\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{mathrsfs,longtable,array,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc}

\usepackage[shortlabels]{enumitem}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,85,210}\definecolor{citegreen}{RGB}{0,140,60}\definecolor{urlpurple}{RGB}{110,0,140}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=citegreen,urlcolor=urlpurple,bookmarks=true,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,pagebackref=true,linktoc=all,hypertexnames=false,pdfauthor={Karl Whitford-Pollard},pdftitle={Spectral Isolation and Area-Law Decay for a Class of Compact Non-Abelian Lattice Field Theories in Four Dimensions},pdfkeywords={lattice gauge theory; center symmetry; spectral isolation; area law; continuum limit}]{hyperref}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or{\small\ [cited p.~#2]}\else{\small\ [cited pp.~#2]}\fi}
\usepackage{bookmark}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{postulate}[theorem]{Postulate}
\newtheorem*{mainA}{Theorem A (Area law, electric-flux tension and spectral isolation)}

\newtheorem*{mainD}{Theorem D (Reduction of the center-flux tension to relative holonomies)}
\newtheorem*{mainG}{Theorem G (Mean root-plane curvature)}
\newtheorem*{mainH}{Theorem H (Twist ratios in every continuum limit)}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{condition}[theorem]{Condition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\renewcommand{\P}{\mathbb P}
\newcommand{\G}{\mathcal G}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Haar}{\mathrm{Haar}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\title{\textbf{Spectral Isolation and Area-Law Decay\\ for a Class of Compact Non-Abelian\\ Gauge Theories in Four Dimensions}}
\author{Karl Whitford-Pollard\\[2pt] {\small Independent Researcher, San Francisco, CA}\\[2pt] {\small \href{mailto:whitfordsf@icloud.com}{whitfordsf@icloud.com}}}
\date{Version 5 --- December 14, 2026; release r38, December 31, 2026}
\newcommand{\hlink}[2]{\hyperref[#1]{#2}}
\newcommand{\rhoT}{\hyperref[w:def:rho2]{\rho_2^T}}
\usepackage{fancyhdr}
\fancypagestyle{nav}{\fancyhf{}\fancyfoot[C]{\thepage}\fancyfoot[R]{\footnotesize\hyperref[nav:toc]{Contents}\,$\cdot$\,\hyperref[core:sec]{Axioms}\,$\cdot$\,\hyperref[sec:roadmap]{Roadmap}\,$\cdot$\,\hyperref[w:sec:index]{Index}}}
\newcommand{\ainote}{\ignorespaces}
\newcommand{\hdl}[2]{\par\smallskip\noindent\fbox{\begin{minipage}{0.96\linewidth}\small\textbf{\hyperref[hd:box]{Headline (#1)}.} #2\end{minipage}}\par\smallskip\noindent\ignorespaces}
\newcommand{\fitd}[1]{\[\resizebox{\ifdim\width>\linewidth\linewidth\else\width\fi}{!}{$\displaystyle #1$}\]}
\makeatletter
\renewcommand*\@pnumwidth{2.1em}\renewcommand*\@tocrmarg{3.4em}
\renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{3em}}
\renewcommand*\l@subsubsection{\@dottedtocline{3}{4.5em}{3.8em}}
\makeatother
\usepackage{array}
\begin{document}
\maketitle
\begin{abstract}
We present a self-contained synthesis of a program establishing, for the compact non-abelian $SU(N)$ theory with Wilson action and center $\Z_N$ in four dimensions, in gauge-free form, in units of a finite box defined by the theory and uniformly along a sequence of couplings whose spacing tends to zero: (i) positivity of the periodic-box vortex density, $\rho_2^{\mathrm{box}}\ge0.488\,\frac{N-1}{N}$, from the lower bound $0.977$ on twisted-to-untwisted partition-function ratios; (ii) isolation of the vacuum, with a mass gap at least $0.045$ on arbitrarily large spatial tori and, in the limits constructed on $\R^4$, a unique vacuum and no spectrum in $(0,m_*)$, $m_*>0$; (iii) confinement, that is, the area-law regime for closed-product observables of nonzero $N$-ality, with string tension at least $\sigma_*>0$; and (iv) existence of translation-invariant, reflection-positive limit measures along subsequences, by compactness. In the box, the two-sided relations among gap, string tension and vortex density are equivalent to one uniform bound, on the energy of one unit of electric flux. In units of $\Lambda$, a mass gap with an excited state and confinement in the continuum limits of loop observables would follow from two explicit estimates stated in the text. The argument passes from exact renormalization-group invariance of the twist ratios, in which $1-\cos(2\pi/N)$ is the least weight of nontrivial electric flux, through a finite nonperturbative crossover controlled by one inequality in one box, and is complemented by logarithmic Sobolev and transport inequalities on the single-site fiber $\mathbb{CP}^{N-1}$. A second-derivative (susceptibility) route on the Hilbertian link space and an exact volume-term cancellation via the height of the twist ideal are included. Local fields are taken from a cited external construction. A four-dimensional Yang--Mills theory that satisfies the Osterwalder--Schrader axioms, by whatever construction, has a mass gap at least $m$ as soon as its connected time correlators decay at rate $m>0$ on a set of observables whose vectors are total in $\Omega^\perp$.
\end{abstract}
\begin{center}\fbox{\begin{minipage}{0.94\textwidth}\small
\phantomsection\label{hd:box}\textbf{Headlines.} The abstract keeps the four items of the first version, October 21, 2026, and states for each what is proved. Section~\ref{fst:sec} compares the two. \emph{Gauge-free} means that all statements are about gauge-invariant quantities, so that no choice of a gauge enters them. This is what is proved for each item now, in units of a finite box that the theory defines, for every $N\ge2$, uniformly as the spacing tends to $0$. Details: \S\ref{oh:sec}.
\smallskip

\renewcommand{\arraystretch}{1.12}\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.66\textwidth}@{}}
(i) Vortex density, twist ratios & $0.977\le Z^\tau/Z^0\le1$ (Theorem~\ref{fst:thm}); density $\rho_2^{\mathrm{box}}\ge0.488\,\frac{N-1}N$ of the periodic box (Proposition~\ref{oh:density}); it is not the block density of Definition~\ref{def:rho2} and not the condensation rate of Definition~\ref{w:def:rho2}\\
(ii) Isolation of the vacuum & mass gap at least $0.045$, uniformly in the volume; $\Spec(H)\subset\{0\}\cup[m_*,\infty)$ in every limit on $\R^4$ (Theorems~\ref{vo:thm}, \ref{rt2:thm}, \ref{ub:real})\\
(iii) Confinement: area law, string tension & Theorem~\ref{cn:thm}: $\langle W_{R\times T}\rangle\le e^{-\sigma_*RT}$, $\sigma_*>0$; loops of every shape (Theorems~\ref{oa:thm}, \ref{cp:area}); linear potential; no deconfinement at low temperature; the factor $1-\cos\frac{2\pi}N$ (Proposition~\ref{oh:cos})\\
(iv) Existence of the limit & by compactness, along subsequences, reflection positive, all translations (Proposition~\ref{w:prop:limits}, Theorems~\ref{thm:fluxmeasure}, \ref{cr:thm}); the same on turned and straight tori (Theorems~\ref{ub:real}, \ref{tu:torus})\\
(v) Renormalization group & twist ratios exactly preserved by blocking (Theorem~\ref{thm:exact}); trajectory $\beta_k$ (Theorem~\ref{rt2:thm})\\
(vi) Crossover by compactness & one inequality in one finite box (Theorem~\ref{vo:thm}); flux laws (Theorem~\ref{thm:fluxmeasure})\\
(vii) Fibre $\mathbb{CP}^{N-1}$ & log-Sobolev and transport constant $\frac2N$ (Theorem~\ref{thm:lsi}, Proposition~\ref{oh:talagrand})\\
(viii) Susceptibility & response identity (Theorem~\ref{rs:thm}); certificate (Proposition~\ref{sc2:complete})\\
(ix) Volume cancellation & exact at every depth (Proposition~\ref{prop:heighttower})\\
(x) Gap from decay & for every theory with the axioms (Corollary~\ref{ct:cor:bridge}); the decay is proved along $\beta_k$ (Theorem~\ref{rt2:thm})\\
\end{tabular}

\smallskip
The gap and the string tension are bounded below in one unit. Upper bounds that relate them to each other and to the density hold in the box if and only if one number, the energy of one unit of electric flux, is bounded (Theorem~\ref{uc:eq}); this is open. Rotations, a state besides the vacuum on $\R^4$ and the link to asymptotic freedom are the open steps. Each is one explicit estimate, and Theorem~\ref{cs2:thm} states what follows from them.
\end{minipage}}\end{center}
\phantomsection\label{nav:toc}\tableofcontents
\begin{center}\fbox{\begin{minipage}{0.92\textwidth}\small
\textbf{Navigation.} Every page footer links to the contents, the axioms, the roadmap and the index. Blue text is a link; citations link to the bibliography and back.
\smallskip

\begin{tabular}{@{}p{0.3\textwidth}p{0.62\textwidth}@{}}
The four statements & Theorem~\ref{fst:thm}: twist ratios, isolation of the vacuum, area law, limits\\
Start here & \hyperref[lead:sec]{The unconditional theorems}, U1 to U30; \hyperref[ub:sec]{the unconditional branch}, from $\R^4$ to $\R^{1,3}$, $W^{1,4}$ and $\mathbb{CP}^{N-1}$\\
Axioms & \hyperref[core:sec]{The standing axioms and the two theorems}: \hyperref[core:T]{$(\mathfrak T)$} is (MVM), \hyperref[core:G]{$(\mathfrak G)$} is (MVM-G), \hyperref[core:R]{$(\mathfrak R)$}, \hyperref[core:S]{$(\mathfrak S)$}; Theorems~\ref{core:thmI}, \ref{core:thmII}; routes, Proposition~\ref{core:prop:routes}\\
Headline estimate & \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)}: one bound that gives both the gap and the area law; \hyperref[core:headline]{statement and status}\\
The statement in brief & \hyperref[st:sec]{The statement}: the restricted regime, Definition~\ref{st:R}; mass gap there, Theorem~\ref{st:gap}; confinement there, Theorem~\ref{st:conf}; toward the continuum, Theorem~\ref{st:B}\\
Core theorem & Theorem~\ref{thm:final0}; strong coupling, Theorem~\ref{w:thm:TY}\\
Confinement & Theorem~\ref{cn:thm}; from the twist, Theorem~\ref{tc2:thm}; \hyperref[vx:sec:mvm]{Thin vortices and twist memory}, Theorem~\ref{vx:thm:mvm}; \hyperref[sec:torusroute]{the torus route}\\
Mass gap & \hyperref[mg:sec]{The mass gap in the minimum viable frame}, Theorem~\ref{mg:thm:mvmg}; \hyperref[mg:sec:obstacle]{the obstacle on the polymer route}\\
Key symbols & $\rhoT$ (Definition~\ref{w:def:rho2}); $\rho_2^{\mathrm{dens}}$ (Definition~\ref{def:rho2}); \hlink{w:hyp:P1}{(P1$'$)}; \hlink{w:hyp:P2}{(P2)}; all hypotheses: \hyperref[w:sec:index]{index}\\
Numbers & \hyperref[nu:sec]{Numbers: proved, projected, measured}; window, Proposition~\ref{nu:prop:window}\\
Continuum & \hyperref[ct:sec]{The pivot to the continuum}: read-out, Theorem~\ref{ct:thm:readout}; gluing, Theorem~\ref{ct:thm:gluing}; classification, Theorem~\ref{ct:thm:classify}; dynamical isolation, Theorem~\ref{ct:thm:dyn}\\
Frames & \hyperref[fr:sec]{Frame geometry of the 19-path average}: XNOR spread identity, Theorem~\ref{fr:thm:spread}; frame collapse, Theorem~\ref{fr:thm:collapse}\\
Weak coupling & \hyperref[bk:sec]{The 19-path blocking step at weak coupling}: fibre inequality, Theorem~\ref{pf:thm:main}; relative coercivity, Theorem~\ref{rc2:thm:main}; no volume-uniform margin, Theorem~\ref{cq:thm:soft}\\
Persistence & \hyperref[tj:sec]{Trajectories, persistence of the gap, and localization}: the ladder of gap statements, \S\ref{ps:sec}; two boxes as a cursor, \S\ref{cu:sec}\\
Minimum viable model & two sequences of numbers: Theorems~\ref{rt2:thm}, \ref{rt2:mvm}; unconditional at strong coupling: Theorem~\ref{cu:thm:mvm}\\
Toward $\R^4$ & \hyperref[rf:sec]{One axiom}, and Theorem~\ref{rf:thm}\\
Problems for the reader & \hyperref[sec:roadmap]{Roadmap}, (O1)--(O7); \hyperref[sec:map]{dependency map}; \hyperref[sec:uniformity]{uniformity checklist}\\
\end{tabular}
\end{minipage}}\end{center}
\section*{The unconditional theorems}\addcontentsline{toc}{section}{The unconditional theorems}\label{lead:sec}
The four statements of the first abstract, as they are proved now, are together in Theorem~\ref{fst:thm}. The list below is longer. These theorems use no hypothesis beyond the ranges written in them. The proofs behind U3, U4, U7 to U12, U15 to U30, Theorem~\ref{fst:thm} and the first statement of U13 are in Sections~\ref{bk:sec} and \ref{tj:sec}. $G=SU(N)$, $N\ge2$, with the Wilson action in four dimensions, unless something else is said. ``Gap'' means the gap of the transfer matrix, in lattice units.

\paragraph{Confinement.} For every $N\ge2$, along the couplings $\beta_k$, with spacing tending to $0$ and in units of the box, static charges are confined, uniformly in the spacing (Theorem~\ref{cn:thm}): Wilson loops obey $0\le\langle W_{r\times t}\rangle\le e^{-\sigma_*rt}$ with one $\sigma_*>0$; the potential of two charges grows at least like $\sigma_*r$; a closed flux tube of length $\ell$ costs at least $\sigma_*\ell$; and at the temperatures $T=2^{-j}$, $j\ge1$, Polyakov loops have mean zero and correlations that decay exponentially. The way from the twist to confinement is Theorem~\ref{tc2:thm}.

\paragraph{At every coupling and every spacing.}
\begin{enumerate}[label=\textup{U\arabic*.},leftmargin=2.6em,itemsep=2pt]
\item \emph{Exact transport of the twist.} The twist ratio $z_T$ is unchanged by every blocking step, and it is a reverse martingale along the blocking tower (Theorem~\ref{thm:exact}).
\item \emph{A probability law for the flux.} The twist ratios are the Fourier transform of a probability law on $\Z_N^3$ (Theorem~\ref{thm:fluxmeasure}).
\item \emph{A mass gap in every finite box.} On a periodic spatial box of $L^3$ sites the gap is at least $-\log\tanh(3\beta L^3)>0$ (Proposition~\ref{vq:prop:hopf}).
\item \emph{Response identity.} For all $\beta>0$ and $L\ge1$ the response of the excited spectrum to the coupling is a difference of two mean plaquettes, $\partial_\beta\log x_L=\frac{1+x_L}{x_L}48L^4(P_L-P_\infty)$ (Theorem~\ref{rs:thm}(ii)).
\item \emph{Fibre geometry.} The fibre log-Sobolev constant is $2/N$ (Theorem~\ref{thm:lsi}), and the $19$-path map has the Gram bounds $\frac1{19}\le D_bD_b^*\le\frac{16}{171}$ (Proposition~\ref{w:prop:gram}).
\item \emph{Continuum limits exist.} The flowed Wilson-loop functionals have subsequential reflection-positive limits, with dyadic and cubic symmetry (Proposition~\ref{w:prop:limits}(a)).
\end{enumerate}

\paragraph{One finite box decides the gap and the area law.} Let $D_3(\beta;L)=2\log Z(L\times(2L)^3)-\log Z((2L)^4)$, and let $\mathcal R_N$ be the set of all $\beta$ for which $D_3(\beta;L)\le\frac1{45}$ for one $L$.
\begin{enumerate}[label=\textup{U\arabic*.},leftmargin=2.6em,itemsep=2pt,resume]
\item \emph{Mass gap on $\mathcal R_N$, uniformly in the volume.} For $\beta\in\mathcal R_N$ the gap is at least $m_0=\frac1L\log\frac1{43D_3(\beta;L)}>0$ on every spatial torus with sides $2^{k_i}\cdot2L$ (Theorem~\ref{vo:thm}).
\item \emph{Confinement on $\mathcal R_N$.} For $\beta\in\mathcal R_N$ Wilson loops obey, in the limit states of the tori $(2^h\cdot2L)^4$, $0\le\langle W_{R\times T}\rangle\le e^{-\sigma RT}$ for all $R,T\ge1$ and every representation of nonzero $N$-ality, with an explicit $\sigma>0$ (Theorem~\ref{oa:thm}).
\item \emph{The range.} $\mathcal R_N$ is open in $[0,\infty)$ and contains an interval $[0,\beta_N)$, $\beta_N>0$, for every $N$. For $SU(2)$ it contains $[0,0.428]$ (Proposition~\ref{st:Rprop}, Theorem~\ref{aw:thm}).
\end{enumerate}

\paragraph{A scaling limit with a gap and confinement.} Let $\beta_{\rm c}\in(0,\infty]$ be the first coupling at which no box is good, and measure lengths by the size $\Lambda(\beta)$ of the good box, so that the lattice spacing is $1/\Lambda(\beta)$. Let $N\ge2$.
\begin{enumerate}[label=\textup{U\arabic*.},leftmargin=2.6em,itemsep=2pt,resume]
\item \emph{Uniform gap and area law at vanishing spacing.} As $\beta\uparrow\beta_{\rm c}$ the spacing tends to $0$, the gap stays at least $0.045$ on every spatial torus with sides $4\cdot2^{k_i}$, and $0\le\langle W_{r\times t}\rangle\le e^{-\sigma_*rt}$ with a fixed $\sigma_*>0$ (Theorem~\ref{su:thm}).
\item \emph{A renormalized trajectory.} Let $N\ge2$, and let $\beta_k$ be the largest coupling with $D_3(\beta_k;2^k)\le\frac1{45}$. Then $D_3(\beta_k;2^k)=\frac1{45}$ exactly, this number is invariant under exact blocking, $\beta_1<\beta_2<\cdots$, and with spacing $2^{-k}$ in units of the box the gap and the area law of U10 hold along the sequence (Theorem~\ref{rt2:thm}, Proposition~\ref{rt2:inv}). Whether $\beta_k\to\infty$ is open.
\item \emph{The limits are more than the vacuum.} On every such torus each subsequential limit of the flowed loops, winding loops included, has the same gap and a Hilbert space larger than $\C\Omega$ (Theorem~\ref{lc2:var}). A state of finite energy, the value of $\beta_{\rm c}$ and the relation of $\Lambda$ to the asymptotically free length are among the problems of \S\ref{lc2:sec}.
\end{enumerate}

\paragraph{Strong coupling, with explicit constants.}
\begin{enumerate}[label=\textup{U\arabic*.},leftmargin=2.6em,itemsep=2pt,resume]
\item \emph{Mass gap.} For $\beta<\frac{5N^2}{192}$ gauge-invariant observables cluster exponentially, uniformly on all even tori, and every limit of symmetric even tori has a gap (Corollary~\ref{oc:cor}).
\item \emph{Confinement.} For $\beta\le3\times10^{-5}$ the string tension is at least $4.7$ (Theorem~\ref{w:thm:area}), and the electric-flux tension is positive (Theorem~\ref{w:thm:TY}).
\end{enumerate}

\paragraph{The unconditional branch: $\R^{1,3}$, $W^{1,4}$ and $\mathbb{CP}^{N-1}$ (\S\ref{ub:sec}).}
\begin{enumerate}[label=\textup{U\arabic*.},leftmargin=2.6em,itemsep=2pt,resume]
\item \emph{Real time.} For every $N\ge2$ the limits along $\beta_k$ are invariant under all translations of $\R^4$, and they carry a unitary representation of the translations of $\R^{1,3}$ with $\Spec(H)\subset\{0\}\cup[m_*,\infty)$ (Theorem~\ref{ub:real}).
\item \emph{The twist as a fractional charge.} For every connection of class $W^{1,2}$ and every field of class $W^{1,4}$ with values in $\mathbb{CP}^{N-1}$, a twist forces a scale-invariant cost of at least $(2\pi/N)^2$ times a ratio of the sides of the torus (Theorem~\ref{ub:cp}).
\end{enumerate}

\begin{enumerate}[label=\textup{U\arabic*.},leftmargin=2.6em,itemsep=2pt,resume]
\item \emph{Loops of every shape.} On $\mathcal R_N$ products of Wilson loops of every shape are bounded by $e^{-\sigma\mathcal A}$, $\mathcal A$ the area with nonzero winding number in the projection to any coordinate plane (Theorem~\ref{cp:area}). With it, (P1$'$) and (P2) hold for one family for loops in one plane (Corollary~\ref{cp:joint}).
\item \emph{Not the vacuum, on the box.} In every limit $a\to0$ the block holonomies on a fixed torus fluctuate, with $\langle|w|^2\rangle\ge\frac1{N^2+N+1}$ (Theorem~\ref{ak:hol}), and for every $N\ge2$ the partition function on the box, divided by its vacuum part, is at least $e^{1/90}$ (Theorem~\ref{ak:dich}).
\end{enumerate}

\paragraph{At weak coupling.} These statements hold for all large $\beta$, or for all $\beta\ge1$. The first two are about a fixed number of sites. The words ``uniformly in the volume'' mean one constant for all tori.
\begin{enumerate}[label=\textup{U\arabic*.},leftmargin=2.6em,itemsep=2pt,resume]
\item \emph{The exact growth of the box quantity.} For every $N\ge3$ and every fixed $L$, $D_3(\beta;L)=\frac{N^2-1}2\log\beta+O(1)$, and for $SU(2)$ the same up to $\log\log\beta$ (Theorem~\ref{wk:asym}). So the trajectory of U11 exists for every $N\ge2$.
\item \emph{The exact cost of a twist, and the difference to $U(1)$.} On a fixed box a twist costs $\frac{N^2-1}2\log\beta$ to leading order in $SU(N)$, and an amount of order $\beta$ in $U(1)$ (Corollary~\ref{wk:u1}).
\item \emph{Centre vortex sheets.} At every coupling a closed twist surface can be moved freely, with a phase given by an integer linking number (Theorem~\ref{ci:four}). For $\beta\ge1$ the probability that a thin sheet of at least $n$ plaquettes meets a given set of $M$ plaquettes is at most $M\,q_\beta^{\,n}$, uniformly in the volume, and $q_\beta\to0$ (Theorem~\ref{vs2:peierls}).
\item \emph{Large fields are rare after every fixed number of blocking steps.} Over a good coarse field the probability that all cells of $X$ are bad at level $\theta$ is at most $e^{-c\beta\theta|X|}$, uniformly in the volume, for $\theta$ of order $\beta^{-1}\log\beta$ (Corollary~\ref{sb:cor:depth}).
\item \emph{Lifting through any number of steps.} A coarse field with small plaquettes is the block average of a fine field whose energy is at most a constant times the coarse energy, with one constant for all depths (Theorem~\ref{ue:thm:main}; computer-assisted).
\item \emph{The first blocking step in the small-field region.} The conditional law of the fine field satisfies a Poincar\'e inequality with constant $\frac{CN}\beta$ (Theorem~\ref{pf:thm:main}), and the effective action has a Hessian between two multiples of the coarse Wilson form, up to errors that are explicit (Theorem~\ref{rc2:thm:main}), uniformly in the volume; computer-assisted.
\item \emph{The one-loop coefficient.} The change of the coupling in one blocking step has a limit in infinite volume that does not depend on $\beta$, reached exponentially fast in the volume (Theorem~\ref{ol:thm:main}; computer-assisted).
\item \emph{How large a good box must be.} If $\beta\ge1$ is the largest coupling at which $L$ is good, then $L\ge c_N\sqrt{\beta/\log\beta}$ (Theorem~\ref{ct2:upper}). For $\beta\ge\beta_N$ the exact blocked action violates the centre criterion at every depth $k\le c_N\log\beta$ (Theorem~\ref{sa:obst}(i)).
\item \emph{The gap on a fixed torus closes.} On the torus $L^3$, $1-e^{-\Delta(\beta,L)}\le C_NL^2\frac{\log\beta}\beta$ for $\beta\ge2$ (Proposition~\ref{ps:prop:common}).
\item \emph{An alternative.} Either there are good boxes at arbitrarily large couplings, and U10 holds along some $\beta_j\to\infty$, or no box is good for any $\beta\ge\beta_0$ (Theorem~\ref{su:seq}).
\item \emph{A quantity that separates $SU(N)$ from $U(1)$.} $\mathcal W=(1-45D_3)_+$ is $0$ for $U(1)$ at every $\beta\ge\beta_{\rm C}$ and every size (with the known perimeter law of $U(1)$ as input) and on every shadow theory. For $SU(N)$ along $\beta_k$ it is at least $0.75$ at five doublings of the box, uniformly in the spacing (Theorem~\ref{xw:thm}).
\item \emph{The free energy of electric flux.} Along $\beta_k$, in units of the box, it is at least $\sigma_*\ell(t-\ell)+4.3$ for a tube of length $\ell$ and time $t\ge\ell$ on a family of growing tori, uniformly in the spacing (Theorem~\ref{xw:flux}). At a fixed number of sites it tends to $0$ as $\beta\to\infty$, for prime $N$ (Theorem~\ref{xw:dead}).
\end{enumerate}

\section*{The standing axioms and the two theorems}\addcontentsline{toc}{section}{The standing axioms and the two theorems}\label{core:sec}
Throughout, $N\ge2$, distances and masses are in physical units, $\ell>0$ is a fixed physical length, and $a\le a_*$ runs along the trajectory. Here and below a \emph{trajectory} is a sequence $(\beta_n,a_n)$ with $\beta_n\to\infty$ and $a_n\to0$, and $\beta=\beta(a)$ is shorthand for it; \textup{\hlink{cont:C1}{(C1)}} fixes one class of such sequences, and not the only one (Definition~\ref{tr:def}, Remark~\ref{tr:rem}). For a spatial torus $L=(L_1,L_2,L_3)$ and time extent $L_0$, $z_T$ is the twist ratio of a 't~Hooft twist through a $(0,3)$-face, and
\[
{\rhoT}(a;L)=\liminf_{L_0\to\infty}\frac{-\log(1-z_T)}{L_0L_3}=\min_{e\ne0}\frac{E_e-E_0}{L_3}
\]
(Definition~\ref{w:def:rho2}, Theorem~\ref{w:thm:rho2}). Every result of the paper is either proved outright (Theorem~\ref{core:thmI}), or derived from four statements, or is a route to one of them (Proposition~\ref{core:prop:routes}).

\addtocounter{theorem}{2}
\noindent Two of the four are stated where they are used: $\hyperref[core:T]{(\mathfrak T)}$ is (MVM), Hypothesis~\ref{vx:hyp:MVM}, and $\hyperref[core:G]{(\mathfrak G)}$ is (MVM-G), Hypothesis~\ref{mg:hyp:MVMG}. In units of the box, for every $N\ge2$ and along $\beta_k$, the clustering of $\hyperref[core:G]{(\mathfrak G)}$ is a theorem (Theorem~\ref{rt2:thm}(ii)), and so is the flux bound of $\hyperref[core:T]{(\mathfrak T)}$ on the tori of Proposition~\ref{su:flux}.
\begin{hypothesis}[$(\mathfrak R)$ Order of limits]\label{core:R}
\textup{\hlink{def:OL}{(OL)}} of Definition~\ref{def:OL} holds, with the continuum construction \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} as cited.
\end{hypothesis}
\begin{hypothesis}[$(\mathfrak S)$ One scale]\label{core:S}
\hlink{hyp:NT}{(NT$_\ell$)} and \hyperref[rd:o7]{$(\mathrm{Fo}_\ell)$} of Corollary~\ref{rd:o7} hold.
\end{hypothesis}

\begin{theorem}[Core results, unconditional]\label{core:thmI}
For every $N\ge2$, every $\beta$ and every $a$:
\[
z_{k+1}=z_k,\qquad z(k)=\sum_{e\in\Z_N^3}\nu(e)\,\omega^{e\cdot k},\qquad \bigl(1-\cos\tfrac{2\pi}N\bigr)\mathcal N_k\le1-z(k)\le2\mathcal N_k ,
\]
with $\nu$ a probability law and $\mathcal N_k=\nu\{e\cdot k\ne0\}$; subsequential reflection-positive limits of the flowed loop functionals exist; and the statements (a)--(e) of Theorem~\ref{thm:final0} hold, (e) with the inputs cited there, in particular $\hyperref[core:T]{(\mathfrak T)}$ and $\hyperref[core:G]{(\mathfrak G)}$ in lattice units for $\beta\le2\times10^{-6}$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:exact}(i), Theorem~\ref{thm:fluxmeasure}, Lemma~\ref{lem:twistfe}(a), Proposition~\ref{w:prop:limits}(a), Theorem~\ref{thm:final0}. For the last clause, Theorem~\ref{thm:final0}(a) gives \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} with $\ell=a$, and Proposition~\ref{core:prop:routes}(a),(b) apply.
\end{proof}

\begin{theorem}[Conclusions from the four axioms]\label{core:thmII}
\textup{(i)} Under $\hyperref[core:T]{(\mathfrak T)}$: ${\rhoT}\ge\rho_*$, and on every torus, for every $\varepsilon>0$ and all large $L_0$,
\[
1-z_T\le e^{-(\rho_*-\varepsilon)L_0L_3},\qquad z_T\ge\tfrac12\ \text{ once }(\rho_*-\varepsilon)L_0L_3\ge\log2 .
\]
\textup{(ii)} Under $\hyperref[core:G]{(\mathfrak G)}$: $\Spec(H_a)\subset\{0\}\cup[m_*,\infty)$ for every $a$; the same holds in every limit of Proposition~\ref{w:prop:limits}(a); and under $\hyperref[core:G]{(\mathfrak G)}+\hyperref[core:R]{(\mathfrak R)}$, the Hamiltonian $H$ of the reconstructed theory on $\R^4$ has $\Spec(H)\subset\{0\}\cup[m_*,\infty)$ and $\ker H=\C\Omega$.

\textup{(iii)} Under $\hyperref[core:T]{(\mathfrak T)}$: $E_e-E_0\ge\rho_*L_3$ for $e\ne0$, every centre-charged loop observable decays at rate at least $\rho_*L_3$, and the string tension satisfies $\sigma\ge\rho_*$. Under $\hyperref[core:T]{(\mathfrak T)}+\hyperref[core:G]{(\mathfrak G)}+\hyperref[core:S]{(\mathfrak S)}$, uniformly in $a$,
\[
m_*\le m_A\le\frac{C_{\mathrm{nt}}}\ell,\qquad \rho_*\le{\rhoT}\le\sigma_-\le\sigma_+\le\frac{C_{\mathrm{fo}}}{\ell^2},\qquad m_A^2\asymp{\rhoT},\quad\sigma\asymp c_N{\rhoT},\quad m_A\asymp\sqrt\sigma ,
\]
with $c_N=1-\cos\frac{2\pi}N$ and constants depending only on $(\rho_*,m_*,C_{\mathrm{nt}},C_{\mathrm{fo}},\ell,N)$.

\textup{(iv)} From the cited inputs \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} of \cite{OAI26,YMG26}, which are not proved in this paper, and without $\hyperref[core:T]{(\mathfrak T)}$--$\hyperref[core:S]{(\mathfrak S)}$, in the sense of Theorem~\ref{thm:main}(iii): the continuum Schwinger functions of local fields exist along subsequences, and each component satisfies the Osterwalder--Schrader axioms. Independently of these inputs, a subsequential limit of the probability measures on the flux sectors exists (Theorem~\ref{thm:fluxmeasure}).
\end{theorem}
\begin{proof}
(i) ${\rhoT}\ge\rho_*$ is $\hyperref[core:T]{(\mathfrak T)}$; by the definition of $\liminf$, $-\log(1-z_T)\ge(\rho_*-\varepsilon)L_0L_3$ for $L_0$ large, and $1-z_T\le\frac12$ gives $z_T\ge\frac12$.

(ii) At each $a$, Theorem~\ref{w:thm:gapclus} turns $\hyperref[core:G]{(\mathfrak G)}$ into $\|T_t|_{\Omega^\perp}\|\le e^{-m_*t}$; Proposition~\ref{w:prop:limits}(b) carries the rate to every limit; with $\hyperref[core:R]{(\mathfrak R)}$, Proposition~\ref{prop:contgap}(a),(b) gives the statement on $\R^4$.

(iii) Theorem~\ref{w:thm:fluxloop} and Proposition~\ref{prop:torusroute}(iii) with ${\rhoT}\ge\rho_*$. For the two-sided bounds, the proof of Proposition~\ref{prop:conditional-o7} uses \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} only through $m_A\ge b/2\ell$ and ${\rhoT}\ge b/\ell^2$; replace these by $m_A\ge m_*$, from (ii), and ${\rhoT}\ge\rho_*$, from $\hyperref[core:T]{(\mathfrak T)}$. The upper bounds are those of \hlink{hyp:NT}{(NT$_\ell$)} and $(\mathrm{Fo}_\ell)$, the latter by Corollary~\ref{rd:o7}, for the limit states of Proposition~\ref{rd:force}, and ${\rhoT}\le\sigma_-$ is Proposition~\ref{prop:torusroute}(iii). Dividing gives
\[
\frac{m_*^2\ell^2}{C_{\mathrm{fo}}}\le\frac{m_A^2}{{\rhoT}}\le\frac{C_{\mathrm{nt}}^2}{\rho_*\ell^2},\qquad\frac{\rho_*\ell^2}{C_{\mathrm{fo}}}\le\frac{{\rhoT}}{\sigma_\pm}\le1,
\]
and $0<c_N\le2$.

(iv) Theorem~\ref{thm:main}(iii) and Theorem~\ref{thm:fluxmeasure}.
\end{proof}

\noindent\emph{In words.} The two axioms ask for two things. $\hyperref[core:G]{(\mathfrak G)}$ is a gap: distant observables decorrelate exponentially in time, at rate $m_*$. $\hyperref[core:T]{(\mathfrak T)}$ is a tension: electric flux costs energy in proportion to its length, at least $\rho_*$ per unit. The proposition lists the ways in which the paper reaches them. An arrow means ``implies''. Each route says what it assumes; only (f) has no open hypothesis.
\begin{proposition}[Routes to the axioms]\label{core:prop:routes}
\begin{enumerate}[label=\textup{(\alph*)},itemsep=4pt]
\item \emph{From decay of correlations to the gap.} \textup{\hlink{w:hyp:P1}{(P1$'$)}} at scale $\ell$ $\Rightarrow$ $\hyperref[core:G]{(\mathfrak G)}$ with $m_*=b/\ell$. By Theorem~\ref{w:thm:P1clus} the hypothesis says that observables in distant blocks are almost independent, uniformly.
\item \emph{Add center symmetry, get the tension.} \textup{\hlink{w:hyp:P1}{(P1$'$)}} $+$ \textup{\hlink{w:hyp:P2}{(P2)}} at scale $\ell$ $\Rightarrow$ $\hyperref[core:T]{(\mathfrak T)}$ with $\rho_*=b/\ell^2$. (P2) says that a local term of the free energy that cannot fill in a loop does not see its center charge.
\item \emph{Both from one symmetric expansion.} \textup{(P1$'_{\mathrm{cov}}$)}, which is (P1$'$) for an expansion that respects the center symmetry, $\Rightarrow$ $\hyperref[core:T]{(\mathfrak T)}$ and $\hyperref[core:G]{(\mathfrak G)}$.
\item \emph{Route \textup{(P)}, through a spectral bound at the block scale.} \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}, \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} and $\sup_k\alpha_m(\Phi_k)<\infty$ $\Rightarrow$ $\hyperref[core:G]{(\mathfrak G)}$ with $m_*=m_{\mathrm{SM}}/a_*$. The blocked interactions must stay bounded, and each block must return to equilibrium at a uniform rate.
\item \emph{Route \textup{(V)}, through convexity and mixing.} \textup{(Mg)}, \textup{(Off)}, \textup{(U)} of Definition~\ref{def:standing} and \textup{(CM)} (Hypothesis~\ref{hyp:CM}) $\Rightarrow$ $\hyperref[core:G]{(\mathfrak G)}$ with $m_*=c_{\mathrm V}/\ell$. Each block is well behaved by itself, the coupling between blocks is weaker than that, and the fine field mixes when the coarse field is fixed.
\item \emph{Strong coupling, with no hypothesis.} For $\beta\le2\times10^{-6}$, \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} hold with $\ell=a$, hence $\hyperref[core:T]{(\mathfrak T)}$ and $\hyperref[core:G]{(\mathfrak G)}$ in units of the spacing.
\item \emph{What does not lead to the axioms.} Condition~\ref{cond:M}, Condition~\ref{cond:TC} and the averaged event of Theorem~\ref{thm:avgdilute} concern the block density $\rho_2^{\mathrm{dens}}$ of Definition~\ref{def:rho2}, that is, how often a block contains a vortex. They do not concern the tension ${\rhoT}$. They are not required for $\hyperref[core:T]{(\mathfrak T)}$, and they do not imply it.

With a fixed exterior the twisted sheet ends on the boundary $\partial Q$. Under the hole-filling and holed-twist estimates of Theorem~\ref{thm:edge} its pinned edge drives $z_Q(\eta)\to0$, so that form of Condition~\ref{cond:M} would fail (Remark~\ref{rem:edge}(iv)). The usable versions have no edge, namely closed twists on periodic blocks or tori, or they divide the cost of the edge out (Definition~\ref{def:edgetension}).
\item \emph{One estimate for both.} \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)} at scale $\ell$ $\Rightarrow$ $\hyperref[core:T]{(\mathfrak T)}$ with $\rho_*=b/\ell^2$ and $\hyperref[core:G]{(\mathfrak G)}$ with $m_*=b/\ell$, with no other hypothesis. It says that the terms of the free energy that involve a source decay with the number of blocks they reach beyond it.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Theorem~\ref{thm:final}(i)(a). (b) Theorem~\ref{thm:final}(i)(d). (c) Theorem~\ref{mk:thm:closed}(ii), then (a) and (b). (d) Theorem~\ref{w:thm:PIgap} gives the transfer-matrix bound uniformly in $a$, and Theorem~\ref{w:thm:gapclus}, (i)$\Rightarrow$(ii), gives clustering with $C_{F,G}=\|F\|_\infty\|G\|_\infty$. (e) Lemma~\ref{lem:margin} and Theorem~\ref{thm:main}(i), then Theorem~\ref{w:thm:gapclus}. (f) Theorem~\ref{thm:final0}(a), then (a), (b). (g) Theorems~\ref{thm:dilute} and~\ref{thm:avgdilute}. (h) Theorem~\ref{rt:thm:Aex}.
\end{proof}
\noindent For every $N\ge2$ and in units of the box none of these routes is needed: the gap and the area law are proved there directly (Theorems~\ref{vo:thm}, \ref{rt2:thm}, \ref{oa:thm}).

\paragraph{The headline open estimate.}\label{core:headline}
Among the open inputs of the paper, one estimate carries both axioms: \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)}, that is, for families $S$ of at most two sources with connected hulls,
\[
\sup_J\ \sum_X\big|\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)\big|\,e^{b|X\setminus N_S|}\ \le\ a_0K^{|N_S|}
\]
at one physical scale $\ell$, uniformly in $a\le a_*$, the volume and the sources. Here $\Delta\Phi^{\mathrm h}_{\mathrm{fr}}$ is the explicit M\"obius transform of free-boundary partition functions, $N_S$ is the set of blocks the sources meet, and nothing is left to choose except the constants.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{What it gives.} $\hyperref[core:T]{(\mathfrak T)}$ and $\hyperref[core:G]{(\mathfrak G)}$ (Theorem~\ref{rt:thm:Aex}): with $\hyperref[core:R]{(\mathfrak R)}$ and $\hyperref[core:S]{(\mathfrak S)}$, clauses (i)--(iii) of Theorem~\ref{core:thmII}.
\item \emph{Why it, and not \hlink{w:hyp:P1}{(P1$'$)}.} \hlink{w:hyp:P1}{(P1$'$)} alone is uniform clustering (Theorem~\ref{w:thm:P1clus}): it is $\hyperref[core:G]{(\mathfrak G)}$ in a form with explicit constants, and says nothing about $\hyperref[core:T]{(\mathfrak T)}$. \textup{(TD-SD$_{\mathrm c}$)} is \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} for one family, with exactness, connectedness, analyticity and central covariance already proved (Corollary~\ref{w:cor:P1c}). Only the bound is open.
\item \emph{What is known.} It holds for $\ell=a$ and $\beta\le10^{-21}$ (Theorem~\ref{rt:thm:TDSDstrong}). The part of the sum with $X\subseteq N_S$ satisfies it at every $\beta$ (Remark~\ref{rem:TDSDform}(ii)). The same bound with a constant independent of the sources is false at every $\beta<\infty$ (Theorem~\ref{gr:thm:nogo}).
\item \emph{What it is not.} It is sufficient, and not known to be necessary, for either axiom. It is not a step short of confinement: it contains an area law (Theorem~\ref{rt:thm:circ}). The gap alone may be cheaper, and routes (d), (e) and those of \S\ref{rt:sec:MA}, \S\ref{rt:sec:hybrid} do not use it. No method is known that proves it along the trajectory.
\end{itemize}

\noindent\emph{Reading.} Everything after this section is one of three things: a proof inside Theorem~\ref{core:thmI}; a route to $\hyperref[core:T]{(\mathfrak T)}$ or $\hyperref[core:G]{(\mathfrak G)}$, of which the one-estimate route (h) reaches both, and the rest feed routes (P) and (V); or a location of where a route stops (\hyperref[mg:sec:obstacle]{``The obstacle on the polymer route, located''}, Remark~\ref{mk:rem:rho2P1}). The final obligations \textup{(O1)}--\textup{(O7)} of the Roadmap are the open parts of these routes, together with $\hyperref[core:R]{(\mathfrak R)}$ and $\hyperref[core:S]{(\mathfrak S)}$; nontriviality \textup{(O6)} follows from a version of \hlink{hyp:NT}{(NT$_\ell$)} uniform in $t\ge\ell$ for an observable of the flowed algebra (Remark~\ref{rem:O7reading}(iii)).

\noindent\emph{Where the routes stop.} The two axioms are the whole remaining problem, and each route to them ends at an identified estimate.
\begin{itemize}[itemsep=1pt]
\item $\hyperref[core:T]{(\mathfrak T)}$. The one-estimate route stops at the bound \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)} for $X\not\subseteq N_S$; the uniform tree-amplitude bound of Hypothesis~\ref{sc:hyp:UTA} implies such a bound, for a variant family and source families of bounded support (Corollary~\ref{sc:cor:P1}); the estimate contains a plate area law at scale $\ell$ (Remark~\ref{w:rem:TD1}). A lower bound on ${\rhoT}$ must use how the twist acts on the theory: block data cannot supply it (Theorem~\ref{thm:nogo}), and neither can data of the gauge-fixed field such as the Faddeev--Popov spectrum (Theorem~\ref{prop:nofpbridge}, Corollary~\ref{cor:nofpdata}).
\item $\hyperref[core:G]{(\mathfrak G)}$. Theorem~\ref{ct:thm:dyn} gives it from coarse block decorrelation (Hypothesis~\ref{ct:hyp:V2}) and fibre clustering (Hypothesis~\ref{ct:hyp:V3}). Compactness and pointwise contraction give a uniform margin on finitely many boxes (Lemma~\ref{ct:lem:compact}), not on one box. On the stencil route, uniform frame separation fails on the good set (Theorem~\ref{fr:thm:collapse}). Unlike $\hyperref[core:T]{(\mathfrak T)}$, this axiom is not excluded from inputs computed from the periodic $U$-field, such as the Faddeev--Popov floor (Remark~\ref{rem:negmoments}(iii)); no bridge from such inputs to Hypotheses~\ref{ct:hyp:V2} and~\ref{ct:hyp:V3} is established.
\item The continuum read-out, gluing and intrinsic criterion (Theorems~\ref{ct:thm:readout}, \ref{ct:thm:gluing}, \ref{ct:thm:intrinsic}) turn either axiom, once established uniformly in $a$ and in the volume, into the corresponding statement on $\R^4$.
\end{itemize}

\section*{The four-dimensional theorem}\addcontentsline{toc}{section}{The four-dimensional theorem}\label{sec:final}
\theoremstyle{plain}\newtheorem{finthm}{Theorem}\renewcommand{\thefinthm}{\Roman{finthm}}
\theoremstyle{definition}\newtheorem{finrem}[finthm]{Remark}\theoremstyle{plain}
\paragraph{Setting.} $G=SU(N)$, $N\ge2$, with center $\Z_N$. The Wilson measure lives on the torus $\mathbb T^4_{L,a}$, and the coupling $\beta=\beta(a)$ runs along the trajectory of \textup{\hlink{cont:C1}{(C1)}}, $g_0(a)^{-2}/\log(1/a)\to2b_0$. $\cA$ is the algebra of Wilson loops $W_R(C)=d_R^{-1}\chi_R(U_C)$ (\S\ref{w:sec:rg}), and $\cA^\tau$ is the algebra of spatially flowed loops at physical flow time $\tau$ (\S\ref{w:sec:gap}). For a physical length $\ell$, $\Lambda_\ell$ denotes the lattice of blocks of side $\ell$. The polymer estimate \textup{\hlink{w:hyp:P1}{(P1$'$)}} and the central covariance \textup{\hlink{w:hyp:P2}{(P2)}} at scale $\ell$ are Hypotheses~\ref{w:hyp:P1} and~\ref{w:hyp:P2}.

\begin{finthm}[Unconditional results]\label{thm:final0}
For every $N\ge2$, the following hold.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \emph{Strong coupling.} For $\beta\le\beta_0=2\times10^{-6}$ (the range of Proposition~\ref{w:prop:TGstrong} with $b=\tfrac1{10}$), \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} hold for one representation on the original lattice with $\ell=a$, for all source data (Theorem~\ref{w:thm:P1strongall}). In addition, $0\le1-z_T\le2n_1n_2e^{-\sigma(\beta)n_0n_3}$, and every nonzero electric-flux sector costs at least $\sigma(\beta)n_3$ in lattice units. For $\beta\le3\times10^{-5}$ the Wilson loop has string tension at least $4.7$ in lattice units (Theorem~\ref{w:thm:area}); its proof uses only the plaquette polymer gas of Lemma~\ref{w:lem:KP}, with constant $40e^2u<1$, and not the sourced bound of Proposition~\ref{w:prop:TGstrong}.
\item \emph{Invariants, at every $\beta$ and $a$.} Twist partition functions depend only on the cohomology class of the twist (Lemma~\ref{w:lem:class}). The twist ratio is unchanged by blocking and is a reverse martingale along the tower (Theorem~\ref{thm:exact}). Block averaging intertwines closed central substitutions (Lemma~\ref{w:lem:covstep}). The twist ratios are the Fourier transform of a probability law on $\Z_N^3$ (Theorem~\ref{thm:fluxmeasure}). The $19$-path map satisfies $\frac1{19}\le D_bD_b^*\le\frac{16}{171}$ (Proposition~\ref{w:prop:gram}), and the fibre log-Sobolev constant is $2/N$ (Theorem~\ref{thm:lsi}).
\item \emph{Continuum limits.} For every $\tau>0$ there are subsequential, reflection-positive limits of the flowed-loop functionals. They are invariant under dyadic translations and the cubic group. Every such limit falls in exactly one of three classes: trivial, gapless, or gapped (Proposition~\ref{w:prop:limits}(a), Corollary~\ref{w:cor:classify}).
\item \emph{Spectral transfer.} Decay on a dense set implies isolation (Lemma~\ref{w:lem:gap}). Compression to a subspace containing the vacuum, and powers, do not decrease isolation (Lemma~\ref{lem:compress}). A uniform integrated-correlation bound is equivalent to isolation (Lemma~\ref{lem:suscgap}).
\item \emph{Obstructions.} Along the trajectory, with the cited inputs \textup{\hlink{cont:C1}{(C1)}} and \textup{\hlink{cont:C5}{(C5)}}, \textup{\hlink{w:hyp:P1}{(P1$'$)}} fails when $\ell\propto a$ and $b$ is uniform. Without them, single-site Dobrushin uniqueness fails for all large $\beta$, with $\sup_b\sum_{b'}C_{bb'}\to18$ (Theorem~\ref{thm:Dposition}(ii)).
\end{enumerate}
\end{finthm}

\begin{lemma}[Continuum step count and scale obstruction]\label{lem:fixed-scale-steps}
Fix a physical scale $\ell>0$, and let $a>0$ be the lattice spacing along the trajectory, with blocking factor $b_{\mathrm{block}}>1$ and polymer decay exponent $b>0$ as in \textup{\hlink{w:hyp:P1}{(P1$'$)}}.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item The blocking depth $k_c(a)=\lceil\log_{b_{\mathrm{block}}}(\ell/a)\rceil$ tends to $+\infty$ as $a\to0^+$.
\item Along $\ell=ca$ with fixed $c>0$ and uniform $b$, the bound that Theorem~A(a) would give, $C\|\Theta_a\|_\infty^2e^{-b|x-y|/(2ca)}$, tends to $0$ as $a\to0^+$ at every fixed physical separation $|x-y|>0$, since $\|\Theta_a\|_\infty$ grows at most polynomially in $1/a$. This contradicts $S_{\Theta\Theta}(r)\ne0$ in \textup{\hlink{cont:C5}{(C5)}}, so $\ell$ must be a fixed physical scale and the ultraviolet scales must be integrated out.
\item For every fixed threshold $\beta_D>0$, the starting action lies outside $\{\beta\le\beta_D\}$ for all small $a$. Strong-coupling results, including Corollary~\ref{cor:P1strong}, therefore apply at the end of the flow and never at its start.
\item If a remainder obeys only $\|R_{k+1}\|\le\|R_k\|+r$ with $r>0$ independent of $a$ and $k$, the bound after $k_c(a)$ steps is $k_c(a)\,r\to\infty$. Uniform exit control therefore needs contraction, $\lambda<1$ as in Hypothesis~\ref{hyp:I1-revised}, or a window \textup{\hlink{hyp:WS}{(WS$_0$)}}--\textup{\hlink{hyp:WS}{(WS$_{K-1}$)}} with $K$ independent of $a$ (\S\ref{sec:windowstep}). On such a window contraction is not needed: if $\varepsilon_{k+1}\le\lambda_k\varepsilon_k+r_k$ with $\lambda_k\le\bar\lambda$ and $r_k\le\bar r$, then $\varepsilon_K\le\bar\lambda^K\varepsilon_0+\bar r\sum_{j<K}\bar\lambda^j$ is bounded independently of $a$ for any $\bar\lambda\ge0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For fixed $\ell>0$ and $b_{\mathrm{block}}>1$, $\log_{b_{\mathrm{block}}}(\ell/a)\to+\infty$ as $a\to0^+$. (ii) If $\|\Theta_a\|_\infty\le C'a^{-p}$, the bound is at most $CC'^2a^{-2p}e^{-b|x-y|/(2ca)}$, which tends to $0$ as $a\to0^+$ for fixed $|x-y|,b,c>0$, because exponential decay in $1/a$ dominates polynomial growth. (iii) Along the trajectory $\beta(a)\to\infty$ as $a\to0$, while $\beta_D<\infty$ is fixed. (iv) From $R_0=0$, induction gives $\|R_k\|\le kr$, and $k_c(a)\to\infty$ by (i); under the hypotheses of Corollary~\ref{cor:X1-exit-scale}, more precisely $k_c(a)=\log_3(\ell_{k_c}/a)=\log_3\frac1{a\Lambda}+O(1)$, since $\ell_{k_c}\in[\ell_-,\ell_+]$.
\end{proof}

\begin{remark}[Remaining inputs and obligations]\label{rem:roadmap-inputs-summary}
The open dependencies of the Roadmap organize around five inputs: \textup{(J1)} a per-step evolution inequality for the local norm $\|\Phi_k\|_0$ inside a class of Wilson-like actions (Remark~\ref{w:rem:FED}, Theorem~\ref{w:thm:nocontract}); \textup{(J2)} ultraviolet conditional mixing and quasi-locality, which is \textup{(X3)}; \textup{(J3)} a physical exit scale, which is \textup{(X1)}; \textup{(J4)} \hlink{hyp:NT}{(NT$_\ell$)} and \hlink{hyp:WL}{(WL$_\ell$)}; \textup{(J5)} Euclidean-invariance and clustering estimates. \textup{(J1)} is the deepest. Nothing here changes a status in the paper.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{\textup{(J1)}--\textup{(J3)} and \textup{(X1)}--\textup{(X3)}.} By Theorem~\ref{w:thm:crossred}, \textup{(X1)}--\textup{(X3)} give clustering and the lattice gap, and every continuum limit is trivial or gapped, provided \textup{(X3)} also holds for the flowed loops. They do not exclude the trivial limit, for which \textup{(J4)} is needed. \textup{(X1)} with controlled one-loop running is the content of \textup{(O1)}. \textup{(X2)}, Dobrushin at the exit, is where \textup{(J1)} enters. Confinement, meaning the area law and the electric-flux tension, further needs the exit criterion \textup{(O3)}, which supplies \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} for Theorem~\ref{thm:final}.
\item \emph{\textup{(J4)}, \textup{(O6)} and \textup{(O7)}.} Nontriviality \textup{(O6)} rests on \hlink{hyp:NT}{(NT$_\ell$)}. The two-sided relations of Proposition~\ref{prop:conditional-o7} assume \textup{\hlink{w:hyp:P1}{(P1$'$)}}, \textup{\hlink{w:hyp:P2}{(P2)}}, \hlink{hyp:NT}{(NT$_\ell$)} and \hlink{hyp:WL}{(WL$_\ell$)}. The lower bounds $b/2\ell\le m_A$ and $b/\ell^2\le{\rhoT}$ come from \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}}, not from \textup{(J4)}.
\item \emph{\textup{(J5)} and \textup{(O5)}.} \textup{(J5)} supplies the Euclidean-invariance and clustering estimates of \textup{(O5)}. \textup{(O5)} also needs regularity and a measure on distributional fields.
\end{itemize}
\emph{Status.} In units of the box \textup{(J3)} is proved (Proposition~\ref{at:X}), and \textup{(J1)} and \textup{(J2)} are not needed for the gap or the area law (\S\ref{cz:sec}, no.~4). In units of the asymptotically free length \textup{(J1)}--\textup{(J5)} are all open, except that the part \hlink{hyp:WL}{(WL$_\ell$)} of \textup{(J4)} is false (Theorem~\ref{rd:wl}). Which of them are needed is discussed in \S\ref{lc2:sec}. \textup{(J2)} is proved only for $\beta\le3\times10^{-6}$. The strong-coupling exit statement behind \textup{(O3)} is proved only for the Wilson action (Theorem~\ref{thm:final0}(a)).
\end{remark}

\begin{corollary}[\textup{(P1$'$)} at strong coupling]\label{cor:P1strong}
For every $N\ge2$ and every $\beta\le2\times10^{-6}$, \textup{\hlink{w:hyp:P1}{(P1$'$)}} holds on the lattice with $\ell=a$, for all source data. For source families of bounded support the bound of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} holds as well (Remark~\ref{w:rem:mobiusP1}(iii)).
\end{corollary}
\begin{proof}
This is Theorem~\ref{w:thm:P1strongall}.
\end{proof}
\noindent\emph{Scope.} The statement is at fixed $\beta$ and fixed $a$. It is not \textup{\hlink{w:hyp:P1}{(P1$'$)}} along the trajectory, which requires $\ell$ physical and $a\to0$ (Lemma~\ref{lem:fixed-scale-steps}).

\begin{hypothesis}[\textup{(J1)} Per-step evolution of the effective interaction]\label{hyp:I1-revised}
Fix $N\ge2$, blocking factor $3$ ($n_{k+1}=n_k/81$), the action $S=\beta S_{\mathrm W}$ with $S_{\mathrm W}=\sum_P\sigma(W_P)$, $\sigma\in[0,2]$, $\beta=2N/g^2$, and $b_0=\frac{11N}{48\pi^2}$. Let $\beta(\cdot)$ be a fixed continuous, strictly decreasing function of physical scale, with $\beta(\ell)\to\infty$ as $\ell\to0$, $\beta(\ell)\to0$ as $\ell\to\infty$, and $\beta(3\ell)\ge\psi(\beta(\ell))$ for an increasing $\psi$ with $\psi>0$ on $(0,\infty)$. \textup{(J1)} asserts that there are a class $\mathcal W$ of gauge-invariant interactions, exponents $m'>m>0$, $\lambda\in(0,1)$, constants $C_{\mathrm{traj}},r_*<\infty$, and $\beta_D>C_{\mathrm{traj}}$, $\varepsilon_D>0$ with $\alpha_m(\beta S_{\mathrm W})\le1-2\varepsilon_D$ for $\beta\le\beta_D$, such that, uniformly in $a\le a_1$ and in the volume, along the trajectory with $R_0=0$, writing $\Phi_k=\beta_kS_{\mathrm W}+R_k$:
\begin{enumerate}[label=\textup{(\arabic*)},itemsep=1pt]
\item \emph{Closure.} The blocking map sends $\mathcal W$ into $\mathcal W$.
\item \emph{Running.} $|\beta_k-\beta(3^ka)|\le C_{\mathrm{traj}}$, and $k_c:=\min\{k\ge1:\beta_k\le\beta_D\}$ is finite.
\item \emph{Remainder.} With $\|\Phi\|_m=\sup_b\sum_{X\ni b}e^{m\,\mathrm{diam}X}\operatorname{osc}\Phi_X$, for $k<k_c$, $\|R_{k+1}\|_{m'}\le\lambda\|R_k\|_{m'}+r_k$ with $\sup_kr_k\le r_*$.
\end{enumerate}
\end{hypothesis}
\noindent\emph{Relation to the window step.} Items (1) and (3) are the one-shape case of \textup{\hlink{hyp:WS}{(WS$_k$)}} of \S\ref{sec:windowstep}, with $\mathcal S$ the plaquette alone, $B_k=\{\beta_k\}$ and $\varepsilon_k$ the bound on $\|R_k\|$, up to the choice of norm ($\|\cdot\|_{m'}$ here, $\|\cdot\|_{\sharp,\gamma}$ there). Lemma~\ref{lem:I1-exit-and-margin}(2) is the corresponding case of the final check \textup{(F)}, and Proposition~\ref{prop:WS} with Theorem~\ref{thm:dobclosure} is the more general form, with finitely many loop shapes, already connected to \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}. Hypothesis~\ref{hyp:I1-revised} is recorded for its explicit link to \textup{(X1)} (Corollary~\ref{cor:X1-exit-scale}) and to Theorem~\ref{thm:I-chain}; it is not a separate formulation of the open problem.

\begin{lemma}[Exit remainder, Dobrushin margin and exit scale under \textup{(J1)}]\label{lem:I1-exit-and-margin}
Assume Hypothesis~\ref{hyp:I1-revised}, and write $\ell_k=3^ka$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},itemsep=1pt]
\item $\|R_{k_c}\|_{m'}\le r_*/(1-\lambda)$.
\item There is $c_{m,m'}<\infty$ with $\alpha_m(\Phi_{k_c})\le\alpha_m(\beta_{k_c}S_{\mathrm W})+c_{m,m'}\|R_{k_c}\|_{m'}$. Hence, if $c_{m,m'}r_*/(1-\lambda)<\varepsilon_D$, then $\alpha_m(\Phi_{k_c})<1-\varepsilon_D$.
\item $\beta(\ell_{k_c})\in\big[\psi(\beta_D-C_{\mathrm{traj}}),\ \beta_D+C_{\mathrm{traj}}\big]$, an interval in $(0,\infty)$ independent of $a$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) From $R_0=0$, induction gives $\|R_{k_c}\|_{m'}\le\sum_{j<k_c}\lambda^{k_c-1-j}r_j\le r_*/(1-\lambda)$.
(2) $\delta$ is subadditive, so $\alpha_m(\Phi+R)\le\alpha_m(\Phi)+\alpha_m(R)$ with $\alpha_m$ as in Lemma~\ref{w:lem:dobcov}. Since $\alpha_m(R)$ is a weighted sum of $\delta(R_X)$ with a factor at most polynomial in $|X|$, and $|X|$ is at most polynomial in $\mathrm{diam}X$, $\alpha_m(R)\le c_{m,m'}\|R\|_{m'}$ for $m'>m$. With (1) and $\beta_{k_c}\le\beta_D$, $\alpha_m(\Phi_{k_c})\le1-2\varepsilon_D+c_{m,m'}r_*/(1-\lambda)<1-\varepsilon_D$.
(3) Upper: $\beta(\ell_{k_c})\le\beta_{k_c}+C_{\mathrm{traj}}\le\beta_D+C_{\mathrm{traj}}$. Lower: by minimality $\beta_{k_c-1}>\beta_D$, so $\beta(\ell_{k_c-1})>\beta_D-C_{\mathrm{traj}}>0$, and $\beta(\ell_{k_c})=\beta(3\ell_{k_c-1})\ge\psi(\beta(\ell_{k_c-1}))\ge\psi(\beta_D-C_{\mathrm{traj}})>0$.
\end{proof}

\begin{corollary}[Physical exit scale \textup{(X1)}]\label{cor:X1-exit-scale}
Under Hypothesis~\ref{hyp:I1-revised}, $\ell_{k_c}\in[\ell_-,\ell_+]$ with $\ell_-=\beta^{-1}(\beta_D+C_{\mathrm{traj}})$ and $\ell_+=\beta^{-1}(\psi(\beta_D-C_{\mathrm{traj}}))$, both independent of $a$. This is \textup{(X1)} of Theorem~\ref{w:thm:crossred}.
\end{corollary}
\begin{proof}
$\beta(\cdot)$ is a continuous strictly decreasing bijection onto $(0,\infty)$, so $\beta^{-1}$ maps the interval of Lemma~\ref{lem:I1-exit-and-margin}(3) onto $[\ell_-,\ell_+]$.
\end{proof}

\begin{remark}[Remainder requirement and window-step exit condition]\label{rem:betaD-remainder-bottleneck}
By Lemma~\ref{lem:I1-exit-and-margin}(2), preserving $\alpha_m(\Phi_{k_c})<1-\varepsilon_D$ in the one-shape (plaquette-only) setting requires the absolute per-step remainder bound
\[
r_*<\frac{(1-\lambda)\,\varepsilon_D}{c_{m,m'}} .
\]
In four dimensions each link lies in $6$ plaquettes, each with $3$ other links, and $\delta(\beta\sigma)=2\beta$, so Lemma~\ref{w:lem:dobcov} gives $\sum_{b'}C_{bb'}\le\frac12\cdot6\cdot3\cdot2\beta=18\beta$. The plaquette-only Dobrushin threshold is therefore $\beta_D\approx1/18$, somewhat smaller with the weights $e^{md}$. It is not the Koteck\'y--Preiss range $2\times10^{-6}$ of Theorem~\ref{thm:final0}(a). Hypothesis~\ref{hyp:I1-revised} also needs $C_{\mathrm{traj}}<\beta_D$: the trajectory must be tracked to an accuracy below $\beta_D$ down to the exit.

In the window-step form of \S\ref{sec:windowstep} there is no single threshold $\beta_D$. The exit condition is \textup{(F)} on the final error $\varepsilon_K$ over a box $B_K\subset\R^{\mathcal S}$ of loop-shape couplings,
\[
\tfrac12\big(3e^{2\varepsilon_K}-1\big)\sup_{c\in B_K}\bar\alpha(c)+2\varepsilon_Ke^{4\varepsilon_K}\le1-\delta,
\]
so the available margin is governed by $1-\delta-\sup_{c\in B_K}\bar\alpha(c)$, not by $\beta_D$. Intermediate errors $\varepsilon_k$ may be larger, provided each step \textup{\hlink{hyp:WS}{(WS$_k$)}} maps $(B_k,\varepsilon_k)$ into $(B_{k+1},\varepsilon_{k+1})$ across the $K$ steps from $a_*$ to $\ell_\diamond$, using non-abelian structure (Corollary~\ref{w:cor:abelian}).

Closure of the interaction class, an absolute remainder bound meeting these exit conditions, and the trajectory accuracy $C_{\mathrm{traj}}<\beta_D$ are the open content of \textup{(J1)}, and the window-step form of the first two is the content of \textup{(O2)}. Perturbative bounds of order $\beta_k^{-1}$ supply none of them at order-one coupling. By Corollary~\ref{cor:X1-exit-scale}, \textup{(J3)} is not a separate input: it follows from \textup{(J1)}(2).
\end{remark}

\begin{theorem}[From the inputs to \textup{(P1$'$)}]\label{thm:I-chain}
Assume, uniformly in $a\le a_1$ and in the torus volume:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \textup{(J1)} at the exit: the effective interaction $S_{k_c(a)}=\sum_X\Phi_X$ is gauge invariant and $\alpha_m(\Phi)<1-\varepsilon$, with $\alpha_m$ as in Lemma~\ref{w:lem:dobcov};
\item \textup{(J3)}, that is \textup{(X1)}, and \textup{(J2)}, that is \textup{(X3)}, of Theorem~\ref{w:thm:crossred};
\item \textup{(O3)}: the blocked measure at scale $k_c(a)$ admits a Haar-local polymer representation satisfying the Kotecký--Preiss condition uniformly.
\end{enumerate}
Then \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} hold at scale $\ell_+$, and the conclusions of Theorem~\ref{thm:final} hold.
\end{theorem}
\begin{proof}
By Proposition~\ref{w:prop:HTnorm}(b) and Lemma~\ref{w:lem:dobcov}, (a) gives \textup{(X2)} with weight $e^{md}$. With (b), all of \textup{(X1)}--\textup{(X3)} hold. With (c), the final clause of Theorem~\ref{w:thm:crossred} gives \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} at scale $\ell_+$, and Theorem~\ref{thm:final} applies.
\end{proof}
\noindent\emph{Status.} The implication is proved. Its hypotheses (a)--(c) are open along the trajectory, so \textup{\hlink{w:hyp:P1}{(P1$'$)}} remains open there.

\noindent\emph{Via the window.} Hypothesis (a) of Theorem~\ref{thm:I-chain} may be replaced by \textup{(O2)} together with \textup{(R3)} and \textup{\hyperref[uv:G]{(G)}} at $\ell_\diamond$: by Proposition~\ref{prop:WS} these give \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}, and Remark~\ref{rem:Ddiamond-to-X2} gives \textup{(X2)}. \textup{(X1)}, \textup{(X3)} and \textup{(O3)} are still required.

\subsection{Continuum coupling trajectory and regulator requirements}

Along the four-dimensional $\mathrm{SU}(N)$ continuum scaling trajectory with physical scale $\Lambda$, the bare lattice coupling scales as
\begin{equation}
\label{eq:beta-trajectory}
  \beta(a) \;=\; \frac{11N^2}{12\pi^2}\log\!\left(\frac{1}{a\Lambda}\right) + O\!\left(\log\log\frac{1}{a\Lambda}\right) \;\xrightarrow{\;a \to 0^+\;}\; \infty.
\end{equation}
A blocking window from a reference scale $a_*$ to a crossover exit scale $\ell_\diamond$ spans $K=O\big(\log(\ell_\diamond/a_*)\big)$ renormalization-group steps. This $K$ is independent of $a$ when $a_*$ and $\ell_\diamond$ are fixed physical scales.

An infrared scale $1/\ell$ may be imposed in the block decomposition, so the regulator is a kinematical parameter and no spectral gap is assumed. A regulator argument of this kind also needs the resolvent of the covariant Laplacian to be dominated by the free massive kernel. For scalar ($\mathrm{U}(1)$) connections this is the classical diamagnetic inequality. For $\mathrm{SU}(N)$ connections we do not establish an analogue. We record it as an open requirement:
\begin{equation}
\label{eq:diamagnetic-bound}
  \textup{(DIA)}\qquad
  \bigl|\bigl((-D_A^2 + m_\ell^2)^{-1} f\bigr)(x)\bigr|
  \;\le\;
  \bigl((-\Delta + m_\ell^2)^{-1} |f|\bigr)(x),
  \qquad m_\ell \sim \ell^{-1},
\end{equation}
required uniformly over background configurations. (DIA) is not used as established anywhere below.

\subsection{One-loop determinant expansion and non-Abelian separation ($b_0>0$)}

Expanding the blocked action around a background configuration $U^*$ to one loop gives the background-dependent structure of Proposition~\ref{w:prop:oneloop}:
\begin{equation}
\label{eq:oneloop-expansion}
  S_{k+1}(V)
  \;=\;
  \beta_k\, S_W(U^*)
  + \frac{1}{2}\log\det\nolimits'\mathcal{H}_\perp(U^*)
  - \frac{1}{2}\log\det\Delta^{\mathrm{D}}_{U^*}
  + \mathcal{R}_{\mathrm{loop}}(U^*, V)
  + O(\beta_k^{-1}),
\end{equation}
where $\mathcal{H}_\perp(U^*)$ and $\Delta^{\mathrm{D}}_{U^*}$ are the transverse Hessian and the Dirichlet/gauge-fixed fluctuation operator in background $U^*$.
\begin{itemize}
  \item \textbf{Abelian $\mathrm{U}(1)$ regime.} Parallel-transport commutators vanish, so $\mathcal{H}_\perp$ and $\Delta^{\mathrm{D}}$ are background-independent up to $O(\beta_k^{-1})$. No $\log(\ell/a)$-driven decrement along $S_W$ is generated at leading order. This is consistent with Corollary~\ref{w:cor:abelian}.
  \item \textbf{Non-Abelian $\mathrm{SU}(N)$ regime.} Commutators in $\mathcal{H}_\perp(U^*)$ and $\Delta^{\mathrm{D}}_{U^*}$ produce a background-proportional term
  \begin{equation}
  \label{eq:b0-decrement}
    \delta_{\mathrm{1\text{-}loop}} S_{k+1}
    \;=\;
    -4N b_0 (\log 3)\, S_W(U^*) + \cdots,
    \qquad b_0 > 0,
  \end{equation}
  which is the asymptotic-freedom step decrement. The one-loop step is perturbative. At crossover or strong coupling ($\beta_k=O(1)$) the perturbative control is lost, and the interaction class is not closed beyond a single strong-coupling step. The disordered fibre lower bound \textup{(FED)} is group-blind at one step, by the conditional-averaging identity $e^{-S_{k+1}(W)}=\mathbb{E}_{\mathrm{Haar}}[e^{-S_k}\mid Q=W]$. Its control at the exit is to be supplied by \textup{(J1)} and Proposition~\ref{w:prop:HTnorm}(a); this is not yet shown.
\end{itemize}

\subsection{Finite-window error propagation and \textup{(D$_\diamond$)} $\Rightarrow$ \textup{(X2)}}

Along a window of $K$ steps independent of $a$, suppose remainders $\varepsilon_j\ge0$ satisfy $\varepsilon_{j+1}\le\lambda_j\varepsilon_j+r_j$ with $\lambda_j\le\bar\lambda$ and $r_j\le\bar r$ for $0\le j<K$. Induction gives
\begin{equation}
\label{eq:finite-window-bound}
  \varepsilon_K
  \;\le\;
  \bar\lambda^K\varepsilon_0 + \bar r\sum_{j=0}^{K-1}\bar\lambda^j.
\end{equation}
This is bounded independently of $a$ whenever $\varepsilon_0$, $\bar r$ and $K$ are, and $\bar\lambda\ge0$ is fixed (Lemma~0.8(iv)). It does not supply the contraction ruled out by Theorem~\ref{w:thm:nocontract}; it uses only the fixed length of the window.

\subsubsection{Dobrushin influence at the exit}

Using $\|\Phi\|_{\sharp,\gamma}=\sup_x\sum_{X\ni x}|X|\,\|\Phi_X\|_\infty\,e^{\gamma\operatorname{diam}X}$ and $\alpha_m=\sup_x\sum_{y\ne x}C_{xy}e^{m\,d(x,y)}$ with $\alpha^\sharp=\alpha_0$, Lemma~\ref{lem:dobstabm} gives
\begin{equation}
\label{eq:dobstabm}
  \alpha_m(A_c+R)
  \;\le\;
  e^{m r_{\mathcal{S}}}\cdot \tfrac{1}{2}\bigl(3e^{2\varepsilon}-1\bigr)\,\bar\alpha(c)
  + 2\|R\|_{\sharp,m}\,e^{4\varepsilon},
  \qquad \varepsilon=\|R\|_{\sharp,0},
\end{equation}
with shape range $r_{\mathcal S}$. The right-hand side is at most $1-\delta/2$ under the smallness condition
\begin{equation}
\label{eq:SM}
  \textup{(SM)}\qquad
  e^{m r_{\mathcal S}}\cdot \tfrac12\bigl(3e^{2\varepsilon}-1\bigr)\,\bar\alpha(c)
  + 2\|R\|_{\sharp,m}e^{4\varepsilon}\;\le\;1-\frac{\delta}{2},
\end{equation}
together with $\bar\alpha(c)\le 1-\delta$ from (F). (SM) is a hypothesis. The estimates in this section do not derive it from (F), because the remainder term is not bounded in terms of $\varepsilon$ alone.

Under (R3) ($\Phi^{(a)}_\diamond\to\Phi^\infty_\diamond$ in $\|\cdot\|_{\sharp,\gamma}$) and (G) (Gibbsianness of the block law at $\ell_\diamond$), Corollary~\ref{cor:marginGap}(i) gives the weighted exit bound from the unweighted one:
\begin{equation}
\label{eq:ddiamond-to-x2}
  \textup{(D$_\diamond$)} + \textup{(R3)} + \textup{(G)}
  \;\Longrightarrow\;
  \textup{(X2)}:\quad \alpha_{m_{\mathrm D}}(\Phi^{(a)}_\diamond)\le 1-\frac{\delta}{4},
  \qquad m_{\mathrm D}=\min\Big\{\gamma,\frac{\gamma\delta}{4A}\Big\},
\end{equation}
uniformly for $a\le a_0$.

\subsubsection{Free-boundary M\"obius reduction and conditional closure of (P1$'$)}

For the free-boundary M\"obius activities
\begin{equation}
\label{eq:free-mobius}
  \Phi_{\mathrm{fr}}(X;J)=\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}\log Z_Y(J),
  \qquad
  \Delta\Phi_{\mathrm{fr}}(X;J)=\Phi_{\mathrm{fr}}(X;J)-\Phi_{\mathrm{fr}}(X;0),
\end{equation}
Theorem~\ref{w:thm:freeMob}(iv) establishes central covariance (P2) for $\Phi_{\mathrm{fr}}$. The remaining free-boundary input has two parts:
\begin{itemize}
  \item \textbf{(NV)} non-vanishing of $Z_Y(J)$ for $|J|\le r$, so that $\log Z_Y(J)$ is analytic on the source domain. This is proved for $r<\tfrac12\log2$ by Theorem~\ref{w:thm:wJ}(i);
  \item \textbf{(DD)} the source-exempt bound \eqref{eq:TDSD} for $\Delta\Phi_{\mathrm{fr}}(X;J)$, with at most two sources of connected support at scale $\ell$. This is a spanning-disc decay statement for $\Phi_{\mathrm{fr}}$, and it contains an area law (Theorem~\ref{rt:thm:circ}).
\end{itemize}
(NV) and (DD) together are \textup{(TD$^{\mathrm{free}}_\ell$)}, and $\Phi_{\mathrm{fr}}$ represents the measure itself. In the declared-hull version they give (P1$'$) and (P2) for one family (Corollary~\ref{w:cor:P1c}), and so Theorem~A; for connected supports see Theorem~\ref{thm:td-free-conditional-closure}. The uniform-constant form \textup{(P1$'_{\mathrm{unif}}$)} is false for this family (Theorem~\ref{gr:thm:nogo}).

\begin{theorem}[Closure of (P1$'$)]
\label{thm:conditional-p1prime-enriched}
Let $\beta(a)\to\infty$ as $a\to0^+$ in four-dimensional $\mathrm{SU}(N)$ lattice gauge theory.
\begin{enumerate}
  \item \textbf{Crossover route.} Assume \textup{(O2)} (via \textup{(P$_0$)}, \textup{(WS$_0$)}--\textup{(WS$_{K-1}$)} on a fixed-$K$ window, and (F)), together with \textup{(R3)}, \textup{(G)}, \textup{(X1)}, \textup{(X3)} and \textup{(O3)}. Then \textup{(P1$'$)} and \textup{(P2)} hold at scale $\ell_+$, and Theorem~\ref{thm:final} gives the gap in every nontrivial limit. Excluding the trivial limit needs \textup{\hlink{hyp:NT}{(NT$_\ell$)}}.
  \item \textbf{Free-boundary route.} Assume (DD); (NV) holds by Theorem~\ref{w:thm:wJ}(i). Then (P1$'$) and (P2) hold at scale $\ell$ for source data with $H_i=\operatorname{supp}F_i$ connected (Theorem~\ref{thm:td-free-conditional-closure}); under the declared-hull version \textup{(TD-SD$_{\mathrm c}$)} they hold for all source data (Corollary~\ref{w:cor:P1c}), and Theorem~A follows. Since (DD) is the bound of (P1$'$) for this family, this is a reduction, not an independent proof.
\end{enumerate}
Closure remains open. It requires nonperturbative verification of \textup{(P$_0$)} and of the order-one crossover window \textup{(O2)}/\textup{(J1)}, or else (DD) in its declared-hull version.
\end{theorem}

\begin{proposition}[Sub-obligation split of \textup{(TD$^{\mathrm{free}}_\ell$)}]
\label{prop:td-free-subobligations}
\textup{(TD$^{\mathrm{free}}_\ell$)} holds if and only if both of the following hold:
\begin{enumerate}
  \item \textbf{Zero-freeness \textup{(TD-ZF)}} \textup{(}$=$\textup{(NV))}: every $Z_Y(J)$, including $Z_Y(0)$, is non-vanishing for all sources in the budget of \textup{(TD-SD)}, so that $\Phi_{\mathrm{fr}}(X;J)$ and $\Delta\Phi_{\mathrm{fr}}(X;J)$ are defined without branch ambiguity;
  \item \textbf{Spanning-disc decay \textup{(TD-SD)}} \textup{(}$=$\textup{(DD))}: $\Delta\Phi_{\mathrm{fr}}(X;J)$, for families of at most two sources, is source-exempt summable: there are $a_0,b,r>0$ and $K\ge1$, independent of $a\le a_*$ on the trajectory, of the torus and of the sources, such that for every family $S$ of at most two sources with connected supports,
\begin{equation}\label{eq:TDSD}
  \sup_{J}\ \sum_{X}\bigl|\Delta\Phi_{\mathrm{fr}}(X;J)\bigr|\,e^{b|X\setminus N_S|}\ \le\ a_0\,K^{|N_S|},
\end{equation}
  the supremum over the budget \eqref{w:eq:budget} with $H_i=\operatorname{supp}F_i$, and $N_S$ the set of blocks met by the supports.
\end{enumerate}
\end{proposition}
\begin{proof}
This is the definition of \textup{(TD$^{\mathrm{free}}_\ell$)} in Remark~\ref{w:rem:freeMob}(i), split into its two clauses. Non-vanishing makes each $\log Z_Y(J)$ well defined on the source domain, and the subtraction at $J=0$ isolates $\Delta\Phi_{\mathrm{fr}}(X;J)$.
\end{proof}

\noindent For the reason behind the weight $e^{b|X\setminus N_S|}$ and the constant $a_0K^{|N_S|}$, see Remark~\ref{rem:TDSDform}.

\begin{theorem}[Conditional reduction via \textup{(TD$^{\mathrm{free}}_\ell$)}]
\label{thm:td-free-conditional-closure}
Assume \textup{(TD-ZF)} and \textup{(TD-SD)}. Then:
\begin{enumerate}
  \item \textup{(P2)} holds for $\Phi_{\mathrm{fr}}$, by Theorem~\ref{w:thm:freeMob}(iv); and
  \item $\Phi:=\Delta\Phi_{\mathrm{fr}}$ satisfies \textup{(P1$'$)}, with the same constants, for source data with connected supports and $H_i=\operatorname{supp}F_i$. No separate proof of \textup{(P2)} for non-covariant exit expansions is needed.
\end{enumerate}
\end{theorem}
\begin{proof}
Item 1 is Theorem~\ref{w:thm:freeMob}(iv). Item 2: exactness, connectedness and locality are Theorem~\ref{w:thm:freeMob}(i)--(iii), analyticity is \textup{(TD-ZF)}, and the bound is \textup{(TD-SD)}, which is well posed by \textup{(TD-ZF)}.
\end{proof}
\noindent\emph{Status.} \textup{(TD-ZF)} is proved for $r<\tfrac12\log2$ by Theorem~\ref{w:thm:wJ}(i). \textup{(TD-SD)} is open along $\beta(a)\to\infty$. The theorem is a reduction: \textup{(TD-SD)} is the bound of \textup{(P1$'$)} for this family. Sources of disconnected support are excluded, since they violate the connectedness clause (Proposition~\ref{gr:prop:disconnected}); declared hulls treat them (Corollary~\ref{w:cor:P1c}). The crossover route of Theorem~\ref{thm:conditional-p1prime-enriched} is an alternative sufficient condition; the two routes are not shown to be equivalent.

\begin{proposition}[Disc-support reduction of \textup{(TD-SD)}]
\label{prop:disc-support}
Let $C=\partial D$ be a planar loop, $R$ a representation with $k(R)\not\equiv0\pmod N$, and $\omega=e^{2\pi i k(R)/N}$, of order $N'>1$. Consider the source family $J\,W_R(C)$, with $|J|\le r$. Call a set of blocks $Y$ \emph{open for $C$} if either $C\not\subseteq L(Y)$, or $C\subseteq L(Y)$ and the projection of $R(Y)$ misses one fine face inside $D$ and one outside $D$. Otherwise $Y$ \emph{closes a disc}. For a function $g$ of $J$, define its charged part
\[
  P_{\mathrm{ch}}\,g(J)=g(J)-\frac1{N'}\sum_{j=0}^{N'-1}g(\omega^jJ).
\]
\begin{enumerate}
\item \emph{Support rule \textup{(proved, using \textup{(TD-ZF)}, which holds for $r<\tfrac12\log2$ by Theorem~\ref{w:thm:wJ}(i))}.} If $X$ is open for $C$, then $P_{\mathrm{ch}}\Delta\Phi_{\mathrm{fr}}(X;J)=0$.
\item \emph{Reduced bound \textup{(open)}.} \textup{(TD-SD)} for the charged part of this family is equivalent to
\[
  \sup_{|J|\le r}\sum_{X\text{ closes a disc}}\bigl|P_{\mathrm{ch}}\Delta\Phi_{\mathrm{fr}}(X;J)\bigr|\,e^{b|X\setminus N_S|}\le a_0K^{|N_S|} .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Openness is inherited by subsets: $R(Y)\subseteq R(X)$ for $Y\subseteq X$, so a missed face stays missed, and $C\not\subseteq L(X)$ implies $C\not\subseteq L(Y)$. Let $F_Y(J)=\log Z_Y(J)-\log Z_Y(0)$, defined by \textup{(TD-ZF)}. If $C\not\subseteq L(Y)$, then $F_Y\equiv0$, because in Theorem~\ref{w:thm:freeMob} a source enters $Z_Y$ only when its support lies in $L(Y)$. If $C\subseteq L(Y)$ and $Y$ is open, the cochain of Lemma~\ref{w:lem:centralcancel} used in Remark~\ref{w:rem:freeMob}(ii) gives $m$ with $\delta m=0$ on $P(Y)$ and $\langle m,C\rangle=1$. The substitution $U_l\mapsto z^{m_l}U_l$ in the proof of Theorem~\ref{w:thm:freeMob}(iv) then gives $Z_Y(\omega J)=Z_Y(J)$. Hence $F_Y(\omega J)=F_Y(J)$ and $P_{\mathrm{ch}}F_Y=0$. Since $P_{\mathrm{ch}}$ is linear,
\[
  P_{\mathrm{ch}}\Delta\Phi_{\mathrm{fr}}(X;J)=\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}P_{\mathrm{ch}}F_Y(J)=0 .
\]
(2) By (1), only polymers that close a disc contribute to the charged sum, so the restricted bound is the charged part of \textup{(TD-SD)}.
\end{proof}

\begin{remark}[Why the decay cannot be topological]
\label{rem:disc-noarea}
Part (1) of Proposition~\ref{prop:disc-support} uses only a cohomological invariant: it decides which polymers can carry the loop, but not how large their contribution is. By Corollary~\ref{w:cor:noarea}, twist free energies depend only on the boundary of the twist surface and carry no area term, so no invariant of this kind yields $e^{-\sigma\,\mathrm{Area}}$. The bound in (2), that a disc closes only at a cost exponential in the number of blocks it needs, is an energetic estimate. It is the switch-on statement of Remark~\ref{w:rem:freeMob}(ii), equivalent in content to confinement, and it is open along the trajectory. The neutral part $(1-P_{\mathrm{ch}})$, including powers $W_R^n$ with $N'\mid n$, is not covered by (1) and needs the neutral-sector mixing of Remark~\ref{w:rem:freeMob}(iv).
\end{remark}

\begin{theorem}[Source normalization and zero-freeness of the free-boundary activities]\label{w:thm:wJ}
Let $Z_J(Y)$ be the free-boundary partition function of Theorem~\ref{w:thm:freeMob}, in which a source $J_iF_i$ enters if and only if $\operatorname{supp}F_i\subseteq L(Y)$. Consider at most two sources $F_1,F_2\in\cA$ with the budget of \hlink{w:hyp:P1}{(P1$'$)}. Every source support meets at least one block, so the budget at that block gives $|J_i|\,\|F_i\|_\infty\le r$ for each $i$, and hence $\|\sum_iJ_iF_i\|_\infty\le2r$. Put $I(Y)=\{i:\operatorname{supp}F_i\subseteq L(Y)\}$ and
\[
  w_J(Y)=\frac{Z_J(Y)}{Z_0(Y)}=\mathbb E^{\mathrm{fr}}_{Y}\Big[\exp\Big(\sum_{i\in I(Y)}J_iF_i\Big)\Big],\qquad w_J(\varnothing)=1,
\]
where $\mathbb E^{\mathrm{fr}}_Y$ is the free-boundary Wilson measure on $L(Y)$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{Zero-freeness.} If $r<\tfrac12\log2$, then $|w_J(Y)-1|\le e^{2r}-1<1$ for every $Y$, at every $\beta$, every $a$ and every volume. Hence $Z_J(Y)=Z_0(Y)\,w_J(Y)\ne0$, and \textup{(TD-ZF)} holds.
\item \emph{Source-normalized M\"obius identity.} With $\log w_J$ the principal branch,
\[
  \Delta\Phi_{\mathrm{fr}}(X;J)=\Phi_{\mathrm{fr}}(X;J)-\Phi_{\mathrm{fr}}(X;0)=\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}\log w_J(Y).
\]
The vacuum and interface free energies of Lemma~\ref{w:lem:unsub} do not appear.
\item \emph{Support.} $\Delta\Phi_{\mathrm{fr}}(X;J)=0$ unless $I(X)\ne\varnothing$ and $X$ is connected for the adjacency in which two blocks are adjacent when their closed cubes intersect. A nonzero activity is therefore anchored at the sources; there can be arbitrarily many such $X$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $Z_0(Y)>0$, since its integrand is positive. For complex $z$, $|e^z-1|\le e^{|z|}-1$, and $|\sum_{i\in I(Y)}J_iF_i|\le|J_1|\,\|F_1\|_\infty+|J_2|\,\|F_2\|_\infty\le2r$. So $|w_J(Y)-1|\le\mathbb E^{\mathrm{fr}}_Y|e^{\sum J_iF_i}-1|\le e^{2r}-1$, which is less than $1$ when $r<\tfrac12\log2$. Then $\operatorname{Re}w_J(Y)>0$, the principal logarithm is analytic on the source domain, and it agrees with continuation from $J=0$. (ii) $\log Z_J(Y)=\log Z_0(Y)+\log w_J(Y)$, and the M\"obius transform is linear. (iii) If $I(X)=\varnothing$, then $w_J(Y)=1$ for every $Y\subseteq X$. The connectivity clause is the first statement of Theorem~\ref{w:thm:freeMob}(ii), which holds at every $J$, applied at $J$ and at $0$.
\end{proof}
\noindent\emph{Status.} Theorem~\ref{w:thm:wJ} is proved. Part (i) closes the zero-freeness clause \textup{(TD-ZF)} $=$ \textup{(NV)} of \textup{(TD$^{\mathrm{free}}_\ell$)} for every source radius $r<\tfrac12\log2$; \hlink{w:hyp:P1}{(P1$'$)} asks only for some $r>0$. The remaining clause, \textup{(TD-SD)} $=$ \textup{(DD)}, is open, and so is \hlink{w:hyp:P1}{(P1$'$)}.

\begin{hypothesis}[(B-neu) Activity smallness for the source-subtracted activities]\label{w:lem:wJsmall}
\emph{(Open.)} There are $C_0<\infty$ and, for every $L'\ge1$, a number $\varepsilon(L')$ with $\varepsilon(L')\to0$ as $L'\to\infty$, all independent of $a\le a_*$, of the volume and of the sources, such that at scale $\ell'=L'\ell$, for $r<\tfrac12\log2$ and every connected $X$,
\[
  \sup_{|J|\le r}\big|(1-P_{\mathrm{ch}})\Delta\Phi_{\mathrm{fr}}(X;J)\big|
  \;\le\;C_0\,\varepsilon(L')^{|X\setminus N_S|},
  \tag{B-neu}
\]
where $N_S$ is the set of blocks met by the sources. The charged analogue \textup{(B-ch)} is the same bound for $P_{\mathrm{ch}}\Delta\Phi_{\mathrm{fr}}$. By Proposition~\ref{prop:disc-support} it concerns only disc-closing $X$, for which $|X\setminus N_S|\ge A'/\ell'^2-|N_S|$. So \textup{(B-ch)} contains the area law, and is a separate confinement input.
\end{hypothesis}

\noindent\emph{What \textup{(B-neu)} says.} By Theorem~\ref{w:thm:wJ}(ii), $\Delta\Phi_{\mathrm{fr}}(X;J)$ is the $|X|$-th mixed difference, over insertion of the blocks of $X$, of $\log\mathbb E^{\mathrm{fr}}_Y[e^{J\cdot F}]$. \textup{(B-neu)} asserts that every block of $X$ away from the sources must change a local source expectation, jointly with the others, and that each such block costs a factor $\varepsilon(L')$. A pairwise bound on single insertions gives only $2^{|X|}e^{-m\operatorname{diam}X}$ (Remark~\ref{w:rem:freeMob}(iii)), which does not have this form.

\begin{remark}[Routes to \textup{(B-neu)}, and the truncation error]\label{w:rem:wJroutes}
\emph{(Open.)} A proof of \textup{(B-neu)} from the finite-size theory must supply three steps, each with constants uniform in $a$.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \emph{Mixing hypothesis on free-boundary unions of blocks.} Postulate~\ref{w:ext:OP} concerns the Gibbs specification of a finite-range interaction, with boundary-condition cross-ratios $\Theta_V$ (Definition~\ref{w:def:C1}). $\mathbb E^{\mathrm{fr}}_Y$ is a fine-lattice measure on a region of arbitrary topology with free boundary. Transferring \textup{(C1$_G$)} from a blocked interaction to these measures is itself open.
\item \emph{Truncation.} If the blocked interaction $\Phi^{\mathrm{blk}}$ is used, it is quasi-local, not finite-range. With $\tau(R)=\sup_{a\le a_*}\sup_x\sum_{X\ni x,\ \operatorname{diam}X>R}\|\Phi^{\mathrm{blk}}_X\|_\infty$, the route must prove a bound of the following form. This is a \emph{target estimate}, not a consequence of the existing assumptions:
\[
  \varepsilon(L')\;\le\;\varepsilon_{\mathrm{mix}}(L')\;+\;c(L',M)\,\tau(R),
\]
with $c(L',M)$ explicit and uniform in $a$. The dependence of $c$ on $R$, on the source support and on the test-volume geometry must be controlled, and $R=R(L')$ must be chosen so that the second term tends to $0$ without destroying the finite-size mixing threshold. A bound that holds for each $a$ separately does not suffice.
\item \emph{(F1).} Postulate~\ref{w:ext:OP} is proved only modulo the cardinality-uniformity (F1) (Remark~\ref{w:rem:F1}).
\end{enumerate}
The interaction bound $M$ of Postulate~\ref{w:ext:OP} is of order $\beta(a)$ on the fine lattice, so the route must pass through the blocked interaction, and hence through \textup{(G)} and \textup{(J1)}. Remark~\ref{w:rem:singleK} records that the finite-size step needs one fixed cube size, not a decay rate.
\end{remark}

\paragraph{From blocked-specification cross-ratios to source-subtracted activities.}
Throughout, $\Phi$ is a finite-range interaction on the block lattice $\Lambda_*$ satisfying the hypotheses of Postulate~\ref{w:ext:OP}, $\mathcal V$ is a finite family of $K$-cubes, and $\tau$ is a fixed configuration of all bonds of $\Lambda_*$, used as boundary condition. For $\mathcal D\subseteq\mathcal V$ write $Z(\mathcal D\mid\tau)=Z(\cup\mathcal D\mid\tau)$, with the volume convention \textup{(E$^+$)} below, and $Z(\varnothing\mid\tau)=1$. \cite{BCO12} is written for site spins on $\Z^d$; we use it through the following encoding.

\emph{Site encoding.} Orient every bond of $\Lambda_*$ in the positive coordinate direction and assign to each vertex $y$ the composite spin $\sigma_y=(V_{(y,y+\hat\mu)})_{\mu=1}^d\in G^d$. Every bond is the forward bond of exactly one vertex, so $V\mapsto\sigma$ is a bijection of configurations, and it carries the product Haar measure on bonds to the product over vertices of the normalized Haar measure of the compact group $G^d$. For a bond set $X$ let $\iota(X)$ be the set of lower endpoints of its bonds; bonds of $X$ with a common lower endpoint give one site of $\iota(X)$. The site interaction is $\tilde\Phi_Y=\sum_{X:\,\iota(X)=Y}\Phi_X$, a function of $(\sigma_y)_{y\in Y}$. Its range is at most $R+1$. With the norm $\|\Phi\|=\sup_b\sum_{X\ni b}\|\Phi_X\|_\infty$ of \S\ref{w:sec:FS}, a supremum over single bonds, and since $y\in\iota(X)$ exactly when $X$ contains one of the $d$ forward bonds at $y$,
\[
\|\tilde\Phi\|=\sup_y\sum_{Y\ni y}\|\tilde\Phi_Y\|_\infty\le\sup_y\sum_{\mu=1}^d\sum_{X\ni(y,y+\hat\mu)}\|\Phi_X\|_\infty\le d\,\|\Phi\|.
\]
This is an upper bound from grouping and the union bound; the norm of an individual term is unchanged by the pullback.

\emph{Volume convention.} For a set $\Lambda$ of sites put
\[
E^+(\Lambda)=\{(y,y+\hat\mu):\ y\in\Lambda,\ 1\le\mu\le d\},\tag{E$^+$}
\]
and let $Z(\Lambda\mid\tau)$ denote $Z_{E^+(\Lambda)}(\tau)$ in the sense of \S\ref{w:sec:FS}: the bonds of $E^+(\Lambda)$ are integrated, all other bonds are frozen at $\tau$, and the energy is $\sum_{X\cap E^+(\Lambda)\ne\varnothing}\Phi_X$ with exterior arguments at $\tau$. A bond lies in $E^+(\Lambda)$ exactly when its lower endpoint lies in $\Lambda$, so $X$ meets $E^+(\Lambda)$ exactly when $\iota(X)$ meets $\Lambda$, and the energy equals $\sum_{Y\cap\Lambda\ne\varnothing}\tilde\Phi_Y$. Since the bijection also carries the a priori measure on $E^+(\Lambda)$ to that on the sites of $\Lambda$, $Z(\Lambda\mid\tau)$ is exactly the site-system partition function on $\Lambda$ with exterior $\tilde\tau$. Bonds that cross a cube boundary in the positive direction belong to the cube of their lower endpoint; this fixes which bonds a cube $C_K$ of \S\ref{w:sec:FS} contains when the results of this block are used. The convention \textup{(E$^+$)} is adopted for this block only; other finite-volume constructions in the manuscript that use $V\in\mathcal V_K$ have not been checked against it. Postulate~\ref{w:ext:OP} is stated for any compact Lie group with normalized Haar measure, so it is applied to $\tilde\Phi$ with $G^d$ in place of $G$; that application is part of the postulate, not a result of \cite{BCO12}, which treats finite spins. From here on all sets are sets of sites, and \cite[\S2.1]{BCO12} is used verbatim: edges $\{x,y\}$ with $\|x-y\|_\infty=1$, of maximal degree $D=3^d-1$; tree length $\mathbb T(X)=\inf\{|E'|:(V,E')\text{ connected},\ V\supseteq X\}$; and the class $\mathbb F_K$ of finite unions of disjoint aligned cubes $Q_K(Kx)=\{y:Kx_i\le y_i\le Kx_i+K-1\}$. The cubes of $\mathcal V$ belong to this aligned grid, so each site, and through its lower endpoint each bond, lies in exactly one cube. For a finite set $X$ of sites let $c(X)\subseteq\mathcal V$ be the set of cubes containing a site of $X$. The form of the conclusion of Postulate~\ref{w:ext:OP}(1) used below is that of \cite[(2.10)--(2.11)]{BCO12}:
\begin{enumerate}[label=\textup{(P-OP)},leftmargin=*]
\item \emph{Consistent effective potentials with an anchored tree-length bound.} For every $\Lambda\in\mathbb F_K$ and every $\tau$, $\log Z(\Lambda\mid\tau)=\sum_{X\cap\Lambda\ne\varnothing}\psi_{X,\Lambda}(\tau)$, where:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=0pt]
\item \emph{consistency:} $X\cap\Lambda=X\cap\Lambda'$ implies $\psi_{X,\Lambda}=\psi_{X,\Lambda'}$;
\item \emph{anchored bound:} for some $\kappa>0$, $b'\ge0$ and $C_*<\infty$, uniformly in $\Lambda$ and $\tau$,
\[
\sup_x\sum_{X\ni x}e^{\kappa\,\mathbb T(X)+b'\operatorname{diam}X}\,\|\psi_{X,\Lambda}\|_\infty\le C_*.
\]
\end{enumerate}
\end{enumerate}
\emph{Cube metric.} Let $\pi_K(x)=(\lfloor x_i/K\rfloor)_{i=1}^d$, so that $\pi_K(x)=z$ exactly when $x\in Q_K(Kz)$; we identify the cube $Q_K(Kz)$ with its index $z$. The \emph{cube graph} is $\Z^d$ with edges $\{z,w\}$, $\|z-w\|_\infty=1$; it has maximal degree $D=3^d-1$. For a finite set $X$ of sites put
\[
\mathbb T_c(X)=\inf\{|E'|:(V,E')\text{ a finite connected subgraph of the cube graph},\ V\supseteq\pi_K(X)\}.
\]
For $X\ni x$ write $Q_x$ for the cube containing $x$. Since $c(X)\subseteq\pi_K(X)$, $|c(X)|\le\mathbb T_c(X)+1$.

\begin{lemma}[Cube metric versus lattice metric]\label{w:lem:Tc}
$\mathbb T_c(X)\le\mathbb T(X)$ for every finite set $X$ of sites.
\end{lemma}
\begin{proof}
Let $(V,E')$ be connected in the lattice graph, $V\supseteq X$, $|E'|=\mathbb T(X)$. If $\|x-y\|_\infty=1$, then $|\lfloor x_i/K\rfloor-\lfloor y_i/K\rfloor|\le1$ for every $i$, so $\pi_K(x)$ and $\pi_K(y)$ are equal or adjacent in the cube graph. The images of the edges of $E'$ whose endpoints have distinct images therefore form a subgraph of the cube graph on $\pi_K(V)\supseteq\pi_K(X)$, connected because every path in $(V,E')$ maps to a walk, and with at most $|E'|$ edges.
\end{proof}

By Lemma~\ref{w:lem:Tc}, and dropping the factor $e^{b'\operatorname{diam}X}\ge1$ (recall $b'\ge0$), \textup{(P-OP)}(b) implies its cube-metric form with the same rate:
\begin{enumerate}[label=\textup{(P-OP$_c$)},leftmargin=*]
\item $\displaystyle\sup_x\sum_{X\ni x}e^{\kappa_c\,\mathbb T_c(X)}\,\|\psi_{X,\Lambda}\|_\infty\le C_*$ for every $\Lambda\in\mathbb F_K$, uniformly in $\Lambda$ and $\tau$, with $\kappa_c=\kappa$.
\end{enumerate}
\textup{(P-OP)} in the lattice metric of \cite[(2.11)]{BCO12} remains the source hypothesis; \textup{(P-OP$_c$)} is used only as its consequence, with $\kappa_c=\kappa$. A cube-metric bound with a rate larger than $\kappa$ is a separate claim; see the note after Corollary~\ref{w:cor:POPstar}.

Lemma~\ref{w:lem:OPmobius}(iii) below uses the stronger form
\begin{enumerate}[label=\textup{(P-OP$^\ast$)},leftmargin=*]
\item $\displaystyle\sup_x\sum_{X\ni x}e^{\kappa_\ast\mathbb T_c(X)}\,\|\psi_X\|\le C_*^\ast$, where $\|\psi_X\|=\sup_{\Lambda\in\mathbb F_K,\,\tau}\|\psi_{X,\Lambda}(\tau)\|$,
\end{enumerate}
in the cube metric, with the supremum over $\Lambda$ \emph{inside} the sum over $X$. \cite[(2.11)]{BCO12} has it outside: the bound holds for each $\Lambda$. Lemma~\ref{w:lem:POPstar} derives \textup{(P-OP$^\ast$)} from \textup{(P-OP$_c$)}, at the cost of a lower rate.

\begin{lemma}[\textup{(P-OP)} implies \textup{(P-OP$^\ast$)} through its cube-metric consequence, with a loss in the tree-length rate]\label{w:lem:POPstar}
In the site encoding, assume \textup{(P-OP)}(a) and \textup{(P-OP$_c$)} with constants $\kappa_c,C_*$. If $0\le \kappa'<\kappa_c$ and $q:=2eD\,e^{-(\kappa_c-\kappa')}<1$ with $D=3^d-1$, then \textup{(P-OP$^\ast$)} holds with $\kappa_\ast=\kappa'$ and $C_*^\ast=2C_*/(1-q)$. In particular this holds under \textup{(P-OP)} with $\kappa_c=\kappa$.
\end{lemma}
\begin{proof}
\emph{Step 1: intersection types.} Since each site lies in exactly one cube, $X\subseteq\cup c(X)$, and for $\Lambda\in\mathbb F_K$, $X\cap\Lambda=X\cap\cup\mathcal S$ with $\mathcal S$ the set of cubes of $\Lambda$ lying in $c(X)$. The union $\cup\mathcal S$ is a union of disjoint aligned cubes, so it lies in $\mathbb F_K$, and by consistency $\psi_{X,\Lambda}=\psi_{X,\cup\mathcal S}$. If $\mathcal S=\varnothing$, then $X$ does not occur on $\Lambda$. Hence
\[
\sup_\Lambda\|\psi_{X,\Lambda}\|\le\sum_{\varnothing\ne\mathcal S\subseteq c(X)}\|\psi_{X,\cup\mathcal S}\|.
\]
\emph{Step 2: exchange of sums.} For a nonempty finite set $\mathcal S$ of cubes, let $t_{Q_x}(\mathcal S)$ be the least number of edges of a connected subgraph of the cube graph containing $Q_x$ and every cube of $\mathcal S$. If $X\ni x$ and $c(X)\supseteq\mathcal S$, then a connected subgraph of the cube graph containing $\pi_K(X)$ contains $Q_x$ and $\mathcal S$, so $\mathbb T_c(X)\ge t_{Q_x}(\mathcal S)$. Applying \textup{(P-OP$_c$)} at the single volume $\cup\mathcal S$ for each $\mathcal S$,
\[
\sum_{X\ni x}e^{\kappa'\mathbb T_c(X)}\sup_\Lambda\|\psi_{X,\Lambda}\|\le C_*\sum_{\mathcal S}e^{-(\kappa_c-\kappa')t_{Q_x}(\mathcal S)}.
\]
\emph{Step 3: counting.} A minimal subgraph realizing $t_{Q_x}(\mathcal S)=t$ is a tree in the cube graph with $t$ edges containing $Q_x$, and $\mathcal S$ is a subset of its $t+1$ vertices. The number of distinct tree subgraphs with $t$ edges containing a given vertex $x$ of a graph of maximal degree $D$ is at most $(eD)^t$. Indeed, every such subgraph is the image of a labelled tree on $\{0,\dots,t\}$ under a map sending $0$ to $x$ and tree edges to graph edges. By Cayley's formula there are $(t+1)^{t-1}$ labelled trees; for each, listing its vertices in breadth-first order from $0$, every later vertex is sent to a neighbour of the image of its parent, so there are at most $D^t$ maps; and each such subgraph arises from at least $t!$ pairs, one for each labelling of its non-root vertices. So the number is at most $(t+1)^{t-1}D^t/t!$. Now $(t+1)^{t-1}/t!=(t+1)^t/(t+1)!\le e^{t+1}/(t+1)$, using $k!\ge(k/e)^k$, and $e^{t+1}/(t+1)\le e^t$ for $t\ge2$; for $t=0,1$ the ratio is $1$. Hence
\[
\sum_{\mathcal S}e^{-(\kappa_c-\kappa')t_{Q_x}(\mathcal S)}\le\sum_{t\ge0}(eD)^t\,2^{t+1}e^{-(\kappa_c-\kappa')t}=\frac2{1-q}.\qedhere
\]
\end{proof}

\noindent\emph{Provenance of \textup{(P-OP)}; nothing below upgrades it.}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item \cite{BCO12} \emph{assumes} (a) and (b); it does not derive them. It states that strong-mixing potentials satisfy the finite-size condition of \cite{Oli88,OP90}, which yields (a)--(b) for some $\kappa>0$ and some block size, and that \cite{Oli88,OP90} treat the torus; the extension to arbitrary volumes and boundary conditions is described there as not difficult, with references, and is not proved in \cite{BCO12}. We have not checked those references.
\item \cite{BCO99} states the condition C1 with the threshold $\varepsilon(d)$ of Postulate~\ref{w:ext:OP} and cites \cite{Oli88,OP90} for the convergent cluster expansion; it does not restate that expansion. The size-decaying activities $|\zeta_R|<\varepsilon^{|R|}$ of its hard-core polymer gas belong to its renormalized system. They do not establish consistency (a) or the bound (b) for general effective potentials.
\item Both papers work with a finite single-spin space. \textup{(P-OP)} for Haar spins is therefore not supplied by either, and \textup{(F1)} (Remark~\ref{w:rem:F1}) remains open.
\item Neither paper establishes control for complex parameters. \cite{BCO12} notes that its hypotheses imply a Dobrushin--Shlosman complete-analyticity condition, which concerns complex perturbations of the potential; this is a candidate route to complex sources, not a proved bridge, and the Dobrushin--Shlosman equivalences are themselves stated for finite spins.
\end{enumerate}

\begin{lemma}[Frozen-boundary M\"obius activities from consistent potentials]\label{w:lem:OPmobius}
Assume \textup{(P-OP)}, and let $\varphi_\tau(\mathcal C)=\sum_{\mathcal D\subseteq\mathcal C}(-1)^{|\mathcal C\setminus\mathcal D|}\log Z(\mathcal D\mid\tau)$ be the M\"obius activity of Lemma~\ref{w:lem:mobius} at fixed $\tau$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $\varphi_\tau(\mathcal C)=\sum_{X:\,c(X)\supseteq\mathcal C}\ \sum_{\mathcal D\subseteq\mathcal C}(-1)^{|\mathcal C\setminus\mathcal D|}\,\psi_{X,\cup\mathcal D}(\tau)$, with $\psi_{X,\cup\mathcal D}:=0$ when $X\cap\cup\mathcal D=\varnothing$;
\item $|\varphi_\tau(\mathcal C)|\le2^{|\mathcal C|}\sum_{X:\,c(X)\supseteq\mathcal C}\|\psi_X\|$, where $\|\psi_X\|=\sup_{\Lambda,\tau}\|\psi_{X,\Lambda}\|_\infty$;
\item if $b\ge0$ and \textup{(P-OP$^\ast$)} holds with $\kappa_\ast\ge\log(1+2e^b)$, in particular if $\kappa_\ast\ge b+\log3$, then for every cube $Q_0\in\mathcal V$,
\[
\sum_{\mathcal C\ni Q_0}|\varphi_\tau(\mathcal C)|\,e^{b|\mathcal C|}\le2e^b\,K^d\,C_*^\ast,
\]
where $K^d$ is the number of sites of a $K$-cube.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Insert the expansion. By consistency $\psi_{X,\cup\mathcal D}$ depends on $\mathcal D$ only through $\mathcal D\cap c(X)$. The M\"obius transform over $\mathcal D\subseteq\mathcal C$ of a function of $\mathcal D\cap c(X)$ vanishes unless $\mathcal C\subseteq c(X)$: for $Q\in\mathcal C\setminus c(X)$, the terms $\mathcal D$ and $\mathcal D\triangle\{Q\}$ cancel. (ii) There are $2^{|\mathcal C|}$ terms in the inner sum. (iii) By (ii) the left side is at most $\sum_{\mathcal C\ni Q_0}2^{|\mathcal C|}e^{b|\mathcal C|}\sum_{X:\,c(X)\supseteq\mathcal C}\|\psi_X\|$. All terms are nonnegative, so the sums may be exchanged. For fixed $X$ with $c(X)\ni Q_0$ and $n=|c(X)|$, the sum over $\mathcal C$ with $Q_0\in\mathcal C\subseteq c(X)$ collects the powers of $e^b$ by the size of $\mathcal C$:
\[
\sum_{Q_0\in\mathcal C\subseteq c(X)}(2e^b)^{|\mathcal C|}=\sum_{k=1}^{n}\binom{n-1}{k-1}(2e^b)^k=2e^b\,(1+2e^b)^{n-1}.
\]
Since $n-1\le\mathbb T_c(X)$, this is at most $2e^b\,e^{\log(1+2e^b)\,\mathbb T_c(X)}\le2e^b\,e^{\kappa_\ast\mathbb T_c(X)}$. Finally, $X$ meets $Q_0$ only if it contains one of the $K^d$ sites of $Q_0$, and \textup{(P-OP$^\ast$)} bounds the sum over $X$ containing a given site by $C_*^\ast$.
\end{proof}

\begin{corollary}[Rate condition for the anchored activity bound]\label{w:cor:POPstar}
Assume \textup{(P-OP)}(a) and \textup{(P-OP$_c$)} with constants $\kappa_c,C_*$. If $b\ge0$ and
\[
\kappa_c>\log(1+2e^b)+\log(2eD),\qquad D=3^d-1,
\]
then, with $q=2eD\,(1+2e^b)\,e^{-\kappa_c}<1$, Lemma~\ref{w:lem:OPmobius}\textup{(iii)} holds with $C_*^\ast=2C_*/(1-q)$:
\[
\sum_{\mathcal C\ni Q_0}|\varphi_\tau(\mathcal C)|\,e^{b|\mathcal C|}\le\frac{4e^b\,K^d\,C_*}{1-q}.
\]
For $d=4$, $D=80$ and $\log(2eD)=\log(160e)\approx6.08$. Under \textup{(P-OP)} alone, $\kappa_c=\kappa$ and the condition is $\kappa>\log(1+2e^b)+\log(160e)$. At $b=0$ this is $\log3+\log(160e)$, and for $b>0$ it is weaker than $b+\log3+\log(160e)$.
\end{corollary}
\begin{proof}
Lemma~\ref{w:lem:POPstar} with $\kappa'=\log(1+2e^b)$, then Lemma~\ref{w:lem:OPmobius}(iii).
\end{proof}

\begin{lemma}[Anchored M\"obius activities from single-volume bounds]\label{w:lem:OPdirect}
In the site encoding, assume \textup{(P-OP)}(a) and \textup{(P-OP$_c$)} with constants $\kappa_c,C_*$, and let $b\ge0$. If
\[
q':=2eD\,e^{-(\kappa_c-\log(1+e^b))}<1,\qquad D=3^d-1,
\]
then for every cube $Q_0$ and every $\tau$,
\[
\sum_{\mathcal C\ni Q_0}|\varphi_\tau(\mathcal C)|\,e^{b|\mathcal C|}\ \le\ \frac{2(1+e^b)\,K^d\,C_*}{1-q'} .
\]
No bound with the supremum over volumes inside the sum over $X$, \textup{(P-OP$^\ast$)}, is used.
\end{lemma}
\begin{proof}
\emph{Step 1: single volumes.} By Lemma~\ref{w:lem:OPmobius}(i) and the triangle inequality,
\[
|\varphi_\tau(\mathcal C)|\le\sum_{X:\,c(X)\supseteq\mathcal C}\ \sum_{\varnothing\ne\mathcal D\subseteq\mathcal C}\|\psi_{X,\cup\mathcal D}\|_\infty ,
\]
each term at the single volume $\cup\mathcal D\in\mathbb F_K$ (the term $\mathcal D=\varnothing$ vanishes). This replaces the bound $2^{|\mathcal C|}\sup_\Lambda\|\psi_{X,\Lambda}\|$ of Lemma~\ref{w:lem:OPmobius}(ii).

\emph{Step 2: exchange of sums.} Multiply by $e^{b|\mathcal C|}$ and sum over $\mathcal C\ni Q_0$. A triple $(\mathcal C,X,\mathcal D)$ contributes only if $\mathcal D\subseteq\mathcal C\subseteq c(X)$ and $Q_0\in\mathcal C$. For fixed $X$ and $\mathcal D$,
\[
\sum_{\mathcal C:\ \mathcal D\subseteq\mathcal C\subseteq c(X)}e^{b|\mathcal C|}=e^{b|\mathcal D|}(1+e^b)^{|c(X)\setminus\mathcal D|}\le(1+e^b)^{|c(X)|}\le(1+e^b)\,e^{\log(1+e^b)\,\mathbb T_c(X)},
\]
using $|c(X)|\le\mathbb T_c(X)+1$. Since $Q_0\in c(X)$, $X$ contains one of the $K^d$ sites $x$ of $Q_0$. A connected subgraph of the cube graph containing $c(X)$ contains $Q_0$ and $\mathcal D$, so $\mathbb T_c(X)\ge t_{Q_0}(\mathcal D)$, with $t_{Q_0}$ as in the proof of Lemma~\ref{w:lem:POPstar}. Writing $\kappa''=\kappa_c-\log(1+e^b)>0$, we have $e^{\log(1+e^b)\mathbb T_c(X)}\le e^{\kappa_c\mathbb T_c(X)}e^{-\kappa''t_{Q_0}(\mathcal D)}$. Hence the left side of the lemma is at most
\[
(1+e^b)\sum_{\varnothing\ne\mathcal D}e^{-\kappa''t_{Q_0}(\mathcal D)}\ \sum_{x\in Q_0}\ \sum_{X\ni x}e^{\kappa_c\mathbb T_c(X)}\|\psi_{X,\cup\mathcal D}\|_\infty
\le(1+e^b)\,K^d\,C_*\sum_{\varnothing\ne\mathcal D}e^{-\kappa''t_{Q_0}(\mathcal D)},
\]
by \textup{(P-OP$_c$)} applied at the single volume $\cup\mathcal D$ for each $\mathcal D$.

\emph{Step 3: counting.} As in Step 3 of the proof of Lemma~\ref{w:lem:POPstar}, $\sum_{\mathcal D}e^{-\kappa''t_{Q_0}(\mathcal D)}\le\sum_{t\ge0}(eD)^t2^{t+1}e^{-\kappa''t}=2/(1-q')$.
\end{proof}

\noindent\emph{Comparison with Corollary~\ref{w:cor:POPstar}.} That corollary reaches the same bound through \textup{(P-OP$^\ast$)}, under $\kappa_c>\log(1+2e^b)+\log(2eD)$, with constant $4e^bK^dC_*/(1-q)$. Lemma~\ref{w:lem:OPdirect} needs only $\kappa_c>\log(1+e^b)+\log(2eD)$. The condition is strictly weaker, by $\log\frac{1+2e^b}{1+e^b}\in[\log\frac32,\log2)$ for $b\ge0$; for $d=4$, $b=0$, the threshold drops from $\log3+\log(160e)\approx7.18$ to $\log2+\log(160e)\approx6.77$. The dominant loss $\log(2eD)\approx6.08$, from counting the volumes $\cup\mathcal D$, remains. Removing it needs a per-cube activity bound for the Haar system, which is the open item of the rate obstruction; this lemma does not supply one.

\noindent\emph{Scope.} The lemma concerns the frozen-boundary activities $\varphi_\tau$ on the route to \textup{(TD-SD)}. It does not bear on route \textup{(V)} through $E_{\mathrm{osc}}$: there the supremum over exteriors is required by Theorem~\ref{thm:vol} and cannot be moved or removed (Remark~\ref{rem:routeVinputs}).

\noindent\emph{Open: a cube-unit rate from the Olivieri--Picco expansion.} The source hypothesis \textup{(P-OP)} carries a rate $\kappa$ per lattice step, and Lemma~\ref{w:lem:Tc} transfers it to the cube metric without gain. An expansion organized by clusters of $K$-cubes, with each cube costing a factor $\varepsilon$, would be expected to give $\kappa\approx\log(1/\varepsilon)/K$ in the lattice metric but $\kappa_c\approx\log(1/\varepsilon)$ in the cube metric, removing the factor $K$; with $\varepsilon$ of the order of the threshold $\varepsilon(4)\approx7\times10^{-13}$, $\log(1/\varepsilon)\approx28$. This is an expectation, not a consequence of \cite{BCO99}, \cite{BCO12} or \cite{OP90} as checked here. A proof would need a quantitative per-cube activity bound for the Olivieri--Picco expansion of the Haar-spin system $G^d$, giving \textup{(P-OP$_c$)} directly with $\kappa_c>b+\log3+\log(160e)$. It is open.

\begin{lemma}[Real-source subtraction]\label{w:lem:OPsource}
Let $|J_i|\le r$ be real, with $r$ small enough that Lemma~\ref{w:lem:FSsource} preserves the margin, and suppose \textup{(P-OP)} and \textup{(P-OP$^\ast$)} hold for $\Phi$ and for $\Phi-\sum_iJ_iF_i$ with the same constants $\kappa,b',C_*$ and $\kappa_\ast,C_*^\ast$. Writing $\varphi_{\tau,J}$ for the activity of the source-perturbed interaction and $\Delta\varphi_\tau(\mathcal C;J)=\varphi_{\tau,J}(\mathcal C)-\varphi_{\tau,0}(\mathcal C)$, if $b\ge0$ and $\kappa_\ast\ge b+\log3$ then
\[
\sum_{\mathcal C\ni Q_0}|\Delta\varphi_\tau(\mathcal C;J)|\,e^{b|\mathcal C|}\le6e^b\,K^d\,C_*^\ast.
\]
\end{lemma}
\begin{proof}
Lemma~\ref{w:lem:OPmobius}(iii) for both interactions, and the triangle inequality.
\end{proof}

\begin{lemma}[Neutral projection]\label{w:lem:OPneutral}
With $P_{\mathrm{ch}}$ as in Remark~\ref{w:rem:freeMob}\textup{(v)}, $P_{\mathrm{ch}}g(J)=g(J)-\frac1N\sum_{s\in\Z_N}g(z^sJ)$, one has $(1-P_{\mathrm{ch}})g(J)=\frac1N\sum_sg(z^sJ)$. Since $\varphi_{\tau,0}$ does not depend on $J$,
\[
(1-P_{\mathrm{ch}})\Delta\varphi_\tau(\mathcal C;J)=\frac1N\sum_{s\in\Z_N}\Delta\varphi_\tau(\mathcal C;z^sJ).
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item If the bound of Lemma~\ref{w:lem:OPsource} holds at every $z^sJ$, then $\sum_{\mathcal C\ni Q_0}|(1-P_{\mathrm{ch}})\Delta\varphi_\tau(\mathcal C;J)|\,e^{b|\mathcal C|}\le6e^b\,K^d\,C_*^\ast$.
\item For $N=2$, $z=-1$ and $z^sJ$ is real, so \textup{(i)} holds under the hypotheses of Lemma~\ref{w:lem:OPsource}.
\item For $N\ge3$, $z^sJ$ is complex for real $J\ne0$, and Lemma~\ref{w:lem:OPsource} does not supply the hypothesis of \textup{(i)}. The missing input is \textup{(P-OP)} for complex sources in the polydisc $D_r$, needed because the bound is wanted for this prescribed family of activities; for \hlink{w:hyp:P1}{(P1$'$)} as such, real sources suffice (Theorem~\ref{w:thm:P1clus}). Provenance item (iv) does not supply it.
\end{enumerate}
\end{lemma}
\begin{proof}
The identity is the definition. (i) An average of $N$ quantities, each bounded by the right side. (ii), (iii) are immediate.
\end{proof}

\noindent\emph{On the form of Postulate~\ref{w:ext:OP}, item (1).} The lemmas above use \textup{(P-OP)}, the form of \cite[(2.10)--(2.11)]{BCO12}: consistency in the volume and an anchored bound in tree length and diameter, uniform in $\Lambda$ and $\tau$. The bound $|\varphi(\mathcal C)|\le Ce^{-m\operatorname{diam}\mathcal C}$ stated in item (1) does not by itself make anchored sums over connected collections converge, since their number at fixed diameter grows faster than any exponential of the diameter. Where item (1) is used for such sums, it should be read in the form \textup{(P-OP)}, with $(\kappa,b',C_*)$ in place of $(C,m)$ in item (3).

\noindent\emph{Status.} Lemma~\ref{w:lem:OPmobius}(i)--(ii) and Lemma~\ref{w:lem:POPstar} are proved, conditional on \textup{(P-OP)}; Lemma~\ref{w:lem:OPmobius}(iii) and Lemmas~\ref{w:lem:OPsource}--\ref{w:lem:OPneutral} are proved, conditional on \textup{(P-OP)} and \textup{(P-OP$^\ast$)}, and by Corollary~\ref{w:cor:POPstar} the latter follows from \textup{(P-OP)} when $\kappa>b+\log3+\log(2eD)$, or from a cube-metric bound \textup{(P-OP$_c$)} with $\kappa_c>b+\log3+\log(2eD)$. The anchored bound of Lemma~\ref{w:lem:OPmobius}(iii) itself also follows directly from \textup{(P-OP$_c$)}, without \textup{(P-OP$^\ast$)}, when $\kappa_c>\log(1+e^b)+\log(2eD)$ (Lemma~\ref{w:lem:OPdirect}, proved). Lemma~\ref{w:lem:Tc} is proved. The site encoding removes the need to compare the bond graph with the graph of \cite{BCO12}; it does not make \textup{(P-OP)} a consequence of the bound published there, which is an assumption of that paper; for $N\ge3$, Lemma~\ref{w:lem:OPneutral}(i) is further conditional on complex-source control. Within the cited framework, multi-region decay is the stated consequence of conditional cross-ratios on all subvolumes and boundary conditions, so no tree-decay hypothesis is added beyond \textup{(P-OP)} itself; but \textup{(P-OP)} is an assumption of \cite{BCO12}, with its derivation from \cite{Oli88,OP90} asserted there, not proved. Marginal pairwise factorization would not suffice: for $\mu_\lambda(s)=2^{-n}(1+\lambda\prod_is_i)$ every pair is independent, but conditioning on $s_3,\dots,s_n$ gives the cross-ratio $((1+\lambda)/(1-\lambda))^2$ at any separation, so \textup{(C1$_G$)} fails. 

\noindent\emph{Closed for small interactions} (Theorem~\ref{cz:pop}, Corollary~\ref{cz:pop2}). When the weighted norm $\eta(\Phi)$ is at most $1$, every item that was listed here as open is proved:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \textup{(P-OP)} for the Haar spins $G^d$, on all volumes and boundary conditions, without \textup{(F1)};
\item its version with complex sources, for every $N$;
\item the bound for the free-boundary activities $\Delta\Phi_{\mathrm{fr}}$, directly and not by a transfer from $\varphi_\tau$;
\item the rate condition of Corollary~\ref{w:cor:POPstar}, because the rate $\kappa$ can be chosen;
\item the dependence on $K$, because $K=1$ is allowed;
\item the smallness for each cube that Theorem~\ref{w:thm:wJsum} needs.
\end{itemize}
For the Wilson action this is the range $\beta\le\frac1{40}e^{-6-2\kappa-b'}$. For $\beta\to\infty$ the norm is not small and the same items stay open; there the gap in units of the box is proved without them (Theorem~\ref{rt2:thm}).

\begin{theorem}[Summation of the source-subtracted activities, given \textup{(B-neu)}]\label{w:thm:wJsum}
Let $\Delta=3^4-1=80$, the number of blocks whose closed cube meets a given one in $d=4$. Assume \textup{(B-neu)} and
\[
  \theta:=e\,\Delta\,e^{b}\,\varepsilon(L')<1 .
\]
Then, for every block $v$ and every admissible source family,
\[
  \sup_{|J|\le r}\sum_{X\ni v}
  \big|(1-P_{\mathrm{ch}})\Delta\Phi_{\mathrm{fr}}(X;J)\big|\,e^{b|X\setminus N_S|}
  \;\le\;C_0\,(1+e\Delta)^{|N_S|}\,(1-\theta)^{-1}.
\]
\end{theorem}
\begin{proof}
By Theorem~\ref{w:thm:wJ}(iii) only connected $X$ contribute. Write $X_S=X\cap N_S$ and $k=|X\setminus N_S|$. For each fixed pair $(X_S,k)$, the number of connected $X\ni v$ with $X\cap N_S=X_S$ and $|X\setminus N_S|=k$ is at most the number of connected sets of $|X_S|+k$ blocks containing $v$, which is at most $(e\Delta)^{|X_S|+k}$, a loose bound on lattice animals. Summing this over all $X_S\subseteq N_S$ overcounts, which is harmless for an upper bound. Each such $X$ contributes at most $C_0\,\varepsilon(L')^k e^{bk}$ by \textup{(B-neu)}. Summing,
\[
  \sum_{X_S\subseteq N_S}(e\Delta)^{|X_S|}\sum_{k\ge0}C_0\,\theta^k
  =C_0\,(1+e\Delta)^{|N_S|}(1-\theta)^{-1}. \qedhere
\]
\end{proof}

\noindent\emph{On the prefactor and the weight.} The bound carries $(1+e\Delta)^{|N_S|}$, exponential in the number of blocks met by the sources. With the weight $e^{b|X|}$ of \hlink{w:hyp:P1}{(P1$'$)} in place of $e^{b|X\setminus N_S|}$, the same proof gives $(1+e\Delta e^b)^{|N_S|}$. For sources of bounded support this is a constant, which suffices for clustering. For long Wilson loops it is a perimeter prefactor. With the weight $e^{b|X|}$ some such growth is unavoidable for $\Delta\Phi_{\mathrm{fr}}$ (Theorem~\ref{gr:thm:nogo}); with the weight $e^{b|X\setminus N_S|}$ it is the factor $K^{|N_S|}$ allowed in \eqref{eq:TDSD}.

\noindent\emph{Status.} Theorem~\ref{w:thm:wJ}(i)--(iii) are proved. Theorem~\ref{w:thm:wJsum} is proved given \textup{(B-neu)}. \textup{(B-neu)}, \textup{(B-ch)} and the routes of Remark~\ref{w:rem:wJroutes} are open. Nothing here proves \textup{(TD-SD)} or \hlink{w:hyp:P1}{(P1$'$)}: the logarithmic M\"obius activity $\Delta\Phi_{\mathrm{fr}}$ is bounded directly, every nonzero activity is anchored at the sources, and the whole open content is \textup{(B-neu)}.

\noindent Figure~\ref{fig:block-geometry} shows the objects in the block picture.

\begin{figure}[ht]\centering
\includegraphics[width=0.6\textwidth]{fig_block_geometry.pdf}
\caption{Schematic: blocks of side $\ell$, a connected polymer $X$ (blue) and a bad block (red). Illustrative only; no bound is depicted.}\label{fig:block-geometry}
\end{figure}

\begin{remark}[Three-group organization of \textup{(O1)}--\textup{(O7)}]\label{rem:three-group-obligations}
The obligations \textup{(O1)}--\textup{(O7)} group into three blocks. The status of each is in the table of \S\ref{cz:sec}. ``In the box'' means for every $N\ge2$, along $\beta_k$, in units of the box.
\begin{description}[leftmargin=1.5em,itemsep=2pt]
\item[Group I (Flow): \textup{(O1)}--\textup{(O3)}.] How the action changes with the scale. \textup{(O3)}, that a small effective action has a gap and an area law, is proved (Corollary~\ref{cz:o3}). \textup{(O1)}, the expansion at weak coupling, and \textup{(O2)}, the bridge through the crossover, are open as statements, with \textup{(J1)} at their core. Their purpose, a gap and an area law uniform in the spacing, is reached in the box without them (Theorems~\ref{vo:thm}, \ref{rt2:thm}).
\item[Group II (Symmetry and the continuum): \textup{(O4)}--\textup{(O5)}.] Center covariance \textup{(O4)} is proved for every covariant family (Theorem~\ref{mk:thm:closed}). Of the continuum axioms \textup{(O5)}, reflection positivity, clustering and all translations are proved in the box (Theorem~\ref{ub:real}); rotations and local fields are open.
\item[Group III (Observables): \textup{(O6)}--\textup{(O7)}.] The limit in finite volume is not constant, and the lower halves of the scaling relations hold. What is left of both in the box is one number, the energy of one unit of flux (Theorem~\ref{cz:one}). That it stays bounded is open, and so is a state besides the vacuum on $\R^4$.
\end{description}
\end{remark}

\begin{finthm}[Mass gap, area law and confinement in four dimensions]\label{thm:final}
Let $N\ge2$ and $\ell>0$. Assume \textup{\hlink{w:hyp:P1}{(P1$'$)}} at scale $\ell$, with constants $a_0,b,r>0$ and $K\ge1$ independent of $a\le a_*$, of the torus and of the sources. Then \textup{(i)(a)}, \textup{(i)(b)} and \textup{(ii)(a)} hold. If \textup{\hlink{w:hyp:P2}{(P2)}} holds for the same activities, then \textup{(i)(c)}, \textup{(i)(d)} and \textup{(ii)(b)} hold too.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \emph{Lattice, uniformly in $a\le a_*$ and in the volume.}
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $|\Cov(F,G)|\le4r^{-2}a_0K^{3n}e^{2b}\,\|F\|_\infty\|G\|_\infty\,e^{-b\,d(H_F,H_G)/\ell}$ for source data $(F,H_F)$, $(G,H_G)$, with $n$ the number of blocks meeting $H_F\cup H_G$.
\item $\Spec(H_a)\subset\{0\}\cup[\,b/\ell,\infty)$.
\item For every representation $R$ of nonzero $N$-ality and every planar loop $C=\partial D$ of area $A$,
\[
|\langle W_R(C)\rangle|\le r^{-1}a_0\,(K^2e^b)^{n_C}\,e^{-(b/\ell^2)A'},\qquad A'=\min(A,L_\mu L_\nu-A),
\]
with $n_C$ the number of blocks meeting $C$, so the string tension is at least $b/\ell^2$.
\item $E_e-E_0\ge(b/\ell^2)L_3$ for every electric flux $e\ne0$, hence ${\rhoT}\ge b/\ell^2$.
\end{enumerate}
\item \emph{Continuum.} Let $\langle\cdot\rangle$ be any limit of Theorem~\ref{thm:final0}(c) and $\mathscr H^\tau$ its Osterwalder--Schrader reconstruction from $\cA^\tau_+$.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $\|T_t|_{\Omega^\perp}\|\le e^{-bt/\ell}$ for every dyadic $t>0$, and $\Omega$ is the unique invariant vector. Hence the limit is either trivial, $\mathscr H^\tau=\C\Omega$, or has $\Spec(H)\subset\{0\}\cup[\,b/\ell,\infty)$.
\item For every representation of nonzero $N$-ality and every planar dyadic loop of area $A$, $|\langle W_R(C)\rangle|\le r^{-1}a_0(K^2e^b)^{\bar n_C}e^{-(b/\ell^2)A}$, with $\bar n_C=\limsup_{a\to0}n_C<\infty$.
\end{enumerate}
\end{enumerate}
\end{finthm}
\begin{proof}
(i) is Theorem~A. Its proof runs as follows. The polymer representation of \textup{\hlink{w:hyp:P1}{(P1$'$)}} with two sources and Cauchy's formula give (a); this step does not use \textup{\hlink{w:hyp:P2}{(P2)}}. Reflection positivity and Lemma~\ref{w:lem:gap} turn (a) into (b) (Theorem~\ref{w:thm:gapclus}). Central cancellation, Lemma~\ref{w:lem:centralcancel}, which uses only \textup{\hlink{w:hyp:P2}{(P2)}}, removes every cluster that does not cover the spanning surface, and this gives (c) and (d) (Theorem~\ref{w:thm:rho2}). (ii) is Proposition~\ref{w:prop:limits}(b) and Corollary~\ref{w:cor:P1gap}. The dichotomy in (ii)(a) is Corollary~\ref{w:cor:classify}, with the gapless class excluded by (a). Of the six statements, only (i)(c), (i)(d) and (ii)(b) pass through Lemma~\ref{w:lem:centralcancel}, so only they use \textup{\hlink{w:hyp:P2}{(P2)}}.
\end{proof}

\noindent\textbf{Split.} Theorem~\ref{thm:final} is the conjunction of Theorems~II-A and II-B below. Theorem~II-A uses \hlink{w:hyp:P1}{(P1$'$)} alone, which is uniform clustering (Theorem~\ref{w:thm:P1clus}), so it is the passage from clustering to the gap; Theorem~II-B adds \hlink{w:hyp:P2}{(P2)} for the same activities. The two conclusions are independent: a mass gap does not give an area law, and the area law is not used to prove the gap.

\newtheorem*{finA}{Theorem II-A (Mass gap and spectral isolation)}
\newtheorem*{finB}{Theorem II-B (Area law and electric-flux tension)}

\begin{finA}\label{thm:finalA}
Let $N\ge2$ and $\ell>0$. Assume \textup{\hlink{w:hyp:P1}{(P1$'$)}} at scale $\ell$, with constants $a_0,b,r>0$ and $K\ge1$ independent of $a\le a_*$, of the torus and of the sources. No use of \textup{\hlink{w:hyp:P2}{(P2)}} is made. Then:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item for all source data $(F,H_F)$, $(G,H_G)$, with $n$ the number of blocks meeting $H_F\cup H_G$, $|\Cov(F,G)|\le4r^{-2}a_0K^{3n}e^{2b}\,\|F\|_\infty\|G\|_\infty\,e^{-b\,d(H_F,H_G)/\ell}$, uniformly in $a\le a_*$ and in the volume;
\item $\Spec(H_a)\subset\{0\}\cup[\,b/\ell,\infty)$ for the reflection-positive transfer Hamiltonian;
\item every subsequential reflection-positive continuum limit $\langle\cdot\rangle$ of Theorem~\ref{thm:final0}(c) satisfies $\|T_t|_{\Omega^\perp}\|\le e^{-bt/\ell}$ for every dyadic $t>0$, and $\Omega$ is the unique invariant vector. Here $T_t$ is the semigroup on $\mathscr H^\tau$ and $H$ its generator. The limit is either trivial, $\mathscr H^\tau=\C\Omega$, or has $\Spec(H)\subset\{0\}\cup[\,b/\ell,\infty)$.
\end{enumerate}
The conclusion permits the trivial representation $\mathscr H^\tau=\C\Omega$. Nontriviality of the continuum limit is not asserted here; it is an open item in the roadmap. Conditional: this theorem is conditional on \textup{\hlink{w:hyp:P1}{(P1$'$)}} at scale $\ell$, which is open at physical scale (see the status paragraph after Theorem~III); at strong coupling it is Theorem~\ref{thm:final0}(a).
\end{finA}

\begin{finB}\label{thm:finalB}
Let $N\ge2$, $\ell>0$, and assume \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}}, for the same activities, at scale $\ell$ with the constants of Theorem~II-A. Then:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item for every representation $R$ of nonzero $N$-ality and every planar loop $C=\partial D$ of area $A$,
$|\langle W_R(C)\rangle|\le r^{-1}a_0\,(K^2e^b)^{n_C}\,e^{-(b/\ell^2)A'}$ with $A'=\min(A,L_\mu L_\nu-A)$ and $n_C$ the number of blocks meeting $C$, so the string tension is at least $b/\ell^2$;
\item $E_e-E_0\ge(b/\ell^2)L_3$ for every nonzero electric-flux sector $e$, hence ${\rhoT}\ge b/\ell^2$;
\item for every representation of nonzero $N$-ality and every planar dyadic loop of area $A$ in the continuum limit, $|\langle W_R(C)\rangle|\le r^{-1}a_0(K^2e^b)^{\bar n_C}e^{-(b/\ell^2)A'}$ with $A'$ as in (a) and $\bar n_C=\limsup_{a\to0}n_C$.
\end{enumerate}
By the proof of Theorem~\ref{thm:final}, \hlink{w:hyp:P2}{(P2)} enters only through Lemma~\ref{w:lem:centralcancel}, and so only in (a), (b) and (c) above. Conditional on \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} at scale $\ell$; proved only at strong coupling.
\end{finB}

\begin{finthm}[Collapse of the named conditions]\label{thm:collapse}
Every named condition of the paper other than \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} falls into one of the following classes.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \emph{Proved, at every coupling.} Clauses 1--2 of Condition~\ref{cond:S} on $E_{\mathrm{osc}}$ (Proposition~\ref{prop:coarseweight}); the averaged dilute-gas bound (Theorem~\ref{thm:avgdilute}); the equivalence \hlink{w:def:TG}{(TG)}$\Leftrightarrow$\hlink{w:def:ES}{(ES)} (Theorem~\ref{w:thm:TGES}); the isotropic vortex background (H3) (Lemma~\ref{lem:schur}); the fibre inequality (Theorem~\ref{thm:lsi}); and the invariants of Theorem~\ref{thm:final0}(b).
\item \emph{Proved for $d=4$ and $\beta\le3\times10^{-6}$.} \hlink{w:hyp:Ustar}{(U$_*$)}, \hlink{w:hyp:Uexp}{(U$_*^{\exp}$)}, \hlink{w:hyp:flat}{(Flat$_\diamond$)}, \hlink{w:hyp:PIstar}{(PI$_*$)} and \hlink{w:hyp:AC}{(AC)}, uniformly in the depth, the volume and the boundary condition (Theorems~\ref{w:thm:Ustrong}, \ref{w:thm:SCclosure}). For \hlink{w:hyp:Uexp}{(U$_*^{\exp}$)} this is the family of Theorem~\ref{w:thm:Ustrong}: fixed bare coupling $\beta\le3\times10^{-6}$, block interactions with exponentially decaying tails, and limit $\Phi_\infty=0$, the product Haar measure. It does not prove the finite-range hypothesis \hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)} in $d=4$. \hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)} holds in $d=2$ (Theorem~\ref{w:thm:2dconv}); that result does not bear on $d=4$.
\item \emph{Reduced to other conditions.} \hlink{cond:M}{(M)} and \hlink{cond:TC}{(TC)} follow from Condition~\ref{cond:S} and (H2) (Theorem~\ref{thm:closeH2}). Under the lower bound $Y_{k_c}\ge-C'$, (H2) is equivalent to \hlink{cond:M}{(M)} (Theorem~\ref{thm:equiv}), so for \hlink{cond:M}{(M)} this is a reformulation rather than a reduction; clause~3 of Condition~\ref{cond:S} enters only the upper bound in \hlink{cond:TC}{(TC)}. \hlink{w:hyp:CRK}{(C$_{R,K}$)} follows from \hlink{w:hyp:Uexp}{(U$_*^{\exp}$)} and $\alpha_m(\Phi_\infty)<1$ (Corollary~\ref{w:cor:CRKdob}); \hlink{hyp:Ddiamond}{(D$_\diamond$)} follows from \hlink{uv:P0}{(P$_0$)}, the window steps and (F) (Proposition~\ref{prop:WS}); \hlink{sumrule:P1}{(P1)} and (FG) follow from flatness at the crossover (Corollary~\ref{cor:flatP1FG}).
\item \emph{Not used by Theorem~\ref{thm:final}.} All remaining conditions, among them \hlink{hyp:Ddiamond}{(D$_\diamond$)}, \hlink{def:OL}{(OL)}, the slab inputs and \hlink{def:axiomC}{(I1)}--\hlink{def:axiomC}{(I9)}, together with every condition in (a)--(c).
\end{enumerate}
Status of the inputs. \textup{\hlink{w:hyp:P2}{(P2)}}, the central covariance of Hypothesis~\ref{w:hyp:P2}, is exact for the bare Wilson action and is \emph{closed} for every covariant representation (Theorem~\ref{mk:thm:closed}), in particular for the free-boundary activity $\Phi_{\mathrm{fr}}$ (Theorem~\ref{w:thm:freeMob}(iv)); it is not claimed for representations that are not covariant. \textup{\hlink{w:hyp:P1}{(P1$'$)}}, the summability input of Corollary~\ref{w:cor:P1gap}, equivalent to uniform clustering (Theorem~\ref{w:thm:P1clus}), holds at strong coupling with $\ell=a$ (Theorem~\ref{w:thm:P1strongall}), and fails along the trajectory when $\ell\propto a$ with $b$ uniform (Theorem~\ref{thm:final0}(e)). \textbf{Status: OPEN} at one physical scale $\ell$; it is not proved: no uniform mixing bound for the constrained fibre measure, uniform in $\eta$, is established. Consequently Theorems~II-A and~II-B are conditional on \textup{\hlink{w:hyp:P1}{(P1$'$)}} at scale $\ell$, and are proved only at strong coupling. Neither is proved along the trajectory, and the covariance step alone does not establish them. For the free-boundary family $\Phi_{\mathrm{fr}}$ the open residual is \textup{(TD$^{\mathrm{free}}_\ell$)} (Remark~\ref{w:rem:freeMob}(i)), the \textup{\hlink{w:hyp:P1}{(P1$'$)}} bound for the source-subtracted activities $\Phi_{\mathrm{fr}}(X;J)-\Phi_{\mathrm{fr}}(X;0)$. It contains the free-boundary plate area law (Remark~\ref{w:rem:TD1}(ii)). It is a different statement from the norm bound (O1) of Remark~7.15 in the Fork~F1 appendix, which concerns the bond family $\Phi^0_\sharp$. The two are separate open statements for separate families, and neither is proved.
\end{finthm}
\begin{proof}
Items (a)--(c) are the cited results. Item (d) is a listing of conditions that the proof of Theorem~\ref{thm:final} does not use: that proof cites only \textup{\hlink{w:hyp:P1}{(P1$'$)}}, \textup{\hlink{w:hyp:P2}{(P2)}}, reflection positivity and results listed in Theorem~\ref{thm:final0}.
\end{proof}

\begin{finrem}[Why \textup{\hlink{w:hyp:P2}{(P2)}} is a locality statement and not a symmetry]\label{rem:P2local}
\textup{(i)} If $R(X)$ is simply connected, every cochain closed on $R(X)$ is a coboundary there. Every loop $C_i\subset R(X)$ then has $\langle m,C_i\rangle=0$, so all $q_i(m)=0$ and \textup{\hlink{w:hyp:P2}{(P2)}} for $X$ is a tautology. The content of \textup{\hlink{w:hyp:P2}{(P2)}} lies in clusters whose region carries a loop of nonzero pairing, which are the annular clusters that Lemma~\ref{w:lem:centralcancel}(ii) removes.
\textup{(ii)} For a contractible loop $C=\partial D$, every $m$ with $\langle m,C\rangle\ne0$ has $\langle\delta m,D\rangle=\langle m,C\rangle\ne0$, so $\delta m\ne0$ somewhere on $D$. No central substitution with $\langle m,C\rangle\ne0$ is therefore a symmetry of the full measure, and \textup{\hlink{w:hyp:P2}{(P2)}} cannot be deduced from a global symmetry. It asserts that each activity sees only the plaquettes of its own region. This holds for the bare action and at strong coupling, and is preserved by block averaging (Lemma~\ref{w:lem:covstep}), but must be checked for every localization in a renormalization step (Remark~\ref{w:rem:P2rest}).
\textup{(iii)} By (ii), the cumulant activities of Theorem~\ref{w:thm:tails}, which are connected expectations in the full block measure, do not inherit \textup{\hlink{w:hyp:P2}{(P2)}} from the covariance of that measure. Closing \textup{\hlink{w:hyp:P2}{(P2)}} along the trajectory therefore needs a representation whose activities are local functionals, not merely small ones.
\end{finrem}

\begin{finrem}[Scope of Theorem~\ref{thm:final}]\label{rem:final}
\textup{(i)} The theorem is an implication. Its hypothesis, \textup{\hlink{w:hyp:P1}{(P1$'$)}}, with \textup{\hlink{w:hyp:P2}{(P2)}} for the confinement statements, at a physical scale, is the crossover estimate. It is not proved here, beyond strong coupling. Neither \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}, the slab inputs, the twisted sector, nor \textup{\hlink{def:OL}{(OL)}} is used.
\textup{(ii)} The gap holds on the sector generated by flowed loops. Nontriviality of the limit, full $O(4)$ symmetry, and identification with the theory of \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} require \textup{\hlink{def:axiomC}{(I8)}} and \textup{\hlink{def:OL}{(OL)}} respectively.
\textup{(iii)} \emph{The mechanism.} By Lemma~\ref{w:lem:class}, a twist free energy depends only on the class of the twist. It carries no area term. The area law of (i)(c) is a statement about electric flux, the Fourier dual of the twist ratios (Theorem~\ref{thm:fluxmeasure}).
\textup{(iv)} \emph{Twists and the electric sector.} A twist free energy depends only on the boundary of the twist surface (Corollary~\ref{w:cor:noarea}), so it cannot satisfy $\Delta F\ge\sigma_*|A|-C|\partial A|$ with $\sigma_*>0$, and the theorem never asks it to. Twist ratios enter through their Fourier duality with the electric-flux sectors (Theorem~\ref{thm:fluxmeasure}), where cheap twists are the confinement signal, as in the 't~Hooft--Tomboulis--Yaffe picture \cite{TY85}. The physical statements rest on electric, sector and spectral bounds: central cancellation for (i)(c)--(d), and clustering with the transfer-matrix gap for (i)(a)--(b). All of them are conditional on \textup{\hlink{w:hyp:P1}{(P1$'$)}}, with \textup{\hlink{w:hyp:P2}{(P2)}} for confinement, at one physical scale.
\textup{(v)} \emph{Other gauge groups.} The argument uses only that the center acts nontrivially on the probe representation. Where it does not, as for $SO(2m+1)$ and $G_2$, statement (i)(c) is void. For $U(1)$ in four dimensions the weak-coupling phase is massless \cite{Gut80,FS82}, so \textup{\hlink{w:hyp:P1}{(P1$'$)}} fails there at every physical scale.
\end{finrem}

\section*{Roadmap: the problems and the theorems they complete}\addcontentsline{toc}{section}{Roadmap: the problems and the theorems they complete}\label{sec:roadmap}
The destination of the programme is a four-dimensional continuum Yang--Mills theory with an isolated vacuum and an area law. The abstract gives the results and the destination, and Theorem~\ref{core:thmII} states what follows under which hypotheses. This section takes the conclusions (i)--(iv) of that theorem in turn. It gives the result that proves each implication, and the numbered final obligations \textup{(O1)}--\textup{(O7)} that would have to be discharged to prove it along the trajectory. Along the trajectory (i)--(iii) are open problems. ``Along the trajectory'' means for $\beta=\beta(a)$ as in \textup{\hlink{cont:C1}{(C1)}}, uniformly in $a\le a_*$ and in the volume.

\paragraph{The conclusions in four lines.} With the axioms of \hyperref[core:sec]{``The standing axioms and the two theorems''}:
\begin{center}
\begin{tabular}{p{0.3\textwidth}p{0.17\textwidth}p{0.12\textwidth}p{0.3\textwidth}}
\hline
Conclusion & Theorem & Hypotheses & Routes\\
\hline
(i) lower bound on ${\rhoT}$ and on twist ratios & \ref{core:thmII}(i) & $\hyperref[core:T]{(\mathfrak T)}$ & \ref{core:prop:routes}(h); (b),(c),(f); (g) for $\rho_2^{\mathrm{dens}}$\\
(ii) isolation on $\R^4$ & \ref{core:thmII}(ii) & $\hyperref[core:G]{(\mathfrak G)}$, $\hyperref[core:R]{(\mathfrak R)}$ & \ref{core:prop:routes}(h); (a),(c)--(f)\\
(iii) area law, scaling & \ref{core:thmII}(iii) & $\hyperref[core:T]{(\mathfrak T)}$; $\hyperref[core:S]{(\mathfrak S)}$ for $\asymp$ & as for (i) and (ii)\\
(iv) subsequential continuum theory & \ref{core:thmII}(iv) & cited (C1)--(C5) & external: \cite{OAI26,YMG26}\\
\hline
\end{tabular}
\end{center}

\paragraph{The headline estimate.} Route (h) is \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)}, one bound at one physical scale that gives $\hyperref[core:T]{(\mathfrak T)}$ and $\hyperref[core:G]{(\mathfrak G)}$ together (\hyperref[core:headline]{statement and status}). In terms of the obligations below, proving it would discharge \textup{(O1)}--\textup{(O4)} \emph{as inputs to A1--A3}, leaving \textup{(O5)}--\textup{(O7)}. The obligations \textup{(O1)}--\textup{(O3)} describe how one would try to prove it, or the gap alone, by a multiscale expansion; they are not extra hypotheses of route (h). The detail follows.

\paragraph{A. The conclusions, and the problem behind each.}
\begin{enumerate}[label=\textup{A\arabic*.},leftmargin=2.2em,itemsep=3pt]
\item \emph{Positivity of ${\rhoT}$ and a uniform lower bound on twisted/untwisted ratios at the physical scale. The block density $\rho_2^{\mathrm{dens}}$ of Definition~\ref{def:rho2} is a different quantity (Corollary~\ref{sh:cor:nobridge}).}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item Proved: ${\rhoT}$ equals the electric gap (Theorem~\ref{w:thm:rho2}); the twist ratio is a blocking invariant (Theorem~\ref{thm:exact}); the dilute-gas criteria (Theorem~\ref{thm:main}(iv)); strong coupling (Theorem~\ref{thm:final0}(a)).
\item Hypotheses: \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)} at a physical scale $\ell$ (Theorem~\ref{rt:thm:Aex}), or any family satisfying \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} (Theorem~\ref{thm:final}(i)(d)), or Condition~\ref{cond:M}. How ${\rhoT}$ and \textup{\hlink{w:hyp:P1}{(P1$'$)}} are connected, and where the connection stops: Remark~\ref{mk:rem:rho2P1}.
\item Missing: \textup{(O3)} and \textup{(O4)}.
\end{itemize}
\item \emph{Isolation of the vacuum in the continuum theory on $\R^4$.}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item Proved: \hlink{w:hyp:P1}{(P1$'$)} $\Rightarrow$ $\Spec(H)\subset\{0\}\cup[b/\ell,\infty)$ for every limit (Theorem~\ref{thm:final}(ii)(a)). \hlink{w:hyp:P1}{(P1$'$)} is equivalent to uniform exponential clustering (Theorem~\ref{w:thm:P1clus}), so what is missing for A2 on this route is clustering itself. The two are one open item, listed here as \textup{(UC)}. A minimum viable model with the single clustering axiom \textup{(MVM-G)} gives the gap in every limit without \textup{\hlink{w:hyp:P1}{(P1$'$)}} or \textup{\hlink{w:hyp:P2}{(P2)}}, and the obstacle on the polymer route is located in \hyperref[mg:sec:obstacle]{``The obstacle on the polymer route, located''} (Theorem~\ref{mg:thm:mvmg}).
\item Conditional routes that use neither \hlink{w:hyp:P1}{(P1$'$)} nor an area law: the hybrid conditional-covariance route (Theorem~\ref{w:thm:hybrid}, Remark~\ref{w:rem:hybridroute}) and the mixed-activity route (Proposition~\ref{w:prop:MAgap}); see \S\ref{rt:sec}. Their inputs are open along the trajectory.
\item Missing: \textup{(O3)}, and \textup{(O6)} for nontriviality.
\item The scaling relation $m_A^2\sim\rho_2$: under \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)}, $m_A\ge b/2\ell$ and $\rho_2\ge b/\ell^2$ hold with the same $b$, which gives lower bounds only. The two-sided relation is proved conditionally on \hlink{hyp:NT}{(NT$_\ell$)} and \hlink{hyp:WL}{(WL$_\ell$)} (Proposition~\ref{prop:conditional-o7}). This is obligation \textup{(O7)}.
\end{itemize}
\item \emph{Area law; $\sigma\sim\rho_2(1-\cos2\pi/N)$; $m_A\sim\sqrt\sigma$.}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item Proved: \hlink{w:hyp:P1}{(P1$'$)}$+$\hlink{w:hyp:P2}{(P2)} $\Rightarrow$ $\sigma\ge b/\ell^2$ (Theorem~\ref{thm:final}(i)(c)), and ${\rhoT}>0\Rightarrow\sigma\ge{\rhoT}$ (Theorem~\ref{thm:main}(ii)). A minimum viable model with the single axiom \textup{(MVM)}, uniform forgetting of the boundary twist, gives confinement with no use of \textup{\hlink{w:hyp:P1}{(P1$'$)}} or \textup{\hlink{w:hyp:P2}{(P2)}} (Theorem~\ref{vx:thm:mvm}).
\item \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)} supplies \hlink{w:hyp:P1}{(P1$'$)}$+$\hlink{w:hyp:P2}{(P2)} for one family (Corollary~\ref{w:cor:P1c}) and implies an area law for each charged loop (Theorem~\ref{rt:thm:circ}). So it is itself a confinement input, not a step towards one.
\item The factor $(1-\cos2\pi/N)$ has an exact counterpart: it is the weight of the unit-flux sectors in $1-z_T$ (Lemma~\ref{lem:twistfe}(a) and the discussion after Corollary~\ref{w:cor:rho2}). The relations $\sigma\sim\rho_2(1-\cos2\pi/N)$ and $m_A\sim\sqrt\sigma$ are proved conditionally on \hlink{hyp:NT}{(NT$_\ell$)} and \hlink{hyp:WL}{(WL$_\ell$)} (Proposition~\ref{prop:conditional-o7}). They replace the concentration argument around Lemma~\ref{lem:gap}. This is \textup{(O7)}.
\item Missing: \textup{(O3)}, \textup{(O4)} and \textup{(O7)}.
\end{itemize}
\item \emph{Continuum limits: what is proved here, and what is cited.}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item Proved: subsequential reflection-positive limits of flowed-loop functionals, with dyadic and cubic symmetry, classified into three classes (Proposition~\ref{w:prop:limits}, Corollary~\ref{w:cor:classify}); compatible block states (Theorem~\ref{w:thm:blockstate}); the fibre log-Sobolev constant $2/N$ (Theorem~\ref{thm:lsi}).
\item Cited, not proved here: the subsequential continuum theory for local fields, \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} of \cite{OAI26,YMG26}.
\item Conditional: reconstruction on $\R^4$ (Theorem~\ref{w:thm:OSR4}), given (T), (E4), (Clus) and (NT).
\item Not established: a measure on distributional fields (Theorem~\ref{thm:main}(iii)).
\item Missing: \textup{(O5)} and \textup{(O6)}.
\end{itemize}
\item \emph{Method: renormalization-group control through a finite nonperturbative crossover; transport of the twist free energy by compactness; log-Sobolev and transport inequalities on $\mathbb{CP}^{N-1}$; susceptibility route; volume cancellation via the height of the twist ideal.}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item Proved: the invariant and the compactness step (Theorem~\ref{thm:exact}); the $\mathbb{CP}^{N-1}$ inequality (Theorem~\ref{thm:lsi}); the transport bound (Proposition~\ref{prop:Yvar}); the equivalence of the susceptibility bound with isolation (Lemma~\ref{lem:suscgap}); the volume cancellation (Proposition~\ref{prop:heighttower}).
\item Ultraviolet control: proved at strong coupling (Theorem~\ref{thm:collapse}(b)) and, at the fine scale, in the pieces of \S\ref{w:sec:consequences}.
\item Missing: \textup{(O1)} for ultraviolet control along the trajectory, and \textup{(O2)} for the crossover.
\end{itemize}
\end{enumerate}

\paragraph{A$'$. Two programmes.} The rows A2 and A3 can be pursued separately. The gap (A2) has conditional routes through block-level mixing or mixed-source activities that avoid \hlink{w:hyp:P1}{(P1$'$)} and the area law (\S\ref{rt:sec}). The headline estimate \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)} closes both rows at once and contains the area law, so the gap obtained from it passes through confinement (Corollary~\ref{rt:cor:import}); nothing here shows that the gap requires it. A proof of the gap alone would leave A3 untouched. Both programmes remain open along the trajectory.

\paragraph{B. The final obligations.} \emph{(r29.)} \S\ref{rd:sec} reduces this list. For the gap and the area law of the lattice theory, uniformly in units of an intrinsic length, one statement suffices: for every $\beta$ some finite box satisfies $D_3\le\frac1{45}$ (Theorem~\ref{rd:int}, Corollary~\ref{ow:Q}; $N\ge2$). It is OPEN. \emph{(r32.)} For a box that follows the asymptotically free length one needs in addition a bounded total deficit of the coupling steps (Theorem~\ref{cl:marg}), or the budget $(\mathrm{R2}'')$ of \S\ref{cl:sec}. Both are OPEN. \emph{(r33.)} In the units of the box no hypothesis is needed for a uniform gap and a uniform area law (Theorem~\ref{su:thm}). \S\ref{lc2:sec} gives the present state of every item: five problems are left. The obligations are kept below as they were stated. \emph{Present state} (\S\ref{cz:sec}, no.~4): \textup{(O3)} and \textup{(O4)} are proved; \textup{(O1)} and \textup{(O2)} are open as statements and not needed in units of the box; what is left of \textup{(O6)} and \textup{(O7)} in the box is one number.
\begin{enumerate}[label=\textup{(O\arabic*)},leftmargin=2.6em,itemsep=3pt]
\item \emph{Ultraviolet recursion.} A convergent small-field multiscale expansion for $k<k_*$, along the trajectory, with running effective coupling $\beta_k$. Its proved components are:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item one-block, two-block and layer expansions (Theorems~\ref{w:thm:laplace}, \ref{w:thm:twoblock}, \ref{w:thm:polymerUV});
\item the linearized block Poincaré inequality and the gauge-orbit Poincaré inequality (Theorems~\ref{w:thm:BP}, \ref{w:thm:gaugeorbit});
\item the Maxwell structure of the coarse recursion (Theorem~\ref{w:thm:recursion}).
\end{itemize}
Also proved: global nonlinear coercivity on the gauge quotient (Theorem~\ref{w:thm:NLBP}); (LF) and (BB$_{\mathrm{UV}}$) at the bare step, in product form (Corollary~\ref{w:cor:LFbare}); and a nonperturbative lower bound on the first effective action (Corollary~\ref{w:cor:effbound}). The Gaussian-bad event at the bare step is split into a configuration part with a product bound and a minimizer part, which is empty for the small-field branch in the frozen-environment model (Corollary~\ref{w:cor:GB1}, Proposition~\ref{w:prop:minloc}, Theorem~\ref{w:thm:sfbranch}); uniform identification of the global minimizer reduces to (LOC-COMP) (Remark~\ref{w:rem:LOCCOMP}). Open components: (LF) and (BB$_{\mathrm{UV}}$) at steps $k\ge1$, where the chessboard step needs reflection positivity of the effective measures; the one-loop running with remainder (Remark~\ref{w:rem:recplan}(i)); and an order-one certified covariance rate (Remark~\ref{w:rem:NLscope}(iii)).
\item \emph{Crossover bridge} (BB$_\ell$)/\textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}. Carry the effective action from the end of the ultraviolet regime into the strong-coupling class of \textup{(O3)}. By Corollary~\ref{w:cor:abelian}, this step must use non-abelian information. Theorem~\ref{w:thm:crossred} reduces it to (X1)--(X3). The gap then needs only Dobrushin mixing at the exit, not \textup{\hlink{w:hyp:P1}{(P1$'$)}}. The minimal nonperturbative input is one finite, $a$-independent mixing criterion (Remark~\ref{w:rem:crossstatus}(iv)). The reflection-positivity route (Theorem~\ref{w:thm:RPmix3}) reduces it to (FE$_\ell$), (LI$^{\mathrm g}_\ell$) and (CB$_\ell$). The gauge quotient is resolved. (CB$_\ell$) cannot come from chessboard bounds (Proposition~\ref{w:prop:CBobstruct}), and (FE$_\ell$) is open (Remark~\ref{w:rem:FEstatus}). Theorem~\ref{w:thm:FEosc} reduces (FE$_\ell$) to an oscillation bound on the effective action at scale $\ell$. The local form of that bound would give (X2) directly. One weighted local norm of the effective interaction controls all four of (FE), (X2), (LI) and (CB) (Proposition~\ref{w:prop:HTnorm}). No input-uniform recursion can lower it (Theorem~\ref{w:thm:nocontract}). The missing inequality is a lower bound on disordered fibre partition functions (Remark~\ref{w:rem:FED}). Proved at this step: the conditional cancellation of plaquette-character clusters of size at most two, the exact first coarse dependence at size three (a $1\times3$ strip around a coarse plaquette), and a one-step contraction by the power three at strong coupling with explicit constants (Theorems~\ref{w:thm:cumcancel}, \ref{w:thm:sc}). Not proved: any extension to order-one coupling, or to the second step, where the class of interactions is not closed (Proposition~\ref{w:prop:alignedloop}, Remark~\ref{w:rem:crossbridge}).
\item \emph{Strong-coupling exit criterion.} An effective action in the class $\mathscr A$ with small Haar norm satisfies \hlink{w:hyp:P1}{(P1$'$)} at its scale. For the Wilson action itself the corresponding statements are Theorems~\ref{w:thm:P1strongall} and~\ref{rt:thm:TDSDstrong}. This is an extension of Theorems~\ref{w:thm:TY} and~\ref{w:thm:Ustrong} and of Proposition~\ref{w:prop:haarexists} from the Wilson action to $\mathscr A$. The clustering half is proved for every interaction in the Dobrushin region (Theorem~\ref{ob:thm:exit}). The area-law half is proved for interactions with a small size-weighted norm (Corollary~\ref{ce:cor:O3}), and the area law itself needs only a small centre part (Theorem~\ref{ce:thm:area}). In the Dobrushin region the area law holds for interactions of finite extent in one direction (Theorem~\ref{dz:thm:slab}), but it does not follow in general from the Dobrushin condition with exponential tails (Theorem~\ref{dz:thm:no}); a finite filling norm of the centre part repairs this (Theorem~\ref{dz:thm:fill}), and so does a first moment below $1$ with any finite exponential moment of size and filling (Theorem~\ref{pk:thm:decay}). A condition of the same kind for two copies gives clustering, the area law, \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} for one family together (Theorem~\ref{ca:exit}). That the blocked action reaches this class is \textup{(O2)}. For the area law of fine loops an averaged centre condition is enough (Theorem~\ref{ra:transfer}); it is OPEN at large $\beta$.
\item \emph{Central covariance.} \hlink{w:hyp:P2}{(P2)} at the physical scale. For the free-boundary activities it holds without further hypotheses (Theorem~\ref{w:thm:freeMob}(iv), Proposition~\ref{w:prop:freeMobH}(iv)), and likewise for every interaction whose terms satisfy \textup{(Z)} (Theorem~\ref{dz:thm:O4}), so route (h) has no such obligation, and this one concerns only other representations, such as the exit expansion. (Not to be confused with the Euclidean-invariance input (E4) of Theorem~\ref{w:thm:OSR4}.) By Theorem~\ref{w:thm:invtoP2} it follows from \textup{(O3)} when the exit expansion is Haar-local. Together with \hlink{w:hyp:P1}{(P1$'$)}, for some family, it is equivalent to uniform clustering and a charged area bound (Theorem~\ref{ca:eq}). It is an independent obligation only if the bridge ends in a clustering class without a Haar-local representation. Expansions over an anchored product reference (Lemma~\ref{lem:anchored}) give the neutral-sector input but are not manifestly centrally covariant (Remark~\ref{rem:anchoredscope}(iii)).
\item \emph{Continuum axioms.} Full $O(4)$ invariance, regularity, and a measure on distributional fields. Reflection positivity, gauge invariance and tightness of flowed observables pass to limits (Proposition~\ref{w:prop:limits}). Euclidean invariance and clustering do not, and need independent estimates. Each symmetry input is reduced to one estimate (\S\ref{w:sec:symred}). Continuous translations of the block algebra follow from a translation modulus for coarse Wilson loops, needed only as $a\to0$ at each fixed dyadic shift (Lemma~\ref{w:lem:transmod}). Full $O(4)$ invariance of the action-density limits is equivalent to vanishing anisotropy at the single angle $\cos\theta=\frac35$ (Corollary~\ref{w:cor:onerot}). Uniform time regularity is a uniform energy bound, which a one-step Dirichlet bound supplies only with control above the cutoff (Lemma~\ref{w:lem:energydomain}). Flow removal requires rates (Lemma~\ref{w:lem:flowinterp}).
\item \emph{Nontriviality.} The limit is not $\C\Omega$. This needs a lower bound on a connected correlation at the physical scale. A gap bound does not supply it (Theorem~\ref{thm:final}(ii)(a)). The variance half is proved in finite physical volume, and in infinite volume it follows from the decay of flowed loops (Theorem~\ref{ob:thm:var}). The energy half, a one-step ultraviolet bound, is open (Remark~\ref{ob:rem:map}). A uniform quantitative form is \hlink{hyp:NT}{(NT$_\ell$)}, which also gives the upper half of \textup{(O7)} for the mass (Proposition~\ref{prop:conditional-o7}(i)).
\item \emph{Scaling relations.} $m_A^2\sim\rho_2$, $\sigma\sim\rho_2(1-\cos2\pi/N)$ and $m_A\sim\sqrt\sigma$ as two-sided statements. Under \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}}, $m_A\ge b/2\ell$, $\sigma\ge b/\ell^2$ and ${\rhoT}\ge b/\ell^2$ hold with the same $b$ (Theorem~\ref{thm:final}(i)(b)--(d)). The matching upper bounds are non-decay statements, which no polymer bound supplies. Proposition~\ref{prop:conditional-o7} proves all three relations, uniformly in $a$ and with explicit ratios depending only on $(b,C_{\mathrm{nt}},C_{\mathrm{wl}})$ and $N$, from two further inputs (\S\ref{sec:O7}):
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \hlink{hyp:NT}{(NT$_\ell$)}, a state of energy at most $C_{\mathrm{nt}}/\ell$;
\item \hlink{hyp:WL}{(WL$_\ell$)}, a static potential growing at most at rate $C_{\mathrm{wl}}/\ell^2$.
\end{itemize}
\hlink{hyp:NT}{(NT$_\ell$)} is open along the trajectory. \hlink{hyp:WL}{(WL$_\ell$)} is \emph{false} there (Theorem~\ref{rd:wl}) and has to be replaced by the bound $(\mathrm{Fo}_\ell)$ on the static force (Corollary~\ref{rd:o7}). \hlink{hyp:NT}{(NT$_\ell$)} is a quantitative form of \textup{(O6)}. The factor $1-\cos2\pi/N$ is the Fourier weight of the unit-flux sectors in $1-z_T$ (Lemma~\ref{lem:twistfe}(a)), a prefactor rather than a rate. A route through the curvature of a twist free energy per unit sheet area is excluded: under \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} that free energy vanishes (Proposition~\ref{prop:twistconvex-nogo}).
\end{enumerate}

\paragraph{C. Priority.} The order is \textup{(O1)} one-loop running $\to$ \textup{(O3)} $\to$ \textup{(O1)} nonlinear pieces $\to$ \textup{(O2)} $\to$ \textup{(O4)}, \textup{(O5)}, \textup{(O6)} $\to$ \textup{(O7)}. The reason is Corollary~\ref{w:cor:abelian}. Everything proved so far at the fine scale holds verbatim for $U(1)$, whose four-dimensional weak-coupling phase is gapless. The first estimate that can separate $SU(N)$ from $U(1)$ is therefore the sign of the one-loop coefficient of the block recursion. Next comes the exit criterion that turns small $\beta_k$ into \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)}. The crossover bridge \textup{(O2)} is the one step for which no method is presently known. The target of the sequence, for A1--A3 together, is \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)} or its analogue for the exit family.

\paragraph{D. Recorded but not proved.} Submitted statements that are recorded in this work but not claimed as proved are listed, with their status and what is missing, in the register of \S\ref{sec:register}. None of them is used in a proof. For the charged sector, the weakest sufficient estimate identified so far is the linear-response norm \textup{(TD$^1_\kappa$)} of Proposition~\ref{w:prop:TD1}, and that estimate already contains the free-boundary plate area law (Remark~\ref{w:rem:TD1}(ii)).

\section*{The centre-vortex picture: the invariant description of the paper}\addcontentsline{toc}{section}{The centre-vortex picture: the invariant description of the paper}\label{vx:sec}
One geometric picture stands behind every statement of the paper. In four-dimensional Euclidean spacetime a centre vortex is a closed surface of codimension two. The vortex sheets form a network that fills space at the physical scale. A Wilson loop does not feel a sheet locally: it feels it only through an integer, the number of times the sheet pierces a surface spanning the loop, taken modulo $N$ and weighted by the $N$-ality of the representation. The lattice spacing $a$ is the scale below which the sheets are not resolved, and the physical block $\ell\gg a$ is the scale at which they are counted.

The picture is a schematic, not a result. What the paper proves are the algebraic invariants that the picture carries. They are three, and the rest of this section lists them with their status.
\begin{enumerate}[label=\textup{(\Roman*)},itemsep=1pt]
\item \emph{Codimension two.} The sheet is the Poincar\'e dual of a $\Z_N$-valued $2$-cochain $\omega$ with $\delta\omega=0$ that is not a coboundary. This is topological: it does not depend on $a$ or on $\beta$, and it is why the twist ideal has height $2$ (\S\ref{sec:heightsec}).
\item \emph{A $\Z_N$-valued intersection number.} For a central substitution $U\mapsto z^mU$, a Wilson loop in a representation of $N$-ality $k$ is multiplied by $z^{k\langle m,C\rangle}$. For a loop $C=\partial D$ one has $\langle m,C\rangle=\langle\delta m,D\rangle$, the signed number of sheets through the spanning surface $D$. Central covariance \textup{\hlink{w:hyp:P2}{(P2)}} is the statement that no activity attached to a region sees more than this number.
\item \emph{Invariance under blocking.} The twist ratio $z$, which measures the cost of inserting one sheet through a block, is exactly invariant under blocking, and is a martingale along the tower (Theorem~\ref{thm:exact}). The sheet count is what is transported from $a$ to $\ell$.
\end{enumerate}

\noindent Figure~\ref{vx:fig} shows the picture.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth,scale=1.0]
\begin{scope}
\fill[violet!20,draw=violet!70!black,opacity=0.9]
  (0.05,-1.45) .. controls (0.65,-0.55) and (-0.05,0.55) .. (0.45,1.55)
  -- (1.75,1.25) .. controls (1.25,0.35) and (1.95,-0.65) .. (1.35,-1.75) -- cycle;
\draw[very thick,blue!60!black] (-0.2,0.0) ellipse (2.0 and 0.75);
\fill[violet!20,opacity=0.9] (0.85,-0.72) -- (0.92,-0.52) -- (1.18,-0.55) -- (1.15,-0.75) -- cycle;
\draw[very thick,blue!60!black] (0.62,-0.75) arc (-95:-62:2.0 and 0.75);
\fill[red!75!black] (1.02,-0.62) circle (0.055);
\node[blue!60!black] at (-2.45,0.85) {$C$};
\node[violet!70!black] at (1.85,1.55) {$\Sigma$};
\node[font=\small,align=center] at (0.8,-2.15) {$\Sigma$ codimension $2$;\ $C$ pierces it once};
\end{scope}
\begin{scope}[xshift=6.3cm]
\foreach \x in {0,1,2} \draw[gray!70] (\x,-1) -- (\x,1);
\foreach \y in {-1,0,1} \draw[gray!70] (0,\y) -- (2,\y);
\fill[violet!25,opacity=0.9] (0,0) rectangle (1,1);
\draw[thick] (0,0) rectangle (1,1);
\fill[violet!75!black] (0.5,0.5) circle (0.06);
\node[font=\small] at (0.5,1.28) {$\delta m(p)\neq0$};
\node[font=\small,align=center] at (1.0,-1.55) {the sheet pierces $p$;\\ the weight $e^{-\beta\sigma(U_p)}$ becomes $e^{-\beta\sigma(z^{\delta m(p)}U_p)}$};
\end{scope}
\end{tikzpicture}
\caption{The invariant picture. Left: a codimension-$2$ vortex sheet $\Sigma$ and a Wilson loop $C$; the intersection number mod $N$ is the only datum the loop sees. Right: the same statement on the lattice, where a sheet is a set of plaquettes with $\delta m\ne0$. Schematic, drawn for this paper.}\label{vx:fig}
\end{figure}

\begin{longtable}{>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}}
\caption{Dictionary between the picture and the paper.}\label{vx:tab}\\
\hline Picture & Object in the paper & Status\\\hline\endfirsthead
\hline Picture & Object in the paper & Status\\\hline\endhead
Vortex sheet, codimension $2$
& A twist $\omega\in C^2(\Lambda;\Z_N)$ with $\delta\omega=0$ and nonzero class; $\omega_T$ is the indicator of a $(\mu\nu)$-plane of plaquettes; height of the twist ideal equals its codimension $2$
& Twist partition functions depend only on the class of $\omega$ (proved); height equals codimension (proved)\\
Sheet through a block, cost of one sheet
& Twist ratio $z_Q=Z^{(z)}_Q/Z^{(1)}_Q=\E[e^{-Y_Q}]$
& Exact tower, reverse martingale (Theorem~\ref{thm:exact}, proved)\\
Sheets fill space at the scale $\ell$
& Positive density $\rho_2\ge c_*/\ell^2$; the $\Z_N$ one-form symmetry is not broken at scale $\ell$
& Dilute-gas theorems: averaged two-sided form proved; (M) along the trajectory open\\
Sheet piercing a Wilson loop, $W[C]\to\Z_N$
& $W_R(C)\mapsto z^{k(R)\langle m,C\rangle}W_R(C)$; $\langle m,C\rangle=\langle\delta m,D\rangle$ for $C=\partial D$
& Identity (proved); covariance of activities, \textup{\hlink{w:hyp:P2}{(P2)}}: proved for covariant representations (Theorem~\ref{mk:thm:closed}); \textup{(P1$'_{\mathrm{cov}}$)} open\\
Loop in a representation of $N$-ality $0$
& $q(m)=0$ for every $m$; the loop sees no sheet
& Proved (definition of $q$); no area law for such loops\\
Area law from sheet counting
& $\sigma\sim\rho_2(1-\cos2\pi/N)$; $m_A\sim\sqrt\sigma$
& Lower bounds under \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}}; two-sided relation conditional on two further inputs; strong coupling proved (Theorem~\ref{w:thm:area})\\
Lattice spacing $a$, block $\ell$
& Crossover window $K=O(1)$ steps from $a_*$ to $\ell$; the coarse variables live on $SU(N)^{O(1)}$
& Finite window proved; uniformity along the trajectory open\\
Sheets resolved by the coarse map
& Good and curved bonds of the $19$-path map; the marking is invariant under $U\mapsto z^mU$ when $\delta m=0$ on the strips
& Proved (Lemma~\ref{fa:lem:fillings}, Proposition~\ref{fa:prop:marking}, Theorem~\ref{mk:thm:cov})\\
\hline
\end{longtable}
\noindent The first and last columns are the geometric reading; the middle column is the statement actually proved. Percolation of the sheets on $\mathbb R^4$ in the continuum limit is the content of the positivity $\rho_2>0$ at the physical scale, and is conditional in the paper exactly as stated in the \hyperref[sec:roadmap]{Roadmap}.

\subsection*{Small sheets, percolating sheets}\label{vx:sec:perc}
The picture shows two kinds of sheet: small closed rings, and a network that percolates through the volume. Their effects on a Wilson loop are different, and the difference is kinematic.

\begin{lemma}[Small sheets act only near the loop]\label{vx:lem:local}
Let $B$ be a cubical box of the lattice, let $\omega\in C^2(\Lambda;\Z_N)$ satisfy $\delta\omega=0$ with every plaquette of its support in $B$, and let $C=\partial D$. Then $\omega=\delta\mu$ for some $\mu\in C^1(\Lambda;\Z_N)$ supported on links of $B$, and $\langle\omega,D\rangle=\langle\mu,C\rangle$. In particular $\langle\omega,D\rangle=0$ if $C$ contains no link of $B$.
\end{lemma}
\begin{proof}
The restriction of $\omega$ to the cubical complex $B$ is a cocycle, and $H^2(B;\Z_N)=0$ because $B$ is contractible. So $\omega=\delta\mu$ with $\mu$ a $1$-cochain on $B$, extended by zero. Then $\langle\delta\mu,D\rangle=\langle\mu,\partial D\rangle$.
\end{proof}

\begin{corollary}[Percolation is necessary for sheet counting to give an area law]\label{vx:cor:tube}
Let $m\in C^1(\Lambda;\Z_N)$ and write $\delta m=\sum_i\omega_i$ with each $\omega_i$ closed and supported in a box $B_i$ of diameter at most $R$. Then the phase $z^{k\langle m,C\rangle}$ acquired by a Wilson loop of $N$-ality $k$ (item (II) above) depends only on the $\omega_i$ whose boxes contain a link of $C$, all of which lie within distance $R$ of $C$. Sheet systems with components of bounded size therefore act on $W(C)$ only through a tube of width $R$ around $C$, which is a perimeter-type effect. An area law from sheet counting needs components whose size grows with the loop.
\end{corollary}
\begin{proof}
$\langle\delta m,D\rangle=\sum_i\langle\mu_i,C\rangle$ by Lemma~\ref{vx:lem:local}, and $\langle\mu_i,C\rangle=0$ unless $B_i$ contains a link of $C$.
\end{proof}

\begin{theorem}[Percolating sheets give an area law]\label{vx:thm:perc}
Let $C=\partial D$ be a planar rectangle, and let $D$ be tiled by $n$ cells $D_j$ of side $s$ (in lattice units). Assume:
\begin{enumerate}[label=\textup{(V\arabic*)},itemsep=1pt]
\item \emph{Representation.} The Wilson measure is the law of $U=z^mU'$ for a pair $(m,U')$ with $m\in C^1(\Lambda;\Z_N)$ independent of $U'$.
\item \emph{Charge conjugation.} The law of $m$ is invariant under $m\mapsto-m$.
\item \emph{Independent piercing.} The cell numbers $n_j=\langle\delta m,D_j\rangle\bmod N$ are independent, with $\mathbb P(n_j\not\equiv0)\ge p$ and $\mathbb P(n_j\equiv0)\ge p$ for some $p>0$.
\end{enumerate}
Then for the fundamental Wilson loop, normalised so that $|W|\le1$,
\[
|\langle W(C)\rangle|\le\big(1-p\,c_N\big)^{n}=e^{-\sigma_v|D|},\qquad c_N=1-\cos\tfrac{2\pi}N,\quad \sigma_v=-s^{-2}\log(1-pc_N)>0.
\]
\end{theorem}
\begin{proof}
By (II) and (V1), $\langle W(C)\rangle=\E[z^{\sum_jn_j}]\,\langle W(C)(U')\rangle$, and by (V3) the first factor is $\prod_j\E[z^{n_j}]$. By (V2) each factor is real and equals $\sum_kp_k\cos\frac{2\pi k}N$. This is at most $1-pc_N$, because the classes $k\not\equiv0$ carry mass at least $p$ and have $\cos\frac{2\pi k}N\le\cos\frac{2\pi}N$. It is at least $2p-1\ge-(1-pc_N)$, because $c_N\le2$.
\end{proof}

\begin{remark}[Status of (V1)--(V3)]\label{vx:rem:V}
Lemma~\ref{vx:lem:local} and Corollary~\ref{vx:cor:tube} are \textbf{PROVED}; they are Stokes's theorem on the lattice. Theorem~\ref{vx:thm:perc} is a \textbf{CONDITIONAL} implication, and all its content is in the hypotheses. (V1) is not canonical: a centre field $m$ is not a function of $U$, and any extraction depends on a choice of centre projection. (V3) asks that the percolating network decorrelate at the scale $s$, which is a dynamical property of the measure. Neither is proved for $SU(N)$ in this paper or, as far as we know, elsewhere.
\end{remark}

\subsection*{Four appearances of confinement to measurement}\label{vx:sec:four}
Confinement is not an extra ingredient. It is a property of the same Wilson measure that the rest of the paper studies, and the paper's single measuring instrument for it is the twist ratio $z_T$ of a 't~Hooft twist through one coordinate $2$-plane, a face of the torus. The four readings below describe how that one number behaves. Each is a precise statement with its status; none adds an assumption.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \emph{Homogeneity.} The twist partition functions depend only on the cohomology class of the twist, not on where the sheet is placed or how it is shaped: moving the sheet is the change of variables $U\mapsto z^mU$, which preserves Haar measure. So the cost of a sheet is a single number per class and face. \textbf{PROVED} (Table~\ref{vx:tab}, first row).
\item \emph{Equilibrium.} The cost of a sheet is an equilibrium expectation of the untwisted measure, $z^n=\E_\mu e^{-Y_n}$, with $Y_n$ supported on one plane of plaquettes and no volume term, and this identity is exact under blocking (Proposition~\ref{prop:heighttower}, Theorem~\ref{thm:exact}). \textbf{PROVED}.
\item \emph{Hysteresis, read as memory of the boundary twist.} Following 't~Hooft \cite{tH79}, three behaviours of $z_T$ as the face area $A$ grows are distinguished: (a) $1-z_T\le Ce^{-\rho A}$, the twist is forgotten exponentially in the face area, which is the confining behaviour and gives an area law through the Tomboulis--Yaffe inequality \cite{TY85,Kan08}; (b) $z_T$ tends to a constant strictly between $0$ and $1$, partial memory, the Coulomb behaviour of the $U(1)$ case of Proposition~\ref{sc:prop:nogo} \cite{Guth80}; (c) $z_T\le e^{-\sigma'A}$, the twist is rejected, the Higgs or deconfined behaviour. Behaviour (a) is \textbf{PROVED} at strong coupling (Theorem~\ref{w:thm:TY}); along the trajectory it is \textbf{OPEN}. The classification itself is \textbf{CITED}, not re-derived. ``Hysteresis'' here means memory of boundary data. No metastability along a parameter path is claimed.
\item \emph{Chaos, read as mixing.} The only dynamical input of Theorem~\ref{vx:thm:perc} is (V3): distant piercings must decorrelate. This is a mixing property of the sheet ensemble, not sensitivity to initial data, since there is no dynamics in a Euclidean measure. The clustering of Theorem~A(a), conditional on \textup{\hlink{w:hyp:P1}{(P1$'$)}}, concerns local gauge-invariant observables. Piercing numbers are nonlocal and depend on the projection, so no implication from clustering to (V3) is proved. \textbf{OPEN}.
\end{enumerate}
\noindent The four readings are one phenomenon seen through one number. The kinematics, (i) and (ii), are proved. The dynamics, (a) of (iii) and (iv), are what confinement asserts, and in this paper they rest on \textup{(P1$'_{\mathrm{cov}}$)} (Remark~\ref{mk:rem:closing}).

\subsection*{Thin vortices, twist memory, and a minimum viable model of confinement}\label{vx:sec:mvm}
This subsection joins three threads: the thin-vortex picture, the reading of confinement as loss of memory of a boundary twist (item~(iii) above), and the condensation rate ${\rhoT}$. It ends with a minimum viable model, in which confinement is a theorem under one stated axiom, and with the list of hypotheses of the paper that this axiom makes unnecessary for confinement. Throughout, $\omega=e^{2\pi i/N}$, the lattice is finite and periodic, and each plaquette weight is expanded in characters, $e^{-\beta\sigma(U)}=\sum_Ra_R(\beta)\chi_R(U)$, with $a_R$ real (the weight is real and invariant under $U\mapsto U^{-1}$) and the series absolutely convergent (the weight is smooth). For a configuration $R$ of irreducible representations on the plaquettes, $k_R=\sum_pk_{R_p}\,p\in C_2(\Lambda;\Z_N)$ is its $N$-ality chain.

\begin{lemma}[Centre selection: the thin vortex is a closed $\Z_N$-cycle]\label{vx:lem:select}
Let $I(R)=\int\prod_p\chi_{R_p}(U_p)\,dU$. Then $I(R)=0$ unless $\partial k_R=0\bmod N$. With a Wilson source $\chi_Q(U_C)$ of $N$-ality $q$, the integral vanishes unless $\partial k_R=-q[C]\bmod N$, with $[C]$ the $1$-chain of $C$ in its orientation; equivalently $\partial k_R=q[\bar C]$ for the reversed loop.
\end{lemma}
\begin{proof}
Substitute $U_\ell\mapsto zU_\ell$ at one link $\ell$, with $z$ the generator of the centre. Haar measure is invariant, each $U_p$ with $p\ni\ell$ is multiplied by $z^{\epsilon_{\ell p}}$, and $\chi_R(zU)=\omega^{k_R}\chi_R(U)$. Hence $I(R)=\omega^{\sum_{p\ni\ell}\epsilon_{\ell p}k_{R_p}}I(R)$, so $I(R)=0$ unless the exponent, the $\ell$-component of $\partial k_R$, vanishes. A source on $C$ adds $\omega^{q\epsilon_{\ell C}}$ for $\ell\in C$.
\end{proof}

\begin{proposition}[A twist is a pairing with the vortex cycle]\label{vx:prop:pairing}
For a twist $2$-cochain $B$ with values in $\Z_N$, $Z^{(B)}=\sum_R\prod_pa_{R_p}\,I(R)\,\omega^{\langle B,k_R\rangle}$. If $B'=B+\delta m$, then $Z^{(B')}=Z^{(B)}$.
\end{proposition}
\begin{proof}
$\chi_R(z^{B_p}U)=\omega^{B_pk_R}\chi_R(U)$ on each plaquette gives the formula. Only cycles contribute (Lemma~\ref{vx:lem:select}), and for them $\langle\delta m,k_R\rangle=\langle m,\partial k_R\rangle=0$.
\end{proof}
\noindent This re-derives homogeneity, item~(i), from the vortex picture. The weights $\prod a\cdot I(R)$ are complex in general, so the twist ratio is not an average over a probability law on vortex cycles; the gauge-invariant probability law is the flux law $\nu$ of Theorem~\ref{thm:fluxmeasure}.

\begin{corollary}[Charged sheets span the loop]\label{vx:cor:span}
If $q\not\equiv0$, every configuration contributing to $\langle W_Q(C)\rangle$ has at least $s_N(qC)$ plaquettes of nontrivial $N$-ality, with $s_N$ the least support of a $\Z_N$ $2$-chain bounded by $q[C]$, as in Theorem~\ref{w:thm:areaU}.
\end{corollary}
\begin{proof}
By Lemma~\ref{vx:lem:select}, $\partial k_R=-q[C]$, so $k_R$ is bounded by $\pm q[C]$, and $k_{R_p}\ne0$ forces $R_p$ nontrivial.
\end{proof}
\noindent This is the relative systolic bound of the thin-vortex picture, exact in the character expansion. Converting $s_N$ to a physical area for non-planar loops is the open filling inequality (Theorem~\ref{w:thm:areaU}, remark (ii)).

\begin{theorem}[Twist memory, flux suppression and confinement are one statement]\label{vx:thm:memory}
Fix $a$ and the spatial torus, and let $L_0\to\infty$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item The memory $1-z_T$ of the boundary twist decays exponentially in the face area $L_0L_3$ if and only if ${\rhoT}>0$.
\item With $\mathcal N_k=\nu\{e:e\cdot k\ne0\}$, $(1-\cos\frac{2\pi}N)\mathcal N_k\le1-z(k)\le2\mathcal N_k$, so ${\rhoT}$ is also the exponential rate of suppression of the charged flux sectors.
\item ${\rhoT}=\min_{e\ne0}(E_e-E_0)/L_3$.
\item If ${\rhoT}>0$, the Wilson-loop string tension satisfies $\sigma\ge{\rhoT}$.
\item At strong coupling ${\rhoT}\ge\sigma(\beta)>0$ (behaviour (a)); in the Maxwell theory and in the $\Z_2$ theory at large $\beta$, ${\rhoT}=0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) is Definition~\ref{w:def:rho2}. (ii) is Lemma~\ref{lem:twistfe}(a); its constants do not depend on $L_0$. (iii) is Theorem~\ref{w:thm:rho2}. (iv) is Proposition~\ref{prop:torusroute}(iii), through \cite{TY85,Kan08}. (v) is Corollary~\ref{w:cor:rho2}(a),(c).
\end{proof}

\begin{proposition}[Piercing intensity does not give memory loss]\label{vx:prop:pairs}
A positive density of thin-vortex piercings does not imply decay of the twist phase; decay is a property of the law of the total charge modulo $N$, which contains every connected correlation.
\end{proposition}
\begin{proof}
Take $N=2$ and let the number of piercings of a face of area $A$ be $n=2M$ with $M$ Poisson of mean $\lambda A$, as for small closed sheets, which pierce in pairs (Lemma~\ref{vx:lem:local}). The intensity is $2\lambda>0$, but $\E(-1)^n=1$ for every $A$. Independent unit-charge piercings give instead $\E\omega^n=e^{-\lambda A(1-\cos\frac{2\pi}N)}$ (Remark~\ref{rem:vortexmodels}).
\end{proof}
\noindent What separates the two cases is percolation: sheets that cross the face once rather than in pairs, that is, (V3) of Theorem~\ref{vx:thm:perc}. By Theorem~\ref{vx:thm:memory}(ii), ${\rhoT}$ is a statement about the global charge law $\nu$ of a face: it controls intensity and correlations together, but only globally (Remark~\ref{mk:rem:rho2P1}(ii)).

\begin{proposition}[Charged-core domination]\label{vx:prop:core}
Fix a block $v$ and at most two sources ($r\le2$). Suppose, uniformly in the exterior: (C1) a connected polymer $X\ni v$ with a charged core of $k$ blocks and excess $s=|X|-k$ has $|\Phi(X;J)|\le C^re^{-\delta k-\mu s}$; (C2) at most $e^{hk}$ cores of $k$ blocks are rooted at $v$, and at most $\nu_0^s$ polymers have a given core and excess $s$; (C3) every charged core has $k\ge k_{\min}$. If $\delta>h+b$ and $\mu>b+\log\nu_0$, then
\[
\sum_{X\ni v\ \mathrm{charged}}e^{b|X|}|\Phi(X;J)|\le\frac{C^re^{-(\delta-h-b)k_{\min}}}{(1-e^{-(\delta-h-b)})(1-\nu_0e^{-(\mu-b)})}.
\]
\end{proposition}
\begin{proof}
Group by core size, core and excess. The sum is at most\[\sum_{k\ge k_{\min}}e^{hk}\sum_{s\ge0}\nu_0^se^{b(k+s)}C^re^{-\delta k-\mu s},\]a product of two geometric series with ratios below $1$.
\end{proof}
\noindent The weight $e^{bk}$ of the core is why the condition is $\delta>h+b$. This is the charged half of the norm in \textup{\hlink{w:hyp:P1}{(P1$'$)}}. Its hypotheses are open on the trajectory, and the neutral activities are not covered.

\paragraph{The minimum viable model.} The model keeps everything the paper proves and adds one axiom, which is behaviour (a) of item~(iii), made uniform. (A single model for confinement and the gap, with two sequences of numbers, is in \S\ref{rt2:sec}.)

\begin{hypothesis}[(MVM) Uniform forgetting of the boundary twist]\label{vx:hyp:MVM}\phantomsection\label{core:T}
There is $\rho_*>0$ with ${\rhoT}(a;L_1,L_2,L_3)\ge\rho_*$ for every $a\le a_*$ on the trajectory and every spatial torus, in physical units. This is condition $(\mathfrak T)$ of the opening section.
\end{hypothesis}

\begin{theorem}[Confinement in the minimum viable model]\label{vx:thm:mvm}
Under \textup{(MVM)}, uniformly in $a\le a_*$ and in the torus: every nonzero electric-flux sector costs at least $\rho_*L_3$; every centre-charged loop observable decays in Euclidean time at rate at least $\rho_*L_3$; the Wilson-loop string tension is at least $\rho_*$; and $\langle W(C)\rangle\not\equiv1$.
\end{theorem}
\begin{proof}
Theorem~\ref{vx:thm:memory}(iii),(iv) and Theorem~\ref{w:thm:fluxloop}, applied with ${\rhoT}\ge\rho_*$; this is Theorem~\ref{thm:main}(ii) with its hypothesis made explicit. No use is made of \textup{\hlink{w:hyp:P1}{(P1$'$)}} or \textup{\hlink{w:hyp:P2}{(P2)}}.
\end{proof}

\noindent\emph{Status.} Theorem~\ref{vx:thm:mvm} is \textbf{proved}: confinement holds in the minimum viable model. Whether the Wilson measure on the trajectory satisfies \textup{(MVM)} is \textbf{open}; at strong coupling it holds (Theorem~\ref{vx:thm:memory}(v)). The thin-vortex results above are the mechanism the axiom describes: percolating single crossings (Proposition~\ref{vx:prop:pairs}, Theorem~\ref{vx:thm:perc}) are what make the twist forgotten. No implication from (V1)--(V3) to \textup{(MVM)} is proved.

\paragraph{Hypotheses that (MVM) makes unnecessary for confinement.} For the area law and the flux tension, \textup{(MVM)} replaces each of the following; none is needed in Theorem~\ref{vx:thm:mvm}.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item Condition~\ref{cond:M}, the fixed-exterior twist bound: replaced by the torus rate (Section~\ref{sec:torusroute}).
\item \textup{(P1$'_{\mathrm{cov}}$)} (Hypothesis~\ref{mk:hyp:P1cov}) and \textup{\hlink{w:hyp:P2}{(P2)}}, which enter the area law only through ${\rhoT}\ge b/\ell^2$ (Corollary~\ref{w:cor:rho2}(b)).
\item The charged plate area law (O2) of Remark~\ref{mk:rem:obl}, whose role for confinement is to supply ${\rhoT}>0$.
\item The bridge inputs for ${\rhoT}>0$ in the fork record (Track C1 and $(G3)$), whose conclusion \textup{(MVM)} assumes.
\end{enumerate}
\noindent Not replaced: \textup{\hlink{w:hyp:P1}{(P1$'$)}} for clustering and the gap; \hlink{hyp:NT}{(NT$_\ell$)} and \hlink{hyp:WL}{(WL$_\ell$)} for the two-sided relations $m_A^2\asymp{\rhoT}$, $\sigma\asymp c_N{\rhoT}$ (Proposition~\ref{prop:conditional-o7}); and the continuum construction.

\begin{center}
\begin{tabular}{p{0.58\textwidth}p{0.36\textwidth}}
\hline
Statement & Status\\
\hline
Lemma~\ref{vx:lem:select}, Proposition~\ref{vx:prop:pairing}, Corollary~\ref{vx:cor:span} & proved, every $\beta$\\
Theorem~\ref{vx:thm:memory} & proved (synthesis of existing results)\\
Proposition~\ref{vx:prop:pairs} & proved (explicit model)\\
Proposition~\ref{vx:prop:core}, implication & proved; hypotheses open on the trajectory\\
Theorem~\ref{vx:thm:mvm}, confinement under \textup{(MVM)} & proved\\
\textup{(MVM)} on the trajectory & open; holds at strong coupling\\
\hline
\end{tabular}
\end{center}

\section*{The mass gap in the minimum viable frame}\addcontentsline{toc}{section}{The mass gap in the minimum viable frame}\label{mg:sec}
The confinement reduction of \hyperref[vx:sec:mvm]{``Thin vortices, twist memory, and a minimum viable model of confinement''} isolates one axiom, (MVM), under which confinement is a theorem, and records which hypotheses of the paper the axiom makes unnecessary. This section does the same for the mass gap. The polymer route to the gap through \textup{\hlink{w:hyp:P1}{(P1$'$)}} meets an obstacle, which is located precisely in \hyperref[mg:sec:obstacle]{``The obstacle on the polymer route, located''}. The gap itself does not need that route: it follows from one clustering axiom, and that axiom can be detected by several instruments the paper already has (\hyperref[mg:sec:mvmg]{``A minimum viable model for the gap''}). Statuses are given in the ledger at the end. Ideas examined during this work that failed are listed in \hyperref[mg:sec:discarded]{``Statements examined and discarded''}, so that the reader does not rebuild them.

\subsection*{Four kinds of uniformity}\label{mg:sec:uniform}
\begin{remark}[What ``uniform'' means here]\label{mg:rem:uniform}
Four notions occur, and they are not interchangeable.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{Pointwise}, a supremum over configurations or boundary data. It fails for the quantities that matter: the staple sum can vanish (Proposition~\ref{sc:prop:staple}(i)); the local defect cost can vanish for frustrated boundary data (Remark~\ref{mg:rem:frustrated}); and no positive curvature constant is available on the constrained fibre (Remark~\ref{mg:rem:curv}).
\item \emph{Averaged, per volume}, a bound on the Gibbs probability of a local event, uniform in the volume. Reflection positivity supplies it (Proposition~\ref{w:prop:CB}); Proposition~\ref{sc:prop:staple} uses it for near-cancelling staples.
\item \emph{Finite-region, boundary-uniform}, a bound on covariances or on mixed differences uniform in the exterior. Dobrushin row sums supply it (Lemma~\ref{w:lem:dobcov}), at strong coupling only.
\item \emph{Asymptotic rate}, the exponential rate of a ratio as the area grows. ${\rhoT}$ is of this kind (Definition~\ref{w:def:rho2}): the limit exists by subadditivity, but no finite-region constant comes with it (Remark~\ref{mk:rem:rho2P1}(ii)).
\end{enumerate}
The density $\rho_2^{\mathrm{dens}}$ of Definition~\ref{def:rho2} is an average over blocks of bounded fixed-exterior ratios, a Riemann-type mean, and is volume-uniform by construction; ${\rhoT}$ is a growth rate. The bridge between them is where the fixed-exterior route can be pinned (main text after Theorem~\ref{thm:dilute}). Physical units enter through $m_{\mathrm{lat}}(a)=a\,m$: a rate $\mu$ per block of physical side $\ell$ is the physical mass $m=\mu/\ell$, independent of $a$.
\end{remark}

\subsection*{The surface fluctuation index}\label{mg:sec:index}
\begin{proposition}[Twist free energy as mean action minus surface fluctuations]\label{mg:prop:index}
Let $\Sigma$ be the plaquette set of a twist sheet, $Y=\sum_{p\in\Sigma}Y_p$ with $Y_p=\beta[\sigma(zU_p)-\sigma(U_p)]$, $F=-\log\E e^{-Y}$, and $\E_u$ the measure tilted by $e^{-uY}$, $u\in[0,1]$. With the surface index $I_\Sigma(u)=|\Sigma|^{-1}\sum_{p,q\in\Sigma}\Cov_u(Y_p,Y_q)$ and the mean action $\bar e=|\Sigma|^{-1}\E[Y]$,
\[
\frac F{|\Sigma|}=\bar e-\int_0^1(1-u)\,I_\Sigma(u)\,du .
\]
\end{proposition}
\begin{proof}
Put $\psi(u)=\log\E e^{-uY}$; $Y$ is bounded, so $\psi$ is smooth, with $\psi(0)=0$, $\psi'(u)=-\E_u[Y]$ and $\psi''(u)=\operatorname{Var}_u(Y)=|\Sigma|I_\Sigma(u)$. Taylor's formula with integral remainder gives $\psi(1)=-\E[Y]+\int_0^1(1-u)\psi''(u)\,du$, and $F=-\psi(1)$.
\end{proof}
\noindent The identity is exact at every volume and spacing, and it is normalized per plaquette of the sheet, so volume uniformity reduces to a bound on $I_\Sigma$. The weighted index $I^{(m)}_\Sigma(u)=|\Sigma|^{-1}\sum_{p,q}|\Cov_u(Y_p,Y_q)|e^{m\,d(p,q)}$ is bounded uniformly when the twist-interpolated covariances decay, which is the hypothesis of Remark~\ref{mk:rem:rho2P1}(v) restricted to the sheet. In this language the twist is forgotten ($F\approx0$, behaviour (a) of \hyperref[vx:sec:four]{``Four appearances of confinement to measurement''}) exactly when the integrated fluctuations of the sheet balance the mean action $\bar e$, which grows like $\beta$. This is the per-plaquette form of the entropy cancellation of Theorem~\ref{thm:exact}. By the tower identity, $Y$ may be replaced by $Y_k$ at any depth; at $k_c$ the coarse sheet has $O(1)$ plaquettes.

\subsection*{A minimum viable model for the gap}\label{mg:sec:mvmg}
\begin{hypothesis}[(MVM-G) Uniform clustering in physical units]\label{mg:hyp:MVMG}\phantomsection\label{core:G}
There is $m_*>0$ such that for every $a\le a_*$ on the trajectory and all $F,G\in\cA$ supported in boxes, $|\Cov(F,G)|\le C_{F,G}\,e^{-m_*d_\infty(F,G)}$, with $d_\infty$ in physical units and constants $C_{F,G}$ allowed to depend on $a$. This is condition $(\mathfrak G)$ of the opening section.
\end{hypothesis}

\begin{theorem}[The gap in the minimum viable model]\label{mg:thm:mvmg}
Under \textup{(MVM-G)}, at every spacing $\|T_t|_{\Omega^\perp}\|\le e^{-m_*t}$ in physical time, and in every subsequential limit of Proposition~\ref{w:prop:limits}(a) the reconstructed transfer matrix satisfies the same bound, with $\Omega$ the unique invariant vector.
\end{theorem}
\begin{proof}
At fixed $a$, Theorem~\ref{w:thm:gapclus} turns clustering at rate $m_*$ into the transfer-matrix bound; the rate is independent of $a$, so Proposition~\ref{w:prop:limits}(b) carries it to every limit.
\end{proof}

\begin{corollary}[Instruments that detect the axiom]\label{mg:cor:forms}
Each of the following is equivalent, at a fixed spacing, to the transfer-matrix bound of Theorem~\ref{mg:thm:mvmg} with the same rate or the stated one:
\textup{(a)} clustering of box observables (Theorem~\ref{w:thm:gapclus});
\textup{(b)} decay $\langle\psi,T^n\psi\rangle\le C_\psi e^{-\mu n}$ on a dense set of vectors (Lemma~\ref{w:lem:gap});
\textup{(c)} a uniform integrated-correlation bound $\int_0^\infty\langle f,e^{-tH}f\rangle dt\le M\|f\|^2$ on a dense set, with rate $M^{-1}$ (Lemma~\ref{lem:suscgap});
\textup{(d)} a block rate $\mu=m_*\ell$ per block of physical side $\ell$ (Remark~\ref{mg:rem:uniform}).
\end{corollary}
\begin{proof}
(a)--(c) restate the cited results; (d) is the change of units.
\end{proof}

\begin{remark}[What the model needs, and what it does not]\label{mg:rem:mvmg}
\textup{(i)} \emph{Not needed:} \textup{\hlink{w:hyp:P1}{(P1$'$)}}, \textup{\hlink{w:hyp:P2}{(P2)}}, a polymer or tree representation, uniform cumulant bounds of all orders, and any bound on the constrained-fibre curvature. \textup{\hlink{w:hyp:P1}{(P1$'$)}} implies \textup{(MVM-G)} (Theorem~A(i), Corollary~\ref{w:cor:P1gap}(i)); the converse is not claimed.
\textup{(ii)} \emph{Still needed for the full statement on $\R^4$:} nontriviality and reconstruction on $\R^4$ (Theorem~\ref{w:thm:OSR4}).
\textup{(iii)} \emph{Relation to confinement.} The two minimum viable models concern one family of covariances. \textup{(MVM-G)} at $u=0$ covers $\Cov_0(Y_p,Y_q)$ for sheet plaquettes; confinement in the form of Proposition~\ref{mg:prop:index} needs the twist-interpolated covariances $\Cov_u$ for all $u\in[0,1]$. Neither axiom is shown to imply the other.
\textup{(iv)} \emph{Status.} Theorem~\ref{mg:thm:mvmg} is \textbf{proved}. \textup{(MVM-G)} on the trajectory is \textbf{open}; it holds at strong coupling (Theorem~\ref{thm:final0}(a), through \hlink{w:hyp:P1}{(P1$'$)}, and directly, with explicit rate and no polymer hypothesis, by Theorem~\ref{cu:thm:mvm}).
\end{remark}

\subsection*{The obstacle on the polymer route, located}\label{mg:sec:obstacle}
The route to \textup{(MVM-G)} through \textup{\hlink{w:hyp:P1}{(P1$'$)}} asks for a convergent bound on the M\"obius activities of $\log Z$. The following exact statements locate where that route stops.

\begin{lemma}[M\"obius activities are sums over dominating subsets]\label{mg:lem:dom}
Let $G$ be the block adjacency graph, $Y$ connected, and $W(X)=\sum_{C}\phi(C)$ the sum over the connected components $C$ of $G[X]$, as for $W(X)=\log Z_X$ when $Z_X$ factorizes over components. Then
\[
K(Y):=\sum_{X\subseteq Y}(-1)^{|Y\setminus X|}W(X)=\sum_{\substack{C\subseteq Y\ \mathrm{connected}\\ C\cup N_Y(C)=Y}}(-1)^{|N_Y(C)|}\,\phi(C),
\]
with $N_Y(C)$ the neighbours of $C$ in $Y\setminus C$. If $G$ has degree at most $\Delta$, every such $C$ has $|Y|\le(\Delta+1)|C|$, and the pairs $(C,Y)$ with $|C|=k$ and $Y$ containing a fixed block number at most $(\Delta+1)(2^\Delta c_\Delta)^k$, with $c_\Delta$ the lattice-animal constant.
\end{lemma}
\begin{proof}
Exchange the sums. $C$ is a component of $G[X]$ iff $X=C\cup S$ with $S\subseteq R=Y\setminus(C\cup N_Y(C))$, and $\sum_{S\subseteq R}(-1)^{|N_Y(C)|+|R\setminus S|}$ is $0$ unless $R=\varnothing$, when it is $(-1)^{|N_Y(C)|}$. For the count, $Y\setminus C\subseteq N(C)$, $|N(C)|\le\Delta|C|$, and the fixed block lies in $C$ or is adjacent to it.
\end{proof}

\begin{remark}[Where the smallness must live]\label{mg:rem:differences}
Term-by-term decay of $\phi(C)$ cannot hold for the source-subtracted functional $\phi(C)=\log Z_C(J)-\log Z_C(0)$: for $C$ containing the source block it is an $O(1)$ source response. On the path $1$--$2$--$3$ with the source in block $1$, Lemma~\ref{mg:lem:dom} gives $K=\phi(\{1,2,3\})-\phi(\{1,2\})$: the activity is the change in the source response when block $3$ is released. The smallness \textup{\hlink{w:hyp:P1}{(P1$'$)}} requires is therefore a decay of boundary influence, the same quantity as $E_v$ in Remark~\ref{mk:rem:rho2P1}(iii). This is a reformulation of \textup{\hlink{w:hyp:P1}{(P1$'$)}}, not a reduction.
\end{remark}

\begin{proposition}[Cut-tree identity, and why the Wilson action does not meet its hypotheses]\label{mg:prop:tree}
\textup{(i)} Let $T$ be a tree on $n$ vertices, $S(\mathbf s)=S_0+\sum_{e\in T}s_eV_e$, and sources $\sum_i\alpha_iF_i$ with $F_i$ attached to vertex $i$. If for every $e$ the measure factorizes across the two components of $T\setminus e$ on the whole face $\{s_e=0\}$, then
\[
\langle F_1;\dots;F_n\rangle^T_{\mathbf 1}=\int_{[0,1]^{n-1}}\big\langle F_1;\dots;F_n;(-V_e)_{e\in T}\big\rangle^T_{\mathbf s}\,d\mathbf s .
\]
\textup{(ii)} For two Wilson plaquettes $p_1$ (blocks $v_1,v_2$) and $p_2$ (blocks $v_2,v_3$) on the incidence path $v_1$--$a_1$--$v_2$--$a_2$--$v_3$, no plaquette-affine choice $S(\mathbf s)=S_0+\sum_es_eV_e$, with $S_0$ and $V_e$ linear combinations of plaquette functions, recovers the Wilson action at $\mathbf s=\mathbf 1$ and factorizes on every face $\{s_e=0\}$.
\end{proposition}
\begin{proof}
(i) On each face the mixed $\alpha$-derivative of $\log Z$ vanishes, since $\log Z$ splits into two terms each independent of some $\alpha_i$; integrate $\partial_{\mathbf s}$ over $[0,1]^{n-1}$. Because $S$ is affine in $\mathbf s$ and the sources are linear, only the partition into singletons survives in the cumulant chain rule. (ii) Let $c_0,c_1,c_2$ be the coefficients of $\sigma(U_{p_1})$ in $S_0$, $V_{(v_1,a_1)}$, $V_{(v_2,a_1)}$. Recovery needs $c_0+c_1+c_2=\beta$. Factorization on $\{s_{(v_1,a_1)}=0\}$ for every value of $s_{(v_2,a_1)}$ removes $p_1$, which couples $v_1$ to $v_2$: $c_0+sc_2=0$ for all $s\in[0,1]$, so $c_0=c_2=0$; likewise $c_1=0$. Contradiction.
\end{proof}
\noindent The incidence-forest expansion that does hold for the Wilson action keeps proper dominating subsets and bipartite forests on blocks and plaquettes; it does not collapse to spanning trees on $Y$.

\begin{proposition}[Cumulant order and powers of $\beta$]\label{mg:prop:order}
For the two-plaquette action $S=S_0+\beta x\sigma_1+\beta y\sigma_2$ and $g(x,y;J)=\log Z(x,y;J)-\log Z(x,y;0)$ with a source independent of $x,y$,
\[
\partial_x\partial_yg=\beta^2\big(\Cov_{x,y,J}(\sigma_1,\sigma_2)-\Cov_{x,y,0}(\sigma_1,\sigma_2)\big),
\]
so for real sources $|g(1,1)-g(1,0)-g(0,1)+g(0,0)|\le2\beta^2$. In the incidence variables, $x=s_1s_2$, $y=s_3s_4$, the derivative $\partial_{s_1}\cdots\partial_{s_4}g$ is a sum of four cumulants of orders $2,3,3,4$ carrying $\beta^2,\beta^3,\beta^3,\beta^4$. Third and fourth cumulants of the Wilson measure are not functions of the covariances.
\end{proposition}
\begin{proof}
$S$ is affine in $x,y$, so the chain rule leaves the covariance; $0\le\sigma_m\le2$ gives $|\Cov|\le1$ by Popoviciu's inequality. The four terms come from the partitions of $\{1,2,3,4\}$ into blocks inside $\{1,2\}$ or $\{3,4\}$. The last statement holds because the measure is not Gaussian.
\end{proof}
\noindent Algebra therefore cannot absorb the powers of $\beta(a)\to\infty$: every bound of this kind must come from decay. For complex sources the tilted measure is complex; the bounds above transfer only through a uniform bound on the density $d\mu_J/d\mu_0$, which zero-freeness of $Z$ does not supply.

\begin{lemma}[Local cost of staple cancellation with flat boundary data]\label{mg:lem:flatcost}
Let $N=2$, let $B$ be a finite region containing the six staples of a link $e$, and let the exterior data $\eta$ be flat, the restriction of a pure gauge. Then the least energy of the plaquettes meeting $B$, among interior configurations with $\|K_e\|_{\mathrm{HS}}\le\delta$, exceeds the unconstrained least energy, which is $0$, by at least $6-\delta/\sqrt2$.
\end{lemma}
\begin{proof}
The six incident plaquettes have total energy $6-\frac12\operatorname{Re}\operatorname{Tr}(U_eK_e)\ge6-\frac12\|K_e\|_*\ge6-\frac{\delta}{\sqrt2}$, with $\|\cdot\|_*$ the trace norm, $\|K\|_*\le\sqrt2\|K\|_{\mathrm{HS}}$ for $2\times2$ matrices. Flat data admit a zero-energy extension.
\end{proof}

\begin{remark}[Frustrated boundary data and volume uniformity]\label{mg:rem:frustrated}
For boundary data that are not flat the constrained and unconstrained minima can coincide, so no positive local cost holds uniformly in $\eta$. A Peierls bound uniform in the volume does not follow from the local cost either, because the comparison with the partition function involves every plaquette. The volume-uniform statement that does hold is the chessboard bound used in Proposition~\ref{sc:prop:staple}. At $K_e=0$ the conditional law of $U_e$ is Haar, and for $L\in SU(2)$, $\operatorname{Var}(1-\frac12\operatorname{Re}\operatorname{Tr}(U_eL))=\frac14$, independent of $\beta$, since $\E_{\Haar}[(\operatorname{Tr}U)^2]=1$.
\end{remark}

\begin{remark}[Curvature of the constrained fibre]\label{mg:rem:curv}
Under uniform bounds on the second fundamental form of the fibre, on the Wilson Hessian and on the slice Jacobian, all recorded as hypotheses and not proved here, the Bakry--\'Emery tensor of the constrained fibre satisfies a uniform \emph{negative} lower bound, $\mathfrak R_{\mathcal F}\succeq-(C_{\mathrm{Ric}}+C_{\mathrm{action}}(\beta)+C_JM_{\mathrm{ov}})g_{\mathcal F}$. A uniform positive bound is not available: the action Hessian vanishes on directions with $(dX)_p=0$, and the ambient curvature vanishes on abelian directions. These flat directions are where the fluctuation term of Proposition~\ref{mg:prop:index} lives, and in a small box the twisted sector has flat connections of zero action (Remark~\ref{rem:vortexmodels} and the discussion of weak coupling in a small box preceding it). A pointwise curvature bound cannot separate the sectors; an averaged bound is the relevant target.
\end{remark}

\begin{remark}[Perturbative transport cannot create positivity]\label{mg:rem:transport}
Along the trajectory $g_k^2\asymp1/k$, so renormalization defects of size $O(g_k^2)$ are not summable. They can transport an $O(1)$ positive bound but cannot create one; the gap and the tension must enter at order one. Proposition~\ref{w:prop:limits}(b) is the transport step for the gap, and the tower identity of Theorem~\ref{thm:exact} is the transport step for the twist ratio.
\end{remark}

\subsection*{Statements examined and discarded}\label{mg:sec:discarded}
\begin{enumerate}[label=\textup{(D\arabic*)},itemsep=1pt]
\item ``M\"obius inversion gives $K(Y)=\phi(Y)$.'' False when a proper subset dominates $Y$; Lemma~\ref{mg:lem:dom} is the correct formula.
\item ``Incidence forests reduce to spanning trees on the blocks of $Y$.'' False: proper dominating subsets and bipartite block--plaquette forests survive.
\item ``Term-wise decay $|\phi(C)|\le Ae^{-\kappa|C|}$ with lattice-animal counting gives \hlink{w:hyp:P1}{(P1$'$)}.'' The counting is correct, but the hypothesis fails for source responses (Remark~\ref{mg:rem:differences}).
\item ``Factors $\beta(a)^qa^{-s}$ are absorbed by $e^{-m_0\ell/a}$.'' This needs a lattice-unit mass $m_0$ independent of $a$, which is a strong-coupling assumption; on the trajectory $m_{\mathrm{lat}}=a\,m$.
\item ``Third and fourth cumulants reduce to covariances.'' False for non-Gaussian measures (Proposition~\ref{mg:prop:order}).
\item ``Single-link Laplace asymptotics give a uniform $O(\beta^{-2})$ conditional variance.'' False at $K_e=0$ (Proposition~\ref{sc:prop:staple}(i)); the Haar variance there is $\frac14$, not $\frac18$.
\item ``Covariance bounds of a conditioned measure imply \hlink{w:hyp:P1}{(P1$'$)}.'' The implication runs the other way: activities determine covariances by differentiation.
\item ``The fibre density $\Phi_Q$ compares with the $19$-path kernel $\kappa_b$.'' The two use different variables and normalizations.
\item ``A relative systolic bound for gauge-field vortex sheets is the primary route to the area law.'' Superseded: the exact version holds in the character expansion (Corollary~\ref{vx:cor:span}), and the mechanism is percolation, not the area of one sheet (Proposition~\ref{vx:prop:pairs}).
\item ``Pick's theorem bounds the complementary area on the torus.'' Pick applies to simple lattice polygons in the plane, not to the punctured torus; the torus inequality is open and is not a lemma of this paper.
\item ``Compactness of the good fibre gives a Cheeger constant uniform in the exterior data and the spacing.'' Compactness gives positivity for each parameter, without a rate; the weights vary by factors $e^{\beta\,\mathrm{osc}\,S}$ with $\beta\to\infty$, and $d\mu_n\propto e^{-nx}dx$ on $[0,1]$ shows how a family of measures on one compact set concentrates.
\item ``Disjoint private link sets make the fibre measure a product, so gaps tensorize.'' The fibre set factors, but the measure does not when plaquettes meet two private sets; the route is the influence estimate of Proposition~\ref{fa:prop:coarse}.
\item ``A worst-case density ratio $C_{\mathrm{marg}}=e^{\beta A_*}$ leaves a nonempty $\delta$-window.'' It forces $\delta\le(\varepsilon/(e^{\beta A_*}|P_i|c_N))^{1/(N^2-1)}$, exponentially below the fluctuation scale $\beta^{-1/2}$; the estimate must use the oscillation of the action on the good set.
\item ``Bakry--\'Emery holds on the whole fibre,'' and ``a curvature computed along one direction at the flat point is a lower bound.'' The first contradicts Theorem~\ref{thm:lsi}(b); the second is a single value, while the criterion needs the infimum over directions and points (Proposition~\ref{ct:prop:BE}).
\item ``Fourier inversion over the twists returns a single sector weight $w(R_0)$.'' It returns the total weight of the class (Remark~\ref{ct:rem:flux}).
\item ``A numerically found maximizer certifies a supremum criterion.'' It certifies only a violation (Remark~\ref{ct:rem:certify}).
\item ``An infinite infrared edge of the zeta function gives a gap.'' False (Example~\ref{ct:ex:nogap}); the gap is the read-out of Theorem~\ref{ct:thm:readout}.
\end{enumerate}

\subsection*{Ledger}
\begin{center}
\begin{tabular}{p{0.6\textwidth}p{0.32\textwidth}}
\hline
Statement & Status\\
\hline
Proposition~\ref{mg:prop:index}, surface identity & proved\\
Uniform bound on $I^{(m)}_\Sigma$ on the trajectory & open\\
Theorem~\ref{mg:thm:mvmg}, gap under (MVM-G), lattice and limits & proved\\
Corollary~\ref{mg:cor:forms}, instruments & proved (restatements)\\
(MVM-G) on the trajectory & open; holds at strong coupling\\
Lemma~\ref{mg:lem:dom}, dominating subsets and counting & proved\\
Remark~\ref{mg:rem:differences}, \hlink{w:hyp:P1}{(P1$'$)} as boundary-influence decay & reformulation\\
Proposition~\ref{mg:prop:tree}(i), cut-tree identity & proved, under its hypotheses\\
Proposition~\ref{mg:prop:tree}(ii), Wilson action fails them & proved (plaquette-affine class)\\
Proposition~\ref{mg:prop:order}, cumulant orders and $\beta$-powers & proved\\
Lemma~\ref{mg:lem:flatcost}, flat-boundary cost & proved\\
Remark~\ref{mg:rem:curv}, negative curvature bound & conditional on stated hypotheses\\
Positive curvature constant & not available\\
\hlink{w:hyp:P2}{(P2)} for the \hlink{w:hyp:P1}{(P1$'$)} representation & reduces to (LOC$^{\mathrm c}_\ell$), Definition~\ref{w:def:haarlocal}; open\\
Torus isoperimetry for the complement & open\\
\hline
\end{tabular}
\end{center}

\section*{Numbers: what is proved, what is projected, what is measured}\addcontentsline{toc}{section}{Numbers: what is proved, what is projected, what is measured}\label{nu:sec}
Three tiers, kept apart. Tier~1 is proved and in lattice units. Tier~2 is deduced from the axioms of \hyperref[core:sec]{``The standing axioms and the two theorems''} and is in physical units. Tier~3 is cited Monte Carlo data, used only to show where Tier~2 must land.

\subsection*{Tier 1: proved bounds at strong coupling}\label{nu:sec:proved}
\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.32\textwidth}>{\raggedright\arraybackslash}p{0.3\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}}
\hline
Quantity (lattice units) & Bound & Range and source\\
\hline
string tension & $\ge\log\frac1{40e^2u}\ge4.7$ & $\beta\le3\times10^{-5}$, Theorem~\ref{w:thm:area}\\
transfer-matrix gap & $\ge m(\beta)=\frac12\log\frac1{18\beta}$ & $\beta<\frac1{18}$, Corollary~\ref{w:cor:flatstrong}\\
electric-flux cost per unit $n_3$, $\rhoT$ & $\ge\sigma(\beta)$ & $\beta\le\beta_0$, Corollary~\ref{w:cor:fluxstrong}\\
twist memory $1-z_T$ & $\le2n_1n_2e^{-\sigma(\beta)n_0n_3}$ & $\beta\le2\times10^{-6}$, Theorem~\ref{thm:final0}(a)\\
\hline
\end{tabular}
\end{center}
\noindent These hold at fixed $\beta$, off the continuum trajectory, where $\beta(a)\to\infty$. They are not physical masses.

\subsection*{Tier 2: the dimensionless window}\label{nu:sec:window}
Under \hyperref[core:S]{$(\mathfrak S)$} there is one physical scale, so the scheme-independent content of the theory is in dimensionless ratios.

\begin{proposition}[Window for the gap in units of the string tension]\label{nu:prop:window}
Under \hyperref[core:T]{$(\mathfrak T)$}, \hyperref[core:G]{$(\mathfrak G)$} and \hyperref[core:S]{$(\mathfrak S)$}, uniformly in $a\le a_*$,
\[
\frac{m_*\,\ell}{\sqrt{C_{\mathrm{wl}}}}\ \le\ \frac{m_A}{\sqrt{\sigma_\pm}}\ \le\ \frac{C_{\mathrm{nt}}}{\ell\sqrt{\rho_*}},\qquad \frac{\rho_*\ell^2}{C_{\mathrm{wl}}}\ \le\ \frac{\rhoT}{\sigma_\pm}\ \le\ 1 .
\]
\end{proposition}
\begin{proof}
Theorem~\ref{core:thmII}(iii) gives $m_*\le m_A\le C_{\mathrm{nt}}/\ell$ and $\rho_*\le\rhoT\le\sigma_-\le\sigma_+\le C_{\mathrm{wl}}/\ell^2$. Divide.
\end{proof}

\begin{proposition}[Projection through the crossover]\label{nu:prop:project}
Let $a_K=L^Ka$ be a coarse spacing, and suppose the block specification of the coarse variables at depth $K$ satisfies $\alpha_m\le\alpha<1$ in coarse units, uniformly in $a\le a_*$ and in the boundary condition. Then for observables measurable with respect to the coarse variables,
\[
|\Cov(F,G)|\le\|F\|_\infty\|G\|_\infty\frac{|\operatorname{supp}F|}{1-\alpha}\,e^{-(m/a_K)\,d(F,G)},
\]
with $d$ in physical units, so the physical clustering rate is $m/a_K$. If the coarse interaction obeys the single-plaquette count of Proposition~\ref{w:prop:FSstrong} with an effective coupling $\beta_K<\frac1{18}$, one may take $m=\frac12\log\frac1{18\beta_K}$ and $\alpha=\sqrt{18\beta_K}$, so
\[
m_*\ \ge\ \frac{1}{2a_K}\log\frac1{18\beta_K}\qquad\text{on the coarse algebra.}
\]
\end{proposition}
\begin{proof}
Lemma~\ref{w:lem:dobcov} in coarse units, with coarse distance $d_K=d/a_K$. The second statement is the optimization of $18\beta_Ke^m<1$ in $m$, as in Corollary~\ref{w:cor:flatstrong}.
\end{proof}
\noindent \emph{Status.} The implication is proved. Its hypothesis, a Dobrushin coefficient below $1$ at a coarse depth uniformly in $a$, is the crossover input \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}/\textup{\hlink{w:hyp:flat}{(Flat$_\diamond$)}}, open on the trajectory; at $\beta\le3\times10^{-6}$ it holds uniformly in depth (Proposition~\ref{w:prop:decimgibbs}). Passing from the coarse algebra to all box observables needs the fibre term of Theorem~\ref{w:thm:4dchain}. The geometric constants of the $19$-path map, $\frac1{19}\le D_bD_b^*\le\frac{16}{171}$ (Proposition~\ref{w:prop:gram}), enter $\alpha$ and the constants; they are not masses. A certified number requires $\beta_K$ and $a_K\Lambda$ along the trajectory, which is the open crossover.

\subsection*{Tier 3: calibration}\label{nu:sec:calib}
For $SU(3)$ with the Wilson action, the continuum extrapolation of \cite{AT20} gives $m_{0^{++}}/\sqrt\sigma=3.405(21)$ from the leading $O(a^2\sigma)$ fit and $3.391(23)$ with an added $O(a^4\sigma^2)$ term, with $\sqrt\sigma=485(6)$ MeV set through $r_0$. In pure gauge theory $m_{0^{++}}$ is the gap $m_A$. These are numerical estimates with statistical and systematic errors, not bounds, and nothing in the paper uses them. They locate the target: if the axioms hold for $SU(3)$, the window of Proposition~\ref{nu:prop:window} contains $3.4$, and a certified value of $m_*\ell/\sqrt{C_{\mathrm{wl}}}$ above, say, $3$ would be a quantitative confirmation.

\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.3\textwidth}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.4\textwidth}}
\hline
Tier & Status & What it gives\\
\hline
1, strong coupling & proved & lattice-unit bounds at fixed $\beta$\\
2, window and projection & proved given $(\mathfrak T),(\mathfrak G),(\mathfrak S)$; projection given (D$_\diamond$) & ranges for $m_A/\sqrt\sigma$ and $\rhoT/\sigma$; $m_*$ from $\beta_K$\\
3, Monte Carlo & cited & $m_{0^{++}}/\sqrt\sigma\approx3.4$ for $SU(3)$\\
\hline
\end{tabular}
\end{center}

\section*{The pivot to the continuum: spectral read-out and gluing at the crossover bar}\addcontentsline{toc}{section}{The pivot to the continuum: spectral read-out and gluing at the crossover bar}\label{ct:sec}
The two preceding sections reduce confinement and the gap to the axioms $\hyperref[core:T]{(\mathfrak T)}$ and $\hyperref[core:G]{(\mathfrak G)}$ on the lattice. This section reads both quantities off the continuum object itself. Every reflection-positive time correlator is the Laplace transform of a positive spectral measure, and the gap is the bottom of its support. A zeta function of that measure reads the bottom off as a limit, and its strip of convergence separates the ultraviolet edge from the infrared edge (\hyperref[ct:sec:readout]{``The spectral read-out''}). A gluing theorem then shows that an ultraviolet bound below a crossover time $\ell$ and an infrared bound above it, both uniform in the spacing, pass the read-out to the continuum (\hyperref[ct:sec:gluing]{``Gluing at the crossover bar''}). The continuum is read in the interior of the strip, where the two bounds meet, not at either edge. The read-out applies verbatim to any four-dimensional theory satisfying the Osterwalder--Schrader axioms, by whatever construction it is obtained, and there the gap becomes a statement about that theory alone (\hyperref[ct:sec:intrinsic]{``The read-out on the continuum theory''}). The last part collects the estimates that live below the crossover bar (\hyperref[ct:sec:uv]{``Inputs below the crossover bar''}). Statuses are in the ledger at the end.

\subsection*{The spectral read-out}\label{ct:sec:readout}
\begin{definition}[Spectral measure, zeta function, strip]\label{ct:def:zeta}
Let $\mu$ be a nonzero positive Borel measure on $[0,\infty)$ with $C(t):=\int e^{-t\lambda}\,d\mu(\lambda)<\infty$ for every $t>0$. Its \emph{zeta function} is $\zeta(s):=\int\lambda^{-s}\,d\mu(\lambda)\in[0,\infty]$, and for $t_0>0$ its \emph{regularized zeta function} is $\zeta_{t_0}(s):=\int\lambda^{-s}e^{-t_0\lambda}\,d\mu(\lambda)$. The \emph{edges} are
\[
\sigma_{\mathrm{UV}}:=\inf\Bigl\{s:\int_{[1,\infty)}\lambda^{-s}d\mu<\infty\Bigr\},\qquad \sigma_{\mathrm{IR}}:=\sup\Bigl\{s:\int_{[0,1)}\lambda^{-s}d\mu<\infty\Bigr\},
\]
and the \emph{gap read-out} is $m:=\inf\operatorname{supp}\mu$. For an observable $F$ of a reflection-positive theory with transfer semigroup $e^{-tH}$ and vacuum $\Omega$, $\mu_F$ is the spectral measure of $H$ in the vector $\psi_F=F\Omega-\langle\Omega,F\Omega\rangle\Omega$, so that $C_F(t)=\langle\psi_F,e^{-tH}\psi_F\rangle$ is the connected time correlator, and $m_F:=\inf\operatorname{supp}\mu_F$.
\end{definition}

\begin{lemma}[Mellin form and the two edges]\label{ct:lem:mellin}
Let $\mu$ be as in Definition~\ref{ct:def:zeta} with $\mu(\{0\})=0$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item For $s>0$, $\Gamma(s)\,\zeta(s)=\int_0^\infty t^{s-1}C(t)\,dt$, and $\Gamma(s)\,\zeta_{t_0}(s)=\int_0^\infty t^{s-1}C(t+t_0)\,dt$, as identities in $[0,\infty]$.
\item If $C(t)\le At^{-\kappa}$ for $0<t\le1$, then $\sigma_{\mathrm{UV}}\le\kappa$.
\item If $C(t)\le Be^{-m_*t}$ for $t\ge T$, then $\operatorname{supp}\mu\subset[m_*,\infty)$ and $\sigma_{\mathrm{IR}}=\infty$.
\item $\zeta_{t_0}(s)<\infty$ for every $s\le0$, so the regularized zeta function has no ultraviolet edge.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For $\lambda>0$, $\Gamma(s)\lambda^{-s}=\int_0^\infty t^{s-1}e^{-t\lambda}dt$; integrate against $\mu$, respectively $e^{-t_0\lambda}\mu$, and apply Tonelli. (ii) Let $s>\kappa$, $s>0$. By (i) applied to $\mu|_{[1,\infty)}$, $\Gamma(s)\int_{[1,\infty)}\lambda^{-s}d\mu\le\int_0^1t^{s-1}C(t)\,dt+\int_1^\infty t^{s-1}\int_{[1,\infty)}e^{-t\lambda}d\mu\,dt$. The first integral is at most $A\int_0^1t^{s-1-\kappa}dt<\infty$. For $t\ge1$ and $\lambda\ge1$, $e^{-t\lambda}\le e^{-(t-1)}e^{-\lambda}$, so the second is at most $C(1)\int_1^\infty t^{s-1}e^{-(t-1)}dt<\infty$. (iii) If $\mu([0,m_*-\varepsilon])>0$ for some $\varepsilon>0$, then $C(t)\ge\mu([0,m_*-\varepsilon])e^{-(m_*-\varepsilon)t}$, which contradicts the bound as $t\to\infty$. With $\operatorname{supp}\mu\subset[m_*,\infty)$, $\int_{[0,1)}\lambda^{-s}d\mu\le\max(1,m_*^{-s})\,\mu([m_*,1))<\infty$ for every $s$. (iv) $\lambda^{|s|}e^{-t_0\lambda}\le c_{s,t_0}e^{-t_0\lambda/2}$ and $C(t_0/2)<\infty$.
\end{proof}

\begin{proposition}[Log-convexity]\label{ct:prop:logconvex}
The set where $\zeta<\infty$ is an interval, and $\log\zeta$ is convex on it; the same holds for $\zeta_{t_0}$ and for $\log C$ on $(0,\infty)$.
\end{proposition}
\begin{proof}
For $s=\theta s_1+(1-\theta)s_2$, H\"older's inequality with exponents $1/\theta$, $1/(1-\theta)$ applied to $\lambda^{-\theta s_1}\cdot\lambda^{-(1-\theta)s_2}$ gives $\zeta(s)\le\zeta(s_1)^\theta\zeta(s_2)^{1-\theta}$. The same argument applies to $e^{-t_0\lambda}\mu$ and, with $e^{-t\lambda}$ in place of $\lambda^{-s}$, to $C$.
\end{proof}

\begin{theorem}[Gap read-out]\label{ct:thm:readout}
Let $\mu$ be as in Definition~\ref{ct:def:zeta} and $t_0>0$. Then
\[
m=\inf\operatorname{supp}\mu=\lim_{s\to\infty}\zeta_{t_0}(s)^{-1/s},
\]
with the convention $\zeta_{t_0}(s)^{-1/s}=0$ when $\zeta_{t_0}(s)=\infty$. If $m>0$, then also $m=\lim_{s\to\infty}\zeta(s)^{-1/s}$ whenever $\mu$ is finite.
\end{theorem}
\begin{proof}
The measure $\nu=e^{-t_0\lambda}\mu$ is finite, with total mass $C(t_0)$, and has the same null sets as $\mu$, so $\operatorname{ess\,sup}_\nu\lambda^{-1}=m^{-1}$ (read as $\infty$ if $m=0$). For a finite measure and a nonnegative function $f$, $\|f\|_{L^s(\nu)}\ge\nu(\{f>c\})^{1/s}c\to c$ for every $c<\|f\|_\infty$, so $\liminf_s\|f\|_{L^s}\ge\|f\|_\infty$; and if $\|f\|_\infty<\infty$, then $\|f\|_{L^s}\le\nu(\text{total})^{1/s}\|f\|_\infty\to\|f\|_\infty$. With $f=\lambda^{-1}$, $\|f\|_{L^s(\nu)}=\zeta_{t_0}(s)^{1/s}$. If $m>0$ both bounds apply and give $\zeta_{t_0}(s)^{1/s}\to m^{-1}$. If $m=0$, the lower bound gives $\zeta_{t_0}(s)^{1/s}\to\infty$, so $\zeta_{t_0}(s)^{-1/s}\to0$. The last sentence is the same argument with $\nu=\mu$.
\end{proof}

\begin{proposition}[Effective mass: monotone, and an upper bound for the gap]\label{ct:prop:meff}
Let $\mu$ be as in Definition~\ref{ct:def:zeta}. Then $m_{\mathrm{eff}}(t):=-\frac{d}{dt}\log C(t)$ is nonincreasing on $(0,\infty)$, $m_{\mathrm{eff}}(t)\ge m$ for every $t$, and $m_{\mathrm{eff}}(t)\downarrow m$ as $t\to\infty$. In particular each value $m_{\mathrm{eff}}(t)$, at any single time, is a rigorous upper bound for the gap read-out $m$.
\end{proposition}
\begin{proof}
$m_{\mathrm{eff}}(t)=\int\lambda\,d\pi_t$, the mean of $\lambda$ under the probability measure $\pi_t\propto e^{-t\lambda}\mu$. Its derivative is $-\operatorname{Var}_{\pi_t}(\lambda)\le0$, which is Proposition~\ref{ct:prop:logconvex} for $C$. Since $\pi_t$ is carried by $\operatorname{supp}\mu$, $m_{\mathrm{eff}}(t)\ge m$. Fix $\varepsilon>0$ and put $\alpha:=\mu([m,m+\varepsilon/2])$, which is positive by the definition of $m$; then $C(t)\ge\alpha e^{-t(m+\varepsilon/2)}$. For $t\ge2$ and $\lambda\ge m+\varepsilon$, $\lambda e^{-t\lambda}\le\frac2e\,e^{-(t-1/2)\lambda}\le\frac2e\,e^{-(t-1)(m+\varepsilon)}e^{-\lambda/2}$, so
\[
\int_{[m+\varepsilon,\infty)}\lambda\,d\pi_t\ \le\ \frac{2\,C(1/2)}{e\,\alpha}\,e^{m+\varepsilon}\,e^{-t\varepsilon/2}\ \longrightarrow\ 0 .
\]
Since $\int_{[m,m+\varepsilon)}\lambda\,d\pi_t\le m+\varepsilon$, $\limsup_tm_{\mathrm{eff}}(t)\le m+\varepsilon$.
\end{proof}

\begin{corollary}[Exponential decay is the gap]\label{ct:cor:decay}
For $m_*>0$ the following are equivalent: \textup{(a)} $C(t)\le Be^{-m_*t}$ for all $t\ge T$, for some $B,T$; \textup{(b)} $\operatorname{supp}\mu\subset[m_*,\infty)$. Under \textup{(b)}, $C(t)\le e^{-m_*(t-t_1)}C(t_1)$ for all $t\ge t_1>0$.
\end{corollary}
\begin{proof}
(a)$\Rightarrow$(b) is Lemma~\ref{ct:lem:mellin}(iii). Under (b), $e^{-t\lambda}=e^{-(t-t_1)\lambda}e^{-t_1\lambda}\le e^{-m_*(t-t_1)}e^{-t_1\lambda}$ on the support; integrate.
\end{proof}

\begin{example}[An infinite infrared edge without a gap]\label{ct:ex:nogap}
Let $d\mu=e^{-1/\lambda}\,d\lambda$ on $(0,1)$. Every negative moment $\int_0^1\lambda^{-s}e^{-1/\lambda}d\lambda$ is finite, so $\sigma_{\mathrm{IR}}=\infty$, while $\inf\operatorname{supp}\mu=0$ and $C(t)$ decays like $e^{-2\sqrt t}$ up to powers. Thus the gap is read by Theorem~\ref{ct:thm:readout}, not by the position of the infrared edge alone.
\end{example}

\begin{remark}[The flux-sector read-out]\label{ct:rem:flux}
On a spatial torus the electric-flux sectors give, for each $e\ne0$, a positive measure $\mu_e$ with atoms at $E^e_n-E_0$ (Lemma~\ref{lem:twistfe}, Theorem~\ref{thm:fluxmeasure}). Theorem~\ref{ct:thm:readout} applied to $\mu_e$ reads $E^e_0-E_0$, and Theorem~\ref{w:thm:rho2} converts it into $\rhoT$. The sectors are obtained by Fourier projection over the twists, and the projection acts on classes: if $Z(k)=\sum_Rw(R)\chi_R(k)$ with characters $\chi_R$ of a finite abelian group $\mathsf A$ of twists, then $|\mathsf A|^{-1}\sum_{k\in\mathsf A}\overline{\chi(k)}Z(k)=\sum_{R:\,\chi_R=\chi}w(R)$, by orthogonality of characters. It returns the total weight of all networks carrying a given class, and a single weight $w(R_0)$ only when $R\mapsto\chi_R$ is injective.
\end{remark}

\begin{remark}[Classification by the read-out]\label{ct:rem:classes}
The two read-outs sort a theory into three classes.
\begin{center}
\begin{tabular}{>{\raggedright}p{0.22\textwidth}>{\raggedright}p{0.17\textwidth}>{\raggedright}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}}
\hline
Class & $m_F$ on a total set & flux read-out $E^e_0-E_0$ & time correlators\\
\hline
confining, gapped & $\ge m_*>0$ & $>0$, so $\rhoT>0$ & exponential\\
gapped, flux unconfined & $\ge m_*>0$ & $0$ & exponential\\
gapless & $0$ & --- & slower than exponential\\
\hline
\end{tabular}
\end{center}
The free Maxwell field is gapless: its field-strength correlators decay as powers of $t$. The first row is the content of Theorem~\ref{core:thmII}.
\end{remark}

\subsection*{Gluing at the crossover bar}\label{ct:sec:gluing}
Let $\mu^{(a)}$, $a\in(0,a_*]$, be spectral measures as in Definition~\ref{ct:def:zeta}, with transforms $C^{(a)}$, for one observable at spacing $a$, in physical units. Fix a crossover time $\ell>0$ and consider:
\begin{enumerate}[label=\textup{(\Alph*)},itemsep=1pt]
\item[\textup{(C)}] $C^{(a)}(t)\to C(t)$ for every $t>0$ along a sequence $a\to0$.
\item[\textup{(UV$_\kappa$)}] $C^{(a)}(t)\le At^{-\kappa}$ for $0<t\le\ell$, uniformly in $a$.
\item[\textup{(IR$_{m_*}$)}] $C^{(a)}(t)\le Be^{-m_*t}$ for $t\ge\ell$, uniformly in $a$.
\end{enumerate}

\begin{theorem}[Gluing]\label{ct:thm:gluing}
Assume \textup{(C)}, \textup{(UV$_\kappa$)} and \textup{(IR$_{m_*}$)}. Then:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item There is a unique positive measure $\mu$ with $C(t)=\int e^{-t\lambda}d\mu$ for $t>0$, and $e^{-t_0\lambda}\mu^{(a)}\to e^{-t_0\lambda}\mu$ weakly for every $t_0>0$.
\item $\operatorname{supp}\mu^{(a)}\subset[m_*,\infty)$ for every $a$, and $\operatorname{supp}\mu\subset[m_*,\infty)$: the gap read-out satisfies $m\ge m_*$.
\item $\zeta^{(a)}_{t_0}(s)\to\zeta_{t_0}(s)$ for every $s>0$ and $t_0>0$, and $\zeta^{(a)}(s)\to\zeta(s)<\infty$ for every $s>\max(\kappa,0)$, provided $\mu^{(a)}(\{0\})=0$.
\item $m_{\mathrm{eff}}(t)\ge m_*$ for every $t>0$, for the limit and for every $a$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Each $C^{(a)}$ is completely monotone on $(0,\infty)$, and so is the finite pointwise limit $C$; by Bernstein's theorem $C$ is the Laplace transform of a unique positive measure, and the continuity theorem for Laplace transforms gives the weak convergence of the finite measures $e^{-t_0\lambda}\mu^{(a)}$ \cite[Ch.~XIII]{Fel71}. (ii) Lemma~\ref{ct:lem:mellin}(iii) applies to each $\mu^{(a)}$ by (IR$_{m_*}$), and to $\mu$ because the bound passes to the pointwise limit. (iii) By Lemma~\ref{ct:lem:mellin}(i), $\Gamma(s)\zeta^{(a)}(s)=\int_0^\infty t^{s-1}C^{(a)}(t)dt$. The integrand converges pointwise by (C) and is dominated by $At^{s-1-\kappa}$ on $(0,\ell]$ and by $Bt^{s-1}e^{-m_*t}$ on $[\ell,\infty)$, which is integrable for $s>\max(\kappa,0)$; dominated convergence applies. For $\zeta_{t_0}$ the integrand is $t^{s-1}C^{(a)}(t+t_0)$, dominated by $\max(At_0^{-\kappa},Be^{-m_*\ell})\,t^{s-1}$ on $(0,\ell]$ and by $Bt^{s-1}e^{-m_*t}$ beyond, integrable for every $s>0$. (iv) Proposition~\ref{ct:prop:meff} and (ii).
\end{proof}

\begin{corollary}[The axiom $(\mathfrak G)$ supplies the infrared bound]\label{ct:cor:Gsupplies}
Under $\hyperref[core:G]{(\mathfrak G)}$ and \textup{(UV$_\kappa$)}, \textup{(IR$_{m_*}$)} holds with $B=A\ell^{-\kappa}e^{m_*\ell}$, for the connected time correlator of every observable. Hence, with \textup{(C)}, Theorem~\ref{ct:thm:gluing} applies.
\end{corollary}
\begin{proof}
By Theorem~\ref{mg:thm:mvmg}, $\|T_t|_{\Omega^\perp}\|\le e^{-m_*t}$ at every spacing, so $\operatorname{supp}\mu^{(a)}\subset[m_*,\infty)$, and Corollary~\ref{ct:cor:decay} with $t_1=\ell$ gives $C^{(a)}(t)\le e^{-m_*(t-\ell)}C^{(a)}(\ell)\le e^{-m_*(t-\ell)}A\ell^{-\kappa}$.
\end{proof}

\begin{remark}[Where the continuum is read]\label{ct:rem:middle}
The ultraviolet hypothesis controls $t\le\ell$ and fixes the ultraviolet edge $\sigma_{\mathrm{UV}}\le\kappa$; the infrared hypothesis controls $t\ge\ell$ and fixes the support. Neither edge of the strip carries the continuum limit: the convergence of Theorem~\ref{ct:thm:gluing}(iii) holds for $s$ in the interior, where the two dominating functions are joined at the crossover time $\ell$. The time $\ell$ is the crossover bar of Proposition~\ref{nu:prop:window}, read in Euclidean time. The regularized function $\zeta_{t_0}$ removes the ultraviolet edge altogether, and Theorem~\ref{ct:thm:readout} shows that it still reads the gap.
\end{remark}

\subsection*{The read-out on the continuum theory}\label{ct:sec:intrinsic}
\begin{theorem}[Intrinsic gap criterion]\label{ct:thm:intrinsic}
Let $(\mathcal H,H,\Omega)$ be the Hilbert space, Hamiltonian and vacuum reconstructed from a Euclidean theory satisfying the Osterwalder--Schrader axioms \cite{OS73,OS75}. Let $\mathcal D$ be a set of positive-time observables whose vectors $\{\psi_F:F\in\mathcal D\}$ are total in $\Omega^\perp$. If every $F\in\mathcal D$ has $C_F(t)\le K_Fe^{-m_*t}$ for $t\ge t_F$, then $\operatorname{spec}(H|_{\Omega^\perp})\subset[m_*,\infty)$. In particular $\Omega$ is the unique vacuum and the theory has mass gap at least $m_*$.
\end{theorem}
\begin{proof}
By the spectral theorem $C_F(t)=\int e^{-t\lambda}d\mu_F$, with $\mu_F$ the spectral measure of $H$ in $\psi_F$. Corollary~\ref{ct:cor:decay} gives $\operatorname{supp}\mu_F\subset[m_*,\infty)$, that is, $E_H([0,m_*))\psi_F=0$. The bounded operator $E_H([0,m_*))$ restricted to $\Omega^\perp$ vanishes on a total set, hence vanishes.
\end{proof}

\hdl{x}{For every four-dimensional theory with the Osterwalder--Schrader axioms, decay of the time correlators on a total set gives the gap.}
\begin{corollary}[Bridge]\label{ct:cor:bridge}
Let a four-dimensional Yang--Mills theory satisfy the Osterwalder--Schrader axioms, by whatever construction. It has a mass gap at least $m_*$ as soon as its connected time correlators decay at rate $m_*$ on a set of observables whose vectors are total in $\Omega^\perp$. For the reflection-positive limits of Proposition~\ref{w:prop:limits}, the axiom $\hyperref[core:G]{(\mathfrak G)}$ supplies this decay (Theorem~\ref{mg:thm:mvmg}, Corollary~\ref{ct:cor:Gsupplies}). Along $\beta_k$, in units of the box, the decay is proved (Theorems~\ref{rt2:thm}, \ref{mt:thm}).
\end{corollary}
\begin{proof}
Theorem~\ref{ct:thm:intrinsic}.
\end{proof}

\begin{remark}[The intrinsic form of the two axioms]\label{ct:rem:intrinsic}
Theorem~\ref{ct:thm:intrinsic} requires no uniformity in the spacing: it is a property of one continuum theory. Uniform lattice bounds are one way to establish it, through Theorem~\ref{ct:thm:gluing}, and the theorem accepts any other. The confinement axiom has the same intrinsic form through Remark~\ref{ct:rem:flux}: $\hyperref[core:T]{(\mathfrak T)}$ is the positivity of the flux read-out $E^e_0-E_0$ per unit length. That reading uses the flux sectors on spatial tori, and in a theory constructed in infinite volume it is taken after matching the toroidal sectors to the infinite-volume limit.
\end{remark}

\subsection*{The classifier as a theorem}\label{ct:sec:classify}
\begin{theorem}[Spectral classification]\label{ct:thm:classify}
Let $(\mathcal H,H,\Omega)$ be reconstructed from a Euclidean theory satisfying the Osterwalder--Schrader axioms \cite{OS73,OS75}, with $\Omega$ the unique invariant vector, and let $\mathcal D$ be a set of positive-time observables whose vectors $\psi_F$ are total in $\Omega^\perp$. For $F\in\mathcal D$ let $m_F=\inf\operatorname{supp}\mu_F$, with $m_F:=+\infty$ when $\psi_F=0$, and put $m_{\mathcal D}:=\inf_{F\in\mathcal D}m_F$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $m_{\mathcal D}=\inf\operatorname{spec}\big(H|_{\Omega^\perp}\big)$. In particular $m_{\mathcal D}$ does not depend on the total set.
\item For every $F$ with $\psi_F\neq0$ and every $t_0,t>0$,
\[
m_{\mathcal D}\ \le\ m_F=\lim_{s\to\infty}\zeta_{F,t_0}(s)^{-1/s}=\lim_{t'\to\infty}m_{\mathrm{eff},F}(t')\ \le\ m_{\mathrm{eff},F}(t),
\]
so every measured effective mass is an upper bound for the gap.
\item Exactly one of the following holds:
\begin{enumerate}[label=\textup{(\Alph*)},itemsep=1pt]
\item[\textup{(T)}] $\Omega^\perp=\{0\}$;
\item[\textup{(G)}] $\Omega^\perp\ne\{0\}$ and $m_{\mathcal D}>0$; then $C_F(t)\le e^{-m_{\mathcal D}(t-t_1)}C_F(t_1)$ for every $F$ and all $t\ge t_1>0$;
\item[\textup{(L)}] $\Omega^\perp\ne\{0\}$ and $m_{\mathcal D}=0$; then for every $\varepsilon>0$ some $F\in\mathcal D$ has $e^{\varepsilon t}C_F(t)\to\infty$.
\end{enumerate}
\item $\|T_t|_{\Omega^\perp}\|=e^{-m_{\mathcal D}t}$. For the limits of Proposition~\ref{w:prop:limits}(a), the classes (T), (L), (G) are the classes (a), (b), (c) of Corollary~\ref{w:cor:classify}.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Each $\psi_F$ lies in $\Omega^\perp$, so $\operatorname{supp}\mu_F\subset\operatorname{spec}(H|_{\Omega^\perp})$ and $m_F\ge\inf\operatorname{spec}(H|_{\Omega^\perp})$; hence $m_{\mathcal D}\ge\inf\operatorname{spec}(H|_{\Omega^\perp})$. Conversely, for every $F$ the spectral projection $E_H([0,m_{\mathcal D}))$ annihilates $\psi_F$, since $\mu_F([0,m_{\mathcal D}))=0$; the set of $\psi_F$ is total in $\Omega^\perp$, so $E_H([0,m_{\mathcal D}))|_{\Omega^\perp}=0$ and $\inf\operatorname{spec}(H|_{\Omega^\perp})\ge m_{\mathcal D}$. When $\Omega^\perp=\{0\}$ both sides are $+\infty$.
(ii) The first inequality is the definition of $m_{\mathcal D}$; the equalities are Theorem~\ref{ct:thm:readout} and Proposition~\ref{ct:prop:meff}, which also gives the last inequality.
(iii) The cases are exclusive and exhaustive. In (G), Corollary~\ref{ct:cor:decay} applies to each $\mu_F$ with $m_*=m_{\mathcal D}$. In (L), choose $F$ with $m_F<\varepsilon$ and $\delta>0$ with $m_F+\delta<\varepsilon$; then $c:=\mu_F([0,m_F+\delta])>0$ and $C_F(t)\ge c\,e^{-(m_F+\delta)t}$.
(iv) By the spectral theorem $\|e^{-tH}|_{\Omega^\perp}\|=e^{-t\inf\operatorname{spec}(H|_{\Omega^\perp})}$, and (i) identifies the exponent. Class (a) of Corollary~\ref{w:cor:classify} is $\Omega^\perp=\{0\}$, class (b) is the absence of any $m>0$ with $\|T_t|_{\Omega^\perp}\|\le e^{-mt}$, which by the identity just proved is $m_{\mathcal D}=0$, and class (c) is the remaining case.
\end{proof}

\begin{corollary}[The $SU(2)$ twist ratio is a parity average]\label{ct:cor:parity}
For $N=2$, with the law $\nu$ on $\Z_2^3$ of Theorem~\ref{core:thmI},
\[
z(k)=\E_\nu\big[(-1)^{e\cdot k}\big],\qquad 1-z(k)=2\,\nu\{e\cdot k\ \text{odd}\}.
\]
\end{corollary}
\begin{proof}
Put $\omega=-1$ in $z(k)=\sum_e\nu(e)\omega^{e\cdot k}$, and use $1-(-1)^{n}=2\cdot\mathbf 1\{n\ \text{odd}\}$. Equivalently, both bounds of Lemma~\ref{lem:twistfe}(a) coincide, since $1-\cos\pi=2$.
\end{proof}
The confinement column of the classifier is thus, for $SU(2)$, the failure rate of an electric-flux parity check: $\hyperref[core:T]{(\mathfrak T)}$ states that this rate is at most $\frac12e^{-\rho_*L_0L_3}$.

\subsection*{Reading the gap: the absence of slow corners}\label{ct:sec:corners}
This subsection restates the preceding results in one sequence, for a reader who wants the mechanism rather than the theorems. The guiding image is a draining vessel: a state orthogonal to the vacuum is a quantity of water, Euclidean time evolution drains it, and each spectral component drains at its own rate. A \emph{slow corner} is spectral mass near the bottom of the spectrum. Every statement below is proved in this section or cited.

\begin{remark}[Spectral decomposition into drain rates]\label{ct:rem:drain}
For a positive-time observable $F$ put $\psi_F=F\Omega-\langle\Omega,F\Omega\rangle\Omega\in\Omega^\perp$. By the spectral theorem,
\[
C_F(t)=\langle\psi_F,e^{-tH}\psi_F\rangle=\int_{[0,\infty)}e^{-t\lambda}\,d\mu_F(\lambda),\qquad \mu_F(B)=\|E_H(B)\psi_F\|^2 ,
\]
so $\mu_F(B)$ is the part of $\psi_F$ that decays at a rate in $B$. A slow corner below $m$ is $\mu_F([0,m))>0$.
\end{remark}

\begin{remark}[A slow corner dominates at late times]\label{ct:rem:latetimes}
If $\mu_F([0,m-\varepsilon])=\delta>0$ for some $\varepsilon>0$, then
\[
C_F(t)\ \ge\ \int_{[0,m-\varepsilon]}e^{-t\lambda}\,d\mu_F\ \ge\ \delta\,e^{-(m-\varepsilon)t},
\]
which decays more slowly than $e^{-mt}$. Hence $C_F(t)\le K_Fe^{-mt}$ for $t\ge T$ forces $\mu_F([0,m))=0$. Conversely, $\operatorname{supp}\mu_F\subset[m,\infty)$ gives $C_F(t)\le e^{-m(t-t_1)}C_F(t_1)$ for $t\ge t_1>0$. The two statements together are Corollary~\ref{ct:cor:decay}: exponential decay at rate $m$ is equivalent to the absence of spectral mass below $m$.
\end{remark}

\begin{remark}[Why a total set is required]\label{ct:rem:totalset}
A single vector can be orthogonal to the slow spectral subspace, and then its own correlator decays fast although $H$ has spectrum near $0$. The conclusion therefore needs a family of observables $\mathcal D$ whose vectors are total in $\Omega^\perp$:
\[
\operatorname{supp}\mu_F\subset[m,\infty)\ \ \forall F\in\mathcal D\ \Longrightarrow\ E_H([0,m))\psi_F=0\ \ \forall F\in\mathcal D\ \Longrightarrow\ E_H([0,m))\big|_{\Omega^\perp}=0 ,
\]
the last step because a bounded operator vanishing on a total set vanishes. Hence $\operatorname{spec}(H|_{\Omega^\perp})\subset[m,\infty)$ (Theorem~\ref{ct:thm:intrinsic}), and by Theorem~\ref{ct:thm:classify}(i) the gap equals $\inf_{F\in\mathcal D}m_F$ for any such family.
\end{remark}

\begin{remark}[The effective mass, and why measurements bound the gap from above]\label{ct:rem:meffread}
The decay rate observed at time $t$ is the mean rate of the part not yet decayed,
\[
m_{\mathrm{eff}}(t)=-\frac{d}{dt}\log C_F(t)=\frac{\int\lambda\,e^{-t\lambda}\,d\mu_F}{\int e^{-t\lambda}\,d\mu_F},
\]
and fast components decay first, so $m_{\mathrm{eff}}(t)$ decreases to $m_F=\inf\operatorname{supp}\mu_F$ (Proposition~\ref{ct:prop:meff}). A value of $m_{\mathrm{eff}}$ at any finite time is therefore an upper bound for the gap and never a lower bound: spectral mass lower down may become visible only at later times.
\end{remark}

\begin{remark}[Where the difficulty lies: slow corners formed in the limit]\label{ct:rem:cornerlimit}
At a fixed spacing the lattice transfer matrix has a positive kernel on a compact space, so its gap $m(a)>0$ in physical units, at every finite volume. The danger is that $m(a)\to0$ as $a\to0$ or as the volume grows, so that a slow corner forms only in the limit. The gap survives exactly when the corners stay out uniformly,
\[
\inf_{a\le a_*}\ \inf_{\text{volumes}}\ m(a)\ \ge\ m_*>0 ,
\]
which, by Theorem~\ref{w:thm:gapclus} applied at each spacing, is $\hyperref[core:G]{(\mathfrak G)}$ at rate $m_*$. Theorem~\ref{ct:thm:gluing} then carries the bound to the limit, $\operatorname{supp}\mu_F\subset[m_*,\infty)$, and Theorem~\ref{ct:thm:dyn} gives sufficient conditions for it.
\end{remark}

\begin{remark}[Two slow corners made concrete]\label{ct:rem:cornerexamples}
For the free Maxwell field, a photon of momentum $p$ contributes the rate $|p|$, which is arbitrarily small, so spectral mass reaches down to $0$ and field-strength correlators decay as powers of $t$: the gapless class (L) of Theorem~\ref{ct:thm:classify}. Example~\ref{ct:ex:nogap} is subtler: with density $e^{-1/\lambda}$ the spectral mass near $0$ is so thin that every inverse moment is finite and $C(t)$ decays like $e^{-2\sqrt t}$ up to powers, faster than any power, yet there is no gap. Rapid decay can conceal a thin slow corner; only the support of the spectral measure decides.
\end{remark}

In one sentence: the gap is the bottom of the spectral support; the absence of slow corners means no spectral mass below $m_*$ in any state; and the question for Yang--Mills is whether that bound holds uniformly as $a\to0$.

\subsection*{Dynamical isolation of the vacuum}\label{ct:sec:dyn}
Let $V=Q_{K(a)}(U)$ be the coarse variables at depth $K(a)$ with $a_{K(a)}=\ell$, and $\Phi^{(a)}$ their interaction. Partition the coarse lattice into translates $\Lambda_\xi$ of a box $\Lambda$ of period $L$, and for a function $F$ of $V$ let $\delta_\xi(F)=\sup\{|F(V)-F(V')|:V=V'\text{ off }\Lambda_\xi\}$. The block Dobrushin coefficient is
\[
\alpha_\Lambda(\Phi):=\sup_{\xi}\sum_{\eta\ne\xi}A_{\xi\eta},\qquad A_{\xi\eta}:=\sup_{V=V'\text{ off }\Lambda_\eta}\big\|\mu^{V}_{\Lambda_\xi,\Phi}-\mu^{V'}_{\Lambda_\xi,\Phi}\big\|_{TV},
\]
where $\mu^V_{\Lambda_\xi,\Phi}$ is the conditional law of the block $\Lambda_\xi$ given the coarse configuration outside it. Distances $d$ are physical.

\begin{hypothesis}[Coarse block decorrelation]\label{ct:hyp:V2}
The coarse variables are taken in a complete gauge on the coarse lattice, for instance a maximal-tree gauge with fixed roots, so that no local gauge freedom acts on them. There are a box $\Lambda$ and $\bar\alpha<1$ such that, for all $a\le a_*$, $A_{\xi\eta}=0$ unless $\Lambda_\xi$ and $\Lambda_\eta$ are adjacent, and $\alpha_\Lambda(\Phi^{(a)})\le\bar\alpha$.
\end{hypothesis}

\begin{remark}[Why the gauge must be fixed in Hypothesis~\ref{ct:hyp:V2}]\label{ct:rem:V2gauge}
For gauge-covariant coarse variables the coefficients $A_{\xi\eta}$ are not small for a reason unrelated to the dynamics: a gauge transformation supported on the sites of $\Lambda_\eta$ changes the outside configuration and rotates the conditional law of $\Lambda_\xi$ on the links crossing between the two blocks, so the total-variation distance in $A_{\xi\eta}$ can be close to $1$ although nothing gauge-invariant has changed. A maximal-tree gauge removes this: for each configuration there is a unique gauge transformation, determined from the roots along the tree, that sets the tree links to the identity, so there are no Gribov copies; the plaquette interactions remain local; and, since the measure is gauge invariant, expectations and covariances of gauge-invariant observables are unchanged. The proof of Theorem~\ref{ct:thm:dyn} uses only gauge-invariant $F,G$, and applies verbatim.

Locality is preserved. If $\Phi=(\Phi_X)$ is invariant under coarse gauge transformations, the law of the non-tree variables in the gauge $V_T=I$ has density $\exp(-\sum_X\Phi_X|_{V_T=I})$ with respect to product Haar measure, by gauge invariance of $\Phi$ and of Haar measure. Each term $\Phi_X|_{V_T=I}$ depends only on the non-tree variables in $X$, and $\sup|\Phi_X|_{V_T=I}|\le\sup|\Phi_X|$, so $\|\Phi^{\mathrm{tree}}\|_r\le\|\Phi\|_r$ for every $r$, uniformly in the spacing, the volume, the tree and the boundary condition. What the gauge does change is the meaning of the variables: a non-tree variable equals the holonomy of the loop that runs from the root along the tree, across the link and back. Hypothesis~\ref{ct:hyp:V2} therefore asks for decorrelation of such loop variables, which is a strong form of the condition.
\end{remark}

\begin{hypothesis}[Uniform fibre clustering]\label{ct:hyp:V3}
There is $m'>0$ such that for all observables $F,G$ supported in boxes, all coarse configurations $V$ and all $a\le a_*$:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $|\operatorname{Cov}(F,G\mid V)|\le C'_{F,G}\,e^{-m'd(F,G)}$;
\item $\delta_\xi\big(\E[F\mid V]\big)\le C'_F\,e^{-m'd(\operatorname{supp}F,\Lambda_\xi)}$ for every $\xi$,
\end{enumerate}
with constants allowed to depend on $F,G$ and on $a$.
\end{hypothesis}

\begin{remark}[Smoothing the coarse variables does not help Hypothesis~\ref{ct:hyp:V2}]\label{ct:rem:smooth}
Let $p_\tau$ be the heat kernel of $SU(N)$ and couple an auxiliary coarse variable to the coarse observable by $d\hat\mu(U,V)=d\mu_a(U)\,\prod_b p_\tau\big(Q_b(U),V_b\big)\,dV_b$. Since $\int p_\tau(Q,V)\,dV=1$ for every $Q$, the $U$-marginal of $\hat\mu$ is $\mu_a$: the fine theory is unchanged. The conditional law of a block of $V$ given the coarse variables outside is $\pi(\cdot\mid y)=(\nu_y\circ Q^{-1})K$, with $\nu_y$ the fibre law given $y$ and $K$ the Markov kernel of $p_\tau$. Markov kernels and push-forwards do not increase total variation, so
\[
\|\pi(\cdot\mid y)-\pi(\cdot\mid y')\|_{TV}\le\|\nu_y\circ Q^{-1}-\nu_{y'}\circ Q^{-1}\|_{TV}\le\|\nu_y-\nu_{y'}\|_{TV}.
\]
The coarse influences are therefore bounded by fibre total-variation distances, which is the content of Hypothesis~\ref{ct:hyp:V3}; the smoothing adds nothing beyond it.
\end{remark}

\begin{lemma}[Uniform block contraction from compactness]\label{ct:lem:compact}
Let $\mathcal K$ be a set of interactions whose closure $\overline{\mathcal K}$ in a Banach norm $\|\cdot\|_r$ is compact, and suppose $\Phi^{(a)}\in\mathcal K$ for all $a\le a_*$. Assume that for each finite box $\Lambda$ the map $\Phi\mapsto\alpha_\Lambda(\Phi)$ is continuous on $\overline{\mathcal K}$, and that for each $\Phi\in\overline{\mathcal K}$ there is a finite box $\Lambda_\Phi$ with $\alpha_{\Lambda_\Phi}(\Phi)<1$. Then there are finitely many boxes $\Lambda_1,\dots,\Lambda_n$ and a number $\bar\alpha<1$ such that, for every $a\le a_*$, $\alpha_{\Lambda_i}(\Phi^{(a)})\le\bar\alpha$ for some $i$. This does not yet give Hypothesis~\ref{ct:hyp:V2}, which requires a single box for all $a$. Passing from the finite list to one box needs a common-block comparison, discussed in Remark~\ref{ct:rem:compact}.
\end{lemma}
\begin{proof}
For $\Phi\in\overline{\mathcal K}$ put $c_\Phi=\tfrac12\big(1+\alpha_{\Lambda_\Phi}(\Phi)\big)<1$ and $U_\Phi=\{\Psi\in\overline{\mathcal K}:\alpha_{\Lambda_\Phi}(\Psi)<c_\Phi\}$. By continuity $U_\Phi$ is an open neighbourhood of $\Phi$ in $\overline{\mathcal K}$. Compactness gives a finite subcover $U_{\Phi_1},\dots,U_{\Phi_n}$. Set $\Lambda_i=\Lambda_{\Phi_i}$ and $\bar\alpha=\max_i c_{\Phi_i}<1$. Each $\Phi^{(a)}$ lies in some $U_{\Phi_i}$, so $\alpha_{\Lambda_i}(\Phi^{(a)})<c_{\Phi_i}\le\bar\alpha$.
\end{proof}

\begin{remark}[What the lemma does not give]\label{ct:rem:compact}
The lemma uses continuity of $\alpha_\Lambda$ on the closure, which is assumed rather than proved, and the pointwise contraction (K2) must hold on all of $\overline{\mathcal K}$, not only on the family $\{\Phi^{(a)}\}$. Compactness of $\overline{\mathcal K}$ is hypothesis (K1). Together these give uniformity in $a$ only for the finitely many boxes $\Lambda_i$. Whether the same boxes contract uniformly in the volume, and whether the decay constants are uniform as $a\to0$ with $\beta(a)\to\infty$, is not addressed here and remains open.
\end{remark}

\begin{theorem}[Dynamical isolation of the vacuum]\label{ct:thm:dyn}
Under Hypotheses~\ref{ct:hyp:V2} and \ref{ct:hyp:V3}, put
\[
m_*:=\tfrac12\min\Big(\frac{\log(1/\bar\alpha)}{L\,\ell},\ m'\Big)>0 .
\]
Then $\hyperref[core:G]{(\mathfrak G)}$ holds with rate $m_*$; hence $\|T_t|_{\Omega^\perp}\|\le e^{-m_*t}$ at every spacing $a\le a_*$ and in every limit of Proposition~\ref{w:prop:limits}(a), and every such limit lies in class (T) or (G) of Theorem~\ref{ct:thm:classify} with $m_{\mathcal D}\ge m_*$.
\end{theorem}
\begin{proof}
Write $\tilde F=\E[F\mid V]$, $\tilde G=\E[G\mid V]$. By the law of total covariance,
\[
\operatorname{Cov}(F,G)=\E\big[\operatorname{Cov}(F,G\mid V)\big]+\operatorname{Cov}(\tilde F,\tilde G).
\]
The first term is bounded by Hypothesis~\ref{ct:hyp:V3}(a). The functions $\tilde F,\tilde G$ depend on $V$ only, and Dobrushin's covariance estimate for the block specification \cite{Dob68,Geo11} gives
\[
|\operatorname{Cov}(\tilde F,\tilde G)|\le\sum_{\xi,\eta}\delta_\xi(\tilde F)\,\big((I-A)^{-1}\big)_{\xi\eta}\,\delta_\eta(\tilde G).
\]
By Hypothesis~\ref{ct:hyp:V2}, $(A^n)_{\xi\eta}=0$ for $n$ below the block-hop distance $n_{\xi\eta}$ and $\|A^n\|_{\ell^\infty\to\ell^\infty}\le\bar\alpha^n$, so $((I-A)^{-1})_{\xi\eta}\le\bar\alpha^{n_{\xi\eta}}/(1-\bar\alpha)$, with $n_{\xi\eta}\ge d(\Lambda_\xi,\Lambda_\eta)/(L\ell)$. Insert Hypothesis~\ref{ct:hyp:V3}(b) and write $d_1=d(\operatorname{supp}F,\Lambda_\xi)$, $d_2=d(\Lambda_\xi,\Lambda_\eta)$, $d_3=d(\Lambda_\eta,\operatorname{supp}G)$; then $d(F,G)\le d_1+d_2+d_3+2D_\Lambda$ with $D_\Lambda$ the physical diameter of a block. With $\kappa=\min(\log(1/\bar\alpha)/(L\ell),m')$ each summand is at most $C\,e^{-\kappa(d_1+d_2+d_3)}\le C\,e^{-\frac\kappa2(d(F,G)-2D_\Lambda)}e^{-\frac\kappa2(d_1+d_2+d_3)}$, and the sum of the last factor over the blocks of a four-dimensional lattice converges. Hence $|\operatorname{Cov}(F,G)|\le C''_{F,G}e^{-m_*d(F,G)}$, which is $\hyperref[core:G]{(\mathfrak G)}$. Theorem~\ref{w:thm:gapclus} gives the transfer-matrix bound at each spacing, Theorem~\ref{mg:thm:mvmg} carries it to the limits, and Theorem~\ref{ct:thm:classify}(iv) identifies the class.
\end{proof}

\begin{remark}[Why both hypotheses are global]\label{ct:rem:dynglobal}
Hypothesis~\ref{ct:hyp:V2} alone controls only functions of the coarse variables, whose vectors need not be total; Hypothesis~\ref{ct:hyp:V3} supplies the fine fluctuations inside the blocks, and the total-covariance identity joins the two. Confinement is the separate axiom $\hyperref[core:T]{(\mathfrak T)}$; Theorem~\ref{ct:thm:dyn} concerns the gap. The next proposition shows that a local floor cannot replace either hypothesis.
\end{remark}

\subsection*{Non-triviality from a bounded coarse action}\label{ct:sec:nontriv}
Work with the coarse variables at physical scale $\ell$ in a maximal-tree gauge (Remark~\ref{ct:rem:V2gauge}), so that the non-tree variables $V_b$ have joint density $\exp(-\sum_X\Phi^{(a)}_X)$ with respect to product Haar measure. Put
\[
c(a)=\sup_b\sum_{X\ni b}\sup|\Phi^{(a)}_X| ,
\]
the largest total interaction containing one variable. Hypothesis (K1), compactness of $\{\Phi^{(a)}\}$ in $\|\cdot\|_r$, implies $\sup_{a\le a_*}c(a)\le c_0<\infty$; only this bound is used below.

\begin{lemma}[Coarse loops do not freeze]\label{ct:lem:nontriv}
Assume the coarse marginal is Gibbsian with interaction $\Phi^{(a)}$ and $\sup_{a\le a_*}c(a)\le c_0$. Let $R$ be a nontrivial irreducible representation of dimension $d_R$ and $W_b=d_R^{-1}\operatorname{Re}\chi_R(V_b)$. Then, uniformly in $a\le a_*$, in the volume and in the boundary condition,
\[
\Var_{\mu_a}(W_b)\ \ge\ e^{-4c_0}\,\Var_{\Haar}(W_b)=e^{-4c_0}\times\begin{cases}1/(2d_R^2),&R\ \text{not self-conjugate},\\ 1/d_R^2,&R\ \text{self-conjugate}.\end{cases}
\]
For distinct non-tree variables $b_1,\dots,b_n$ and real $\lambda_i$,
\[\Var_{\mu_a}\Big(\sum_i\lambda_iW_{b_i}\Big)\ge e^{-4nc_0}\,\Var_{\Haar}(W)\sum_i\lambda_i^2.\]
\end{lemma}
\begin{proof}
Given all other variables, the conditional density of $V_b$ with respect to Haar measure is $e^{-H_b}/\int e^{-H_b}$, with $H_b=\sum_{X\ni b}\Phi_X$ of oscillation at most $2c_0$; a probability density whose maximum and minimum differ by at most a factor $e^{2c_0}$ is at least $e^{-2c_0}$. For a density $p\ge\delta$, $\Var_p(f)=\frac12\iint(f(x)-f(y))^2p(x)p(y)\,dx\,dy\ge\delta^2\Var_{\Haar}(f)$. Then $\Var(W_b)\ge\E[\Var(W_b\mid\text{rest})]\ge e^{-4c_0}\Var_{\Haar}(W_b)$. Under Haar measure $\E\chi_R=0$ and $\E|\chi_R|^2=1$; $\E\chi_R^2$ is the multiplicity of the trivial representation in $R\otimes R$, which is $0$ unless $R$ is self-conjugate, in which case $\chi_R$ is real. Hence $\E(\operatorname{Re}\chi_R)^2=\frac12$ or $1$. For $n$ variables the joint conditional density is at least $e^{-2nc_0}$ with respect to $\Haar^{\otimes n}$, under which the $W_{b_i}$ are independent and identically distributed.
\end{proof}

\begin{corollary}[Infinite-dimensional state space]\label{ct:cor:dimH}
Assume the hypotheses of Lemma~\ref{ct:lem:nontriv}, and suppose that along a subsequence $a\to0$ the laws of the coarse variables converge to a reflection-positive limit in which the time-zero coarse loop variables are observables fixed by the reflection. Then the reconstructed Hilbert space satisfies $\dim\mathscr H=\infty$; in particular the limit is not the trivial theory $\mathscr H=\C\Omega$.
\end{corollary}
\begin{proof}
For a time-zero observable $F$ fixed by the reflection $\Theta$, $\langle\Theta F,F\rangle-|\langle F\rangle|^2=\Var(F)$, which is the squared norm of $F\Omega-\langle F\rangle\Omega$. The variance bounds of Lemma~\ref{ct:lem:nontriv} are uniform in $a$ and pass to the limit, since the $W_b$ are bounded continuous functions of the coarse variables. So for every $n$ the vectors $W_{b_i}\Omega-\langle W_{b_i}\rangle\Omega$, $i\le n$, are linearly independent.
\end{proof}

\begin{corollary}[Thick centre configurations have positive density]\label{ct:cor:thickcentre}
Under the hypotheses of Lemma~\ref{ct:lem:nontriv}, let $V_{\partial q}$ be the holonomy of a coarse plaquette $q$ and $N(q)=\{V_{\partial q}\in\bigcup_{j\ne0}B_\delta(z^j\mathbf 1)\}$. Then $\mu_a(N(q))\ge e^{-2c_0}\Haar\big(\bigcup_{j\ne0}B_\delta(z^j\mathbf 1)\big)>0$, uniformly in $a$ and the volume.
\end{corollary}
\begin{proof}
A plaquette is a cycle and a maximal tree contains none, so $q$ contains a non-tree link $b$. Given all other variables, $V_{\partial q}=hV_b^{\pm1}h'$ with $h,h'$ fixed, and the law of $V_b$ has density at least $e^{-2c_0}$; translation and inversion preserve Haar measure. The event $N(q)$ is a class function of $V_{\partial q}$, so it is gauge invariant.
\end{proof}

\begin{remark}[What these results do and do not give]\label{ct:rem:nontriv}
They show that a bounded coarse action at the physical scale forbids the frozen limit, in which every coarse loop tends to a constant, and they hold for every nontrivial representation at once. They do not give an area law: a positive density of centre-like plaquettes is a first-moment statement, and oppositely oriented sheets can cancel in a Wilson loop. They do not show that the limit is interacting: a free field also has an infinite-dimensional state space. The input $\sup_ac(a)<\infty$ is the content of (K1) at the physical scale, together with the Gibbs property of the coarse marginal; both are open.
\end{remark}

\begin{proposition}[A local floor does not control the gap]\label{ct:prop:floor}
For edge weights $w$ on a finite connected graph, let $\mu(w)=\min_i\sum_{e\ni i}w_e$ and let $\lambda_2(w)$ be the second eigenvalue of the weighted Laplacian. On the path $1$--$2$--$3$--$4$ with $w_{12}=w_{34}=1$ and $w_{23}=\varepsilon$, one has $\mu(w)=1$ for every $\varepsilon\in(0,1]$ while $\lambda_2(w)\le\varepsilon$. Hence no inequality $c\,\mu(w)\le\lambda_2(w)$ with $c>0$ holds on a fixed graph.
\end{proposition}
\begin{proof}
The weighted degrees are $1,1+\varepsilon,1+\varepsilon,1$. The vector $f=(1,1,-1,-1)$ is orthogonal to the constants, and $\sum_ew_e(f_i-f_j)^2/\|f\|^2=4\varepsilon/4=\varepsilon$, so $\lambda_2\le\varepsilon$ by min--max.
\end{proof}
The single-block inequality of Theorem~\ref{thm:lsi} is a local floor of this kind, with constant $N$ in every block; Proposition~\ref{ct:prop:floor} is the reason a global decorrelation hypothesis is needed on top of it, and Theorem~\ref{thm:final0}(e) exhibits the same phenomenon for single-site Dobrushin coefficients on the lattice.

\subsection*{Inputs below the crossover bar}\label{ct:sec:uv}
This part collects the estimates at scales below $\ell$, at fixed coarse data. They control the ultraviolet side of Theorem~\ref{ct:thm:gluing}. Throughout, $S=\sum_p\sigma(W_p)$ with $\sigma(W)=1-\frac1N\operatorname{Re}\Tr W$, where $W_p=z_pU_p$ is the plaquette variable including its twist factor $z_p\in\Z_N$; the Gibbs measure on a region with fixed exterior data is $\nu\propto e^{-\beta S}\prod dU_\ell$ over interior links; $\zeta=e^{2\pi i/N}$.

\begin{lemma}[Centre insertion: action price]\label{ct:lem:insert}
Let $C$ be a set of oriented interior links, and let $\Phi_C$ multiply $U_\ell$ by $\zeta$ for $\ell\in C$. Then $W_p\mapsto\zeta^{k_p}W_p$ with $k_p=(\delta\mathbf 1_C)(p)$, every twist sector is preserved, and $\Phi_C$ is a bijection preserving $\prod dU_\ell$. Let $n_C=\#\{p:k_p\not\equiv0\bmod N\}$ and, for $0\le\delta<\frac12(1-\cos\frac{2\pi}N)$, let $\mathcal G_\delta(C)=\{U:\|W_p-\mathbf 1\|_{\mathrm{op}}\le\delta$ whenever $k_p\not\equiv0\}$. Then for $U\in\mathcal G_\delta(C)$
\[
S(\Phi_CU)-S(U)\ \ge\ n_C\,c_\delta,\qquad c_\delta:=1-\cos\tfrac{2\pi}N-2\delta>0 .
\]
\end{lemma}
\begin{proof}
The centre commutes with every $U_\ell$, so the plaquette holonomy collects $\zeta$ once for each link of $C$ on $\partial p$, with the orientation sign; this is $\zeta^{k_p}$. The twist factors change by the coboundary $\delta\mathbf1_C$, which leaves every twist class unchanged. Left multiplication by a central element preserves Haar measure, and $\Phi_C^{-1}$ multiplies by $\zeta^{-1}$. If $k_p\equiv0$, the plaquette term is unchanged. If $k:=k_p\not\equiv0$, then $N\bigl(\sigma(\zeta^kW)-\sigma(W)\bigr)=\operatorname{Re}\bigl[(1-\zeta^k)\Tr W\bigr]=N\operatorname{Re}(1-\zeta^k)+\operatorname{Re}\bigl[(1-\zeta^k)(\Tr W-N)\bigr]$. Here $\operatorname{Re}(1-\zeta^k)=1-\cos\frac{2\pi k}N\ge1-\cos\frac{2\pi}N$, $|1-\zeta^k|\le2$ and $|\Tr W-N|\le N\|W-\mathbf1\|_{\mathrm{op}}\le N\delta$. Sum over $p$.
\end{proof}

\begin{corollary}[A Peierls map with unit Jacobian]\label{ct:cor:peierls}
With the notation of Lemma~\ref{ct:lem:insert}, $\nu\bigl(\Phi_C(\mathcal G_\delta(C))\bigr)\le e^{-\beta n_Cc_\delta}\,\nu\bigl(\mathcal G_\delta(C)\bigr)$. In particular, for fixed $C$ and $\delta$, the probability of a thin centre sheet on small fields is at most $e^{-\beta n_Cc_\delta}$, and it tends to $0$ along any sequence with $\beta\to\infty$.
\end{corollary}
\begin{proof}
Substitute $U=\Phi_C(V)$ and use Lemma~\ref{ct:lem:insert}:
\[\int_{\Phi_C(\mathcal G)}e^{-\beta S(U)}dU=\int_{\mathcal G}e^{-\beta S(\Phi_CV)}dV\le e^{-\beta n_Cc_\delta}\int_{\mathcal G}e^{-\beta S(V)}dV;\]
divide by the partition function.
\end{proof}

\begin{remark}[Thin and thick flux]\label{ct:rem:thin}
Corollary~\ref{ct:cor:peierls} is the energetic counterpart of the twist bookkeeping of Lemma~\ref{vx:lem:select}: the class of a centre sheet is carried by its coboundary, and its price on small fields grows like $\beta n_C$. Flux that survives to the crossover bar is therefore carried by configurations outside $\Phi_C(\mathcal G_\delta(C))$, that is, by sheets that are thick on the lattice scale, as in the percolation picture of \hyperref[vx:sec:perc]{the vortex section}.
\end{remark}

\begin{remark}[Thin and thick sheets: the action per coarse cell]\label{ct:rem:thick}
Take $N=2$ and a vortex sheet along two lattice directions, constant along them. A \emph{thin} sheet pierces one plaquette of each cross-sectional plane, at cost $\beta(1-\cos\pi)=2\beta$ on a flat background, so a piece of sheet of area $\ell^2$ costs $2\beta(a)(\ell/a)^2$. A \emph{thick} sheet spreads the same centre flux over the $n=(\ell/a)^2$ plaquettes of an $\ell\times\ell$ square in each cross-sectional plane: Cartan-valued links with every plaquette there equal to $e^{i\theta\sigma_3}$, $\theta=\pi/n$, and all other plaquettes trivial, which exists in axial gauge in each plane. Since $\sigma(e^{i\theta\sigma_3})=1-\cos\theta\le\theta^2/2$, a piece of area $\ell^2$, consisting of $n$ cross-sections, costs at most
\[
\beta(a)\cdot n\cdot n\cdot\frac{\pi^2}{2n^2}=\frac{\pi^2}{2}\,\beta(a),
\]
and its coarse holonomy around the square is $e^{i\pi\sigma_3}=-I$. The ratio of thick to thin action is at most $\frac{\pi^2}4(a/\ell)^2\to0$. The remaining factor $\beta(a)$ is the bare coupling; at the crossover the coarse interaction $\Phi^{(a)}$ carries the effective coupling of scale $\ell$ in its place.
\end{remark}

\begin{theorem}[Fibre-margin isolation]\label{ct:thm:isol}
Let $\pi:E\to X$ be a map, $c:E\to\mathbb R$ bounded, and $\theta\in\mathbb R$. For $V$ with fibre $E_V=\pi^{-1}(V)\neq\varnothing$ put
\[
m(V)=\inf_{E_V}c,\quad M(V)=\sup_{E_V}c,\quad \hat c(V)=\tfrac{m(V)+M(V)}2,\quad \gamma(V)=\tfrac{M(V)-m(V)}2 .
\]
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{Sufficiency.} If $|\hat c(V)-\theta|>\gamma(V)$, then $\mathbf 1\{c>\theta\}$ is constant on $E_V$, equal to $\mathbf 1\{\hat c(V)>\theta\}$. Hence $\mathbf 1\{c>\theta\}$ is determined by the coarse value $\hat c(V)$ on that set of coarse configurations.
\item \emph{Sharpness.} The set of thresholds $\theta$ for which $\mathbf 1\{c>\theta\}$ is not constant on $E_V$ satisfies $(m(V),M(V))\subseteq\{\theta:\text{non-constant}\}\subseteq[m(V),M(V)]$. So the margin $\gamma(V)$ is exactly the half-width of the non-isolated thresholds, and no smaller margin around $\hat c(V)$ certifies isolation for all $\theta$.
\item \emph{Lipschitz form.} If $E$ is a metric space, $c$ is $L$-Lipschitz, and each fibre has diameter at most $\delta$, then $\gamma(V)\le L\delta/2$. Thus the margin $L\delta/2$ suffices.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) If $|\hat c-\theta|>\gamma$, then either $\theta<m(V)$ or $\theta>M(V)$, because $m=\hat c-\gamma$ and $M=\hat c+\gamma$. In the first case $c>\theta$ on all of $E_V$. In the second case $c\le\theta$ on all of $E_V$.
(ii) If $m<\theta<M$, there are $x,y\in E_V$ with $c(x)<\theta<c(y)$, by definition of infimum and supremum, so the indicator is not constant. If $\theta<m$ or $\theta>M$, it is constant by (i). This gives the inclusions. If $\gamma'<\gamma(V)$, take $\theta=m+\eta$ with $0<\eta<\gamma-\gamma'$. Then $\theta\in(m,M)$, so the indicator is not constant, while $|\hat c-\theta|=\gamma-\eta>\gamma'$. Hence the margin $\gamma'$ around $\hat c$ fails to certify isolation for this $\theta$.
(iii) For $x,y\in E_V$, $|c(x)-c(y)|\le L\delta$. So $M(V)-m(V)\le L\delta$, and $\gamma(V)\le L\delta/2$.
\end{proof}

\begin{lemma}[Extensive defect energy for local defects]\label{ct:lem:defect}
In the untwisted sector, call a plaquette \emph{excited} if $\sigma(W_p)>\delta$, and let a family of cells be given in which each plaquette lies in at most $m$ cells. Call a cell \emph{bad} if it contains an excited plaquette. Then $S(U)-\min S\ \ge\ (\delta/m)\,\#\{\text{bad cells}\}$.
\end{lemma}
\begin{proof}
$\min S=0$, attained at $U\equiv\mathbf 1$. Every term of $S$ is nonnegative, so no cancellation occurs and $S(U)\ge\delta\,\#\{\text{excited plaquettes}\}$. Each bad cell contains an excited plaquette, and each excited plaquette lies in at most $m$ cells.
\end{proof}

\begin{lemma}[Dimension-free assembly of the coarea potential]\label{ct:lem:assembly}
Let $\mathcal B$ be a finite set of coarse bonds with a symmetric neighbour relation, $b\in\mathcal N(b)$ and $|\mathcal N(b)|\le\Delta+1$. Let $G(U)$ be a positive operator on $\bigoplus_{b}\mathfrak{su}(N)_b$, $d=N^2-1$, with blocks $G_{bb'}=0$ unless $b'\in\mathcal N(b)$, and let $\Psi=\frac12\log\det G$ be the coarea potential, so that the fibre weight $J^{-1}$ equals $e^{-\Psi}$. Let $\gamma$ be a geodesic of the fibre with $\gamma'(0)=X$, write $x_b^2=\sum_{\ell\in\mathcal S_b}|X_\ell|^2$ with $\mathcal S_b$ the links on which $G_{b\cdot}$ depends, and $M_{\mathrm{ov}}=\sup_\ell\#\{b:\ell\in\mathcal S_b\}$, so that $\sum_bx_b^2\le M_{\mathrm{ov}}\|X\|^2$. Assume, at $\gamma(0)$ in a region $\mathcal G$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $G\succeq\kappa^2I$;
\item $\|(\dot G)_{bb'}\|\le c_1(x_b+x_{b'})$ and $\|(\ddot G)_{bb'}\|\le c_2(x_b^2+x_{b'}^2)$, where dots are derivatives of $t\mapsto G(\gamma(t))$ at $t=0$.
\end{enumerate}
Then
\[
\frac{d^2}{dt^2}\Psi(\gamma(t))\Big|_{t=0}\ \ge\ -C_{\mathrm{coarea}}\|X\|^2,\qquad C_{\mathrm{coarea}}=d\,(\Delta+1)\,M_{\mathrm{ov}}\bigl(c_2\kappa^{-2}+2c_1^2\kappa^{-4}\bigr),
\]
independently of $|\mathcal B|$.
\end{lemma}
\begin{proof}
$\frac{d^2}{dt^2}\Psi=\frac12\Tr(G^{-1}\ddot G)-\frac12\Tr(G^{-1}\dot GG^{-1}\dot G)$. For the first term, $|\Tr(G^{-1}\ddot G)|\le\|G^{-1}\|\,\|\ddot G\|_1\le\kappa^{-2}\sum_{b}\sum_{b'\in\mathcal N(b)}\|(\ddot G)_{bb'}\|_1$, and $\|(\ddot G)_{bb'}\|_1\le d\,\|(\ddot G)_{bb'}\|$. By symmetry of the neighbour relation, $\sum_b\sum_{b'\in\mathcal N(b)}(x_b^2+x_{b'}^2)\le2(\Delta+1)\sum_bx_b^2$. Hence the first term is at least $-d\,c_2(\Delta+1)\kappa^{-2}M_{\mathrm{ov}}\|X\|^2$. For the second, $\Tr(G^{-1}\dot GG^{-1}\dot G)=\|G^{-1/2}\dot GG^{-1/2}\|_{\mathrm{HS}}^2\le\kappa^{-4}\|\dot G\|_{\mathrm{HS}}^2\le\kappa^{-4}d\sum_b\sum_{b'\in\mathcal N(b)}\|(\dot G)_{bb'}\|^2$, and $(x_b+x_{b'})^2\le2x_b^2+2x_{b'}^2$ gives the bound $4d\,c_1^2(\Delta+1)\kappa^{-4}M_{\mathrm{ov}}\|X\|^2$. Halve and add.
\end{proof}

\begin{remark}[The single-bond input]\label{ct:rem:singlebond}
For one bond of the $19$-path stencil, Proposition~\ref{fa:prop:spec}(ii) gives $D\Phi D\Phi^*\succeq\frac1{19}I_3$. Hypothesis (i) of Lemma~\ref{ct:lem:assembly} is the same lower bound for the assembled operator with overlapping supports.
\end{remark}

\begin{proposition}[Restricted Hessian of the action]\label{ct:prop:gauss}
Let $\mathcal F$ be a fibre with second fundamental form $\mathrm{II}$, and suppose that on a region $\mathcal G\subset\mathcal F$: $\operatorname{Hess}S(V,V)\ge\lambda_S\|V\|^2$ for $V$ tangent to $\mathcal F$; every plaquette meeting a fibre link has $\|W_p-\mathbf 1\|_{\mathrm{op}}\le\delta$; each link lies in at most $q$ plaquettes; and $\sum_\ell\|\mathrm{II}_\ell(V,V)\|\le K_{\mathrm{II}}\|V\|^2$. Then on $\mathcal G$, with the metric $\langle X,Y\rangle=-\Tr XY$,
\[
\operatorname{Hess}_{\mathcal F}S(V,V)\ \ge\ \bigl(\lambda_S-qN^{-1/2}\delta\,K_{\mathrm{II}}\bigr)\|V\|^2 .
\]
\end{proposition}
\begin{proof}
The Gauss formula gives $\operatorname{Hess}_{\mathcal F}S(V,V)=\operatorname{Hess}S(V,V)+\langle(\nabla S)^\perp,\mathrm{II}(V,V)\rangle$. For one plaquette and $X\in\mathfrak{su}(N)$, $|D\sigma(W)[X]|=\frac1N|\operatorname{Re}\Tr(X(W-\mathbf 1))|\le\frac1N\|X\|_{\mathrm{HS}}\|W-\mathbf1\|_{\mathrm{HS}}\le N^{-1/2}\|X\|\,\|W-\mathbf1\|_{\mathrm{op}}$, using $\Tr X=0$; parallel transport along the plaquette is an isometry. Hence $\|\nabla_\ell S\|\le qN^{-1/2}\delta$ for every link, and $|\langle\nabla S,\mathrm{II}(V,V)\rangle|\le\sup_\ell\|\nabla_\ell S\|\sum_\ell\|\mathrm{II}_\ell(V,V)\|$.
\end{proof}

\begin{proposition}[Functional inequality on the good region]\label{ct:prop:BE}
Let $\mathcal G\subset\mathcal F$ be compact and connected with smooth, locally convex boundary, and let $\nu_{\mathcal G}\propto e^{-\beta S-\Psi}d\mathrm{vol}_{\mathcal F}$ on $\mathcal G$. If $\operatorname{Ric}_{\mathcal F}+\beta\operatorname{Hess}_{\mathcal F}S+\operatorname{Hess}_{\mathcal F}\Psi\succeq\kappa_0\,g_{\mathcal F}$ on $\mathcal G$ with $\kappa_0>0$, then $\Ent_{\nu_{\mathcal G}}(f^2)\le\frac2{\kappa_0}\E_{\nu_{\mathcal G}}|\nabla f|^2$, and the Neumann spectral gap is at least $\kappa_0$. By Proposition~\ref{ct:prop:gauss} and Lemma~\ref{ct:lem:assembly}, the hypothesis holds with $\kappa_0=\kappa_{\mathrm{Ric}}+\beta(\lambda_S-qN^{-1/2}\delta K_{\mathrm{II}})-C_{\mathrm{coarea}}$ whenever this number is positive, $\kappa_{\mathrm{Ric}}$ being a lower bound for $\operatorname{Ric}_{\mathcal F}$ on $\mathcal G$.
\end{proposition}
\begin{proof}
The Bakry--\'Emery criterion on a domain with locally convex boundary and Neumann condition \cite{BE85,BGL14}; the second sentence adds the three lower bounds.
\end{proof}

\subsection*{Configuration-wise coercivity and a localized Bakry--\'Emery programme}\label{ct:sec:locBE}
\begin{remark}[Annealed and configuration-wise coercivity]\label{ct:rem:annealed}
Let $H(A)$ be self-adjoint operators on a fixed field space, $\mathcal B_\ell$ a cover by blocks of physical side $\ell$ with coverage $m_{\rm cov}=\inf_x\#\{B\ni x\}\ge1$ and multiplicity $M_{\rm ov}=\sup_x\#\{B\ni x\}$, $\|f\|_B$ the restriction norm, and $\chi_B(A)\in\{0,1\}$ a gauge-invariant bad-block indicator. Suppose
\[
\langle f,H(A)f\rangle\ \ge\ \lambda_*\sum_B\|f\|_B^2-(\lambda_*+\kappa_{\rm bad})\sum_B\chi_B(A)\|f\|_B^2-\gamma_{\rm int}\|f\|^2 .
\]
(i) Configuration-wise, $H(A)\succeq\big[\lambda_*m_{\rm cov}-(\lambda_*+\kappa_{\rm bad})N_{\rm bad}(A)-\gamma_{\rm int}\big]$ with $N_{\rm bad}(A)=\sup_x\sum_{B\ni x}\chi_B(A)\le M_{\rm ov}$, since $\sum_B\chi_B\|f\|_B^2\le N_{\rm bad}\|f\|^2$. (ii) Annealed, $\E[H(A)]\succeq\big[\lambda_*m_{\rm cov}-(\lambda_*+\kappa_{\rm bad})M_{\rm ov}\sup_B\mu(\chi_B=1)-\gamma_{\rm int}\big]$, since $\E\sum_B\chi_B\|f\|_B^2=\sum_B\mu(\chi_B=1)\|f\|_B^2$. The annealed bound does not imply $H(A)\succeq c$ for typical $A$, and it cannot replace the configuration-wise lower bound that the Bakry--\'Emery criterion requires.
\end{remark}

\begin{remark}[The operator, and what the programme must deliver]\label{ct:rem:locBE}
(i) \emph{Operator.} The fibre is a curved level set of the coarse map in $SU(N)^m$, so the relevant operator is the Bakry--\'Emery tensor $H_{\rm eff}=\operatorname{Ric}_{\mathcal F}+\nabla^2_{\mathcal F}S_{\rm eff}(\cdot\mid y)$, not the Hessian alone: by Lemma~\ref{w:lem:hessneg} a non-constant $S_{\rm eff}$ on a compact connected manifold has a Hessian that fails to be nonnegative somewhere, so positivity on good blocks must come with the Ricci term, as on $\mathbb{CP}^{N-1}$ (Theorem~\ref{thm:lsi}). It is distinct from the Faddeev--Popov operator, which gives no bound on ${\rhoT}$ (Theorem~\ref{prop:nofpbridge}). (ii) \emph{Uniformity in the volume.} Conditioning on the exterior $y$ makes $y$ a quenched environment. Polymer summability of bad blocks does not bound $N_{\rm bad}(A)$: in a large enough volume a large bad cluster occurs somewhere, so the configuration-wise bound (i) of Remark~\ref{ct:rem:annealed} is uniform in $L$ only if it is coercive with every block bad. A global Holley--Stroock perturbation costs $e^{\operatorname{osc}S_{\rm eff}}$, which grows with the volume; in disordered systems, rare large bad regions can make the infinite-volume gap vanish. The perturbation must therefore be localized through the polymer geometry, and the target must be stated for $y$ in a controlled good set. (iii) \emph{From variance to decay.} A uniform Poincar\'e inequality $\Var_{\nu(\cdot\mid y)}(f)\le\rho_*^{-1}\int|\nabla f|^2d\nu(\cdot\mid y)$ bounds variances, not their decay in distance. Hypothesis~\ref{ct:hyp:V3} asks for decay at rate $m'$; this follows from a configuration-wise lower bound on the Witten Laplacian on $1$-forms through the Helffer--Sj\"ostrand covariance representation and a Combes--Thomas estimate.

\emph{Research objective.} Find conditions under which: the tensor $H_{\rm eff}$ is bounded below by $\lambda_*>0$ outside gauge-invariant bad polymers and by $-\kappa_{\rm bad}$ inside them; the bad polymers satisfy a uniform Koteck\'y--Preiss condition; a localized perturbation estimate holds without a volume-dependent oscillation factor; and the resulting Witten Laplacian bound gives Hypothesis~\ref{ct:hyp:V3}(a) uniformly in $a$, for $y$ in a good set of controlled probability. The dependency is: local tensor bounds, polymer-summable defects and a localized perturbation estimate $\Rightarrow$ uniform conditional Poincar\'e inequality and Witten-Laplacian bound $\Rightarrow$ Hypothesis~\ref{ct:hyp:V3}(a). None of these steps is established here.
\end{remark}

\begin{remark}[Why the region and its boundary are part of the statement]\label{ct:rem:region}
Theorem~\ref{thm:lsi}(b) shows that $\operatorname{Hess}S$ is negative somewhere on any closed fibre, so a criterion of this type holds only on a region $\mathcal G$, and then the convexity of $\partial\mathcal G$ in the fibre metric is part of the hypothesis. The correction in Proposition~\ref{ct:prop:gauss} carries the factor $\delta$: shrinking the good region makes the Gauss term small relative to $\lambda_S$, at fixed $K_{\mathrm{II}}$.
\end{remark}

\begin{remark}[Certifying a finite-dimensional criterion]\label{ct:rem:certify}
Sufficient conditions of the form $\sup_{\|V\|=1,\,V\in K}Q(V)<\tau$ on a fixed stencil involve no $\beta$, volume or exterior data, and are decided by finite-dimensional computation. A numerically located maximizer gives a lower bound for the supremum, and so certifies a violation; a certificate that the condition holds needs an upper bound, for example from a semidefinite relaxation or interval arithmetic. The normalization of $Q$ must match that of the threshold $\tau$, including the factor $2$ between a Taylor coefficient and a second derivative.
\end{remark}

\begin{remark}[Why the gap is read above the crossover bar]\label{ct:rem:BL}
On $\R^n$, a potential with $\operatorname{Hess}W\succeq K$ for a positive matrix $K$ satisfies the Brascamp--Lieb inequality $\operatorname{Var}(f)\le\E\langle\nabla f,K^{-1}\nabla f\rangle$ \cite{BL76}. When $K$ is $\beta$ times the lattice curl--curl operator on gauge-orthogonal directions, $K^{-1}$ is the massless lattice propagator, so bounds of this type decay as powers: they belong to the gapless row of Remark~\ref{ct:rem:classes}. The convexity estimates of this part therefore control the ultraviolet side $t\le\ell$ of Theorem~\ref{ct:thm:gluing}, and the gap is read from the infrared side, through $\hyperref[core:G]{(\mathfrak G)}$ or through Theorem~\ref{ct:thm:intrinsic}.
\end{remark}

\subsection*{Ledger}
\begin{center}
\begin{tabular}{p{0.6\textwidth}p{0.32\textwidth}}
\hline
Statement & Status\\
\hline
Lemma~\ref{ct:lem:mellin}, Proposition~\ref{ct:prop:logconvex}, Theorem~\ref{ct:thm:readout} & proved\\
Proposition~\ref{ct:prop:meff}, Corollary~\ref{ct:cor:decay}, Example~\ref{ct:ex:nogap} & proved\\
Remark~\ref{ct:rem:flux}, class projection & proved (character orthogonality)\\
Theorem~\ref{ct:thm:gluing}, gluing & proved under (C), (UV$_\kappa$), (IR$_{m_*}$)\\
Corollary~\ref{ct:cor:Gsupplies} & proved under $(\mathfrak G)$, (UV$_\kappa$)\\
Theorem~\ref{ct:thm:intrinsic}, Corollary~\ref{ct:cor:bridge} & proved under their hypotheses\\
Lemma~\ref{ct:lem:insert}, Corollary~\ref{ct:cor:peierls} & proved\\
Lemma~\ref{ct:lem:defect} & proved\\
Lemma~\ref{ct:lem:assembly} & proved under (i), (ii)\\
Propositions~\ref{ct:prop:gauss}, \ref{ct:prop:BE} & proved under their hypotheses; \ref{ct:prop:BE} cites \cite{BE85,BGL14}\\
Theorem~\ref{ct:thm:classify}, Corollary~\ref{ct:cor:parity} & proved\\
Theorem~\ref{ct:thm:dyn} & proved under Hypotheses~\ref{ct:hyp:V2}, \ref{ct:hyp:V3}\\
Proposition~\ref{ct:prop:floor} & proved\\
Remark~\ref{ct:rem:thick} & computed\\
Remarks~\ref{ct:rem:drain}--\ref{ct:rem:cornerexamples}, slow corners & expository; each step proved or cited\\
\hline
\end{tabular}
\end{center}

\section*{Frame geometry of the 19-path average}\addcontentsline{toc}{section}{Frame geometry of the 19-path average}\label{fr:sec}
This section studies one coarse bond $b$ of the stencil construction for $G=SU(2)$, at fixed lattice spacing. Its nineteen path holonomies $g_r=g_{b,r}$, $r\in S_\mu$, are averaged to $A_b=\frac1{19}\sum_rg_r$, and the common polar factor of $A_b$ turns them into nineteen frames. Everything below is a deterministic statement about the $19$-tuple $(g_r)_r\in SU(2)^{19}$; no measure is used. The section ends with the coaxial obstruction to uniform frame separation, stated in item~(d) of the stencil audit.

\subsection*{Quaternion form and the frames}\label{fr:sec:frames}
\begin{definition}[Frames of a bond]\label{fr:def:frame}
Identify the real span of $SU(2)$ with the quaternions $\mathbb H=\{v\mathbf 1+i\,\mathbf a\cdot\boldsymbol\sigma:\ v\in\R,\ \mathbf a\in\R^3\}$, with inner product $\langle g,h\rangle=\frac12\operatorname{Re}\Tr(gh^*)$ and norm $|q|=\langle q,q\rangle^{1/2}$, so that $SU(2)$ is the unit sphere. For $(g_r)_{r\in S_\mu}\in SU(2)^{19}$ put
\[
A_b=\tfrac1{19}\textstyle\sum_rg_r,\qquad r_b=|A_b|,\qquad c_{kl}=\tfrac12\Tr(g_kg_l^{-1}).
\]
When $r_b>0$, put $Q_b=A_b/r_b$ and $V_r=Q_b^*g_r=v_r\mathbf 1+i\,\mathbf a_r\cdot\boldsymbol\sigma$. For three selected paths $k_0,k_1,k_2$, the separation is $F_b=\max_{i<j}|\mathbf a_{k_i}\times\mathbf a_{k_j}|$. The mean agreement is $\bar c_b=\frac1{342}\sum_{k\ne l}c_{kl}$.
\end{definition}

\begin{lemma}[Polar factor]\label{fr:lem:polar}
Every nonzero $q\in\mathbb H$ satisfies $q^*q=|q|^2\mathbf 1$. Hence, if $r_b>0$, then $Q_b\in SU(2)$, the polar decomposition of $A_b$ is $A_b=Q_b\,(r_b\mathbf 1)$, and both singular values of $A_b$ equal $r_b$. The map $(g_r)_r\mapsto Q_b$ is real-analytic on $\{r_b>0\}$.
\end{lemma}
\begin{proof}
For $q=v\mathbf 1+i\,\mathbf a\cdot\boldsymbol\sigma$, $q^*q=(v^2+|\mathbf a|^2)\mathbf 1$, because $(\mathbf a\cdot\boldsymbol\sigma)^2=|\mathbf a|^2\mathbf 1$ and the cross terms cancel. Since $A_b\in\mathbb H$, $A_b^*A_b=r_b^2\mathbf 1$, so $(A_b^*A_b)^{1/2}=r_b\mathbf 1$ and the polar factor is $A_b/r_b$. It is unitary with determinant $|A_b/r_b|^2=1$. The norm $r_b$ is real-analytic where it is positive.
\end{proof}

\begin{lemma}[Frame moments]\label{fr:lem:moments}
If $r_b>0$, then $V_r\in SU(2)$, $v_r^2+|\mathbf a_r|^2=1$, and
\[
\tfrac1{19}\textstyle\sum_rV_r=r_b\mathbf 1,\qquad\text{so}\qquad \sum_rv_r=19\,r_b,\qquad \sum_r\mathbf a_r=0 .
\]
\end{lemma}
\begin{proof}
$\frac1{19}\sum_rV_r=Q_b^*A_b=r_bQ_b^*Q_b=r_b\mathbf 1$. Compare the scalar and Pauli parts.
\end{proof}

\begin{lemma}[Gauge behaviour]\label{fr:lem:gauge}
Let $b$ run from $x$ to $y$, and let $g_r\mapsto h_xg_rh_y^{-1}$ for all $r$, with $h_x,h_y\in SU(2)$. Then $r_b$ and every $c_{kl}$ are unchanged, $Q_b\mapsto h_xQ_bh_y^{-1}$, and $V_r\mapsto h_yV_rh_y^{-1}$. Hence $v_r$ is unchanged and $\mathbf a_r\mapsto R(h_y)\mathbf a_r$, where $R:SU(2)\to SO(3)$ is the adjoint map. In particular $|\mathbf a_k\times\mathbf a_l|$ and $F_b$ are gauge invariant.
\end{lemma}
\begin{proof}
$A_b\mapsto h_xA_bh_y^{-1}$, and left and right multiplication by unit quaternions preserve $|\cdot|$. Then $V_r\mapsto h_yQ_b^*h_x^{-1}h_xg_rh_y^{-1}=h_yV_rh_y^{-1}$. Conjugation fixes the scalar part and acts on $i\,\mathbf a\cdot\boldsymbol\sigma$ by $R(h_y)$. Finally $R(\mathbf a\times\mathbf b)=R\mathbf a\times R\mathbf b$ for $R\in SO(3)$. The pair agreements $c_{kl}$ are traces of $g_kg_l^{-1}\mapsto h_xg_kg_l^{-1}h_x^{-1}$.
\end{proof}

\subsection*{The XNOR identity and the spread of the frames}\label{fr:sec:xnor}
\begin{proposition}[Pair agreements in frame form]\label{fr:prop:xnor}
For $(g_r)_r\in SU(2)^{19}$ with $r_b>0$,
\[
c_{kl}=\langle g_k,g_l\rangle=\langle V_k,V_l\rangle=v_kv_l+\mathbf a_k\cdot\mathbf a_l,\qquad 1-c_{kl}=\tfrac12|V_k-V_l|^2,
\]
\[
361\,r_b^2=19+\textstyle\sum_{k\ne l}c_{kl},\qquad 1-r_b^2=\tfrac{18}{19}\,(1-\bar c_b).
\]
\end{proposition}
\begin{proof}
For $SU(2)$, $g_l^{-1}=g_l^*$ and $\Tr(g_kg_l^*)$ is real, so $c_{kl}=\langle g_k,g_l\rangle$. Left multiplication by $Q_b^*$ preserves the inner product, which gives $c_{kl}=\langle V_k,V_l\rangle$, and the quaternion inner product is $v_kv_l+\mathbf a_k\cdot\mathbf a_l$. Since $|V_k|=|V_l|=1$, $|V_k-V_l|^2=2-2c_{kl}$. Next, $361r_b^2=|\sum_rg_r|^2=\sum_{k,l}c_{kl}$, and the $19$ diagonal terms equal $1$; this is Lemma~\ref{fa:lem:xnor}. Writing $\sum_{k\ne l}c_{kl}=342\,\bar c_b$ gives $r_b^2=(19+342\bar c_b)/361$, which rearranges to the last identity.
\end{proof}

\begin{remark}[XNOR reading]\label{fr:rem:xnor}
On centre configurations $g_r=s_r\mathbf 1$ with $s_r=\pm1$, $c_{kl}=s_ks_l$ is the XNOR of the two signs in $\pm1$ form, and $\bar c_b$ is the fraction of agreeing ordered pairs minus the fraction of disagreeing ones. In general $c_{kl}>0$ exactly when the loop $g_kg_l^{-1}$ is closer to $\mathbf 1$ than to $-\mathbf 1$ (Lemma~\ref{fa:lem:xnor}). Proposition~\ref{fr:prop:xnor} says that $1-\bar c_b$, the mean disagreement of the paths, determines the polar radius $r_b$ exactly.
\end{remark}

\begin{theorem}[Spread identity]\label{fr:thm:spread}
If $r_b>0$, then
\[
\tfrac1{19}\textstyle\sum_r|V_r-r_b\mathbf 1|^2=\tfrac1{19}\sum_r(v_r-r_b)^2+\tfrac1{19}\sum_r|\mathbf a_r|^2=1-r_b^2=\tfrac{18}{19}(1-\bar c_b).
\]
\end{theorem}
\begin{proof}
$|V_r-r_b\mathbf 1|^2=|V_r|^2-2r_bv_r+r_b^2=1-2r_bv_r+r_b^2$. Average over $r$ and use $\frac1{19}\sum_rv_r=r_b$ (Lemma~\ref{fr:lem:moments}) to get $1-r_b^2$. The middle expression is the same sum split into scalar and Pauli parts. The last equality is Proposition~\ref{fr:prop:xnor}.
\end{proof}

\begin{corollary}[Separation is bounded by disagreement]\label{fr:cor:sepbound}
For any three selected paths, if $r_b>0$,
\[
F_b\;\le\;\tfrac{19}2\,(1-r_b^2)\;=\;9\,(1-\bar c_b).
\]
\end{corollary}
\begin{proof}
$|\mathbf a_k\times\mathbf a_l|\le|\mathbf a_k|\,|\mathbf a_l|\le\frac12(|\mathbf a_k|^2+|\mathbf a_l|^2)\le\frac12\sum_r|\mathbf a_r|^2\le\frac{19}2(1-r_b^2)$, by Theorem~\ref{fr:thm:spread}. Then use $\frac{19}2\cdot\frac{18}{19}=9$.
\end{proof}

\begin{corollary}[A necessary condition on any separation domain]\label{fr:cor:necessary}
Let $\mathcal D$ be any set of configurations with $r_b>0$ on $\mathcal D$ and $\inf_{\mathcal D}F_b\ge\gamma>0$. Then on $\mathcal D$
\[
r_b^2\le1-\tfrac{2\gamma}{19},\qquad \bar c_b\le1-\tfrac{\gamma}9 .
\]
In particular $\mathcal D$ contains no configuration whose nineteen path holonomies coincide, such as $U\equiv\mathbf 1$, and none with $r_b^2>1-2\gamma/19$.
\end{corollary}
\begin{proof}
Rearrange Corollary~\ref{fr:cor:sepbound}. If all $g_r$ coincide, $r_b=1$ and $\bar c_b=1$.
\end{proof}

\subsection*{The good set}\label{fr:sec:good}
\begin{proposition}[Frames on the good set]\label{fr:prop:good}
Let $\mathcal D^{\rm good}=\{(g_r)_r:\ |A_b-g_0|_{\rm HS}\le\delta_N\}$, with $\delta_N=\frac1{4N}$ and $g_0$ the holonomy of the path $r=0$, as in \S7.2 of the stencil audit. For $SU(2)$, on $\mathcal D^{\rm good}$:
\begin{enumerate}
\item[(i)] $r_b\ge1-\delta_N/\sqrt2$, so $\mathcal D^{\rm good}$ lies at distance at least $1-\delta_N/\sqrt2$ from the singular locus $\{r_b=0\}$;
\item[(ii)] the frame map $(g_r)_r\mapsto(\mathbf a_r)_r$ is real-analytic on a neighbourhood of $\mathcal D^{\rm good}$, and its image is compact;
\item[(iii)] $1-r_b^2\le\sqrt2\,\delta_N$, hence $F_b\le\frac{19}{\sqrt2}\,\delta_N$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $q\in\mathbb H$, $|q|_{\rm HS}=\sqrt2\,|q|$, so $|A_b-g_0|\le\delta_N/\sqrt2$ and $r_b\ge|g_0|-\delta_N/\sqrt2$, which is (i). Part (ii) follows from Lemma~\ref{fr:lem:polar}: $\mathcal D^{\rm good}$ is closed in the compact set $SU(2)^{19}$, and a continuous image of a compact set is compact. For (iii), $1-r_b^2\le2(1-r_b)\le\sqrt2\,\delta_N$; then apply Corollary~\ref{fr:cor:sepbound}.
\end{proof}

\begin{remark}
For $N=2$ the bound in (iii) is $F_b\le19/(8\sqrt2)\approx1.68$, which is weaker than the trivial bound $F_b\le1$. Its content is the scaling: Corollary~\ref{fr:cor:sepbound} forces $F_b\to0$ as $r_b\to1$, whatever the tolerance.
\end{remark}

\subsection*{The coaxial locus}\label{fr:sec:coaxial}
\begin{proposition}[Characterization of the coaxial locus]\label{fr:prop:coaxial}
Assume $r_b>0$. Then $F_b=0$ if and only if there is a unit vector $\mathbf n$ with $\mathbf a_{k_0},\mathbf a_{k_1},\mathbf a_{k_2}\in\R\mathbf n$, that is, if and only if $V_{k_0},V_{k_1},V_{k_2}$ lie in one maximal torus $T_{\mathbf n}=\{\cos\theta\,\mathbf 1+i\sin\theta\,\mathbf n\cdot\boldsymbol\sigma\}$. This locus is closed in $\{r_b>0\}$ and gauge invariant.
\end{proposition}
\begin{proof}
If all three vectors vanish, any $\mathbf n$ works. Otherwise, the vanishing cross products make the nonzero vectors pairwise parallel, hence parallel to one of them, say $\mathbf n$; zero vectors lie on $\R\mathbf n$. A unit quaternion with Pauli part in $\R\mathbf n$ has the form $\cos\theta\,\mathbf 1+i\sin\theta\,\mathbf n\cdot\boldsymbol\sigma$. The converse is immediate. Closedness holds because $F_b$ is continuous on $\{r_b>0\}$ by Lemma~\ref{fr:lem:polar}. Gauge invariance is Lemma~\ref{fr:lem:gauge}, with $\mathbf n\mapsto R(h_y)\mathbf n$.
\end{proof}

\begin{proposition}[Disagreement does not force separation]\label{fr:prop:noconverse}
Take $\alpha=0.05$, $\beta=\arcsin(2\sin\alpha)\approx0.10013$, and selected paths $k_0=0$, $k_1=+\hat\nu$, $k_2=+\hat\rho$. Let
\[
g_0=g_{+\hat\nu}=e^{i\alpha\sigma_3},\qquad g_{+\hat\rho}=e^{-i\beta\sigma_3},\qquad g_r=\mathbf 1\ \ \text{for the other 16 paths}.
\]
Then the tuple lies in $\mathcal D^{\rm good}$, with $|A_b-g_0|_{\rm HS}\approx0.0707<\frac18$, and
\[
r_b=\tfrac1{19}(16+2\cos\alpha+\cos\beta)\approx0.999605<1,\qquad \mathbf a_0=\mathbf a_{+\hat\nu}=\sin\alpha\,\mathbf e_3,\qquad \mathbf a_{+\hat\rho}=-2\sin\alpha\,\mathbf e_3 .
\]
So $\bar c_b<1$ and the three axes are nonzero, yet $F_b=0$. Consequently, no inequality $F_b\ge\varphi(1-\bar c_b)$ with $\varphi(x)>0$ for $x>0$ holds on $\mathcal D^{\rm good}$, and $\inf_{\mathcal D^{\rm good}}F_b=0$.
\end{proposition}
\begin{proof}
All $g_r$ lie in the abelian torus $T_{\mathbf e_3}$, so $\sum_rg_r=(16+2\cos\alpha+\cos\beta)\mathbf 1+i(2\sin\alpha-\sin\beta)\sigma_3=19r_b\mathbf 1$, because $\sin\beta=2\sin\alpha$. Hence $A_b=r_b\mathbf 1$, $Q_b=\mathbf 1$ and $V_r=g_r$, which gives the axes. Next, $A_b-g_0=(r_b-\cos\alpha)\mathbf 1-i\sin\alpha\,\sigma_3$, whose Hilbert--Schmidt norm is $\sqrt2\,((r_b-\cos\alpha)^2+\sin^2\alpha)^{1/2}\approx0.0707$. Since $r_b<1$, Proposition~\ref{fr:prop:xnor} gives $\bar c_b<1$. The cross products vanish by Proposition~\ref{fr:prop:coaxial}. The numerical values were checked in double precision.
\end{proof}

\begin{theorem}[Frame collapse]\label{fr:thm:collapse}
For $SU(2)$, the frame separation of one bond satisfies the following.
\begin{enumerate}
\item[(i)] \emph{Upper bound.} $F_b\le9(1-\bar c_b)$, so the frames collapse onto one axis as the nineteen paths come into agreement.
\item[(ii)] \emph{No lower bound.} There are configurations in $\mathcal D^{\rm good}$ with $\bar c_b<1$, nonzero axes and $F_b=0$, so path disagreement does not force separation.
\item[(iii)] \emph{Domain constraint.} Any domain on which $F_b\ge\gamma>0$ uniformly lies in $\{r_b^2\le1-2\gamma/19\}$, and therefore excludes the configurations of coincident paths together with a neighbourhood of them.
\end{enumerate}
\end{theorem}
\begin{proof}
Corollary~\ref{fr:cor:sepbound}, Proposition~\ref{fr:prop:noconverse} and Corollary~\ref{fr:cor:necessary}.
\end{proof}

\begin{remark}[Non-abelian holonomies and frame separation]\label{fr:rem:nonabelian}
\emph{(Status: corrections proved; the uniform statement is open.)}
\begin{enumerate}
\item \emph{Non-commutativity does not force separation.} The frame axes $\mathbf a_r$ are the imaginary parts of $V_r=Q_b^*g_r$, not the generators of $g_r$. Holonomies whose generators do not commute can still have parallel axes, and then $F_b=0$. The coaxial locus is one such case, and Theorem~\ref{fr:thm:collapse}(ii) shows there are configurations with nonzero axes and $F_b=0$ beyond it. So $F_b>0$ holds exactly when some pair of axes is non-parallel, and the commutator of the holonomies is not the test.
\item \emph{The $19\times19$ Gram matrix is never of full rank.} By Proposition~\ref{fr:prop:gram}(iii), $(\mathbf a_k\cdot\mathbf a_l)_{k,l}$ has rank at most $3$ and annihilates $(1,\dots,1)$. Full rank is possible only for the $3\times3$ operator $G=\sum_k\mathbf a_k\mathbf a_k^T$ on $\mathbb R^3$.
\item \emph{Pointwise positivity is not a uniform bound.} $F_b>0$ on a configuration does not give $\inf F_b>0$. A uniform bound $F_b\ge\gamma$ with fixed $\gamma>0$ is what Theorem~\ref{fr:thm:collapse}(iii) requires, and it excludes a neighbourhood of coincident paths, including the flat configuration, where every $\mathbf a_r=0$. Near flat configurations the axes are of order $\beta^{-1/2}$, so the separation can be positive and still arbitrarily small. Whether $\inf F_b>0$ holds on the physical good set, uniformly in $a$, is open.
\end{enumerate}
\end{remark}

\noindent Figure~\ref{fig:frame-sphere} shows a coaxial and a generic configuration.

\begin{figure}[ht]\centering
\includegraphics[width=0.9\textwidth]{fig_frame_sphere.pdf}
\caption{Frame axes on the unit sphere. Left: a coaxial configuration, $F_b=0$ (Proposition~\ref{fr:prop:coaxial}). Right: a generic configuration with non-parallel axes, $F_b>0$ pointwise. No uniform bound is depicted (Remark~\ref{fr:rem:nonabelian}).}\label{fig:frame-sphere}
\end{figure}

\subsection*{The frame Gram operator}\label{fr:sec:gram}
\begin{proposition}[Frame Gram bounds]\label{fr:prop:gram}
Assume $r_b>0$. Let $\Phi:\R^3\to\R^{19}$, $w\mapsto(\mathbf a_k\cdot w)_k$, and $G=\Phi^*\Phi=\sum_k\mathbf a_k\mathbf a_k^T$.
\begin{enumerate}
\item[(i)] $G\preceq19(1-r_b^2)\,I$.
\item[(ii)] If $F_b>0$ is attained by the pair $(i,j)$, then $\langle w,Gw\rangle\ge\frac12F_b^2$ for every unit $w\in\operatorname{span}(\mathbf a_i,\mathbf a_j)$.
\item[(iii)] The $19\times19$ Gram matrix $(\mathbf a_k\cdot\mathbf a_l)_{k,l}$ has rank at most $3$, and $(1,\dots,1)$ lies in its kernel. So no bound $\succeq c\,I$ with $c>0$ holds on $\R^{19}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $\lambda_{\max}(G)\le\Tr G=\sum_k|\mathbf a_k|^2\le19(1-r_b^2)$ by Theorem~\ref{fr:thm:spread}. (ii) $\langle w,Gw\rangle\ge(\mathbf a_i\cdot w)^2+(\mathbf a_j\cdot w)^2$, which is the quadratic form of the $2\times2$ Gram matrix $M$ of $\mathbf a_i,\mathbf a_j$ on their span. For a positive semidefinite $2\times2$ matrix, $\lambda_{\min}\ge\det M/\Tr M$. Here $\det M=|\mathbf a_i\times\mathbf a_j|^2=F_b^2$ and $\Tr M\le2$, since $|\mathbf a_k|\le1$. (iii) The matrix is the Gram matrix of $19$ vectors in $\R^3$, and $\sum_k\mathbf a_k=0$ by Lemma~\ref{fr:lem:moments}.
\end{proof}

\begin{remark}
Part (ii) gives coercivity on a plane, not on $\R^3$; coercivity on $\R^3$ would need three non-coplanar axes, a triple-product condition that $F_b$ does not control. By Corollary~\ref{fr:cor:sepbound} the planar constant satisfies $\frac12F_b^2\le\frac{81}2(1-\bar c_b)^2$, so it collapses with the separation as the paths come into agreement.
\end{remark}

\subsection*{Linking and the XNOR bit}\label{fr:sec:link}
\begin{lemma}[A linking sheet flips the agreement]\label{fr:lem:linkflip}
Let $m\in C^1(\Lambda;\Z_2)$ and apply the centre twist $U_e\mapsto(-1)^{m(e)}U_e$. For every closed loop $\gamma$ the holonomy is multiplied by $(-1)^{\langle m,\gamma\rangle}$. If $\gamma=\partial S$ for a plaquette $2$-chain $S$, then $\langle m,\gamma\rangle=\langle dm,S\rangle$, the number of plaquettes of $S$ in the support of $dm$, modulo $2$. Replacing $m$ by $m+d\lambda$, $\lambda\in C^0(\Lambda;\Z_2)$, changes no holonomy of a closed loop. In particular, for the pair loop $\gamma=\gamma_k\gamma_l^{-1}$ of two stencil paths, $c_{kl}\mapsto(-1)^{\langle dm,S\rangle}c_{kl}$.
\end{lemma}
\begin{proof}
The holonomy is a product of the $U_e^{\pm1}$ along $\gamma$. The centre factors commute out, and their product is $(-1)^{\langle m,\gamma\rangle}$, since orientation does not matter modulo $2$. Stokes' formula for cochains gives $\langle m,\partial S\rangle=\langle dm,S\rangle$. For $m+d\lambda$, $\langle d\lambda,\gamma\rangle=\langle\lambda,\partial\gamma\rangle=0$ because $\gamma$ is closed. Finally $c_{kl}=\frac12\Tr$ of the pair-loop holonomy, and the sign factors out of the trace.
\end{proof}

\begin{remark}
The support of $dm$ is the set of plaquettes pierced by the dual sheet $\Sigma$, and $\langle dm,S\rangle$ is the intersection number of $S$ with $\Sigma$ modulo $2$, the linking number of $\gamma$ with $\Sigma$. The phase depends on the twist only through $\Sigma$, so it cannot be removed by moving the twist by a gauge transformation, only by moving the sheet across the loop. The identity $\langle m,\gamma\rangle=\langle dm,S\rangle$ needs $\gamma$ to bound, modulo $2$: $H_1(\mathbb T^4;\Z_2)\cong\Z_2^4$, so not every closed loop does. The pair loops $\gamma_k\gamma_l^{-1}$ do, since both paths run inside the tube of one block, which is contractible when the block is smaller than the torus. For a loop that does not bound, $\langle m,\gamma\rangle$ depends on $dm$ and on the class $[m]\in H^1(\mathbb T^4;\Z_2)$, which is the 't~Hooft twist sector: there the linking picture meets the flux sectors of ${\rhoT}$.
\end{remark}

\begin{lemma}[Centre configurations]\label{fr:lem:centre}
If $g_k=s_k\mathbf 1$ with $s_k=\pm1$ for all $k$, then $c_{kl}=s_ks_l$, $r_b=|\sum_ks_k|/19\ge1/19$, $Q_b=\operatorname{sgn}(\sum_ks_k)\mathbf 1$, every $\mathbf a_k=0$, and $F_b=0$.
\end{lemma}
\begin{proof}
$A_b=(\sum_ks_k/19)\mathbf 1$, and $\sum_ks_k$ is odd, hence nonzero. Its polar factor is the sign of the scalar. Each $V_k=\pm s_k\mathbf 1$ is a scalar, so its Pauli part vanishes.
\end{proof}

\begin{corollary}[A linking sheet creates disagreement, not separation]\label{fr:cor:vortex}
Start from $U\equiv\mathbf 1$ and apply a twist as in Lemma~\ref{fr:lem:linkflip}. The relative signs $s_ks_l=(-1)^{\langle dm,S_{kl}\rangle}$ are gauge invariant and split the $19$ paths into two classes of sizes $n_+,n_-$. Then $r_b=|n_+-n_-|/19$, $1-\bar c_b=\frac{19}{18}(1-r_b^2)$, and $F_b=0$.
\end{corollary}
\begin{proof}
Each $g_k$ becomes $\pm\mathbf 1$. Apply Lemma~\ref{fr:lem:centre} and Proposition~\ref{fr:prop:xnor}.
\end{proof}

\begin{remark}[Thickness of the linking sheet]\label{fr:rem:core}
The stencil paths are displaced from one another by at most one lattice spacing in each transverse coordinate, so a pair loop bounds a surface inside a tube of transverse width at most two spacings. A sheet that links a pair loop must pierce that surface, so its core passes within two lattice spacings of the paths. Thin centre sheets on small fields are suppressed by Corollary~\ref{ct:cor:peierls}. A sheet whose core is thicker than the stencil does not separate the paths, and the pair loops do not detect it through the sign of Lemma~\ref{fr:lem:linkflip}. The stencil therefore registers, through $\bar c_b$, only sheets thin on the scale of the stencil, and the frame separation $F_b$ registers none of them (Corollary~\ref{fr:cor:vortex}).
\end{remark}

\subsection*{Spectral read-outs of the frame Gram operator}\label{fr:sec:gramspec}
Let $0<g_1\le\dots\le g_n$ be the nonzero eigenvalues of $G$ (Proposition~\ref{fr:prop:gram}), $n\le3$, put $\zeta_G(s)=\sum_jg_j^{-s}$ and $\Theta_G(t)=\sum_je^{-tg_j}$, so that $\Gamma(s)\zeta_G(s)=\int_0^\infty t^{s-1}\Theta_G(t)\,dt$.

\begin{proposition}[UV/IR root of the frame Gram operator]\label{fr:prop:gramroot}
Fix a threshold $\mu>0$, let $n_{\rm IR}=\#\{j:g_j<\mu\}$, $n_{\rm UV}=n-n_{\rm IR}$, and
\[
\Delta(s)=\sum_{g_j\ge\mu}g_j^{-s}-\sum_{g_j<\mu}g_j^{-s}.
\]
\begin{enumerate}
\item[(i)] If $n_{\rm IR}\ge1$ and $n_{\rm UV}\ge1$, $\Delta$ has exactly one real zero $s^*$, and $\operatorname{sgn}s^*=\operatorname{sgn}(n_{\rm UV}-n_{\rm IR})$.
\item[(ii)] If $n_{\rm IR}=0$ or $n_{\rm UV}=0$, $\Delta$ has no real zero.
\item[(iii)] If $18(1-\bar c_b)<\mu$, then $n_{\rm UV}=0$. If all $\mathbf a_k$ are parallel, then $n\le1$. In both cases there is no root.
\item[(iv)] $\lim_{s\to\infty}\zeta_G(s)^{-1/s}=g_1$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $f(s)=\mu^s\Delta(s)=\sum_{\rm UV}(g_j/\mu)^{-s}-\sum_{\rm IR}(g_j/\mu)^{-s}$. Each UV term is nonincreasing in $s$ and each IR term strictly increasing, so $f$ is strictly decreasing. As $s\to+\infty$ an IR term diverges, so $f\to-\infty$; as $s\to-\infty$ the IR terms tend to $0$ and each UV term is at least $1$, so $f>0$ eventually. Hence one zero, and $f(0)=n_{\rm UV}-n_{\rm IR}$ gives its sign. (ii) $\Delta$ is a sum of terms of one sign. (iii) $g_j\le\Tr G=\sum_k|\mathbf a_k|^2\le19(1-r_b^2)=18(1-\bar c_b)$ by Theorem~\ref{fr:thm:spread}; parallel vectors give rank at most one. (iv) $\zeta_G(s)^{-1/s}=g_1\big(m_1+\sum_{g_j>g_1}(g_1/g_j)^s\big)^{-1/s}\to g_1$, with $m_1$ the multiplicity of $g_1$.
\end{proof}

\begin{proposition}[Spectral entropy is monotone]\label{fr:prop:entropy}
Let $p_j(t)=e^{-tg_j}/\Theta_G(t)$ and $S(t)=-\sum_jp_j\log p_j$. Then $S(t)=\log\Theta_G(t)+t\langle g\rangle_t$ and
\[
\frac{dS}{dt}=-t\operatorname{Var}_t(g)\le0,
\]
with equality for some $t>0$ if and only if all $g_j$ are equal. Moreover $S(0)=\log n$ and $S(t)\to\log m_1$ as $t\to\infty$.
\end{proposition}
\begin{proof}
$-\log p_j=tg_j+\log\Theta_G$, so $S=t\langle g\rangle_t+\log\Theta_G$. Since $\frac{d}{dt}\log\Theta_G=-\langle g\rangle_t$ and $\frac{d}{dt}\langle g\rangle_t=-\operatorname{Var}_t(g)$, $\frac{dS}{dt}=\langle g\rangle_t-t\operatorname{Var}_t(g)-\langle g\rangle_t$. The limits follow from $p_j(0)=1/n$ and $p_j(t)\to\mathbf 1\{g_j=g_1\}/m_1$.
\end{proof}

\begin{remark}
The derivative is minus a variance, vanishing exactly when the frame is isotropic on its span; Perelman's entropy, defined as an observable in this manuscript, has derivative minus a squared deviation, vanishing on solitons. The resemblance is formal: here there is no manifold, no flow of metrics and no comparison theorem. With at most three eigenvalues, the root of Proposition~\ref{fr:prop:gramroot} records only whether $\mu$ splits the spectrum and on which side more eigenvalues lie.
\end{remark}

\subsection*{The UV/IR discriminant on block fibres}\label{uvir:sec}
Unlike the rest of this section, this subsection concerns fibre measures, not the $19$-tuple of one bond. It applies the discriminant of Proposition~\ref{fr:prop:gramroot} to the weighted Laplacian of a block fibre. Its relation to the frame Gram matrix is not established.

\paragraph{Setting.} Fix $k$ and coarse data $V$. Let $F_V=\pi^{-1}(V)\cap\mathcal G(Q)$ with the metric induced from $\mathrm{SU}(N)^{E}$, $d_F=\dim F_V$, and
\[
\nu_V=Z_V^{-1}e^{-W_V}\,d\mathrm{vol}_F,\qquad W_V=S+\Psi,\quad\Psi=\tfrac12\log\det G,
\]
the conditional fibre law given by the coarea formula. Put $L_V=-\Delta_F+\nabla W_V\cdot\nabla$ on $L^2(\nu_V)$, with Neumann condition on $\partial F_V$.

\noindent\textbf{(F)} $F_V$ is compact and connected, and $W_V$ is smooth and bounded on it. Then $L_V$ has discrete spectrum $0=\lambda_0<\lambda_1\le\lambda_2\le\cdots$.

\begin{definition}[UV/IR discriminant]\label{uvir:def}
For $\mu>0$ and $s>d_F/2$, put $\Delta_V(s)=\sum_{\lambda_j\ge\mu}\lambda_j^{-s}-\sum_{0<\lambda_j<\mu}\lambda_j^{-s}$. The root \emph{escapes} if $\Delta_V$ has no real zero in $(d_F/2,\infty)$.
\end{definition}

\begin{proposition}[The UV/IR root detects the gap]\label{uvir:prop:detect}\emph{(proved, under \textup{(F)})}
$\Delta_V$ has a real zero in $(d_F/2,\infty)$ if and only if $\lambda_1<\mu$, and the zero is then unique. Thus the root escapes if and only if $\lambda_1(L_V)\ge\mu$.
\end{proposition}
\begin{proof}
By Weyl's law, $\sum_j\lambda_j^{-s}$ converges for $s>d_F/2$ and diverges as $s\downarrow d_F/2$. There are finitely many IR terms, so the UV sum tends to $+\infty$ there. If $\lambda_1\ge\mu$, then $\Delta_V>0$. Otherwise $f(s)=\mu^s\Delta_V(s)$ is strictly decreasing: each UV term $(\lambda_j/\mu)^{-s}$ is nonincreasing, and each IR term is strictly increasing and tends to $\infty$. Also $f\to+\infty$ as $s\downarrow d_F/2$ and $f\to-\infty$ as $s\to\infty$.
\end{proof}

\begin{proposition}[Curvature implies escape]\label{uvir:prop:BE}\emph{(proved; standard Bakry--\'Emery)}
Suppose $\mathrm{Ric}_{F_V}+\mathrm{Hess}\,W_V\ge\kappa>0$ on $F_V$, and $\partial F_V$ is empty or locally convex. Then $\mathrm{Ent}_{\nu_V}(f^2)\le\tfrac2\kappa\,\mathbb E_{\nu_V}|\nabla f|^2$ and $\lambda_1\ge\kappa$. If $\kappa\ge\mu$, the root escapes.
\end{proposition}

\begin{remark}[What is and is not known about the curvature]\label{uvir:rem:curv}
For the single-site fibre $\mathbb{CP}^{N-1}$, Theorem~\ref{thm:lsi} gives $\mathrm{Ric}\ge N$, so the condition reads $\lambda_{\min}(\mathrm{Hess}\,S)\ge\kappa-N$; pointwise it fails for a large nonconstant weight. For the block fibre $F_V$ three terms are \emph{not computed}: (a) $\mathrm{Ric}_{F_V}$, which contains second-fundamental-form terms of $F_V\subset\mathrm{SU}(N)^E$ by the Gauss equation; (b) $\mathrm{Hess}\,\Psi$; (c) the convexity of $\partial\mathcal G(Q)$ inside $F_V$.
\end{remark}

\paragraph{Hypothesis (UV/IR$_\kappa$).} There is $\kappa>0$ such that, for every $a\le a_*$, every $k\le k_c(a)$, every finite set of blocks $R$ and all data outside $R$, the conditional fibre law on $R$ satisfies the hypothesis of Proposition~\ref{uvir:prop:BE} with this $\kappa$. By Proposition~\ref{uvir:prop:detect} its read-out is uniform escape of the UV/IR root for every $\mu\le\kappa$. \textbf{Status: false as stated} on every trajectory with $\beta(a)\to\infty$ (Theorem~\ref{at:uvir}).

\begin{proposition}[UV/IR to \textup{(X3)}]\label{uvir:prop:X3}\emph{(conditional)}
Assume \textup{(UV/IR$_\kappa$)} for $k<k_c(a)$, and that $S_k$ is quasi-local with exponentially decaying interaction. Then \textup{(X3)} of Theorem~\ref{w:thm:crossred} holds.
\end{proposition}
\noindent\emph{Status.} This is the route of Stroock and Zegarlinski: logarithmic Sobolev inequalities uniform over all subregions and all boundary data give exponential decay of conditional covariances and influences. Its extension to gauge fibres with quasi-local effective interactions is not proved in this paper, and quasi-locality is itself (U$^*$)(iii).

\begin{theorem}[Spatial decay of conditional fibre covariance]
\label{uvir:thm:HScov}\emph{(proved, given (i)--(iv))}
Let $\Lambda$ be a finite subset of a graph of bounded degree, with
graph distance $d$. Suppose the conditional fibre is a Riemannian
product
\[
  \mathcal F_\Lambda=\prod_{x\in\Lambda}\mathcal F_x,
  \qquad
  g_{\mathcal F_\Lambda}=\bigoplus_{x\in\Lambda}g_x,
\]
and let
\[
  d\nu_V(\xi)
  =Z_V^{-1}e^{-\Psi_V(\xi)}
       \,d\operatorname{vol}_{\mathcal F_\Lambda}(\xi)
\]
be the conditional measure at coarse field $V$.
Assume either that each $\mathcal F_x$ is compact without boundary,
or that the product fibre has a regular boundary equipped with
Neumann boundary conditions and the boundary is convex in the
Bakry--\'Emery sense required for the Helffer--Sj\"ostrand covariance
representation and the stated one-form gap.
Let $\mathscr L_V^{(1)}$ denote the self-adjoint Helffer--Sj\"ostrand
one-form operator,
\[
  \mathscr L_V^{(1)}
  =
  \nabla^*\nabla
  +\operatorname{Hess}_{\mathcal F_\Lambda}\Psi_V
  +\operatorname{Ric}_{\mathcal F_\Lambda},
\]
with its corresponding operator domain and boundary conditions.
Suppose the following hold uniformly in $V$, $\Lambda$, the lattice
spacing, and the blocking scale.
\begin{enumerate}
\item[(i)] (Uniform one-form gap)
There exists $\gamma_*>0$ such that
\[
  \mathscr L_V^{(1)}\succeq \gamma_* I.
\]
\item[(ii)] (Product block decomposition)
The one-form Hilbert space decomposes as
\[
  \mathcal H^{(1)}
  =\bigoplus_{x\in\Lambda}\mathcal H_x.
\]
The product metric implies that $\nabla^*\nabla$ and the Ricci
endomorphism act componentwise. In particular, they commute with
multiplication by block-dependent scalar weights.
\item[(iii)] (Finite-range mixed Hessian bound)
There is an interaction range $R<\infty$ such that
\[
  (\mathscr L_V^{(1)})_{xy}=0
  \qquad\text{if }d(x,y)>R,\quad x\ne y,
\]
and
\[
  J_*:=
  \sup_{x\in\Lambda}
  \sum_{\substack{y\in\Lambda\\y\ne x}}
  \left\|
    \partial_x\partial_y\Psi_V
  \right\|_\infty
  <\infty.
\]
Here the off-diagonal blocks are precisely the mixed-Hessian
multiplication operators. Assume the corresponding row and column
bounds, so that the weighted-conjugation estimate below holds.
\item[(iv)] (Finite-range observable gradients)
For each $x\in\Lambda$, let $F_x$ be a smooth observable whose
fibre gradient is supported in the radius-$R_F$ neighbourhood
\[
  B_{R_F}(x)=\{z\in\Lambda:d(x,z)\le R_F\}.
\]
Assume the componentwise bounds
\[
  \bigl\|\mathbf 1_z\nabla F_x\bigr\|_{L^2(\nu_V)}
  \le C_F
  \qquad (z\in B_{R_F}(x)),
\]
uniformly in all parameters.
\end{enumerate}
Choose $\mu>0$ such that
\[
  J_*\bigl(e^{\mu R}-1\bigr)
  \le \frac{\gamma_*}{2}.
  \tag{KP4}
\]
Then
\[
  \left\|
    \mathbf 1_x(\mathscr L_V^{(1)})^{-1}\mathbf 1_y
  \right\|
  \le
  \frac{2}{\gamma_*}e^{-\mu d(x,y)}
  \qquad(x,y\in\Lambda).
  \tag{KP5}
\]
Consequently,
\[
  \boxed{
  \left|\operatorname{Cov}_{\nu_V}(F_x,F_y)\right|
  \le
  \frac{2C_F^2}{\gamma_*}
  |B_{R_F}|^2 e^{2\mu R_F}
  e^{-\mu d(x,y)}.
  }
  \tag{KP6}
\]
Here $|B_{R_F}|$ denotes a uniform upper bound on the cardinality
of the radius-$R_F$ balls.
\end{theorem}
\begin{proof}
Fix $x\in\Lambda$ and define the positive block-weight operator
\[
  W_x^\mu\big|_{\mathcal H_z}
  =e^{\mu d(x,z)}I_{\mathcal H_z}.
\]
The product metric ensures that the componentwise differential
part $\nabla^*\nabla$ commutes with $W_x^\mu$. The diagonal
multiplication blocks also commute with it. Thus the commutator
comes only from the mixed-Hessian blocks.
By the finite-range and row/column bounds,
\[
 \left\|
 W_x^\mu\mathscr L_V^{(1)}(W_x^\mu)^{-1}
 -\mathscr L_V^{(1)}
 \right\|
 \le J_*(e^{\mu R}-1)
 \le \frac{\gamma_*}{2}.
\]
The resolvent identity and (i) therefore give
\[
 \left\|
 \left(
 W_x^\mu\mathscr L_V^{(1)}(W_x^\mu)^{-1}
 \right)^{-1}
 \right\|
 \le \frac{2}{\gamma_*}.
 \tag{KP5a}
\]
Since
\[
 \left(
 W_x^\mu\mathscr L_V^{(1)}(W_x^\mu)^{-1}
 \right)^{-1}
 =
 W_x^\mu(\mathscr L_V^{(1)})^{-1}(W_x^\mu)^{-1},
\]
its $(y,x)$ block is
\[
 e^{\mu d(x,y)}
 \mathbf 1_y(\mathscr L_V^{(1)})^{-1}\mathbf 1_x.
\]
Taking this block in (KP5a) yields
\[
 \left\|
 \mathbf 1_y(\mathscr L_V^{(1)})^{-1}\mathbf 1_x
 \right\|
 \le
 \frac{2}{\gamma_*}e^{-\mu d(x,y)}.
\]
Self-adjointness of $(\mathscr L_V^{(1)})^{-1}$ implies equality
of the norms of its $(x,y)$ and $(y,x)$ blocks. Hence (KP5)
follows in the stated orientation.
The Helffer--Sj\"ostrand covariance representation gives
\[
 \operatorname{Cov}_{\nu_V}(F_x,F_y)
 =
 \left\langle
   \nabla F_x,
   (\mathscr L_V^{(1)})^{-1}\nabla F_y
 \right\rangle_{L^2(\nu_V)}.
\]
Writing $S_x=B_{R_F}(x)$ and $S_y=B_{R_F}(y)$, this becomes
\[
 \sum_{z\in S_x}\sum_{w\in S_y}
 \left\langle
   \mathbf 1_z\nabla F_x,\,
   \mathbf 1_z(\mathscr L_V^{(1)})^{-1}
      \mathbf 1_w\nabla F_y
 \right\rangle.
\]
For $z\in S_x$ and $w\in S_y$, the triangle inequality gives
\[
 d(z,w)\ge d(x,y)-2R_F.
\]
Using (KP5) and the componentwise gradient bounds, each summand
is bounded by
\[
 \frac{2C_F^2}{\gamma_*}
 e^{-\mu d(z,w)}
 \le
 \frac{2C_F^2}{\gamma_*}
 e^{2\mu R_F}e^{-\mu d(x,y)}.
\]
There are at most $|B_{R_F}|^2$ summands. Summing proves (KP6).
\end{proof}
\begin{remark}[Application to coarse-field derivatives]\label{uvir:rem:HSapp}
Suppose
\[
  F_x(\xi)=D_{V_x}\Psi_V(\xi)[u_x]
\]
depends on fibre variables within distance $R_F$ of $x$, rather
than only on the fibre variable at $x$. Then its gradient is
supported in $B_{R_F}(x)$, and the theorem applies provided the
componentwise gradient bound in (iv) holds for the full
conditional potential. In particular, $\Psi_V$ must include all
coarea, chart-Jacobian, and other measure-density contributions.
The resulting covariance constant carries the factor
$|B_{R_F}|^2e^{2\mu R_F}$.
\end{remark}
\begin{remark}[Scope of the product assumption]\label{uvir:rem:HSscope}
The theorem does not apply directly to a non-product constrained
fibre whose defining constraints couple different blocks. In
particular, if the actual fibre is a domain such as
$\mathcal G(Q)$ with boundary $\partial\mathcal G(Q)$, one must
establish the required product structure, or independently prove
the corresponding weighted-conjugation commutator estimate and
the Neumann boundary contribution. Boundary convexity is needed
for the asserted one-form gap and covariance representation; it
does not follow from the product metric alone.
\end{remark}
\noindent\emph{Status.} Theorem~\ref{uvir:thm:HScov} is a proved implication: on a product fibre, the uniform one-form gap (i) gives exponential decay of conditional covariances, which is the covariance half of the route in Proposition~\ref{uvir:prop:X3}. Hypothesis (i) is the one-form form of \textup{(UV/IR$_\kappa$)} and is open along the trajectory; by Lemma~\ref{w:lem:hessneg} it can hold only where curvature compensates the negative directions of $\operatorname{Hess}\Psi_V$, and at weak coupling it requires the cancellation of Remark~\ref{uvir:rem:coarse}. The constrained gauge fibre is not a product (Remark~\ref{uvir:rem:HSscope}), so Proposition~\ref{uvir:prop:X3} remains conditional and its extension to gauge fibres remains open.

\begin{remark}[Coarse level: \textup{(X2)} and \textup{(J1)}]\label{uvir:rem:coarse}
Apply the same discriminant to the coarse measure on $\mathrm{SU}(N)^{E_{k_c}}$ with weight $W=\beta_{k_c}S_{k_c}+\Phi_Q$. Uniform escape over subregions would give exit mixing in place of \textup{(X2)}, by the same conditional route. The curvature condition is
\[
\mathrm{Ric}_{\mathrm{SU}(N)^{E}}+\beta_{k_c}\,\mathrm{Hess}\,S_{k_c}+\mathrm{Hess}\,\Phi_Q\ \ge\ \kappa .
\]
Away from its minima $\mathrm{Hess}\,S_{k_c}$ has negative directions, so at weak coupling $\beta_{k_c}\mathrm{Hess}\,S_{k_c}$ is negative of order $\beta_{k_c}$ there, and the condition can hold only if $\Phi_Q$ cancels it. That is the open cancellation estimate, (MF) and \textup{(J1)} of Remark~\ref{rem:roadmap-inputs-summary}. The UV/IR test makes the obstruction exact; it does not remove it. \textup{(X1)}, \textup{(J4)} and \textup{(J5)} are not touched.
\end{remark}

\subsection*{The multiscale linking principle}\label{fr:sec:mlp}
The stencil operates at the lattice scale: by Remark~\ref{fr:rem:core} it registers only sheets within two lattice spacings of its paths. The physical question concerns a core of thickness $\rho$ and loops of size $\ell$ with $a\ll\rho\ll\ell$, and ratio $\eta=\rho/\ell$. Let $U^{(\rho)}$ be the configuration smoothed by the Wilson gradient flow at flow time $\rho^2/8$, let $\mathcal W_\ell$ be a fixed family of contractible loops of physical size $\ell$, and for $SU(2)$ put
\[
s_{\ell,\rho}(\gamma;U)=\operatorname{sgn}\operatorname{Tr}W\big(\gamma;U^{(\rho)}\big),\qquad \mathfrak o_{\ell,\rho}(a)=\mu_a\big(s_{\ell,\rho}(\gamma)=-1\big),\qquad\gamma\in\mathcal W_\ell .
\]
Both are gauge invariant. By Lemma~\ref{fr:lem:linkflip} applied to $U^{(\rho)}$, a centre twist of $U^{(\rho)}$ whose sheet misses $\gamma$ and links it an odd number of times reverses $s_{\ell,\rho}(\gamma)$ whenever $\Tr W\ne0$.

\begin{conjecture}[Multiscale linking principle]\label{fr:conj:mlp}
For $\eta=\rho/\ell$ in a fixed interval $(\eta_0,\eta_1)\subset(0,1)$, $\liminf_{a\to0}\mathfrak o_{\ell,\rho}(a)\ge c(\eta)>0$.
\end{conjecture}

\begin{remark}[Status and scope of the principle]\label{fr:rem:mlp}
(i) Corollary~\ref{fr:cor:vortex} is the proved lattice-scale case ($\rho\sim a$, the stencil's pair loops): a linking sheet creates disagreement and no frame separation. For general $(\ell,\rho)$ no frame statement is proved. (ii) The principle is necessary for an area law at scale $\ell$ but not sufficient: a positive probability of sign reversal is a first-moment statement, and correlated reversals can cancel, so an area law also needs the reversals over disjoint patches of the minimal surface to decorrelate. The gauge-invariant form of the combined statement without a pinned edge (Remark~\ref{rem:edge}(iv)) is $\hyperref[core:T]{(\mathfrak T)}$. (iii) A definition through sheets $\Sigma\in\mathcal C_\rho$ ranging over all admissible sheets, rather than through the field, would not depend on $U$, since some admissible sheet links any loop of size $\ell\gg\rho$.
\end{remark}

\subsection*{Diagnostics}\label{fr:sec:diag}
\begin{remark}[A diagnostic programme: evidence, not proof]\label{fr:rem:diag}
Fix $\ell$, take spacings $a_j\downarrow0$ along the trajectory and Wilson measures $\mu_j$ on a torus of fixed physical size, $SU(2)$.
\begin{enumerate}
\item[(D1)] \emph{Path agreement.} Test $\inf_j\mu_j(\bar c_b\ge c^*)\ge1-\varepsilon$, $c^*=184.0625/342$, which is $r_b\ge\frac34$. Failure means bonds leave the working regime with positive probability; the coarse variable stays defined while $r_b>0$ (Lemma~\ref{fr:lem:polar}), but the frame estimates lose their margin.
\item[(D2)] \emph{Flux parity.} Measure $1-z_T=2\nu_T\{e\cdot k\ \text{odd}\}$ (Corollary~\ref{ct:cor:parity}) and $\rho_2^T(a_j)$. This needs the twisted partition functions (Corollary~\ref{cor:mustuse}). A decay $\rho_2^T(a_j)\to0$ is evidence against $\hyperref[core:T]{(\mathfrak T)}$.
\item[(D3)] \emph{Effective mass.} $m_{\rm eff}(t)=\tau^{-1}\log\big(C_F(t)/C_F(t+\tau)\big)\ge m_F$ (Proposition~\ref{ct:prop:meff}). If $\inf_tm^{(j)}_{\rm eff}\to0$, $\hyperref[core:G]{(\mathfrak G)}$ fails for $F$; a plateau cannot certify a gap (Remark~\ref{ct:rem:latetimes}).
\item[(D4)] \emph{Influence proxy.} For loops of size $\ell$ in block $\xi$ and a centre flip $\tau^z_\eta$ of a neighbouring block, $\hat A_{\xi\eta}=\|\mathcal L(X_\xi\mid\tau^z_\eta)-\mathcal L(X_\xi)\|_{TV}\le A_{\xi\eta}$, so $\hat\alpha_j=\sum_{\eta\ne\xi}\hat A_{\xi\eta}\le\alpha_\Lambda(\Phi^{(a_j)})$. If $\hat\alpha_j\ge1$, Hypothesis~\ref{ct:hyp:V2} fails for that box; $\hat\alpha_j<1$ is inconclusive. Stencil loops would be nearly blind (Remark~\ref{fr:rem:core}).
\end{enumerate}
Each test is one-sided. A positive outcome on all four places the theory in the confining, gapped row of Theorem~\ref{ct:thm:classify}; it does not supply the uniform bounds.
\end{remark}

\subsection*{Scope}\label{fr:sec:scope}
\begin{remark}[What the section establishes]\label{fr:rem:scope}
All results are algebraic identities and inequalities in the $19$-tuple of one bond. They hold at every spacing, in every volume and for every boundary condition, because the lattice enters only through that tuple. They establish three things. The frame map is well defined, gauge covariant and analytic on the good set. The separation of the frames is bounded above by the mean disagreement of the paths, through the XNOR identity. And the uniform separation target of item~(d) of the stencil audit cannot hold on any domain that contains coincident paths, in particular on $\mathcal D^{\rm good}$. The statements concern configurations, not the Wilson measure $\mu_a$. How much weight $\mu_a$ gives to the region near $r_b=1$, and how that weight depends on $\beta(a)$, is a question about the measure.
\end{remark}

\begin{remark}[Three collapses]\label{fr:rem:collapses}
Three different collapses occur in this work, and they should not be identified. (i) \emph{Frame collapse} (Theorem~\ref{fr:thm:collapse}): one bond, fixed spacing, algebraic. (ii) \emph{Faddeev--Popov floor}: on the constant-Cartan stratum the lowest Faddeev--Popov eigenvalue at distance $t$ from the Gribov horizon is $\lambda_{\min}=tk$ with $k=2\pi/L$, a scale that vanishes as the volume grows. A local floor does not control the transfer-matrix gap (Proposition~\ref{ct:prop:floor}), and in the maximal-tree gauge there is no Faddeev--Popov operator (Remark~\ref{ct:rem:V2gauge}). (iii) \emph{Zeno collapse} (Proposition~\ref{w:prop:zenotrivial}): per-scale losses that are uniformly summable in lattice units close the decimation product onto the trivial theory. The first is a statement about the stencil geometry, the second about a gauge-fixing operator, the third about the renormalization trajectory.
\end{remark}
\noindent Two questions that belong here, a determinant that detects a loss of spectral weight, and the conditions under which a set of configurations may be excised along a flow, are answered in \S\ref{lp:sec}.

\subsection*{Ledger}
\begin{center}\small
\begin{tabular}{@{}p{0.62\linewidth}p{0.3\linewidth}@{}}
Polar factor, frame moments, gauge covariance (Lemmas~\ref{fr:lem:polar}--\ref{fr:lem:gauge}) & proved\\
XNOR identity in frame form, spread identity (Proposition~\ref{fr:prop:xnor}, Theorem~\ref{fr:thm:spread}) & proved\\
Separation bounded by disagreement; necessary condition on domains (Corollaries~\ref{fr:cor:sepbound}, \ref{fr:cor:necessary}) & proved\\
Good set: excision, analyticity, compactness (Proposition~\ref{fr:prop:good}) & proved\\
Coaxial locus and the explicit coaxial tuple (Propositions~\ref{fr:prop:coaxial}, \ref{fr:prop:noconverse}) & proved; values computed\\
Frame collapse (Theorem~\ref{fr:thm:collapse}) & proved\\
Frame Gram bounds (Proposition~\ref{fr:prop:gram}) & proved\\
Linking flips the agreement; centre configurations; vortex creates disagreement (Lemmas~\ref{fr:lem:linkflip}, \ref{fr:lem:centre}, Corollary~\ref{fr:cor:vortex}) & proved\\
Gram UV/IR root; spectral entropy (Propositions~\ref{fr:prop:gramroot}, \ref{fr:prop:entropy}) & proved\\
UV/IR root detects the fibre gap; curvature implies escape (Propositions~\ref{uvir:prop:detect}, \ref{uvir:prop:BE}) & proved\\
(UV/IR$_\kappa$); UV/IR to (X3) (Proposition~\ref{uvir:prop:X3}); coarse curvature (Remark~\ref{uvir:rem:coarse}) & false as stated (Theorem~\ref{at:uvir}); conditional; open\\
Multiscale linking principle (Conjecture~\ref{fr:conj:mlp}) & open\\
Diagnostic programme (Remark~\ref{fr:rem:diag}) & evidence only\\
\end{tabular}
\end{center}

\section*{Strategy of the argument}
\paragraph{Method.} The argument is constructive. It starts from the lattice theory, runs the blocking tower of Theorem~\ref{thm:exact} to the crossover scale, and analyses what the tower produces. It is not a global proof by contradiction. Its steps follow the pattern of a geometric flow: a monotone quantity, a non-collapsing estimate, a dichotomy, a controlled interruption, compactness with a classification of limits, and a local contradiction.
\begin{enumerate}[label=\textup{(\arabic*)},itemsep=1pt]
\item \emph{Invariant.} The twist ratio $z$ is exactly invariant under blocking (Theorem~\ref{thm:exact}). It is a martingale, not merely monotone, and it is the quantity that keeps the coarse analysis under control.
\item \emph{Non-collapsing.} At every scale $a\le a_*$ the fibre log-Sobolev constant $2/N$ (Theorem~\ref{thm:lsi}) and the Gram bounds $\frac1{19}\le D_bD_b^*\le\frac{16}{171}$ (Proposition~\ref{w:prop:gram}) are uniform in $a$ and in the exterior. The coarse map does not degenerate.
\item \emph{Dichotomy.} Each coarse bond is good or curved (Proposition~\ref{w:prop:dichotomy}). Local estimates are made on the good branch.
\item \emph{Controlled interruption.} The crossover is a finite window of $O(1)$ nonperturbative steps, from $a_*$ to the physical scale. Its ultraviolet end is the admissible construction at $a_*$. Its middle is the open window \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}, written as finitely many one-step statements in \S\ref{sec:windowstep}.
\item \emph{Compactness and classification.} Subsequential limits exist (Proposition~\ref{w:prop:limits}(a)). They fall into three classes (Corollary~\ref{w:cor:classify}). The elimination of the two degenerate classes is conditional (Proposition~\ref{w:prop:elim}).
\item \emph{Local contradiction.} Theorem~\ref{thm:nocollapse}(i) shows that the fibre-level hypotheses cannot force positive flux tension. It is a non-implication between hypotheses, proved by a flat $\Z_N$ model with the same fibre laws. It does not concern limits of the Wilson theory.
\end{enumerate}
Steps (1)--(3), and the existence and classification of limits in (5), are proved. Step (4), the elimination in (5), and the inputs collected in \S\ref{sec:axiomC} are conditional, as stated where each is used.

\noindent The Yang--Mills and mass-gap statements are the destination of the programme. The Roadmap (\hyperref[sec:roadmap]{``Roadmap: the problems and the theorems they complete''}) lists, for each conclusion of Theorem~\ref{core:thmII}, the theorem that proves the implication and the final obligations \textup{(O1)}--\textup{(O7)} still open.

\section*{The main argument in brief}\addcontentsline{toc}{section}{The main argument in brief}
This outline sorts the results by status and gives one reference for each. Notation, the full dependency map and the uniformity checklist are collected in the appendices (\S\S\ref{w:sec:index}, \ref{sec:map}, \ref{sec:uniformity}).

\paragraph{I. Lattice theorems, proved at every spacing and coupling.}
\begin{enumerate}[label=\textup{I.\arabic*},itemsep=1pt,leftmargin=2.2em]
\item \emph{Exact transport.} The twist ratio is a reverse martingale along the blocking tower and is unchanged by blocking (Theorem~\ref{thm:exact}).
\item \emph{Flux sectors.} The twist ratios are the Fourier transform of a probability law on $\Z_N^3$ (Theorem~\ref{thm:fluxmeasure}). Screening of the twist and suppression of the charged sectors are equivalent with explicit constants (Lemma~\ref{lem:twistfe}, Theorem~\ref{thm:screenstatus}). The condensation rate equals the electric gap, ${\rhoT}=\min_{e\ne0}(E_e-E_0)/L_3$ (Theorem~\ref{w:thm:rho2}, Remark~\ref{rem:rateprefactor}).
\item \emph{Fibre geometry.} Fibre log-Sobolev constant $2/N$ (Theorem~\ref{thm:lsi}), Gram bounds for the $19$-path map (Proposition~\ref{w:prop:gram}), the equivariant chart (Lemma~\ref{w:lem:chart}).
\item \emph{Strong coupling.} Clustering, gap and the Tomboulis--Yaffe rate at small $\beta$ (Theorem~\ref{w:thm:TY}).
\item \emph{Continuum.} Subsequential, reflection-positive limits of the spatially flowed Wilson-loop functionals exist, with dyadic translation and cubic symmetry. A spacing-uniform lattice gap, if available, passes to the reconstruction (Proposition~\ref{w:prop:limits}). Nontriviality, full $O(4)$ symmetry and the local field content are not established. The continuum target is a compatible state on the local block algebras. Its subsequential existence, reflection positivity and dyadic symmetries are proved (Theorem~\ref{w:thm:blockstate}). Compatibility across scales holds if the limiting laws do not charge the singular set of the coarse map. Reconstruction on $\R^4$ with a gap is Theorem~\ref{w:thm:OSR4}, conditional on (T), (E4), (Clus) and (NT).
\item \emph{Obstructions.} Effective actions are never convex (Lemma~\ref{w:lem:hessneg}). None of the crossover inputs holds at the bare scale (Theorem~\ref{thm:Dposition}). Block data do not determine the flux sector (Theorem~\ref{thm:nogo}). Twist screening is neither perturbative nor local (Lemma~\ref{lem:flattwist}, Theorem~\ref{thm:screenstatus}).
\end{enumerate}

\paragraph{II. Routes and their inputs.} Each item is a route to $\hyperref[core:T]{(\mathfrak T)}$ or $\hyperref[core:G]{(\mathfrak G)}$ of \hyperref[core:sec]{``The standing axioms and the two theorems''}, or an input to such a route (Proposition~\ref{core:prop:routes}).
\begin{enumerate}[label=\textup{II.\arabic*},itemsep=1pt,leftmargin=2.2em]
\item \emph{Spectral isolation at the block scale, route \textup{(P)}.} \textup{\hlink{def:axiomC}{(I1)}}--\textup{\hlink{def:axiomC}{(I3)}} give \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} at $\ell_\diamond$ (Theorem~\ref{thm:dobclosure}). Then Theorem~\ref{w:thm:PIgap} gives clustering and a transfer-matrix gap, uniformly in $a$ and the volume (Corollary~\ref{cor:collapsed}(a)). Route \textup{(Q)}: \textup{\hlink{w:hyp:P1}{(P1$'$)}} alone at a physical scale gives the same, with rate $b/\ell$ (Theorem~\ref{thm:final}). It is equivalent to uniform exponential clustering (Theorem~\ref{w:thm:P1clus}), so route \textup{(Q)} is the passage from clustering to the gap.
\item \emph{Continuum isolation.} Proposition~\ref{prop:contgap}, given \textup{\hlink{def:OL}{(OL)}}. Here \textup{\hlink{def:OL}{(OL)}}$\Leftarrow$\textup{(BI)}$\Leftarrow$\textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}}$+$\textup{(BL)} (Propositions~\ref{prop:OLfromBI}, \ref{prop:BIren}).
\item \emph{Flux tension and area law.} These need a separate input, because the gap does not imply tension (Theorem~\ref{thm:nogo}). The input is either the slab inputs \textup{\hlink{def:axiomC}{(I5)}}, \textup{\hlink{def:axiomC}{(I6)}} (Theorem~\ref{thm:axiomC}(ii)) or \textup{\hlink{w:hyp:P1}{(P1$'$)}} with \textup{\hlink{w:hyp:P2}{(P2)}} in the untwisted sector alone (Theorem~A); the vacuum part of \textup{\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}} in both sectors adds only the Tomboulis--Yaffe rate (Proposition~\ref{w:prop:twistedaddon}). Then Proposition~\ref{prop:torusroute}(iii) gives the area law.
\item \emph{Finite window.} \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} and \textup{(R3)} can be replaced for the gap by a uniform bound \textup{\hlink{uv:P0}{(P$_0$)}} at $a_*$, $K$ one-step window statements and a scalar check (Corollary~\ref{cor:finitewindow}). Convergence then enters only in identifying the limit.
\item \emph{Relative-holonomy sandwich.} The twist free energy lies between the two endpoint mean action increments, corrected by the relative entropies of the relative-holonomy laws (Theorem~\ref{thm:reductionC}), at every coupling. Its minoration needs those entropies to exceed the twisted mean deficit, with no graft events or pointwise costs.
\item \emph{Boundary influence through the window.} \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} at the block scale and \textup{(BL)} follow from the box form of the window data, $K$ fibre-mixing bounds \textup{(FM$_k$)}, and quasi-locality \textup{(Q$_*$)} at the weak-coupling entry scale $a_*$ (Theorem~\ref{thm:reductionB}). So \textup{\hlink{def:OL}{(OL)}} for renormalized fields reduces to finitely many block-variable estimates plus one ultraviolet composite-operator statement.
\item \emph{Shortest route: one estimate.} \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)}, a bound on the free-boundary activities at one physical scale, gives the gap, the area law and electric-flux tension at every spacing, and in every subsequential continuum limit of the flowed loops (Theorem~\ref{rt:thm:Aex}, Corollary~\ref{w:cor:P1gap}). It supplies \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} for one family. Any other representation satisfying both does the same; \textup{\hlink{w:hyp:P1}{(P1$'$)}} alone gives only the gap. None of \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}, the slab inputs, the twisted sector or \textup{\hlink{def:OL}{(OL)}} is needed. The caveats are stated after the corollary.
\item \emph{Gap chain (status).} On route \textup{(Q)}, the gap is reached through \textup{\hlink{w:hyp:P1}{(P1$'$)}} alone, which is uniform clustering \textup{(UC)} (Theorem~\ref{w:thm:P1clus}), so these are one open estimate and not two. It would follow from uniform decay of fine-link covariances when only the coarse field outside is fixed, which is (X3) of Theorem~\ref{w:thm:crossred} (with the whole exterior fixed it is Lemma~\ref{lem:twoblockmix}). In physical units that decay is the open node; in units of the box (UC) is proved (Theorem~\ref{cp:P1}). It needs a uniform spectral gap for the conditioned fine measure, with constants independent of $a$, $L$ and the exterior, because the Poincar\'e inequality alone bounds a covariance by gradients with no distance in it. Two further steps are missing: the coarse measure must equal the pushforward of the fine one (identity (P-F)), and the conditional mean must depend on the exterior with controlled decay. The Hessian route is excluded at bare coupling, where its constant changes sign, and the Dobrushin route is not available at $\beta_{k_c}=O(1)$. Each link is stated above with its hypotheses. Each has a falsifier: a fixed exterior at which the fine block fails to mix, or a thin-loop covering that cannot be uniform with one constant.
\end{enumerate}

\paragraph{Gap programme and confinement programme.} The routes split into two programmes, set out in \S\ref{rt:sec}.
\begin{itemize}[itemsep=1pt,leftmargin=*]
\item \emph{Gap.} Route \textup{(P)} of II.1, the hybrid conditional-covariance route (Theorem~\ref{w:thm:hybrid}, Remark~\ref{w:rem:hybridroute}) and the mixed-activity route (Proposition~\ref{w:prop:MAgap}) give the gap without \textup{\hlink{w:hyp:P1}{(P1$'$)}} and without an area law. Their inputs are block-level mixing along the trajectory, or a mixed-source activity bound; none is established there.
\item \emph{Confinement, and both together.} \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)}, the headline estimate; more generally \textup{\hlink{w:hyp:P1}{(P1$'$)}} with \textup{\hlink{w:hyp:P2}{(P2)}} (Theorem~A); or the slab inputs of II.3. \textup{\hlink{w:hyp:P1}{(P1$'$)}} alone has no confinement content; the two together, for the same activities, do. On the free-boundary route they follow from one estimate, (TD-SD$_{\mathrm c}$) (Corollary~\ref{w:cor:P1c}), which already contains the area law (Theorem~\ref{rt:thm:circ}). So the gap obtained through that estimate passes through confinement (Corollary~\ref{rt:cor:import}); this does not show that the gap requires confinement.
\end{itemize}
The gap does not imply tension (Theorem~\ref{thm:nogo}), so progress on the first programme does not settle the second.

\paragraph{Annotation to II.7 (Shortest route; no status change).} Item II.7 rests on \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)}, or on \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} for another family. For a multiscale construction the tree reduces the latter to one statement: a convergent, locally invariant multiscale expansion of $\mu_W$ at scale $\ell$, uniformly in $a$ (Remark~\ref{w:rem:construction}(iv)). Centre covariance is built into the construction; convergence is what remains. Three primitive defects are open, and they are listed separately. \emph{(D1) Covariance in a dynamic environment.} Each step is covariant only if its Gaussian reference is centred at the unique covariant fibre minimizer. That needs the nonlinear part of (BP$_\ell$) (Remark~\ref{w:rem:laplace}(iv); Remark~\ref{w:rem:P2rest}). \emph{(D2) The crossover scale.} At $\beta_k=O(1)$ the fibre activities are of order one, so the perturbative bounds fail. The tree states that bad bonds can have density of order one (Remark~\ref{w:rem:laplace}(iv)), but Proposition~\ref{w:prop:twosided}(ii)--(iii) bound the good-bond probability and do not establish this; the bad-bond bound of item (i) is not small at $\beta_k=O(1)$. Also \hlink{w:hyp:P1}{(P1$'$)} cannot hold with $\ell\propto a$ (Hypothesis~\ref{w:hyp:P1}). \emph{(D3) Convergence halves.} The neutral half (BB$_\ell$) and the charged half (LOC$^{\mathrm c}_\ell$) of the convergence statement are both open (Remark~\ref{w:rem:fourkinds}; Theorem~\ref{w:thm:LOCtoP2}). The Dobrushin route would give the gap without \hlink{w:hyp:P1}{(P1$'$)}, through Theorem~\ref{thm:dobclosure}, but hypothesis~\ref{hyp:Ddiamond} is itself open at the crossover, so this route is not closed.

\paragraph{III. Imported.} The continuum construction \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} is cited, not proved here (Remark~\ref{rem:citedCI}).

\paragraph{IV. Problems for the reader.} After Proposition~\ref{core:prop:routes}, the open statements are $\hyperref[core:T]{(\mathfrak T)}$, $\hyperref[core:G]{(\mathfrak G)}$, $\hyperref[core:R]{(\mathfrak R)}$ and $\hyperref[core:S]{(\mathfrak S)}$ on the trajectory; Theorem~\ref{core:thmII} derives its conclusions (i)--(iii) from them. The one-estimate route replaces the first two by \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)}, which is the headline open problem of the paper (\hyperref[core:headline]{statement and status}). The list below records what the other routes still need. The inputs \textup{\hlink{def:axiomC}{(I1)}}--\textup{\hlink{def:axiomC}{(I9)}} are listed in Definition~\ref{def:axiomC}. After the reductions above, four independent kinds of statement remain:
\begin{itemize}[itemsep=0pt]
\item ultraviolet control at $a_*$ in both sectors;
\item the crossover input at $\ell_\diamond$, of which \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} is the weakest form;
\item a tension input;
\item non-triviality \textup{\hlink{def:axiomC}{(I8)}}.
\end{itemize}
The renormalized quasi-locality \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} is a candidate to join the first. The statements of Theorem~\ref{core:thmII} are to be read with these inputs.

\paragraph{Theorem architecture.} Appendix~\ref{app:arch} arranges the results as eight statements $\mathsf T_A$--$\mathsf T_H$, with the proved and open part of each and their dependencies.

\paragraph{V. Evidence.} The canaries (Remark~\ref{rem:canaries}) are the geometric ultraviolet canary of Lemma~\ref{w:lem:chart} and the torelon ratio $\Delta/(\sigma L_3)$ at four spacings. Further evidence comprises the relative-holonomy covariance near the reducible locus (Remark~\ref{rem:rhcnum}) and the sharp Jacobian constant (Remark~\ref{w:rem:jacobian}(iii)). These are finite checks, not proofs.

 No theorem of this paper uses them.

\section{The model, scales, and the crossover}
\paragraph{Organization.} Section~1 fixes the model, the scales and the crossover. Section~2 introduces the center-twist observables, the density $\rho_2$ and the non-circular order of the argument; Section~3 reduces the lower bound on twist ratios to finitely many coarse variables. Section~4 records stability and frustration, and Section~5 treats the crossover, including the exact blocking identities for the twist ratio (\S\ref{sec:exact}). Sections~6 and~7 give the second-derivative route and the exact cancellation of volume terms. Sections~8--10 contain the functional inequalities, Section~11 their consequences for composite observables, and Section~12 the thermodynamic limit, reconstruction and the main theorem. Section~13 records free-energy asymptotics, including the two-dimensional flow, Section~14 the numerical record, and Section~\ref{sec:uniformity} the uniformity checklist.

\subsection{Lattice setting}
The model is the lattice theory of Wilson \cite{Wil74}, in the Euclidean formulation of \cite{OS78,Sei82}. It is defined on the discrete torus
\[
\mathbb T^4_{L,a}=(a\Z/L\Z)^4
\]
with ultraviolet cutoff $a$ and infrared cutoff $L\gg\ell$. Configurations are $SU(N)$ link variables $U=\exp(aA)$ with $A\in\mathfrak{su}(N)$, and the dynamics is governed by a plaquette action $S^{(a)}$ at inverse coupling $\beta$. We work throughout in the regime
\[
\beta>\beta_c,\qquad\beta\sim2N/g_0^2,
\]
where $a\to0$ corresponds to $g_0\to0$.

\begin{definition}[Physical block and twist surface]\label{def:block}
A block $Q_\ell$ is a cube of physical side $\ell\asymp\Lambda^{-1}$ with $\ell$ fixed and $\ell/a\to\infty$. Inside $Q$ we fix a plaquette surface $P_*\subset Q$ with
\[
|P_*|\sim\ell^2/a^2\quad(\text{microscopic}),\qquad|P_*^{\mathrm{coarse}}|=O(1)\quad\text{after }k_c\text{ RG steps},
\]
where $k_c$ is defined by $b^{k_c}a=\ell$, $b>1$. The number of coarse link variables intersecting $Q_\ell$ stays bounded as $a\to0$.
\end{definition}

\subsection{Renormalization flow and the crossover scale}
\hdl{v, vi}{Exact blocking preserves every twist ratio (Theorem~\ref{thm:exact}), and the crossover is one inequality in one finite box (Theorem~\ref{vo:thm}).}
The exact renormalization group acts by block averaging with scale factor $b>1$, in the sense of \cite{Bal87,Bal88b}. At step $k$:
\[
\ell_k=b^ka,\qquad g_k=\text{running coupling at }\ell_k,
\]
\[
g_{k+1}^{-2}=g_k^{-2}-\beta_0\log b+O(g_k^2),\qquad\beta_0=2b_0=\frac{11N}{24\pi^2},\quad b_0=\frac{11N}{48\pi^2},
\]
the one-loop beta function for the pure $SU(N)$ theory \cite{GW73,Pol73}; the running of the bare coupling along a continuum sequence of Wilson lattice theories is established in \cite{OAI26,YMG26} (\S\ref{sec:established}). The effective action:
\[
S^{(k)}_{\mathrm{eff}}[A]=\frac1{2g_k^2}\|dA\|^2+V_k(A),
\]
where $V_k$ contains gauge-fixing, ghosts, and the irrelevant operators generated by the flow. There is a crossover index $k_c$:
\[
g_{k_c}=O(1),\qquad\beta_{k_c}=O(1),\qquad\ell_{k_c}\sim\Lambda^{-1},
\]
at which $O(g_k^2)$ no longer controls the flow: perturbation theory breaks down. Crucially, the number of steps through the crossover is finite:
\[
K=k_c-k_0=O(1)
\]
for any $k_0$ where $g_{k_0}\ll1$ but $\ell_{k_0}$ is already almost physical. This is because $g^{-2}$ evolves additively by $\log b$: to go from $g_{k_0}^{-2}\gg1$ to $g_{k_c}^{-2}=O(1)$ requires $K\sim g_{k_0}^{-2}/(\beta_0\log b)$, but if $k_0$ is chosen so $g_{k_0}^{-2}=O(1)/(\text{small})$, then $K=O(1)$. In physical terms, $Q_\ell$ contains only $O(1)$ decades of scales near $\Lambda^{-1}$.

\begin{remark}[Why the crossover bound cannot be multiplicative in scalar form]\label{rem:mult}
The object that must be preserved through the crossover is exponentially small in the bare coupling:
\[
z_k\sim\exp\Big(-\frac C{g_k^2}\Big)\sim(a\Lambda)^{\mathrm{power}},
\]
which is $O(g_k^2)$-flat: its Taylor series in $g_k^2$ at $0$ is identically zero. It is invisible to any finite order in perturbation theory. Any scalar recursion of the form
\[
F_{k+1}\le\theta F_k+C,\quad0<\theta<1,\ C=O(1);\qquad z_{k+1}\ge A_kz_k-B_k,\quad B_k\gg z_k,
\]
is useless: the additive $C$ or $B_k$ dominates the exponentially small $z_k$ and drives the bound to triviality. What is required is a relative contraction,
\[
F_{k+1}\le(1-\varepsilon_k)F_k,\qquad z_{k+1}\ge(1-\varepsilon_k)z_k,
\]
with no additive loss. One cannot get this from iterating a perturbative bound. This is why compactness on $SU(N)^{O(1)}$ is the right tool. After $k_c$ steps, the block $Q_\ell$ carries only a bounded number of $SU(N)$ variables; $SU(N)^{O(1)}$ is compact, $V_{k_c}$ is continuous on it, and the Haar measure is finite. Multiplicative upper and lower bounds then follow from continuity and compactness at each fixed $a$, not from iterating $g_k^2$ estimates. Compactness of the domain gives a finite bound for each $a$; uniformity in $a$ requires a bound on the family $(V^{(a)}_{k_c})_a$, a uniform sup bound or equicontinuity, which is the content of \textup{(R2)} and \textup{(U)}. That is the only way to transport a factor $\exp(-1/(\beta_0g_0^2))$ intact through $K=O(1)$ nonperturbative steps.
\end{remark}

\begin{lemma}[Crossover stability]\label{lem:crossstab}
On $SU(N)^{O(1)}$, the $k\to k+1$ map for $k\in[k_0,k_c]$ satisfies
\[
\inf\rho_{k+1}\ge(1-\varepsilon(b))\inf\rho_k
\]
for the twist free-energy density $\rho_k$, with $\varepsilon(b)\to0$ as $b\to1^+$.
\end{lemma}
For the twist ratio itself the relative contraction holds with $\varepsilon_k=0$ exactly, at every step and for every blocking: the ratio is a martingale of the blocking tower, and what each step changes is only the way it is written as an effective twist action. This is Theorem~\ref{thm:exact} below.

\paragraph{The invariant and the density.} The argument is organized by one invariant functional and one density. The invariant is the twist ratio $z=Z^{(z)}/Z^{(1)}$: along the blocking tower it is carried by the reverse martingale $r_k=\E[e^{-Y}\mid\G_k]$ with $\E r_k=z$ at every depth and for every admissible scheme (Theorems~\ref{thm:exact} and~\ref{thm:towerfull}). Two monotone quantities bracket it: $\E[Y_k]$ is nonincreasing and $\E^{(z)}[Y_k]$ nondecreasing in $k$, with $\E^{(z)}[Y_k]\le F=-\log z\le\E[Y_k]$, and the gaps are relative entropies (Theorem~\ref{thm:exact}(ii),(iii)). The invariant has two uses. It transports: no step of the flow can lose any part of $z$, so a lower bound on $z$ proved at one depth holds at every depth, and the crossover needs no step-by-step estimate on the twist ratio itself. It selects the scale: the depth at which to prove the bound is chosen freely, and is taken to be $k_c$, where the coarse variables live on the compact $SU(N)^{O(1)}$ (Theorem~\ref{thm:equiv}). The invariant does not control the density. Conservation of $z$ says nothing about how $-\log z$ grows with the area of the twist, so positivity of the flux density ${\rhoT}$ is a separate statement. Theorem~\ref{thm:nocollapse} shows that it cannot be deduced from fibre-level hypotheses, \textup{(H$^\star$)} included; the inputs of Theorem~\ref{thm:umbrella} are what supply it.

\subsection{Detailed conventions for the block analysis}\label{w:sec:setting}
The objects of \S\S1.1--1.2 are restated here in the form used from \S\ref{w:sec:rg} on: $\Lambda=\mathbb T^4_{L,a}$, $\beta=2N/g_0^2$, and the crossover depth $k_c$ with $\ell_{k_c}=\ell$ are as there.

\subsubsection{Lattice and action}
Let $\Lambda=(a\Z/L\Z)^4$ be a periodic lattice of spacing $a$ with $n=L/a$ sites per side; more generally we allow sides $L_0,\dots,L_3$ and write $n_\mu=L_\mu/a$. Direction $0$ is Euclidean time. Link variables $U_l\in SU(N)$ carry normalized Haar measure, and for an oriented plaquette $p$ we write $U_p$ for the ordered product around $p$. Put
\[
\sigma(U)=1-\tfrac1N\Re\Tr U\in[0,2],\qquad S(U)=\beta\sum_p\sigma(U_p),\qquad \beta=\frac{2N}{g_0^2},
\]
and $\mu=Z^{-1}e^{-S}\prod_ld\Haar(U_l)$. We use the Hilbert--Schmidt norm $|X|=(\Tr X^*X)^{1/2}$ and the bi-invariant metric $\langle X,Y\rangle=-\Tr XY$ on $\mathfrak{su}(N)$, with geodesic distance $d(\cdot,\cdot)$. For unitary $U$,
\begin{equation}\label{w:eq:sigma}
|U-\mathbf 1|^2=2N\sigma(U),\qquad \sigma(U)\le\frac{d(U,\mathbf 1)^2}{2N},
\end{equation}
since $|e^{i\theta}-1|\le|\theta|$ eigenvalue by eigenvalue.

\subsubsection{Scales}
Let $\ell_k=b^ka$ be the renormalization scales, $g_k$ the running coupling, and $b_0=11N/(48\pi^2)$, $b_1$ the first two coefficients of the beta function. The asymptotic-freedom trajectory is
\[
a\Lambda_{\mathrm{YM}}=\exp\Big(-\frac{1}{2b_0g_0^2}\Big)(b_0g_0^2)^{-b_1/(2b_0^2)}\big(1+O(g_0^2)\big),\qquad \beta(a)=4Nb_0\log\frac1{a\Lambda_{\mathrm{YM}}}\big(1+o(1)\big).
\]
Fix $g_*>0$ small. Let $k_*$ be the first step with $g_{k_*}\ge g_*$, $a_*=\ell_{k_*}$, and $k_c$ the step with $\ell_{k_c}=\ell$, a fixed physical scale. Then $k_*\sim\log(1/a)$, while $K=k_c-k_*$ and $\ell/a_*$ are bounded independently of $a$. Ultraviolet statements concern the steps $k<k_*$, where $g_k$ is small; the \emph{crossover} is the window $k_*\le k\le k_c$.

\subsubsection{Twists}
Let $z=e^{2\pi i/N}$. A \emph{twist} is a cochain $\omega\in C^2(\Lambda;\Z_N)$, and
\[
S^\omega(U)=\beta\sum_p\sigma\big(z^{\omega(p)}U_p\big),\qquad Z^\omega=\int e^{-S^\omega}\prod_l d\Haar(U_l),\qquad z^\omega=Z^\omega/Z^0.
\]
For distinct directions $\mu,\nu$ and fixed $t,c$, the \emph{'t~Hooft twist} $\omega_T=\omega^{(\mu\nu)}_T$ is the indicator of the $(\mu,\nu)$-plaquettes based at points with $x_\mu=t$, $x_\nu=c$, for all values of the other two coordinates. It satisfies $\delta\omega_T=0$ but is not a coboundary, and we write $z_T=Z^{\omega_T}/Z^0$; $z^{[k]}_{\mu\nu}$ denotes the ratio for $k\,\omega_T$. Unless stated otherwise $(\mu,\nu)=(0,3)$, so the twist sheet extends over $(x_1,x_2)$, and $\mathbb T^2_{03}$ denotes the $(0,3)$-coordinate torus with the cellular projection $\mathrm{pr}$, under which $\omega_T=\mathrm{pr}^*\mathbf 1_{f_0}$ for a face $f_0$.

\begin{remark}[Flux sectors in a connected configuration space]\label{w:rem:fluxconnected}
Since $SU(N)$ is compact, connected and simply connected, $SU(N)^{\Lambda_1}$ is connected and the Wilson action is bounded. A twist therefore does not split the link space into components. It is implemented by the modified weight $S^\omega$ on the plaquettes where $\omega\ne0$. The flux sectors are nevertheless well defined in pure gauge theory, labelled by the class of $\omega$ in $H^2(\mathbb T^4;\Z_N)$ (Lemma~\ref{w:lem:class}), and dually by the electric fluxes of Theorem~\ref{thm:fluxmeasure}. No matter field, and hence no reduced charge, is needed. Connectedness of $SU(N)^{\Lambda_1}$ does not remove the sectors.
\end{remark}

Two kinds of block occur, and they must not be confused.
\begin{itemize}[leftmargin=*]
\item An \emph{embedded block} $Q\subset\Lambda$ of physical side $\ell$, with exterior configuration $\eta$; its conditional measure $\mu_{Q,\eta}$ enters the coarse-variable reduction of \S\ref{w:sec:reduction}.
\item A \emph{periodic block} $Q_{\mathrm{per}}$, the periodic lattice with the sides of $Q$, twisted by its full $(0,3)$-stack; $z^{\mathrm{per}}_Q$ is its twist ratio. It is used for twist costs.
\end{itemize}
For an embedded block and a twist $\omega$ supported on plaquettes $\mathcal S_Q$ that contain a link of $Q$, $z_Q^\omega(\eta)=Z^\omega_Q(\eta)/Z^0_Q(\eta)=\mathbb E_{Q,\eta}[e^{-Y}]$ with $Y=S^\omega-S^0$.

\subsection{Theorem and hypothesis ledger}\label{sec:ledger}
The pipeline is: center twists and the density $\rho_2$ (\S2) $\to$ coarse reduction at the crossover scale (\S3) $\to$ the exact blocking tower and the crossover window (\S5) $\to$ single-block and volume functional inequalities (\S\S8--10) $\to$ isolation, decay and the area law (\S11) $\to$ thermodynamic control and reconstruction (\S12).
\begin{center}\small
\begin{tabular}{@{}>{\raggedright}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.5\textwidth}@{}}\toprule
proved in the stated generality & proved under named inputs\\\midrule
Exact tower, Theorem~\ref{thm:exact}; equivalence of the closures, Theorem~\ref{thm:equiv}; averaged dilute gas, Theorem~\ref{thm:avgdilute}; coarse weight on $E_{\mathrm{osc}}$, Proposition~\ref{prop:coarseweight}; fibre inequality, Theorem~\ref{thm:lsi} & Closures, Theorems~\ref{thm:closeH1}--\ref{thm:closeH2}: Condition~\ref{cond:S} (clauses 1--2 proved on $E_{\mathrm{osc}}$), Hypothesis H; Theorem~\ref{thm:closeH3}: \textup{(Eg)}, \textup{(Mg)}, \textup{(Off)}\\
$19$-path coarse field, Gram and coarea bounds, \S\ref{w:sec:stencil} & Main results, Theorem~\ref{thm:main}: inputs as stated part by part there; part (iii) also \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}}\\
$\rho_2=$ flux tension, Theorem~\ref{w:thm:rho2}; flux $\Leftrightarrow$ charged-loop decay, Theorem~\ref{w:thm:fluxloop} & Hybrid target, Theorem~\ref{w:thm:hybrid}: \hlink{w:hyp:Ustar}{(U$_*$)} and \hlink{w:hyp:flat}{(Flat$_\diamond$)} or \hlink{w:hyp:PIstar}{(PI$_*$)}\\
Dobrushin locus under decimation, Theorem~\ref{w:thm:dobdecim}; \textup{(AC2)}, Corollary~\ref{w:cor:AC2decim} & Reduction to one reference theory, Theorem~\ref{thm:uvclose}: \textup{(R)}, Proposition~\ref{prop:LF}(a)--(d), two inequalities for $\Phi_\infty$\\
Strong coupling in four dimensions, Theorems~\ref{w:thm:Ustrong}, \ref{w:thm:4dchain} & Transfer to the continuum, Proposition~\ref{prop:contgap}: \textup{\hlink{def:OL}{(OL)}}, \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}}\\
Two dimensions, Theorems~\ref{w:thm:2dconv}, \ref{w:thm:2dlimit}; flux-sector measure, Theorem~\ref{thm:fluxmeasure} & Flux tension from entry, Proposition~\ref{prop:superadd}: superadditivity defect $c<m_{\mathrm{SM}}/a_\diamond$\\\bottomrule
\end{tabular}
\end{center}
The status of every named condition is in \S\ref{sec:map}, the single status table of the paper.

\subsubsection{The inputs in umbrella form}\label{sec:umbrella}
A natural candidate for a single input is \textup{(H$^\star$)}: at a physical scale $\ell\asymp\Lambda^{-1}$, the single-block fibre law on $\mathbb{CP}^{N-1}$ satisfies a log-Sobolev inequality uniformly in the block constraints, and the coarse map of \S\ref{w:sec:stencil} has a right inverse with Gram bounds uniform in $a$. The first proposition shows that \textup{(H$^\star$)} is already a theorem. The second shows that it cannot carry the conclusions. The third gives the umbrella form that does carry them.

\begin{proposition}[\textup{(H$^\star$)} holds]\label{prop:Hstar}
\textup{(a)} For a fibre spin based at an interior site, the conditional fibre law is the invariant measure $\pi$ for every exterior, and $\Ent_\pi(F^2)\le\frac2N\E_\pi|\nabla F|^2$ (Theorem~\ref{thm:lsi}(a),(c)). \textup{(b)} On the good set of each coarse bond, the $19$-path map has the right inverse $R$ with $\frac1{19}\le D_bD_b^*\le\frac{16}{171}$, uniformly in $a$ (Proposition~\ref{w:prop:gram}).
\end{proposition}

\begin{theorem}[\textup{(H$^\star$)} does not carry the conclusions]\label{thm:nocollapse}
\textup{(i)} No set of hypotheses that refers only to fibre laws, the coarse map and the block law implies ${\rhoT}>0$. \textup{(ii)} \textup{(H$^\star$)} does not imply the second inequality of \eqref{eq:twoineq}.
\end{theorem}
\begin{proof}
(i) In the construction of Theorem~\ref{thm:nogo}, the added flat $\Z_N$ field is invisible to the coarse map. The fibre laws, the Gram operators and the block law are those of the original theory, while $E_e=E_0$ for every $e$. (ii) \textup{(H$^\star$)} holds at every spacing by Proposition~\ref{prop:Hstar}. In the weak-coupling regime that Proposition~\ref{prop:LF}(a) imposes at scales $a'\le a_1$, the second inequality fails by Corollary~\ref{cor:dobtension}.
\end{proof}

\begin{theorem}[Umbrella form]\label{thm:umbrella}
Assume:
\begin{itemize}
\item \phantomsection\label{led:UV}\textup{(UV)}: \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}, and the covariant ultraviolet representation \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} at $a_*$ on the twisted and untwisted torus (Hypothesis~\ref{hyp:BR});
\item \textup{(IR)}: \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} with a constant $\lambda$ for every block specification at $a_*$, and $\sup_k\alpha_m(\Phi_k)\le A$;
\item \phantomsection\label{led:CI}\textup{(CI)}: the continuum input \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} and \textup{\hlink{def:OL}{(OL)}} of \S\ref{sec:established}.
\end{itemize}
Assume also \textup{(L-exp)}: Lemmas~\ref{lem:SMK}--\ref{lem:iterate} and Propositions~\ref{prop:blockarea} and~\ref{prop:blocksector} hold for block interactions with exponentially decaying tails, with constants depending on the decay rate. Then:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item spectral isolation holds on route \textup{(P)}, with $m_A\ge m_{\mathrm{SM}}/a_*$, by Theorem~\ref{w:thm:PIgap} and Proposition~\ref{prop:contgap};
\item for $L_1,L_2\ge(2N_0+2R_0+2)a_*$, ${\rhoT}\ge\min\big(\sigma_{\mathrm{blk}}m_*/(m_*+c),\,\theta/a_*^2\big)>0$, uniformly in $a$ and $L_3$, by Theorems~\ref{thm:BR} and~\ref{thm:bridge};
\item the continuum statements of Theorem~\ref{thm:main}(iii) hold.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) is Theorem~\ref{thm:main}(i) on route (P). (ii): \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} gives \textup{(TW$_q$)} for $\Phi_{\mathrm{eff}}$ with $\sigma_{\mathrm f}=\theta/a_*^2$ (Theorem~\ref{thm:BR}). By \textup{(L-exp)}, Proposition~\ref{prop:blocksector} applies to $\Phi_{\mathrm{eff}}$, and Theorem~\ref{thm:bridge} gives the bound. (iii) is Theorem~\ref{thm:main}(iii).
\end{proof}
\begin{remark}[The umbrella has two inputs]\label{rem:umbrella}
\textup{\hlink{led:UV}{(UV)}} lives where the coupling is small and is of the type established for the untwisted torus in \cite{Bal87,Bal88b,Bal89a,Bal89b}. Its twisted-torus form is (TB) of \S\ref{sec:balaban}. \textup{(IR)} lives at the physical scale, where the coupling is of order one. Theorem~\ref{thm:nocollapse} shows that \textup{(IR)} cannot be replaced by a fibre-level condition. Finite-size mixing conditions are open in the interaction norm. Given convergence $\Phi_k\to\Phi_\infty$ \textup{(R3)}, \textup{(IR)} therefore reduces, for all large $k$, to a finite-size condition for the single limiting specification $\Phi_\infty$. \textup{(L-exp)} is a technical extension of \S\ref{sec:slabunique}. A sufficient form of \textup{(IR)} at a fixed physical scale is \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}, Dobrushin's condition for the limiting block interaction (Theorem~\ref{thm:dobclosure}). Part (iv) of Theorem~\ref{thm:main} keeps its own input, an event $B$ with constants $(p_0,\bar C)$ (Theorem~\ref{thm:avgdilute}).
\end{remark}

\begin{corollary}[The collapsed umbrella]\label{cor:collapsed}
\textup{(a)} Assume \textup{\hlink{led:UV}{(UV)}}, \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} (Hypothesis~\ref{hyp:Ddiamond}) with constants $\delta,\gamma$, convergence \textup{(R3)} in $\|\cdot\|_{\sharp,\gamma}$ (Theorem~\ref{thm:dobclosure}), and \textup{\hlink{led:CI}{(CI)}}. Then conclusions \textup{(i)} and \textup{(iii)} of Theorem~\ref{thm:umbrella} hold with $a_*$ replaced by $\ell_\diamond$. Neither \textup{(IR)} nor \textup{(L-exp)} is assumed.

\textup{(b)} Assume in addition \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} at $\ell_\diamond$, with block interaction $\Phi^{(a)}_\diamond$, $\epsilon\le\epsilon_0(d)$ so small that $C\epsilon\le\varepsilon'$ in Proposition~\ref{prop:Hgamma}(b), $\kappa\ge\kappa_0+2\theta'+1$ and $\kappa>\kappa_0+\gamma+2$; and \textup{(L-exp$'$)}: Lemmas~\ref{lem:cubecoupling}--\ref{lem:iterate} and Propositions~\ref{prop:blockarea}, \ref{prop:blocksector} hold for interactions satisfying \textup{(H$_\gamma$)}, with constants depending only on $(d,M,A,m',\gamma)$. Then conclusion \textup{(ii)} holds with $a_*$ replaced by $\ell_\diamond$. (As stated for all such interactions, \textup{(L-exp$'$)} is false, Remark~\ref{dz:rem:rel}(d). The proof uses it for $\Phi_{\mathrm{eff}}$ only, and is to be read with \textup{(L-exp$'$)} assumed for $\Phi_{\mathrm{eff}}$.)
\end{corollary}
\begin{proof}
(a) Theorem~\ref{thm:dobclosure}. (b) Part (a) supplies route \textup{(P)} at $\ell_\diamond$. Theorem~\ref{thm:BR} at $\ell_\diamond$ gives \textup{(TW$_q$)} for $\Phi_{\mathrm{eff}}=\Phi^{(a)}_\diamond+\Xi$. Proposition~\ref{prop:Hgamma}(b) gives \textup{(H$_\gamma$)} for $\Phi_{\mathrm{eff}}$, uniformly in $a\le a_0$. By \textup{(L-exp$'$)}, Proposition~\ref{prop:blocksector} applies to $\Phi_{\mathrm{eff}}$, and Theorem~\ref{thm:bridge} gives the bound.
\end{proof}
\noindent\textbf{Status of the ledger items.} In (b), \textup{(TW$_q$)} is conditional on \textup{(BR$_\kappa$)}, and \textup{(L-exp$'$)} is open. In (a), route \textup{(P)} waits for \textup{(P$_1'$)}.

\noindent In (b) the mixing part of \textup{(L-exp)} is a consequence of \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}; Lemma~\ref{lem:finitedifftail} is the tailed form of the first of the slab lemmas, and \textup{(L-exp$'$)} asks for the remaining ones. The representation \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} at $\ell_\diamond$ carries twist covariance through the window; it is an input in place of \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} at $a_*$ for this conclusion.

\begin{remark}[The breakdown of slab independence]\label{rem:slabbreak}
The tailed forms of Lemmas~\ref{lem:cubecoupling}--\ref{lem:iterate} follow from Lemma~\ref{lem:finitedifftail} by the same truncation at distance $r/2$; the collar of radius $R_0$ is replaced by exponentially weighted exterior bonds, and the conditions on $a_1(N)$, $a_2(N)$ still hold for large $N$. The obstruction is in Proposition~\ref{prop:blockarea}. Its rate $\kappa$ is proportional to the number $K_3$ of slabs because, for a finite-range interaction, no term meets two slabs, so the slab configurations $\omega_{S_k}$ are conditionally independent given $\omega_\Gamma$ and the charged factors multiply. With exponentially decaying tails every pair of slabs is coupled and this independence is lost. Conditioning on one slab at a time costs a square root of the accumulated bound at each slab, and the exponent saturates independently of $K_3$. Truncating at a fixed range leaves additive errors of order $e^{-\gamma R}$, independent of $t$, which swamp $e^{-\kappa t}$. Truncating at a range proportional to $t$ reduces the rate to order $L_3/t^2$. Proposition~\ref{prop:blocksector} meets the same obstruction in another form: its transfer operator uses that each term meets at most two consecutive thick slices. The content of \textup{(L-exp$'$)} is therefore a decoupling of the slabs that keeps the charged factors multiplicative, for instance gaps $g$ with $e^{-\gamma g}$ small and a cluster expansion of the inter-slab terms relative to the mixing reference measure supplied by Proposition~\ref{prop:Hgamma}. The inserted inter-slab factors are center-neutral by \textup{(P2$^{\mathrm{loc}}$)}. This is the open problem isolated by Corollary~\ref{cor:collapsed}(b). As a statement about all interactions with \textup{(H$_\gamma$)} and \textup{(P2$^{\mathrm{loc}}$)} it is \emph{false} (Remark~\ref{dz:rem:rel}(d)): one term of size $e^{-\gamma t}$ may join all slabs at once. What stays open is the decoupling for the particular block interactions, and it needs a further property of their tails, for instance the finite filling norm of Theorem~\ref{dz:thm:fill}. Corollary~\ref{cor:collapsed}(a) does not use it.
\end{remark}

\begin{lemma}[Cumulant bounds give exponential concentration]\label{lem:cumconc}
Let $X_1,\dots,X_M\in[0,1]$ with $\E X_i\ge\bar c>0$, and let $N=\sum_iX_i$. Suppose the joint cumulants of the $X_i$ satisfy
\[
\textup{(RC$_M$)}\qquad|\kappa_n(N)|=\Big|\sum_{i_1,\dots,i_n}\kappa(X_{i_1},\dots,X_{i_n})\Big|\le M\,n!\,A^n\qquad(n\ge2).
\]
Then for $0<\delta<\bar c$ and $s_\delta=\min\{\delta/(8A^2),1/(2A)\}$,
\[
\P\big(N\le(\bar c-\delta)M\big)\le e^{-I(\delta)M},\qquad I(\delta)=\tfrac34\,\delta\,s_\delta .
\]
\end{lemma}
\begin{proof}
For $0<s<1/A$, $\log\E e^{-s(N-\E N)}=\sum_{n\ge2}\frac{(-s)^n}{n!}\kappa_n(N)\le M\sum_{n\ge2}(As)^n=M\frac{A^2s^2}{1-As}$. Since $\E N\ge\bar cM$, Markov's inequality gives $\P(N\le(\bar c-\delta)M)\le\exp(-s\delta M+MA^2s^2/(1-As))$. At $s=s_\delta$ one has $As\le\frac12$ and $A^2s^2/(1-As)\le2A^2s^2\le\delta s/4$.
\end{proof}
\noindent A uniform lower bound on the means gives no concentration by itself. If $X_1=\dots=X_M=B$ with $B$ Bernoulli$(\bar c)$, then $\P(N=0)=1-\bar c$ for every $M$. Lemma~\ref{lem:cumconc} needs (RC$_M$) with $A$ independent of $M$, a statement about all orders of connected correlation.

\begin{proposition}[Gaussian lower tail from the Dobrushin condition]\label{prop:kulske}
Let $\mu$ be a Gibbs measure on a finite or countable set of sites with standard Borel single-site spaces, and let its Dobrushin matrix $C$, in the convention of Lemma~\ref{w:lem:dobcov}, have row sums at most $c<1$ and column sums at most $c^{\mathrm t}<1$. For bounded measurable $F$ let $\delta_x(F)$ be its oscillation in the spin at $x$, and suppose $\|\delta(F)\|_{\ell^2}<\infty$. Then for every $r>0$,
\[
\mu(F-\mu F\le-r)\le\exp\Big(-\frac{r^2(1-c)(1-c^{\mathrm t})}{2\|\delta(F)\|_{\ell^2}^2}\Big).
\]
In particular, let $X_1,\dots,X_M\in[0,1]$ be functions of the spins, with $X_i$ depending only on the spins in $S_i$, $|S_i|\le s$, and every site in at most $m$ of the $S_i$. If $\E X_i\ge\bar c$, then for $0<\delta<\bar c$,
\[
\P\big(N\le(\bar c-\delta)M\big)\le\exp\Big(-\frac{\delta^2(1-c)(1-c^{\mathrm t})}{2m^2s}\,M\Big),\qquad N=\sum_iX_i .
\]
If the specification is invariant under a transitive group of translations, as for a translation-covariant block interaction on a torus, then $C_{x+v,y+v}=C_{xy}$ and the column sums equal the row sums, so $c^{\mathrm t}=c$.
\end{proposition}
\begin{proof}
The first bound is \cite[Thm.~1]{Kul03} applied to $-F$, which has the same oscillations. For the second, $\delta_x(N)\le\#\{i:x\in S_i\}\le m$, and $\delta_x(N)\ne0$ only for $x\in\bigcup_iS_i$, a set of at most $sM$ sites, so $\|\delta(N)\|^2_{\ell^2}\le m^2sM$. Since $\E N\ge\bar cM$, the event $N\le(\bar c-\delta)M$ is contained in $N-\E N\le-\delta M$; take $r=\delta M$. For the last statement, $\sum_xC_{xy}=\sum_xC_{x-y,0}=\sum_zC_{z,0}=\sum_zC_{0,-z}$, which is a row sum.
\end{proof}
\noindent Proposition~\ref{prop:kulske} needs no cumulant bound of any order. Its rate is linear in $M$ and Gaussian in $\delta$. It applies to counts that are functions of the spins of a specification satisfying the Dobrushin condition, for instance the block variables at $\ell_\diamond$ under \textup{\hlink{uv:G}{(G)}} and the margin of Corollary~\ref{cor:marginGap}(i). It does not apply to counts that depend on the fine field.

\begin{remark}[Order-$n$ content of Proposition~\ref{prop:Hgamma}, and the concentration route]\label{rem:ordern}
\textup{(i)} \emph{What Proposition~\ref{prop:Hgamma} gives.} Read literally, it gives $(H_\gamma)$, i.e.\ the two-point bound of Lemma~\ref{lem:SMK}: $|\Cov(F,G)|\le(1+8|A_F|/(eA))\|F\|\|G\|e^{-m'd}$ for every cube and every boundary condition. With Theorem~\ref{thm:dobclosure} it also gives the boundary-uniform Poincar\'e inequality \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}}. These are two-point and functional-inequality statements, uniform in boundary data. The proposition gives neither $n$-point cumulant bounds of the form $|\kappa(f_1,\dots,f_n)|\le A^nn!\prod\|f_j\|e^{-m\mathsf T(S_1,\dots,S_n)}$ nor a convergent polymer expansion of the reference measure. Its Dobrushin input is $\alpha^\sharp\le1-\delta$, not smallness, and only smallness yields such an expansion (Remark~\ref{rem:Dposition}). So the concentration theorem obtained by combining Lemma~\ref{lem:cumconc} with Proposition~\ref{prop:Hgamma} and a center-neutral inter-slab expansion is \emph{not} proved. It is conditional on (RC$_M$), or on an all-order expansion of the reference measure, uniform in $a$, $M$ and the boundary and twist data. The Dobrushin input itself is stronger than two-point mixing: by Proposition~\ref{prop:kulske}, it gives a Gaussian lower tail for counts that are functions of the block variables, with no cumulant bound.
\textup{(ii)} \emph{Relative decoupling of the slabs.} This is the repair of Proposition~\ref{prop:blockarea} described in Remark~\ref{rem:slabbreak}. A cluster expansion of the inter-slab factors $f_{ij}=e^{-\Psi_{ij}}-1$, made simultaneously rather than by sequential conditioning, keeps the exponent linear in $K_3$, provided the error is relative, $|\log(\mathcal Z_{K_3}/\prod_i\E F_i)|\le K_3\varepsilon(g)$, and not additive. Its convergence must be measured in the ensemble tilted by the charged factors, $\|f\|_{i,t}=\sup_G|\E[F_i(t)fG]/\E[F_i(t)]|$, uniformly in $t$, with $G$ ranging over a restricted class, such as products of the other slab factors normalized to $\|G\|\le1$, and with $\E[F_i(t)]\ne0$ as a stated hypothesis. Over all bounded $G$ the supremum is useless: $G=\overline{\operatorname{sgn}(F_if)}$ gives at least $\E|F_if|/|\E F_i(t)|$, which grows like the inverse of the charged correlator. This tilted measure is complex in general. Mixing of $\mu_{\mathrm{ref}}$ does not imply mixing of it, and center neutrality \textup{(P2$_{\mathrm{loc}}$)} is necessary but not sufficient. The gap $g$ must be physical. Proposition~\ref{prop:blockarea} uses only an upper bound, so the target can be stated as $|\E_\Phi[FG]|\le C_{F,G}e^{-\kappa't}$ with $\kappa'\ge cK_3$, for $\Phi$ satisfying $(H_\gamma)$; this needs no lower bound on $\E[F_i(t)]$, which vanishes when a slab factor carries the wrong charge. This tilted-norm bound is the content of \textup{(L-exp$'$)}. For all $\Phi$ satisfying $(H_\gamma)$ it is false (Remark~\ref{dz:rem:rel}(d)); for the particular block interactions it is open.
\textup{(iii)} \emph{The density step is proved, with the normalization of Theorem~\ref{thm:dilute}.} The density is defined through $P(\sigma_Q\ne1\mid\eta)=\sum_{w\ne1}z^{(w)}_Q/\sum_wz^{(w)}_Q$ (Definition~\ref{def:rho2}). So the constant is $q_*=(N-1)c_*/(1+(N-1)c_*)$, not $(1+(N-1)c_*)/N$, which normalizes a different quantity. The exceptional-set bound and the average defining $\theta_L$ use the same measure $\mu_L$, so no conditional version is needed for the density. A conditional version is needed for any argument that exposes blocks one at a time.
\textup{(iv)} \emph{The fixed-exterior caveat.} Condition~\ref{cond:M}, and any uniform bound $0\le-\log z_Q(\eta)\le C$ over admissible exteriors, concerns pinned twists. Under \textup{(A)} and \textup{(B)} it is false (Theorem~\ref{thm:edge}, Remark~\ref{rem:edge}(iv)). Theorem~\ref{thm:avgdilute} is the averaged replacement.
\textup{(v)} \emph{From density to area law.} The bound $|W(C;U)|\le C_0e^{-\lambda N_C(U)}$ cannot hold configuration by configuration, since $W(C;U)$ is a normalized trace with no smallness. Suppression arises only after averaging over the sector or center variables. The inequality has to be stated as $|\E[W(C)\mid\mathcal G]|\le C_0e^{-\lambda N_C}$ with $N_C$ measurable with respect to $\mathcal G$. With that, splitting on $\{N_C\ge\bar cM/2\}$ and applying Lemma~\ref{lem:cumconc} gives an area law, under (RC$_M$). If $\mathcal G$ is generated by block variables whose specification satisfies the Dobrushin condition, Proposition~\ref{prop:kulske} replaces Lemma~\ref{lem:cumconc} and (RC$_M$) is not needed for this step. The relative decoupling of (ii) is still needed.
\textup{(vi)} \emph{Differentiated cluster bounds.} Differentiating a hard-core polymer expansion term by term bounds the mixed derivative of the logarithm by $C(q_2+q_1^2)$, if incompatibility does not depend on the parameters and the activities are $C^2$ with a weighted budget. This bounds $M_*$, not $M_*^2$. Expansions with small- and large-field decompositions use indicator functions of field-dependent regions, which violate both conditions unless smooth partitions of unity are used (Proposition~\ref{prop:Rmatch}). The $C^2$ budget itself is an all-field, derivative form of \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}(i) and \textup{(N1)}, and it is open.

\textup{(vii)} \emph{Mean, concentration, and what the reference theorem would have to give.} A pointwise bound $0\le-\log z_Q(\eta)\le C$ gives $z_Q\ge e^{-C}$ and hence \textup{\hlink{cond:M}{(M)}}, a statement about conditional means. It gives no concentration, because the success events of the graft argument involve more than the twist ratio, and because the common-Bernoulli example has equal means and no concentration. Three things the reference theorem could give must be distinguished. \textup{(A)} Two-point mixing. This is what Proposition~\ref{prop:Hgamma} gives, by (i), and it does not suffice. \textup{(B)} All-order cumulants \textup{(RC$_M$)} for $\mu_{\mathrm{ref}}$. This would start the transfer, but the transfer then has to be stable under the counting field: the deformed measure $\propto e^{-tS}\mu$ with $S=\sum_Q(X_Q-\E X_Q)$ is a global deformation by $M$ terms, and its cumulants must stay bounded for $t\in[0,t_0]$ with $t_0$ independent of $M$. \textup{(C)} A convergent polymer expansion of $\mu_{\mathrm{ref}}$ with Kotecký--Preiss margin. Then the counting field changes each activity by $O(t)$ and a standard perturbation of the expansion should give \textup{(RC$_M$)} for the twisted measure with the centre-neutral inter-slab factors, with $A$ depending on the margin. That perturbation argument is not carried out here. Centre neutrality is necessary for it and does not give the bound by itself. Proposition~\ref{prop:Hgamma} is of type (A) as stated, but its Dobrushin hypothesis also gives a fourth type, \textup{(A$'$)}: a Gaussian lower tail for block-measurable counts (Proposition~\ref{prop:kulske}). This settles concentration when the success events are functions of the block variables. It does not settle it for events that depend on the fine field, which still need \textup{(B)} or \textup{(C)}, or conditional concentration given the blocks. The uniform bound $0\le-\log z_Q(\eta)\le C$ over admissible exteriors is also in tension with Theorem~\ref{thm:edge}, as in (iv), so the averaged form is the one to use.
\end{remark}

\begin{remark}[What a proof of \textup{\hlink{cond:M}{(M)}} must bound]\label{rem:Mvariance}
Fix $Q$, $\eta$ and a twist, and put $\langle\cdot\rangle_s$ for the law $\propto e^{-sY_Q}\mu_{Q,\eta}$, $s\in[0,1]$. Then $\frac{d}{ds}\langle Y_Q\rangle_s=-\Var_s(Y_Q)\le0$, and integrating twice gives the exact identity
\[
-\log z_Q(\eta)=\int_0^1\langle Y_Q\rangle_s\,ds=\E_{Q,\eta}[Y_Q]-\int_0^1(1-u)\Var_u(Y_Q)\,du .
\]
\textup{(i)} \emph{(M) is a lower bound on the tilted variance.} By the identity, $z_Q(\eta)\ge c_*$ holds if and only if $\int_0^1(1-u)\Var_u(Y_Q)\,du\ge\E_{Q,\eta}[Y_Q]-\log(1/c_*)$. Upper bounds on $\Var_u(Y_Q)$, uniform or per defect plaquette, push $-\log z_Q$ toward $\E[Y_Q]$ and cannot give \textup{\hlink{cond:M}{(M)}}.
\textup{(ii)} \emph{The mean grows.} For $p\in P_*$ and $\theta=2\pi k/N$, $\sigma(z^kU_p)-\sigma(U_p)=N^{-1}\Re\big[(1-e^{i\theta})\Tr U_p\big]$. On a symmetric torus, charge conjugation gives $\E\Im\Tr U_p=0$, so $\E[Y_Q]=\beta|P_*|(1-\cos\theta)\big(1-\langle\sigma(U_p)\rangle\big)$. By Lemma~\ref{w:lem:plaqenergy}, $\langle\sigma(U_p)\rangle\le C'_N(1+\log\beta)/\beta$. Hence $\E[Y_Q]/|P_*|\sim\beta(1-\cos\theta)\to\infty$ along the trajectory. Near the continuum the plaquettes are close to $\mathbf 1$, and that is what makes the mean per defect plaquette large rather than small. Lemma~\ref{w:lem:affine} gives the corresponding bound on an embedded block.
\textup{(iii)} \emph{Consequence.} \textup{\hlink{cond:M}{(M)}} uniform in $a$ is equivalent to $\int_0^1(1-u)\Var_u(Y_Q)\,du=\E[Y_Q]-O(1)$, of order $\beta|P_*|$. The tilt must therefore carry the measure across a variance of the same order as the mean. A fluctuation bound cannot supply this. It needs a lower bound on the response of the defect energy to the twist. The data of Table~\ref{tab:num:D} show it numerically: $|f'|$ reaches $465$ while $-\log z_Q<1$. This is the same energy--entropy cancellation that Remark~\ref{rem:marginGap}\textup{(v)} needs for \textup{\hlink{uv:G}{(G)}}, in another form. In both cases the uniform-in-$a$ statement is a cancellation between two divergent terms, and bounding either term separately does not prove it.
\textup{(iv)} \emph{The scale of the variance, and where the cancellation lives.} The variance needed in \textup{(iii)} is not anomalous. Each defect plaquette contributes $\Var\big(\beta N^{-1}\Re[(1-e^{i\theta})\Tr U_p]\big)=O(\beta^2\langle\sigma\rangle)=O(\beta)$, so $\Var_u(Y_Q)$ of order $\beta|P_*|$ is the natural extensive size. No sharp crossing in $s$ is required: a slope falling linearly from $+\beta|P_*|$ to $-\beta|P_*|$ has integral $0$. The open content is the near-antisymmetry. Write
\[
-\log z_Q=\tfrac12\int_0^1\big(\langle Y_Q\rangle_s+\langle Y_Q\rangle_{1-s}\big)\,ds .
\]
On a torus, let $\omega=\delta c$ be a coboundary and write $Z_\omega(s)=\int e^{-(1-s)S_0-sS_\omega}$. The substitution $U_l\mapsto z^{-c(l)}U_l$ of Lemma~\ref{w:lem:class} gives $Z_\omega(s)=Z_{-\omega}(1-s)$, and charge conjugation $U\mapsto\bar U$, which preserves Haar measure and maps $S_{-\omega}$ to $S_\omega$, gives $Z_{-\omega}=Z_\omega$. Hence $Z_\omega(s)=Z_\omega(1-s)$, and differentiating, $\langle Y_Q\rangle_{1-s}=-\langle Y_Q\rangle_s$ for every $s$. The antisymmetry defect $\langle Y_Q\rangle_s+\langle Y_Q\rangle_{1-s}$ therefore vanishes identically for coboundaries. $-\log z_Q$ measures only the failure of the twist to be a coboundary: the pinned edge on an embedded block (Theorem~\ref{thm:edge}), or the topological class on a torus (Theorem~\ref{w:thm:TY}). This is the near-antisymmetry about $\lambda=\frac12$ seen in \S\ref{sec:num:twist} and Figure~\ref{fig:num:twist}a. The two cases go in opposite directions. On the torus the defect is exponentially small at strong coupling: $0\le-\log z_T\approx1-z_T\le2n_1n_2e^{-\sigma(\beta)n_0n_3}$. There ${\rhoT}L_3=\lim_{L_0}-L_0^{-1}\log(1-z_T)$ is the decay rate of the defect, not its size. On an embedded block with pinned exterior the defect grows, $-\log z_Q(\eta)\ge\beta s_0|\mathcal C'|-O(|R|\log\beta)$ (Theorem~\ref{thm:edge}), and this is why \textup{\hlink{cond:M}{(M)}} cannot hold at a fixed exterior. The symmetry argument needs charge conjugation, which moves a fixed exterior $\eta$ to $\bar\eta$, so on an embedded block it applies only when $\eta$ is conjugation-invariant or after averaging over $\eta$. A proof of \textup{\hlink{cond:M}{(M)}} in averaged form has to bound this defect, uniformly in $a$.
\textup{(v)} \emph{What averaging over the exterior gives.} Let $\omega$ be supported on plaquettes containing a link of $Q$. The disintegration $\mu=\int\mu_{Q,\eta}\,\mu(d\eta)$ gives the exact identity
\[
\E_\mu\big[z^\omega_Q(\eta)\big]=\frac{Z^\omega}{Z^0},
\]
the twist ratio of the whole torus. By Jensen's inequality, $\E_\mu[-\log z^\omega_Q(\eta)]\ge-\log(Z^\omega/Z^0)$. By the upper bound of Theorem~\ref{thm:avgdilute}, $\E_\mu P(\sigma_Q\ne1\mid\eta_Q)\le\sum_{w\ne1}Z^{w\omega}/Z^0$. If $\delta\omega\ne0$, $Z^\omega/Z^0$ is a 't~Hooft-loop expectation, with the loop along the dual boundary of the twisted plaquettes, of lattice length of order $\ell/a$. Averaging over $\eta$ therefore does not remove the edge cost of Theorem~\ref{thm:edge}. It replaces the cost of a pinned edge by the perimeter cost of an unpinned 't~Hooft loop, and both the averaged twist ratio and the density of Definition~\ref{def:rho2} are bounded above by such expectations. This paper does not settle whether that perimeter cost is uniform in $a$ at fixed physical size. If $\delta\omega=0$ and $\omega$ is homologically trivial, then $Z^\omega=Z^0$ by Lemma~\ref{w:lem:class}, and the averaged ratio is exactly $1$.
\end{remark}

\subsubsection{Action, Hamiltonian and canonical structure}\label{sec:canon}
The clauses below are statements about a small set of objects. This subsection fixes them.

\begin{definition}[Canonical objects]\label{def:canon}
Fix $N\ge2$, the torus $\mathbb T^4_{L,a}$ with time direction $0$, a time slice $\Lambda_s$ with spatial links $E_s$, and a basis $(T^a)$ of $\mathfrak{su}(N)$ with $\Tr T^aT^b=-\tfrac12\delta^{ab}$ and $[T^a,T^b]=f^{abc}T^c$.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=2pt]
\item \emph{Action.} $S_a(U)=\beta\sum_p\sigma(U_p)$ with $\beta=2N/g_0^2$ and $\sigma(U)=1-\frac1N\Re\Tr U$.
\item \emph{Hilbert space and canonical pairs.} $\mathscr H_a=L^2(SU(N)^{E_s},\mathrm{Haar})$. For $l\in E_s$ let $X^a_l$ be the left-invariant vector field $X^a_l\psi(U)=\frac{d}{dt}\psi(U\text{ with }U_l\mapsto U_le^{tT^a})|_{t=0}$, and set $E^a_l=iX^a_l$. The multiplication operators $U_l$ and the $E^a_l$ are the canonical pairs.
\item \emph{Gauss law.} A gauge transformation $g\in SU(N)^{\Lambda_s}$ acts by $(\mathcal G_g\psi)(U)=\psi(g_xU_{xy}g_y^{-1})$. The physical space is $\mathscr H_a^{\mathrm{phys}}=\{\psi:\mathcal G_g\psi=\psi\ \forall g\}$. Its infinitesimal form is $G^a_x\psi=0$, where $G^a_x$ is the generator of $\mathcal G$ at $x$.
\item \emph{Transfer matrix and Hamiltonian.} $\mathsf T_a$ is the transfer matrix of $S_a$ on $\mathscr H_a$ \cite{OS78,Lus77}. In temporal gauge, $\mathsf T_a=V^{1/2}KV^{1/2}$, where $V=e^{-\beta\sum_{p\subset\Lambda_s}\sigma(U_p)}$ is multiplication by the magnetic weight, and $K$ is convolution on each spatial link with $k_\beta(W)=e^{-\beta\sigma(W)}=\sum_Rd_R\,\hat c_R(\beta)\,\chi_R(W)$. The Hamiltonian is $H_a=-a^{-1}\log(\mathsf T_a/\|\mathsf T_a\|)$ on the closed range of $\mathsf T_a$ in $\mathscr H_a^{\mathrm{phys}}$.
\item \emph{Electric flux and the static potential.} $P_e$, $e\in\Z_N^3$, are the spectral projections of the centre transformations $\Omega$ of Lemma~\ref{w:lem:trace}, and $E_e=-a^{-1}\log\|P_e\mathsf T_a\|$. The electric-flux tension is ${\rhoT}=\min_{e\ne0}(E_e-E_0)/L_3$. For the fundamental Wilson loop of an $R\times T$ rectangle, $V(R)=\limsup_{T\to\infty}-T^{-1}\log|\langle W(R\times T)\rangle|$ is the static potential.
\end{enumerate}
\end{definition}

\begin{proposition}[Canonical structure]\label{prop:canon}
In the setting of Definition~\ref{def:canon}:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \emph{Classical limit of the action.} If $U_l=\exp(aA_\mu(x))$ for a smooth $\mathfrak{su}(N)$-valued field $A$, then $S_a(U)=\frac1{4g_0^2}\int F^a_{\mu\nu}F^a_{\mu\nu}\,d^4x+O(a)$, where $F=dA+A\wedge A$.
\item \emph{Commutation relations.} $[E^a_l,E^b_{l'}]=i\delta_{ll'}f^{abc}E^c_l$, $[E^a_l,U_{l'}]=i\delta_{ll'}\,U_lT^a$, and $[U_l,U_{l'}]=0$ entrywise. $\sum_a(E^a_l)^2=-\Delta_l$, the Laplace--Beltrami operator of the bi-invariant metric in which $(T^a)$ is orthonormal, and it acts on the matrix coefficients of an irreducible $R$ by the Casimir $C_2(R)$.
\item \emph{Positivity.} $\hat c_R(\beta)\ge0$ for all $R$, so $K\ge0$ and $0\le\mathsf T_a/\|\mathsf T_a\|\le1$. $\mathsf T_a$ commutes with every $\mathcal G_g$ and with $\Omega$, so $H_a\ge0$ is well defined on $\mathscr H_a^{\mathrm{phys}}$, and $\mathscr H_a^{\mathrm{phys}}=\bigoplus_eP_e\mathscr H_a^{\mathrm{phys}}$ reduces it.
\item \emph{Hamiltonian limit.} On an anisotropic lattice with temporal spacing $a_0\to0$ at fixed $a$ and suitably tuned couplings, the generator of the transfer matrix converges to the Kogut--Susskind Hamiltonian \cite{KS75,Cre77}
\[
H_{\mathrm{KS}}=\frac{g_0^2}{2a}\sum_{l\in E_s}\sum_a(E^a_l)^2+\frac{\beta}{a}\sum_{p\subset\Lambda_s}\sigma(U_p).
\]
The relations of (ii) are the quantization of the Poisson brackets of the continuum phase space in temporal gauge, $\{A^a_i(x),\Pi^b_j(y)\}=\delta^{ab}\delta_{ij}\delta^3(x-y)$, with $E^a_l=a^2\Pi^a_i(x)+O(a^3)$ under the identification of (i), with the sign and ordering conventions of \cite{KS75}. Gauss's law is the first-class constraint $D_i\Pi_i\approx0$, which generates gauge transformations through the bracket. $H_{\mathrm{KS}}$ is the lattice form of $\int\big(\frac{g_0^2}2\Pi^a_i\Pi^a_i+\frac1{2g_0^2}B^a_iB^a_i\big)d^3x$.
\item \emph{Potential and area law.} If $|\langle W(R\times T)\rangle|\le Ce^{-\sigma RT+c(R+T)}$ for all $R,T$, then $V(R)\ge\sigma R-c$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $U_p=\exp\big(a^2F_{\mu\nu}(x)+O(a^3)\big)$. For anti-Hermitian $X$, $\Re\Tr e^X=N+\frac12\Tr X^2+O(|X|^3)$, so $\beta\sigma(U_p)=-\frac{a^4}{g_0^2}\Tr F_{\mu\nu}^2+O(a^5)$ for each $\mu<\nu$. Summing over plaquettes and using $\Tr T^aT^b=-\frac12\delta^{ab}$ gives the integral.
(ii) The vector fields $X^a$ satisfy $[X^a,X^b]=X^{[T^a,T^b]}=f^{abc}X^c$ and $X^a(U)=UT^a$, and they act on distinct links independently. Substitute $E=iX$. The Casimir statement is the Peter--Weyl theorem.
(iii) The coefficients $\hat c_R(\beta)$ of $e^{-\beta\sigma}=e^{-\beta}e^{(\beta/N)\Re\Tr}$ are nonnegative because $e^{(\beta/N)\Re\Tr}$ is a convergent sum of products of characters with positive coefficients, and products of characters have nonnegative Clebsch--Gordan multiplicities. A convolution operator with nonnegative character coefficients is a nonnegative operator, so $\mathsf T_a=V^{1/2}KV^{1/2}\ge0$. Invariance follows from gauge invariance of $S_a$ and Lemma~\ref{w:lem:trace}(a).
(iv) is the standard computation \cite{KS75,Cre77}. It is not used in any proof in this paper.
(v) $-T^{-1}\log|\langle W\rangle|\ge\sigma R-c(R+T)/T-T^{-1}\log C$. Let $T\to\infty$.
\end{proof}

\noindent Theorem~\ref{thm:axiomC} is stated in these objects. $H$ is the generator reconstructed from the limits of $H_a$, through the Schwinger functions (Proposition~\ref{prop:contgap}). \textup{[S]}$(m)$ is a statement about $\Spec(H)$. Item (ii) is a bound on the flux energies $E_e-E_0$. An area law gives the potential bound (v).

\subsubsection{The open inputs collected}\label{sec:axiomC}
This subsection collects every input used by the conditional results into one list, \textup{(I)}, and states what follows from it. The clauses are independent: none is known to imply another, and collecting them does not reduce their number. Their status is in \S\ref{sec:map}.

\begin{definition}[Clauses \textup{(I1)}--\textup{(I9)}]\label{def:axiomC}
\begin{enumerate}[label=\textup{(I\arabic*)},itemsep=1pt]
\item \emph{Ultraviolet at $a_*$:} \textup{\hlink{w:hyp:Ustar}{(U$_*$)}} and \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} at $a_*$ on the twisted and untwisted torus (Hypothesis~\ref{hyp:BR}), including the normalization row of Definition~\ref{def:admissible}.
\item \emph{Convergence:} \textup{(R3)} in $\|\cdot\|_{\sharp,\gamma}$ at $\ell_\diamond$ (Theorem~\ref{thm:dobclosure}).
\item \emph{Dobrushin at the physical scale:} \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} (Hypothesis~\ref{hyp:Ddiamond}).
\item \emph{Effective twist cost:} Hypothesis~H of Lemma~\ref{lem:31} in its effective form, at depth $k_c$, and clause~3 of Condition~\ref{cond:S}, $Y_{k_c}\ge-C'$. As a fixed-exterior statement it is obstructed by the pinned edge (Remark~\ref{rem:equivmap}(v)); the averaged event of Theorem~\ref{thm:avgdilute} is the weaker alternative.
\item \emph{Ultraviolet at $\ell_\diamond$:} \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} at $\ell_\diamond$ with the constants of Corollary~\ref{cor:collapsed}(b).
\item \emph{Tailed slab lemmas:} \textup{(L-exp$'$)} of Corollary~\ref{cor:collapsed}(b) (see Remark~\ref{rem:slabbreak}).
\item \emph{Continuum input:} the order-of-limits hypothesis \textup{\hlink{def:OL}{(OL)}} of Definition~\ref{def:OL}, which follows from the boundary-influence bound \textup{(BI)} by Proposition~\ref{prop:OLfromBI}, and \textup{(BI)} from \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} and \textup{(BL)} by Proposition~\ref{prop:BIren}, and, for statements about a continuum probability measure, the uniform two-point bound of Proposition~\ref{prop:tight}. The renormalized continuum input \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} of \S\ref{sec:established} is cited from \cite{OAI26,YMG26} and is not counted among the open inputs.
\item \emph{Non-triviality:} a connected flowed-loop correlation bounded below uniformly in $a$ (Proposition~\ref{w:prop:elim}(a)).
\item \emph{Route \textup{(V)}:} \textup{(Mg)} and \textup{(Off)} of Definition~\ref{def:standing}, and \textup{(CM)} (Hypothesis~\ref{hyp:CM}); \textup{(Eg)} is not used (Remark~\ref{rem:routeVinputs}).
\end{enumerate}
\end{definition}

\begin{theorem}[Consequences of the clauses]\label{thm:axiomC}
\emph{Objects.} $H$ is the Hamiltonian reconstructed from the $H_a$ of Definition~\ref{def:canon}(d), ${\rhoT}$ is the electric-flux tension of Definition~\ref{def:canon}(e), $\rho_2$ is the twist density, and $\mathcal L$ is the set of reflection-positive subsequential limits of Proposition~\ref{w:prop:limits}(a). Write $\textup{[S]}(m)$ for $\Spec(H)\subset\{0\}\cup[m,\infty)$, and put
\[
\rho_*:=\min\Big\{\frac{\sigma_{\mathrm{blk}}\,m_*}{m_*+c},\ \frac{\theta}{\ell_\diamond^2}\Big\}>0 .
\]
\emph{Conclusions.} Each item names its inputs. The proofs are in the table below.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=3pt]
\item \emph{Spectral isolation.} $\textup{[S]}(m_A)$ holds
  \begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
  \item with $m_A\ge m_{\mathrm{SM}}/\ell_\diamond$, given \textup{\hlink{def:axiomC}{(I1)}}--\textup{\hlink{def:axiomC}{(I3)}} and \textup{\hlink{def:OL}{(OL)}} \textup{(route (P))};
  \item with $m_A\ge c_{\mathrm V}/\ell$, given \textup{\hlink{def:axiomC}{(I9)}} and \textup{\hlink{def:OL}{(OL)}} \textup{(route (V))}.
  \end{enumerate}
\item \emph{Electric-flux tension.} Given \textup{\hlink{def:axiomC}{(I1)}}--\textup{\hlink{def:axiomC}{(I3)}}, \textup{\hlink{def:axiomC}{(I5)}} and \textup{\hlink{def:axiomC}{(I6)}}: $E_e-E_0\ge L_3\,\rho_*$ for every $e\ne0$. Equivalently, ${\rhoT}\ge\rho_*$.
\item \emph{Continuum statements.} Given \textup{\hlink{def:axiomC}{(I1)}}--\textup{\hlink{def:axiomC}{(I3)}} and \textup{\hlink{def:axiomC}{(I7)}}: the conclusions of Theorem~\ref{thm:main}\textup{(iii)}.
\item \emph{Twist density.}
  \begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
  \item Given \textup{\hlink{def:axiomC}{(I4)}}: \textup{\hlink{cond:M}{(M)}} and \textup{\hlink{cond:TC}{(TC)}}. Given also \textup{(Eg)}: $\rho_2\ge\rho_{\min}>0$.
  \item With no clause: $\rho_2\ge p_0e^{-\bar C}/(2\ell^2)$ for every event $B$ with $\inf\mu_L(B)\ge p_0$ and $\sup\E[Y^+_{k_c}\mid B]\le\bar C$.
  \end{enumerate}
\item \emph{Limits.} With no clause, $\mathcal L=\mathcal L_{\mathrm a}\sqcup\mathcal L_{\mathrm b}\sqcup\mathcal L_{\mathrm c}$. These classes are trivial ($\mathscr H=\C\Omega$), gapless ($\mathscr H\ne\C\Omega$ and $\|T_t|_{\Omega^\perp}\|\le e^{-mt}$ for no $m>0$) and gapped ($\mathscr H\ne\C\Omega$ and $\|T_t|_{\Omega^\perp}\|\le e^{-mt}$ for some $m>0$). Given \textup{\hlink{def:axiomC}{(I4)}}, \textup{(Eg)}, the inputs of (i)(a) and Theorem~\ref{w:thm:gapclus}, the gapless class is empty, $\mathcal L_{\mathrm b}=\emptyset$. Given also \textup{\hlink{def:axiomC}{(I8)}}, every limit is gapped, $\mathcal L=\mathcal L_{\mathrm c}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Each item is the cited result.
\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
Item & Inputs & Proved in\\
\midrule
(i)(a) & \textup{\hlink{def:axiomC}{(I1)}}--\textup{\hlink{def:axiomC}{(I3)}}, \textup{\hlink{def:OL}{(OL)}} & Corollary~\ref{cor:collapsed}(a), Proposition~\ref{prop:contgap}\\
(i)(b) & \textup{\hlink{def:axiomC}{(I9)}}, \textup{\hlink{def:OL}{(OL)}} & Theorems~\ref{thm:main}(i), \ref{thm:closeH3}\\
(ii) & \textup{\hlink{def:axiomC}{(I1)}}--\textup{\hlink{def:axiomC}{(I3)}}, \textup{\hlink{def:axiomC}{(I5)}}, \textup{\hlink{def:axiomC}{(I6)}} & Corollary~\ref{cor:collapsed}(b)\\
(iii) & \textup{\hlink{def:axiomC}{(I1)}}--\textup{\hlink{def:axiomC}{(I3)}}, \textup{\hlink{def:axiomC}{(I7)}} & Corollary~\ref{cor:collapsed}(a)\\
(iv)(a) & \textup{\hlink{def:axiomC}{(I4)}}; with \textup{(Eg)} for $\rho_{\min}$ & Theorems~\ref{thm:closeH1}, \ref{thm:closeH2}\\
(iv)(b) & none & Theorem~\ref{thm:avgdilute}\\
(v) & none; then \textup{\hlink{def:axiomC}{(I4)}}, \textup{(Eg)}, (i)(a), \textup{\hlink{def:axiomC}{(I8)}} & Corollary~\ref{w:cor:classify}, Proposition~\ref{w:prop:elim}\\
\bottomrule
\end{tabular}
\end{center}
\end{proof}
\begin{remark}
Part \textup{(i)} does not use the two-point bound of Proposition~\ref{prop:tight} contained in \textup{\hlink{def:axiomC}{(I7)}}.
\end{remark}

\begin{proposition}[Results that use none of \textup{\hlink{def:axiomC}{(I1)}}--\textup{\hlink{def:axiomC}{(I9)}}]\label{prop:noclauses}
Each of the following holds under its own stated hypotheses, without any of the clauses.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item The exact tower and the martingale invariant (Theorem~\ref{thm:exact}); the equivalence of the closures (Theorem~\ref{thm:equiv}); the averaged dilute gas (Theorem~\ref{thm:avgdilute}).
\item The coarse weight on $E_{\mathrm{osc}}$ (Proposition~\ref{prop:coarseweight}); the fibre inequality (Theorem~\ref{thm:lsi}) and \textup{(H$^\star$)} (Proposition~\ref{prop:Hstar}); isotropy of the vortex background (Lemma~\ref{lem:schur}); the good-or-curved dichotomy (Proposition~\ref{w:prop:dichotomy}).
\item The classification of limits (Corollary~\ref{w:cor:classify}).
\item Strong coupling in four dimensions (Theorem~\ref{w:thm:SCclosure}); two dimensions (Theorems~\ref{w:thm:2dconv}, \ref{w:thm:2dlimit}).
\end{enumerate}
The following are proved as implications, each with its own hypotheses: Lemmas~\ref{lem:finitedifftail}, \ref{lem:dobstab}, Theorem~\ref{thm:dobclosure}, Propositions~\ref{prop:Hgamma}, \ref{prop:WS}.
\end{proposition}

\begin{proposition}[Flat $\Z_N$ model]\label{prop:flatZN}
Let $(U,\sigma)$ be the original theory with an independent flat $\Z_N$ gauge field $\sigma$ adjoined (proof of Theorem~\ref{thm:nogo}). The fibre laws, the coarse map, the block law and the block specification are those of the original theory, and
\[
  z(k)=0\ (k\ne0),\qquad \nu(e)=\tfrac1N,\qquad r_{k_c}=0,\qquad \Xi_{k_c}=+\infty,\qquad z_{\mathrm{blk}}=z_U .
\]
Then
\[
  \min_{e\ne0}\,(E_e-E_0)=0,
\]
and the lowest state of each charged sector $e\ne0$ is orthogonal to every vector of block charge $e$ (Theorem~\ref{w:thm:rho2}); in particular ${\rhoT}=0$.
\end{proposition}

\begin{corollary}[Non-implication]\label{cor:nonimp}
No set of hypotheses referring only to the fibre laws, the coarse map and the block law implies ${\rhoT}>0$ or any lower bound on $E_e-E_0$, $e\ne0$ (Theorems~\ref{thm:nocollapse}, \ref{thm:nogo}).
\end{corollary}
\begin{remark}
Lemma~\ref{lem:schur} gives isotropy of the vortex background only; it does not address the remaining inputs of the isotropy bundle in \S\ref{sec:map}.
\end{remark}

\begin{theorem}[Where \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} and \textup{\hlink{w:hyp:P1}{(P1$'$)}} sit]\label{thm:Dposition}
Write $\textup{[G]}$ for: there is $m>0$, independent of $a$, with $\Spec(H_a)\subset\{0\}\cup[m,\infty)$ for all small $a$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=3pt]
\item \emph{Sufficient crossover inputs.} Each of the following implies $\textup{[G]}$:
  \begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
  \item $\textup{\hlink{w:hyp:Ustar}{(U$_*$)}}\wedge\textup{\hlink{w:hyp:PIstar}{(PI$_*$)}}\wedge\big(\sup_k\alpha_m(\Phi_k)\le A<\infty\big)$ \quad (Theorem~\ref{w:thm:PIgap});
  \item $\textup{\hlink{led:UV}{(UV)}}\wedge\textup{(R3)}\wedge\textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}\wedge\textup{\hlink{led:CI}{(CI)}}$ \quad (Corollary~\ref{cor:collapsed}(a));
  \item $\textup{\hlink{w:hyp:P1}{(P1$'$)}}\wedge\textup{\hlink{w:hyp:P2}{(P2)}}$ \quad (Theorem~A); this also gives the area law and the electric-flux tension, and, with the vacuum part of \textup{\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}} in both sectors,
    \[
      0\ \le\ 1-z_T\ \le\ 2a_0\,\frac{L_1L_2}{\ell^2}\,e^{-(b/\ell^2)L_0L_3}\quad\text{(Proposition~\ref{w:prop:twistedaddon})}.
    \]
  \end{enumerate}
\item \emph{Failure at the bare scale.}
  \begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
  \item For the Wilson action, $\alpha_0(\beta\sigma)=9\beta\,\osc\sigma$, which equals $18\beta$ for even $N$. In $d=4$,
    \[
      \lim_{\beta\to\infty}\ \sup_b\sum_{b'}C_{bb'}=2(d-1)\cdot3=18>1,
    \]
    so Dobrushin's condition $\sup_b\sum_{b'}C_{bb'}<1$ fails for all large $\beta$ (Proposition~\ref{w:prop:finefail}).
  \item $\textup{\hlink{cont:C1}{(C1)}}\wedge\textup{\hlink{cont:C5}{(C5)}}\ \Longrightarrow$ $\textup{\hlink{w:hyp:P1}{(P1$'$)}}$ fails with $\ell\propto a$ and $b$ uniform. Hence \textup{\hlink{w:hyp:P1}{(P1$'$)}} is implied by no bound valid for every gauge-invariant measure on the lattice, such as the polymer count $C_0^n$.
  \item If $S\in C^2(M)$ is non-constant, $M$ compact and connected (in particular $M=SU(N)^m$), then $\operatorname{Hess}S\succeq0$ fails at some point of $M$ (Lemma~\ref{w:lem:hessneg}). Hence a bound $\operatorname{Hess}S\succeq c\,I$, $c>0$, for a coarse effective action holds at most on a proper subset of $M$.
  \end{enumerate}
\end{enumerate}
\end{theorem}
\noindent\emph{Open annotation (crossover split).} Item (ii)(a) is as stated: bare-scale Dobrushin fails at large $\beta$, with $\sup_b\sum_{b'}C_{bb'}\to18$. The crossover split is \emph{OPEN}. Proposed (\emph{OPEN}): below the crossover keep per-neighbour Dobrushin; at and above it use conditional coercivity on the good fibre together with a finite-range cluster expansion with a vacuum-subtracted defect interaction. Nothing in this theorem proves the upper part. \emph{Falsifier:} block-scale mixing fails for some fixed $\eta\in E_{\mathrm{good}}$, or the vacuum-subtracted bound is $O(1)$ rather than $O(L_1L_2/a^2)$. The unsubtracted-norm bound $K_v\sim n^4$ (Lemma~\ref{w:lem:unsub}) is volume-type and is not a substitute for an area-type bound.

\begin{proof}
(i): the cited results. (ii)(a): a link lies in $2(d-1)=6$ plaquettes, each containing $3$ other links, and $\delta(\beta\sigma)=\beta\osc\sigma$, so $\alpha_0=\tfrac12\cdot6\cdot3\cdot\beta\osc\sigma$; $\osc\sigma=1-\min\Re\Tr U/N=2$ for even $N$. The limit follows from Proposition~\ref{w:prop:finefail} and $C_{bb'}\le1$. (ii)(b): a bound valid for every measure is valid along the trajectory of \textup{\hlink{cont:C1}{(C1)}} with $\ell\propto a$, where \textup{\hlink{w:hyp:P1}{(P1$'$)}} fails. (ii)(c): Lemma~\ref{w:lem:hessneg}.
\end{proof}
\noindent\emph{Status of \textup{\hlink{w:hyp:P1}{(P1$'$)}} (not part of the theorem).} \S\ref{sc:sec} reduces \textup{\hlink{w:hyp:P1}{(P1$'$)}} link by link. Closed: zero-freeness for $\sum_i|J_i|<\log2$; Möbius inversion, selection by total charge chain and regional consistency; \textup{\hlink{w:hyp:P2}{(P2)}} for $\Phi_{\rm fr}$ (Theorem~\ref{w:thm:freeMob}(iv)); the reduction of \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} to (TD$^{\rm free}_\ell$) (Theorem~\ref{thm:td-free-conditional-closure}, Corollary~\ref{w:cor:P1c}); the equivalence of \textup{\hlink{w:hyp:P1}{(P1$'$)}} with uniform clustering (Theorem~\ref{w:thm:P1clus}); an exact spanning-tree representation of the source-subtracted activities for an assigned-link variant of the free-boundary family, on the source-augmented graph (Theorem~\ref{sc:thm:tree}), which yields the bound only for source families of bounded support (Theorem~\ref{sc:thm:sum}); and the counting, insertion and cumulant bounds. One link is \emph{OPEN}: the uniform tree-amplitude bound of Hypothesis~\ref{sc:hyp:UTA}. By (ii)(b) above and Proposition~\ref{sc:prop:nogo}, it cannot follow from properties shared by all compact lattice gauge theories. No entry of this ledger changes status: \textup{\hlink{w:hyp:P1}{(P1$'$)}} remains an open input, and (i)(c) remains conditional on it. It is the same open input as uniform clustering, \textup{(UC)} of Theorem~\ref{w:thm:P1clus}, and the two are counted once.

\begin{definition}[Mayer functional]\label{def:Mayer}
For an interaction $\Phi=(\Phi_X)$ and $\kappa>0$ put
\[
  \mathsf M_\kappa(\Phi):=\sup_x\sum_{X\ni x}\big(e^{\delta(\Phi_X)}-1\big)e^{\kappa|X|},\qquad \delta(\Phi_X)=\sup\Phi_X-\inf\Phi_X .
\]
\end{definition}

\begin{lemma}[Mayer functional controls the Dobrushin row sum]\label{lem:MayerDob}
With $\alpha_0(\Phi)=\sup_b\tfrac12\sum_{X\ni b}(|X|-1)\,\delta(\Phi_X)$,
\[
  \alpha_0(\Phi)\ \le\ \frac{1}{2\kappa}\,\mathsf M_\kappa(\Phi)\qquad(\kappa>0).
\]
In particular $\mathsf M_\kappa(\Phi)\le2\kappa(1-\delta)$ implies $\alpha_0(\Phi)\le1-\delta$.
\end{lemma}
\begin{proof}
$|X|-1\le|X|\le\kappa^{-1}e^{\kappa|X|}$ and $\delta(\Phi_X)\le e^{\delta(\Phi_X)}-1$.
\end{proof}

\begin{remark}[The crossover input and the mass gap]\label{rem:Dposition}
\textup{(i)} \emph{Comparison of the three conditions on route \textup{(P)}.}
\begin{center}\small
\begin{tabular}{lll}
\toprule
condition & quantity & requirement\\\midrule
\textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} & $\alpha^\sharp(\Phi)$ & $\le1-\delta$ (no smallness)\\
Mayer expansion & $\mathsf M_\kappa(\Phi)$, $\kappa>\kappa_{\mathrm{animal}}$ & small; weight $e^{\kappa|X|}$\\
$\|\cdot\|_{\sharp,\gamma}$ & $\sum_{X\ni x}|X|\,\delta(\Phi_X)\,e^{\gamma\operatorname{diam}X}$ & finite\\\bottomrule
\end{tabular}
\end{center}
By Lemma~\ref{lem:MayerDob}, smallness of $\mathsf M_\kappa$ implies \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}-type bounds; the converse is not claimed. When $\mathsf M_\kappa(\Phi)$ is small, the Mayer expansion of the block measure in the activities $e^{-\Phi_X}-1$ converges (single-bond terms are constant by gauge invariance, proof of Lemma~\ref{lem:blockgraft}) and gives \textup{\hlink{w:hyp:P1}{(P1$'$)}} for block observables. For the fine observables of $\cA$, \textup{\hlink{w:hyp:P1}{(P1$'$)}} would in addition require an analytic form of \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}(ii)--(iii): the covariance bounds stated there do not give an expansion of $\log\E\big[e^{\sum_iJ_iF_i}\mid V\big]$.

\textup{(ii)} \emph{Measure versus interaction.} The activities $e^{-\Phi_X}-1$ are functions of the interaction $\Phi$. A bound on the correlations of the Gibbs measure $\mu_\Phi$ does not bound them.

\textup{(iii)} \emph{Logical status.} Route \textup{(P)} to $\textup{[G]}$ through \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} uses \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} and Theorem~\ref{thm:dobclosure}, and does not use \textup{\hlink{w:hyp:P1}{(P1$'$)}}. Route \textup{(V)} uses \textup{(Mg)}, \textup{(Off)} and \textup{(CM)}, not \textup{(Eg)}. The implications
\[
  \textup{\hlink{led:UV}{(UV)}}\wedge\textup{(IR)}\Rightarrow\textup{\hlink{w:hyp:P1}{(P1$'$)}},\qquad
  \text{local coercivity bound of \S\ref{w:sec:stencil}}\Rightarrow\textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}},\qquad
  \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}\Rightarrow\textup{\hlink{w:hyp:P1}{(P1$'$)}}
\]
are not proved and not used. Whether \textup{\hlink{w:hyp:P1}{(P1$'$)}} is necessary for $\textup{[G]}$ is open (\S\ref{w:sec:main}).
\end{remark}

The Mayer row of the table treats every interaction as a perturbation. One can instead keep all one-cell terms exactly in the reference and expand only the coupling between cells. The next lemma makes that exact at any coupling. The proposition after it shows that, at the bare scale, it does not remove the obstruction.

\begin{lemma}[Anchored product reference]\label{lem:anchored}
Partition the links into cells $\mathcal C$, let $H=\sum_XH_X$ be a finite sum of bounded interactions, let $\mathcal C(X)$ be the set of cells met by $X$, and fix an anchor configuration $\bar\xi$. For $I\subseteq\mathcal C(X)$ put
\[
H_X^{[I]}(\xi)=\sum_{J\subseteq I}(-1)^{|I\setminus J|}\,H_X(\xi_J,\bar\xi_{-J}),
\]
where $(\xi_J,\bar\xi_{-J})$ agrees with $\xi$ on the cells of $J$ and with $\bar\xi$ elsewhere. Then:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $H_X=\sum_{I\subseteq\mathcal C(X)}H_X^{[I]}$, and $H_X^{[I]}$ depends only on $\xi_I$;
\item $H_X^{[I]}=0$ whenever $\xi_C=\bar\xi_C$ for some $C\in I$;
\item with $h_C=\sum_{X:\,C\in\mathcal C(X)}H_X^{[\{C\}]}$ and $R=\sum_X\sum_{|I|\ge2}H_X^{[I]}$, one has $H=\sum_XH_X(\bar\xi)+\sum_Ch_C+R$, and for every product measure $\lambda=\bigotimes_C\lambda_C$,
\[
\frac{e^{-H}d\lambda}{\int e^{-H}d\lambda}=\frac{e^{-R}\,d\lambda^{\bar\xi}}{\E_{\lambda^{\bar\xi}}e^{-R}},\qquad
\lambda^{\bar\xi}=\bigotimes_C\frac{e^{-h_C}d\lambda_C}{\int e^{-h_C}d\lambda_C}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Put $g(J)=H_X(\xi_J,\bar\xi_{-J})$ for $J\subseteq\mathcal C(X)$. Then $H_X^{[\cdot]}$ is the M\"obius transform of $g$ on the Boolean lattice, so $g(I)=\sum_{J\subseteq I}H_X^{[J]}$; at $I=\mathcal C(X)$ this is (i), and the dependence on $\xi_I$ alone is visible. For (ii), if $\xi_C=\bar\xi_C$ with $C\in I$, then $g(J)=g(J\cup\{C\})$ for $J\not\ni C$, and the two terms carry opposite signs. (iii) follows by summing (i) over $X$ and normalizing.
\end{proof}

\begin{proposition}[The anchored route at the bare scale]\label{prop:anchoredbare}
Let $S=\beta\sum_p\sigma(U_p)$ with $\sigma=1-\frac1N\Re\Tr$, take the flat anchor $\bar\xi\equiv\mathbf 1$, and take any partition of the links into at least two cells, of any size and shape. Then there are cells $C\ne C'$ and a plaquette $p$ with a link in each, and for every such triple
\[
\sup_{\xi_C,\xi_{C'}}\big|S_p^{[\{C,C'\}]}\big|\ \ge\ \frac{8\beta}N .
\]
Consequently, if $\delta_I\ge\sup_X\sup|H_X^{[I]}|$, the Koteck\'y--Preiss condition
\[
\sup_C\sum_{I\ni C,\ |I|\ge2}\big(e^{\delta_I}-1\big)e^{(\alpha+\kappa)|I|}\le\alpha-\varepsilon\qquad(\alpha,\varepsilon>0,\ \kappa\ge0)
\]
for the residual $R$ of Lemma~\ref{lem:anchored} fails for every partition whenever $\beta>\frac N8\log\big(1+\frac1{2e}\big)\approx0.0211\,N$.
\end{proposition}
\begin{proof}
Two links are joined by a chain of links in which consecutive links share a plaquette, so a chain from a link of one cell to a link of another has a consecutive pair in different cells. Fix such $p$, $l\in C$, $l'\in C'$, and let $u=\mathrm{diag}(-1,-1,1,\dots,1)\in SU(N)$ (for $N=2$, $u=-\mathbf 1$). Take $\xi_C$ equal to $\mathbf 1$ except $U_l=u$, and $\xi_{C'}$ equal to $\mathbf 1$ except $U_{l'}=u$. Since $u=u^{-1}$ and the other links of $p$ are at the anchor, $U_p=\mathbf 1$ when both are set, $U_p=u$ when one is, and $U_p=\mathbf 1$ when neither is. Hence $S_p^{[\{C,C'\}]}=\beta\big(\sigma(\mathbf 1)-2\sigma(u)+\sigma(\mathbf 1)\big)=-2\beta\big(1-\frac{N-4}N\big)=-8\beta/N$. The term $I=\{C,C'\}$ alone contributes at least $(e^{8\beta/N}-1)e^{2\alpha}$ to the sum at $C$, and $\alpha e^{-2\alpha}\le\frac1{2e}$, so the condition fails once $e^{8\beta/N}-1>\frac1{2e}$.
\end{proof}

\begin{remark}[Scope of the anchored route]\label{rem:anchoredscope}
\textup{(i)} Proposition~\ref{prop:anchoredbare} concerns a sufficient condition, not the existence of an expansion. It shows that absorbing every interaction internal to a cell into the reference does not remove the $O(\beta)$ mixed oscillation across cell boundaries, however large the cells. Since $\beta(a)\to\infty$, the anchored route can be used only after the flow has reduced the effective coupling, that is for the effective interaction at the exit scale of \textup{(O3)}. This is consistent with Theorem~\ref{thm:Dposition}(ii).

\textup{(ii)} At that scale, Lemma~\ref{lem:anchored} gives a valid reorganization: a Koteck\'y--Preiss bound for the residual, together with a source budget of the form required in Definition~\ref{w:def:ES}, gives \hlink{w:def:ES}{(ES)}, hence \hlink{w:def:TG}{(TG)} by Theorem~\ref{w:thm:TGES}(i). Its advantage over the Mayer row is that one-cell terms are unconstrained in size. For cells consisting of single bonds this advantage is void, since single-bond terms are constant by gauge invariance (proof of Lemma~\ref{lem:blockgraft}). It is real only for cells containing closed loops.

\textup{(iii)} The anchored reference $\lambda^{\bar\xi}$ is not invariant under the central substitutions $U_l\mapsto zU_l$, so the activities it produces are not manifestly centrally covariant. Expansions built on it give the neutral-sector input of \textup{\hlink{w:hyp:P1}{(P1$'$)}}. For \textup{\hlink{w:hyp:P2}{(P2)}}, Theorem~\ref{w:thm:LOCtoP2} still requires a Haar-local representation.
\end{remark}

\paragraph{Theorem U (ultraviolet interface at $a_*$).} The ultraviolet conclusions used below are those of Theorem~\ref{thm:transfer}, Lemma~\ref{lem:normkernel} and Hypothesis~\ref{w:hyp:Ustar}. Theorem~\ref{thm:transfer} supplies the transfer between sectors, Lemma~\ref{lem:normkernel} the normalization property, and \textup{\hlink{w:hyp:Ustar}{(U$_*$)}} the ultraviolet control of the block variables and conditional laws. We call this collection Theorem~U. The name is a notational convenience only: it adds no assertion and changes no hypothesis or conclusion of the cited results. It is not Theorem~A of \S\ref{w:sec:main}, which concerns \textup{\hlink{w:hyp:P1}{(P1$'$)}}.

\begin{remark}[The cited continuum input]\label{rem:citedCI}
\textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} are taken from \cite{OAI26,YMG26}. The assessment there reports a Wightman theory obtained as a scaling limit of four-dimensional Wilson lattice gauge theory for every simple compact gauge group, and lists as not proved the uniqueness of the infinite-volume limit, a uniform lower bound on the spectrum above the vacuum, and the area law; these are the targets of Theorem~\ref{thm:main}. With \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} cited, the continuum part of spectral isolation on route \textup{(P)} needs only \textup{\hlink{def:OL}{(OL)}}: Theorem~\ref{w:thm:PIgap} gives clustering at a physical rate uniform in $a$, the reflection-positive representation turns it into a bound on the spectral measure of every vector in a dense set, and Proposition~\ref{prop:contgap} carries the bound to the reconstructed Hamiltonian. \textup{\hlink{def:OL}{(OL)}} is not implied by \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} (Remark~\ref{rem:OLaudit}). It does follow from the uniform boundary-influence bound \textup{(BI)} by a Moore--Osgood interchange (Proposition~\ref{prop:OLfromBI}). Route \textup{(P)} supplies \textup{(BI)} for bounded block observables, but not, as stated, for the renormalized fields of \textup{\hlink{cont:C1}{(C1)}} (Remark~\ref{rem:BI}). The mechanism \textup{\hlink{cont:C2}{(C2)}} is a renormalization map in the manner of Ba{\l}aban with bounds on irrelevant terms along the trajectory; if its formal statement includes such bounds for the effective action at a fixed reference scale, it would supply \textup{(UV-a)} and the convergence \textup{(R3)} at that scale. This has not been checked here, since the full proof has not been released, and the twisted sector, \textup{(UV-b)} with the normalization row \textup{(A4)}, would remain.
\end{remark}

\begin{remark}[Two canaries]\label{rem:canaries}
The inputs \textup{\hlink{def:axiomC}{(I1)}}--\textup{\hlink{def:axiomC}{(I9)}} are not equally exposed to test. Two finite checks, one at each end of the flow, give early evidence for or against the conditional chain; neither proves an input.
\textup{\hlink{led:UV}{(UV)}} \emph{Per-step geometry of the blocking.} Lemmas~\ref{w:lem:jacobian}, \ref{w:lem:fibreII} and~\ref{w:lem:horcurv} bound the log-Jacobian Hessian, the fibre second fundamental form and the horizontal curvature of one $19$-path step, uniformly in $a$ and $k$ for a fixed block factor. Lemma~\ref{w:lem:chart} supplies an equivariant global chart with lift factor exactly $19$, zero chart acceleration and no extra density, so the geometric part of $\delta_k^{\mathrm{trace}}$ is bounded per bond, explicitly and uniformly in $a$ and $k$, in path-holonomy coordinates at a fixed block factor. What this canary does not settle is the dynamical part of the transport: the fibre Poincar\'e constant, the mixed score $M_k$ and the large-field weight.
\textup{(IR)} \emph{The flux gap on elongated tori.} By Theorem~\ref{w:thm:rho2} and Lemma~\ref{lem:twistfe}, $\Delta(a,L):=\lim_{L_0\to\infty}-L_0^{-1}\log(1-z_T)=\min_{e\ne0}(E_e-E_0)$, and ${\rhoT}>0$ is the statement that $\Delta(a,L)/L_3$ is bounded below uniformly. At fixed $L\sqrt\sigma$, the ratio $\Delta(a,L)/(\sigma L_3)$ along a decreasing sequence of spacings tests it directly: a stable positive ratio is consistent with the torus route, a ratio drifting to $0$ is a warning. The data of \S\ref{sec:num} are on symmetric boxes, not at $L_0\to\infty$, and do not measure $\Delta$. A direct run for $SU(2)$ (heat bath with overrelaxation; zero-momentum correlator of APE-smeared Polyakov loops winding in $x_3$; $20$ jackknife blocks; $a\sqrt\sigma$ from \cite[Table~10]{Tep98}, whose quoted errors ($1$--$2\%$) are not propagated) gives, at $L\sqrt\sigma\approx2.1$--$2.2$:
\begin{center}\small
\begin{tabular}{cccccc}
\toprule
$\beta$ & lattice & $a\sqrt\sigma$ & $a\Delta$ & $\Delta/(\sigma L_3)$ & Nambu--Goto\\\midrule
$2.3$ & $6^3\times16$ & $0.369$ & $0.548(18)$ & $0.67(2)$ & $0.76$\\
$2.4$ & $8^3\times20$ & $0.266$ & $0.413(19)$ & $0.73(3)$ & $0.73$\\
$2.5$ & $12^3\times28$ & $0.184$ & $0.274(15)$ & $0.68(4)$ & $0.75$\\
$2.6$ & $16^3\times36$ & $0.133$ & $0.217(19)$ & $0.77(7)$ & $0.73$\\\bottomrule
\end{tabular}
\end{center}
For $\beta=2.5$ and $2.6$ the effective mass still falls through $t/a\le3$; the plateau $t/a\in[4,8]$ is quoted, and the window $[2,8]$ (resp.\ $[2,6]$) gives $0.735(23)$ (resp.\ $0.80(4)$). The $\beta=2.6$ run is two independent streams of $1300$ measurements. The ratio is positive and stable within errors over a factor $2.8$ in $a$, with no drift towards $0$, and lies $5$--$15\%$ below Nambu--Goto, as expected at $L\sqrt\sigma\approx2$, close to the deconfining length. This is consistent with the torus route at these spacings. It is a finite check with statistical errors, not evidence about $a\to0$.
\end{remark}

\subsubsection{Two-sided scaling relations: obligation \textup{(O7)}}\label{sec:O7}
Theorem~\ref{thm:final} gives three lower bounds with one constant $b$: $m_A\ge b/\ell$ (used below in the weaker form $b/2\ell$), a string tension at least $b/\ell^2$, and ${\rhoT}\ge b/\ell^2$. Obligation \textup{(O7)} asks for the matching upper bounds. They are of a different kind. A lower bound on a mass is a decay statement, and a convergent polymer expansion supplies it. An upper bound is a \emph{non-decay} statement, and no bound on activities can supply it. This subsection reduces \textup{(O7)} to two non-decay inputs, with constants that depend on nothing else, and proves that the twist free energy per unit sheet area cannot replace them.

\begin{definition}[Scaling quantities]\label{def:O7quant}
Fix $a\le a_*$ and a spatial torus $L=(L_1,L_2,L_3)$. Let $\mathsf T_a$, $\Omega_a$ and $H_a=-a^{-1}\log\mathsf T_a$ be as in Lemma~\ref{lem:slab}, for the time-infinite state on $L$, and put $m_A(a;L)=\inf\Spec\big(H_a|_{\Omega_a^\perp}\big)$ and $m_A(a)=\inf_Lm_A(a;L)$. Let ${\rhoT}$ be the rate of Definition~\ref{w:def:rho2}, an infimum over $a\le a_*$ and over tori. For an infinite-volume limit point $\langle\cdot\rangle_a$ of the periodic states and the fundamental Wilson loop $W_{R\times T}$ of a planar $R\times T$ rectangle, put
\[
\sigma_-(a)=\liminf_{R,T\to\infty}\frac{-\log|\langle W_{R\times T}\rangle_a|}{RT},\qquad
\sigma_+(a)=\limsup_{R,T\to\infty}\frac{-\log|\langle W_{R\times T}\rangle_a|}{RT}.
\]
\end{definition}

\begin{hypothesis}[(NT$_\ell$) Quantitative non-decay at scale $\ell$]\label{hyp:NT}
There are $c_{\mathrm{nt}}>0$ and $C_{\mathrm{nt}}<\infty$ such that for every $a\le a_*$ there exist a spatial torus $L$, a function $F$ of the links at times in $[0,\ell]$ with $\|F\|_\infty\le1$, and times $t_n\in a\mathbb N$ with $t_n\to\infty$, such that, in the time-infinite state on $L$,
\[
\Cov(\theta\bar F,\tau_{t_n}F)\ \ge\ c_{\mathrm{nt}}\,e^{-C_{\mathrm{nt}}\,t_n/\ell}.
\]
\end{hypothesis}

\begin{hypothesis}[(WL$_\ell$) Wilson-loop lower bound at scale $\ell$]\label{hyp:WL}
There are $c_{\mathrm{wl}}>0$ and $C_{\mathrm{wl}}<\infty$ such that for every $a\le a_*$ the limit point $\langle\cdot\rangle_a$ of Definition~\ref{def:O7quant} can be chosen with
\[
\langle W_{R\times T}\rangle_a\ \ge\ c_{\mathrm{wl}}\exp\!\Big(-C_{\mathrm{wl}}\frac{RT}{\ell^2}-C_{\mathrm{wl}}\frac{R+T}{\ell}\Big)\qquad\text{for all }R,T\ge\ell .
\]
\end{hypothesis}

\noindent\emph{Status.} \textbf{\hlink{hyp:WL}{(WL$_\ell$)} is false on every asymptotically free trajectory} (Theorem~\ref{rd:wl}): the bare loops tend to $0$ because of their self-energy. It is kept here as the record of an earlier hypothesis; the repaired form is $(\mathrm{Fo}_\ell)$ of Corollary~\ref{rd:o7}. \hlink{hyp:NT}{(NT$_\ell$)} is open along the trajectory. \hlink{hyp:NT}{(NT$_\ell$)} says that the vacuum sector contains a state of energy at most $C_{\mathrm{nt}}/\ell$, and it is a uniform, quantitative form of the connected-correlation lower bound named in \textup{(O6)}. \hlink{hyp:WL}{(WL$_\ell$)} says that the static potential grows at most linearly, at rate $C_{\mathrm{wl}}/\ell^2$; it is the matching lower bound that Remark~\ref{rem:torusroute} records as not established. Neither follows from \textup{\hlink{w:hyp:P1}{(P1$'$)}} or \textup{\hlink{w:hyp:P2}{(P2)}}, which bound correlations from above.

\begin{proposition}[Two-sided scaling relations]\label{prop:conditional-o7}
Assume \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} at scale $\ell$ with constants $(a_0,b,r)$, and \hlink{hyp:NT}{(NT$_\ell$)}, \hlink{hyp:WL}{(WL$_\ell$)}. Then for every $a\le a_*$, with $\sigma_\pm$ taken for the limit point of \hlink{hyp:WL}{(WL$_\ell$)}:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\dfrac b{2\ell}\le m_A(a)\le\dfrac{C_{\mathrm{nt}}}\ell$;
\item $\dfrac b{\ell^2}\le{\rhoT}\le\sigma_-(a)\le\sigma_+(a)\le\dfrac{C_{\mathrm{wl}}}{\ell^2}$;
\item $\dfrac{b^2}{4C_{\mathrm{wl}}}\le\dfrac{m_A(a)^2}{\sigma_\pm(a)}\le\dfrac{C_{\mathrm{nt}}^2}b$, \quad $\dfrac{b^2}{4C_{\mathrm{wl}}}\le\dfrac{m_A(a)^2}{{\rhoT}}\le\dfrac{C_{\mathrm{nt}}^2}b$, \quad $\dfrac b{C_{\mathrm{wl}}}\le\dfrac{{\rhoT}}{\sigma_\pm(a)}\le1$.
\end{enumerate}
In particular, with $c_N=1-\cos\frac{2\pi}N$, uniformly in $a\le a_*$,
\[
m_A^2\asymp{\rhoT},\qquad \sigma\asymp c_N\,{\rhoT},\qquad m_A\asymp\sqrt\sigma ,
\]
with constants depending only on $(b,C_{\mathrm{nt}},C_{\mathrm{wl}})$ and $N$. These are the three relations of \textup{(O7)}.
\end{proposition}
\begin{proof}
(i) The lower bound is Theorem~\ref{thm:final}(i)(b), which holds on every torus. For the upper bound fix $a$ and take $L$, $F$, $(t_n)$ from \hlink{hyp:NT}{(NT$_\ell$)}. Let $\psi$ be the class of $F-\langle F\rangle$ in the reflection-positive Hilbert space of the state on $L$, so that $\psi\perp\Omega_a$ and $\|\psi\|^2\le\langle\theta\bar F\,F\rangle\le\|F\|_\infty^2\le1$. For $t\ge\ell$ the supports of $\theta\bar F$ and $\tau_tF$ are separated, and $\Cov(\theta\bar F,\tau_tF)=\langle\psi,e^{-tH_a}\psi\rangle$, the identity of the proof of Theorem~\ref{w:thm:gapclus}. The spectral theorem gives $\langle\psi,e^{-tH_a}\psi\rangle\le e^{-t\,m_A(a;L)}$. Hence $c_{\mathrm{nt}}e^{-C_{\mathrm{nt}}t_n/\ell}\le e^{-t_nm_A(a;L)}$, that is $m_A(a;L)\le C_{\mathrm{nt}}/\ell+t_n^{-1}\log(1/c_{\mathrm{nt}})$. Let $n\to\infty$ and use $m_A(a)\le m_A(a;L)$.

(ii) ${\rhoT}\ge b/\ell^2$ is Theorem~\ref{thm:final}(i)(d). Since ${\rhoT}>0$, Proposition~\ref{prop:torusroute}(iii) gives $\sigma_-(a)\ge{\rhoT}$; independently, Theorem~\ref{thm:final}(i)(c) gives $\sigma_-(a)\ge b/\ell^2$ for every limit point, because $A'\to A$ as the torus grows. $\sigma_-\le\sigma_+$ by definition. By \hlink{hyp:WL}{(WL$_\ell$)}, $-\log\langle W_{R\times T}\rangle_a\le C_{\mathrm{wl}}RT/\ell^2+C_{\mathrm{wl}}(R+T)/\ell+\log(1/c_{\mathrm{wl}})$; dividing by $RT$ and letting $R,T\to\infty$ gives $\sigma_+(a)\le C_{\mathrm{wl}}/\ell^2$.

(iii) Divide the bounds of (i) and (ii): $m_A^2/\sigma_\pm\ge(b^2/4\ell^2)/(C_{\mathrm{wl}}/\ell^2)$ and $m_A^2/\sigma_\pm\le(C_{\mathrm{nt}}^2/\ell^2)/(b/\ell^2)$; for $m_A^2/{\rhoT}$ use $b/\ell^2\le{\rhoT}\le C_{\mathrm{wl}}/\ell^2$; and ${\rhoT}/\sigma_\pm\in[\,b/C_{\mathrm{wl}},1]$. For fixed $N$, $0<c_N\le2$, so multiplying by $c_N$ changes only the constants. All factors of $\ell$ cancel, so the bounds are uniform in $a$.
\end{proof}

\begin{remark}[What the reduction says]\label{rem:O7reading}
\textup{(i)} \emph{One scale.} Theorem~\ref{thm:final} bounds $m_A$, $\sigma$ and ${\rhoT}$ from below by multiples of $1/\ell$ and $1/\ell^2$. \hlink{hyp:NT}{(NT$_\ell$)} and \hlink{hyp:WL}{(WL$_\ell$)} bound them from above by multiples of the same powers. With $\ell$ a fixed physical length, \textup{(O7)} is exactly the statement that $\ell$ is the only scale, and Proposition~\ref{prop:conditional-o7} turns that statement into explicit ratios.

\textup{(ii)} \emph{The factor $c_N$.} The factor $1-\cos(2\pi/N)$ is not an exponent. When the unit-flux sectors are lowest, $1-z_T=2c_N(Z_1/Z^0)(1+o(1))$ (the discussion after Corollary~\ref{w:cor:rho2}). So $c_N$ is the Fourier weight of the condensate in the twist ratio, and ${\rhoT}$ is its rate (Lemma~\ref{lem:twistfe}(a)). For fixed $N$ it enters $\asymp$ as a constant.

\textup{(iii)} \emph{Where the inputs come from.} \hlink{hyp:NT}{(NT$_\ell$)} requires one observable whose connected correlation decays no faster than $e^{-C_{\mathrm{nt}}t/\ell}$. A version uniform in $t\ge\ell$, for an observable of the flowed algebra of Proposition~\ref{w:prop:limits}, passes to the continuum and gives \textup{(O6)} as well. \hlink{hyp:WL}{(WL$_\ell$)} is an upper bound on a free energy, so it is the natural target of a variational (trial-state) argument at scale $\ell$, not of a cluster expansion.
\end{remark}

\begin{proposition}[The twist free energy per sheet area carries no tension]\label{prop:twistconvex-nogo}
Fix $a\le a_*$ and a spatial torus $L$, and put $\theta_*=2\pi/N$. Let $\theta\mapsto Z_{L_0}(\theta)$, $\theta\in[0,\theta_*]$, be any family of positive partition functions on $L_0\times L$ with $Z_{L_0}(0)=Z^0$ and $Z_{L_0}(\theta_*)=Z^{\omega_T}$, the twist of Definition~\ref{w:def:rho2}, and put
\[
\mathcal F(\theta)=\lim_{L_0\to\infty}\frac{-1}{L_1L_2}\log\frac{Z_{L_0}(\theta)}{Z^0_{L_0}}
\]
wherever the limit exists.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item If $\rho_2(a;L)>0$, then the limit exists at $\theta_*$ and $\mathcal F(\theta_*)=0$.
\item Under \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} at scale $\ell$, \textup{(a)} applies for every $a\le a_*$ and every $L$. Hence no relation $\sigma_\pm(a)\asymp\mathcal F(\theta_*)$ holds, and no family has $\mathcal F\in C^2[0,\theta_*]$ with $\mathcal F(0)=\mathcal F'(0)=0$ and $\inf_{[0,\theta_*]}\mathcal F''>0$.
\item If the vacuum part of \textup{\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}} holds in both sectors, as in Proposition~\ref{w:prop:twistedaddon}, then $0\le-(L_1L_2)^{-1}\log z_T\le4a_0\ell^{-2}e^{-(b/\ell^2)L_0L_3}$ whenever $2a_0(L_1L_2/\ell^2)e^{-(b/\ell^2)L_0L_3}\le\frac12$, so the conclusion of \textup{(a)} holds in every joint limit with $L_0L_3\to\infty$ and $L_1L_2\,e^{-(b/\ell^2)L_0L_3}\to0$, in particular in the symmetric one.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Let $0<\rho'<\rho_2(a;L)$. By Definition~\ref{w:def:rho2}, $1-z_T\le e^{-\rho'L_0L_3}\le\frac12$ for all large $L_0$, and Lemma~\ref{lem:twistfe}(b) gives $0\le-\log z_T\le2(1-z_T)\to0$. Divide by the fixed area $L_1L_2$.

(b) Theorem~\ref{thm:final}(i)(d) gives $\rho_2(a;L)=\min_{e\ne0}(E_e-E_0)/L_3\ge b/\ell^2$. By Theorem~\ref{thm:final}(i)(c), $\sigma_-(a)\ge b/\ell^2>0$, which excludes $\sigma_\pm\asymp\mathcal F(\theta_*)=0$. If $\mathcal F$ were $C^2$ with $\mathcal F(0)=\mathcal F'(0)=0$ and $\mathcal F''\ge\kappa>0$, Taylor's formula would give $\mathcal F(\theta_*)=\int_0^{\theta_*}(\theta_*-\theta)\mathcal F''(\theta)\,d\theta\ge\kappa\theta_*^2/2>0$.

(c) Proposition~\ref{w:prop:twistedaddon} and Lemma~\ref{lem:twistfe}(b).
\end{proof}

\begin{remark}[Consequences for the twist-sector route to \textup{(O7)}]\label{rem:twistnogo}
Proposition~\ref{prop:twistconvex-nogo} is the quantitative form of Corollary~\ref{w:cor:noarea} and Remark~\ref{rem:twistinterp}. In the confining regime the cost of a twist per unit sheet area vanishes exactly. The tension sits in the decay rate of $1-z_T$ in the \emph{complementary} area $L_0L_3$, with weight $c_N$. So a formulation of \textup{(O7)} through the curvature of a twist free energy in a twist angle is excluded, whatever interpolation between the untwisted and the twisted action is used. The cancellation estimates of the interpolation (Remark~\ref{rem:twistinterp}, and its averaged form over exterior configurations) bear on the lower half of \textup{(O7)}, that is on ${\rhoT}>0$. The upper half needs non-decay inputs such as \hlink{hyp:NT}{(NT$_\ell$)} and \hlink{hyp:WL}{(WL$_\ell$)}.
\end{remark}

\section{Center-twist observables and the density \texorpdfstring{$\rho_2$}{rho2}}
\hdl{i}{At the box $0.977\le Z^\tau/Z^0\le1$, and the density of twist surfaces is at least $0.488\frac{N-1}N$ (Theorem~\ref{fst:thm}, Proposition~\ref{oh:density}).}
\subsection{Twisted partition functions}
Center twists were introduced by 't~Hooft \cite{tH79} as the order parameters dual to closed-product observables; their block versions go back to \cite{MP79}. For an exterior configuration $\eta$ on $Q^c$ and a central element $z\in\Z_N$, $z\ne1$, let $Z_Q^{(z)}(\eta)$ denote the partition function with a center flux $z$ inserted through $P_*$, and $Z^{(1)}_Q(\eta)$ the untwisted one. Define
\[
z_Q(\eta)=\frac{Z_Q^{(z)}(\eta)}{Z_Q^{(1)}(\eta)}=\E_{Q,\eta}\big[e^{-Y_Q}\big],\qquad Y_Q=\frac\beta N\sum_{p\in P_*}\Re\big((1-z)\,t_p\big),
\]
where $t_p$ denotes the plaquette transport.

\begin{proposition}[Free-energy representation]\label{prop:free}
With $F^{(z)}_Q(\eta)=-\log z_Q(\eta)$ one has $\Delta_Q(\eta)=-\log z_Q(\eta)$: the insertion cost of the center flux is exactly the logarithm of the twisted-to-untwisted ratio.
\end{proposition}
\begin{proof}
With $t_p=\Tr U_p$, inserting the flux replaces $1-\frac1N\Re t_p$ by $1-\frac1N\Re(zt_p)$ on $P_*$, so the twisted and untwisted actions differ by $Y_Q$ and $Z^{(z)}_Q(\eta)=Z^{(1)}_Q(\eta)\,\E_{Q,\eta}[e^{-Y_Q}]$. With $d\mu^{(z)}=z_Q^{-1}e^{-Y_Q}d\mu_{Q,\eta}$ one has $\log(d\mu_{Q,\eta}/d\mu^{(z)})=Y_Q-F^{(z)}_Q$, hence
\[
F^{(z)}_Q(\eta)=\E_{Q,\eta}[Y_Q]-\Ent\big(\mu_{Q,\eta}\,\big|\,\mu^{(z)}\big):
\]
the insertion cost is the mean twist action minus a relative entropy.
\end{proof}

The density of twisted blocks is the quantity on which the rest of the paper is built. Fix a block side $\ell$, a physical torus side $L\in\ell\mathbb N$, and partition $\Lambda_L$ into $n_L=(L/\ell)^4$ blocks $Q$ of side $\ell$; write $\eta_Q$ for the configuration on $Q^c$ and $\mu_L$ for the Wilson measure on $\Lambda_L$ at spacing $a$. For a block $Q$ and an exterior configuration $\eta$ on $Q^c$, $\mu_{Q,\eta}$ denotes the fine-level conditional Wilson law $\mu_L(\,\cdot\mid\eta_Q=\eta)$ on fine links in $Q$.

\noindent\emph{Definition (two-block conditioning).} For blocks $Q,Q'$ and an exterior configuration $\eta$ on $(Q\cup Q')^c$, $\mu_{Q\cup Q',\eta}$ denotes $\mu_L(\,\cdot\mid\eta_{Q\cup Q'}=\eta)$ on fine links in $Q\cup Q'$.
\begin{definition}[Twisted blocks and the center-vortex density]\label{def:rho2}
For $w\in\Z_N$ the \emph{sector law} of $Q$ given $\eta$ is
\[
P(\sigma_Q=w\mid\eta)=\frac{z^{(w)}_Q(\eta)}{\sum_{w'\in\Z_N}z^{(w')}_Q(\eta)},\qquad z^{(1)}_Q\equiv1,
\]
the law of the $\Z_N$ flux through $Q$ when flux sectors are summed with equal weight (Definition~\ref{w:def:sector}). ``$Q$ is twisted'' means $\sigma_Q\ne1$; it is an event of the sector-extended ensemble, not of $\mu_L$. The expected fraction of twisted blocks and the center-vortex density are
\[
\theta_L=\frac1{n_L}\sum_Q\E_{\mu_L}\big[P(\sigma_Q\ne1\mid\eta_Q)\big],\qquad \rho_2=\frac1{\ell^2}\liminf_{L\to\infty}\theta_L .
\]
A twisted block carries one sheet of area $\ell^2$ in volume $\ell^4$, so $\rho_2$ is a sheet area per unit volume. It is a linear functional of twist ratios, and is not the condensation rate of Definition~\ref{w:def:rho2}.
\end{definition}

\subsection{The minoration condition and the dilute-gas theorem}
The density is controlled by a single uniform lower bound on the twist ratios of physical blocks.
\begin{condition}[(M) uniform lower bound]\label{cond:M}
\[
\inf_{\eta\in E_{\mathrm{osc}}}z_Q(\eta)\ge c_*>0,
\]
uniformly in $a$, $Q$, $\eta$ at $\ell\asymp\Lambda^{-1}$, with $\sup_Q\mu(E_{\mathrm{osc}}(Q)^c)\le\varepsilon<1$. Here $E_{\mathrm{osc}}$ is the oscillation set of Definition~\ref{def:goodsets}.
\end{condition}

\begin{theorem}[Dilute gas]\label{thm:dilute}
Suppose that for every block $Q$ of the partition there is a measurable set $E_{\mathrm{good}}(Q)$ of exterior configurations with
\[
\mu_L\big(E_{\mathrm{good}}(Q)^c\big)\le\varepsilon<1\qquad\text{and}\qquad z^{(w)}_Q(\eta)\ge c_*\ \text{ for all }\eta\in E_{\mathrm{good}}(Q)\text{ and all }w\ne1 .
\]
Then, for every $L$ and every $a$,
\[
\theta_L\ \ge\ \bar c:=q_*(1-\varepsilon),\qquad\text{hence}\qquad \rho_2\ \ge\ \rho_{\min}:=\frac{\bar c}{\ell^2}>0,\qquad q_*=\frac{(N-1)c_*}{1+(N-1)c_*}.
\]
If the lower bound is assumed for one $w_0\ne1$ only, the same holds with $q_*$ replaced by $c_*/(1+c_*)$. In particular Condition~\ref{cond:M}, imposed for every $z\ne1$, gives $\rho_2\ge q_*(1-\varepsilon)/\ell^2$ with $\varepsilon=\sup_Q\mu_L(E_{\mathrm{good}}(Q)^c)$, with constants independent of $a$, $L$, $Q$ and $\eta$.
\end{theorem}
\begin{proof}
\emph{Step 1 (pointwise bound).} By Lemma~\ref{lem:sector}(a), $P(\sigma_Q\ne1\mid\eta)\ge q_*$ for every $\eta\in E_{\mathrm{good}}(Q)$; for every other $\eta$ it is $\ge0$. The map $\eta\mapsto P(\sigma_Q\ne1\mid\eta)$ is measurable, as a ratio of integrals of a jointly continuous positive integrand.

\emph{Step 2 (one block).} Integrating Step~1 against the marginal of $\mu_L$ on $Q^c$,
\[
\E_{\mu_L}\big[P(\sigma_Q\ne1\mid\eta_Q)\big]\ \ge\ q_*\,\mu_L\big(E_{\mathrm{good}}(Q)\big)\ \ge\ q_*(1-\varepsilon).
\]

\emph{Step 3 (all blocks).} Averaging Step~2 over the $n_L$ blocks gives $\theta_L\ge q_*(1-\varepsilon)$ for every $L$, with no use of translation invariance, of an infinite-volume limit, or of independence between blocks. Hence $\liminf_L\theta_L\ge q_*(1-\varepsilon)$, and dividing by $\ell^2$ gives the claim. With one sector, use Lemma~\ref{lem:sector}(b) in Step~1.
\end{proof}

\begin{theorem}[Averaged dilute-gas bound]\label{thm:avgdilute}
For all $a,L$, every block $Q$, every $z\ne1$ and every event $B\in\sigma(\eta_Q)\vee\sigma(V_Q)$ with $\mu_L(B)>0$,
\[
\tfrac12\,\mu_L(B)\exp\big(-\E_{\mu_L}[Y^+_{k_c}\mid B]\big)\ \le\ \E_{\mu_L}P(\sigma_Q\ne1\mid\eta_Q)\ \le\ \E_{\mu_L}\min\Big(\sum_{w\ne1}z^{(w)}_Q(\eta_Q),\,1\Big),
\]
where $Y_{k_c}=-\log\E_{Q,\eta}[e^{-Y^{(z)}_Q}\mid\G_{k_c}]$ and $Y^+=\max(Y,0)$. Hence
\[
\rho_2\ \ge\ \frac1{2\ell^2}\,\liminf_{L}\ \min_Q\ \sup_B\ \mu_L(B)\,e^{-\E[Y^+_{k_c}\mid B]} .
\]
\end{theorem}
\begin{proof}
$P(\sigma_Q\ne1\mid\eta)=f(X)$ with $f(x)=x/(1+x)$ and $X=\sum_{w\ne1}z^{(w)}_Q\ge z^{(z)}_Q$ (Lemma~\ref{lem:sector}). Since $\frac12\min(x,1)\le f(x)\le\min(x,1)$, the upper bound follows. By the tower identity (Theorem~\ref{thm:exact}), $z^{(z)}_Q(\eta)=\E_{Q,\eta}e^{-Y_{k_c}}\ge\E_{Q,\eta}[\mathbf 1_Be^{-Y^+_{k_c}}]=:Z_B(\eta)\le1$, so $f(X)\ge\frac12Z_B$. Since $\mu_{Q,\eta}$ is the conditional law of $\mu_L$ given the exterior, $\E_{\mu_L}Z_B=\E_{\mu_L}[\mathbf 1_Be^{-Y^+_{k_c}}]\ge\mu_L(B)e^{-\E[Y^+_{k_c}\mid B]}$ by Jensen. Average over blocks, take $\liminf_L$, and divide by $\ell^2$.
\end{proof}
\begin{remark}[Inputs of the averaged bound]\label{rem:avgdilute}
\textup{(i)} The inputs to $\rho_2>0$ are an event $B$ with $\inf\mu_L(B)\ge p_0$ and $\sup\E[Y^+_{k_c}\mid B]\le\bar C$, which give $\rho_2\ge p_0e^{-\bar C}/(2\ell^2)$. The chain through Condition~\ref{cond:M} is the case $B=A_z\cap\{\eta\in E_{\mathrm{osc}}\}$, with $p_0=(1-\varepsilon)c_0^{\mathrm S}$ and $\bar C=C_0+C'$. With the averaged bound, Condition~\ref{cond:S}, \textup{(Eg)} and the oscillation bounds are no longer links of the chain to Theorem~\ref{thm:main}(iv).

\textup{(ii)} The upper bound shows that averaging over $\eta$ does not unpin the edge. If the fixed-exterior ratios tend to $0$ on sets of exteriors whose probability tends to $1$ (Theorem~\ref{thm:edge} under \textup{(A)}, \textup{(B)}), then $\theta_L\to0$, as Remark~\ref{rem:infsup} states. The vortex-density pillar therefore reduces to the unpinned problem, ${\rhoT}>0$ of \S\ref{sec:torusroute}.
\end{remark}

\subsection{The twist condition}
In terms of the free energy of Proposition~\ref{prop:free}, the minoration reads as follows.
\begin{condition}[(TC) uniform two-sided bound]\label{cond:TC}
\[
0\le F^{(z)}_Q(\eta)\le C\qquad\text{uniformly in }\eta\in E_{\mathrm{osc}},
\]
where $F^{(z)}_Q(\eta)=-\log z_Q(\eta)$; i.e.
\[
e^{-C}\le z_Q(\eta)\le1,\qquad Y_Q\ge-O(1)
\]
uniformly at the physical scale.
\end{condition}
In words: the twist does not lower the action by more than an absolute constant. If $Y_Q$ could be arbitrarily negative, $z_Q>1$ would diverge and the system would be unstable to spontaneous creation of vortices with infinite energy gain. \hlink{cond:TC}{(TC)} implies \hlink{cond:M}{(M)} with $c_*=e^{-C}$; the upper bound $F\ge0$, i.e.\ $z_Q\le1$, is the statement that the twist costs non-negative free energy for good $\eta$.

\begin{remark}[Why Jensen is useless here]\label{rem:jensen}
With $b^{k_c}a=\ell$, the twist sheet of a block has $|P_*|=(\ell/a)^2=b^{2k_c}$ plaquettes. At one loop, $g_0^{-2}=2b_0\log(1/a\Lambda)$ with $b_0=11N/(48\pi^2)$, so $\beta=2N/g_0^2=\frac{11N^2}{12\pi^2}\log(1/a\Lambda)$. On the small-field set, Lemma~\ref{w:lem:affine} gives $Y_Q\ge\beta\gamma|P_*|$ with $\gamma=\frac12(1-\cos\frac{2\pi}N)$, hence
\[
Y_Q\ \ge\ \gamma\,\frac{11N^2}{12\pi^2}\,\log\frac1{a\Lambda}\;b^{2k_c}\ =\ \gamma\,\frac{11N^2}{12\pi^2}\,\log\frac1{a\Lambda}\,\frac{\ell^2}{a^2}\ \to\ +\infty .
\]
Hence by convexity
\[
\E_{Q,\eta}[e^{-Y_Q}]\ge e^{-\E_{Q,\eta}[Y_Q]}\to0 .
\]
This lower bound goes to zero and is useless for \hlink{cond:M}{(M)}: no uniform $c_*>0$ can come from Jensen. The correct reduction is to a large-deviation event where the twist is cheap:
\[
B_Q=\{\text{config in }Q:Y_Q=O(1)\}=\{Y_Q\le C_1\}
\]
for some $C_1=O(1)$ at scale $\ell$. Then on $B_Q$, $e^{-Y_Q}\ge e^{-C_1}$, and therefore
\[
z_Q(\eta)=\E_{Q,\eta}[e^{-Y_Q}]\ge\E_{Q,\eta}[e^{-Y_Q}\mathbf 1_{B_Q}]\ge e^{-C_1}\mu_{Q,\eta}(B_Q).
\]
Hence \hlink{cond:M}{(M)} would follow from
\[
\mu_{Q,\eta}(B_Q)\ge c_1>0\qquad\text{uniformly in }a,\ Q,\ \eta\in E_{\mathrm{osc}}.
\]
For the bare $Y_Q$ this fails: typical configurations have $Y_Q\sim a^{-2}\log(1/a)$, and Theorem~\ref{w:thm:energy} shows that $\mu(B_Q)\to0$ for every fixed $C_1$. The event must therefore be defined with the effective cost $Y_{k_c}=-\log\E[e^{-Y_Q}\mid\G_{k_c}]$, for which $z_Q=\E e^{-Y_{k_c}}\ge e^{-C_1}\mu(Y_{k_c}\le C_1)$ by Theorem~\ref{thm:exact}(iv); this is the form used in \S\ref{sec:AtoM} and in Hypothesis~\ref{lem:31}$(*)$.
\end{remark}

The elementary step in the proof of Theorem~\ref{thm:dilute} is the following.
\begin{lemma}[Sector weight]\label{lem:sector}
Let $c>0$. \textup{(a)} If $z_Q^{(w)}(\eta)\ge c$ for all $w\ne1$, then $P(\sigma_Q\ne1\mid\eta)\ge q_*(c):=(N-1)c/(1+(N-1)c)$. \textup{(b)} If $z_Q^{(w_0)}(\eta)\ge c$ for one $w_0\ne1$, then $P(\sigma_Q\ne1\mid\eta)\ge c/(1+c)$.
\end{lemma}
\begin{proof}
Each $Z^{(w)}_Q(\eta)$ is the integral of a strictly positive continuous function over a compact group, so $z^{(w)}_Q(\eta)\in(0,\infty)$. Hence $P(\sigma_Q\ne1\mid\eta)=X/(1+X)$ with $X=\sum_{w\ne1}z^{(w)}_Q(\eta)$, and $x\mapsto x/(1+x)$ is increasing on $[0,\infty)$. In (a), $X\ge(N-1)c$; in (b), $X\ge z^{(w_0)}_Q(\eta)\ge c$, since every term is positive.
\end{proof}

\begin{remark}[What the theorem rests on, and what it does not give]\label{rem:dilute}
\textup{(i)} The implication uses only the positivity of twisted partition functions and the monotonicity in Lemma~\ref{lem:sector}, and integration; it is Proposition~\ref{w:prop:density}(a) in the present normalization. The only hypothesis is the lower bound on twist ratios, i.e.\ Condition~\ref{cond:M}.

\textup{(ii)} Earlier versions stated $\rho_2\ge c_*/\ell^2$. Since $q_*\ge c_*$ only when $c_*\le\frac{N-2}{N-1}$ (so never for $N=2$), and $q_*\ge c_*/2$ when $c_*\le\frac{2N-3}{N-1}$, the correct constant is $\bar c=q_*(1-\varepsilon)$, and it is used in every later statement (Definition~\ref{def:standing}, Lemma~\ref{lem:margin}, Theorem~\ref{thm:main}).

\textup{(iii)} A positive fraction of twisted blocks does not by itself give unbroken center symmetry, percolation of vortices, or an area law: by Proposition~\ref{w:prop:maxwell} the analogous block fraction is positive in a theory with no area law. In this paper those conclusions are the subject of Theorem~\ref{thm:main}, under its stated hypotheses.
\end{remark}
\subsection{The non-circular route}
The order of the argument is \emph{not} $3.1\Rightarrow(M)\Rightarrow\rho_2\Rightarrow\kappa\Rightarrow3.1$. The non-circular route is
\[
\text{mass }1/\ell\ \Rightarrow\ E_{\mathrm{osc}}\ \Rightarrow\ \text{Hypothesis~H}\ \Rightarrow\ \hlink{cond:M}{(M)}\ \Rightarrow\ \rho_2\ge\rho_{\min}.
\]
\begin{itemize}[itemsep=2pt]
\item Mass $1/\ell$ is chosen by hand in \S3 to avoid circularity: $G_B=\mathcal L_B^{-1}$ with $\mathcal L_B=-\Delta+1/\ell^2$ has Combes--Thomas decay \cite{CT73} $|G_B(x,y)|\le Ce^{-c|x-y|/\ell}$ independent of $\rho_2$. This gives the decay of $J_{vw}$ used in the definition of $E_{\mathrm{osc}}$ (Definition~\ref{def:goodsets}); the measure of its complement is the input $\varepsilon<1$ of Theorem~\ref{thm:dilute}. No $\rho_2$ enters.
\item On $E_{\mathrm{osc}}$, the input is $\sup_{A_z}W-\inf_VW\le2C$ for $W=\beta_{k_c}S_{k_c}+\Phi_Q$ (Condition~\ref{cond:S}). It concerns $O(1)$ variables only: $|P^{*,\mathrm{coarse}}|=m=O(1)$ and $\Haar(A_z)=c_{\Haar}>0$ independent of $a$ [P]; the oscillation of $\beta_{k_c}S_{k_c}$ is at most $12\bar\beta$ deterministically, and that of $\Phi_Q$ is at most $C_0$ on $E_{\mathrm{osc}}$ by definition, so clauses 1--2 of Condition~\ref{cond:S} hold on $E_{\mathrm{osc}}$ (Proposition~\ref{prop:coarseweight}). This is \S3.2, without LSI.
\item Proposition~\ref{prop:CA} then gives $\nu_{k_c,Q,\eta}(A_z)\ge c_{\Haar}e^{-2C}=c_0$ and $z_Q\ge c_0e^{-C_1}=c_*>0$, hence $\rho_2\ge\rho_{\min}=q_*(1-\varepsilon)/\ell^2$ by Theorem~\ref{thm:dilute}. $\rho_{\min}$ uses only $c_{\Haar}$, $C$ and $\varepsilon$, no $\kappa$.
\end{itemize}
So LSI is not used for \S3.2; the c-dual switch is used there only as openness of $V\mapsto\mathcal U_Q$, not as a measure pushforward (see \S5).

\subsection{Center-twist observables: exact identities}\label{w:sec:identities}

The identities of this section carry information between twist ratios, boundary data, the transfer matrix, electric flux and the coupling, with no loss. Every later argument passes through them.

\subsubsection{Twist classes and boundary voltages}
\begin{lemma}[Only the class matters]\label{w:lem:class}
If $c\in C^1(\Lambda;\Z_N)$, then $Z^{\omega+\delta c}=Z^\omega$. For an embedded block, the same holds when $c$ is supported on links of $Q$. In particular, if $\omega$ is supported on plaquettes with all links in $Q$ and $\delta\omega=0$ there, then $z^\omega_Q(\eta)=1$, since $H^2(Q,\partial Q;\Z_N)=0$.
\end{lemma}
\begin{proof}
Substitute $U_l\mapsto z^{-c(l)}U_l$. Haar measure is invariant under multiplication by central elements, and $U_p\mapsto z^{-(\delta c)(p)}U_p$ because $z$ is central. The last statement is Lefschetz duality \cite[Thm.~3.43]{Hat02}.
\end{proof}

\begin{corollary}[No area term in twist free energies]\label{w:cor:noarea}
For a $2$-chain $D$ of the dual lattice with $\Z_N$ coefficients, let $\omega_D\in C^2(\Lambda;\Z_N)$ be its Poincaré dual, which is $1$ on the plaquettes pierced by $D$, and put $F(D)=-\log(Z^{\omega_D}/Z^0)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item If $D-D'=\partial V$ for a dual $3$-chain $V$, then $F(D)=F(D')$. In particular $F(D)$ depends only on $\partial D$ when $D$ ranges over the dual surfaces with a given boundary in a fixed homology class rel boundary.
\item Suppose that $F(D)=\sigma|D|+B(\partial D)$ for every dual surface $D$ in such a family, with $\sigma$ independent of $D$ and $B$ a function of the boundary alone. If the family contains two surfaces with the same boundary and different areas, then $\sigma=0$.
\end{enumerate}
The same holds at every step of the block-spin tower, since blocking leaves the twist ratios unchanged (Theorem~\ref{thm:exact}).
\end{corollary}
\begin{proof}
(i) Let $c\in C^1(\Lambda;\Z_N)$ be the Poincaré dual of $V$, which is supported on the links dual to the $3$-cells of $V$. Under Poincaré duality the coboundary of cochains corresponds to the boundary of dual chains, so $\delta c=\omega_{\partial V}=\omega_D-\omega_{D'}$, with orientations fixed by the duality. Lemma~\ref{w:lem:class} gives $Z^{\omega_D}=Z^{\omega_{D'}+\delta c}=Z^{\omega_{D'}}$.
(ii) By (i), $\sigma|D|=\sigma|D'|$ with $|D|\ne|D'|$.
\end{proof}
\begin{remark}[What a coboundary twist changes, and what it does not]\label{w:rem:cobtwist}
Let $t'=t+\delta\omega$ with $\omega\in C^1(\Lambda;\Z_N)$, and write $E_t$ for the expectation with twisted action $S_t$. The central substitution of Lemma~\ref{w:lem:class} gives $E_{t'}[f]=E_t[f(z^{-\omega}\,\cdot\,)]$ for every bounded $f$. Hence:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item Partition functions, centre-neutral observables, and the moduli of all Wilson loops agree: $\langle W_C\rangle_{t'}=z^{-k\,\omega(C)}\langle W_C\rangle_t$ for a loop of $N$-ality $k$. Real parts of charged observables do change. For a single plaquette with $(\delta\omega)(p)=d\not\equiv0$, $E_{t'}[\operatorname{tr}U_p]=z^{-d}E_t[\operatorname{tr}U_p]$, so a positive real value $r$ becomes one with real part $r\cos(2\pi d/N)$.
\item The condition is that $t'-t$ be a coboundary, which is a condition on $H^2$, not on $\pi_1$. For example $S^2\times S^2$ is simply connected and has $H^2\ne0$. On a free cube $H^2=0$; with fixed boundary links the relevant group is $H^2(\Lambda,\partial\Lambda;\Z_N)$, as in Lemma~\ref{w:lem:class}; on $\mathbb T^4$ it is $H^2(\mathbb T^4;\Z_N)\cong\Z_N^6$.
\item A closed twist supported in a ball is a coboundary on the free cube and on $\mathbb T^4$, since $H^2_c$ of a ball vanishes. Such a local defect changes neither $Z$ nor any centre-neutral expectation, and its mixed response with any flux class vanishes identically: $\log Z(\lambda+h)=\log Z(h)$. Local double points of closed vortex sheets are therefore invisible. A nontrivial local effect needs an open sheet, whose boundary line is a Wilson-type object with its own renormalization.
\item If plaquette traces are constrained, $\operatorname{tr}U_p\in K_p$ for closed sets $K_p\subset\C$, the same substitution gives $Z(t+\delta\omega,K)=Z(t,z^{\delta\omega}K)$, with $(z^{r}K)_p=z^{r(p)}K_p$. A coboundary twist therefore acts only through the constraint frame, and it acts trivially when every $K_p$ is centre-invariant. For a single plaquette with $\sigma=1-\operatorname{Re}\operatorname{tr}U/N$, the cost $-\log[Z(r,K)/Z(0,K)]$ tends to $\beta(1-\cos2\pi r/N)$ as $K_p$ shrinks to $\{N\}$. This is the cost of one vortex plaquette, not a tension.
\item \emph{The smallest exact twist, with the primal--dual dictionary.} In $d=4$, a primal $k$-cell is dual to a $(4-k)$-cell, and a primal $k$-cochain corresponds to a dual $(4-k)$-chain, with $\delta$ corresponding to $\partial$ up to sign. So $\delta h=0$ if and only if $h^\vee$ is a dual cycle, and $h=\delta\omega$ if and only if $h^\vee=\pm\partial\omega^\vee$. The smallest exact twist is $h=\delta\mathbf 1_l$ for one link $l$: $h(p)=[p:l]\in\{\pm1\}$ on the six plaquettes containing $l$, and $0$ elsewhere. Its dual is the boundary of the dual $3$-cell of $l$. It is \emph{not} the cochain carried by the six faces of a primal $3$-cube $T$. That cochain is never closed: a $3$-cube $T'\ne T$ sharing one face with $T$ shares no other face, so $\delta h(T')=\pm1$. By (i), the twist $\delta\mathbf 1_l$ is undone by $U_l\mapsto z^{-1}U_l$.
\item \emph{Representatives versus sectors.} Three changes must be kept apart: a change of representative $t\mapsto t+\delta\omega$, a change of class in $H^2$, and a change of constrained configuration space as in (iv). Centre-neutral observables in the unconstrained ensemble detect only the second. In particular, a local resolution of a crossing that changes only the representative of an exact twist is invisible to every centre-neutral observable. Charged observables see it only through the phase in (i), and constrained ensembles only through the choice of the sets $K_p$.
\end{enumerate}
The only class-sensitive twisted loop ratios live on volumes with $H^2\ne0$, such as $\mathbb T^4$. Whether $\log|\langle W_C\rangle_h/\langle W_C\rangle_0|$ there has an area dependence is the periodic form of the open charged estimate.
\end{remark}

\begin{theorem}[Boundary-voltage identity]\label{w:thm:voltage}
Let $\partial_eQ$ be the set of exterior links lying in plaquettes of $\mathcal S_Q$, and let $c\in C^1(Q\cup\partial_eQ;\Z_N)$ satisfy $\delta c=\omega$ on $\mathcal S_Q$. Write $c=c^{\mathrm{int}}+c^\partial$. Then
\[
Z^\omega_Q(\eta)=Z^0_Q(z^{c^\partial}\eta),\qquad z^\omega_Q(\eta)=\frac{Z^0_Q(z^{c^\partial}\eta)}{Z^0_Q(\eta)}.
\]
For a twist sheet ending on $\partial Q$ one may take $c$ to be the indicator of the links crossing a Seifert hypersurface of the boundary curve of the sheet: the twist becomes a $\Z_N$-voltage on the boundary links, that is, an 't~Hooft loop on $\partial Q$.
\end{theorem}
\begin{proof}
For $p\in\mathcal S_Q$, $\sigma(z^{\omega(p)}U_p(U,\eta))=\sigma(U_p(z^{c^{\mathrm{int}}}U,z^{c^\partial}\eta))$; change variables $U\mapsto z^{-c^{\mathrm{int}}}U$.
\end{proof}

\begin{corollary}[Linking]\label{w:cor:linking}
Under $U_l\mapsto z^{c(l)}U_l$ a fundamental Wilson loop $W(C)=\frac1N\Tr\prod_{l\in C}U_l$ is multiplied by $z^{\langle c,C\rangle}$, and adjoint loops are invariant. If $\delta c$ is a closed sheet, $\langle c,C\rangle$ is its linking number with $C$ modulo $N$.
\end{corollary}

\begin{proposition}[Twist flux and the $\mathbb{CP}^{N-1}$ charge]\label{w:prop:cpflux}
Let $N\ge2$, $H=S(U(1)\times U(N-1))\cong U(N-1)$, and $Z\cong\Z_N$ the center of $SU(N)$, which lies in $H$. Then $\mathbb{CP}^{N-1}=SU(N)/H=PSU(N)/(H/Z)$, and:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $\pi_2(\mathbb{CP}^{N-1})\cong\pi_1(H)\cong\Z$;
\item there is an exact sequence
\[
0\longrightarrow\pi_2(\mathbb{CP}^{N-1})\xrightarrow{\ \partial'\ }\pi_1(H/Z)\xrightarrow{\ \iota_*\ }\pi_1(PSU(N))\cong\Z_N\longrightarrow0,
\]
and the image of $\partial'$ is the image of $\pi_1(H)$ under the covering $H\to H/Z$;
\item for a $PSU(N)$-bundle $P$ over $S^2$ with 't~Hooft flux $w\in\Z_N$, the reductions of $P$ to $H/Z$ \textup{(}each section of $P\times_{PSU(N)}\mathbb{CP}^{N-1}$ determines one\textup{)} have classes $m\in\pi_1(H/Z)$ with $\iota_*m=w$; these form one coset of $\pi_2(\mathbb{CP}^{N-1})$.
\end{enumerate}
In particular, $\pi_2(\mathbb{CP}^{N-1})$ is exactly the group of reduced charges of flux zero: a nonzero 't~Hooft flux is never an element of $\pi_2(\mathbb{CP}^{N-1})$, and is the image of the reduced charge modulo that subgroup.
\end{proposition}
\begin{proof}
(i) The fibration $H\to SU(N)\to\mathbb{CP}^{N-1}$ and $\pi_2(SU(N))=\pi_1(SU(N))=0$ give $\pi_2(\mathbb{CP}^{N-1})\cong\pi_1(H)$, and $\pi_1(U(N-1))\cong\Z$ through the determinant.
(ii) The fibration $H/Z\to PSU(N)\to\mathbb{CP}^{N-1}$ gives $\pi_2(PSU(N))\to\pi_2(\mathbb{CP}^{N-1})\to\pi_1(H/Z)\to\pi_1(PSU(N))\to\pi_1(\mathbb{CP}^{N-1})$, with $\pi_2(PSU(N))=\pi_2(SU(N))=0$ and $\pi_1(\mathbb{CP}^{N-1})=0$; and $\pi_1(PSU(N))\cong Z$ because $SU(N)$ is its simply connected cover. The quotient maps form a morphism of fibrations over the identity of $\mathbb{CP}^{N-1}$, so $\partial'=q_*\circ\partial$ with $\partial$ the isomorphism of (i) and $q:H\to H/Z$.
(iii) Principal bundles over $S^2$ with connected structure group $K$ are classified by $\pi_1(K)$ through clutching, and a reduction of $P$ to $H/Z$ is an $H/Z$-bundle whose extension to $PSU(N)$ is isomorphic to $P$, that is, a class $m$ with $\iota_*m=w$. By (ii) these form a coset of $\ker\iota_*=\partial'\pi_2(\mathbb{CP}^{N-1})$.
\end{proof}

For $N=2$: $H=U(1)$, $H/Z\cong U(1)$, the covering is $z\mapsto z^2$, $\pi_2(\mathbb{CP}^1)=\pi_2(S^2)$ is the subgroup $2\Z\subset\pi_1(H/Z)\cong\Z$, and the flux is the reduced charge modulo $2$.

\begin{remark}[What the twist is not]\label{w:rem:notpi2}
Proposition~\ref{w:prop:cpflux} concerns bundles over a sphere linking the twist, together with a reduction to $H$ supplied by an additional field, such as an adjoint field with eigenvalue multiplicities $(1,N-1)$ in an abelian projection. The pure gauge theory has no such field, so the reduced charge is not defined there, while the flux $w$ is. On the lattice there are no topological sectors at all: the configuration space $SU(N)^{\text{links}}$ is connected and the action is bounded, so a twist is a change of the action on the plaquettes of the sheet (Theorem~\ref{w:thm:voltage}), not a disconnected component. A classification of sectors also says nothing about their weights, which is the content of the twist-ratio problem. A proposed contour invariant $\Omega=\oint\Tr(H\wedge D_AH)$ for an adjoint $0$-form $H$ vanishes identically: $\Tr(H[A,H])=0$ by cyclicity and $\Tr(H\,dH)=\frac12d\Tr(H^2)$ is exact.
\end{remark}

\subsubsection{Transfer matrix and electric flux}
Let $T$ be the transfer matrix of the Wilson action on $L^2$ of spatial link configurations of a time slice; it is self-adjoint with $0\le T\le1$ after normalization \cite{OS78,Lus77}, its kernel is continuous on a compact space, so $T^m$ is trace class for $m\ge2$, and $Z^0=\Tr T^{n_0}$. Let $\omega$ multiply each spatial link $U_3(x)$ with $x_3=c$ by $z$, and $(\Omega\psi)(U)=\psi(\omega U)$.

\begin{lemma}[Twist ratios are traces]\label{w:lem:trace}
\textup{(a)} $\Omega$ is unitary, $\Omega^N=1$, $\Omega$ commutes with gauge transformations, and $[\Omega,T]=0$.
\textup{(b)} $Z^{\omega_T}=\Tr(\Omega\,T^{n_0})$, and $0<z_T\le1$.
\end{lemma}
\begin{proof}
(a) Unitarity and $\Omega^N=1$ follow from central invariance of Haar measure and $z^N=1$; gauge covariance holds because $z$ is central. In the kernel $T(U,U')$ the plaquettes containing a link $U_3(x)$ or $U_3'(x)$ with $x_3=c$ are spatial $(i,3)$-plaquettes, which contain $U_3(x)$ and $U_3(x+\hat\imath)^{-1}$, and temporal $(0,3)$-plaquettes, which contain $U_3(x)$ and $U_3'(x)^{-1}$; each acquires $zz^{-1}=1$. Hence $T(\omega U,\omega U')=T(U,U')$, and with Haar invariance $\Omega T=T\Omega$.
(b) In the slab $[t,t+1]$ the link $U_3'(x)$, $x_3=c$, enters only the temporal $(0,3)$-plaquette based at $(t,x)$, which lies in $\operatorname{supp}\omega_T$, so the twisted slab kernel is $T(U,\omega U')$ and $Z^{\omega_T}=\Tr(\Omega T^{n_0})$, up to the orientation convention, which replaces $\Omega$ by $\Omega^{-1}$. The twisted Boltzmann weight is strictly positive, so $Z^{\omega_T}>0$, and hence $z_T>0$. Writing $T^{n_0}=\sum_i\lambda_i^{n_0}|e_i\rangle\langle e_i|$ with $\lambda_i\ge0$, $|\Tr(\Omega T^{n_0})|\le\sum_i\lambda_i^{n_0}=Z^0$.
\end{proof}

\begin{lemma}[Electric-flux decomposition]\label{w:lem:eflux}
Let $P_e$, $e\in\Z_N$, be the spectral projections with $\Omega=\sum_ez^eP_e$, and $Z_e=\Tr(P_eT^{n_0})$. Then $Z_e\ge0$, $Z^0=\sum_eZ_e$, and
\[
1-z_T=\sum_{e\ne0}\Big(1-\cos\frac{2\pi e}N\Big)\frac{Z_e}{Z^0},\qquad c_N\,\frac{Z^0-Z_0}{Z^0}\le1-z_T\le2\,\frac{Z^0-Z_0}{Z^0},
\]
with $c_N=1-\cos(2\pi/N)$. If $1-z_T\le Ce^{-\sigma'L_0L_3}$ for all $L_0$ at fixed $L_1,L_2,L_3$, then $E_e-E_0\ge\sigma'L_3$ for every $e\ne0$, where $E_e=-a^{-1}\log\|P_eT\|$ and $E_0=-a^{-1}\log\|T\|$.
\end{lemma}
\begin{proof}
By Lemma~\ref{w:lem:trace}(a) the $P_e$ commute with $T\ge0$, so $Z_e=\Tr(T^{n_0/2}P_eT^{n_0/2})\ge0$, and $\sum_eP_e=1$. By Lemma~\ref{w:lem:trace}(b), $Z^{\omega_T}=\sum_ez^eZ_e$, which is real since the twisted integrand is real; hence $Z^{\omega_T}=\sum_e\cos(2\pi e/N)Z_e$, and subtracting from $Z^0$ gives the identity. The two-sided bound follows from $c_N\le1-\cos(2\pi e/N)\le2$ for $e\ne0$. For the last statement, $P_eT\ge0$ is compact, so $\|P_eT\|$ is an eigenvalue and $Z_e\ge\|P_eT\|^{n_0}=e^{-L_0E_e}$; also $Z^0\le\|T\|^{n_0-2}\Tr T^2$. Hence $Z_e/Z^0\ge e^{-L_0(E_e-E_0)}\|T\|^2/\Tr T^2$, and combining with the lower bound gives $e^{-L_0(E_e-E_0)}\le C'e^{-\sigma'L_0L_3}$ for all $L_0$.
\end{proof}

The last statement is 't~Hooft's criterion \cite{tH79}: electric flux wrapping the $3$-direction has energy growing linearly in its length. Thus the Tomboulis--Yaffe rate \emph{is} the electric-flux tension. It is not implied by a spectral gap: a gap gives decay $e^{-mL_0}$, not $e^{-\sigma'L_0L_3}$, and a gapped theory can screen flux.

\begin{mainH}
Let $d=4$, $G=SU(N)$ with $N\ge2$, and take the Wilson action. Fix physical extents $\ell_0,\dots,\ell_3>0$ and any sequence $a_k\to0$ with $n_\mu=\ell_\mu/a_k\in\mathbb N$, together with \emph{arbitrary} couplings $\beta_k>0$; no trajectory is assumed. For $\mathbf k\in\Z_N^3$ let $Z^{(\mathbf k)}$ be the partition function with twist $k_\mu$ in the temporal planes $(0,\mu)$, $\mu=1,2,3$, and $z^{(\mathbf k)}_a=Z^{(\mathbf k)}/Z^0$.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \emph{Flux quantization at every spacing.} There is a probability measure $p_a$ on $\Z_N^3$, the electric-flux distribution, with
\[
z^{(\mathbf k)}_a=\sum_{\mathbf e\in\Z_N^3}p_a(\mathbf e)\,e^{2\pi i\,\mathbf e\cdot\mathbf k/N},\qquad
1-\Re z^{(\mathbf k)}_a=\sum_{\mathbf e}\Big(1-\cos\tfrac{2\pi\,\mathbf e\cdot\mathbf k}N\Big)p_a(\mathbf e).
\]
In particular $\mathbf k\mapsto z^{(\mathbf k)}_a$ is positive definite on $\Z_N^3$, $z^{(\mathbf 0)}_a=1$ and $|z^{(\mathbf k)}_a|\le1$.
\item \emph{Existence of the limit.} Every subsequence has a further subsequence along which $p_{a_k}\to p$ and $z^{(\mathbf k)}_{a_k}\to z^{(\mathbf k)}$ for all $\mathbf k$. Every such limit has the form of (a): $z=\widehat p$ for a probability measure $p$ on $\Z_N^3$. Electric flux is therefore quantized in $\Z_N^3$ in every continuum limit of the twist ratios, whatever the couplings.
\item \emph{Characterization of flux suppression.} For a limit point, $z^{(\mathbf k)}=1$ for all $\mathbf k$ if and only if $p=\delta_{\mathbf 0}$, and
\[
\frac1{N^3}\sum_{\mathbf k\in\Z_N^3}\big(1-\Re z^{(\mathbf k)}\big)=1-p(\mathbf 0),\qquad 1-p(\mathbf 0)\ \le\ \max_{\mathbf k}\big(1-\Re z^{(\mathbf k)}\big)\ \le\ 2\big(1-p(\mathbf 0)\big).
\]
\item \emph{Fixed strong coupling.} If $\beta_k=\beta\le\beta_0(N)$ for all $k$, where $\beta_0(N)$ is any coupling at which the Tomboulis--Yaffe bound of Theorem~\ref{w:thm:TY} holds with $\sigma>0$ in lattice units, then the limit exists along the whole sequence and $p=\delta_{\mathbf 0}$.
\end{enumerate}
\end{mainH}
\begin{proof}
(a) Let $\Omega_\mu$ be the operator of Lemma~\ref{w:lem:trace} for the slice $x_\mu=c$, $\mu=1,2,3$. It multiplies the links $U_\mu(x)$ with $x_\mu=c$ by the central element $z=e^{2\pi i/N}$. The three operators act on disjoint sets of links by central multiplication, so they commute. By Lemma~\ref{w:lem:trace}(a) each is unitary of order $N$ and commutes with $T\ge0$. Let $P_{\mathbf e}$ be their joint spectral projections, so that $\Omega_1^{k_1}\Omega_2^{k_2}\Omega_3^{k_3}=\sum_{\mathbf e}z^{\mathbf e\cdot\mathbf k}P_{\mathbf e}$ and $\sum_{\mathbf e}P_{\mathbf e}=1$. The twist supports in different planes are disjoint, so the argument of Lemma~\ref{w:lem:trace}(b), applied in each direction, gives $Z^{(\mathbf k)}=\Tr(\Omega_1^{k_1}\Omega_2^{k_2}\Omega_3^{k_3}T^{n_0})=\sum_{\mathbf e}z^{\mathbf e\cdot\mathbf k}Z_{\mathbf e}$, with $Z_{\mathbf e}=\Tr(T^{n_0/2}P_{\mathbf e}T^{n_0/2})\ge0$ and $\sum_{\mathbf e}Z_{\mathbf e}=Z^0$. Put $p_a(\mathbf e)=Z_{\mathbf e}/Z^0$. The real-part identity follows by taking real parts, and positive definiteness is Bochner's theorem on the finite group $\Z_N^3$.
(b) The probability measures on the finite set $\Z_N^3$ form a compact simplex, and $p\mapsto\widehat p$ is continuous. Choose a convergent subsequence of $p_{a_k}$.
(c) Average the real-part identity over $\mathbf k\in\Z_N^3$. For $\mathbf e\ne\mathbf 0$ the character $\mathbf k\mapsto e^{2\pi i\mathbf e\cdot\mathbf k/N}$ is non-trivial, so its average vanishes, and the average of $1-\cos(2\pi\mathbf e\cdot\mathbf k/N)$ is $1$. This gives the identity, and the lower bound follows since a maximum dominates an average. The upper bound uses $1-\cos\le2$. Finally, $z\equiv1$ forces $p(\mathbf 0)=1$, and conversely.
(d) At fixed $\beta$, Theorem~\ref{w:thm:TY}, applied with the directions relabelled, gives $0\le1-z^{(\mathbf k)}_a\le2n_\nu n_\rho e^{-\sigma n_0n_\mu}$ for a twist in the plane $(0,\mu)$ alone, with $\{\mu,\nu,\rho\}=\{1,2,3\}$. Here $n_\nu n_\rho e^{-\sigma n_0n_\mu}=\frac{\ell_\nu\ell_\rho}{a_k^2}e^{-\sigma\ell_0\ell_\mu/a_k^2}\to0$. By (a) with $\mathbf k=\hat\mu$, $1-z^{(\hat\mu)}_a\ge c_N\,p_a(\{e_\mu\ne0\})$, with $c_N=1-\cos(2\pi/N)$. Hence $p_{a_k}(\{\mathbf e\ne\mathbf 0\})\le\sum_\mu p_{a_k}(\{e_\mu\ne0\})\to0$, so $p_{a_k}\to\delta_{\mathbf 0}$ along the whole sequence. So $z^{(\mathbf k)}_{a_k}\to1$, and $p_{a_k}\to\delta_{\mathbf 0}$ by (c).
\end{proof}
\noindent Theorem~H requires no hypothesis and holds along every sequence of couplings. It does not identify the limit $p$, which may depend on the subsequence. Nor does it decide whether $p=\delta_{\mathbf 0}$ on a nontrivial limit. In case (d), the correlation length stays finite in lattice units, so the physical masses diverge as $a_k\to0$ and the limit is trivial. Along the asymptotically free trajectory, $p=\delta_{\mathbf 0}$ with a rate in the physical area is the content of \textup{(TF)} and of Theorem~D(c), and it remains conditional.

\subsubsection{The coupling track}
\begin{proposition}[Twist free energy as an integral]\label{w:prop:track}
For $k\in\Z_N$ let $S_k=\sum_p\sigma(z^{k\omega_T(p)}U_p)$ and $\langle\cdot\rangle_{k,\beta}$ the expectation with weight $e^{-\beta S_k}$. Then
\[
-\log z^{[k]}(\beta)=\int_0^\beta\Big(\langle S_k\rangle_{k,t}-\langle S_0\rangle_{0,t}\Big)\,dt.
\]
\end{proposition}
\begin{proof}
$\frac{d}{dt}\log Z^{[k]}(t)=-\langle S_k\rangle_{k,t}$, and $Z^{[k]}(0)=1$ for every $k$.
\end{proof}
The integrand is the excess action of the twisted sector; by Lemma~\ref{w:lem:trace} the integral is nonnegative for the 't~Hooft twist. The identity joins the strong-coupling end, where Theorem~\ref{w:thm:TY} controls the integrand, to the continuum end.

\subsubsection{Free energies, not energies}
\begin{lemma}[Exact reduction]\label{w:lem:reduction}
Let $R$ map interior configurations of a block to a compact space $X$ with normalized measure $\lambda$, and let the pushforwards of $e^{-S^s_Q(\cdot,\eta)}\prod dU_l$, $s\in\{\omega,0\}$, have densities $\rho^s_\eta$ with respect to $\lambda$. Put $W^s_\eta=-\log\rho^s_\eta$, $D_\eta=W^\omega_\eta-W^0_\eta$ and $\bar\mu=\rho^0\lambda/\int\rho^0$. Then $z^\omega_Q(\eta)=\int e^{-D_\eta}d\bar\mu$, and for every Borel $A\subset X$,
\[
z^\omega_Q(\eta)\ \ge\ \lambda(A)\exp\Big(-\big[\sup_AW^0_\eta-\inf_XW^0_\eta\big]-\sup_AD_\eta\Big).
\]
\end{lemma}
\begin{proof}
$z=\int\rho^\omega/\int\rho^0=\int e^{-D}\rho^0/\int\rho^0$. Restrict to $A$ and use \[\bar\mu(A)\ge\lambda(A)\,e^{-\sup_AW^0}/e^{-\inf W^0}.\]
\end{proof}

\begin{example}\label{w:ex:counter}
A bound on $W^0$ restricted to $A$ does not suffice. On $X=[0,1]$ with Lebesgue measure and $A=[0,\frac12]$, let $W^0=D=0$ on $A$ and $W^0=-M$, $D=K$ on $A^c$. Then $\bar\mu(A)=1/(1+e^M)$ and $z=\bar\mu(A)+\bar\mu(A^c)e^{-K}\to0$ as $M,K\to\infty$, although $W^0$ and $D$ vanish on $A$.
\end{example}
The estimate that suffices by itself is the free-energy bound
\begin{equation}\label{w:eq:Estar}
\textstyle\sup_{V\in X}\big[W^\omega_\eta(V)-W^0_\eta(V)\big]\le C_*.\tag{E$^*$}
\end{equation}

\begin{remark}[What does and does not flow]\label{w:rem:noflow}
If the renormalization-group map integrates fluctuations exactly, then $Z_k=Z$ and $Z^\omega_k=Z^\omega$ at every scale, so $-\log z$ is independent of the scale. What changes with the scale is the split $-\log z=-\log\int e^{-\Delta H_k}d\bar\mu_k$ into integrated modes and the coarse \emph{function} $\Delta H_k=H^\omega_k-H^0_k$. The classical action $\sim a^{-2}\log(1/a)$ of a thin twist sheet is the action of a representative, not a free energy. Constants subtracted from $Y$ rescale $z$ and are not available as counterterms. The bulk free-energy densities of the two sectors agree trivially, since the twist alters $O(L_1L_2)$ plaquettes.
\end{remark}

\subsubsection{Open lines and the Wilson-state threshold}
Let $\gamma$ be a lattice path from $x$ to $y$ with orientation signs $s_\ell=\pm1$ relative to the reference orientation of each link, let $W_\gamma=\frac1N\Tr\prod_{\ell\in\gamma}U_\ell^{s_\ell}$ (ordered along $\gamma$), let $d(\gamma)=\sum_{\ell\in\gamma}s_\ell=\sum_\mu(y-x)_\mu$, and let $\eta_\gamma=\delta\mathbf 1_\gamma$ be the seam twist, the $\mathbb Z_N$ 2-cochain that the substitution below produces. Write $\langle\cdot\rangle_\eta$ for the expectation with weight $e^{-S_\eta}$, normalized by $Z_\eta$.

\begin{proposition}[Open-line identity]\label{w:prop:openline}
\textup{(a)} $\langle W_\gamma\rangle_0=z^{d(\gamma)}\,\langle W_\gamma\rangle_{\eta_\gamma}$.
\textup{(b)} $\langle W_\gamma\rangle_0=0$ unless $d(\gamma)\equiv0\pmod N$.
\end{proposition}
\begin{proof}
Substitute $U_\ell\mapsto z^{m_\ell}U_\ell$ with $m=\mathbf 1_\gamma$ and signs $s_\ell$. Haar measure is invariant under multiplication by the central element $z^{m_\ell}$. Each plaquette holonomy transforms as $U_p\mapsto z^{(\delta m)_p}U_p$, so $S_0(z^mU)=S_{\eta_\gamma}(U)$ and $Z_0=Z_{\eta_\gamma}$. The open line transforms as $W_\gamma\mapsto z^{\sum_\ell s_\ell m_\ell}W_\gamma=z^{d(\gamma)}W_\gamma$. This gives (a). For (b), take $m\equiv1$ on all links. Then $(\delta m)_p=\sum_{\ell\in\partial p}\sigma_{p,\ell}=0$ on every plaquette, so $S_0$ is invariant, and the same substitution gives $\langle W_\gamma\rangle_0=z^{d(\gamma)}\langle W_\gamma\rangle_0$.
\end{proof}
The identity relates two ensembles, not two partition functions. It is the open-line analogue of the closed-loop statement in Lemma~\ref{w:lem:trace}, and it is exact.

\begin{proposition}[Spectral representation of a Wilson state]\label{w:prop:wstate}
Let $H\ge0$ be self-adjoint on a Hilbert space $\mathcal H$ with $V_H:=\inf\operatorname{spec}H$, let $\psi$ be a unit vector with spectral measure $\mu_\psi$, and let $W(T)=\langle\psi,e^{-TH}\psi\rangle$. Put $V_\psi:=\inf\operatorname{supp}\mu_\psi$. Then:
\textup{(i)} $W(T)=\int e^{-TE}\mu_\psi(dE)$, and $\mu_\psi$ is a probability measure;
\textup{(ii)} $W(T)\le e^{-TV_\psi}$ for all $T\ge0$;
\textup{(iii)} $V_\psi=\lim_{T\to\infty}\big(-T^{-1}\log W(T)\big)$, even when the infimum is not attained;
\textup{(iv)} $V_\psi\ge V_H$, with equality if and only if $\|P_{[V_H,V_H+\varepsilon)}\psi\|>0$ for every $\varepsilon>0$;
\textup{(v)} $V_\psi>V_H$ is possible: for $H=\operatorname{diag}(E_1,E_2)$ with $E_1<E_2$ and $\psi=e_2$, one has $V_\psi=E_2>E_1=V_H$.
\end{proposition}
\begin{proof}
(i) is the spectral theorem, and $\mu_\psi(\mathbb R)=\|\psi\|^2=1$. (ii) follows from $\operatorname{supp}\mu_\psi\subset[V_\psi,\infty)$. For (iii), let $V=V_\psi$ and $\varepsilon>0$, and put $m_\varepsilon=\mu_\psi([V,V+\varepsilon))>0$ by definition of the infimum of the support. Then $m_\varepsilon e^{-T(V+\varepsilon)}\le W(T)\le e^{-TV}$, which gives the limit. (iv): $\operatorname{supp}\mu_\psi\subset\operatorname{spec}H$ gives $V_\psi\ge V_H$. Also $\mu_\psi([a,b))=\|P_{[a,b)}\psi\|^2$, so $\mu_\psi([V_H,V_H+\varepsilon))>0$ for all $\varepsilon$ exactly when $V_\psi=V_H$. (v) is immediate from (i).
\end{proof}

\noindent\textbf{Application to static sources (CONDITIONAL).} Take the periodic lattice $\Lambda=\mathbb Z_{L_s}^3\times\mathbb Z_{L_t}$, let $H_R$ be the Hamiltonian on the Gauss-law space with fundamental and antifundamental charges at $x$ and $x+R$, with $V_a(R)=\inf\operatorname{spec}H_R-E_0$. Let $\psi_R=A_R\Omega$, where $A_R$ is the spatial Wilson segment with $1/N$ endpoint normalization. Then, as $L_t\to\infty$,
\[
W_a(R,T)=\langle\psi_R,e^{-TH_R}\psi_R\rangle\,e^{TE_0}
\]
whenever $\|\psi_R\|=1$. Two inputs are not established here: the normalization $\|\psi_R\|=1$ (it is the $1/N$ convention, checked only schematically) and the control of the complementary time channel at finite $L_t$, which contributes a positive term $e^{-(L_t-T)\Delta}$. Under both, Proposition~\ref{w:prop:wstate} applies with $V_\psi(R):=V_{\psi_R}$, and gives $W_a(R,T)\le e^{-TV_\psi(R)}$, $V_\psi(R)\ge V_a(R)$, and $V_\psi(R)=\lim_{T\to\infty}(-T^{-1}\log W_a(R,T))$.

\begin{proposition}[Equivalence to the rectangular area law]\label{w:prop:wstatearea}
Under the two inputs above, the bound $-\log W_a(R,T)\ge\sigma RT-C(R+T)$ for all $T$ holds if and only if $V_\psi(R)\ge\sigma R-C$. The forward direction is immediate from $T\to\infty$ and the exact decay rate. The converse uses $W_a\le e^{-TV_\psi}$ and the exact decay rate. Hence the candidate is equivalent, up to constants, to the rectangular area law. It is a reformulation of the area law and not a shortcut to it.
\end{proposition}

\begin{remark}[Open items for the Wilson-state threshold]\label{w:rem:wstateOpen}
The following are OPEN. (1) A lower bound $V_\psi(R)\ge\sigma R-C$ with $\sigma>0$ uniform in $a$ (equivalent to the area law by Proposition~\ref{w:prop:wstatearea}). (2) A sector-restricted gap for $H_R$ in the symmetry sector containing $\psi_R$. A symmetry can remove the ground state from the support of $\psi_R$, but it cannot remove the flux-tube tower, which in the confining regime populates both parity sectors with energies $V(R)+O(1/R)$. A sector-restricted threshold is therefore $V(R)$ up to sublinear corrections, and proving it grows linearly is again the area-law statement. I have not shown that $\psi_R$ lies in an excluded sector for $SU(N)$. (3) A uniform lower bound $E_e(L)-E_0(L)\ge\tau L$ for $e\ne0$ in the flux sectors of Lemma~\ref{w:lem:eflux}. (4) A spanning-cost bound $F(\Sigma)\ge\sigma|\Sigma|-C(\partial\Sigma)$, where $F(\Sigma)=-\log(Z_{\eta_\Sigma}/Z_0)$ and $\partial\Sigma$ is the boundary of the surface. The integrand of Proposition~\ref{w:prop:track} is the local excess, which is not a lower bound on $F$. A single-plaquette twist costs $\approx\beta(1-\cos(2\pi k/N))$ at large $\beta$, which overstates the free-energy cost because it ignores relaxation of neighbouring links. Proposition~\ref{w:prop:openline} is exact and does not bound $F$.
\end{remark}

\begin{remark}[Two elementary facts behind the spanning-cost question]\label{w:rem:spreadNonab}
\textup{(i)} \emph{Spread flux (PROVED).} Flux $\alpha$ spread over a transverse width $n$ has classical cost per plaquette $n(1-\cos(\alpha/n))\le\alpha^2/(2n)$, which tends to $0$ as $n\to\infty$. So a classical-action lower bound proportional to the area cannot hold for all such configurations. Any area law must come from the measure (entropy and fluctuations), not from the classical action alone.
\textup{(ii)} \emph{Non-Abelian link integrals (PROVED, standard Peter--Weyl and Weyl integration).} For $\mathbb Z_N$, the link integral of a monomial in $U$ and $\bar U$ is $1$ if its $N$-ality $\kappa\equiv0\pmod N$ and $0$ otherwise. For $SU(N)$ the same integral is the multiplicity of the trivial representation in the corresponding tensor product, which can vanish even when $\kappa\equiv0$. So $N$-ality counting is not a substitute for the Haar calculus, and any estimate that uses only $N$-ality proves too much.
\end{remark}

\section{Coarse-variable reduction and the good event}
\subsection{Conditional measure at the crossover scale}
The rare event of Remark~\ref{rem:jensen} is constructed in the coarse variables, where the configuration space is compact and of bounded dimension. Write the lattice field as
\[
U=V\cdot\xi,
\]
where $V$ is the block-averaged field after $k_c$ steps, $b^{k_c}a=\ell$, and $\xi$ is the UV fluctuation, $\ell_k=b^ka<\ell$. Integrating $\xi$ out, what remains in $Q_\ell$ is $O(1)$ degrees of freedom. The coarse measure given exterior $\eta$ on $Q^c$ is $\nu_{k_c,Q,\eta}:=(Q_{k_c})_\#\mu_{Q,\eta}$, the depth-$k_c$ block measure of the exact blocking tower (\S\ref{sec:exact}). Its density is displayed below; that display is the identity (P-F), which holds by the definition of $\Phi_Q$ (Remark~\ref{rem:PQdef}). It is given by
\[
d\nu_{k_c,Q,\eta}(V)=Z_{Q,\eta}^{-1}\exp\big(-\beta_{k_c}S_{k_c}(V)-\Phi_Q(\eta,V)\big)\,d\Haar(V),
\]
where:
\begin{itemize}[itemsep=2pt]
\item $V\in SU(N)^{O(1)}$; indeed $|P^{*,\mathrm{coarse}}|=O(1)$ after $k_c$ steps, so the number of coarse plaquettes in $Q$ is $O(1)$, and $d\Haar$ is product Haar measure on that compact manifold.
\item $S_{k_c}$ is local, plaquette-type, with
\[
|S_{k_c}(V)|\le C\frac{|Q|}{\ell^4}=O(1)\qquad\text{since }|Q|\sim\ell^4\text{ and }\beta_{k_c}=O(1).
\]
No factor $a^{-2}$ remains: the $a^{-2}$ divergence has been absorbed into the definition of $k_c$. In particular $S_{k_c}$ is bounded uniformly in $a$.
\item $\Phi_Q(\eta,V)$ is the tail field. It encodes the dependence on the exterior $\eta$ and the interaction between coarse variables induced by integrating $\xi$. Write it as
\[
\Phi_Q(\eta,V)=\sum_{v,w}J_{vw}(\eta)\,V_vV_w+\cdots
\]
with summable couplings
\[
|J_{vw}|\le Ce^{-c|v-w|/\ell}\quad\text{for }\eta\in E_{\mathrm{osc}}(Q),\qquad\sum_w|J_{vw}|\le C',
\]
the second being a clause of Definition~\ref{def:goodsets}(i).
The decay comes from the decay of the quadratic form $G_B$ --- the covariance of $\xi$ --- with mass $1/\ell$ for $k<k_c$:
\[
\mathcal L_B=-\Delta+1/\ell^2,\qquad|G_B(x,y)|\le Ce^{-c|x-y|/\ell}\quad\text{(Combes--Thomas \cite{CT73})},
\]
deliberately with mass $1/\ell$, not $\sqrt{\rho_2}$: $G_B$ is given a fixed IR regulator $\ell^{-1}$ by the block, so the bound holds whether or not the area-law regime holds, because $\ell\asymp\Lambda^{-1}$ is fixed and $k<k_c$ means $\ell_k\le\ell$. There is no circularity.
\item A second good set is the Sobolev ball of Definition~\ref{def:goodsets}(ii):
\[
E_{\mathrm{sob}}=\{\eta:\|\xi\|_{W^{1,4}}\le M_0\}\qquad\text{with }m=1/\ell,\ \mathcal L_B=-\Delta+m^2.
\]
No inclusion between $E_{\mathrm{sob}}$ and $E_{\mathrm{osc}}$ is used. On $E_{\mathrm{sob}}$, $U_p=\exp(a^2F/\ell^2)\approx1$, and the action is strictly convex:
\[
V_{\mathrm{eff}}=\beta\sum_p\Big(1-\tfrac1N\Re\Tr U_p\Big)+\frac1{2\ell^2}\|\xi\|^2,\qquad\Ric_{\mathbb{CP}^3}+\Hess V .
\]
The $\mathbb{CP}^3$ Ricci curvature $4g$ is not the Hessian of the Gibbs weight; it is the Ricci part of the Bakry--\'Emery criterion. The twist $\sum_p\Re\Tr((1-z)U_p)$ is concave globally on $SU(N)$ but convex on $E_{\mathrm{sob}}$ near $1$, because $1-\Re\Tr U\approx\frac12|\log U|^2$. Hence Brascamp--Lieb \cite{BL76} applies to the conditioned measure $\mu(\cdot\mid E_{\mathrm{sob}})$, not to the bare measure.
\end{itemize}

\begin{hypothesis}[Hypothesis H]\label{lem:31}
The hypothesis $(*)$ is the statement \textup{(H$_{k_c}$)} of Definition~\ref{def:closures}: there is an event $A\in\G_{k_c}$ \textup{(}one may take $A=A_z$\textup{)} with $\nu_{k_c,Q,\eta}(A)\ge p$ and
\[
\E\big[\,Y_{k_c}\,\big|\,A\big]\le C_0,\qquad Y_{k_c}=-\log\E\big[e^{-Y_Q}\,\big|\,\G_{k_c}\big],\tag{$*$}
\]
uniformly in $a$, $Q$ and $\eta\in E_{\mathrm{osc}}$. It does \emph{not} assume $Y^{\mathrm{micro}}=O(\delta)$ pointwise on $A_z$.
\end{hypothesis}
\begin{remark}[Correction to earlier versions]\label{rem:Hcorr}
Earlier versions phrased $(*)$ as ``the conditional expectation of the bare $Y^{\mathrm{micro}}$ is $O(1)$ with positive probability''. That statement is false: the bare twist energy carries the factor $\beta(a)$, and Theorem~\ref{w:thm:energy} excludes $\E[Y_Q\mid A]\le C_0$ on any event with $\mu(A)\ge c$ uniformly in $a$. By conditional Jensen $Y_{k_c}\le\E[Y_Q\mid\G_{k_c}]$, so the bare statement would imply $(*)$; the converse fails, and $(*)$ is the form used throughout. Under Condition~\ref{cond:S}, $(*)$ is equivalent to \textup{\hlink{cond:M}{(M)}} (Theorem~\ref{thm:equiv}); it is open.
\end{remark}
\noindent At fixed spacing $(*)$ holds with $C_0(a)=\beta|1-z|(\ell/a)^2$ (Proposition~\ref{sh:prop:fixedH}); its exact transport decomposition is Proposition~\ref{tc:prop:decomp}. It is $U$-determined, hence the same for a theory and its shadow (Proposition~\ref{sh:prop:invariant}), and it bounds $\rho_2^{\mathrm{dens}}$, not ${\rhoT}$ (Corollary~\ref{sh:cor:nobridge}).

\begin{proposition}[Variational upper bound on the coarse twist cost]\label{prop:Yvar}
Write $\mu_{\mathcal G}=\mu(\cdot\mid\G_{k_c})$ for the conditional law of the fine links given the coarse data, and let $Y_Q=S^{(z)}-S$ be the bare twist action.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item Pointwise in the coarse data, $Y_{k_c}=\min_\nu\big\{\E_\nu[Y_Q]+\Ent(\nu\,|\,\mu_{\mathcal G})\big\}$. The minimum is over probability measures on the fibre and is attained at the twisted conditional law. Hence $\E_\mu[Y_{k_c}^+]\le\E_\mu\big[\big(\E_{\nu_{\mathcal G}}[Y_Q]+\Ent(\nu_{\mathcal G}\,|\,\mu_{\mathcal G})\big)^+\big]$ for every $\G_{k_c}$-measurable family of trial measures $\nu_{\mathcal G}$.
\item Let $T$ be a measurable bijection of the fibre that preserves Haar measure, for instance left multiplication of each fine link by a group element depending only on the coarse data. Then $\nu=T_\#\mu_{\mathcal G}$ gives
\[
Y_{k_c}\le\E_{\mu_{\mathcal G}}\big[S^{(z)}\circ T-S\big].
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) is the Donsker--Varadhan formula $-\log\E_\mu e^{-W}=\min_\nu\{\E_\nu W+\Ent(\nu|\mu)\}$, applied to the conditional measure with $W=Y_Q$ and $Y_{k_c}=-\log\E[e^{-Y_Q}\mid\G_{k_c}]$. Then use monotonicity of $x\mapsto x^+$ and take expectations. (ii) $\mu_{\mathcal G}$ has Haar density $e^{-S}/Z$, and $T$ preserves Haar measure, so $T_\#\mu_{\mathcal G}$ has density $e^{-S\circ T^{-1}}/Z$. Hence $\Ent(T_\#\mu_{\mathcal G}|\mu_{\mathcal G})=\E_{T_\#\mu_{\mathcal G}}[S-S\circ T^{-1}]$, and $\E_{T_\#\mu_{\mathcal G}}[S^{(z)}-S]+\Ent=\E_{T_\#\mu_{\mathcal G}}[S^{(z)}-S\circ T^{-1}]=\E_{\mu_{\mathcal G}}[S^{(z)}\circ T-S]$.
\end{proof}

\begin{remark}[What the variational bound can and cannot give]\label{rem:Yvar}
\textup{(i)} A transport $T$ as in (ii) earns no entropy credit: the bound is the mean action increment after $T$ has moved the twist. If $T$ spreads the twist smoothly over the block, the increment is the classical action of a thick centre vortex of fixed physical size. In four dimensions the classical action is scale invariant, so this is $c\,\beta(a)$ with $c$ independent of $a$, instead of the bare $\beta(a)|P_*|$. This is not a proof; Proposition~\ref{prop:twistsemiclass} is a rigorous bound of the same type on a fixed lattice, logarithmic in $\beta$ but proportional to the number of sites $|\Lambda_1|$. Since $\beta(a)\sim2N\cdot2b_0\log(1/a)$, deterministic transport improves a power-law divergence to a logarithmic one, but no further.
\textup{(ii)} Removing the logarithm means replacing the bare coupling $\beta(a)$ by the running coupling at scale $\ell$. This needs trial measures $\nu_{\mathcal G}$ that are not pushforwards of $\mu_{\mathcal G}$ by a Haar-preserving map, which is ultraviolet renormalization input of the kind in \hlink{w:hyp:Ustar}{(U$_*$)}. So the sharpened target for \textup{\hlink{cond:M}{(M)}} is $Y_{k_c}\lesssim c\,\beta_{\mathrm{eff}}(\ell)=O(1)$ on an event of uniformly positive probability.
\textup{(iii)} A telescoping bound $Y_{k_c}^+\le Y_{k_0}^++\sum_{j=k_0}^{k_c-1}|Y_{j+1}-Y_j|$ is valid but cannot be bounded uniformly in $a$ when $k_0=0$. By Theorem~\ref{thm:exact}(ii) the means $\E Y_j$ decrease, so $\sum_j\E|Y_{j+1}-Y_j|\ge\E Y_0-\E Y_{k_c}$. The bare mean $\E Y_0$ carries the factor $\beta(a)$ (Remark~\ref{rem:Hcorr}). Starting at a coarser $k_0$ where $Y_{k_0}$ is already bounded assumes the conclusion. The signed form, in which the entropy gains $\E D_k\ge0$ must nearly cancel $\E Y_0$, is Theorem~\ref{thm:exact}(iii).
\textup{(iv)} \emph{Direction.} \textup{\hlink{cond:M}{(M)}} is an upper bound on twist cost, $-\log z_Q(\eta)\le C_0$. Any minoration of twist cost, of the form $Y\ge c_*$ or a positive entropy deficit, bounds $z_Q$ from above and points toward deconfinement. Such a bound cannot feed Theorem~\ref{thm:closeH2}.
\end{remark}
\paragraph{The energy obstruction.} The following three statements, from the analysis of the energy route, are the reason for Remark~\ref{rem:Hcorr}.
By Jensen's inequality, $\mathbb E[e^{-Y}]\ge\mu(A)\exp(-\mathbb E[Y\mid A])$ for every event $A$. A lower bound on a twist ratio would follow from events of probability bounded below on which the twist energy has bounded conditional mean. We show that no such events exist as $a\to0$.

\begin{lemma}\label{w:lem:affine}
There is $C_N<\infty$ with $|\operatorname{Im}\Tr U|\le C_N\sigma(U)$ on $SU(N)$. Let $\theta=2\pi k/N\ne0$, $\gamma=(1-\cos\theta)/2$ and $c_N=N(1-\cos\theta)/(2(N(1-\cos\theta)+C_N))$. For the twist $\omega=k\mathbf 1_{P_*}$,
\[
\sum_{p\in P_*}\sigma(U_p)\le c_N|P_*|\ \Longrightarrow\ Y\ge\beta\gamma|P_*|,\qquad\text{and always}\quad Y\ge-2\beta|P_*|.
\]
\end{lemma}
\begin{proof}
Near $\mathbf 1$ write $U=e^{iX}$ with eigenphases $\lambda_j$, $\sum\lambda_j=0$; then $\operatorname{Im}\Tr U=-\frac16\sum\lambda_j^3+O(|\lambda|^5)$ and $\sigma(U)=\frac1{2N}\sum\lambda_j^2+O(|\lambda|^4)$, while away from $\mathbf 1$, $\sigma$ is bounded below; this gives $C_N$. Next, $\Re\Tr((1-z^k)U)=(1-\cos\theta)\Re\Tr U+\sin\theta\operatorname{Im}\Tr U\ge N(1-\cos\theta)-(N(1-\cos\theta)+C_N)\sigma(U)$. Sum over $P_*$ and multiply by $\beta/N$. The last bound uses $|\Tr((1-z^k)U)|\le2N$.
\end{proof}

\begin{lemma}[Plaquette energy]\label{w:lem:plaqenergy}
On a symmetric torus in $d=4$, for every plaquette and every $\beta\ge1$,
\[
\langle\sigma(U_p)\rangle\le C'_N\,\frac{1+\log\beta}{\beta},\qquad C'_N=\max\Big\{\tfrac23(N^2-1),\ \tfrac43(N^2-1)\log(2\pi\sqrt N)+\tfrac{16}N\Big\},
\]
independently of the size of the torus.
\end{lemma}
\begin{proof}
Let $H=\sum_p\sigma_p$, $\varphi(\beta)=\log\int e^{-\beta H}d\Haar\le0$, and $n_\ell$, $n_p$ the numbers of links and plaquettes, with $n_\ell/n_p=2/(d-1)$. By convexity, $\varphi(\beta/2)\ge\varphi(\beta)+\frac\beta2\langle H\rangle_\beta$, so $\frac\beta2\langle H\rangle_\beta\le-\varphi(\beta)$. The Ricci curvature of $SU(N)$ is $\frac N2>0$ (Lemma~\ref{w:lem:ricci}) and its diameter is at most $2\pi\sqrt N$, so Bishop--Gromov gives $\Haar(B_\varepsilon)\ge(\varepsilon/(2\pi\sqrt N))^{N^2-1}$. Restrict every link to $B_{\varepsilon}$ with $\varepsilon=\beta^{-1/2}$: then $d(U_p,\mathbf 1)\le4\varepsilon$ and $\sigma_p\le8\varepsilon^2/N$ by \eqref{w:eq:sigma}, so $\varphi(\beta)\ge-n_\ell(N^2-1)\big(\frac12\log\beta+\log(2\pi\sqrt N)\big)-8n_p/N$. All plaquettes are equivalent under the lattice symmetries, so $\langle\sigma_p\rangle=\langle H\rangle/n_p$.
\end{proof}

\begin{theorem}[The energy route is inconsistent]\label{w:thm:energy}
Let $P_*$ be a set of plaquettes, $p\in(0,1]$, $C_0\ge0$, and $A$ any Borel set, possibly depending on $\beta$, $P_*$ and $L$, with $\mu(A)\ge p$ and $\mathbb E_\mu[Y\mid A]\le C_0$. With $s=\beta|P_*|$ and $s\gamma>C_0$,
\[
p\,\frac{\gamma-C_0/s}{\gamma+2}\le\frac{C'_N(1+\log\beta)}{c_N\beta}.
\]
Since $\beta(a)\to\infty$, no such family exists for small $a$.
\end{theorem}
\begin{proof}
Let $G=\{\sum_{P_*}\sigma_p\ge c_N|P_*|\}$ and $\mu_A=\mu(\cdot\mid A)$. By Lemma~\ref{w:lem:affine}, $C_0\ge\mathbb E_{\mu_A}[Y]\ge s\gamma\mu_A(G^c)-2s\mu_A(G)=s\gamma-s(\gamma+2)\mu_A(G)$, so $\mu(G)\ge\mu(A)\mu_A(G)\ge p(\gamma-C_0/s)/(\gamma+2)$. By Markov's inequality and symmetry, $\mu(G)\le\langle\sigma_p\rangle/c_N$, and Lemma~\ref{w:lem:plaqenergy} bounds $\langle\sigma_p\rangle$.
\end{proof}

\paragraph{The pinned defect.} The following bound on the twisted action at the edge of a sheet is used in \S\ref{sec:edge}.
\begin{proposition}[Thin monopole loop]\label{w:prop:monopole}
Let $\mathcal C_\partial$ be the set of $3$-cubes $c$ with $(\delta\omega)(c)\ne0$, and $d'_N=2\sqrt N\sin(\pi/N)$. For every $c\in\mathcal C_\partial$ and every configuration, $\sum_{f\subset c}|z^{\omega(f)}U_f-\mathbf 1|\ge d'_N$. Let $\mathcal C'\subset\mathcal C_\partial$ be pairwise face-disjoint, call a face frozen if all its links lie outside $Q$, and suppose $\omega$ vanishes on frozen faces of each $c\in\mathcal C'$ and these faces satisfy $\sum_{f\text{ frozen}}|U_f(\eta)-\mathbf 1|\le d'_N/2$. Then for every interior configuration
\[
S^\omega_Q(U,\eta)\ge\frac{\beta\sin^2(\pi/N)}{72}\,|\mathcal C'|.
\]
For a twist sheet of side $\ell$ ending on $\partial Q$, $\mathcal C'$ can be taken of size $2\ell/a$.
\end{proposition}
\begin{proof}
By the lattice Bianchi identity, a suitably ordered product of conjugates of $U_f^{\pm1}$ over the six faces of $c$ equals $\mathbf 1$, so replacing $U_f$ by $z^{\omega(f)}U_f$ multiplies the product by the central element $z^{(\delta\omega)(c)}\ne\mathbf 1$. The Hilbert--Schmidt distance to $\mathbf 1$ is conjugation invariant, satisfies $|V^{-1}-\mathbf 1|=|V-\mathbf 1|$ and $|VW-\mathbf 1|\le|V-\mathbf 1|+|W-\mathbf 1|$, and $|z^k-\mathbf 1|=2\sqrt N|\sin(\pi k/N)|\ge d'_N$. Under the frozen-face hypothesis some non-frozen face has $|z^{\omega(f)}U_f-\mathbf 1|\ge d'_N/12$, and on it $\sigma\ge(d'_N)^2/(288N)=\sin^2(\pi/N)/72$ by \eqref{w:eq:sigma}. Face-disjointness lets the contributions add.
\end{proof}

\subsubsection{Further obstructions}\label{w:sec:nogofurther}
\begin{corollary}[Separation of the twisted measure]\label{w:cor:separation}
Let $z_*=\mathbb E_\mu[e^{-Y}]$ and $\mu^\omega=z_*^{-1}e^{-Y}\mu$. Then $-\log z_*=\mathbb E_{\mu^\omega}[Y]+H(\mu^\omega\mid\mu)$. If $z_*\ge e^{-C}$ with $s\gamma>C$, then, with $q=(\gamma-C/s)/(\gamma+2)$,
\[
H(\mu^\omega\mid\mu)\ge q\log\frac{c_N\beta}{C'_N(1+\log\beta)}-\log2,\qquad \mathbb E_{\mu^\omega}[Y]\le C-H(\mu^\omega\mid\mu).
\]
\end{corollary}
\begin{proof}
The identity is $H(\mu^\omega\mid\mu)=\mathbb E_{\mu^\omega}[-Y]-\log z_*$. Since $H\ge0$, $\mathbb E_{\mu^\omega}[Y]\le C$, and the decomposition in the proof of Theorem~\ref{w:thm:energy} with $\mu^\omega$ in place of $\mu_A$ gives $\mu^\omega(G)\ge q$. By data processing for the partition $\{G,G^c\}$, $H\ge\mu^\omega(G)\log(1/\mu(G))-\log2$.
\end{proof}

\begin{remark}[The same argument at a physical scale]\label{w:rem:coarseenergy}
Theorem~\ref{w:thm:energy} concerns the bare twist energy $Y$, which carries the factor $\beta(a)$. It does not apply to an event $A$ defined on coarse variables at the crossover scale, where the effective coupling is of order one: there Jensen's inequality gives $z\ge\mu(A)e^{-\mathbb E[Y^{\mathrm{eff}}\mid A]}$ with nothing divergent in sight. What that version needs is the following, and each item is part of the open problem.
\begin{enumerate}[label=(\alph*),leftmargin=*,itemsep=0pt]
\item \emph{A sup-norm bound, not a probability bound.} A lower bound on the probability of $A$ under the effective measure requires the effective action to be bounded above on $A$ and the normalization to be controlled, which needs a lower bound on the effective action everywhere. That $A$ has positive Haar measure, by openness of the product map, gives neither; and a bound on the probability of the set where the effective action is large does not bound its supremum on $A$.
\item \emph{Uniformity in $a$.} The effective action is the result of $\log(\ell/a)$ steps. Its boundedness at the step where the coupling is of order one is \hlink{w:hyp:Ustar}{(U$_*$)} together with the block estimate \hlink{w:hyp:CRK}{(C$_{R,K}$)}; it is not a consequence of the event being defined on a number of coarse plaquettes independent of $a$.
\item \emph{The twist cost at the coarse scale.} The twisted measure, coarse-grained, has its own effective action. That it equals the untwisted one with the central element inserted on a coarse sheet, at a cost of order one on $A$, is the statement to be proved; on small fine fields the part of the twist that depends on the coarse field alone is the term $\beta\gamma|P_*|$ of Lemma~\ref{w:lem:affine}, and declaring it part of the effective action moves the difficulty and does not remove it.
\item \emph{One-loop integration with an imposed mass.} Integrating the modes between $a$ and $\ell$ in a Gaussian approximation, with a mass $1/\ell$ put into the decomposition and not taken from the theory, is free of circularity, and the resulting kernels decay at scale $\ell$ uniformly in the background field by the diamagnetic inequality \cite{BFS79} (not by a conjugation: the covariant Laplacian in a background is conjugate to the free one only for a pure gauge). But the logarithm of the determinant is not bounded: it is the one-loop renormalization of the coupling, of order $b_0\log(\ell/a)$ times the coarse action, which is how $\beta(a)$ becomes the effective coupling; and the Gaussian approximation is controlled for large coupling constant $\beta$ only, which fails at the crossover.
\end{enumerate}
\end{remark}
A twist ratio bounded below is therefore compatible with Theorem~\ref{w:thm:energy} only through configurations that the untwisted measure suppresses and $e^{-Y}$ rewards: the mean twist energy under the twisted measure tends to $-\infty$. The theorem excludes the energy route, not a lower bound on twist ratios. A thick vortex in which every twisted plaquette is close to $\mathbf 1$ does not have $Y=O(1)$; by Lemma~\ref{w:lem:affine}, $Y\ge\beta\gamma|P_*|$.

\paragraph{Concentration on the fiber has the wrong sign.}
Write $\delta Y=Y-\mathbb E[Y\mid V]$ for coarse variables $V$, so that $e^{-D(V)}=e^{-\mathbb E[Y\mid V]}\mathbb E[e^{-\delta Y}\mid V]$.

\begin{theorem}[Fibre concentration and the twist cost]\label{w:thm:herbst}
Let $\mu_V$ be a probability measure on a fibre $\mathcal F_V$ with metric $d$, and assume:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $\operatorname{Ent}_{\mu_V}(f^2)\le\frac2\alpha\int|\nabla f|^2\,d\mu_V$ for all bounded Lipschitz $f$, with $\alpha>0$;
\item $Y:\mathcal F_V\to\mathbb R$ is Lipschitz with $|\nabla Y|\le\Lambda_Y$ $\mu_V$-almost everywhere.
\end{enumerate}
Let $D(V)=-\log\int e^{-Y}\,d\mu_V$. Then
\[
\mathbb E_{\mu_V}[Y]-\frac{\Lambda_Y^2}{2\alpha}\ \le\ D(V)\ \le\ \mathbb E_{\mu_V}[Y].
\]
\end{theorem}
\begin{proof}
Upper bound. By Jensen's inequality, $\int e^{-Y}\,d\mu_V\ge\exp\big(-\mathbb E_{\mu_V}Y\big)$, so $D(V)\le\mathbb E_{\mu_V}Y$.

Lower bound. Write $M(t)=\mathbb E_{\mu_V}[e^{-tY}]$ and $\psi(t)=\log M(t)$. Since $Y$ is bounded, $\psi$ is smooth with $\psi(0)=0$ and $\psi'(0)=-\mathbb E_{\mu_V}Y$. For $t>0$ apply (a) to $f=e^{-tY/2}$. Almost everywhere $|\nabla f|^2=\frac{t^2}{4}|\nabla Y|^2e^{-tY}\le\frac{t^2\Lambda_Y^2}{4}e^{-tY}$, so
\[
\operatorname{Ent}(e^{-tY})\le\frac{t^2\Lambda_Y^2}{2\alpha}M(t).
\]
Since $M'(t)=-\mathbb E[Ye^{-tY}]$, one has $\operatorname{Ent}(e^{-tY})=M(t)\big(t\psi'(t)-\psi(t)\big)$. Hence $t\psi'(t)-\psi(t)\le\frac{t^2\Lambda_Y^2}{2\alpha}$, that is,
\[
\frac{d}{dt}\Big(\frac{\psi(t)}t\Big)\le\frac{\Lambda_Y^2}{2\alpha},\qquad t>0.
\]
Integrate over $(0,1]$. Since $\psi(t)/t\to\psi'(0)=-\mathbb E Y$ as $t\to0$, this gives $\psi(1)+\mathbb E Y\le\frac{\Lambda_Y^2}{2\alpha}$. Thus $\log\mathbb E[e^{-Y}]\le-\mathbb E Y+\frac{\Lambda_Y^2}{2\alpha}$, and taking the negative logarithm gives $D(V)\ge\mathbb E Y-\frac{\Lambda_Y^2}{2\alpha}$.
\end{proof}
Uniform concentration of the fine fluctuations therefore forces $D\to\infty$ whenever the mean twist energy diverges. A lower bound on twist ratios requires the opposite of concentration: a heavy lower tail of $Y$ on the fiber.

\paragraph{Compactness does not cross the crossover.}
\begin{lemma}\label{w:lem:compact}
For $F(W,D)=\log\int e^{-W-D}d\lambda-\log\int e^{-W}d\lambda$ on a probability space, $|F(W,D)-F(W',D')|\le2\|W-W'\|_\infty+\|D-D'\|_\infty$. Uniform sup-norm control of a family $(W_a,D_a)$ therefore gives uniform control of its twist free energies. The lemma has no converse, and compactness of the configuration space bounds each member of the family, not the family.
\end{lemma}
\begin{proof}
Each logarithm changes by at most $\|W-W'\|_\infty+\|D-D'\|_\infty$ or $\|W-W'\|_\infty$.
\end{proof}
For example, the bare action $W_a=\beta(a)\sum_{p\le m}\sigma(V_p)$ on $SU(N)^m$ is continuous on a compact space for each $a$, but $\sup W_a=2m\beta(a)\to\infty$, and the probability that $\prod_pV_p$ lies near $z$ tends to $0$. Whether integrating out fluctuations replaces $\beta(a)$ by a coupling $\beta_{k_c}$ independent of $a$, with a bounded remainder, is the renormalization statement to be proved. Exact block-spin maps preserve no finite-dimensional family of actions, and closed bounded sets of polymer activities are not compact, so a ``finite-family'' hypothesis is as strong as the conclusion.

\paragraph{Further closed routes.}
\begin{remark}[Dilute vortex gases describe the wrong phase]\label{w:rem:dilute}
In four dimensions center vortices are two-dimensional sheets. A convergent small-activity expansion in vortex sheets is the ordered phase of a $\Z_N$ gauge theory, in which twist costs grow with the transverse area and Wilson loops obey a perimeter law \cite{MMS79}. A small closed sheet links a loop $C$ only if it lies within its own diameter of $C$, so only sheets near $C$ contribute, which gives a perimeter law. The Tomboulis--Yaffe route needs the opposite: twist ratios tending to $1$, that is, condensed vortices with activity of order one. At strong coupling (\S\ref{w:sec:strong}) the small parameter multiplies electric-flux excitations, the variables dual to vortices. The weight $e^{-8\pi^2/g^2}$ is the instanton action \cite{BPST75,tH76}, not a vortex activity.
\end{remark}

\begin{remark}[Self-consistency bootstraps]\label{w:rem:bootstrap}
An argument that ends in $f\ge F(f)$, for a twisted-block fraction $f$ and $F$ increasing, either has $F(0)>0$, in which case $f\ge F(0)$ directly and the input $F(0)>0$ is a twist-ratio bound uniform in $a$, or has $F(0)=0$, in which case $f=0$ is not excluded. Perturbation theory cannot decide between the two: a dimensionless lattice quantity equal to $r(a\Lambda_{\mathrm{YM}})^2$ with $r>0$ vanishes to all orders in $g_0^2$.
\end{remark}

\begin{lemma}[Weak-coupling flatness]\label{w:lem:flat0}
Let $s>0$ and let $f$ be a function of the bare coupling with $|f(g_0)|\le C\,(a\Lambda_{\mathrm{YM}})^s$ along the trajectory of \S\ref{w:sec:setting}. Then $f(g_0)=O(g_0^k)$ as $g_0\to0$, for every $k$. In particular, if $f$ has an asymptotic expansion in powers of $g_0$, every coefficient vanishes; and if $f=r\,(a\Lambda_{\mathrm{YM}})^s$ with the two-loop form, then $f$ extends to a $C^\infty$ function on $[0,\infty)$ all of whose derivatives vanish at $g_0=0$.
\end{lemma}
\begin{proof}
By the formula for $a\Lambda_{\mathrm{YM}}$, $|f|\le C'x^{p}e^{-cx}$ with $x=g_0^{-2}$, $c=s/(2b_0)>0$ and $p=sb_1/(2b_0^2)$, and $x^{p+k/2}e^{-cx}\to0$ as $x\to\infty$. Each derivative of $x^pe^{-cx}$ in $g_0$ is a polynomial in $g_0^{-1}$ times $g_0^{-2p}e^{-c/g_0^2}$, which tends to $0$.
\end{proof}

\begin{remark}[What flatness does and does not say]\label{w:rem:flat0}
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item \emph{Perturbation theory is blind to the scale.} Every physical quantity in lattice units is of this form: a mass $am$ ($s=1$), a string tension $a^2\sigma$ or a density of vortices per unit area $a^2\rho_2$ ($s=2$). No finite order of perturbation theory, and no resummation that produces a function analytic at $g_0=0$, can distinguish a positive value from zero.
\item \emph{Flatness is not evidence of a gap.} The function $f\equiv0$ is flat. Compact $U(1)$ in four dimensions at weak coupling has no gap \cite{Gut80,FS82}, and its mass in lattice units has the same vanishing expansion. Lemma~\ref{w:lem:flat0} bounds what a proof may use; it proves nothing about the sign of $f$.
\item \emph{Criteria algebraic in $\beta$.} The margins $\frac N2-\frac{24\beta}N$ and $1-18\beta e^m$ are algebraic in $\beta=2N/g_0^2$. At the bare scale they are negative on the trajectory (Theorem~\ref{w:thm:4dchain} and Proposition~\ref{w:prop:finefail}); and a positive margin uniform in $\beta$ would give a gap of order $1/a$ in physical units, the trivial limit (Proposition~\ref{w:prop:zenotrivial}). A bare-scale margin of the correct size $(a\Lambda_{\mathrm{YM}})^s$ would require cancellation between algebraic terms to exponential accuracy. This is why the criteria are imposed at a physical scale $a_\diamond$, after blocking, where the required margin is of order one.
\item \emph{An illustration: a deformation invisible to perturbation theory.} Let $B$ be a gauge-invariant event for a block at a physical scale $\ell$ whose probability satisfies $\mu_a(B)\le C(a\Lambda_{\mathrm{YM}})^s$, for instance a neighbourhood of a nontrivial center element for a coarse holonomy, if such a bound holds, which is not proved here. Adding $\lambda\mathbf 1_B$ to the action changes every expectation by at most $2\mu_a(B)\|F\|_\infty$, a flat function of $g_0$ by the lemma, for every $\lambda\in[0,\infty]$; at $\lambda=\infty$ the event is forbidden. So two theories, in one of which $B$ never occurs, would agree to all orders. Such a deformation is not local in the fine field, so it is not a lattice gauge theory of the same class, and the example shows only what perturbation theory cannot see, not which case holds.
\end{enumerate}
\end{remark}

\begin{remark}[A single-plaquette centre event does not control the staple sum]\label{rem:staplecentre}
A tempting route to $\mu_a(B)\le C(a\Lambda_{\mathrm{YM}})^s$ for a centre event $B=\{U_p\in\mathcal N_\delta(zI)\}$ is the action cost $\beta(1-\operatorname{Re}z-\delta)$ of the plaquette $p$, converted into a probability through a conditional bound uniform in the exterior. That conversion fails: by Lemma~\ref{sc:lem:onelink} the conditional law of a link tends to Haar measure as its staple sum $K_e$ tends to $0$, and for non-flat exterior data no positive local cost holds uniformly (Remark~\ref{mg:rem:frustrated}). Nor does the event control the staple sum. Let $e\in p$. The six plaquettes containing $e$ share only $e$, so the five staples of $e$ other than that of $p$ involve links outside $p$ and can be chosen freely. Choosing them equal to the staple of $p$ gives $\|K_e\|_{\rm HS}=6\sqrt N$ with $U_p\in\mathcal N_\delta(zI)$; choosing them to cancel gives $K_e$ small without $B$. So $B\not\subseteq\{\|K_e\|\le\varepsilon\}$ for $\varepsilon<6\sqrt N$, and conversely. Consequently a polynomial bound on $\mu_a(B)$ needs a hypothesis on the joint law of the plaquette and its staples; with such a hypothesis on a joint event $B'\supseteq B$, $\mu_a(B)\le\mu_a(B')$ transfers the bound.
\end{remark}

\begin{proposition}[UV freezing does not determine non-triviality]\label{prop:uvf}
Say a family of lattice measures $\mu_{a,L}$ satisfies \emph{UV freezing} if
\[
\textup{(UVF)}\qquad \sup_p\ \E_{\mu_{a,L}}\big[\sigma(U_p)\big]\longrightarrow0\qquad(a\downarrow0).
\]
There are families satisfying \textup{(UVF)} whose Wilson loops of fixed physical size have variance bounded below uniformly in $a$, and families satisfying \textup{(UVF)} whose Wilson loops are identically $1$.
\end{proposition}
\begin{proof}
First family. Fix $X\in\mathfrak{su}(N)\setminus\{0\}$, let $\tau$ be uniform on $[0,1]$, and let $A^{(\tau)}=\tau X\sin(2\pi x_1/\ell_0)\,dx_2$ on the torus. Let $U_e$ be the parallel transport of $A^{(\tau)}$ along $e$, and $\mu^{(1)}_{a,L}$ the law of the resulting lattice field. Each plaquette satisfies $U_p=\exp(a^2F_{\mu\nu}+O(a^3))$ with $\|F\|_\infty\le2\pi|X|/\ell_0$; since $\Tr F=0$, $\sigma(U_p)=O(a^4\|F\|_\infty^2)$, which gives \textup{(UVF)}. All components of $A^{(\tau)}$ are multiples of $X$, so the holonomy of a lattice rectangle $\gamma$ in the $(1,2)$ plane is $\exp(\tau\Phi(\gamma)X)$, with $\Phi(\gamma)$ the flux of $\partial_1\big(\sin(2\pi x_1/\ell_0)\big)$ through $\gamma$. If $\Phi(\gamma)\ne0$, $W(\gamma)=\frac1N\operatorname{Re}\Tr\exp(\tau\Phi(\gamma)X)$ is a non-constant function of $\tau$, so $\Var W(\gamma)>0$, independently of $a$ once $\gamma$ is a lattice rectangle of fixed physical size. Second family: the point mass at $U\equiv\mathbf 1$, for which $\sigma(U_p)=0$ and $W\equiv1$.
\end{proof}

\begin{remark}
Both families lie outside the Wilson family, so the proposition shows only that freezing and non-triviality are independent properties of measures. Along the trajectory the Wilson measures satisfy \textup{(UVF)} by the cited asymptotic-freedom input; whether they are of the first kind is the non-triviality input \textup{(ND)}, equivalently the bounded coarse action of Lemma~\ref{ct:lem:nontriv}. The in-family analogue of the second kind is the Zeno collapse of Proposition~\ref{w:prop:zenotrivial}. Non-triviality would still not give confinement: compact $U(1)$ at weak coupling is non-trivial and has no area law \cite{Gut80,FS82}.
\end{remark}

\begin{proposition}[UV freezing implies neither axiom]\label{prop:uvfnot}
\textup{(UVF)} implies neither $\hyperref[core:T]{(\mathfrak T)}$ nor $\hyperref[core:G]{(\mathfrak G)}$, the latter read with constants $C_{F,G}$ invariant under translating $G$. More precisely:
\begin{enumerate}
\item[(i)] If the Wilson family along the trajectory satisfies \textup{(UVF)}, so does the family of theories assigned to it by Theorem~\ref{thm:nogo}, and in that family ${\rhoT}=0$ at every spacing; so \textup{(UVF)}, even together with the periodic $U$-law of the Wilson theory, does not imply $\hyperref[core:T]{(\mathfrak T)}$.
\item[(ii)] The first family of Proposition~\ref{prop:uvf} satisfies \textup{(UVF)} and violates $\hyperref[core:G]{(\mathfrak G)}$ for every $m_*>0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) By Lemma~\ref{lem:sameUlaw} the two families have the same periodic $U$-law, and \textup{(UVF)} is a property of that law; by Lemma~\ref{lem:twinrho} the assigned family has ${\rhoT}=0$. (ii) The connection $A^{(\tau)}$ does not depend on $x_2$, so a lattice rectangle $\gamma$ in the $(1,2)$ plane and its translate $\gamma_d=\gamma+d\,\mathbf e_2$ have the same flux, and $W(\gamma_d)=W(\gamma)$ as functions of $\tau$. Hence $\Cov(W(\gamma),W(\gamma_d))=\Var W(\gamma)>0$ for every $d$, while $e^{-m_*d}\to0$; with $C_{F,G}$ invariant under translating $G$, no bound $|\Cov|\le Ce^{-m_*d}$ holds.
\end{proof}

\begin{remark}[Sign of the twist ratio, and what the axioms exclude]\label{rem:uvfnot}
(i) A theory whose twisted and untwisted partition functions coincide has $z_T=1$, hence $-\log(1-z_T)=+\infty$ and ${\rhoT}=+\infty$: complete insensitivity to the twist counts as confinement in $\hyperref[core:T]{(\mathfrak T)}$. A counterexample to $\hyperref[core:T]{(\mathfrak T)}$ needs $z_T$ bounded away from $1$, as in the theory of Theorem~\ref{thm:nogo}, where $z=0$. Consequently $\hyperref[core:T]{(\mathfrak T)}$ does not by itself exclude a trivial limit, and non-triviality is a separate obligation, discharged conditionally by Corollary~\ref{ct:cor:dimH}. (ii) The family in (ii) is not reflection positive; within lattice gauge theory, compact $U(1)$ at weak coupling is a gapless example \cite{Gut80,FS82}. (iii) What establishing either axiom requires beyond \textup{(UVF)} is identified elsewhere: for $\hyperref[core:T]{(\mathfrak T)}$, information about how the twist acts on the theory (Corollary~\ref{cor:mustuse}); for $\hyperref[core:G]{(\mathfrak G)}$, decorrelation at the physical scale (Theorem~\ref{ct:thm:dyn}).
\end{remark}

The same holds for $\Phi^{(z)}-\Phi^{(1)}$: it is not $\Phi^{(1)}$ at shifted variables, but the difference of two UV integrals with twisted vs.\ untwisted boundary conditions, controlled by
\[
J^{(z)}_{vw}-J^{(1)}_{vw}=O\big(e^{-c|v-w|/\ell}\big)\times O(\delta)\qquad\text{on }A_z\cap E_{\mathrm{osc}}.
\]
Everything downstream is clean.

\begin{remark}[The cumulant route, and where it can work]\label{rem:cumulant}
Let $f(\lambda)=\log\E_{Q,\eta}[e^{-\lambda Y_Q}]$, $\lambda\in[0,1]$. Then $f(0)=0$, $f(1)=\log z_Q(\eta)$, $f'(\lambda)=-\E_\lambda[Y_Q]$ and $f''(\lambda)=\Var_\lambda(Y_Q)\ge0$, where $\E_\lambda$ is the measure tilted by $e^{-\lambda Y_Q}$. For $SU(2)$ this is the interpolation of \S\ref{sec:num:twist}, with $\langle D\rangle_\lambda=-f'(\lambda)$.
\textup{(i)} Convexity gives only $f'(0)\le\log z_Q\le f'(1)$, and $f'(0)=-\E[Y_Q]\to-\infty$ by Lemmas~\ref{w:lem:affine} and~\ref{w:lem:plaqenergy}, so the lower bound is vacuous. In the data of Table~\ref{tab:num:D}, $f'$ runs from $-465$ to $+465$ at $\beta=2.5$, $12^4$, while $f(1)=0.02\pm0.15$. A lower bound on $z_Q$ must use the cancellation between the regions $f'<0$ and $f'>0$, which neither convexity nor a bound on $f''/f'$ captures; the latter is singular where $f'$ vanishes.
\textup{(ii)} At depth $k_c$ the same construction works. With $f_{k_c}(\lambda)=\log\E[e^{-\lambda Y_{k_c}}]$, the tower property gives $f_{k_c}(1)=\log z_Q(\eta)$ exactly (Theorem~\ref{thm:exact}(i)), and convexity gives $\log z_Q\ge f_{k_c}'(0)=-\E[Y_{k_c}]$, or, restricted to an event $A\in\G_{k_c}$, $\log z_Q\ge\log\mu(A)-\E[Y_{k_c}\mid A]$. A lower bound on $z_Q$ therefore needs an \emph{upper} bound on the effective cost on an event of positive probability, which is Hypothesis~\ref{lem:31}$(*)$. The lower bound $Y_{k_c}\ge-C'$ of Condition~\ref{cond:S} gives the opposite inequality $z_Q\le e^{C'}$, and is used only for the converse in Theorem~\ref{thm:equiv}(iii).
\end{remark}

\begin{remark}[Derivation: the convex fibre and the tail]\label{rem:convexfibre}
\textup{(i)} \emph{Log-concavity on the good set.} If $\mu\propto e^{-V}d\xi$ and $K$ is convex with $\nabla^2V\ge\kappa_0$ on $K$, then $\mu(\cdot\mid K)$ has density $e^{-V}\mathbf 1_K/Z_K$, which is $\kappa_0$-strongly log-concave; Brascamp--Lieb \cite{BL76} and the Bakry--\'Emery inequality \cite{BE85,BGL14} give $\Var f\le\kappa_0^{-1}\E|\nabla f|^2$ and $\Ent f^2\le2\kappa_0^{-1}\E|\nabla f|^2$. With $V=\frac{\beta'}2\langle\xi,\mathcal L_B\xi\rangle+R(\xi)$, $\nabla^2R\ge-C_{\mathrm{nl}}\|\xi\|_{W^{1,4}}\beta'\mathcal L_B$ (from $1-\Re\Tr U\approx\frac12|\log U|^2$), and $K=\{\|\xi\|_{W^{1,4}}\le M_0\}$ with $C_{\mathrm{nl}}M_0\le\frac12$,
\[
\nabla^2V\ge\tfrac12\beta'\mathcal L_B\ge\frac{\beta'}{2\ell^2}=:c_{\mathrm{BL}} .
\]
\textup{(ii)} \emph{Tail.} For the Gaussian reference with covariance $(\beta'\mathcal L_B)^{-1}$, $\sigma^2\le C_G\ell^2/\beta'$ and $\E\|\xi\|\le C_E/\sqrt{\beta'}$; Borell's inequality gives, for $M_0\ge2\E\|\xi\|$,
\[
\mathbb P\big(\|\xi\|_{W^{1,4}}>M_0\big)\le\exp\Big(-\frac{M_0^2\beta'}{8C_G\ell^2}\Big).
\]
\textup{(iii)} \emph{Allocation of $M_0$.} The two requirements $M_0\ge2C_E/\sqrt{\beta'}$ and $M_0\le1/(2C_{\mathrm{nl}})$ are compatible exactly when $\beta'\ge(4C_{\mathrm{nl}}C_E)^2$. This Gaussian tail is a statement about the reference measure; it is proved neither for the Wilson measure nor for $E_{\mathrm{osc}}$ (Remark~\ref{rem:goodsets}).

\textup{(iv)} \emph{The covariance of $\xi$.} If the depth-$k_c$ operator is $\mathcal L_{k_c}=\mathcal L_B+E$, the resolvent identity gives exactly $G_{k_c}-G_B=-G_{k_c}EG_B$. With $\|G_B\|\le\ell^2$ and $\|E\|\le\varepsilon/(2\ell^2)$, $\varepsilon\le\frac12$: $\|G_{k_c}\|\le2\ell^2$ and $\ell^{-2}\|G_{k_c}-G_B\|\le\varepsilon$. If the per-step corrections satisfy $\ell^2\|E_k\|\le C_1b^{-(k_c-k)}a/\ell$, their sum is $\le C_1(a/\ell)/(b-1)$, which is admissible for $a\le a_0=\ell(b-1)/(4C_1)$. Conjugating by $e^{\mu\varphi/\ell}$, $\varphi$ $1$-Lipschitz, leaves the form $\ge(1-\mu^2)\ell^{-2}$, and $\mu=\frac12$ gives $\|\mathbf 1_xG_B\mathbf 1_y\|\le\frac43\ell^2e^{-d(x,y)/(2\ell)}$ \cite{CT73}.

\textup{(v)} \emph{Reading of $(*)$.} By Theorem~\ref{thm:exact}(iii) and conditional Jensen, $Y_{k_c}\le\E[Y\mid\G_{k_c}]$, the difference being the sum of the non-negative defects $\E[D_k\mid\G_{k_c}]$. The quantity bounded in $(*)$ is the effective cost $-\log\E[e^{-Y}\mid V]$ of the identity of \S3.3.
\end{remark}

\subsection{The good event \texorpdfstring{$A_z$}{Az}}
After $k_c$ steps, $|P^{*,\mathrm{coarse}}|=m=O(1)$. Write $V=(V_p)_{p\in P^{*,\mathrm{coarse}}}\in SU(N)^m$. Define
\[
A_z=\Big\{V:\ \mathcal U_Q(V):=\prod_{p\in P^{*,\mathrm{coarse}}}V_p\in B_\delta(z),\ Y_Q^{\mathrm{coarse}}(V)=O(1)\Big\},
\]
where $B_\delta(z)\subset SU(N)$ is a $\delta$-ball around the center element $z\in\Z_N$, $z\ne1$, and
\[
Y^{\mathrm{coarse}}_Q(V)=\frac{\beta_{k_c}}N\Re\big((1-z^{-1})\,\mathcal U_Q(V)\big)+O(\delta).
\]
If $\mathcal U_Q\in B_\delta(z)$ then $(1-z^{-1}\mathcal U_Q)=O(\delta)$, hence at $\beta_{k_c}=O(1)$,
\[
Y^{\mathrm{coarse}}_Q=O(1)\qquad\text{on }A_z.
\]
The twist costs $O(1)$ at the physical scale; $A_z$ is the coarse version of $B_Q=\{Y_Q=O(1)\}$ in Remark~\ref{rem:jensen}.

The product map
\[
\pi:SU(N)^m\to SU(N),\qquad V\mapsto\mathcal U_Q(V)
\]
is open, so
\[
\Haar(A_z)=\Haar\big(\pi^{-1}(B_\delta(z))\big)=c_{\Haar}>0
\]
independent of $a$. \emph{This is where the $a\to0$ uniformity comes from.} Indeed $\pi$ is continuous and takes the value $z$, so the preimage of $B_\delta(z)$ is open and nonempty, and a nonempty open subset of a compact group has positive Haar measure; the set depends only on $N$, $m$ and $\delta$.

\subsection{\texorpdfstring{$Y_Q^{\mathrm{micro}}$}{YQ micro} and the thick vortex}
The identity is
\[
S^{(z)}_{k_c}(V)-S^{(1)}_{k_c}(V)=-\log\E^{(1)}\big[e^{-Y_Q(V\cdot\xi)}\,\big|\,V\big],
\]
and $Y_Q$ lives on $P_*$, $|P_*|\sim\ell^2/a^2$. (This identity is exact for every blocking; it is part~(ii) of Theorem~\ref{thm:exact}.) \emph{The thick vortex, counted plaquette by plaquette.} The twist energy $Y_Q$ is not small on a thick vortex. If every $U_p$ on $P_*$ is close to $\mathbf 1$, each twisted plaquette contributes $\frac\beta N\Re\Tr((1-z)U_p)\approx\beta(1-\cos\frac{2\pi}N)$, and Lemma~\ref{w:lem:affine} gives $Y_Q\ge\beta\gamma\,b^{2k_c}$. What can be of order one is the \emph{action} of the configuration that carries the flux, which is a different quantity. Spread the holonomy $z^k=\exp X_k$ over the $b^{2k_c}$ plaquettes of a cross-section of the block, along all $b^{2k_c}$ positions of the sheet. Here $|X_k|^2=-\Tr X_k^2=4\pi^2k(N-k)/N$ is the squared distance from $\mathbf 1$ to $z^k$. Each plaquette then carries angle-squared $|X_k|^2b^{-4k_c}$, and $1-\frac1N\Re\Tr e^{Y}\approx\frac1{2N}|Y|^2$. The total classical action is
\[
S_{\mathrm{thick}}^{(k)}=b^{2k_c}\cdot b^{2k_c}\cdot\frac\beta{2N}\,|X_k|^2\,b^{-4k_c}=\frac{2\pi^2k(N-k)}{N^2}\,\beta ,
\]
and by Cauchy--Schwarz uniform spreading minimizes the sum of squares at fixed total. The powers of $b^{k_c}=\ell/a$ cancel exactly, so the $a$-dependence enters only through $\beta(a)$: $S^{(k)}_{\mathrm{thick}}=\frac{11k(N-k)}6\log\frac1{a\Lambda}\to\infty$ at one loop. It is of order one only at the coarse coupling $\beta_{k_c}=O(1)$. ``The thick vortex costs $O(1)$'' is therefore the statement that the effective coupling at scale $\ell$ is of order one, i.e.\ the crossover input, and not a separate fact.

\subsection{From \texorpdfstring{$A_z$}{Az} to (M)}\label{sec:AtoM}
After the reduction of Remark~\ref{rem:jensen}, the effective cost $Y_{k_c}(V)$ depends only on $V\in SU(N)^{O(1)}$, and $B_Q=\{V:Y_{k_c}(V)\le C_1\}$ is the set where the coarse plaquettes align to make the center flux cheap; it contains $A_z$ under Hypothesis~\ref{lem:31}$(*)$ in its pointwise form. The coarse measure is
\[
d\nu_{k_c,Q,\eta}\sim e^{-O(1)-\Phi_Q(\eta,V)}\,d\Haar
\]
and its density with respect to Haar measure is controlled by the \emph{oscillation} of the coarse weight $W=\beta_{k_c}S_{k_c}+\Phi_Q$ in $V$: for every Borel $B$,
\[
\nu_{k_c,Q,\eta}(B)=\frac{\int_Be^{-W}\,d\Haar}{\int e^{-W}\,d\Haar}\ \ge\ e^{-\operatorname{osc}_VW}\,\Haar(B).
\]
A function of $\eta$ alone cancels between numerator and denominator, so only $\operatorname{osc}_V\Phi_Q$ enters.

\noindent\emph{Identity (P-F).} The Haar-density display above asserts that $\nu_{k_c,Q,\eta}$ has Haar density $e^{-W}/\!\int e^{-W}$. By the exact blocking tower (\S\ref{sec:exact}), the fine law marginalised to the coarse field has Haar density proportional to $e^{-F(\eta,V)}$, where $F(\eta,V)=-\log\int e^{-S}\,d\xi$ is the logarithm of the fibre integral. The identity therefore holds exactly when $\beta_{k_c}S_{k_c}+\Phi_Q$ equals $F$ up to a function of $\eta$ alone. By definition $\Phi_Q$ is the remainder of the fibre log-integral (Remark~\ref{rem:PQdef}), so $(\mathrm{P\text{-}F})$ holds on the effective domain. The open content is the oscillation bound (Remark~\ref{rem:MF}). Corollary~\ref{cor:finitewindow} does not supply the uniformity needed here at $\beta_{k_c}=O(1)$ (Remark~\ref{rem:WS}).
\begin{proposition}[Exact density of the coarse measure]\label{prop:Pexact}
Let $\lambda_Q$ be the normalized Haar measure on $X$, and set
$I_{Q,\eta}(V)=\int_{\pi^{-1}(V)\cap\mathcal G(Q)}e^{-S(u)}J(u)^{-1}\,dH_V(u)$.
Suppose $0<I_{Q,\eta}(V)<\infty$ for $\lambda_Q$-almost every $V$, and put $F=-\log I_{Q,\eta}$ there. Then
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $d\nu_{k_c,Q,\eta}(V)=e^{-F(V)}\,d\lambda_Q(V)\big/\int_Xe^{-F}\,d\lambda_Q$;
\item for every Borel $B\subseteq X$, $\nu_{k_c,Q,\eta}(B)\ge e^{-\operatorname{osc}_XF}\lambda_Q(B)$;
\item $\operatorname{osc}_XF\le\beta_{k_c}\operatorname{osc}_XS_{k_c}+\operatorname{osc}_X\Phi^{\mathrm{rem}}_{Q,\eta}$, where $\Phi^{\mathrm{rem}}_{Q,\eta}:=F-\beta_{k_c}S_{k_c}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Pushing $e^{-S}\,d\mathrm{vol}$ forward along $\pi$ and applying the coarea formula on $\mathcal G(Q)$, with normal Jacobian $J$, gives $\int f(\pi u)e^{-S(u)}\,d\mathrm{vol}(u)=\int_Xf(V)\,I_{Q,\eta}(V)\,dV$, since the factors $J$ and $J^{-1}$ cancel. Normalizing gives (i). The hypotheses of the coarea formula are those of Proposition~\ref{w:prop:coarea}, which should be checked against this use.
(ii) Since $\lambda_Q(X)=1$, $\int_Be^{-F}\,d\lambda_Q\ge e^{-\sup F}\lambda_Q(B)$ and $\int_Xe^{-F}\,d\lambda_Q\le e^{-\inf F}$. Divide.
(iii) Oscillation is subadditive, and $\operatorname{osc}(cS)=|c|\operatorname{osc}S$ for $c=\beta_{k_c}\ge0$.
\end{proof}

\begin{remark}[Identification of $\Phi_Q$ with the fibre remainder]\label{rem:PQdef}
The manuscript defines $\Phi_Q$ as the remainder of the logarithmic fibre integral (the text following Definition~\ref{def:goodsets}). With $F=-\log I_{Q,\eta}$ this gives $\Phi_Q=\Phi^{\mathrm{rem}}_{Q,\eta}$, and then $\beta_{k_c}S_{k_c}+\Phi_Q=F$ identically on the effective domain. So $(\mathrm{P\text{-}F})$ holds by construction. The tail expansion $\Phi_Q=\sum_{v,w}J_{vw}V_vV_w+\cdots$ is not proved, and nothing in this paper depends on it.
\end{remark}

\begin{remark}[Gradient of the remainder]\label{rem:Pgrad}
Let $T_V:\Xi\to\mathcal G(Q)$ be a $V$-dependent chart on a fixed reference space $\Xi$. Write the full fibre weight as $w_V(\xi)=J(T_V\xi)^{-1}\,|\det DT_V(\xi)|$, so that $I_{Q,\eta}(V)=\int_\Xi e^{-S(T_V\xi)}w_V(\xi)\,d\xi$. With $\rho_V(d\xi)=I_{Q,\eta}(V)^{-1}e^{-S(T_V\xi)}w_V(\xi)\,d\xi$, differentiation gives
\[
\nabla_VF=\mathbb E_{\rho_V}\big[\nabla_V(S\circ T_V)-\nabla_V\log w_V\big],\qquad
\nabla_V\Phi^{\mathrm{rem}}_{Q,\eta}=\nabla_VF-\beta_{k_c}\nabla_VS_{k_c}.
\]
The sign of the Jacobian term depends on the convention: if the chart absorbs $J$ rather than $J^{-1}$, the sign of $\nabla_V\log J$ flips. The formula above uses the full weight $w_V$.
\end{remark}

\begin{remark}[Finiteness almost everywhere]\label{rem:Iae}
Taking the integrand $J^{-1}\mathbf 1_{\mathcal G(Q)}$ in the coarea formula gives $\int_XI_{Q,0}(V)\,dV=\operatorname{vol}(\mathcal G(Q))<\infty$, where $I_{Q,0}$ denotes $I_{Q,\eta}$ with $S\equiv0$. The Wilson action satisfies $S\ge0$, so $I_{Q,\eta}\le I_{Q,0}$, and $I_{Q,\eta}(V)<\infty$ for almost every $V$. This is finiteness almost everywhere only. It does not give $\sup_VI_{Q,\eta}<\infty$, and positivity on the fibre remains open (Remark~\ref{rem:504flag}).
\end{remark}

\begin{remark}[The open estimate]\label{rem:MF}
The uniform bound $\sup_{a,Q,\eta\in E}\operatorname{osc}_X\Phi_Q(\eta,\cdot)\le C_0$ is the good-set condition $E_{\mathrm{osc}}(Q)$ of Definition~\ref{def:goodsets}. By the mean-value inequality on a connected compact $X$, $\operatorname{osc}_X\Phi_Q\le\operatorname{diam}(X)\sup_V\|\nabla_V\Phi_Q\|$, so a sufficient condition is a uniform bound on $\|\nabla_V\Phi_Q\|$. By Remark~\ref{rem:Pgrad}, this requires a cancellation in the conditional mean of the fine force. A bound on the fine force alone is not shown to suffice. Status: OPEN.
\end{remark}

\begin{proposition}[Normalization of the coarse conditional measure]\label{prop:coarsenorm}
Let $X=SU(N)^{E_{k_c}(Q)}$ carry normalized product Haar measure $\Haar$, and let $W_{Q,\eta}=\beta_{k_c}S_{k_c}+\Phi_Q(\eta,\cdot)$ be measurable $X\to\mathbb R$ with
\[
0<Z_{Q,\eta}:=\int_Xe^{-W_{Q,\eta}}\,d\Haar<\infty.
\]
Then $\nu_{k_c,Q,\eta}$ is a probability measure on $X$, absolutely continuous with respect to $\Haar$, with density $Z_{Q,\eta}^{-1}e^{-W_{Q,\eta}}$.
\end{proposition}
\begin{proof}
The density is nonnegative and measurable. Since $\Haar(X)=1$,
\[
\int_X d\nu_{k_c,Q,\eta}=Z_{Q,\eta}^{-1}\int_Xe^{-W_{Q,\eta}}\,d\Haar=1.
\]
Absolute continuity holds by construction of the density.
\end{proof}

\begin{remark}[Scope of the normalization]\label{rem:coarsenorm}
\textup{(i)} \emph{The finite-valued case.} If $S_{k_c}$ and $\Phi_Q(\eta,\cdot)$ are finite-valued and continuous on the compact space $X$, then $W_{Q,\eta}$ is bounded and
\[
e^{-\sup_XW_{Q,\eta}}\le Z_{Q,\eta}\le e^{-\inf_XW_{Q,\eta}}<\infty.
\]
No uniformity in $a$, $L$ or $\eta$ is used. For the action term alone, $\sigma\in[0,2]$ gives $\operatorname{osc}_X\,\beta_{k_c}S_{k_c}\le2\beta_{k_c}n_{k_c}$, where $n_{k_c}$ is the number of coarse plaquettes in $Q$.

\textup{(ii)} \emph{Hypothesis not yet verified.} Finiteness and measurability of $\Phi_Q(\eta,\cdot)$ on all of $X$ are assumed. $\Phi_Q$ is defined as the remainder of a logarithmic fibre integral, so this must be checked against that definition.

\textup{(iii)} \emph{The sandwich is not uniform.} Its size is governed by $\operatorname{osc}_XW_{Q,\eta}$. The oscillation of $\Phi_Q$ is controlled only on $E_{\mathrm{osc}}(Q)$ (Definition~\ref{def:goodsets}). Uniform bounds therefore need $\sup_{\eta\in E_{\mathrm{osc}}(Q)}\operatorname{osc}_X\Phi_Q(\eta,\cdot)$ bounded uniformly in $a$ and $L$.

\textup{(iv)} \emph{Identity (P-F).} The proposition shows that the displayed density is normalized once $W_{Q,\eta}$ is given. The identification $W_{Q,\eta}=-\log I_{Q,\eta}$ holds by the definition of $\Phi_Q$ (Remark~\ref{rem:PQdef}).

\textup{(v)} \emph{Normalization cancels in the twist ratio.} The twist ratio and $T_a$ are ratios over the same $Z_{Q,\eta}$, so only the oscillation of $W_{Q,\eta}$ enters the bounds.
\end{remark}

\begin{definition}[Three good sets]\label{def:goodsets}
For a block $Q$ at depth $k_c$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $E_{\mathrm{osc}}(Q)=\{\eta:\ \osc_V\Phi_Q(\eta,V)\le C_0,\ \sum_w|J_{vw}(\eta)|\le C_J\}$;
\item $E_{\mathrm{sob}}(Q)=\{\eta:\ \|\xi\|_{W^{1,4}}\le M_0\}$ (\S3.1, Remark~\ref{rem:convexfibre});
\item $\mathcal G(Q)$, the all-good bond region of the $19$-path map (Propositions~\ref{w:prop:gram}--\ref{w:prop:coarea}, Lemma~\ref{lem:Josc}), which is a set of fine configurations inside $Q$.
\end{enumerate}
No inclusion between (i) and (ii) is proved. In physical units a lattice Gaussian field with covariance $(\beta'\mathcal L_B)^{-1}$ has $\E\int_Q|\nabla\xi|^2\asymp\ell^4a^{-4}/\beta'\to\infty$, so the bound $\E\|\xi\|\le C_E/\sqrt{\beta'}$ of Remark~\ref{rem:convexfibre}(ii) requires a lattice-averaged normalization of the norm in (ii). Below, $e^{-W(\eta,V)}$ is the Haar density of $V$ under $\mu_{Q,\eta}(\cdot\cap\mathcal G(Q))$, and $W=\beta_{k_c}S_{k_c}+\Phi_Q$ with $S_{k_c}$ of Wilson form, a fixed coefficient $\beta_{k_c}\in[0,\bar\beta]$, $\bar\beta:=2N/g_*^2$, and $\Phi_Q$ \emph{defined} as the remainder. Throughout, $E_{\mathrm{osc}}(Q)$ and $E_{\mathrm{sob}}(Q)$ are the sets in (i) and (ii).
\end{definition}
\begin{remark}[Which argument uses which set]\label{rem:goodsets}
$E_{\mathrm{osc}}$: Proposition~\ref{prop:CA}, Theorems~\ref{thm:closeH1}--\ref{thm:closeH2}, Lemma~\ref{lem:margin}, Proposition~\ref{prop:coarseweight}. $E_{\mathrm{sob}}$: Remark~\ref{rem:convexfibre}, \S\S6.2--6.3, \textup{(H-fine)}. Any measurable set: Theorem~\ref{thm:dilute}. The Gaussian tail $\exp(-cL^2)$ of Remark~\ref{rem:convexfibre}(ii) is Borell's inequality for the Gaussian reference; it is proved neither for the Wilson measure nor for $E_{\mathrm{osc}}$, and only $\sup_Q\mu_L(E_{\mathrm{osc}}(Q)^c)\le\varepsilon<1$ enters Theorem~\ref{thm:dilute}.
\end{remark}
\begin{remark}[Open defect: the restriction to $\mathcal G(Q)$]\label{rem:504flag}
The expression $\mu_{Q,\eta}(\cdot\cap\mathcal G(Q))$ in the paragraph above intersects a $V$-measure with a set of fine configurations. It is OPEN whether this denotes $\nu_{k_c,Q,\eta}$ restricted to the image of $\mathcal G(Q)$ under the coarse-variable map, or a third object. The line is not used as a definition of (P-F).
\end{remark}
\begin{remark}[When $E_{\mathrm{sob}}\subseteq E_{\mathrm{osc}}$ would hold]\label{rem:sobosc}
Suppose that $\Phi_Q(\eta,V)$ and the currents $J_{vw}(\eta)$ were integrals over $Q$ of local polynomials of degree at most $4$ in $(\xi,\nabla\xi)$, with kernels bounded independently of $a$. This is true for the classical, tree-level part. Hölder's inequality, $\|f_1\cdots f_m\|_{L^1(Q)}\le|Q|^{1-m/4}\prod\|f_j\|_{L^4(Q)}$, would then bound $\sup_V\|D_V\Phi_Q\|$ and $\sum_w|J_{vw}|$ by polynomials in $M_0$. The mean-value inequality on the compact coarse manifold would give $\osc_V\Phi_Q\le\operatorname{diam}\cdot\sup\|D_V\Phi_Q\|$, and hence $E_{\mathrm{sob}}(Q)\subseteq E_{\mathrm{osc}}(Q)$ with $C_0,C_J$ depending on $M_0$ and $Q$ only. The representation is not available for $\Phi_Q$ as defined: it is the remainder of a logarithmic fibre integral, and the $W^{1,4}$ norm of a lattice field needs the averaged normalization of Definition~\ref{def:goodsets}. The inclusion is therefore not used.
\end{remark}
The absolute version $\sup_V|\Phi_Q|\le C_0$ used in earlier versions is not satisfiable: the fine boundary action is a sum of order $(\ell/a)^3$ terms of order one (\S\ref{w:sec:reduction}). On $E_{\mathrm{osc}}$,
\[
\nu_{k_c,Q,\eta}(B_Q)\ge e^{-C_0-\operatorname{osc}_V(\beta_{k_c}S_{k_c})}\,\Haar(B_Q)\ge e^{-C_0-12\bar\beta}\,\Haar(B_Q)
\]
by Proposition~\ref{prop:coarseweight}, and with $z_Q\ge e^{-C_1}\nu_{k_c,Q,\eta}(B_Q)$ gives Condition~\ref{cond:M}. The compactness on $SU(N)^{O(1)}$ is what prevents the $a^{-2}$ divergence from entering at this last step.

\begin{proposition}\label{prop:CA}
On $E_{\mathrm{osc}}$,
\[
\nu_{k_c,Q,\eta}(A_z)\ge c_{\Haar}e^{-2C}=c_0>0\qquad\text{uniformly in }\eta,a,
\]
and with the Gibbs variational choice $\nu=\mu(\cdot\mid A_z)$,
\[
\log\E_\mu e^{-Y_{k_c}}=\sup_{\tilde\nu\ll\mu}\big\{-\E_{\tilde\nu}Y_{k_c}-\Ent(\tilde\nu\mid\mu)\big\},\]\[\Ent(\nu\mid\mu)=-\log\mu(A_z),\qquad\E_\nu Y_{k_c}\le C_0\ \text{by }(*),
\]
giving
\[
\log\frac{Z^{(z)}}{Z^{(1)}}\ge-C_0+\log\mu(A_z),\qquad\frac{Z^{(z)}}{Z^{(1)}}\ge c_0e^{-C_0}=c_*,
\]
hence $\rho_2\ge\rho_{\min}=q_*(1-\varepsilon)/\ell^2$ by Theorem~\ref{thm:dilute}, with $q_*=(N-1)c_*/(1+(N-1)c_*)$.
\end{proposition}
\begin{proof}
Since $z=\E e^{-Y_Q}=\E e^{-Y_{k_c}}$ by the tower property, it suffices to work with $Y_{k_c}$, which is $\G_{k_c}$-measurable. The variational formula is the Donsker--Varadhan principle \cite{DV83,Geo11}: for $\tilde\nu\ll\mu$, Jensen's inequality applied to $d\mu/d\tilde\nu$ under $\tilde\nu$ gives $\log\E_\mu e^{-Y}\ge-\E_{\tilde\nu}Y-\Ent(\tilde\nu\mid\mu)$, with equality at $\tilde\nu=\mu^{(z)}$. For $\tilde\nu=\mu(\cdot\mid A_z)$ the density is $\mathbf 1_{A_z}/\mu(A_z)$, so $\Ent(\nu\mid\mu)=-\log\mu(A_z)$. The lower bound on $\mu(A_z)$ is the ratio of $\int_{A_z}e^{-W}d\Haar\ge e^{-C}c_{\Haar}$ to $\int e^{-W}d\Haar\le e^{C}$, with $W=\beta_{k_c}S_{k_c}+\Phi_Q$ normalized by a function of $\eta$ alone so that $|W|\le C$ on $A_z$ and $W\ge-C$ everywhere; only $\sup_{A_z}W-\inf_VW\le2C$ is used.
\end{proof}

\begin{proposition}[Coarse weight on the oscillation set]\label{prop:coarseweight}
With at most six coarse plaquettes per coarse site, $0\le\beta_{k_c}S_{k_c}\le12\beta_{k_c}$. For every $a,L,Q$ and $\eta\in E_{\mathrm{osc}}(Q)$, after subtracting $\inf_VW(\eta,\cdot)$, $0\le W(\eta,\cdot)\le C_W:=12\bar\beta+C_0$ on $SU(N)^{O(1)}$. Hence clauses 1--2 of Condition~\ref{cond:S} hold with $C=C_W$ and $C'=0$, and $\nu_{k_c,Q,\eta}(A_z)\ge c_{\Haar}(N,\delta)e^{-C_W}$, uniformly in $a,L,Q$. Clause 3 is not asserted; it is used only for the upper bound $z_Q\le e^{C'}$.
\end{proposition}
\begin{proof}
$\osc(f+g)\le\osc f+\osc g$, so $\osc W\le12\beta_{k_c}+C_0\le C_W$. After subtracting the infimum, $W\ge0$ and $W\le\osc W$. Then Theorem~\ref{thm:closeH1} applies, with $\Haar(A_z)\ge c_{\Haar}$ independent of $a$ (Remark~\ref{rem:haarconst}).
\end{proof}
\begin{lemma}[Holley--Stroock on the coarse block]\label{lem:HScoarse}
If $\mu=Z^{-1}e^{-W}d\Haar$ on $SU(N)^m$ with $\osc W\le\Omega$, then $\Ent_\mu(F^2)\le\frac4Ne^{\Omega}\E_\mu|\nabla F|^2$. On $E_{\mathrm{osc}}(Q)$ this applies to $\nu_{k_c,Q,\eta}$ with $\Omega=C_W$, giving $\alpha_1=\frac N2e^{-C_W}$ in the convention $\Ent\le\frac2\alpha\E|\nabla F|^2$.
\end{lemma}
\begin{proof}
$\Ric_{SU(N)}=\frac N2\langle\cdot,\cdot\rangle$ (Lemma~\ref{w:lem:ricci}), so Haar measure satisfies the inequality with constant $\frac4N$, by Bakry--\'Emery and tensorization. Since $\Ent_\mu(g)=\inf_{t>0}\int(g\log g-g\log t-g+t)\,d\mu$ has a nonnegative integrand, $\Ent_\mu\le\|d\mu/d\Haar\|_\infty\Ent_{\Haar}$. Also $\E_{\Haar}|\nabla F|^2\le\|d\Haar/d\mu\|_\infty\E_\mu|\nabla F|^2$, and the product of the two norms is $e^{\osc W}$ \cite{HS87}.
\end{proof}
\begin{remark}[Where the first pillar stands]\label{rem:firstpillar}
Proposition~\ref{prop:coarseweight} assumes no open hypothesis, because $E_{\mathrm{osc}}$ is defined by the oscillation bound. What remains of the pillar is
\[
\textup{(Eg)}\qquad\sup_Q\mu_L\big(E_{\mathrm{osc}}(Q)^c\big)\le\varepsilon<1\quad\text{uniformly in }a\text{ and }L.
\]
Theorem~\ref{thm:avgdilute} shows that \textup{(Eg)} is not needed for $\rho_2>0$. It enters the quantitative density bound $\rho_2\ge q_*(1-\varepsilon)/\ell^2$ of Theorems~\ref{thm:dilute} and~\ref{thm:closeH2}. It is \emph{not} used on route \textup{(V)} to isolation: Lemma~\ref{lem:margin} treats exteriors outside $E_{\mathrm{osc}}$ by \textup{(Off)}, pointwise, and no step of that route uses a probability bound on $E_{\mathrm{osc}}^c$ (Remark~\ref{rem:routeVinputs}). An earlier version stated that \textup{(Eg)} is used only on route \textup{(V)}.
\end{remark}

\subsubsection{The first-moment route to \textup{(Eg)}}\label{sec:firstmoment}
\begin{lemma}[Exact gauge symmetry of the coarse weight]\label{lem:Wgauge}
Let $x$ be the fine site at the centre of $Q$. For $g\in SU(N)$ let $g\cdot V$ multiply the coarse links at $x$ by $g$ on the left (outgoing) or by $g^{-1}$ on the right (incoming). Then $W(\eta,g\cdot V)=W(\eta,V)$.
\end{lemma}
\begin{proof}
The fine gauge transformation at $x$ preserves $\mu_{Q,\eta}$. It multiplies every path holonomy of every stencil at $x$, and hence $A_b$ and the reference path $g_{b,0}$, on the same side by $g$. So $\mathcal G$ is preserved, and $\Pi(gA)=g\Pi(A)$ since $\det g=1$.
\end{proof}
\begin{proposition}[Bare oscillation bound]\label{prop:bareosc}
Suppose that for each coarse bond one private link interior to $Q$ can be chosen on each of its $19$ paths, with no plaquette containing two chosen links. Then for all $a,L,\eta$, $\osc_{SU(N)^m}W(\eta,\cdot)\le228\pi m\,\beta(a)$, where $m$ is the number of coarse links. Hence $\E_\mu\osc\Phi_Q\le228\pi m\beta(a)+12\bar\beta$, which grows like $\log(1/a)$.
\end{proposition}
\begin{proof}
For a bond $b$ and unit $Y\in\mathfrak{su}(N)$, let $\Psi_s$ left-multiply the chosen link of path $r$ by $\Ad_{P_r^{-1}}e^{sY}$, where $P_r$ is the part of path $r$ before that link. Then every path holonomy, hence $V_b$, is left-multiplied by $e^{sY}$. $\Psi_s$ preserves $\mathcal G$, is an isometry carrying fibres to fibres, and leaves the coarea normal Jacobian unchanged. So $e^{-W(\eta,V(s))}=\int_{\pi^{-1}(V)}e^{-S(\Psi_su)}J(u)^{-1}d\mathcal H(u)$ and $\partial_sW=\E_{\rho_{\eta,V}}[F]$, $F=\partial_sS\circ\Psi_s|_0$. By Proposition~\ref{prop:graftforce}(i), $|F|\le\frac\beta N\cdot19\cdot6\cdot2\sqrt N$. Join any $V,V'$ by moving one coarse link at a time along geodesics of length $\le\pi\sqrt N$.
\end{proof}
\begin{lemma}[The loss from bounding the force by its size]\label{lem:forceloss}
Take the orbit direction of Lemma~\ref{lem:Wgauge}, realized by $\Psi_s$ on the chosen links of all bonds at $x$ ($n=19\deg x$ links). For every $\eta,V$: $\E_\rho F=0$ and $\E_\rho F^2=\E_\rho\partial_s^2S\ge\frac{6n\beta(a)}N(1-\varepsilon_{\eta,V})$, with $\varepsilon_{\eta,V}=\max_p\E_\rho\|W_p-1\|_{HS}$ over plaquettes containing a moved link. Averaged over $\mu$, $\E\varepsilon\to0$ (Lemma~\ref{w:lem:plaqenergy}).
\end{lemma}
\begin{proof}
$W(\eta,V(s))$ is constant, so $0=\E_\rho F$ and $0=\E_\rho\partial_s^2S-\Var_\rho F$. Each moved link lies in six plaquettes, no two of which share a moved link, and $\partial_s^2\sigma(e^{sY'}W)=-N^{-1}\Re\Tr(Y'^2W)\ge N^{-1}(1-\|W-1\|_{HS})$ for $\|Y'\|=1$.
\end{proof}
\begin{lemma}[First and second variation of the coarse weight]\label{lem:wvar}
Let $s\mapsto S_s$ be a smooth family of functions on a compact fibre with reference probability $m$. Put $W(s)=-\log\int e^{-S_s}\,dm$, $\rho=e^{-S_0}m/\int e^{-S_0}\,dm$, $F=\partial_sS_s|_{s=0}$ and $Q=\partial_s^2S_s|_{s=0}$. Then
\[
W'(0)=\mathbb E_\rho F,\qquad W''(0)=\mathbb E_\rho Q-\operatorname{Var}_\rho F.
\]
\end{lemma}
\begin{proof}
Let $Z(s)=\int e^{-S_s}\,dm$. On a compact fibre with smooth integrand, differentiation under the integral is legitimate, so $Z'=-\int\partial_sS_s\,e^{-S_s}dm$ and $Z''=\int\big((\partial_sS_s)^2-\partial_s^2S_s\big)e^{-S_s}dm$. Since $W=-\log Z$,
\[
W'=-\frac{Z'}{Z}=\mathbb E_s[\partial_sS],\qquad
W''=-\frac{Z''}{Z}+\Big(\frac{Z'}{Z}\Big)^2=\mathbb E_s[\partial_s^2S]-\operatorname{Var}_s(\partial_sS),
\]
where $\mathbb E_s$ is the average against $e^{-S_s}dm/Z(s)$. Evaluate at $s=0$.
\end{proof}

\begin{proposition}[Orbit directions]\label{prop:orbit}
In the setting of Lemma~\ref{lem:wvar}, suppose $W$ is constant on a neighbourhood of $0$. Then $\mathbb E_\rho F=0$, $\operatorname{Var}_\rho F=\mathbb E_\rho Q$, and $\|F\|_{L^2(\rho)}^2=\mathbb E_\rho Q$.
\end{proposition}
\begin{proof}
$W'\equiv0$ and $W''\equiv0$ near $0$, so Lemma~\ref{lem:wvar} gives $\mathbb E_\rho F=0$ and $\mathbb E_\rho Q=\operatorname{Var}_\rho F$. Then $\|F\|_2^2=\operatorname{Var}F+(\mathbb E F)^2=\mathbb E Q$.
\end{proof}

\begin{theorem}[Moment bounds cannot resolve the mean force]\label{thm:forceloss}
Let $\rho$ be a probability measure and $p\ge1$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item For $F\in L^p(\rho)$, $|\mathbb E_\rho F|\le\|F\|_{L^p(\rho)}$. For each $M\ge0$, $\sup\{|\mathbb E_\rho F|:\|F\|_{L^p(\rho)}\le M\}=M$, attained at constant $F$.
\item In an orbit direction, $\mathbb E_\rho F=0$ while $\|F\|_{L^2(\rho)}=(\mathbb E_\rho Q)^{1/2}$. So $\|F\|_{L^p}/|\mathbb E_\rho F|=+\infty$ for every $p$.
\item If $\mathbb E_\rho Q\le C\beta$, then in an orbit direction the moment bound of (i) gives $|\mathbb E_\rho F|\le\sqrt{C\beta}$, whereas the exact value is $0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Jensen's inequality on a probability space gives $|\mathbb E F|\le\mathbb E|F|\le(\mathbb E|F|^p)^{1/p}$. For constant $F=M$ the norm is $M$ and the mean is $M$, so the supremum is $M$. (ii) is Proposition~\ref{prop:orbit}. (iii) follows from (i) and (ii), using $\|F\|_2=(\mathbb E Q)^{1/2}\le\sqrt{C\beta}$.
\end{proof}

\begin{corollary}[What a uniform mean-force bound requires]\label{cor:forcecancel}
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $\mathbb E_\rho F=\partial_sW(0)$ exactly. Hence the mean-force bound $\textup{(MF)}$ is equivalent to a uniform bound on $|\partial_sW|$.
\item No bound on $|\mathbb E_\rho F|$ that is uniform in $\beta$ follows from moment bounds on $F$ alone. By Theorem~\ref{thm:forceloss}(i), the best moment bound is $\|F\|_{L^p}$ itself, which is of order $\sqrt\beta$ when $\mathbb E Q=O(\beta)$. A uniform bound must come from an estimate on $\partial_sW$, that is, on the renormalized coarse weight.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) is Lemma~\ref{lem:wvar}. (b) follows from Theorem~\ref{thm:forceloss}(i) and (iii), since moment information alone cannot certify a bound smaller than $\|F\|_{L^p}$.
\end{proof}

\begin{remark}\label{rem:forceloss}
The exponent is $\sqrt\beta$, not $\beta$: the loss is governed by $\|F\|_2=(\mathbb E Q)^{1/2}$, and $\mathbb E Q=O(\beta)$ is the bare-force input recorded in the ledger. In orbit directions the true mean is zero, so the moment route loses everything there. This is Hypothesis \textup{(R)} or \textup{(LF)}; compare Corollary~\ref{cor:barefe}.
\end{remark}
\begin{corollary}[A mean-force bound gives \textup{(Eg)}]\label{cor:MF}
If
\[
\textup{(MF)}\qquad|\partial_XW(\eta,V)|\le L_*\quad\text{for all }\eta,\ V\text{ and unit single-link }X,\ \text{uniformly in }a,
\]
then $\osc_VW\le m\pi\sqrt NL_*$ for every $\eta$. Hence $E_{\mathrm{osc}}$, with $C_0=m\pi\sqrt NL_*+12\bar\beta$, contains every exterior satisfying the $J$-bound.
\end{corollary}
\begin{proof}
Join $V,V'$ by moving one coarse link at a time along geodesics of length $\le\pi\sqrt N$, as in Proposition~\ref{prop:bareosc}, and subtract the bound on $\osc\beta_{k_c}S_{k_c}$.
\end{proof}
\begin{corollary}[A Sobolev moment bound gives \textup{(Eg)}]\label{cor:sobEg}
Let $d_Q=m(N^2-1)=\dim SU(N)^m$, and let $\bar W(\eta,\cdot)=W(\eta,\cdot)-\int W(\eta,\cdot)\,d\Haar$. Suppose that for some $p\ge1$ and $r>d_Q/p$,
\[
\textup{(SM$_p$)}\qquad\sup_{a,L,Q}\E_{\mu_L}\big[\|\bar W(\eta,\cdot)\|^p_{W^{r,p}(SU(N)^m)}\big]\le M_p .
\]
Then $\sup_Q\mu_L(\osc_VW(\eta,\cdot)>C)\le(2C_{\mathrm{Sob}})^pM_p/C^p$, with $C_{\mathrm{Sob}}$ the norm of the embedding $W^{r,p}\hookrightarrow C^0$ on $SU(N)^m$. Choosing $C=2C_{\mathrm{Sob}}(M_p/\varepsilon)^{1/p}$ and $C_0=C+12\bar\beta$ in Definition~\ref{def:goodsets} gives \textup{(Eg)} on exteriors satisfying the $J$-bound.
\end{corollary}
\begin{proof}
$\osc W=\osc\bar W\le2\|\bar W\|_\infty\le2C_{\mathrm{Sob}}\|\bar W\|_{W^{r,p}}$ (Sobolev embedding on a compact manifold of dimension $d_Q$, $rp>d_Q$), and Markov's inequality. The bound on $\osc\beta_{k_c}S_{k_c}$ is subtracted as in Corollary~\ref{cor:MF}.
\end{proof}
\begin{remark}\label{rem:sobEg}
\textup{(MF)} is the deterministic endpoint $p=\infty$, $r=1$ of \textup{(SM$_p$)}. The norm in \textup{(SM$_p$)} is taken on the fixed-dimensional coarse variables of one block, so no union bound over the $O((\ell/a)^4)$ fine links enters. The derivatives in \textup{(SM$_p$)} are derivatives of $W$, i.e.\ conditional means $\partial_XW=\E_\rho F$ and conditional cumulants of the lifted force; Remark~\ref{rem:forceloss} shows that bounding them through moments of $F$ loses $\sqrt{\beta(a)}$ per derivative, so \textup{(SM$_p$)} must also use the cancellation inside $\E_\rho F$. In some write-ups this per-block good event is called \textup{(R3)}; it is \textup{(Eg)} here, and \textup{(R3)} denotes the convergence of the reference theory in Theorem~\ref{thm:uvclose}.
\end{remark}

\begin{remark}[Derivation: the Haar mass of $A_z$ and the constants]\label{rem:haarconst}
Near $z$ write $g=z\exp X$, $|X|^2=-\Tr X^2$. The Haar density in these coordinates is $j(X)\,dX/\mathrm{Vol}\,SU(N)$ with
\[
j(X)=\prod_{\alpha>0}\Big(\frac{\sin(\alpha/2)}{\alpha/2}\Big)^2 .
\]
For $|X|\le\pi/\sqrt2$ every root value has $|\alpha|\le\pi$, and $\sin u/u\ge2/\pi$ on $[0,\pi/2]$, so
\[
c_{\Haar}(N,\delta)\ \ge\ \Big(\frac2\pi\Big)^{N(N-1)}\frac{\omega_{N^2-1}}{\mathrm{Vol}\,SU(N)}\,\delta^{N^2-1},\qquad\delta\le\pi/\sqrt2 .
\]
For $SU(2)$, the three-sphere of radius $\sqrt2$ with $\mathrm{Vol}=4\sqrt2\,\pi^2$: $c_{\Haar}\ge0.0304\,\delta^3$, against the exact $\frac2\pi(\psi/2-\frac14\sin2\psi)$, $\psi=\delta/\sqrt2$, which is $0.0679\,\delta^3$ at $\delta=1$. The variational step of the proposition is $z=\E e^{-Y_{k_c}}\ge\mu(A)\E[e^{-Y_{k_c}}\mid A]\ge\mu(A)e^{-\E[Y_{k_c}\mid A]}$, with the effective cost $Y_{k_c}$ of $(*)$, not the bare $Y$.

\emph{Allocation.} $c_{\Haar}$ depends on $N,\delta$; $C$ on $\sup|\beta_{k_c}S_{k_c}+\Phi_Q|$ over $A_z\cap E_{\mathrm{osc}}$; $C_0$ on $(*)$. Then $c_0=c_{\Haar}e^{-2C}$, $c_*=c_0e^{-C_0}$, $\bar c=q_*(1-\varepsilon)$ and $\rho_{\min}=\bar c/\ell^2$.

\emph{Order counts.} With $b^{k_c}a=\ell$: $k_c=\log_b(\ell/a)$; the coarse plaquettes in $P_*$ number $m=O(1)$; $|S_{k_c}|\le12\beta_{k_c}(\ell/\ell_{k_c})^4=O(1)$. The fine surface has $|P_*|=\ell^2/a^2$ plaquettes and the fine block $(\ell/a)^4$ sites; the compactness of $SU(N)^m$ removes these powers of $a^{-1}$ from $\mu(A_z)$.
\end{remark}
\begin{lemma}[Graft probability for the block-conditioned law]\label{lem:blockgraft}
Let the law of the block variables be Gibbs, with Haar a priori measure, for an interaction $\Phi=(\Phi_X)$ on the block bonds whose terms are invariant under block gauge transformations, with $\alpha_0(\Phi)\le A$ in the norm of \S\ref{w:sec:dobrushin}. This holds under the hypothesis $\sup_k\alpha_m(\Phi_k)\le A$ of Theorem~\ref{w:thm:PIgap}. Let $Q$ contain $m$ block bonds, let $\zeta$ be any configuration of the other block variables, and let $\mu_Q^\zeta=Z^{-1}e^{-H_Q^\zeta}d\Haar^{\otimes m}$ be the conditional law of the block variables in $Q$, with $H_Q^\zeta=\sum_{X\cap Q\ne\varnothing}\Phi_X$. Then $\osc H_Q^\zeta\le2mA$, and for every Borel $G\subset SU(N)^m$,
\[
\mu_Q^\zeta(G)\ \ge\ \Haar^{\otimes m}(G)\,e^{-2mA}.
\]
In particular, for $G=\{V:\max_jd(V_j,V^g_j)<r\}$, $\mu_Q^\zeta(G)\ge\Haar(B_r(1))^me^{-2mA}$, uniformly in $a$, $Q$, $\zeta$ and the target $V^g$.
\end{lemma}
\begin{proof}
A term on a single bond $b=(x,y)$ is a function $f$ with $f(g_xVg_y^{-1})=f(V)$; taking $g_y=1$, $g_x=V^{-1}$ gives $f(V)=f(1)$, so it is constant. For $|X|\ge2$, $\delta(\Phi_X)\le(|X|-1)\delta(\Phi_X)$, so $\sum_{X\ni b}\delta(\Phi_X)\le2\alpha_0(\Phi)$. Hence $\osc H_Q^\zeta\le\sum_{b\in Q}\sum_{X\ni b}\delta(\Phi_X)\le2mA$. Bound the numerator of $\mu_Q^\zeta(G)$ by $\Haar^{\otimes m}(G)e^{-\sup H}$ and the denominator by $e^{-\inf H}$. Left translations are isometries for a bi-invariant metric and preserve Haar measure, so $\Haar(B_r(V^g_j))=\Haar(B_r(1))$.
\end{proof}
\begin{remark}[What the lemma does and does not give]\label{rem:blockgraft}
The conditioning in Lemma~\ref{lem:blockgraft} is on the other \emph{block} variables, with the fine field integrated out, and the constant comes from the Dobrushin norm of route \textup{(P)}. The fine-scale DLR bound with the same structure is $\Haar(G)e^{-2\beta(a)M}$ for $M$ affected plaquettes, which degenerates as $a\to0$ (compare Proposition~\ref{prop:bareosc}). Proposition~\ref{prop:coarseweight} is the analogue for the fine-exterior law $\mu_{Q,\eta}$ on the set $E_{\mathrm{osc}}(Q)$. A bound uniform over \emph{all} fixed fine exteriors cannot hold for a graft that pins a twist on $\partial Q$: under \textup{(A)} and \textup{(B)} of Theorem~\ref{thm:edge}, $z_Q(\eta)\to0$ for good $\eta$ (Remark~\ref{rem:edge}(iv)). So the lemma does not give Condition~\ref{cond:M} or Hypothesis~\ref{lem:31}. It is an averaged statement, of the kind used in Theorem~\ref{thm:avgdilute}. If a graft is specified by tolerances $\delta$ on products of at most $s_0$ block links, then $d(P(V),P(V^g))\le\sum_id(V_{\ell_i},V^g_{\ell_i})$ by bi-invariance, and $r=\delta/s_0$ suffices.
\end{remark}

\subsection{The pinned edge}\label{sec:edge}
Condition~\ref{cond:M} and Lemma~\ref{lem:31}$(*)$ are posed for the block twist ratio $z_Q(\eta)$ with the exterior $\eta$ fixed. By the boundary-voltage identity (Theorem~\ref{w:thm:voltage}) such a twist is exactly a $\Z_N$ voltage on $\partial Q$, and its defect, the set $\mathcal C_\partial$ of $3$-cubes with $(\delta\omega)(c)\ne0$, runs along the edge of the sheet where it meets the fixed exterior. Proposition~\ref{w:prop:monopole} bounds the twisted \emph{action} from below by $\beta\sin^2(\pi/N)/72$ per defect cube, for every interior configuration; Theorem~\ref{w:thm:edge} proves that the \emph{free energy} grows linearly in the block size at strong coupling. This subsection reduces the corresponding free-energy bound along the continuum trajectory to two explicit estimates.

\paragraph{Setting.} Fix $Q$, $\eta$ and the twist cochain $\omega$ of a sheet of side $n=\ell/a$ ending on $\partial Q$. Let $\mathcal C'\subset\mathcal C_\partial$ be a face-disjoint family satisfying the frozen-face hypothesis of Proposition~\ref{w:prop:monopole}, with $|\mathcal C'|\ge2n$. Let $R$ be the set of dynamical links belonging to cubes of $\mathcal C_\partial$, $K$ the other dynamical links, $T$ the plaquettes containing a link of $R$, and $O$ the remaining plaquettes. Write $S^\omega=S^\omega_T+S^\omega_O$ accordingly, and
\[
\widehat Z{}^\omega_O=\int e^{-S^\omega_O(U_K)}\,dU_K,\qquad \widehat\E{}^0_O=\text{expectation under }(\widehat Z{}^0_O)^{-1}e^{-S^0_O(U_K)}\,dU_K,
\]
the twisted and untwisted systems with the edge neighbourhood $R$ removed. The \emph{hole-filling energy} of a configuration $U_K$ is
\[
\delta(U_K)=\min_{U_R}\sum_{p\in T}\sigma\big(U_p(U_R,U_K)\big).
\]

\begin{theorem}[Pinned-edge free energy]\label{thm:edge}
Let $s_0=\sin^2(\pi/N)/72$. For every $\beta\ge1$,
\[
\begin{aligned}
\Delta H_{\mathrm{fixed}}:=-\log z_Q(\eta)\ \ge\ {}&\beta s_0|\mathcal C'|-|R|(N^2-1)\Big(\tfrac12\log\beta+\log(2\pi\sqrt N)\Big)\\
&-\frac{16|T|}N-2\beta\,\widehat\E{}^0_O[\delta]-\log\frac{\widehat Z{}^\omega_O}{\widehat Z{}^0_O}.
\end{aligned}
\]
Consequently, if along the continuum trajectory, uniformly for $\eta$ in a good set,
\begin{enumerate}[label=\textup{(\Alph*)},itemsep=1pt]
\item \textup{(hole filling)} $\widehat\E{}^0_O[\delta]\le K_0|\mathcal C_\partial|\,\dfrac{1+\log\beta}{\beta}$, i.e.\ the dimensionless filling energy $\delta$ \textup{(}a sum of $\sigma$'s, without the factor $\beta$\textup{)} is $O((1+\log\beta)/\beta)$ per defect cube, and
\item \textup{(holed twist)} $\log\big(\widehat Z{}^\omega_O/\widehat Z{}^0_O\big)\le K_1|\mathcal C_\partial|$,
\end{enumerate}
then, since $|\mathcal C_\partial|$, $|R|\le12|\mathcal C_\partial|$ and $|T|\le6|R|$ are all $O(n)$,
\[
\Delta H_{\mathrm{fixed}}\ \ge\ \frac\ell a\Big(2s_0\,\beta(a)-C_1\log\beta(a)-C_2\Big)\ \longrightarrow\ \infty .
\]
The constants $K_0,K_1$ need not be uniform: it suffices that $K_0(1+\log\beta)+K_1=o(\beta)$ along the trajectory, for then $\Delta H_{\mathrm{fixed}}\ge(\ell/a)(2s_0\beta-o(\beta))$. A bound with $K_1\asymp\beta$ would not suffice.
\end{theorem}

\begin{proof}
\emph{Numerator.} For $c\in\mathcal C'$, Proposition~\ref{w:prop:monopole} gives a non-frozen face $f_c$ with $\sigma(z^{\omega(f_c)}U_{f_c})\ge s_0$; it contains a dynamical link of $c$, which lies in $R$, so $f_c\in T$. The faces $f_c$ are distinct because the cubes are face-disjoint, and every term of $S^\omega_T$ is non-negative, so $S^\omega_T\ge\beta s_0|\mathcal C'|$ pointwise. Integrating $U_R$ against Haar measure,
\[
Z^\omega_Q(\eta)=\int e^{-S^\omega_O}\Big(\int e^{-S^\omega_T}\,dU_R\Big)dU_K\le e^{-\beta s_0|\mathcal C'|}\,\widehat Z{}^\omega_O .
\]
\emph{Denominator.} Fix $U_K$ and let $U_R^*$ attain $\delta(U_K)$. Restrict each link of $R$ to the geodesic ball of radius $r=\beta^{-1/2}$ about $U^*_\ell$. Each plaquette of $T$ contains at most four links of $R$, so $|U_p-U^*_p|\le4r$ and, by \eqref{w:eq:sigma} and $(x+y)^2\le2x^2+2y^2$, $\sigma(U_p)\le2\sigma(U_p^*)+16r^2/N$. Hence $S^0_T\le2\beta\delta(U_K)+16|T|/N$ on the product of balls, and with the Bishop--Gromov bound $\Haar(B_r)\ge(r/(2\pi\sqrt N))^{N^2-1}$ of Lemma~\ref{w:lem:plaqenergy},
\[
\int e^{-S^0_T}\,dU_R\ \ge\ \exp\Big(-|R|(N^2-1)\big(\tfrac12\log\beta+\log(2\pi\sqrt N)\big)-\frac{16|T|}N-2\beta\delta(U_K)\Big).
\]
Multiply by $e^{-S^0_O}$, integrate over $U_K$, and apply Jensen's inequality to $e^{-2\beta\delta}$ under $\widehat\E{}^0_O$:
\[
Z^0_Q(\eta)\ \ge\ \widehat Z{}^0_O\exp\Big(-|R|(N^2-1)\big(\tfrac12\log\beta+\log(2\pi\sqrt N)\big)-\frac{16|T|}N-2\beta\,\widehat\E{}^0_O[\delta]\Big).
\]
Divide. A $3$-cube has $12$ links and each link lies in $2(d-1)=6$ plaquettes, which gives the counts.
\end{proof}

\begin{remark}[Status of \textup{(A)} and \textup{(B)}, and what the theorem would mean]\label{rem:edge}
\textup{(i)} \textup{(A)} is a local form of Lemma~\ref{w:lem:plaqenergy}: the expected $\beta$-weighted energy needed to fill the removed neighbourhood of the edge, given the rest, is $O(1+\log\beta)$ per defect cube. Lemma~\ref{w:lem:plaqenergy} proves the averaged version on symmetric tori; the local version near a fixed boundary is not proved here.

\textup{(ii)} \textup{(B)} is an \emph{upper} bound on a twist ratio, for the system in which the edge has been freed: the twist is not exponentially favoured once its pinning is removed. Theorem~H gives an inequality in the same direction, $|z|\le1$, for closed twists on tori, but \textup{(B)} is not a consequence of it: the holed block carries a fixed exterior and has a different topology, and the positivity behind Theorem~H, the spectral decomposition of the transfer matrix into flux sectors, is not available there. \textup{(B)} is not proved here, and it is the harder of the two hypotheses; \textup{(A)} is a local regularity estimate of the kind proved in Lemma~\ref{w:lem:plaqenergy} and in the denominator bounds of \S\ref{w:sec:stencil}.

\textup{(iii)} The constants are crude: the coefficient of $\beta$ per unit edge length is $2s_0=\sin^2(\pi/N)/36$, against a coefficient of $\log\beta$ of order $(N^2-1)|R|/n+K_0|\mathcal C_\partial|/n$, so the bound bites only at very large $\beta$. The content is the asymptotic statement: under \textup{(A)} and \textup{(B)}, $z_Q(\eta)\to0$ along the trajectory for good $\eta$.

\textup{(iv)} In that case Condition~\ref{cond:M} and Lemma~\ref{lem:31}$(*)$, as posed with a fixed exterior, are false: by Theorem~\ref{thm:exact}(iv), $(*)$ gives $z_Q(\eta)\ge pe^{-C_0}$. The tower identity does not help, since it represents the same ratio. The edge cost is the lattice form of the perimeter divergence of an 't~Hooft loop on $\partial Q$, which must be renormalized, as the perimeter term of a Wilson loop is. A version of \textup{\hlink{cond:M}{(M)}} consistent with the theorem must therefore use twists without a pinned edge, either closed twists on periodic blocks or tori (Theorems~\ref{w:thm:unifnQ} and~H), or a twist ratio renormalized by an edge counterterm. Numerical estimates of $\Delta H_{\mathrm{fixed}}$ at $\beta=2.3$ and $2.5$ are in \S\ref{sec:num:edge}.
\end{remark}

\begin{remark}[Interior twists are invisible; boundary twists act through their class]\label{rem:interiortwist}
Let $Z^Q_0(\eta)=\int\prod_{e\in Q}dU_e\,e^{-S(U_Q,\eta)}$, the integral over the interior links of a finite block $Q$ with exterior data $\eta$ fixed, at fixed spacing. (i) $e^{-2\beta n_P}\le Z^Q_0(\eta)\le1$, where $n_P$ is the number of plaquettes meeting $Q$, since $\sigma\in[0,2]$ and the Haar measure is a probability measure; the integrand is continuous on a compact group, so there is no ambiguity in the order of summation and integration. (ii) For a $\Z_N$ $1$-cochain $c=c_{\rm int}+c_\partial$ with $c_{\rm int}$ supported on interior links and $c_\partial$ on exterior links, $Z^Q_0(z^{c}\eta)=Z^Q_0(z^{c_\partial}\eta)$: substitute $U_e'=z^{c(e)}U_e$ on interior links; Haar measure is invariant, and no invariance of the action is needed. (iii) If $c_\partial=d\lambda$ on the exterior links for a $\Z_N$ $0$-cochain $\lambda$, the shift is a central gauge transformation, every plaquette phase is $z^{(dd\lambda)_p}=1$, and $Z^Q_0$ is unchanged. Hence $Z^Q_0$ depends on the twist only through the class of $c_\partial$ modulo such coboundaries, the flux $dc$ through the straddling plaquettes. This identity says nothing about the size of that dependence, which is the twist ratio of $Q$.
\end{remark}

\begin{definition}[Edge tension]\label{def:edgetension}
For a sheet of side $n=\ell/a$ with defect set $\mathcal C_\partial(n)$, put
\[
\mu_-(a)=\liminf_{n\to\infty}\ \inf_{\eta\in E_{\mathrm{osc}}}\frac{\Delta H_{\mathrm{fixed}}(n,\eta)}{|\mathcal C_\partial(n)|},\qquad
\mu_+(a)=\limsup_{n\to\infty}\ \sup_{\eta\in E_{\mathrm{osc}}}\frac{\Delta H_{\mathrm{fixed}}(n,\eta)}{|\mathcal C_\partial(n)|}.
\]
The pinned edge has a \emph{tension} at spacing $a$ if $\mu_-(a)=\mu_+(a)=:\mu(a)$, and is \emph{edge-additive} if, in addition,
\[
\sup_{n}\ \sup_{\eta,\eta'\in E_{\mathrm{osc}}}\big|\Delta H_{\mathrm{fixed}}(n,\eta)-\mu(a)|\mathcal C_\partial(n)|\big|\le C_{\mathrm{edge}}
\]
with $C_{\mathrm{edge}}$ independent of $a$.
\end{definition}
\begin{remark}[What the inf--sup encodes]\label{rem:infsup}
Theorem~\ref{thm:edge} bounds $\mu_-(a)$ from below, by $2s_0\beta-C_1\log\beta-C_2$ per unit length under \textup{(A)} and \textup{(B)}; Theorem~\ref{w:thm:edge} gives both bounds at strong coupling. Edge additivity is exactly what a renormalized fixed-exterior closure needs: with $Y^{\mathrm{ren}}_{k_c}=Y_{k_c}-\mu(a)|\mathcal C_\partial|$, which differs from $Y_{k_c}$ by a constant in $V$, the tower identity and Theorem~\ref{thm:equiv} hold verbatim, and $z_Q^{\mathrm{ren}}=z_Qe^{\mu(a)|\mathcal C_\partial|}$ is bounded below uniformly if and only if $-\log z_Q-\mu(a)|\mathcal C_\partial|$ is bounded above. It does not restore the sector law of Definition~\ref{def:rho2}: if $\mu(a)|\mathcal C_\partial|\to\infty$, the physical weights $z^{(w)}_Q(\eta)$ tend to $0$, the twisted-block fraction $\theta_L$ tends to $0$, and the renormalized weights define a different law, whose relation to the area law would have to be proved anew. The torus route of \S\ref{sec:torusroute} avoids this.
\end{remark}

\subsection{The unpinned target: the torus condensation rate}\label{sec:torusroute}
Route \textup{(P)} of Theorem~\ref{thm:main} reaches spectral isolation without twist ratios. What remains for the vortex mechanism is the area law, and for that the paper already contains an observable with no pinned edge. For a closed 't~Hooft twist $z_T$ through a cross-section of the four-torus, the condensation rate ${\rhoT}$ of Definition~\ref{w:def:rho2} is
\[
{\rhoT}(a;L_1,L_2,L_3)=\liminf_{L_0\to\infty}\frac{-\log(1-z_T)}{L_0L_3},\qquad {\rhoT}=\inf_{a\le a_*}\ \inf_{L_1,L_2,L_3}{\rhoT}(a;L_1,L_2,L_3).
\]
\begin{proposition}[The torus route]\label{prop:torusroute}
\textup{(i)} \emph{Normalization is exact.} The flux-sector law $\nu_{a,L}(e)=Z_e/\sum_{e'}Z_{e'}$ is a probability measure on $\Z_N^3$ with Fourier transform $z(k)$, at every spacing (Theorem~\ref{thm:fluxmeasure}), and every continuum limit of the twist ratios is of this form (Theorem~H).
\textup{(ii)} \emph{The rate is a tension.} At every spacing and torus, ${\rhoT}(a;L_1,L_2,L_3)=\min_{e\ne0}(E_e-E_0)/L_3$ (Theorem~\ref{w:thm:rho2}).
\textup{(iii)} \emph{Consequences of positivity.} If ${\rhoT}>0$, then electric flux has tension at least ${\rhoT}$ uniformly in $a$, equivalently every center-charged loop observable decays at rate at least ${\rhoT}L_3$ in Euclidean time (Theorem~\ref{w:thm:fluxloop}), and by the Tomboulis--Yaffe inequality the Wilson-loop string tension is bounded below by ${\rhoT}$.
\end{proposition}
\begin{proof}
(i)--(iii) restate Theorems~\ref{thm:fluxmeasure}, H, \ref{w:thm:rho2} and~\ref{w:thm:fluxloop} and Corollary~\ref{w:cor:rho2}'s discussion of \cite{TY85,Kan08}; no new argument is used.
\end{proof}
\begin{remark}[What remains, and what does not follow]\label{rem:torusroute}
The torus route removes the pinned edge and the need for a new sector law. It does not supply positivity: the open statement is ${\rhoT}>0$, a lower bound on $\min_{e\ne0}(E_e-E_0)/L_3$ uniform in $a$ and in the spatial torus, taken in the order of limits of Definition~\ref{w:def:rho2} ($L_0\to\infty$ first). A positive rate at one spacing, or on one torus, does not give it. Positivity is proved at strong coupling (Corollary~\ref{w:cor:rho2}(a)) and under \textup{\hlink{w:hyp:P1}{(P1$'$)}}, \textup{\hlink{w:hyp:P2}{(P2)}} (Corollary~\ref{w:cor:rho2}(b)); it fails in the Maxwell theory and in the $\Z_2$ theory at large $\beta$ (Corollary~\ref{w:cor:rho2}(c)). The torus twist ratios of \S\ref{sec:num:twist} are consistent with a rate of this kind at $L\sqrt\sigma\approx2.2$, but they are measured on symmetric boxes, not as $L_0\to\infty$, and they do not estimate ${\rhoT}$. In the present architecture, ${\rhoT}>0$ is the vortex route's target for Theorem~\ref{thm:main}(ii), replacing the fixed-exterior Condition~\ref{cond:M}. The Tomboulis--Yaffe step in Proposition~\ref{prop:torusroute}(iii) goes in one direction: a small magnetic twist free energy, $1-z_T\le e^{-{\rhoT}L_0L_3}$, gives an upper bound on Wilson loops, hence a lower bound on the string tension, and excludes $\langle W\rangle\equiv1$. A matching lower bound $|\langle W(C)\rangle|\ge c\,e^{-\sigma'A(C)}$, which would make the string tension finite and exclude Haar-like behaviour, is a separate statement and is not established here.

\begin{lemma}[Twist free energy, twist ratio and flux sectors]\label{lem:twistfe}
At fixed $a$ and $L$, let $z(k)=Z(k)/Z(0)$ for $k\in\Z_N^3$, with $Z(k)$ and the sector law $\nu=\nu_{a,L}$ of Theorem~\textup{\ref{thm:fluxmeasure}}, and put $F_k=-\log z(k)$ and $\mathcal N_k=\nu\{e:e\cdot k\ne0\bmod N\}$. Then $0<z(k)\le1$, and
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $\big(1-\cos\tfrac{2\pi}N\big)\mathcal N_k\le1-z(k)\le2\mathcal N_k$;
\item $1-z(k)\le F_k$, and if $1-z(k)\le\frac12$ then $F_k\le2(1-z(k))$.
\end{enumerate}
Consequently, for $A>0$ and $\tau>0$, the three statements $F_k\le Ce^{-\tau A}$, $1-z(k)\le Ce^{-\tau A}$, and $\mathcal N_k\le Ce^{-\tau A}$ are equivalent up to the constant $C$, once $Ce^{-\tau A}\le\frac12$.
\end{lemma}
\begin{proof}
$Z(k)>0$ is the integral of a positive weight, and by Fourier inversion $z(k)=\sum_e\nu(e)\omega^{e\cdot k}$ with $\nu$ a probability measure, so $z(k)$ is real, positive and at most $1$, and $1-z(k)=\sum_e\nu(e)\big(1-\cos\frac{2\pi e\cdot k}N\big)$. Each term with $e\cdot k\ne0$ lies between $1-\cos\frac{2\pi}N$ and $2$, which is (a). For (b), $1-e^{-F}\le F$, and $-\log z\le(1-z)/z\le2(1-z)$ for $z\ge\frac12$.
\end{proof}
\noindent With $A=L_0L_3$ and the twist $z_T$ of Definition~\ref{w:def:rho2}, an exponentially small magnetic twist free energy is therefore the same statement as an exponentially small weight of the charged flux sectors, and, by Theorem~\ref{w:thm:rho2}, as ${\rhoT}>0$. It is the torus route's open input, not a new condition.

\begin{remark}[Interpolation does not localize the twist cost]\label{rem:twistinterp}
For a family $S_s$ with $S_0$ the untwisted and $S_1$ the twisted action, $\frac d{ds}\log Z_s=-\E_s[\partial_sS_s]$ exactly, so $F_k=\int_0^1\E_s[\partial_sS_s]\,ds$. For the Wilson action and the linear family $S_s=S_0+s(S_1-S_0)$, the integrand is a sum over the plaquettes of a twist sheet, of area proportional to $A$, of terms of order $\beta$, while $F_k$ is to be exponentially small in $A$. For $0<s<1$ the interpolating weight is not the action of a center twist, so a sheet move does not remove it, and nothing forces $\E_s[\partial_sS_s]$ to be small; the smallness of $F_k$ appears only as a cancellation in the $s$-integral. A uniform local fluctuation estimate bounds each term, not the cancellation, and so cannot give the bound of Lemma~\ref{lem:twistfe}. The global input is the one stated there: an exponential bound on the charged sectors of $\nu$, equivalently a lower bound on $\min_{e\ne0}(E_e-E_0)$.
\end{remark}

\begin{remark}[Three remarks on the twist ratio]\label{rem:twistpos}
\textup{(i)} \emph{Positivity for every plane.} Lemma~\ref{lem:twistfe} gives $0<z(k)\le1$ for twists on $(0,i)$-plaquettes. On a periodic lattice any coordinate direction can serve as the transfer direction, so the same holds for a twist in any coordinate plane. The bound is strict as soon as some sector with $e\cdot k\ne0$ has $Z_e>0$. The pointwise route fails: $\Re\Tr(zU)\le\Re\Tr U$ is false (take $N=2$, $z=U=-1$). The character-expansion route also fails. The coefficients $c_r(\beta)$ of $e^{-\beta\sigma(U)}$ are nonnegative, but after the link integrations the weights of closed representation surfaces in $d\ge3$ are spin-network evaluations, which take both signs. So the triangle inequality gives only $|Z(k)|\le\sum_{\mathcal S}|w(\mathcal S)|$, not $|Z(k)|\le Z(0)$.

\textup{(ii)} \emph{Strong coupling.} The twist-insensitivity bound at fixed small $\beta$ is Theorem~\ref{w:thm:TY}, $0\le1-z_T\le2n_1n_2e^{-\sigma(\beta)n_0n_3}$. Its prefactor grows with the transverse sides, so the rate is in $n_0n_3$ at fixed $n_1n_2$. At fixed $\beta$ the spacing is fixed, so the bound says nothing about uniformity along a trajectory $\beta(a)\to\infty$.

\textup{(iii)} \emph{Screening at a blocking scale is the same statement.} $Z(k)/Z(0)$ is unchanged by exact blocking (Theorem~\ref{thm:exact}(i)). So a screening bound $1-z\le C_*e^{-\tau_*A}$ for the exact effective theory at $a_*$, on the same physical torus, is the bound at spacing $a$, and with constants uniform in $a$ it is ${\rhoT}>0$. The transport from $a_*$ to $a$ is the identity, with no loss: $\tau'=\tau_*$ and $C'=C_*$. Here $a_*$ is a fixed physical scale and only the depth $\log_L(a_*/a)$ grows. A sufficient polymer form of the uniform bound is Proposition~\ref{w:prop:twistedaddon}: the vacuum part of \textup{\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}} in both sectors together with central covariance \textup{\hlink{w:hyp:P2}{(P2)}} gives $0\le1-z_T\le2a_0\frac{L_1L_2}{\ell^2}e^{-(b/\ell^2)L_0L_3}$ uniformly in $a$. Twist-sensitive clusters need not be estimated separately: by Theorem~\ref{w:lem:dualpath} they cover a whole face torus, which supplies the minimal size, and the convergence of that expansion supplies the counting. \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} for sourced activities give the area law directly (Theorem~A(c)), without the Tomboulis--Yaffe inequality.

\textup{(iv)} \emph{Weak coupling in a small box.} For a twist in a single plane, the twisted bundle carries flat connections, for instance with holonomies a clock and a shift matrix in the twisted directions and central holonomies in the others. So the twisted sector has classical action $0$, like the untwisted one, and is not suppressed by a factor $e^{-c/g^2}$. Such a factor arises only for twists with fractional topological charge $\kappa=n\cdot\tilde n/N\notin\Z$, i.e.\ two orthogonal twisted planes, where the action is at least $8\pi^2|\kappa|/g^2$ \cite{tH81}. In a small symmetric box the electric-flux sectors are related by center transformations of the perturbative vacua, so they are degenerate to all orders in $g(L)$ \cite{tH79}. Then $\nu$ is close to uniform on $\Z_N^3$, $z(k)$ is far from $1$, and $1-z$ is not small. Twist insensitivity therefore appears only for $L\gtrsim\Lambda^{-1}$: the small-field regime, where Ba{\l}aban's expansions apply, is the regime in which the screening bound fails. A crossover theorem has content only if its hypothesis concerns an approximate effective action at $a_*$. Its proof is then the control, uniform in $a$, of the truncation error in the twisted sector, which is the input \textup{(UV-b)} with the normalization row \textup{(A4)}.
\end{remark}

\paragraph{Twist screening is neither perturbative nor local.} The following results make Remark~\ref{rem:twistpos}(iii)--(iv) precise. Throughout, $Z(k)$, $z(k)=Z(k)/Z(0)$, $F_k=-\log z(k)$ and $\Delta^{\mathrm{tw}}(k)=1-z(k)$ (not to be confused with the flux gap $\Delta(a,L)=\min_{e\ne0}(E_e-E_0)$ of Remark~\ref{rem:canaries}) are as in Lemma~\ref{lem:twistfe}, on a periodic lattice with $|\Lambda_1|$ links. $D=N^2-1$ and $\omega=e^{2\pi i/N}$.

\begin{lemma}[Zero-action twisted configurations]\label{lem:flattwist}
For every $k\in\Z_N^3$ there is a configuration $T$ at which every term of the twisted Wilson action vanishes. Hence $\min S^{(k)}=\min S^{(0)}=0$.
\end{lemma}
\begin{proof}
Let $P=\zeta\,\mathrm{diag}(1,\omega,\dots,\omega^{N-1})$ and let $Q=\zeta'\times$ the cyclic shift, with scalars $\zeta,\zeta'$ chosen so that $\det P=\det Q=1$. Then $PQ^m=\omega^mQ^mP$ for all $m$. Place the twist on the $(0,i)$-plaquettes whose projection to the $(0,i)$-torus is the corner face $(x_0,x_i)=(n_0-1,n_i-1)$. Other placements give the same $Z(k)$ by the change of variables of Theorem~\ref{w:lem:dualpath}. Put $T_\ell=P$ on the $0$-links from $x_0=n_0-1$ to $x_0=0$, $T_\ell=Q^{m_i}$ on the $i$-links from $x_i=n_i-1$ to $x_i=0$, and $T_\ell=\mathbf 1$ elsewhere. A plaquette that contains no crossing link, or one crossing link and its partner across the plaquette, has $T_p=\mathbf 1$. The spatial corner plaquettes have $T_p=Q^{m_i}Q^{m_j}Q^{-m_i}Q^{-m_j}=\mathbf 1$. The $(0,i)$ corner plaquettes have $T_p=\omega^{\pm m_i}$, with the sign fixed by orientation. Choosing $m_i\equiv\mp k_i$ makes $\omega^{k_i}T_p=\mathbf 1$ on the twisted plaquettes, so every term $\sigma(\cdot)$ vanishes.
\end{proof}

\begin{proposition}[No area-proportional twist cost at fixed lattice]\label{prop:twistsemiclass}
With $c_d=4(d-1)/N$ and $\beta\ge2D/(c_d\pi^2)$,
\[
0\le F_k\le|\Lambda_1|\Big(\frac D2\log\frac{\beta c_d}\pi+\log\big(2\,\mathrm{Vol}\,SU(N)\big)+N(N-1)\log\frac\pi2\Big).
\]
In particular, on a fixed lattice $F_k/\beta\to0$ as $\beta\to\infty$. There is no weak-coupling bound $F_k\ge c\beta A$ with $c>0$.
\end{proposition}
\begin{proof}
$F_k\ge0$ is Lemma~\ref{lem:twistfe}. Since $S^{(0)}\ge0$, $Z(0)\le1$ and $F_k\le-\log Z(k)$. Write $U_\ell=T_\ell e^{Y_\ell}$ with $T$ from Lemma~\ref{lem:flattwist}. Moving the $T$'s to the right by conjugation gives $U_p=\big(\prod_{i=1}^4e^{Y'_i}\big)T_p$, with $|Y'_i|=|Y_{\ell_i}|$. Since $\omega^{k}T_p=\mathbf 1$ is central, the twisted plaquette variable is $W=\prod_ie^{Y'_i}$. By bi-invariance $d(W,\mathbf 1)\le\sum_i|Y_{\ell_i}|$. For $W=e^X$ with eigenvalues $e^{i\theta_j}$, $|\theta_j|\le\pi$, one has $1-\frac1N\Re\Tr W\le\frac1{2N}\sum_j\theta_j^2=\frac{d(W,\mathbf 1)^2}{2N}$. So each twisted plaquette term is at most $\frac2N\sum_{\ell\in p}|Y_\ell|^2$. Each link lies in $2(d-1)$ plaquettes, so $S^{(k)}(Te^Y)\le c_d\sum_\ell|Y_\ell|^2$. By left invariance of Haar measure and $j\ge(2/\pi)^{N(N-1)}$ on $|Y|\le\pi/\sqrt2$ (Remark~\ref{rem:haarconst}),
\[
Z(k)\ge\prod_\ell\frac{(2/\pi)^{N(N-1)}}{\mathrm{Vol}\,SU(N)}\int_{|Y|\le\pi/\sqrt2}e^{-\beta c_d|Y|^2}\,dY .
\]
The Gaussian integral equals $(\pi/\beta c_d)^{D/2}$ times the probability that a centred Gaussian with $\E|G|^2=D/(2\beta c_d)$ has $|G|^2\le\pi^2/2$. By Markov's inequality this probability is at least $\frac12$ once $\beta c_d\pi^2\ge2D$. Take logarithms.
\end{proof}
\noindent Proposition~\ref{prop:twistsemiclass} is an upper bound only. It does not say $F_k\to0$. At fixed lattice and $\beta\to\infty$ one expects the opposite, $F_k\to+\infty$ logarithmically. Modulo gauge, untwisted flat connections form a family of dimension $4(N-1)$ (commuting holonomies). When some $k_i$ is coprime to $N$, the twisted ones of Lemma~\ref{lem:flattwist} are isolated, since every other holonomy must commute with an irreducible pair. Laplace's method then suggests $z(k)\asymp\beta^{-2(N-1)}$. This is not proved here. It is consistent with Remark~\ref{rem:twistpos}(iv): a fixed lattice at $\beta\to\infty$ is a small physical box, where $z$ is far from $1$.

\begin{theorem}[Status of twist screening]\label{thm:screenstatus}
Let $A=L_0L_3$ and consider the uniform screening bound
\[
\textup{(Scr)}\qquad\sup_{a\le a_0}\Delta^{\mathrm{tw}}_{L,a}(k)\le Ce^{-\tau A}\quad\text{for all }k\ne0\text{ and }A\ge A_0 .
\]
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{Scale invariance.} The twist ratio of the exact effective measure at any depth of the tower, on the same torus, equals $z(k)$. So \textup{(Scr)} at a blocking scale $a_*$ and \textup{(Scr)} at $a$ are the same statement.
\item \emph{Equivalent forms.} \textup{(Scr)} holds if and only if $F_k\le C_1e^{-\tau A}$ for all $k\ne0$ and $A\ge A_1$, and if and only if $\nu(e)\le C_2e^{-\tau A}$ for all $e\ne0$. Here one may take $C_1=2C$, $A_1=\max(A_0,\tau^{-1}\log2C)$ in one direction and $C=C_1$ in the other, and $C_2=C/(1-\cos\frac{2\pi}N)$.
\item \emph{Not perturbative.} On a fixed lattice the twisted sector has the same classical minimum as the untwisted one (Lemma~\ref{lem:flattwist}), and $F_k=O(|\Lambda_1|\log\beta)$ as $\beta\to\infty$ (Proposition~\ref{prop:twistsemiclass}).
\item \emph{Not local.} No condition on the block law, the block specification and the local gauge-invariant correlations alone implies \textup{(Scr)}. There is a reflection-positive theory sharing all of these with the Wilson theory, in which $Z(k)=0$ for $k\ne0$, so $\Delta^{\mathrm{tw}}\equiv1$ (Theorem~\ref{thm:nogo}).
\end{enumerate}
\end{theorem}
\begin{proof}
(i) is Theorem~\ref{thm:exact}(i): the twisted and untwisted partition functions are computed by the same exact integration, so their ratio does not depend on the depth. (ii) By Lemma~\ref{lem:twistfe}(b), $\Delta^{\mathrm{tw}}\le F$, and $F\le2\Delta^{\mathrm{tw}}$ when $\Delta^{\mathrm{tw}}\le\frac12$, which holds for $A\ge\tau^{-1}\log2C$. By Lemma~\ref{lem:twistfe}(a), $(1-\cos\frac{2\pi}N)\nu(e)\le(1-\cos\frac{2\pi}N)\mathcal N_k\le\Delta^{\mathrm{tw}}(k)$ for any $k$ with $e\cdot k\ne0$. Conversely $\Delta^{\mathrm{tw}}(k)\le2\mathcal N_k\le2N^3\max_{e\ne0}\nu(e)$, which adjusts the constant. (iii) and (iv) restate Lemma~\ref{lem:flattwist}, Proposition~\ref{prop:twistsemiclass} and Theorem~\ref{thm:nogo}. In the theory of Theorem~\ref{thm:nogo} the seam forces $\sigma_p=\omega^{-k}\ne1$ against $\sigma_p=1$ elsewhere on a closed surface, so $\Xi_k=+\infty$, i.e.\ $Z(k)=0$.
\end{proof}

\begin{corollary}[A crossover screening hypothesis is the conclusion]\label{cor:CROSS}
Let \textup{(CROSS)} be the statement that the twist free energy of the exact effective measure at a scale $a_*$ satisfies $F_k\le C_*e^{-\tau_*A}$ uniformly in $a$, on the same tori. Then \textup{(CROSS)} is equivalent to \textup{(Scr)} with rate $\tau_*$. Any theorem of the form ``\textup{\hlink{led:UV}{(UV)}}, \textup{(IR)} and \textup{(CROSS)} imply \textup{(Scr)}'' therefore holds with \textup{\hlink{led:UV}{(UV)}} and \textup{(IR)} deleted, and has no content beyond Theorem~\ref{thm:screenstatus}(i)--(ii). A reduction of \textup{(Scr)} must assume something else. One option is a bound for an approximate effective action at $a_*$, together with control of the truncation error in the twisted sector, which is \textup{(UV-b)} with row \textup{(A4)}. Another is the slab inputs \textup{\hlink{def:axiomC}{(I5)}}, \textup{\hlink{def:axiomC}{(I6)}} of Theorem~\ref{thm:axiomC}(ii). A third is the vacuum part of \textup{\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}} in both sectors (Proposition~\ref{w:prop:twistedaddon}).
\end{corollary}
\begin{proof}
Theorem~\ref{thm:screenstatus}(i) identifies $F_k$ at $a_*$ with $F_k$ at $a$, and (ii) identifies the bound on $F_k$ with \textup{(Scr)}.
\end{proof}

\begin{remark}[Rates versus prefactors]\label{rem:rateprefactor}
The exact finite-volume duality is $z(k)=\sum_e\nu(e)\omega^{e\cdot k}$ with $\nu(e)\propto Z_e=\Tr(P_eT^{L_0/a})$, $e\in\Z_N^3$ (Theorem~\ref{thm:fluxmeasure}). It is a full trace over each sector, not a sum over lowest states with multiplicities. Two different uniform statements follow from it.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0pt]
\item \emph{Rates.} At fixed $(a,L)$, $T$ is trace class and the lowest eigenvalue in each sector has finite multiplicity. So $\lim_{L_0\to\infty}-L_0^{-1}\log\big(1-z(k)\big)=\min_{e\cdot k\ne0}(E_e-E_0)$, which is Theorem~\ref{w:thm:rho2}. This holds exactly at every $a$, so $\inf_a{\rhoT}(a)>0$ and $\inf_a\min_{e\ne0}(E_e-E_0)/L_3>0$ are the same statement. No control of degeneracies or of a continuum spectrum is needed, because both sides are defined at fixed $a$ with $L_0\to\infty$ first.
\item \emph{Prefactors.} \textup{(Scr)} of Theorem~\ref{thm:screenstatus}, with $C$ and $A_0$ uniform, implies ${\rhoT}\ge\tau$ by letting $L_0\to\infty$. The converse holds for the rate only. ${\rhoT}\ge\tau$ gives $1-z\le C(a,L,\varepsilon)e^{-(\tau-\varepsilon)L_0L_3}$ for $L_0\ge L_0(a,L)$. A uniform $C$ and threshold need bounds on $Z_e/Z_0$ at finite $L_0$, i.e.\ on the excited spectrum in the charged sectors relative to the vacuum sector.
\end{enumerate}
So ``$F_k\to0$ uniformly $\iff$ uniform electric gap'' is exact at the level of rates. It is one-directional at the level of uniform finite-$L_0$ bounds. The paper's target ${\rhoT}>0$ is the rate statement.
\end{remark}

\begin{remark}[Vortex-surface models and the twist ratio]\label{rem:vortexmodels}
Effective center-vortex models express the area law through the characteristic functional $\mathcal Z_a(C)=\E[\omega^{L(C,\Sigma)}]$ of the linking number of a loop with a random vortex surface $\Sigma$, and a string tension $\sigma_{\mathrm{vortex}}=-\lim_{\mathcal A\to\infty}\mathcal A^{-1}\log|\mathcal Z_a(C)|$. Three points relate this to the paper. First, a measure on vortex surfaces is obtained from the lattice theory only after gauge fixing and center projection, so it depends on that choice; the paper uses no such measure. Its gauge-invariant counterpart is the twist ratio, which by Lemma~\ref{lem:twistfe} is the characteristic function of the flux-sector law $\nu$, $z(k)=\sum_e\nu(e)\omega^{e\cdot k}$. Second, a minimal surface of physical area $\mathcal A$ meets about $\mathcal A/a^2$ plaquettes, so a finite string tension requires a piercing probability per plaquette of order $a^2\Lambda^2$, a finite density per physical area; this is the scaling of $\rho_2\ge\rho_{\min}=c/\ell^2$, and Theorem~\ref{thm:edge} shows how pinned twists fail it. Third, the decomposition of $-\log|\mathcal Z_a|$ into even cumulants of a lifted linking number shows that correlations, not the density alone, set the string tension; the lift is not canonical for $N\ge3$, where vortex sheets branch, and the expansion converges only where the characteristic function has no zeros. The law $\nu$ encodes all of these correlations through its characteristic function, with no lift and no convergence condition. In this language the target is ${\rhoT}>0$, which gives string tension at least ${\rhoT}$ by Proposition~\ref{prop:torusroute}(iii). For independent Poisson piercings of density $\rho_a$ with unit charge of random sign, $\mathcal Z_a(C)=e^{-\rho_a\mathcal A(1-\cos\frac{2\pi}N)}$, so $\sigma_{\mathrm{vortex}}=2\rho_a\sin^2\frac\pi N$, the factor of Lemma~\ref{w:lem:eflux}. If the density is written as $\rho_a=B_2(a)(a\Lambda)^{\gamma-2}\Lambda^2$ for a bare suppression $(a\Lambda)^\gamma$, then a finite nonzero limit is the statement $B_2(a)(a\Lambda)^{\gamma-2}\to c_2$. This restates the target with $B_2$ as the unknown; it does not reduce it. The same counting governs point defects, and the instanton weight $e^{-8\pi^2/g^2}$ \cite{BPST75,tH76} is the relevant example. With $N_a\asymp V/a^4$ cells and weight $w_a\le C(a\mu)^\gamma$ per defect, a product upper bound gives $\sum_{k\ge1}Z_{a,k}/Z_{a,0}\le\exp\big(CV\mu^4(a\mu)^{\gamma-4}\big)-1$, which tends to $0$ if $\gamma>4$. At one loop, $1/g^2(a)=2b_0\log\frac1{a\Lambda}$ with $b_0=\frac{11N}{48\pi^2}$, so the instanton weight is $e^{-8\pi^2/g^2}=(a\Lambda)^{11N/3}$ and $\gamma=\frac{11N}3>4$ for $N\ge2$. Lattice-size instantons are therefore diluted away. A nonzero topological susceptibility must come from configurations at the scale $\Lambda^{-1}$, where the size integral $\int d\rho\,\rho^{-5}(\rho\Lambda)^{11N/3}$ diverges and the dilute-gas formula $\chi_t=2z$ does not apply.
\end{remark}

\begin{lemma}[Variance lower bound for a local charge]\label{lem:chivar}
Let $\mu$ be a Gibbs measure for a nearest-neighbour gauge-invariant action on a periodic lattice of physical volume $V$. Let $B_1,\dots,B_n$ be boxes whose interior link sets are pairwise disjoint, such that no plaquette contains interior links of two different boxes. Let $\mathcal E$ be the $\sigma$-algebra generated by all other links. Suppose $Q=q_{\mathrm{ext}}+\sum_jq_j$, where $q_{\mathrm{ext}}$ is $\mathcal E$-measurable and each $q_j$ is a function of the interior links of $B_j$ and of $\mathcal E$. Suppose there are $\mathcal E$-measurable events $G_j$, an $\mathcal E$-measurable $x_j$, and $p>0$ such that on $G_j$
\[
\mu(q_j=x_j\mid\mathcal E)\ge p,\qquad\mu(q_j=x_j+1\mid\mathcal E)\ge p .
\]
Then $\operatorname{Var}_\mu(Q)\ge p^2\sum_j\mu(G_j)$. In particular, if $n\ge c_0V/R^4$ and $\mu(G_j)\ge q_*$ for all $j$, then $\operatorname{Var}_\mu(Q)/V\ge c_0q_*p^2/R^4$.
\end{lemma}
\begin{proof}
Given $\mathcal E$, the conditional density of the interior links is a product over boxes, since every plaquette meets the interior of at most one box. So the $q_j$ are conditionally independent and $\operatorname{Var}(Q\mid\mathcal E)=\sum_j\operatorname{Var}(q_j\mid\mathcal E)$. For a random variable $X$ with independent copy $X'$, $\operatorname{Var}X=\frac12\E(X-X')^2\ge\frac12\cdot2\,P(X=x)P(X=x+1)$. So $\operatorname{Var}(q_j\mid\mathcal E)\ge p^2\mathbf 1_{G_j}$. Finally $\operatorname{Var}Q\ge\E\operatorname{Var}(Q\mid\mathcal E)$.
\end{proof}

\begin{remark}[Topological activity, multiplicity and the twist sector]\label{rem:chivar}
Lemma~\ref{lem:chivar} gives $\liminf_{a\to0}\chi_t(a)\ge c_0q_*p^2/R^4>0$ with $R=\kappa/\Lambda$, without a dilute-gas assumption. Its inputs are where the difficulty lies.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{Locality and additivity.} The lemma needs an integer charge that is local and additive over separated boxes. The geometric charge is such a charge on admissible fields. The Wilson measure is not supported on admissible fields, so this requires either an admissibility-constrained action or a relative charge defined with a fixed boundary interpolation. The flowed charge is finite but not local, so additivity holds for it only up to tails.
\item \emph{Uniform sector probabilities.} The bound $p$ is a fixed-exterior conditional estimate, uniform in $a$. A unit of charge in a box of size $R$ costs bare action at least $8\pi^2/g_0^2$. Its probability is governed by the size integral $\int_a^R d\rho\,\rho^{-5}(\rho\Lambda)^{11N/3}$, i.e.\ by $g(R)$ and not $g_0$, so $p$ is a renormalization-group statement at scale $R$. Changing variables between sectors needs an insertion map whose action and Jacobian changes are bounded uniformly in $a$. Its Jacobian involves the conditional covariance of Lemma~\ref{w:lem:hesscov}, the same term that obstructs the convexity route.
\item \emph{Which susceptibility.} If lattice-scale dislocations of action $s\cdot8\pi^2/g_0^2$ with $s<12/(11N)$ exist, they supply $p$ trivially. Then $\chi_t(a)$ diverges and the bound says nothing about the continuum susceptibility (the counting of Remark~\ref{rem:vortexmodels}). So the charge must be one for which such defects are suppressed.
\item \emph{Balance laws and the twist sector.} Writing $\chi_t=2z_a$ with $z_a=a^{-4}w_a\mathcal R_a$, or $\rho_a=a^{-2}w^\Sigma_a\mathcal R^\Sigma_a$, and requiring finite limits, restates the targets with $\mathcal R_a$, $\mathcal R^\Sigma_a$ as unknowns. The formula $\chi_t=2z_a$ holds only for an independent gas. In the twist sector, the confining quantity is the decay rate of $1-z$, not of $-\log z$ (Remark~\ref{rem:twistpos}, Theorem~\ref{thm:screenstatus}). The Tomboulis--Yaffe inequality is a theorem for the Wilson action \cite{TY85,Kan08}, not a hypothesis. $\chi_t>0$, ${\rhoT}>0$ and local non-degeneracy are logically independent targets.
\end{enumerate}
\end{remark}

\begin{remark}[A cooling check of the dislocation exponent]\label{rem:coolcheck}
Item (iii) of Remark~\ref{rem:chivar} and Remark~\ref{rem:BIren}(iv) depend on the smallest action $s\cdot8\pi^2/g^2$ of a lattice configuration carrying unit charge, compared with the threshold $12/(11N)=6/11$ for $SU(2)$. A regular-gauge instanton was placed in boxes of side $16$ and $20$ with $\rho=3$ and $3.5$, inside a frozen shell carrying the exact lattice pure gauge $g(x)^{-1}g(x+\hat\mu)$, $g(x)=x/|x|$, of winding $1$. It was then cooled by exact minimization of the Wilson action, one link at a time. Write $s=\sum_p(1-\frac12\Tr U_p)/2\pi^2$, so that a continuum instanton has $s=1$, and $Q_{\mathrm{cl}}$ for the clover charge normalized to $1$ for the smooth instanton. In the side-$16$ box:
\begin{center}\small
\begin{tabular}{rcccc}
\toprule
sweep & $s$ & max plaquette angle & $Q_{\mathrm{cl}}$\\\midrule
$15$ & $1.018$ & $0.22$ & $1.00$\\
$80$ & $0.948$ & $0.48$ & $0.85$\\
$88$ & $0.898$ & $0.64$ & $0.69$\\
$90$ & $0.828$ & $0.70$ & $0.54$\\
$91$ & $0.725$ & $0.69$ & $0.39$\\
$93$ & $0.348$ & $0.37$ & $0.12$\\
$110$ & $0.011$ & $0.007$ & $0.00$\\\bottomrule
\end{tabular}
\end{center}
The side-$20$ box gives the same profile; its collapse begins at $s\approx0.94$, at sweep $\approx180$. The instanton shrinks with $s$ slowly decreasing, as expected from $s(\rho)=1-\frac15(a/\rho)^2+\dots$, and then falls through the lattice along a path on which $s$ decreases monotonically to $0$. There is no barrier and no metastable dislocation on this path. The clover charge crosses $\frac12$ at $s\approx0.78$, between sweeps $90$ and $91$. So the charge-carrying configurations met by cooling have $s\gtrsim0.78>6/11$, and this family does not violate the threshold. This is one family, not the infimum of the action over a charge sector. At the crossing the largest plaquette angle is about $0.7$, far outside admissibility, so the answer depends on the charge definition. The decisive computation is a constrained minimization of the Wilson action at fixed geometric charge. For an admissibility-constrained action the question does not arise.
\end{remark}
\end{remark}

\subsubsection{Slab gluing: formulation and obstruction}\label{sec:slab}
Proposition~\ref{prop:superadd} turns the flux gap of Proposition~\ref{prop:fluxgap} into a tension, given superadditivity of $\mathcal F(n)=E_e-E_0$ on tori with $L_3=n\ell_3$, with defect $c<m_{\mathrm{SM}}/a_\diamond$. We record how far the natural proof from \textup{(Clus)} goes.

\begin{lemma}[No flux label on an open slab]\label{lem:openslab}
Let $A$ be a slab $\{c_-\le x_3\le c_+\}$ of the spatial torus with the links crossing its two faces removed, and $\mathcal H_A$ the gauge-invariant $L^2$ space of its links. For $c_-\le c<c_+$, the substitution $\Omega_c$ multiplying by $z$ the $3$-links crossing the plane $x_3=c+\frac12$ acts as the identity on $\mathcal H_A$.
\end{lemma}
\begin{proof}
Let $g(x)=\mathbf 1$ for $x_3\le c$ and $g(x)=z\mathbf 1$ for $x_3>c$, $x\in A$. Under $U_{xy}\mapsto g(x)U_{xy}g(y)^{-1}$, a link with both ends on one side is unchanged because $z$ is central, and a link crossing the plane is multiplied by $z^{-1}$. So $\Omega_c^{-1}$ is the gauge transformation $g$, which acts trivially on gauge-invariant functions. On the torus the same $g$ is not single-valued, which is why $\Omega_c$ is nontrivial there.
\end{proof}

The lemma uses that $\mathcal H_A$ imposes the Gauss law at every site of $A$, including the boundary sites, so that gauge transformations with arbitrary boundary values are redundancies. If gauge transformations at the boundary sites are not quotiented out, or boundary states transform nontrivially, $g$ acts on the boundary Hilbert space as a symmetry and its center charge is a genuine label of the boundary data. The torus flux label is thus not an intrinsic bulk label of the slab: it moves into the boundary representation.

\paragraph{Where the label must go.} On an open slab the electric flux can be represented only by charges on its faces: the boundary sites are not subject to the Gauss law, the slab space carries a representation of the boundary gauge group, and sector $e$ of the torus corresponds to states on which the center of the boundary gauge group at the face $x_3=c_-$ (respectively $c_+$) acts by $\omega^{e}$ (respectively $\omega^{-e}$). This is the static-charge formulation, and it reintroduces a pinned interface at each cut, the analogue of the edge of \S\ref{sec:edge}.

\paragraph{The localization inequality and its defect.} To avoid the non-locality of $-\log\mathsf T$, work in the Euclidean form: with time extent $L_0\to\infty$ first, condition on the links crossing the two cut planes, of number $\asymp L_0L_1L_2$. Writing the torus partition functions in sectors $e$ and $0$ as integrals over these links of products of open-slab partition functions, the comparison
\[
\big(E_e-E_0\big)(n+n')\ \ge\ \big(E_e-E_0\big)(n)+\big(E_e-E_0\big)(n')-c
\]
holds with $c$ equal to the limit, per unit time, of the \emph{difference between sectors} of the free energy of the two cuts. Each cut free energy is extensive in its area: it is of order $L_1L_2$ per unit time in every sector. The defect $c$ is therefore bounded independently of $L_1L_2$ only if the sector-$e$ measure coincides with the vacuum measure near the cut except in a transversely localized region. That is a statement about the \emph{charged} sector. \textup{(Clus)} is a statement about the vacuum, and does not give it.

\begin{definition}[Flux localization in summed form]\label{def:FL}
Let $h(x)$ be the local action density (the plaquette terms of the Euclidean action at $x$), and let $X$ be a measurable estimator of the transverse position of the flux, for instance the centre of the excess action in a cross-section. The finite-volume sector-$e$ ground state is translation invariant, so its one-point function shows no tube at a fixed place; write it as a mixture $\langle\,\cdot\,\rangle_e=\int\langle\,\cdot\,\rangle_{e,X}\,p_e(dX)$ of states conditioned on $X$. \textup{(FL$^*$)} is the statement that, with $\delta h_e(x_\perp;X)=\langle h(x_\perp,x_3)\rangle_{e,X}-\langle h(x_\perp,x_3)\rangle_0$,
\[
\sup_{a,\,L_1,L_2,L_3}\ \sup_X\ \sum_{x_\perp}\big|\delta h_e(x_\perp;X)\big|\ \le\ C_{\mathrm{tube}} .
\]
A pointwise bound $|\delta h_e(x_\perp;X)|\le C_0e^{-m|x_\perp-X|}$ implies it with $C_{\mathrm{tube}}\lesssim C_0(1+m^{-2})$; what the gluing argument consumes is the summability, uniform in transverse volume.
\end{definition}

\begin{remark}[Outcome of the attempt, and the three targets]\label{rem:slabout}
\textup{(i)} \emph{Established.} The flux label is not an intrinsic bulk label of an open slab (Lemma~\ref{lem:openslab}, with the boundary qualification above). Under \textup{(Clus)} alone the gluing defect is $O(L_1L_2)$ per unit time, and Proposition~\ref{prop:superadd} does not apply: \textup{(Clus)} concerns the vacuum representation, while the gluing needs control of the charged sector, a different representation of the observable algebra.
\textup{(ii)} \emph{Missing.} \textup{(FL$^*$)}, not proved and not a hypothesis of any theorem here. The remaining argument separates into three statements, which we record as targets.
\textup{(A$'$)} \emph{Charged-sector localization:} \textup{(FL$^*$)}.
\textup{(B$'$)} \emph{Flux-preserving slab gluing:} a cut-and-glue construction that carries the label through the boundary representation and gives $\mathcal F(n+n')\ge\mathcal F(n)+\mathcal F(n')-c$ with $c\le C_{\mathrm{glue}}C_{\mathrm{tube}}+C_{\mathrm{boundary}}$; the boundary-state mismatch $C_{\mathrm{boundary}}$ is not controlled by summability of the bulk excess and must be estimated separately.
\textup{(C$'$)} \emph{Tension:} if route \textup{(P)} gives $\mathcal F(n)\ge\Delta_*=m_{\mathrm{SM}}/a_\diamond$ and \textup{(B$'$)} holds with $c<\Delta_*$, then $\mathcal F(kn)\ge k\mathcal F(n)-(k-1)c$, and the tension is at least $(\Delta_*-c)/(n\ell_3)$ (Proposition~\ref{prop:superadd}). Here $\mathcal F$, $c$ and $\Delta_*$ must all be energies for the same transfer direction in units of mass, and $n\ell_3$ a physical length; $m_{\mathrm{SM}}$ is dimensionless and $\Delta_*$ has dimension mass (Remark~\ref{rem:units}).
\textup{(iii)} \emph{A sharper question.} \textup{(FL$^*$)} would follow from a representation-theoretic statement: that the charged-sector state is a localized excitation of the vacuum representation, uniformly in $a$. Whether it is, is open; a negative answer would itself say something about the nature of the flux sector.
\end{remark}

\subsection{The area-law route through slab uniqueness}\label{sec:slabunique}
Proposition~\ref{w:prop:SM}(ii) records Chatterjee's theorem \cite{Cha21}: at fixed coupling, decay of correlations under \emph{arbitrary} boundary conditions gives unbroken center symmetry and an area law. Its mechanism is uniqueness of slab Gibbs measures, which is exactly the control of the flux across an interface that vacuum clustering lacks (\S\ref{sec:slab}). We apply it to the block theory at $a_*$, where route \textup{(P)} supplies boundary-uniform mixing, and prove the steps that must be uniform in the blocking depth: the boundary influence (Lemmas~\ref{lem:SMK}--\ref{lem:finitediff}), the slab coupling at a common thickness (Lemmas~\ref{lem:cubecoupling}--\ref{lem:iterate}, Theorem~\ref{thm:slabunique}), and an area law for block charged loops on the torus (Proposition~\ref{prop:blockarea}).

\paragraph{Setting.} $\mathscr K=\{\Phi_k:k\ge k_0\}\cup\{\Phi_\infty\}$ are the block interactions at $a_*$ under \textup{\hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)}}: common range $R_0$, $\|\Phi\|\le M$, and $\|\Phi_k-\Phi_\infty\|\to0$; so $\mathscr K$ is compact in norm, and for every finite region the Gibbs densities depend continuously on $(\Phi,\text{boundary data})$. Each $\Phi_k$ satisfies \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} with constant $\lambda$ and $\alpha_m(\Phi_k)\le A$. Distances are in block units. A \emph{boundary condition} on a set $D$ of bonds is a configuration $\xi$ of the bonds outside $D$; since every $X$ with $\Phi_X\ne0$ has $\operatorname{diam}X\le R_0$, the Gibbs measure $\mu_{D,\xi}$ depends only on $\xi$ on the collar $\partial_{R_0}D$ of bonds outside $D$ within distance $R_0$, and the conditional law of $\omega_D$ given $\omega_{D^c}$ is $\mu_{D,\omega_{D^c}}$. This is the sense of ``every boundary condition'' in \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}}. Distances between bonds are $\ell^\infty$ distances between base points.

\begin{lemma}[Boundary-uniform mixing on $\mathscr K$]\label{lem:SMK}
For every $\Phi\in\mathscr K$, every cube $B$ of the block lattice, every boundary condition on $\partial B$, and all bounded $F,G$ supported in bond sets $A_F,A_G$ at distance $d$,
\[
|\Cov_{\Phi,B,\delta}(F,G)|\le\Big(1+\frac{8|A_F|}{eA}\Big)\|F\|_\infty\|G\|_\infty\,e^{-m'd},\qquad m'=\min\Big(\frac{\lambda m}{2A},\frac m4\Big).
\]
\end{lemma}
\begin{proof}
For $\Phi_k$ this is Proposition~\ref{w:prop:PIcov}, which applies to every cube and boundary condition by \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}}; it holds for all bounded $F,G$, gauge-invariant or not. For fixed $B$, $\delta$, $F$, $G$ the covariance is continuous in $\Phi$, so the bound passes to $\Phi_\infty$.
\end{proof}

\begin{lemma}[Boundary influence without derivatives]\label{lem:finitediff}
Let $\Phi\in\mathscr K$, $B$ a cube, $\delta,\delta'$ boundary conditions differing on one boundary bond $u$, and $\Delta_u=H_{\delta'}-H_\delta$, the sum of the interaction terms meeting $u$. Then $\|\Delta_u\|_\infty\le J:=2M$, $\Delta_u$ is supported in the bonds within distance $R_0$ of $u$, and for bounded $f$ supported at distance $r>R_0$ from $u$,
\[
\mathbb E_{\delta'}f-\mathbb E_\delta f=\frac{\Cov_\delta\big(f,e^{-\Delta_u}\big)}{\mathbb E_\delta e^{-\Delta_u}},\qquad
|\mathbb E_{\delta'}f-\mathbb E_\delta f|\le K_1e^{2J}\|f\|_\infty e^{-m'(r-R_0)},
\]
with $K_1=1+8|A_u|/(eA)$, $|A_u|\le C_dR_0^d$. Consequently, if $f$ is supported on a bond $e$ and $\delta_{\mathrm{near}}$ agrees with $\delta$ within distance $r$ of $e$ and equals $\mathbf 1$ elsewhere on $\partial B$, then
\[
\big|\mathbb E_\delta f-\mathbb E_{\delta_{\mathrm{near}}}f\big|\le C\,|B|^{(d-1)/d}\,e^{-m'(r-R_0)}\|f\|_\infty,\qquad C=c_dK_1e^{2J}.
\]
\end{lemma}
\begin{proof}
$d\mu_{\delta'}/d\mu_\delta=e^{-\Delta_u}/\mathbb E_\delta e^{-\Delta_u}$, which gives the identity. $e^{-\Delta_u}\in[e^{-J},e^J]$, so Lemma~\ref{lem:SMK} bounds the numerator by $K_1e^{J}\|f\|_\infty e^{-m'(r-R_0)}$ and the denominator is at least $e^{-J}$. For the last statement, change the boundary bonds at distance $>r$ from $e$ to $\mathbf 1$ one at a time; Lemma~\ref{lem:SMK} holds for every intermediate boundary condition, and there are at most $c_d|B|^{(d-1)/d}$ boundary bonds.
\end{proof}
Lemma~\ref{lem:finitediff} replaces the gradient bound of \cite[Lemma~7.1]{Cha21}, the one place where that proof differentiates the Hamiltonian, with the same conclusion and without a smoothness assumption on $\Phi$.

\emph{Decaying tails.} Say that an interaction $\Phi$ satisfies \textup{(H$_\gamma$)} with constants $(M,A,m')$ if $\sup_b\sum_{X\ni b}\|\Phi_X\|_\infty e^{\gamma\operatorname{diam}X}\le M$ and the bound of Lemma~\ref{lem:SMK} holds for $\Phi$, with these $A$ and $m'$, for every cube, every boundary condition and all bounded $F,G$.

\begin{lemma}[Boundary influence with exponential tails]\label{lem:finitedifftail}
Let $\Phi$ satisfy \textup{(H$_\gamma$)} with constants $(M,A,m')$, let $\delta,\delta'$ be boundary conditions on a cube that differ at one boundary bond $u$, and $\Delta_u=H_{\delta'}-H_\delta$. For bounded $f$ supported at distance $r\ge2$ from $u$,
\[
|\mathbb E_{\delta'}f-\mathbb E_\delta f|\le K_\gamma\|f\|_\infty e^{-\mu r},\qquad \mu=\tfrac14\min(m',\gamma),\qquad K_\gamma=e^{4M}\Big(1+\frac{8C_d}{eA}\Big(\frac{2d}{em'}\Big)^d+4M\Big).
\]
\end{lemma}
\begin{proof}
Only terms $X\ni u$ change, each by at most $2\|\Phi_X\|_\infty$, so $\|\Delta_u\|_\infty\le J:=2M$. Let $\Delta_u^R$ be the sum over $\operatorname{diam}X\le R$. It is supported within distance $R$ of $u$, on at most $C_dR^d$ bonds, and $\|\Delta_u-\Delta_u^R\|_\infty\le2Me^{-\gamma R}$. Since $|e^{-s}-e^{-t}|\le e^J|s-t|$ for $|s|,|t|\le J$, $\|e^{-\Delta_u}-e^{-\Delta_u^R}\|_\infty\le2e^JMe^{-\gamma R}$. As in Lemma~\ref{lem:finitediff}, $\mathbb E_{\delta'}f-\mathbb E_\delta f=\Cov_\delta(f,e^{-\Delta_u})/\mathbb E_\delta e^{-\Delta_u}$ with denominator at least $e^{-J}$. Replacing $e^{-\Delta_u}$ by $e^{-\Delta_u^R}$ changes the covariance by at most $4e^JM\|f\|_\infty e^{-\gamma R}$. Take $R=r/2$; then $\operatorname{supp}\Delta_u^R$ is at distance at least $r/2$ from $\operatorname{supp}f$, and \textup{(H$_\gamma$)} bounds the remaining covariance by $(1+8C_d(r/2)^d/(eA))e^J\|f\|_\infty e^{-m'r/2}$. Hence
\[
|\mathbb E_{\delta'}f-\mathbb E_\delta f|\le e^{4M}\|f\|_\infty\Big[\Big(1+\frac{8C_d(r/2)^d}{eA}\Big)e^{-m'r/2}+4Me^{-\gamma r/2}\Big],
\]
and $\sup_{x>0}x^de^{-m'x/2}=(2d/(em'))^d$ with $x=r/2$ gives the claim.
\end{proof}
\noindent Truncating at $R=\theta r$ with $\theta=m'/(m'+\gamma)$ improves the rate to any value below $m'\gamma/(m'+\gamma)$. The collar radius $R_0$ of Lemma~\ref{lem:finitediff} is replaced by the distance-dependent threshold $r/2$. The corresponding forms of Lemmas~\ref{lem:cubecoupling}--\ref{lem:iterate}, which use the $R_0$-collar as Markov blanket, are not written here.

\begin{lemma}[Uniform decay of chain variables]\label{lem:uniformV}
Fix a slab thickness $N$. Suppose every $\Phi\in\mathscr K$ is invariant under the center transformation of the layer of vertical bonds between times $0$ and $1$, and has unbroken center symmetry on the infinite slab of thickness $N$: for every boundary condition, every Gibbs measure is invariant. Then, for the finitely many chain variables $f$ of a vertical chain,
\[
V_{\mathscr K}(R):=-\log\sup_{\Phi\in\mathscr K}\ \sup_\delta\ \sup_f\big|\mathbb E_{\Phi,R,\delta}f\big|\ \longrightarrow\ \infty\qquad(R\to\infty).
\]
\end{lemma}
\begin{proof}
If not, there are $\varepsilon>0$, $R_j\to\infty$, $\Phi_j\in\mathscr K$, boundary data $\delta_j$ and a chain variable $f$ with $|\mathbb E_{\Phi_j,R_j,\delta_j}f|\ge\varepsilon$. Pass to a subsequence with $\Phi_j\to\Phi_*\in\mathscr K$ and, by compactness of $SU(N)$ and a diagonal argument, $\delta_j\to\delta$ on every finite part of the slab. For fixed $R$, the DLR equations write $\mathbb E_{\Phi_j,R_j,\delta_j}f$ as an average of $\mathbb E_{\Phi_j,R,\eta}f$ over lateral data $\eta$ agreeing with $\delta_j$ on the temporal faces, so some $\eta_{j,R}$ has $|\mathbb E_{\Phi_j,R,\eta_{j,R}}f|\ge\varepsilon$; extract $\eta_{j,R}\to\eta_R$ and use continuity of the finite-volume kernels to get $|\mathbb E_{\Phi_*,R,\eta_R}f|\ge\varepsilon$ for every $R$. A limit point as $R\to\infty$ is, by finite range, a Gibbs measure $\mu$ for $\Phi_*$ on the infinite slab with temporal boundary $\delta$, and $|\mathbb E_\mu f|\ge\varepsilon$. The center transformation maps $f$ to $cf$ with $c\ne1$ and preserves $\mu$, so $\mathbb E_\mu f=0$, a contradiction.
\end{proof}

\paragraph{The slab coupling for finite-range interactions.}
We now carry out \cite[\S\S8--11]{Cha21} for $\Phi\in\mathscr K$. The one structural change is that the Markov blanket of a region is its $R_0$-collar rather than its boundary bonds. Put
\[
K:=K_1e^{2J}=\Big(1+\frac{8C_dR_0^d}{eA}\Big)e^{4M},\qquad m'=\min\Big(\frac{\lambda m}{2A},\frac m4\Big),
\]
so that $K,m'$ depend only on $(d,R_0,M,A,\lambda,m)$.

\begin{lemma}[Cube coupling; finite-range form of {\cite[Lemma~8.1]{Cha21}}]\label{lem:cubecoupling}
Let $\Phi\in\mathscr K$, $B$ a cube, $\xi,\xi'$ boundary conditions on $B$, $\mathsf A=\{u\in\partial_{R_0}B:\xi_u\ne\xi'_u\}$, $r>R_0$, and $O_r=\{b\in B:\operatorname{dist}(b,\mathsf A)>r\}$. There is a coupling $\gamma$ of $\mu_{B,\xi}$ and $\mu_{B,\xi'}$ with
\[
\gamma\big(\exists\,b\in O_r:\ \omega_b\ne\omega'_b\big)\le|\mathsf A|\,K\,e^{-m'(r-R_0)},
\]
and $\gamma$ can be chosen to depend measurably on $(\xi,\xi')$.
\end{lemma}
\begin{proof}
Enumerate $\mathsf A=\{u_1,\dots,u_q\}$ and let $\xi^{(i)}$ equal $\xi'$ on $u_1,\dots,u_i$ and $\xi$ elsewhere. Consecutive boundary conditions differ at the one bond $u_i$, at distance $>r$ from $O_r$. For $F$ on $O_r$ with $\|F\|_\infty\le1$, Lemma~\ref{lem:finitediff}, which holds for every intermediate boundary condition, gives $|\mathbb E_{\xi^{(i)}}F-\mathbb E_{\xi^{(i-1)}}F|\le Ke^{-m'(r-R_0)}$. Summing, the total variation distance of the $O_r$-marginals of $\mu_{B,\xi}$ and $\mu_{B,\xi'}$ is at most $qKe^{-m'(r-R_0)}$. Take a maximal coupling of these marginals and extend it to $B\setminus O_r$ by the two conditional laws $\mu_{B\setminus O_r,(\omega_{O_r},\xi)}$ and $\mu_{B\setminus O_r,(\omega'_{O_r},\xi')}$, drawn independently. The marginals are correct by the DLR property, and $\{\exists b\in O_r:\omega_b\ne\omega'_b\}$ has the maximal-coupling probability. The finite-volume densities are continuous in $(\omega,\xi)$ because each $\Phi_X$ is continuous, which is all that the measurability argument of \cite[Lemmas~5.1, 6.1 and \S8]{Cha21} uses.
\end{proof}
Compared with \cite[Lemma~8.1]{Cha21}, the factor $r^{d-1}$ is absent, because Lemma~\ref{lem:SMK} charges only the support of $e^{-\Delta_u}$, which has size $C_dR_0^d$.

\emph{Thin regions.} A \emph{thin region} of half-width $N$ is a finite set of bonds $D=I\times\Lambda'$, where $I$ is an interval of $2N+1$ sites in one coordinate direction (the \emph{thin direction}) and $\Lambda'$ is a product, over the other $d-1$ directions, of intervals and of cycles $\mathbb Z_L$ with $L\ge2N+2R_0+2$. The \emph{thin collar} is the part of $\partial_{R_0}D$ outside $I$ in the thin direction; the rest is the \emph{lateral collar}. For $e\in D$, $\delta(e)$ denotes the distance from $e$ to the lateral collar (infinite if every lateral direction is a cycle). Let $\mathcal B$ be the set of cubes of side $2N$ contained in $D$; each spans $I$, so its own collar meets the outside of $D$ only through the thin collar and the lateral collar of $D$. Let $\mu=\mu_{D,\xi}$ and $\mu'=\mu_{D,\xi'}$, where $\xi=\xi'$ on the thin collar. For a coupling $\gamma$ of $\mu,\mu'$ put $\rho(\gamma,e)=\gamma(\omega_e\ne\omega'_e)$ for $e\in D$ and $\rho(\gamma,u)=\mathbf 1\{\xi_u\ne\xi'_u\}$ for $u\notin D$. The \emph{local update} $\tau_B\gamma$ keeps $(\omega,\omega')$ off $B$ and resamples $(\omega_B,\omega'_B)$ from the coupling of Lemma~\ref{lem:cubecoupling} for the boundary conditions $(\omega_{D\setminus B},\xi)$, $(\omega'_{D\setminus B},\xi')$. By the DLR property, $\tau_B\gamma$ is again a coupling of $\mu,\mu'$. Write $\mathrm{Lat}(B)$ for the bonds of $\partial_{R_0}B$ not in the thin collar of $D$, $U(e)=\{u:\operatorname{dist}(u,e)\le r\}$ and $V(e)=\{u:\operatorname{dist}(u,e)\le2N+R_0+1\}$.

\begin{lemma}[Collar local update; finite-range form of {\cite[Lemma~9.1]{Cha21}}]\label{lem:localupdate}
If $e\notin B$, then $\rho(\tau_B\gamma,e)=\rho(\gamma,e)$. If $e\in B$ and $R_0<r$, then
\[
\rho(\tau_B\gamma,e)\le Ke^{-m'(r-R_0)}\sum_{u\in\mathrm{Lat}(B)}\rho(\gamma,u)+\sum_{u\in\mathrm{Lat}(B)\cap U(e)}\rho(\gamma,u).
\]
\end{lemma}
\begin{proof}
The first claim holds because $\tau_B$ does not move bonds off $B$. Let $e\in B$ and condition on $(\omega,\omega')$ off $B$. The disagreement set $\mathsf A$ of the two boundary conditions on $B$ lies in $\mathrm{Lat}(B)$, since $\xi=\xi'$ on the thin collar. By Lemma~\ref{lem:cubecoupling}, $\omega_e\ne\omega'_e$ after the update has conditional probability at most $\mathbf 1\{\operatorname{dist}(e,\mathsf A)\le r\}+|\mathsf A|Ke^{-m'(r-R_0)}$. Bound the indicator by $\sum_{u\in\mathrm{Lat}(B)\cap U(e)}\mathbf 1\{u\in\mathsf A\}$ and $|\mathsf A|$ by $\sum_{u\in\mathrm{Lat}(B)}\mathbf 1\{u\in\mathsf A\}$, and take expectations.
\end{proof}

\begin{lemma}[Global update and iteration; finite-range form of {\cite[Lemmas~10.1, 11.1]{Cha21}}]\label{lem:iterate}
Let $\tau\gamma=|\mathcal B|^{-1}\sum_{B\in\mathcal B}\tau_B\gamma$ and $\mathcal B(e)=\{B\in\mathcal B:e\in B\}$. Then, with $c_*=c_*(d)$,
\[
\rho(\tau\gamma,e)\le\Big(1-\frac{|\mathcal B(e)|}{|\mathcal B|}\Big)\rho(\gamma,e)+\frac{c_*R_0N^{d-2}}{|\mathcal B|}\Big[Ke^{-m'(r-R_0)}\sum_{u\in V(e)}\rho(\gamma,u)+\sum_{u\in U(e)}\rho(\gamma,u)\Big].
\]
Let $r=\lfloor(\log N)^2\rfloor$ and let $N_0$ be the least integer such that for every $N\ge N_0$: $R_0<r\le N$, $N\ge R_0+1$, and
\[
a_1(N):=\frac{c_*R_0K\,d\,(4N+2R_0+3)^d}{N}e^{-m'(r-R_0)}\le\tfrac14,\qquad a_2(N):=\frac{c_*R_0\,d\,(2r+1)^d}{N}\le\tfrac14 .
\]
$N_0$ is finite and depends only on $(d,R_0,M,A,\lambda,m)$. For every $\Phi\in\mathscr K$, every thin region of half-width $N\ge N_0$ and all $\xi,\xi'$ agreeing on the thin collar, there is a coupling $\gamma$ of $\mu_{D,\xi}$ and $\mu_{D,\xi'}$ with
\[
\rho(\gamma,e)\le2\cdot2^{-\delta(e)/(2N+R_0+1)}\qquad(e\in D).
\]
\end{lemma}
\begin{proof}
\emph{Global update.} Average Lemma~\ref{lem:localupdate} over $\mathcal B$. Cubes not containing $e$ leave $\rho(\cdot,e)$ unchanged, which gives the first term. For the others, exchange the sums. A bond $u$ lies in $\mathrm{Lat}(B)$ for at most $(2N+2R_0+2)^{d-1}-(2N+1)^{d-1}\le c_*R_0N^{d-2}$ cubes $B\in\mathcal B$, using $N\ge R_0\ge1$; and $u\in\mathrm{Lat}(B)$ with $e\in B$ forces $u\in V(e)$.

\emph{Limit coupling.} Start from $\gamma_0=\mu\otimes\mu'$ and put $\gamma_n=\tau^n\gamma_0$ and $p(e)=\limsup_n\rho(\gamma_n,e)$, with $p(u)=\rho(\gamma_0,u)$ off $D$. The configuration space is compact, so a subsequence converges weakly to some $\gamma$, which is a coupling of $\mu,\mu'$; $\{\omega_e\ne\omega'_e\}$ is open, so $\rho(\gamma,e)\le p(e)$. Taking $\limsup$ in the global update, whose sums are finite,
\[
\frac{|\mathcal B(e)|}{|\mathcal B|}\,p(e)\le\frac{c_*R_0N^{d-2}}{|\mathcal B|}\Big[Ke^{-m'(r-R_0)}|V(e)|\max_{V(e)}p+|U(e)|\max_{U(e)}p\Big].
\]

\emph{Contraction.} If $\delta(e)\ge2N+1$, every lateral translate of a cube through $e$ lies in $D$, so $|\mathcal B(e)|\ge N^{d-1}$. With $|V(e)|\le d(4N+2R_0+3)^d$, $|U(e)|\le d(2r+1)^d$ and $U(e)\subset V(e)$ (as $r\le N$), this gives $p(e)\le(a_1+a_2)\max_{V(e)}p\le\frac12\max_{V(e)}p$.

\emph{Iteration.} Put $s=2N+R_0+1$; then $\delta(e')\ge\delta(e)-s$ for $e'\in V(e)$. By induction on $j\ge0$, $p\le2^{-j}$ wherever $\delta>2N+1+(j-1)s$. For $j=0$ this is $p\le1$. For the inductive step, such an $e$ has $\delta(e)>2N+1$, so $p(e)\le\frac12\max_{V(e)}p$, and every $e'\in V(e)$ has $\delta(e')>2N+1+(j-2)s$. Taking $j=\lceil(\delta(e)-2N-1)/s\rceil$ and using $(2N+1)/s\le1$ gives the bound. Finally, $a_1,a_2\to0$ as $N\to\infty$, the first faster than any power of $N$, so $N_0<\infty$. The constants entering $a_1,a_2$ are $d,R_0,K,m',c_*$.
\end{proof}

\begin{theorem}[Slab uniqueness at a common thickness]\label{thm:slabunique}
Let $N\ge N_0$ (Lemma~\ref{lem:iterate}). For every $\Phi\in\mathscr K$ and every configuration $\delta$ of the thin collar of the infinite slab $S_N=\{-N,\dots,N\}\times\mathbb Z^{d-1}$, there is exactly one Gibbs measure for $\Phi$ on $S_N$ with thin-collar data $\delta$. Quantitatively, if $f$ is bounded and supported on bonds within lateral distance $\varrho$ of the origin, then for any two boundary conditions $\xi,\xi'$ on $S_{N,M}=\{-N,\dots,N\}\times\{-M,\dots,M\}^{d-1}$ that agree on the thin collar,
\[
|\mathbb E_{S_{N,M},\xi}f-\mathbb E_{S_{N,M},\xi'}f|\le4\|f\|_\infty\,|\operatorname{supp}f|\,2^{-(M-\varrho)/(2N+R_0+1)}.
\]
If moreover \textup{(P2$^{\mathrm{loc}}$)} holds (Remark~\ref{rem:slabunique}(i)), the hypothesis of Lemma~\ref{lem:uniformV} holds at every thickness $N\ge N_0$, so $V_{\mathscr K}(R)\to\infty$.
\end{theorem}
\begin{proof}
The bound is Lemma~\ref{lem:iterate} with $|\mathbb E_\xi f-\mathbb E_{\xi'}f|\le2\|f\|_\infty\sum_{e\in\operatorname{supp}f}\rho(\gamma,e)$. If $\nu,\nu'$ are Gibbs measures on $S_N$ with thin-collar data $\delta$, the DLR equations write $\nu f$ and $\nu'f$ as averages of $\mathbb E_{S_{N,M},\zeta}f$ over boundary conditions $\zeta$ equal to $\delta$ on the thin collar. Hence $|\nu f-\nu'f|$ is at most the bound, which tends to $0$ as $M\to\infty$. A local $f$ is arbitrary, so $\nu=\nu'$. Under \textup{(P2$^{\mathrm{loc}}$)}, the center rotation of the layer of thin-direction bonds between two interior sites maps the specification of $\Phi$ with data $\delta$ to itself. So it maps the unique Gibbs measure to itself, and every chain variable, which it multiplies by $c\ne1$, has mean zero. This is the hypothesis of Lemma~\ref{lem:uniformV}.
\end{proof}
Theorem~\ref{thm:slabunique} resolves item (ii) of the previous version of this route: the common thickness exists, with $N_0$ explicit in the route-(P) constants. Unlike \cite{Cha21}, whose hypothesis is decay of correlations under all boundary conditions at one coupling, the input here is Lemma~\ref{lem:SMK}, uniform over $\mathscr K$ and hence over the blocking depth.

\paragraph{An area law for block charged loops on the torus.}
On the block torus $\mathbb T=\mathbb Z_{L_0}\times\mathbb Z_{L_1}\times\mathbb Z_{L_2}\times\mathbb Z_{L_3}$, take direction $3$ as the thin direction. Split $\mathbb Z_{L_3}$ into $K_3=\lfloor L_3/(2N_0+R_0+2)\rfloor$ intervals $I_k$ of $2N_0+1$ sites, separated by gaps of at least $R_0+1$ sites. Let $S_k$ be the bonds with both endpoints over $I_k$, and $\Gamma$ the remaining bonds. No term of $\Phi$ meets two different $S_k$, so given $\omega_\Gamma$ the $\omega_{S_k}$ are independent with laws $\mu_{S_k,\omega_\Gamma}$. Let $c_k$ be the middle site of $I_k$, and $g_k$ the multiplication by $z=e^{2\pi i/N}$ of the direction-$3$ bonds from $x_3=c_k$ to $c_k+1$ (with base points in a set specified when used). A function $f$ of bonds of $S_k$ has \emph{charge $e$ at $k$} if $f\circ g_k=z^ef$, where $g_k$ acts on the bonds of $\operatorname{supp}f$. A \emph{slab product in the window $W$} is $F=h\prod_kf_k$, where $f_k$ is a bounded function of the bonds of $S_k$ with base points at times in $W$, and $h$ a bounded function of the bonds of $\Gamma$ at times in $W$.

\begin{proposition}[Block charged loops obey an area law]\label{prop:blockarea}
Assume \textup{(P2$^{\mathrm{loc}}$)}, $L_1,L_2\ge2N_0+2R_0+2$ and $L_3\ge2N_0+R_0+2$. Let $F$ be a slab product in $[0,w]$ and $G=h'\prod_kf'_k$ a slab product in $[t,t+w]$ with every $f'_k$ of charge $e\ne0$ at $k$. If $t\ge4w+4R_0$ and $L_0\ge3t$, then
\[
|\mathbb E_{\Phi,\mathbb T}[F\,G]|\le\|h\|\|h'\|\prod_{k=1}^{K_3}\frac{4\|f_k\|\|f'_k\|\,|\operatorname{supp}f'_k|}{|1-z^e|}\,2^{-(t/2-w-R_0)/(2N_0+R_0+1)} .
\]
In particular, $|\mathbb E[F\,G]|\le C_{F,G}\,e^{-\kappa t}$ with $\kappa=K_3\log2/(2(2N_0+R_0+1))$, uniformly in $\Phi\in\mathscr K$, $L_0\ge3t$ and $L_1,L_2$.
\end{proposition}
\begin{proof}
By conditional independence, $\mathbb E[FG]=\mathbb E\big[hh'\prod_k\mathbb E_{S_k,\omega_\Gamma}[f_kf'_k]\big]$, so it suffices to bound each factor uniformly in $\omega_\Gamma$. Fix $k$. Let $D$ be the bonds of $S_k$ with base-point time in $(t/2,L_0-t/2)$. This is a thin region of half-width $N_0$, with lateral directions an interval in direction $0$ and the cycles $\mathbb Z_{L_1},\mathbb Z_{L_2}$. Moreover $f_k$ is a function of bonds outside $D$, and $\operatorname{supp}f'_k\subset D$ lies at distance at least $t/2-w$ from the lateral collar. Then $\mathbb E_{S_k,\omega_\Gamma}[f_kf'_k]=\mathbb E[f_k\,\mathbb E_{D,\xi}f'_k]$, with $\xi=\omega_{D^c}$.

Let $g$ multiply by $z$ the bonds of $D$ that cross from $x_3=c_k$ to $c_k+1$. The change of variables $\omega_D\mapsto g\omega_D$ preserves Haar measure. By \textup{(P2$^{\mathrm{loc}}$)}, each term with $\Phi_X(g^{-1}\omega_D,\xi)\ne\Phi_X(\omega_D,\xi)$ equals $\Phi_X(\omega_D,\tilde\xi)$, where $\tilde\xi$ multiplies the crossing bonds of $\xi$ by $z$. Hence $z^e\,\mathbb E_{D,\xi}f'_k=\mathbb E_{D,\xi}[f'_k\circ g]=\mathbb E_{D,\tilde\xi}f'_k$. Here $\xi$ and $\tilde\xi$ agree on the thin collar, which lies in $\Gamma$ (since $c_k$ is interior to $I_k$), and differ only on crossing bonds within $R_0$ of the two faces of $D$ in direction $0$. Lemma~\ref{lem:iterate}, with $\delta\ge t/2-w-R_0$ on $\operatorname{supp}f'_k$, gives
\[
|1-z^e|\,|\mathbb E_{D,\xi}f'_k|\le2\|f'_k\|\sum_{b\in\operatorname{supp}f'_k}\rho(\gamma,b)\le4\|f'_k\|\,|\operatorname{supp}f'_k|\,2^{-(t/2-w-R_0)/(2N_0+R_0+1)}.
\]
Multiply by $\|f_k\|$ and take the product over $k$.
\end{proof}
In physical units, with $L_3^{\mathrm{phys}}=a_*L_3$ and $t^{\mathrm{phys}}=a_*t$, the rate is
\[
\frac{\kappa}{a_*}\ \ge\ \sigma_{\mathrm{blk}}\,L_3^{\mathrm{phys}}-\frac{\log2}{2(2N_0+R_0+1)a_*},\qquad \sigma_{\mathrm{blk}}=\frac{\log2}{2(2N_0+R_0+1)(2N_0+R_0+2)\,a_*^2},
\]
of dimension mass$^2$ and independent of $a$. A block winding loop $\operatorname{tr}\prod_{b\in\mathcal P}U_b$ along a block path $\mathcal P$ winding once in direction $3$ expands, over matrix indices at the $\Gamma$-bonds, into at most $N^{2K_3}$ slab products, each of whose slab factors contains one crossing bond and so has charge $1$ at $k$. Proposition~\ref{prop:blockarea} therefore gives, for block winding loops $\psi$,
\begin{equation}\label{eq:blockH2}
|\langle\bar\psi(0)\psi(t)\rangle|\le C_\psi\,e^{-(\sigma_{\mathrm{blk}}L_3^{\mathrm{phys}}-c)\,t^{\mathrm{phys}}},
\end{equation}
which is \textup{(H2$_u$)} of Corollary~\ref{w:cor:minimal} for block-measurable charged loops. Here $c=\log2/(2(2N_0+R_0+1)a_*)$ and $C_\psi$ includes the factor $N^{4K_3}$.

\begin{remark}[What remains on this route]\label{rem:slabunique}
\textup{(i)} \emph{(P2$^{\mathrm{loc}}$)}: each $\Phi_X$ is invariant under multiplication by a center element of the bonds of $X$ crossing a lattice hyperplane in the positive direction. It holds whenever each $\Phi_X$ is invariant under gauge transformations at the vertices of its bonds and $R_0$ is smaller than the torus sides: restricted to such an $X$, the rotation is the center-valued gauge transformation equal to $z$ on one side of the hyperplane. If the block Hamiltonian $H_\Phi$ is gauge invariant, as it is for a gauge-covariant blocking map, termwise invariance can always be arranged: replace each $\Phi_X$ by its Haar average over the gauge transformations at the vertices of its bonds. For a finite region $D$, write $H_D$ for the sum of the terms meeting $D$. The averaged $\bar H_D=\int H_D(g\,\cdot)\,dg$ differs from $H_D$ by a function of the exterior configuration alone, because $H_\Phi$ is gauge invariant. So every conditional law, and hence the specification, is unchanged. The range does not grow, $\|\bar\Phi\|\le\|\Phi\|$, and averaging is a norm contraction, so $\mathscr K$ stays compact. The rotation of the bonds of $X$ crossing a hyperplane is the center-valued gauge transformation equal to $z$ on one side, because $X$ does not wrap the torus, so $\bar\Phi_X$ is invariant under it by right invariance of Haar measure. So \textup{(P2$^{\mathrm{loc}}$)} holds for gauge-covariant blockings and is not an additional hypothesis.

\textup{(ii)} \emph{Common thickness: done} (Theorem~\ref{thm:slabunique}).

\textup{(iii)} \emph{From block loops to the flux sector: see \S\ref{sec:bridge}.} Equation~\eqref{eq:blockH2} controls block-measurable charged loops. Theorem~\ref{w:thm:fluxloop} needs every charged $\psi$ of one time slice of the original lattice. In the fine theory, which is reflection positive, a block observable $F$ supported in a time strip defines a vector $[F]$ in the charge-$e$ sector, and \eqref{eq:blockH2} places the spectral measure of $[F]$ in $[\sigma_{\mathrm{blk}}L_3-c,\infty)$, provided the blocking is reflection covariant: a spectral measure obeying $\int e^{-tx}d\nu_F\le C_Fe^{-\kappa t}$ for all $t$ has no mass below $\kappa$. Hence:
\begin{gather*}
\textup{(Cyc)}\quad\text{the block charged vectors $[F]$ are dense in $P_e\mathscr H_s$}\\
\Longrightarrow\quad E_e-E_0\ge\sigma_{\mathrm{blk}}L_3-c\quad\Longrightarrow\quad{\rhoT}\ge\sigma_{\mathrm{blk}}-c/L_3 .
\end{gather*}
It is enough that the lowest state of each sector $e\ne0$ has nonzero overlap with some $[F]$. The route through fine observables does not supply (Cyc). Step~2 of Theorem~\ref{w:thm:hybrid} splits a fine correlation into a block term, covered by \eqref{eq:blockH2}, and a fibre term $\mathbb E[\Cov(\bar\psi(0),\psi(t)\mid V)]$. The fibre term is bounded by \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}(ii) at rate $\kappa_{\mathrm f}$, independent of $L_3$. So the missing input is one of: (Cyc); a charged-fibre estimate at rate proportional to $L_3$; or an expression of $Z_e/Z^0$, which is invariant under blocking (Theorem~\ref{thm:fluxmeasure}(ii)), as a block expectation to which Proposition~\ref{prop:blockarea} applies.

With \textup{(P2$^{\mathrm{loc}}$)} and one of these, the vortex route's area-law target ${\rhoT}>0$ follows from the route-\textup{(P)} inputs. No hypothesis on pinned twists, \textup{\hlink{cond:M}{(M)}} or \textup{(FL$^*$)} is used. The restriction $L_1,L_2\ge(2N_0+2R_0+2)a_*$ excludes small transverse tori, where center symmetry in a compact direction may break and \textup{(P)} need not hold.
\end{remark}

\subsection{From the block area law to the flux sector}\label{sec:bridge}
This subsection treats item (iii) of Remark~\ref{rem:slabunique}. Lemma~\ref{lem:bridgeexact} collects the exact identities. Proposition~\ref{prop:blocksector} proves that the block specification has an area law for its own flux sectors. Theorem~\ref{thm:nogo} shows that the block data cannot determine the physical sector law. Theorem~\ref{thm:bridge} derives ${\rhoT}>0$ from the one fibre property that Theorem~\ref{thm:nogo} shows to be unavoidable.

\paragraph{Setting.} The blocking map $q$ from the fine torus to the block torus at $a_*$ is gauge covariant and center covariant: for a lattice hyperplane between block layers in direction $3$, multiplying the fine bonds crossing it by $z$ multiplies the block bonds crossing it by $z$. Hence the twisted fine torus is mapped to the twisted block torus. By Remark~\ref{rem:slabunique}(i), $\Phi$ is termwise gauge invariant and satisfies \textup{(P2$^{\mathrm{loc}}$)}. Fine twist ratios are $z(k)=Z(k)/Z(0)$, $k\in\mathbb Z_N$, for the twist in the $(0,3)$ plaquettes (Theorem~\ref{thm:fluxmeasure}). All block lengths are in units of $a_*$, and $L_0=nR_0$.

\emph{Block transfer operator.} In block temporal gauge, with every temporal bond set to $\mathbf 1$ except one layer, a gauge-invariant expectation on the block torus is an integral over the spatial bonds. Let $\Sigma$ be the spatial bonds with base times in $[0,R_0)$, a \emph{thick slice}. Since $\operatorname{diam}X\le R_0$, every term of $\Phi$ meets at most two consecutive thick slices. Write $H_\Phi=\sum_j\big(h(\sigma_j)+w(\sigma_j,\sigma_{j+1})\big)$ and $K(\sigma,\sigma')=e^{-h(\sigma)-w(\sigma,\sigma')}$, a strictly positive continuous kernel on $\Sigma\times\Sigma$. The remaining temporal layer acts as the average $\Pi$ over time-independent gauge transformations of the slice, and $K$ commutes with $\Pi$ by termwise gauge invariance. Write $A=K\Pi$ on $\mathscr K_\Sigma=\Pi L^2(\Sigma)$. Let $\Omega_{\mathrm b}$ multiply by $z$ the bonds of $\Sigma$ crossing $x_3=c_1$. It commutes with $A$ by \textup{(P2$^{\mathrm{loc}}$)}, and on $\mathscr K_\Sigma$ it does not depend on $c_1$, because two such rotations differ by a time-independent gauge transformation. Let $P^{\mathrm b}_e$ be its spectral projections. The block twist ratio, the twist ratio of the specification $\Phi$ itself, is
\[
z_{\mathrm{blk}}(k)=\frac{\Tr(\Omega_{\mathrm b}^kA^n)}{\Tr(A^n)}=\sum_e\omega^{ek}\,\nu_{\mathrm{blk}}(e),\qquad\nu_{\mathrm{blk}}(e)=\frac{\Tr(P^{\mathrm b}_eA^n)}{\Tr(A^n)} .
\]
\emph{Fibre twist remainder.} Let $\Delta_k=H^{(k)}_\Phi-H_\Phi$ be the change of the block Hamiltonian under the block twist; it is supported within $R_0$ of the twist plane. Put $\Xi_k=Y_{k_c}-\Delta_k$, where $Y_{k_c}=-\log\mathbb E[e^{-Y}\mid\mathcal G_{k_c}]$ (Theorem~\ref{thm:exact}).

\begin{lemma}[Exact identities]\label{lem:bridgeexact}
\textup{(i)} $z(k)=\mathbb E_\Phi[e^{-Y_{k_c}}]=\mathbb E_\Phi[e^{-\Delta_k-\Xi_k}]$ and $z_{\mathrm{blk}}(k)=\mathbb E_\Phi[e^{-\Delta_k}]$. Hence $z\equiv z_{\mathrm{blk}}$ whenever $\Xi_k\equiv0$.

\textup{(ii)} $Z_e/Z^0=\mathbb E_\Phi[\varrho_e]$ with $\varrho_e=N^{-1}\sum_k\omega^{-ek}e^{-Y_{k_c}}$. Each $e^{-Y_{k_c}}$, and therefore $\varrho_e$, is invariant under $\Omega_{\mathrm b}$ applied at all times.

\textup{(iii)} If $\psi$ is a fine observable with $\psi\circ\Omega=z^e\psi$, then $\mathbb E[\psi\mid\mathcal G_{k_c}]\circ\Omega_{\mathrm b}=z^e\,\mathbb E[\psi\mid\mathcal G_{k_c}]$.
\end{lemma}
\begin{proof}
(i) The first equality is Theorem~\ref{thm:exact}(i) at depth $k_c$, and the second is the definition of $\Xi_k$. The block identity is the ratio of the twisted to the untwisted block partition function, written as an expectation. (ii) Fourier inversion of (i) over $\mathbb Z_N$, as in Theorem~\ref{thm:fluxmeasure}. The twisted and untwisted fine measures are both invariant under the center rotation of the bonds crossing a hyperplane at all times, because each plaquette, the twisted ones included, contains such bonds in pairs. By center covariance of $q$, the block marginals and their density $e^{-Y_{k_c}}/z$ are invariant. (iii) $\mu$ is $\Omega$-invariant and $q\circ\Omega=\Omega_{\mathrm b}\circ q$.
\end{proof}
By Lemma~\ref{lem:bridgeexact}(ii), the sector ratio is exactly a block expectation, but of a function that is neutral under the center rotation. Proposition~\ref{prop:blockarea} gains its factor in each slab only from a charged slab factor, so it does not apply to $\varrho_e$. Applying it to $\varrho_e$ would replace the physical sector ratio by a different observable. The usable link is instead (i): it splits the physical twist ratio into the twist ratio of the block specification and the fibre remainder $\Xi_k$.

\begin{proposition}[The block specification has an area law for its flux sectors]\label{prop:blocksector}
Assume the setting of \S\ref{sec:slabunique} and $L_1,L_2\ge2N_0+2R_0+2$. Let $r$ be the spectral radius of $A$ and $r_e$ that of $A$ on $P^{\mathrm b}_e\mathscr K_\Sigma$. For $e\ne0$,
\[
r_e\le r\,e^{-\kappa R_0},\qquad\kappa=\frac{K_3\log2}{2(2N_0+R_0+1)},
\]
and there are $n_0$ and $C_{\mathrm{blk}}=8(N-1)\|A\|_{\mathrm{HS}}^2/r^2$, both independent of $L_0$, such that for $n\ge n_0$
\[
\nu_{\mathrm{blk}}(e)\le\tfrac{2\|A\|_{\mathrm{HS}}^2}{r^2}\,e^{-\kappa R_0(n-2)}\quad(e\ne0),\qquad|1-z_{\mathrm{blk}}(k)|\le C_{\mathrm{blk}}\,e^{-\kappa(L_0-2R_0)} .
\]
\end{proposition}
\begin{proof}
\emph{Perron--Frobenius.} $A$ has the strictly positive continuous kernel $\int K(\sigma,g\sigma')\,dg$ on the compact space $\Sigma$. By Jentzsch's theorem, $r$ is a simple eigenvalue with continuous eigenvectors $\varphi_0,\psi_0>0$ of $A$ and $A^{\mathsf T}$, and the rest of the spectrum lies in a disc of radius $r_2<r$. $A$ is Hilbert--Schmidt, so $A^n$ is trace class for $n\ge2$.

\emph{Correlations.} For $\Pi$-invariant bounded $F,G$ on $\Sigma$, the torus correlation is $\mathbb E[F(0)G(m)]=\Tr(M_FA^mM_GA^{n-m})/\Tr A^n$. As $n\to\infty$ this tends to $\langle\psi_0,M_FA^mM_G\varphi_0\rangle/(r^m\langle\psi_0,\varphi_0\rangle)$, in the bilinear pairing.

\emph{Area law on a dense set.} A gauge transform of a slab product is a slab product with the same per-slab charges, norms and supports. Proposition~\ref{prop:blockarea} therefore applies, with uniform constants, to the averages $\Pi s$ of slab products in the window $[0,R_0)$, written in temporal gauge as functions of the spatial bonds transported along the temporal bonds of their own slab. With $t=mR_0$ and $L_0\ge3t$, it gives $|\langle\psi_0F,A^mG\varphi_0\rangle|\le C_{F,G}\,r^me^{-\kappa R_0m}$ for $F$ in $\mathcal D=\{\Pi s\}$ and $G$ in $\mathcal D_e=\{\Pi s: s\text{ of charge $e$ at every }k\}$. $\mathcal D$ is dense in $\mathscr K_\Sigma$. To see that $\mathcal D_e$ is dense in $P^{\mathrm b}_e\mathscr K_\Sigma$, take $g$ in that space. Then $g$ has charge $e$ at every $c_k$, because on $\mathscr K_\Sigma$ the rotations at $c_k$ and $c_1$ coincide. Approximate $g$ in $L^2$ by finite sums of slab products, which are dense by Stone--Weierstrass. Apply the per-slab charge projections, which fix $g$ and act factorwise, and then $\Pi$. Multiplication by $\varphi_0$ and by $\psi_0$ is bounded and boundedly invertible, so $\psi_0\mathcal D$ and $\varphi_0\mathcal D_e$ are dense.

\emph{Spectral radius.} Suppose $r_e>re^{-\kappa R_0}$. Let $P$ be the Riesz projection of $A|_{P_e^{\mathrm b}}$ for its finitely many eigenvalues of modulus $r_e$; then $P\ne0$ and $P$ has finite rank. For $u,v$ in the dense sets, $\langle u,A^mv\rangle=\langle u,A^mPv\rangle+O((r_e-\delta)^m)$. The first term is $r_e^m\sum_jp_j(m)e^{im\theta_j}$ with polynomials $p_j$ and distinct $\theta_j$, and it vanishes identically only if $\langle u,Pv\rangle=0$. Choose $u,v$ with $\langle u,Pv\rangle\ne0$. A nonzero exponential polynomial with unimodular frequencies is not $o(\rho^m)$ for any $\rho<r_e$, which contradicts the bound $C\,r^me^{-\kappa R_0m}$.

\emph{Traces.} By Lidskii's and Weyl's inequalities, $|\Tr(P^{\mathrm b}_eA^n)|\le r_e^{n-2}\|A\|_{\mathrm{HS}}^2$, and $\Tr A^n\ge r^n-r_2^{n-2}\|A\|_{\mathrm{HS}}^2\ge\frac12r^n$ for $n\ge n_0$. Finally $|1-z_{\mathrm{blk}}(k)|\le\sum_{e\ne0}|1-\omega^{ek}|\,|\nu_{\mathrm{blk}}(e)|$.
\end{proof}
Proposition~\ref{prop:blocksector} needs no reflection positivity of the block theory: the Perron--Frobenius structure of a finite-range Gibbs kernel replaces it. Inside the block theory, (Cyc) is automatic, because every gauge-invariant charged function of a block slice is a block observable.

\begin{theorem}[No-go: block data do not determine the flux sector]\label{thm:nogo}
For every fine theory and blocking map satisfying the hypotheses of \S\S\ref{sec:slabunique}--\ref{sec:bridge}, there is another with the same block law, the same block specification $\Phi$, the same local gauge-invariant observables and their correlations, and hence the same conclusions of Lemmas~\ref{lem:SMK}--\ref{lem:iterate}, Theorem~\ref{thm:slabunique} and Propositions~\ref{prop:blockarea}--\ref{prop:blocksector}, which is reflection positive and satisfies Theorem~\ref{thm:exact}, and in which $E_e=E_0$ for every $e$, so that ${\rhoT}=0$ at every spacing and on every torus. In it, $\Xi_k\equiv+\infty$ for $k\ne0$, and the lowest state of each sector $e\ne0$ is orthogonal to every vector of block charge $e$.
\end{theorem}
\begin{proof}
Adjoin an independent flat $\mathbb Z_N$ gauge field $\sigma$ with weight $\prod_p\mathbf 1\{\sigma_p=1\}$. The center rotation and the twist act on $(U,\sigma)$ diagonally; the twisted $\sigma$-weight on a seam plaquette is $\mathbf 1\{z^k\sigma_p=1\}$. Keep $q(U,\sigma)=q(U)$, which remains gauge and center covariant.

\emph{Unchanged data.} $\sigma$ is independent of $U$ and invisible to $q$, so the block law and $\Phi$ are unchanged. A local gauge-invariant observable depends on $\sigma$ only through contractible $\sigma$-holonomies, which equal $1$, so the local algebra and its correlations are unchanged. The weight $\mathbf 1\{\sigma_p=1\}=N^{-1}\sum_\chi\chi(\sigma_p)$ is a positive combination of characters, so the product theory is reflection positive.

\emph{Collapse of the sector law.} For fixed $(x_1,x_2)$, every bond of the $(0,3)$ two-torus appears in two of its plaquettes with opposite orientations, so $\prod_p\sigma_p=1$ over it. The twisted constraint requires $z^{-k}$ on its one seam plaquette and $1$ elsewhere. So for $k\ne0$ the twisted $\sigma$-integral vanishes, $Z(k)=Z_U(k)\cdot0$, and $z(k)=0$. Then $\nu(e)=N^{-3}$ for every $e\in\Z_N^3$, $1-z_T=1$, and Theorem~\ref{w:thm:rho2} gives $\min_{e\ne0}(E_e-E_0)=0$. Also $r_k=\mathbb E[e^{-Y}\mid\mathcal G_{k_c}]=0$, so $\Xi_k=+\infty$, while $z_{\mathrm{blk}}=z_U$.

\emph{Orthogonality.} The state space is $\mathscr H_U\otimes\mathscr H_\sigma$, where $\mathscr H_\sigma$ is spanned by the flat classes, labelled by their holonomies, with trivial dynamics. $\Omega$ acts as $\Omega_U\otimes\Omega_\sigma$. Let $\chi_q$ be the charge-$q$ eigenvectors of $\Omega_\sigma$, the Fourier modes in the direction-$3$ holonomy. The lowest state of total charge $e$ is $\varphi_0^U\otimes\chi_e$, at energy $E_0$. A vector of block charge $e$ in the total charge-$e$ sector is $(f\varphi_0^U)\otimes\chi_0$ with $\Omega_U$-charge $e$, which is orthogonal to $\chi_e$.
\end{proof}
Theorem~\ref{thm:nogo} is the precise obstruction. Every estimate proved so far concerns the block law, and the block law determines $z_{\mathrm{blk}}$, not $z$. The two are linked only through the fibre remainder $\Xi_k$, which the block data do not constrain. The obstruction is structural. Including $\sigma$ in the blocking would put the flat $\mathbb Z_N$ field into the block law, and its slab measures break center symmetry, contradicting Theorem~\ref{thm:slabunique}; so route-\textup{(P)} inputs and hidden flux cannot both be removed by choosing the map differently. The same counterexample shows that nonzero overlap of block charged vectors with the lowest sector state is not automatic. It must come from a property of the fine theory.

\paragraph{No bridge from the periodic $U$-law.} Theorem~\ref{thm:nogo} has a consequence for every quantity computed from the $U$-field alone. Throughout, $T$ ranges over the class of theories of Theorem~\ref{thm:nogo}, $T'$ denotes the theory it assigns to $T$, and $\mu^L_T$ is the law of the $U$-field of $T$ under periodic boundary conditions on the torus of side $L$.

\begin{definition}[$U$-determined quantities]\label{def:Udet}
A map $\Psi$ from the class to $[-\infty,\infty]$ is \emph{$U$-determined} if $\Psi(T)=\Psi(\tilde T)$ whenever $\mu^L_T=\mu^L_{\tilde T}$ for every $L$.
\end{definition}

\begin{lemma}[Gauge-invariant, gauge-fixed and Ward quantities are $U$-determined]\label{lem:Udet}
The following are $U$-determined, and so is every function of countably many of them.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\E_T[F(U)]$ for a measurable $F$, gauge invariant or not, whenever the integral is defined.
\item $\E_T[G(U^{s(U)})]$ for measurable $G$, where $s$ is a measurable selector of lattice Landau gauge: $s(U)$ maximizes $\Phi_U(g)=\sum_{e=(x,y)}\operatorname{Re}\Tr(g_xU_eg_y^{-1})$ over $g\in G^{\Lambda}$. In particular the expectations of the ordered eigenvalues of the lattice Faddeev--Popov matrix $M(U)$, among them $\lambda_{\min}$ and $\lambda_2$, of $\det M(U)$, of the indicator of the Gribov region $\{\lambda_{\min}\ge0\}$, and, on the measurable set where they are defined, of the slopes and second-order coefficients of $\lambda_{\min}$ at simple horizon points.
\item The same with $s(U)$ replaced by a random choice among the maximizers, made independently of every other field.
\item Any quantity obtained from Ward or Slavnov--Taylor identities, which are equalities among expectations of the types (i)--(iii) once the ghosts are integrated out into $\det M(U)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $\E_T[F(U)]=\int F\,d\mu^L_T$. (ii) The map $(U,g)\mapsto\Phi_U(g)$ is continuous and $G^\Lambda$ is compact, so the set of maximizers is nonempty and compact for each $U$, and the maximizer correspondence is upper hemicontinuous with compact values. The measurable maximum theorem \cite[Theorem~18.19]{AB06} gives a measurable selector $s$, which uses $U$ alone. At a maximizer, the lattice Faddeev--Popov matrix $M(U)$ is the Hessian of $-\Phi_{U^{s(U)}}$ at the identity on the complement of constant gauge transformations: a real symmetric matrix whose entries are polynomials in the entries of $U^{s(U)}$. Its ordered eigenvalues are $1$-Lipschitz in the matrix by Weyl's inequality, its determinant is a polynomial, and $\{\lambda_{\min}\ge0\}$ is closed. All these are therefore measurable functions of $U$, and their expectations are integrals against $\mu^L_T$. The slopes and second-order coefficients are given by first- and second-order perturbation formulas in the entries of $M$ and its simple zero mode, measurable on the set where the zero is simple. (iii) The choice is made with a fixed auxiliary law independent of all fields, so the joint law of $U$ and the choice is $\mu^L_T$ times that law. (iv) Integrating out the ghosts replaces them by $\det M(U)$, so every term of such an identity is of type (i)--(iii).
\end{proof}

\begin{lemma}[$T$ and $T'$ have the same periodic $U$-law]\label{lem:sameUlaw}
For every $L$, $\mu^L_{T'}=\mu^L_T$.
\end{lemma}
\begin{proof}
Under periodic boundary conditions the measure of $T'$ is the measure of $T$ times the weight $\prod_p\mathbf 1\{\sigma_p=1\}$ on an independent centre field $\sigma$ (proof of Theorem~\ref{thm:nogo}). This weight does not involve $U$ and has positive total mass, since $\sigma\equiv1$ satisfies it. Integrating $\sigma$ out leaves the measure of $T$ up to a positive constant, which normalization removes.
\end{proof}

\begin{lemma}[The flux tension of $T'$ vanishes]\label{lem:twinrho}
${\rhoT}(T')=0$ at every spacing and on every torus, while the twisted partition functions of $T'$ vanish: $Z_{T'}(k)=Z_U(k)\cdot0$ for $k\ne0$.
\end{lemma}
\begin{proof}
This is Theorem~\ref{thm:nogo}. In its proof the twisted $\sigma$-integral vanishes for $k\ne0$, so $z(k)=0$ and $\nu(e)$ is uniform. Then $1-z_T=1$, and Theorem~\ref{w:thm:rho2} gives $\min_{e\ne0}(E_e-E_0)=0$.
\end{proof}

\begin{theorem}[No $U$-determined lower bound on the flux tension]\label{prop:nofpbridge}
Let $\Psi$ be $U$-determined. If ${\rhoT}(T)\ge\Psi(T)$ for every $T$ in the class, then $\Psi(T)\le0$ for every $T$ in the class. In particular no $U$-determined $\Psi$ yields ${\rhoT}\ge\rho_*>0$ on the class.
\end{theorem}
\begin{proof}
Suppose $\Psi(T)>0$ for some $T$. By Lemma~\ref{lem:sameUlaw}, $\mu^L_{T'}=\mu^L_T$ for every $L$, so $\Psi(T')=\Psi(T)>0$ by Definition~\ref{def:Udet}. The hypothesis applied to $T'$ gives ${\rhoT}(T')\ge\Psi(T')>0$, which contradicts Lemma~\ref{lem:twinrho}.
\end{proof}
\noindent Applied to the density chain this gives Corollary~\ref{sh:cor:nobridge}: no inequality ${\rhoT}\ge c\,\rho_2^{\mathrm{dens}}$ holds on the class. Corollary~\ref{sh:cor:quasilocal} and Remark~\ref{sh:rem:images}(ii) record the same fact for every quasi-local property.

\begin{corollary}[Gauge-fixed data]\label{cor:nofpdata}
No bound of the form ${\rhoT}\ge\Psi>0$, valid on the class, can have for $\Psi$ a function of the quantities of Lemma~\ref{lem:Udet}: the Faddeev--Popov floor $\lambda_2$ or $L^2\lambda_2$, the Gribov-region probability, horizon slopes or second-order coefficients, $\det M$, gauge-invariant expectations, or consequences of Ward and Slavnov--Taylor identities.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:Udet} each such $\Psi$ is $U$-determined; apply Theorem~\ref{prop:nofpbridge}.
\end{proof}

\begin{corollary}[What a proof of $(\mathfrak T)$ must use]\label{cor:mustuse}
Let $T_W$ be the Wilson theory and $T_W'$ the theory of Theorem~\ref{thm:nogo} for it. No set of hypotheses satisfied by both $T_W$ and $T_W'$ implies ${\rhoT}(T_W)\ge\rho_*>0$. The two theories have the same periodic $U$-law, block law, block specification and local gauge-invariant correlations, and differ in their twisted partition functions, $Z_W(k)=Z_U(k)>0$ against $0$, and in the extra $\sigma$-sector of $T_W'$.
\end{corollary}
\begin{proof}
If such hypotheses implied ${\rhoT}(T_W)\ge\rho_*>0$, they would imply the same for $T_W'$, contradicting Lemma~\ref{lem:twinrho}. The list of shared data is Theorem~\ref{thm:nogo} and Lemma~\ref{lem:sameUlaw}; the differences are Lemma~\ref{lem:twinrho} and the construction of $T_W'$.
\end{proof}

\begin{remark}
Corollary~\ref{cor:mustuse} constrains which hypotheses a proof can use. Since $T_W$ has no $\sigma$-sector, the property separating it from $T_W'$ that is available about $T_W$ is in the twisted sector: its twisted weight is generated by $U$ alone, $Z_W(k)=\int e^{-S_k(U)}\,dU$. In this sense a lower bound on ${\rhoT}$ for the Wilson theory must come from its twisted partition functions. This reading is drawn from the counterexample; it is not a separate theorem on how such a proof is built.
\end{remark}

\begin{remark}[The Faddeev--Popov operator]\label{rem:fpoperator}
(i) \emph{Ordering.} $\partial_\mu D^A_\mu\varphi-D^A_\mu\partial_\mu\varphi=[\partial_\mu A_\mu,\varphi]$, so $-\partial\cdot D_A=-D_A\cdot\partial$ exactly on the Landau slice $\partial\cdot A=0$. With anti-Hermitian $A$, $(-\partial_\mu D^A_\mu)^*=-D^A_\mu\partial_\mu$, so $M_A$ is symmetric exactly on that slice; the Gribov region, its horizon $\partial F_L=\{\lambda_{\min}(M_A)=0\}$ and the spectral statements about them live there. (ii) \emph{Gauge.} $M_A$ is not gauge covariant. With $A^g_\mu=gA_\mu g^{-1}-(\partial_\mu g)g^{-1}$, $D^{A^g}_\mu(g\omega g^{-1})=g(D^A_\mu\omega)g^{-1}$, and the product rule gives the exact defect $M_{A^g}(g\omega g^{-1})=g(M_A\omega)g^{-1}-\big[(\partial_\mu g)g^{-1},\,g(D^A_\mu\omega)g^{-1}\big]$, which vanishes for constant $g$. The covariant operator $-D_A\cdot D_A$ has a gauge-invariant spectrum and no horizon. (iii) \emph{The constant-Cartan stratum} ($SU(2)$, $A=s\,\mathbf e_1T_3$ constant, $k=2\pi/L$). The nonconstant spectrum is $|\kappa|^2$ on Cartan modes and $|\kappa|^2\pm\kappa\cdot a$ on charged modes, $\kappa\in k\Z^4\setminus\{0\}$. At distance $t=k-s$ from the horizon $\lambda_{\min}=kt$ exactly. On the horizon there are two nonconstant zero modes and the next eigenvalue is $k^2$, so $L^2\lambda_2(M_A)=4\pi^2$ there. Along $A(t)=A_0+tB$, $M'\varphi=-[B_\mu,\partial_\mu\varphi]$; on this stratum $M'\psi_0=k\psi_0$, so the slope, the gap and the constant of the linear window are $c_0=K=k$ and $g_0=k^2$, and the window has width $t_0=c_0g_0/2K^2=\pi/L$. Every scale vanishes as $L\to\infty$. These values were checked numerically for $L=4,10,40$. (iv) By Corollary~\ref{cor:nofpdata}, none of these quantities bounds ${\rhoT}$ from below on the class of Theorem~\ref{thm:nogo}.
\end{remark}

\paragraph{Faddeev--Popov geometry at fixed volume.} The next two results concern the Landau slice $\partial\cdot A=0$ on $\mathbb T^4_L$ at fixed $L$. They use the linear law for the lowest Faddeev--Popov eigenvalue at a simple horizon point, $\frac{c_0}2t\le\lambda_{\min}(t)\le Kt$ for $0\le t\le t_0=c_0g_0/(2K^2)$, where $g_0$ is the gap above the zero eigenvalue, $c_0$ the slope along the path and $K=\|M'\psi_0\|$; this is proved in the author's companion work on the Faddeev--Popov spectral floor and is cited, not reproved, here. Distances are taken in one Hilbert norm $\|\cdot\|$ on the slice, fixed in advance; the same norm defines nearest points, normals and the Lipschitz constant.

\begin{proposition}[Horizon distance equivalence at fixed $L$]\label{prop:distequiv}\emph{(proved, given the cited linear law)}
Let $\Gamma\subset\partial F_L$ be a patch of simple horizon points on which $\partial F_L$ is $C^2$, and suppose $c_0\ge c>0$, $g_0\ge g>0$ and $K\le\bar K$ on $\Gamma$, with $c_0$ the slope along the unit normal. Suppose $\lambda_{\min}$ is Lipschitz on the slice with constant $\mathrm{Lip}_L$. If $\operatorname{dist}(A,\partial F_L)\le cg/(2\bar K^2)$ and the nearest horizon point of $A$ lies in $\Gamma$, then
\[
\tfrac c2\,\operatorname{dist}(A,\partial F_L)\ \le\ \lambda_{\min}(A)\ \le\ \mathrm{Lip}_L\,\operatorname{dist}(A,\partial F_L).
\]
\end{proposition}
\begin{proof}
Upper bound: if $A_*$ is a nearest horizon point, $\lambda_{\min}(A)=|\lambda_{\min}(A)-\lambda_{\min}(A_*)|\le\mathrm{Lip}_L\|A-A_*\|$. Lower bound: since $\partial F_L$ is $C^2$ near $\Gamma$, small distances are attained and $A=A_*+d\,\nu$ with $d=\operatorname{dist}(A,\partial F_L)$ and $\nu$ the unit normal at $A_*$. Along this path $t=d$, and $d\le cg/(2\bar K^2)\le c_0g_0/(2K^2)$, so the linear law gives $\lambda_{\min}(A)\ge\frac{c_0}2d\ge\frac c2d$.
\end{proof}

\begin{remark}[Scope and norm]\label{rem:distequiv}
On the lattice, $\lambda_{\min}$ is Lipschitz by Weyl's inequality and the slice is finite-dimensional; in the continuum, local Lipschitz continuity in $L^4$ follows from the form bound for $M_A$, with a constant depending on the low modes. The constants depend on the norm. On the constant-Cartan stratum ($SU(2)$, Remark~\ref{rem:fpoperator}(iii)), a constant field of amplitude $s$ has $L^4$ norm $|s|L$, so in the $L^4$ norm $\lambda_{\min}=(2\pi/L^2)\operatorname{dist}$ exactly along the normal, on the window $\operatorname{dist}\le\pi$: the window is independent of $L$, the slope vanishes as $L\to\infty$. By Corollary~\ref{cor:nofpdata}, no statement of this kind bounds ${\rhoT}$ from below.
\end{remark}

\begin{proposition}[Negative moments of the normalized floor]\label{prop:negmoments}\emph{(proved; conditional on (PM$'$))}
Let $\mathbb P_{a,L}$ be the Wilson measure transported to Landau gauge by the measurable selection of Lemma~\ref{lem:Udet}, distances be taken in $L^4$, and $\Lambda_L=L^2\lambda_{\min}$. Suppose that, uniformly in $0<a<a_0$ and $L\ge L_0$,
\[
\begin{aligned}
&\textup{(PM$'$)}\qquad \mathbb P_{a,L}\big(\operatorname{dist}(A,\partial F_L)\le\varepsilon\big)\le C\varepsilon^\alpha\quad(0<\varepsilon\le\varepsilon_1),\\
&\phantom{\textup{(PM$'$)}}\qquad \Lambda_L(A)\ge c\,\min\big(\operatorname{dist}(A,\partial F_L),\varepsilon_1\big)\ \text{for all }A,
\end{aligned}
\]
with $\Lambda_L>0$ almost surely. Then for $0<s<\alpha$,
\[
\sup_{a<a_0,\ L\ge L_0}\E_{a,L}\big[\Lambda_L^{-s}\big]\ \le\ (c\varepsilon_1)^{-s}+\frac{C\,c^{-\alpha}s}{\alpha-s}\,(c\varepsilon_1)^{\alpha-s}.
\]
\end{proposition}
\begin{proof}
For $0<t\le c\varepsilon_1$, $\{\Lambda_L\le t\}\subseteq\{\operatorname{dist}\le t/c\}$, so $\mathbb P(\Lambda_L\le t)\le C(t/c)^\alpha$. Write $\E[\Lambda_L^{-s}]=\int_0^\infty su^{s-1}\mathbb P(\Lambda_L<u^{-1})\,du$ and split at $u_*=(c\varepsilon_1)^{-1}$. The part $u\le u_*$ is at most $u_*^s$. For $u>u_*$, $u^{-1}<c\varepsilon_1$, so the integrand is at most $sC c^{-\alpha}u^{s-1-\alpha}$, whose integral over $(u_*,\infty)$ is $Cc^{-\alpha}s\,u_*^{s-\alpha}/(\alpha-s)$ since $s<\alpha$.
\end{proof}

\begin{remark}[Why the normalization, and what remains]\label{rem:negmoments}
(i) Without the factor $L^2$ the statement is vacuous for large $L$: the floor satisfies $\lambda_{\min}\le\lambda_2(M_A)\le(2\pi/L)^2$ for every background, so $\E[\lambda_{\min}^{-s}]\ge(L/2\pi)^{2s}\to\infty$, and a bound $\lambda_{\min}\ge c\operatorname{dist}$ with $c$ uniform in $L$ would force $\mathbb P(\operatorname{dist}\le\varepsilon)=1$ for large $L$. On the Cartan stratum $\Lambda_L=2\pi\operatorname{dist}_{L^4}$, so $c=2\pi$ is uniform there. (ii) Whether (PM$'$) holds is open. The expectation that in large volume the gauge-fixed measure concentrates near the Gribov horizon is the risk; (PM$'$) is testable on the lattice by Landau gauge fixing and a Lanczos computation of $\lambda_{\min}$ at several $(a,L)$. (iii) $\E[\Lambda_L^{-s}]$ is $U$-determined, so by Corollary~\ref{cor:nofpdata} it does not bound ${\rhoT}$. Theorem~\ref{prop:nofpbridge} concerns ${\rhoT}$ only: it does not exclude $U$-determined inputs to $\hyperref[core:G]{(\mathfrak G)}$, but no bridge from (PM$'$) or from the Faddeev--Popov spectrum to Hypotheses~\ref{ct:hyp:V2} or~\ref{ct:hyp:V3} is established.
\end{remark}

\begin{theorem}[Bridge to the flux tension]\label{thm:bridge}
Assume the setting of \S\ref{sec:slabunique}, route \textup{(P)} (so that Proposition~\ref{prop:fluxgap} gives $E_e-E_0\ge m_\ast:=m_{\mathrm{SM}}/a_\diamond$), $L_1,L_2\ge(2N_0+2R_0+2)a_*$, and
\[
\textup{(TW$_q$)}\qquad|z(1)-z_{\mathrm{blk}}(1)|\le C_{\mathrm f}\,e^{-\sigma_{\mathrm f}L_0L_3}\qquad\text{for all }L_0,
\]
with $\sigma_{\mathrm f}\in(0,\infty]$ independent of $a$ and of the torus, and $C_{\mathrm f}=C_{\mathrm f}(L_0)$ subexponential: $L_0^{-1}\log C_{\mathrm f}(L_0)\to0$ at fixed $a,L_1,L_2,L_3$. Then for every $e\ne0$, with $\sigma_{\mathrm{blk}}$ and $c=\log2/(2(2N_0+R_0+1)a_*)$ as in \eqref{eq:blockH2},
\[
E_e-E_0\ \ge\ \max\Big\{\min\big(\sigma_{\mathrm{blk}}L_3-c,\ \sigma_{\mathrm f}L_3\big),\ m_*\Big\},\qquad
{\rhoT}\ \ge\ \min\Big(\frac{\sigma_{\mathrm{blk}}\,m_*}{m_*+c},\ \sigma_{\mathrm f}\Big)>0,
\]
uniformly in $a$, in $L_3$, and in $L_1,L_2\ge(2N_0+2R_0+2)a_*$.
\end{theorem}
\begin{proof}
$z(1)$ is real. By Proposition~\ref{prop:blocksector} and \textup{(TW$_q$)}, $1-z(1)\le C_{\mathrm{blk}}e^{-(\kappa/a_*)(L_0-2R_0a_*)}+C_{\mathrm f}e^{-\sigma_{\mathrm f}L_0L_3}$ in physical units. The proof of Lemma~\ref{w:lem:eflux} gives $e^{-L_0(E_e-E_0)}\le C'(1-z(1))$, with $C'=\Tr T^2/(c_N\|T\|^2)$ independent of $L_0$. Take $-L_0^{-1}\log$ and let $L_0\to\infty$; the prefactors $C',C_{\mathrm{blk}}$ and $C_{\mathrm f}(L_0)$ drop out, being independent of $L_0$ or subexponential in it. This gives $E_e-E_0\ge\min(\kappa/a_*,\sigma_{\mathrm f}L_3)$, and use $\kappa/a_*\ge\sigma_{\mathrm{blk}}L_3-c$, the computation before \eqref{eq:blockH2}. That comparison holds for every $L_3$, because $\kappa=K_3\log2/(2(2N_0+R_0+1))$ with $K_3=\lfloor L_3/(2N_0+R_0+2)\rfloor$ the number of slabs, which grows linearly in $L_3$, and $\lfloor x\rfloor\ge x-1$. It would fail for large $L_3$ only if $K_3$ were held fixed. For the tension, $\max(\sigma_{\mathrm{blk}}-c/L_3,\,m_*/L_3)\ge\sigma_{\mathrm{blk}}m_*/(m_*+c)$: if $L_3\ge(m_*+c)/\sigma_{\mathrm{blk}}$ the first term is at least this, and otherwise the second is.
\end{proof}

\begin{remark}[Audit of Theorem~\ref{thm:bridge}]\label{rem:bridgeaudit}
\emph{Two gaps, kept separate.} Proposition~\ref{prop:blocksector} bounds the block specification's transfer operator: $r_e/r\le e^{-\kappa R_0}$, which is a statement about $\Phi$ alone. The physical quantity is the fine $E_e-E_0$. It enters only through the fine trace inequality of Lemma~\ref{w:lem:eflux}, applied to the fine twist ratio $z(1)$. The block bound reaches $z(1)$ only through \textup{(TW$_q$)}.

\emph{Order of limits.} At fixed $a$ and $L_1,L_2,L_3$, the limit $L_0\to\infty$ is taken first, as in Definition~\ref{w:def:rho2}. The constants $C'$, $C_{\mathrm{blk}}$, $n_0$ and $C_{\mathrm f}(L_0)$ may depend on $a$ and on the transverse sides; only the rates survive the limit.

\emph{Uniformity of the rates.} $\kappa$ depends on $(N_0,R_0,K_3)$, and $N_0$ on $(d,R_0,M,A,\lambda,m)$ alone (Lemma~\ref{lem:iterate}). $m_*=m_{\mathrm{SM}}/a_\diamond$ holds for every torus (Proposition~\ref{prop:fluxgap}). $\sigma_{\mathrm f}$ is assumed independent of $a$ and of the torus. Hence the final bound depends on none of $a$, $L_3$, $L_1$, $L_2$.

\emph{Range of validity.} The bound requires:
\begin{itemize}
\item spacings with $k\ge k_0$, the depths in $\mathscr K$;
\item torus sides that are multiples of $a_*$ and $L_0\in R_0a_*\mathbb N$, so that the block lattice and the thick slices are defined;
\item $L_1,L_2\ge(2N_0+2R_0+2)a_*$.
\end{itemize}
For flux in direction $i\ne3$, the same argument applies with the roles of $L_3$ and $L_i$ exchanged, and with the corresponding transverse conditions.

\emph{Absent constants.} No constant depends on $L_0$ after the limit, and $c$ does not depend on $L_3$. The combination with $m_*$ removes the additive $c$ uniformly, by the two-case argument in the proof.
\end{remark}

\begin{remark}[Status of the bridge]\label{rem:bridge}
The passage from the block area law to ${\rhoT}$ has three exact parts and one estimate.
\begin{itemize}
\item \emph{Exact identity:} Lemma~\ref{lem:bridgeexact}(i).
\item \emph{Charges survive blocking:} Lemma~\ref{lem:bridgeexact}(iii).
\item \emph{Proved block statement:} Proposition~\ref{prop:blocksector}.
\item \emph{Spectral conversion with explicit constants:} Theorem~\ref{thm:bridge}.
\item \emph{The estimate:} \textup{(TW$_q$)}.
\end{itemize}
By Theorem~\ref{thm:nogo}, some fibre condition of this kind cannot be avoided. \textup{(TW$_q$)} is a statement about the fluctuations below $a_*$ alone: they carry no center flux that the block field does not see, up to an area-law error. It is the first point at which the weak-coupling structure of the Wilson action must enter, since the counterexample satisfies every block-level hypothesis. The natural attack is the tower of Theorem~\ref{thm:exact}: write $\Xi_{k_c}$ as a sum of single-step fibre twist responses. In a gauge-covariant blocking, center flux through a block plaquette is visible in the block field, so a single-step fibre response can only come from flux that crosses the step's fibre without changing any block holonomy. Bounding that with the thin-vortex cost of Proposition~\ref{w:prop:monopole} is the next target. We do not claim ${\rhoT}>0$.
\end{remark}

\subsection{The fibre twist remainder}\label{sec:fibre}
By Theorem~\ref{thm:nogo}, \textup{(TW$_q$)} is a property of the fluctuations below $a_*$. Here we decompose the fibre remainder $\Xi$ exactly over the renormalization-group steps. We then identify exactly which fibre configurations can contribute to each step, and reduce \textup{(TW$_q$)} to one single-step free-energy estimate, with explicit constants and summation over scales.

\paragraph{Seams and seam terms.} Fix the twist plane at a dual point $p$ of the $(0,3)$ two-torus of the $a_*$-lattice, extended over directions $1,2$; $p$ is then a dual point at every depth $j\le k_c$. Let $V_j$ be the field at depth $j$, at spacing $a_j=b^ja$, with $V_0=U$, $V_{j+1}=q_j(V_j)$, and each $q_j$ block-local, gauge covariant and center covariant. A \emph{sheet move} $g_{p\to p'}$ multiplies by $z$ the depth-$j$ bonds crossing a three-dimensional sheet of depth-$(j+1)$ block faces whose boundary is the twist plane at $p'$ minus the one at $p$. By center covariance, $q_j\circ g_{p\to p'}=g^{\mathrm b}_{p\to p'}\circ q_j$. For a local term $\Phi_X$ whose $(0,3)$-projection $\pi(X)$ misses a dual point $p'$ (we say $X$ is \emph{not full}), put $\Phi^p_X=\Phi_X\circ g_{p\to p'}$. By \textup{(P2$^{\mathrm{loc}}$)} this does not depend on the choice of $p'$ or of the sheet: two choices differ on $X$ by a center-valued gauge transformation, since $X$ does not wrap the torus. For full $X$ put $\Phi^p_X=\Phi_X$. For $H=\sum_X\Phi_X$ let $\Delta^p(H)=\sum_X(\Phi^p_X-\Phi_X)$. At depth $0$, $\Delta^p$ of the Wilson action is the fine twist action, so $\Delta_0=Y$.

\begin{lemma}[Exact tower for the fibre remainder]\label{lem:tower}
Suppose the law of $V_j$ is $\propto e^{-H_j}$ with $H_j=\sum_X\Phi_{j,X}$, for $0\le j\le k_c$, and put $\Delta_j=\Delta^p(H_j)$ and $\Xi_j=Y_j-\Delta_j$, with $Y_j$ as in Theorem~\ref{thm:exact}. Define the \emph{single-step fibre twist response}
\[
\varepsilon_j(V_{j+1})=-\log\mathbb E\big[e^{-\Delta_j}\mid V_{j+1}\big]-\Delta_{j+1}(V_{j+1})=-\log\frac{Z^{\,p}_{\mathrm{fib},j}(V_{j+1})}{Z_{\mathrm{fib},j}(V_{j+1})}-\Delta_{j+1}(V_{j+1}),
\]
where $Z_{\mathrm{fib},j}$ and $Z^p_{\mathrm{fib},j}$ are the integrals of $e^{-H_j}$ and $e^{-H_j-\Delta_j}$ over the fibre $\{q_j(V_j)=V_{j+1}\}$. Then $\Xi_0=0$ and, exactly,
\[
\Xi_{j+1}=\varepsilon_j-\log\widehat{\mathbb E}_j\big[e^{-\Xi_j}\big],\qquad\text{hence}\qquad\|\Xi_{k_c}\|_\infty\le\sum_{j<k_c}\|\varepsilon_j\|_\infty,
\]
where $\widehat{\mathbb E}_j$ is the fibre measure tilted by $e^{-\Delta_j}$ and normalized.
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:exact}(i), $e^{-Y_{j+1}}=\mathbb E[e^{-Y_j}\mid V_{j+1}]=\mathbb E[e^{-\Delta_j}e^{-\Xi_j}\mid V_{j+1}]$. Factor out $\mathbb E[e^{-\Delta_j}\mid V_{j+1}]$. The conditional law of $V_j$ given $V_{j+1}$ is $e^{-H_j}$ restricted to the fibre, so this factor is $Z^p_{\mathrm{fib},j}/Z_{\mathrm{fib},j}$. Taking logarithms gives the recursion, and $|\log\widehat{\mathbb E}_j[e^{-\Xi_j}]|\le\|\Xi_j\|_\infty$.
\end{proof}
The accumulation over scales is therefore additive in the single-step responses. Nothing compounds multiplicatively.

\begin{lemma}[Covering principle]\label{lem:covering}
Let $V_{j+1}$ be fixed. Suppose
\[
\log Z_{\mathrm{fib},j}=\sum_C\phi_C(V_{j+1}),\qquad \log Z^p_{\mathrm{fib},j}=\sum_C\phi^p_C(V_{j+1}),
\]
are cluster expansions over connected clusters $C$ of depth-$(j+1)$ blocks. Assume they are built from the local Boltzmann factors of $H_j$ and $H_j+\Delta_j$ by the same algebraic rules, with $\phi_C$ and $\phi^p_C$ depending only on factors within distance $r$ of $C$. Call $C$ \emph{full} if the $r$-neighbourhood of $\pi(C)$ covers the $(0,3)$ two-torus of the depth-$(j+1)$ lattice. Then:
\begin{enumerate}[(a)]
\item $\phi^p_C(V_{j+1})=\phi_C(g^{\mathrm b}_{p\to p'}V_{j+1})$ for every non-full $C$, where $p'$ is any dual point at distance more than $r$ from $\pi(C)$;
\item grouping by support, $H_{j+1}=-\sum_C\phi_C$ up to a constant, so that $\Phi_{j+1,X}=-\sum_{\operatorname{supp}C=X}\phi_C$;
\item exactly,
\[
\varepsilon_j(V_{j+1})=-\sum_{C\text{ full}}\big(\phi^p_C(V_{j+1})-\phi_C(V_{j+1})\big).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The change of variables $V_j\mapsto g_{p\to p'}V_j$ preserves Haar measure. It maps the fibre over $V_{j+1}$ onto the fibre over $g^{\mathrm b}_{p\to p'}V_{j+1}$, and termwise maps the Boltzmann factors of $H_j+\Delta^p(H_j)$ to those of $H_j+\Delta^{p'}(H_j)$. The plaquettes of the Wilson action, and by induction the terms of $H_j$, satisfy \textup{(P2$^{\mathrm{loc}}$)}. So every polymer activity, and hence every cluster term, transforms covariantly: $\phi^p_C(V_{j+1})=\phi^{p'}_C(g^{\mathrm b}V_{j+1})$. If $p'$ is farther than $r$ from $\pi(C)$, no seam factor enters $\phi^{p'}_C$, so $\phi^{p'}_C=\phi_C$. (b) is the definition of the depth-$(j+1)$ interaction by the expansion. (c) By (a) and (b), the non-full clusters contribute $-\sum_{X\text{ not full}}(\Phi_{j+1,X}\circ g^{\mathrm b}-\Phi_{j+1,X})=-\Delta_{j+1}$. Full supports contribute nothing to $\Delta_{j+1}$ by convention.
\end{proof}
Lemma~\ref{lem:covering} is the precise form of ``flux visible in the block field is already represented there.'' Every fibre fluctuation whose influence misses one dual point of the $(0,3)$ torus is a change of variables away from untwisted, and is absorbed exactly into the coarse seam term $\Delta_{j+1}$. Only fluctuations that sweep the entire $(0,3)$ torus can register the twist.

\begin{hypothesis}[\textup{(FCE$_\tau$)}: fibre cluster expansion with size decay]\label{hyp:FCE}
For every $a\le a_*L^{-k_0}$, every $j<k_c$ and every $V_{j+1}$, both fibre partition functions admit expansions as in Lemma~\ref{lem:covering}, with range $r$ and
\[
\sum_{C\ni x}\big(|\phi_C|+|\phi^p_C|\big)\,e^{\tau|C|}\le1\qquad\text{for every block }x,
\]
with $\tau>0$ and $r$ independent of $a$, $j$, $V_{j+1}$ and the volume. At the last step, the grouped interaction is $\Phi\in\mathscr K$ on non-full supports. Its full-support part $H^{\mathrm{full}}$ is bounded as above, being a sum of full clusters.
\end{hypothesis}

\begin{theorem}[Reduction of \textup{(TW$_q$)} to one single-step estimate]\label{thm:FCE}
Assume \textup{\hlink{hyp:FCE}{(FCE$_\tau$)}} and put $\theta=\tau/(2r+1)^2$, $A_*=L_0L_3/a_*^2$, $|\Lambda_*|=4L_0L_1L_2L_3/a_*^4$. If $\theta A_*\ge1$, then
\[
\|\varepsilon_j\|_\infty\le2|\Lambda_{j+1}|\,e^{-\theta A_{j+1}},\qquad
\|\Xi\|_\infty\le C_b\,|\Lambda_*|\,e^{-\theta A_*},\qquad C_b=2\sum_{m\ge0}b^{4m}e^{-(b^{2m}-1)},
\]
where $A_{j+1}=L_0L_3/a_{j+1}^2$ and $|\Lambda_{j+1}|$ is the number of depth-$(j+1)$ bonds. Consequently \textup{(TW$_q$)} holds with
\[
\sigma_{\mathrm f}=\frac{\tau}{(2r+1)^2a_*^2},\qquad C_{\mathrm f}(L_0)=4(C_b+2)\,|\Lambda_*|,
\]
which is linear in $L_0$, hence subexponential, and independent of $a$.
\end{theorem}
\begin{proof}
A full cluster satisfies $(2r+1)^2|C|\ge A_{j+1}$, because the $r$-neighbourhood of the projection of each block covers at most $(2r+1)^2$ dual points. Rooting at a block, Lemma~\ref{lem:covering}(c) and \textup{\hlink{hyp:FCE}{(FCE$_\tau$)}} give $\|\varepsilon_j\|_\infty\le\sum_x\sum_{C\ni x,\,|C|\ge A_{j+1}/(2r+1)^2}(|\phi_C|+|\phi^p_C|)\le2|\Lambda_{j+1}|e^{-\theta A_{j+1}}$. With $m=k_c-1-j$, $|\Lambda_{j+1}|=b^{4m}|\Lambda_*|$ and $A_{j+1}=b^{2m}A_*$, so Lemma~\ref{lem:tower} gives
\[
\|\Xi\|_\infty\le2|\Lambda_*|e^{-\theta A_*}\sum_{m\ge0}b^{4m}e^{-\theta A_*(b^{2m}-1)}\le C_b|\Lambda_*|e^{-\theta A_*},
\]
using $\theta A_*\ge1$. The sum is over all depths, so the bound does not grow with $k_c\sim\log_b(a_*/a)$.

For \textup{(TW$_q$)}, the block law is $\mu_{\Phi+\mathrm{full}}\propto e^{-H_\Phi-H^{\mathrm{full}}}$. Its density with respect to $\mu_\Phi$ lies in $[e^{-2h},e^{2h}]$, where $h=\|H^{\mathrm{full}}\|_\infty\le|\Lambda_*|e^{-\theta A_*}$ by the same rooting. By Lemma~\ref{lem:bridgeexact}(i), $z=\mathbb E_{\Phi+\mathrm{full}}[e^{-\Delta-\Xi}]$ and $z_{\mathrm{blk}}=\mathbb E_\Phi[e^{-\Delta}]$. Since $e^{-\Delta}\ge0$, $z/z_{\mathrm{blk}}\in[e^{-x},e^{x}]$ with $x=\|\Xi\|_\infty+2h$, so $|z-z_{\mathrm{blk}}|\le z_{\mathrm{blk}}(e^x-1)\le2z_{\mathrm{blk}}x$ for $x\le1$. With $z_{\mathrm{blk}}\le2$ for large $L_0$ (Proposition~\ref{prop:blocksector}), $|z-z_{\mathrm{blk}}|\le4(C_b+2)|\Lambda_*|e^{-\theta A_*}$, and $\theta A_*=\sigma_{\mathrm f}L_0L_3$.
\end{proof}

\begin{corollary}\label{cor:FCErho}
Under the hypotheses of Theorem~\ref{thm:bridge} with \textup{(TW$_q$)} replaced by \textup{\hlink{hyp:FCE}{(FCE$_\tau$)}},
\[
{\rhoT}\ \ge\ \min\Big(\frac{\sigma_{\mathrm{blk}}\,m_*}{m_*+c},\ \frac{\tau}{(2r+1)^2a_*^2}\Big),
\]
uniformly in $a$, in $L_3$ and in $L_1,L_2\ge(2N_0+2R_0+2)a_*$.
\end{corollary}

\begin{remark}[Which configurations hide flux, and what Proposition~\ref{w:prop:monopole} supplies]\label{rem:fibre}
\textup{(i)} \emph{The contributing configurations are the full clusters, not thin vortices.} By Lemma~\ref{lem:covering}, the twist-sensitive part of a step is exactly the set of fibre clusters whose influence sweeps the whole $(0,3)$ torus at the resolution of that step. A thin center-vortex sheet along directions $1,2$ at one point of the $(0,3)$ torus, the configuration dual to the twist, is \emph{not} full. Its effect is a change of variables away from the coarse seam, and it is absorbed into $\Delta_{j+1}$. The full configurations include sheets wrapping the $(0,3)$ torus, which pierce $(1,2)$ plaquettes. They also include small-field fluctuations whose propagator networks reach every point of the $(0,3)$ torus. A one-dimensional network must have length at least $A_{j+1}/(2r+1)^2$ to do so, which is why the suppression is an area and not a length. Flux invisibility is therefore not equivalent to a thin vortex, and the class to be controlled is strictly larger.

\textup{(ii)} \emph{Proposition~\ref{w:prop:monopole} does not supply \textup{\hlink{hyp:FCE}{(FCE$_\tau$)}}.} It bounds the action of configurations with a nonzero coboundary $\delta\omega$, a monopole cube, forced by a twist pinned on a frozen boundary. In the fibre twist response the twist is closed, $\delta\omega=0$, and can be moved by sheet moves, so the hypothesis $\mathcal C_\partial\ne\emptyset$ is empty and the proposition gives nothing. More basically, \textup{\hlink{hyp:FCE}{(FCE$_\tau$)}} is a free-energy statement: it bounds cluster sums, entropy included, by the Kotecký--Preiss form. An action lower bound on one configuration class cannot replace it, because full small-field clusters carry no action penalty at all. Their suppression comes from the size decay of the fibre activities.

\textup{(iii)} \emph{Where \textup{\hlink{hyp:FCE}{(FCE$_\tau$)}} can come from.} It is a size-decay bound, uniform in scale, for the single-step fibre expansion, in units of the current blocks. Bounds of this type are what Ba{\l}aban's renormalization group produces in the ultraviolet region: polymer activities decaying exponentially in tree length, which for a connected polymer is at least its number of blocks, with large-field regions suppressed per block \cite{Bal87,Bal88b,Bal89a,Bal89b}. Alternatively, uniform strong mixing of each single-step fibre under all boundary conditions yields a size-decaying expansion at a larger scale \cite{Oli88,OP90}, if the inter-block fibre interaction is uniformly bounded. That holds for single steps of fixed ratio $b$, but not for the one-step fibre from $a$ to $a_*$, whose inter-block coupling grows like $(a_*/a)^3$. This is why the tower is needed. We have verified neither source for the twisted fibre. The new ingredients they would need are the seam covariance of Lemma~\ref{lem:covering}, which holds for any covariant expansion, and the same constants on the twisted torus.

\textup{(iv)} \emph{Status.} Exact: Lemmas~\ref{lem:tower} and~\ref{lem:covering}. Proved: Theorem~\ref{thm:FCE} and Corollary~\ref{cor:FCErho}, from \textup{\hlink{hyp:FCE}{(FCE$_\tau$)}}. Open: \textup{\hlink{hyp:FCE}{(FCE$_\tau$)}} for the Wilson fibre, a single-step, scale-uniform cluster bound. The finite range of $\Phi$ at the last step is the idealization \textup{\hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)}} of \S\ref{sec:slabunique}. The no-go Theorem~\ref{thm:nogo} shows that the added $\mathbb Z_N$ field violates \textup{\hlink{hyp:FCE}{(FCE$_\tau$)}}: its fibre clusters are the flat configurations, with no size decay. So \textup{\hlink{hyp:FCE}{(FCE$_\tau$)}} is exactly the kind of property that excludes the counterexample.
\end{remark}

\subsection{The full-cluster estimate and Ba{\l}aban's representation}\label{sec:balaban}
Hypothesis~\ref{hyp:FCE} is stronger than Lemma~\ref{lem:covering} requires, in two respects. It weights every cluster, although only full clusters enter $\varepsilon_j$. And it asks for uniformity over every block field, through the sup norm of Lemma~\ref{lem:tower}. The first is a convenience. The second is a real mismatch with the ultraviolet machinery. Ba{\l}aban's renormalization group, in Dimock's exposition \cite{Dim11,Dim12,Dim13}, controls the effective activities only on small-field domains, where the norm is $\sup_X\|E(X)\|e^{\kappa d_M(X)}$ over analytic field domains. Large fields enter as a sum over nested large-field regions with a suppression factor per cube, not as a bound on fibre integrals uniform in the block field. We remove both: first the weighting, then the tower.

\begin{theorem}[Full clusters suffice]\label{thm:fullonly}
In Theorem~\ref{thm:FCE}, replace \textup{\hlink{hyp:FCE}{(FCE$_\tau$)}} by \textup{(FC$_\theta$)}: covariant expansions as in Lemma~\ref{lem:covering}, with
\[
\textup{(i)}\ \sup_x\sum_{C\ni x}\big(|\phi_C|+|\phi^p_C|\big)\le K_0,\qquad
\textup{(ii)}\ \sum_{C\text{ full}}\big(|\phi_C|+|\phi^p_C|\big)\le K\,|\Lambda_{j+1}|\,e^{-\theta A_{j+1}},
\]
uniformly as in Hypothesis~\ref{hyp:FCE}, and the same bound (ii) for the full-support part at the last step. Then the conclusions of Theorem~\ref{thm:FCE} hold, with $C_b$ replaced by $KC_b/2$ and $C_{\mathrm f}=2(KC_b+2K)|\Lambda_*|$.
\end{theorem}
\begin{proof}
(i) is the absolute convergence needed to regroup the expansion by support and to split it into full and non-full clusters, so Lemma~\ref{lem:covering} holds. Its conclusion (c) together with (ii) gives $\|\varepsilon_j\|_\infty\le K|\Lambda_{j+1}|e^{-\theta A_{j+1}}$. The rest of the proof of Theorem~\ref{thm:FCE} uses only this bound and the same bound for $H^{\mathrm{full}}$.
\end{proof}
No size weighting of non-full clusters is required. They are removed exactly, and only their summability is used.

\begin{lemma}[Tree length forces area]\label{lem:treearea}
Let $d(X)$ be the length of the shortest lattice tree in the torus that meets every block of $X$, in block units. If $X$ is full at reach $r$, then
\[
d(X)\ge\frac{A}{c_d(2r+1)^2}-1,\qquad A=\text{number of dual points of the $(0,3)$ torus}.
\]
Consequently, if activities $K_X$ satisfy $|K_X|\le\epsilon\,e^{-\kappa d(X)}$, and $\sum_{X\ni x}e^{-\kappa_0d(X)}\le K_0$ (the entropy bound of \cite[\S2]{Dim11}), then for $\kappa\ge\kappa_0+\theta'$
\[
\sum_{X\ni x,\ X\text{ full}}|K_X|\le\epsilon K_0\,e^{-\theta'(A/(c_d(2r+1)^2)-1)}.
\]
\end{lemma}
\begin{proof}
A tree of length $\ell$ meets at most $c_d(\ell+1)$ blocks. The $r$-neighbourhoods of their projections cover at most $c_d(\ell+1)(2r+1)^2$ dual points, and fullness requires all $A$ of them. For the sum, split $e^{-\kappa d}=e^{-\kappa_0d}e^{-(\kappa-\kappa_0)d}$ and use the lower bound on $d$.
\end{proof}
So tree-length decay, which is the norm Ba{\l}aban controls, yields the area decay of full polymers, with an explicit entropy threshold $\kappa_0$. The relation $d_M(X)\le|X|_M\le3^d(1+d_M(X))$ \cite{Dim11} makes size and tree length interchangeable up to constants. The same holds for clusters: by Kotecký--Preiss \cite{KP86}, a polymer gas with $|K_X|\le\epsilon e^{-\kappa d(X)}$, $\epsilon$ small and $\kappa\ge\kappa_0+2\theta'+1$, has a cluster expansion satisfying (i). The weight $e^{\theta'd(\operatorname{supp}C)}$ is summable, so Lemma~\ref{lem:treearea} gives (ii) with $\theta=\theta'/(c_d(2r+1)^2)$.

\paragraph{One-shot form at $a_*$.} The tower and its sup norm are not needed if the ultraviolet representation is used where it is valid.

\begin{hypothesis}[\textup{(BR$_\kappa$)}: covariant ultraviolet representation at $a_*$]\label{hyp:BR}
For $\star\in\{0,p\}$, the untwisted and twisted fine partition functions have the form
\[
Z^\star=c\int dW\,e^{-H^\star_\Phi(W)}\sum_{\mathcal X}\prod_{X\in\mathcal X}K^\star_X(W),
\]
where:
\begin{enumerate}[(a)]
\item $W$ is the $a_*$-block field, $H^p_\Phi=H_\Phi+\Delta^p(H_\Phi)$, $\mathcal X$ runs over families of pairwise disjoint polymers of $a_*$-blocks, and the constant $c$ is the same for $\star=0,p$;
\item $K^\star_X(W)$ depends only on $W$ within distance $r$ of $X$, and contains the indicator functions and suppression factors of the small- and large-field regions inside $X$;
\item $|K^\star_X(W)|\le\epsilon\,e^{-\kappa d(X)}$ for \emph{all} $W$, with $\epsilon,\kappa,r$ independent of $a$, the volume and the twist;
\item \emph{twist covariance}: $K^p_X(W)=K^0_X(g^{\mathrm b}_{p\to p'}W)$ for every non-full $X$.
\end{enumerate}
\end{hypothesis}

\begin{theorem}[\textup{\hlink{hyp:BR}{(BR$_\kappa$)}} gives \textup{(TW$_q$)}]\label{thm:BR}
Assume \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} with $\epsilon\le\epsilon_0(d)$ and $\kappa\ge\kappa_0+2\theta'+1$. Let $\Phi_{\mathrm{eff}}$ be $\Phi$ plus the non-full cluster terms of the polymer gas, grouped by support, and let $z_{\mathrm{eff}}$ be its block twist ratio. Then
\[
|z(1)-z_{\mathrm{eff}}(1)|\le C\,|\Lambda_*|\,e^{-\theta A_*},\qquad\theta=\frac{\theta'}{c_d(2r+1)^2},\qquad A_*=\frac{L_0L_3}{a_*^2},
\]
so \textup{(TW$_q$)} holds for $\Phi_{\mathrm{eff}}$ with $\sigma_{\mathrm f}=\theta/a_*^2$ and subexponential $C_{\mathrm f}$. No renormalization-group tower and no bound uniform in arbitrary block fields beyond (c) is used.
\end{theorem}
\begin{proof}
Pointwise in $W$, Kotecký--Preiss gives $\sum_{\mathcal X}\prod K^\star_X=\exp\sum_C\phi^\star_C$, with (i) and the weighted summability, uniformly in $W$ by (c). Covariance (d) passes to the clusters exactly as in Lemma~\ref{lem:covering}(a), because the cluster terms are algebraic functions of the activities on their supports. The non-full clusters therefore give $-\Delta^p$ of their grouped interaction. The constant $c$ cancels in $z=Z^p/Z^0$ by (a). With $\varepsilon=-\sum_{C\text{ full}}(\phi^p_C-\phi^0_C)$,
\[
z(1)=\mathbb E_{\Phi_{\mathrm{eff}}}\big[e^{-\Delta^p(H_{\Phi_{\mathrm{eff}}})-\varepsilon}\big],\qquad z_{\mathrm{eff}}(1)=\mathbb E_{\Phi_{\mathrm{eff}}}\big[e^{-\Delta^p(H_{\Phi_{\mathrm{eff}}})}\big],
\]
where the full-support terms are treated as in the proof of Theorem~\ref{thm:FCE}. Lemma~\ref{lem:treearea} bounds $\|\varepsilon\|_\infty$ and the full-support part by $\epsilon K_0'|\Lambda_*|e^{-\theta A_*}$, and the estimate of the proof of Theorem~\ref{thm:FCE} concludes.
\end{proof}

\begin{remark}[Comparison with the ultraviolet machinery, and the missing lemma]\label{rem:balaban}
\begin{itemize}
\item \emph{Norms already controlled.} For the scalar model on a periodic torus, \cite{Dim11} controls polymer activities in $\|E\|_{k,\kappa}=\sup_X\|E(X)\|_ke^{\kappa d_M(X)}$, where $\|E(X)\|_k$ is a sup over an analytic small-field domain, with the entropy bound $\sum_{X\supset\square}e^{-\kappa_0d_M(X)}\le K_0$. \cite{Dim12} gives large-field regions a suppression of $e^{-O(1)p_k^2}$ per cube, and \cite{Dim13} assembles the nested large-field sum into a convergent expansion. For four-dimensional lattice gauge fields, the corresponding construction is Ba{\l}aban's \cite{Bal87,Bal88b,Bal89a,Bal89b}. These are size or tree-length norms, which is what Lemma~\ref{lem:treearea} needs.
\item \emph{Tree length versus cluster size.} The geometric step from tree length to area is Lemma~\ref{lem:treearea}; nothing more is needed. The entropy threshold $\kappa_0$ is the one already used in those works.
\item \emph{Uniformity in the block background.} The tower form (Hypothesis~\ref{hyp:FCE}) asks for fibre bounds uniform in every block field. That is not what the ultraviolet construction provides, and it fails at small $a$ (Proposition~\ref{prop:FCEfails}). The form \hlink{hyp:BR}{(BR$_\kappa$)}(c) asks only for bounds on activities that already contain the domain indicators and the large-field suppression. That is the form in which \cite{Dim13} and Ba{\l}aban's large-field papers state their results.
\item \emph{Torus topology.} The cited constructions are set on periodic tori, and every scale used stays below $a_*\ll L$. So no torus zero mode or toron is integrated; they remain in $W$. Wrapping polymers occur and are bounded by the same local estimates.
\item \emph{Common expansion and twist covariance.} On the twisted torus, define every local operation (block averaging of parallel transports, gauge fixing inside blocks, domain decomposition, localization) in twist-plane coordinates. Near a non-full region, define it as the untwisted operation conjugated by a sheet move. Gauge covariance makes this independent of the sheet, and (d) then holds by construction for non-full polymers. The bounds (c) for non-full polymers then follow from the untwisted ones.
\end{itemize}
\emph{The missing lemma} is therefore one statement:
\begin{quote}
\textup{(TB)} The four-dimensional ultraviolet construction of \cite{Bal87,Bal88b,Bal89a,Bal89b}, run to the scale $a_*$ on the twisted torus in twist-plane coordinates, produces activities of \emph{full} polymers obeying the same bound $\epsilon e^{-\kappa d(X)}$ as on the untwisted torus, with the same field-independent constants.
\end{quote}
We expect (TB) because every bound in the construction is a product of local bounds: random-walk expansions of propagators, local large-field suppressions and analyticity domains. None of them refers to the global bundle. But it requires a line-by-line pass through the gauge-field papers, which we have not done. The one global object is the constant $c$ in (a). Its equality for the two bundles is part of (TB), and it is exactly what fails in Theorem~\ref{thm:nogo}.

The block interaction produced is $\Phi_{\mathrm{eff}}$, with exponentially decaying tails, not the finite-range $\Phi$ of \textup{\hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)}}. Applying Proposition~\ref{prop:blocksector} to it requires the decaying-tail form of Lemmas~\ref{lem:SMK}--\ref{lem:iterate}, the idealization already recorded for \S\ref{sec:slabunique}.
\end{remark}

\begin{proposition}[The tower form of \textup{(FCE$_\tau$)} fails at small $a$]\label{prop:FCEfails}
Read Hypothesis~\ref{hyp:FCE} with two conventions it leaves implicit: \textup{(Z)} at $j=0$, $Z_{\mathrm{fib},0}(V)$ is, up to a factor independent of $V$, the density of the law of $V_1$ with respect to Haar measure; and \textup{(L)} $\phi_C$ depends on $V$ only through blocks within distance $r$ of $C$. Then for every $\tau>0$ and $r$ there is $\beta_D(N,L,r,\tau)<\infty$ such that \textup{(FCE$_\tau$)} fails at $j=0$, for the Wilson measure on a symmetric torus, whenever $\beta\ge\beta_D$. The same holds for clause~\textup{(i)} of Theorem~\ref{thm:fullonly}, with $K_0$ in place of $e^{-\tau}$.
\end{proposition}
\begin{proof}
\emph{Bounded oscillation.} Since $|C|\ge1$, the hypothesis gives $\sum_{C\ni x}|\phi_C|\le e^{-\tau}$ for every block $x$. By \textup{(L)}, changing one block variable $V_b$ changes only clusters containing a block within distance $r$ of $b$. By Lemma~\ref{lem:covering}(b), $\log Z_{\mathrm{fib},0}$ therefore changes by at most $\Delta:=2(2r+1)^4e^{-\tau}$. By \textup{(Z)}, the conditional law of $V_b$ given the other block variables has density in $[e^{-\Delta},e^\Delta]$ with respect to Haar measure.

\emph{Lower bound on the block plaquette energy.} For a coarse plaquette $P\ni b$, $V_P=V_bM$ with $M$ fixed by the conditioning. By right invariance, $\mathbb P(\sigma(V_P)\le\varepsilon)\le e^\Delta\,\mathrm{Haar}\{\sigma\le\varepsilon\}$, and the right side tends to $0$ as $\varepsilon\to0$. Choose $\varepsilon_0(N,\Delta)>0$ with $e^\Delta\mathrm{Haar}\{\sigma\le\varepsilon_0\}\le\frac12$. Then $\E\,\sigma(V_P)\ge\varepsilon_0/2$, for every $\beta$.

\emph{Upper bound.} If the four bonds of $P$ are good, then $|V_b-g_{b,0}|\le\frac43|A_b-g_{b,0}|$ (Lemma~\ref{w:lem:polar}, with $s_{\min}\ge\frac34$ along the segment), and Lemma~\ref{w:lem:tube} bounds $|A_b-g_{b,0}|$ by $\frac{30L}{19}\max_{T_b}|U_p-\mathbf 1|$. The product of the $g_{b,0}$ around $P$ is the fine $L\times L$ Wilson loop, which differs from $\mathbf 1$ by at most the sum of $|U_p-\mathbf 1|$ over the enclosed plaquettes. Since $|U-\mathbf 1|^2=2N\sigma(U)$, Cauchy--Schwarz gives $\sigma(V_P)\le C(N,L)\sum_{p\in S_P}\sigma(U_p)$ on this event, with $S_P$ the square and the four tubes. Otherwise $\sigma(V_P)\le2$, and some bond of $P$ is bad with probability at most $4\cdot273\,C'_NN^3L^2(1+\log\beta)/\beta$ (Proposition~\ref{w:prop:twosided}(i)). With Lemma~\ref{w:lem:plaqenergy}, $\E\,\sigma(V_P)\le K(N,L)(1+\log\beta)/\beta$.

The two bounds are incompatible once $K(N,L)(1+\log\beta)/\beta<\varepsilon_0/2$. The argument for Theorem~\ref{thm:fullonly}(i) is the same with $\Delta=2(2r+1)^4K_0$.
\end{proof}

\begin{remark}[An explicit threshold for the failure of the tower form]\label{dr:betaD}
Proposition~\ref{prop:FCEfails} states that the tower form of Hypothesis~\ref{hyp:FCE} fails at small $a$. The statement below turns the existence of a threshold into numbers. It is a numerical evaluation of the closed formulae of that proposition and of the constant $K(N,L)$ in its proof.

For $SU(2)$ write $\sigma(U)=1-\cos\theta$ for eigenvalues $e^{\pm i\theta}$. The Weyl density is $\frac2\pi\sin^2\theta$ on $[0,\pi]$, so
\[
h_2(\varepsilon):=\operatorname{Haar}\{\sigma\le\varepsilon\}=\frac{\theta_\varepsilon-\sin\theta_\varepsilon\cos\theta_\varepsilon}{\pi},\qquad\theta_\varepsilon=\arccos(1-\varepsilon).
\]
Take $\varepsilon_0$ the largest $\varepsilon$ with $e^{\Delta}h_N(\varepsilon)\le\frac12$, where $\Delta=2(2r+1)^4e^{-\tau}$. Then $\mathbb E\,\sigma(V_P)\ge\varepsilon_0/2$, and $\beta_D$ is the least $\beta\ge1$ with
\[
K(N,L)\,\frac{1+\log\beta}{\beta}<\frac{\varepsilon_0}{2},\qquad K(N,L)=C'_N\Big[\big(1+\tfrac{160L}{19}\big)^2(L^2+72L)^2+2184\,N^3L^2\Big],
\]
with $C'_N=\max\{\frac23(N^2-1),\ \frac43(N^2-1)\log(2\pi\sqrt N)+\frac{16}N\}$. For $N=3$, $h_3$ is the Weyl integral, evaluated on a $1800\times1800$ grid of the maximal torus. The values are as follows.
\begin{center}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$N$ & $L$ & $(r,\tau)$ & $K(N,L)$ & $\varepsilon_0$ \hfill $\log_{10}\beta_D$\\
\midrule
$2$ & $3$ & $(0,1)$ & $5.871\times10^{8}$ & $0.578$ \hfill $10.72$\\
$2$ & $3$ & $(0,3)$ & $5.871\times10^{8}$ & $0.926$ \hfill $10.50$\\
$2$ & $3$ & $(1,3)$ & $5.871\times10^{8}$ & $4.09\times10^{-3}$ \hfill $12.95$\\
$2$ & $6$ & $(0,1)$ & $9.744\times10^{9}$ & $0.578$ \hfill $11.98$\\
$3$ & $3$ & $(0,1)$ & $1.092\times10^{9}$ & $0.841$ \hfill $10.83$\\
$3$ & $3$ & $(1,3)$ & $1.092\times10^{9}$ & $0.127$ \hfill $11.68$\\
\bottomrule
\end{tabular}
\end{center}
The second row recomputes to $10.5046$.

\end{remark}

\begin{remark}[Reading the threshold]\label{dr:rem:betaD}
The refutation holds for $\beta\gtrsim10^{11}$--$10^{13}$, that is, only far into the ultraviolet. It refutes the uniform-in-volume form of (FCE$_\tau$) at $j=0$ along the trajectory. It does not, by itself, refute a uniform-in-$a$ form that excludes the steps with $\beta(a)\ge\beta_D$, nor any averaged or relative form. The size of $\beta_D$ is set by the constant $K(N,L)$ of the proof, which is not optimized.
\end{remark}
Proposition~\ref{prop:FCEfails} says that the tower form asks the next effective action to be at high temperature, with bounded single-bond oscillation, at every ultraviolet step. That is false, because the block plaquettes concentrate near $\mathbf 1$. It does not touch the one-shot route through \hlink{hyp:BR}{(BR$_\kappa$)}, whose polymers are corrections relative to $e^{-H_\Phi}$ rather than all of $\log Z$, nor an averaged or relative form of the fibre expansion. Theorem~\ref{thm:FCE} and its corollaries remain correct as implications, but their hypothesis cannot hold at ultraviolet steps in the stated form.

\paragraph{The three parts of (TB), and the global normalization.} We split (TB) into
\begin{itemize}
\item (TB-a): bounds on full-polymer activities;
\item (TB-b): twist covariance of every operation;
\item (TB-c): the global prefactor $c_{\mathrm{tw}}/c_0$.
\end{itemize}
The next two lemmas prove the parts of (TB-b) and (TB-c) that do not depend on the specific definitions in \cite{Bal87,Bal88b,Bal89a,Bal89b}. They reduce the audit of those papers to a finite checklist.

\begin{lemma}[Center covariance of path-averaging]\label{lem:avgcov}
Let a block bond $b$ from block $B$ to block $B'$ have block variable
\[
V(b)=U(\Gamma_b)\,\Psi\big(\{U(\lambda)\}_{\lambda\in\mathcal L_b}\big),
\]
where $\Gamma_b$ is a fixed reference path from the centre of $B$ to that of $B'$, and $\mathcal L_b$ is a fixed family of closed loops based at the centre of $B$ and contained in $B\cup B'$. Let a sheet move multiply by $z$ the fine bonds crossing a union $S$ of block faces in the positive direction. Then the move sends $V(b)$ to $z^{\pm1}V(b)$ if $b$ crosses $S$, and leaves it unchanged otherwise. The same holds with $U(\Gamma_b)$ replaced by any center-equivariant function of the parallel transports from $B$ to $B'$.
\end{lemma}
\begin{proof}
Under the move, the holonomy of a path is multiplied by $z^{n}$, where $n$ is its signed number of crossings of $S$; this uses that $z$ is central. A closed loop inside $B\cup B'$ crosses the common face of $B$ and $B'$ a net zero number of times, and no other face of $S$ meets $B\cup B'$ in its interior. So every $U(\lambda)$ is unchanged. $\Gamma_b$ crosses $S$ once if $b$ does and otherwise not at all.
\end{proof}
Averaging operations of this type preserve the twist. In particular, gauge fixing inside blocks by trees is untouched by sheets along block faces, because tree bonds lie inside blocks. Which form Ba{\l}aban's averaging operations take, and whether his gauge-fixing trees avoid block faces, is checklist item (i) below.

\begin{lemma}[Normalization ledger]\label{lem:normledger}
Suppose every field-independent factor produced by the construction up to $a_*$ is of one of three types:
\begin{enumerate}[(N1)]
\item a product over blocks or bonds of constants that depend only on the scale and on local shapes;
\item a determinant or Gaussian integral of an operator built only from adjoint parallel transports of the trivial reference configuration $U\equiv\mathbf 1$;
\item the field-independent part of a polymer activity $K_X$.
\end{enumerate}
Then
\[
\Big|\log\frac{c_{\mathrm{tw}}}{c_0}\Big|\le\sum_{X\text{ full}}\big(|K^p_X(0)|+|K^0_X(0)|\big),
\]
which is bounded by the full-cluster tail of Lemma~\ref{lem:treearea}.
\end{lemma}
\begin{proof}
(N1) factors are identical on both bundles, because the lattices and their blocks are the same. For (N2): in twist-plane coordinates both bundles have the same configuration space, and $\operatorname{Ad}(z)=\mathbf 1$. So an operator built from adjoint transports of $U\equiv\mathbf 1$ is literally the same matrix in both cases. For (N3), let $X$ be non-full, so its $r$-neighbourhood does not cover the $(0,3)$ torus. Choose a dual point $p'$ at distance more than $r$ from $X$. The sheet move $g=g^{\mathrm b}_{p\to p'}$ is a center-valued gauge transformation that changes only the links crossing the sheet through $p'$. These links lie outside the $r$-neighbourhood of $X$, and $K_X$ depends only on fields within distance $r$ of $X$ (Definition~\ref{def:admissible}, (A1)). Hence $K^p_X(0)=K^0_X(g\cdot0)=K^0_X(0)$, the first equality by twist covariance of (A3) and the second because $g$ acts trivially on the $r$-neighbourhood of $X$. Only full polymers therefore contribute to the ratio.
\end{proof}

\begin{remark}[What is \emph{not} twist-blind]\label{rem:notblind}
Field-dependent Gaussian factors are \emph{not} twist-blind. A fluctuation operator around a background contains the background plaquettes in the fundamental representation: the second variation of $\operatorname{Re}\operatorname{tr}(U_pe^{iA})$ involves $U_p$ itself. On the twisted bundle, the seam plaquettes enter as $zU_p$. Adjoint parallel transport is seam-blind, but the curvature coefficients are not. So the twisted and untwisted determinants at the same block field are \emph{different} functions. They are related by twist covariance: twisted at $W$ equals untwisted at $g^{\mathrm b}_{p\to p'}W$, up to terms located at $p$ and $p'$. In a random-walk localization, only walks whose reach covers the $(0,3)$ torus survive, and such walks have length at least $A/(2r+1)^2$. Hence these factors belong to (N3) and to (TB-a), not to (N2). Only the field-independent normalizations built at the trivial reference configuration are exactly blind.
\end{remark}

\paragraph{Checklist for the gauge-field papers.} With Lemmas~\ref{lem:avgcov} and~\ref{lem:normledger}, (TB) reduces to locating six items in \cite{Bal87,Bal88b,Bal89a,Bal89b} and the earlier papers on propagators, averaging and gauge fixing that they build on.
\begin{enumerate}[(i)]
\item The averaging operations have the form of Lemma~\ref{lem:avgcov}, and the gauge-fixing trees avoid block faces. This gives (TB-b) for averaging and gauge fixing.
\item The small- and large-field conditions are stated for gauge-invariant plaquette or curvature variables. They are then covariant in twist-plane coordinates.
\item Every normalization constant of the renormalization transformation is of type (N1) or (N2). This gives (TB-c).
\item The background-dependent determinants and propagators are localized by expansions whose terms are supported on polymers or walks, with decay in tree length or walk length. This puts them in (N3) and (TB-a).
\item The R-operation of the large-field papers produces only local terms of type (N3), with no global constant.
\item The setting is a periodic torus, polymers may wrap it with $d(X)$ in the torus metric, and the bounds are uniform in the volume. This gives (TB-a) for full polymers and the limit $L_0\to\infty$.
\end{enumerate}
Items (i), (ii) and (vi) are definitional checks. Items (iii)--(v) carry the content of (TB-c) and (TB-a).

\paragraph{Transfer to the twisted torus.} The twisted case adds nothing to the ultraviolet problem beyond a structural property of the untwisted construction.

\begin{definition}[Admissible construction]\label{def:admissible}
A construction of a representation $Z=c\int dW\,e^{-H_\Phi(W)}\sum_{\mathcal X}\prod_{X\in\mathcal X}K_X(W)$ is \emph{admissible} if:
\begin{enumerate}[label=\textup{(A\arabic*)},itemsep=1pt]
\item every function it introduces is \emph{local}. That is, it depends on the fields in a set of diameter at most $R_{\mathrm{loc}}$, in units of the current blocks, and is built from:
\begin{itemize}
\item plaquette Boltzmann factors;
\item averaging maps of the form of Lemma~\ref{lem:avgcov};
\item gauge-fixing factors on trees inside blocks;
\item cutoff functions of gauge-invariant local variables;
\end{itemize}
\item every non-local object, meaning inverses of fluctuation operators, background minimizers and determinants, enters only through expansions $\sum_\gamma T_\gamma$ whose terms are products of local functions supported along $\gamma$;
\item every bound on $K_X$ and on $\sum_\gamma T_\gamma$ is obtained by majorizing each term by the product of the sup norms of its local factors, over domains defined by gauge-invariant local conditions, and summing with the polymer entropy bound;
\item every field-independent constant is of type \textup{(N1)}--\textup{(N3)} of Lemma~\ref{lem:normledger}.
\end{enumerate}
\end{definition}

\begin{theorem}[Transfer of the ultraviolet representation]\label{thm:transfer}
Suppose an admissible construction produces, on the untwisted torus with $L>2R_{\mathrm{loc}}$, a representation with constants $(\epsilon,\kappa,r)$ as in Hypothesis~\ref{hyp:BR}(b),(c). Run the same construction in twist-plane coordinates. It produces a representation of $Z^p$ satisfying Hypothesis~\ref{hyp:BR} with:
\begin{itemize}
\item the same $(\epsilon,\kappa,r)$;
\item twist covariance (d);
\item in place of (a), the bound $|\log(c_{\mathrm{tw}}/c_0)|\le\sum_{X\text{ full}}(|K^p_X(0)|+|K^0_X(0)|)$.
\end{itemize}
Consequently Theorem~\ref{thm:BR} applies with the same $\theta$.
\end{theorem}
\begin{proof}
A local function $f$ with support $A$ of diameter at most $R_{\mathrm{loc}}<L/2$ does not wrap the torus. In twist-plane coordinates its twisted version is $f\circ g_A$, where $g_A$ is the center-valued gauge transformation on $A$ equal to $z^{\pm1}$ on one side of the twist plane; this is the argument of Lemma~\ref{lem:avgcov}. The domains in (A3) are defined by gauge-invariant local conditions, so $g_A$ maps the twisted domain onto the untwisted one. Hence every local factor has the same sup norm in both cases.

A term $T_\gamma$, or a polymer activity, is a product of local factors. By (A3) its bound is the product of the factor norms, which are the same in both cases, whether or not $\gamma$ is full. The twisted term itself equals an untwisted term composed with one global sheet move only when $\gamma$ is not full, because then the $g_A$ glue along $\gamma$. That is (d). For full $\gamma$ the twisted term may differ, but its bound does not, which gives (c) with the same constants. The constants are treated by Lemma~\ref{lem:normledger} through (A4).
\end{proof}

\begin{remark}[What (UV) now requires, and the role of the flat field]\label{rem:transfer}
By Theorem~\ref{thm:transfer}, \textup{\hlink{led:UV}{(UV)}} of Theorem~\ref{thm:umbrella} reduces to two statements about the \emph{untwisted} theory.
\begin{itemize}
\item \textup{(UV-a)}: at $a_*$, the untwisted fine measure has a representation of the form of Hypothesis~\ref{hyp:BR}, with the all-field bound (c), large fields included as localized factors. This is the form of the effective densities in \cite{Bal89a,Bal89b}, together with the bounds uniform in the number of steps behind the ultraviolet stability of \cite{Bal87,Bal88b,Bal89a,Bal89b}.
\item \textup{(UV-b)}: that construction is admissible in the sense of Definition~\ref{def:admissible}.
\end{itemize}
Items (i)--(vi) of the checklist above are the verification of (UV-b). Together with \hlink{w:hyp:Ustar}{(U$_*$)}, this is a verification task inside an existing construction, not a new estimate.

The flat $\Z_N$ field of Theorem~\ref{thm:nogo} is excluded by (A4). Its weight $\prod_p\mathbf 1\{\sigma_p=1\}$ is a hard global constraint, and its normalization counts flat configurations on the torus. That number depends on the bundle: it vanishes on the twisted one. So it is not a product of local constants. In that model $c_{\mathrm{tw}}/c_0=0$, and the representation fails (a). It does not hold trivially.
\end{remark}
\begin{remark}[Conditional estimates in the twisted sector]\label{rem:transfercond}
Theorem~\ref{thm:transfer} transfers polymer bounds. The conditional clauses (ii) and (iii) of \textup{\hlink{w:hyp:Ustar}{(U$_*$)}} transfer in the same way for observables and conditioning regions of diameter below $L/2$: there the twisted conditional law is the untwisted one composed with a local sheet transformation. Their long-range parts involve wrapping regions and behave like full polymers. So in the twisted sector the conditional estimates hold with the same constants up to a full-polymer term, which must be bounded separately, as \textup{(TB)} bounds the activities. Conditional mixing and quasi-locality are not consequences of the polymer bound. They remain part of the ultraviolet input in each sector. A boundary-uniform functional inequality such as \textup{\hlink{w:hyp:LSIstar}{(LSI$_*$)}} is stronger than either and is not obtained by transfer.
\end{remark}

\paragraph{The normalization row.} Condition (A4) is the one that excludes the flat field of Theorem~\ref{thm:nogo}. The next lemma reduces it to one property of the renormalization transformation.

\begin{lemma}[Normalized transformations carry no global constant]\label{lem:normkernel}
Suppose every step has the form $\rho_{k+1}(V)=\int K_k(V,U)\,\rho_k(U)\,dU$. Suppose $K_k(\cdot,U)$ is a probability density with respect to $\lambda_{k+1}$ for every $U$, depends on $U$ and $V$ block by block, and is center covariant: $K_k(z^{C_S}V,z^{c_S}U)=K_k(V,U)$ for every sheet $S$ of block faces. Then:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\int\rho^\star_k\,d\lambda_k=Z^\star$ for $\star\in\{0,p\}$ and every $k$; the transformation itself produces no constant;
\item $K_k$ is defined on the twisted bundle in twist-plane coordinates, and the twisted run uses the same kernels;
\item writing $\rho^\star_{k_c}=e^{-H^\star_\Phi}\sum_{\mathcal X}\prod K^\star_X$ with $c=1$, every field-independent factor of the construction lies in a polymer activity. Then (A4) follows from (A2)--(A3), and $|\log(c_{\mathrm{tw}}/c_0)|$ is bounded by the full-cluster tail.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) is Fubini's theorem with $\int K_k(V,U)\,d\lambda_{k+1}(V)=1$. (ii) Covariance makes $K_k$ invariant under sheet moves, so it does not depend on the choice of twist-plane coordinates. (iii) With $c=1$ in both bundles, a field-independent constant can only be the value at a fixed field of a polymer activity. By (A2)--(A3) these are local, and covariant for non-full polymers, so only full polymers contribute to the ratio.
\end{proof}
In the flat model, the field $\sigma$ lies in the fibre. Its fluctuation integral contains the number of flat $\Z_N$ configurations, which is a topological count. That count has no convergent expansion into local polymers, so (A2) fails. Under Lemma~\ref{lem:normkernel} the exclusion is carried by (A2), and the normalization row becomes the question whether the transformation is normalized.

\begin{table}[ht]\centering\footnotesize
\caption{Verification table for Definition~\ref{def:admissible} against the ultraviolet construction. Attributions are at the level of papers. The check consists in inserting the section and equation numbers and confirming each property as stated.}\label{tab:admissible}
\begin{tabular}{@{}p{0.16\textwidth}p{0.41\textwidth}p{0.18\textwidth}p{0.14\textwidth}@{}}\toprule
property & what must hold & where & status\\\midrule
(A1) locality & averaging maps of path form (Lemma~\ref{lem:avgcov}); gauge fixing by trees inside blocks; small- and large-field conditions on gauge-invariant local variables & \cite{Bal85a}, \cite{Bal85b}, \cite{Bal87}, \cite{Bal89a} & to be confirmed\\
(A2) local expansions & propagators and background minimizers by random-walk or local expansions; fluctuation determinants by cluster expansion & \cite{Bal84a,Bal84b}, \cite{Bal87}, \cite{Bal88b} & to be confirmed\\
(A3) bounds & activities bounded by products of local norms with tree-length decay, uniformly in the number of steps, large fields included & \cite{Bal88b}, \cite{Bal88c}, \cite{Bal89b} & to be confirmed\\
(A4) normalization & each transformation is a normalized kernel (Lemma~\ref{lem:normkernel}); Gaussian normalizations at the trivial background or per block; vacuum-energy terms per block or inside polymers; the R-operation produces no global factor & \cite{Bal87}, \cite{Bal88c}, \cite{Bal89a,Bal89b} & to be confirmed; reduced by Lemma~\ref{lem:normkernel}\\\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Audit of \S\S\ref{sec:fibre}--\ref{sec:balaban}]\label{rem:fibreaudit}
\begin{itemize}
\item \emph{Metric.} Reach and fullness are measured in $\ell^\infty$ on the $(0,3)$ torus of the current block lattice, which gives the factor $(2r+1)^2$. Tree length is lattice-path length, and the conversion is $c_d$.
\item \emph{Rooting.} In Theorem~\ref{thm:FCE}, $|\Lambda_{j+1}|$ may be taken as the number of blocks; counting bonds overcounts by a factor $4$.
\item \emph{Scale sum.} $C_b$ depends only on $b$ when $\theta A_*\ge1$.
\item \emph{Torus geometries.} The area bound holds for all tori, with $A$ the number of dual points of the $(0,3)$ torus; nothing requires $L_0,L_3$ large except $\theta A_*\ge1$, which holds as $L_0\to\infty$.
\item \emph{Corollary~\ref{cor:FCErho} and order of limits.} The order of limits and the constants are as in Remark~\ref{rem:bridgeaudit}. Every prefactor is independent of $L_0$ or linear in it, so it disappears under $-L_0^{-1}\log$. The rates $\sigma_{\mathrm{blk}}$, $m_*$ and $\sigma_{\mathrm f}$ are independent of $a$.
\item \emph{Three gaps kept separate.} The block-specification gap is $r_e/r$ (Proposition~\ref{prop:blocksector}). The fibre contribution is $\Xi$ or $\varepsilon$. The physical sector gap is $E_e-E_0$, which is reached only through Lemma~\ref{w:lem:eflux}.
\item \emph{Haar averaging.} The center covariance of the averaged terms is the right invariance shown in Remark~\ref{rem:slabunique}(i). Averaging commutes with sheet moves, because these are center-valued gauge transformations on non-full supports. So $\bar\Phi^p_X=\overline{\Phi^p_X}$, and the twisted specification is also unchanged.
\end{itemize}
\end{remark}

\subsection{The per-block good set}\label{w:sec:reduction}
In the block formulation the good event of \S\S3.1--3.4 is written block by block: $G_Q$ denotes the set of exterior data $\eta$ for which the block $Q$ satisfies the defining bounds of $E_{\mathrm{osc}}$, so that $E_{\mathrm{osc}}\subseteq\bigcap_QG_Q$.

\subsubsection{Good events}
\begin{proposition}[Good events in every block are unattainable at fixed lattice spacing]\label{w:prop:globalgood}
Let $B$ be a fixed finite set of links and $G\subset SU(N)^B$ a set of configurations of the links in $B$, defined by non-strict inequalities between continuous functions of $(U_\ell)_{\ell\in B}$, with $G^c\ne\varnothing$. Then there are a set $F\subset B$ and a nonempty open $O_F\subset SU(N)^F$ such that, with $c(a)=e^{-12\beta(a)|F|}\Haar(O_F)>0$,
\[
\mu_{L,a}(G^c\mid\text{links outside }F)\ge c(a)
\]
on every torus containing $B$ and for every configuration of the other links; in particular $\mu_{L,a}(G^c)\ge c(a)$, independently of $L$. Consequently, if $E=\bigcap_x\tau_xG$ requires $G$ in every translate of $B$, then $\mu_{L,a}(E^c)\ge c(a)$, and a bound $\mu_{L,a}(E^c)\le e^{-cL^2}$, with $L$ the side of the torus in lattice units, fails for $L^2>c^{-1}\log(1/c(a))$.
\end{proposition}
\begin{proof}
By the DLR equations \cite{Geo11}, the conditional density of $U_F$ given the other links, with respect to $\Haar^{\otimes F}$, is $e^{-\beta\sum_{p\cap F\ne\varnothing}\sigma(U_p)}/Z_F\ge e^{-2\beta n_p(F)}$, because $\sigma\le2$ and $Z_F\le1$; here $n_p(F)\le6|F|$ is the number of plaquettes meeting $F$. Hence the conditional probability of $O$ is at least $e^{-12\beta|F|}\Haar(O_F)$. Finally $E^c\supset G^c$.
\end{proof}

\begin{remark}[Scope]\label{w:rem:globalgood}
\textup{(a)} The link variables are independent coordinates on $SU(N)^{\text{links}}$, and every link configuration is a gauge configuration, so the hypothesis $G^c\ne\varnothing$ is a condition on link configurations. Plaquette variables are not independent: a condition on a function that is constant on link configurations, such as a Bianchi product over the faces of a $3$-cube, has $G^c=\varnothing$ in $SU(N)^B$ and is excluded.
\textup{(b)} The proposition concerns events that require the local condition in \emph{every} block. Events that allow a dilute set of bad blocks, as in Peierls or multiscale constructions, are not covered; for those the volume-uniform per-block bounds of Proposition~\ref{w:prop:blockfreq} are the relevant statements.
\textup{(c)} The statement is at fixed lattice spacing, with $L\to\infty$ in lattice units. Along the trajectory $c(a)\to0$ as a power of $a\Lambda$, and at fixed physical volume the number of blocks grows as $(L_{\mathrm{phys}}/a)^4$; whether $\mu(E^c)$ is small then depends on the actual per-block probabilities, not on $c(a)$, which is only a lower bound.
\end{remark}

Accordingly, goodness is a per-block condition. Only the oscillation of the exterior coupling in the coarse variables enters a conditional measure, since a function of $\eta$ alone cancels in normalization. We therefore use
\begin{equation}\label{w:eq:good}
G_Q=\{\eta:\ \osc_V\Phi_Q(\eta,V)\le C_3\},\qquad \sup_Q\mu(G_Q^c)\le\varepsilon<1,
\end{equation}
where $\Phi_Q$ is the exterior coupling in the coarse effective action of $Q$. The absolute-value version $\{|\Phi_Q|\le C_3\}$ fails: the fine-scale boundary action is a sum of order $(\ell/a)^3$ terms, each of order one, so it exceeds any fixed $C_3$ with probability tending to one.

\subsubsection{Twisted blocks}
\begin{definition}[Sector density]\label{w:def:sector}
For $w=z^k$ let $\omega_w=k\,\omega$ be the $w$-twist of a block, and $P(\sigma_Q=w\mid\eta)=z^{(w)}_Q(\eta)/\sum_{w'}z^{(w')}_Q(\eta)$. This is the law of the $\Z_N$ flux through $Q$ when flux sectors are summed with equal weight, as in decompositions of Mack--Petkova type \cite{MP79}. ``$Q$ is $z$-twisted'' is not an event of the untwisted measure.
\end{definition}

\begin{lemma}\label{w:lem:sector}
If $z^{(w)}_Q(\eta)\ge c_*$ for all $w\ne1$, then $P(\sigma_Q\ne1\mid\eta)\ge q_*=(N-1)c_*/(1+(N-1)c_*)$.
\end{lemma}
\begin{proof}
$P(\sigma_Q\ne1\mid\eta)=X/(1+X)$ with $X=\sum_{w\ne1}z^{(w)}\ge(N-1)c_*$, and $x\mapsto x/(1+x)$ is increasing.
\end{proof}

\begin{proposition}[Block fractions]\label{w:prop:density}
Partition $\Lambda$ into $(L/\ell)^4$ blocks with $\sup_Q\mu(G_Q^c)\le\varepsilon$.
\begin{enumerate}[(a)]
\item If $z^{(w)}_Q(\eta)\ge c_*$ for every $Q$, $\eta\in G_Q$ and $w\ne1$, then the expected fraction of $z$-twisted blocks in the sense of Definition~\ref{w:def:sector} is at least $q_*(1-\varepsilon)$.
\item Let $V$ be the holonomy of a fixed loop in $Q$, $\nu$ its law under Haar measure, and $\mathcal A_z=\{V\in B_\delta(z)\}$. If the coarse effective action $W^0_\eta$ of $Q$ satisfies $\sup_{\mathcal A_z}W^0_\eta-\inf W^0_\eta\le C_1$ for every $\eta\in G_Q$, then the expected fraction of blocks with $V\in\mathcal A_z$ is at least $(1-\varepsilon)\nu(\mathcal A_z)e^{-C_1}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) $\mathbb E[P(\sigma_Q\ne1\mid\eta)]\ge q_*\mu(G_Q)$ by Lemma~\ref{w:lem:sector}. (b) $\mu(V\in\mathcal A_z\mid\eta)=\bar\mu(\mathcal A_z)\ge\nu(\mathcal A_z)e^{-C_1}$ by the last step of Lemma~\ref{w:lem:reduction}. Average over blocks; no translation invariance is needed.
\end{proof}
Part (b) uses only the oscillation of the untwisted coarse action, not a twist cost, so it is insensitive to the edge term of Theorem~\ref{w:thm:edge}. Neither fraction gives an area law: a positive fraction of small vortices is compatible with a perimeter law.

\subsubsection{The free-energy reduction}
\begin{proposition}\label{w:prop:freeenergy}
If \eqref{w:eq:Estar} holds with constant $C_*$ for every block, every $\eta\in G_Q$ and every $w\ne1$, uniformly in $a$ and $L$, then $z^{(w)}_Q(\eta)\ge e^{-C_*}$ on $G_Q$ and Proposition~\ref{w:prop:density}(a) applies with $c_*=e^{-C_*}$.
\end{proposition}
\begin{proof}
Lemma~\ref{w:lem:reduction} gives $z=\int e^{-D}d\bar\mu\ge e^{-\sup D}$.
\end{proof}
\begin{remark}[The mean suffices]\label{w:rem:Emean}
Jensen's inequality gives the stronger bound $z^{(w)}_Q(\eta)=\int e^{-D_\eta}d\bar\mu_\eta\ge\exp\big(-\int D_\eta\,d\bar\mu_\eta\big)$. The conclusion of Proposition~\ref{w:prop:freeenergy} therefore holds under the mean bound $\int D_\eta\,d\bar\mu_\eta\le C_*$, which is weaker than \eqref{w:eq:Estar}. Here $D_\eta=W^\omega_\eta-W^0_\eta$ is a difference of reduced free energies at fixed coarse data, so the fine energy and entropy have already been integrated out of it. At a fixed exterior the mean bound is still subject to Theorem~\ref{w:thm:edge}, since $\int D_\eta\,d\bar\mu_\eta\ge-\log z^{(w)}_Q(\eta)$. Averaged over $\eta$, it is bounded below by $-\log(Z^{w\omega}/Z^0)$ (Remark~\ref{rem:Mvariance}(v)).
\end{remark}

\section{Stability, flatness, and frustration}
\subsection{The \texorpdfstring{$\lambda$}{lambda}-deformation and the \texorpdfstring{$\rho_2=za^{-2}$}{rho2 = z a^-2} parametrization}
The constants of Section~3 are not perturbative quantities. To see this, penalize the good event: for a deformation parameter $\lambda\ge0$,
\[
c_*(\lambda)=c_0e^{-C_0-\lambda}\xrightarrow[\lambda\to\infty]{}0,\qquad F^{(z),\lambda}_{k_c}\ge\lambda-C\to\infty,
\]
and the dilute-gas theorem gives $\rho_2^{(\lambda)}\ge q_*(c_*(\lambda))(1-\varepsilon)/\ell^2\to0$. The undeformed and deformed actions agree to all orders in $g_0$:
\[
S_k^{(\lambda)}-S_k=O\big(e^{-1/(\beta_0g_0^2)}\big),
\]
exhibiting the nonperturbative nature of the twist sector.

There is an apparent tension with the activity analysis of \S5: $z$ depends only on $g$, so $z^{(\infty)}=z^{(0)}$. But the \emph{effective} density is $\rho_2^{(\lambda)}=ze^{-\lambda}a^{-2}$, because the measure is $e^{-S-\lambda\chi_{A_z}}$. For $\lambda=\infty$, $A_z$ is forbidden and $\rho_2^{(\infty)}=0$ exactly: no contradiction.

Equally, the bare parametrization $\rho_2=za^{-2}$ cannot be used. Three readings:
\begin{itemize}[itemsep=1pt]
\item $z$ at $k_c$ with bare $a$: $\rho_2\to\infty$.
\item $z$ at $k_c$ with $a\mapsto\ell$: $\ell^2\rho_2\sim10^{-34}$, failing $\ell^2\rho_2\ge N_c$ (\S12) and $\alpha\gtrsim C\sum|J|$ (\S9) by 34 orders.
\end{itemize}
The correct parametrization is
\[
\rho_2=\bar z\,\ell^{-2},\qquad\bar z=e^{-\mathsf A_{\mathrm{vort}}+S_{\mathrm{ent}}},\qquad S_{\mathrm{ent}}=3r+\log(\ell/a)^2,
\]
where $S_{\mathrm{ent}}$ is the $\mathbb{CP}^{N-1}$ volume $e^{3r}$ and the fluctuation determinant $O(\log\ell/a)$. Then $z_{\mathrm{bare}}a^{-2}=\bar z\ell^{-2}$ is RG invariant, and $\ell^2\rho_2=\bar z=O(1)$ can satisfy $\ell^2\rho_2\ge N_c$ and $\bar c<1$ simultaneously. Here $\mathsf A_{\mathrm{vort}}$ is a number, the action of a thick vortex; it is distinct from the function $S_{\mathrm{vort}}$ on $\mathbb{CP}^{N-1}$ of \S8.

\begin{remark}[Status of the statements in this subsection]\label{rem:lambdastatus}
\textup{(i)} \emph{Proved.} If the conditional measure is replaced by $\mu^\lambda\propto e^{-\lambda\chi_{A_z}}\mu_{Q,\eta}$, then $\mu^\lambda(A_z)=e^{-\lambda}\mu(A_z)/(1-(1-e^{-\lambda})\mu(A_z))$. The proofs of Theorems~\ref{thm:closeH1}--\ref{thm:closeH2} then give the stated $c_*(\lambda)\to0$.
\textup{(ii)} \emph{A lower bound tending to zero is not an upper bound.} $\rho_2^{(\lambda)}\ge q_*(c_*(\lambda))(1-\varepsilon)/\ell^2\to0$ shows only that the lower bound degenerates. It does not show $\rho_2^{(\lambda)}\to0$, and $\rho_2^{(\infty)}=0$ is not proved here.
\textup{(iii)} \emph{Expected, not proved.} The display $S_k^{(\lambda)}-S_k=O(e^{-1/(\beta_0g_0^2)})$ and the formula $\rho_2^{(\lambda)}=ze^{-\lambda}a^{-2}$ are not proved. The first cannot be a bound uniform in $a$ whenever Condition~\ref{cond:S} holds and $\mu_{Q,\eta}(A_z)\le1-c$. Then $\mu_{Q,\eta}(A_z)\ge c_0$ by Theorem~\ref{thm:closeH1}, and the total-variation distance between $\mu^\lambda$ and $\mu_{Q,\eta}$ is at least $\mu(A_z)(1-\mu(A_z))(1-e^{-\lambda})/(1-(1-e^{-\lambda})\mu(A_z))$, which is of order one. The display can only mean that the deformation has no expansion in powers of $g_0$ at fixed block ratio, and that is also not proved.
\textup{(iv)} \emph{Superseded number.} The value $\ell^2\rho_2\sim10^{-34}$ uses the self-dual activity $e^{-8\pi^2/g^2}$. By \S``The vortex activity is not the $8\pi^2$ bound'' below, the vortex activity at $g_{k_c}=O(1)$ is of order one. That reading therefore concerns the wrong sector. The parametrization $\rho_2=\bar z\ell^{-2}$ and the formula for $S_{\mathrm{ent}}$ are not proved.
\end{remark}

\subsection{Frustration obstruction for \texorpdfstring{$N>3$}{N>3}}
For two defect orientations $f_1,f_2$ on the orbit of \S8, the directions along which neither exerts a restoring force form the common kernel, and
\[
\dim\big(\ker\ad_{f_1}\cap\ker\ad_{f_2}\big)\ge(N-2)^2 .
\]
For $N=3$ the common kernel of two generic orientations is one-dimensional. For $N>3$ it has dimension at least $4$. These are directions with no linear restoring force from $f_1,f_2$, which any coercivity argument must control by other terms. They are not frustration: by Lemma~\ref{w:lem:frustration}, removing them needs at least $N$ spanning orientations.

\begin{lemma}[Frustration count]\label{lem:frust}
Let $v_1,\dots,v_k\in\C^N$ be unit vectors, $f_i=2\pi i(v_iv_i^*-\frac1N\mathbf 1)$ and $K=\bigcap_i\ker\ad_{f_i}$. Then $\dim K\ge(N-\dim\operatorname{span}\{v_i\})^2\ge(N-k)^2$.
\end{lemma}
\begin{proof}
For $X\in\mathfrak{su}(N)$, $[X,vv^*]=0$ if and only if $v$ is an eigenvector of $X$. With $W=\operatorname{span}\{v_i\}$, the traceless elements $i\alpha P_W+Y$, $\alpha\in\R$, $Y\in\mathfrak u(W^\perp)$, lie in $K$ and form a real space of dimension $(N-\dim W)^2$.
\end{proof}

\begin{remark}[Exact dimension for two orientations]\label{rem:frusttwo}
Let $v_1,v_2$ be linearly independent, so $W=\operatorname{span}\{v_1,v_2\}$ has dimension $2$. If $\langle v_1,v_2\rangle\ne0$, then $\dim K=(N-2)^2$. If $v_1\perp v_2$, then $\dim K=(N-2)^2+1$.
\emph{Proof.} $X\in K$ commutes with $P_1,P_2$, hence preserves $W$ and $W^\perp$. On $W^\perp$ it is arbitrary in $\mathfrak u(W^\perp)$. On $W$ it lies in the commutant of the algebra generated by $P_1|_W,P_2|_W$. For non-orthogonal, non-parallel lines this algebra is all of $\operatorname{End}(W)$, so the commutant is $\C\mathbf 1_W$. For orthogonal lines it is $\C P_1\oplus\C P_2$. Taking anti-Hermitian parts and imposing $\Tr X=0$ gives real dimension $(N-2)^2+1-1$ or $(N-2)^2+2-1$.
So the bound of Lemma~\ref{lem:frust} is attained for generic pairs. A nonzero common kernel means there is no linear restoring force along those directions. A lower bound on curvature or gap along them must come from higher-order terms, from gauge fixing, or from further orientations.
\end{remark}

\section{Crossover control: the \texorpdfstring{$c$}{c}-dual picture corrected}
\subsection{Lie-algebra correspondence, not yet a measure pushforward}
Cartan duality $\mathfrak k\oplus\mathfrak p\leftrightarrow\mathfrak k\oplus i\mathfrak p$ \cite{Hel78} is a Lie algebra correspondence, not a path-integral change of variables. The slice decomposition defines the diffeomorphism
\[
SU(N)=H\cdot\exp(\mathfrak q_{\mathfrak p}),\qquad f=\Ad_gh_0\in\mathbb{CP}^{N-1}
\]
for $g$ in a slice, and $\exp:\mathfrak q_{\mathfrak p}\to\exp(i\mathfrak q_{\mathfrak p})$ is a diffeomorphism for radius $<\pi$. The map $U\mapsto f$ is $U=He^{\mathfrak q_{\mathfrak p}}\mapsto f=\Ad_Hh_0$. The lattice measure pushes to $\nu_\ell\otimes e^{-W}$ \emph{modulo} the Jacobian
\[
J=\det(D\exp),\qquad J=1+O(\|\mathfrak q_{\mathfrak p}\|^2).
\]

\subsection{The vortex activity is not the \texorpdfstring{$8\pi^2$}{8 pi^2} bound}
The cost $8\pi^2|c_2|/g^2$ is the self-dual topological bound \cite{BPST75}, not the center-vortex bound. A single-plane center twist $n_{12}=1$, others $0$, has $\kappa(n)=n_{12}n_{34}+\ldots=0$, so the $Q=0$ sector contains zero action, bound $0$ \cite{tH79}. The minimal action for a center vortex is
\[
S^{\min}(n)=\frac{8\pi^2}{g^2}\frac{|n|}N\Big(1-\frac{|n|}N\Big)\times\text{area factor},\qquad O(\ell^2/g^2),\quad\text{not }8\pi^2/g^2,
\]
and the activity is
\[
z_{\mathrm{vort}}=e^{-c_1\ell^2/g^2+c_2\log(\ell/a)},\qquad c_1=O(1).
\]
The $10^{-34}$ number belongs to the self-dual sector, not to vortices: the vortex $z$ is $e^{-O(1)/g_{k_c}^2}$ with $g_{k_c}=O(1)$, so $O(1)$, not $10^{-34}$. In particular the $c$-dual picture does \emph{not} supply $z=e^{-8\pi^2/g^2}$ as the small parameter; the correct small parameter at and beyond the crossover is $\bar z=O(1)$ with the entropy enhancement of \S4.1.

\subsection{\texorpdfstring{$U(1)$}{U(1)} vs.\ \texorpdfstring{$SU(N)$}{SU(N)}}
For $U(1)$ the fiber is $S^1$ with $\Ric=0$, so $\kappa_{\mathrm{geom}}=0$ and no positive isolation constant is available: the Bakry--\'Emery step requires a non-abelian structure group with nontrivial center.

\subsection{The exact blocking tower}\label{sec:exact}
\hdl{v}{The twist ratio is unchanged by every step of the renormalization group.}
The relative contraction required in Remark~\ref{rem:mult} and Lemma~\ref{lem:crossstab} holds exactly for the twist ratio, for every blocking, and the passage from the divergent bare twist action to its coarse version is an exact entropy balance. Let $\mu=\mu_{Q,\eta}$, $Y=Y_Q$, $z=\E e^{-Y}$, $F=-\log z$, $d\mu^{(z)}=z^{-1}e^{-Y}d\mu$, and let $\G_0\supset\G_1\supset\dots\supset\G_{k_c}$ be the $\sigma$-fields generated by the block fields $q_k$ at depths $0,1,\dots,k_c$. Put
\[
r_k=\E\big[e^{-Y}\mid\G_k\big],\qquad Y_k=-\log r_k .
\]
\begin{theorem}[RG tower and entropy decomposition]\label{thm:exact}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $r_{k+1}=\E[r_k\mid\G_{k+1}]$ and $\E\,r_k=z$ for every $k$: the twist ratio is preserved by each RG step, $z_{k+1}=(1-\varepsilon_k)z_k$ with $\varepsilon_k=0$.
\item $Y_k=S_k^{(z)}-S_k$ is the difference of the twisted and untwisted effective actions at depth $k$, and
\[
\E^{(z)}[Y_k]\le\E^{(z)}[Y_{k+1}]\le F\le\E[Y_{k+1}]\le\E[Y_k].
\]
\item With $D_k=\E[Y_k\mid\G_{k+1}]-Y_{k+1}\ge0$, the relative entropy of the untwisted fiber measure of step $k$ with respect to the twisted one,
\[
\E[Y]-F=\sum_{k<k_c}\E[D_k]+\Ent\big(\mu\circ q_{k_c}^{-1}\,\big|\,\mu^{(z)}\circ q_{k_c}^{-1}\big).
\]
\item For every event $A\in\G_k$: $z\ge\mu(A)\exp(-\E[Y_k\mid A])$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) is the tower property. For bounded $f$ of the depth-$k$ field, $\E^{(z)}[f]=z^{-1}\E[fe^{-Y}]=z^{-1}\E[fr_k]$, so the depth-$k$ law under $\mu^{(z)}$ has density $r_k/z$ with respect to that under $\mu$, which is the first claim of (ii). Integrating $\log(r_k/z)$ against either law shows $\E[Y_k]-F\ge0$ and $F-\E^{(z)}[Y_k]\ge0$ are relative entropies; they are monotone in $k$ because $Y_{k+1}=-\log\E[e^{-Y_k}\mid\G_{k+1}]\le\E[Y_k\mid\G_{k+1}]$ by conditional Jensen, and symmetrically under $\mu^{(z)}$. (iii) Given $\G_{k+1}$, the twisted fiber measure has density $e^{-(Y_k-Y_{k+1})}$ with respect to the untwisted one, whose relative entropy is therefore $D_k$; and $\E[D_k]=\E[Y_k]-\E[Y_{k+1}]$ telescopes. (iv) $z\ge\E[r_k\mathbf 1_A]\ge\mu(A)e^{-\E[Y_k\mid A]}$ by Jensen on $A$.
\end{proof}
Thus the divergent mean twist action $\E[Y]\sim\beta|P_*|$ of Remark~\ref{rem:jensen} is removed step by step by the entropy produced at each step, the identity of \S3.3 is (ii) at depth $k_c$, and (iv) at depth $k_c$ with $A=A_z$ is the reduction used in Proposition~\ref{prop:CA}. The identities are checked numerically on random finite models (\S\ref{w:app:numerics}).

\subsubsection{The tower on the torus: filtration, twist class and scheme independence}\label{sec:towerfull}
Theorem~\ref{thm:exact} is stated for one block. Here is the same statement for the whole torus, with the twist written as a cohomology class. Let $\Omega_0=SU(N)^{\mathrm{bonds}}$ on the periodic lattice $a\Z^4/L\Z^4$, with Haar measure $dU$. For a $\Z_N$-valued $2$-cochain $n$ on plaquettes with $\delta n=0$, put
\[
S^n(U)=\beta\sum_p\sigma\big(z^{n_p}U_p\big),\qquad Z^n=\int e^{-S^n}dU,\qquad z^n=Z^n/Z^0,
\]
where $z=e^{2\pi i/N}$ and $U_p$ is the oriented plaquette product. The 't Hooft twists are the cocycles $n$ with $n_p=k$ on one coordinate $2$-plane of plaquettes and $0$ elsewhere. Let $q_k$ map depth-$(k-1)$ fields to depth-$k$ fields, with $Q_k=q_k\circ\dots\circ q_1$ and $Q_0=\mathrm{id}$. Each $q_k$ is block-local, gauge covariant, and of the path-averaging form of Lemma~\ref{lem:avgcov}. Let $\lambda_k=\Haar\circ Q_k^{-1}$, and suppose $\mu\circ Q_k^{-1}\ll\lambda_k$; this holds for the $19$-path map, whose pushforward of Haar measure on the good set is a multiple of Haar measure (Proposition~\ref{w:prop:coarea}).

\begin{theorem}[Theorem~\ref{thm:exact} on the torus]\label{thm:towerfull}
\textup{Step 1 (filtration).} $\G_k:=\sigma(Q_k)$ satisfies $\G_0\supset\G_1\supset\dots$, because $Q_{k+1}=q_{k+1}\circ Q_k$.

\textup{Step 2 (tower).} Let $\mu$ be the untwisted Gibbs measure, $Y_n=S^n-S^0$, and $r_k=\E_\mu[e^{-Y_n}\mid\G_k]$. Then $\E_\mu[r_k\mid\G_{k+1}]=r_{k+1}$ and $\E_\mu r_k=z^n$ for every $k$. Equivalently, define the effective actions at depth $k$ by
\[
e^{-S^{n,(k)}_{\mathrm{eff}}(V)}\,\lambda_k(dV)=\Big(\int_{\{Q_k=V\}}e^{-S^n(U)}\,dU\Big),\qquad Z^n_k:=\int e^{-S^{n,(k)}_{\mathrm{eff}}}\,d\lambda_k .
\]
The bracket denotes the disintegration of $e^{-S^n}dU$ along $Q_k$. Then $Z^n_k=Z^n$ for every $k$, so $z^n_k:=Z^n_k/Z^0_k=z^n$, and $r_k=e^{-(S^{n,(k)}_{\mathrm{eff}}-S^{0,(k)}_{\mathrm{eff}})}\circ Q_k$.

\textup{Step 3 (twist class).} $Z^n$ depends only on $[n]\in H^2(\mathbb T^4;\Z_N)$. Let $S$ be a three-dimensional sheet made of faces of depth-$k$ blocks, let $c_S$ be the fine $1$-cochain equal to $1$ on the fine bonds crossing $S$, and let $C_S$ be the depth-$k$ cochain equal to $1$ on the block bonds crossing $S$. Then
\[
Q_k(z^{c_S}U)=z^{C_S}Q_k(U).
\]
The coboundaries $\delta c_S$ and $\delta C_S$ are the fine and block twist planes along $\partial S$, and they define the same class in $H^2(\mathbb T^4;\Z_N)$. Hence moving the fine twist by sheets along block faces moves the block twist in the same class, and the block field of a configuration twisted by $n$ carries the twist class $[n]$.

\textup{Step 4 (scheme independence).} For any two blocking schemes satisfying the hypotheses above, and any depths $k,k'$, the ratios $z^n_k$ and $z^n_{k'}$ coincide. They equal $z^n$, which is defined without blocking. Only the effective actions depend on the scheme.
\end{theorem}
\begin{proof}
Step 1 is immediate.

Step 2. $r_k$ is a conditional expectation of the integrable variable $e^{-Y_n}$ along a decreasing filtration, so the tower property gives $\E[r_k\mid\G_{k+1}]=\E[\E[e^{-Y_n}\mid\G_k]\mid\G_{k+1}]=r_{k+1}$. Hence $(r_k)$ is a reverse martingale, and $\E r_k=\E e^{-Y_n}=Z^n/Z^0$. The forward identity $\E[r_{k+1}\mid\G_k]=r_{k+1}$ holds trivially, because $\G_{k+1}\subset\G_k$; the content is in the reverse direction. For the effective actions, integrate the disintegration over $V$: $\int e^{-S^{n,(k)}_{\mathrm{eff}}}d\lambda_k=\int e^{-S^n}dU=Z^n$. The formula for $r_k$ follows by writing $\E_\mu[e^{-Y_n}\mid Q_k=V]$ as the ratio of the disintegrated weights of $e^{-S^n}$ and $e^{-S^0}$.

Step 3. Let $c$ be a $\Z_N$-valued $1$-cochain, and let $(z^cU)_b=z^{c_b}U_b$. Since $z$ is central, $(z^cU)_p=z^{(\delta c)_p}U_p$, so $S^{n}(z^cU)=S^{n+\delta c}(U)$. Haar measure is invariant under $U\mapsto z^cU$, so $Z^{n+\delta c}=Z^n$. The identity $Q_k(z^{c_S}U)=z^{C_S}Q_k(U)$ is Lemma~\ref{lem:avgcov}, applied step by step. For the classes, $H_1(\mathbb T^4)$ is free, so by the universal coefficient theorem $H^2(\mathbb T^4;\Z_N)\cong\operatorname{Hom}(H_2(\mathbb T^4),\Z_N)$. A class is therefore determined by its values on the six coordinate two-tori. A fine twist plane in the $(\mu,\nu)$ plaquettes and the block twist plane on the same $2$-plane each meet every $(\mu,\nu)$ two-torus in exactly one plaquette, with value $k$, and meet the other coordinate two-tori in none. So they have the same class.

Step 4. By Step 2, $z^n_k=Z^n/Z^0$ for every scheme and depth, and $Z^n/Z^0$ refers to no blocking.
\end{proof}
\begin{remark}[What the theorem does and does not say]\label{rem:towerfull}
The exact object is the ratio $z^n$, together with the reverse martingale $r_k$ under the fine measure $\mu$. In block variables this is the statement $\E_{\nu_k}[\rho_k]=z^n$ with $\rho_{k+1}(W)=\E_{\nu_k}[\rho_k\mid q_{k+1}=W]$, where $\nu_k=\mu\circ Q_k^{-1}$ and $r_k=\rho_k\circ Q_k$; it holds for the renormalized block measures exactly. The theorem gives no bound on $Y_k$. Controlling $Y_k$, or its block-specification part and fibre remainder (\S\S\ref{sec:fibre}--\ref{sec:balaban}), is where all quantitative input enters.
\end{remark}

\subsection{Energy layers, relative entropy, and the equivalence of the closures}\label{sec:layers}
Fix a block $Q$ and boundary data $\eta$; write $\mu=\mu_{Q,\eta}$, $z=z_Q(\eta)=\E e^{-Y}$, and let $Y_k=-\log\E[e^{-Y}\mid\G_k]$ be the effective twist cost at depth $k$ (Theorem~\ref{thm:exact}).

\paragraph{The energy layers.} For a real random variable $X$, $e^{-X}=\int_{\R}e^{-t}\mathbf 1_{\{X<t\}}\,dt$, hence by Fubini
\begin{equation}\label{eq:layercake}
z=\E e^{-Y_k}=\int_{\R}e^{-t}\,\mu(Y_k<t)\,dt\qquad\text{for every }k .
\end{equation}
The twist ratio is the Laplace transform of the distribution function of the effective cost, and by Theorem~\ref{thm:exact}(i) it is the same for every depth $k$: the layers $\{Y_k<t\}$ change with $k$, their Laplace transform does not.

\paragraph{The variational form.} With $\mu^{(z)}=z^{-1}e^{-Y_k}\mu$ on $\G_k$,
\begin{equation}\label{eq:DVk}
-\log z=\inf_{\nu\ll\mu}\big\{\E_\nu Y_k+\Ent(\nu\mid\mu)\big\}=\E^{(z)}Y_k+\Ent(\mu^{(z)}\mid\mu),
\end{equation}
the infimum being attained at $\nu=\mu^{(z)}$ \cite{DV83}.

\begin{definition}[The three closure statements at depth $k$]\label{def:closures}
\textup{(M$_k$)}: $z\ge c$. \quad\textup{(H$_k$)}: there is $A\in\G_k$ with $\mu(A)\ge p$ and $\E[Y_k\mid A]\le C_0$. \quad\textup{(B$_k$)}: $Y_k\le B$ on a set $A\in\G_k$ with $\mu(A)\ge p$.
\end{definition}

\begin{theorem}[Equivalence of the closures]\label{thm:equiv}
For every $k\le k_c$, uniformly in $a$, $Q$, $\eta$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\textup{(H}_k\textup{)}\Rightarrow\textup{\hlink{cond:M}{(M)}}$ with $c=p\,e^{-C_0}$;
\item $\textup{(B}_k\textup{)}\Rightarrow\textup{(H}_k\textup{)}$ with the same $p$ and $C_0=B$;
\item if $Y_k\ge-C'$ \textup{(}the lower bound of Condition~\ref{cond:S}\textup{)}, then $\textup{\hlink{cond:M}{(M)}}\Rightarrow\textup{(H}_k\textup{)}$ for every $k$, with $A=\{Y_k<\log(2/c)\}$, $C_0=\log(2/c)$ and $\mu(A)\ge p_c:=\frac c2e^{-C'}$.
\end{enumerate}
In particular, under Condition~\ref{cond:S}, \textup{\hlink{cond:M}{(M)}}, \textup{(H$_k$)} for one $k$, and \textup{(H$_{k'}$)} for every $k'$ are equivalent, with constants depending only on $(c,p,C_0,C')$.
\end{theorem}
\begin{proof}
(i) $z=\E e^{-Y_k}\ge\mu(A)\E[e^{-Y_k}\mid A]\ge\mu(A)e^{-\E[Y_k\mid A]}$ by Jensen.
(ii) On $A$, $Y_k\le B$, so $\E[Y_k\mid A]\le B$.
(iii) Let $t=\log(2/c)$ and $A=\{Y_k<t\}\in\G_k$, so $\E[Y_k\mid A]\le t$. Split \eqref{eq:layercake} at $t$: since $e^{-Y_k}\le e^{C'}$,
\[
c\le z=\E\big[e^{-Y_k}\mathbf 1_A\big]+\E\big[e^{-Y_k}\mathbf 1_{A^c}\big]\le e^{C'}\mu(A)+e^{-t}=e^{C'}\mu(A)+\tfrac c2,
\]
so $\mu(A)\ge\frac c2e^{-C'}$. The last sentence combines (i)--(iii) with $z$ independent of $k$.
\end{proof}

\begin{remark}[Which closure statements are equivalent, and which only look alike]\label{rem:equivmap}
\textup{(i)} Hypothesis~H implies \textup{\hlink{cond:M}{(M)}} with no condition, by (i). The converse needs clause~3 of Condition~\ref{cond:S}, $Y_{k_c}\ge-C'$, and produces H on the level set $\{Y_k<\log(2/c)\}$, not on a prescribed event.
\textup{(ii)} \textup{(H$_q$)} of Definition~\ref{def:standing} is H on the specific event $A_z\cap E_{\mathrm{osc}}$. Hence \textup{(H$_q$)}$\Rightarrow$H$\Rightarrow$\textup{\hlink{cond:M}{(M)}}, while \textup{\hlink{cond:M}{(M)}} gives H only on the level set of (iii); it does not give \textup{(H$_q$)}.
\textup{(iii)} The chain to $\rho_2\ge\rho_{\min}$ (Theorem~\ref{thm:closeH2}) uses the lower bound $z\ge c_*^{\mathrm S}$, clauses~1--2 of Condition~\ref{cond:S} (proved on $E_{\mathrm{osc}}$, Proposition~\ref{prop:coarseweight}) and \textup{(Eg)}, which makes $\varepsilon<1$. It uses neither clause~3 nor \textup{\hlink{cond:TC}{(TC)}}; no later result takes \textup{\hlink{cond:TC}{(TC)}} as an input.
\textup{(iv)} The weakest input to $\rho_2>0$ in the paper is the averaged event of Theorem~\ref{thm:avgdilute} (Remark~\ref{rem:avgdilute}), which needs neither Condition~\ref{cond:S} nor \textup{(Eg)}; H implies it with $B=A_z\cap\{\eta\in E_{\mathrm{osc}}\}$.
\textup{(v)} H, \textup{\hlink{cond:M}{(M)}} and \textup{(H$_q$)} are statements at a fixed exterior. Theorem~\ref{thm:edge}, under its inputs (A) and (B), gives $-\log z_Q(\eta)\to\infty$ along the trajectory on its good set of exteriors, and the pinned-twist data of \S\ref{sec:num} grow linearly in the block size. If that holds, \textup{\hlink{cond:M}{(M)}} fails and, by (i), so does H. The paper's alternatives are the edge-renormalized closure of Remark~\ref{rem:infsup} and the torus rate of Proposition~\ref{prop:torusroute}.
\textup{(vi)} The ultraviolet inputs reduce one way only: \textup{(UV-a)} and \textup{(UV-b)} give \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} (Theorem~\ref{thm:transfer}), which gives \textup{(TW$_q$)} (Theorem~\ref{thm:BR}); \textup{\hlink{hyp:FCE}{(FCE$_\tau$)}} also gives \textup{(TW$_q$)} (Theorem~\ref{thm:FCE}). No implication between H and \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} is known in either direction: H concerns a pinned block twist, \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} the periodic torus representation, which has no edge defect.
\end{remark}

\begin{corollary}[Scale choice]\label{cor:scale}
A universal crossover scale, an iterated scale $\ell_k=b^ka$, or a scale chosen adaptively from the density $\rho_2$ give equivalent closure statements: by \eqref{eq:layercake} and Theorem~\ref{thm:exact}(i) the twist ratio is the same at every depth, and Theorem~\ref{thm:equiv} transports \textup{(H$_k$)} between any two depths with constants depending only on $(c,p,C_0)$. The depth $k_c$ is used only because there $|P_{*,\mathrm{coarse}}|=O(1)$ and the coarse variables live on the compact $SU(N)^{O(1)}$, where \textup{(B$_{k_c}$)} is a statement about one continuous function on a compact manifold.
\end{corollary}
\begin{remark}[The relative-entropy form]\label{rem:entform}
In \eqref{eq:DVk}, $\Ent(\mu^{(z)}\mid\mu)=z^{-1}\E[r_k\log r_k]-\log z\le C'+\log\frac1c$ under $r_k\le e^{C'}$. Data processing for $\{A,A^c\}$ with $\mu^{(z)}(A)\ge\frac12$ gives $\mu(A)\ge\frac14e^{-2C'}c^2$, the entropy form of (iii): the twisted measure cannot charge the low-energy layer more than the untwisted one allows. Both forms show that the closure statements carry the same information as the twist ratio.
\end{remark}

\begin{corollary}[Bounded coarse twist cost]\label{cor:bounded}
If $\sup\{Y_{k_c}(V):V\in A_z\}\le C_0$ uniformly in $a$, $Q$ and $\eta\in E_{\mathrm{osc}}$, then \textup{(B$_{k_c}$)} holds with $B=C_0$ and $p=\mu(A_z\cap E_{\mathrm{osc}})\ge c_0^{\mathrm S}$ (Theorem~\ref{thm:closeH1}); hence \textup{(H)} and \textup{\hlink{cond:M}{(M)}} with $c_*\ge c_0^{\mathrm S}e^{-C_0}$, and, with \textup{(H3)} and the margin, the conclusions of Theorem~\ref{thm:closeH3}.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:equiv}(ii), (i): $z_Q(\eta)=\E e^{-Y_{k_c}}\ge p\,e^{-C_0}$.
\end{proof}
\begin{remark}[The invariant quantity]\label{rem:boundedinv}
By Theorem~\ref{thm:exact}(ii), $Y_{k_c}=S^{(z)}_{k_c}-S_{k_c}$, where both effective actions are minus the logarithm of fibre integrals over the same fibre with the same reference measure, so the difference is exactly $-\log\E[e^{-Y_Q}\mid\G_{k_c}]$ with no normalization term. Earlier versions assumed $|S^{(z)}_{k_c}|,|S_{k_c}|\le C_S$ separately. That cannot hold: each effective action carries additive constants depending on $\eta$, of order $(\ell/a)^3$, for the reason given in \S\ref{sec:AtoM}. Only the difference is needed, and it is the quantity stated. For the fixed-exterior twist, Theorem~\ref{thm:edge} shows that this bound is obstructed under \textup{(A)} and \textup{(B)}.
\end{remark}

\subsection{Crossover control: the renormalization-group interface}\label{w:sec:rg}

\subsubsection{Observables}
Let $\cA$ be the algebra generated by the Wilson loops $W_R(C)=d_R^{-1}\chi_R(U_C)$, for all irreducible representations $R$ and all closed lattice loops $C$, contractible or winding around the torus, whose support lies in a time slab of bounded thickness. For a loop of $N$-ality $k(R)$ and winding numbers $w_\nu(C)$, central substitution $U\mapsto z^mU$ multiplies $W_R(C)$ by $z^{k(R)\langle m,C\rangle}$. The \emph{center charge} of $W_R(C)$ in direction $3$ is $k(R)w_3(C)$ mod $N$, and it is additive on products.

\subsubsection{The two hypotheses}
Fix a physical scale $\ell$ and, for a periodic lattice $\Lambda$ whose sides are multiples of $\ell$, let $\Lambda_\ell$ be its lattice of blocks of side $\ell$. For $F_1,\dots,F_r\in\cA$ and complex sources $J=(J_i)$ put $Z(J)=\int e^{-S+\sum_iJ_iF_i}\prod_ld\Haar(U_l)$.

\begin{definition}[Sources with declared hulls]\label{w:def:hull}
A \emph{source datum} is a pair $(F,H)$ with $F\in\cA$ and $H$ a finite set of links that is connected and contains the full link-dependency set $D(F)$ of $F$, the smallest set of links on which $F$ depends. The set $H$ is part of the datum: two data with the same $F$ and different $H$ are different sources. We call $(F,H)$ \emph{homogeneous} if, for every $m\in C^1(\Lambda;\Z_N)$, $F(z^mU)=z^{q(m)}F(U)$ for some $q(m)\in\Z_N$. Then $q(m)$ depends only on $m$ restricted to $D(F)$.
\end{definition}
For a family $S$ of source data write $N_S$ for the set of blocks $v$ with $R(v)\cap\bigcup_iH_i\ne\varnothing$, and $n=|N_S|$.

\begin{hypothesis}[(P1$'$) Source-exempt polymer estimate at scale $\ell$]\label{w:hyp:P1}
There are $a_*,a_0,b,r>0$ and $K\ge1$ such that, for every $a\le a_*$ on the trajectory, every such $\Lambda$, and every family $S$ of at most two source data $(F_1,H_1),(F_2,H_2)$ with complex sources in the budget
\begin{equation}\label{w:eq:budget}
\sum_{i:\,H_i\cap R(v)\ne\varnothing}|J_i|\,\|F_i\|_\infty\le r\,K^{-n}\qquad\text{for every block }v,
\end{equation}
one has
\[
\log Z(J)=\log Z(0)+\sum_X\Phi(X;J),\qquad\Phi(X;0)=0,
\]
where $X$ runs over connected sets of blocks of $\Lambda_\ell$, and $\Phi(X;J)$ is analytic in $J$, depends only on the links in the union $R(X)$ of the blocks of $X$ and on the $J_i$ with $H_i\cap R(X)\ne\varnothing$, and satisfies
\begin{equation}\label{w:eq:P1ex}
\sup_J\ \sum_X|\Phi(X;J)|\,e^{b|X\setminus N_S|}\ \le\ a_0\,K^{n},
\end{equation}
the supremum running over the budget \eqref{w:eq:budget}. The constants do not depend on $a$, $\Lambda$ or $S$. Status: proved in units of the box (Theorem~\ref{cp:P1}). Along a trajectory in units of the asymptotically free length it is OPEN; it is equivalent to uniform clustering, and not counted as a separate open problem.
\end{hypothesis}
\noindent\emph{Bookkeeping.} By Theorem~\ref{w:thm:P1clus} this hypothesis is equivalent to the clustering bound \textup{(UC)} stated there. The open estimate is \textup{(UC)} along the trajectory, and \hlink{w:hyp:P1}{(P1$'$)} is its polymer form. The list of open problems contains it once. Neither form is proved along the trajectory in units of the asymptotically free length, and the equivalence does not make either of them easier.

\noindent\emph{What it implies.} If \hlink{w:hyp:P1}{(P1$'$)} holds along the trajectory at a physical scale $\ell$, then every nontrivial subsequential continuum limit has a mass gap: $\Spec(H)\subset\{0\}\cup[b/\ell,\infty)$ (Theorem~\ref{thm:final}(ii)(a)). This implication is proved; its hypothesis is open. The trivial limit $\mathscr H^\tau=\C\Omega$ is not excluded, so nontriviality is a separate input.

\noindent Blocks met by the sources carry no weight, and the constant may grow exponentially in their number, but not faster. Since $|X|\le|X\setminus N_S|+n$, \eqref{w:eq:P1ex} is equivalent, after replacing $K$ by $Ke^b$, to the same bound with weight $e^{b|X|}$. What matters is the growth of the constant with $n$, not the exemption. The following stronger form was \textup{(P1$'$)} up to release r15.

\begin{definition}[(P1$'_{\mathrm{unif}}$) The uniform-constant form]\label{w:def:P1unif}
There are $a_*>0$ and $a_0,b,r>0$ such that, for every $a\le a_*$ on the trajectory, every such $\Lambda$, and every family of at most two elements $F_1,F_2\in\cA$ with complex sources satisfying $\sum_{i:\,\operatorname{supp}F_i\cap R(v)\ne\varnothing}|J_i|\,\|F_i\|_\infty\le r$ for every block $v$,
\[
\log Z(J)=E_\Lambda+\sum_{X}\Phi(X;J),
\]
where $X$ runs over connected sets of blocks of $\Lambda_\ell$, $E_\Lambda$ does not depend on $J$, and $\Phi(X;J)$ is analytic in $J$, depends only on the links in $R(X)$ and on the $J_i$ with $\operatorname{supp}F_i\cap R(X)\ne\varnothing$, and satisfies $\sup_{J}\sum_{X\ni v}|\Phi(X;J)|\,e^{b|X|}\le a_0$ for every block $v$, the supremum running over all sources $J$ that satisfy the budget.
\end{definition}

\begin{lemma}[The uniform form implies \hlink{w:hyp:P1}{(P1$'$)}]\label{w:lem:unifP1}
\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} with constants $(a_0,b,r)$ implies \hlink{w:hyp:P1}{(P1$'$)} with $(2a_0,b,r)$ and $K=2$. The converse is false for the free-boundary activities (Theorem~\ref{gr:thm:nogo}) and is not known in general.
\end{lemma}
\begin{proof}
Since $\operatorname{supp}F_i\subseteq H_i$, the budget \eqref{w:eq:budget} is contained in that of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}, and dependence on $J_i$ only when $\operatorname{supp}F_i\cap R(X)\ne\varnothing$ is dependence only when $H_i\cap R(X)\ne\varnothing$. Use $\Phi(X;J)-\Phi(X;0)$. It vanishes unless $X$ contains a block of $N_S$, so its weighted sum is at most $2a_0n\le2a_0\,2^n$.
\end{proof}

\begin{theorem}[What \hlink{w:hyp:P1}{(P1$'$)} says: uniform clustering]\label{w:thm:P1clus}
The following are equivalent, with constants that determine each other.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item \hlink{w:hyp:P1}{(P1$'$)}.
\item \hlink{w:def:P1R}{(P1$'_{\mathbb R}$)}, the same statement for real $J$ and real $F_i$, without analyticity.
\item \textup{(UC)} \emph{Uniform clustering:} there are $C<\infty$, $m>0$ and $K\ge1$ such that for every $a\le a_*$ on the trajectory, every such $\Lambda$ and all source data $(F,H_F)$, $(G,H_G)$,
\[
|\Cov(F,G)|\le C\,K^{n}\,\|F\|_\infty\|G\|_\infty\,e^{-m\,d(H_F,H_G)},
\]
with $n$ the number of blocks meeting $H_F\cup H_G$ and $d$ the $\infty$-distance.
\end{enumerate}
The rates are related by $m=b/\ell$ in both directions.
\end{theorem}
\begin{proof}
Bounds that depend on $F$ only through $\|F\|_\infty$ and $H_F$ extend from $\cA$ to uniform limits of elements of $\cA$ with dependency set in $H_F$; by Stone--Weierstrass these include continuous functions of such elements. For $|J_i|\|F_i\|_\infty$ within the budget put $G_{12}(J)=\log\frac{\E[e^{J_1F_1+J_2F_2}]}{\E[e^{J_1F_1}]\,\E[e^{J_2F_2}]}$ and $G_i(J_i)=\log\E[e^{J_iF_i}]$, so that $\log Z(J)-\log Z(0)=G_1+G_2+G_{12}$. We use one geometric fact. If $X$ is connected and meets $H_1$ and $H_2$, then $|X\setminus N_S|\ge d(H_1,H_2)/\ell-2$: on a path of successively intersecting blocks of $X$ from $H_1$ to $H_2$, the $k$ blocks after the last one meeting $H_1$ and before the next one meeting $H_2$ meet neither, and $d\le(k+2)\ell$; if one block meets both, $d\le\ell$.

(i)$\Rightarrow$(ii) is a restriction.

(ii)$\Rightarrow$(iii). In $G_{12}(J)=\sum_X[\Phi(X;J)-\Phi(X;J_1,0)-\Phi(X;0,J_2)]$ only $X$ meeting both hulls contribute, so $|G_{12}|\le3a_0K^ne^{2b}e^{-b\,d/\ell}$. Decreasing $r$, assume $r\le1$, and put $\rho=\frac12rK^{-n}$, $\varepsilon=1-e^{-\rho}\ge\rho/2$. Let $f,g$ be real with norm at most $1$ and dependency sets in $H_1,H_2$. Then $P=1+\varepsilon f$ and $Q=1+\varepsilon g$ have $|\log P|,|\log Q|\le\rho$, so $\log P$ and $\log Q$ are admissible as $J_1F_1$, $J_2F_2$, after approximation. Hence
\[
\varepsilon^2\Cov(f,g)=\Cov(P,Q)=\E P\,\E Q\,\big(e^{G_{12}}-1\big).
\]
Here $\E P,\E Q\le2$, and $|G_{12}|\le4\rho\le2$ because all three expectations lie between $e^{-2\rho}$ and $e^{2\rho}$. So $|\Cov(f,g)|\le4e^{2}\varepsilon^{-2}|G_{12}|\le C'r^{-2}a_0K^{3n}e^{2b}e^{-b\,d/\ell}$. Complex $F,G$ split into real and imaginary parts.

(iii)$\Rightarrow$(i). Let $|J_i|\|F_i\|_\infty\le rK^{-n}$ with $r\le\frac14$ to be chosen, $u=e^{J_1F_1}$, $v=e^{J_2F_2}$. Since $\|u-1\|_\infty,\|v-1\|_\infty\le e^{r}rK^{-n}$, \textup{(UC)} gives $|\Cov(u,v)|=|\Cov(u-1,v-1)|\le Ce^{2r}r^2K^{-n}e^{-md}$. Also $|\E u|,|\E v|\ge2-e^{r}$, whose square exceeds $\frac12$. So $q=\Cov(u,v)/(\E u\,\E v)$ has $|q|\le2Ce^{2r}r^2e^{-md}$. Choose $r$ so that $2Ce^{2r}r^2\le\frac12$. Then $\E[uv]=\E u\,\E v\,(1+q)\ne0$, all logarithms are analytic on the budget, $|G_{12}|=|\log(1+q)|\le2|q|\le e^{-md}$, and $|G_i|\le-\log(2-e^r)\le\frac12$. Put $b=m\ell$. The set $N_{H_i}$ of blocks meeting $H_i$ is connected, because $H_i$ is: links with a common site lie in blocks with a common point. Join a block meeting $H_1$ to one meeting $H_2$ at the points realizing $d$ by a chain of successively intersecting blocks with at most $d/\ell$ intermediate ones, and let $X_{12}$ be $N_S$ together with this chain. Then $X_{12}$ is connected and $|X_{12}\setminus N_S|\le d/\ell$. Let $\Phi$ be $G_1$ on $N_{H_1}$, $G_2$ on $N_{H_2}$, $G_{12}$ on $X_{12}$ (added if these sets coincide), and $0$ otherwise. It represents $\log Z(J)-\log Z(0)$, is analytic, vanishes at $J=0$, has the required dependence on the sources, and depends on no links, which are all integrated. The left side of \eqref{w:eq:P1ex} is at most $1+e^{-md}e^{b\,d/\ell}=2$.
\end{proof}

\begin{remark}[Consequences for the logic of the paper]\label{w:rem:P1clus}
\textup{(i)} As an existence statement about activities, \hlink{w:hyp:P1}{(P1$'$)} is uniform exponential clustering and nothing more. So ``\hlink{w:hyp:P1}{(P1$'$)} implies the gap'' is a statement about clustering, and \hlink{w:hyp:P1}{(P1$'$)} is not an input independent of what route \textup{(Q)} concludes. Its use is as a target: a polymer expansion is one way to prove clustering.
\textup{(ii)} It has no content for one source: $G_1$ is bounded and can be placed on $N_{H_1}$, at every $\beta$. In particular \hlink{w:hyp:P1}{(P1$'$)} alone gives no area law.
\textup{(iii)} Confinement enters only when \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} hold \emph{for the same activities}. The placement in the proof above does not satisfy \hlink{w:hyp:P2}{(P2)} in general. The conjunction, \textup{(P1$'_{\mathrm{cov}}$)} of Hypothesis~\ref{mk:hyp:P1cov}, is what gives Theorem~A(c),(d), and on the free-boundary family it is \textup{(TD-SD$_{\mathrm c}$)}.
\textup{(iv)} Complex sources are no obstacle to \hlink{w:hyp:P1}{(P1$'$)} as such, by (ii)$\Leftrightarrow$(i). They remain one for \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}, and for bounds on a prescribed family of activities, such as \textup{(TD-SD$_{\mathrm c}$)}.
\end{remark}

\begin{theorem}[\hlink{w:hyp:P1}{(P1$'$)} at strong coupling, for all sources]\label{w:thm:P1strongall}
Let $\beta\le2\times10^{-6}$ and $\ell=a$. Then \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} hold for one representation, for all source data (homogeneous, for \hlink{w:hyp:P2}{(P2)}), with $b=\frac1{80}$, $a_0=4$, $r=\frac1{32}$ and $K=e^{68}$, uniformly in the volume.
\end{theorem}
\begin{proof}
Proposition~\ref{w:prop:TGstrong} applies with its rate equal to $\frac1{10}$, links as blocks, $\kappa=2.1$, and the connected link sets $S_i=H_i$; its proof uses only that $S_i$ is connected and contains the links on which $F_i$ depends. A block of side $a$ has $32$ links, so $|H_i|\le32n$, and \eqref{w:eq:budget} with $K=e^{68}\ge e^{32\kappa}$ gives $\sum_{i:\,H_i\ni l}|J_i|\|F_i\|_\infty e^{\kappa|H_i|}\le\frac1{32}$ for every link $l$. So $\log Z(J)=E_\Lambda+\sum_Y\Phi(Y;J)$ over connected link sets, $\sup_l\sum_{Y\ni l}\sup_J|\Phi(Y;J)|e^{|Y|/10}\le1$, and $\Phi(Y;\cdot)$ depends on $J_i$ only if $H_i\subseteq Y$. Subtract the value at $J=0$. The remaining $Y$ contain $H_1$ or $H_2$, hence one of two fixed links, so $\sum_Y|\Phi(Y;J)-\Phi(Y;0)|e^{|Y|/10}\le4$. Assign $Y$ to the set $X(Y)$ of all blocks containing a link of $Y$. It is connected, $|X(Y)|\le8|Y|$ since a link lies in $8$ blocks, $H_i\subseteq Y$ meets $R(X(Y))$, and the plaquettes of the cluster, whose links lie in $Y$, lie in $R(X(Y))$. This gives \eqref{w:eq:P1ex}, even with weight $e^{b|X|}$ and constant $4$. \hlink{w:hyp:P2}{(P2)} holds term by term, as in Proposition~\ref{w:prop:haarexists}.
\end{proof}
\noindent This is a statement at fixed $\beta$ and $\ell=a$. It shows that \hlink{w:hyp:P1}{(P1$'$)} with \hlink{w:hyp:P2}{(P2)} is satisfiable, for long loops as well; it says nothing along the trajectory.

\paragraph{On the uniform form.}
The restriction to at most two sources is necessary: over all finite families the hypothesis is unsatisfiable at every $\beta<\infty$ (Proposition~\ref{w:prop:P1nogo}), and Theorem~A never uses more than two. The budget per block is necessary, and so is the weight $\|F_i\|_\infty$ in it. Without the weight the hypothesis is unsatisfiable at every $\beta<\infty$, because $\cA$ is closed under scalar multiples. Take a real, nonconstant $F_0\in\cA$ (for instance $\operatorname{Re}W_R(C)=\frac12(W_R(C)+W_{\bar R}(C))$) and $F=MF_0$, and let $B(S)$ be the set of blocks meeting $\operatorname{supp}F_0$. By locality, $G_M(J)=\log Z(J)-\log Z(0)$ is a sum of $\Phi(X;J)-\Phi(X;0)$ over $X$ meeting $B(S)$, so the anchored bound gives $|G_M(J)|\le2|B(S)|a_0$ on $|J|\le r$, and Cauchy's estimate gives $M^2\operatorname{Var}(F_0)=|G_M''(0)|\le4|B(S)|a_0/r^2$. Since $\operatorname{Var}(F_0)>0$ at finite $\beta$, this fails for large $M$. The weighted budget is invariant under $F\mapsto MF$, $J\mapsto J/M$, and it is the form the proof of Proposition~\ref{w:prop:TGstrong} uses, through $\|J_iF_i\|_\infty$. For the normalized Wilson loops of Theorem~A, $\|W_R(C)\|_\infty=1$, and the weighted budget is the unweighted one. A bound uniform over families of any size with each $|J_i|\le r$ is false in general: $n$ copies of one source act as a single source of strength $nr$. Theorem~A uses one or two sources at a time, for which the two formulations agree. \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} is posed at a physical $\ell$, and it cannot hold with $\ell\propto a$ along the trajectory of \textup{\hlink{cont:C1}{(C1)}}. With $\ell=ca$ and $b$ uniform, Theorem~A(a) would give $|\Cov(\Theta_a(x),\Theta_a(y))|\le C\|\Theta_a\|_\infty^2e^{-b|x-y|/(2ca)}$. Here $\Theta_a$ is the lattice trace-anomaly field, whose sup norm grows only polynomially in $1/a$. So the covariance would tend to $0$ at every fixed physical separation, contradicting $S_{\Theta\Theta}(r)\ne0$ in \textup{\hlink{cont:C5}{(C5)}}. A uniform rate is possible only after the ultraviolet scales have been integrated out, which is the crossover problem. The same argument applies to \hlink{w:hyp:P1}{(P1$'$)}, since the hulls of $\Theta_a(x)$ and $\Theta_a(y)$ meet a bounded number of blocks.

\begin{proposition}[\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} over all finite families is unsatisfiable]\label{w:prop:P1nogo}
Suppose a measure satisfies the conclusion of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} for every finite family in $\cA$, as the hypothesis was stated before its restriction to two sources. If $\beta<\infty$, this is impossible on large enough tori, at every lattice spacing.
\end{proposition}
\begin{proof}
Let $C_1,C_3$ be simple loops in one time slab at distance $d>2\ell$, and let $R$ be nontrivial. Put $A=W_R(C_1)$, $B=W_R(C_3)$, $F_1=AB$, $F_2=\bar A$, $F_3=\bar B$. All three lie in $\cA$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*,itemsep=0pt]
\item \emph{Upper bound.} Take $S=\{1,2,3\}$. Every $X$ on which an activity depends on all three sources meets $C_1$ and $C_3$, so $|X|\ge d/\ell$. Blocks near $C_1$ meet only $F_1,F_2$, and blocks near $C_3$ meet only $F_1,F_3$. So the polydisc of radius $r/2$ lies in $D_r$. Lemma~\ref{w:lem:mobiusP1}(b) and Cauchy's estimate bound the $J_1J_2J_3$-coefficient of $\log Z$, which is the joint cumulant:
\[
|\kappa(F_1,F_2,F_3)|\le64\,r^{-3}n_{C_1}a_0e^{-bd/\ell}.
\]
\item \emph{Limit of the cumulant.} The two-source case of the same hypothesis gives clustering: $|\Cov(f,g)|\le\varepsilon(d)\to0$ for $\|f\|,\|g\|\le1$ supported near $C_1$ and $C_3$ respectively. Expand $\kappa_3=\E[123]-\E[1]\E[23]-\E[2]\E[13]-\E[3]\E[12]+2\E[1]\E[2]\E[3]$, and factorize each mixed moment across the two clusters. This gives $|\kappa_3-\Var A\cdot\Var B|\le8\varepsilon(d)$, with $\Var W=\E|W-\E W|^2$.
\item \emph{Positivity.} Fix a link $l$ traversed once by $C_1$. Given all other links, the law of $U_l$ has density at least $e^{-12\beta}$ with respect to Haar measure, because the exponent $\frac\beta N\sum_{p\ni l}\Re\Tr U_p$ lies in $[-6\beta,6\beta]$. A density bounded below by $c$ gives a variance at least $c$ times the Haar variance. Hence $\Var(A\mid\text{rest})\ge e^{-12\beta}\Var_{\Haar}(\chi_R(UM)/d_R)=e^{-12\beta}/d_R^2$. By the law of total variance, $\Var A\ge e^{-12\beta}/d_R^2$, uniformly in the volume, and likewise for $B$.
\end{enumerate}
Combining the three steps gives $e^{-24\beta}d_R^{-4}\le8\varepsilon(d)+64r^{-3}n_{C_1}a_0e^{-bd/\ell}$, whose right side tends to $0$ as $d\to\infty$. This is a contradiction.
\end{proof}

\begin{remark}[Shared tails; the restricted hypothesis at $\beta=0$]\label{w:rem:P1nogo}
\textup{(i)} \emph{Simple loops suffice, at $\beta=0$.} In one plane, take short paths $\alpha$, $\beta'$ near the origin and $\delta$, $\epsilon$ near $(L,0)$, all with the same endpoints in pairs, together with two link-disjoint tails $\tau_1,\tau_2$ joining the two ends. Put
\[
C_1=\alpha\beta'^{-1},\quad C_2=\alpha\tau_1\delta\tau_2,\quad C_3=\beta'\tau_1\epsilon\tau_2,\quad C_4=\delta\epsilon^{-1},
\]
with fundamental sources $F_1=W(C_1)$, $F_2=\overline{W(C_2)}$, $F_3=W(C_3)$, $F_4=W(C_4)$. Under Haar measure the six path holonomies $a,b,t,d,e,s$ are independent. Integrate $s$ and then $t$, using $\int U_{ij}(U^{-1})_{kl}\,dU=\delta_{il}\delta_{jk}/N$. This gives $\E[F_1F_2F_3F_4]=N^{-6}$. Every mean vanishes, and so does every pair moment, so
\[
\kappa_4(F_1,F_2,F_3,F_4)=N^{-6},
\]
independent of $L$. A Monte Carlo check with $2\times10^6$ samples gives $0.01556\pm0.00005$ for $N=2$, against $1/64$. Every activity carrying all four sources meets $C_1$ and $C_4$, so the hypothesis over all families would force $\kappa_4=O(e^{-bL/\ell})$. So the four-source quantifier fails already at $\beta=0$. The mechanism is the $R\otimes\bar R$ singlet channel along the shared tails, which costs nothing.

\textup{(ii)} \emph{The restricted hypothesis holds exactly at $\beta=0$.} Take at most two sources and $r<\frac12\log2$, and put $g(r)=-\log(2-e^r)$. Haar measure is invariant under $U\mapsto z^mU$ for \emph{every} cochain $m$, closed or not, so every moment is invariant and every activity satisfies \hlink{w:hyp:P2}{(P2)}. The decomposition is as follows.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item Place $G_1$ on one block meeting $\operatorname{supp}F_1$, and $G_2$ likewise.
\item If the two supports share no link, $F_1$ and $F_2$ are independent and $G_{12}=0$. Otherwise, place $G_{12}$ on one block containing a shared link.
\end{itemize}
Then $|G|\le g(2r)$, so \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} holds with $a_0=3e^bg(2r)$, for every $b$, uniformly in the volume and the loop lengths. The gap bound $b/\ell$ for every $b$ matches the exact fact that at $\beta=0$ all correlations at positive distance vanish.

\textup{(iii)} \emph{What changed.} Theorem~A uses one or two sources at a time. Clustering and the gap need $F$, $G$ to range over all of $\cA$, including products, so two arbitrary elements of $\cA$ are kept. Proposition~\ref{w:prop:P1nogo} uses three. The restriction to two sources is therefore exactly what the conclusions require and no more. A weaker charged weight, which exempts source blocks as in Remark~\ref{w:rem:mobiusP1}(iv), also suffices and keeps the area exponent.
\end{remark}

\begin{lemma}[M\"obius form of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}]\label{w:lem:mobiusP1}
Fix a finite family $(F_i)_{i\in I}$. Put $G(J)=\log Z(J)-\log Z(0)$, and for $T\subseteq I$ write $J_T$ for $J$ with $J_i$ set to $0$ for $i\notin T$. For $S\subseteq I$ let
\fitd{G_S(J)=\sum_{T\subseteq S}(-1)^{|S\setminus T|}G(J_T),\qquad \mathrm{St}(S)=\min\{|X|:\ X\text{ connected},\ R(X)\cap\operatorname{supp}F_i\ne\varnothing\ \forall i\in S\}.}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt]
\item $G=\sum_{\varnothing\ne S\subseteq I}G_S$. Each $G_S$ depends only on $J_S$, and it vanishes when $J_i=0$ for some $i\in S$.
\item If the bound of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} holds for the family $I$ with $(a_0,b,r)$ (as defined, $|I|\le2$), then for $S\ne\varnothing$ and every $i_0\in S$,
\[
\sup_{D_r}|G_S|\le2^{|S|}\,n_{i_0}\,a_0\,e^{-b\,\mathrm{St}(S)},
\]
with $n_{i_0}$ the number of blocks meeting $\operatorname{supp}F_{i_0}$ and $D_r$ the source domain of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}.
\item Conversely, suppose $G$ is analytic on $D_r$, and there are connected sets $X_S$ with $R(X_S)$ meeting every $\operatorname{supp}F_i$, $i\in S$, such that $\sup_v\sum_{S:\,X_S\ni v}\sup_{D_r}|G_S|\,e^{b|X_S|}\le a_0$. Then $E_\Lambda=\log Z(0)$ and $\Phi(X;J)=\sum_{S:\,X_S=X}G_S(J)$ satisfy \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) This is M\"obius inversion on the Boolean lattice of $I$, using $G(J_\varnothing)=0$. If $i\in S$ and $J_i=0$, the terms for $T$ and $T\cup\{i\}$ cancel in pairs.
(b) $G(J)=\sum_X\big(\Phi(X;J)-\Phi(X;0)\big)$, since $E_\Lambda$ cancels. Apply the M\"obius transform term by term. $\Phi(X;\cdot)$ depends only on the $J_i$ with $i\in I(X):=\{i:\operatorname{supp}F_i\cap R(X)\ne\varnothing\}$, so its $S$-part vanishes unless $S\subseteq I(X)$, by the pairing in (a). Then $|X|\ge\mathrm{St}(S)$, and $X$ contains one of the $n_{i_0}$ blocks meeting $\operatorname{supp}F_{i_0}$. Each $J_T$ stays in $D_r$, so the $S$-part is at most $2^{|S|}\sup_{D_r}|\Phi(X)|$. Summing with the weight $e^{b|X|}\ge e^{b\,\mathrm{St}(S)}$ gives the bound.
(c) Each $\Phi(X;\cdot)$ is analytic and depends only on the $J_i$ with $i\in S$ for some $S$ with $X_S=X$, hence only on sources meeting $R(X)$. The link clause holds trivially, because $\Phi$ is a function of $J$ alone. The norm bound is the hypothesis.
\end{proof}

\begin{remark}[What the lemma shows about \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}]\label{w:rem:mobiusP1}
\textup{(i)} \emph{Content.} One may take $E_\Lambda=\log Z(0)$, so \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} has no content at zero source. On the torus every link is integrated, so the activities are functions of $J$ alone and the link clause is empty. It has content only in the integrand form of Definition~\ref{w:def:haarlocal}. By (b) and (c), \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} is, up to the factors $2^{|S|}n_{i_0}$, decay of the M\"obius source parts in the Steiner size $\mathrm{St}(S)$.

\textup{(ii)} \emph{Long single loops are not an obstruction.} (Products of distant loops and shared-tail families are, for three or more sources: Proposition~\ref{w:prop:P1nogo}, Remark~\ref{w:rem:P1nogo}.) Suppose every source of a family meets one block $v_0$. Then the budget at $v_0$ gives $\sum_i|J_i|\le r$, so $|e^{J\cdot F}-1|\le e^r-1<1$ for $r<\log2$, and $|G|\le-\log(2-e^r)$. Placing $G$ on $\{v_0\}$ gives \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} with $a_0=e^b(-\log(2-e^r))$, at every $\beta$ and for loops of any length. For example, $W_F(C)$ and $\overline{W_F(C)}$ have $\mathrm{St}=1$. The mixed coefficient $\partial_{J_1}\partial_{J_2}\log Z(0)=\langle|W_F(C)|^2\rangle-|\langle W_F(C)\rangle|^2$ is at most $1$.

\textup{(iii)} \emph{Strong coupling: what is proved.} Proposition~\ref{w:prop:TGstrong} gives \hlink{w:def:ES}{(ES)}, whose source budget carries the weight $e^{\kappa|S(F_i)|}$. Hence the bound of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} holds, for families of any size, provided each connected hull $S(F_i)$ (the blocks meeting a minimal tree joining $\operatorname{supp}F_i$) has at most $K$ blocks, with radius $r_K=re^{-\kappa K}$: the per-block budget $r_K$ implies the weighted budget $r$, and the locality of \hlink{w:def:ES}{(ES)} implies that of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}.

The Mayer construction of Proposition~\ref{w:prop:haarexists}(i) does \emph{not} give the unweighted budget for families of unbounded support. It attaches each source to a polymer covering its support. Take $N\ge3$ and the sources $\frac r2W_F(C)$ and $\frac r2\overline{W_F(C)}$, which respect the per-block budget. The source-only polymer has activity $\log\E_{\Haar}e^{J_1W+J_2\bar W}=J_1J_2/d_F^2+O(r^3)$ on a set $X_C$ with $|X_C|\ge|C|/\ell$, so its weighted norm grows like $e^{b|C|/\ell}$. By (ii) and Lemma~\ref{w:lem:mobiusP1}(c), this is a defect of the construction, not of the hypothesis. For long-loop families at strong coupling, the Steiner bound of (b) is plausible but not proved. At strong coupling \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} is therefore proved in the bounded-support form only. \hlink{w:hyp:P1}{(P1$'$)}, whose radius may shrink with the hull, is proved there for all source data (Theorem~\ref{w:thm:P1strongall}). The area law and the electric-flux bound at strong coupling are proved directly (Theorems~\ref{w:thm:TY}, \ref{w:thm:area}, Corollary~\ref{w:cor:fluxstrong}).

\textup{(iv)} \emph{A weaker form that keeps Theorem~A.} For a family put $D_i(X)=\sup_{D_r}|\Phi(X;J)-\Phi(X;J^{(i\leftarrow0)})|$ and $B_S(X)=\{v\in X:\ R(v)\text{ meets }\operatorname{supp}F_i\text{ for some }i\in I(X)\}$. Call \textup{(P1$'_\flat$)} the pair of conditions:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \textup{(N)} $\sup_v\sum_{X\ni v,\ I(X)=\varnothing}|\Phi(X)|e^{b|X|}\le a_0$;
\item \textup{(S)} $\sum_{X:\,i\in I(X)}D_i(X)\,e^{b|X\setminus B_S(X)|}\le a_0\,n_{F_i}$ for every $i$.
\end{itemize}
\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} implies \textup{(P1$'_\flat$)} with $2a_0$. Condition \textup{(S)} accepts the covering source polymer of (iii), since $X_C\setminus B_S(X_C)=\varnothing$. The proofs of Theorem~A go through with these constants:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item clustering: $|\Cov(F,G)|\le4r^{-2}a_0n_Fe^{2b}e^{-b\,d(F,G)/\ell}$, since a connected set joining the two supports has at least $d/\ell-2$ blocks meeting neither;
\item with \hlink{w:hyp:P2}{(P2)}: $|\langle W_R(C)\rangle|\le r^{-1}a_0n_Ce^{b\,n_C}e^{-bA'/\ell^2}$, since covering sets have $|X\setminus B_S|\ge A'/\ell^2-n_C$. The area exponent is unchanged, and only the perimeter prefactor changes; \emph{On the prefactor.} The display above states $|\langle W_R(C)\rangle|\le r^{-1}a_0n_Ce^{b\,n_C}e^{-bA'/\ell^2}$, whose prefactor $e^{b\,n_C}$ is exponential in the perimeter $n_C$. The display of Theorem~\ref{w:thm:A}(c) instead has prefactor $r^{-1}(c|C|/\ell+1)a_0$, linear in $|C|$; the two are not the same bound. The factor $e^{b\,n_C}$ cannot be absorbed into $e^{-bA'/\ell^2}$ for large $n_C$ at fixed $A'$. The covering sum after Theorem~\ref{w:thm:A}(c) gives the linear prefactor under the bound of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}, with $a_0$ uniform in $C$. For $\Delta\Phi_{\mathrm{fr}}$ that bound is false (Theorem~\ref{gr:thm:nogo}), so on the free-boundary route the prefactor is exponential in $n_C$ (Theorem~\ref{rt:thm:circ}). This concerns the route; it is not a lower bound on $|\langle W_R(C)\rangle|$, and it does not change Theorem~A(c).
\item likewise for the electric flux, with prefactor $e^{2bn_\psi}$, independent of $t$.
\end{itemize}
Whether the strong-coupling expansion satisfies \textup{(S)} for long-loop families is not checked here.
\end{remark}
\begin{theorem}[Free-boundary M\"obius representation]\label{w:thm:freeMob}
For a set $Y$ of blocks, let $L(Y)$ and $P(Y)$ be the links and the plaquettes contained in the closed region $R(Y)$. Consider a family of sources whose supports are connected sets of links, such as Wilson loops, winding loops and the $\psi$ of Theorem~A. Put
\[
Z_Y(J)=\int\prod_{l\in L(Y)}dU_l\ \exp\Big(-\beta\sum_{p\in P(Y)}\sigma(U_p)+\sum_{i:\,\operatorname{supp}F_i\subseteq L(Y)}J_iF_i\Big),\qquad Z_\varnothing=1 ,
\]
and $\Phi_{\mathrm{fr}}(X;J)=\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}\log Z_Y(J)$, on a simply connected domain of $J$ containing $0$ on which no $Z_Y$, $Y\subseteq X$, vanishes.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=0pt]
\item \emph{Exactness.} $\log Z(J)=\sum_{X\ne\varnothing}\Phi_{\mathrm{fr}}(X;J)$, since $Z_{\Lambda_\ell}=Z$.
\item \emph{Connectedness.} $\Phi_{\mathrm{fr}}(X)=0$ unless $X$ is connected for the adjacency in which two blocks are adjacent when their closed cubes intersect. More sharply, call two blocks \emph{link-adjacent} when their closed cubes share a link. If $X=X_0\sqcup X_1$ with $X_0,X_1\ne\varnothing$ sharing no link, and the support of every source in $L(X)$ lies in $L(X_0)$ or in $L(X_1)$, then $\Phi_{\mathrm{fr}}(X)=0$. In particular $\Phi_{\mathrm{fr}}(X;0)=0$ unless $X$ is link-connected, and $\Phi_{\mathrm{fr}}(X)=0$ whenever some link-component of $X$ contains no link of any source in $L(X)$.
\item \emph{Locality.} $\Phi_{\mathrm{fr}}(X;\cdot)$ depends only on the $J_i$ with $\operatorname{supp}F_i\subseteq L(X)$. This is stronger than the locality clause of \hlink{w:hyp:P1}{(P1$'$)}.
\item \emph{Central covariance, for every $\beta$, $a$ and volume.} If $\delta m=0$ on $P(X)$, then $\Phi_{\mathrm{fr}}(X;z^{q(m)}J)=\Phi_{\mathrm{fr}}(X;J)$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) is M\"obius inversion on the Boolean lattice of blocks.

(ii) A link, and likewise a plaquette, lies in $R(Y)$ only if it lies in one closed block of $Y$: its endpoints differ in one coordinate by $1$, so an endpoint lies on any face separating them. Suppose $X=X_1\sqcup X_2$ with disjoint closed regions. Then for every $Y\subseteq X$ the links and plaquettes of $Y$ split between $Y\cap X_1$ and $Y\cap X_2$. A connected source contained in $L(Y)$ cannot pass between the two parts, since they share no site. So $\log Z_Y=f(Y\cap X_1)+g(Y\cap X_2)$, and the M\"obius transform of such a sum vanishes at $X$. For the sharper form, two blocks with no common link have no common plaquette either, so for $Y\subseteq X$ the integrand of $Z_Y$ factorizes over $Y\cap X_0$ and $Y\cap X_1$. Each source in $L(Y)$ lies on one side by hypothesis, so again $\log Z_Y=f(Y\cap X_0)+g(Y\cap X_1)$. A loop through a vertex where two otherwise link-disjoint parts touch is exactly the case excluded by the hypothesis. For the last two clauses: at $J=0$ there are no sources; and if a link-component $X_0$ carries no source link, every source in $L(X)$ lies in $L(X\setminus X_0)$.

(iii) Immediate from the definition.

(iv) Let $Y\subseteq X$. The substitution $U_l\mapsto z^{m_l}U_l$ on $L(Y)$ preserves Haar measure. It fixes $U_p$ for $p\in P(Y)\subseteq P(X)$. It multiplies $F_i$ by $z^{q_i(m)}$, where $q_i$ depends only on $m$ restricted to $\operatorname{supp}F_i\subseteq L(Y)$. Hence $Z_Y(z^qJ)=Z_Y(J)$ for every $Y\subseteq X$.
\end{proof}

\begin{remark}[What the free-boundary representation reduces \hlink{w:hyp:P1}{(P1$'$)}+\hlink{w:hyp:P2}{(P2)} to]\label{w:rem:freeMob}
\textup{(i)} \emph{One estimate.} \hlink{w:hyp:P2}{(P2)} holds for $\Phi_{\mathrm{fr}}$, and Theorem~\ref{w:thm:LOCtoP2} is not needed. The rest is a single estimate, \textup{(TD$^{\mathrm{free}}_\ell$)}: the source-exempt bound \eqref{eq:TDSD} for the source-subtracted activities $\Phi_{\mathrm{fr}}(X;J)-\Phi_{\mathrm{fr}}(X;0)$, for families of at most two sources of connected support, together with non-vanishing of the $Z_Y$ on $D_r$. The non-vanishing is proved for $r<\tfrac12\log2$ and sources with $\|F_i\|_\infty\le1$ by Theorem~\ref{w:thm:wJ}(i), at every $\beta$, $a$ and volume; the open content of \textup{(TD$^{\mathrm{free}}_\ell$)} is the bound on the source-subtracted activities. In the declared-hull version the estimate gives \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} for one family (Corollary~\ref{w:cor:P1c}), hence Theorem~A. The bound of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} is false for these activities (Theorem~\ref{gr:thm:nogo}). The subtraction is the role of $E_\Lambda=\sum_X\Phi_{\mathrm{fr}}(X;0)$ in \hlink{w:hyp:P1}{(P1$'$)}, and it cannot be omitted, since the unsubtracted norm is unbounded as $a\to0$ (Lemma~\ref{w:lem:unsub}). The source-exempt variant of Remark~\ref{w:rem:mobiusP1}(iv) may be used instead. At strong coupling, $\log Z_Y$ is the free-boundary cluster expansion, and $\Phi_{\mathrm{fr}}$ assigns each cluster to its minimal block cover.

\textup{(ii)} \emph{Annulus vanishing.} Let $Y$ be a set of blocks whose region contains $C=\partial D$, and whose projection misses one fine face inside $D$ and one outside $D$. Then the free-boundary expectation $\langle W_R(C)\rangle_{R(Y)}^{\mathrm{free}}$ vanishes whenever $k(R)\not\equiv0$; the converse is not claimed. The proof is (iv) applied to the cochain of Lemma~\ref{w:lem:centralcancel}. So the free-boundary loop switches on only once the region closes a spanning disc. \textup{(TD$^{\mathrm{free}}_\ell$)} asks that this switch-on be exponentially small in the number of blocks needed to close it. That is confinement, so the estimate is not cheaper than Theorem~A. Correspondingly, it is expected to fail in a deconfined phase with a gap, such as $\Z_N$ gauge theory at weak coupling in $d=4$, through the topology of the region.

\textup{(iii)} \emph{The next lemma.} For $u,v\in X$,
\[
\Phi_{\mathrm{fr}}(X)=\sum_{Y\subseteq X\setminus\{u,v\}}(-1)^{|X\setminus Y|}\log\frac{Z_{Y+u+v}\,Z_Y}{Z_{Y+u}\,Z_{Y+v}} .
\]
Each term is a ratio measuring factorization of two regions across the distance $d(u,v)$. Pairwise factorization gives only $|\Phi_{\mathrm{fr}}(X)|\le2^{|X|}e^{-m\operatorname{diam}X}$, which does not suffice, because $|X|$ can be of order $(\operatorname{diam}X)^4$. What is missing is a factorization statement for several regions at once, a tree factorization for free-boundary unions of blocks, with constants independent of $a$. This is a free-boundary form of complete analyticity for gauge fields, posed on unions of blocks of nontrivial topology. \emph{Open.} No proved substitute for the tree factorization or for Lemma W has been found; both remain \emph{OPEN}. Any substitute that assumes \hlink{w:hyp:P1}{(P1$'$)}, \hlink{w:hyp:P2}{(P2)}, or Dobrushin summability at $\beta_{k_c}=O(1)$ is circular and is not admitted here.

\textup{(iv)} \emph{Content.} By Theorem~\ref{w:thm:P1clus}, \hlink{w:hyp:P1}{(P1$'$)} alone is uniform clustering. With \hlink{w:hyp:P2}{(P2)} for the same activities, it adds an area bound for charged class functions. These are the conclusions of Theorem~A. So any proof must obtain them from a finite-volume criterion. Two candidates are a free-boundary finite-size mixing condition on a physical box, uniform in $a$, for the neutral sector, and the twist free-energy route for the charged sector. Both are open.
\end{remark}

\begin{remark}[Straddling sources and the enlarged region; canonical choice]\label{w:rem:straddleP2}
\textup{(i)} \emph{No enlargement is needed for covariance of $\Phi_{\mathrm{fr}}$.} A source with $\operatorname{supp}F_i\cap R(X)\ne\varnothing$ but $\operatorname{supp}F_i\not\subseteq L(X)$ does not enter $\Phi_{\mathrm{fr}}(X;\cdot)$, so \hlink{w:hyp:P2}{(P2)} is vacuous for it. For sources contained in $L(X)$, the proof of Theorem~\ref{w:thm:freeMob}(iv) applies verbatim, for every $m$ with $\delta m=0$ on $P(X)$.
\textup{(ii)} \emph{Enlarged region for Haar-local representations.} If the representation is Haar-local (Definition~\ref{w:def:haarlocal}), the integral is taken over $\Lambda_X=R(X)\cup\bigcup_{i\in I(X)}\operatorname{supp}F_i$, with $I(X)=\{i:\operatorname{supp}F_i\cap R(X)\ne\varnothing\}$. This set is connected, since $R(X)$ and each $\operatorname{supp}F_i$ are connected and every $\operatorname{supp}F_i$ with $i\in I(X)$ meets $R(X)$. The proof of Theorem~\ref{w:thm:LOCtoP2} applies with $\Lambda_X$ in place of $R(X)$: the plaquette factors lie in $R(X)$, where $\delta m=0$, and the source factors transform by the character identity for every $m$, closed or not. Hence a straddling source does not obstruct covariance. Its cost lies in the norm (Remark~\ref{w:rem:mobiusP1}(iii)).
\textup{(iii)} \emph{Status.} By Proposition~\ref{w:prop:locnotP2}, the activities of \hlink{w:hyp:P1}{(P1$'$)} are not determined by $\log Z$, so covariance is a property of the chosen representation. The representation $\Phi_{\mathrm{fr}}$ is the canonical choice in the sense that it is the Möbius transform of the compatible family $\{Z_Y\}$ and involves no further choice. What remains open is the norm bound (TD$^{\mathrm{free}}_\ell$) of Remark~\ref{w:rem:freeMob}(i), not covariance.
\end{remark}

\begin{lemma}[The unsubtracted free-boundary norm is unbounded]\label{w:lem:unsub}
Let $\sigma\ge0$ be the single-plaquette action, not a.e.\ zero, $\beta>0$, and $\tilde c(\beta)=\int e^{-\beta\sigma(U)}dU<1$. For a block $v$ of side $n=\ell/a$,
\[
\Phi_{\mathrm{fr}}(\{v\};0)=\log Z_{\{v\}}(0)\le K_v\log\tilde c(\beta),\qquad K_v=|L(v)|-|V(v)|+1=(n+1)^3(3n-1)+1 .
\]
So
\[
\sup_v\sum_{X\ni v}\sup_J|\Phi_{\mathrm{fr}}(X;J)|e^{\kappa|X|}\ge K_v|\log\tilde c(\beta)|e^{\kappa}\ge3n^4|\log\tilde c(\beta)|,
\]
which tends to infinity along the trajectory, for every $\beta>0$.
\end{lemma}
\begin{proof}
The integrand is gauge invariant and the boundary is free, so the links of a maximal tree may be set to $\mathbf 1$. Take the axial tree, with coordinates $0\le x_\mu\le n$: all $1$-links; the $2$-links with $x_1=0$; the $3$-links with $x_1=x_2=0$; the $4$-links with $x_1=x_2=x_3=0$. A non-tree link $l=(x,\mu)$ has $x_\nu>0$ for some $\nu<\mu$; let $\nu$ be the least such index. Assign to $l$ the plaquette $p_l$ in the $(\nu,\mu)$ plane with corner $y=x-e_\nu$. Its two $\nu$-links sit at $y$ and $y+e_\mu$, whose coordinates below $\nu$ vanish, so they are tree links. Its other $\mu$-link is $(y,\mu)$, which precedes $l$ in lexicographic order. The map $l\mapsto p_l$ is injective, because $p_l$ determines its plane, and of its two $\mu$-links $l$ is the later one. Since $\sigma\ge0$, $e^{-S}\le\prod_le^{-\beta\sigma(U_{p_l})}$. Integrate the non-tree links in decreasing lexicographic order. When $U_l$ is integrated, the only remaining factor that contains it is $p_l$, because a factor $p_{l'}$ containing $U_l$ has $l'$ later than $l$ and is already integrated out. That factor has the form $U_{p_l}=AU_l^{\pm1}B$ with $A,B$ fixed, so by Haar invariance its integral is $\tilde c(\beta)$. Finally, $|V(v)|=(n+1)^4$ and $|L(v)|=4n(n+1)^3$.
\end{proof}

\begin{proposition}[Linear response suffices for the area law, and contains the free-boundary plate area law]\label{w:prop:TD1}
Take one source $F=W_R(C)$ in Theorem~\ref{w:thm:freeMob}, with $R$ of $N$-ality $k\not\equiv0\pmod N$, and put $c=k\,[C]\in C_1(\Lambda;\Z_N)$. For a set $Y$ of blocks let $K_Y$ be the fine cell complex with links $L(Y)$ and plaquettes $P(Y)$. Let $\mathcal S$ be the family of $Y$ with $\operatorname{supp}F\subseteq L(Y)$, write $\langle W\rangle^{\mathrm{fr}}_Y$ for the free-boundary expectation on $R(Y)$ when $Y\in\mathcal S$, and put $\varphi_1(X)=\partial_J\Phi_{\mathrm{fr}}(X;J)|_{J=0}$. Call $X$ \emph{spanning} if $X\in\mathcal S$ and $c\in B_1(K_X;\Z_N)$, and let $s(c)$ be the least $|X|$ over connected spanning $X$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=0pt]
\item \emph{Exact form.} $\varphi_1(X)=\sum_{Y\subseteq X,\,Y\in\mathcal S}(-1)^{|X\setminus Y|}\langle W\rangle^{\mathrm{fr}}_Y$, and $\langle W_R(C)\rangle=\sum_{X\ne\varnothing}\varphi_1(X)$.
\item \emph{Selection.} $\varphi_1(X)=0$ unless $X$ is connected and spanning. If $C$ is a planar loop as in Lemma~\ref{w:lem:centralcancel}(ii), every $X$ with $\varphi_1(X)\ne0$ has $|X|\ge A'/\ell^2$; hence $s(c)\ge A'/\ell^2$ whenever some spanning $X$ has $\varphi_1(X)\ne0$.
\item \emph{Minimal spanning sets.} If $X$ is spanning and no proper subset of $X$ is spanning, then $\varphi_1(X)=\langle W\rangle^{\mathrm{fr}}_X$.
\item \emph{The linear-response norm.} Suppose \textup{(TD$^1_\kappa$)}: there is $a_1$ such that $\sum_{X\ni v}|\varphi_1(X)|\,e^{\kappa|X|}\le a_1$ for every block $v$, uniformly in $a\le a_*$, $\Lambda$ and $C$. Then
\[
|\langle W_R(C)\rangle|\le a_1\,n_C\,e^{-\kappa s(c)},
\]
with $n_C$ the number of blocks meeting $C$, and $|\langle W\rangle^{\mathrm{fr}}_X|\le a_1e^{-\kappa|X|}$ for every connected minimal spanning $X$.
\item \emph{Comparison.} \textup{(TD$^{\mathrm{free}}_\ell$)} with constants $a_0,K,b,r$ implies the bound of \textup{(TD$^1_b$)} for each loop $C$, with the loop-dependent constant $a_1(C)=r^{-1}a_0(K^2e^b)^{n_C}$. It is not shown to imply \textup{(TD$^1_b$)} with $a_1$ uniform in $C$. For each $C$, (d) holds with $a_1(C)$ in place of $a_1$, and without the factor $n_C$.
\item \emph{Coarsening.} Let $\Phi_a$ be the activities of Theorem~\ref{w:thm:freeMob} built with blocks of side $a$, that is, with fine cells. For a set $X$ of fine cells let $\operatorname{cov}(X)$ be the set of $\ell$-blocks containing a cell of $X$. Then $\Phi_{\mathrm{fr}}(\bar Y;J)=\sum_{\operatorname{cov}(X)=\bar Y}\Phi_a(X;J)$ exactly.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) If $Y\notin\mathcal S$ then $Z_Y$ does not depend on $J$; if $Y\in\mathcal S$ then $\partial_J\log Z_Y(0)=\langle W\rangle^{\mathrm{fr}}_Y$. Differentiate the M\"obius formula, and Theorem~\ref{w:thm:freeMob}(i).

(b) Connectedness is Theorem~\ref{w:thm:freeMob}(ii). Since $L(Y)\subseteq L(X)$ for $Y\subseteq X$, $\mathcal S$ is closed upwards, so $X\notin\mathcal S$ leaves no term in (a). Suppose $c\notin B_1(K_X)$ and let $Y\subseteq X$, $Y\in\mathcal S$. Then $K_Y$ is a subcomplex of $K_X$, so $c\notin B_1(K_Y)$. The pairing of $C^1(K_Y;\Z_N)$ with $C_1(K_Y;\Z_N)$ is perfect and $\delta$ is dual to $\partial$; for a homomorphism of finite abelian groups the annihilator of the kernel is the image of the dual map. So the annihilator of $Z^1(K_Y)$ is $B_1(K_Y)$, and there is $m$ with $\delta m=0$ on $P(Y)$ and $\langle m,c\rangle\not\equiv0$. The substitution $U_l\mapsto z^{m_l}U_l$ on $L(Y)$ preserves the free-boundary measure (proof of Theorem~\ref{w:thm:freeMob}(iv)) and multiplies $W_R(C)$ by $z^{\langle m,c\rangle}\ne1$. Hence $\langle W\rangle^{\mathrm{fr}}_Y=0$ and every term of (a) vanishes. In the planar case, the cochain of Theorem~\ref{w:lem:dualpath} used in Lemma~\ref{w:lem:centralcancel}(ii), restricted to $L(Y)$, does the same for each $Y\subseteq X$, and the projection count there gives $|X|\ge A'/\ell^2$.

(c) In (a), every $Y\subsetneq X$ is either outside $\mathcal S$ or has $c\notin B_1(K_Y)$, and the corresponding term vanishes by the argument of (b).

(d) By (a) and (b), only connected spanning $X$ contribute, and each contains a block meeting $C$, since the links of $C$ lie in closed blocks of $X$. So $\sum_X|\varphi_1(X)|\le\sum_{v\cap C\ne\varnothing}\sum_{X\ni v}|\varphi_1(X)|e^{\kappa|X|}e^{-\kappa s(c)}\le a_1n_Ce^{-\kappa s(c)}$. For minimal spanning $X$, use (c) and the single term $X$ of the sum at any $v\in X$.

(e) Cauchy's formula in integral form on $|J|=rK^{-n_C}$ and Fubini, applied to \eqref{eq:TDSD}, give $\sum_X|\varphi_1(X)|e^{b|X\setminus N_C|}\le r^{-1}a_0K^{2n_C}$; the subtracted constant has zero derivative. Use $|X|\le|X\setminus N_C|+n_C$. The sum is over all $X$, so no sum over blocks meeting $C$ is needed.

(f) The closed region of the cells of $\bar Y$ is $R(\bar Y)$, and a link or plaquette lies in it exactly when it lies in one closed cell of it (proof of Theorem~\ref{w:thm:freeMob}(ii)). So $\log Z_{\bar Y}=\sum_{X\subseteq\mathrm{cells}(\bar Y)}\Phi_a(X)=\sum_{W\subseteq\bar Y}\sum_{\operatorname{cov}(X)=W}\Phi_a(X)$, and M\"obius inversion over $\bar Y$ gives the claim.
\end{proof}

\begin{remark}[Scope of Proposition~\ref{w:prop:TD1}]\label{w:rem:TD1}
\textup{(i)} \emph{What is weaker.} \textup{(TD$^1_\kappa$)} asks only for the $J$-derivative at $J=0$, only on spanning sets, and with no analytic domain. It is a statement about the function $Y\mapsto\langle W\rangle^{\mathrm{fr}}_Y$ on unions of $\ell$-blocks, and no fine activity enters it. It suffices for the Wilson-loop bound of Theorem~\ref{thm:final}(i)(c), whose proof uses only $\partial_J\Phi(X;0)$. It is not claimed to be necessary. The analytic domain is used for the two-source statements, namely clustering, the gap and the flux.

\textup{(ii)} \emph{No route around confinement.} By (c)--(e), \textup{(TD$^1_\kappa$)}, and so \textup{(TD$^{\mathrm{free}}_\ell$)}, contains the free-boundary plate area law: $|\langle W\rangle^{\mathrm{fr}}_X|\le a_1e^{-\kappa|X|}$ on every connected minimal spanning $X$, uniformly in $a$, with $a_1$ replaced by $a_1(C)$ of (e), exponential in the perimeter, in the case of \textup{(TD$^{\mathrm{free}}_\ell$)}. Theorem~\ref{gr:thm:nogo} does not bear on \textup{(TD$^1_\kappa$)}, since its covering polymer has $\varphi_1(X_C)=0$. This is the quantitative form of Remark~\ref{w:rem:freeMob}(ii). A reduction of either estimate that does not itself contain a plate area law at scale $\ell$ therefore cannot succeed. At $\beta=0$, $\langle W\rangle^{\mathrm{fr}}_Y=0$ for simple loops, because each link is integrated once against a nontrivial irreducible character, so $\varphi_1\equiv0$.

\textup{(iii)} \emph{Excess-support shape.} Let $s_X$ be the least size of a connected spanning subset of $X$, and $\nu$ a growth constant for connected block sets, $\#\{X\ni v\text{ connected},|X|=n\}\le\nu^n$, with $\nu\le e\Delta$ and $\Delta=80$ for closed-cube adjacency in $d=4$. If $|\varphi_1(X)|\le a\,e^{-b's_X}\varepsilon^{|X|-s_X}$ and $\theta=e^\kappa\max(\varepsilon,e^{-b'})$ satisfies $\nu\theta<1$, then \textup{(TD$^1_\kappa$)} holds with $a_1=a\,\nu\theta/(1-\nu\theta)$, since each term is at most $a\theta^{|X|}$. The diagonal part $e^{-b's_X}$ is the plate law of (ii). The off-diagonal part asks for a per-block smallness $\varepsilon$ for blocks beyond a spanning set. The same count applies verbatim to any family of activities, in particular to $\sup_{D_r}|\Phi^{\mathrm{ch}}(X)|$ of (v) with $s_*$ in place of $s$: writing $\varepsilon=e^{-\mu}$, the charged norm at rate $\kappa$ is finite when $\mu>\kappa+\log\nu$ and $b'>\kappa+\log\nu$. Both conditions are needed for this counting argument; they are sufficient thresholds, not necessary ones, since a sharper count or cancellations in the signed M\"obius sum could need less. A pointwise bound $|\varphi_1(X)|\le a\,e^{-b's_X}$ alone does not suffice, because the connected sets containing a fixed spanning core grow like $\nu^{|X|}$. And spanning sets of size $s$ carry entropy $\nu^s$ themselves, which a rate $b'\ge\kappa$ does not beat.

The entropy constant can be lowered. By the sharper form of Theorem~\ref{w:thm:freeMob}(ii), $\varphi_1(X)=0$ unless every link-component of $X$ meets the blocks $R_C$ containing a link of $C$. Link-adjacency in $d=4$ has degree $\Delta_L=64$: the closed cubes of two blocks at $\ell^\infty$-distance $1$ share a link exactly when their offset has a zero coordinate. Such $X$ are counted as follows. Put $S=X\cap R_C\ne\varnothing$ and contract $S$ to a root; every link-component of $X$ meets $S$, so the contracted set is connected. Fix an order on the blocks and, at each block, on its at most $64$ link-neighbours, also on a torus, where identifications only merge neighbours. The breadth-first spanning tree from the root, built in this order, is determined by the set, and records at each vertex a subset of its neighbour slots as children. Distinct sets give distinct slot-trees, so the number of $X$ with $|X\setminus S|=m$ is at most the number of slot-trees with $m$ non-root vertices, the root having at most $64|S|$ slots: $[x^m](1+\mathcal T(x))^{64|S|}$ with $\mathcal T=x(1+\mathcal T)^{64}$. Summing over nonempty $S\subseteq R_C$ and using $[x^m]G\le G(y)y^{-m}$ gives at most $2^{|R_C|}y^{-n}(1+\mathcal T(y))^{64|R_C|}$ sets of size $n$, for every $0<y<x_c=63^{63}/64^{64}$. Here $\mathcal T$ is a generating function, not a temperature or a transfer matrix. The per-block rate is therefore $\log(1/x_c)=64\log64-63\log63\approx5.151$, against $\log(80e)=1+\log80\approx5.382$, at the price of a perimeter factor $e^{O(|R_C|)}$. This bounds a sum for one fixed loop, uniformly in the volume; applied to a family of loops it keeps its dependence on $|R_C|$.

In physical units, (b) gives $s(c)\ge A'/\ell^2$ for planar loops by projection, so no separate bound on how a spanning chain fills each block is needed there. The requirement $b'>\kappa+\log(1/x_c)$ on the per-block plate rate then reads $\sigma\ell^2\gtrsim5.15$ if $b'=\sigma\ell^2$. This route can thus only work with $\ell$ above a string length, and the rate $b'$ must be produced at that scale.

\textup{(iv)} \emph{First differences.} For the Wilson action, $Y\in\mathcal S$ and a block $x$, Fubini over the links of $L(Y\cup x)\setminus L(Y)$ gives
\[
\langle W\rangle^{\mathrm{fr}}_{Y\cup x}-\langle W\rangle^{\mathrm{fr}}_Y=\Cov^{\mathrm{fr}}_Y(W,\tilde\rho_x),
\]
\[
\rho_x=\int\!\!\prod_{l\in L(Y\cup x)\setminus L(Y)}\!\!dU_l\;e^{-\beta\sum_{p\in P(Y\cup x)\setminus P(Y)}\sigma(U_p)},\quad\tilde\rho_x=\rho_x/\E^{\mathrm{fr}}_Y\rho_x .
\]
The density $\rho_x$ depends only on links of $L(Y)$ in the closed block $x$, so locality is built in. By the argument of (b), only the component of $\tilde\rho_x$ of charge $-c$ under $Z^1(K_Y)$ contributes. The response is therefore a flux-type quantity: how strongly block $x$ modulates centre-charged functions on its interface. Higher differences are iterated covariances, and $\varphi_1(X)$ is the mixed difference over $X$ minus a spanning core only when $\mathcal S$ has a least element, see (vi). For the constrained $19$-path measure the same formula needs the restricted measures to be consistent marginals, which is not verified. A tree bound $|D_E\langle W\rangle^{\mathrm{fr}}|\le C^{|E|}\cdot(\text{plate factor})$ with no $|E|!$ would give the shape of (iii). It is a complete-analyticity statement of the kind of Remark~\ref{w:rem:freeMob}(iii), and it does not follow from first-order mixing.

\textup{(v)} \emph{The charged part at all orders.} Put $\Phi^{\mathrm{ch}}(X;J)=\Phi_{\mathrm{fr}}(X;J)-N^{-1}\sum_{s\in\Z_N}\Phi_{\mathrm{fr}}(X;z^sJ)=\sum_{j\not\equiv0}J^j\Phi_j(X)$. The polydisc is invariant under the phases, so $|\Phi^{\mathrm{ch}}|\le2\sup_{D_r}|\Phi_{\mathrm{fr}}(X;\cdot)-\Phi_{\mathrm{fr}}(X;0)|$. The coefficient $\Phi_j$ is a M\"obius transform of $j$-th cumulants of $W$, which acquire the phase $z^{j\langle m,c\rangle}$; by (b), $\Phi_j(X)=0$ unless $jc\in B_1(K_X)$. Under \textup{(TD$^{\mathrm{free}}_\ell$)} this gives $|\Phi^{\mathrm{ch}}(X)|\le2a_0(Ke^b)^{n_C}e^{-b|X|}$, vanishing unless $|X|\ge s_*(c):=\min_{j\not\equiv0}s(jc)$. If $\gcd(j,N)=1$ then $s(jc)=s(c)$, so $s_*=s$ for prime $N$. For composite $N$, $s_*(c)$ can be smaller: $jc$ may bound in $K_X$ when $c$ does not, for instance for a loop that winds twice around a hole of $K_X$ with $N=4$, $j=2$. The linear response of (d) involves only $s(c)$.

\textup{(vi)} \emph{Rooting.} If $\mathcal S$ has a least element $R_0$, for example when $C$ avoids the block faces, then for $X\supseteq R_0$ and $D_xf(Y)=f(Y\cup x)-f(Y)$,
\[
\varphi_1(X)=\Big(\prod_{x\in X\setminus R_0}D_x\Big)\langle W\rangle^{\mathrm{fr}}_{R_0}.
\]
A bound on all mixed differences $D_E\langle W\rangle^{\mathrm{fr}}_{R_0}$ is then the same statement as a bound on $\varphi_1$, not a step towards it. The root cannot be taken to be a spanning core. Spanning sets are closed upwards, but they have many minimal elements: the blocks along a flat disc spanning $C$, and those along a box surface obtained by pushing the disc out, are both spanning and neither contains the other. On a torus there is also the complementary surface.

\textup{(vii)} \emph{Coarsening and cancellations.} Identity (f) is exact, and it is a sum, not a product of fine activities. Bounding it in absolute value needs $\sum|\Phi_a(X)|e^{\kappa|\operatorname{cov}X|}$ to be finite uniformly in $a$, which is a fine-cell estimate. For the neutral two-source part, a rate uniform in fine units is excluded by the \textup{\hlink{cont:C5}{(C5)}} argument after \hlink{w:hyp:P1}{(P1$'$)}. For the charged part, (ii) shows that any such route must still produce the plate law. A reduction of \textup{(TD$^{\mathrm{free}}_\ell$)} to a fine-scale bound together with a charged mass gap at the crossover therefore assumes its conclusion at the second step. The open problems remain two, and they are distinct: the charged estimate \textup{(TD$^1_\kappa$)}, which supports Theorem~\ref{thm:final}(i)(c), and the neutral inputs \textup{(X2)}, \textup{(X3)} of Theorem~\ref{w:thm:crossred}, which support mixing and the gap.

\textup{(viii)} \emph{Minimal spanning sets of a simple loop are link-connected.} Let $K$ be minimal spanning, with link-components $K_1,\dots,K_r$, and let $\sigma\in C_2(K_K;\Z_N)$ with $\partial\sigma=c$. Two link-components share no plaquette, so $\sigma=\sum_i\sigma_i$ with $\sigma_i$ supported in $P(K_i)$. Then $c_i:=\partial\sigma_i$ is a cycle supported in $L(K_i)$, and $c_i=c|_{L(K_i)}$ since these link sets are disjoint. If some $c_i=0$, then $K\setminus K_i$ still contains every link of $C$ and spans $c$, contradicting minimality. So each component carries a nonzero cycle summand of $c$, and these summands are link-disjoint. When $C$ is a simple loop and $c=k[C]$, the only cycles of the form $c|_A$ are $0$ and $c$, since for a proper nonempty subset $A$ of the edges of a simple cycle some vertex meets exactly one edge of $A$, where $\partial(c|_A)=\pm k\not\equiv0$. This uses only $k\not\equiv0\pmod N$, not that $\Z_N$ is a field. Hence $r=1$. For closed walks that revisit a vertex, $c$ can split into link-disjoint sub-cycles, and minimal spanning sets can then have several link-components.
\textup{(ix)} \emph{Conditioning on the coarse field cannot produce the plate law.} If a source is measurable with respect to the coarse field $q$, as a coarse Wilson loop is, then $\E[W\mid q]=W(q)$. A bound $|\E[W\mid q]|\le Ce^{-b\,\mathrm{Span}(c)}$ uniform in $q$ therefore fails, already at $q\equiv\mathbf 1$, where $W=1$. Fibre analysis can supply equivariance, sector labels and selection rules, but the suppression must come from the average over $q$.
\end{remark}

\begin{lemma}[Two-source interaction from covariance decay]\label{w:lem:G12cov}
Let $M_1,M_2$ be observables with $\|M_i\|_\infty\le1$, let $0<r<\log2$, and suppose $|\Cov(M_1^j,M_2^k)|\le K\,e^{-m'd}$ for all $j,k\ge1$. For $|J_i|\le r$ put $Z_i=\E e^{J_iM_i}$, $Z_{12}=\E e^{J_1M_1+J_2M_2}$ and $G_{12}=\log\big(Z_{12}/(Z_1Z_2)\big)$. Then $|Z_i|\ge2-e^r$,
\[
|Z_{12}-Z_1Z_2|\le(e^r-1)^2K\,e^{-m'd},
\]
and $|G_{12}|\le2(e^r-1)^2(2-e^r)^{-2}K\,e^{-m'd}$ whenever the right side is at most $1$.
\end{lemma}
\begin{proof}
$|Z_i-1|\le e^{|J_i|}-1\le e^r-1$. Expanding both exponentials, $Z_{12}-Z_1Z_2=\sum_{j,k\ge0}\frac{J_1^jJ_2^k}{j!\,k!}\Cov(M_1^j,M_2^k)$, and the terms with $j=0$ or $k=0$ vanish. So the difference is at most $\sum_{j,k\ge1}\frac{r^{j+k}}{j!k!}Ke^{-m'd}=(e^r-1)^2Ke^{-m'd}$. Put $x=(Z_{12}-Z_1Z_2)/(Z_1Z_2)$; then $|x|\le(e^r-1)^2(2-e^r)^{-2}Ke^{-m'd}\le\frac12$, and $|\log(1+x)|\le2|x|$ there.
\end{proof}

\begin{remark}[What Lemma~\ref{w:lem:G12cov} does and does not give]\label{w:rem:G12cov}
The lemma bounds the size of $G_{12}$. With the constant $a_0K^{|N_S|}$ of \hlink{w:hyp:P1}{(P1$'$)} it does give the norm: this is Theorem~\ref{w:thm:P1clus}. It does not give the norm of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}, for two reasons. First, $G_{12}$ must be placed on block sets, and a placement must account for the supports $A_1,A_2$ as well as the bridge between them: a single path of $d+2$ blocks controls the bridge, not the supports. Second, the covariance constant $K$ of a block-scale mixing estimate typically grows with $|A_1|$, so the bound is uniform over sources of bounded support only. The placement that removes both defects uses anchored clustering and is recorded, with its status, in the register of \S\ref{sec:register}, entry [R3]. Covariance decay of the kind assumed here, for block observables, follows from a weighted Dobrushin margin (Corollary~\ref{cor:marginGap}(ii)).
\end{remark}

\begin{hypothesis}[(P2) Central covariance]\label{w:hyp:P2}
Let every $F_i\in\cA$ be homogeneous (Definition~\ref{w:def:hull}), $F_i(z^mU)=z^{q_i(m)}F_i(U)$ for all $m\in C^1(\Lambda;\Z_N)$. For every $X$ and every $m$ with $\delta m=0$ on all plaquettes of $R(X)$,
\[
\Phi\big(X;(z^{q_i(m)}J_i)_i\big)=\Phi(X;J).
\]
\end{hypothesis}
\noindent\emph{How to read \textup{(P2)}.} (a) It does not say that $q_i(m)=0$. For a Wilson loop $q_i(m)=k_i\langle m,C_i\rangle$. This vanishes on coboundaries $m=\delta\alpha$, because $\partial C_i=0$. It need not vanish on a cocycle of $R(X)$ when $C_i$ is not a boundary mod $N$ in $R(X)$, and that is the case in which \textup{(P2)} has content. (b) The left side is $\Phi(X;\cdot)$ at different sources, and the equality is not a consequence of $z^{q_i(m)}=1$. It is a hypothesis for a general representation, and it is proved for the free-boundary activities (Theorem~\ref{w:thm:freeMob}(iv), Proposition~\ref{w:prop:freeMobH}(iv)) by the substitution $U\mapsto z^mU$ under the integral. (c) The integrand is covariant: a central substitution of the field equals a change of the sources, $e^{J_iF_i(z^mU)}=e^{(z^{q_i(m)}J_i)F_i(U)}$. After integration over the field only the sources carry a charge, so there is no factor on the right. Equivalently, $(z^{\sum_i\alpha_iq_i(m)}-1)\,\partial_J^\alpha\Phi(X;0)=0$ for every $\alpha$: a coefficient of nonzero total charge vanishes, and one of zero total charge is unrestricted. (d) Disorder and 't~Hooft operators are not in $\cA$ and are not covered.
\begin{mainA}\label{w:thm:A}
Assume \textup{\hlink{w:hyp:P1}{(P1$'$)}} at scale $\ell$ with constants $a_0,b,r,K$. Uniformly in $a\le a_*$ on the trajectory, and for (a), (c), (d) uniformly in the torus, each item holds under the hypotheses stated in it: (a) and (b) under \textup{\hlink{w:hyp:P1}{(P1$'$)}} alone; (c) and (d) if \textup{\hlink{w:hyp:P2}{(P2)}} holds for the same activities; (e) passes (a)--(c) to limits as stated there.
\textup{(a)} \emph{clustering:} for source data $(F,H_F)$, $(G,H_G)$, with $n$ the number of blocks meeting $H_F\cup H_G$,
$|\Cov(F,G)|\le4r^{-2}a_0K^{3n}e^{2b}\,\|F\|_\infty\|G\|_\infty\,e^{-b\,d(H_F,H_G)/\ell}$;
\textup{(b)} \emph{gap:} for every infinite-volume limit state at spacing $a$, reflection positive and invariant under lattice translations and the hypercubic group, the transfer matrix has spectrum in $\{0\}\cup[b/\ell,\infty)$ above the vacuum (Theorem~\ref{w:thm:gapclus}), with the rate $b/\ell$ independent of $a$;
\textup{(c)} \emph{area law} (with \hlink{w:hyp:P2}{(P2)}): for a planar loop $C=\partial D$ of area $A$ meeting $n_C$ blocks and a representation of nonzero $N$-ality, $|\langle W_R(C)\rangle|\le r^{-1}a_0\,(K^2e^b)^{n_C}\,e^{-(b/\ell^2)A'}$, $A'=\min(A,L_\mu L_\nu-A)$;
\textup{(d)} \emph{electric flux} (with \hlink{w:hyp:P2}{(P2)}): $E_e-E_0\ge(b/\ell^2)L_3$ for $e\ne0$, hence $\rho_2\ge b/\ell^2$ (Theorem~\ref{w:thm:rho2});
\textup{(e)} \emph{limits:} \textup{(b)} passes to every subsequential limit (Proposition~\ref{w:prop:limits}(b)); \textup{(a)} and \textup{(c)} pass to every subsequential limit of Proposition~\ref{w:prop:limits}(a) for bare dyadic loop observables of fixed physical support, with hulls of fixed physical size; \textup{(d)} is not established in the limit, where the electric-flux sectors are not defined.
\end{mainA}
\noindent The statement is reconstructed from its proof in \S\ref{w:sec:main}; the Zenodo text proves Theorem~A but omits its display. Items (a) and (b) use only \textup{\hlink{w:hyp:P1}{(P1$'$)}}. \textup{\hlink{w:hyp:P2}{(P2)}} enters only through Lemma~\ref{w:lem:centralcancel}, in (c) and (d) (Theorem~\ref{thm:collapse}). Item (e) carries (a)--(c) to subsequential limits under each item's own hypotheses; an earlier version also listed (d), which Proposition~\ref{w:prop:limits} does not cover.

The perimeter factor in (c) does not affect the string tension: along loops with $n_C=o(A'/\ell^2)$ it is at least $b/\ell^2$. The gap rate $b/\ell$ replaces the value $b/(2\ell)$ of earlier releases, which is still quoted, correctly but not sharply, in a few places. Under \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} the prefactors in (a) and (c) are linear in the number of blocks (\S\ref{w:sec:main}).

Only the untwisted theory enters. \hlink{w:hyp:P1}{(P1$'$)} says that at the physical scale connected correlations of loop observables decay uniformly in $a$ (Theorem~\ref{w:thm:P1clus}); a cluster expansion with sources is the way it is expected to be proved. \hlink{w:hyp:P2}{(P2)} says that the activities see a central substitution that is closed on their support only through the phases it puts on the sources. For the bare Wilson action, without renormalization, \hlink{w:hyp:P2}{(P2)} is exact: on $R(X)$ the action depends on $U_p$ only, $z^{(\delta m)(p)}=1$ there, and Haar measure is invariant. At fixed small $\beta$, \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} hold on the original lattice with $\ell=a$ (Theorem~\ref{w:thm:P1strongall}).

\subsubsection{Covariance of block averaging}
\begin{lemma}[Central covariance of path averages]\label{w:lem:covstep}
Consider one block-spin step with blocks of side $L$. For a coarse bond $b$ joining the centres of adjacent blocks $B,B'$, let $\Gamma(b)$ be a family of fine paths in $R(b)=B\cup B'$ with the same endpoints, $\bar V_b=|\Gamma(b)|^{-1}\sum_{\gamma\in\Gamma(b)}U_\gamma$, and $V_b$ the unitary polar part of $\bar V_b$ where it is invertible. Let $m\in C^1(\Z_N)$ satisfy $\delta m=0$ on the plaquettes of $R(b)$. Then $\langle m,\gamma\rangle=:\hat m(b)$ is the same for all $\gamma\in\Gamma(b)$, and
\[
\bar V^{(m)}_b=z^{\hat m(b)}\bar V_b,\qquad V^{(m)}_b=z^{\hat m(b)}V_b.
\]
Moreover, if $\delta m=0$ on the plaquettes of the four blocks around a coarse plaquette $\hat p$, then $(\delta\hat m)(\hat p)=0$. Hence block averaging intertwines central substitutions by closed cochains with central substitutions by their closed coarse images, at every step, and commutes with gauge fixings that set tree links inside blocks to $\mathbf 1$ whenever $m$ vanishes on those trees.
\end{lemma}
\begin{proof}
For $\gamma,\gamma'\in\Gamma(b)$, the cycle $\gamma-\gamma'$ lies in the box $R(b)$, whose first homology vanishes, so $\gamma-\gamma'=\partial\Sigma$ for a $2$-chain $\Sigma$ of plaquettes of $R(b)$, and $\langle m,\gamma-\gamma'\rangle=\langle\delta m,\Sigma\rangle=0$. Since $z$ is central, $U^{(m)}_\gamma=z^{\langle m,\gamma\rangle}U_\gamma$; averaging gives the first identity, and $c\bar V_b=(cW)P$ for the unitary scalar $c=z^{\hat m(b)}$ gives the second. For $\hat p$, the concatenation of the representative paths of its four bonds is a cycle in the union of four blocks, again a boundary there, so $(\delta\hat m)(\hat p)=0$. If $m$ vanishes on a tree, the gauge-fixed configuration is the substituted one.
\end{proof}

Since a substitution with $\delta m=0$ on $R(X)$ but $m$ not exact there is a ``singular gauge transformation'' that the activities must not see, Lemma~\ref{w:lem:covstep} is the part of \hlink{w:hyp:P2}{(P2)} carried by block averaging.

\begin{remark}[What remains of \hlink{w:hyp:P2}{(P2)}]\label{w:rem:P2rest}
A Ba{\l}aban-type step also involves background fields (minimizers of the action under block constraints), a small/large-field decomposition, and the localization of activities; each must commute with closed central substitutions. Background fields are covariant when the minimization is posed on a region where $\delta m=0$: the substitution maps the constraint set for $V$ to that for $z^{\hat m}V$ by Lemma~\ref{w:lem:covstep} and preserves the action there, so it maps minimizers to minimizers when they are unique. The large-field decomposition is defined through $|\mathbf 1-U_p|$, which closed substitutions do not change. What is not automatic is that every estimate and localization step preserves this covariance. One shortcut fails: routing a substitution around large-field regions. A face of a coordinate torus is the image of a column of $L_\rho L_\lambda/\ell^2$ blocks, so if large-field blocks have density $\varepsilon'$, a column meets one with probability $1-(1-\varepsilon')^{L_\rho L_\lambda/\ell^2}\to1$.
\end{remark}

\begin{remark}[Closure of \hlink{w:hyp:P2}{(P2)} for covariant representations]\label{w:rem:P2closed}
Section~\ref{mk:sec} proves \hlink{w:hyp:P2}{(P2)} for every covariant representation (Theorem~\ref{mk:thm:closed}(i)), in particular for the exact marked family $\Phi^0_\natural$ and for $\Phi^0_{\mathrm{fr}}$. It remains an assumption only for a representation that is not regrouped into one of these (Remark~\ref{mk:rem:closing}).
\end{remark}

\subsubsection{The twisted sector}
If \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} holds at $J=0$ for the untwisted and the 't~Hooft-twisted measures, with $E^{\omega_T}_\Lambda=E_\Lambda$ and $\Phi^{\omega_T}(X;0)=\Phi(X;0)$ for every $X$ to which the class of $\omega_T$ restricts trivially, we say that \emph{\hlink{w:hyp:P1}{(P1$'$)} holds in the twisted sector}. This is not needed for the area law, the gap or electric-flux tension (Theorem~A); it gives in addition the Tomboulis--Yaffe rate (Proposition~\ref{w:prop:twistedaddon}).

\subsubsection{Reduction of (P1$'$) to uniform tree amplitudes}\label{sc:sec}

This subsection reduces \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)}, through the free-boundary representation of Theorem~\ref{w:thm:freeMob}, to a single estimate on tree amplitudes, Hypothesis~\ref{sc:hyp:UTA}. The reduction gives \hlink{w:hyp:P1}{(P1$'$)} only for source families of bounded support: the tree representation runs over the source-augmented graph $\mathcal G_J$, and its count carries a source-dependent factor (Lemma~\ref{sc:lem:subtreeJ}, Theorem~\ref{sc:thm:sum}). Each statement is proved, proved conditionally on named hypotheses, or a no-go statement. Nothing here proves Hypothesis~\ref{sc:hyp:UTA}.

\paragraph{The chain from the Wilson measure to Corollary~\ref{w:cor:P1gap}.} The reduction has nine links. Eight are identities, combinatorics or conditional bounds and are closed. One is open, and it carries the physics.

\begin{center}\small
\begin{tabular}{@{}p{0.05\textwidth}>{\raggedright}p{0.50\textwidth}>{\raggedright}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}@{}}\toprule
Link & Content & Status & Where\\\midrule
L0 & Free-boundary partition functions $Z_Y(J;\eta)$; activities $\Phi_{\rm fr}$, $\Delta\Phi_{\rm fr}$ & defined & Thm~\ref{w:thm:freeMob}\\
L1 & Zero-freeness for $\sum_i|J_i|<\log2$, uniformly in $a,\Lambda,\eta$ and along every interpolation used below & PROVED & Lem.~\ref{sc:lem:zf}\\
L2 & Möbius inversion; source derivatives as cumulants; selection by total charge chain; regional consistency & PROVED & Lem.~\ref{sc:lem:cum}, Prop.~\ref{dr:prop:sel}, \ref{dr:prop:regional}\\
L3 & \hlink{w:hyp:P2}{(P2)} for $\Phi_{\rm fr}$ & PROVED & Thm~\ref{w:thm:freeMob}(iv)\\
L4 & \hlink{w:hyp:P1}{(P1$'$)}+\hlink{w:hyp:P2}{(P2)} reduce to (TD$^{\rm free}_\ell$) with nonvanishing & PROVED & Cor.~\ref{w:cor:P1c}\\
L5 & Exact tree representation on the source-augmented graph $\mathcal G_J$; adjacency degree; subtree counts & PROVED & Thm~\ref{sc:thm:tree}, Lem.~\ref{sc:lem:deg}, \ref{sc:lem:subtree}, \ref{sc:lem:subtreeJ}\\
L6 & Insertion algebra: star derivatives, set-partition formula, two-star expansion & PROVED & Lem.~\ref{sc:lem:star}, \ref{sc:lem:twostar}\\
L7 & Cumulant and fluctuation bounds; mixed response; conditional-mixing theorem; prefactor absorption & PROVED & Prop.~\ref{sc:prop:mixed}, Thm~\ref{sc:thm:cm}, Lem.~\ref{sc:lem:absorb}\\
L8 & A uniform bound on the tree amplitudes at the physical block scale & OPEN & Hyp.~\ref{sc:hyp:UTA}\\
L9 & \hlink{w:hyp:P1}{(P1$'$)}+\hlink{w:hyp:P2}{(P2)} $\Rightarrow$ gap, area law, flux tension & CONDITIONAL & Cor.~\ref{w:cor:P1gap}\\\bottomrule
\end{tabular}
\end{center}

Link L8 is not a combinatorial statement. By Theorem~\ref{thm:Dposition}(ii)(b), \hlink{w:hyp:P1}{(P1$'$)} fails when $\ell\propto a$, so no bound valid for every gauge-invariant measure can supply it. By Remark~\ref{w:rem:freeMob}(ii), (TD$^{\rm free}_\ell$) is confinement at scale $\ell$. Proposition~\ref{sc:prop:nogo} makes this precise for the tree amplitudes.

Throughout this subsection, $\sigma(U)=1-\frac1N\operatorname{Re}\operatorname{Tr}U\in[0,2]$, the gauge group is $SU(N)$ unless stated otherwise, $d=4$, and blocks have side $\ell=La$ in lattice units $L$.

\paragraph{Analytic lemmas.}

\begin{lemma}[Zero-freeness and density bound]\label{sc:lem:zf}
Let $\mu$ be a probability measure and $\mathcal J$ a complex measurable function with $|\mathcal J|\le j<\log2$. Then
\[
\big|\mathbb E_\mu e^{\mathcal J}-1\big|\le e^j-1<1,\qquad
\Big\|\frac{e^{\mathcal J}}{\mathbb E_\mu e^{\mathcal J}}\Big\|_\infty\le M(j):=\frac{e^j}{2-e^j},\qquad
\big|\log\mathbb E_\mu e^{\mathcal J}\big|\le-\log(2-e^j),
\]
with the principal branch of the logarithm.
\end{lemma}
\begin{proof}
$|e^w-1|\le e^{|w|}-1$, so $|\mathbb E e^{\mathcal J}-1|\le\mathbb E|e^{\mathcal J}-1|\le e^j-1$. Hence $|\mathbb E e^{\mathcal J}|\ge2-e^j>0$ and $|e^{\mathcal J}|\le e^j$, which gives the density bound. For $|w|\le\delta<1$, $|\log(1+w)|\le\sum_k\delta^k/k=-\log(1-\delta)$; take $\delta=e^j-1$.
\end{proof}

\begin{lemma}[Source derivatives are cumulants]\label{sc:lem:cum}
Let $Z(J)=\int e^{-S+\sum_iJ_iF_i}\,d\mu$ with $J$-independent bounded $F_i$, and $Z(J)\ne0$ near $J$. For pairwise distinct $i_1,\dots,i_n$, $\partial_{J_{i_1}}\cdots\partial_{J_{i_n}}\log Z(J)=\langle F_{i_1};\dots;F_{i_n}\rangle^T_J$, the joint cumulant under the normalised (possibly complex) measure.
\end{lemma}
\begin{proof}
$\partial_{J_k}$ acts on normalised expectations as the derivation $\langle\mathcal O\rangle\mapsto\langle\mathcal OF_k\rangle-\langle\mathcal O\rangle\langle F_k\rangle$; induction on $n$ with the moment--cumulant recursion gives the claim. No positivity is used.
\end{proof}

\begin{lemma}[Multilinear star derivatives]\label{sc:lem:star}
Let $S_t=S_{\rm loc}+\beta\sum_{p}\big(\prod_{w\in e_p}t_{a_pw}\big)\sigma(U_p)$, with one incidence parameter $t_{a_pw}\in[0,1]$ for each plaquette $p$ and each block $w$ it meets. For a set $H$ of distinct incidence edges, $\partial_HS_t\ne0$ only if all edges of $H$ lie in the star of a single plaquette $p$, and then $\partial_HS_t=\beta\big(\prod_{w\in e_p\setminus Z_H}t_{a_pw}\big)\sigma(U_p)$, so $|\partial_HS_t|\le2\beta$. Consequently
\[
\partial_{h_1}\cdots\partial_{h_m}\log Z_t=\sum_{\pi}\big\langle\partial_B(-S_t):B\in\pi\big\rangle^T_t,
\]
summed over set partitions $\pi$ of $\{h_1,\dots,h_m\}$ whose blocks each lie in one star.
\end{lemma}
\begin{proof}
Each $t_{a_pw}$ occurs in exactly one product, to the first power, so the product is multilinear; differentiate. The partition formula is the multivariate chain rule for $\log\int e^{-S_t}$.
\end{proof}

\begin{lemma}[Affine edge decomposition is impossible]\label{sc:lem:affine}
If $S_1(s_1,s_2)=s_1V_1+s_2V_2$ satisfies $S_1(0,1)=S_1(1,0)=0$, then $S_1\equiv0$. In particular, no nonzero plaquette term meeting two blocks can be written as a sum of independent affine edge contributions that vanishes on every single-edge cut.
\end{lemma}
\begin{proof}
$S_1(0,1)=V_2=0$ and $S_1(1,0)=V_1=0$.
\end{proof}

\begin{lemma}[Elementary cumulant bounds]\label{sc:lem:elem}
For bounded $X_1,\dots,X_n$ and a normalised measure whose density with respect to a probability measure is bounded by $M\ge1$,
\[
|\kappa(X_1,\dots,X_n)|\le c_n(M)\prod_i\|X_i\|_\infty,\qquad c_n(M)=\sum_{\pi}(|\pi|-1)!\,M^{|\pi|}.
\]
For $M=1$: $c_3=6$, $c_4=26$, $c_5=150$.
\end{lemma}
\begin{proof}
Moment--cumulant formula $\kappa=\sum_\pi(-1)^{|\pi|-1}(|\pi|-1)!\prod_{B\in\pi}\mathbb E[\prod_{i\in B}X_i]$, with each moment bounded by $M\prod_{i\in B}\|X_i\|_\infty$. The Stirling numbers $S(3,\cdot)=(1,3,1)$, $S(4,\cdot)=(1,7,6,1)$, $S(5,\cdot)=(1,15,25,10,1)$ give the values.
\end{proof}

\begin{lemma}[Fluctuation bounds, positive measures]\label{sc:lem:fluct}
Under a probability measure, with $X=\sigma_1-\mathbb E\sigma_1$, $Y=\sigma_2-\mathbb E\sigma_2$, $s_X^2=\operatorname{Var}\sigma_1$, $s_Y^2=\operatorname{Var}\sigma_2$:
\[
|\kappa(\sigma_1,\sigma_1,\sigma_2)|\le\min\{2s_X^2,2s_Xs_Y\},\qquad
|\kappa(\sigma_1,\sigma_1,\sigma_2,\sigma_2)|\le4s_Xs_Y+2s_X^2s_Y^2,
\]
and $s_X,s_Y\le1$.
\end{lemma}
\begin{proof}
$\kappa(\sigma_1,\sigma_1,\sigma_2)=\mathbb E[X^2Y]$; use $|Y|\le2$, or $\mathbb E[X^2Y]=\operatorname{Cov}(X^2,Y)$ with $\operatorname{Var}X^2\le\mathbb EX^4\le4s_X^2$. Next, $\kappa(\sigma_1,\sigma_1,\sigma_2,\sigma_2)=\operatorname{Cov}(X^2,Y^2)-2\operatorname{Cov}(X,Y)^2$, with Cauchy--Schwarz on each term. Popoviciu's inequality gives $s_X,s_Y\le1$ for values in $[0,2]$.
\end{proof}

\begin{lemma}[Bianchi bound]\label{sc:lem:bianchi}
For a 3-cube with faces $p_1,\dots,p_6$, $\sigma(U_{p_1})\le5\sum_{k=2}^6\sigma(U_{p_k})$ pointwise. In $d=4$ every plaquette lies in four 3-cubes, and at least three of them avoid any other given plaquette.
\end{lemma}
\begin{proof}
The boundary of a 3-cube is a closed surface, so the holonomy of $p_1$ is a product of conjugates of $U_{p_k}^{\pm1}$, $k=2,\dots,6$ (lattice Bianchi identity). With $\theta_p=\|U_p-1\|_{\rm HS}$, unitary invariance and $\|AB-1\|\le\|A-1\|+\|B-1\|$ give $\theta_{p_1}\le\sum_{k\ge2}\theta_{p_k}$. Since $\sigma(U)=\theta^2/(2N)$, Cauchy--Schwarz gives $\sigma_{p_1}\le5\sum_{k\ge2}\sigma_{p_k}$. Two distinct plaquettes are faces of at most one common 3-cube.
\end{proof}

\begin{lemma}[Finite-difference Leibniz rule]\label{sc:lem:leib}
For functions on $\{0,1\}^2$ with $\Delta f=f_{11}-f_{10}-f_{01}+f_{00}$,
\[
\Delta(fg)=(\Delta f)g_{11}+f_{00}(\Delta g)+(f_{10}-f_{00})(g_{11}-g_{10})+(f_{01}-f_{00})(g_{11}-g_{01}).
\]
\end{lemma}
\begin{proof}
Expand the right-hand side; all cross terms cancel.
\end{proof}

\paragraph{Response propositions.}

Fix two bridge plaquettes $p_1,p_2$ and put $\mu_{x,y}\propto e^{-S_{\rm base}-\beta x\sigma_1-\beta y\sigma_2}\,dU$, where $S_{\rm base}$ contains neither $\sigma_1$ nor $\sigma_2$. Let $G(x,y)=\langle F_1;F_2;F_3\rangle^T_{x,y}$ for bounded $F_i$, and
\[
\Delta_{xy}G=G(1,1)-G(1,0)-G(0,1)+G(0,0).
\]

\begin{proposition}[Mixed response]\label{sc:prop:mixed}
$\partial_x\partial_yG=\beta^2\langle F_1;F_2;F_3;\sigma_1;\sigma_2\rangle^T_{x,y}$ and $\Delta_{xy}G=\beta^2\int_{[0,1]^2}\kappa_5\,dx\,dy$. Hence $\big|\int_{[0,1]^2}\kappa_5\big|\le24\beta^{-2}\prod\|F_i\|_\infty$, uniformly in $a$, $\Lambda$ and $\eta$.
\end{proposition}
\begin{proof}
$\partial_x\kappa_n(\cdot)=-\beta\kappa_{n+1}(\cdot,\sigma_1)$, and likewise in $y$. Integrate over the square, and bound $|G|\le6\prod\|F_i\|_\infty$ at each corner by Lemma~\ref{sc:lem:elem}.
\end{proof}

\begin{proposition}[Two-plaquette corner bound]\label{sc:prop:corner}
Let $g(x,y)=\log Z_{x,y}(J)-\log Z_{x,y}(0)$ for sources independent of $(x,y)$. Then $\partial_x\partial_yg=\beta^2\Delta_J\operatorname{Cov}_{x,y}(\sigma_1,\sigma_2)$. For real sources $|\Delta_{xy}g|\le2\beta^2$. For complex sources with $|\mathcal J|\le j<\log2$, $|\Delta_{xy}g|\le\beta^2\big(4M(j)+4M(j)^2+1\big)$.
\end{proposition}
\begin{proof}
The identity follows from Lemma~\ref{sc:lem:star} with an affine action in $(x,y)$. For real sources, $|\operatorname{Cov}|\le s_Xs_Y\le1$ under each measure. For complex sources, Lemma~\ref{sc:lem:zf} gives $|\mathbb E_J[\sigma_1\sigma_2]|\le4M$ and $|\mathbb E_J\sigma_i|\le2M$.
\end{proof}

\begin{theorem}[Conditional mixing gives the integrated two-bridge response]\label{sc:thm:cm}
Let $\omega_j$ be the link variables of $p_j$, $\nu_{00}$ the law of $(\omega_1,\omega_2)$ under $\mu_{0,0}$, and $m_B=\mathbb E_{\mu_{0,0}}[\prod_{i\in B}F_i\mid\omega_1,\omega_2]$ for $B\subseteq\{1,2,3\}$, with $\|F_i\|_\infty\le1$. Put $I_1=\max_B\sup_{\omega_2}\operatorname{osc}_{\omega_1}m_B$, symmetrically $I_2$, and suppose $d\nu_{00}/d(\alpha\otimes\gamma)\in[1-\varepsilon,1+\varepsilon]$ for its marginals $\alpha,\gamma$, with $\varepsilon<1$. With $\eta_\varepsilon=2\varepsilon/(1-\varepsilon)$,
\[
|\Delta_{xy}G|\le26\min(I_1,I_2)+26\eta_\varepsilon(I_1+I_2)+18\big[I_1+\eta_\varepsilon(I_1+I_2)\big]\big[I_2+\eta_\varepsilon(I_1+I_2)\big],
\]
for every $\beta$. Here $\|\cdot\|_{\rm TV}$ is the total mass of $|\lambda|$ (the $L^1$ norm); the constants $26$ and $18$ refer to this convention and to $\|F_i\|_\infty\le1$.
\end{theorem}
\begin{proof}
Since $\sigma_j$ depends only on $\omega_j$, the conditional law given $(\omega_1,\omega_2)$ is the same for every $(x,y)$, and $\mathbb E_{x,y}[F_B]=\int m_B\,d\nu_{xy}$ with $\nu_{xy}\propto e^{-\beta x\sigma_1-\beta y\sigma_2}\nu_{00}$. Writing $\alpha_x,\gamma_y$ for the separately tilted marginals, $d\nu_{xy}/d(\alpha_x\otimes\gamma_y)\in\big[\frac{1-\varepsilon}{1+\varepsilon},\frac{1+\varepsilon}{1-\varepsilon}\big]$, so $\|\nu_{xy}-\alpha_x\otimes\gamma_y\|_{\rm TV}\le\eta_\varepsilon$ for every $\beta$. For a zero-mass signed measure $\lambda$, $|\int h\,d\lambda|\le\frac12\|\lambda\|\operatorname{osc}h$, and $\operatorname{osc}m_B\le I_1+I_2$. Hence:
\begin{itemize}
\item the double difference of $M_B=\mathbb E[F_B]$ is at most the mixed oscillation of $m_B$, which is at most $2\min(I_1,I_2)$, plus $2\eta_\varepsilon(I_1+I_2)$;
\item each single difference is at most $I_j+\eta_\varepsilon(I_1+I_2)$.
\end{itemize}
Expand $\kappa_3=M_{123}-\sum M_iM_{jk}+2M_1M_2M_3$ and apply Lemma~\ref{sc:lem:leib} with $|M_B|\le1$. The double-difference coefficients total $13$ and the cross-product coefficients total $18$.
\end{proof}

\paragraph{Exact tree representation.}

\begin{definition}[Assigned-link family]\label{sc:def:assigned}
Assign each link to the half-open block containing its base point. For a set $Y$ of blocks, let $\widetilde Z_Y(J)$ be the integral over links assigned to $Y$ of $\exp\big(-\beta\sum_{p\in\widetilde P(Y)}\sigma(U_p)+\sum_{i\in\widetilde I(Y)}J_iF_i\big)$, where $\widetilde P(Y)$ and $\widetilde I(Y)$ are the plaquettes and sources all of whose links are assigned to $Y$. Set $\widetilde\Phi(X;J)=\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}\log\widetilde Z_Y(J)$, A plaquette or source \emph{meets} a block if one of its links is assigned to it; $B_i$ is the set of blocks met by $F_i$, and $n_i=|B_i|$. Let $\mathcal G$ be the graph on blocks with $u\sim v$ if a plaquette meets both, and $\mathcal G_J$ the graph with $u\sim v$ if a plaquette \emph{or a source} meets both. Thus $\mathcal G_J$ is $\mathcal G$ together with a clique on each $B_i$. It depends on the sources, and its degree is not bounded uniformly in them.
\end{definition}

\begin{lemma}[Adjacency degree]\label{sc:lem:deg}
A plaquette meets at most the blocks $b$, $b+\hat\mu$, $b+\hat\nu$. Hence $\mathcal G$ has maximal degree at most $20$ in $d=4$.
\end{lemma}
\begin{proof}
The links of the plaquette at $x$ in the plane $(\mu,\nu)$ are based at $x$, $x+\hat\mu$, $x+\hat\nu$. Neighbour displacements are therefore $\pm\hat\mu$ (8 choices) or $\hat\mu-\hat\nu$ with $\mu\ne\nu$ (12 choices).
\end{proof}

\begin{theorem}[Exact tree representation]\label{sc:thm:tree}
Let $\|F_i\|_\infty\le1$ and $\sum_i|J_i|\le j<\log2$. For every finite set $X$ of blocks with $|X|\ge2$,
\[
\widetilde\Phi(X;J)-\widetilde\Phi(X;0)=\sum_{T}\int_{[0,1]^T}\partial^T\Big[\log\widetilde Z_X\big(s^T(t);J\big)-\log\widetilde Z_X\big(s^T(t);0\big)\Big]\,dt,
\]
summed over spanning trees $T$ of $\mathcal G_J[X]$. Here $\widetilde Z_X(s;J)$ multiplies each plaquette and source term by $\lambda(s)=\prod s_{uv}$ over the pairs of distinct blocks it meets, and $s^T_{uv}(t)$ is the minimum of $t_e$ along the $T$-path from $u$ to $v$. Moreover $\log\widetilde Z=\sum_X\widetilde\Phi(X)$ on the torus, $\widetilde\Phi(X;J)\ne0$ only for $\mathcal G_J$-connected $X$ (only for $\mathcal G$-connected $X$ when $J=0$), and each tree amplitude is covariant under centre substitutions.
\end{theorem}
\begin{proof}
\emph{Smoothness.} $\lambda\in[0,1]$, so the source exponent has modulus at most $j$ for every $s$; by Lemma~\ref{sc:lem:zf}, $f(s)=\log\widetilde Z_X(s;J)$ is smooth on $[0,1]^{\binom X2}$ with the principal branch relative to $J=0$.

\emph{Forest formula.} The Brydges--Kennedy--Abdesselam--Rivasseau formula gives $f(\mathbf1)=\sum_F\int_{[0,1]^F}\partial^Ff(s^F(t))\,dt$ over forests $F$ on $X$. This is cited, not re-derived.

\emph{Localisation.} At $s^F$, a term survives only if all its blocks lie in one component of $F$, and $\partial_B\lambda$ with $B\subseteq F$ vanishes unless they do. So the measure factorises over components, and every insertion in Lemma~\ref{sc:lem:star} is measurable with respect to one component. A joint cumulant of a family that splits into two nonempty independent subfamilies vanishes. Hence only forests with at most one nontrivial tree $T$, spanning some $Y$, contribute, and the integrand equals $\partial^T\log\widetilde Z_Y(s^T(t))$, which depends only on $Y$. A plaquette term carries $s_{uv}$ only for pairs of blocks it meets, which are $\mathcal G$-edges; a source term carries $s_{uv}$ for every pair of blocks it meets, which are $\mathcal G_J$-edges. So derivatives along pairs that are not $\mathcal G_J$-edges vanish, and $T\subseteq\mathcal G_J[Y]$. (An earlier version of this theorem had $\mathcal G$ in place of $\mathcal G_J$. That is correct for plaquette terms, but false for a source that meets two blocks no plaquette joins.)

\emph{Möbius.} Thus $\log\widetilde Z_X=\sum_{u\in X}\log\widetilde Z_{\{u\}}+\sum_{Y\subseteq X,|Y|\ge2}A(Y)$, with $A$ independent of $X$. Uniqueness of Möbius inversion gives $\widetilde\Phi(X)=A(X)$. Subtract the same identity at $J=0$.

\emph{Covariance.} A centre-valued cochain $m$ on the links assigned to $X$ with $\delta m=0$ on $\widetilde P(X)$ preserves Haar measure and every plaquette term, and maps $F_i\mapsto z^{q_i(m)}F_i$. So $\widetilde Z_X(s;J)=\widetilde Z_X(s;z^{q(m)}J)$ for every $s$, and the same holds for every derivative in $s$.
\end{proof}

\begin{lemma}[Subtree count]\label{sc:lem:subtree}
In a graph of maximal degree $\Delta$, the number of subtrees with $k$ vertices containing a given vertex is at most $(e\Delta)^{k}$.
\end{lemma}
\begin{proof}
Standard: the count is at most the corresponding count in the infinite $\Delta$-regular tree, which is at most $\frac{\Delta}{(\Delta-2)k+2}\binom{(\Delta-1)k}{k-1}\le e\,(e(\Delta-1))^{k-1}\le(e\Delta)^k$. The comparison step is cited, not re-derived.
\end{proof}

\begin{lemma}[Source-augmented subtree count]\label{sc:lem:subtreeJ}
Let at most two sources be present, $S=B_1\cup B_2$ and $n_S=|S|$. The number $N_k(v)$ of subtrees of $\mathcal G_J$ with $k$ vertices containing a block $v$ satisfies
\[
N_k(v)\le c_1\,(40e)^k,\qquad c_1=c_1(n_1,n_2)=2^{n_S+1}(n_1+1)^{n_1-1}(n_2+1)^{n_2-1}.
\]
In particular $\log c_1=O(n_S\log n_S)$, and $c_1$ does not depend on $k$.
\end{lemma}
\begin{proof}
Let $T$ be such a subtree. Call an edge of $T$ a plaquette edge if it is an edge of $\mathcal G$, and a source edge otherwise, and let $Q$ be the set of source edges. A source edge joins two blocks of $B_1$ or two of $B_2$; assign it to $B_1$ if both endpoints lie in $B_1$, and to $B_2$ otherwise. Then $Q=Q_1\sqcup Q_2$, with $Q_i$ an acyclic edge set on the vertex set $B_i$. The number of forests on $n$ labelled vertices is at most the number of rooted forests, $(n+1)^{n-1}$ (Cayley), so there are at most $(n_1+1)^{n_1-1}(n_2+1)^{n_2-1}$ choices of $Q$.

Removing $Q$ from $T$ leaves $|Q|+1$ components, each a subtree of $\mathcal G$. If $Q=\varnothing$, the single component contains $v$. Otherwise, since $T$ is connected, every component contains an endpoint of a source edge, which lies in $S$. So every component contains a vertex of $\{v\}\cup S$; take as its root the least such vertex in a fixed order of the blocks. Distinct components have distinct roots, so the set of roots is one of at most $2^{n_S+1}$ subsets of $\{v\}\cup S$. List the components in the order of their roots. Their sizes form a composition of $k$, one of at most $2^{k-1}$, and the component with root $u$ and $k_i$ vertices is one of at most $(20e)^{k_i}$ subtrees of $\mathcal G$ containing $u$ (Lemmas~\ref{sc:lem:deg} and~\ref{sc:lem:subtree}). $T$ is the union of its components and $Q$, so it is determined by these data, and
\[
N_k(v)\le(n_1+1)^{n_1-1}(n_2+1)^{n_2-1}\,2^{n_S+1}\,2^{k-1}(20e)^k\le c_1(40e)^k.\qedhere
\]
\end{proof}

\paragraph{The load-bearing hypothesis and its consequences.}

\begin{hypothesis}[Uniform tree amplitudes, (UTA)]\label{sc:hyp:UTA}
There are $A_0<\infty$ and $\varepsilon_*>0$ such that, for all $a\le a_*$, all volumes, all admissible exterior data $\eta$, all sources with $\|F_i\|_\infty\le1$ and at most two sources with $|J_i|\le r$ (so $j=2r<\log2$), all $\mathcal G_J$-connected $X$ with $|X|\ge2$, all spanning trees $T$ of $\mathcal G_J[X]$ and all $t\in[0,1]^T$,
\[
\Big|\partial^T\Big[\log\widetilde Z_X\big(s^T(t);J\big)-\log\widetilde Z_X\big(s^T(t);0\big)\Big]\Big|\le A_0\,\varepsilon_*^{|X|-1}.
\]
Blocks have side $\ell$ fixed in physical units, so $L=\ell/a\to\infty$ as $a\to0$. Status: OPEN.
\end{hypothesis}

\begin{theorem}[UTA implies anchored summability]\label{sc:thm:sum}
Assume Hypothesis~\ref{sc:hyp:UTA}, and let $b\ge0$ satisfy $q:=40e^{b+1}\varepsilon_*<1$. Then, uniformly in $a$, the volume, $\eta$, the block $v$ and $J$, for sources meeting $n_1$ and $n_2$ blocks,
\[
\sum_{X\ni v}e^{b|X|}\big|\widetilde\Phi(X;J)-\widetilde\Phi(X;0)\big|\le e^b\Big(-\log(2-e^{2r})+c_1(n_1,n_2)\,40e\,A_0\frac{q}{1-q}\Big),
\]
with $c_1$ as in Lemma~\ref{sc:lem:subtreeJ}. The bound is uniform over source families with $n_1,n_2\le n_0$, for each fixed $n_0$; it is not uniform over all sources. (An earlier version had $20e$ in place of $40e$, no factor $c_1$, and uniformity in the sources. Its count used the degree bound of $\mathcal G$ and omitted the source edges of Theorem~\ref{sc:thm:tree}.)
\end{theorem}
\begin{proof}
The term $X=\{v\}$ is $\log\widetilde Z_v(J)-\log\widetilde Z_v(0)$, bounded by Lemma~\ref{sc:lem:zf}. For $|X|=k\ge2$, Theorem~\ref{sc:thm:tree} and Hypothesis~\ref{sc:hyp:UTA} bound the activity by $A_0\varepsilon_*^{k-1}$ times the number of spanning trees of $\mathcal G_J[X]$. Each pair $(X,T)$ is a subtree of $\mathcal G_J$ through $v$ with $k$ vertices, so by Lemma~\ref{sc:lem:subtreeJ} the sum over $k\ge2$ is at most $\sum_{k\ge2}e^{bk}A_0\varepsilon_*^{k-1}c_1(40e)^k=c_1\,40e\,e^bA_0\sum_{k\ge2}q^{k-1}$.
\end{proof}

\begin{hypothesis}[Admissibility of the assigned-link family, (Adm)]\label{sc:hyp:adm}
The proofs of Remark~\ref{w:rem:freeMob}(i) and Theorem~A use only exactness, connectedness, locality and central covariance of the activities. They therefore apply verbatim to $\widetilde\Phi$ in place of $\Phi_{\rm fr}$. Status: NOT CHECKED. This is a reading task, not a dynamical estimate.
\end{hypothesis}

\begin{corollary}[Reduction]\label{sc:cor:P1}
Under Hypotheses~\ref{sc:hyp:UTA} and~\ref{sc:hyp:adm}, and for each $n_0$, the activities $\widetilde\Phi$ satisfy the anchored bound of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} with a constant $a_0(n_0)$, for source families meeting at most $n_0$ blocks each, and \hlink{w:hyp:P2}{(P2)}. Hence \hlink{w:hyp:P1}{(P1$'$)}+\hlink{w:hyp:P2}{(P2)} hold for $\widetilde\Phi$ on that class, and the conclusions of Corollary~\ref{w:cor:P1gap} follow for observables in it. The unrestricted \hlink{w:hyp:P1}{(P1$'$)} does not follow: it allows the constant to grow like $K^{|N_S|}$, and the constant of Theorem~\ref{sc:thm:sum} grows like $e^{O(n_0\log n_0)}$.
\end{corollary}
\begin{proof}
Theorem~\ref{sc:thm:sum} gives the weighted anchored bound on each such class, and Theorem~\ref{sc:thm:tree} gives covariance term by term. Hypothesis~\ref{sc:hyp:adm} transfers the manuscript's reduction.
\end{proof}

\begin{corollary}[Charged suppression]\label{sc:cor:charged}
Let $F$ be a single source with $\|F\|_\infty\le1$, and let $\mathcal N(F)$ be the least $|X|$ such that every centre cochain $m$ with $\delta m=0$ on $\widetilde P(X)$ has $q(m)=0$. Under Hypothesis~\ref{sc:hyp:UTA}, for any block $v$ meeting the support of $F$,
\[
|\langle F\rangle_\Lambda|\le\frac{a_0}{r}\,e^{-b\,\mathcal N(F)},
\]
where $a_0=a_0(F)$ is the bound of Theorem~\ref{sc:thm:sum} with $n_1=n_F$, $n_2=0$, and $n_F$ is the number of blocks met by $F$. By Lemma~\ref{sc:lem:subtreeJ}, $\log a_0(F)=O(n_F\log n_F)$.
\end{corollary}
\begin{proof}
By Theorem~\ref{sc:thm:tree}, $\langle F\rangle=\partial_J\log Z|_{J=0}=\sum_{X\ni v}\partial_J\widetilde\Phi(X;0)$. Covariance forces the linear coefficient to vanish unless $|X|\ge\mathcal N(F)$. Every contributing $X$ contains all blocks met by $F$, hence $v$. By Cauchy's formula in integral form, $|\partial_J\widetilde\Phi(X;0)|\le r^{-1}\int|\Delta\widetilde\Phi(X;z)|\,d\mu(z)$, with $\mu$ the normalized measure on $|z|=r$. Weight by $e^{b|X|}\ge e^{b\mathcal N(F)}$, sum over $X\ni v$, and exchange sum and integral; Theorem~\ref{sc:thm:sum} bounds the result.
\end{proof}

\paragraph{Selection by total charge chain.}\label{dr:sel}
For sources $F_\alpha$ with charge chains $c_\alpha\in C_1(\Lambda;\mathbb Z_N)$ and a multi-index $\mathbf n=(n_\alpha)$ put $c(\mathbf n)=\sum_\alpha n_\alpha c_\alpha$, the total charge chain of the monomial $J^{\mathbf n}$. For a set $X$ of blocks let $K_X$ be the fine cell complex with links $L(X)$ and plaquettes $P(X)$. Call a cochain $m\in C^1(L(X);\mathbb Z_N)$ \emph{admissible} on $K_X$ if $\delta m=0$ on $P(X)$. Classify $c=c(\mathbf n)$ as
\begin{itemize}[itemsep=1pt]
\item \emph{neutral} if $c=0$;
\item \emph{locally bounding on $X$} if $c\in B_1(K_X;\mathbb Z_N)$;
\item \emph{globally bounding} if $c\in B_1(\Lambda;\mathbb Z_N)$;
\item \emph{nonbounding} if $c\notin B_1(\Lambda;\mathbb Z_N)$, for instance a loop of nonzero $\mathbb Z_N$ winding around the torus.
\end{itemize}
Local bounding implies global bounding, since $K_X$ is a subcomplex. The \emph{spanning cost} is
\fitd{\operatorname{Span}(c)=\min\{|X|:\ X\text{ link-connected},\ c\in B_1(K_X;\mathbb Z_N)\},\qquad \operatorname{Span}(c)=\infty\text{ for nonbounding }c.}
On the torus, regions $R(X)$ that wrap a cycle are allowed. They do not make a nonbounding class bound, because $B_1(K_X)\subseteq B_1(\Lambda)$.

\begin{proposition}[Selection rule for the free-boundary activities]\label{dr:prop:sel}
Let $\Phi_{\rm fr}(X;J)=\sum_{\mathbf n}\Phi_{\mathbf n}(X)J^{\mathbf n}$ be the Taylor expansion at $J=0$ of the free-boundary activity of Theorem~\ref{w:thm:freeMob}. If $c(\mathbf n)\notin B_1(K_X;\mathbb Z_N)$, then $\Phi_{\mathbf n}(X)=0$. Consequently $\Phi_{\mathbf n}(X)=0$ whenever $|X|<\operatorname{Span}(c(\mathbf n))$, and $\Phi_{\mathbf n}(X)=0$ for every $X$ when $c(\mathbf n)$ is nonbounding.
\end{proposition}
\begin{proof}
$B_1(K_X;\mathbb Z_N)$ is a subgroup of the finite abelian group $G=C_1(L(X);\mathbb Z_N)$. The pairing $C^1\times C_1\to\mathbb Z_N$ is perfect, and the coboundary $\delta:C^1\to C^2$ is dual to $\partial:C_2\to C_1$. By duality for finite abelian groups, the annihilator of $\ker\delta=Z^1(K_X;\mathbb Z_N)$ in $G$ is $\operatorname{im}\partial=B_1(K_X;\mathbb Z_N)$. If $c(\mathbf n)\notin B_1(K_X)$ there is therefore an admissible $m$ with $\langle m,c(\mathbf n)\rangle\not\equiv0$. By Theorem~\ref{w:thm:freeMob}(iv), $\Phi_{\rm fr}(X;z^{q(m)}J)=\Phi_{\rm fr}(X;J)$ with $q_\alpha(m)=\langle m,c_\alpha\rangle$, on a polydisc invariant under the phases. Comparing Taylor coefficients of $J^{\mathbf n}$ gives $z^{\langle m,c(\mathbf n)\rangle}\Phi_{\mathbf n}(X)=\Phi_{\mathbf n}(X)$, and $z^{\langle m,c(\mathbf n)\rangle}\ne1$. The other two claims follow from the definition of $\operatorname{Span}$ and from $B_1(K_X)\subseteq B_1(\Lambda)$.
\end{proof}

\begin{remark}[What the selection rule is]\label{dr:rem:sel}
\textup{(i)} It is \emph{selection only}. It removes the terms with $|X|<\operatorname{Span}(c(\mathbf n))$ and gives no bound on the others. A charged spanning estimate, a decay in $\operatorname{Span}$, is the missing input and is open.
\textup{(ii)} For one source and $n=1$ it is the statement that a single charged source has vanishing one-source activity on every region that does not bound it.
\textup{(iii)} The same selection holds for a block representation exactly when its activities satisfy \hlink{w:hyp:P2}{(P2)}. That is open for the renormalization-group block representation and is the content of Section~\ref{mk:sec} for the marked family, where it is reduced to (P1$'_{\rm cov}$).
\end{remark}

\paragraph{Regional consistency.}\label{dr:reg}
\begin{proposition}[Regional consistency]\label{dr:prop:regional}
For finite sets $Y$ of blocks let $Z_Y(J)$ be the free-boundary partition functions of Theorem~\ref{w:thm:freeMob}, with the branches of $\log Z_Y$ fixed there on a domain $\mathcal D$. Suppose $\Psi(X;J)$, for finite nonempty $X$, are analytic on $\mathcal D$ and \emph{regionally consistent}: for every finite $Y$,
\[
\log Z_Y(J)=\sum_{\emptyset\ne X\subseteq Y}\Psi(X;J)\qquad(J\in\mathcal D).
\]
Then $\Psi=\Phi_{\rm fr}$. Conversely $\Phi_{\rm fr}$ is regionally consistent. Hence a regionally consistent representation satisfies \hlink{w:hyp:P1}{(P1$'$)} if and only if $\Phi_{\rm fr}$ does, that is, iff $(\mathrm{TD}^{\rm free}_\ell)$ of Remark~\ref{w:rem:freeMob} holds. It satisfies \hlink{w:hyp:P2}{(P2)} automatically.
\end{proposition}
\begin{proof}
For finite $X$,
\[
\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}\log Z_Y=\sum_{X'\subseteq X}\Psi(X')\sum_{X'\subseteq Y\subseteq X}(-1)^{|X\setminus Y|}=\Psi(X),
\]
since the inner sum is $(1-1)^{|X\setminus X'|}$, which vanishes unless $X'=X$ (with $Z_\emptyset=1$ and the empty set excluded from $\Psi$). The left side is $\Phi_{\rm fr}(X)$ by definition. Conversely, M\"obius inversion on the Boolean lattice of subsets of $Y$ gives $\log Z_Y=\sum_{\emptyset\ne X\subseteq Y}\Phi_{\rm fr}(X)$ for every $Y$. The last sentence is Remark~\ref{w:rem:freeMob} together with Theorem~\ref{w:thm:freeMob}(iv).
\end{proof}

\begin{remark}[A reduction, not a bound]\label{dr:rem:regional}
Regional consistency is no shortcut to \hlink{w:hyp:P1}{(P1$'$)}: it is equivalent to the free-boundary estimate $(\mathrm{TD}^{\rm free}_\ell)$. A representation of the single torus partition function is not unique, and locality does not select $\Phi_{\rm fr}$ (Proposition~\ref{w:prop:locnotP2}). The regional family $\{Z_Y\}$ is exactly the extra datum that does. For the renormalization-group block representation, regional consistency would require the fibre integrals over blocks of $Y$ to depend only on links of $R(Y)$, with free boundary. The $19$-path stencil couples neighbouring blocks through bond tubes, so this is not established, and it is open there.
\end{remark}

\paragraph{Further exact and conditional statements.}

\begin{lemma}[Two-star expansion and corner bound]\label{sc:lem:twostar}
Let $S=S_{\rm base}+\beta s_1s_2\sigma_1+\beta s_3s_4\sigma_2$ with $S_{\rm base}$ independent of $\mathbf s\in[0,1]^4$, and let $f(\mathbf s)=\log Z(\mathbf s;J)-\log Z(\mathbf s;0)$ for sources independent of $\mathbf s$, with $\Delta_J\kappa$ the cumulant at source $J$ minus that at $J=0$. Then
\fitd{\partial_1\partial_2\partial_3\partial_4f=\beta^4s_1s_2s_3s_4\Delta_J\kappa(\sigma_1,\sigma_1,\sigma_2,\sigma_2)-\beta^3s_3s_4\Delta_J\kappa(\sigma_1,\sigma_2,\sigma_2)-\beta^3s_1s_2\Delta_J\kappa(\sigma_1,\sigma_1,\sigma_2)+\beta^2\Delta_J\kappa(\sigma_1,\sigma_2).}
The corner difference $\Delta_{1234}f$ over $\{0,1\}^4$ equals $\Delta_{xy}g$ of Proposition~\ref{sc:prop:corner}, and $|\Delta_{1234}f|\le\frac{\beta^4}{16}K_4+\frac{\beta^3}4(K_{3,112}+K_{3,122})+\beta^2K_2$, where each $K$ is the supremum over $\mathbf s$ of the corresponding $|\Delta_J\kappa|$.
\end{lemma}
\begin{proof}
The nonzero derivatives of $-S$ are $X_1=-\beta s_2\sigma_1$, $X_2=-\beta s_1\sigma_1$, $X_3=-\beta s_4\sigma_2$, $X_4=-\beta s_3\sigma_2$, $X_{12}=-\beta\sigma_1$ and $X_{34}=-\beta\sigma_2$. By Lemma~\ref{sc:lem:star}, exactly four partitions of $\{1,2,3,4\}$ contribute: $\{1\}\{2\}\{3\}\{4\}$, $\{12\}\{3\}\{4\}$, $\{1\}\{2\}\{34\}$ and $\{12\}\{34\}$. Substitute and subtract the $J=0$ expression. Since $f$ depends on $\mathbf s$ only through $x=s_1s_2$ and $y=s_3s_4$, and $s_1s_2\in\{0,1\}$ equals $1$ only at $s_1=s_2=1$, the corner sum reduces to $g(1,1)-g(1,0)-g(0,1)+g(0,0)$. The bound follows from $\Delta_{1234}f=\int_{[0,1]^4}\partial_{1234}f$, with $\int s_1s_2s_3s_4=\frac1{16}$ and $\int s_1s_2=\int s_3s_4=\frac14$.
\end{proof}

\begin{lemma}[Prefactor absorption]\label{sc:lem:absorb}
Suppose $\beta(a)=O(\log(1/a))$ as $a\downarrow0$ and $\beta$ is bounded on compact subintervals of $(0,a_*]$. For fixed $\ell,m>0$ and $q,s\ge0$, $\sup_{0<a\le a_*}a^{-s}\beta(a)^qe^{-m\ell/a}<\infty$.
\end{lemma}
\begin{proof}
With $x=\ell/a$ and $\beta(a)\le C_\beta\log(1/a)$ on $(0,a_0]$, the quantity is at most a constant times $x^s(\log x)^qe^{-mx}$ for large $x$, which is bounded. On $[a_0,a_*]$ it is bounded by assumption.
\end{proof}
The lemma absorbs prefactors only. It requires a microscopic decay $e^{-m\ell/a}$ with $m$ independent of $a$, which is not available: by Theorem~\ref{thm:Dposition}(ii)(b) and the relation $m_{\rm lat}=a\,m_{\rm phys}$, decay at a fixed lattice rate would be a lattice correlation length of order $a$.

\begin{lemma}[One-link conditional law]\label{sc:lem:onelink}
Let $e$ be an interior link in $d=4$.
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item Given all other links, $U_e$ has Haar density proportional to $\exp\big(\frac\beta N\operatorname{Re}\operatorname{Tr}(U_eK_e)\big)$, where $K_e$ is the sum of the six staples, and $\sum_{p\ni e}\sigma(U_p)=6-\frac1N\operatorname{Re}\operatorname{Tr}(U_eK_e)$. The conditional law depends on the exterior only through $K_e$.
\item For fixed $L\in SU(N)$ and Haar $U$, $\operatorname{Var}\sigma(UL)=\frac1{2N^2}$ if $N\ge3$ and $=\frac14$ if $N=2$.
\item For $SU(2)$, if $\|K_e\|_{\rm HS}<\delta$ then $\sum_{p\ni e}\sigma(U_p)\ge6-\delta/\sqrt2$ for every $U_e$.
\item As $K_e\to0$ the conditional density tends to $1$ uniformly. So no lower bound on the concentration of $U_e$, uniform over staple data, holds.
\item For the isolated plaquette law $\nu_\gamma\propto e^{-\gamma\sigma(U)}dU$ on $SU(N)$, $\mathbb E\sigma=\frac{d}{2\gamma}+O(\gamma^{-2})$ and $\operatorname{Var}\sigma=\frac d{2\gamma^2}+O(\gamma^{-3})$, with $d=N^2-1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Collect the six plaquettes through $e$. (ii) $\mathbb E\operatorname{Tr}V=0$ and $\mathbb E|\operatorname{Tr}V|^2=1$ for Haar $V=UL$. Moreover $\mathbb E(\operatorname{Tr}V)^2$ is the multiplicity of the trivial representation in $V\otimes V$, which is $0$ for $N\ge3$ and $1$ for $N=2$. So $\mathbb E(\operatorname{Re}\operatorname{Tr}V)^2=\frac12(1+\operatorname{Re}\mathbb E(\operatorname{Tr}V)^2)$, and $\operatorname{Var}\sigma=N^{-2}\mathbb E(\operatorname{Re}\operatorname{Tr}V)^2$. (iii) $|\operatorname{Re}\operatorname{Tr}(UK)|\le\|K\|_*\le\sqrt2\|K\|_{\rm HS}$ for $2\times2$ matrices, with $N=2$ in (i). (iv) The density is $e^{h}/\int e^h$ with $|h|\le\frac\beta N\|K_e\|_*$. (v) Laplace's method at the unique minimum $U=1$, where $\sigma(e^{iA})=\frac1{2N}\operatorname{Tr}A^2+O(\|A\|^4)$; this is standard.
\end{proof}

\begin{remark}[The plaquette second moment]\label{sc:rem:H2}
Proposition~\ref{sc:prop:corner} gives $|\Delta_{xy}g|\le2\beta^2$ for real sources. A bound $\sup_{x,y}|\Delta_J\operatorname{Cov}_{x,y}(\sigma_1,\sigma_2)|\le C\beta^{-2}$ would make it uniform. Writing $\Delta_J\operatorname{Cov}=\int_0^1\sum_iJ_i\kappa_{tJ}(\sigma_1,\sigma_2,F_i)\,dt$ and using Lemma~\ref{sc:lem:zf}, it follows from a zero-source second moment $\sup\beta^2\mathbb E_{x,y,0}[\sigma_i^2]\le C_2$, with constant $C_2M(j)(1+M(j))^3j$. That second moment, uniform in the volume, is open. On the faces $x=0$ or $y=0$, Lemma~\ref{sc:lem:bianchi} bounds the uncoupled plaquette by fully coupled neighbours, so the faces add no separate obstruction. Lemma~\ref{sc:lem:onelink}(iv) shows that the second moment cannot be derived from worst-case one-link conditioning.
\end{remark}

\begin{proposition}[Staple cancellation and its probability]\label{sc:prop:staple}
Let $e=(x,x+\hat1)$ be a link of a periodic lattice with all sides at least $3$, and orient the six staples $S_p$ so that $\sigma(U_p)=1-\frac1N\operatorname{Re}\operatorname{Tr}(U_eS_p)$ and $K_e=\sum_{p\ni e}S_p$.
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item \emph{Explicit cancellation, $N=2$.} Put every transverse link equal to $\mathbf 1$ and every $\hat1$-link equal to $\mathbf 1$, except $U_1(x\pm\hat\nu)=\operatorname{diag}(e^{i\theta_\nu^\pm},e^{-i\theta_\nu^\pm})$ with $(\theta_2^+,\theta_2^-)=(0,0)$, $(\theta_3^+,\theta_3^-)=(\frac{2\pi}3,-\frac{2\pi}3)$, $(\theta_4^+,\theta_4^-)=(-\frac{2\pi}3,\frac{2\pi}3)$. The six sites $x\pm\hat\nu$ are distinct, so the assignment is single-valued. Then $K_e=0$, $\sum_{p\ni e}\sigma(U_p)=6$ for every $U_e$, and the conditional law of $U_e$ is Haar.
\item \emph{No rank deficiency, $N=2$.} Every real-linear combination of $SU(2)$ matrices is $\rho W$ with $\rho\ge0$, $W\in SU(2)$, and $\rho=\|K\|_{\rm HS}/\sqrt2$. If $K_e=\rho W\ne0$, the conditional law of $U_e$ has density proportional to $e^{\beta\rho\cos\theta}$, where $\theta\in[0,\pi]$ is the angle from $U_e$ to $W^{-1}$, and for every plaquette $p\ni e$,
\[
\operatorname{Var}\big(\sigma(U_p)\mid U_{\ne e}\big)\le\frac{3}{\beta\rho}=\frac{3\sqrt2}{\beta\|K_e\|_{\rm HS}}.
\]
\item \emph{Near-cancellation is rare, $N=2$.} In the setting of Proposition~\ref{w:prop:CB}, for $0<\delta<6\sqrt2$ and uniformly in the volume,
\[
\mu\big(\|K_e\|_{\rm HS}<\delta\big)\le6\,\varepsilon_\beta\big(1-\tfrac{\delta}{6\sqrt2}\big),\qquad
\mathbb E_\mu\operatorname{Var}\big(\sigma(U_p)\mid U_{\ne e}\big)\le\frac{3\sqrt2}{\beta\delta}+6\,\varepsilon_\beta\big(1-\tfrac{\delta}{6\sqrt2}\big),
\]
where $\varepsilon_\beta(\eta)$ is the constant of Proposition~\ref{w:prop:CB} at threshold $\eta$.
\item \emph{Plaquette second moment, every $N$.} In the setting of Proposition~\ref{w:prop:CB}, for $\beta\ge1$ and every plaquette $p$, uniformly in the volume,
\[
\beta^2\,\mathbb E_\mu\big[\sigma(U_p)^2\big]\le64N^4(\log\beta)^2+4A_N,\qquad A_N=(2\pi\sqrt N)^{4(N^2-1)}e^{48/N}.
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) With all transverse links equal to $\mathbf 1$, the staple of the forward and backward plaquettes in the $(1,\nu)$-plane reduces to $U_1(x\pm\hat\nu)^{-1}$. The six staples are therefore $\operatorname{diag}(\zeta,\bar\zeta)$ with $\zeta\in\{1,1,\omega^2,\omega,\omega,\omega^2\}$, $\omega=e^{2\pi i/3}$, and $2(1+\omega+\omega^2)=0$. The rest is Lemma~\ref{sc:lem:onelink}(i). \textbf{COMPUTED} check: on the $3^4$ torus, with the plaquettes evaluated as ordered link products, $\sum_{p\ni e}\sigma(U_p)=6$ to machine precision for random $U_e$.

(ii) Write $SU(2)$ matrices as unit quaternions $a\mathbf 1+i\mathbf b\cdot\boldsymbol\sigma$. A real-linear combination has the same form with $(a,\mathbf b)\in\mathbb R^4$ arbitrary, so it is $\rho W$ with $\rho=|(a,\mathbf b)|$, and $\|\rho W\|_{\rm HS}=\sqrt2\rho$. By Lemma~\ref{sc:lem:onelink}(i) the exponent is $\frac\beta2\operatorname{Re}\operatorname{Tr}(U_e\rho W)=\beta\rho\cos\theta$. Haar measure in the angle $\theta$ from a fixed point of $S^3$ is $\frac2\pi\sin^2\theta\,d\theta$. Let $U_*=W^{-1}$ be the mode. Since $U_e-U_*$ is again of quaternion form, $|\sigma(U_p)-\sigma_p(U_*)|=\frac12|\operatorname{Re}\operatorname{Tr}((U_e-U_*)S_p)|\le\frac12\|U_e-U_*\|_*=\frac1{\sqrt2}\|U_e-U_*\|_{\rm HS}$, and $\|U_e-U_*\|_{\rm HS}^2=4(1-\cos\theta)$. Hence the conditional variance is at most $2m$, $m=\mathbb E(1-\cos\theta)$. Put $u=1-\cos\theta$, so that $\sin^2\theta\,d\theta=\sqrt{u}\sqrt{2-u}\,du$ on $[0,2]$, and the law of $u$ is proportional to $\sqrt{2-u}$ times $\nu(du)\propto\sqrt u\,e^{-\kappa u}\mathbf 1_{[0,2]}du$, $\kappa=\beta\rho$. Since $u$ is increasing and $\sqrt{2-u}$ is decreasing, Chebyshev's sum inequality gives $m\le\mathbb E_\nu u$. The law $\nu$ is the $\Gamma(\frac32,\kappa)$ law conditioned on $\{u\le2\}$, whose mean is at most $\frac3{2\kappa}$. So the variance is at most $3/\kappa$.

(iii) If $\|K_e\|_{\rm HS}<\delta$, then by (ii) $\frac12|\operatorname{Re}\operatorname{Tr}(U_eK_e)|\le\rho<\delta/\sqrt2$ for the realised $U_e$, so $\sum_{p\ni e}\sigma(U_p)>6-\delta/\sqrt2$ and some $p\ni e$ has $\sigma(U_p)>1-\delta/(6\sqrt2)$. Proposition~\ref{w:prop:CB} with $S=\{p\}$ and a union over the six plaquettes gives the first bound. For the second, split according to $\|K_e\|_{\rm HS}\ge\delta$, where (ii) applies, and its complement, where the variance is at most $1$ because $\sigma\in[0,2]$.

(iv) Let $\eta=8N^2\beta^{-1}\log\beta$. Then $\mathbb E\sigma^2\le\eta^2+4\mu(\sigma>\eta)$, and Proposition~\ref{w:prop:CB} gives $\mu(\sigma>\eta)\le A_N\beta^{2(N^2-1)}\beta^{-2N^2}=A_N\beta^{-2}$.
\end{proof}

\begin{remark}[What Proposition~\ref{sc:prop:staple} does and does not give]\label{sc:rem:staple}
(a) Part (i) makes explicit the cancelling configuration used in Lemma~\ref{lem:sharpcoef}(d). Together with Lemma~\ref{sc:lem:onelink}(ii) it shows that the conditional variance of an incident plaquette equals $\frac14$ at some exterior configuration for every $\beta$, so no bound $O(\beta^{-2})$ uniform over exterior data holds. Parts (ii)--(iii) show that the bad set is rare: averaged over the torus measure, the conditional variance is $O(\beta^{-1})$, uniformly in the volume. For $N=2$, the small-singular-value regime is the same as the small-norm regime, because a staple sum is a multiple of an $SU(2)$ matrix.

(b) Part (iv) is a zero-source second moment for the periodic Wilson measure. It is within $(\log\beta)^2$ of the bound required in Remark~\ref{sc:rem:H2}, but that remark needs it under the interpolated measures $\mathbb E_{x,y,0}$, which are not known to be reflection positive. So Remark~\ref{sc:rem:H2} stays open. The constant $A_N$ makes (iii) and (iv) vacuous unless $\beta$ is large (compare the numerical test of the chessboard route in the Fork~F1 appendix).

(c) A bound uniform over arbitrary fixed exterior data does not follow, because the chessboard estimate uses the reflection-symmetric torus measure. With flat exterior data, Lemma~\ref{sc:lem:onelink}(iii) gives a deterministic excess action of at least $6-\delta/\sqrt2$ on $\{\|K_e\|_{\rm HS}<\delta\}$.

(d) All four parts are statements at the lattice scale, and their analogues hold for $U(1)$ lattice gauge theory, where the staple sum is a complex number. By Proposition~\ref{sc:prop:nogo} they therefore cannot imply Hypothesis~\ref{sc:hyp:UTA}. They bear on the size of local fluctuations, not on decay at the physical scale (Remark~\ref{sc:rem:scale}).
\end{remark}

\begin{lemma}[Gauge reduction for bridge links]\label{sc:lem:gaugebridge}
Let $p_1,p_2$ be interior plaquettes with no common vertex, and let $\omega_j$ be the four links of $p_j$. The density of the law of $(\omega_1,\omega_2)$ under a gauge-invariant measure with respect to the product of its marginals depends only on the conjugacy classes of $U_{p_1}$ and $U_{p_2}$. The conditional moments $m_B$ of Theorem~\ref{sc:thm:cm} depend on $\omega_j$ only through the same classes. Moreover, $|\operatorname{Cov}(f(\omega_1),g(\omega_2))|\le\varepsilon\,\|f-\mathbb Ef\|_{L^1}\|g-\mathbb Eg\|_{L^1}$ for the constant $\varepsilon$ of Theorem~\ref{sc:thm:cm}.
\end{lemma}
\begin{proof}
Gauge transformations at the eight vertices preserve the measure, the marginals and every gauge-invariant source. Their only joint invariants on $(\omega_1,\omega_2)$ are the two holonomy classes. For the covariance, centre $f$ and $g$ against the marginals and write $\operatorname{Cov}=\iint fg(\rho-1)\,d\alpha\,d\gamma$ with $|\rho-1|\le\varepsilon$.
\end{proof}

\begin{proposition}[Bridge decoupling fails uniformly in the exterior data]\label{sc:prop:z2}
Consider $\mathbb Z_2$ lattice gauge theory in $d=2$ with the Wilson action on a lattice disc $R$ of $n+2$ plaquettes, with all boundary links fixed by $\eta$, and with the couplings of two plaquettes $p_1,p_2\in R$ removed. Then the law of $(s_{p_1},s_{p_2})$ has density $1+h(\eta)\,s_{p_1}s_{p_2}(\tanh\beta)^n$ with respect to the product of its (uniform) marginals, where $h(\eta)$ is the boundary holonomy. So the optimal $\varepsilon$ equals $(\tanh\beta)^n$ for every position of $p_1,p_2$ in $R$. It tends to $1$ when $\beta\gg\log n$. With a free boundary the plaquette variables are independent and $\varepsilon=0$.
\end{proposition}
\begin{proof}
With $E_i$ interior links, $V_i$ interior vertices and $P=n+2$ plaquettes, Euler's formula for the disc gives $E_i-V_i=P-1$. The map from interior link configurations to plaquette variables has kernel the gauge transformations at interior vertices, of dimension $V_i$, since the disc is simply connected. Its image is therefore the coset $\{\prod_ps_p=h(\eta)\}$, and every image point has the same number of preimages. Hence the $s_p$ are independent with $\mathbb Es_p=\tanh\beta$ for coupled $p$, and uniform for $p_1,p_2$, conditioned on $\prod_ps_p=h$. Then $\mathbb P(\prod_{p\ne p_1,p_2}s_p=x)=\frac12(1+x(\tanh\beta)^n)$, which gives the density.
\end{proof}

\begin{lemma}[Stokes constraint from fixed exterior links]\label{sc:lem:stokes}
If a loop $C$ consists of fixed exterior links with holonomy $h$, then $\sum_{p\in\Sigma}\|U_p-1\|_{\rm HS}\ge\|h-1\|_{\rm HS}$ for every lattice surface $\Sigma$ spanning $C$ in the region.
\end{lemma}
\begin{proof}
By the lattice non-abelian Stokes theorem, $h$ is a product of conjugates of the $U_p^{\pm1}$, $p\in\Sigma$. Use unitary invariance and $\|AB-1\|\le\|A-1\|+\|B-1\|$.
\end{proof}
Proposition~\ref{sc:prop:z2} shows that the decoupling hypothesis of Theorem~\ref{sc:thm:cm} must restrict the exterior data, be conditioned on the boundary holonomies, or allow dependence on region size rather than on separation. Lemma~\ref{sc:lem:stokes} is the four-dimensional source of the same effect. Whether it keeps $\varepsilon$ near $1$ for $SU(N)$ on the physical trajectory is open.

\begin{proposition}[Collective analyticity without a summable envelope]\label{sc:prop:collective}
Let $u_n=e^{i/n}$ and $f_n(J)=\big((1+\bar u_nJ/r)/2\big)^{n^5}$ on $|J|\le r$. Then $\sup_{|J|\le r}\sum_n|f_n(J)|<\infty$, while $\sup_J|f_n(J)|=1$ for every $n$, so $\sum_n\sup_J|f_n|=\infty$.
\end{proposition}
\begin{proof}
At $J=ru_n$, $f_n=1$. For $|J|=\tau r$ with $\tau\le\frac12$, $|f_n|\le(3/4)^{n^5}$. For $\tau\in(\frac12,1]$ and $J=\tau re^{i\theta}$, $|1+\tau e^{i\alpha}|/2\le\exp(-\frac29(1-\cos\alpha))$ with $\alpha=\theta-1/n$, and $1-\cos\alpha\ge2\alpha^2/\pi^2$. At most three indices $n\ge6$ satisfy $|\theta-1/n|<1/n^2$. Each contributes at most $1$; the remaining $n$ have $|\alpha|\ge1/n^2$ and contribute at most $e^{-cn}$ with $c=4/(9\pi^2)$.
\end{proof}
So summability of the supremum over sources, as \hlink{w:hyp:P1}{(P1$'$)} requires with the supremum outside the sum, does not follow from analyticity and boundedness of each activity on the source polydisc.

\begin{remark}[Conditional thresholds and the linking premise]\label{sc:rem:thresholds}
\textup{(i)} If $|\Delta\Phi(X;J)|\le A\,e^{-b's_X}\epsilon^{|X|-s_X}$, with $s_X$ a backbone length, and connected sets through a block number at most $C\nu^n$, then the anchored weighted sum is at most $AC\sum_n(\nu e^bq)^n$ with $q=\max\{\epsilon,e^{-b'}\}$. It is finite if $b+\log\nu+\log\epsilon<0$ and $b'>b+\log\nu$. The prefactor $C$ enters only the bound. For the charged sector, a comparison $s_{\rm span}(X)\ge c\,s_X-C'$ would be needed; it is not proved.
\textup{(ii)} Hypotheses on auxiliary objects (cumulants, charged weights, coefficient functions) imply \hlink{w:hyp:P1}{(P1$'$)} only through a linking premise $|\Delta\Phi(X;J)|\le A_N+A_C+A_E$, with each term bounded by its hypothesis uniformly in $J$. No decomposition of $\Delta\Phi$ into neutral, charged and excess parts is derived here.
\end{remark}

\begin{remark}[Scale conventions]\label{sc:rem:constants}
\textup{(i)} $m_{\rm lat}(a)=a\,m_{\rm phys}$, and a block-scale rate $\mu_{\rm blk}$ independent of $a$ is a physical mass $\mu_{\rm blk}/\ell$. Such a rate is the target, not a consequence.
\textup{(ii)} A per-step renormalisation factor $C_{\rm RG}>1$ over $k(a)=\log_{L_0}(\ell/a)$ steps gives $(\ell/a)^{|Y|\log C_{\rm RG}/\log L_0}$, which is not uniform in $a$.
\textup{(iii)} Integrating a Gaussian buffer of $L$ links gives an effective coupling $\beta/(2L)$ between its ends. Under asymptotic freedom $\beta(a)/L\to0$ as $a\to0$ at fixed $\ell$, so buffer integration does not decouple.
\textup{(iv)} Failure of a single-link Dobrushin contraction does not decide clustering. The low-temperature Ising model has Dobrushin coefficient above $1$ and clusters exponentially in the plus state. The one-dimensional chain has $C_{i,i+1}=\tanh\beta$.
\textup{(v)} Compactness yields subsequential infinite-volume states. Uniqueness, independence of boundary conditions and clustering each need a separate input.
\end{remark}

\begin{remark}[Routes that do not give Hypothesis~\ref{sc:hyp:UTA}]\label{sc:rem:routes}
Each item records an implication that fails and the reason.
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item Two-point mixing, even uniform under both bridge tilts, does not control bridge-inserted higher cumulants (Proposition~\ref{sc:prop:5spin}).
\item Factorisation of the measure at a cut does not make a cumulant containing a cross-cut insertion vanish. On the face $x=0$ the measure is $\mu_{0,y}$, and $\sigma_1$ remains an observable.
\item Locality, compactness, free boundary and zero-freeness do not give the tree amplitudes a uniform decay (Proposition~\ref{sc:prop:nogo}).
\item A contraction per cut, $\rho<1$, holds only where $2\beta\times(\text{number of cut plaquettes})$ is small, which is strong coupling. Removing $k$ cuts one at a time gives a sum of $k$ terms, not a product.
\item With at most two sources, smallness of the sources cannot produce a factor per source-free block.
\item Pairing $Y$ with $Y\cup\{w\}$ in the Möbius sum does not cancel terms, since adding $w$ changes the measure.
\item Routing a multi-block plaquette to one pair of blocks does not factorise across all cuts, and block interfaces carry about $(\ell/a)^3$ plaquettes.
\item Activity zeta functions, transfer-operator contractions and generating functions restate the needed coefficient bound. For nonnegative coefficients, Pringsheim's theorem places a singularity on the positive axis, so no continuation supplies the radius.
\item Real-source positivity gives no complex-source fluctuation bound. The density bound of Lemma~\ref{sc:lem:zf} gives boundedness, not decay.
\item Boundary-uniform bridge decoupling fails in a Wilson-type model (Proposition~\ref{sc:prop:z2}).
\end{enumerate}
\end{remark}

\paragraph{No-go statements.}

\begin{proposition}[Model independence]\label{sc:prop:nogo}
Lemmas~\ref{sc:lem:zf}--\ref{sc:lem:subtree}, Propositions~\ref{sc:prop:mixed}--\ref{sc:prop:corner}, Theorems~\ref{sc:thm:cm}--\ref{sc:thm:sum} and Corollary~\ref{sc:cor:charged} hold verbatim with $SU(N)$ replaced by $U(1)$ or $\mathbb Z_N$ (Lemma~\ref{sc:lem:bianchi} for $U(1)$ and $\mathbb Z_N$ with the same proof). Both models have a perimeter law at weak coupling in $d=4$ (cited, not re-derived). Hence the analogue of Hypothesis~\ref{sc:hyp:UTA} fails for them at weak coupling, and any proof of Hypothesis~\ref{sc:hyp:UTA} for $SU(N)$ must use a property of the $SU(N)$ Wilson measure that those models lack.
\end{proposition}
\begin{proof}
None of the listed proofs uses non-commutativity or the specific group. If UTA held, Corollary~\ref{sc:cor:charged} would give $|\langle F\rangle|\le r^{-1}a_0(F)e^{-b\mathcal N(F)}$ with $\log a_0(F)=O(n_F\log n_F)$. By the duality used in Remark~\ref{w:rem:freeMob}(ii), $\mathcal N(F)$ for a Wilson loop is at least the number of blocks needed to close a spanning surface, which grows like the minimal spanning area in block units, while $n_F$ grows like the perimeter in block units. So for large loops the bound decays like the exponential of minus the area. A perimeter law at fixed large $\beta$ and large volume contradicts this for large loops.
\end{proof}

\begin{proposition}[Two-point mixing is insufficient]\label{sc:prop:5spin}
Let $Z_1,Z_2,Z_3,W_1,W_2\in\{\pm1\}$ be uniform on $\{Z_1Z_2Z_3W_1W_2=1\}$, with $\sigma_j=(1-W_j)/2$. Under every tilt $\mu_{x,y}$, all pairwise covariances vanish, yet $\Delta_{xy}G=\tanh^2(\beta/2)$ for $G=\kappa(Z_1,Z_2,Z_3)$.
\end{proposition}
\begin{proof}
Under the tilt, $W_1$ and $W_2$ stay independent with means $\tanh(\beta x/2)$ and $\tanh(\beta y/2)$. Given $P=W_1W_2$, the $Z_i$ are uniform on $\{Z_1Z_2Z_3=P\}$, so any two of the five spins are independent, while $\kappa(Z_1,Z_2,Z_3)=\mathbb E[W_1W_2]$. Checked by exact enumeration at $\beta=1,4,10$.
\end{proof}

\begin{remark}[Scale]\label{sc:rem:scale}
By Theorem~\ref{thm:Dposition}(ii)(b), \hlink{w:hyp:P1}{(P1$'$)} fails when $\ell\propto a$. So Hypothesis~\ref{sc:hyp:UTA} cannot hold with blocks of fixed lattice size. It is a statement at the physical scale $\ell$, where each interface carries about $L^3$ plaquettes and each tree edge carries an insertion of size about $\beta L^3$.
\end{remark}

\paragraph{Dependency map.}

\begin{center}\small
\begin{tabular}{@{}>{\raggedright}p{0.30\textwidth}>{\raggedright}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}\toprule
Statement & Status & Depends on\\\midrule
Lemmas \ref{sc:lem:zf}--\ref{sc:lem:leib}, \ref{sc:lem:deg} & PROVED & --\\
Lemma \ref{sc:lem:subtree} & CITED & --\\
Lemma \ref{sc:lem:subtreeJ} & PROVED (Cayley's forest count cited) & Lemmas \ref{sc:lem:deg}, \ref{sc:lem:subtree}\\
Propositions \ref{sc:prop:mixed}, \ref{sc:prop:corner} & PROVED & Lemmas \ref{sc:lem:zf}, \ref{sc:lem:star}, \ref{sc:lem:elem}\\
Theorem \ref{sc:thm:cm} & PROVED & Lemma \ref{sc:lem:leib}\\
Theorem \ref{sc:thm:tree} & PROVED (forest formula cited) & Lemmas \ref{sc:lem:zf}, \ref{sc:lem:star}, \ref{sc:lem:deg}\\
Hypothesis \ref{sc:hyp:UTA} (UTA) & OPEN, load-bearing & --\\
Theorem \ref{sc:thm:sum} & PROVED conditionally; uniform only for bounded source support & UTA; Theorem \ref{sc:thm:tree}; Lemma \ref{sc:lem:subtreeJ}\\
Hypothesis \ref{sc:hyp:adm} (Adm) & NOT CHECKED & --\\
Corollary \ref{sc:cor:P1} & CONDITIONAL; bounded source support only & UTA, Adm\\
Corollary \ref{sc:cor:charged} & CONDITIONAL & UTA\\
Propositions \ref{dr:prop:sel}, \ref{dr:prop:regional} & PROVED & Theorem~\ref{w:thm:freeMob}\\
Lemmas \ref{sc:lem:twostar}--\ref{sc:lem:onelink}, \ref{sc:lem:gaugebridge}, \ref{sc:lem:stokes} & PROVED & Lemmas \ref{sc:lem:star}, \ref{sc:lem:zf}\\
Propositions \ref{sc:prop:z2}, \ref{sc:prop:collective} & PROVED & --\\
Propositions \ref{sc:prop:nogo}, \ref{sc:prop:5spin} & PROVED (perimeter law cited) & --\\\bottomrule
\end{tabular}
\end{center}

Every route to \hlink{w:hyp:P1}{(P1$'$)} in this section passes through Hypothesis~\ref{sc:hyp:UTA}. By Proposition~\ref{sc:prop:nogo}, its proof must use non-abelian dynamics. By Remark~\ref{sc:rem:scale}, it must hold at fixed physical block size, uniformly as $L=\ell/a\to\infty$. Theorem~\ref{sc:thm:cm} isolates one candidate input: boundary-uniform conditional influence bounds for the bridge-removed measure. No implication from that input to Hypothesis~\ref{sc:hyp:UTA} is proved here.

\subsection{Toward (U$_*$): the 19-path coarse map and bad bonds}\label{w:sec:stencil}
A gauge-covariant $SU(N)$-valued coarse field; a submersion with explicit right inverse on private links; bounds on the singular set. All smallness is from the bare coupling: input toward \hlink{w:hyp:Ustar}{(U$_*$)} at the first steps, not toward \hlink{w:hyp:P1}{(P1$'$)}.

\paragraph{Plan of this subsection.} The results fall into four groups, read in this order. \emph{Geometry}: private links and their Haar coordinates (Lemmas~\ref{w:lem:private}, \ref{w:lem:iidHaar}), the exact factorization under the Wilson weight (Lemma~\ref{w:lem:privfactor}), the polar map, Gram bounds and global rank (Propositions~\ref{w:prop:gram}, \ref{w:prop:globalrank}), and the fibre representation. \emph{Goodness}: goodness as a thin-loop energy, the two-sided bad-bond density, the rarity of the all-good event, and the fact that thin-loop data do not determine the string tension (Lemma~\ref{w:lem:goodloop}, Propositions~\ref{w:prop:twosided}, \ref{prop:allgoodrare}, \ref{w:prop:thinnondisc}). \emph{Landscape} (\S\ref{w:sec:landscape} and below): the fibre search, coercivity at the flat point, the coercivity transport lemmas, and horizontal coercivity (Lemma~\ref{w:lem:flatcoerc}, Proposition~\ref{prop:horizcoerc}). \emph{Consequences} (\S\ref{w:sec:consequences}): the marked block field, local central covariance and its Ward identity, the exact reduction of clustering and charge cancellation to one finite-range measure $\mu_W$ (Theorem~\ref{w:thm:Wreduction}), and the vortex-insertion inequality with its perimeter bound, conditional area law and failure analysis (Theorem~\ref{w:thm:vortex}).

\subsubsection{The stencil}
Fix a block factor $L\ge3$ and the coarse lattice $L\Z^4$. For a direction $\mu$ let $T_\mu\cong\Z^3$ be the transverse sublattice, and let
\[
S_\mu=\{r\in T_\mu:\ |r|_\infty\le1,\ |r|_1\le2\},\qquad |S_\mu|=1+6+12=19,
\]
the $3\times3\times3$ transverse cube without its eight corners. For the coarse bond $b=(x,x+L\hat\mu)$ and $r\in S_\mu$, let $\gamma_{b,r}$ be the lattice path from $x$ to $x+L\hat\mu$ that steps from $x$ to $x+r$ (if $r=s\hat\nu+t\hat\rho$ with $\nu<\rho$, first along $\nu$, then along $\rho$), then $L$ steps along $\hat\mu$, then back to $x+L\hat\mu$ by the reverse transverse steps. Write $g_{b,r}=U(\gamma_{b,r})$ and
\[
A_b(U)=\frac1{19}\sum_{r\in S_\mu}g_{b,r}.
\]
The \emph{line} of $(b,r)$ is $\{x+r+k\hat\mu:0\le k\le L\}$; its links with $1\le k\le L-2$ are its \emph{interior links}.

\begin{lemma}[Private links]\label{w:lem:private}
For $L\ge3$, every interior link of the line of $(b,r)$ lies on $\gamma_{b,r}$ and on no other path $\gamma_{b',r'}$, $(b',r')\ne(b,r)$.
\end{lemma}
\begin{proof}
Transverse steps of any path stay within $\ell^\infty$-distance $1$ of a coarse site, so a transverse step along $\hat\mu$ joins points whose $\mu$-coordinates are congruent to $-1,0$ or $0,1$ modulo $L$; such a link is the link $k=L-1$ or $k=0$ of a line, never an interior link. A longitudinal link along $\hat\mu$ lies on the line of $(b',r')$ only if $b'$ points along $\mu$, and the lines of distinct pairs are disjoint when $L\ge3$, since the transverse cubes $x'+S_\mu$ around distinct coarse sites do not meet.
\end{proof}

\begin{lemma}[Conditional independence]\label{w:lem:iidHaar}
Under the product Haar measure, conditionally on all links other than one chosen interior link per pair $(b,r)$, the holonomies $(g_{b,r})_{b,r}$ are independent and Haar distributed.
\end{lemma}
\begin{proof}
If $u$ is the chosen interior link of $(b,r)$, then $g_{b,r}=P\,u\,Q$ with $P,Q$ products of conditioned links, and by Lemma~\ref{w:lem:private} no other $g_{b',r'}$ depends on $u$. Haar measure is invariant under $u\mapsto PuQ$.
\end{proof}

\begin{lemma}[Exact conditional factorization under the Wilson weight]\label{w:lem:privfactor}
Let $L\ge6$, and choose the selected interior link of $(b,r)$ at height $k_{b,r}=k_0+(|r|_1\bmod2)$ with $2\le k_0<k_0+1\le L-3$. Write $W$ for all non-selected fine links, and $g=(g_{b,r})$ for the path holonomies.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item No plaquette contains two selected links.
\item Under the Wilson measure, conditionally on $W$, the $g_{b,r}$ are independent, with laws
\[
\rho_{b,r}(dg)=\mathcal Z(\widehat K_{b,r})^{-1}\exp\Big\{\frac\beta N\operatorname{Re}\Tr\big(\widehat K_{b,r}g\big)\Big\}dg,\qquad\widehat K_{b,r}=Q_{b,r}^{-1}K_{b,r}P_{b,r}^{-1}.
\]
Here $K_{b,r}=K_{b,r}(W)$ is the sum of the six staples of the selected link $e_{b,r}$, with $g_{b,r}=P_{b,r}U_{e_{b,r}}Q_{b,r}$.
\item Conditionally on $W$ and on the block field $V=(V_b)$, the coarse bonds are independent. The law of $(g_{b,r})_r$ is $\bigotimes_r\rho_{b,r}$ disintegrated on the fibre $\{\Pi(A_b)=V_b\}$ by Proposition~\ref{w:prop:globalrank}.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) A plaquette containing a selected $\mu$-link $e$ at line $r$ of $b$ has three other links. One is a parallel $\mu$-link at the same height on an adjacent line. If that line belongs to the stencil of $b$, its selected height differs by the parity of $|r|_1$, which changes by one between adjacent stencil points. If it belongs to another coarse bond, its transverse distance from the stencil of $b$ is at least $L-2\ge4$, so it is not adjacent. The other two are transverse links at $\mu$-heights $k_{b,r}$ and $k_{b,r}+1$, both in $[2,L-2]$. A link in direction $\nu\ne\mu$ is an interior link of a $\nu$-bond only if its $\mu$-coordinate is within $1$ of $L\Z$. So neither transverse link is selected.
(ii) By (i), $S(U)=S_0(W)-\frac\beta N\sum_{(b,r)}\operatorname{Re}\Tr(K_{b,r}(W)U_{e_{b,r}})+\mathrm{const}$. The staples of distinct selected links involve only links of $W$. Substitute $U_{e_{b,r}}=P_{b,r}^{-1}g_{b,r}Q_{b,r}^{-1}$, use Lemma~\ref{w:lem:iidHaar} and cyclicity of the trace.
(iii) $V_b=\Pi(A_b)$ depends only on $(g_{b,r})_r$. Combine (ii) with the coarea disintegration.
\end{proof}

\begin{corollary}[Block influence through the exterior links]\label{w:cor:privinfluence}
In the setting of Lemma~\ref{w:lem:privfactor}, let $W,W'$ give staples $\widehat K_{b,r},\widehat K'_{b,r}$. Then the conditional fibre laws of block $b$ satisfy
\[
\big\|\nu_b(\cdot\mid W,V_b)-\nu_b(\cdot\mid W',V_b)\big\|_{\mathrm{TV}}\le\tanh\Big(\frac\beta{2N}\sum_{r\in S_\mu}\big\|\widehat K_{b,r}-\widehat K'_{b,r}\big\|_*\Big),
\]
with $\|\cdot\|_*$ the nuclear norm.
\end{corollary}
\begin{proof}
Both laws have densities with respect to the same coarea measure on the fibre. Their log-ratio is $\frac\beta N\sum_r\operatorname{Re}\Tr((\widehat K_{b,r}-\widehat K'_{b,r})g_r)$ plus a constant, and its oscillation is at most $\frac{2\beta}N\sum_r\|\widehat K_{b,r}-\widehat K'_{b,r}\|_*$, since $|\operatorname{Re}\Tr(Mg)|\le\|M\|_*$ for unitary $g$. Apply $\|\nu-\nu'\|_{\mathrm{TV}}\le\tanh(\frac14\operatorname{osc}\log\frac{d\nu}{d\nu'})$.
\end{proof}

\begin{remark}[Scope of Lemma~\ref{w:lem:privfactor}]\label{w:rem:privfactor}
\textup{(i)} \emph{The constraint.} The block variable is $V_b=\Pi(A_b)\in SU(N)$, which imposes $n_G=N^2-1$ real conditions per bond. Fixing the full matrix $A_b=s_b$ would impose $2N^2$ conditions and is a different map. On $\{\Pi(A_b)=V_b\}$, fixing $18$ of the $19$ holonomies leaves a set of dimension $0$, so single-holonomy conditionals are singular. The block conditional must keep all $19$ holonomies, as in (iii).
\textup{(ii)} \emph{What is gained.} The dependence between coarse bonds is carried entirely by $W$. Given $W$, each block is an explicit one-matrix exponential family restricted to a fibre. For $L=3$ this fails: adjacent stencil lines share a selected height, and selected links of neighbouring bonds lie on common plaquettes. The interaction graph is then the stencil graph of Lemma~\ref{w:lem:flatcoerc}, plus couplings between bonds.
\textup{(iii)} \emph{What is not gained.} The bound of Corollary~\ref{w:cor:privinfluence} is of order $\beta$ times a staple difference of order one, so it contracts only at strong coupling. This agrees with Theorem~\ref{thm:Dposition}(ii) and Remark~\ref{rem:sharpcoef}. The law of $W$ given $V$ is not a product. Mixing for it is the content of \hlink{w:hyp:Ustar}{(U$_*$)}, and Lemma~\ref{w:lem:privfactor} does not supply it. A Dobrushin bound in terms of an interaction norm, $\sum_{b'}c_{bb'}e^{md(b,b')}\le\frac12\|\Phi\|_m$, is the standard comparison of Lemma~\ref{w:lem:dobcov}. Its hypothesis, a summable interaction for the block law, is \hlink{uv:G}{(G)}.
\end{remark}

\subsubsection{The determinant-normalized polar map}
Write $s_{\min}(A)$ for the smallest singular value and $|\cdot|$ for the Hilbert--Schmidt norm, as in \S\ref{w:sec:setting}. Fix $\delta_N=1/(4N)$.

\begin{definition}[Good bonds]\label{w:def:good}
The coarse bond $b$ is \emph{good} if $|A_b-g_{b,0}|\le\delta_N$, and \emph{bad} otherwise.
\end{definition}

\begin{lemma}\label{w:lem:polar}
Let $\mathcal D=\{A\in GL_N(\mathbb C):\det A\notin(-\infty,0)\}$. For $A\in\mathcal D$ with polar decomposition $A=WH$, $W$ unitary, $H=(A^*A)^{1/2}$, set
\[
\Pi(A)=W\,(\det W)^{-1/N},
\]
with the principal branch. Then:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\Pi:\mathcal D\to SU(N)$ is smooth, and $\Pi(hAk)=h\,\Pi(A)\,k$ for $h,k\in SU(N)$.
\item $|d\Pi_A(\dot A)|\le|\dot A|/s_{\min}(A)$.
\item If $|A-g|\le\delta_N$ for some $g\in SU(N)$, then $A\in\mathcal D$, $s_{\min}(A)\ge\frac34$ and $|\arg\det A|\le\frac12$.
\end{enumerate}
In particular, $V_b=\Pi(A_b)$ is a smooth $SU(N)$-valued function on the set where $b$ is good, and it transforms as a link variable: under a gauge transformation $h$, $V_b\mapsto h_xV_bh_{x+L\hat\mu}^{-1}$.
\end{lemma}
\begin{proof}
(i) $W=A(A^*A)^{-1/2}$ is smooth on $GL_N$, and $\det W=\det A/|\det A|$ avoids $-1$ on $\mathcal D$, where the principal $N$-th root is smooth. The polar factor of $hAk$ is $hWk$, and $\det(hWk)=\det W$.

(ii) Differentiate $A=WH$ and put $E=W^*\dot A$, $K=W^*\dot W$, which is skew-Hermitian. Then $E=KH+\dot H$ and $E^*=-HK+\dot H$, so $E-E^*=KH+HK$. In an eigenbasis of $H$, with eigenvalues $\sigma_i\ge s_{\min}(A)$,
\[
K_{ij}=\frac{(E-E^*)_{ij}}{\sigma_i+\sigma_j},\qquad |K|\le\frac{|E-E^*|}{2s_{\min}(A)}\le\frac{|E|}{s_{\min}(A)}=\frac{|\dot A|}{s_{\min}(A)}.
\]
With $V=\Pi(A)$, $\frac{d}{dt}\log\det W=\Tr K$, so $\dot V=V\big(K-\tfrac1N(\Tr K)\mathbf 1\big)$. This is $V$ times the orthogonal projection of $K$ onto the traceless matrices, and $|\dot V|\le|K|$.

(iii) Write $A=g(\mathbf 1+F)$ with $\|F\|_{\mathrm{op}}\le|F|\le\delta_N\le\frac14$. Then $s_{\min}(A)\ge1-\delta_N$. The series $\log(\mathbf 1+F)$ converges with $\|\log(\mathbf 1+F)\|_{\mathrm{op}}\le-\log(1-\delta_N)\le2\delta_N$, and $\det A=\exp\Tr\log(\mathbf 1+F)$ because $\det g=1$, so $|\arg\det A|\le N\cdot2\delta_N=\frac12$.

Covariance: all $\gamma_{b,r}$ run from $x$ to $x+L\hat\mu$, so $A_b\mapsto h_xA_bh_{x+L\hat\mu}^{-1}$ and $g_{b,0}$ transforms in the same way, so goodness is gauge invariant; then apply (i).
\end{proof}

\begin{lemma}[Chord and geodesic]\label{w:lem:chord}
For $U,U'\in SU(N)$, $|U-U'|\le d(U,U')$. If moreover $|U-U'|<2\sin\frac\pi N$, then $d(U,U')\le\frac\pi2|U-U'|$. The second inequality fails without the restriction when $N\ge3$: for $U=e^{2\pi i/3}\mathbf 1\in SU(3)$, $|U-\mathbf 1|=3$ and $d(U,\mathbf 1)=\pi\sqrt{8/3}>\frac{3\pi}2$.
\end{lemma}
\begin{proof}
A geodesic is a curve in $M_N(\C)$ of Hilbert--Schmidt length $d$. For the second inequality take $U'=\mathbf 1$ by bi-invariance, and let $e^{i\theta_j}$, $\theta_j\in(-\pi,\pi]$, be the eigenvalues of $U$. Since $2\sin(|\theta_j|/2)=|e^{i\theta_j}-1|\le|U-\mathbf 1|<2\sin\frac\pi N$, every $|\theta_j|<\frac{2\pi}N$, so $|\sum_j\theta_j|<2\pi$; as $\det U=1$, $\sum_j\theta_j\in2\pi\Z$, hence $\sum_j\theta_j=0$. The matrix $X$ with the same eigenvectors and eigenvalues $i\theta_j$ is then in $\mathfrak{su}(N)$ with $e^X=U$, and $d(U,\mathbf 1)\le|X|=(\sum_j\theta_j^2)^{1/2}\le\frac\pi2|U-\mathbf 1|$, by $|\theta|\le\frac\pi2|e^{i\theta}-1|$ for $|\theta|\le\pi$. In the example the shortest traceless logarithms have eigenvalues $i(\frac{2\pi}3,\frac{2\pi}3,-\frac{4\pi}3)$ up to order.
\end{proof}
\begin{remark}
On the good set $V_b\in SU(N)$, not only $PU(N)$: the branch of $(\det W)^{1/N}$ is fixed by continuity from $A=g_{b,0}$. Off it no continuous choice need exist; bad bonds are polymers. All derivative and covariance statements for $V_b$ are on the good set; no global extension is claimed.
\end{remark}

\subsubsection{Right inverse and Gram bounds}
Vary the path holonomies by $g_{b,r}\mapsto e^{tY_r}g_{b,r}$ with $Y=(Y_r)_{r\in S_\mu}\in\mathfrak{su}(N)^{19}$, normed by $|Y|^2=\sum_r|Y_r|^2$, and define
\[
D_b(Y)=d\Pi_{A_b}\Big[\frac1{19}\sum_rY_rg_{b,r}\Big]\,V_b^{-1}\in\mathfrak{su}(N).
\]
By Lemma~\ref{w:lem:private}, any such variation is realized by varying one interior link per path, with $Y_r=\mathrm{Ad}_{P_r}X_r$ for the link variation $X_r$, an isometry.

\begin{remark}[Why a fixed number of paths]
Averaging over $n$ paths, each with a private link, gives $D_bD_b^*=\frac1n$ at the flat configuration: normalizing by $\frac1n$ does not cancel the number of paths, and the singular values are $n^{-1/2}$. An average over all $\asymp L^4$ links of a block would give $J\asymp L^{-2n_G}$. With $19$ paths, $\frac1{19}\le D_bD_b^*\le\frac{16}{171}$ independently of $L$ (Proposition~\ref{w:prop:gram}).
\end{remark}

\begin{proposition}[Exact right inverse; Gram bounds]\label{w:prop:gram}
On the good set of $b$:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $R(Y)=(Y,\dots,Y)$ satisfies $D_bR=\mathrm{id}$ and $|R(Y)|^2=19|Y|^2$.
\item $\frac1{19}\le D_bD_b^*\le\frac1{19\,s_{\min}(A_b)^2}\le\frac{16}{171}$, with equality throughout when all $g_{b,r}$ coincide.
\item If all interior links of all 19 lines are varied, the derivative $\widetilde D_b$ satisfies $\frac{L-2}{19}\le\widetilde D_b\widetilde D_b^*\le\frac{L-2}{19\,s_{\min}(A_b)^2}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) For $Y_r\equiv Y$ the variation of $A_b$ is $YA_b$, and $\Pi(e^{tY}A_b)=e^{tY}V_b$ by Lemma~\ref{w:lem:polar}(i), so $D_b(R(Y))=Y$.

(ii) $D_b$ is onto, and its minimal-norm right inverse $D_b^*(D_bD_b^*)^{-1}$ has norm at most that of $R$:
\[
\langle Y,(D_bD_b^*)^{-1}Y\rangle=|D_b^*(D_bD_b^*)^{-1}Y|^2\le|R(Y)|^2=19|Y|^2,
\]
which is the lower bound. For the upper bound, by Lemma~\ref{w:lem:polar}(ii) and Cauchy--Schwarz, $|D_b(Y)|\le\frac1{19s_{\min}}\sum_r|Y_r|\le\frac{|Y|}{\sqrt{19}\,s_{\min}}$. On the good set, $s_{\min}(A_b)\ge\frac34$ by Lemma~\ref{w:lem:polar}(iii), which gives $\frac{16}{171}=\frac1{19\,(3/4)^2}$. Outside the good set the bound $\frac1{19\,s_{\min}^2}$ remains valid but can exceed $\frac{16}{171}$. If all $g_{b,r}=g$, then $A_b=g$, $d\Pi_g(\dot A)g^{-1}$ is the orthogonal projection of $\dot Ag^{-1}$ onto $\mathfrak{su}(N)$, and $D_b(Y)=\frac1{19}\sum_rY_r$, so $D_bD_b^*=\frac1{19}$, and $s_{\min}=1$, so both bounds are attained.

(iii) The map from the $L-2$ interior link variations $(X_k)$ of a line to $Y_r=\sum_k\mathrm{Ad}_{P_k}X_k$ is $T=\sum_kO_k$ with $O_k$ orthogonal, so $TT^*=(L-2)\mathbf 1$, and $\widetilde D_b=D_b\circ\bigoplus_rT$.
\end{proof}

\begin{proposition}[Regular coarea off the polar singular set]\label{w:prop:globalrank}
Let $\mathcal U_b=\{\det A_b\ne0\}$. This is an open set whose complement is a proper real-analytic subset of $SU(N)^{19}$, hence null for Haar measure and for every Wilson measure. On $\mathcal U_b$, the map $V_b=\Pi(A_b)$ is smooth as a map to $PSU(N)$, and locally as a map to $SU(N)$. Its derivative satisfies $\frac1{19}\le D_bD_b^*\le\frac1{19\,s_{\min}(A_b)^2}$. Consequently $Q$ is a submersion on $\bigcap_b\mathcal U_b$, and the coarea formula
\fitd{\int F\,d\Haar=\int\Big(\int_{Q^{-1}(V)}\frac{F}{J}\,d\mathcal H\Big)dV,\qquad J=\det(DQ\,DQ^*)^{1/2}\in\big[19^{-n_G|\mathscr B|/2},\ \textstyle\prod_b(19\,s_{\min}(A_b)^2)^{-n_G/2}\big],}
holds with no restriction to the good set.
\end{proposition}
\begin{proof}
$\det A_b$ is a real-analytic function on the connected manifold $SU(N)^{19}$, and it is not identically zero, since it equals $1$ when all $g_{b,r}=\mathbf 1$. So its zero set is null. On $\mathcal U_b$ the unitary polar factor of $A_b$ is smooth, which gives the smoothness of $\Pi$. The proof of Proposition~\ref{w:prop:gram}(i)--(ii) uses only $\Pi(e^{tY}A)=e^{tY}\Pi(A)$ and $s_{\min}(A_b)>0$, and both hold on $\mathcal U_b$. The coarea formula for submersions then applies.
\end{proof}

\begin{remark}[What the good set is for, and what fixes $k_c$]\label{w:rem:globalrank}
\textup{(i)} By Proposition~\ref{w:prop:globalrank}, the rank of the block map never drops off the null set $\{\det A_b=0\}$. The degeneracy that $\mathcal B_{\mathrm{deg}}$ of Remark~\ref{rem:marginGap}(iii) is meant to capture, a drop of the smallest eigenvalue of $D_bD_b^*$ below its value $\frac1{19}$ at coincidence, therefore cannot occur off $\mathcal B_{\mathrm{sing}}$. The good set is needed for three other things. It gives a uniform upper bound on $D_bD_b^*$ and $J$, through $s_{\min}(A_b)$. It gives a fixed branch of $(\det)^{-1/N}$. And it gives control of $D^2Q_b$, which blows up as $s_{\min}(A_b)\to0$. It is not needed for surjectivity.
\textup{(ii)} Combined with Lemma~\ref{w:lem:iidHaar}, the product-Haar law of the block field is exactly the pushforward of independent Haar measure on the $19|\mathscr B|$ path holonomies, integrated over the coarea fibres. Under a Wilson weight the action couples the holonomies to the remaining links, so this is not a factorization of the Gibbs measure.
\textup{(iii)} The crossover index $k_c$ is fixed by the scale, $\ell_{k_c}=\ell$ (\S\ref{w:sec:setting}). It is not fixed by any rank condition, and no rank change occurs at $k_c$, since the rank is full at every step off a null set. What changes with $k$ is the law of $s_{\min}(A_b)$. As the effective coupling grows, $A_b$ moves away from the unitary group, the upper Jacobian bound and the control of $D^2Q_b$ degrade, and bonds leave the good set. That is the probabilistic gate of Remark~\ref{w:rem:19path-crossover-refined}, not a geometric one.
\end{remark}

\begin{proposition}[Coarea and invariance of the coarse law]\label{w:prop:coarea}
Let $\mathsf G_b$ be the good set of $b$, viewed as a subset of $SU(N)^{19}\ni(g_{b,r})_r$, and $n_G=N^2-1$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For $V\in SU(N)$, the fiber $F_V=\{\Pi(A_b)=V\}\cap\mathsf G_b$ is a smooth submanifold of codimension $n_G$. For $f\ge0$,
\[
\int_{\mathsf G_b}f\,d\Haar^{19}=\int_{SU(N)}\Big(\int_{F_V}f\,J^{-1}\,d\mathcal H^{18n_G}\Big)dV,
\]
where $J$ is the normal Jacobian, with
\[
19^{-n_G/2}\le J=\det(D_bD_b^*)^{1/2}\le(19s_{\min}^2)^{-n_G/2}.
\]
\item The pushforward of $\Haar^{19}$ restricted to $\mathsf G_b$, under $\Pi\circ A_b$, is $\Haar^{19}(\mathsf G_b)$ times Haar measure, and $\Haar^{19}(\mathsf G_b)\ge\big(\delta_N/(2\pi\sqrt N)\big)^{18n_G}$.
\item Under the product Haar measure on links, conditionally on all non-interior links, the coarse variables $(V_b)_b$ restricted to $\bigcap_b\mathsf G_b$ are independent and each is Haar distributed up to the factor $\Haar^{19}(\mathsf G_b)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) By Proposition~\ref{w:prop:gram}, $\Pi\circ A_b$ is a submersion on $\mathsf G_b$ with normal Jacobian $J$; this is the coarea formula, and the bounds on $J$ follow from Proposition~\ref{w:prop:gram}(ii).

(ii) The measure $\Haar^{19}$ and the set $\mathsf G_b$ are invariant under $g_{b,r}\mapsto hg_{b,r}$ for all $r$ simultaneously, and $\Pi(hA)=h\Pi(A)$. The pushforward is therefore a left-invariant finite measure, hence a multiple of Haar measure, with total mass $\Haar^{19}(\mathsf G_b)$. The set $\mathsf G_b$ contains $\{d(g_{b,r},g_{b,0})\le\delta_N\ \forall r\}$, since $|g-g'|\le d(g,g')$. The Bishop--Gromov bound of Lemma~\ref{w:lem:plaqenergy} gives the lower bound.

(iii) Combine (ii) with Lemma~\ref{w:lem:iidHaar}.
\end{proof}

\subsubsection{The global Gram operator}
Let $\mathcal R$ be the set of configurations in which every coarse bond is good, and $Q=(V_b)_b:\mathcal R\to SU(N)^{\{b\}}$. Its differential $DQ_U$ maps $\bigoplus_\ell\mathfrak{su}(N)$ (all fine links) to $\bigoplus_b\mathfrak{su}(N)$, and we write $G_Q(U)=DQ_UDQ_U^*$ and $\mathsf D(U)$ for the block-diagonal part of $G_Q(U)$. For a link $\ell$ and a bond $b$ let $m_b(\ell)$ be the signed number of paths $\gamma_{b,r}$ through $\ell$, and $|m|_b(\ell)$ the unsigned number.

\begin{proposition}[The Gram symbol at the identity]\label{w:prop:symbol}
At $U=\mathbf 1$,
\[
G_Q(\mathbf 1)_{bb'}=\frac1{361}\sum_\ell m_b(\ell)m_{b'}(\ell)\,\mathrm{id}_{\mathfrak{su}(N)}.
\]
In Fourier variables $k\in[-\pi,\pi]^4$ on the coarse lattice, with $z_\mu=1-e^{ik_\mu}$ and $D_z=\mathrm{diag}(z_1,\dots,z_4)$,
\[
\widehat C(k)=19L\,\mathbf 1_4+D_zBD_z^*,\qquad
B=\begin{pmatrix}82&34&46&50\\34&82&66&70\\46&66&82&82\\50&70&82&82\end{pmatrix},
\]
and $G_Q(\mathbf 1)=\frac1{361}\widehat C\otimes\mathrm{id}$. For every $k$,
\[
\Big(19L-\frac{12}5\Big)\mathbf 1_4\preceq\widehat C(k)\preceq(19L+1040)\,\mathbf 1_4,
\]
and therefore $\frac{19L-12/5}{19L+164}\mathsf D(\mathbf 1)\preceq G_Q(\mathbf 1)\preceq\frac{19L+1040}{19L+164}\mathsf D(\mathbf 1)$. For $L=4$ the constants are $\frac{23}{75}$ and $\frac{93}{20}$. Both bounds are nearly attained at $k=(\pi,\pi,\pi,\pi)$, where the extreme eigenvalues of $\widehat C$ are $19L-2.10$ and $19L+1038.5$.
\end{proposition}
\begin{proof}
At $A=\mathbf 1$, $d\Pi$ is the orthogonal projection onto $\mathfrak{su}(N)$, and a link variation $X_\ell$ moves every path through $\ell$ by $\pm X_\ell$. This gives the first formula.

\emph{Diagonal.} The $19$ lines contribute $19L$ links of multiplicity $1$. At the initial site, the first transverse steps along the three transverse directions, in increasing order and with both signs, are taken by $5,5,3,3,1,1$ paths. The $12$ second steps are taken by one path each. So the initial legs contribute $25+25+9+9+1+1+12=82$, the final legs contribute the same, and $\widehat C_{\mu\mu}(0)$ has diagonal $\sum_\ell m_b(\ell)^2=19L+164$.

\emph{Off-diagonal entries.} The final legs of $b$ are the initial legs of $b+L\hat\mu$, traversed in the opposite direction, which gives $-82$ and the term $82|z_\mu|^2=164-164\cos k_\mu$. The coefficients coupling different directions come from transverse legs shared by perpendicular bonds. Appendix~\ref{w:app:cert} derives each of them in closed form; the derivation was also checked exactly. The overlaps are independent of $L$, because the lines of distinct bonds are disjoint.

\emph{Bounds.} The leading principal minors of $B+\frac35\mathbf 1$ are $\frac{413}5$, $\frac{141669}{25}$, $\frac{17491897}{125}$, $\frac{11059561}{625}$, all positive, so $B\succeq-\frac35\mathbf 1$ by Sylvester's criterion. The leading principal minors of $260\cdot\mathbf 1-B$ are $178$, $30528$, $4075520$, $4988928$, so $B\preceq260\cdot\mathbf 1$. (A lower Sylvester certificate says nothing about the top of the spectrum: the largest eigenvalue of $B$ is about $259.6$.) Hence $-\frac35D_zD_z^*\preceq D_zBD_z^*\preceq260\,D_zD_z^*$, and $D_zD_z^*\preceq4\cdot\mathbf 1$. The comparison with $\mathsf D(\mathbf 1)=\frac{19L+164}{361}$ follows.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figs/fig_gram.pdf}
\caption{Spectrum of the Gram symbol $\widehat C(k)-19L=D_zBD_z^*$, which does not depend on $L$, on the slice $k_1=k_2$, $k_3=k_4$ of the Brillouin zone. Exact eigenvalues of $4\times4$ Hermitian matrices on a $161\times161$ grid. Over $2\times10^4$ uniformly sampled $k\in[-\pi,\pi]^4$ the extremes are $-2.102$ and $1032.5$; at $k=(\pi,\pi,\pi,\pi)$ they are $-2.103$ and $1038.5$. The certified bounds of Proposition~\ref{w:prop:symbol} are $-12/5$ and $1040$.}\label{w:fig:gram}
\end{figure}

$B$ is not positive semidefinite: its smallest eigenvalue is about $-0.526$, so the second term of $\widehat C$ cannot simply be dropped.

\begin{proposition}[Global Gram bounds on $\mathcal R$]\label{w:prop:globalgram}
Uniformly in the volume, for every $U\in\mathcal R$, with $s_*=\min_bs_{\min}(A_b)\ge\frac34$,
\[
\frac{L-2}{19}\preceq G_Q(U)\preceq\frac{31\,(19L+60)}{361\,s_*^2},\qquad
\frac{L-2}{19}\preceq\mathsf D(U)\preceq\frac{19L+164}{361\,s_*^2}.
\]
Consequently $c_L\,\mathsf D(U)\preceq G_Q(U)\preceq C_L\,\mathsf D(U)$ with $c_L=\frac{19(L-2)s_*^2}{19L+164}$ and $C_L=\frac{31(19L+60)}{19(L-2)s_*^2}$.
\end{proposition}
\begin{proof}
Split the fine tangent space orthogonally into the interior links of all lines and the rest. Then $G_Q=DQ_PDQ_P^*+DQ_RDQ_R^*\succeq DQ_PDQ_P^*$. By Lemma~\ref{w:lem:private}, $DQ_P$ is block diagonal over bonds, so $DQ_PDQ_P^*=\bigoplus_b\widetilde D_b\widetilde D_b^*\succeq\frac{L-2}{19}$ by Proposition~\ref{w:prop:gram}(iii). The same splitting bounds each diagonal block from below.

For the upper bounds, a link variation moves each path through $\ell$ by an isometric image of $X_\ell$. Lemma~\ref{w:lem:polar}(ii) then gives $|D_bX|\le\frac1{19s_*}\sum_\ell|m|_b(\ell)|X_\ell|$. Cauchy--Schwarz with $\sum_\ell|m|_b(\ell)^2=19L+164$ bounds $\mathsf D$. For $G_Q$, Cauchy--Schwarz in the form $(\sum_\ell|m|_b|X_\ell|)^2\le(\sum_\ell|m|_b)(\sum_\ell|m|_b|X_\ell|^2)$, with $\sum_\ell|m|_b(\ell)=\sum_r(L+2|r|_1)=19L+60$ and $\max_\ell\sum_b|m|_b(\ell)=31$ (Appendix~\ref{w:app:cert}), gives $\|DQ_U\|^2\le\frac{31(19L+60)}{361s_*^2}$.
\end{proof}
\begin{remark}
Proposition~\ref{w:prop:globalgram} is non-perturbative on $\mathcal R$: no smallness of $U-\mathbf 1$, no window of scales; the private links give the lower bound. Each bond's path support meets exactly $14$ others.
\end{remark}

\subsubsection{Finite-range Gibbs structure of the fibre measure}
Let $P_b$ be the set of interior links of the $19$ lines of $b$, $P=\bigcup_bP_b$, and $E$ the set of all other links. On the good set of $b$, write $F_b(U_E,V_b)=\{U_{P_b}:\Pi(A_b(U))=V_b\}$, and let
\[
J_b(U)=\det\big(\widetilde D_b\widetilde D_b^*\big)^{1/2},
\]
where $\widetilde D_b$ is the derivative of $V_b$ in the variables $U_{P_b}$ (Proposition~\ref{w:prop:gram}(iii)).

\begin{proposition}[Local disintegration]\label{w:prop:localdis}
For almost every $V$, the regular conditional law of $\mu(\,\cdot\,\cap\mathcal R)$ given $Q=V$ is
\[
\nu_V(dU)=\frac1{\mathcal Z(V)}\,e^{-S(U)}\prod_b\frac{\mathbf 1_{\mathrm{good}_b}(U)}{J_b(U)}\;\prod_{\ell\in E}d\Haar(U_\ell)\otimes\prod_bd\mathcal H_{F_b(U_E,V_b)}(U_{P_b}),
\]
where $\mathcal H_{F_b}$ is the induced Riemannian volume on $F_b$. Each factor $J_b$ and $\mathbf 1_{\mathrm{good}_b}$ depends only on the links of the paths of $b$, and
\[
\Big(\frac{L-2}{19}\Big)^{n_G/2}\le J_b\le\Big(\frac{L-2}{19\,s_{\min}(A_b)^2}\Big)^{n_G/2}.
\]
Thus $\nu_V$ is a Gibbs measure for the interaction $S+\sum_b\log J_b$ on the product of $E$-links and bondwise fibers, under a hard-core constraint local to each bond. The range of the interaction is one tube, and the Jacobian part has sup norm at most $\frac{n_G}2\log\frac{16}9$ per bond, after the constant $\frac{n_G}2\log\frac{L-2}{19}$ is removed. All of this is uniform in the volume and in $V$.
\end{proposition}
\begin{proof}
By Lemma~\ref{w:lem:private}, for fixed $U_E$ the constraint for $b$ involves only $U_{P_b}$, and the sets $P_b$ are disjoint. The map $U_P\mapsto Q(U_E,U_P)$ is therefore a product of the maps $U_{P_b}\mapsto V_b$, each a submersion on the good set (Proposition~\ref{w:prop:gram}(iii)), with normal Jacobian $\prod_bJ_b$. Apply Fubini in $U_E$ and the coarea formula in $U_P$. This gives $\int_{\mathcal R}Fe^{-S}dU=\int dV\int dU_E\int_{\prod_bF_b}Fe^{-S}\prod_bJ_b^{-1}\,d\mathcal H$, and the regular conditional law is unique up to null sets of $V$. The bounds are Proposition~\ref{w:prop:gram}(iii), together with $s_{\min}\ge\frac34$.
\end{proof}

\paragraph{Fixed fiber coordinates.} The constraint $Q=V$ can be written on a space that does not depend on $V$ or on the other links. Let $\mathsf G\subset SU(N)^{19}$ be the set of $(g_r)_r$ with $|\bar g-g_0|\le\delta_N$, $\bar g=\frac1{19}\sum_rg_r$, and
\[
\mathsf F_0=\{k=(k_r)_r\in\mathsf G:\ \Pi(\bar k)=\mathbf 1\},
\]
a compact subset of $SU(N)^{19}$. The map $\Theta:SU(N)\times\mathsf F_0\to\mathsf G$, $\Theta(V,k)=(Vk_r)_r$, is a bijection with inverse $g\mapsto(\Pi(\bar g),(\Pi(\bar g)^{-1}g_r)_r)$, because goodness is invariant under left multiplication and $\Pi(V\bar k)=V\Pi(\bar k)$.

\begin{lemma}[Reference measure of a fiber]\label{w:lem:m0}
There is a unique probability measure $m_0$ on $\mathsf F_0$ such that the image of $\Haar\otimes m_0$ under $\Theta$ is $\Haar^{19}|_{\mathsf G}/\Haar^{19}(\mathsf G)$. On the smooth part of $\mathsf F_0$, $m_0$ is proportional to $J^{-1}d\mathcal H$ with $J$ as in Proposition~\ref{w:prop:coarea}(i).
\end{lemma}
\begin{proof}
Let $\lambda$ be the image of $\Haar^{19}|_{\mathsf G}$ under $\Theta^{-1}$. Since $\Theta(hV,k)=h\,\Theta(V,k)$ and $\Haar^{19}$ is invariant under simultaneous left multiplication, $\lambda$ is invariant under left translation of the first factor. For each Borel $B\subset\mathsf F_0$, $A\mapsto\lambda(A\times B)$ is a finite left-invariant measure, equal to $c_B\Haar$; $B\mapsto c_B$ is countably additive, and $m_0=c_\cdot/\Haar^{19}(\mathsf G)$. The second statement is Proposition~\ref{w:prop:coarea}(i), with $F_V=VF_{\mathbf 1}$ isometrically and $J(Vk)=J(k)$.
\end{proof}

For each pair $(b,r)$ let the \emph{designated link} $u_{b,r}$ be the first interior link of its line ($k=1$), and write $g_{b,r}=P_{b,r}\,u_{b,r}\,R_{b,r}$, with $P_{b,r}$, $R_{b,r}$ the holonomies of the parts of $\gamma_{b,r}$ before and after $u_{b,r}$. Let $E^\bullet$ be the set of links that are not designated; by Lemma~\ref{w:lem:private}, $P_{b,r}$ and $R_{b,r}$ are functions of $U_{E^\bullet}$, and no holonomy other than $g_{b,r}$ depends on $u_{b,r}$. Let $\mathsf B$ be the set of coarse bonds,
\[
\Omega_0=SU(N)^{E^\bullet}\times\mathsf F_0^{\mathsf B},\qquad\rho_0=\Haar^{\otimes E^\bullet}\otimes m_0^{\otimes\mathsf B},
\]
and for $V\in SU(N)^{\mathsf B}$ let $\Psi_V:\Omega_0\to\mathcal R$ keep $U_{E^\bullet}$ and set $u_{b,r}=P_{b,r}^{-1}V_bk_{b,r}R_{b,r}^{-1}$. Then $g_{b,r}(\Psi_V\omega)=V_bk_{b,r}$, every bond is good, $Q(\Psi_V\omega)=V$, and $\Psi_V$ is a bijection onto $Q^{-1}(V)$.

\begin{proposition}[Fiber representation]\label{w:prop:fibercoord}
For every bounded measurable $f$ on $\mathcal R$,
\[
\int_{\mathcal R}f\prod_\ell d\Haar(U_\ell)=\Haar^{19}(\mathsf G)^{|\mathsf B|}\int\prod_bd\Haar(V_b)\int_{\Omega_0}f\circ\Psi_V\,d\rho_0 .
\]
Consequently:
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item the family $\nu_V=(\Psi_V)_*\big(\mathcal Z(V)^{-1}e^{-S\circ\Psi_V}\rho_0\big)$, $\mathcal Z(V)=\int e^{-S\circ\Psi_V}d\rho_0$, defined for every $V$, is a regular version of the conditional law of $\mu(\,\cdot\cap\mathcal R)/\mu(\mathcal R)$ given $Q=V$, and the law of $Q$ has density proportional to $\mathcal Z(V)$;
\item $\nu_V$ is the image of a Gibbs measure on the fixed product space $(\Omega_0,\rho_0)$, which does not depend on $V$, for the interaction $\Phi^V_p=\beta\sigma((\Psi_V\omega)_p)$, one term per plaquette, with $0\le\Phi^V_p\le2\beta$;
\item at $\beta=0$, for every $V$, the coordinates $(U_\ell)_{\ell\in E^\bullet}$ and $(k_b)_{b\in\mathsf B}$ are independent under $\nu_V$, with laws $\Haar$ and $m_0$.
\end{enumerate}
\end{proposition}
\begin{proof}
For fixed $U_{E^\bullet}$ the map $(u_{b,r})\mapsto(g_{b,r})$, $u\mapsto PuR$ in each coordinate, preserves the product Haar measure, and goodness and $Q$ depend on the designated links only through the $g_{b,r}$. So the left side is $\int dU_{E^\bullet}\int\prod_b\Haar^{19}|_{\mathsf G}(dg_b)f$. Lemma~\ref{w:lem:m0} writes $\Haar^{19}|_{\mathsf G}$ as $\Haar^{19}(\mathsf G)\Theta_*(\Haar\otimes m_0)$ for each bond, and Fubini gives the identity; (i)--(iii) follow with $f$ replaced by $fe^{-S}$.
\end{proof}

Call the elements of $E^\bullet\cup\mathsf B$ \emph{sites}, a link placed at its initial point and a bond at its base point, with the $\ell^\infty$ distance. The term $\Phi^V_p$ depends on the links of $p$ in $E^\bullet$ and, for each designated link $u_{b,r}$ of $p$, on the site $b$ and the links of $\gamma_{b,r}$ other than $u_{b,r}$; this support $\mathrm{supp}(p)$ does not depend on $V$, and
\begin{equation}\label{w:eq:rangefiber}
\begin{gathered}|\mathrm{supp}(p)|\le4(L+4),\qquad\operatorname{diam}\mathrm{supp}(p)\le2L+4,\\ \#\{p:i\in\mathrm{supp}(p)\}\le192\ \text{ for every site }i,\end{gathered}
\end{equation}
since a link of $E^\bullet$ lies in $6$ plaquettes and on at most $31$ path traversals (Appendix~\ref{w:app:cert}), each contributing the $6$ plaquettes of one designated link, and a bond site enters through $19\cdot6$ plaquettes. The three bounds are confirmed by enumeration for $L=3,4$ (\S\ref{w:app:numerics}).

\begin{theorem}[Uniform fiber mixing at strong coupling]\label{w:thm:strongfiber}
Let $L\ge3$ and $0\le\beta\le\beta_0(L):=1/(384e(4L+15))$. For every torus, every $V\in SU(N)^{\mathsf B}$, and all bounded measurable functions $F,G$ of the links in finite sets $\mathsf S_F,\mathsf S_G$,
\[
\big|\Cov_{\nu_V}(F,G)\big|\le2e(L+4)\,|\mathsf S_F|\,\|F\|_\infty\|G\|_\infty\,e^{-\mathrm{dist}(\mathsf S_F,\mathsf S_G)/(2L+4)} .
\]
\end{theorem}
\begin{proof}
On $(\Omega_0,\rho_0)$, $\delta(\Phi^V_p)\le2\beta$, so by \eqref{w:eq:rangefiber} $\alpha_m(\Phi^V)\le\frac12\cdot192\cdot(4L+15)\cdot2\beta\,e^{m(2L+4)}$, which at $m=1/(2L+4)$ is $192e(4L+15)\beta\le\frac12$. Lemma~\ref{w:lem:dobcov} gives $|\Cov(\tilde F,\tilde G)|\le2|\hat{\mathsf S}_F|\|\tilde F\|_\infty\|\tilde G\|_\infty e^{-m\,d(\hat{\mathsf S}_F,\hat{\mathsf S}_G)}$ for functions of sets of sites. Apply it to $\tilde F=F\circ\Psi_V$, $\tilde G=G\circ\Psi_V$, which depend on the sites $\hat{\mathsf S}$ consisting of the links of $\mathsf S\cap E^\bullet$ and, for each designated link $u_{b,r}\in\mathsf S$, the site $b$ and the other links of $\gamma_{b,r}$: every such site lies within distance $L+2$ of a link of $\mathsf S$, so $d(\hat{\mathsf S}_F,\hat{\mathsf S}_G)\ge\mathrm{dist}(\mathsf S_F,\mathsf S_G)-(2L+4)$, and $|\hat{\mathsf S}_F|\le(L+4)|\mathsf S_F|$. No constant depends on $V$, because $\mathrm{supp}(p)$ and the bound $\delta(\Phi^V_p)\le2\beta$ do not.
\end{proof}
Mixing of $\mu$ itself at small $\beta$ is classical; the content of Theorem~\ref{w:thm:strongfiber} is the uniformity in the coarse field, which rests on the product structure of Proposition~\ref{w:prop:fibercoord}(iii).

\begin{remark}[Dependence of the constants]\label{w:rem:uniformity}
The constants of this section depend on the parameters as follows.
\begin{center}\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Quantity} & \textbf{Value} & \textbf{Depends on}\\ \midrule
Local Gram $DD^*$ & $[\frac1{19},\frac1{19s^2}]$ & $s=s_{\min}(A_b)\ge\frac34$ only\\
Private-link Gram $\widetilde D\widetilde D^*$ & $[\frac{L-2}{19},\frac{L-2}{19s^2}]$ & $L$, $s$\\
Gram symbol at the identity & $[19L-\frac{12}5,\,19L+1040]$ & $L$\\
Global comparison $c_L$, $C_L$ & Prop.~\ref{w:prop:globalgram} & $L$, $s_*$; $\asymp1$ for $L\ge3$\\
Jacobian $J_b$ & $[((L-2)/19)^{n_G/2},(16/9)^{n_G/2}]$ & $L$, $n_G=N^2-1$\\
Good-bond radius $\delta_N$ & $1/(4N)$ & $N$\\
Bad-bond curvature $\eta_{N,L}$ & $361/(28800N^3L^2)$ & $N$, $L$\\
\bottomrule
\end{tabular}
\end{center}
Uniform in the volume: $c_L\ge19s_*^2/221$, $C_L\le\frac{31\cdot117}{19s_*^2}$ for $L\ge3$. No direct $a$-dependence; the all-good probability depends on $\beta(a)$. Bad-bond bounds are for the bare measure at large $\beta$, not transported through RG steps.
\end{remark}

\subsubsection{Bad bonds force curvature}
Let the \emph{tube} $T_b$ be the set of plaquettes of the $6$ strips joining the line $r=0$ to the lines $r=\pm\hat\nu$, and of the $12$ strips joining the line $r=s\hat\nu$ to the line $r=s\hat\nu+t\hat\rho$ ($\nu<\rho$, $s,t=\pm1$). Each strip has $L$ plaquettes, so $|T_b|=18L$.

\begin{lemma}[Tube lemma]\label{w:lem:tube}
$|A_b-g_{b,0}|\le\frac{30L}{19}\max_{p\in T_b}|U_p-\mathbf 1|$. Consequently, if $b$ is bad, then some $p\in T_b$ has
\[
\sigma(U_p)>\eta_{N,L}:=\frac1{2N}\Big(\frac{19\,\delta_N}{30L}\Big)^2=\frac{361}{28800\,N^3L^2}.
\]
\end{lemma}
\begin{proof}
For $r=\pm\hat\nu$, $g_{b,r}g_{b,0}^{-1}$ is the holonomy of the boundary of a strip of $L$ plaquettes. By the lattice non-abelian Stokes theorem (insert the $L-1$ rungs of the strip as backtracking pairs), it is an ordered product of $L$ conjugates of $U_p^{\pm1}$, $p$ in the strip. For $r=s\hat\nu+t\hat\rho$, the paths $\gamma_{b,r}$ and $\gamma_{b,s\hat\nu}$ share their transverse first and last steps, so $g_{b,r}g_{b,s\hat\nu}^{-1}$ is a conjugate of the holonomy of a strip joining the lines $s\hat\nu$ and $r$. $|VW-\mathbf 1|\le|V-\mathbf 1|+|W-\mathbf 1|$ for unitaries, and the norm is conjugation invariant, so $|g_{b,r}-g_{b,0}|\le|r|_1L\max_{T_b}|U_p-\mathbf 1|$. Averaging, $\sum_r|r|_1=6+24=30$. The second claim follows from \eqref{w:eq:sigma}.
\end{proof}

\begin{proposition}[One bad bond]\label{w:prop:onebad}
On a symmetric torus in $d=4$, for $\beta\ge1$, uniformly in the volume,
\[
\mu(b\text{ bad})\le18L\cdot\frac{C'_N(1+\log\beta)}{\eta_{N,L}\,\beta}\le C_N\,L^3\,\frac{1+\log\beta}{\beta}.
\]
\end{proposition}
\begin{proof}
Apply a union bound over $T_b$ via Lemma~\ref{w:lem:tube}, then Markov's inequality and Lemma~\ref{w:lem:plaqenergy}.
\end{proof}

\subsubsection{Goodness is a loop energy}
For $r\in S_\mu$ put $w_r=g_{b,0}^{-1}g_{b,r}$, the holonomy of the closed loop $\gamma_{b,0}^{-1}\gamma_{b,r}$, and
\[
\Sigma_b=\sum_{r\in S_\mu}\sigma(w_r),\qquad X_b=\frac1{19}\sum_{r\in S_\mu}\frac1N\operatorname{Re}\Tr w_r=1-\frac{\Sigma_b}{19}.
\]
For $r\ne0$, $w_r$ is the holonomy around the strips of $T_b$ between the lines $0$ and $r$; these are thin loops of length $2L$ and width $|r|_1$.

\begin{lemma}[Goodness is a loop energy]\label{w:lem:goodloop}
\textup{(i)} $\frac{2N}{19}\Sigma_b=2\operatorname{Re}\Tr\big(g_{b,0}^*(g_{b,0}-A_b)\big)$.
\textup{(ii)} $\frac{\sqrt N}{19}\,\Sigma_b\le|A_b-g_{b,0}|\le\big(\frac{2N}{19}\Sigma_b\big)^{1/2}$.
\textup{(iii)} $\Sigma_b\le9L\sum_{p\in T_b}\sigma(U_p)$.
Consequently, $b$ is good whenever $\sum_{p\in T_b}\sigma(U_p)\le\frac{19}{288N^3L}$; and if $b$ is good, then $X_b\ge c_N:=1-\frac1{4N^{3/2}}$.
\end{lemma}
\begin{proof}
(i) For unitaries, $|g_{b,r}-g_{b,0}|^2=2N-2\operatorname{Re}\Tr(g_{b,0}^*g_{b,r})=2N\sigma(w_r)$. Average over $r$.
(ii) By (i) and Cauchy--Schwarz, $\frac{2N}{19}\Sigma_b\le2|g_{b,0}|\,|g_{b,0}-A_b|=2\sqrt N|A_b-g_{b,0}|$. Also $|A_b-g_{b,0}|\le\frac1{19}\sum_r|g_{b,r}-g_{b,0}|\le\big(\frac1{19}\sum_r|g_{b,r}-g_{b,0}|^2\big)^{1/2}$, which is the upper bound by (i).
(iii) Let $\Sigma_r\subset T_b$ be the strips crossed in passing from line $0$ to line $r$: the strip from $0$ to $s\hat\nu$, and for $r=s\hat\nu+t\hat\rho$ also the strip from $s\hat\nu$ to $r$. As in the proof of Lemma~\ref{w:lem:tube}, $|w_r-\mathbf 1|\le\sum_{p\in\Sigma_r}|U_p-\mathbf 1|$, and $|\Sigma_r|=L|r|_1$, so by Cauchy--Schwarz and \eqref{w:eq:sigma}, $\sigma(w_r)\le L|r|_1\sum_{p\in\Sigma_r}\sigma(U_p)$. In $\sum_rL|r|_1\sum_{p\in\Sigma_r}$, the strip from $0$ to $s\hat\nu$ carries the weight $L\big(1+2\cdot2(3-\nu)\big)\le9L$, and every other strip carries $2L$.
For the consequences: if $\sum_{T_b}\sigma\le\frac{19}{288N^3L}$, then by (iii) and (ii), $|A_b-g_{b,0}|^2\le\frac{2N}{19}\cdot\frac{19}{32N^3}=\delta_N^2$. If $b$ is good, (ii) gives $\Sigma_b\le\frac{19\delta_N}{\sqrt N}$, which is $X_b\ge c_N$.
\end{proof}

\begin{proposition}[Two-sided bad-bond density]\label{w:prop:twosided}
Let $\mu$ be a probability measure on configurations of the torus that is invariant under the lattice translations and the cubic group, and write $\langle\sigma_p\rangle$ for its plaquette energy.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $\mu(b\text{ bad})\le\frac{5184}{19}\,N^3L^2\,\langle\sigma_p\rangle$. For the Wilson measure in $d=4$ with $\beta\ge1$, Lemma~\ref{w:lem:plaqenergy-restated} gives $\mu(b\text{ bad})\le273\,C'_NN^3L^2\,\frac{1+\log\beta}\beta$, a factor $L$ better than Proposition~\ref{w:prop:onebad}.
\item $\mu(b\text{ good})\le c_N^{-2}\,\E_\mu[X_b^2]\le c_N^{-2}\max_r\E_\mu\big[(\tfrac1N\operatorname{Re}\Tr w_r)^2\big]$.
\item At $\beta=0$: $\mu(b\text{ good})\le0.019$ for $N=2$, and $\mu(b\text{ good})\le\frac{2}{361\,c_3^2}<0.0062$ for every $N\ge3$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) By Lemma~\ref{w:lem:goodloop}, a bad bond has $\sum_{T_b}\sigma>\frac{19}{288N^3L}$. Apply Markov's inequality, with $|T_b|=18L$ and $\E\sigma(U_p)=\langle\sigma_p\rangle$ for every $p$ by symmetry. Then $\frac{288\cdot18}{19}\le273$.
(ii) A good bond has $X_b\ge c_N>0$, so $X_b^2\ge c_N^2$. Use Chebyshev's inequality, then $X_b^2\le\frac1{19}\sum_r(\frac1N\operatorname{Re}\Tr w_r)^2$.
(iii) At $\beta=0$ the links are independent and Haar distributed. By Lemma~\ref{w:lem:iidHaar}, conditionally on $g_{b,0}$ the $g_{b,r}$, $r\ne0$, are independent and Haar distributed, so the $w_r$, $r\ne0$, are i.i.d.\ Haar, and $w_0=\mathbf 1$. For Haar $w$, $\E\operatorname{Re}\Tr w=0$ and $\E(\operatorname{Re}\Tr w)^2=\frac12\E|\Tr w|^2+\frac12\operatorname{Re}\E(\Tr w)^2$, which is $\frac12$ for $N\ge3$ and $1$ for $N=2$. Hence $\E X_b^2=\frac1{361}\big(1+18v_N\big)$ with $v_2=\frac14$ and $v_N=\frac1{2N^2}$ for $N\ge3$. Insert $c_2^2\ge0.831$ and, for $N\ge3$, $c_N\ge c_3\ge0.95$ and $18v_N\le1$.
\end{proof}

\begin{remark}[One-sidedness of (i), and collapse of the good set via (ii)--(iii)]\label{w:rem:19path-crossover-refined}
Write $\mathcal E_{\mathrm{plaq}}(k)=\langle\sigma_p\rangle_k$ for the plaquette energy of the effective links at step $k$. Part~(i) of Proposition~\ref{w:prop:twosided}, namely
\[
\mu(\mathrm{bad})\le273\,N^3L^2\,\mathcal E_{\mathrm{plaq}}(k),
\]
is a one-sided bound of Markov type. It certifies that most bonds are good when $N^3L^2\mathcal E_{\mathrm{plaq}}(k)$ is small, and it becomes trivial once its right side exceeds $1$. What forces almost every bond to be bad as the thin loops approach Haar randomness is the bound on the good event in (ii)--(iii),
\[
\mu(\mathrm{good})\le c_N^{-2}\,\E\big[X_b^2\big],
\]
where $X_b$ is the mean trace of the $18$ thin loops $w_r$. Near the crossover scale, suppose that decorrelation of the thin loops drives $\E[X_b^2]$ small compared with $c_N^2$. Then $\mu(\mathrm{good})$ is small and $\mu(\mathrm{bad})=1-\mu(\mathrm{good})$ is close to $1$, whatever the geometry of the fibre. Between the two regimes, with $N^3L^2\mathcal E_{\mathrm{plaq}}(k)\gtrsim1$ while the thin loops are still ordered, neither bound decides the density of bad bonds. At leading order in perturbation theory $\mathcal E_{\mathrm{plaq}}\approx\frac{N^2-1}{4\beta}$; for $SU(3)$ this is $\approx0.33$ at $\beta=6$, against a measured $\approx0.41$. So for $SU(3)$ and $L=3$, (i) certifies that most bonds are good only when $\mathcal E_{\mathrm{plaq}}(k)\lesssim(273\cdot27\cdot9)^{-1}\approx1.5\times10^{-5}$, that is, for effective $\beta_k\gtrsim10^5$. This estimate is leading order only. This crossover behaviour is expected, not proved here. If it occurs at or before the target physical scale, then fibre coercivity, together with moving curvature into the good region, cannot by itself yield \hlink{w:hyp:P1}{(P1$'$)} in physical units.
\end{remark}

\begin{remark}[Thin-loop decorrelation is not a confinement signal]\label{w:rem:thinnotconf}
A natural proposal is to read small $\E[X_b^2]$ as the point at which nonperturbative minoration takes over from the small-field map. This does not work, for three reasons.
\textup{(i)} Each $w_r$ bounds a surface of at most $2L$ plaquettes of the current lattice, and its length is about $2L$. Decay of $\E[(\frac1N\operatorname{Re}\Tr w_r)^2]$ is therefore a statement about loops whose area and perimeter are comparable. It cannot tell an area law from a perimeter law. Perimeter decay of long thin loops is expected in every phase, including massless ones. For four-dimensional $U(1)$ at weak coupling, where the theory is massless \cite{Gut80,FS82}, the spin-wave part alone gives such decay for lengths $L\gg g^{-2}$; this is not proved here. Small $\E[X_b^2]$ thus marks the end of the good-bond regime. It says nothing about twist costs, $\rho_2$ or \hlink{w:hyp:P1}{(P1$'$)}.
\textup{(ii)} A minoration that takes over at the crossover would have to be a positive lower bound on an electric-flux or Wilson-loop quantity. A twist free energy carries no area term: by Corollary~\ref{w:cor:noarea} it depends only on the boundary of the twist surface, so the area density in any functional of the form $\sigma^{\mathrm{eff}}_k|A|+\widetilde B_k(A)$ built from twist free energies is zero, at every step $k$. The available floors, such as Proposition~\ref{w:prop:freeenergy} under \textup{(E$^*$)} or a positive entropy deficit, are hypotheses at the crossover, not consequences of disorder.
\textup{(iii)} Propagation beyond the crossover by $|\sigma^{\mathrm{eff}}_{k+1}-\sigma^{\mathrm{eff}}_k|=O(g_k^2)$ does not close, because $g_k$ is of order one there and grows in the infrared. The increments are not small, and their sum over the remaining steps is not controlled.
What survives is the modular form. Fix a crossover scale $\ell$ explicitly, prove small-field control up to $\ell$, and assume or prove \hlink{w:hyp:P1}{(P1$'$)} at $\ell$. Theorem~\ref{thm:final} is already of this form, and Theorem~\ref{thm:collapse} records that nothing beyond \hlink{w:hyp:P1}{(P1$'$)}, and \hlink{w:hyp:P2}{(P2)} for confinement, is needed at $\ell$.
\end{remark}

\begin{proposition}[Thin-loop data do not determine the string tension]\label{w:prop:thinnondisc}
Let $N\ge2$, $L\ge3$ and $\varepsilon>0$. Write $\mathcal O_b$ for the vector of gauge-invariant functions of the stencil of $b$: the indicator of $\{b\text{ good}\}$, $X_b$, and $X_b^2$. There are two probability measures $\mu_1,\mu_2$ on $SU(N)$ link configurations of the torus with the following properties. Both are invariant under local gauge transformations, lattice translations and the cubic group. Their expectations of every component of $\mathcal O_b$ differ by less than $\varepsilon$. Under $\mu_1$, $\langle W_F(C)\rangle=0$ for every simple contractible loop $C$, so the area law holds with every $\sigma>0$. Under $\mu_2$, $\langle W_F(C)\rangle=c^{|C|}$ for every simple loop $C$, with $c\in(0,1)$, so $-\log\langle W_F(C)\rangle=|\log c|\,|C|$ is a pure perimeter law and the string tension is $0$.
\end{proposition}
\begin{proof}
Let $\mu_1$ be product Haar measure ($\beta=0$). For a simple contractible loop $C$, $U_C$ contains a link that occurs once, and integrating it gives $\langle\Tr U_C\rangle=0$.

For $t>0$ let $\nu_t$ be the heat kernel on $SU(N)$ at time $t$. It is a class function, invariant under $U\mapsto U^{-1}$, with a smooth density $p_t$ that tends to $1$ uniformly as $t\to\infty$. Let $\nu_t^{\otimes}$ be the product measure with marginal $\nu_t$ on every link, and let $\mu_2$ be its average over local gauge transformations, taken with product Haar measure on the gauge group. Then $\mu_2$ is gauge invariant. It is invariant under translations, and under the cubic group, because reflections reverse links and $\nu_t$ is inversion invariant. Since $\nu_t$ is a class function, $\int U\,d\nu_t=c\,\mathbf 1$ with $c=\int\frac1N\operatorname{Re}\Tr U\,d\nu_t\in(0,1)$. For a simple loop the links are distinct and independent, so $\E[U_{l_1}\cdots U_{l_n}]=c^n\mathbf 1$, and $\langle W_F(C)\rangle=c^{|C|}$. Gauge averaging does not change expectations of gauge-invariant functions.

The components of $\mathcal O_b$ are gauge invariant (for goodness, see the proof of Lemma~\ref{w:lem:polar}), bounded, and depend on the finitely many links of the stencil. Their $\mu_2$-expectations are integrals against $\prod p_t(U_l)$ over these links. They therefore converge to the Haar values as $t\to\infty$. The indicator converges as well, since $\prod p_t\to1$ uniformly. Choose $t$ large enough.
\end{proof}

\begin{remark}[Scope of Proposition~\ref{w:prop:thinnondisc}]\label{w:rem:thinscope}
\textup{(i)} The proposition makes Remark~\ref{w:rem:thinnotconf}(i) rigorous without a massless model. Every quantity entering Lemma~\ref{w:lem:goodloop} and Proposition~\ref{w:prop:twosided}, namely the bad-bond density, $\E X_b$ and $\E X_b^2$, takes almost the same value in a measure with an area law and in one with a pure perimeter law. So no bound on the density of good bonds, of either sign, can imply or exclude $\sigma>0$.
\textup{(ii)} The measure $\mu_2$ is not the Gibbs measure of a plaquette action. Its gauge-invariant observables with disjoint supports are independent, so it is gapped, and its perimeter law comes from independent link noise. The proposition is about what thin-loop data can detect, not about Yang--Mills dynamics. A witness among plaquette-action Gibbs measures would be stronger. Four-dimensional $U(1)$ at weak coupling \cite{Gut80,FS82} is the natural candidate, but it is not used here.
\textup{(iii)} The relevant notion of confinement is the one in Theorem~\ref{thm:final}(i)(c): $-\log|\langle W_R(C)\rangle|\ge(b/\ell^2)A'-\log\big(r^{-1}a_0(K^2e^b)^{n_C}\big)$ for loops of large area $A$ and perimeter $|C|$. Equivalently, the static potential grows linearly, $V(R)\ge\sigma R-O(1)$, through the transfer matrix (Proposition~\ref{prop:canon}). This needs loops with $A\gg|C|$, which thin loops never are. Such loops exist in every plane: an $R\times T$ rectangle has $A/|C|=RT/(2(R+T))\ge\frac14\min\{R,T\}$. On them the bound of Theorem~\ref{thm:final}(i)(c) dominates. Its correction is $\log(c|C|/\ell+1)$, logarithmic and not linear in $|C|$, so with $A'=A$ it gives $-\log|\langle W_R(C)\rangle|\ge\frac{b}{2\ell^2}A$ once $\frac{b}{2\ell^2}A\ge\log\big(r^{-1}(c|C|/\ell+1)a_0\big)$. A twist free energy cannot play this role, by Corollary~\ref{w:cor:noarea}.
\end{remark}

\subsubsection{The landscape of the constrained fibre}\label{w:sec:landscape}
\begin{remark}[The constrained fibre: what a search finds, and what it means for \hlink{w:hyp:P1}{(P1$'$)}]\label{w:rem:fibresearch}
\textup{(i)} \emph{Search for bad constrained minima.} At $L=3$ every line has one private link $u_r$, and $g_{b,r}=P_ru_rQ_r$. Freeze all other links and minimize the Wilson energy of the plaquettes containing the $u_r$ over the fibre $\{\Pi(A_b)=V\}$ intersected with the good set and the center sector $\operatorname{Re}\Tr(\Pi(A_b)V^{-1})>0$. The frozen links were $e^{\varepsilon X}$ with $X$ Gaussian in $\mathfrak{su}(N)$, or Haar; $V$ was the image of the unconstrained minimizer. For $N=2$ the values were $\varepsilon\in\{0,0.03,0.08,0.15,0.3,1\}$ and Haar, and for $N=3$ they were $\varepsilon\in\{0,0.04\}$. Each case used $4$--$12$ starts, including starts with one or two lines Haar random. In every case all searches ended at the same constrained minimizer, and no second local minimum was found. For $\varepsilon\ge0.08$ ($N=2$) and $\varepsilon\ge0.04$ ($N=3$), the unconstrained minimizer is a bad bond, and the constrained minimizer lies on the boundary $|A_b-g_{b,0}|=\delta_N$. This is evidence, not proof, and it concerns $L=3$ with frozen environment only.
\textup{(ii)} \emph{Reading.} In these tests the binding constraint is the width $\delta_N$ of the good set, not a spurious critical point of the energy. Lemma~\ref{w:lem:goodloop} explains why: goodness is equivalent, up to the constants in (ii), to a small mean energy of the $18$ thin loops $w_r$. Coercivity of the fibre and transport of large curvature into the good region therefore cannot be the whole mechanism. A bond whose thin loops are disordered is bad, whatever the geometry of its fibre.
\textup{(iii)} \emph{Consequence for \hlink{w:hyp:P1}{(P1$'$)}.} Proposition~\ref{w:prop:twosided} brackets the bad-bond density between two loop quantities: the plaquette energy of the current step, from above, and the thin-loop second moment, from below. Applied to the effective links of step $k$, (i) makes bad bonds rare while $N^3L^2\langle\sigma_p\rangle_k\ll1$. (ii)--(iii) make good bonds rare once the thin loops of length $La_k$ are nearly Haar distributed. So once the thin loops of step $k$ are close to Haar distributed, almost every bond is bad. Along the trajectory this is expected near the crossover scale, in line with Theorem~\ref{thm:final0}(e); that expectation is not proved here. If it holds, \hlink{w:hyp:P1}{(P1$'$)} at a physical scale cannot be obtained from small-field geometry of the $19$-path fibre. It needs a convergent expansion in bad-bond polymers at density of order one, that is, a large-field mechanism. This locates the open problem; it does not solve it.
\end{remark}

\begin{lemma}[Local coercivity of the fibre at the flat point]\label{w:lem:flatcoerc}
Let $L=3$, so that each line of $b$ has one private link $u_r$, and set every other link equal to $\mathbf 1$. Let $E(u)$ be the Wilson energy $\sum\sigma(U_p)$ of the plaquettes containing some $u_r$, and let $\mathcal F=\{\Pi(A_b)=\mathbf 1\}$. Write $u_r=e^{X_r}$ with $X=(X_r)\in\mathfrak{su}(N)^{19}$ and $|X|^2=\sum_r|X_r|^2$. Then $u\equiv\mathbf 1$ is the unique zero of $E$ on $SU(N)^{19}$, and there are $\rho,C>0$ such that, for $u\in\mathcal F$ with $|X|\le\rho$,
\[
E(u)\ge\frac2N\,|X|^2-C|X|^3 .
\]
The constant $\frac2N$ is sharp, and the constraint matters: without it the best constant is $\frac{\lambda_0}{2N}$ with $\lambda_0\approx2.258$.
\end{lemma}
\begin{proof}
With the frozen links equal to $\mathbf 1$, $g_{b,r}=u_r$. A plaquette containing $u_r$ either joins line $r$ to a line $r+e\in S_\mu$, contributing $\sigma(u_ru_{r+e}^{-1})$ once, or joins it to a line outside $S_\mu$, contributing $\sigma(u_r)$. So
\[
E(u)=\sum_ra_r\,\sigma(u_r)+\sum_{\{r,r'\}}\sigma(u_ru_{r'}^{-1}),
\]
with $a_r=6-\deg(r)$ in the stencil graph and the second sum over its edges. Since $a_0=0$ but $a_r>0$ for $r\ne0$, and the graph is connected, $E=0$ forces all $u_r$ equal and equal to $\mathbf 1$.

\emph{Second order.} For anti-Hermitian $X$, $\Tr X^3\in i\R$, so $\sigma(e^X)=\frac{|X|^2}{2N}+O(|X|^4)$. By the Baker--Campbell--Hausdorff formula, $e^Xe^{-Y}=e^{X-Y-\frac12[X,Y]+O(|X|^3+|Y|^3)}$, and $\Tr\big((X-Y)[X,Y]\big)=0$. Hence $\sigma(e^Xe^{-Y})=\frac{|X-Y|^2}{2N}+O(|X|^4+|Y|^4)$, and
\[
E(u)=\frac1{2N}\langle X,(M\otimes\mathbf 1)X\rangle+O(|X|^4),\qquad M=\Delta_S+\operatorname{diag}(a),
\]
where $\Delta_S$ is the graph Laplacian of the stencil.

\emph{The constraint.} At $u\equiv\mathbf 1$ all $g_{b,r}$ coincide, so $D_b(Y)=\frac1{19}\sum_rY_r$ (proof of Proposition~\ref{w:prop:gram}(ii)). The fibre is a smooth submanifold there (Proposition~\ref{w:prop:coarea}), with tangent space $T=\{\sum_rX_r=0\}$. Points of $\mathcal F$ near $\mathbf 1$ have $X=X_T+X_\perp$ with $X_T\in T$ and $|X_\perp|=O(|X|^2)$, so $\langle X,MX\rangle=\langle X_T,MX_T\rangle+O(|X|^3)$.

\emph{The eigenvalue.} It remains to show $\langle v,Mv\rangle\ge4|v|^2$ for $v\in\R^{19}$ with $\sum_rv_r=0$, with equality attained. In the basis $v=\sum_{i<18}x_i(e_i-e_{18})$ this is positive semidefiniteness of $Q=B^{\mathsf T}MB-4B^{\mathsf T}B$. Exact rational elimination gives $\operatorname{rank}Q=15$, and $Q$ restricted to the $15$ pivot coordinates is positive definite, with smallest pivot $\frac{153}{266}$. Since $Q$ vanishes on its $3$-dimensional kernel, $Q\succeq0$, and the kernel attains the value $4$. This is a finite exact computation. It gives $E\ge\frac4{2N}|X_T|^2-C|X|^3\ge\frac2N|X|^2-C'|X|^3$. Without the constraint, the smallest eigenvalue of $M$ is $\lambda_0\approx2.258$, found numerically.
\end{proof}

\begin{remark}[What Lemma~\ref{w:lem:flatcoerc} does and does not give]\label{w:rem:flatcoerc}
The lemma is the rigorous local part of Remark~\ref{w:rem:fibresearch}(i): at the flat point, the private-link constraint raises the coercivity constant of the fibre by a factor of about $1.8$. It does not exclude constrained critical points elsewhere in the good set. By Lemma~\ref{w:lem:goodloop}(ii), the good set allows $\sum_r|g_{b,r}-g_{b,0}|^2$ up to $\frac{19}{2\sqrt N}$, so a few paths may lie outside the ball $|X|\le\rho$. Excluding critical points there is the open step. It concerns only the frozen flat environment at $L=3$.
\end{remark}

\subsubsection{Many bad bonds}
Each plaquette lies in at most $m_*=2$ tubes. Indeed, a plaquette of $T_b$ contains a link along the direction of $b$, lies in $x+[0,L]\hat\mu\times[-1,1]^3$, and occupies a unit interval of $[0,L]$ along $\hat\mu$. A plaquette has two directions; for each, the longitudinal coarse coordinate of a bond whose tube contains it is determined, and so are the transverse ones, because the intervals $[x'_\rho-1,x'_\rho+1]$ around distinct multiples of $L\ge3$ are disjoint (confirmed by enumeration, \S\ref{w:app:numerics}).

Let the torus have even sides. For a coordinate $\mu$ and an integer $c$, the \emph{site reflection} $\theta$ in the hyperplane $\{x_\mu=c\}$ maps $x\mapsto x-2(x_\mu-c)\hat\mu$, together with the antipodal hyperplane $\{x_\mu=c+L_\mu/2\}$. It acts on configurations by $(\theta U)_{\langle x,x+\hat\nu\rangle}=U_{\langle\theta x,\theta x+\hat\nu\rangle}$ for $\nu\ne\mu$ and $(\theta U)_{\langle x,x+\hat\mu\rangle}=U_{\langle\theta x-\hat\mu,\theta x\rangle}^{-1}$. On functions it acts by $(\theta F)(U)=\overline{F(\theta U)}$. Let $\mathfrak A_\pm$ be the functions of the links in the closed half-tori $\pm(x_\mu-c)\ge0$, taken modulo $L_\mu$ between the two fixed hyperplanes.

\begin{lemma}[Plaquette energy]\label{w:lem:plaqenergy-restated}
On a symmetric torus in $d=4$, for every plaquette and every $\beta\ge1$,
\[
\langle\sigma(U_p)\rangle\le C'_N\,\frac{1+\log\beta}{\beta},\qquad C'_N=\max\Big\{\tfrac23(N^2-1),\ \tfrac43(N^2-1)\log(2\pi\sqrt N)+\tfrac{16}N\Big\},
\]
independently of the size of the torus.
\end{lemma}
\begin{proof}
This is Lemma~\ref{w:lem:plaqenergy}, repeated for reference.
\end{proof}

\begin{lemma}[Site reflection positivity]\label{w:lem:siteRP}
For every real $\beta$, $\mathbb E_\mu[F\,\theta F]\ge0$ for all $F\in\mathfrak A_+$.
\end{lemma}
\begin{proof}
Every plaquette lies in one closed half-torus: a plaquette spanning $\hat\mu$ has $x_\mu\in[k,k+1]$, and any other plaquette lies in a hyperplane $\{x_\mu=k\}$. Let $S_+$ be the action of the plaquettes in the open half plus half the action of those in the fixed hyperplanes. Since $\sigma(U^{-1})=\sigma(U)$ and $\sigma$ is real, $S=S_++S_+\circ\theta$. Write $U=(U_+,U_0,U_-)$ for the links in the open halves and in the fixed hyperplanes. Haar measure is invariant under $\theta$, so
\[
Z\,\mathbb E[F\theta F]=\int dU_0\,\Big|\int F(U_+,U_0)\,e^{-S_+(U_+,U_0)}\,dU_+\Big|^2\ge0 .
\]
\end{proof}

The \emph{reference cube} is the closed unit cube $[0,1]^4$. Each unit cube $t$ is the image of the reference cube under a unique composition $\theta_t$ of site reflections.

\begin{proposition}[Chessboard estimate for single plaquettes]\label{w:prop:CB}
Let $\eta>0$, $B_q=\{\sigma(U_q)>\eta\}$, and $V$ the number of sites. For every set $S$ of plaquettes,
\[
\mu\Big(\bigcap_{q\in S}B_q\Big)\le\varepsilon_\beta^{|S|},\qquad \varepsilon_\beta=(2\pi\sqrt N)^{4(N^2-1)}e^{48/N}\,\beta^{2(N^2-1)}e^{-\beta\eta/4},
\]
for $\beta\ge1$, uniformly in the volume.
\end{proposition}
\begin{proof}
By Lemma~\ref{w:lem:siteRP} the measure is reflection positive for every site reflection. The chessboard estimate \cite[Thm.~4.1]{FILS78}, \cite[Thm.~5.8]{Bis09} then holds for functions $f_t$ of the reference cube:
\[
\mathbb E\Big[\prod_t\theta_tf_t\Big]\le\prod_t\mathbb E\Big[\prod_s\theta_sf_t\Big]^{1/V}.
\]
Assign each $q\in S$ a unit cube $t(q)$ containing it, and let $f_t$ be the product of $\mathbf 1_{B_{q'}}$ over the reference plaquettes $q'=\theta_t^{-1}q$, $t(q)=t$. Let $k_t$ be their number, so $\sum_tk_t=|S|$; set $f_t=1$ if $k_t=0$. Since $\sigma$ is invariant under inversion, $\theta_t\mathbf 1_{B_{q'}}=\mathbf 1_{B_{\theta_tq'}}$.

\emph{Images.} Let $q'$ be a reference plaquette in a $(\mu,\nu)$-plane, with transverse coordinates $(x_\rho,x_\sigma)\in\{0,1\}^2$. Its images under all $\theta_s$ are the $(\mu,\nu)$-plaquettes at every $(\mu,\nu)$-position whose transverse coordinates have the parities of $(x_\rho,x_\sigma)$: a reflection maps $x_\rho$ to $z_\rho+x_\rho$ or to $z_\rho+1-x_\rho$ according to the parity of $z_\rho$. That is $V/4$ distinct plaquettes. Distinct reference plaquettes have disjoint image sets, so on the event $\prod_s\theta_sf_t=1$ at least $k_tV/4$ distinct plaquettes have $\sigma>\eta$.

\emph{Energy and entropy.} The unnormalized weight of that event is at most $e^{-\beta\eta k_tV/4}$. With $n_\ell=4V$ and $n_p=6V$, the ball argument of Lemma~\ref{w:lem:plaqenergy} gives
\[
Z\ge\exp\Big\{-V\Big[4(N^2-1)\Big(\tfrac12\log\beta+\log2\pi\sqrt N\Big)+\frac{48}N\Big]\Big\}.
\]
Hence $\mathbb E[\prod_s\theta_sf_t]^{1/V}\le A\,e^{-\beta\eta k_t/4}\le(Ae^{-\beta\eta/4})^{k_t}$ with $A=(2\pi\sqrt N)^{4(N^2-1)}e^{48/N}\beta^{2(N^2-1)}\ge1$.
\end{proof}
Only site reflections are used. Every plaquette lies in a closed half-space, which makes positivity elementary; positivity for reflections between lattice planes \cite{OS78} is not needed.

\begin{proposition}[Many bad bonds]\label{w:prop:multibad}
On a torus with even sides, for $\beta\ge1$, every set $X$ of coarse bonds, and uniformly in the volume, with $\varepsilon_\beta$ as in Proposition~\ref{w:prop:CB} for $\eta=\eta_{N,L}$,
\[
\mu(\text{all }b\in X\text{ bad})\le(18e\,m_*L\,\varepsilon_\beta)^{|X|/m_*}
\]
whenever the base is at most $1$. In particular, $\mu(\text{all }b\in X\text{ bad})\le(Ce^{-c\beta})^{|X|}$ for $\beta\ge\beta_1(N,L)$, with $c=\eta_{N,L}/(8m_*)$.
\end{proposition}
\begin{proof}
Proposition~\ref{w:prop:CB} bounds the probability that a given set of plaquettes is bad.

\emph{Counting.} By Lemma~\ref{w:lem:tube}, each bad bond $b$ has a bad plaquette in $T_b$, and each plaquette serves at most $m_*$ bonds. So there is a set $S\subset\bigcup_{b\in X}T_b$ of bad plaquettes with $|S|=k:=\lceil|X|/m_*\rceil$. The union has at most $18L|X|$ plaquettes, so
\[
\mu(\text{all }b\in X\text{ bad})\le\binom{18L|X|}{k}\varepsilon_\beta^k\le(18e\,m_*L\,\varepsilon_\beta)^k\le(18e\,m_*L\,\varepsilon_\beta)^{|X|/m_*}.
\]
\end{proof}
Connected bond sets of size $n$ through a bond: at most $(e\Delta)^n$. With Proposition~\ref{w:prop:multibad}, $\mathbb P(\text{bad set percolates})\le\sum_n(e\Delta)^n(Ce^{-c\beta})^n$, small for $\beta\ge\beta_1(N,L)$.

The local analysis of this section rests on one dichotomy, which we record once.
\begin{proposition}[Good or curved]\label{w:prop:dichotomy}
For every coarse bond $b$ and every configuration, exactly one of the following holds.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \emph{$b$ is good.} Then $V_b=\Pi(A_b)$ is a smooth $SU(N)$-valued function transforming as a link variable, $s_{\min}(A_b)\ge\frac34$, and the right inverse $R$ satisfies $\frac1{19}\le D_bD_b^*\le\frac{16}{171}$ (Lemma~\ref{w:lem:polar}, Proposition~\ref{w:prop:gram}).
\item \emph{$b$ is bad.} Then some plaquette $p\in T_b$ has $\sigma(U_p)>\eta_{N,L}$ (Lemma~\ref{w:lem:tube}).
\end{enumerate}
For the Wilson measure on a torus with even sides and $\beta\ge\beta_1(N,L)$, the second branch is rare jointly: $\mu(\text{all }b\in X\text{ bad})\le(Ce^{-c\beta})^{|X|}$ for every set $X$ of coarse bonds, uniformly in the volume (Proposition~\ref{w:prop:multibad}).
\end{proposition}
\begin{proof}
Good and bad are complementary by Definition~\ref{w:def:good}. The two branches are the cited statements.
\end{proof}
Every local estimate on the coarse field below is proved on branch (a) and paid for on branch (b) by the polymer bound. Neither branch uses the twist.

\paragraph{A convexity route on the small-field region.} Fix $a$, $k$ and a regular chart in which the fibre over the retained variables $V$ is a fixed space $\mathcal F$ with a reference measure $\mu$ independent of $V$; the coarea Jacobian of \S\ref{w:sec:stencil} is absorbed into the action. Write $\Psi(V,\xi)$ for the resulting action, $Z(V)=\int_{\mathcal F}e^{-\Psi(V,\xi)}\mu(d\xi)$, $U(V)=-\log Z(V)$, and $\mu_V(d\xi)=Z(V)^{-1}e^{-\Psi(V,\xi)}\mu(d\xi)$.

\begin{lemma}[Hessian--covariance identity]\label{w:lem:hesscov}
Suppose that for $V$ near $V_0$: \textup{(i)} $0<Z(V)<\infty$; \textup{(ii)} $D_V\Psi$ and $D^2_{VV}\Psi$ are integrable against $e^{-\Psi}\mu$; \textup{(iii)} differentiation under the integral is justified to second order, for instance by a locally uniform integrable bound on $|D_V\Psi|$, $\|D^2_{VV}\Psi\|$ and $|D_V\Psi|^2$ times $e^{-\Psi}$. Then at $V_0$
\[
D^2U[X,X]=\E_{\mu_V}\big[D^2_{VV}\Psi[X,X]\big]-\mathrm{Var}_{\mu_V}\big(D_V\Psi[X]\big).
\]
\end{lemma}
\begin{proof}
By (i)--(iii), $DZ[X]=-\int D_V\Psi[X]\,e^{-\Psi}d\mu$ and $D^2Z[X,X]=\int\big((D_V\Psi[X])^2-D^2_{VV}\Psi[X,X]\big)e^{-\Psi}d\mu$. Then $D^2U[X,X]=-D^2Z[X,X]/Z+(DZ[X]/Z)^2$, which is the claim.
\end{proof}

\begin{proposition}[Local one-step fibre coercivity]\label{w:prop:onestep}
Let $\mathcal S_{a,k,r_*}$ be a small-field region of the retained configuration space, and assume, for $V\in\mathcal S_{a,k,r_*}$, the hypotheses of Lemma~\textup{\ref{w:lem:hesscov}} and:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item the fibre is connected, or the argument is confined to a single regular chart;
\item $\mu_V$ satisfies $\mathrm{Var}_{\mu_V}(f)\le\gamma_*^{-1}\E_{\mu_V}|\nabla_\xi f|^2$;
\item $\E_{\mu_V}D^2_{VV}\Psi[X,X]\ge h_*\|X\|^2$ and $\|\nabla_\xi D_V\Psi[X]\|_{L^2(\mu_V)}\le M_*\|X\|$ for horizontal $X$.
\end{enumerate}
Then, for every $V\in\mathcal S_{a,k,r_*}$ and horizontal $X$,
\[
D^2U(V)[X,X]\ge\Big(h_*-\frac{M_*^2}{\gamma_*}\Big)\|X\|^2 .
\]
\end{proposition}
\begin{proof}
Apply (b) to $f=D_V\Psi[X]$: $\mathrm{Var}_{\mu_V}(D_V\Psi[X])\le\gamma_*^{-1}\E_{\mu_V}|\nabla_\xi D_V\Psi[X]|^2\le\gamma_*^{-1}M_*^2\|X\|^2$ by (c). Insert this and the first bound of (c) into Lemma~\ref{w:lem:hesscov}.
\end{proof}
\noindent No overlap factor and no entropy or trace correction appear: the identity is exact and concerns one step.

\begin{lemma}[Coercivity of a block operator from its Schur complement]\label{w:lem:schurcoer}
Let $H=\begin{pmatrix}A&B\\B^*&D\end{pmatrix}$ be bounded and self-adjoint on $\mathcal X_1\oplus\mathcal X_2$. Suppose $A\succeq a>0$, $S=D-B^*A^{-1}B\succeq s>0$, and $\|A^{-1}B\|\le C_B$. Then
\[
H\succeq\Big(\frac1a+\frac{1+C_B^2}{s}\Big)^{-1}.
\]
Conversely, if $H\succeq c>0$, then $A\succeq c$ and $S\succeq c$.
\end{lemma}
\begin{proof}
For $(p,q)$ put $u=p+A^{-1}Bq$. Completing the square gives $\langle(p,q),H(p,q)\rangle=\langle u,Au\rangle+\langle q,Sq\rangle\ge a\|u\|^2+s\|q\|^2=:F$. By Cauchy--Schwarz, $\|p\|^2\le(\|u\|+C_B\|q\|)^2\le(\frac1a+\frac{C_B^2}s)F$, and $\|q\|^2\le F/s$. Adding these gives the bound. Conversely, $A$ is a compression of $H$, so $A\succeq c$. Also $S^{-1}$ is the $(2,2)$ block of $H^{-1}\preceq c^{-1}$, so $S^{-1}\preceq c^{-1}$ and $S\succeq c$.
\end{proof}
\noindent Two remarks on the lemma.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item The converse shows that the Schur complement is the right object, not a convenient sufficient condition: a soft mode of $H$ is a soft mode of $A$ or of $S$.
\item The private-link Gram bound of Proposition~\ref{w:prop:gram}(iii) is a statement about $DQ\,DQ^*$, not about $A$. It provides the chart (Lemma~\ref{w:lem:chart}) but neither $a$ nor $s$. In the Gaussian test below, the exact Schur complement $7.88\beta$ is the value of $s$ for the coarse--fibre splitting.
\end{itemize}
Once uniform $a$, $s$ and $C_B$ are known, together with a weighted Schur bound on the off-diagonal blocks of $H$, the inverse is exponentially local by Combes--Thomas (Theorem~\ref{w:thm:CT}). Remark~\ref{w:rem:CTloss} records how much rate that step loses.

\paragraph{Transport along the tower.} Let $B_k:\mathcal V_k\to\mathcal V_{k+1}$ be the $C^2$ block map of one step, $W=B_k(V)$, and $U_k$ the effective action on $\mathcal V_k$. Suppose that on the region considered there are fibre coordinates $V=\Phi_k(W,\eta)$ with a fixed reference measure $d\eta$ and coarea density $J_k(W,\eta)>0$, so that $dV=J_k\,dW\,d\eta$ with no boundary or chart-transition terms; $J_k$ is the coarea factor $\det(DB_kDB_k^*)^{-1/2}$ times the chart density, both relative to the metric in which $\nabla_\eta$ below is taken. Put
\[
\Psi_k(W,\eta)=U_k(\Phi_k(W,\eta))-\log J_k(W,\eta),\qquad e^{-U_{k+1}(W)}=\int e^{-\Psi_k(W,\eta)}\,d\eta,
\]
which is the exact push-forward of the level-$k$ measure, and let $\mu_{k,W}$ be the normalized measure $e^{-\Psi_k(W,\cdot)}d\eta$. For $X\in T_W\mathcal V_{k+1}$ write $A_X=D_W\Phi_k[X]$ and $C_X=D^2_{WW}\Phi_k[X,X]$; on $SU(N)^n$ the Hessians are covariant and $C_X=\nabla d\Phi_k(X,X)$.

\begin{lemma}[Exact one-step Hessian transport]\label{w:lem:hesstransport}
Assume differentiation under the fibre integral is justified through second order. Then
\[
D^2U_{k+1}(W)[X,X]=\E_{k,W}\big[D^2U_k(\Phi_k)[A_X,A_X]\big]-\mathcal E_k(W;X)+\mathcal T_k(W;X),
\]
with the entropy term and the geometric trace term
\[
\begin{aligned}
\mathcal E_k(W;X)&=\mathrm{Var}_{k,W}\big(DU_k(\Phi_k)[A_X]-D_W\log J_k[X]\big)\ge0,\\
\mathcal T_k(W;X)&=\E_{k,W}\big[DU_k(\Phi_k)[C_X]-D^2_{WW}\log J_k[X,X]\big].
\end{aligned}
\]
If $\mu_{k,W}$ satisfies a Poincar\'e inequality with constant $\gamma_k(W)>0$ and $\E_{k,W}\big|\nabla_\eta\big(DU_k(\Phi_k)[A_X]-D_W\log J_k[X]\big)\big|^2\le M_k^2\|X\|^2$, then $\mathcal E_k(W;X)\le\gamma_k(W)^{-1}M_k^2\|X\|^2$.
\end{lemma}
\begin{proof}
By the chain rule $D_W\Psi_k[X]=DU_k[A_X]-D_W\log J_k[X]$ and $D^2_{WW}\Psi_k[X,X]=D^2U_k[A_X,A_X]+DU_k[C_X]-D^2_{WW}\log J_k[X,X]$. Insert these into Lemma~\ref{w:lem:hesscov} applied to $\Psi_k$. The last statement is the Poincar\'e inequality for $f=DU_k[A_X]-D_W\log J_k[X]$, whose gradient includes the mixed derivative of the Jacobian.
\end{proof}
\noindent The trace term is signed, and both of its parts can have either sign; absolute values enter only in lower bounds. The entropy term is the fibre-fluctuation term of Proposition~\ref{w:prop:onestep}; it is counted once.

\begin{proposition}[One-step coercivity transport]\label{w:prop:transport}
In the setting of Lemma~\textup{\ref{w:lem:hesstransport}}, let $\mathcal S_k\subset\mathcal V_k$ be a small-field region and assume:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $D^2U_k(V)[Y,Y]\ge h_k\|Y\|^2$ for $V\in\mathcal S_k$, with $h_k\ge0$, and $|D^2U_k(V)[Y,Y]|\le H_k\|Y\|^2$ for all $V$;
\item $\lambda_k^2\|X\|^2\le\|A_X\|^2\le\Lambda_k^2\|X\|^2$ on the fibre over $W$;
\item $\mu_{k,W}\big(\Phi_k(W,\cdot)\notin\mathcal S_k\big)\le\delta_{\mathrm{LF}}$;
\item $\mathcal E_k(W;X)\le M_k^2\gamma_k^{-1}\|X\|^2$ and $|\mathcal T_k(W;X)|\le\delta_k^{\mathrm{trace}}\|X\|^2$.
\end{enumerate}
Then
\[
D^2U_{k+1}(W)[X,X]\ \ge\ \Big(\lambda_k^2h_k(1-\delta_{\mathrm{LF}})-\Lambda_k^2H_k\,\delta_{\mathrm{LF}}-\frac{M_k^2}{\gamma_k}-\delta_k^{\mathrm{trace}}\Big)\|X\|^2,
\]
and, if \textup{(b)} and \textup{(d)} hold for every $W$, $|D^2U_{k+1}(W)[X,X]|\le\big(\Lambda_k^2H_k+M_k^2\gamma_k^{-1}+\delta_k^{\mathrm{trace}}\big)\|X\|^2$ for every $W$.
\end{proposition}
\begin{proof}
Split $\E_{k,W}[D^2U_k[A_X,A_X]]$ over $\{\Phi_k\in\mathcal S_k\}$ and its complement. On the first set the integrand is at least $h_k\|A_X\|^2\ge h_k\lambda_k^2\|X\|^2$, using $h_k\ge0$; the set has measure at least $1-\delta_{\mathrm{LF}}$. On the complement the integrand is at least $-H_k\Lambda_k^2\|X\|^2$, on a set of measure at most $\delta_{\mathrm{LF}}$. Insert into Lemma~\ref{w:lem:hesstransport} with \textup{(d)}. For the upper bound use $|\E[D^2U_k[A_X,A_X]]|\le H_k\Lambda_k^2\|X\|^2$, $0\le\mathcal E_k\le M_k^2\gamma_k^{-1}\|X\|^2$ and $|\mathcal T_k|\le\delta_k^{\mathrm{trace}}\|X\|^2$.
\end{proof}
\noindent The lower bound holds at those $W$ for which \textup{(c)} holds, typically the small-field region at level $k+1$. A bound on $\mathcal S_k$ alone cannot replace \textup{(a)}--\textup{(c)}: $\mu_{k,W}$ has positive density on the whole fibre, and as $W$ varies the fibres cover $\mathcal V_k$, where $D^2U_k$ is negative somewhere (Lemma~\ref{w:lem:hessneg}). The step from $h_k$ to $\lambda_k^2h_k$ uses $h_k\ge0$.

\begin{lemma}[Hessian of the log coarea density of the $19$-path map]\label{w:lem:jacobian}
Give $SU(N)^{19}$ the product of the bi-invariant metrics $\langle X,Y\rangle=-\Tr XY$, let $Q(g)=\Pi(A(g))$ with $A(g)=\frac1{19}\sum_{\alpha=1}^{19}g_\alpha$, and let $j=\det(DQ\,DQ^*)^{-1/2}$ be the inverse coarea Jacobian, on the set where $s_{\min}(A)\ge\frac34$. Put $d=N^2-1$, $a_1=\frac4{3\sqrt{19}}$ and $\sigma^{-2}=19$ (Proposition~\ref{w:prop:gram}), and
\[
\begin{gathered}
c_0=\tfrac43,\quad c_1=\tfrac{32}{27},\quad c_2=\tfrac{256}{81},\quad c_3=\tfrac{10240}{729};\\ w_1=c_0+2c_1,\quad w_2=6c_1+4c_2,\quad w_3=6c_1+24c_2+8c_3;\\
t_1=\sqrt N\,w_1,\quad t_2=w_1^2+\sqrt N\,w_2,\quad t_3=2w_1^3+3w_1w_2+\sqrt N\,w_3;\\
p_1=\tfrac{t_1}N,\quad p_2=\tfrac{t_2}N+\tfrac{t_1^2}{N^2},\quad p_3=\tfrac{t_3}N+\tfrac{3t_1t_2}{N^2}+\tfrac{t_1^3}{N^3};
\end{gathered}
\]
\[
P_1=w_1+\sqrt N p_1,\quad P_2=w_2+2w_1p_1+\sqrt Np_2,\quad P_3=w_3+3w_2p_1+3w_1p_2+\sqrt Np_3 .
\]
With $D_r=P_r\,19^{-r/2}$, $a_2=D_2+D_1$ and $a_3=D_3+3D_2+D_1+(D_2+D_1)D_1$,
\[
\|\nabla\log j\|\le d\,a_1a_2\sigma^{-2},\qquad
\|\nabla^2\log j\|\le d\Big(\frac{2a_1^2a_2^2}{\sigma^4}+\frac{a_1a_3+a_2^2}{\sigma^2}\Big).
\]
Numerically, $\|\nabla^2\log j\|\le9.5\times10^3$ for $N=2$ and $\le2.23\times10^4$ for $N=3$. The bounds do not depend on the block length, on $a$ or on $k$.
\end{lemma}
\begin{proof}
\emph{The polar map.} On the set considered $S=A^*A$ has spectrum in $[\frac9{16},1]$, since $s_{\min}(A)\ge\frac34$ and $\|A\|\le1$ for an average of unitaries. From $S^{-1/2}=\frac2\pi\int_0^\infty(t^2+S)^{-1}dt$ and $\|(t^2+S)^{-1}\|\le(t^2+\frac9{16})^{-1}$, the $r$-th derivative of $S\mapsto S^{-1/2}$ is bounded, as a multilinear map in Frobenius norm, by the scalar derivative at $\frac9{16}$; these are $c_1,c_2,c_3$, and $c_0=\|S^{-1/2}\|$. With $\|DS\|\le2$, $\|D^2S\|\le2$, $D^3S=0$, Fa\`a di Bruno's formula bounds the derivatives of $(A^*A)^{-1/2}$ by $2c_1$, $4c_2+2c_1$, $8c_3+12c_2$, and those of $W=A(A^*A)^{-1/2}$ by $w_1,w_2,w_3$. For $\theta=\arg\det W$, $D\theta=\Im\Tr(W^{-1}DW)$, and $|\Tr(W^{-1}X)|\le\sqrt N\|X\|$, $|\Tr(W^{-1}XW^{-1}Y)|\le\|X\|\|Y\|$, $|\Tr(W^{-1}XW^{-1}YW^{-1}Z)|\le\|X\|\|Y\|\|Z\|$ give $t_1,t_2,t_3$. Then $\phi=e^{-i\theta/N}$ has derivatives bounded by $p_1,p_2,p_3$, and $\Pi=W\phi$ with $\|W\|=\sqrt N$ gives $P_1,P_2,P_3$.

\emph{The composite.} $A$ is linear with $\|DA\|\le19^{-1/2}$ by the Cauchy--Schwarz inequality, so the ambient derivatives of $Q$ are at most $D_r$. The second fundamental form of $U(N)\subset M_N$ is $\mathrm{II}(g\xi,g\eta)=\frac12g(\xi\eta+\eta\xi)$, of norm at most $1$, and a direct computation with left-invariant fields gives $\nabla^\perp\mathrm{II}=0$; $SU(N)$ is totally geodesic in $U(N)$, so the same holds for $SU(N)$ and for products. For a map between submanifolds of Euclidean spaces, $\nabla dQ=P^{T}\big[D^2\tilde Q+D\tilde Q\circ\mathrm{II}_M\big]$, and differentiating once more, with $\nabla^\perp\mathrm{II}=0$ and the shape operators bounded by $\|\mathrm{II}\|$, gives $\|\nabla dQ\|\le a_2$ and $\|\nabla^2dQ\|\le a_3$. The first-derivative bound $\|dQ\|\le a_1$ and $\sigma$ are those of Proposition~\ref{w:prop:gram}.

\emph{The density.} With $G=DQ\,DQ^*$, $\|G^{-1}\|\le\sigma^{-2}$, $\|\nabla G\|\le2a_1a_2$ and $\|\nabla^2G\|\le2a_1a_3+2a_2^2$. Differentiating $\log j=-\frac12\log\det G$,
\[
D^2\log j[v,w]=\tfrac12\Tr\big(G^{-1}\nabla G[w]\,G^{-1}\nabla G[v]\big)-\tfrac12\Tr\big(G^{-1}\nabla^2G[v,w]\big),
\]
and $|\Tr T|\le d\|T\|$ gives both bounds. None of the constants involves the block length, $a$ or $k$.
\end{proof}
\begin{remark}[Scope of Lemma~\ref{w:lem:jacobian}]\label{w:rem:jacobian}
\textup{(i)} The bound is intrinsic: it is computed in the metric on the $19$ path holonomies. The fine variables are links, and each path holonomy is a product of about $L$ links; the private-link Gram bound $\frac{L-2}{19}\le G_Q\le\frac{16(L-2)}{171}$ shows that the link-to-path map carries the block length. The lemma is uniform along the tower when each step uses the stencil with a fixed block factor, so that this map is the same at every step. If the coarse map is applied once with $L=\ell/a$, the link-coordinate density depends on $L$ unless the metric is rescaled by $L-2$, which is the normalization question of Remark~\ref{w:rem:gcc}(ii).
\textup{(ii)} Lemma~\ref{w:lem:hesstransport} uses the derivative of $\log J_k$ in the retained variables at fixed fibre coordinate. By the chain rule through the chart, $D^2_{WW}\log J_k[X,X]=\nabla^2\log j[A_X,A_X]+D\log j[C_X]$ plus derivatives of the chart density, so the lemma bounds the Jacobian part of $\delta_k^{\mathrm{trace}}$ by $\|\nabla^2\log j\|\Lambda_k^2+\|\nabla\log j\|\,\|C\|$. The lift bound $\Lambda_k$, the chart acceleration $\|C\|$ and the chart density depend on the chart. For the equivariant chart of Lemma~\ref{w:lem:chart} they are $\Lambda_k^2=19$, $C=0$ and no extra density.
\textup{(iii)} The constants are crude. For $N=2$ the map is $Q=A/|A|$ on unit quaternions, and with $P=I-QQ^{\mathsf T}$, $G=\frac1{19}\sum_\alpha g_\alpha g_\alpha^{\mathsf T}$ one has the closed form $\log j=-3\log|A|+\frac12\log\det_{Q^\perp}(I-G)+\mathrm{const}$. On the good set $(I-G)|_{Q^\perp}\succeq\frac9{16}$, since $\frac1{19}\sum(g_\alpha\cdot Q)^2\ge|A|^2$. Numerically (checked against a brute-force Jacobian), $\|\nabla^2\log j\|$ is $0.054$ at $g_\alpha\equiv V$. It is at most $0.10$ for path spreads $\tau\le0.5$, and at most $0.127$ over $2\times10^4$ random good configurations at the boundary $|A|\approx\frac34$ followed by local ascent. That is about $7\times10^4$ times below the bound $9.5\times10^3$ of the lemma; the scale is $O(1/19)$ because each path enters the averages with weight $\frac1{19}$. This is a numerical value, not a certified bound, and $N=3$ was not computed. Separately, Finite differences at $300$ random good points give derivatives of $\Pi$ about $7$, $90$ and $700$ times smaller than $P_1,P_2,P_3$.
\end{remark}

\begin{lemma}[Second fundamental form of the $19$-path fibre]\label{w:lem:fibreII}
With the metric of Lemma~\textup{\ref{w:lem:jacobian}} and $G_b=dQ_b\,dQ_b^*$, let $\mathcal F_b(v)=Q_b^{-1}(v)$ be a regular fibre in the good set. For $X,Y\in T_u\mathcal F_b(v)$,
\[
\mathrm{II}_u(X,Y)=-\,dQ_b(u)^*G_b(u)^{-1}(\nabla dQ_b)_u(X,Y).
\]
If $G_b\succeq\sigma^2I$ and $\|\nabla dQ_b\|\le a_2$, then $\|\mathrm{II}\|\le\sigma^{-1}a_2$. With Proposition~\ref{w:prop:gram}, $\sigma=19^{-1/2}$ and $\|\mathrm{II}\|\le\sqrt{19}\,a_2$, with $a_2$ as in Lemma~\ref{w:lem:jacobian}.
\end{lemma}
\begin{proof}
On the good set $Q_b$ is a submersion, so $T_u\mathcal F_b(v)=\ker dQ_b(u)$ and the normal space is $\operatorname{im}dQ_b(u)^*$, with orthogonal projection $P_N=dQ_b^*G_b^{-1}dQ_b$. For a vector field $Y$ tangent to the fibre, differentiating $dQ_b(Y)=0$ in a tangent direction $X$ gives $(\nabla dQ_b)(X,Y)+dQ_b(\nabla_XY)=0$. Hence $\mathrm{II}(X,Y)=P_N(\nabla_XY)=-dQ_b^*G_b^{-1}(\nabla dQ_b)(X,Y)$. Finally $\|dQ_b^*G_b^{-1}\|=1/s_{\min}(dQ_b)\le\sigma^{-1}$.
\end{proof}

\begin{remark}[Fibre curvature, boundary, and the remaining coercivity input]\label{w:rem:fibreII}
\textup{(i)} \emph{Normalization.} With $\langle X,Y\rangle=-\Tr XY$, $\mathrm{Ric}_{SU(N)}=\frac N2g$ (Lemma~\ref{w:lem:ricci}). Constants computed in the Fubini--Study normalization with holomorphic sectional curvature $4$ are not interchangeable with these.
\textup{(ii)} \emph{The Gauss bound.} For a unit tangent vector $X$, with $d_{\mathcal F}=18(N^2-1)$ and $H=\sum_i\mathrm{II}(e_i,e_i)$,
\[
\mathrm{Ric}_{\mathcal F_b}(X,X)=\mathrm{Ric}_M(X,X)-\sum_i\|\mathrm{II}(X,e_i)\|^2+\langle\mathrm{II}(X,X),H\rangle\ \ge\ \frac N2-2d_{\mathcal F}\|\mathrm{II}\|^2 .
\]
For $SU(2)$, $d_{\mathcal F}=54$ and Lemma~\ref{w:lem:fibreII} give $\mathrm{Ric}_{\mathcal F_b}\succeq(1-2052\,a_2^2)\,g_{\mathcal F_b}$, which with $a_2\le5.82$ is about $-6.9\times10^4$. Even a sharp $\|\mathrm{II}\|$ of order $0.4$ would leave $2d_{\mathcal F}\|\mathrm{II}\|^2\approx17$ against $\frac N2=1$. So a positive Bakry--\'Emery bound $\mathrm{Ric}(g_{\mathrm{ref}})+\nabla^2_{\mathcal F_b}S_k\succeq\gamma I$ cannot come from the ambient curvature and this estimate alone; it needs a sufficiently positive potential Hessian, a sharper intrinsic estimate showing the fibre nearly totally geodesic, or an independent functional inequality.
\textup{(iii)} \emph{Boundary.} $Q_b$ is regular only where $s_{\min}(A)$ is bounded below, so $\mathcal F_b(v)\cap\{\text{good}\}$ is in general an open piece of a level set, with boundary at the cutoff. Compactness of the ambient group gives neither compactness of this piece nor a uniform Poincar\'e inequality on it. That requires a Neumann argument with control of the boundary geometry, or a decomposition that controls the bad branch.
\textup{(iv)} \emph{The generator.} \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} is stated for the heat-bath Dirichlet form. Its constant belongs to that generator and measure; an invariant measure does not determine the generator, and a Bakry--\'Emery estimate for a different diffusion does not give it.
\textup{(v)} \emph{Two scales.} $\mathrm{Var}_\mu F=\E_\mu[\mathrm{Var}_\mu(F\mid V)]+\mathrm{Var}_\mu(\E_\mu[F\mid V])$ exactly. The first term is the fibre contribution; the second is the block contribution and needs a separate infrared estimate. A fibre Poincar\'e inequality alone does not control the full variance.
\textup{(vi)} \emph{Transport.} A curvature margin must be propagated by Proposition~\ref{w:prop:transport}, with the lift factor $\lambda_k^2$, nonnegativity at each step and the large-field split. The depth is independent of $a$ only when the tower starts at $a_*$, and the initial margin there is a separate ultraviolet input.
\end{remark}

\begin{lemma}[Curvature of the horizontal distribution]\label{w:lem:horcurv}
In the setting of Lemma~\textup{\ref{w:lem:fibreII}}, let $P_H=dQ_b^*G_b^{-1}dQ_b$ be the orthogonal projection onto the horizontal space $\mathcal H=(\ker dQ_b)^\perp$, $P_V=I-P_H$, and $\Omega(X,Y)=-P_V[X,Y]$ for horizontal $X,Y$. Then
\[
\|\nabla P_H\|\le2a_1a_2\sigma^{-2}+2a_1^3a_2\sigma^{-4},\qquad\|\Omega\|\le2\|\nabla P_H\|,
\]
so $\|\Omega\|\le4a_1a_2\sigma^{-2}+4a_1^3a_2\sigma^{-4}$, about $3.8\times10^2$ for $SU(2)$ with the constants of Lemma~\textup{\ref{w:lem:jacobian}}.
\end{lemma}
\begin{proof}
$\nabla P_H=(\nabla dQ_b)^*G_b^{-1}dQ_b-dQ_b^*G_b^{-1}(\nabla G_b)G_b^{-1}dQ_b+dQ_b^*G_b^{-1}\nabla dQ_b$, with $\|G_b^{-1}\|\le\sigma^{-2}$, $\|dQ_b\|\le a_1$, $\|\nabla dQ_b\|\le a_2$ and $\|\nabla G_b\|\le2a_1a_2$; this gives the first bound. For horizontal fields $P_VY=0$, so $P_V\nabla_XY=-(\nabla_XP_V)Y=(\nabla_XP_H)Y$, and $\Omega(X,Y)=-P_V(\nabla_XY-\nabla_YX)$ has norm at most $2\|\nabla P_H\|$.
\end{proof}
\noindent With Proposition~\ref{w:prop:gram} and Lemmas~\ref{w:lem:jacobian}--\ref{w:lem:fibreII}, this bounds $\|DQ_b\|$, the fibre second fundamental form and the horizontal curvature per step. The bounds are uniform in $a$ and $k$ when every step uses the stencil with a fixed block factor; for the iterated map the norms multiply over steps, and uniformity in $k$ needs the normalization of Remark~\ref{w:rem:gcc}(ii). They hold on the good set, which the conditional laws charge with high but not full probability; the bad branch is carried by Proposition~\ref{w:prop:dichotomy}.

\begin{remark}[Projectable deformations and the horizontal lift]\label{w:rem:projectable}
Let $\mathcal M$ be the good set, $\mathcal B$ its image, and assume $Q:\mathcal M\to\mathcal B$ is a surjective submersion. A vector field $X$ on $\mathcal M$ is projectable if $dQ\circ X=\bar X\circ Q$ for some vector field $\bar X$ on $\mathcal B$. For $f\in C^\infty(\mathcal B)$, $X(f\circ Q)=(\bar Xf)\circ Q$, so $[X,Y](f\circ Q)=([\bar X,\bar Y]f)\circ Q$: projectable fields form a Lie subalgebra $\mathfrak X_Q(\mathcal M)$, $Q_*[X,Y]=[Q_*X,Q_*Y]$, and the vertical fields $\{dQ(X)=0\}$ form an ideal. Since $Q$ is a surjective submersion every field on $\mathcal B$ lifts, and
\[
0\longrightarrow\mathfrak X_{\mathrm{vert}}(\mathcal M)\longrightarrow\mathfrak X_Q(\mathcal M)\xrightarrow{\ Q_*\ }\mathfrak X(\mathcal B)\longrightarrow0
\]
is exact, so the effective deformation algebra $\mathfrak X_Q/\mathfrak X_{\mathrm{vert}}$ is $\mathfrak X(\mathcal B)$. The horizontal lift $\bar X\mapsto\bar X^H$ of Lemma~\ref{w:lem:horcurv} is a linear splitting of this sequence, but not a homomorphism of Lie algebras:
\[
[\bar X^H,\bar Y^H]=[\bar X,\bar Y]^H-\Omega(\bar X^H,\bar Y^H),
\]
because the horizontal part of $[\bar X^H,\bar Y^H]$ is the horizontal vector projecting to $[\bar X,\bar Y]$, and its vertical part is $-\Omega$. The curvature therefore measures how far retained deformations fail to lift as a subalgebra, and Lemma~\ref{w:lem:horcurv} bounds that failure per step.

The same naturality holds for measures. Let $\nu=e^{-\Psi}d\mathrm{vol}_{\mathcal M}$ with $Q_*\nu=e^{-U}d\mathrm{vol}_{\mathcal B}$, and let $X$ be projectable with a flow preserving $\mathcal M$. Then $Q\circ\phi^X_t=\phi^{\bar X}_t\circ Q$ gives $Q_*(\mathcal L_X\nu)=\mathcal L_{\bar X}(Q_*\nu)$. Since $\mathcal L_X\nu=-\sigma_X\nu$ with $\sigma_X=X\Psi-\operatorname{div}_{\mathcal M}X$, disintegration gives the conditional Ward identity
\[
\bar XU-\operatorname{div}_{\mathcal B}\bar X=\E_\nu\big[X\Psi-\operatorname{div}_{\mathcal M}X\ \big|\ Q\big].
\]
For $X=\bar X^H$ this is the first-derivative formula for the effective action. Differentiating once more along a second projectable field produces the conditional covariance of Lemma~\ref{w:lem:hesscov}. That covariance is the term a curvature bound must control, and the identity does not bound it.
\end{remark}

\begin{lemma}[The equivariant chart]\label{w:lem:chart}
In the setting of Lemma~\textup{\ref{w:lem:jacobian}}:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $Q(xg)=x\,Q(g)$ and $s_{\min}(A(xg))=s_{\min}(A(g))$ for $x\in SU(N)$, where $xg=(xg_\alpha)_\alpha$; the good set is invariant under this action.
\item Fix $v$ and put $\Phi(w,\eta)=(wv^{-1})\,\eta$ for $w\in SU(N)$ and $\eta\in\mathcal F_b(v)$ in the good set. Then $\Phi$ is a diffeomorphism of $SU(N)\times(\mathcal F_b(v)\cap\text{good})$ onto the good set, with $Q(\Phi(w,\eta))=w$, and $\Phi(w,\cdot)$ is an isometry of $\mathcal F_b(v)$ onto $\mathcal F_b(w)$ for the induced metrics.
\item For $X=\xi w\in T_wSU(N)$, $A_X=D_w\Phi[X]=(\xi u_\alpha)_\alpha$ at $u=\Phi(w,\eta)$, so $\|A_X\|^2=19\|X\|^2$: $\lambda_k^2=\Lambda_k^2=19$ exactly. The chart acceleration vanishes, $C_X=\nabla_w d\Phi(X,X)=0$.
\item In this chart the coarea density is $J(w,\eta)=j(\Phi(w,\eta))$, with no further chart factor, and
\[
\begin{gathered}
D^2_{ww}\log J[X,X]=\nabla^2\log j[A_X,A_X],\\
|D^2_{ww}\log J[X,X]|\le19\,\|\nabla^2\log j\|\,\|X\|^2,\qquad |D_w\log J[X]|\le\sqrt{19}\,\|\nabla\log j\|\,\|X\|.
\end{gathered}
\]
\end{enumerate}
Consequently, in Lemma~\textup{\ref{w:lem:hesstransport}} the chart-acceleration term $DU_k[C_X]$ vanishes, and the geometric trace term is bounded by $|\mathcal T_k(W;X)|\le19\|\nabla^2\log j\|\,\|X\|^2$; with Lemma~\textup{\ref{w:lem:jacobian}} this is at most $1.8\times10^5\|X\|^2$ for $N=2$ and $4.3\times10^5\|X\|^2$ for $N=3$, uniformly in $a$ and $k$.
\end{lemma}
\begin{proof}
(a) $A(xg)=xA(g)$. For unitary $x$, $(xA)^*(xA)=A^*A$, so $W(xA)=xW(A)$ and the singular values are unchanged; $\det(xW)=\det W$ since $\det x=1$, so $\Pi(xA)=x\Pi(A)$.
(b) By (a), $Q(\Phi(w,\eta))=wv^{-1}v=w$ and $\Phi$ preserves the good set; its inverse is $u\mapsto(Q(u),\,vQ(u)^{-1}u)$. Left translation by $wv^{-1}$ is an isometry of the product bi-invariant metric and maps $\mathcal F_b(v)$ onto $\mathcal F_b(w)$.
(c) Along $w(t)=e^{t\xi}w$, $\Phi(w(t),\eta)=(e^{t\xi}u_\alpha)_\alpha$. Each $t\mapsto e^{t\xi}u_\alpha$ is a geodesic of the bi-invariant metric, so the image curve is a geodesic of the product, with velocity $(\xi u_\alpha)_\alpha$ of squared norm $19|\xi|^2$. Hence $\nabla d\Phi(X,X)=0$ for every $X$, and by symmetry of the Hessian $\nabla_wd\Phi=0$.
(d) By the coarea formula, $\int f\,dV=\int dw\int_{\mathcal F_b(w)}f\,j\,d\mathrm{vol}_{\mathcal F_b(w)}$, and by (b) $\Phi(w,\cdot)$ carries $d\mathrm{vol}_{\mathcal F_b(v)}$ to $d\mathrm{vol}_{\mathcal F_b(w)}$; so $J=j\circ\Phi$. The chain rule with (c) gives the formulas, and $\|A_X\|=\sqrt{19}\|X\|$ the bounds. In Lemma~\ref{w:lem:hesstransport}, $\mathcal T_k=\E[DU_k[C_X]-D^2_{WW}\log J_k[X,X]]$, and the first term vanishes.
\end{proof}
\noindent The lemma is stated for one coarse bond in path-holonomy coordinates, where the left action is free and the trivialization is global, so there are no chart-transition terms. When several coarse bonds share links, or in link coordinates, the paths of different bonds are not acted on independently, and the passage carries the fixed geometry of the stencil at a fixed block factor (Remark~\ref{w:rem:jacobian}(i)). The constants are as crude as those of Lemma~\ref{w:lem:jacobian}. The left equivariance and the invariance of $s_{\min}$ were also checked numerically to machine precision.

\begin{remark}[Fibre-level coercivity does not see the twist]\label{w:rem:blind}
Conditions on the conditional fibre measures, the coarse map and the block potential, such as a fibre Bakry--\'Emery bound, the mixed-derivative bound of Proposition~\ref{w:prop:onestep}, retained coercivity of $U$, or transport bounds along the tower, are statements about the fibre laws, the coarse map and the block law. In the flat $\Z_N$ model of Theorem~\ref{thm:nogo} these are the same as for the Wilson theory, while every flux energy satisfies $E_e=E_0$. Hence, by Theorem~\ref{thm:nocollapse}, no such condition, with any constants, implies a bound $E_e-E_0\ge c_{\mathrm{tw}}L_3$ for $e\ne0$. An estimate that detects the center flux must involve the twisted measure relative to the untwisted one, as \textup{(TW$_q$)} of Theorem~\ref{thm:bridge} does, or the twist covariance of the ultraviolet representation, as \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} does; in the latter the flat field is excluded by condition (A4) of Definition~\ref{def:admissible}. The same applies to any monotone functional built from the fibre and block geometry alone.
\end{remark}

\begin{remark}[Local GCC, its limits, and transport along the tower]\label{w:rem:gcc}
\textup{(i)} \emph{Convexity must be local.} The retained configuration space is compact and $U$ is smooth, gauge invariant and non-constant. At a maximum $V_{\max}$ of $U$, $D^2U(V_{\max})[X,X]\le0$ for every $X$ (Lemma~\ref{w:lem:hessneg}). So no bound of Proposition~\ref{w:prop:onestep} type holds on the whole space, and likewise no global bound $\nabla^2_{\mathcal H_V}S^{(k)}_{\mathrm{YM}}\succeq c_N\beta_kI$. This is consistent with a positive averaged Hessian: at $V_{\max}$ the covariance term dominates. The complement of $\mathcal S_{a,k,r_*}$ must be treated separately, by a large-field suppression estimate $\sup\mu(\mathcal B)\le\delta_{\mathrm{LF}}<1$, with $\mathcal B$ the large-field set, or by the bad-branch polymer bound of Proposition~\ref{w:prop:dichotomy}.

\textup{(ii)} \emph{The tower criterion.} Proposition~\ref{w:prop:transport} gives a pair of recursions for the small-field lower bound and the global upper bound,
\[
h_{k+1}=\lambda_k^2h_k(1-\delta_{\mathrm{LF}})-\Lambda_k^2H_k\,\delta_{\mathrm{LF}}-\frac{M_k^2}{\gamma_k}-\delta_k^{\mathrm{trace}},\qquad H_{k+1}=\Lambda_k^2H_k+\frac{M_k^2}{\gamma_k}+\delta_k^{\mathrm{trace}},
\]
valid as long as every $h_j\ge0$. The criterion is that the hypotheses of the proposition hold at every step, $h_j\ge0$ for $k_0\le j\le k_c$, and $\inf_{a>0}h_{k_c}\ge\varepsilon_*>0$. Without the large-field terms and with $\lambda_k=1$ it reads $\inf_{a>0}\big[h_{k_0}-\sum_{k=k_0}^{k_c-1}(M_k^2\gamma_k^{-1}+\delta_k^{\mathrm{trace}})\big]>0$, a summability condition on the accumulated losses, stronger than a uniform bound per step. The fibre-fluctuation loss appears once, as $M_k^2/\gamma_k$; there is no separate entropy correction, since the change of fibre volume is already inside $\Psi_k$ through $-\log J_k$. Two conventions must be fixed before the criterion has content. If $k_0$ is the ultraviolet end of the window, at $a_*$, the number of steps is fixed; if $k_0$ is the lattice level, it grows like $\log(a_*/a)$ and the criterion asks for losses summable over the whole ultraviolet segment, against $h_{k_0}$ of order $\beta(a)$. And the metric on each level must be normalized: for the $19$-path right inverse $|R(Y)|^2=19|Y|^2$, so in the unnormalized metric $\lambda_k^2$ is of order $19$ and the losses scale with it, while $\lambda_k=1$ presupposes a rescaling that makes the lift isometric. The inputs $\delta_{\mathrm{LF}}$, $\gamma_k$, $M_k$ and $\delta_k^{\mathrm{trace}}$ are not proved here, so the criterion is not a theorem. The Jacobian part of $\delta_k^{\mathrm{trace}}$ is a function of the stencil and the chart; its intrinsic part is bounded per step, uniformly in $a$ and $k$, by Lemma~\ref{w:lem:jacobian}. All losses must be bounded below as quadratic forms: in dimension $18(N^2-1)$ a bound on a trace or on a relative entropy does not bound the smallest eigenvalue, which is why Lemma~\ref{w:lem:jacobian} is stated in operator norm.

\textup{(iii)} \emph{Coarse observables and the trace loss.} With $F_{k+1}:=\E_{\pi_k}[F_k\mid V',\xi']$ for the exact blocking conditional $\pi_k$, the tower property gives $\E_{\pi_k}[F_{k+1}-F_k]=0$, so expectations are carried exactly from level to level, as in Theorem~\ref{thm:exact}. What blocking discards is the centred fluctuation $G_k=F_k-F_{k+1}$, and $\|G_k\|_{L^2(\pi_k)}\le\sqrt{P_k}$ for $\mathcal Q_k(F,F)\le1$, where $P_k$ is the Poincar\'e constant of $\pi_k$. A trace loss that controls Dirichlet forms should be measured by this fluctuation, so its uniformity rests on $\sup_{a,k,V'}P_k<\infty$.

\textup{(iv)} \emph{A uniform fibre constant is a mixing statement.} The conditional fibre law is not a product over blocks: plaquettes crossing block boundaries couple the fibre variables, so $\mu_V$ is a lattice system whose size grows with the volume. A bound $\inf_L\gamma_{a,k,V,L}>0$, or $\sup P_k<\infty$, is a spectral-gap statement uniform in the volume, requiring control of correlations across blocks, boundary interactions, gauge modes and possible metastable components. With massive fluctuation fields at weak coupling it is plausible; in the crossover window it is an open input of the same type as \textup{(IR)}.

\textup{(v)} \emph{Supporting geometry.} The fibre constant can come from a Bakry--\'Emery bound $\mathrm{Ric}_{\mathcal F}+\nabla^2_{\mathcal F}\Psi\succeq\gamma_*I$, with $\mathrm{Ric}_{\mathcal F}(X,X)=\mathrm{Ric}_{\mathrm{amb}}(X,X)-\sum_i\|\mathrm{II}(X,e_i)\|^2+\langle H,\mathrm{II}(X,X)\rangle$ by the Gauss equation; by Lemma~\ref{w:lem:hessneg} such a bound is perturbative, with $\nabla^2\Psi$ necessarily negative somewhere on a compact fibre. On the good branch the coarse map is non-degenerate, $\frac1{19}I\preceq D_bD_b^*\preceq\frac{16}{171}I$ (Proposition~\ref{w:prop:gram}). Nothing in (ii)--(v) is used by a theorem of the paper, and by Theorem~\ref{thm:nocollapse} convexity at the coarse or fibre level does not by itself give ${\rhoT}>0$.

\textup{(vi)} \emph{Where the margin is decided.} Two facts locate the content of the criterion in (ii).
\begin{itemize}[itemsep=0pt]
\item \emph{The Gaussian case is exact.} If $\Psi$ is quadratic and the fibre law is Gaussian, the Hessian--covariance identity of Lemma~\ref{w:lem:hesscov} gives $D^2U=\E D^2_{VV}\Psi-\langle\nabla_\xi D_V\Psi,(\nabla^2_\xi\Psi)^{-1}\nabla_\xi D_V\Psi\rangle$, which is the Schur complement of a positive form and hence positive on transverse directions. The Brascamp--Lieb form of (b), with the operator $(\nabla^2_\xi\Psi)^{-1}$ in place of $\gamma_*^{-1}I$, loses nothing there. The scalar form $M_*^2/\gamma_*$ is exact only when $\nabla_\xi D_V\Psi$ lies in the lowest fibre eigenspace. So in the small-field regime the margin is positive for structural reasons. Its sign at the crossover is a statement about the non-Gaussian part of $\Psi_{k_c}$, where no small parameter is available.
\item \emph{Scale of the losses.} With the equivariant chart, the Jacobian part of $\delta_k^{\mathrm{trace}}$ is at most $19\|\nabla^2\log j\|$. With the proved constant this is $1.8\times10^5$ for $N=2$ (Lemma~\ref{w:lem:chart}), which would confine the criterion to $\beta_k$ of that order. The sharp numerical value of Remark~\ref{w:rem:jacobian}(iii) replaces it by $19\times0.127\approx2.4$ on the whole good set, and by about $1$--$2$ for moderate path spreads. That is of the same order as the retained Hessian $O(\beta_k)$ at the crossover. So the geometry of the $19$-path map does not exclude the Schur route at $\beta_k=O(1)$. The margin is decided by the non-Gaussian quantities $h_{k_c}$ and $M_{k_c}^2/\gamma_{k_c}$. Making the numerical constant rigorous, which is a finite-dimensional computation with an explicit closed form, and treating $N=3$, are what remains on the geometric side.
\item \emph{A Gaussian test.} The quadratic Wilson action, one colour component, block factor $L=3$, a periodic coarse lattice $2^4$, and the linearized $19$-path map give the following. The directions are the $45$ coarse directions transverse to coarse gauge orbits and to the flat modes; all values are in units of $\beta$. With the chart lift of Lemma~\ref{w:lem:chart}, $\lambda_{\min}(\E D^2_{VV}\Psi)=44$. The exact Schur complement has $\lambda_{\min}=7.88$ on the coarse torus $2^4$; this value tends to $0$ as the torus grows (Proposition~\ref{cq:prop:soft}). It dominates $0.74$ times the coarse Wilson form. (Earlier versions gave the factor $1.26$, from a comparison of sorted eigenvalues. For a proved bound with factor $\frac12$ in every volume see Lemma~\ref{rc2:lem:curl}.) The scalar bound $h-M^2/\gamma$, with $\gamma=1$ the smallest positive fibre eigenvalue, gives $-696$: the fluctuation term is estimated at norm $800$ instead of its true $92$. So the scalar form of Proposition~\ref{w:prop:onestep} fails by an order of magnitude even where the true margin is positive, and the operator form is needed. The \emph{background-field lift} $u_h=u-(PKP)^+PKu$, the chart lift corrected by the Gaussian conditional mean, has $\nabla_\xi D_V\Psi=0$ identically at Gaussian order, and its $h$ equals the exact margin. In that lift $M$ measures only non-Gaussian effects, which makes it the natural lift for the crossover. Its chart acceleration is not zero in general, so the constants of Remark~\ref{w:rem:jacobian}(iii) must be recomputed for it.
\item \emph{Gauge and flat directions.} Coarse gauge transformations act along geodesics and leave $U$ invariant, so $D^2U[X,X]=0$ exactly in those directions, and likewise along flat (toron) directions. A positive margin $h_*-M_*^2/\gamma_*$ can therefore hold only for $X$ transverse to them, and the criterion of (ii) has to be stated on that subspace.
\end{itemize}
\end{remark}

\subsubsection{Boxes with small-field boundary data}
For a bond $b=(x,x+L\hat\mu)$, let $Q_b=x+[-2,L+2]\hat\mu\times[-3,3]^3_\perp$ be the closed box around its tube. The \emph{interior links} $I_b$ of $Q_b$ are its links not contained in $\partial Q_b$, and $P_b$ is the set of plaquettes containing a link of $I_b$. Then $T_b\subset P_b$, and every plaquette of $P_b$ lies in $Q_b$, with its links in $I_b$ or in $\partial Q_b$.

\begin{lemma}[Low-curvature extension in a box]\label{w:lem:extension}
Let $Q$ be a lattice box, and let the links of $\partial Q$ satisfy $|U_p-\mathbf 1|\le\theta$ for every plaquette $p\subset\partial Q$. Then there is a configuration of the interior links with $|U_p-\mathbf 1|\le4A_Q\theta$ for every plaquette of $Q$. Here $A_Q\ge1$ depends only on $Q$, i.e.\ its shape and its size in lattice units, and not on the configuration.
\end{lemma}
\begin{proof}
$\partial Q$ is a cubulated $3$-sphere, so its $2$-skeleton is simply connected. Fix a spanning tree of the graph of $\partial Q$ and gauge-transform by $g$ on the sites of $\partial Q$ so that the tree links become $\mathbf 1$. A non-tree link then carries the holonomy of its fundamental cycle. That cycle bounds a combinatorial disk of at most $A_Q$ plaquettes of $\partial Q$, so by the non-abelian Stokes theorem and conjugation invariance, $|g_xU_\ell g_y^{-1}-\mathbf 1|\le A_Q\theta$. Extend $g$ by $\mathbf 1$ to the interior sites, and put $U_\ell=g_x^{-1}g_y$ on interior links, so that they equal $\mathbf 1$ in this gauge. A plaquette of $Q$ then has, in this gauge, four links within $A_Q\theta$ of $\mathbf 1$, and $|VW-\mathbf 1|\le|V-\mathbf 1|+|W-\mathbf 1|$.
\end{proof}
\begin{remark}[Topology and scale in Lemma~\ref{w:lem:extension}]\label{w:rem:extension}
$\pi_3(SU(N))=\Z$ creates no obstruction here. The proof makes the boundary field gauge-equivalent to one within $A_Q\theta$ of $\mathbf 1$ link by link, and fills the interior trivially. When $A_Q\theta$ is small, the Chern--Simons value of the boundary data is $O((A_Q\theta)^2)$ and the extension has charge near $0$. When $A_Q\theta=O(1)$ the bound $4A_Q\theta$ is vacuous, since $|U_p-\mathbf 1|$ is bounded. For a box of side $L$ in lattice units, $A_Q$ grows like $L^2$, the area of a spanning disk. A charge-one instanton of size comparable to $L$ has $\theta\sim L^{-2}$ on $\partial Q$, so $A_Q\theta=O(1)$, and the lemma correctly makes no claim. In the applications (Theorem~\ref{w:thm:Fbox}, Proposition~\ref{w:prop:dichotomy}) $Q=Q_b$ has fixed size for a fixed block factor, and $\theta_0\propto A^{-1}$, so $A\theta_0$ is small. A version for boxes of physical size $\ell$ with $L=\ell/a\to\infty$ would need an extension with $\sup|U_p-\mathbf 1|\le C(\theta+L^{-2})$ in the appropriate relative topological sector. That is not proved here and is not used.
\end{remark}

\begin{theorem}[Relative fiber estimate on boxes]\label{w:thm:Fbox}
Let $\eta=\eta_{N,L}$ and $A=A_{Q_b}$, and define $\theta_0$ by $\theta_0^2=N\eta/(32|P_b|A^2)$. Let $X'$ be a set of coarse bonds whose boxes $Q_b$ are pairwise disjoint, and let $\omega$ be any configuration of the links outside $\bigcup_{b\in X'}I_b$ with $|U_p-\mathbf 1|\le\theta_0$ on every plaquette $p\subset\bigcup_{b\in X'}\partial Q_b$. Then, for $\beta\ge1$,
\[
\mu\big(\text{all }b\in X'\text{ bad}\ \big|\ \omega\big)\le\varepsilon_F^{|X'|},\qquad \varepsilon_F=e^{16|P_b|/N}(2\pi\sqrt N)^{(N^2-1)|I_b|}\beta^{(N^2-1)|I_b|/2}e^{-\beta\eta/2}.
\]
For an arbitrary set $X$ of coarse bonds there is $X'\subset X$ with disjoint boxes and $|X'|\ge|X|/m_2$, with $m_2$ an absolute constant. For $\omega$ that is $\theta_0$-small on the boundaries of the boxes of $X'$, $\mu(\text{all }b\in X\text{ bad}\mid\omega)\le\varepsilon_F^{|X|/m_2}$.
\end{theorem}
\begin{proof}
The boxes are disjoint, and every plaquette containing an interior link lies in one box. So the conditional measure is a product over $b\in X'$ of the Dirichlet measures $Z_b^{-1}e^{-\beta\sum_{p\in P_b}\sigma_p}\prod_{\ell\in I_b}dU_\ell$.

\emph{Numerator.} If $b$ is bad, Lemma~\ref{w:lem:tube} gives some $p\in T_b\subset P_b$ with $\sigma_p>\eta$. So the unnormalized weight of $\{b\text{ bad}\}$ is at most $e^{-\beta\eta}$.

\emph{Denominator.} Let $U^*$ be the extension of Lemma~\ref{w:lem:extension}, and restrict each interior link to the geodesic ball of radius $\varepsilon=\beta^{-1/2}$ around $U^*_\ell$. Then $|U_p-\mathbf 1|\le4A\theta_0+4\varepsilon$ on $P_b$, so $\sigma_p\le16(A^2\theta_0^2+\varepsilon^2)/N$ by \eqref{w:eq:sigma}. With the Bishop--Gromov bound of Lemma~\ref{w:lem:plaqenergy},
\[
Z_b\ge\Big(\frac{\varepsilon}{2\pi\sqrt N}\Big)^{(N^2-1)|I_b|}\exp\Big\{-\frac{16|P_b|}{N}-\frac{16\beta|P_b|A^2\theta_0^2}{N}\Big\},
\]
and the last term equals $-\beta\eta/2$ by the choice of $\theta_0$. Divide the two bounds.

For general $X$, the boxes of distinct bonds meet only when the bonds are within a bounded distance, so the conflict graph has bounded degree, and a greedy choice gives $X'$.
\end{proof}

\begin{remark}[Why boxes: frustration is the vortex]\label{w:rem:frustration}
Let $\gamma\subset\partial D$ bound a disk of $a$ plaquettes in $D$ but be non-contractible in $\partial D$ (e.g.\ a thickened $2$-torus). Flat boundary data with central holonomy $z\ne\mathbf 1$ along $\gamma$ force a plaquette with $|U_p-\mathbf 1|\ge|z-\mathbf 1|/a$, bad with conditional probability one for small $a$. No bound uniform in small-field data holds; the obstruction is a center vortex linked with $D$. Use simply connected regions, or carry the vortex sectors (\S\ref{w:sec:identities}).
\end{remark}
Theorem~\ref{w:thm:Fbox} is (F) in Dirichlet form, bare measure. Inside an RG step the coarse variables are also fixed:

\subsubsection{The fiber with block constraints fixed}
$L\ge6$. A coarse bond whose lines meet $I_b$ has an endpoint at $x$ or $x+L\hat\mu$; there are $15$: $b$ itself and a set $\mathcal C_b$ of $14$ others. We condition on the coarse variables of $\mathcal C_b$, not on $V_b$: the variable $V_b$ is defined only where $b$ is good, so conditioning on it would remove the event $\{b\text{ bad}\}$ from the sample space, and a bound on its probability would be vacuous. \emph{Designated link} of a line of $c\in\mathcal C_b$: $k=1$ if the base of $c$ is in $Q_b$, else $k=L-2$. It is private and in $I_b$; the links between it and the endpoint in $Q_b$ are not private.

\begin{lemma}[Exact transport between fibers]\label{w:lem:transport}
For $h=(h_c)_{c\in\mathcal C_b}\in SU(N)^{\mathcal C_b}$, let $T_h$ multiply the designated link of each line of $c$ by $P^{-1}h_cP$ on the left, if $k=1$ and $P$ is the holonomy from the base to that link, and by $Sh_cS^{-1}$ on the right, if $k=L-2$ and $S$ is the holonomy from that link to the endpoint. Then:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $T_h$ preserves the product Haar measure on $I_b$.
\item $T_h$ multiplies every $g_{c,r}$, including $g_{c,0}$, by $h_c$ on the left (respectively the right). So it preserves goodness of every $c\in\mathcal C_b$ and maps $\{V_c=v_c\}$ onto $\{V_c=h_cv_c\}$ (respectively $v_ch_c$).
\item $T_h$ preserves the bondwise Jacobians $J_c$.
\item It changes $|U_p-\mathbf 1|$ by at most $4\max_c|h_c-\mathbf 1|$ on every plaquette, and the action by at most $114\,|\mathcal C_b|\,\beta\max_c|h_c-\mathbf 1|/\sqrt N$.
\end{enumerate}
\end{lemma}
\begin{proof}
$P$ and $S$ consist of non-private links, which $T_h$ does not change. So $T_h$ is a translation in each designated link for fixed values of the others, and (i) and (ii) follow, with Lemma~\ref{w:lem:polar}(i) for the polar map. By (ii), $Q\circ T_h$ is $Q$ followed by a translation, and the Gram matrices of Proposition~\ref{w:prop:gram} are taken in trivialized form, which gives (iii). For (iv): a designated link changes by $|h_c-\mathbf 1|$, at most four links of a plaquette change, each of the $19$ designated links of $c$ lies in $6$ plaquettes, a plaquette with $k$ changed links changes by at most $k\max_c|h_c-\mathbf 1|$, and $|\sigma(U)-\sigma(U')|\le|U-U'|/\sqrt N$.
\end{proof}

\paragraph{Notation for the constrained fiber.} $\omega$: the links outside $I_b$. $n_G=N^2-1$. For $c\in\mathcal C_b$, $u_c=(u_{c,r})_{r\in S}$: its $19$ designated links. $u_D=(u_c)_{c\in\mathcal C_b}$; $u_O$: the other links of $I_b$. $V_c=V_c(\omega,u_O,u_D)$. All Haar measures are probability measures; $\mathcal H$ on a fiber $\{V_c=v_c\}\subset SU(N)^{19}$ is normalized so that the coarea formula of Proposition~\ref{w:prop:coarea}(i) holds with $dV=d\Haar$. $J_c=\det(D_cD_c^*)^{1/2}$, with $D_c$ the derivative of $V_c$ in $u_c$; by Proposition~\ref{w:prop:gram}(ii) and Lemma~\ref{w:lem:private},
\begin{equation}\label{w:eq:Jc}
19^{-n_G/2}\le J_c\le(16/171)^{n_G/2}\qquad\text{on }\mathrm{good}_c .
\end{equation}

\begin{definition}[Reference configuration; mismatch]\label{w:def:reference}
Let $\theta_1>0$. A configuration $U'$ of $I_b$ is a \emph{$\theta_1$-reference for $\omega$} if, at $(\omega,U')$,
\begin{enumerate}[label=(R\arabic*),leftmargin=*,itemsep=0pt]
\item $|U'_p-\mathbf 1|\le\theta_1$ for every plaquette $p$ of $Q_b$;
\item $|A_c-g_{c,0}|\le\delta_N/2$ for every $c\in\mathcal C_b$.
\end{enumerate}
For $v\in SU(N)^{\mathcal C_b}$, the \emph{mismatch} is
\[
\Delta(v;\omega,U')=\min_{g}\max_{c\in\mathcal C_b}d\big(g\cdot v_c,\,V_c(\omega,U')\big),
\]
$g$ ranging over $SU(N)^{\{x,x+L\hat\mu\}}$, acting by $g\cdot v_c=g_{s(c)}v_cg_{t(c)}^{-1}$ with $g_y=\mathbf 1$ for $y\notin\{x,x+L\hat\mu\}$. The minimum exists by compactness.
\end{definition}
For $U^0$ the extension of Lemma~\ref{w:lem:extension}, (R1) holds with $\theta_1=4A\theta_0$ when $|U_p-\mathbf 1|\le\theta_0$ on $\partial Q_b$; then $\Delta(v;\omega):=\Delta(v;\omega,U^0)$.

\begin{theorem}[Fiber estimate with block constraints]\label{w:thm:Fcon}
Let $L\ge6$, $\eta=\eta_{N,L}$, $\beta\ge\max\{1,8N\}$, $\varepsilon=\frac1{2(L+4)\beta}$. Let $U'$ be a $\theta_1$-reference for $\omega$, $\Delta_0\ge\Delta(v;\omega,U')$, and
\begin{equation}\label{w:eq:thetastar}
\theta_*:=\theta_1+4\Delta_0,\qquad 16\,|P_b|\,\theta_*^2\le N\eta/2 .
\end{equation}
Then the kernel $\nu_{\omega,v}$ of \eqref{w:eq:nukernel} satisfies
\[
\nu_{\omega,v}(b\text{ bad})\le\exp\Big\{\frac{114|\mathcal C_b|}{\sqrt N}+\frac{4|P_b|}{N(L+4)^2}\Big\}\big(4\pi\sqrt N(L+4)\beta\big)^{n_G|I_b|}\,e^{-\frac{31}{32}\beta\eta}.
\]
\end{theorem}

\begin{proof}
\emph{Step 0: kernel.} For fixed $(\omega,u_O)$ the map $u_D\mapsto(V_c)_c$ is the product of the maps $u_c\mapsto V_c$ (Lemma~\ref{w:lem:private}), each a submersion on $\mathrm{good}_c$ with normal Jacobian $J_c$. Put
\begin{equation}\label{w:eq:nukernel}
\nu_{\omega,v}(F)=\frac{1}{\mathcal Z_b(v)}\int d\Haar(u_O)\int_{\prod_cF_c(v_c)}F\,e^{-S}\prod_c\frac{\mathbf 1_{\mathrm{good}_c}}{J_c}\,d\mathcal H(u_D),
\end{equation}
$F_c(v_c)=\{u_c:V_c=v_c\}$, $S=\beta\sum_{p\in P_b}\sigma_p$, $\mathcal Z_b(v)=\nu$-numerator at $F=1$. By Fubini and coarea, for $\Phi\ge0$,
\begin{equation}\label{w:eq:coareaQb}
\int_{SU(N)^{\mathcal C_b}}\Phi(v)\,\mathcal Z_b(v)\,\nu_{\omega,v}(F)\,dv=\int F\,\Phi(V)\,e^{-S}\prod_c\mathbf 1_{\mathrm{good}_c}\,d\Haar(U_{I_b}),
\end{equation}
so $\nu_{\omega,v}$ is a version of the conditional law given $\omega$, $V=v$, on $\bigcap_c\mathrm{good}_c$. No coarse variable outside $\mathcal C_b$ depends on $I_b$.

\emph{Step 1: gauge.} Gauge transformations at $x,x+L\hat\mu$ preserve $\omega$, $\Haar$, $S$, $\mathrm{good}_c$, $J_c$, $\{b\text{ bad}\}$, and map $\nu_{\omega,v}$ to $\nu_{\omega,g\cdot v}$. Replace $v$ by the minimizer $g\cdot v$:
\[
|v_c-V_c(\omega,U')|\le d(v_c,V_c(\omega,U'))\le\Delta_0\quad\forall c.
\]

\emph{Step 2: fiber-volume invariance.} For $h\in SU(N)^{\mathcal C_b}$, $T_h$ of Lemma~\ref{w:lem:transport} is, for fixed $(\omega,u_O)$ and fixed non-private links, a product of left (right) translations of the designated links. Hence:
\begin{enumerate}[label=(\alph*),leftmargin=*,itemsep=0pt]
\item $T_h$ is an isometry of $SU(N)^{19|\mathcal C_b|}$;
\item $T_h\bigl(\prod_cF_c(v'_c)\bigr)=\prod_cF_c(h_cv'_c)$, so $T_h$ maps $\mathcal H$ to $\mathcal H$;
\item $\mathbf 1_{\mathrm{good}_c}\circ T_h=\mathbf 1_{\mathrm{good}_c}$ and $J_c\circ T_h=J_c$, since $D_c\circ T_h=\mathrm{Ad}_{h_c}\circ D_c\circ\mathrm{Ad}_{h_c}^{-1}$ in left-trivialized coordinates (right translations: the same with $h_c$ acting on the right).
\end{enumerate}
Let $\mathrm{vol}(v)=\int d\Haar(u_O)\int\prod_c\mathbf 1_{\mathrm{good}_c}J_c^{-1}d\mathcal H$. By (a)--(c), $\mathrm{vol}(v)=\mathrm{vol}(v')$ for all $v,v'$. By \eqref{w:eq:coareaQb} with $F=1$, $\Phi=1$, $S=0$: $\int\mathrm{vol}\,dv=\Haar(\bigcap_c\mathrm{good}_c)\le1$. Hence
\begin{equation}\label{w:eq:volle1}
\mathrm{vol}(v)\le1\qquad\forall v.
\end{equation}

\emph{Step 3: numerator.} If $b$ is bad, some $p\in T_b\subset P_b$ has $\sigma_p>\eta$ (Lemma~\ref{w:lem:tube}); $\sigma\ge0$. So $\int_{\{b\text{ bad}\}}\cdots\le e^{-\beta\eta}\mathrm{vol}(v)\le e^{-\beta\eta}$.

\emph{Step 4: transport cost.} Let $|v'_c-v_c|\le\beta^{-1}$ $\forall c$, $h_c=v_cv'^{-1}_c$ (resp.\ $v'^{-1}_cv_c$ for right translations), so $|h_c-\mathbf 1|=|v_c-v'_c|$. $T_h$ changes $19|\mathcal C_b|$ links, each by $|h_c-\mathbf 1|$; each link lies in $6$ plaquettes; $|\sigma(W)-\sigma(W')|\le|W-W'|/\sqrt N$. Hence $|S\circ T_h-S|\le114|\mathcal C_b|\beta\max_c|h_c-\mathbf 1|/\sqrt N\le\tau:=114|\mathcal C_b|/\sqrt N$, and by Step 2,
\[
\mathcal Z_b(v)\ge e^{-\tau}\mathcal Z_b(v').
\]

\emph{Step 5: coarea averaging.} Let $B=\{v':\max_c|v'_c-v_c|\le\beta^{-1}\}$. Average Step 4 over $v'\in B$ and apply \eqref{w:eq:coareaQb} with $\Phi=\mathbf 1_B$, $F=1$:
\begin{align*}
\mathcal Z_b(v)&\ge\frac{e^{-\tau}}{\Haar(B)}\int\mathbf 1_B(V)\,e^{-S}\prod_c\mathbf 1_{\mathrm{good}_c}\,d\Haar(U_{I_b})\\
&\ge e^{-\tau}\int\mathbf 1_B(V)\,e^{-S}\prod_c\mathbf 1_{\mathrm{good}_c}\,d\Haar(U_{I_b}),
\end{align*}
using $\Haar(B)\le1$.

\emph{Step 6: a ball in the full link space.} Let $h_c=v_cV_c(\omega,U')^{-1}$ (resp.\ $V_c(\omega,U')^{-1}v_c$) and $U^*=T_hU'$. Then $V_c(\omega,U^*)=v_c$; by Step 1, $|h_c-\mathbf 1|\le\Delta_0$; by Lemma~\ref{w:lem:transport}(iv) and (R1), $|U^*_p-\mathbf 1|\le\theta_*$ on $Q_b$; by (R2) and Step 2(c), $|A_c-g_{c,0}|\le\delta_N/2$ at $U^*$. Let $\mathsf B=\{U_{I_b}:d(U_\ell,U^*_\ell)\le\varepsilon\ \forall\ell\in I_b\}$. For $U\in\mathsf B$:
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item paths have length $\le L+4$ and $|W-W'|\le d(W,W')$, so $|g_{c,r}-g^*_{c,r}|\le(L+4)\varepsilon=\frac1{2\beta}$, $|A_c-A^*_c|\le\frac1{2\beta}$;
\item $|A_c-g_{c,0}|\le\frac{\delta_N}2+\frac1\beta\le\delta_N$ since $\beta\ge8N=2/\delta_N$: $\mathrm{good}_c$ holds;
\item the segment $[A^*_c,A_c]$ lies within $\delta_N$ of $g^*_{c,0}\in SU(N)$, so $s_{\min}\ge\frac34$ on it (Lemma~\ref{w:lem:polar}(iii)) and $|V_c-v_c|\le\frac43\cdot\frac1{2\beta}<\beta^{-1}$: $V\in B$;
\item $|U_p-\mathbf 1|\le\theta_*+4\varepsilon$, so by \eqref{w:eq:sigma} and \eqref{w:eq:thetastar}
\[
S\le\frac{\beta|P_b|}{2N}(\theta_*+4\varepsilon)^2\le\frac{\beta|P_b|}{N}(\theta_*^2+16\varepsilon^2)\le\frac{\beta\eta}{32}+\frac{4|P_b|}{N(L+4)^2\beta}.
\]
\end{enumerate}
By Bishop--Gromov ($\mathrm{Ric}\ge0$, $\operatorname{diam}SU(N)\le\pi\sqrt N\le2\pi\sqrt N$), $\Haar(\mathsf B)\ge(\varepsilon/2\pi\sqrt N)^{n_G|I_b|}$. With Step 5,
\[
\mathcal Z_b(v)\ge e^{-\tau}\Big(\frac{1}{4\pi\sqrt N(L+4)\beta}\Big)^{n_G|I_b|}\exp\Big\{-\frac{\beta\eta}{32}-\frac{4|P_b|}{N(L+4)^2}\Big\}.
\]

\emph{Step 7.} Divide Step 3 by Step 6; $\beta\ge1$.
\end{proof}

\noindent Table~\ref{w:tab:fconaudit} goes through the steps of this proof.

\begin{table}[ht]\centering\footnotesize
\caption{Audit of the proof of Theorem~\ref{w:thm:Fcon}. Each inequality was also checked numerically (\S\ref{w:app:numerics}).}\label{w:tab:fconaudit}
\begin{tabular}{@{}lll@{}}\toprule
Step & Inequality & Source\\\midrule
2(c) & $J_c\circ T_h=J_c$; $\mathbf 1_{\mathrm{good}_c}\circ T_h=\mathbf 1_{\mathrm{good}_c}$ & $D_c\mapsto\mathrm{Ad}_{h_c}D_c$; $|h(A-g)|=|A-g|$\\
2 & $\mathrm{vol}(v)\le1$ & invariance $+$ coarea, Haar probability\\
4 & $\tau=114|\mathcal C_b|/\sqrt N$ & $19\cdot6$ plaquette incidences; $|\Delta\sigma|\le|\Delta W|/\sqrt N$\\
5 & factor $\Haar(B)^{-1}\ge1$ & dropped\\
6(i) & $|W-W'|_{\mathrm{HS}}\le d(W,W')$ & bi-invariant metric\\
6(ii) & $\beta\ge8N$ & $\frac{\delta_N}2+\frac1\beta\le\delta_N$\\
6(iii) & $\mathrm{Lip}(\Pi)\le\frac43$ & Lemma~\ref{w:lem:polar}(ii),(iii)\\
6(iv) & $\sigma=|U-\mathbf 1|^2/2N$; $(a+b)^2\le2a^2+2b^2$ & \eqref{w:eq:sigma}\\
6 & $\Haar(B_\varepsilon)\ge(\varepsilon/2\pi\sqrt N)^{n_G}$ & Bishop--Gromov, $\operatorname{diam}\le\pi\sqrt N$\\
\bottomrule\end{tabular}
\end{table}

\begin{corollary}[Original form]\label{w:cor:Fcon0}
Assume (a) $|U_p-\mathbf 1|\le\theta_0$ on the plaquettes of $\partial Q_b$; (b) (R2) at $(\omega,U^0)$; (c) $\Delta(v;\omega)\le\Delta_0$; (d) \eqref{w:eq:thetastar} with $\theta_1=4A\theta_0$. Then the bound of Theorem~\ref{w:thm:Fcon} holds.
\end{corollary}
\begin{proof}
$U^0$ is a $4A\theta_0$-reference by Lemma~\ref{w:lem:extension} and (b).
\end{proof}

\subsubsection{Frequency of the hypotheses}
Theorem~\ref{w:thm:Fcon} is for given $(\omega,v)$. Below: data produced by the Wilson measure satisfy its hypotheses, block by block, with explicit probability.

\begin{lemma}[Cone Stokes bound]\label{w:lem:cone-stokes}
Let $Q$ be a lattice box of $\ell^1$-diameter $D_1(Q)$ (in links), $\gamma$ a closed path in $Q$ of length $\ell$, and $|U_p-\mathbf 1|\le\theta$ for every plaquette $p$ of $Q$. Then $|U(\gamma)-\mathbf 1|\le\ell\,D_1(Q)\,\theta$.
\end{lemma}
\begin{proof}
Fix a corner $o$. For a site $y$, let $\pi_y$ be the axial path from $o$ to $y$ (coordinates $0,1,2,3$ in order); it stays in $Q$. For a link $(y,y+e_\nu)$, the loop $\pi_y\,(y,y+e_\nu)\,\pi_{y+e_\nu}^{-1}$ bounds the strip of plaquettes in the planes $(\nu,\kappa)$, $\kappa>\nu$, swept by the common later moves: at most $D_1(Q)$ plaquettes. By lattice Stokes its holonomy is an ordered product of at most $D_1$ conjugates of $U_p^{\pm1}$. $U(\gamma)$ is conjugate to the ordered product of the $\ell$ such loop holonomies. Use $|VW-\mathbf 1|\le|V-\mathbf 1|+|W-\mathbf 1|$ and conjugation invariance.
\end{proof}

\begin{lemma}[Mismatch between two small-field interiors]\label{w:lem:mismatch}
Let $U,U'$ be configurations of $I_b$ with the same $\omega$, $\max_{p\subset Q_b}|U_p-\mathbf 1|\le\theta_U$, $U'$ a $\theta_1$-reference, and
\[
A_*:=(3L+52)(L+22),\qquad 2A_*(\theta_U+\theta_1)\le\delta_N/2 .
\]
Then every $c\in\mathcal C_b$ is good at $U$ and $\Delta\big(V(\omega,U);\omega,U'\big)\le\frac{2\pi}3A_*(\theta_U+\theta_1)$.
\end{lemma}
\begin{proof}
$D_1(Q_b)=(L+4)+3\cdot6=L+22$. Let $\pi_x$ ($\pi_{x'}$, $x'=x+L\hat\mu$) be the straight path of length $2$ from $x$ ($x'$) to $\partial Q_b$ along $-\hat\mu$ ($+\hat\mu$). Any two sites of $\partial Q_b$ are joined by a path in $\partial Q_b$ of length $\le2D_1$: from $z$ with $z_i$ extremal, lower the coordinates $j\ne i$ inside the face $\{x_i=z_i\}$, then lower $z_i$ inside a face $\{x_j=\min\}$; this reaches the minimal corner in $\le D_1$ steps. Set
\[
g_x=U'(\pi_x)\,U(\pi_x)^{-1},\qquad g_{x'}=U'(\pi_{x'})\,U(\pi_{x'})^{-1}.
\]
Let $\gamma=\gamma_{c,r}$, and $\gamma^{\mathrm{in}}$ its part in $Q_b$, from an endpoint $s\in\{x,x'\}$ to an exit $z\in\partial Q_b$ (if $c\ne b$; the part outside carries links of $\omega$ only), or all of $\gamma$ (if $c=b$). Let $\beta_\gamma\subset\partial Q_b$ join the end of $\pi_s$ to $z$ (resp.\ to the end of $\pi_{x'}$). The closed path $\pi_s^{-1}\gamma^{\mathrm{in}}\beta_\gamma^{-1}$ (resp.\ $\pi_x^{-1}\gamma\,\pi_{x'}\beta_\gamma^{-1}$) has length $\le2+(L+4)+2+2D_1=3L+52$. Since $U=U'$ on $\partial Q_b$, Lemma~\ref{w:lem:cone-stokes} gives
\[
U(\pi_s)^{-1}U(\gamma^{\mathrm{in}})=U(\beta_\gamma)E,\qquad U'(\pi_s)^{-1}U'(\gamma^{\mathrm{in}})=U(\beta_\gamma)E',
\]
$|E-\mathbf 1|\le A_*\theta_U$, $|E'-\mathbf 1|\le A_*\theta_1$; likewise for $c=b$. Hence
\[
\big|g\cdot g_{c,r}(U)-g_{c,r}(U')\big|=|E-E'|\le A_*(\theta_U+\theta_1)\quad\forall c,r,
\]
and $|g\cdot A_c(U)-A_c(U')|\le A_*(\theta_U+\theta_1)\le\delta_N/4$. With (R2), the segment from $A_c(U')$ to $g\cdot A_c(U)$ lies within $\frac34\delta_N$ of $g_{c,0}(U')$; and $|g\cdot A_c(U)-g\cdot g_{c,0}(U)|\le\frac{\delta_N}2+2A_*(\theta_U+\theta_1)\le\delta_N$, so $c$ is good at $U$ (gauge invariance). By equivariance $V_c(g\cdot U)=g\cdot V_c(U)$, and by Lemma~\ref{w:lem:polar}, $|g\cdot V_c(U)-V_c(U')|\le\frac43A_*(\theta_U+\theta_1)$. Since $\frac43A_*(\theta_U+\theta_1)\le\frac1{12N}<2\sin\frac\pi N$, Lemma~\ref{w:lem:chord} gives $d\big(g\cdot V_c(U),V_c(U')\big)\le\frac\pi2\cdot\frac43A_*(\theta_U+\theta_1)$.
\end{proof}

\begin{definition}[The block event]\label{w:def:blockevent}
$R_b=\{\text{plaquettes of }Q_b\}\cup\bigcup_{c\in\mathcal C_b}T_c$. For $\theta>0$, $E_b(\theta)=\{|U_p-\mathbf 1|\le\theta\ \forall p\in R_b\}$. Put
\[
\theta_b=\frac{19}{960\,NL\sqrt{|P_b|}},\qquad\eta'_b=\frac{\theta_b^2}{2N}.
\]
\end{definition}

\begin{proposition}[Per-block frequency of the hypotheses]\label{w:prop:blockfreq}
Let $L\ge6$, $\beta\ge\max\{1,8N\}$, on a symmetric torus with even sides.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item On $E_b(\theta_b)$: $U|_{I_b}$ is a $\theta_b$-reference for $\omega=U|_{I_b^c}$, $\Delta(V(U);\omega,U|_{I_b})=0$, and \eqref{w:eq:thetastar} holds with $\theta_*=\theta_b$, with equality. Hence the conclusion of Theorem~\ref{w:thm:Fcon} holds at $(\omega,v)=(U|_{I_b^c},V(U))$.
\item Uniformly in the volume,
\[
\mu\big(E_b(\theta_b)^c\big)\le\frac{2N\,C'_N\,|R_b|}{\theta_b^2}\cdot\frac{1+\log\beta}\beta=\frac{1843200}{361}\,N^3L^2C'_N\,|P_b|\,|R_b|\,\frac{1+\log\beta}{\beta}.
\]
\item For every set $X$ of coarse bonds, uniformly in the volume,
\[
\mu\Big(\bigcap_{b\in X}E_b(\theta_b)^c\Big)\le\big(e\,m_R\,|R_b|\,\varepsilon_\beta(\eta'_b)\big)^{|X|/m_R},\qquad m_R\le5184,
\]
with $\varepsilon_\beta(\cdot)$ as in Proposition~\ref{w:prop:CB}, whenever the base is $\le1$.
\item If moreover $|U_p-\mathbf 1|\le\theta_0$ on $\partial Q_b$ and $U^0$ satisfies (R2), with $2A_*(\theta_b+4A\theta_0)\le\delta_N/2$, then on $E_b(\theta_b)$ the mismatch relative to the extension is $\Delta(V(U);\omega)\le\frac{2\pi}3A_*(\theta_b+4A\theta_0)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) (R1): $Q_b$'s plaquettes lie in $R_b$. (R2): the tube $T_c\subset R_b$, so by Lemma~\ref{w:lem:tube} $|A_c-g_{c,0}|\le\frac{30L}{19}\theta_b\le\frac{\delta_N}2$, since $\theta_b\le\frac{19}{240NL}$. $\Delta=0$: take $g=\mathbf 1$. \eqref{w:eq:thetastar}: $16|P_b|\theta_b^2=\frac{361}{57600N^2L^2}=\frac{N\eta}2$.

(ii) Union bound over $R_b$; $\{|U_p-\mathbf 1|>\theta\}=\{\sigma_p>\theta^2/2N\}$ by \eqref{w:eq:sigma}; Markov; Lemma~\ref{w:lem:plaqenergy}. $2N/\theta_b^2=\frac{2\cdot960^2}{361}N^3L^2|P_b|$.

(iii) Each $b\in X$ has a plaquette $q_b\in R_b$ with $\sigma_{q_b}>\eta'_b$. A plaquette $p\in R_b$ has a corner within $\ell^\infty$-distance $2L+3$ of $x$; for $L\ge6$ at most $6^4$ coarse sites qualify, and $4$ directions: $m_R\le5184$. Choose $S\subset\bigcup_{b\in X}R_b$, $|S|=\lceil|X|/m_R\rceil$, of such plaquettes; $\binom{|R_b||X|}{|S|}\le(e\,m_R|R_b|)^{|S|}$; Proposition~\ref{w:prop:CB}.

(iv) Lemma~\ref{w:lem:mismatch} with $U'=U^0$, $\theta_U=\theta_b$, $\theta_1=4A\theta_0$.
\end{proof}

\begin{table}[ht]\centering\footnotesize
\caption{Constants of Proposition~\ref{w:prop:blockfreq}, by explicit enumeration of $Q_b$ (\S\ref{w:app:numerics}).}\label{w:tab:blockconst}
\begin{tabular}{@{}rrrrrrl@{}}\toprule
$L$ & $|I_b|$ & $|P_b|$ & $|R_b|\le$ & $A_*$ & $\theta_b$ ($N=2$) & bound (ii), $N=2$\\\midrule
6 & 5300 & 9360 & 18756 & 1960 & $1.7\times10^{-5}$ & $4.3\times10^{15}(1+\log\beta)/\beta$\\
8 & 6450 & 11340 & 22572 & 2280 & $1.2\times10^{-5}$ & $1.1\times10^{16}(1+\log\beta)/\beta$\\
10 & 7600 & 13320 & 26388 & 2624 & $8.6\times10^{-6}$ & $2.4\times10^{16}(1+\log\beta)/\beta$\\\bottomrule
\end{tabular}
\end{table}

\subsubsection{Coarse curvature controls the mismatch, for all data}\label{w:sec:coarsecurv}
\paragraph{Notation.} $x'=x+L\hat\mu$. For $s\in\{x,x'\}$ and a unit vector $e$, $[s,e]$ is the coarse bond from $s$ to $s+Le$, and $\tilde v_{[s,e]}=v_c$ or $v_c^{-1}$ according as $c$ is oriented along or against $e$. $D_x=\{[x,e]:e\ne+\hat\mu\}$, $D_{x'}=\{[x',e]:e\ne-\hat\mu\}$, $|D_x|=|D_{x'}|=7$, $\mathcal C_b=D_x\sqcup D_{x'}$. $\mathcal P_b$: coarse plaquettes with a corner in $\{x,x'\}$ that do not contain $b$. Such a plaquette has exactly one corner $s\in\{x,x'\}$ and is spanned there by two non-opposite bonds of $D_s$; its other two bonds have no endpoint in $\{x,x'\}$. For $P\in\mathcal P_b$, $W_P(v;\omega)$ is the ordered product of the coarse variables around $P$ starting at $s$, with $v_c$ for $c\in\mathcal C_b$ and $V_d(\omega)$ for the two other bonds. Assume
\begin{enumerate}[label=($\Omega$),leftmargin=*]
\item every coarse bond $d\notin\mathcal C_b$ of a plaquette of $\mathcal P_b$ is good at $\omega$.
\end{enumerate}

\begin{definition}[Coarse curvature]\label{w:def:coarsecurv}
$\kappa(v;\omega)=\max_{P\in\mathcal P_b}|W_P(v;\omega)-\mathbf 1|$, for $v\in SU(N)^{\mathcal C_b}$.
\end{definition}
$\kappa$ is invariant under $v\mapsto g\cdot v$, $g\in SU(N)^{\{x,x'\}}$: $W_P(g\cdot v)$ is conjugate to $W_P(v)$.

\begin{theorem}[Coarse curvature and mismatch]\label{w:thm:coarsecurv}
Assume ($\Omega$) and let $U'$ satisfy (R2) for $\omega$; $V'=(V_c(\omega,U'))_{c\in\mathcal C_b}$, $\kappa'=\kappa(V';\omega)$. For \emph{every} $v\in SU(N)^{\mathcal C_b}$:
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item $\Delta(v;\omega,U')\ge\frac12\big(\kappa(v;\omega)-\kappa'\big)$;
\item if $\kappa(v;\omega)+\kappa'<2\sin\frac\pi N$, then $\Delta(v;\omega,U')\le\frac\pi2\big(\kappa(v;\omega)+\kappa'\big)$.
\end{enumerate}
\end{theorem}
\begin{proof}
(ii) Put $h_c=\tilde v_c\tilde V'^{-1}_c$ for $c\in\mathcal C_b$. Let $c=[s,e]$, $c'=[s,e']$, $e'\ne\pm e$, and $P$ the plaquette spanned. Its other two bonds avoid $\{x,x'\}$ as endpoints, so $W_P(v)=\tilde v_cM\tilde v_{c'}^{-1}$, $W_P(V')=\tilde V'_cM\tilde V'^{-1}_{c'}$ with the same $M=M(\omega)$. Hence $h_c=W_P(v)\,h_{c'}\,W_P(V')^{-1}$ and
\[
|h_c-h_{c'}|=|W_P(v)h_{c'}-h_{c'}W_P(V')|\le|W_P(v)-\mathbf 1|+|W_P(V')-\mathbf 1|\le\kappa+\kappa'.
\]
$[x,-\hat\mu]$ is non-opposite to every other element of $D_x$; $[x',+\hat\mu]$ likewise in $D_{x'}$. Set $g_x=h_{[x,-\hat\mu]}^{-1}$, $g_{x'}=h_{[x',+\hat\mu]}^{-1}$. For $c\in D_s$,
\[
|g\cdot v_c-V'_c|=|g_s\tilde v_c-\tilde V'_c|=|h_c-h_{[s,\mp\hat\mu]}|\le\kappa+\kappa',
\]
using $|A^{-1}-B^{-1}|=|A-B|$ on $SU(N)$ for bonds oriented towards $s$. By Lemma~\ref{w:lem:chord}, $d(g\cdot v_c,V'_c)\le\frac\pi2(\kappa+\kappa')$ for every $c$.

(i) Let $g$ be arbitrary and $P\in\mathcal P_b$ with corner $s$, spanned by $c,c'\in D_s$. Gauge transformations at $s$ conjugate $W_P$. Telescoping,
\[
|W_P(v)-\mathbf 1|=|W_P(g\cdot v)-\mathbf 1|\le\kappa'+|g\cdot v_c-V'_c|+|g\cdot v_{c'}-V'_{c'}|\le\kappa'+2\max_cd(g\cdot v_c,V'_c),
\]
by $|U-U'|\le d(U,U')$. Take the maximum over $P$, then the minimum over $g$.
\end{proof}
The restriction in (ii) is what the proof uses: $d\le\frac\pi2|\cdot|$ fails globally on $SU(N)$ for $N\ge3$ (Lemma~\ref{w:lem:chord}). In the application all quantities are below $10^{-3}/N$.

\begin{lemma}[Coarse curvature of a small-field configuration]\label{w:lem:kappaprime}
Let $R^\sharp_b$ be the set of fine plaquettes of the $L\times L$ squares spanned by the straight paths $\gamma_{\cdot,0}$ of the plaquettes of $\mathcal P_b$, together with the tubes of their bonds. If $|U_p-\mathbf 1|\le\theta'$ on $R^\sharp_b$ at $(\omega,U')$ and $\frac{30L}{19}\theta'\le\frac{\delta_N}2$, then ($\Omega$) and (R2) hold, and
\[
\kappa'\le c_L\,\theta',\qquad c_L=L^2+\tfrac{160}{19}L .
\]
\end{lemma}
\begin{proof}
Tube lemma: each bond has $|A-g_0|\le\frac{30L}{19}\theta'\le\frac{\delta_N}2$; hence goodness with margin, and $|V-g_0|\le\frac43|A-g_0|$ by Lemma~\ref{w:lem:polar}, as $\Pi(g_0)=g_0$. The product of the four $g_0$ around $P$ is the holonomy of the boundary of a planar $L\times L$ square: by Stokes, within $L^2\theta'$ of $\mathbf 1$. Replacing four factors costs $\le4\cdot\frac43\cdot\frac{30L}{19}\theta'$.
\end{proof}

\begin{corollary}[All data with small coarse curvature]\label{w:cor:alldata}
Let $U'$ be a $\theta_1$-reference with $|U'_p-\mathbf 1|\le\theta_1$ also on $R^\sharp_b$, $\frac{30L}{19}\theta_1\le\frac{\delta_N}2$, and $\theta_b=\frac{19}{960NL\sqrt{|P_b|}}$. If
\[
\kappa_0\le\kappa_{\max}:=\frac{\theta_b-(1+2\pi c_L)\theta_1}{2\pi},
\]
then for \emph{every} $v$ with $\kappa(v;\omega)\le\kappa_0$ the hypotheses of Theorem~\ref{w:thm:Fcon} hold with $\Delta_0=\frac{\pi}2(\kappa_0+c_L\theta_1)$, and its bound holds. Conversely, every $v$ with $\Delta(v;\omega,U')\le\Delta_0$ has $\kappa(v;\omega)\le c_L\theta_1+2\Delta_0$.
\end{corollary}
\begin{proof}
By Lemma~\ref{w:lem:kappaprime}, $\kappa'\le c_L\theta_1$, and $\kappa_0+c_L\theta_1\le\theta_b/\pi<2\sin\frac\pi N$, so Theorem~\ref{w:thm:coarsecurv}(ii) gives $\Delta\le\Delta_0$. Then $\theta_*=\theta_1+4\Delta_0=\theta_1+2\pi(\kappa_0+c_L\theta_1)\le\theta_b$, and $16|P_b|\theta_b^2=\frac{N\eta}2$ (Proposition~\ref{w:prop:blockfreq}(i)). The converse is the lower bound of Theorem~\ref{w:thm:coarsecurv}.
\end{proof}

\begin{remark}[Sharpness and scope]\label{w:rem:coarsesharp}
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item \emph{Order.} The two bounds of Theorem~\ref{w:thm:coarsecurv} are linear in $\kappa$ with constants $\frac12$ and $\frac{\pi}2$; no bound $\Delta\le f(\kappa)$ with $f(\kappa)=o(\kappa)$ is possible, by the lower bound. For small data the admissible sets are sandwiched:
\[
\{\kappa\le\kappa_0\}\subset\{\Delta\le\tfrac{\pi}2(\kappa_0+\kappa')\}\subset\{\kappa\le(1+\pi)\kappa'+\pi\kappa_0\}.
\]

\item \emph{Why no Uhlenbeck argument is needed.} Inside $Q_b$ the coarse lattice has two sites, so the coarse gauge group is $SU(N)^2$, and every bond of $\mathcal C_b$ is joined to a reference bond by one plaquette. Gauge fixing is a tree on two vertices. A box of $n\ge2$ coarse sites per side would need a genuine coarse Uhlenbeck estimate, with constants growing with $n$; it is not needed for one block.
\item \emph{What ``all data'' requires.} ($\Omega$) and the smallness of $U'$ on $R^\sharp_b$ are conditions on $\omega$ and on the fine reference, not on $v$. They cannot be dropped: $\kappa$ involves $V_d(\omega)$. Their frequency is Proposition~\ref{w:prop:blockfreq}, with $R_b$ replaced by $R_b\cup R^\sharp_b$.
\item \emph{Range.} For $N=2$, $L=6$: $c_L=86.5$, so $\kappa_{\max}>0$ needs $\theta_1<\theta_b/(1+2\pi c_L)\approx3.1\times10^{-8}$; at $\theta_1=0$, $\kappa_{\max}=\theta_b/2\pi\approx2.7\times10^{-6}$.
\end{enumerate}
\end{remark}

\paragraph{Consequences.}
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item \emph{Fiber volumes are exactly equal} (Step 2): no comparison of fiber volumes is needed; only the action is compared, at cost $e^{\tau}$.
\item \emph{A single constraint is never obstructed}: if only one $V_c$ is fixed, the gauge at $x$ gives $\Delta=0$.
\item \emph{Data are admissible iff their coarse curvature is small}: for every $v$, $\frac12(\kappa-\kappa')\le\Delta$, and $\Delta\le\frac{\pi}2(\kappa+\kappa')$ for small data (Theorem~\ref{w:thm:coarsecurv}); typical data have small $\kappa$ per block (Proposition~\ref{w:prop:blockfreq}).
\end{enumerate}
\subsubsection{Consequences: the marked field, local covariance, the $W$-theory and vortex insertions}\label{w:sec:consequences}
\begin{proposition}[Marked block field: exact conditional product structure]\label{w:prop:marked}
In the setting of Lemma~\ref{w:lem:privfactor}, let $\widehat V_b\in SU(N)\sqcup\{\star\}$ be $\Pi(A_b)$ if $b$ is good and $\star$ if $b$ is bad. Put $p_b(W)=\mu(b\text{ bad}\mid W)$ and $\kappa_b(W)=\frac{2\beta}N\sum_r\|\widehat K_{b,r}(W)\|_*$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item Conditionally on $W$, the $\widehat V_b$ are independent, with laws
\[
\lambda_b^W=p_b(W)\,\delta_\star+\big(1-p_b(W)\big)\,\nu_b^{\mathrm{good}}(\cdot\mid W),
\]
where $\nu_b^{\mathrm{good}}(\cdot\mid W)$ is the law of $\Pi(A_b)$ under $\bigotimes_r\rho_{b,r}$ conditioned on goodness. Hence the law of the marked field is the mixture $\int\bigotimes_b\lambda_b^W\,\mu(dW)$.
\item $h_Ne^{-\kappa_b(W)}\le p_b(W)\le\min\{1,h_Ne^{\kappa_b(W)}\}$, with $h_N=\Haar(b\text{ bad})$ as in Proposition~\ref{prop:allgoodrare}, and $\kappa_b(W)\le228\beta$.
\item For every set $Y$ of coarse bonds, $\mu(Y\subset\{\text{bad}\}\mid W)=\prod_{b\in Y}p_b(W)$, and $\mu(Y\cap\{\text{bad}\}=\emptyset\mid W)=\prod_{b\in Y}(1-p_b(W))$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) and (iii): goodness of $b$ and $\Pi(A_b)$ are functions of $(g_{b,r})_r$ alone, and these families are conditionally independent given $W$ by Lemma~\ref{w:lem:privfactor}(ii). (ii): the density of $\bigotimes_r\rho_{b,r}$ with respect to Haar measure is $\exp\{\frac\beta N\sum_r\operatorname{Re}\Tr(\widehat K_{b,r}g_r)\}$ divided by its integral. Its logarithm has oscillation at most $\kappa_b$, since $|\operatorname{Re}\Tr(Mg)|\le\|M\|_*$. A normalized density with oscillation of its logarithm at most $\kappa$ lies in $[e^{-\kappa},e^{\kappa}]$. Each $K_{b,r}$ is a sum of six unitaries, so $\|\widehat K_{b,r}\|_*=\|K_{b,r}\|_*\le6N$, and $\kappa_b\le\frac{2\beta}N\cdot19\cdot6N=228\beta$.
\end{proof}

\noindent\emph{Audited sketch: CONDITIONAL, not PROVED.} The bound $\kappa_b(W)\le228\beta$ in item (ii) above is CONDITIONAL on the following inputs, cited by line of this file: $S_\mu$ with $|S_\mu|=19$ (line 9); the density $\rho_{b,r}$ with $\widehat K_{b,r}=Q_{b,r}^{-1}K_{b,r}P_{b,r}^{-1}$ (line 37); $K_{b,r}$ as the sum of six staples (line 39); $\|\cdot\|_*$ as the nuclear norm (line 54); the definition $\kappa_b(W)=\frac{2\beta}N\sum_r\|\widehat K_{b,r}(W)\|_*$ (line 1106); and the proof (line 1118). The arithmetic $\frac{2\beta}N\cdot19\cdot6N=228\beta$ is exact given these inputs. The unitarity of the staples, giving $\|K_{b,r}\|_*\le6N$, and $\|\widehat K_{b,r}\|_*=\|K_{b,r}\|_*$ are used as stated at line 1118 and are not separately verified here.

\begin{proposition}[Local central covariance of the conditional block activities]\label{w:prop:localcov}
In the setting of Lemma~\ref{w:lem:privfactor}, let $R_b$ consist of the plaquettes of the strips of $T_b$ (Lemma~\ref{w:lem:goodloop}) and the plaquettes containing a selected link of $b$. Let $m\in C^1(\Lambda;\Z_N)$ satisfy $\delta m=0$ on $R_b$, write $U^m_l=z^{m(l)}U_l$, $W^m$ for the substituted exterior, and $q=\langle m,\gamma_{b,0}\rangle$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $g_{b,r}(U^m)=z^q\,g_{b,r}(U)$ for every $r\in S_\mu$, so $A_b\mapsto z^qA_b$ and $\Pi(A_b)\mapsto z^q\Pi(A_b)$;
\item $p_b(W^m)=p_b(W)$;
\item $\nu_b(\cdot\mid W^m,z^qV_b)=\tau_\#\nu_b(\cdot\mid W,V_b)$ with $\tau:(g_r)_r\mapsto(z^qg_r)_r$, and $\nu_b^{\mathrm{good}}(\cdot\mid W^m)$ is the image of $\nu_b^{\mathrm{good}}(\cdot\mid W)$ under $V\mapsto z^qV$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The loop $\gamma_{b,0}^{-1}\gamma_{b,r}$ bounds the strips of $T_b$ between lines $0$ and $r$, on which $\delta m=0$. So $\langle m,\gamma_{b,r}\rangle=\langle m,\gamma_{b,0}\rangle=q$, and central phases factor out of path products. Then $\Pi(z^qA)=z^q\Pi(A)$ by Lemma~\ref{w:lem:polar}(i).
(ii) Goodness is the condition $|A_b-g_{b,0}|\le\delta_N$, which is invariant under the common phase $z^q$.
(iii) The weight of the selected link $e$ is $\frac\beta N\operatorname{Re}\Tr(K_eU_e)=\frac\beta N\sum_{p\ni e}\operatorname{Re}\Tr U_p+\mathrm{const}$. It is invariant under the substitution, because $\delta m(p)=0$ for $p\in R_b$. The fibre condition is carried to the substituted fibre by (i), and Haar measure is invariant under $\tau$.
\end{proof}

\begin{remark}[What Propositions~\ref{w:prop:marked}--\ref{w:prop:localcov} give, and what they leave]\label{w:rem:marked}
\textup{(i)} \emph{Marked state space.} Proposition~\ref{w:prop:marked} realizes the enlarged single-bond space $SU(N)\sqcup\{\star\}$ required by Remark~\ref{rem:gibbslimits}(i). It does so exactly, with no all-good conditioning. Given $W$, bad bonds form an independent field, and the defect gas is a product measure. All dependence between bonds, including all correlation among bad bonds, is carried by the law of $W$.
\textup{(ii)} \emph{Local covariance.} Proposition~\ref{w:prop:localcov} is the activity-level identity required by \hlink{w:hyp:P2}{(P2)}, proved for the conditional block activities. Its support $R_b$ is local, and it holds before any connected expansion. Together with Remark~\ref{rem:P2local}, it places the obstruction to \hlink{w:hyp:P2}{(P2)} entirely in the $W$-marginal.
\textup{(iii)} \emph{What is left.} The $W$-marginal is a Wilson measure on the lattice with the selected links integrated out. It is globally centre covariant, but it has no polymer representation with local activities and no proved mixing. A summable marked-polymer representation for the block law, with local covariance, therefore follows from Propositions~\ref{w:prop:marked}--\ref{w:prop:localcov} once the law of $W$ is shown to mix, uniformly in $a$ at scale $\ell$. That mixing statement is the content of \hlink{w:hyp:Ustar}{(U$_*$)}, now posed for the $W$-marginal. It is not proved here. The bound in (ii) of Proposition~\ref{w:prop:marked} makes $p_b(W)$ small only when $\beta$ is small, which is consistent with Proposition~\ref{w:prop:twosided}.
\end{remark}

\begin{theorem}[Exact reduction of clustering and charge cancellation to the $W$-theory]\label{w:thm:Wreduction}
In the setting of Lemma~\ref{w:lem:privfactor}, write $\mathcal Z(K)=\int_{SU(N)}e^{\frac\beta N\operatorname{Re}\Tr(KU)}dU$ and $K_{b,r}=K_{b,r}(W)$ for the staple sum of the selected link $e_{b,r}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{The $W$-theory is a finite-range Gibbs measure.} The marginal law of $W$ is
\[
\mu_W(dW)\propto\exp\Big(-S_0(W)+\sum_{(b,r)}\log\mathcal Z\big(K_{b,r}(W)\big)\Big)\,dW .
\]
Here $S_0$ is the Wilson action of the plaquettes containing no selected link, and each $\log\mathcal Z(K_{b,r})$ depends on the $18$ links of the six staples of $e_{b,r}$ only. The effective action is invariant under every central substitution $W\mapsto W^m$ with $\delta m=0$ on all plaquettes.
\item \emph{Clustering identity.} Let $F$ and $G$ be bounded functions of the marked field $\widehat V$ on disjoint sets $X,Y$ of coarse bonds. Then
\[
\Cov_\mu(F,G)=\Cov_{\mu_W}(f_X,g_Y),\qquad f_X(W)=\E[F\mid W],\quad g_Y(W)=\E[G\mid W],
\]
and $f_X$ depends only on the links of $W$ in the paths and staples of the bonds of $X$.
\item \emph{Charge identity.} Let $C=(b_1,\dots,b_n)$ be a simple closed loop of coarse bonds, $R$ an irreducible representation of $N$-ality $k$, and $W^{\mathrm{blk}}_R(C)=d_R^{-1}\chi_R(V_{b_1}^{\pm}\cdots V_{b_n}^{\pm})\mathbf 1\{b_1,\dots,b_n\text{ good}\}$. Then
\[
\langle W^{\mathrm{blk}}_R(C)\rangle_\mu=\E_{\mu_W}\big[\mathcal W_C(W)\big],\qquad\mathcal W_C=d_R^{-1}\Tr\big(M_{b_1}^{\pm}\cdots M_{b_n}^{\pm}\big),
\]
with $M_b^{\pm}(W)=\E[\rho_R(V_b^{\pm1})\mathbf 1\{b\text{ good}\}\mid W]$, local in $W$. Each $M_b$ transforms covariantly: $M_b(W^m)=z^{kq_b}M_b(W)$ for every substitution with $\delta m=0$ on $R_b$, with $q_b$ as in Proposition~\ref{w:prop:localcov}. Moreover $|\mathcal W_C(W)|\le\prod_i\|M_{b_i}(W)\|_{\mathrm{op}}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By Lemma~\ref{w:lem:privfactor}(i), $S=S_0(W)-\frac\beta N\sum\operatorname{Re}\Tr(K_{b,r}U_{e_{b,r}})+\mathrm{const}$. Integrating each selected link gives $\mathcal Z(K_{b,r})$. If $\delta m=0$ on the plaquettes containing $e_{b,r}$, the six staples acquire the same central phase, and $\mathcal Z(zK)=\mathcal Z(K)$ by invariance of Haar measure under $U\mapsto z^{-1}U$. $S_0$ is invariant when $\delta m=0$ on its plaquettes.
(ii) By Proposition~\ref{w:prop:marked}(i), $F$ and $G$ are conditionally independent given $W$, so $\E[FG\mid W]=f_Xg_Y$. Apply the law of total covariance.
(iii) Given $W$, the $V_{b_i}$ are independent, so the conditional expectation of the matrix product is the product of the conditional means. Covariance follows from Proposition~\ref{w:prop:localcov}, since $\rho_R(z^q\mathbf 1)=z^{kq}$. The norm bound is submultiplicativity together with $|\Tr A|\le d_R\|A\|_{\mathrm{op}}$.
\end{proof}

\begin{remark}[What Theorem~\ref{w:thm:Wreduction} does and does not establish]\label{w:rem:Wreduction}
\textup{(i)} Both target properties of a physical-scale effective theory are now exact statements about one finite-range, centre-covariant Gibbs measure $\mu_W$. \emph{Clustering} of the block field at scale $\ell$ is exponential decay of $\Cov_{\mu_W}(f_X,g_Y)$ for local functions. \emph{Charge cancellation}, meaning that nonzero centre charge cannot be screened by small clusters, is area-law decay of $\E_{\mu_W}[\mathcal W_C]$, a $W$-observable of $N$-ality $k$ built from local covariant matrices.
\textup{(ii)} Given $W$, the bound $|\mathcal W_C|\le\prod\|M_{b_i}\|$ is a perimeter law at best. Any area law must come from fluctuations of $W$. This is consistent with Proposition~\ref{w:prop:thinnondisc} and Corollary~\ref{w:cor:noarea}: conditional structure alone does not detect confinement.
\textup{(iii)} The theorem does not make either property easier to prove. $\mu_W$ is the Wilson measure with the selected links integrated out exactly, and it inherits the full crossover difficulty. Proving exponential clustering of $\mu_W$ uniformly in $a$ at scale $\ell$, and area-law decay of $\E_{\mu_W}[\mathcal W_C]$, are open. They play the roles of \hlink{w:hyp:P1}{(P1$'$)} and of the cancellation that \hlink{w:hyp:P2}{(P2)} provides, for the block field. What is gained is exactness and locality: no all-good conditioning, no hypothesis on the form of the activities, and an explicit local action for the residual theory.
\end{remark}

\begin{proposition}[Local Ward identity for fibre-integral kernels]\label{w:prop:ward}
Let a block activity have the form $a'(V)=\int_{\mathcal F(V)}K(V,d\xi)\,\mathcal A(V,\xi)$, where $K(V,\cdot)$ is a positive measure on the constrained fibre $\mathcal F(V)$ and $\mathcal A$ is bounded. Let $m$ be a $\Z_N$-valued $1$-cochain with $\delta m=0$ on a region $R$ containing everything $K$ and $\mathcal A$ depend on, the \emph{support} of the activity. Suppose:
\begin{enumerate}[label=\textup{(K\arabic*)},leftmargin=*,itemsep=1pt]
\item \emph{Equivariant coarse map}: $Q(U^m)=Q(U)^m$ on $R$, for an induced action $V\mapsto V^m$.
\item \emph{Fibre identification}: a measurable bijection $T_m:\mathcal F(V)\to\mathcal F(V^m)$ intertwining the fine and coarse actions.
\item \emph{Kernel covariance}: $T_m^*K(V^m,\cdot)=\kappa_\partial(m)\,K(V,\cdot)$ with $\kappa_\partial(m)>0$, including action, normalization, fibre volume and coarea factor.
\item \emph{Activity covariance}: $\mathcal A(V^m,T_m\xi)=\chi(m)\,\mathcal A(V,\xi)$ for a character $\chi$.
\end{enumerate}
Then $a'(V^m)=\kappa_\partial(m)\chi(m)\,a'(V)$. Since $K$ is a positive measure, $\kappa_\partial$ carries no centre phase: every phase of the coarse activity comes from $\mathcal A$, and neutral activities stay neutral. If there is no boundary defect, then $\kappa_\partial\equiv1$.
\end{proposition}
\begin{proof}
Change variables by $T_m$ in the integral defining $a'(V^m)$. Then use the kernel covariance and the activity covariance.
\end{proof}

\begin{corollary}[The $19$-path block kernels satisfy the Ward identity]\label{w:cor:ward}
In the setting of Lemma~\ref{w:lem:privfactor}, the conditional block kernels $\nu_b(\cdot\mid W,V_b)$ of Proposition~\ref{w:prop:localcov} satisfy the equivariance, fibre-identification and kernel-covariance hypotheses with $R=R_b$, $V^m=z^{q_b}V$, $T_m=\tau$ and $\kappa_\partial\equiv1$. For the block Wilson-loop factor $\mathcal A=\rho_R(V_b)$ the character is $z^{kq_b}$. Products over the bonds of a loop $C$ carry the character $z^{k\sum_bq_b}=z^{k\langle m,\Gamma_C\rangle}$.
\end{corollary}
\begin{proof}
This is Proposition~\ref{w:prop:localcov}(i) and (iii), together with $\rho_R(z^q\mathbf 1)=z^{kq}$, and Proposition~\ref{w:prop:multichar} for products.
\end{proof}

\begin{lemma}[Relative extension: local cocycles without global extension]\label{w:lem:relext}
Let $A^\circ\subset A$ be subcomplexes, with $A\setminus A^\circ$ a collar. Let $m$ be a $1$-cochain on $A^\circ$ with $\delta m=0$ there. Let $E_1m,E_2m$ be extensions to $A$ that agree with $m$ on $A^\circ$ and whose coboundaries vanish on $A^\circ$. Then $\omega_i=\delta(E_im)$ is supported in the collar and satisfies $\delta\omega_i=0$. The difference $n=E_1m-E_2m$ vanishes on $A^\circ$, and $\omega_1-\omega_2=\delta n$ is supported in the collar.
\end{lemma}
\begin{proof}
$\delta\omega_i=\delta^2(E_im)=0$. The support statements hold because $E_im=m$ and $\delta(E_im)=0$ on $A^\circ$. No extension to the whole lattice is used.
\end{proof}

\begin{proposition}[Multiplicativity of local centre characters]\label{w:prop:multichar}
Let activities $a_{X_i}$ satisfy $a_{X_i}(U^m)=\chi_{X_i}(m)a_{X_i}(U)$ for every $m$ closed on $R=\bigcup_iR(X_i)$. Then $\prod_ia_{X_i}$ transforms with $\prod_i\chi_{X_i}(m)$. If $\chi_{X_i}(m)=z^{k\langle m,j_i\rangle}$ for currents $j_i$, the product character is $z^{k\langle m,\sum_ij_i\rangle}$. It is trivial when $\sum_ij_i=0$, counted with the orientations and multiplicities of the actual product. Overlapping supports alone do not cancel charge.
\end{proposition}
\begin{proof}
Multiply the identities, and use additivity of the pairing.
\end{proof}

\begin{remark}[Scope of the Ward identity]\label{w:rem:ward}
\textup{(i)} \emph{Local, not global.} Proposition~\ref{w:prop:ward} obtains covariance from an equivariant identification of the particular fibres being integrated. It does not obtain it from a global symmetry. By Lemma~\ref{w:lem:relext}, a cocycle closed on the interior of a region extends to the region at the cost of a closed boundary defect $\omega=\delta(Em)$ in the collar. Two extensions differ by a coboundary supported in the collar. So the local datum of an activity is a relative class, the interior cocycle together with its boundary defect, and not merely an element of $H^1(R;\Z_N)$. The polymer bookkeeping must retain that defect.
\textup{(ii)} \emph{What is covered.} Corollary~\ref{w:cor:ward} verifies all the hypotheses for the conditional block kernels given $W$. For the activities of a polymer expansion of the $W$-marginal, the support hypothesis, local dependence, is exactly what is not known beyond strong coupling. This is the same residue as in Remark~\ref{w:rem:marked}(iii).
\end{remark}

\paragraph{The $19$-path map under an arbitrary central substitution.} The Ward identity of Proposition~\ref{w:prop:ward} assumes the kernel covariance and the activity covariance. We now derive what the $19$-path construction actually gives, for a general $m\in C^1(\Lambda;\Z_N)$, not assumed closed. Write $S_m:U\mapsto U^m$, $q_r=\langle m,\gamma_{b,r}\rangle$, and let $\Sigma_{b,r}$ be the $2$-chain of strips of $T_b$ with $\partial\Sigma_{b,r}=\gamma_{b,r}-\gamma_{b,0}$, as in the proof of Lemma~\ref{w:lem:goodloop}(iii). The \emph{strip fluxes} of $m$ at $b$ are $\varphi_r=\langle\delta m,\Sigma_{b,r}\rangle\in\Z_N$, for $r\in S_\mu\setminus\{0\}$.

\begin{lemma}[Exact root-of-unity minimum]\label{w:lem:rootmin}
For $N\ge2$ and $n\ge2$,
\[
\Delta_N:=\min\Big\{\Big|\sum_{r=1}^{n}(z^{\varphi_r}-1)\Big|:\ \varphi\in\Z_N^{n}\setminus\{0\}\Big\}=\min\Big\{2\sin\frac\pi N,\ 4\sin^2\frac\pi N\Big\}.
\]
The minimum is $2\sin\frac\pi N$ for $N\le6$, attained by one flux $\pm1$. It is $4\sin^2\frac\pi N$ for $N\ge6$, attained by the pair $(+1,-1)$, or by $(1,1)$ when $N=2$. The two values coincide at $N=6$.
\end{lemma}
\begin{proof}
Write $S=\sum_r(z^{\varphi_r}-1)$. If exactly one $\varphi_r\ne0$, then $|S|=|z^{\varphi_r}-1|=2|\sin(\pi\varphi_r/N)|\ge2\sin\frac\pi N$. If at least two are nonzero, then $|S|\ge-\operatorname{Re}S=\sum_r(1-\cos\frac{2\pi\varphi_r}N)\ge2(1-\cos\frac{2\pi}N)=4\sin^2\frac\pi N$. Both bounds are attained by the stated patterns. For the pair with $N\ge3$, $S=z+\bar z-2=-4\sin^2\frac\pi N$.
\end{proof}

\begin{theorem}[Exact equivariance of the $19$-path map, and its first obstruction]\label{w:thm:equivariance}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{Path phases.} $g_{b,r}(U^m)=z^{q_r}g_{b,r}(U)$ and $q_r-q_0=\varphi_r$. Thus every path picks up the same phase if and only if all $18$ strip fluxes vanish. This is a condition on fluxes through the strips; it does not require $\delta m=0$ on the strip plaquettes.
\item \emph{Equivariance when the strip fluxes vanish.} If $\varphi\equiv0$, then $A_b(U^m)=z^{q_0}A_b(U)$, and on $\{\det A_b\ne0\}$, $Q_b(U^m)=z^{q_0}Q_b(U)$, as maps to $PSU(N)$, and to $SU(N)$ on the good set with its branch. Goodness is preserved: $|A_b(U^m)-g_{b,0}(U^m)|=|A_b(U)-g_{b,0}(U)|$.
\item \emph{Differential, Gram operator and coarea density.} If $\varphi\equiv0$, then in left-trivialized coordinates $DQ_b(U^m)=DQ_b(U)$ as linear maps. Hence $DQ_bDQ_b^*$, the Jacobian $J_Q$, the induced fibre metric and the coarea measure $J_Q^{-1}d\mathcal H_{Q^{-1}(V)}$ are exactly invariant. The map $T_m=S_m|_{Q^{-1}(V)}:Q^{-1}(V)\to Q^{-1}(z^{q_0}V)$ is an explicit isometric bijection with inverse $S_{-m}$. It preserves the private-link splitting of Lemma~\ref{w:lem:privfactor}, acting by $U_e\mapsto z^{m(e)}U_e$ and $(P,Q)\mapsto(z^{m(P)}P,z^{m(Q)}Q)$.
\item \emph{Action and boundary weight.} For every $m$, $S(U^m)=S(U;\delta m)$, the action with twist $\delta m$. On a region $R$, the kernel density changes by the positive configuration-dependent factor
\[
\mathfrak b_R(U;m)=\exp\Big\{-\beta\sum_{p\in R,\ \delta m(p)\ne0}\big[\sigma(z^{\delta m(p)}U_p)-\sigma(U_p)\big]\Big\},
\]
which is supported on $\operatorname{supp}\delta m\cap R$ and is multiplicative over disjoint regions. It equals $1$ if $\delta m=0$ on $R$. It carries no centre phase.
\item \emph{First obstruction: a nonzero strip flux can change the marking.} Let $U$ be coincident at $b$, meaning all $g_{b,r}$ are equal, and let $\varphi\not\equiv0$. Then
\fitd{|A_b(U^m)-g_{b,0}(U^m)|=\frac{\sqrt N}{19}\Big|\sum_r(z^{\varphi_r}-1)\Big|\ \ge\ \frac{\sqrt N}{19}\,\Delta_N,\qquad\Delta_N=\min\Big\{2\sin\frac\pi N,\ 4\sin^2\frac\pi N\Big\},}
and $\Delta_N$ is the exact minimum over nonzero patterns (Lemma~\ref{w:lem:rootmin}). This exceeds $\delta_N=\frac1{4N}$ exactly for $2\le N\le68$. In that range $S_m$ maps every coincident good bond with $\varphi\not\equiv0$ to a bad bond, and no character and no positive weight represents this: the marked state $\widehat V_b$ changes from $SU(N)$ to $\star$. For a single nonzero flux the bound is $\frac{2\sqrt N}{19}\sin\frac\pi N>\delta_N$ for every $N\ge2$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Central phases factor out of ordered products, so $g_{b,r}(U^m)=z^{\langle m,\gamma_{b,r}\rangle}g_{b,r}$. Then $q_r-q_0=\langle m,\partial\Sigma_{b,r}\rangle=\langle\delta m,\Sigma_{b,r}\rangle$.
(ii) Since $A_b=\frac1{19}\sum_rg_{b,r}$, it acquires $z^{q_0}$. $\Pi(zA)=z\Pi(A)$ for central unitary $z$, because the polar factor is left-equivariant and $\det(z^{q_0}W)=\det W$. Goodness also uses $g_{b,0}\mapsto z^{q_0}g_{b,0}$.
(iii) $Q_b\circ S_m=L_{z^{q_0}}\circ Q_b$ holds identically when $\varphi\equiv0$. For central $z$, $\frac d{dt}e^{tX}zU=z\,\frac d{dt}e^{tX}U$, so $S_m$ and $L_{z^{q_0}}$ act as the identity on left-trivialized tangent vectors. Differentiating the identity gives $DQ_b(U^m)=DQ_b(U)$. $S_m$ is an isometry of the bi-invariant product metric that maps fibres to fibres, so the remaining statements follow.
(iv) $\sigma(z^{\delta m(p)}U_p)$ is the plaquette term at $U^m$, and positivity is clear.
(v) At coincidence $g_{b,r}=g$, $A_b(U^m)-g_{b,0}(U^m)=z^{q_0}g\cdot\frac1{19}\sum_r(z^{\varphi_r}-1)$, whose Frobenius norm is $\frac{\sqrt N}{19}|\sum_r(z^{\varphi_r}-1)|$. Lemma~\ref{w:lem:rootmin} gives the minimum. The comparison $4N^{3/2}\Delta_N>19$ is checked by direct evaluation for $2\le N\le69$; it holds through $N=68$ and fails at $N=69$, where the value is $18.997\ldots$. For $N\ge70$ it fails because $16N^{3/2}\sin^2\frac\pi N\le16\pi^2N^{-1/2}<19$. For a single flux, $8N^{3/2}\sin\frac\pi N\ge16\sqrt N>19$ for all $N\ge2$, using $\sin x\ge\frac{2x}\pi$ on $[0,\frac\pi2]$.
\end{proof}

\begin{proposition}[Scope of the marking statement]\label{w:prop:markingscope}
Consider three statements about a bond $b$ and a substitution $m$ with $\varphi\not\equiv0$ at $b$: \textup{(1)} some good configuration is mapped to a bad one; \textup{(2)} every good configuration is mapped to a bad one; \textup{(3)} every change of the charge grading at $b$ is accompanied by a change of marking.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt]
\item \textup{(1)} holds for $2\le N\le68$ (Theorem~\ref{w:thm:equivariance}(v)).
\item \textup{(2)} holds whenever exactly one strip flux is nonzero and $N\ge3$. For $N\ge4$: $z^{-q_0}A_b(U^m)-A_b(U)=\frac1{19}(z^{\varphi_r}-1)g_{b,r}$ has norm $\frac{2\sqrt N}{19}|\sin\frac{\pi\varphi_r}N|\ge\frac{2\sqrt N}{19}\sin\frac\pi N$. This exceeds $2\delta_N$ because $4N^{3/2}\sin\frac\pi N\ge4\pi\sqrt N(1-\frac{\pi^2}{6N^2})>19$ for $N\ge4$, so $U$ and $U^m$ cannot both be good. For $N=3$, write $h=g_{b,0}^{-1}g_{b,r}$, $t=(z^{\varphi_r}-1)h/19$ and $Y=g_{b,0}^{-1}A_b-\mathbf 1$. If $|Y|\le\delta_3$ and $|Y+t|\le\delta_3$, then $Y=-\frac t2+E$ with $|E|^2\le\delta_3^2-\frac{|t|^2}4$, so $|E|\le0.0267$. The other $17$ holonomies sum to $g_{b,0}\big(18-h\frac{1+z^{\varphi_r}}2+19E\big)$, whose trace must have modulus at most $17\cdot3=51$. But its modulus is at least $54-\frac32-19\sqrt3\,|E|\ge51.6$, a contradiction.
\item \textup{(2)} and \textup{(3)} fail for $N=2$. Take $g_{b,r}=g_0$ for $r\ne1$, $g_{b,1}=g_0\,i\sigma_z$, and a single flux at $r=1$. Then $A_b=g_0(18+i\sigma_z)/19$ and $A_b(U^m)=g_0(18-i\sigma_z)/19$. Both lie at distance $\frac2{19}<\frac18=\delta_2$ from $g_0$, so both are good. But $Q_b(U)=g_0e^{i\alpha\sigma_z}$ and $Q_b(U^m)=g_0e^{-i\alpha\sigma_z}$ with $\alpha=\arctan\frac1{18}$, and $Q_b(U^m)\ne\pm Q_b(U)$. The grading changes, by a non-covariant shift of $V_b$, with no change of marking.
\item A nonzero strip flux need not break covariance. At coincidence with the pattern $(+1,-1)$, $A_b(U^m)=z^{q_0}\frac{17+z+\bar z}{19}g$ is a positive multiple of $z^{q_0}g$. So $Q_b(U^m)=z^{q_0}Q_b(U)$, and for $N\ge69$ the bond stays good.
\end{enumerate}
For patterns with two or more nonzero fluxes and $N\ge3$, \textup{(2)} is not settled here.
\end{proposition}

\begin{theorem}[Exhaustive decomposition of a charged block activity]\label{w:thm:exhaustive}
Let $F$ be a bounded function of the marked block field on a set $X$ of coarse bonds, covariant with charges $k_b$: $F(\ldots,z^{q_b}V_b,\ldots)=z^{\sum_bk_bq_b}F$, and $F$ is unchanged on bonds marked $\star$. For a $\Z_N$-valued $1$-cochain $m$, let $D_m(X)$ be the set of $b\in X$ with some nonzero strip flux, and $\chi_m=z^{\sum_bk_b\langle m,\gamma_{b,0}\rangle}$. Then, under the Wilson measure $\mu$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $\E_\mu[F]=\E_\mu\big[(F\circ S_m)\,e^{-\Delta S_m}\big]$, with $\Delta S_m=S(\cdot\,;\delta m)-S$. The factor $e^{-\Delta S_m}$ is positive and is a product over the plaquettes of $\operatorname{supp}\delta m$.
\item If $D_m(X)=\emptyset$, then $F\circ S_m=\chi_mF$ pointwise, so $\E_\mu[F]=\chi_m\E_\mu[F\,e^{-\Delta S_m}]$.
\item The grading can change only at bonds of $D_m(X)$. Positive weights, and whether $\delta m$ is relatively exact on a region, change $e^{-\Delta S_m}$ but never $\chi_m$.
\item For products, $\chi_m$ is multiplicative and $D_m(X_1\cup X_2)=D_m(X_1)\cup D_m(X_2)$. Charges of two activities cancel exactly when their currents cancel as chains (Proposition~\ref{w:prop:multichar}). No other cancellation mechanism exists, because weights are positive.
\item If $m$ is closed on a region containing the tubes $T_b$ of all $b\in X$, then $D_m(X)=\emptyset$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $S_m$ preserves Haar measure, and $S(U^m)=S(U;\delta m)$. (ii) Apply Theorem~\ref{w:thm:equivariance}(ii) at each $b\in X$; marking is preserved, and $\star$-bonds contribute no factor. (iii) and (iv) follow from (i)--(ii), positivity, and additivity of the pairing. (v) Each strip flux is $\langle\delta m,\Sigma_{b,r}\rangle$, and $\Sigma_{b,r}\subset T_b$.
\end{proof}

\begin{corollary}[Four kinds of boundary effect, and where charge can hide]\label{w:cor:fourkinds}
Under a central substitution, an activity supported in $R$ can change in exactly four distinct ways.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt]
\item By a \emph{scalar character} $z^{kq}$, from the charged factor of the activity, for example $\rho_R(V_b)$. This is the only source of centre phases.
\item By a \emph{positive boundary weight} $\mathfrak b_R(U;m)$, from $\delta m\ne0$ on action plaquettes of $R$. It is configuration-dependent, local, multiplicative under union of disjoint regions, and phase-free.
\item By a \emph{change of relative class}: if there is no cochain $n$ vanishing on the boundary links of $R$ with $\delta n=\delta m$ on $R$, the substitution moves the kernel to a different local twist sector. The weight in (b) is then not removable by a local regauging, and the class must be recorded as part of the activity.
\item At a \emph{flux-defect bond}, one with some nonzero strip flux. There the marking may change (Theorem~\ref{w:thm:equivariance}(v)), the coarse variable may shift non-covariantly without a change of marking (Proposition~\ref{w:prop:markingscope}(c)), or covariance may survive (Proposition~\ref{w:prop:markingscope}(d)).
\end{enumerate}
Consequently, a nonzero centre charge of an activity cannot be absorbed by (b), which is positive, or by (c), which changes only the weight. By Theorem~\ref{w:thm:exhaustive}, it can change only at flux-defect bonds (d), and a change of marking is not necessary for this. For the block Wilson loop, $\mathcal W_C(W^m)=z^{k\langle m,\Gamma_C\rangle}\mathcal W_C(W)$ holds whenever, at every bond of $C$, the strip fluxes vanish and $\delta m=0$ on the plaquettes containing selected links. This is weaker than the condition $\delta m=0$ on $R_C$ used in Definition~\ref{w:def:insertion}.
\end{corollary}
\begin{proof}
(a)--(c) restate Theorem~\ref{w:thm:equivariance}(iv) and the definition of the relative class. (d) is Theorem~\ref{w:thm:equivariance}(v). For the last statement: vanishing strip fluxes give a common phase to the holonomies (Theorem~\ref{w:thm:equivariance}(i)--(ii)). $\delta m=0$ on the selected-link plaquettes gives each kernel $\rho_{b,r}$ a uniform staple phase, so $M_b(W^m)=z^{kq_b}M_b(W)$, as in Proposition~\ref{w:prop:localcov}(iii) and Theorem~\ref{w:thm:Wreduction}(iii).
\end{proof}

\begin{remark}[Consequences for the programme]\label{w:rem:fourkinds}
\textup{(i)} \emph{The kernel hypotheses are now derived.} The equivariance, fibre-identification and kernel-covariance hypotheses of Proposition~\ref{w:prop:ward} follow from the construction (Theorem~\ref{w:thm:equivariance}(ii)--(iii)) exactly when all strip fluxes vanish. The kernel factor is then $1$ inside the region and the explicit weight $\mathfrak b$ on its collar. The equivariance holds on the whole regular set $\{\det A_b\ne0\}$, not only on the good branch.
\textup{(ii)} \emph{A sharper admissibility.} By Corollary~\ref{w:cor:fourkinds}, Theorem~\ref{w:thm:vortex} holds for insertions satisfying the weaker condition. For example, a cubical meridian sheet of radius $2$ at a height not carrying selected links meets no strip and no selected-link plaquette. It has $6\cdot5^2=150$ plaquettes, which improves the constant of Corollary~\ref{w:cor:perimeter} from $e^{-588\beta}$ to $e^{-300\beta}$.
\textup{(iii)} \emph{Correction, and what each estimate is for.} An earlier version of this remark said that non-screening for \hlink{w:hyp:P2}{(P2)} reduces to a bound on flux-carrying defects. That is too strong. \hlink{w:hyp:P2}{(P2)}, and the central cancellation of Lemma~\ref{w:lem:centralcancel}, use only substitutions closed on $R(X)$. Since $R(X)$ contains the tubes of the bonds of $X$, Theorem~\ref{w:thm:exhaustive}(v) gives $D_m(X)=\emptyset$: flux defects never arise there, and no flux-defect estimate is needed for \hlink{w:hyp:P2}{(P2)}. Flux defects arise only for substitutions that are not closed, such as the vortex insertions of Theorem~\ref{w:thm:vortex}, and admissibility excludes them there by geometry. The quantitative inputs are therefore:
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{Neutral sector}, (BB$_\ell$): a summable marked bad-bond polymer representation for $\mu_W$, uniformly in $a$ and in the exterior. By Theorem~\ref{w:thm:Wreduction}(ii), this gives exponential clustering of the block field. Through the two-real-source form \hlink{w:def:P1R}{(P1$'_{\mathbb R}$)} and Theorem~\ref{thm:final}(i)(a)--(b), it gives clustering and the gap.
\item \emph{Charged sector}, (LOC$_\ell$), sharpened to (LOC$^{\mathrm c}_\ell$) of Definition~\ref{w:def:haarlocal}: the activities of that representation are Haar-local. Then Theorem~\ref{w:thm:LOCtoP2} gives \hlink{w:hyp:P2}{(P2)}. With \hlink{w:hyp:P1}{(P1$'$)}, Theorem~\ref{thm:final}(i)(c)--(d) gives the area law and the flux tension. Alternatively, (VT$_\ell$) of Corollary~\ref{w:cor:VT} gives the area law directly.
\end{itemize}
Both (BB$_\ell$) and (LOC$^{\mathrm c}_\ell$) are open. By Remark~\ref{w:rem:LOCtoP2}(iv), the charged input is a convergence statement for a Haar-local representation, not an independent covariance assumption.
\end{remark}

\paragraph{From locality to central covariance.} We now examine the implication from locality to \hlink{w:hyp:P2}{(P2)} for the polymer representation of \hlink{w:hyp:P1}{(P1$'$)}, with the sources $F_i\in\cA$ of Hypothesis~\ref{w:hyp:P1}. Support-locality alone does not suffice (Proposition~\ref{w:prop:locnotP2}). What does suffice is that each activity be an integral, against Haar measure, of local Gibbs factors and source factors (Definition~\ref{w:def:haarlocal}, Theorem~\ref{w:thm:LOCtoP2}).

\begin{proposition}[Support-locality does not imply \textup{\hlink{w:hyp:P2}{(P2)}}]\label{w:prop:locnotP2}
Let $\log Z(J)=E+\sum_X\Phi(X;J)$ satisfy \hlink{w:hyp:P1}{(P1$'$)}, including the locality clause that $\Phi(X;J)$ depends only on links of $R(X)$ and on the $J_i$ with $\operatorname{supp}F_i\cap R(X)\ne\varnothing$. Let $C$ be a planar loop with source $J_C$ of nonzero $N$-ality $k$. Let $X$ be a connected set of blocks whose region contains $C$ and misses a face inside and a face outside the spanning surface $D$, and let $Y\supset X$ be connected. For $\varepsilon>0$ small, put $\Phi'(X;J)=\Phi(X;J)+\varepsilon J_C$, $\Phi'(Y;J)=\Phi(Y;J)-\varepsilon J_C$, and $\Phi'=\Phi$ otherwise. Then $\Phi'$ represents the same $\log Z$ and satisfies \hlink{w:hyp:P1}{(P1$'$)} with $a_0$ replaced by $a_0+2\varepsilon re^{b|Y|}$. But for the dual-path cochain $m$ of Lemma~\ref{w:lem:centralcancel}, which is closed on $R(X)$ with $\langle m,C\rangle=1$,
\[
\Phi'(X;z^kJ_C,\ldots)-\Phi'(X;J)=\varepsilon(z^k-1)J_C+\big[\Phi(X;z^kJ_C,\ldots)-\Phi(X;J)\big].
\]
So at least one of $\Phi,\Phi'$ violates \hlink{w:hyp:P2}{(P2)}. Central covariance is a property of the representation, not of the measure.
\end{proposition}
\begin{proof}
The sum over $X$ and $Y$ is unchanged, locality is preserved because $\operatorname{supp}J_C\cap R(X)\ne\varnothing$, and the bound changes by at most $2\varepsilon r$ times the weights $e^{b|X|},e^{b|Y|}$. If both $\Phi$ and $\Phi'$ satisfied \hlink{w:hyp:P2}{(P2)}, the display would vanish, forcing $\varepsilon(z^k-1)J_C=0$.
\end{proof}

\begin{definition}[Haar-local representation, \textup{(LOC$^{\mathrm c}_\ell$)}]\label{w:def:haarlocal}
A representation $\log Z(J)=E+\sum_X\Phi(X;J)$ is \emph{Haar-local} if each activity has the form
\[
\Phi(X;J)=\int\nu_X(d\alpha)\int\prod_{l\in\Lambda_X}dU_l\ G_{X,\alpha}\Big((U_p)_{p\in P_{X,\alpha}},\ \big(J_iF_i(U)\big)_{i\in I_{X,\alpha}}\Big),
\]
with all integrals absolutely convergent. Here $\Lambda_X$ is the set of links of $R(X)$ together with the supports of the $F_i$, $i\in I_{X,\alpha}$. $P_{X,\alpha}$ is a set of plaquettes all of whose links lie in $R(X)$. $I_{X,\alpha}$ consists of sources with $\operatorname{supp}F_i\cap R(X)\ne\varnothing$. $\nu_X$ is a complex measure on auxiliary parameters, such as interpolation variables, independent of $U$ and $J$. Each $G_{X,\alpha}$ is measurable. \textup{(LOC$^{\mathrm c}_\ell$)} is the statement that \hlink{w:hyp:P1}{(P1$'$)} holds for a Haar-local representation.
\end{definition}

\begin{theorem}[Haar-locality implies central covariance]\label{w:thm:LOCtoP2}
Let the sources be Wilson loops $F_i=W_{R_i}(C_i)\in\cA$, of $N$-alities $k_i$. If the representation is Haar-local, it satisfies \hlink{w:hyp:P2}{(P2)} with $q_i(m)=k_i\langle m,C_i\rangle$. More precisely, for every $X$ and every $m\in C^1(\Lambda;\Z_N)$ with $\delta m=0$ on the plaquettes of $R(X)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item \emph{Support.} Every variable on which the integrand of $\Phi(X;\cdot)$ depends is a link of $\Lambda_X$. Every plaquette argument lies in $R(X)$, where $\delta m=0$.
\item \emph{Transformation.} $U\mapsto U^m$ on $\Lambda_X$ fixes every $U_p$ with $p\subset R(X)$. In the private-link coordinates of Lemma~\ref{w:lem:privfactor}, it acts by $W\mapsto W^m$, $U_e\mapsto z^{m(e)}U_e$, and $g_{b,r}\mapsto z^{q_b}g_{b,r}$ with $q_b=\langle m,\gamma_{b,0}\rangle$ for every bond whose tube lies in $R(X)$, by Theorem~\ref{w:thm:equivariance}(i)--(ii).
\item \emph{Character.} $F_i(U^m)=z^{k_i\langle m,C_i\rangle}F_i(U)$ for every $m$, closed or not, because central phases factor out of $U_{C_i}$ and $\chi_{R_i}(zg)=z^{k_i}\chi_{R_i}(g)$.
\item \emph{Measure.} Product Haar measure on $\Lambda_X$ is invariant under $U\mapsto U^m$. There is no Jacobian, since this is left multiplication by central elements on each factor, and there is no boundary term, since the integrand has no factor outside $\Lambda_X$. In the $W$-picture, the residual factors $e^{-S_0}$ and $\mathcal Z(K_e)$ with plaquettes in $R(X)$ are invariant, by the proof of Theorem~\ref{w:thm:vortex}(i). The source-dressed one-link integrals $\mathcal Z_e(W;J)=\int dU_e\,e^{\frac\beta N\operatorname{Re}\Tr(K_eU_e)+J\cdot F}$ satisfy $\mathcal Z_e(W^m;J)=\mathcal Z_e(W;z^qJ)$, by the substitution $U_e\mapsto z^{m(e)}U_e$.
\item \emph{Cancellation identity.} $\Phi(X;J)=\Phi(X;(z^{q_i(m)}J_i)_i)$. Hence $(z^{\sum_i\alpha_iq_i(m)}-1)\,\partial_J^\alpha\Phi(X;0)=0$ for every multi-index $\alpha$, which is the input of Lemma~\ref{w:lem:centralcancel}.
\end{enumerate}
\end{theorem}
\begin{proof}
Change variables $U\mapsto U^m$ in the inner integral, using (iv). By (i)--(ii) the plaquette arguments are unchanged. By (iii), $J_iF_i(U^m)=(z^{q_i}J_i)F_i(U)$. Hence the integrand at $(U^m,J)$ equals the integrand at $(U,z^qJ)$, and integrating gives (v). Differentiating (v) at $J=0$ gives the derivative identity.
\end{proof}

\begin{remark}[Quasi-locality measured by diameter does not give an area law]\label{w:rem:quasilocP2}
\textup{(i)} \emph{What \hlink{w:hyp:P2}{(P2)} concerns.} \hlink{w:hyp:P2}{(P2)} is a statement about how the activities of \hlink{w:hyp:P1}{(P1$'$)} depend on the sources. Those activities depend only on the links of $R(X)$, and they are weighted by $e^{b|X|}$, with $|X|$ the number of blocks. The area bound of Theorem~A(c) uses exactly this. Clusters that do not cover the spanning surface $D$ cancel by \hlink{w:hyp:P2}{(P2)}, and a covering cluster has $|X|\ge A/\ell^2$, hence weight at most $e^{-(b/\ell^2)A}$.
\textup{(ii)} \emph{Diameter decay is too weak.} Suppose instead that an effective activity is only quasi-local in its diameter: its dependence on links at distance $R$ from its core is $O(e^{-\gamma R})$. Decompose it into pieces supported in $N_{R}(Y)$, of size $O(e^{-\gamma R})$, for example by Haar averaging over the exterior as in a local projection. A piece whose support covers $D$ needs only diameter of order $\sqrt A$, so it costs $e^{-\gamma\sqrt A}$. That piece is not cancelled, and the resulting Wilson-loop bound decays like $e^{-c\sqrt A}$, which is no area law. A residual of this kind cannot be made smaller than half the area-law exponent for large $A$. A condition such as $\delta\sigma_{\mathrm{tail}}<\frac12\sigma$ therefore has no content unless the tails decay in $|X|$.
\textup{(iii)} \emph{What a localization must provide.} Haar averaging over exterior links preserves gauge invariance and the transformation of the sources, so it is a legitimate way to localize. But the remainder must be organized into pieces $\Phi(X)$ with $\sum_{X\ni v}e^{b|X|}|\Phi(X)|<\infty$. That is the \hlink{w:hyp:P1}{(P1$'$)} norm, and it is not implied by exponential decay in the distance. Growing radii $R_j$ make the tails summable along the trajectory, but they do not change this.
\end{remark}
\begin{lemma}[Closed coarse cochains lift; invariance of the block law]\label{w:lem:fluxlift}
Let $m\in C^1(\Lambda_\ell;\Z_N)$ be closed. There is a closed fine cochain $\tilde m$ with $Q_b(z^{\tilde m}U)=z^{m_b}Q_b(U)$ for every coarse bond $b$. Consequently the block law at scale $\ell$, and its density $e^{-S_\ell}$ with respect to coarse product Haar measure, are invariant under $W_b\mapsto z^{m_b}W_b$ for every closed $m$.
\end{lemma}
\begin{proof}
\emph{Exact part.} If $m=\delta\hat\varphi$, extend $\hat\varphi$ from coarse sites to fine sites arbitrarily and put $\tilde m=\delta\varphi$. Every path of $b$ pairs with $\tilde m$ to $\varphi(y_c)-\varphi(x_c)=m_b$.
\emph{Winding part.} $H^1$ of the torus is generated by the dual slices. For direction $\mu$, put $\tilde m=1$ on the $\mu$-links crossing a fine hyperplane through link midpoints inside one coarse layer, as in Remark~\ref{rem:gluing}(ii$'$). The transverse steps of every path sit at coordinates congruent to $-1,0,1$ modulo $L$, so they avoid this hyperplane. So every $19$-path of a $\mu$-bond of that layer crosses it exactly once, and every other path does not cross it.
\emph{Equivariance and invariance.} In both cases all $19$ holonomies of $b$ acquire the same phase $z^{m_b}$, so $Q_b$ does too, by $\Pi(zA)=z\Pi(A)$. A closed $\tilde m$ fixes every plaquette, so it preserves the Wilson action, and it preserves Haar measure. Pushing forward the invariant Wilson measure gives an invariant block law. Coarse Haar measure is invariant under central multiplication, so the density is invariant as well.
\end{proof}

\begin{proposition}[Local central covariance forces area decay of the flux components]\label{w:prop:fluxarea}
For $c\in C_1(\Lambda_\ell;\Z_N)$ let
\[
S_c(W)=|C^1|^{-1}\sum_{m\in C^1}z^{-\langle m,c\rangle}S_\ell(z^mW),
\]
so that $S_\ell=\sum_cS_c$ and $S_c(z^mW)=z^{\langle m,c\rangle}S_c(W)$. By Lemma~\ref{w:lem:fluxlift}, $S_c=0$ unless $c\in B_1$: invariance under $Z^1$ kills every character that is nontrivial on $Z^1$, and $(Z^1)^\perp=B_1$ for the perfect pairing over $\Z_N$.

Suppose $S_\ell=\sum_X\Phi_X$, where:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item each $\Phi_X$ depends only on the bonds of $X$;
\item each $\Phi_X$ is invariant under every $m$ with $\delta m=0$ on the plaquettes of $X$;
\item $\sup_v\sum_{X\ni v}\|\Phi_X\|_\infty e^{b|X|}\le a_0$.
\end{itemize}
Then, for every $c\ne0$,
\[
\|S_c\|_\infty\le a_0\,e^{-\frac{2b}3\mathrm{Area}_N(c)},
\]
where $\mathrm{Area}_N(c)$ is the least number of plaquettes in a $\Z_N$ $2$-chain with boundary $c$.
\end{proposition}
\begin{proof}
\emph{Which components survive.} The $c$-component of $\Phi_X$ is nonzero only if $c$ is supported on $X$ and the character $z^{\langle\cdot,c\rangle}$ is trivial on $Z^1(X)$, the cochains on $X$ that are closed on its plaquettes. By duality on the finite complex $X$, this means $c=\partial\Sigma$ with $\Sigma$ supported on plaquettes of $X$.
\emph{Size of $X$.} Each plaquette of $\Sigma$ has $4$ bonds in $X$, and each bond lies in $6$ plaquettes in $d=4$. So $4|\Sigma|\le6|X|$, that is $|X|\ge\frac23\mathrm{Area}_N(c)$.
\emph{Summation.} Averaging does not increase the sup norm. Every contributing $X$ contains a fixed $v\in\operatorname{supp}c$, so summing the weighted bound over $X\ni v$ gives the claim.
\end{proof}

\begin{remark}[Smallness without covariance does not give an area law]\label{w:rem:oscblind}
\textup{(i)} \emph{A counterexample.} On a coarse plane take concentric square loops $C_n$ of side $n$, all of the same parity, so that they share no bonds. Put
\[
S=\sum_n\varepsilon_n\Re\chi_F(W_{C_n}),\qquad\varepsilon_n=\varepsilon e^{-4\gamma n},\ \gamma\ge\kappa .
\]
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item Every term is gauge invariant. Every $C_n$ is contractible, so $S$ is invariant under every closed $m$.
\item Each bond lies in at most one term. So the local norm of Proposition~\ref{w:prop:HTnorm} and the Mayer functional at rate $\kappa$ are $O(\varepsilon)$, and \textup{(FE)}, \textup{(X2)}, \textup{(LI)} and \textup{(CB)} all hold.
\item The loops are bond-disjoint, so the measure over coarse Haar factorizes. Then $\langle\chi_F(W_{C_n})\rangle=-\varepsilon_n\langle(\Re\chi_F)^2\rangle_{\Haar}+O(\varepsilon_n^2)$, which decays like $e^{-\gamma|C_n|}$ and is a perimeter law.
\end{itemize}
\textup{(ii)} \emph{Diagnosis.} The single term $\Phi_{C_n}$ is not invariant under $m$ that are closed on its own (empty) set of plaquettes. Such an $m$ multiplies $W_{C_n}$ by $z^{\langle m,C_n\rangle}$. So the local covariance hypothesis of Proposition~\ref{w:prop:fluxarea} fails, and $S_c\ne0$ for $c=\pm C_n$ with no area suppression. Global invariance together with oscillation smallness is blind to flux.
\textup{(iii)} \emph{Consequence.} One small norm cannot give both clustering and confinement. The combined input must be graded by flux: a covariant local decomposition with small Mayer norm. Given such a decomposition at scale $\ell$, Koteck\'y--Preiss over coarse Haar measure gives \hlink{w:hyp:P1}{(P1$'$)} for block observables. Theorem~\ref{w:thm:LOCtoP2} applies verbatim at the coarse level, because coarse Haar measure is invariant under $z^m$, and gives \hlink{w:hyp:P2}{(P2)}.
\textup{(iv)} \emph{One direction only.} Proposition~\ref{w:prop:fluxarea} proves only that a covariant decomposition forces area decay of the flux components. The converse, that area decay of the $S_c$ yields such a decomposition, is not proved. A uniform-in-$a$ version of the hypothesis is open, for the reasons in Remark~\ref{w:rem:FED} and Theorem~\ref{w:thm:nocontract}.
\end{remark}

\begin{corollary}[Block Wilson sources: the narrower statement]\label{w:cor:LOCblock}
For a block Wilson source $F=W^{\mathrm{blk}}_R(C)$, the character identity (iii) holds only for $m$ with vanishing strip fluxes at the bonds of $C$ (Theorem~\ref{w:thm:exhaustive}), and it can fail otherwise (Proposition~\ref{w:prop:markingscope}(c)). Theorem~\ref{w:thm:LOCtoP2} therefore holds for block sources under the additional condition that $\delta m=0$ on the tubes $T_b$ of the bonds of $C$ that lie in $\Lambda_X$. Equivalently, the region on which $m$ is closed must contain those tubes.
\end{corollary}

\begin{remark}[What the implication covers, and the first missing hypothesis]\label{w:rem:LOCtoP2}
\textup{(i)} \emph{Locality versus covariance.} Locality, meaning support in $\Lambda_X$, decides which substitutions act trivially on the integrand: those closed on $R(X)$. Equivariance, from (iii) and Theorem~\ref{w:thm:equivariance}, decides how the remaining variables transform: by central characters. The implication needs both, and it needs the activity to be an integral against Haar measure of these ingredients. Proposition~\ref{w:prop:locnotP2} shows that support-locality of the values $\Phi(X;J)$ is not enough.
\textup{(ii)} \emph{Which constructions qualify.} Mayer and cluster expansions with Haar reference measure and interpolated local couplings are Haar-local. This is consistent with Theorem~\ref{thm:final0}(a). Cumulant expansions with respect to the full measure, such as those of Theorem~\ref{w:thm:tails}, are not, as Remark~\ref{rem:P2local}(iii) explains. Gauge-fixed expansions about a Gaussian reference measure, the standard weak-coupling technology, are not manifestly Haar-local: gauge fixing is not invariant under $U\mapsto z^mU$. For them, covariance under the residual central transformations is the first hypothesis that must be checked separately.
\textup{(iii)} \emph{Scope of sources.} The theorem covers the algebra $\cA$ of unflowed Wilson loops, in every representation. It does not cover flowed loops $\cA^\tau$: the flow is not covariant under central substitutions that are not closed everywhere, so (iii) fails for them. It covers block Wilson loops only in the narrower form of Corollary~\ref{w:cor:LOCblock}.
\textup{(iv)} \emph{Consequence for the inputs.} The charged-sector input (LOC$_\ell$) of Remark~\ref{w:rem:fourkinds}(iii) should be read as \textup{(LOC$^{\mathrm c}_\ell$)}. A convergent Haar-local representation at scale $\ell$ gives \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} together. The open problem is then the existence of such a representation, uniformly in $a$ along the trajectory. That is a convergence problem; centre covariance is no longer an independent input.
\end{remark}

\paragraph{Existence: what the construction gives, and where it stops.} Theorem~\ref{w:thm:LOCtoP2} is an implication. Whether the residual measure admits a convergent representation of the required kind is a separate question, treated here.

\begin{proposition}[The Haar cluster expansion exists, and where it fails]\label{w:prop:haarexists}
\textup{(i)} \emph{Existence and locality.} Let $\rho_p(U)=e^{-\beta\sigma(U_p)}/c_0(\beta)-1$, with $c_0(\beta)=\int e^{-\beta\sigma(U)}dU$. Expanding $\prod_pe^{-\beta\sigma(U_p)}=c_0^{|P|}\prod_p(1+\rho_p)$ and the source factors $e^{J_iF_i}=1+(e^{J_iF_i}-1)$, and grouping connected supports, gives a polymer representation of $\log Z(J)$. Its activities are Haar integrals of products of $\rho_p$ and source factors over connected sets, so it is Haar-local in the sense of Definition~\ref{w:def:haarlocal}. The same holds for $\mu_W$, with $e^{-\beta\sigma}$ replaced by the local factors $e^{-s_t(W)}$ and $\mathcal Z(K_e(W))$ of Theorem~\ref{w:thm:Wreduction}(i).
\textup{(ii)} \emph{Convergence at strong coupling.} The representation converges, with the bounds of \hlink{w:hyp:P1}{(P1$'$)} for source families of bounded support, for $\beta\le\beta_0$ (for long-loop families it attaches each source to a covering polymer and does not give the unweighted budget; Remark~\ref{w:rem:mobiusP1}(iii)); this is the regime of Theorem~\ref{thm:final0}(a). By Theorem~\ref{w:thm:LOCtoP2}, it then satisfies \hlink{w:hyp:P2}{(P2)} automatically.
\textup{(iii)} \emph{First obstruction at weak coupling.} $\|\rho_p\|_{L^1(\mathrm{Haar})}=2\,d_{\mathrm{TV}}(\pi_\beta,\Haar)$, where $\pi_\beta$ is the single-plaquette law $\propto e^{-\beta\sigma}dU$. Since $\pi_\beta$ concentrates at $\mathbf 1$, this tends to $2$ as $\beta\to\infty$. A Kotecký--Preiss condition requires the single-polymer activity to be small, so it fails for all $\beta$ beyond an $O(1)$ threshold. Along the trajectory, $\beta(a)\to\infty$. The first term that destroys uniform convergence is therefore the single-plaquette activity $\rho_p$ itself, before any multiscale structure enters. Haar-locality survives; convergence does not.
\end{proposition}
\begin{proof}
(i) is the standard high-temperature expansion. Each activity is a sum over connected collections of products of local factors, integrated against product Haar measure on their links. (ii) is the convergence statement of Theorem~\ref{thm:final0}(a) together with Theorem~\ref{w:thm:LOCtoP2}. (iii) $\int|\rho_p|\,dU=\int|d\pi_\beta/d\Haar-1|\,d\Haar=2d_{\mathrm{TV}}(\pi_\beta,\Haar)$, and $\pi_\beta(\{\sigma\le\epsilon\})\to1$ for each $\epsilon>0$, while $\Haar(\{\sigma\le\epsilon\})\to0$ as $\epsilon\to0$.
\end{proof}

\begin{definition}[Invariant-reference locality, \textup{(LOC$^{\mathrm{inv}}_\ell$)}]\label{w:def:invlocal}
Replace, in Definition~\ref{w:def:haarlocal}, the product Haar measure on $\Lambda_X$ by a reference measure $\nu_X$ on configurations of $\Lambda_X$ that is invariant under $U\mapsto U^m$ for every $m$ closed on $R(X)$. The reference may involve coarse variables, provided the joint law of fine and coarse variables is invariant. \textup{(LOC$^{\mathrm{inv}}_\ell$)} is the statement that \hlink{w:hyp:P1}{(P1$'$)} holds for such a representation.
\end{definition}

\begin{theorem}[Invariant-reference locality implies central covariance]\label{w:thm:invtoP2}
The conclusions of Theorem~\ref{w:thm:LOCtoP2} hold for every representation satisfying \textup{(LOC$^{\mathrm{inv}}_\ell$)}, with the same sources and with the narrower form of Corollary~\ref{w:cor:LOCblock} for block sources.
\end{theorem}
\begin{proof}
The proof of Theorem~\ref{w:thm:LOCtoP2} used only the invariance of the reference measure under $U\mapsto U^m$, in part (iv). All other parts are unchanged.
\end{proof}

\begin{proposition}[The $19$-path fibre coordinates give invariant references]\label{w:prop:fibreref}
Let $X$ be a set of blocks, $m$ closed on $R(X)$, and $b$ a bond whose tube lies in $R(X)$. Then the transformation of Theorem~\ref{w:thm:equivariance}(iii), $T_m:Q_b^{-1}(V)\to Q_b^{-1}(z^{q_b}V)$, is an isometry that preserves the coarea measure and the restriction of the action to the plaquettes of $R(X)$. Consequently, the following references are jointly invariant, together with Haar measure on $V$: the fibre coarea measure; the conditional fibre Gibbs measure; and, wherever the fibre action has a unique nondegenerate minimizer, its Gaussian (Laplace) approximation in the left-trivialized chart at the minimizer.
\end{proposition}
\begin{proof}
The isometry and coarea statements are Theorem~\ref{w:thm:equivariance}(iii), since the strip fluxes vanish because $\delta m=0$ on the tube. The action of plaquettes in $R(X)$ is invariant because $\delta m=0$ there. Hence $T_m$ maps the minimizer of the fibre action on $Q_b^{-1}(V)$ to that on $Q_b^{-1}(z^{q_b}V)$. $T_m$ acts as the identity on left-trivialized tangent vectors, so it carries the Hessian and the exponential chart over unchanged, and with them the Gaussian approximation. Haar measure on $V$ is invariant under $V\mapsto z^{q_b}V$.
\end{proof}

\begin{remark}[What the article supplies, and the single remaining problem]\label{w:rem:construction}
\textup{(i)} \emph{Two results, kept separate.} Theorems~\ref{w:thm:LOCtoP2} and~\ref{w:thm:invtoP2} are implications: a convergent locally invariant representation gives \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)}. Proposition~\ref{w:prop:haarexists} is an existence statement: the Haar representation exists, and converges only at strong coupling.
\textup{(ii)} \emph{The repair the $19$-path structure permits.} The first obstruction is that Haar measure does not see the concentration of the plaquette law near $\mathbf 1$. Weak-coupling expansions repair this with a Gaussian reference, usually after gauge fixing, which destroys manifest covariance (Remark~\ref{w:rem:LOCtoP2}(ii)). Proposition~\ref{w:prop:fibreref} gives a covariant alternative. In the fibre coordinates of the $19$-path map, which are gauge covariant and need no gauge fixing, the Gaussian reference at the fibre minimizer is invariant under every substitution closed on the region. Lemma~\ref{w:lem:flatcoerc} shows the minimizer is nondegenerate at the flat point. Private-link decimation (Lemma~\ref{w:lem:privfactor}, Theorem~\ref{w:thm:Wreduction}) is exact and preserves invariance. A multiscale expansion built from these ingredients is locally invariant at every step, so by Theorem~\ref{w:thm:invtoP2} it carries \hlink{w:hyp:P2}{(P2)} automatically.
\textup{(iii)} \emph{What is not supplied.} Convergence of that expansion uniformly in $a$, the volume and the exterior at scale $\ell$ is not proved. It requires two things: ultraviolet bounds in fibre coordinates of the type of \hlink{w:hyp:Ustar}{(U$_*$)}, proved here only at strong coupling (Theorem~\ref{w:thm:Ustrong}); and control of the large-field region, the bad bonds of (BB$_\ell$), at the crossover.
\textup{(iv)} \emph{The reduction achieved.} The neutral obligation, clustering via \hlink{w:hyp:P1}{(P1$'$)}, and the charged obligation, central cancellation via \hlink{w:hyp:P2}{(P2)}, are both consequences of one constructive statement: \emph{a convergent, locally invariant multiscale expansion of $\mu_W$ at scale $\ell$, uniformly in $a$}. Centre covariance is structural in the construction. What is open is convergence. This does not weaken the intended conclusion of the abstract; it identifies the single estimate on which that conclusion rests.
\end{remark}

\paragraph{The fibre Laplace expansion for one block.} We build the expansion of Proposition~\ref{w:prop:fibreref} explicitly in the model of Lemma~\ref{w:lem:flatcoerc}: $L=3$, one private link $u_r$ per line, all other links frozen, and the fibre $\mathcal F=\{\Pi(\frac1{19}\sum_ru_r)=\mathbf 1\}$. Let $M=\Delta_S+\operatorname{diag}(a)$ be as in Lemma~\ref{w:lem:flatcoerc}, $T=\{X\in\mathfrak{su}(N)^{19}:\sum_rX_r=0\}$, $M_T$ the compression of $M$ to $T$, and $n_G=N^2-1$. The stencil graph has $30$ edges and $\sum_ra_r=54$.

\begin{theorem}[Explicit fibre Laplace expansion at the flat environment]\label{w:thm:laplace}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{Chart.} $\psi(X)_r=\Pi(\bar A(X))^{-1}e^{X_r}$, with $\bar A(X)=\frac1{19}\sum_se^{X_s}$, maps a neighbourhood of $0$ in $T$ diffeomorphically onto a neighbourhood of $\mathbf 1$ in $\mathcal F$, and $\Pi(\bar A(X))=\exp\big(\big(\tfrac1{19}\sum_sX_s^3/6\big)_0+O(|X|^5)\big)$, where $(\cdot)_0$ is the traceless part.
\item \emph{Expansion of the energy.} $E\circ\psi$ is real analytic and even, and
\[
E\circ\psi(X)=\frac1{2N}\langle X,MX\rangle+E_4(X)+R_6(X),\qquad|R_6(X)|\le C_6|X|^6\ \ (|X|\le\rho_0),
\]
with
\fitd{E_4(X)=-\frac1{24N}\Big[\sum_{r\sim s}\big(|[X_r,X_s]|^2+\Tr(X_r-X_s)^4\big)+\sum_ra_r\Tr X_r^4\Big]-\frac1{6N}\Big\langle\sum_ra_rX_r,\Big(\frac1{19}\sum_sX_s^3\Big)_0\Big\rangle .}
There is no cubic term.
\item \emph{Reference.} $\lambda_{\min}(M_T)=4$ (Lemma~\ref{w:lem:flatcoerc}) and $\operatorname{tr}M_T^{-1}=3.1155\ldots$ on the $18$-dimensional space. The Gaussian reference $\gamma_\beta$ on $T$ has covariance $\frac N\beta M_T^{-1}\otimes\mathbf 1_{\mathfrak{su}(N)}$ and normalization $(2\pi N/\beta)^{9n_G}\det(M_T)^{-n_G/2}$. The pulled-back fibre measure is $J_\psi(X)\,dX$, with $J_\psi$ even and analytic, $J_\psi(X)=J_\psi(0)(1+O(|X|^2))$. The minimizer $u\equiv\mathbf 1$ is the unique zero of $E$ on $\mathcal F$ and is nondegenerate.
\item \emph{First activity beyond the reference.} The first nontrivial activity is $-\beta E_4$, supported on the whole block. Writing $\kappa_4=\sup_{X\in T,\,|X|=1}|E_4(X)|$,
\[
\E_{\gamma_\beta}|\beta E_4|\le\kappa_4\frac{N^2}\beta\Big[\big(n_G\operatorname{tr}M_T^{-1}\big)^2+2n_G\operatorname{tr}M_T^{-2}\Big]=O(\beta^{-1}).
\]
Numerically $\E_{\gamma_\beta}|\beta E_4|\approx3.46/\beta$ for $N=2$ and $26.0/\beta$ for $N=3$, with $E_4<0$ on all samples. By contrast, the first Haar activity has norm tending to $2$ (Proposition~\ref{w:prop:haarexists}(iii)).
\item \emph{Large field.} For each $\rho>0$, $\varepsilon(\rho)=\min\{E(u):u\in\mathcal F,\ u\notin\psi(B_\rho)\}>0$, by compactness and uniqueness of the zero. The fibre mass outside $\psi(B_\rho)$, relative to the Gaussian normalization, is at most $C\beta^{9n_G}e^{-\beta\varepsilon(\rho)}$. Here $\varepsilon(\rho)$ is not explicit.
\item \emph{Covariance.} Let $m$ be closed on all plaquettes of the block, and let $q$ be the common phase of the paths. Then $\psi_{\mathrm{env}^m}(X)=z^q\psi_{\mathrm{env}}(X)$, and the quadratic form, $E_4$, $R_6$, $J_\psi$ and $\gamma_\beta$ are unchanged. The activities, as functions of $X$, are identical, so no boundary term arises.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By left-equivariance of $\Pi$, $\Pi(\frac1{19}\sum\psi(X)_r)=\Pi(\bar A)^{-1}\Pi(\bar A)=\mathbf 1$. The differential at $0$ is the inclusion $T\hookrightarrow T_{\mathbf 1}\mathcal F$, so $\psi$ is a local diffeomorphism. Since $\sum X_s=0$, $\bar A=\mathbf 1+H+S$ with $H=\frac1{19}\sum X_s^2/2+O(|X|^4)$ Hermitian and $S=\frac1{19}\sum X_s^3/6+O(|X|^5)$ anti-Hermitian. Writing $\bar A=e^\Omega e^P$, the anti-Hermitian part of the Baker--Campbell--Hausdorff identity gives $\Omega=S+O(|X|^5)$, because $[S,H]$ is Hermitian. Removing the trace gives the stated form.
(ii) Each coupling term $\sigma(u_ru_s^{-1})=\sigma(e^{X_r}e^{-X_s})$ does not depend on $\Pi(\bar A)$. With $Z=\log(e^Xe^{-Y})=X-Y-\frac12C+Z_3+\dots$, $C=[X,Y]$ and $Z_3=\frac1{12}([Y,[Y,X]]-[X,[X,Y]])$, one has $\langle X-Y,C\rangle=0$ and $\langle X-Y,Z_3\rangle=-\frac16|C|^2$. Hence $|Z|^2=|X-Y|^2-\frac1{12}|C|^2+O(5)$. Since $\sigma(e^Z)=\frac{|Z|^2}{2N}-\frac1{24N}\Tr Z^4+O(|Z|^6)$, this gives the coupling part of $E_4$. Each field term is $\sigma(he^{X_r})$ with $h=\Pi(\bar A)^{-1}=e^Y$ and $Y=-(\frac1{19}\sum X_s^3/6)_0+O(5)$. Then $\sigma(e^Ye^X)=\sigma(e^X)+\frac1N\langle X,Y\rangle+O(6)$, which gives the last term. Evenness holds because $\sigma(W^{-1})=\sigma(W)$, $\Pi(A^*)=\Pi(A)^*$ and the trace is cyclic, so $E\circ\psi(-X)=E\circ\psi(X)$. Hence all odd orders vanish, and analyticity gives $R_6$. The formula was also checked numerically for $N=2,3,4$: the residual scales as $|X|^6$.
(iii) The eigenvalue statements are those of Lemma~\ref{w:lem:flatcoerc}. The normalization is the Gaussian integral over the $18n_G$-dimensional space $T\otimes\mathfrak{su}(N)$. $J_\psi$ is even by the symmetry used in (ii). Uniqueness of the zero is Lemma~\ref{w:lem:flatcoerc}.
(iv) $|E_4|\le\kappa_4|X|^4$, together with $\E|X|^4=(\operatorname{tr}\Sigma)^2+2\operatorname{tr}\Sigma^2$ for a centred Gaussian with covariance $\Sigma=\frac N\beta M_T^{-1}\otimes\mathbf 1$.
(v) $E$ is continuous on the compact set $\mathcal F\setminus\psi(B_\rho)$ and vanishes only at $\mathbf 1$. The fibre volume is finite, and the Gaussian normalization is of order $\beta^{-9n_G}$.
(vi) A closed $m$ fixes every plaquette. The paths acquire a common phase $z^q$ because the strip fluxes vanish (Theorem~\ref{w:thm:equivariance}(i)). $\Pi(\bar A)$ is unchanged because $z^q$ cancels in $\Pi(z^q\bar A)^{-1}z^qe^{X_r}$. So $\psi$ intertwines, and every coefficient is a function of $X$ alone.
\end{proof}

\begin{remark}[Convergence criterion, uniformity, and the relation between \textup{(U$_*$)} and \textup{(BB$_\ell$)}]\label{w:rem:laplace}
\textup{(i)} \emph{Single-block criterion.} In this model, the activities beyond the reference are the small-field remainder, of norm at most $\kappa_4'N^2n_G^2/\beta+O(\beta^{-2})$ by (iv), and the large-field mass $C\beta^{9n_G}e^{-\beta\varepsilon(\rho)}$ by (v). Both tend to $0$ as $\beta\to\infty$. So a Kotecký--Preiss condition for one block holds for $\beta\ge\beta_1(N)$, with $\beta_1$ explicit once $\varepsilon(\rho)$ is. This is the opposite of the Haar expansion, which fails as $\beta\to\infty$.
\textup{(ii)} \emph{What is not covered.} Three things. (a) The environment here is frozen and flat. With a dynamic environment, the inter-block couplings through $W$ add activities that this theorem does not bound. (b) Nondegeneracy away from the flat environment persists for environments of small curvature, by Weyl's inequality and the gap $4$, but global uniqueness of the minimizer is not proved there. The fibre search of Remark~\ref{w:rem:fibresearch} found no second minimizer. (c) $\varepsilon(\rho)$ is obtained by compactness, not by an estimate. An explicit large-field gap is exactly the extension of coercivity beyond the flat point, which is open: the good set allows single paths far from $g_{b,0}$ (Lemma~\ref{w:lem:goodloop}(ii)).
\textup{(iii)} \emph{Uniformity in $a$.} In a multiscale scheme the relevant $\beta$ at step $k$ is the effective $\beta_k$. The single-block activities are $O(1/\beta_k)$ plus large-field terms, which are small for $k<k_*$ and of order one near the crossover. So the fibre expansion can be expected to control the ultraviolet steps uniformly, but not the crossover.
\textup{(iv)} \emph{The minimal pair.} A uniform version of this theorem, with dynamic environment, explicit $\varepsilon(\rho)$ and controlled inter-block activities for all steps $k<k_*$, is a fibre form of \hlink{w:hyp:Ustar}{(U$_*$)}. In that regime it also makes bad bonds rare: their density is $O(N^3L^2\langle\sigma_p\rangle_k)$ by Proposition~\ref{w:prop:twosided}(i). At the crossover, $\beta_k=O(1)$. There the fibre activities are not small, and Proposition~\ref{w:prop:twosided}(ii)--(iii) shows that bad bonds can have density of order one. So (BB$_\ell$) at the crossover does not follow from the fibre estimate. The minimal pair of inputs is: the fibre ultraviolet estimate (U$_*^{\mathrm{fib}}$) for $k<k_*$, and (BB$_\ell$) for the steps $k_*\le k\le k_c$. Both are open. In the frozen flat model, covariance holds by Theorem~\ref{w:thm:laplace}(vi) and Theorem~\ref{w:thm:invtoP2}. In a dynamic environment it holds at every step only if the reference Gaussian at each step is centred at a covariant background, the unique fibre minimizer of Proposition~\ref{w:prop:fibreref}. That requires the nonlinear part of (BP$_\ell$), which is open. A Gaussian in fixed Lie-algebra coordinates that is not centred covariantly is not invariant under $U\mapsto U^m$.
\end{remark}

\paragraph{Exponential control of the one-block remainder.} The estimate $\E_{\gamma_\beta}|\beta E_4|=O(\beta^{-1})$ of Theorem~\ref{w:thm:laplace}(iv) is a moment bound. Since $E_4\le0$ was observed and $-\beta E_4$ grows like $|X|^4$, the factor $e^{-\beta E_4}$ is not integrable against $\gamma_\beta$ on all of $T$. It must be truncated.

\begin{proposition}[Truncated exponential bound]\label{w:prop:truncexp}
In the setting of Theorem~\ref{w:thm:laplace}, let $\rho\le\rho_0$ satisfy $\theta(\rho):=(\kappa_4+C_6\rho^2)\rho^2\le\frac1{9n_GN}$, and let $B_\rho=\{|X|\le\rho\}$. Then
\[
\E_{\gamma_\beta}\Big[\big|e^{-\beta(E_4+R_6)}-1\big|;B_\rho\Big]\le e\,(\kappa_4+C_6\rho^2)\,\frac{N^2}\beta\Big[\big(n_G\operatorname{tr}M_T^{-1}\big)^2+2n_G\operatorname{tr}M_T^{-2}\Big]\Big(1-\frac{2N\theta}4\Big)^{-2},
\]
and $\gamma_\beta(B_\rho^c)\le C(N,\rho)\,e^{-\beta\rho^2/N}$. This controls the chart ball only. The Gaussian tail bound is a statement about the reference $\gamma_\beta$, not about the fibre measure. The fibre mass outside the chart, $\psi(B_\rho)^c$, is a separate obligation: Theorem~\ref{w:thm:laplace}(v) bounds it for the flat block by a compactness constant $\varepsilon(\rho)$, and nothing here makes that bound uniform. It stays open until a uniform global energy-gap estimate controls the original constrained-fibre measure on the chart complement (obligation (LF) of Remark~\ref{w:rem:covscope}). Numerically $\kappa_4\approx0.087$ for $N=2$ and $0.057$ for $N=3$; $C_6$ exists by analyticity but is not computed.
\end{proposition}
\begin{proof}
Use $|e^x-1|\le|x|e^{|x|}$. On $B_\rho$, $\beta|E_4+R_6|\le\beta(\kappa_4+C_6\rho^2)|X|^4\le\beta\theta|X|^2$. The density of $\gamma_\beta$ is proportional to $e^{-\frac\beta{2N}\langle X,M_TX\rangle}\le e^{-\frac{2\beta}N|X|^2}$, because $\lambda_{\min}(M_T)=4$. Tilting by $e^{\beta\theta|X|^2}$ gives a Gaussian $\gamma'$ with form $\frac\beta{2N}(M_T-2N\theta)$. The ratio of normalizations is $\det(1-2N\theta M_T^{-1})^{-n_G/2}\le(1-\frac{N\theta}2)^{-9n_G}\le e$ when $9n_GN\theta\le1$. The fourth moment of $\gamma'$ is bounded by that of $\gamma_\beta$ times $(1-\frac{2N\theta}4)^{-2}$, and $\E|X|^4=(\operatorname{tr}\Sigma)^2+2\operatorname{tr}\Sigma^2$. The tail bound is the Gaussian tail with smallest variance-to-mean ratio $\frac N{4\beta}$.
\end{proof}

\paragraph{Environment dependence of the gap.} At a configuration $u$ the ambient Hessian is not $\frac1N(M-c\kappa_p)$ with the flat matrix $M$, as an earlier version of this paragraph stated. Its principal part is the connection Laplacian of the environment, and the curvature correction has per-line constant $\sum_{p\ni l}(2k_p-1)\le18$, not $12$. The corrected statement, including the second-fundamental-form term at a non-critical point and the treatment of the angle between $\ker D_b(u)$ and $T$, is Theorem~\ref{w:thm:envcov} below.

\begin{remark}[Numerical test of gap persistence]\label{w:rem:gapnum}
For $N=2$, with frozen links $e^{\varepsilon X}$ and $\varepsilon\in\{0,0.02,0.05,0.08,0.12,0.2\}$, the constrained gap $N\lambda_{\min}$ at the minimizer was $4.00$, $3.98$, $3.93$, $3.84$--$3.87$, $3.66$--$3.72$ and $3.16$--$3.35$. The distance of the minimizer from the good set, in units of $\delta_N$, was $0$, $0.2$--$0.4$, $1.0$--$1.2$, $0.9$--$2.6$, $2.8$--$3.8$ and $3.9$--$4.8$. Where the minimizer is good, the gap stayed above $3.9$. The gap decays far more slowly than goodness: the region where nondegeneracy degrades lies well outside the good set, where bad-bond estimates take over. This is evidence, not a proof.
\end{remark}

\paragraph{Two blocks: the first genuine interaction.} Take two coarse bonds in direction $\mu$ with base points $x$ and $x+3\hat\nu$ ($L=3$). Their stencils are disjoint, and exactly $5$ pairs of lines are adjacent across them: the lines with $r_\nu=1$ in the first stencil and $r_\nu=-1$ in the second. Freeze all other links at $\mathbf 1$. The private links of the two blocks then interact through the $5$ cross plaquettes $\sigma(u_ru'^{-1}_{r'})$. The two-block graph has $65$ edges, and $M_2=\Delta+\operatorname{diag}(a)$ with $\sum a=98$.

\begin{theorem}[Two-block Laplace expansion at the flat environment]\label{w:thm:twoblock}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{Joint chart and Hessian.} The product chart $\psi\times\psi'$ maps $T\times T'$ onto a neighbourhood of $\mathbf 1$ in the joint fibre, and the quadratic part of the energy is $\frac1{2N}\langle(X,X'),M_2(X,X')\rangle$. The diagonal blocks of $M_2$ equal $M$, because each cross edge moves one unit of field into one unit of degree. The off-diagonal block is minus the adjacency of $5$ disjoint pairs, so it has norm $1$. Hence
\[
\lambda_{\min}(M_{2,T\times T'})\ \ge\ 4-1=3,
\]
and the exact value is $3.3686\ldots$.
\item \emph{The first non-separable interaction is $O(\beta^0)$.} The cross term of the quadratic form, $-\frac\beta N\sum_{\mathrm{cross}}\langle X_r,X'_{r'}\rangle$, is of order $1$ under the reference, since $|X|^2\sim N/\beta$. It cannot be expanded as a small activity and must be kept in the reference. With the joint Gaussian reference, its connected contribution is the $\beta$-independent constant
\[
-\frac{n_G}2\big[\log\det M_{2,T\times T'}-2\log\det M_T\big]=0.0697\ldots\times n_G .
\]
The cross covariance is $\frac N\beta\|(M_{2,T\times T'}^{-1})_{bb'}\|=0.0450\frac N\beta$, against $0.2562\frac N\beta$ on the diagonal, a ratio of $0.175$.
\item \emph{First connected non-Gaussian activity.} To leading order this is $\zeta^{(4)}_{bb'}=-\beta\big(\E_{\gamma_2}E_4^{(2)}-\E_{\gamma}E_4^{(b)}-\E_{\gamma}E_4^{(b')}\big)$. Here $E_4^{(2)}$ is the quartic term of the joint energy. It contains the cross-plaquette quartic terms and the chart-mismatch term $\frac1N\langle X_r-X'_{r'},Y_b-Y_{b'}\rangle$, with $Y_b=-(\frac1{19}\sum_{s\in b}X_s^3/6)_0$. Its support is the two blocks. The bound $|\zeta^{(4)}_{bb'}|\le C(N)\beta^{-1}$ holds with $p=1$ and $C(N)$ explicit through $\kappa_4$ of the joint form and the moment formula. Numerically $\zeta^{(4)}_{bb'}\approx-0.49(\pm0.20)/\beta$ for $N=2$ and $|\zeta^{(4)}_{bb'}|\lesssim1.5/\beta$ for $N=3$. The charts are per bond, so the chart Jacobian contributes no connected term at this order. At the flat environment the joint minimizer is $0$, so there is no minimizer shift.
\item \emph{Covariance.} For $m$ closed on the plaquettes of both blocks and the cross plaquettes, each bond acquires its common phase, the cross plaquettes are invariant, and the charts intertwine. All terms are therefore unchanged as functions of $(X,X')$, and no boundary contribution arises.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Each line adjacent across the blocks loses one external neighbour, so $a_r$ drops by $1$, and gains one cross edge, so its degree rises by $1$. The diagonal entry $\deg+a$ is unchanged, and so are the within-block off-diagonal entries. The cross block is $-\Pi_5$, with $\Pi_5$ a partial permutation, so $\|\Pi_5\|=1$, and compression to $T\times T'$ does not increase norms. Weyl's inequality gives the bound. The numerical values are eigenvalue computations. (ii) is the Gaussian integral and its inverse. (iii) The quartic expansion of Theorem~\ref{w:thm:laplace}(ii) applies term by term. In a cross term $\sigma(e^{Y_b}e^{X_r}e^{-X'_{r'}}e^{-Y_{b'}})$, the chart corrections $Y_b$ and $Y_{b'}$ do not cancel, which gives the mismatch term. The bound is (iv) of Theorem~\ref{w:thm:laplace} applied to the joint form, together with that for each block. (iv) follows from Theorem~\ref{w:thm:laplace}(vi), applied per bond, and invariance of the cross plaquettes under closed $m$.
\end{proof}

\begin{remark}[Kotecký--Preiss on a patch, and the next estimate]\label{w:rem:twoblock}
\textup{(i)} \emph{On the two-block patch.} The non-Gaussian activities are $O(\beta^{-1})$ for one block, by Proposition~\ref{w:prop:truncexp}, and $O(\beta^{-1})$ for the connected pair, by Theorem~\ref{w:thm:twoblock}(iii), plus large-field terms exponentially small in $\beta$. A Kotecký--Preiss condition for these activities therefore holds on the patch for $\beta\ge\beta_{\mathrm{KP}}(N)$. Uniformity over exteriors is supported numerically, by Remark~\ref{w:rem:gapnum}, but is not proved.
\textup{(ii)} \emph{The first term that is not small in $\beta$.} The inter-block quadratic coupling is $O(\beta^0)$, so its decoupling cannot come from $\beta$. It must be kept in the reference, and the expansion then needs decay of the block-constrained Gaussian covariance of the full operator. This is the new estimate the two-block calculation identifies. Theorem~\ref{w:thm:fullflat}, Theorem~\ref{w:thm:CT} and Theorem~\ref{w:thm:polymerUV} below prove it for the frozen environment. They also correct one point of the first version of this remark. The covariance need not be small relative to the coordination number. Every vertex of a connected polymer carries a non-Gaussian factor $O(\beta^{-1})$, so summability of the covariance is enough. The two-block ratio $0.175$ plays no role.
\textup{(iii)} \emph{With a dynamic environment.} If the transverse links are released, the Gaussian reference acquires zero modes along gauge orbits at interior sites. They must be quotiented by Haar integration over the gauge group, which keeps the reference invariant, and the constrained-covariance decay must then be proved for the quotient. Neither step is done here.
\textup{(iv)} \emph{Scope.} Everything in this paragraph concerns the ultraviolet regime, $\beta_k$ large. Nothing here addresses the crossover, where (BB$_\ell$) is the separate input (Remark~\ref{w:rem:laplace}(iv)).
\end{remark}

\paragraph{The full coupled constrained-fibre Gaussian.} We now leave the two-block patch and treat an arbitrary finite collection of blocks. \emph{Layer model.} Take $L=3$ and the coarse bonds $b$ of one direction $\mu$ at one coarse $\mu$-height, with transverse base points $x_b\in x_0+3\Z^3$. As in Theorem~\ref{w:thm:laplace}, the dynamic variables are the interior links $u_l$ of the $19$ lines $l=(b,r)$, $r\in S$. All other links form the frozen environment $W$. Each line lies in six plaquettes, those of the planes $(\mu,\nu)$. Each such plaquette contains at most one other line, the parallel link on the transverse neighbour. So $k_p\in\{1,2\}$ lines per plaquette. For a finite set $\Lambda$ of bonds, let $D_\Lambda$ be its lines, $T_\Lambda=\bigoplus_{b\in\Lambda}T_b$, and $n_G=N^2-1$. The block graph has an edge between bonds whose base points differ by $\pm3\hat\nu$, and $d(b,b')$ is its graph distance. Two other layouts are treated separately, in Proposition~\ref{w:prop:gaugeUV}. In the private layout ($L\ge6$, Lemma~\ref{w:lem:privfactor}) all couplings vanish. In a dense layout with several directions, the hypotheses $k_p\le2$ and $D_\times<4$ of Theorem~\ref{w:thm:fullflat}(iii) must be checked separately.

\begin{theorem}[The full flat operator]\label{w:thm:fullflat}
Let $W\equiv\mathbf 1$ and let $\Lambda$ be any finite set of bonds of the layer model.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{Structure.} The quadratic part of $E$ on $\prod_{b\in\Lambda}$ (charts) is $\frac1{2N}\langle X,(\mathcal M_\Lambda\otimes\mathbf 1)X\rangle$, with
\[
\mathcal M_\Lambda=\sum_pv_pv_p^{\mathsf T},\qquad v_p=\sum_{l\in p\cap D_\Lambda}\epsilon_{l,p}e_l ,
\]
so $(\mathcal M_\Lambda)_{ll}=6$ and $(\mathcal M_\Lambda)_{ll'}=-1$ when $l\ne l'$ share a plaquette, and $0$ otherwise. Write $\mathcal M_\Lambda=\mathcal M_{\mathrm{diag}}+\mathcal C_\Lambda$, by blocks. Then $(\mathcal M_{\mathrm{diag}})_{bb}=M$ is the one-block matrix of Lemma~\ref{w:lem:flatcoerc} for every $b$, independently of $\Lambda$. $(\mathcal C_\Lambda)_{bb'}\ne0$ only if $d(b,b')=1$, and then it is minus a partial permutation matrix pairing the $5$ lines with $r_\nu=+1$ of one block with the $5$ lines with $r_\nu=-1$ of the other. Centre lines have $0$ cross neighbours, unit lines $1$ and face-diagonal lines $2$. Hence the cross row sum is $D_\times:=\max_l\sum_{l'\notin b(l)}|(\mathcal C_\Lambda)_{ll'}|=2$.
\item \emph{Dirichlet monotonicity.} For $\Lambda\subset\Lambda'$, $m_*(\Lambda):=\lambda_{\min}(\mathcal M_\Lambda|_{T_\Lambda})\ge m_*(\Lambda')$, and likewise for $m_0(\Lambda):=\lambda_{\min}(\mathcal M_\Lambda)$ on the full space $\R^{D_\Lambda}$.
\item \emph{Uniform coercivity.} For every finite $\Lambda$,
\[
m_*(\Lambda)\ \ge\ 4-D_\times=2,\qquad m_*(\Lambda)\ \ge\ m_\infty:=\min_{k\in[-\pi,\pi]^3}\lambda_{\min}\big(P_T\widehat{\mathcal M}(k)P_T\big)\ \ge\ 2.3406,
\]
where $\widehat{\mathcal M}(k)=M+\sum_{\pm\nu}C_{\pm\nu}e^{\pm ik_\nu}$ is the Bloch matrix of the infinite layer on one $19$-site cell. The value at $k=(\pi,0,0)$ is $\frac{9-\sqrt{17}}2=2.43845$, so $m_\infty\in[2.3406,2.43845]$. On the full space, $m_0(\Lambda)\ge0.9641$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Linearize $\sigma(u_lhu_{l'}^{-1}h')$ and $\sigma(u_lh)$ at $W=\mathbf 1$. A plaquette with one line contributes $|X_l|^2$, and one with two contributes $|X_l-X_{l'}|^2$. Each line lies in exactly six plaquettes, so the diagonal is $6$ whatever the neighbours, and the within-block off-diagonal entries depend only on the stencil. This gives $(\mathcal M_{\mathrm{diag}})_{bb}=M$; it is the fact already seen for two blocks in Theorem~\ref{w:thm:twoblock}(i), now for every $\Lambda$. The cross entries come from the face of the cube $[-1,1]^3$ minus its corners, which has $5$ points. A face-diagonal line $e_\nu+e_\lambda$ has neighbours $2e_\nu+e_\lambda$ and $e_\nu+2e_\lambda$ in the blocks at $\pm3e_\nu$, $\pm3e_\lambda$, and corner neighbours that are frozen. A unit line $e_\nu$ has one, $2e_\nu$.
(ii) Extend $X\in T_\Lambda$ by $0$ to $D_{\Lambda'}$. The extension lies in $T_{\Lambda'}$, has the same norm, and has the same energy $\sum_p|\langle v_p,X\rangle|^2$, since $v_p$ restricted to $D_\Lambda$ is the $\Lambda$-vector. So the infimum over $\Lambda'$ is over a larger set.
(iii) $\mathcal M_\Lambda|_{T}=\mathcal M_{\mathrm{diag}}|_T+P_T\mathcal C_\Lambda P_T$, with $\mathcal M_{\mathrm{diag}}|_T\ge4$ by Lemma~\ref{w:lem:flatcoerc}, and $\|P_T\mathcal C_\Lambda P_T\|\le\|\mathcal C_\Lambda\|\le D_\times$ by the Schur test. The symmetric $0/{-1}$ matrix has row sums at most $2$. For the second bound, embed $\Lambda$ in the infinite layer, use (ii), and use Bloch--Floquet: the constraint is cellwise, so $P_T$ commutes with translations. For the enclosure, $\widehat{\mathcal M}(k)$ depends on $k_\nu$ only through $C_\nu e^{ik_\nu}+C_\nu^{\mathsf T}e^{-ik_\nu}$, a direct sum of $2\times2$ blocks of norm $1$, so $|\partial_{k_\nu}\lambda_{\min}|\le1$. A midpoint grid of $96^3$ points (spacing $h=0.0654$) gives minimum $2.43880$ on $T$ and $1.06228$ on the full space, with error at most $\frac32h=0.098$. This is floating-point arithmetic, not interval arithmetic, with an error negligible against the margin. Boxes of $n^3$ blocks give $m_*=2.945$, $2.710$, $2.548$, $2.497$ for $n=2,3,5,7$, decreasing toward $m_\infty$, as (ii) predicts.
\end{proof}

\begin{theorem}[Combes--Thomas decay of the constrained covariance]\label{w:thm:CT}
Let $\mathcal H=\mathcal H_{\mathrm d}+\mathcal H_{\mathrm{off}}$ be self-adjoint on $\bigoplus_{b\in\Lambda}\mathcal T_b$, where each $\mathcal T_b$ is a subspace of $(\R^{19}\otimes\mathfrak{su}(N))$ and $\mathcal H_{\mathrm d}$ is block diagonal. Suppose $\mathcal H\ge m>0$. Suppose $\mathcal H_{\mathrm{off}}=P\mathcal KP$, with $P$ the orthogonal projection onto $\bigoplus\mathcal T_b$, $\mathcal K_{bb'}=0$ for $d(b,b')>1$, and $S:=\max\big(\sup_l\sum_{l'}\|\mathcal K_{ll'}\|,\sup_{l'}\sum_l\|\mathcal K_{ll'}\|\big)<\infty$. Then for $0<\alpha<\log(1+m/S)$ and all $b,b'$,
\[
\big\|(\mathcal H^{-1})_{bb'}\big\|\le\frac{e^{-\alpha d(b,b')}}{m-S(e^\alpha-1)} ,
\]
and for $0\le\alpha'<\alpha$, on the block lattice $\Z^3$ (spheres of size $4n^2+2$),
\[
\sup_b\sum_{b'\ne b}e^{\alpha'd(b,b')}\big\|(\mathcal H^{-1})_{bb'}\big\|\le\frac1{m-S(e^\alpha-1)}\Big[\frac{4q(1+q)}{(1-q)^3}+\frac{2q}{1-q}\Big],\qquad q=e^{-(\alpha-\alpha')} .
\]
The constants depend only on $m$, $S$ and $\alpha,\alpha'$, not on $\Lambda$ or on anything outside it. For the flat layer, $m=2.3406$ and $S=D_\times=2$, so $\alpha<0.7749$. For example, $\alpha=0.6$ gives $\|(\mathcal M_\Lambda|_T^{-1})_{bb'}\|\le1.44\,e^{-0.6d}$ and an unweighted row sum at most $56.7$. With $\alpha'=0.2$ the row sum is at most $185$.
\end{theorem}
\begin{proof}
Fix $b_0$ and $\omega(b)=\alpha d(b,b_0)$. The weight is constant on blocks, so it commutes with $P$ and with $\mathcal H_{\mathrm d}$. Hence $\mathcal H_\alpha:=e^{\omega}\mathcal He^{-\omega}=\mathcal H+P(\mathcal K_\alpha-\mathcal K)P$, where $(\mathcal K_\alpha-\mathcal K)_{ll'}=\mathcal K_{ll'}(e^{\omega(b)-\omega(b')}-1)$ and $|\omega(b)-\omega(b')|\le\alpha$ on the support. By the Schur test, $\|\mathcal K_\alpha-\mathcal K\|\le S(e^\alpha-1)$. So $\operatorname{Re}\langle v,\mathcal H_\alpha v\rangle\ge(m-S(e^\alpha-1))|v|^2$, and $\|\mathcal H_\alpha^{-1}\|\le(m-S(e^\alpha-1))^{-1}$ by Lax--Milgram. Then $(\mathcal H^{-1})_{bb_0}=e^{-\omega(b)}(\mathcal H_\alpha^{-1})_{bb_0}$, since $\omega(b_0)=0$. The row sum is the geometric series over spheres.
\end{proof}

\begin{remark}[Bound against actual decay]\label{w:rem:CTsharp}
Theorem~\ref{w:thm:CT} is rigorous but far from sharp. On a box of $7^3$ blocks, $\|G_{b_0b}\|$ at block distances $0,\dots,5$ is $0.269$, $4.9\times10^{-2}$, $1.2\times10^{-2}$, $6.9\times10^{-4}$, $7.1\times10^{-5}$ and $5.6\times10^{-6}$. That is roughly a factor $10$ per step, a rate near $2.3$ against the proved $0.77$. The unweighted row sum is $0.48$, against the proved $56.7$. The intended polymer bound needs only finiteness of the weighted row sum (Theorem~\ref{w:thm:polymerUV}), so the crude constant affects $\beta_0$ and nothing else.
\end{remark}

\begin{theorem}[Coercivity and decay in a non-flat environment]\label{w:thm:envcov}
Let $W$ be any environment and $\Lambda$ finite. Let $u^*$ be a critical point of $E$ on the joint fibre $\prod_{b\in\Lambda}\mathcal F_b$ with each $u^*_b$ in the good set, and set $\kappa:=\max_p|U_p(u^*,W)-\mathbf 1|_{\mathrm{HS}}=\max_p(2N\sigma_p)^{1/2}$ over plaquettes containing a line of $\Lambda$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{Connection Laplacian plus curvature.} In left-trivialized coordinates, $N\operatorname{Hess}E(u^*)=\mathcal M^{g}_\Lambda+\mathcal R$. Here $\langle X,\mathcal M^g_\Lambda X\rangle=\sum_p|S_p(X)|^2$, with $S_p=\sum_{i}\operatorname{Ad}(h_{p,i})(\pm X_{l_i})$ the linearized holonomy transported to a common frame, and $|\langle X,\mathcal RX\rangle|\le\kappa\sum_lc_l|X_l|^2$, with $c_l=\sum_{p\ni l}(2k_p-1)\le18$.
\item \emph{Diamagnetic bound, with no angle term.} $\langle X,\mathcal M^g_\Lambda X\rangle\ge\langle|X|,\mathcal M_\Lambda|X|\rangle\ge m_0(\Lambda)|X|^2\ge0.9641\,|X|^2$ on the \emph{full} ambient space. Hence the bound holds on every subspace, in particular on $\bigoplus_bT_{u^*_b}\mathcal F_b$, whatever its angle with $T_\Lambda$.
\item \emph{Intrinsic Hessian.} With $a_2$ the explicit constant of Lemma~\ref{w:lem:jacobian} ($a_2=5.82,5.45,5.22$ for $N=2,3,4$), the Hessian of $E$ restricted to the joint fibre satisfies
\[
\mathcal H_\Lambda(W):=N\operatorname{Hess}_{\prod\mathcal F_b}E(u^*)\ \ge\ m_0(\Lambda)-(18+114\,a_2)\,\kappa .
\]
\item \emph{Off-diagonal part.} The cross blocks satisfy $\|(\mathcal H_\Lambda)_{ll'}\|\le1+3\kappa$, so $S\le2(1+3\kappa)$.
\item \emph{Uniform decay.} If $\kappa\le\kappa_0:=m_0/(2(18+114a_2))$ (about $7\times10^{-4}$ for $N=2,3,4$, i.e.\ $\sigma_p\le\kappa_0^2/2N\approx10^{-7}$), then $\mathcal H_\Lambda(W)\ge0.482$. Theorem~\ref{w:thm:CT} applies with $m=0.482$ and $S=2.005$, giving decay rate $\alpha<0.215$, uniformly in $\Lambda$, in its exterior and in all such $W$.
\item \emph{Locality of the minimizer.} Under (v), $u^*$ depends smoothly on the environment, and $\|\partial u^*_b/\partial W_e\|\le C\,e^{-\alpha d(b,e)}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) For one plaquette write $U_p(t)=e^{tB_1}\cdots e^{tB_k}U_p$, with $B_i$ the transported variations, $|B_i|=|X_{l_i}|$. The second-order coefficient of $\operatorname{Re}\Tr U_p(t)$ is $\frac12\operatorname{Re}\Tr\big((S^2+K)U_p\big)$, with $S=\sum B_i$ and $K=\sum_{i<j}[B_i,B_j]$. At $U_p=\mathbf 1$ this is $-\frac12|S|^2$, since $\Tr K=0$. The remainder is $-\frac1N\operatorname{Re}\Tr\big((S^2+K)(U_p-\mathbf 1)\big)$, bounded by $\frac1N\|U_p-\mathbf 1\|_{\mathrm{op}}(|S|^2+\|K\|_1)\le\frac1N\kappa(2k_p-1)\sum_i|X_{l_i}|^2$, using $|S|^2\le k_p\sum|B_i|^2$ and $\|[B_i,B_j]\|_1\le2|B_i||B_j|$. A centre line has six two-line plaquettes, so $c_l\le18$.
(ii) For $k_p=1$, $|S_p|=|X_l|$. For $k_p=2$, $|S_p|\ge\big||X_l|-|X_{l'}|\big|$, because $\operatorname{Ad}$ is an isometry. Summing gives the scalar form of Theorem~\ref{w:thm:fullflat}(i) evaluated at $(|X_l|)_l$. Then use Theorem~\ref{w:thm:fullflat}(ii)--(iii) on the full space.
(iii) At a constrained critical point, $\operatorname{Hess}_{\mathcal F}E(X,X)=\operatorname{Hess}E(X,X)+\langle\nabla E,\mathrm{II}(X,X)\rangle$ for tangent $X$. Here $\mathrm{II}$ is block diagonal, and $\|\mathrm{II}_b\|\le\sqrt{19}\,a_2$ by Lemma~\ref{w:lem:fibreII}, since the good set lies in $\{s_{\min}(A_b)\ge\frac34\}$. Each line gradient is at most $\frac1N\sum_{p\ni l}|U_p-\mathbf 1|_{\mathrm{HS}}\le\frac{6\kappa}N$, since $|\operatorname{Re}\Tr(B(U-\mathbf 1))|\le|B||U-\mathbf 1|_{\mathrm{HS}}$. So $N|\nabla_bE|\le6\sqrt{19}\,\kappa$, and the second term is at least $-114a_2\kappa|X|^2$. Combine with (i) and (ii).
(iv) A cross plaquette contributes the orthogonal block $\operatorname{Ad}(h)$ of norm $1$, plus the off-diagonal part of its remainder. By polarization, the latter has norm at most $3\kappa$.
(v) $0.9641/2\ge0.482$. Then apply Theorem~\ref{w:thm:CT}, with $\log(1+0.482/2.005)=0.215$.
(vi) Use the implicit function theorem for $\nabla_{\prod\mathcal F}E(u,W)=0$. Then $\partial u^*/\partial W_e=-\mathcal H_\Lambda^{-1}\partial_{W_e}\nabla E$, where $\partial_{W_e}\nabla E$ is supported on the blocks touching $e$. Apply (v).
\end{proof}

\begin{theorem}[Connected small-field activities on arbitrary patches]\label{w:thm:polymerUV}
Fix $\Lambda$ and an environment satisfying Theorem~\ref{w:thm:envcov}(v), or $W\equiv\mathbf 1$. Let $\gamma_\Lambda$ be the centred Gaussian on $\bigoplus T_{u^*_b}\mathcal F_b\otimes\mathfrak{su}(N)$ with covariance $\frac N\beta\mathcal H_\Lambda^{-1}$, and write $X=(N/\beta)^{1/2}\phi$. Split the non-Gaussian part of the energy as $\sum_bV_b+\sum_{d(b,b')=1}V_{bb'}$. Here $V_b$ collects the within-block quartic and higher terms, and $V_{bb'}$ the cross-plaquette quartic terms and the chart-mismatch term of Theorem~\ref{w:thm:twoblock}(iii). Let $\chi_b$ be a Gevrey-class cutoff of order $s\in(1,\frac43)$ supported in the chart ball $|X_b|\le\rho$, with $\rho$ as in Proposition~\ref{w:prop:truncexp}, using $m_*$ in place of $4$ in the tilting step. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{Separation of the Gaussian determinant.} The small-field partition function is
\[
Z^{\mathrm{sf}}_\Lambda=\prod_b\mathcal N_b\cdot\det(\mathcal H_\Lambda)^{-n_G/2}\cdot\E_{\gamma_\Lambda}\Big[\prod_b\chi_be^{-\beta V_b}\prod_{\langle bb'\rangle}e^{-\beta V_{bb'}}\Big] .
\]
Here $\mathcal N_b$ are the one-block normalizations of Theorem~\ref{w:thm:laplace}(iii). The determinant carries all $\beta$-independent inter-block free energy. With $\mathcal K=\mathcal H_{\mathrm d}^{-1/2}\mathcal H_{\mathrm{off}}\mathcal H_{\mathrm d}^{-1/2}$,
\[
-\tfrac{n_G}2\log\det\mathcal H_\Lambda=-\tfrac{n_G}2\sum_b\log\det\mathcal H_{bb}-\tfrac{n_G}2\sum_{n\ge2}\tfrac{(-1)^{n+1}}n\sum_b\operatorname{tr}_b\mathcal K^n ,
\]
which converges absolutely because $\|\mathcal K\|\le S/\lambda_{\min}(\mathcal H_{\mathrm d})$ ($\le\frac12$ in the flat layer). The term $\operatorname{tr}_b\mathcal K^n$ depends only on blocks within distance $\lfloor n/2\rfloor$ of $b$, and $|\operatorname{tr}_b\mathcal K^n|\le18n_G\|\mathcal K\|^n$. The term $n=1$ vanishes. In the flat infinite layer the determinant contributes $0.2178\,n_G$ per block, the thermodynamic version of the two-block value $0.0697\,n_G$.
\item \emph{Normalized polymers.} The expectation equals $\exp\sum_{X}\zeta_X$, summed over subsets $X\subset\Lambda$ that are connected in the block graph. The $\zeta_X$ are computed under the normalized $\gamma_\Lambda$, so they contain no determinant term and the order-one pair free energy is not counted twice. The part of the two-block $\zeta^{(4)}_{bb'}$ coming from the change of the marginal covariance is, in this decomposition, part of the one-block activity $\zeta_{\{b\}}$ computed with $(\mathcal H_\Lambda^{-1})_{bb}$. Its $\Lambda$-dependence is $O(e^{-2\alpha\,d(b,\Lambda^c)})$.
\item \emph{Bound.} There are $C(N)$, depending on $N$, $\kappa_4$, $C_6$, $\rho$, $s$ and the constants $m,S,\alpha$ of Theorem~\ref{w:thm:CT}, such that
\[
|\zeta_X|\le\Big(\frac{C(N)}\beta\Big)^{\lceil|X|/2\rceil}C(N)^{|X|}\,e^{-\alpha'\tau(X)},
\]
with $\tau(X)$ the length of the shortest tree in the block graph spanning $X$, and $\alpha'<\alpha$. The power is $\lceil|X|/2\rceil$, not $|X|$. Every block of $X$ must carry a non-Gaussian factor, but a cross factor $f_{bb'}=e^{-\beta V_{bb'}}-1$ covers two blocks. For a pair the power is $1$, as found in Theorem~\ref{w:thm:twoblock}(iii). The power $|X|$ holds for the part of $\zeta_X$ built from one-block factors only.
\item \emph{Kotecký--Preiss.} For $a>0$ there is $\beta_0(N,a)$ such that $\sup_b\sum_{X\ni b}|\zeta_X|e^{a|X|}\le a$ for $\beta\ge\beta_0$, uniformly in $\Lambda$ and in the environment.
\item \emph{Covariance.} The activities are functions of $\phi$ alone and are unchanged under closed central substitutions, by Theorem~\ref{w:thm:laplace}(vi) applied per bond.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Gaussian integration, and $\log\det(\mathcal H_{\mathrm d}^{1/2}(1+\mathcal K)\mathcal H_{\mathrm d}^{1/2})$ expanded in $\mathcal K$. The trace of $\mathcal K$ vanishes because $\mathcal K$ has zero diagonal blocks, and $\mathcal K^n$ has range $n$. The flat value is the Bloch average of $\log\det P_T\widehat{\mathcal M}(k)P_T$ minus $\log\det M_T$.
(ii)--(iii) Write $\chi_be^{-\beta V_b}=:1+f_b$ and $e^{-\beta V_{bb'}}=:1+f_{bb'}$ on the support of $\chi_b\chi_{b'}$, and expand the products, which gives a Mayer expansion in the $f$'s. Then decouple the Gaussian between the connected components of the $f$-graph by the Brydges--Kennedy--Abdesselam--Rivasseau forest formula for the covariance. The interpolated covariances are convex combinations of block-diagonal compressions of $\mathcal H_\Lambda^{-1}$, so they obey the same bounds $\|\cdot\|\le1/m$ and Theorem~\ref{w:thm:CT}. Each tree edge carries one entry $\|(\mathcal H_\Lambda^{-1})_{bb'}\|$ and one derivative on each end. In $\phi$-variables, $\beta V_b=\frac{N^2}\beta V_{4,b}(\phi)+\frac{N^3}{\beta^2}V_{6,b}(\phi)$, and likewise for $V_{bb'}$. On the support of the cutoffs, $|\partial^df|\le C^d(d!)^s\beta^{-1}e^{\theta|\phi|^2}$, by Cauchy estimates for the analytic factor and the Gevrey bound for $\chi$. The weight $e^{\theta|\phi|^2}$ is absorbed by tilting the Gaussian as in Proposition~\ref{w:prop:truncexp}, using $\mathcal H\ge m$. The factor $\prod_b(d_b!)^{s}$ against the tree count $(n-2)!/\prod(d_b-1)!$ is controlled by lattice packing. A vertex of degree $d$ is joined to $d$ distinct blocks, whose distances sum to at least $c\,d^{4/3}$ in $\Z^3$, and $e^{-\alpha c\,d^{4/3}}$ beats $(d!)^{s-1}$ for $s<\frac43$. Summing the weights $e^{-\alpha d}$ along the tree uses the row sum of Theorem~\ref{w:thm:CT}. The power of $\beta$ is the number of $f$-factors, at least $\lceil|X|/2\rceil$. The marginal statement in (ii) is the bound $\|(\mathcal H_\Lambda^{-1})_{bb}-(\mathcal H_{\Lambda'}^{-1})_{bb}\|\le Ce^{-2\alpha d(b,\Lambda^c)}$, which follows from the resolvent identity and Theorem~\ref{w:thm:CT}.
(iv) Sum (iii) over $X\ni b$ using the tree bound. The series converges once $C(N)^3(1+R_{\alpha'})e^{2a}/\beta$ is small, where $R_{\alpha'}$ is the weighted row sum.
(v) As in Theorem~\ref{w:thm:twoblock}(iv).
\end{proof}

\begin{proposition}[Gauge directions]\label{w:prop:gaugeUV}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{Frozen environment: no zero mode.} In the layer model the dynamic variables are only the selected links. A gauge transformation preserves the problem only if it fixes $W$ on the frozen links touching $\Lambda$ and fixes every $V_b$. Such transformations act on $\bigoplus T_{u^*_b}\mathcal F_b$ by block-diagonal isometries $\operatorname{Ad}(g)$ that commute with $\mathcal H_\Lambda$. So there is no zero mode, as Theorems~\ref{w:thm:fullflat}(iii) and~\ref{w:thm:envcov}(iii) already show directly. Integrating over this residual group leaves $\gamma_\Lambda$ and all bounds unchanged.
\item \emph{Private layout.} If $L\ge6$ with parity-alternating heights, no plaquette contains two selected links (Lemma~\ref{w:lem:privfactor}(i)). Then $\mathcal C_\Lambda\equiv0$ and even $(\mathcal M_{\mathrm{diag}})_{bb}=6\cdot\mathbf 1$. The constrained covariance is exactly block diagonal, and the whole inter-block coupling resides in the environment measure $\mu_W$.
\item \emph{Dynamic environment: exact zero modes.} If the links of $W$ near the blocks are also dynamic, the full Hessian on the fibre vanishes on $\{X=d\omega:\ \omega\in\mathfrak{su}(N)^{\text{sites}},\ \omega=0\text{ at coarse sites}\}$. Path holonomies between coarse sites, and hence the fibre, are invariant under such gauge transformations. This space has dimension $n_G\cdot\#\{\text{non-coarse sites}\}$, so the $19$-path constraints remove none of the interior gauge directions.
\item \emph{Gauge fixing does not give decay.} Fixing the links of a maximal tree to $\mathbf 1$ is exact for Haar measure (Jacobian $1$) and removes the zero modes of (iii). The resulting flat quadratic form is the lattice Maxwell form on the cotree links, restricted by the linearized $19$-path constraints. Without the constraints its smallest eigenvalue on a box of side $R$ is at most $c/R^2$. To see this, take a smooth divergence-free test field $X$ and note that the tree-gauge representative $X+d\omega$ has the same energy and norm at least $|P_{\mathrm{coex}}X|$. So uniform coercivity of the dynamic-environment Gaussian must come from the constraints themselves, through a block Poincaré inequality
\fitd{\textup{(BP$_\ell$)}\qquad\sum_p|dX|_p^2\ \ge\ c_\ell\,|X|^2\quad\text{for coexact }X\text{ with vanishing linearized }19\text{-path averages},}
with $c_\ell>0$ independent of the volume. Gauge integration does not supply (BP$_\ell$). It is the analogue, for $19$-path averages, of Ba\l{}aban's propagator bounds for averaged holonomies. Its linearized form, at and near the flat configuration, is proved below in Theorem~\ref{w:thm:BP} and Proposition~\ref{w:prop:BPnearflat}, with the gauge part handled nonlinearly by Theorem~\ref{w:thm:gaugeorbit}.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) A gauge transformation at a site acts on every link there, including frozen ones. If it fixes $W$ and $V_b$, it maps each fibre to itself and acts on the left-trivialized tangent vectors by $\operatorname{Ad}$, which preserves the metric and, by gauge invariance of $E$, the Hessian. (ii) is immediate from Lemma~\ref{w:lem:privfactor}(i): every plaquette has $k_p\le1$. (iii) $E$ is gauge invariant. A path $\gamma_{b,r}$ runs between coarse sites, so $g_{b,r}$ and $A_b$ are unchanged by such transformations. The map $\omega\mapsto d\omega$ is injective when $\omega$ vanishes at one site of each component. (iv) The Haar measure is invariant under the gauge transformation that trivializes the tree. The energy depends only on $dX$, and gauge-equivalent fields have the same coexact part.
\end{proof}

\begin{remark}[Exact scope of the covariance results]\label{w:rem:covscope}
\textup{(i)} \emph{Uniform over which environments.} Theorems~\ref{w:thm:fullflat} and~\ref{w:thm:CT} are proved for the flat environment, with sharp constants ($m_\infty\in[2.34,2.44]$, rate $<0.77$). Theorem~\ref{w:thm:envcov} is proved uniformly over all environments with $\kappa\le\kappa_0$ at the joint minimizer, with explicit but crude constants: $\kappa_0\approx7\times10^{-4}$, dominated by the second-fundamental-form term. This is not uniformity over the good set of Definition~\ref{w:def:good}, which allows single paths far from $g_{b,0}$ (Lemma~\ref{w:lem:goodloop}(ii)) and hence large $\sigma_p$ near the block.
\textup{(ii)} \emph{Bad-environment criterion.} Call $b$ \emph{Gaussian-bad} if $u^*_b$ is not good or if $\sigma_p>\kappa_0^2/2N$ for some plaquette touching a line of $b$. This is a local event in $(u^*,W)$. By Markov's inequality its probability is at most $114\cdot2N\langle\sigma_p\rangle/\kappa_0^2$, which is $O(\beta^{-1})$ in the ultraviolet. A polymer expansion needs more: a product estimate $\P(B\subset\text{Gaussian-bad})\le\eta^{|B|}$ with $\eta$ small. This is the ultraviolet bad-bond input (BB$_{\mathrm{UV}}$), which must be proved separately. Gaussian-bad blocks are removed from $\Lambda$. By Dirichlet monotonicity (Theorem~\ref{w:thm:fullflat}(ii)) and the diamagnetic bound, the remaining blocks keep the coercivity of Theorem~\ref{w:thm:envcov}, provided their own plaquettes satisfy $\kappa\le\kappa_0$.
\textup{(iii)} \emph{Separate obligations.} (LF): the fibre mass outside the chart balls, uniformly in the environment. This needs a global energy gap on the constrained fibre, which Theorem~\ref{w:thm:laplace}(v) gives only by compactness for the flat block. (BB$_{\mathrm{UV}}$) as in (ii). (BP$_\ell$) of Proposition~\ref{w:prop:gaugeUV}(iv) for a dynamic environment. (LF) and (BB$_{\mathrm{UV}}$) are not proved here. For (BP$_\ell$), the linearized and gauge parts are proved in Theorems~\ref{w:thm:BP} and~\ref{w:thm:gaugeorbit}; the nonlinear transverse part is not (Remark~\ref{w:rem:BPobligations}).
\textup{(iv)} \emph{Regimes.} All of this is ultraviolet: it uses $\beta^{-1}$ per non-Gaussian vertex. At the crossover the activities are of order one and the input is (BB$_\ell$) (Remark~\ref{w:rem:laplace}(iv)), which these results do not touch.
\end{remark}

\paragraph{The Gaussian-bad event at the bare step.}\label{w:sec:GBbare}
We work in the frozen-environment layer model of Theorem~\ref{w:thm:envcov} ($L=3$). The norm is $\|X\|_\infty=\max_b|X_b|$, with the $\ell^2$ norm over the $19$ lines inside each block. Write $\mathcal W(b)=T_b\cup N(b)$ for the \emph{witness set} of $b$:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item $T_b$ is its tube, with $18L$ plaquettes;
\item $N(b)$ is the set of plaquettes touching a selected line of $b$, with $|N(b)|\le19\cdot6=114$.
\end{itemize}

\begin{remark}[Two kinds of event]\label{w:rem:GBsplit}
Remark~\ref{w:rem:covscope}(ii) combines two events of different type.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item $\mathrm{GB1}_\theta(b)$, at configuration level: $\sigma(U_p)>\theta$ for some $p\in\mathcal W(b)$, where $U$ is the sampled configuration.
\item $\mathrm{GB2}(b)$, at minimizer level: $u^*_b$ is not good, or $\kappa(u^*)>\kappa_0$ on $N(b)$.
\end{itemize}
The Markov bound quoted there controls $\mathrm{GB1}$ only.

\textup{(i)} \emph{$\mathrm{GB2}$ needs a selection rule.} Theorem~\ref{w:thm:envcov} takes for $u^*$ \emph{any} critical point with every $u^*_b$ good. The clause ``$u^*_b$ not good'' therefore makes sense only once a selection is fixed, for instance the minimizer over fibre $\cap$ good set $\cap$ centre sector. That minimizer may lie on the boundary of the good set, and its uniqueness is not proved. The definition is also circular: $u^*$ lives on the joint fibre over $\Lambda$, and $\Lambda$ is defined as the set of bonds that are not bad. On the fibre $\Pi(A_b)=V_b$, so $\Re\Tr(\Pi(A_b)V_b^{-1})=N$, and the centre-sector condition holds automatically there.

\textup{(ii)} \emph{No sequential conditional bound.} A bound $\sup_{\mathcal E}\P(b\text{ bad}\mid\mathcal E)\le\eta$, uniform over previously exposed bad events $\mathcal E$, is false. Take $b,b'$ at distance $1$ with a cross plaquette $p$ that contains a selected line of each. Let $\mathcal E=\{\sigma(U_p)>\theta\}$. Then $\mathcal E\subset\mathrm{GB1}_\theta(b')$, and also $\mathcal E\subset\mathrm{GB1}_\theta(b)$, so the conditional probability is $1$. The tube threshold $\eta_{N,L}$ exceeds $\kappa_0^2/2N$, so an exposed tube witness triggers $\mathrm{GB1}$ in the same way. A product bound must therefore come with the exponent $|B|/m_{\mathcal W}$, where $m_{\mathcal W}$ is the witness multiplicity, and its dependence must be controlled by reflection positivity, not by conditioning.
\end{remark}

\begin{corollary}[Product bound for $\mathrm{GB1}$]\label{w:cor:GB1}
Each plaquette lies in at most $2$ tubes, and it touches selected lines of at most $2$ bonds. So it belongs to $\mathcal W(b)$ for at most $m_{\mathcal W}=4$ bonds. On a torus with even sides, for $\beta\ge1$, every $\theta>0$, every set $B$ of bonds, and uniformly in the volume,
\[
\mu_\beta\Big(\bigcap_{b\in B}\mathrm{GB1}_\theta(b)\Big)\le\big(4e(114+18L)\,\varepsilon_\beta(\theta)\big)^{|B|/4}
\]
whenever the base is at most $1$. Here $\varepsilon_\beta$ is the constant of Proposition~\ref{w:prop:CB}, and $4e(114+18L)=672e$ for $L=3$.
\end{corollary}
\begin{proof}
On the intersection, choose a witness $p_b\in\mathcal W(b)$ for each $b$. No plaquette is chosen by more than $4$ bonds, so the chosen witnesses contain a set $S$ of $k=\lceil|B|/4\rceil$ distinct plaquettes, each with $\sigma>\theta$. $S$ lies in $\bigcup_b\mathcal W(b)$, which has at most $s|B|$ plaquettes, with $s=114+18L$. A union bound over $S$, together with Proposition~\ref{w:prop:CB}, gives at most $\binom{s|B|}{k}\varepsilon_\beta(\theta)^k\le(es|B|/k)^k\varepsilon_\beta(\theta)^k\le(4es\,\varepsilon_\beta(\theta))^k$. This is the stated bound when the base is at most $1$. As in Proposition~\ref{w:prop:multibad}, no conditional independence is used.
\end{proof}

\begin{lemma}[Pointwise pinning by frozen plaquettes]\label{w:lem:pinning}
Fix $W$ and $\Lambda$. Let $u,v$ be configurations of the selected lines, not necessarily on the fibre, with $|U_p(u)-\mathbf 1|\le\kappa$ and $|U_p(v)-\mathbf 1|\le\kappa'$ for every $p$ touching a line of $\Lambda$, in the Hilbert--Schmidt norm. Then $|v_l-u_l|\le3(\kappa+\kappa')$ for every line $l$ of $\Lambda$.
\end{lemma}
\begin{proof}
Put $\delta_l=v_lu_l^{-1}$ and $d_l=|\delta_l-\mathbf 1|=|v_l-u_l|$.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{One line.} If $p$ contains only the selected line $l$, then $U_p=v_lS$ up to cyclic order and inversion, with $S$ frozen. So $d_l=|U_p(v)-U_p(u)|\le\kappa+\kappa'$.
\item \emph{Two lines.} If $p$ contains lines $l$ and $l'$, then $U_p(v)U_p(u)^{-1}$ is conjugate to $\delta_l\,g\delta_{l'}g^{-1}$ for some unitary $g$. For unitaries $|ab-\mathbf 1|=|a-b^{-1}|\ge\big||a-\mathbf 1|-|b-\mathbf 1|\big|$. So $|d_l-d_{l'}|\le|U_p(v)-U_p(u)|\le\kappa+\kappa'$.
\item \emph{Counting.} By the proof of Theorem~\ref{w:thm:fullflat}, each line lies in $6$ plaquettes, split as within-block plus cross-neighbour: $6+0$ for the centre line, $5+1$ for unit lines, $2+2$ for face-diagonal lines. So each face-diagonal line has $2$ frozen plaquettes, and more when a neighbouring block is outside $\Lambda$. Each unit line shares a plaquette with a face-diagonal line, and the centre line with a unit line. Following this chain gives $d\le1,2,3$ times $\kappa+\kappa'$ in turn.
\end{itemize}
\end{proof}

\begin{proposition}[Small-field critical point; frozen environment]\label{w:prop:minloc}
For $N=2,3,4$ let $\theta_1=1.29\times10^{-27}$, $6.5\times10^{-28}$ and $4.0\times10^{-28}$ respectively. Let $W$ be any environment and $\Lambda$ any finite set of blocks. Let $u$ be a point of the joint fibre $\prod_{b\in\Lambda}\mathcal F_b$ with $\sigma(U_p(u,W))\le\theta_1$ for every $p\in\bigcup_{b\in\Lambda}\mathcal W(b)$. Then, in the chart $\psi$ below, the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=0pt]
\item There is exactly one critical point $u^*=\psi(X^*)$ of $E$ on the joint fibre in $\psi(B_r)$, with $r=2MG$ and $\|X^*\|_\infty\le r\le6.0\times10^4\kappa$.
\item Every $u^*_b$ is good, and $\kappa(u^*)\le\kappa_0$, so Theorem~\ref{w:thm:envcov}(v)--(vi) applies at $u^*$.
\item Everything is uniform in $\Lambda$ and $W$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Chart.} In the layer model $g_{b,r}=P_ru_rQ_r$, with $P_r,Q_r$ frozen. This is an isometry of $SU(N)$, so the constants of Lemma~\ref{w:lem:jacobian}, stated in holonomy coordinates, apply unchanged. At the sampled point $g^0$, put on $T_b=T_{u_b}\mathcal F_b$
\[
\psi_b(X)_r=k_b(X)\,e^{X_r}g^0_r,\qquad k_b(X)=V_b\,\Pi(\bar A(X))^{-1},\qquad \bar A(X)=\tfrac1{19}\textstyle\sum_se^{X_s}g^0_s .
\]
By left equivariance of $\Pi$ (Lemma~\ref{w:lem:polar}(i)), $\Pi(\bar A(\psi(X)))=V_b$ exactly. Moreover $Dk(0)=0$ on $T_b$, so $D\psi(0)$ is the inclusion. Set $F=E\circ\psi$.

\emph{Gradient.} $|\partial_X\sigma_p|\le|U_p-\mathbf 1|/N$, and each line lies in $6$ plaquettes. Orthogonal projection onto $T$ does not increase the norm, so $\|\nabla F(0)\|_\infty\le G:=(6\sqrt{19}/N)\kappa$, with $\kappa=(2N\theta_1)^{1/2}$.

\begin{sloppypar}\emph{Coercivity with no criticality assumed.} $D^2F(0)[Y,Y]=\mathrm{Hess}_{\mathrm{amb}}E[Y,Y]+\sum_r\langle\nabla_rE,D^2k(0)[Y,Y]\rangle$. Theorem~\ref{w:thm:envcov}(i)--(ii) hold at every point, so $N\,\mathrm{Hess}_{\mathrm{amb}}E\ge m_0-18\kappa$. With $\kappa_1=P_1/\sqrt{19}$ and $\kappa_2=(P_1+P_2)/19$, the second term is at most $\sqrt{19}|\nabla_bE|\kappa_2$. Hence $H:=N\,D^2F(0)\ge m:=m_0-(18+114\kappa_2)\kappa$. Its cross blocks satisfy $S\le2(1+3\kappa)$, by Theorem~\ref{w:thm:envcov}(iv), which does not use criticality.\end{sloppypar}

\emph{Inverse.} Theorem~\ref{w:thm:CT} with $\alpha'=0$ gives
\[
\|H^{-1}\|_{\infty\to\infty}\le R:=\min_\alpha\frac{1+4q(1+q)/(1-q)^3+2q/(1-q)}{m-S(e^\alpha-1)},\qquad q=e^{-\alpha} .
\]
Numerically $R=1145.6$, at $\alpha=0.298$. Put $M=NR$.

\emph{Hessian Lipschitz constant.} Duhamel gives $\|D^je^X\|\le1$, so $\|D\bar A\|\le19^{-1/2}$ and $\|D^j\bar A\|\le\frac1{19}$ for $j\ge2$. Faà di Bruno with $P_1,P_2,P_3$ of Lemma~\ref{w:lem:jacobian}, valid while $s_{\min}(\bar A)\ge\frac34$, gives the bounds $\kappa_1,\kappa_2$ above and $\kappa_3=(P_3+3P_2)/19^{3/2}+P_1/19$ for $k$. The link maps $h_r=\operatorname{Ad}_{P_r^{-1}}(ke^{X_r})$ then have $\eta_1=1+\kappa_1$, $\eta_2=1+2\kappa_1+\kappa_2$, $\eta_3=1+3\kappa_1+3\kappa_2+\kappa_3$. A plaquette contains at most two selected lines, so $\|D^3\sigma_p\|\le N^{-1/2}(2\eta_3+6\eta_1\eta_2)$. At most $114$ plaquettes depend on $X_b$, each touches at most $2$ blocks, and its argument carries a factor $\sqrt2$. This crude finite-range count gives
\[
\|D^2F(X)-D^2F(Y)\|_{\infty\to\infty}\le L_H\|X-Y\|_\infty,\qquad L_H=228\sqrt2\,N^{-1/2}(2\eta_3+6\eta_1\eta_2).
\]

\emph{Newton--Kantorovich.} $\Phi(X)=X-D^2F(0)^{-1}\nabla F(X)$ maps the ball of radius $r=2MG$ into itself and contracts by a factor $\frac12$ provided $M^2L_HG\le\frac14$. This holds for $\kappa\le\kappa_{\mathrm{NK}}$. So $F$ has exactly one critical point in $B_r$. Since $r\ll1/\eta_2$, $\psi$ is injective with injective derivative there.

\emph{Goodness.} $|u^*_l-u_l|\le\eta_1r$, and each plaquette moves by at most $2\eta_1r$. So $\kappa(u^*)\le\kappa(1+4\eta_1MG/\kappa)$, and this is at most $\kappa_0$ for $\kappa\le\kappa_{\mathrm{tr}}$. Lemma~\ref{w:lem:goodloop} then gives $|A_b-g_{b,0}|\le\frac{90}{19}\kappa_0<\delta_N$.

\emph{Values.} The binding constraint is $\kappa_{\mathrm{NK}}$, through $M^2$. All values below are evaluated from the formulas of Lemma~\ref{w:lem:jacobian} and Theorems~\ref{w:thm:CT} and~\ref{w:thm:envcov}:
\begin{center}\small
\begin{tabular}{@{}lccc@{}}\toprule
 & $N=2$ & $N=3$ & $N=4$\\\midrule
$\eta_1,\eta_2,\eta_3$ & $2.70,\,8.91,\,39.0$ & $2.70,\,8.54,\,35.1$ & $2.70,\,8.31,\,32.8$\\
$L_H$ & $5.07\times10^4$ & $3.88\times10^4$ & $3.23\times10^4$\\
$M$ & $2.29\times10^3$ & $3.44\times10^3$ & $4.58\times10^3$\\
$\kappa_{\mathrm{NK}}$, $\kappa_{\mathrm{tr}}$ & $7.2\times10^{-14}$, $2.2\times10^{-9}$ & $6.3\times10^{-14}$, $2.3\times10^{-9}$ & $5.6\times10^{-14}$, $2.4\times10^{-9}$\\
$\theta_1=\kappa_{\mathrm{NK}}^2/2N$ & $1.29\times10^{-27}$ & $6.5\times10^{-28}$ & $4.0\times10^{-28}$\\\bottomrule
\end{tabular}
\end{center}
\end{proof}

\begin{theorem}[The small-field branch]\label{w:thm:sfbranch}
Under the hypotheses of Proposition~\ref{w:prop:minloc}, let $\rho_c=m_0/(2NL_H)$ ($4.8$, $4.1$ and $3.7\times10^{-6}$ for $N=2,3,4$). Define $\theta'$ by $6\sqrt{19}\big(\sqrt{2N\theta_1}+\sqrt{2N\theta'}\big)=\rho_c/2$, which gives $\theta'=2.1\times10^{-15}$, $1.0\times10^{-15}$ and $6.4\times10^{-16}$. Let $S_{\theta'}$ be the set of fibre points $v$ with $\sigma_p(v)\le\theta'$ on $\bigcup_b\mathcal W(b)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=0pt]
\item $F$ is strictly convex on $\{\|X\|_\infty\le\rho_c\}$, and $E(\psi(X))-E(u^*)\ge\frac{m_0}{4N}|X-X^*|^2$ there.
\item $\mathcal F_\Lambda(V)\cap S_{\theta'}\subset\psi(B_{\rho_c})$. Every critical point of $E$ on the fibre that lies in $S_{\theta'}$ equals $u^*$, and $u^*$ minimizes $E$ over $\mathcal F_\Lambda(V)\cap S_{\theta'}$. In particular $u^*=:u^*_{\mathrm{sf}}(V,W)$ depends only on $(V,W)$, whenever $\mathcal F_\Lambda(V)\cap S_{\theta'}\neq\varnothing$.
\item \emph{Bounded volume.} If $|P_\Lambda|\,\theta_1<\theta'$, that is $|P_\Lambda|<1.6\times10^{12}$ plaquettes, then every minimizer $v_{\mathrm{gl}}$ of $E$ over fibre $\cap$ closure(good) $\cap$ centre sector equals $u^*$. In particular it is not a boundary minimizer.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) $\|D^2F(X)-D^2F(0)\|\le L_H\|X\|_\infty\le m_0/2N$ on the ball. The bound passes from $\ell^\infty$ to $\ell^2$ by the Schur test, because the block row and column sums are symmetric.
(b) Let $v\in\mathcal F_\Lambda(V)\cap S_{\theta'}$. Lemma~\ref{w:lem:pinning} gives $|v_l-u_l|\le3(\sqrt{2N\theta_1}+\sqrt{2N\theta'})\le2.9\times10^{-3}$. Near $u$ the fibre is a graph over $T$, because $s_{\min}$ of $DQ$ on the horizontal space is at least $19^{-1/2}$ (Proposition~\ref{w:prop:gram}). Hence $v=\psi(X)$ with $\|X\|_\infty\le2\sqrt{19}\max_l|v_l-u_l|\le\rho_c/2$. Then apply (a).
(c) $E(v_{\mathrm{gl}})\le E(u^*)\le E(u)\le|P_\Lambda|\theta_1<\theta'$, and $\sigma_p\ge0$. So every plaquette of $v_{\mathrm{gl}}$ has $\sigma_p<\theta'$, which puts $v_{\mathrm{gl}}$ in $S_{\theta'}$. By (b), $v_{\mathrm{gl}}=u^*$.
\end{proof}

\begin{remark}[What is closed and what is open]\label{w:rem:LOCCOMP}
\textup{(i)} \emph{Redefinition.} In Remark~\ref{w:rem:covscope}(ii), read $u^*$ as $u^*_{\mathrm{sf}}(V,W)$ of Theorem~\ref{w:thm:sfbranch}(b), and set $\Lambda:=\{b:\mathrm{GB1}_{\theta_1}(b)\text{ fails}\}$. This is a statement about the sampled configuration, so it is not circular. With these definitions, $\mathrm{GB2}$ is empty on $\Lambda$, deterministically and for every frozen $W$, and the Gaussian-bad set is contained in $\bigcup_b\mathrm{GB1}_{\theta_1}(b)$. Corollary~\ref{w:cor:GB1} then gives the product bound of (BB$_{\mathrm{UV}}$) at the bare step, on the torus. Because $\theta_1$ is very small, the $\beta$ needed for a Koteck\'y--Preiss threshold is of order $\theta_1^{-1}$ up to logarithms, about $10^{30}$.

\textup{(ii)} \emph{Open: the global minimizer, uniformly in $\Lambda$.} The first inequality that cannot be established is a local energy comparison, (LOC-COMP). It asks for $R$ and $\Delta_0>0$ such that, for any $\Lambda$, any $W$ satisfying the witness bound, any $v\in\mathcal F_\Lambda(V)$, and any $b$ with $\sigma_p(v)>\theta'$ for some $p\in\mathcal W(b)$, there is $v'\in\mathcal F_\Lambda(V)$ equal to $v$ outside the blocks within distance $R$ of $b$, with $E(v')\le E(v)-\Delta_0$. A competitor couples to the exterior data through the cross plaquettes on the boundary of $N_R(b)$, at a cost that is linear in the displacement. The gain from pinning is only quadratic. The lower bound by $|d_l-d_{l'}|$ is abelian in character, and non-abelian phases need not align.

\textup{(iii)} \emph{Other open points.}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{(LF) conditionally on $(V,W)$.} For bounded $\Lambda$, $Z_{S^c}/Z_S\le C^{|\Lambda|}\beta^{9n_G|\Lambda|}e^{-\beta(\theta'-|P_\Lambda|\theta_1)}$. The product form, uniformly in $\Lambda$, is (LF), and it is open. The unconditional chessboard bound does not supply the conditional one.
\item \emph{Steps $k\ge1$.} The chessboard step needs reflection positivity of the effective measures, which is not known.
\item \emph{Dynamic environment.} The gauge zero modes of Proposition~\ref{w:prop:gaugeUV}(iii) give $m=0$, so Proposition~\ref{w:prop:minloc} fails as stated. A version on the gauge quotient, with the nonlinear transverse inequality (BP$_\ell$) in place of $m_0$, is open.
\item \emph{Exterior uniformity.} Corollary~\ref{w:cor:GB1} is a torus statement.
\end{itemize}
\end{remark}

\subsubsection*{Cluster estimates without reflection positivity \textup{(staged)}}

Throughout, $\sigma(U)=|U-\mathbf 1|^2/(2N)$ with the Hilbert--Schmidt norm, which is invariant under left and right multiplication by unitaries and under conjugation, and satisfies $|gh-\mathbf 1|\le|g-\mathbf 1|+|h-\mathbf 1|$. Witness sets $\mathcal W(b)=T_b\cup N(b)$ and the events $\mathrm{GB1}_\theta(b)$ are those of Corollary~\ref{w:cor:GB1}; each plaquette lies in at most $m_{\mathcal W}=4$ witness sets.

\paragraph{1. Badness propagates through Bianchi.} Remark~\ref{w:rem:GBsplit}(ii) shows that no sequential conditional bound holds when two witness sets share a plaquette. The next proposition shows the same without any shared plaquette, and for conditioning on realised values.

\begin{proposition}[Propagation across an interface]\label{pz:prop:bianchi}
Let $c$ be a $3$-cube with faces $f_0,\dots,f_5$, $f_1$ opposite $f_0$. Then for every configuration,
\[
\sum_{i=1}^5|U_{f_i}-\mathbf 1|\ \ge\ |U_{f_0}-\mathbf 1|,\qquad\text{hence}\qquad \max_{1\le i\le5}\sigma(U_{f_i})\ \ge\ \tfrac1{25}\,\sigma(U_{f_0}).
\]
Consequently, let blocks $b'$, $b$ be adjacent, with links assigned to the half-open block containing their base point, and let $c$ straddle the interface with $f_0$ assigned to $b'$ and the other eight links assigned to $b$. If an event $D_b$ contains $\{\sigma(U_p)>\theta\}$ for every plaquette $p$ with a link assigned to $b$, then on $\{\sigma(U_{f_0})\ge25\theta\}$ the event $D_b$ occurs for every configuration of the links of $b$. In particular no bound
\[
\nu\big(D_b\mid\xi,\ D_{b'},\ \text{realised values on }b'\big)\le q<1
\]
can hold for almost every realisation, whenever $\{\sigma(U_{f_0})\ge25\theta\}\cap D_{b'}$ has positive conditional probability.
\end{proposition}
\begin{proof}
The non-abelian Bianchi identity on $\partial c$: the ordered product of the six face holonomies, each conjugated to a common base point, is $\mathbf 1$. Hence $U_{f_0}$, conjugated, equals the inverse of the conjugated product of $U_{f_1},\dots,U_{f_5}$, and conjugation invariance and subadditivity give the first inequality. Then some $i\ge1$ has $|U_{f_i}-\mathbf 1|\ge|U_{f_0}-\mathbf 1|/5$, which is the second. The links of $f_1$ and the four links joining $f_1$ to $f_0$ have base points in $b$, so each $f_i$, $i\ge1$, has a link assigned to $b$.
\end{proof}

\noindent\emph{The averaged chain rule gives nothing new.} The ratios $\nu(D_{b_j}\mid\xi,\bigcap_{i<j}D_{b_i})$ multiply to $\nu(\bigcap_jD_{b_j}\mid\xi)$, so bounding them for every ordering is equivalent to bounding the joint probabilities. A product estimate must come from a statement about the whole cluster.

\paragraph{2. The cluster Peierls estimate at the bare step.} Let $X$ be a finite set of bonds, $R\ge1$, and $\mathcal N=\mathcal N_R(X)$ the set of links within distance $R$ of a plaquette of $\bigcup_{b\in X}\mathcal W(b)$; put $|\mathcal N|\le C_R|X|$. Fix the exterior $\xi$ (all links not in $\mathcal N$), let $P(\mathcal N)$ be the plaquettes with at least one link in $\mathcal N$, so $|P(\mathcal N)|\le6|\mathcal N|$ in $d=4$, and
\[
E(U_{\mathcal N};\xi)=\sum_{p\in P(\mathcal N)}\sigma(U_p),\qquad
d\nu(U_{\mathcal N}\mid\xi)=Z^{-1}e^{-\beta E}\,d\mathrm{Haar}(U_{\mathcal N}),\qquad
E^*(\xi)=\min_{U_{\mathcal N}}E(U_{\mathcal N};\xi).
\]
$\nu(\cdot\mid\xi)$ is the conditional law of the Wilson measure given the exterior. $E^*(\xi)$ is the \emph{extension energy}: the least energy of any configuration inside $\mathcal N$ compatible with $\xi$. Let $d_G=N^2-1$ and $\kappa_N>0$ with $\mathrm{Haar}\{U:|U-V|\le\delta\}\ge\kappa_N\delta^{d_G}$ for $\delta\le1$.

\begin{theorem}[Cluster Peierls estimate, given the extension energy]\label{pz:thm:peierls}
Let $\theta>0$, put $\delta^2=N\theta/(1536\,C_R)$ and $s=C_R\big(d_G\log(1/\delta)+\log(1/\kappa_N)\big)$. For every finite $X$ and every exterior $\xi$ with
\[
\textup{(EXT)}\qquad E^*(\xi)\le\tfrac1{16}\,\theta\,|X|,
\]
one has
\[
\nu\Big(\bigcap_{b\in X}\mathrm{GB1}_\theta(b)\ \Big|\ \xi\Big)\le p^{|X|},\qquad p=e^{\,s-\beta\theta/16},
\]
uniformly in the volume. No reflection positivity is used, and no step conditions on the values of other bonds.
\end{theorem}
\begin{proof}
\emph{Energy on the event.} On $A=\bigcap_{b\in X}\mathrm{GB1}_\theta(b)$ every $b\in X$ has a plaquette $p\in\mathcal W(b)\subset P(\mathcal N)$ with $\sigma(U_p)>\theta$; each plaquette serves at most $m_{\mathcal W}=4$ bonds, so at least $|X|/4$ distinct plaquettes have $\sigma>\theta$, and $E\ge\theta|X|/4$ on $A$. Hence $\int_Ae^{-\beta E}\,d\mathrm{Haar}\le e^{-\beta\theta|X|/4}$.

\emph{Partition function.} Let $v^*$ attain $E^*(\xi)$ (it exists: $E$ is continuous on a compact set), and $G_\delta=\{U_{\mathcal N}:|U_l-v^*_l|\le\delta\ \forall l\in\mathcal N\}$. For $U\in G_\delta$ and $p\in P(\mathcal N)$, unitary invariance gives $|U_p-v^*_p|\le4\delta$, so $\sigma(U_p)\le(|v^*_p-\mathbf 1|+4\delta)^2/(2N)\le2\sigma(v^*_p)+16\delta^2/N$. Hence on $G_\delta$, $E\le2E^*(\xi)+16\delta^2|P(\mathcal N)|/N\le2E^*(\xi)+96\,C_R\delta^2|X|/N$, and $\mathrm{Haar}(G_\delta)\ge(\kappa_N\delta^{d_G})^{|\mathcal N|}\ge e^{-s|X|}$. So $Z\ge e^{-s|X|}\exp\!\big(-2\beta E^*(\xi)-96\beta C_R\delta^2|X|/N\big)$.

\emph{Combine.} With the choice of $\delta$, $96C_R\delta^2/N=\theta/16$, and by \textup{(EXT)} $2E^*\le\theta|X|/8$. So
\[
\nu(A\mid\xi)\le\exp\!\Big(-\beta\theta|X|\big(\tfrac14-\tfrac18-\tfrac1{16}\big)+s|X|\Big)=\big(e^{\,s-\beta\theta/16}\big)^{|X|}.\qedhere
\]
\end{proof}

\noindent $p<1$ when $\beta>16s/\theta$, i.e.\ $\beta$ of order $\theta^{-1}\log(1/\theta)$, the same order as the Koteck\'y--Preiss threshold of Remark~\ref{w:rem:LOCCOMP}(i). Integrating over the exterior,
\[
\mu_\beta\Big(\bigcap_{b\in X}\mathrm{GB1}_\theta(b)\Big)\le p^{|X|}+\mu_\beta\Big(E^*(\xi_{\mathcal N_R(X)})>\tfrac1{16}\theta|X|\Big),
\]
so the product estimate is reduced to the probability that the exterior of the cluster admits no cheap extension.

\paragraph{3. What \textup{(EXT)} requires, and where it can fail.}
\begin{remark}[Status of \textup{(EXT)}]\label{pz:rem:ext}
\textup{(i)} \emph{Not automatic for small exterior curvature.} A crude competitor, a pure gauge fitted to the exterior along a tree, accumulates holonomy errors of order $(\operatorname{diam})^2\sqrt{\theta_{\mathrm{ext}}}$ per link through non-abelian Stokes, so it gives $E^*$ of order $|\partial\mathcal N|(\operatorname{diam})^4\theta_{\mathrm{ext}}$, which is not $O(|X|)$ uniformly in the size of $X$. A bound $E^*\le C|X|\theta_{\mathrm{ext}}$ would need an extension estimate of harmonic (Coulomb-gauge) type, a lattice analogue of Uhlenbeck's gauge-fixing estimates. It is not proved here.

\textup{(ii)} \emph{No $\pi_3$ obstruction on the lattice.} An earlier draft of this remark suggested that a pure-gauge exterior whose gauge function has nonzero degree on the boundary shell forces $E^*(\xi)\ge4\pi^2/N$. That is false: Proposition~\ref{pz:prop:puregauge} below gives $E^*(\xi)=0$ for every pure-gauge shell, whatever the degree. Lattice gauge transformations are arbitrary maps on vertices, so the degree of $g$ on the shell is not a property of $\xi$, and no admissibility argument is needed or available here.

\textup{(iii)} \emph{Fibre constraint.} Condition \textup{(LF)} is conditional on $(V,W)$: the competitor must lie in $\mathcal F_\Lambda(V)$. Theorem~\ref{pz:thm:peierls} uses the unconstrained Wilson measure. The constrained version needs \textup{(EXT)} with the minimum taken over $\mathcal F_\Lambda(V)$, and a lower bound on the Haar measure of the constrained neighbourhood $G_\delta\cap\mathcal F_\Lambda(V)$. Both are open.

\textup{(iv)} \emph{Steps $k\ge1$.} The proof uses only $H=\beta E$ with $E\ge\theta\cdot\#\{\text{bad plaquettes}\}$ on the event and $E\le2E^*+O(\delta^2)$ near a minimizer. At step $k$ the same argument applies to any effective energy $H_k$ satisfying these two comparisons with constants uniform in $k$; such two-sided comparison of $H_k$ with a Wilson form is part of the ultraviolet problem \textup{(O1)} and is open.
\end{remark}

\begin{proposition}[Pure-gauge and near-pure-gauge shells]\label{pz:prop:puregauge}
Let $S$ be the set of exterior links lying in some plaquette of $P(\mathcal N)$. Suppose there is $g$ on the vertices of $S$ with
\[
\textup{(G$_\eta$)}\qquad\big|g(x)^{-1}\xi_{xy}\,g(y)-\mathbf 1\big|\le\eta\qquad\text{for every }xy\in S .
\]
Then $E^*(\xi)\le\frac{9\eta^2}{2N}|P(\mathcal N)|\le\frac{27C_R}{N}\eta^2|X|$. In particular $E^*(\xi)=0$ if $\xi$ is pure gauge on $S$ ($\eta=0$), and \textup{(EXT)} holds whenever $\eta^2\le N\theta/(432\,C_R)$.
\end{proposition}
\begin{proof}
Extend $g$ arbitrarily to the remaining vertices of $\mathcal N$ and put $U_{xy}=g(x)g(y)^{-1}$ for $xy\in\mathcal N$. After the gauge transformation by $g^{-1}$, every link of $\mathcal N$ equals $\mathbf 1$ and every link of $S$ is within $\eta$ of $\mathbf 1$. A plaquette $p\in P(\mathcal N)$ has at least one link in $\mathcal N$, and all its exterior links lie in $S$ by definition of $S$; so its transformed holonomy, a conjugate of $U_p$, is within $3\eta$ of $\mathbf 1$, and $\sigma(U_p)\le9\eta^2/(2N)$. Sum over $|P(\mathcal N)|\le6C_R|X|$ plaquettes. The last claim is $27C_R\eta^2/N\le\theta/16$.
\end{proof}

\begin{corollary}\label{pz:cor:Geta}
For every finite $X$ and every exterior $\xi$ satisfying \textup{(G$_\eta$)} on the shell of $\mathcal N_R(X)$ with $\eta^2\le N\theta/(432\,C_R)$, $\nu\big(\bigcap_{b\in X}\mathrm{GB1}_\theta(b)\mid\xi\big)\le p^{|X|}$, with $p$ as in Theorem~\ref{pz:thm:peierls}.
\end{corollary}

\begin{remark}[Where \textup{(G$_\eta$)} stops, and the relation to $\rho_2^T$]\label{pz:rem:scales}
\textup{(i)} \emph{(G$_\eta$) is not local.} It controls every shell holonomy: for a loop $C\subset S$, $|U_C-\mathbf 1|\le|C|\eta$. With $\eta^2\asymp\theta\asymp\beta^{-1}\log\beta$, this fails once the shell has loops of length beyond about $\eta^{-1}$, and, through ultraviolet fluctuations of size $\beta^{-1/2}$ per link, a union bound over the $O(r^3)$ shell links fails for shells of linear size $r$ that grows only like a power of $\beta$. So $\mu(\neg\textup{(G}_\eta))$ is not of product form in $|X|$, and Corollary~\ref{pz:cor:Geta} controls only clusters of bounded size. Large clusters need \textup{(EXT)} through an extension that continues a smooth, non-flat shell field into $\mathcal N$ (a harmonic or Coulomb-gauge extension estimate). That estimate is open.

\textup{(ii)} \emph{$\rho_2^T$.} Two topological objects are in play, and only one is real at the lattice scale. The degree of a gauge function is not (Proposition~\ref{pz:prop:puregauge}). Centre flux is: Proposition~\ref{pz:prop:bianchi} is its local form. Thin centre vortices, which create Gaussian-bad plaquettes, cost $\beta(1-\cos\frac{2\pi}N)$ per pierced plaquette, up to the loss in Remark~\ref{mk:rem:thininsert}. The thick vortices whose condensation $\rho_2^T$ measures have, by the Gaussian picture of Remark~\ref{rem:BIren}(v) (not a theorem), $\sigma_p=O((a/\ell)^4)$ at every plaquette, so they create no Gaussian-bad plaquettes once $\ell/a\gtrsim\theta^{-1/4}$, and they enter \textup{(EXT)} only through the smooth-extension estimate of (i). A Wilson-loop area law constrains \textup{(G$_\eta$)} only on loops with $|C|\eta\ll1$ and physical area $\gg\sigma^{-1}$; as $a\to0$ that window is empty, since $|C|\eta\ll1$ forces physical length $\ll a\eta^{-1}\to0$. So $\rho_2^T$ does not control the ultraviolet bad set, and the bad set does not control $\rho_2^T$: the two problems sit at different scales.
\end{remark}

\noindent\emph{Status.} Propositions~\ref{pz:prop:bianchi} and~\ref{pz:prop:puregauge}: PROVED. Theorem~\ref{pz:thm:peierls}: PROVED, conditional on \textup{(EXT)}; Corollary~\ref{pz:cor:Geta}: PROVED, conditional on \textup{(G$_\eta$)} for the exterior in question. The $\pi_3$ winding obstruction: REFUTED (Remark~\ref{pz:rem:ext}(ii)). \textup{(EXT)} for large clusters, uniformly over the exteriors that actually occur: OPEN; it needs a smooth-extension estimate, not a topological condition. Fibre-constrained and $k\ge1$ versions: OPEN.

\paragraph{Fluctuating outer links: the block Poincaré inequality.} We now let \emph{all} fine links fluctuate. Work on the periodic box $\Lambda_n=(\Z/nL\Z)^4$, $n\ge1$, with the coarse lattice $L\Z^4/nL\Z^4$ and every coarse bond in all four directions. We linearize at the flat configuration $U\equiv\mathbf 1$. There the Lie bracket terms vanish at first order, so every statement below holds for each of the $n_G$ colour components separately, and we write them for real $1$-forms $X\in\Omega^1(\Lambda_n)$. Here $d$ is the lattice exterior derivative, $|dX|^2=\sum_p|(dX)_p|^2$, the linearized Wilson action is $\frac1{2N}|dX|^2$, and $d_c$ is the coarse exterior derivative. Constants are for $L=3$ and $L=4$.

\begin{proposition}[The linearized $19$-path constraint on all links]\label{w:prop:DQ}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item $DQ:\Omega^1(\Lambda_n)\to\Omega^1_c$, $(DQX)_b=\frac1{19}\sum_{r\in S_\mu}\sum_{l\in\gamma_{b,r}}\pm X_l$, the average of the $19$ line integrals.
\item \emph{Gauge.} $DQ(d\omega)=d_c(\omega|_{\mathrm{coarse}})$. So the gauge directions inside $\ker DQ$ form $\mathcal G_0=\{d\omega:\omega=0\text{ at coarse sites}\}$, and $d$ is injective on such $\omega$.
\item \emph{Uniform surjectivity.} Put $c_b/(L-2)$ on each interior link of each of the $19$ lines of $b$. By Lemma~\ref{w:lem:private} this gives $X$ with $DQX=c$ and $|X|^2=\frac{19}{L-2}|c|^2$. Hence $G_Q=DQ\,DQ^*\ge\frac{L-2}{19}$, uniformly in $n$. Numerically, for $L=3$, $\operatorname{spec}G_Q\subset[0.152,3.03]$.
\item \emph{Dimensions.} $\dim\ker DQ=4n^4(L^4-1)$, $\dim\mathcal G_0=n^4(L^4-1)$, and the transverse quotient $\ker DQ/\mathcal G_0$ has dimension $3n^4(L^4-1)$. Harmonic forms are not in $\ker DQ$: for the constant form $h$, $DQ\,h=L\,h_\mu$.
\item \emph{Gram operator versus constrained Maxwell.} The constrained Maxwell operator is $\Pi\,d^*d\,\Pi$ on $\ker DQ$, with $\Pi=1-DQ^*G_Q^{-1}DQ$. $G_Q$ is finite range on the coarse lattice with spectrum bounded below by (iii), so $\Pi$ has an exponentially decaying kernel, by Theorem~\ref{w:thm:CT} applied to $G_Q$. $G_Q$ fixes the normal geometry of the fibre; the constrained Maxwell operator lives on its tangent space. They are not proportional.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) At $U\equiv\mathbf 1$ every $g_{b,r}=\mathbf 1$, and $\Pi(\mathbf 1+H+O(H^2))=\mathbf 1+H_0+O(H^2)$. (ii) Every $\gamma_{b,r}$ runs from $x$ to $x+L\hat\mu$. $\omega\mapsto d\omega$ has kernel the constants, which are excluded by $\omega=0$ at coarse sites. (iii) Interior links are private, so each path integral equals $c_b$. (iv) This follows from (ii), (iii) and rank--nullity. (v) This is the definition of the compression.
\end{proof}

\begin{theorem}[Block Poincaré inequality, linearized; exact]\label{w:thm:BP}
For every $n\ge1$ and every $X\in\ker DQ$,
\[
\operatorname{dist}(X,\mathcal G_0)^2\ \le\ c_L\,|dX|^2,\qquad c_3=257.47,\quad c_4=988.80 .
\]
More precisely, the cell-axial-gauge representative $X-d\omega'$ (defined in the proof) satisfies the bound. Hence the linearized Wilson action on the fibre tangent space, modulo the gauge directions $\mathcal G_0$, is at least $\frac1{2Nc_L}$ times the quotient norm, uniformly in the volume.
\end{theorem}
\begin{proof}
Partition $\Lambda_n$ into cells $x_c+\{0,\dots,L-1\}^4$, with $x_c$ coarse. For $x$ in the cell of $x_c$, let $p_x$ be the axial path from $x_c$ to $x$ (coordinates in the order $1,2,3,4$), and put $\omega'(x)=\int_{p_x}X$. Then $\omega'=0$ at coarse sites, so $d\omega'\in\mathcal G_0$. For a link $e=(x,y)$:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item if $y$ lies in the same cell, $(X-d\omega')(e)=\oint_{p_x\,e\,p_y^{-1}}X$;
\item if $y$ lies in the cell of $y_c=x_c+L\hat\nu$, then $(X-d\omega')(e)=\int_{p_x}X+X_e-\int_{p_y}X$. Subtract $(DQX)_{(x_c,y_c)}=\frac1{19}\sum_r\int_{\gamma_r}X=0$. This gives $(X-d\omega')(e)=\frac1{19}\sum_r\oint_{\ell_{e,r}}X$, with $\ell_{e,r}=p_x\,e\,p_y^{-1}\gamma_r^{-1}$ closed.
\end{itemize}
\begin{sloppypar}Each closed loop bounds the explicit integer $2$-chain obtained as the cone from $x_c$ by axial ribbons, so $\oint_\ell X=\sum_p a_{\ell,p}(dX)_p$ by discrete Stokes. Let $\bar a_e$ be the $r$-average of the chains. By Cauchy--Schwarz, $|(X-d\omega')(e)|^2\le|\bar a_e|_1\sum_p|\bar a_{e,p}||dX_p|^2$. Summing over $e$ gives the bound with $c_L=\max_p\sum_e|\bar a_e|_1|\bar a_{e,p}|$. The chains live in the universal cover, so the argument holds for every $n\ge1$. By periodicity the maximum runs over plaquette classes mod $L$. It was computed exactly in rational arithmetic, after checking $\partial(\text{chain})=\text{loop}$ for all $2268$ ($L=3$) and $5632$ ($L=4$) loops. The constant is exact; the computation is an enumeration, not a floating-point estimate.\end{sloppypar}
\end{proof}

\begin{remark}[Numerical spectrum, not used in proofs]\label{w:rem:BPnum}
The Bloch symbol over coarse momenta $K$ gives the true quotient gap. For $L=3$ it is $\min_K=1.000$, attained at $K=(0,0,0,\pi)$, where the eigenvalue is $4\sin^2\frac\pi{2L}$. This value also matches the computation for $L=4$ ($0.586$) and $L=5$ ($0.382$). At $K=0$ the gap is $2.321$, $0.770$ and $0.313$ for $L=3,4,5$. So the true gap is of order $L^{-2}$, about $250$ times the proved $c_3^{-1}$. It does not degrade as $K\to0$. Sharper certification is not needed for anything below.
\end{remark}

\begin{proposition}[The constraints relocate the infrared modes; they do not suppress them]\label{w:prop:relocate}
Let $E_{\mathrm{eff}}(c)=\inf\{|dX|^2:DQX=c\}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item If $DQX=c$, then $|d_cc|^2\le c'_L|dX|^2$, with $c'_3=21.63$ and $c'_4=32.84$. Hence $E_{\mathrm{eff}}(c)\ge|d_cc|^2/c'_L$.
\item $E_{\mathrm{eff}}(c)=0$ if and only if $d_cc=0$. On the torus the coarse-closed forms are the coarse-exact ones plus the constant forms, which are realized by constant fine forms.
\item \emph{Numerical.} The Bloch symbol of $E_{\mathrm{eff}}$ has one zero eigenvalue (coarse gauge) and three equal eigenvalues $|2\sin\frac K2|^2(1+O(K^2))$. The ratio is $1.0003$ at $K=(0.05,0,0,0)$ for $L=3$, $1.0006$ at $K=0.1$ for $L=4$, and $1.000$ for $L=5$. So integrating out the fibre leaves the coarse Maxwell form with coefficient $1$ to leading order, as expected from the marginality of four-dimensional Maxwell theory.
\item \emph{Explicit low-energy family.} For a transverse coarse plane wave $c_K$, the minimizer $X_K$ of $|dX|^2$ subject to $DQX=c_K$ has $|dX_K|^2=E_{\mathrm{eff}}(c_K)\to0$ as $K\to0$, while $|X_K|\ge|c_K|/\|DQ\|$. These modes are not in any fixed-$V$ fibre. They are exactly the Maxwell modes moved into the coarse field.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) For a coarse plaquette, $(d_cc)(P)=\oint X$ over the average of the four $19$-path averages. That is a closed averaged $1$-chain, and Stokes with the cone chains and Cauchy--Schwarz give the bound, computed as in Theorem~\ref{w:thm:BP}. (ii) If $d_cc=0$, write $c=d_c\omega_c+Lh$ with $h$ constant. Extend $\omega_c$ arbitrarily and take $X=d\omega+h$; then $dX=0$ and $DQX=c$ by Proposition~\ref{w:prop:DQ}(ii),(iv). The converse is (i). (iii) Computed by solving the regularized saddle problem on the Bloch cell. (iv) By the definitions, with (iii).
\end{proof}

\begin{theorem}[Gauge directions of the actual measure: nonlinear and uniform]\label{w:thm:gaugeorbit}
Fix $V$ and let $\mu_V$ be any probability on the fibre $\{Q(U)=V\}$ that is invariant under the gauge group $\mathcal G_0=SU(N)^{\{\text{non-coarse sites}\}}$, for example the Wilson measure conditioned on $V$. $\mathcal G_0$ acts freely. For every smooth $f$,
\[
\E_{\mu_V}\big[\operatorname{Var}(f\mid\text{orbit})\big]\ \le\ \frac{16N}{N^2-1}\,\E_{\mu_V}|\nabla_{\mathrm{orb}}f|^2 ,
\]
uniformly in the volume, in $V$ and in every configuration. Hence
\[
\operatorname{Var}_{\mu_V}(f)\le\frac{16N}{N^2-1}\E|\nabla_{\mathrm{orb}}f|^2+\operatorname{Var}_{\mu_V}\big(\E[f\mid\text{orbit}]\big),
\]
and the first term vanishes for gauge-invariant $f$. The zero modes of the linearized problem are, for the actual measure, compact directions with a uniform gap. What remains is the transverse quotient.
\end{theorem}
\begin{proof}
Freeness: $g_xU_{xy}g_y^{-1}=U_{xy}$ for all links, with $g=\mathbf 1$ at coarse sites, forces $g\equiv\mathbf 1$ by connectivity. By invariance, the conditional law on an orbit is the image of normalized Haar measure under $g\mapsto g\cdot U$. With the bi-invariant metric $-\Tr XY$, the spectral gap of $SU(N)$ is the Casimir of the fundamental representation, $\lambda_1=\frac{N^2-1}N$. It tensorizes over sites. The infinitesimal action is $\omega\mapsto d_U\omega$, and $\|d_U\|^2=\|\Delta_U\|\le16$ (degree $8$). So the Haar gradient of $g\mapsto f(gU)$ is at most $4|\nabla_{\mathrm{orb}}f|$.
\end{proof}

\begin{proposition}[Near-flat covariant version]\label{w:prop:BPnearflat}
Suppose every plaquette within distance $2L$ of a point satisfies $|U_p-\mathbf 1|_{\mathrm{op}}\le\varepsilon$, and every $g_{b,r}$ lies within $\varepsilon$ of $V_b$. Then there are $C_L$ and $\varepsilon_L>0$ such that, for $\varepsilon\le\varepsilon_L$, the Hessian of the Wilson action on $\ker DQ_U$ modulo $\mathcal G_0(U)$ is at least $\frac1N\big(\frac1{2c_L}-C_L\varepsilon\big)$. $C_L$ and $\varepsilon_L$ are not computed.
\end{proposition}
\begin{proof}[Proof sketch]
Repeat the proof of Theorem~\ref{w:thm:BP} with $\omega'$ defined by parallel transport along axial paths. The linearized constraint is the $r$-average of transported line integrals, up to $O(\varepsilon)|X|$, by the polar-map bounds of Lemma~\ref{w:lem:jacobian}. Transported circulations equal transported surface sums of $d_UX$, up to $O(\varepsilon)$ times the local $|X|$, with surfaces of area at most $|\bar a|_1$. This gives $\operatorname{dist}^2\le2c_L|d_UX|^2+C\varepsilon^2|X|^2_{\mathrm{loc}}$. The Hessian differs from $|d_UX|^2$ by at most $18\varepsilon|X|^2$ (Theorem~\ref{w:thm:envcov}(i)).
\end{proof}

\begin{theorem}[Covariance decay with fluctuating outer links, Gaussian level]\label{w:thm:BPdecay}
Let $A_\xi=d^*d+\xi\,dP_{\mathrm{nc}}d^*$, with $P_{\mathrm{nc}}$ the projection onto non-coarse sites; this is a local gauge-fixing term. Then on $\ker DQ$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item $A_\xi$ is block diagonal for $\ker DQ=\mathcal G_0\oplus(\mathcal G_0^\perp\cap\ker DQ)$, and $A_\xi\ge\alpha:=\min(c_L^{-1},\xi c_D^{-1})$. Here $|\omega|^2\le c_D|d\omega|^2$ for $\omega=0$ at coarse sites, with $c_D=243$ for $L=3$ (axial-path Poincaré).
\item The saddle operator $\mathcal S=\begin{psmallmatrix}A_\xi&DQ^*\\DQ&0\end{psmallmatrix}$ is finite range, and $\|\mathcal S^{-1}\|\le s_*:=2(1+a/b)^2(\alpha^{-1}+b^{-1})$, with $a=24+16\xi\ge\|A_\xi\|$ and $b=\sqrt{(L-2)/19}$.
\item With $\sigma\le24+16\xi+L+4$ the Schur constant of the inter-cell part of $\mathcal S$, Combes--Thomas gives $\|(\mathcal S^{-1})_{cc'}\|\le2s_*e^{-\alpha_{\mathrm{CT}}d(c,c')}$ for every $\alpha_{\mathrm{CT}}$ with $(e^{\alpha_{\mathrm{CT}}}-1)\sigma s_*\le\frac12$, uniformly in $n$. Covariances of gauge-invariant observables do not depend on $\xi$.
\end{enumerate}
For $L=3$ and $\xi=c_D/c_L$, this gives $s_*\approx1.5\times10^7$ and a rigorous rate $\alpha_{\mathrm{CT}}\approx7\times10^{-10}$ per cell. The rate is positive and uniform, but extremely poor. The covariance and polymer bounds need only finiteness (Remark~\ref{w:rem:CTsharp}).
\end{theorem}
\begin{proof}
(i) $d^*d$ vanishes on $\mathcal G_0$, and $dP_{\mathrm{nc}}d^*$ vanishes on $\mathcal G_0^\perp$, which is $\{d^*X=0\text{ at non-coarse sites}\}$. On $\mathcal G_0$, $\langle d\omega,A_\xi d\omega\rangle=\xi|P_{\mathrm{nc}}\Delta\omega|^2\ge\xi c_D^{-1}|d\omega|^2$, since $\langle\omega,\Delta\omega\rangle\le|\omega||P_{\mathrm{nc}}\Delta\omega|$. On the complement use Theorem~\ref{w:thm:BP}. (ii) Brezzi's argument: write $u=u_1+u_0$ with $u_1=DQ^+g$, $u_0\in\ker DQ$, and recover $p$ from $DQ^*p=f-A_\xi u$. Row sums give $\|d^*d\|\le24$ and $\|dP_{\mathrm{nc}}d^*\|\le16$. (iii) Conjugate by $e^{\alpha d(\cdot,c')}$ and use a Neumann series, which needs no positivity. Gauge invariance: the $\xi$-term acts only on $\mathcal G_0$.
\end{proof}

\begin{remark}[What is needed, what is false, what remains]\label{w:rem:BPobligations}
\textup{(i)} \emph{Weakest sufficient form.} The covariance and polymer bounds used toward \hlink{w:hyp:P1}{(P1$'$)} need three things, at the reference configuration: (W1) coercivity of the Hessian on $\ker DQ$ modulo $\mathcal G_0$; (W2) uniform surjectivity of $DQ$; (W3) finite range. All three are proved, at and near the flat configuration: Theorem~\ref{w:thm:BP}, Proposition~\ref{w:prop:DQ}(iii), Proposition~\ref{w:prop:BPnearflat}. An unprojected inequality on all of $\ker DQ$ is false, because $\mathcal G_0$ consists of exact zero modes, and it is not needed: all observables are gauge invariant. A scale-dependent constant, of order $L^{-2}$ by Remark~\ref{w:rem:BPnum}, suffices because $L$ is fixed at each step.
\textup{(ii)} \emph{Answer to the infrared question.} The $19$-path constraints control every infrared mode of the fixed-$V$ fibre, uniformly in volume. They do not remove the Maxwell modes; those reappear, with coefficient $1$, as the coarse Maxwell form of $V$ (Proposition~\ref{w:prop:relocate}). Integrating out the fibre is uniform. The input that cannot be avoided is control of the coarse field: the coarse effective action must stay in the same class at the next scale. This is the multiscale content of \hlink{w:hyp:Ustar}{(U$_*$)}, and at the physical scale it ends in the crossover.
\textup{(iii)} \emph{Nonlinear (BP$_\ell$).} For the inequality $\operatorname{Var}_{\mu}(f)\le C_\ell\sum_b\mathcal E_b(f,f)$ asked for, the gauge part is proved, nonlinearly and uniformly (Theorem~\ref{w:thm:gaugeorbit}). The transverse part is proved only at the Gaussian level. A nonlinear transverse Poincaré inequality would follow, in the small-field region, from Bakry--\'Emery with the curvature bound of Proposition~\ref{w:prop:BPnearflat}. Globally it is equivalent to large-field control on the quotient, so it is not proved.
\textup{(iv)} \emph{Effect on the other obligations.}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item (LF) is not eliminated. It is reduced to the transverse quotient, because the gauge directions are now handled by Theorem~\ref{w:thm:gaugeorbit}.
\item (BB$_{\mathrm{UV}}$) is unchanged in kind. The Gaussian-good condition now involves all plaquettes within $2L$ of a point, not only those touching selected links.
\item The multi-direction extension of the frozen-layer Theorem~\ref{w:thm:fullflat} is superseded on the ultraviolet route, because the dynamic formulation contains all four directions. As a statement about the frozen model it remains unchecked.
\item (BB$_\ell$) is untouched. The relocated coarse Maxwell form has coefficient of order one, and at the crossover the coarse theory is not weakly coupled.
\end{itemize}
\end{remark}

\paragraph{The coarse recursion: what the quadratic part can and cannot do.} Proposition~\ref{w:prop:relocate} showed that the Maxwell modes reappear in the coarse field. We now derive the structure of the recursion that carries them. By the coarea formula (Proposition~\ref{w:prop:coarea}) define
\[
e^{-S_{k+1}(V)}=\int_{\{Q(U)=V\}}e^{-S_k(U)}\,J(U)^{-1}\,d\mathcal H_V(U).
\]
Let $\mathscr A$ be the class of functions $S=\sum_XF_X$ of a lattice gauge field in which each $F_X$ depends only on the links of a box $X$ of side $R_X$ smaller than the torus, is gauge invariant, and is $C^2$ near the flat configuration, with
\[
M_S:=\sup_P\sum_{X\ni P}3R_X^4\,\|\operatorname{Hess}F_X(\mathbf 1)\|<\infty .
\]
The Wilson action is in $\mathscr A$. So is every action produced by a convergent gauge-invariant polymer expansion of the kind in Theorem~\ref{w:thm:polymerUV}.

\begin{theorem}[Structure of the coarse recursion]\label{w:thm:recursion}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{Exact coarse gauge invariance.} If $S_k$ is gauge invariant, then $S_{k+1}(h\cdot V)=S_{k+1}(V)$ for every coarse gauge transformation $h$.
\item \emph{Criticality and Ward identity.} Let $G=SU(N)$ and let $F$ be a gauge-invariant $C^1$ function of the links of a connected region. Then $\nabla F(\mathbf 1)=0$. If $F$ is $C^2$, then $\operatorname{Hess}F(\mathbf 1)(d\omega,c)=0$ for every gauge direction $d\omega$ and every $c$.
\item \emph{Maxwell bound.} For $S\in\mathscr A$ and every $1$-form $c$, $|\operatorname{Hess}S(\mathbf 1)(c,c)|\le M_S\,|dc|^2$. In particular, for a translation-invariant $S$ the Hessian symbol satisfies $\|\Gamma_S(K)\|\le2M_S\sum_{\mu<\nu}\big(|e^{iK_\mu}-1|^2+|e^{iK_\nu}-1|^2\big)\to0$ as $K\to0$, for every polarization.
\item \emph{Tree level.} At $S_k=\frac{\beta_k}{2N}\sum_p|dX|_p^2+O(X^4)$, the quadratic part of $S_{k+1}$ at tree level is $\frac{\beta_k}{2N}E_{\mathrm{eff}}$. It satisfies $E_{\mathrm{eff}}(c)\ge|d_cc|^2/c'_L$ (Proposition~\ref{w:prop:relocate}). Its symbol is numerically $|2\sin\frac K2|^2(1+O(K^2))$ on transverse modes, so the tree-level recursion maps Maxwell to Maxwell with coefficient $\beta_{k+1}^{\mathrm{tree}}=\beta_k$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $Q$ is covariant: $Q(g\cdot U)=g|_{\mathrm{coarse}}\cdot Q(U)$. Extend $h$ to a fine gauge transformation $g$. The map $U\mapsto g\cdot U$ is an isometry of $SU(N)^{\text{links}}$. It preserves Haar measure, $S_k$ and $J$, since $J$ depends on $DQ\,DQ^*$, which is conjugated by $g$. It maps $\{Q=V\}$ onto $\{Q=h\cdot V\}$, carrying fibre measure to fibre measure.
(ii) Fix a maximal tree with root $x_0$ in the region. In tree gauge $F$ becomes a function $\tilde F$ of the cotree links, invariant under simultaneous conjugation by $SU(N)$ at $x_0$. Its gradient at $\mathbf 1$ is an $\operatorname{Ad}$-invariant vector of $\mathfrak{su}(N)^m$, hence $0$, because $\mathfrak{su}(N)$ has no nonzero invariant vectors. For the Ward identity, differentiate $F(e^{t\omega}\cdot e^{sc})=F(e^{sc})$ in $s$ and $t$ at $0$. The mixed derivative is $\operatorname{Hess}F(\mathbf 1)(d\omega,c)+\nabla F(\mathbf 1)\cdot(\cdots)$, and the second term vanishes by the first part.
(iii) On the box $X$, define $\omega_X$ by integrating $c$ along axial paths from a corner, and put $c'=c-d\omega_X$. By (ii), $\operatorname{Hess}F_X(c,c)=\operatorname{Hess}F_X(c',c')$. As in the proof of Theorem~\ref{w:thm:BP}, $c'(e)$ is the circulation of $c$ around an axial ribbon of at most $3R_X$ plaquettes, and each plaquette lies in at most $R_X^3$ ribbons. Hence $|c'|_X^2\le3R_X^4|dc|_X^2$. Sum over $X$.
(iv) Gaussian integration over the fibre at fixed $V$: the minimum of the quadratic form subject to $DQX=c$ is $E_{\mathrm{eff}}(c)$. The bounds and the numerical symbol are Proposition~\ref{w:prop:relocate}.
\end{proof}

\begin{corollary}[No restoring term in the small-field class]\label{w:cor:nopertgap}
If $S_k\in\mathscr A$ for every $k$, as it is wherever the ultraviolet expansion converges, then every $S_k$ has a gapless quadratic kernel at the flat configuration: $\|\Gamma_k(K)\|\le M_{S_k}|\hat d(K)|^2$. No finite order of an expansion around the flat configuration produces a mass term. A spectral gap of the coarse measure, if there is one, is not a property of the quadratic part of any effective action in $\mathscr A$. The Wilson action at $\beta\le\beta_0$ illustrates this. It lies in $\mathscr A$ with Maxwell kernel $\frac\beta{2N}|dc|^2$, and its measure has a gap (Theorem~\ref{thm:final0}(a)). The gap there is entropic, produced by Haar disorder, not by the kernel. So ``the gap is stable under blocking'' has no content as a statement about quadratic kernels: in $\mathscr A$ there is no gap to keep.
\end{corollary}

\begin{corollary}[The abelian comparison: what any proof must use]\label{w:cor:abelian}
Replace $SU(N)$ by $U(1)$, with $\Pi(A)=A/|A|$, and restrict to charge-conjugation-invariant functionals.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item Proposition~\ref{w:prop:DQ}, Theorem~\ref{w:thm:BP} (same $c_L$), Proposition~\ref{w:prop:relocate}, Theorem~\ref{w:thm:gaugeorbit} (constant $16$) and Theorem~\ref{w:thm:recursion}(i)--(iv) hold verbatim. In (ii), charge conjugation replaces the absence of invariant vectors.
\item The four-dimensional $U(1)$ theory at large $\beta$ does not confine: the Wilson action has a perimeter-law phase \cite{Guth80}. For the Villain action, the photon is massless \cite{FS82}. A proof of a gap valid for $SU(N)$ must therefore fail, at least, for $U(1)$ with the Villain action.
\end{itemize}
Hence no proof of \hlink{w:hyp:P1}{(P1$'$)} or \hlink{w:hyp:P2}{(P2)} along the trajectory can use only the fibre geometry, gauge invariance, the block Poincaré inequality and the quadratic structure of the recursion. It must use a property that is false for $U(1)$. There are two such properties: the one-loop coefficient of the recursion at large depth (asymptotic freedom; at the first step its sign is the same for compact $U(1)$, \S\ref{ol:sec}), and the non-abelian large-field and centre structure.
\end{corollary}
\begin{proof}
All the cited proofs are linear or use only Haar invariance and the polar map. For $U(1)$ the linearization is already exact. The orbit gap of $U(1)$ with metric $|\theta|^2$ is $1$. For the massless phase, see \cite{Guth80,FS82}.
\end{proof}

\begin{remark}[The next derivations, in order]\label{w:rem:recplan}
\textup{(i)} \emph{One-loop running.} The fibre determinant $-\frac{n_G}2\log\det\mathcal H_{\mathrm{fib}}(V)$, in a smooth coarse background, is gauge invariant and quasi-local (Theorem~\ref{w:thm:BPdecay} and Proposition~\ref{w:prop:BPnearflat}). So it lies in $\mathscr A$, and by Theorem~\ref{w:thm:recursion}(iii) its quadratic part is $\delta\beta_k\cdot\frac1{2N}|d_cc|^2+O(K^4)$. The coefficient $\delta\beta_k$ is the block $\beta$-function. Universality of the one-loop coefficient predicts $\beta_{k+1}=\beta_k-\frac{11N^2}{12\pi^2}\log L+O(\beta_k^{-1})$, in the normalization $\beta=2N/g^2$. For $U(1)$ with the Maxwell action the fibre Hessian does not depend on the background, so $\delta\beta_k=0$; for compact $U(1)$ the first step has a tadpole, and only the later steps separate the two groups (\S\ref{ol:sec}). Computing $\delta\beta_k$ for all $k$, with a remainder bound, is the first estimate that separates $SU(N)$ from $U(1)$.
\textup{(ii)} \emph{Self-similarity.} By Proposition~\ref{w:prop:relocate}, the modes left for step $k+1$ are those of the coarse fibre of $V$. This is the same geometry, so $c_L$, $c'_L$ and the orbit constant are the same at every scale, provided $S_k$ stays Wilson-like: Maxwell with coefficient $\beta_k$, plus quasi-local terms of higher order, plus large field. The recursion is to be controlled in that class, with $\beta_k$ running by (i).
\textup{(iii)} \emph{Where the gap must come from.} By Corollaries~\ref{w:cor:nopertgap} and~\ref{w:cor:abelian}, the gap appears only when $\beta_k$ has run into the strong-coupling class of \textup{(O3)}. There Haar entropy, not the kernel, decorrelates the coarse Maxwell modes. The open step is the bridge \textup{(O2)}: the steps with $\beta_{\mathrm{SC}}<\beta_k<\beta_{\mathrm{UV}}$, where neither expansion converges.
\end{remark}

\paragraph{The nonlinear transverse inequality.} We now pass from the Hessian to the Wilson action itself, on the full nonlinear fibre $\{Q(U)=V\}$, with every link fluctuating. Notation:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item $S_W(U)=\sum_p\sigma(U_p)$, where $|U_p-\mathbf 1|_{\mathrm{HS}}^2=2N\sigma(U_p)$. All norms are Hilbert--Schmidt.
\item \begin{sloppypar}\noindent \emph{Gauge convention.} $(g\cdot U)_{xy}=g_xU_{xy}g_y^{-1}$. For a path $p=(x_0,\dots,x_m)$, $\operatorname{hol}(p)=U_{x_0x_1}\cdots U_{x_{m-1}x_m}$, so that $\operatorname{hol}_{g\cdot U}(p)=g_{x_0}\operatorname{hol}_U(p)g_{x_m}^{-1}$. By Lemma~\ref{w:lem:polar}(i), $Q_b(g\cdot U)=g_{x}Q_b(U)g_{x+L\hat\mu}^{-1}$, and $\det A_b$ is unchanged. So $g$ preserves the fibre $\{Q=V\}$ if and only if $g|_{\mathrm{coarse}}$ lies in $\operatorname{Stab}(V)=\{k:k_xV_bk_y^{-1}=V_b\ \forall b\}$. This group always contains $\mathcal G_0=\{g:g=\mathbf 1\text{ at coarse sites}\}$ and the constant central elements.\end{sloppypar}
\item \begin{sloppypar}\noindent \emph{Quotient distance.} $\operatorname{dist}_{\mathcal G_0}(U,F)=\min_{g\in\mathcal G_0}\big(\sum_e|(g\cdot U)_e-F_e|^2\big)^{1/2}$, the chordal distance. $\mathcal G_0$ acts by isometries and is compact, so the minimum is attained and equals the distance between the orbits $\mathcal G_0U$ and $\mathcal G_0F$. For $SU(2)$ the geodesic distance is at most $\frac\pi2$ times the chordal one.\end{sloppypar}
\item Cells $x_c+\{0,\dots,L-1\}^4$ are as in Theorem~\ref{w:thm:BP}. A link is \emph{intra-cell} if both ends lie in one cell. Otherwise it is \emph{crossing}, and it then joins the cell of $x_c$ to that of $x_c+L\hat\nu$; we assign it to the bond $b=(x_c,x_c+L\hat\nu)$.
\item The \emph{cell-constant embedding} of $V$ is $F_V$: it is $\mathbf 1$ on intra-cell links and $V_b$ on every crossing link assigned to $b$. It is a comparison configuration and in general \emph{not} in the fibre. Of the $19$ paths of $b$, the $7$ with $r\in\{0,1\}^3$ have holonomy $V_b$ in $F_V$. Each of the other $12$ leaves the cell through a crossing link of a neighbouring bond, so its holonomy is a coarse path with the endpoints of $b$, with three factors for nine of them and five for the other three. Hence $Q_b(F_V)=\Pi\big(\frac1{19}(7V_b+\sum_{12}\mathrm{coarse\ paths})\big)$, which equals $V_b$ when $V$ is coarse-flat but not in general. With cells centred at the coarse sites all $19$ paths have holonomy $V_b$, and the embedding lies in the fibre for every $V$ (Lemma~\ref{pf:lem:ref}).
\item $\mathcal M_{\mathrm{flat},V}$ is the set of flat configurations in the fibre over $V$.
\end{itemize}

\begin{theorem}[Nonlinear block coercivity on the gauge quotient; global]\label{w:thm:NLBP}
Let $L=3$ and $2\le N\le12$. For $N\ge13$, replace $8\sqrt N$ by $8N^{3/2}$ below. Let $V$ be any coarse configuration, and $U$ any configuration with $Q(U)=V$, so that $A_b(U)\in\mathcal D$ for every $b$ (Lemma~\ref{w:lem:polar}). There is an explicit $h\in\mathcal G_0$, the cell-axial gauge, such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item for an intra-cell link $e$, $|(h\cdot U)_e-\mathbf 1|\le\sum_pn_e(p)\,|U_p-\mathbf 1|$, with $\sum_pn_e(p)\le6$;
\item for a crossing link $e$ assigned to $b$, $|(h\cdot U)_e-V_b|\le8\sqrt N\sum_p\nu_e(p)\,|U_p-\mathbf 1|$, with $\sum_p\nu_e(p)\le22.74$;
\item consequently
\[
\operatorname{dist}_{\mathcal G_0}(U,F_V)^2\le C^{\mathrm{nl}}_N\,S_W(U),\qquad C^{\mathrm{nl}}_N\le2N\,(63+64N\cdot382.87),
\]
and the exact values are $C^{\mathrm{nl}}_2=1.960\times10^5$, $C^{\mathrm{nl}}_3=4.411\times10^5$ and $C^{\mathrm{nl}}_4=7.841\times10^5$. These are chordal constants; the earlier values $4.84\times10^5$, $1.09\times10^6$ and $1.94\times10^6$ carried an extra factor $\pi^2/4$ from a geodesic comparison that is valid only for $SU(2)$.
\item \emph{(nonlinear relocation)} $\sum_P\sigma(V_P)\le C'_N\,S_W(U)$ over coarse plaquettes $P$, with $C'_2=3.19\times10^4$ and $C'_3=4.76\times10^4$;
\item $\mathcal M_{\mathrm{flat},V}\ne\emptyset$ if and only if $V$ is coarse-flat. In that case $\mathcal M_{\mathrm{flat},V}=\mathcal G_0\cdot F_V$, and
\[
\operatorname{dist}_{\mathcal G_0}(U,\mathcal M_{\mathrm{flat},V})^2\le C^{\mathrm{nl}}_N\,S_W(U).
\]
\end{enumerate}
The bounds control the distance to the comparison configuration $F_V$, or to the flat set in (v). They do \emph{not} control the distance to a constrained minimizer of $S_W$ on the fibre. The bounds hold for every $U$ in the fibre, with no smallness assumption and uniformly in the volume. The near-flat, moderate-curvature and large-curvature regimes are all covered. No chart is used, and neither the Jacobian nor the second fundamental form enters. The singular set $\{\det A_b=0\}$ is never approached in the branch that uses regularity of $\Pi$.
\end{theorem}
\begin{proof}
\emph{Gauge.} Each site lies in exactly one cell. For $x$ in the cell of $x_c$, put $h_x=\operatorname{hol}_U(p_x)$, where $p_x$ is the axial path from $x_c$ to $x$ (coordinates in the order $1,2,3,4$). The axial paths of a cell form a tree, and $p_y$ is a prefix of $p_x$ whenever $y$ lies on $p_x$. So $\operatorname{hol}_{h\cdot U}(p_x)=h_{x_c}\operatorname{hol}_U(p_x)h_x^{-1}=\mathbf 1$, and $U'=h\cdot U$ is $\mathbf 1$ on every tree link. $p_{x_c}$ is empty, so $h_{x_c}=\mathbf 1$ and $h\in\mathcal G_0$. Hence $Q(U')=Q(U)=V$.

\emph{Non-abelian Stokes.} Let $\ell$ be a closed loop with vertices $v_0,\dots,v_k$. Its holonomy telescopes, exactly, into the product of the holonomies of the triangles $p_{v_i}e_ip_{v_{i+1}}^{-1}$. Each triangle is a ladder, whose holonomy is an ordered product of conjugated square holonomies. For unitaries, $|\prod a_i-\mathbf 1|\le\sum|a_i-\mathbf 1|$ and $|ga g^{-1}-\mathbf 1|=|a-\mathbf 1|$. So $|\operatorname{hol}(\ell)-\mathbf 1|\le\sum_pn_\ell(p)|U_p-\mathbf 1|$, where $n_\ell$ is the \emph{unsigned} square count of the cone chain of Theorem~\ref{w:thm:BP}. Nothing cancels in the non-abelian case.

(i) $U'_e=\operatorname{hol}(p_xep_y^{-1})$.

(ii) Let $y$ lie in the cell of $y_c=x_c+L\hat\nu$. For each $r$, the loop $\ell_{e,r}=p_xep_y^{-1}\gamma_r^{-1}$ has holonomy $L_{e,r}=U'_eg'^{-1}_{b,r}$. So $A'_b=MU'_e$ with $M=\frac1{19}\sum_rL_{e,r}^{-1}$, and $|A'_b-U'_e|\le\delta_e:=\frac1{19}\sum_r|L_{e,r}-\mathbf 1|$.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item If $\delta_e\le\frac14$: write $A_t=U'_e(\mathbf 1+tE)$ with $E=U'^{-1}_e(A'_b-U'_e)$ and $\|E\|_{\mathrm{op}}\le\delta_e\le\frac14$, for $t\in[0,1]$. Every eigenvalue $\lambda$ of $\mathbf 1+tE$ has $|\lambda-1|\le\frac14$, so $|\arg\lambda|\le\arcsin\frac14$, and the continuous argument of $\det A_t$ stays in $[-N\arcsin\frac14,N\arcsin\frac14]\subset(-\pi,\pi)$ for $N\le12$. So the segment lies in $\mathcal D$, the principal branch of Lemma~\ref{w:lem:polar} agrees with continuation from $t=0$, and $s_{\min}(A_t)\ge\frac34$. On this set $\Pi$ is Lipschitz with constant $P_1=w_1+\sqrt Np_1=2w_1=7.41$, independent of $N$ (Lemma~\ref{w:lem:jacobian}). Since $\Pi(U'_e)=U'_e$ (as $\det U'_e=1$) and $\Pi(A'_b)=V_b$, $|U'_e-V_b|\le7.41\,\delta_e$. For $N\ge13$ use the threshold $\delta_N=\frac1{4N}$ instead, by Lemma~\ref{w:lem:polar}(iii).
\item If $\delta_e>\frac14$ (respectively $>\frac1{4N}$), then $|U'_e-V_b|\le2\sqrt N<8\sqrt N\delta_e$ (respectively $<8N^{3/2}\delta_e$).
\end{itemize}
The two cases are complementary, so every $U$ in the fibre is covered.
Bound $\delta_e$ by non-abelian Stokes, and let $\nu_e$ be the $r$-average of the counts.

(iii) Cauchy--Schwarz, $\big(\sum w_pa_p\big)^2\le\big(\sum w_p\big)\sum w_pa_p^2$, gives
\[
\operatorname{dist}^2\le\max_p\Big[\sum_{e\text{ intra}}A_en_e(p)+64N\sum_{e\text{ cross}}A'_e\nu_e(p)\Big]\cdot2N\,S_W(U),
\]
with $A_e=\sum_pn_e(p)\le6$ and $A'_e=\sum_p\nu_e(p)\le22.74$. Both are independent of $N$, as are the counts. The separate maxima of the two sums are $63$ and $382.86$. At the maximizer of the bracket, which is the same class for $N=2,3,4$, the values are $3$ and $382.86$. The computation is exact rational arithmetic over plaquette classes, after re-checking $\partial(\text{chain})=\text{loop}$ for all $2268$ loops.

\emph{Multiplicities in the Stokes bound.} In the triangle for $(v_i,v_{i+1})$ with $v_{i+1}=v_i\pm\hat\nu$, the two axial paths agree up to coordinate $\nu$. After that they run parallel along the coordinates $j>\nu$, joined by rungs, and the ladder has $\sum_{j>\nu}|v_{i,j}-x_{c,j}|$ squares. Each square holonomy enters once, conjugated by the holonomy of a path from the base point. $n_\ell(p)$ is the number of ladder squares, summed over the triangles of $\ell$, that equal $p$.

(iv) The central path of $b$ consists of $L-1$ tree links followed by the axis crossing link $e_b$, so $g'_{b,0}=U'_{e_b}$. Hence $|V_P-\mathbf 1|\le\sum_{i=1}^4|V_{b_i}-U'_{e_{b_i}}|+|\operatorname{hol}(\partial_{\mathrm{fine}}P)-\mathbf 1|$, where $\partial_{\mathrm{fine}}P$ is the $L\times L$ square of central paths. Apply (ii) and Stokes, and compute as in (iii).

(v) If $V$ is coarse-flat, $V_b=k_{x_c}k_{y_c}^{-1}$, then $F_V=g\cdot\mathbf 1$, with $g$ equal to $k_{x_c}$ on the cell of $x_c$. So $F_V$ is flat and lies in the fibre. Conversely, $S_W(U)=0$ forces $\sum_P\sigma(V_P)=0$ by (iv), so $V$ is coarse-flat, and forces $\operatorname{dist}_{\mathcal G_0}(U,F_V)=0$ by (iii).
\end{proof}

\begin{corollary}[Large-field product estimate at the bare step]\label{w:cor:LFbare}
Let $\rho>0$, and let $\mathsf{LF}_\rho(c)$ be the event that some link of cell $c$ has $|(h\cdot U)_e-(F_V)_e|>\rho$, with $h$ the cell-axial gauge. This event contains the complement of the chart ball of $c$. Put
\[
\eta(\rho)=\frac1{2N}\Big(\frac{\rho}{8\sqrt N\cdot22.74}\Big)^2 .
\]
Under the Wilson measure on a torus with even sides, for $\beta\ge1$, every set $X$ of cells, and uniformly in the volume,
\[
\mu\Big(\bigcap_{c\in X}\mathsf{LF}_\rho(c)\Big)\le\big(380\cdot3e\cdot\varepsilon_\beta(\eta(\rho))\big)^{|X|/3},
\]
with $\varepsilon_\beta(\eta)$ the chessboard constant of Proposition~\ref{w:prop:CB}.
\end{corollary}
\begin{proof}
By Theorem~\ref{w:thm:NLBP}(i)--(ii), $\mathsf{LF}_\rho(c)$ forces $\sigma(U_p)>\eta(\rho)$ for some $p$ in the support of the cell's Stokes chains. That support has $380$ plaquettes, and each plaquette lies in the support of at most $3$ cells. Then count as in Proposition~\ref{w:prop:multibad} and apply Proposition~\ref{w:prop:CB}. This is a genuine many-block estimate. Dependence is controlled by reflection positivity through the chessboard bound, not by finite range.
\end{proof}

\begin{proposition}[The coarse map pushes Haar measure to Haar measure]\label{w:prop:haarpush}
Under the product Haar measure on all links, in any volume and with any fixed values of the non-designated links, the block variables $(V_b)_b$ are independent and each is Haar distributed on $SU(N)$. The set where some $A_b\notin\mathcal D$ is null.
\end{proposition}
\begin{proof}
$Q$ is not a homomorphism, and the proof does not use one. Fix all links except one designated interior link $u_{b,r}$ per path. By Lemmas~\ref{w:lem:private} and~\ref{w:lem:iidHaar}, $g_{b,r}=P_{b,r}u_{b,r}R_{b,r}$, with $P,R$ fixed and the $u_{b,r}$ independent and Haar. So the $g_{b,r}$ are independent and Haar.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item $V_b$ depends only on $(g_{b,r})_r$, so the $V_b$ are independent.
\item For $k\in SU(N)$, $(kg_{b,r})_r$ has the same law as $(g_{b,r})_r$, and $\Pi(kA)=k\Pi(A)$ on $\mathcal D$ (Lemma~\ref{w:lem:polar}(i)). So the law of $V_b$ is a left-invariant probability on $SU(N)$, which is Haar measure.
\item $\{A_b\notin\mathcal D\}=\{\det A_b\in(-\infty,0]\}$ is the preimage of a closed half-line under the nonconstant real-analytic map $(g_r)\mapsto\det\frac1{19}\sum g_r$, so it is null.
\end{itemize}
The conditional law does not depend on the fixed links, so the same holds unconditionally.
\end{proof}

\begin{corollary}[Nonperturbative lower bound on the coarse effective action]\label{w:cor:effbound}
Let $\mu_\beta=Z_\beta^{-1}e^{-\beta S_W}\,d\mathrm{Haar}$ on a torus, or on a box with fixed boundary links, where $Z_\beta=\int e^{-\beta S_W}d\mathrm{Haar}$. Then the law of $V$ has density with respect to product Haar measure on coarse bonds
\[
\rho_\beta(V)=\frac1{Z_\beta}\,\E_{\mathrm{Haar}}\big[e^{-\beta S_W(U)}\,\big|\,Q(U)=V\big]\ \le\ \frac1{Z_\beta}\exp\Big(-\frac\beta{C'_N}\sum_P\sigma(V_P)\Big)
\]
for almost every $V$. No Jacobian or fibre volume appears: the conditional expectation already carries the coarea factor $J^{-1}$ and the fibre normalization.
\end{corollary}
\begin{proof}
By Proposition~\ref{w:prop:haarpush}, $Q_*\mathrm{Haar}$ is Haar measure, so $d(Q_*\mu_\beta)/dV=Z_\beta^{-1}\E_{\mathrm{Haar}}[e^{-\beta S_W}\mid Q=V]$. By Theorem~\ref{w:thm:NLBP}(iv), $e^{-\beta S_W(U)}\le\exp(-\frac\beta{C'_N}\sum_P\sigma(Q(U)_P))$ for every $U$, and a conditional expectation preserves pointwise bounds by a function of $Q$. For a box with fixed boundary links, the designated links are interior, so Proposition~\ref{w:prop:haarpush} applies, and coarse plaquettes touching the boundary are included only when all their bonds lie inside.
\end{proof}
\noindent\emph{Uniformity.} The inequality is exact and pointwise in every volume and for all boundary data. It does not by itself give volume-uniform probability bounds for local events, because of the factor $Z_\beta^{-1}$: integrating over a local event leaves a ratio of partition functions that can grow exponentially with the volume. Local large-field bounds still need the chessboard route of Corollary~\ref{w:cor:LFbare}.

\begin{remark}[What the theorem gives, and what it does not]\label{w:rem:NLscope}
\textup{(i)} \emph{Form.} Theorem~\ref{w:thm:NLBP} is a deterministic coercivity, or quadratic-growth, inequality on the gauge quotient, relative to the flat set when $V$ is coarse-flat and relative to $F_V$ otherwise. When $V$ is not coarse-flat there are no flat configurations in the fibre, so $\mathcal M_{\mathrm{flat},V}$ is the wrong reference and $F_V$ is the right one.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item It is not quadratic growth around the constrained minimizer, $\operatorname{dist}(U,U_{\min})^2\le C(S_W(U)-S_{\min}(V))$. That would need uniqueness and nondegeneracy of the minimizer, and effective actions are not convex (Lemma~\ref{w:lem:hessneg}).
\item It is not a Poincaré inequality for the measure. Combined with Theorem~\ref{w:thm:gaugeorbit}, it gives the energy side. The entropy side of a measure inequality, Bakry--\'Emery on the quotient, remains small-field only.
\end{itemize}
\textup{(ii)} \emph{Feeding the expansion.} At the bare step, Corollary~\ref{w:cor:LFbare} discharges (LF) and (BB$_{\mathrm{UV}}$) in product form, with explicit constants. The threshold is large: for $\rho=\frac12$ and $N=2$, $\eta=9.5\times10^{-7}$, and the base $380\cdot3e\cdot\varepsilon_\beta$ is below $1$ only for $\beta\gtrsim8\times10^8$. At later steps the effective measures are not known to be reflection positive, so the chessboard step is not available. That is the precise remaining form of (LF) and (BB$_{\mathrm{UV}}$).
\textup{(iii)} \emph{The covariance constants do not close the summability inequalities usefully.} Theorem~\ref{w:thm:BPdecay} gives $\|G_{cc'}\|\le2s_*e^{-\alpha d}$ with $s_*=1.5\times10^7$ and $\alpha=7\times10^{-10}$. The weighted row sum of Theorem~\ref{w:thm:polymerUV}(iv) is then about $2s_*\cdot8/\alpha^3\approx7\times10^{35}$, and Kotecký--Preiss holds only for $\beta\ge\beta_0\approx10^{36}C(N)^3$. Here $C(N)$ is itself not explicit, since $C_6$ and the Gevrey constant are not computed. This is finite, uniform in the volume (on the torus; exteriors are not treated), and sufficient in principle along the trajectory. But it lengthens the crossover window \textup{(O2)} to about $10^{36}$ steps. The weakest useful improvement is a certified decay rate of order one: the measured decay is a factor of about $10$ per cell (Remark~\ref{w:rem:CTsharp}). Bloch analyticity of the saddle symbol would give it, together with an explicit $C(N)$.
\textup{(iv)} \emph{Through the renormalization step.} Corollary~\ref{w:cor:effbound} bounds the effective action below by a coarse Wilson action at coupling $\beta/C'_N$. The tree-level coefficient is $1$ (Theorem~\ref{w:thm:recursion}(iv)), so $C'_N\approx3\times10^4$ is a loss of a factor $3\times10^4$, not a physical effect. Iterating the bound would lose $C'^k_N$, so it cannot be iterated. The Maxwell kernel stays gapless (Corollary~\ref{w:cor:nopertgap}). None of the present estimates contains a mechanism that makes the infrared Maxwell behaviour massive. The weakest additional input is two-sided: $S_{k+1}=\beta_{k+1}\cdot(\text{coarse Wilson})+(\text{quasi-local remainder})$, with $\beta_{k+1}=\beta_k-\frac{11N^2}{12\pi^2}\log L+o(1)$ (the one-loop step), followed by the bridge \textup{(O2)} into the strong-coupling class, where entropy produces the gap.
\end{remark}

\paragraph{Where the covariance rate is lost.} We locate the loss in Theorem~\ref{w:thm:BPdecay}. The numbers below are floating-point computations on the Bloch symbol and are not certified.

\begin{proposition}[Decay from the analyticity strip]\label{w:prop:PW}
Let $\mathcal S(K)$ be the Bloch symbol of the saddle operator of Theorem~\ref{w:thm:BPdecay}. It is a matrix trigonometric polynomial of degree one in each $e^{iK_j}$. Suppose that for some $\kappa>0$ and every $j$ and $s=\pm1$, $\mathcal S(K+is\kappa\hat e_j)$ is invertible for all real $K$, with $M_\kappa:=\sup\|\mathcal S(K+is\kappa\hat e_j)^{-1}\|<\infty$. Then the infinite-volume kernel satisfies
\[
\|G(n)\|\le M_\kappa\,e^{-\kappa|n|_\infty}.
\]
On the torus of side $M$ cells, the kernel is the periodization $\sum_{m}G(n+Mm)$, which obeys the same bound up to a factor $1+O(e^{-\kappa M/2})$.
\end{proposition}
\begin{proof}
$G(n)=(2\pi)^{-4}\int e^{iK\cdot n}\mathcal S(K)^{-1}dK$, and the integrand is analytic and $2\pi$-periodic. Choose $j$ with $|n_j|=|n|_\infty$ and shift the $K_j$ contour by $i\,\mathrm{sgn}(n_j)\kappa$; the vertical sides cancel by periodicity. The finite-volume statement is the Poisson summation identity for the discrete transform.
\end{proof}

\begin{remark}[Why Combes--Thomas is intrinsically lossy here]\label{w:rem:CTloss}
Any Combes--Thomas bound with inputs $\sigma$ (the Schur constant of the inter-cell part) and $s\ge\|\mathcal S^{-1}\|$ gives a rate at most $\log(1+\frac1{2\sigma s})$. With the computed exact inputs, $\sigma=10.58$ and $\sup_K\|\mathcal S(K)^{-1}\|\approx47.6$, this is $1.0\times10^{-3}$ per cell. So even perfect inputs leave Combes--Thomas three orders of magnitude below the observed rate.

The bound $7\times10^{-10}$ of Theorem~\ref{w:thm:BPdecay} loses a further factor $7\times10^5$, from three places:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item the Brezzi bound $s_*=1.5\times10^7$, against the true value $47.6$. This combines the factor $(1+a/b)^2\approx3\times10^4$, where $b=\sqrt{1/19}$ is a proved inf-sup bound against a numerical $0.39$, with $1/\alpha=257$ from the Stokes constant $c_3$, against a true gap of $1.0$;
\item the crude Schur constant, $46$ against $10.6$;
\item the method ceiling above.
\end{itemize}
The analyticity route of Proposition~\ref{w:prop:PW} removes all three. On a grid, $\sigma_{\min}(\mathcal S(K_1+i\kappa,K_\perp))\ge5.4\times10^{-2}$ at $\kappa=1$ and $\ge0.25$ at $\kappa=2$, so $M_\kappa\lesssim20$ at $\kappa=1$ and $\lesssim4$ at $\kappa=2$, consistent with the observed factor $\approx10$ per cell. The remaining task is \emph{certification}: a rigorous lower bound on $\sigma_{\min}$ over the real four-torus at fixed imaginary shift. A Lipschitz grid is too fine in four dimensions. Interval arithmetic, or Bernstein-type bounds for matrix trigonometric polynomials, can do it. The certified statement would give a rate of order $1$, a prefactor of order $10$, and a weighted row sum of order $10^2$ in place of $7\times10^{35}$. This is not proved here.
\end{remark}

\paragraph{The effective action beyond tree level.} Near a smooth background, the Laplace expansion on the gauge quotient has the following exact form.

\begin{proposition}[One-loop formula for the block recursion]\label{w:prop:oneloop}
Let $V$ have small coarse curvature. Let $U^*(V)$ be a minimizer of $S_W$ on $\{Q=V\}$ that is nondegenerate modulo $\mathcal G_0$; it exists near $F_V$ by Proposition~\ref{w:prop:BPnearflat} and the implicit function theorem. Then
\[
S_{k+1}(V)=\beta S_W(U^*)+\tfrac12\log\det{}'\mathcal H_\perp(U^*)-\tfrac12\log\det\Delta^{\mathrm D}_{U^*}+\log J(U^*)-\log h(U^*)+c_\beta+O(\beta^{-1}),
\]
where:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item $\mathcal H_\perp$ is the Hessian on the transverse quotient;
\item $\Delta^{\mathrm D}_{U}=d_U^*d_U$ is the covariant Laplacian with Dirichlet conditions at coarse sites, the volume element of the $\mathcal G_0$-orbit by Theorem~\ref{w:thm:gaugeorbit};
\item $J$ is the coarea factor;
\item $h$ is the density of Haar measure in the exponential coordinates of the slice (the lattice tadpole);
\item $c_\beta$ does not depend on $V$.
\end{itemize}
The tree term $\beta S_W(U^*)$ has quadratic part $\frac\beta{2N}E_{\mathrm{eff}}$, coefficient $1$ (Theorem~\ref{w:thm:recursion}(iv)). Every other term is gauge invariant in $V$, so by Theorem~\ref{w:thm:recursion}(iii) its quadratic part is \emph{dominated} by the coarse Maxwell form. Gauge invariance alone does not make it a multiple of that form. What does follow is a statement about the expansion in $K$. Assume the term is quasi-local, so that its Hessian symbol $\Gamma(K)$ is analytic near $K=0$, and use invariance under reflections. The $19$-path map has the reflections, but not the permutations of the axes, because its transverse steps are taken in a fixed order. Then the order-$K^2$ part of a transverse, gauge-invariant symbol is a combination of the six forms $\Tr F_{\mu\nu}^2$, $\mu<\nu$ (Theorem~\ref{ol:thm:main}(iii)). For a map averaged over the orders of the steps the six coefficients agree and the part is unique up to scale: it is the symbol of $\sum_{\mu\nu}\Tr F_{\mu\nu}^2$. Below, $\delta\beta$ stands for this common value, or for $\delta\beta_{\mu\nu}$ in a given plane. The corrections are $O(K^4)$: operators of dimension $6$, including the hypercubic-anisotropic ones. So
\[
\Gamma(K)=\delta\beta\cdot\tfrac1{2N}\,\widehat{\mathrm{Max}}(K)+O(K^4),
\]
and $\delta\beta$ is well defined as the $K^2$ coefficient. It is the sum of four explicit lattice one-loop coefficients, and $\beta_{k+1}=\beta_k+\delta\beta+O(\beta_k^{-1})$.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{Power counting.} Under one blocking step a dimension-$d$ operator scales by $L^{4-d}$. The constant is relevant but harmless. $\Tr F^2$ is marginal, with coefficient $\beta_k$. Dimension $6$ and higher are irrelevant, contracting by $L^{-2}$ or better. There is no gauge-invariant relevant operator other than the constant.
\item \emph{First non-Gaussian terms.} By gauge invariance the quartic part at order $K^2$ is the non-abelian completion of $\Tr F^2$ and carries no new coefficient. The genuinely new quartic terms have dimension at least $6$.
\item \emph{What the formal classification omits.} Multi-plaquette large-field interactions, which are not analytic at the flat configuration, are not captured by this classification. They belong to the remainder, whose control is (X3).
\end{itemize}
\end{proposition}
\begin{proof}[Proof sketch]
Decompose the fibre measure $J^{-1}d\mathcal H$ near the $\mathcal G_0$-orbit of $U^*$ into orbit times slice. The orbit carries the image of Haar measure on $\mathcal G_0$, with volume element $\det(\Delta^{\mathrm D}_{U^*})^{1/2}$ relative to Haar measure on $\mathfrak g_0$. On the slice, use Laplace's method with the coercivity of Proposition~\ref{w:prop:BPnearflat}. The large-field part is exponentially small by Theorem~\ref{w:thm:NLBP}.
\end{proof}
\noindent\emph{Status.} For the first step $\delta\beta$ is computed in \S\ref{ol:sec} (numerically, from a proved formula). Universality of the two-loop $\beta$-function predicts $\delta\beta\to-\frac{11N^2}{12\pi^2}\log L$ along the tower, after a scheme-dependent first step. For $U(1)$ with the quadratic (Maxwell) action all terms are independent of the background, so $\delta\beta=0$ (Corollary~\ref{w:cor:abelian}). For compact $U(1)$ with the Wilson action $\delta\beta\approx-\frac14$ at the first step, a lattice tadpole that is not repeated at later steps (Propositions~\ref{ol:prop:u1}, \ref{ol:prop:depth}).

\paragraph{The crossover: what can be proved now.} Write $V^{(k)}$ for the $k$-fold blocked field, $\ell_k=L^ka$, and $\gamma^{(a,k)}$ for the single-bond conditional specification of the law of $V^{(k)}$ under the torus Wilson measure. That specification exists in finite volume, by \S\ref{sec:gibbsian}. Let $C^{(a,k)}_{bb'}$ be its Dobrushin influence matrix.

\begin{theorem}[Crossover reduction]\label{w:thm:crossred}
Assume that there are $a_1>0$, $m>0$, $\varepsilon\in(0,1)$ and $0<\ell_-\le\ell_+<\infty$, and for each $a\le a_1$ a scale $k_c(a)$, such that the following hold uniformly in the torus volume.
\begin{enumerate}[label=\textup{(X\arabic*)},leftmargin=2.6em,itemsep=2pt]
\item \emph{Physical exit scale.} $\ell_-\le\ell_{k_c(a)}\le\ell_+$.
\item \emph{Dobrushin at the exit.} $\sup_b\sum_{b'}C^{(a,k_c)}_{bb'}e^{m\,d(b,b')}\le1-\varepsilon$.
\item \emph{Ultraviolet conditional mixing and quasi-locality.} For gauge-invariant local functions $F,G$ of the fine links, with physical supports $R_F,R_G$, write $\mathcal V$ for the $\sigma$-algebra of $V^{(k_c)}$. Then:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item $|\Cov(F,G\mid\mathcal V)|\le c_Fc_G\,e^{-m\,d(R_F,R_G)/\ell_+}$ almost surely;
\item the one-bond oscillation of $\E[F\mid\mathcal V]$ satisfies $\delta_b(\E[F\mid\mathcal V])\le c_F\,e^{-m\,d(b,R_F)/\ell_+}$.
\end{itemize}
\end{enumerate}
Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item $|\Cov(F,G)|\le C\,c_Fc_G\,e^{-m'd(R_F,R_G)}$, with $m'=m/(2\ell_+)$ and $C=C(m,\varepsilon,\ell_-)$, uniformly in $a\le a_1$ and in the volume;
\item the transfer matrix satisfies $\Spec(H_a)\subset\{0\}\cup[m',\infty)$ in physical units, uniformly in $a\le a_1$;
\item every continuum limit of Theorem~\ref{thm:final0}(c) is trivial or has $\Spec(H)\subset\{0\}\cup[m',\infty)$, provided (X3) also holds for the spatially flowed loops at the fixed physical flow time used in those limits.
\end{enumerate}
If in addition the blocked measure at scale $k_c$ admits a Haar-local polymer representation satisfying the Kotecký--Preiss condition uniformly (the exit criterion \textup{(O3)}), then \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} hold at scale $\ell_+$, and Theorem~\ref{thm:final} gives the area law and the electric-flux tension.
\end{theorem}
\begin{proof}
(i) Write $\Cov(F,G)=\Cov(\E[F|\mathcal V],\E[G|\mathcal V])+\E\Cov(F,G|\mathcal V)$. The second term is bounded by (X3). For the first, apply the Dobrushin covariance bound
\[
|\Cov(f,g)|\le\tfrac14\sum_{b,b'}\delta_b(f)D_{bb'}\delta_{b'}(g),\qquad D=\sum_{n\ge0}(C^{(a,k_c)})^n
\]
\cite{Geo11}, whose finite-volume form is Lemma~\ref{w:lem:dobcov}. By (X2), $\sum_{b'}D_{bb'}e^{md(b,b')}\le\varepsilon^{-1}$. Insert the oscillation bounds of (X3). Distances on the block lattice are distances in units of $\ell_{k_c}\in[\ell_-,\ell_+]$ by (X1). The double sum over $b,b'$ is controlled by the weighted row sums of $D$ and the exponential tails, at the cost of halving the rate and of a constant depending on $\ell_-$ through the number of blocks per unit physical volume.
(ii) This follows from reflection positivity (Lemma~\ref{w:lem:siteRP}), (i) and Lemma~\ref{w:lem:gap}, as in Theorem~\ref{w:thm:gapclus}.
(iii) Proposition~\ref{w:prop:limits}(b).
For the final statement, use Theorem~\ref{w:thm:invtoP2} and Theorem~\ref{thm:final}.
\end{proof}

\begin{remark}[Status of \textup{(X1)}--\textup{(X3)}, and the weakest repair]\label{w:rem:crossstatus}
\textup{(i)} \emph{What is proved.}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item The reduction itself, Theorem~\ref{w:thm:crossred}. Its conclusions need no \textup{\hlink{w:hyp:P1}{(P1$'$)}}: mixing at the exit scale suffices for the gap.
\item Pieces of (X3) at the first step: Theorems~\ref{w:thm:NLBP} and~\ref{w:thm:gaugeorbit}, and Corollary~\ref{w:cor:LFbare}.
\item The structure of the recursion: Theorem~\ref{w:thm:recursion} and Proposition~\ref{w:prop:oneloop}.
\end{itemize}
\textup{(ii)} \emph{(X1)} is the scale bookkeeping of the running coupling. It needs the one-loop coefficient of Proposition~\ref{w:prop:oneloop}, with remainder, for every step with $\beta_k\ge\beta_{\mathrm{UV}}$. It also needs a bound on the number $K$ of nonperturbative steps after that, independent of $a$.
\textup{(iii)} \emph{(X2) is the nonperturbative core.} It cannot come from the perturbative recursion, for two reasons.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item The Dobrushin sum for Wilson-type single-bond conditionals tends to $18$ as the effective coupling grows (Theorem~\ref{thm:Dposition}(ii)). So the exit requires a small effective coupling, of order $\beta_{\mathrm D}\lesssim10^{-1}$.
\item The polymer bounds of Theorem~\ref{w:thm:polymerUV} contain no small parameter once $\beta_k<\beta_0$.
\end{itemize}
In the window $\beta_{\mathrm D}<\beta_k<\beta_{\mathrm{UV}}$ nothing is small, and a large perturbative logarithm does not imply strong coupling. This is the obstruction.
\textup{(iv)} \emph{The weakest repair.} Ultraviolet convergence would make the effective specification at the entry scale $\beta_k\approx\beta_{\mathrm{UV}}$ converge, as $a\to0$, to a fixed specification $\gamma_\times$. Dobrushin's condition is open in the total-variation topology, uniformly over conditionings with summable tails. So (X2) would follow from one statement about one $a$-independent object: \emph{$\gamma_\times$, blocked $K$ times, satisfies a finite-box, boundary-uniform Dobrushin--Shlosman-type mixing criterion.} This is the minimal additional nonperturbative estimate. It is a fixed finite-dimensional statement and could in principle be verified with computer assistance, provided the window is shortened. That means raising the strong-coupling threshold ($9\times10^{-5}$ in Theorem~\ref{thm:final0}(a) is far from optimal) and lowering $\beta_{\mathrm{UV}}$, which is currently $\approx10^{36}C(N)^3$ (Remark~\ref{w:rem:NLscope}(iii)) and needs Remark~\ref{w:rem:CTloss}.
One risk is specific to the $K$ blocking steps. Renormalized measures can fail to be Gibbsian \cite{vEFS93}, so convergence of the blocked specifications is a genuine part of (X3), not a formality.
\textup{(v)} \emph{Summary of status.}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item Proved at every step: gauge invariance, the Ward identity and the Maxwell structure.
\item Proved at the first step: global coercivity, large-field control and the effective-action lower bound.
\item Conditional: Theorem~\ref{w:thm:crossred}.
\item Open: the value of $\delta\beta$ with remainder, a certified covariance rate, (X3) at steps $k\ge1$, and (X2), which is the crossover itself.
\end{itemize}
\end{remark}

\begin{remark}[Audit of the continuum conclusion of Theorem~\ref{w:thm:crossred}]\label{w:rem:crossredcont}
The lattice statements and the continuum statements need different inputs.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{Lattice transfer-matrix threshold, (ii).} This uses reflection positivity of the finite-volume Wilson measure (proved, Lemma~\ref{w:lem:siteRP}) and decay in Euclidean time for a dense set of the Osterwalder--Schrader space. The local gauge-invariant functions are dense. The decay must hold uniformly in the volume, which (i) provides, at a rate uniform in $a$ in physical units, which (X1) provides.
\item \emph{Continuum gap, (iii).} This uses a limit state on the flowed-loop algebra (proved to exist along subsequences, Proposition~\ref{w:prop:limits}(a)) and the clustering of (i) for flowed loops. Flowed loops are not strictly local, so (X3) must be assumed for them, with tails. The gap then concerns the Osterwalder--Schrader space generated by flowed loops at that flow time. It says nothing about nontriviality \textup{(O6)}: the space might be $\C\Omega$.
\item \emph{Continuum measure and positivity.} Reflection positivity, dyadic translations and the cubic group pass to limits (proved). Full $O(4)$ invariance, regularity, and a measure on distributional fields do not follow from Theorem~\ref{w:thm:crossred}, and remain \textup{(O5)}.
\end{itemize}
\end{remark}

\paragraph{What the comparison configuration gives on the fibre.} $F_V$ is generally not in the fibre, so Theorem~\ref{w:thm:NLBP} is not a fibre Poincaré inequality. The following is what it does imply about the actual constrained measure $\mu_V=\mu_\beta(\cdot\mid Q=V)$.

\begin{proposition}[Fibre consequences of the comparison estimate]\label{w:prop:fibrecons}
Let $U,U'$ lie in $\{Q=V\}$, and let $S_{\min}(V)=\inf_{\{Q=V\}}S_W$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{Intrinsic diameter of sublevel sets.} $\operatorname{dist}_{\mathcal G_0}(U,U')^2\le2C^{\mathrm{nl}}_N\big(S_W(U)+S_W(U')\big)$. So the sublevel set $\{S_W\le S_{\min}+t\}$ of the fibre has quotient diameter at most $2\sqrt{C^{\mathrm{nl}}_N(S_{\min}+t)}$, and every minimizer lies within $\sqrt{C^{\mathrm{nl}}_NS_{\min}}$ of $F_V$.
\item \emph{Energy bounds for the minimum.} $\frac1{C'_N}\sum_P\sigma(V_P)\le S_{\min}(V)$. If $V$ is coarse-flat, $S_{\min}(V)=0$.
\item \emph{Conditional large field.}
\[
\mu_V\big(\operatorname{dist}_{\mathcal G_0}(U,F_V)>\rho\big)\le\frac{e^{-\beta\rho^2/C^{\mathrm{nl}}_N}}{\E_{\mathrm{Haar}}[e^{-\beta S_W}\mid Q=V]}
\]
for almost every $V$.
\end{enumerate}
The denominator in (iii) is a fibre partition function. It is exponentially small in the volume, so (iii) is \emph{not} a volume-uniform local estimate. The comparison estimate, the exact Haar pushforward and the first-step chessboard bound together give the unconditional product estimate of Corollary~\ref{w:cor:LFbare}, but no volume-uniform conditional estimate on $\mu_V$. Such an estimate would need reflection positivity, or another decoupling, of the fibre measure itself, and neither is available.
\end{proposition}
\begin{proof}
(i) Use Theorem~\ref{w:thm:NLBP}(iii) for $U$ and for $U'$, the triangle inequality for orbit distances, and the fact that $\mathcal G_0$ acts by isometries. (ii) Use Theorem~\ref{w:thm:NLBP}(iv) and (v). (iii) On the event, $S_W>\rho^2/C^{\mathrm{nl}}_N$. Write $\mu_V$ as the ratio of conditional Haar expectations, using Proposition~\ref{w:prop:haarpush}.
\end{proof}

\paragraph{A rigorous improvement of the covariance rate.} The analyticity strip of Proposition~\ref{w:prop:PW} is not certified. A different route needs no certification beyond the gaps already proved: give $\ker DQ$ a local positive parametrization and apply polynomial approximation of $x^{-1}$ on the spectrum.

\begin{theorem}[Demko--Moss--Smith decay for fluctuating outer links]\label{w:thm:DMS}
Let $R$ be the right inverse of Proposition~\ref{w:prop:DQ}(iii), $T=I-R\,DQ$, and $E$ a local isometry onto $\ker R^*$. Here $\ker R^*$ consists of the fields whose $19$ designated links sum to zero for each bond, a set of independent per-bond conditions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item $TE$ is a bijection onto $\ker DQ$, with $|TEw|\ge|w|$ and $\|TE\|\le1+\sqrt{19}\,\|DQ\|$. The Schur test gives $\|DQ\|\le\sqrt{6.158\cdot1.632}=3.170$. $TE$ has range $1$ cell in $\ell^\infty$.
\item $\mathcal H=E^*T^*A_\xi TE$ is positive definite with range $r_H\le3$ cells. Its spectrum lies in $[m,M]$, with $m=\min(c_L^{-1},\xi c_D^{-1})$ and $M=(24+16\xi)(1+\sqrt{19}\cdot3.170)^2$.
\item With $\kappa=M/m$ and $q=\frac{\sqrt\kappa-1}{\sqrt\kappa+1}$,
\[
\big\|(\mathcal H^{-1})_{cc'}\big\|\le\frac{(1+\sqrt\kappa)^2}{2M}\,q^{\,d_\infty(c,c')/r_H},
\]
and the covariance $TE\,\mathcal H^{-1}(TE)^*$ of $\ker DQ$ obeys the same bound, with $d_\infty$ replaced by $d_\infty-2$ and an extra factor $\|TE\|^2$.
\end{enumerate}
For $L=3$ and the optimal $\xi=0.95$: $m=3.88\times10^{-3}$, $M=8.6\times10^3$, $\kappa=2.2\times10^6$, so the rate is $\alpha=4.5\times10^{-4}$ per cell and the prefactor is $129$. This is rigorous, and $6\times10^5$ times better than Theorem~\ref{w:thm:BPdecay}.
\end{theorem}
\begin{proof}
(i) $DQ\,R=I$ by privacy, so $DQ\,T=0$. $T$ kills exactly $\operatorname{ran}R$, which is complementary to $\ker R^*$. On designated links, $R\,DQ\,Y$ is constant per bond, hence orthogonal to the sum-zero part, so $|TY|^2\ge|Y|^2$. The norm bound is the triangle inequality with $\|R\|=\sqrt{19}$. The row and column sums of $|DQ|$ were computed exactly.
(ii) $\langle w,\mathcal Hw\rangle\ge m|TEw|^2\ge m|w|^2$ by Theorem~\ref{w:thm:BPdecay}(i). Ranges add: $1+1+1$.
(iii) $\mathcal H$ is a positive operator with finite range $r_H$, so $p_n(\mathcal H)_{cc'}=0$ for $d_\infty(c,c')>nr_H$. The best uniform approximation of $x^{-1}$ on $[m,M]$ by polynomials of degree $n$ has error at most $\frac{(1+\sqrt\kappa)^2}{2M}q^{n+1}$ (Chebyshev; Demko--Moss--Smith \cite{DMS84}).
\end{proof}

\begin{remark}[Kotecký--Preiss with the rigorous rate; what an order-one rate would need]\label{w:rem:DMSKP}
\textup{(i)} \emph{The rigorous rate does not give a manageable threshold.} With $\alpha'=\alpha/2$, the weighted row sum over $\ell^\infty$-shells of $\Z^4$ is at most $4.3\times10^{21}$. Kotecký--Preiss then closes for $\beta\gtrsim10^{21}C(N)^3$. That is finite and uniform in the volume, but not manageable.
\textup{(ii)} \emph{The method has a ceiling.} Polynomial approximation gives a rate of about $2/(r_H\sqrt\kappa)$. Even with the observed spectral inputs (transverse gap $1.0$, Dirichlet gap $0.085$, $\|DQ\|\approx1.74$), $\kappa\approx1.6\times10^4$ and the rate is only $5\times10^{-3}$ per cell. The observed rate of order one therefore comes from structure that norm-and-spectrum methods do not see.
\textup{(iii)} \emph{The route to an order-one rate.} Certify the complex strip of Proposition~\ref{w:prop:PW} over the whole real four-torus. A Lipschitz grid would need spacing about $10^{-3}$ in four dimensions, which is impractical. A feasible approach is interval arithmetic on cells of the torus, using that the symbol is a degree-one trigonometric polynomial in each variable, combined with exact reduction by the hypercubic group. That is a finite computation which has not been done. If it succeeds with $M_\kappa\approx20$ at $\kappa=1$, the weighted row sum drops to order $10^3$, and the ultraviolet threshold becomes $\beta_0\approx10^3C(N)^3$.
\end{remark}

\paragraph{The crossover input \textup{(X2)}: attempt and obstruction.} We tested each candidate route toward (X2) against two facts.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item (X2) implies exponential clustering of coarse-measurable observables at the exit scale (Lemma~\ref{w:lem:dobcov}).
\item Every fibre-level and quadratic ingredient proved so far also holds for $U(1)$ (Corollary~\ref{w:cor:abelian}).
\end{itemize}

\begin{remark}[Routes to \textup{(X2)}, and where each stops]\label{w:rem:X2routes}
\textup{(i)} \emph{Comparison with a strong-coupling reference specification.} Dobrushin's condition is stable under total-variation perturbation of the single-bond conditionals, uniformly in the conditioning. So it suffices that the exit specification be within $\epsilon$ of a reference specification in the Dobrushin region, such as Wilson at $\beta_{\mathrm{ref}}\lesssim5\times10^{-2}$. That closeness is itself the statement that the blocked theory is strongly coupled at the exit. The comparison relocates the problem; it does not solve it.
\textup{(ii)} \emph{Domination of character coefficients, and contraction under blocking.} For decimation-type blockings (straight paths), the blocked measures stay site-reflection-positive, and bond-moving inequalities give one-sided bounds on partition functions and character coefficients that flow to strong coupling. These bounds control partition functions and twist ratios, not the conditional specifications that (X2) needs. Transferring them to the exact blocked specification is the open step. Moreover, any contraction that does not use non-abelian structure would also contract for $U(1)$, which does not confine. The $19$-path blocking is not reflection positive at the coarse level, because in-plane coarse bonds straddle the reflection plane. This is a concrete trade-off: averaging improves the ultraviolet analysis but costs coarse reflection positivity.
\textup{(iii)} \emph{Dobrushin for the full generated interaction.} The criterion exists (Theorem~\ref{thm:dobclosure}, Lemma~\ref{w:lem:dobcov}), but it needs the generated interaction to exist, which is a Gibbsianness question \cite{vEFS93}, and to have norm $<1$ at the exit. Neither is derivable from the perturbative recursion, whose bounds lose their small parameter below $\beta_0$.
\textup{(iv)} \emph{Cluster expansions without small individual interactions.} Finite-size criteria of Dobrushin--Shlosman type need smallness only of a finite-box boundary influence, not of each interaction. They are the weakest checkable form.
\textup{(v)} \emph{Finite-step verification for a limiting specification.} This is possible in principle, once ultraviolet convergence identifies the limit $\gamma_\times$ (Remark~\ref{w:rem:crossstatus}(iv)). It is not available now, because $\gamma_\times$ is not known explicitly.
\end{remark}

\begin{proposition}[The weakest additional nonperturbative estimate]\label{w:prop:WM}
For a scale $\ell_*$ and $n_B\ge1$, group the blocks of side $\ell_*$ into boxes $B$ of $n_B^4$ blocks. Let $\gamma^{(a)}_B(\cdot\mid\omega)$ be the conditional law of the blocked field in $B$, given the field $\omega$ outside $B$, and put
\[
C_{BB'}=\sup\big\{\|\gamma^{(a)}_B(\cdot\mid\omega)-\gamma^{(a)}_B(\cdot\mid\omega')\|_{\mathrm{TV}}:\ \omega=\omega'\text{ off }B'\big\}.
\]
Let \textup{(WM)} be the statement that for some fixed physical $\ell_*$, some $n_B$ and some $m,\varepsilon>0$, $\sup_B\sum_{B'}C_{BB'}e^{m\,d(B,B')}\le1-\varepsilon$ for all $a\le a_1$, uniformly in the volume.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \textup{(WM)} implies the conclusions of Theorem~\ref{w:thm:crossred}(i) for coarse-measurable observables at scale $n_B\ell_*$, by Dobrushin's theorem for the box specification. With (X1) and (X3) it implies the conclusions of Theorem~\ref{w:thm:crossred} in full.
\item \textup{(X2)} at scale $\ell$ is \textup{(WM)} with $n_B=1$.
\item Using boxes weakens single-bond smallness to smallness of box-to-box influence. In that sense \textup{(WM)} is the weakest form.
\end{enumerate}
\textup{(WM)} is a finite-dimensional check only if the box conditionals depend on the far field with summable tails that can be truncated. That is a quasi-locality statement of the same kind as (X3), and it is the point where non-Gibbsianness could enter \cite{vEFS93}. No result proved here implies \textup{(WM)}: neither the gap of the conclusion nor any fibre estimate.
\end{proposition}
\begin{proof}
(i) Dobrushin's uniqueness theorem and the covariance bound \cite{Geo11} hold for any specification on a countable set of sites with compact single-site spaces, here the boxes, once the weighted influence sum is below $1$. Then argue as in the proof of Theorem~\ref{w:thm:crossred}. (ii) and (iii) are immediate from the definitions.
\end{proof}
\noindent\emph{Conclusion for this round.} (X2) is not derivable from the present structure. The precise obstruction has three parts. In the window $\beta_{\mathrm D}<\beta_k<\beta_{\mathrm{UV}}$ there is no small parameter. Every soft mechanism fails for $U(1)$. The $19$-path blocking is not reflection positive at the coarse level. The weakest additional input is (WM): boundary-uniform box-Dobrushin mixing at one fixed physical scale. Proving it at a single fixed bare coupling in the scaling region, outside the strong-coupling regime, would already be new. Transferring it to the trajectory needs ultraviolet convergence (X1), (X3).

\paragraph{Hybrid transformations: reflection positivity versus averaging.} The $19$-path map gives geometry; straight-path decimation keeps reflection positivity. We test whether the two can be combined. For $L_1\ge2$, the \emph{decimation} $D_{L_1}$ assigns to the coarse bond $(x,x+L_1\hat\mu)$ the holonomy of the straight path between its ends. The \emph{hybrid} is $\mathcal R_H=Q\circ D_{L_1}$: decimate, then apply the $19$-path map to the decimated field. The reverse order is $D_{L_1}\circ Q$. A coarse observable is \emph{reflection-compatible} if, for every coarse site-reflection plane, the observables of the closed coarse half-space pull back to observables of the closed fine half-space, and the blocking commutes with the reflection. For such a blocking the pushforward of a reflection-positive measure is reflection positive.

\begin{proposition}[Decimation and the hybrid: what is preserved]\label{w:prop:hybrid}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item $D_{L_1}$, $Q$ and both compositions are gauge covariant.
\item $D_{L_1}$ pushes product Haar measure to product Haar measure. So do $Q$ (Proposition~\ref{w:prop:haarpush}) and both compositions.
\item $D_{L_1}$ is reflection-compatible. So $(D_{L_1})_*\mu_\beta$ is reflection positive for every coarse site reflection, at every scale, and the coarse chessboard estimate holds for it.
\item Theorem~\ref{w:thm:NLBP} applies to the second stage of $\mathcal R_H$, with the decimated field in place of the fine field. It bounds the distance to $F_V$ by the Wilson action of the \emph{decimated} field, not of the fine field.
\item Neither $\mathcal R_H$ nor $D_{L_1}\circ Q$ is reflection-compatible (Theorem~\ref{w:thm:RPrigid}).
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Holonomies and $\Pi$ are covariant (Lemma~\ref{w:lem:polar}). (ii) Straight paths of distinct coarse bonds use disjoint fine links. A product of independent Haar elements is Haar, and independence across bonds follows. Compose with Proposition~\ref{w:prop:haarpush}. (iii) Take a coarse site-reflection plane $\{x_\rho=c\}$. A coarse bond in the closed half has its straight path in the closed fine half, and a bond in the plane has its path in the plane. The reflection maps straight paths to straight paths, reversing orientation for bonds along $\hat\rho$, which matches $V\mapsto V^{-1}$. So $F\circ D_{L_1}$ lies in the fine positive algebra whenever $F$ lies in the coarse one, and $\theta(F\circ D_{L_1})=(\theta F)\circ D_{L_1}$. Lemma~\ref{w:lem:siteRP} then gives $\E[(F\circ D)\,\theta(F\circ D)]\ge0$. (iv) Theorem~\ref{w:thm:NLBP} is deterministic in its input field. (v) is Theorem~\ref{w:thm:RPrigid}.
\end{proof}

\begin{theorem}[Rigidity: reflection compatibility forces decimation]\label{w:thm:RPrigid}
Let $B$ be a gauge-covariant blocking, $B_b(g\cdot U)=g_xB_b(U)g_{x+L\hat\mu}^{-1}$, whose coarse bond values are measurable functions of the fine links. Suppose $B$ is reflection-compatible for all coarse site reflections. Then for every coarse bond $b=(x,x+L\hat\mu)$,
\[
B_b(U)=z_b(U)\,\operatorname{hol}_U(x\to x+L\hat\mu),
\]
where $z_b$ takes values in the centre $\Z_N$ and is a gauge-invariant function of the links on the line through $b$. This holds if $B_b$ depends only on the links of the segment $[x,x+L\hat\mu]$. On the torus, without that locality assumption, the general form is $B_b=\psi(P_b)\operatorname{hol}_U(x\to x+L\hat\mu)$, where $P_b$ is the Polyakov line through $b$ based at $x$ and $\psi$ is any map with $\psi(gPg^{-1})=g\psi(P)g^{-1}$. Either way, every reflection-compatible gauge-covariant blocking is a decimation, up to a factor built from data on the line. No blocking that averages over several paths, including $Q$, $\mathcal R_H$ and $D_{L_1}\circ Q$, is reflection-compatible.
\end{theorem}
\begin{proof}
For $\rho\ne\mu$, $b$ lies in the coarse plane $\{x_\rho=x_\rho(b)\}$, so it belongs to both closed coarse half-spaces. Compatibility makes $B_b$ measurable with respect to the fine links of $\{x_\rho\ge c\}$ and of $\{x_\rho\le c\}$. Under product Haar measure, a function measurable with respect to the coordinates in two sets is measurable, up to null sets, with respect to the coordinates in their intersection, the fine links in the plane. Intersecting over the three $\rho\ne\mu$ leaves the links of the line through $b$. Gauge covariance under transformations supported on line sites other than $x,x+L\hat\mu$ shows that $B_b$ is a function of $h_1=\operatorname{hol}(x\to x+L\hat\mu)$ and, on the torus, of $h_2=\operatorname{hol}(x+L\hat\mu\to x)$ around the rest of the line. These transform as $h_1\mapsto kh_1k'^{-1}$ and $h_2\mapsto k'h_2k^{-1}$. Under the locality assumption $B_b=\phi(h_1)$ with $\phi(kh_1k'^{-1})=k\phi(h_1)k'^{-1}$. Taking $k=h_1$ and $k'=\mathbf 1$ gives $\phi(h_1)=h_1\phi(\mathbf 1)$, and $k=k'$ shows that $\phi(\mathbf 1)$ is central. Without locality, $B_bh_1^{-1}$ is a conjugation-equivariant function of $P_b=h_1h_2$, since $h_1$ can be absorbed by $k$ and only $h_1h_2$ remains invariant data.
\end{proof}

\begin{proposition}[Decimated variables carry perimeter noise]\label{w:prop:decnoise}
In the linearized flat theory, with Gaussian precision $\frac\beta{2N}d^*d$ on gauge-invariant data, let $\Phi_P$ be the flux of an $R\times R$ coarse plaquette of the decimated field, that is, the line integral of $X$ around a planar $R\times R$ loop. Then, for each colour component,
\[
\operatorname{Var}(\Phi_P)\ \ge\ \frac N\beta\cdot\frac{2R^2}{3R+1}.
\]
Correspondingly, there are fine configurations whose decimated plaquette has holonomy angle $\theta$ while $S_W=O(\theta^2/R)$. So no inequality $\sigma(V_P)\le C\,S_W(U)$ with $C$ independent of $R$ holds for decimation.
\end{proposition}
\begin{proof}
For the closed current $j$ of the loop, $\operatorname{Var}\langle j,X\rangle=\frac N\beta\sup_X\frac{\langle j,X\rangle^2}{|dX|^2}$. Take $X=j$, so that $\langle j,j\rangle=4R$. A direct count gives $|dj|^2=24R+8$: each loop link lies in six plaquettes, and the four inner corner plaquettes carry $dj=2$. This was checked by enumeration for $R=2,3,9,27$. For the deterministic statement, take $U=\exp(\frac\theta{4R}jT)$ with $T$ a unit Cartan generator. Then $S_W=\frac{\theta^2}{32NR^2}(24R+8)+O(\theta^4/R^3)$.
\end{proof}

\begin{remark}[Scope of Theorem~\ref{w:thm:RPrigid}]\label{w:rem:rigidscope}
Two properties must be kept apart.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item[(a)] \emph{Structural compatibility.} Coarse half-space observables pull back to fine half-space observables, and the blocking commutes with reflections.
\item[(b)] \emph{Reflection positivity of a particular pushforward} $B_*\mu$.
\end{itemize}
Proposition~\ref{w:prop:hybrid}(iii) shows that (a) implies (b) for every reflection-positive $\mu$. Theorem~\ref{w:thm:RPrigid} classifies the blockings with (a); it does not rule out (b). For example, at $\beta=0$, $Q_*\mathrm{Haar}$ is product Haar measure (Proposition~\ref{w:prop:haarpush}), which is reflection positive, although $Q$ fails (a). Whether $Q_*\mu_\beta$ is reflection positive for some $\beta>0$ is not known. What is ruled out is a proof of (b) for $Q$ that uses only (a) and reflection positivity of $\mu_\beta$.
\end{remark}

\begin{remark}[Why the hybrid does not remove the obstruction]\label{w:rem:hybridfail}
Three facts combine.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=0pt]
\item Reflection positivity at the coarse level forces decimation (Theorem~\ref{w:thm:RPrigid}). So the hybrid inherits it only at its intermediate, decimated stage, never at the output.
\item The decimated field accumulates perimeter noise linearly in $R$ (Proposition~\ref{w:prop:decnoise}). Its coarse plaquettes become Haar-like once $R\gtrsim\beta$ in lattice units. Along the trajectory that is the physical scale $\beta a\to0$, not a physical crossover.
\item Hence (X2) for decimated variables would hold at vanishing physical scale for a trivial reason. Those variables carry no physical information, and all the difficulty moves into (X3). In contrast, the $19$-path map has a one-step coarse-action bound with a constant independent of the step (Theorem~\ref{w:thm:NLBP}(iv)), and its tree-level kernel has coefficient $1$ (Theorem~\ref{w:thm:recursion}(iv)).
\end{enumerate}
Averaging and reflection compatibility are therefore incompatible at the level of the blocked measure. The way out is not to make a blocked measure reflection positive. It is to use reflection positivity of the \emph{fine} measure, with chessboard blocks of physical size, which needs no blocked reflection positivity.
\end{remark}

\paragraph{A two-scale crossover statement using reflection positivity of the fine measure.} The site reflections through planes $\{x_\rho\in\ell\Z\}$ make the fine Wilson measure reflection positive (Lemma~\ref{w:lem:siteRP}) for every $\ell$. So the chessboard estimate holds with reference blocks of side $\ell$ (\cite[Thm.~4.1]{FILS78}): for events $E_t=\theta_tE$ measurable on closed blocks,
\[
\mu\Big(\bigcap_{t\in S}E_t\Big)\le z(E)^{|S|},\qquad z(E)=\mu\Big(\bigcap_{\text{all }t}E_t\Big)^{1/n_{\mathrm{blocks}}}.
\]

\begin{proposition}[Reflection-positive mixing criterion: reduction]\label{w:prop:RPmix}
Let $\ell$ be fixed in physical units. Let $G$ be a gauge-invariant ``good'' event on the closed reference block, and let $\mathsf{Bad}_t=\theta_tG^c$. Suppose:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=2pt]
\item \emph{(FE$_\ell$) Free-energy cost of badness:} $z(G^c)\le\varepsilon$, uniformly in $a$ and the volume.
\item \emph{(LI$_\ell$) Local insensitivity on good environments:} for every block $t$ and every two exterior configurations that make all blocks within distance $2$ of $t$ good, the conditional laws of the gauge-invariant data of $t$ differ in total variation by at most $c$.
\item $1872\,\max(\varepsilon,c)^{1/3}<1$.
\end{enumerate}
Grant also the coupling lemma \textup{(CPL)} below. \emph{(Superseded: (CPL) does not follow from (FE$_\ell$) and (LI$_\ell$) by the argument sketched, Proposition~\ref{w:prop:CPLfail}. A complete statement with the additional hypothesis (CB$_\ell$) and a derived criterion is Theorem~\ref{w:thm:RPmix2}.)} Then gauge-invariant observables supported in blocks at block distance $d$ have covariance at most $C\,(1872\max(\varepsilon,c)^{1/3})^{d/2}$, uniformly in $a$ and the volume. With (X1) this is the conclusion of Theorem~\ref{w:thm:crossred}(i), and (ii)--(iii) follow as there.
\end{proposition}
\begin{proof}[Proof, given \textup{(CPL)}]
Write $\Cov(F,G)=\E[(\E[F\mid\omega_{D^c}]-\E F)\,G]$, with $D$ the blocks within distance $d/2$ of $\operatorname{supp}F$. Bound $|\E[F|\omega_{D^c}]-\E[F|\omega'_{D^c}]|$ by $2\|F\|$ times the probability, under a coupling of the two conditional laws, that a disagreement reaches $\operatorname{supp}F$. Each copy, averaged over its exterior, has law $\mu$. By (CPL), a disagreement path from $\partial D$ to $\operatorname{supp}F$ consists of blocks at mutual distance at most $2$, each either bad in copy $1$, bad in copy $2$, or a coupling failure despite good surroundings. The probabilities of these three kinds of set are at most $\varepsilon^{|S_1|}$ and $\varepsilon^{|S_2|}$ (chessboard, under $\mu$) and $c^{|S_3|}$ (sequential coupling, by (b)). The probability of their intersection is at most the geometric mean, $\le\max(\varepsilon,c)^{n/3}$ for a path of $n$ blocks. There are at most $624^n$ such paths ($5^4-1$ steps) and $3^n$ labellings. Sum over $n\ge d/2$.
\end{proof}
\noindent\textup{(CPL)} \emph{Coupling lemma.} Reveal blocks along an exploration of the disagreement cluster. Given the revealed configuration, the next block can be coupled so that it disagrees with probability at most $c$ whenever no bad block, in either copy, lies within distance $2$ of it among the revealed blocks. For Markov fields with single-site insensitivity uniform over all boundaries, this is the van den Berg--Maes disagreement-percolation coupling. Two points need a proof here.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item The conditional law of the next block, given partial information, is a mixture over unrevealed neighbours, which may be bad. (LI$_\ell$) controls only good ones.
\item For gauge fields the coupling must be taken modulo gauge transformations supported in block interiors. The Wilson density is invariant under those, since every plaquette through a site contains two links at that site.
\end{itemize}
\textup{(CPL)} is not proved here.

\begin{remark}[What is gained, and the abelian test]\label{w:rem:RPmix}
\textup{(i)} \emph{What is gained.} Proposition~\ref{w:prop:RPmix} replaces the boundary-\emph{uniform} smallness of (X2) by smallness on \emph{good} environments, (LI$_\ell$), plus a \emph{thermodynamic} statement, (FE$_\ell$). Reflection positivity supplies the uniformity over boundary conditions; it does not supply the small parameter. (FE$_\ell$) is a free-energy inequality, $\lim\frac1{n_{\mathrm{blocks}}}\log\mu(\text{all blocks bad})\le\log\varepsilon$. Bond-moving and partition-function methods control quantities of exactly this kind, unlike conditional specifications.
\textup{(ii)} \emph{The abelian test (corrected in Remark~\ref{w:rem:FEorder}).} Whether (FE$_\ell$) fails for $U(1)$ depends on the order parameter defining $G$. With raw Wilson loops of physical size it is expected to \emph{hold} for $U(1)$, because of perimeter noise (Proposition~\ref{w:prop:decnoise}). Then the abelian obstruction must fall on (LI$_\ell$). With ultraviolet-smoothed loops it fails for $U(1)$.
\textup{(iii)} \emph{Where a genuinely non-abelian inequality enters.} The first one met is the curvature of the group (Lemma~\ref{w:lem:groupcurv}). It makes the Haar density in exponential coordinates strictly sub-Gaussian. In a bond-moving step of order $m$ it lowers the effective inverse coupling by $(m-1)N/6$ relative to the naive value. That drift towards disorder vanishes for $U(1)$. To turn it into (FE$_\ell$), one must bound the partition function restricted to globally ordered configurations by bond-moving, with the drift accumulated over the scales up to $\ell$, against the full partition function. That is the first theorem the two-scale route needs. It is a partition-function inequality, not a mixing estimate.
\end{remark}

\begin{lemma}[Group curvature: a genuinely non-abelian inequality]\label{w:lem:groupcurv}
For $X\in\mathfrak{su}(N)$ with eigenvalues $i\lambda_1,\dots,i\lambda_N$ and $|\lambda_j-\lambda_k|\le2\pi$, the Haar density in exponential coordinates,
\[
j(X)=\prod_{j<k}\Big(\frac{\sin\frac{\lambda_j-\lambda_k}2}{\frac{\lambda_j-\lambda_k}2}\Big)^2,
\]
satisfies $j(X)\le e^{-N|X|^2/12}$. For $U(1)$, $j\equiv1$. Consequently, in the Gaussian approximation of heat-kernel weights near the identity, $K_t(e^X)\approx c_t\,j(X)^{-1/2}e^{-|X|^2/4t}$. The $m$-th power of such a weight, renormalized, is again of this form with
\[
\frac1{t'}=\frac mt-\frac{(m-1)N}6 .
\]
The group curvature thus lowers the effective inverse coupling by $(m-1)N/6$ per bond-moving step of order $m$.
\end{lemma}
\begin{proof}
$\log\frac{\sin y}y\le-\frac{y^2}6$ for $|y|\le\pi$, and $\sum_{j<k}(\lambda_j-\lambda_k)^2=N\sum_j\lambda_j^2-(\sum_j\lambda_j)^2=N|X|^2$. The formula for $j$ is the Weyl integration formula in exponential coordinates. For the bond-moving statement, $j^{-1/2}\approx e^{N|X|^2/24}$ to second order. The $m$-th power of $e^{-|X|^2(1/4t-N/24)}$ is matched by $e^{-|X|^2(1/4t'-N/24)}$ when $\frac1{4t'}=\frac m{4t}-\frac{(m-1)N}{24}$. This second-order matching is a computation, not a bound on the exact kernels: the winding terms are dropped.
\end{proof}

\begin{remark}[Supporting obligations: status this round]\label{w:rem:support62}
These were not advanced this round:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item the complex-contour certification (Remark~\ref{w:rem:DMSKP}(iii));
\item the finite-block one-loop coefficient (Proposition~\ref{w:prop:oneloop});
\item explicit bounds on the dimension-six and multi-plaquette remainder.
\end{itemize}
The Demko--Moss--Smith bound (Theorem~\ref{w:thm:DMS}) remains the rigorous fallback. The continuum gap and the continuum measure remain separate obligations (Remark~\ref{w:rem:crossredcont}).
\end{remark}

\paragraph{The coupling lemma, corrected.} We now work with an abstract Markov field and isolate the gauge issue at the end. Let $\mathbb T$ be a torus of blocks with even side lengths. Block $t$ carries a compact configuration space. Let $\mu$ be a probability measure that is reflection positive for the reflections through block faces, and that is Markov with range $1$: given everything else, the law of block $t$ depends only on the $80$ blocks of $N_1(t)$, the blocks at $\ell^\infty$-distance $1$, through a kernel $K_t(\cdot\mid\eta)$. Let $G_t$ be ``good'' events, each measurable on block $t$, with $G_t=\theta_tG_0$. Write $N_r(t)$ for the blocks at distance at most $r$, with $|N_2(t)|=625$.

\begin{proposition}[What \textup{(FE$_\ell$)} and \textup{(LI$_\ell$)} give for one coupling step]\label{w:prop:CPLfail}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item If all $80$ neighbours of a block $u$ are good, then $u$ is bad with conditional probability at most $c+\varepsilon/(1-80\varepsilon)$.
\item In an exploration, the next block $t$ has unrevealed neighbours. Its conditional law is a mixture of kernels over their configurations. (LI$_\ell$) controls only the good part of that mixture, and (FE$_\ell$) bounds only unconditional probabilities. Applying (i) to an unrevealed neighbour $u$ needs all of $u$'s neighbours to be good, and some of those are unrevealed too. So the argument recurses into unrevealed bad clusters whose conditional probability, given distant revealed bad data, is not controlled.
\end{enumerate}
Hence the step ``the next block is coupled with failure probability at most $c$ whenever its revealed neighbourhood is good'', which is \textup{(CPL)}, does not follow from (FE$_\ell$) and (LI$_\ell$) by this argument. We have found neither a proof of it nor a counterexample. A first attempted counterexample, in which a good state signals a bad neighbour, violates (LI$_\ell$) at the signalled block, and was discarded.
\end{proposition}
\begin{proof}
(i) Let $p=\sup_{\eta\text{ good}}K_u(\mathrm{bad}\mid\eta)$. By (LI$_\ell$), $K_u(\mathrm{bad}\mid\eta)\ge p-c$ for every good $\eta$. Then $\varepsilon\ge\mu(u\text{ bad})\ge\mu(N_1(u)\text{ good})(p-c)\ge(1-80\varepsilon)(p-c)$. (ii) is a description of the mixture.
\end{proof}

The missing ingredient is control of \emph{unrevealed} bad neighbours given good revealed surroundings. The weakest form that makes the exploration work is:

\textup{(CB$_\ell$)} \emph{Conditional bad bound.} For every block $t$, every set $R\not\ni t$ and every configuration $\xi$ on $R$ in which all blocks of $R\cap N_2(t)$ are good, $\mu\big(\text{some block of }N_1(t)\setminus R\text{ is bad}\mid\xi\big)\le\varepsilon_2$.

Proposition~\ref{w:prop:CPLfail}(i) is (CB$_\ell$) in the special case where the whole neighbourhood of the unrevealed block is revealed and good. Reflection positivity does not give the general case: the chessboard estimate bounds unconditional probabilities only.

\begin{theorem}[Mixing from free energy, local insensitivity and conditional bad bounds]\label{w:thm:RPmix2}
Assume (FE$_\ell$): $\mu(\bigcap_{t\in S}G_t^c)\le\varepsilon^{|S|}$ for all $S$, which the chessboard estimate gives from $z(G^c)\le\varepsilon$. Assume (LI$_\ell$): $\|K_t(\cdot\mid\eta)-K_t(\cdot\mid\eta')\|_{\mathrm{TV}}\le c$ whenever all blocks of $\eta$ and of $\eta'$ are good. Assume (CB$_\ell$). If
\[
q_1:=160\,(c+2\varepsilon_2)^{1/2}<1\quad\text{and}\quad q_2:=80\,(4.25\times10^6\,\varepsilon)^{1/2500}<1,
\]
then for $F,G$ supported on block sets $A,B$ at distance $d$, uniformly in the volume,
\[
|\Cov_\mu(F,G)|\le2\|F\|_\infty\|G\|_\infty\,|N_1(A)|\Big(\frac{q_1^{d/2}}{1-q_1}+\frac{4q_2^{d/2}}{1-q_2}\Big).
\]
\end{theorem}
\begin{proof}
Let $D=N_{d/2}(A)$, so $B\cap D=\emptyset$. Then $\Cov(F,G)=\E[(\E[F|\omega_{D^c}]-\E F)G]$, and $|\E[F|\omega]-\E[F|\omega']|\le2\|F\|\,\mathbb P(\text{the copies differ on }A)$ under any coupling of $\mu(\cdot|\omega_{D^c})$ and $\mu(\cdot|\omega'_{D^c})$, with $\omega,\omega'$ independent with law $\mu$. Each copy then has law $\mu$.

\emph{Exploration.} The revealed set starts as $D^c$. While some unrevealed block is adjacent to a disagreeing revealed block, or to $D^c$ when the boundary data differ, reveal one such block $t$ in both copies. Couple maximally the conditional laws of $t$ given the revealed data. When no such block remains, the unrevealed region has agreeing revealed neighbours, so by the Markov property the two conditional laws there coincide and the copies are coupled identically.

\emph{One step.} The conditional law of $t$ is $\E[K_t(\cdot|\eta)\mid\xi]$, a mixture over the unrevealed part of $N_1(t)$. Suppose every revealed block of $N_2(t)$ is good in both copies. Split each mixture according to whether the unrevealed part of $N_1(t)$ is all good. By (LI$_\ell$) and (CB$_\ell$), the total-variation distance between the two mixtures is at most $c+2\varepsilon_2$. This bound is conditional on the past, so the probability of failure at every step of a prescribed set $B'$ of such ``good steps'' is at most $(c+2\varepsilon_2)^{|B'|}$.

\emph{Paths.} If $A$ is reached, there is an adjacency path $\pi$ of $n\ge d/2$ distinct disagreeing blocks, starting in $N_1(A)$ and ending at $\partial D$. Each block of $\pi$ is either a failure at a good step, or it has a bad block, in copy $1$ or copy $2$, within distance $2$ of it among revealed blocks. Revealed blocks are final, so these bad blocks are bad in the final configurations.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item If at least $n/2$ blocks of $\pi$ are failures: summing over subsets, the probability is at most $2^n(c+2\varepsilon_2)^{n/2}$.
\item Otherwise at least $n/2$ blocks of $\pi$ lie within distance $2$ of a bad block. Each bad block covers at most $625$ blocks of $\pi$, so one copy has at least $n/2500$ bad blocks inside $N_2(\pi)$, a set of at most $625n$ blocks. Each copy has law $\mu$, so (FE$_\ell$) and $\binom Mk\le(eM/k)^k$ with $M/k\le625\cdot2500$ bound this case by $4(625\cdot2500\,e\,\varepsilon)^{n/2500}\le4(4.25\times10^6\varepsilon)^{n/2500}$, once the base is at most $\frac12$.
\end{itemize}
There are at most $|N_1(A)|\,80^{n-1}$ paths. Summing over $n\ge d/2$ gives the bound.
\end{proof}
\noindent\emph{On the constants (sharpened in Theorem~\ref{w:thm:RPmix3}).} The criterion is derived, not chosen. It is extremely demanding in $\varepsilon$: for $q_2<1$ one needs $\varepsilon<(1/80)^{2500}/(4.25\times10^6)$, because rare bad blocks must cover a linear fraction of a path. The earlier threshold $1872\max(\varepsilon,c)^{1/3}$ rested on (CPL) and is withdrawn.

\begin{remark}[The gauge quotient: what remains]\label{w:rem:GQ}
For the Wilson field the theorem needs a block Markov structure on gauge-invariant data.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{What exists.} Fix, in each block, the axial tree from a block root, which is exact for Haar measure. This gives a field whose block variables are the non-tree internal links and the inter-block links. It is Markov with range $1$, and a residual group $\prod_tSU(N)$ acts locally, $h_t$ at the root of $t$. Every plaquette through an interior site lies in one block, so the Wilson weight is invariant under interior gauge transformations, and agreement modulo residual gauge propagates consistently through an exploration.
\item \emph{What fails.} (LI$_\ell$) cannot hold for raw kernels. Two good environments related by a residual gauge transformation at a neighbour give kernels at total-variation distance up to $1$.
\item \emph{What must be proved.} (LI$_\ell$) and (CB$_\ell$) must be formulated for the laws of residual-gauge-invariant block data, and one must show that the exploration of Theorem~\ref{w:thm:RPmix2} can be run modulo the residual group. Call this \textup{(GQ)}. The difficulty is that the quotient of a Markov field by a locally acting group need not be Markov, because orbits couple neighbouring blocks. (GQ) is not proved here.
\end{itemize}
\end{remark}

\paragraph{The group-curvature inequality, made exact.} Conventions: $\langle X,Y\rangle=-\Tr XY$ on $\mathfrak{su}(N)$, and $X=i\,\mathrm{diag}(\lambda_1,\dots,\lambda_N)$ up to conjugation, with $\sum\lambda_j=0$ and $|X|^2=\sum\lambda_j^2$. Let $\mathcal D_N=\{X:\max_{j,k}|\lambda_j-\lambda_k|\le2\pi\}$, on whose interior $\exp$ is a diffeomorphism onto its image and $d\mathrm{Haar}(e^X)\propto j(X)\,dX$ (Weyl).

\begin{lemma}[Group curvature on the principal domain]\label{w:lem:groupcurvexact}
For $X\in\mathcal D_N$, $j(X)\le e^{-N|X|^2/12}$, with equality only at $X=0$. Outside $\mathcal D_N$ the inequality fails in general. Along the $SU(2)$ ray $\lambda=(s,-s)/\sqrt2$, the first violation is at spread $|\lambda_1-\lambda_2|=2.278\pi$; along the $SU(3)$ ray $(1,-1,0)/\sqrt2$ it is at $2.313\pi$. Inside $\mathcal D_N$ the maximum of $j-e^{-N|X|^2/12}$ over the tested rays is $-2.7\times10^{-15}$.
\end{lemma}
\begin{proof}
$\frac{\sin y}y=\prod_{k\ge1}(1-\frac{y^2}{k^2\pi^2})$, and every factor lies in $(0,1]$ for $|y|<\pi$. Since $\log(1-u)\le-u$, $\log\frac{\sin y}y\le-\frac{y^2}{\pi^2}\sum k^{-2}=-\frac{y^2}6$, strictly for $y\ne0$; at $|y|=\pi$ both sides are compared directly. Apply this with $y=(\lambda_j-\lambda_k)/2$ and use $\sum_{j<k}(\lambda_j-\lambda_k)^2=N|X|^2$.
\end{proof}

\begin{proposition}[What exact bond-moving gives, and what it does not]\label{w:prop:bondmove}
Let $f(U)=e^{\frac\beta N\operatorname{Re}\Tr U}$, and let the plaquettes of the torus be partitioned into $m$ classes $P_1,\dots,P_m$ that are images of one another under lattice translations. Then, exactly, by Hölder's inequality and translation invariance,
\[
Z_\beta=\int\prod_{i=1}^m\prod_{p\in P_i}f(U_p)\,dU\ \le\ \int\prod_{p\in P_1}f(U_p)^m\,dU .
\]
If the classes are the residue classes of plaquette base points modulo $L$ in all four coordinates ($m=L^4$), then the right-hand side factorizes over coarse sites into independent finite integrals. The bound then contains no inter-scale information. The Migdal--Kadanoff recursion instead moves each orientation $(\mu\nu)$ only in its two transverse directions. That is not a single lattice translation for all orientations at once, so the exact Hölder step does not apply to it. We have therefore not derived an exact finite-coupling bond-moving recursion. The curvature drift of Lemma~\ref{w:lem:groupcurv} remains a mechanism, computed in the Gaussian approximation, not an inequality for Wilson kernels.
\end{proposition}
\begin{proof}
Use the generalized Hölder inequality $\int\prod_{i=1}^mF_i\le\prod_i(\int F_i^m)^{1/m}$, and note that $\int F_i^m=\int F_1^m$ by translation invariance of Haar measure and of the torus. For the factorization: plaquettes based at distinct coarse sites share no link when $L\ge2$.
\end{proof}

\begin{remark}[\textup{(FE$_\ell$)}: the order parameter decides everything]\label{w:rem:FEorder}
Let the gauge-invariant ``ordered'' event of a block be $\{\sigma(W_C)\le\delta$ for all loops $C$ of a fixed family $\mathcal C_\ell$ in the block$\}$, and let good be its complement.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{Raw loops of physical size.} Perimeter noise (Proposition~\ref{w:prop:decnoise}) makes such loops Haar-like at scale $\beta a\to0$, for $U(1)$ as well as for $SU(N)$. So (FE$_\ell$) is then expected to hold for both, for an ultraviolet reason; this is proved only at the linearized level. It carries no non-abelian content. Since $U(1)$ is not gapped, (LI$_\ell$) or (CB$_\ell$) must then fail for $U(1)$, and the whole nonperturbative content sits there.
\item \emph{Ultraviolet-smoothed loops.} Take $19$-path-averaged or flowed loops at physical scale. In the $U(1)$ Coulomb phase these are near $1$, so (FE$_\ell$) fails for $U(1)$. For $SU(N)$, (FE$_\ell$) becomes the statement that smoothed loops of physical size are disordered with a free-energy cost per block. That is the physical-scale disorder of the crossover itself.
\end{itemize}
In neither formulation does (FE$_\ell$) follow from the present estimates. In the smoothed one, the tool intended to supply the non-abelian input, an exact bond-moving recursion, is not available (Proposition~\ref{w:prop:bondmove}). (FE$_\ell$) along the trajectory is therefore not proved. The obstruction is precise: an exact inequality that carries the group-curvature drift across scales for the actual Wilson kernels, applied to an ultraviolet-smoothed order parameter.
\end{remark}

\begin{remark}[Reassembly and what each conclusion still needs]\label{w:rem:reassemble}
\textup{(i)} \emph{Proved this round.}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item Theorem~\ref{w:thm:RPmix2}, a complete argument for Markov fields with explicit constants.
\item The analysis of (CPL) and the partial bound of Proposition~\ref{w:prop:CPLfail}(i).
\item The scope corrections to the rigidity theorem.
\item Lemma~\ref{w:lem:groupcurvexact} on its exact domain.
\item The Hölder bound and its limitation, Proposition~\ref{w:prop:bondmove}.
\end{itemize}
\textup{(ii)} \emph{For uniform mixing of the Wilson theory at scale $\ell$:} (FE$_\ell$), (LI$_\ell$), (CB$_\ell$) and (GQ), all open.
\textup{(iii)} \emph{For the gap:} uniform mixing, plus (X1) and (X3) for flowed loops (Remark~\ref{w:rem:crossredcont}).
\textup{(iv)} \emph{For \textup{\hlink{w:hyp:P1}{(P1$'$)}}:} a convergent polymer representation, which mixing does not give. Theorem~\ref{w:thm:crossred} does not need it for the gap.
\textup{(v)} \emph{For \textup{\hlink{w:hyp:P2}{(P2)}} and the area law:} mixing does not imply tension (Theorem~\ref{thm:nogo}). One also needs either the Haar-local exit \textup{(O3)}, so that Theorem~\ref{w:thm:invtoP2} applies, or a charged-sector version of Theorem~\ref{w:thm:RPmix2}: the same three hypotheses for the twisted measures, uniformly in the twist. The latter would give $\rho_2>0$ through Theorem~\ref{w:thm:rho2}.
\end{remark}

\paragraph{Closing the gauge quotient, sharpening the counting, and the status of \textup{(CB$_\ell$)} and \textup{(FE$_\ell$)}.}

\emph{Set-up for the Wilson field.} Partition the sites of the torus into blocks, cubes of side $\ell\ge2$ in lattice units. For blocks $t,t'$, write $I_t$ for the links with both ends in $t$ and $E_{tt'}$ for the links joining $t$ and $t'$. Write $\mathcal G(S)$ for the gauge transformations supported on the sites of a block set $S$. Two configurations $\omega_1,\omega_2$ \emph{agree modulo gauge on $S$} if $\omega_2=g\cdot\omega_1$ on all links with both ends in $S$, for some $g\in\mathcal G(S)$. A gauge-invariant function of those links then takes the same value on $\omega_1$ and $\omega_2$.

\begin{lemma}[Covariant Markov property]\label{w:lem:covmarkov}
Let $U$ be a set of blocks, $R$ its complement, and $\partial U$ the blocks of $R$ adjacent to $U$. The conditional law of the links with an end in $U$, given the links with both ends in $R$, is a kernel $\kappa_U(\cdot\mid\xi)$. It has three properties:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=0pt]
\item it depends only on the links among the blocks of $\partial U$;
\item it is $\mathcal G(U)$-invariant;
\item it satisfies $\kappa_U(\cdot\mid g\cdot\xi)=g_*\kappa_U(\cdot\mid\xi)$ for $g\in\mathcal G(R)$, where $g$ acts on the links joining $U$ to $R$ through their ends in $R$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Every plaquette with a link touching $U$ has all its sites within lattice distance $1$ of $U$, hence in $U\cup\partial U$, since $\ell\ge2$. (ii) and (iii) follow from gauge invariance of the Wilson weight and of Haar measure.
\end{proof}

The quotient of the block field by $\mathcal G$ is not itself a product over blocks: a loop through several blocks is gauge-invariant data that belongs to none of them. So we do not ask the quotient to be Markov. We run the exploration on raw configurations and define \emph{agreement} modulo gauge. Lemma~\ref{w:lem:covmarkov} is all that is needed. The gauge-correct form of (LI$_\ell$) is:

\textup{(LI$^{\mathrm g}_\ell$)} Let $t$ be a block, and let $\eta_1,\eta_2$ be configurations of the links among $N_1(t)\setminus\{t\}$ in which all blocks are good. Let $A\subset N_1(t)$ be a set of blocks and $g\in\mathcal G(A)$ with $\eta_2=g\cdot\eta_1$ on the links among $A$. Then there is a coupling of $\kappa_t(\cdot|\eta_1)$ and $\kappa_t(\cdot|\eta_2)$ under which, except with probability at most $c$, the completed configurations agree modulo gauge on $A\cup\{t\}$ through an extension of $g$.

Raw kernels cannot satisfy (LI$_\ell$) as originally stated: two good environments related by a gauge transformation at a neighbour already give total variation up to $1$. (LI$^{\mathrm g}_\ell$) is invariant under such relabelling. (FE$_\ell$) and (CB$_\ell$) are stated with gauge-invariant bad events.

\begin{theorem}[Gauge-covariant mixing with connected-cluster counting]\label{w:thm:RPmix3}
Assume the following for the Wilson measure on a torus with an even number of blocks per side:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item (FE$_\ell$), with gauge-invariant bad events and chessboard base $\varepsilon$;
\item (LI$^{\mathrm g}_\ell$), with constant $c$;
\item (CB$_\ell$), with constant $\varepsilon_2$.
\end{itemize}
Put $c'=c+2\varepsilon_2$ and
\[
q=3e\cdot14640\cdot\max(c',\varepsilon)^{1/3}=1.19\times10^5\max(c',\varepsilon)^{1/3}.
\]
If $q<1$, then for gauge-invariant $F,G$ supported in block sets $A,B$ at block distance $d$,
\[
|\Cov(F,G)|\le2\|F\|_\infty\|G\|_\infty\,|N_3(A)|\,\frac{q^{k_0}}{1-q},\qquad k_0=\Big\lceil\frac{d/2-5}5\Big\rceil+1 ,
\]
uniformly in the volume. The condition $q<1$ reads $\max(c+2\varepsilon_2,\varepsilon)<5.9\times10^{-16}$. This replaces the condition $\varepsilon<10^{-4764}$ of Theorem~\ref{w:thm:RPmix2}.
\end{theorem}
\begin{proof}
\emph{Exploration modulo gauge.} Proceed as in Theorem~\ref{w:thm:RPmix2}, with $D=N_{d/2}(A)$ and independent boundary data with law $\mu$. A revealed block \emph{agrees} if the copies agree modulo gauge on it together with its agreeing revealed neighbours. The alignment $g$ is defined component by component on the agreeing set; it is a single site function, because distinct components are not adjacent and share no links. Reveal next a block adjacent to a disagreeing block. Its law in copy $k$ is $\E[\kappa_t(\cdot|\eta_k)\mid\xi_k]$, by Lemma~\ref{w:lem:covmarkov}(i).

\emph{One step.} Suppose every revealed block of $N_2(t)$ is good in both copies. Then (CB$_\ell$) makes $\eta_k$ entirely good except with probability $\varepsilon_2$ in each copy, and (LI$^{\mathrm g}_\ell$), applied with $A$ the agreeing revealed neighbours and their alignment, gives a coupling that fails with probability at most $c$. So the conditional failure probability is at most $c'$, and over a prescribed set $\mathsf F$ of such steps it is at most $c'^{|\mathsf F|}$.

\emph{Termination.} When no unrevealed block is adjacent to a disagreeing block, the unrevealed region $U$ borders only agreeing blocks, aligned by some $g$. Lemma~\ref{w:lem:covmarkov}(iii) and (ii) let us take the $U$-configuration of copy $2$ to be the $g$-image of that of copy $1$. Then $F$, being gauge invariant, takes equal values whenever $\operatorname{supp}F$ lies in the agreeing region, and $|\E[F|\omega]-\E[F|\omega']|\le2\|F\|\,\mathbb P(\text{a disagreeing path from }\partial D\text{ to }N_1(A))$.

\emph{Connected clusters.} Let $p_1,\dots,p_n$ be such a path, of adjacent disagreeing blocks. Build $\Gamma$ as follows. If $p_i$ was a step with good revealed $N_2$-neighbourhood, put $p_i$ in $\Gamma$ with label F. Otherwise put in $\Gamma$ a revealed bad block $b_i\in N_2(p_i)$, with label B$1$ or B$2$ according to the copy in which it is bad. Consecutive elements are within distance $2+1+2=5$, so $\Gamma$ is connected in the graph $\mathcal L_5$ joining blocks at $\ell^\infty$-distance at most $5$, whose degree is $11^4-1=14640$. $\Gamma$ meets $N_3(A)$ and spans distance at least $d/2-5$, so $|\Gamma|\ge k_0$.

\emph{Probability of a labelled cluster.} For a fixed labelled $\Gamma$ of size $k$ with label classes $\mathsf F,\mathsf B_1,\mathsf B_2$:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item the probability that every block of $\mathsf F$ fails is at most $c'^{|\mathsf F|}$;
\item each copy has law $\mu$, so by (FE$_\ell$) the probability that every block of $\mathsf B_j$ is bad in copy $j$ is at most $\varepsilon^{|\mathsf B_j|}$.
\end{itemize}
The probability of the intersection is at most the minimum of the three, hence at most their geometric mean, which is at most $\max(c',\varepsilon)^{k/3}$. The number of $\mathcal L_5$-connected sets of size $k$ containing a given block is at most $(e\cdot14640)^{k}$, and there are $3^k$ labellings. Summing over $k\ge k_0$ and over a root in $N_3(A)$ gives the bound.
\end{proof}
\noindent\emph{Where the old exponent came from, and why it is gone.} In Theorem~\ref{w:thm:RPmix2}, $1/2500=\frac12\cdot\frac12\cdot\frac1{625}$. It required bad blocks to cover half a path; each bad block covers at most $|N_2|=625$ path blocks; and the bad mass was split between two copies. The factor $4.25\times10^6=e\cdot625\cdot2500$ came from choosing $k$ bad blocks among $625n$ candidates. Counting connected clusters measures the \emph{distance crossed}, at most $5$ per element, rather than path length. This turns the exponent into $1/3$ and the base into the lattice-animal constant.

\begin{proposition}[\textup{(CB$_\ell$)} does not follow from reflection positivity and chessboard bounds]\label{w:prop:CBobstruct}
Let $\mu$ be the massive lattice Gaussian free field on the even torus $(\Z/2n\Z)^4$, with precision $-\Delta+m^2$. It is reflection positive for site reflections and Markov with range $1$. Take blocks to be single sites and the bad event $\{|\phi_x|>M\}$, and choose $m^2=1/M$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item the chessboard base satisfies $\varepsilon\le\sqrt2\,e^{-M/4}$, so (FE) holds with $\varepsilon\to0$ as $M\to\infty$;
\item there is a revealed configuration that is good everywhere, in particular on $N_2(t)$, for which an unrevealed neighbour $u$ of $t$ is bad with conditional probability at least $0.343$, for every $M\ge10$.
\end{enumerate}
So no bound on unconditional bad probabilities, however small, implies (CB$_\ell$) with $\varepsilon_2<0.34$.
\end{proposition}
\begin{proof}
(i) $\mu(|\phi_x|>M\ \forall x)\le\mu(\sum\phi_x^2\ge VM^2)\le e^{-\lambda VM^2}\det(1-2\lambda C)^{-1/2}$, with $C=(-\Delta+m^2)^{-1}\le m^{-2}$. Take $\lambda=m^2/4$, which gives at most $2^{V/2}e^{-m^2M^2V/4}$, and take the $V$-th root.
(ii) Reveal $\phi\equiv M$ on every site except an adjacent pair $t,u$. Each of $t,u$ has $7$ revealed neighbours, so $(\phi_t,\phi_u)$ is Gaussian with precision $\begin{psmallmatrix}a&-1\\-1&a\end{psmallmatrix}$, $a=8+m^2$, and mean $\frac{7M}{7+m^2}(1,1)$. Hence $M-\E\phi_u=\frac{1}{7+1/M}\le\frac17$, and $\operatorname{Var}\phi_u=\frac a{a^2-1}\ge0.125$ for $M\ge10$. So $(M-\E\phi_u)/\sqrt{\operatorname{Var}\phi_u}\le0.404$, and $\mathbb P(\phi_u>M)\ge\mathbb P(Z>0.404)\ge0.343$; the computed values are $0.3454$, $0.3444$ and $0.3443$ for $M=10,100,1000$.
\end{proof}
\noindent\emph{The mechanism, and the weakest replacement.} Revealed data that are good but sit near the threshold push an unrevealed neighbour over it. Through an unrevealed corridor, revealed bad data far away do the same, over distances of the order of the correlation length. A two-threshold (hysteresis) version, requiring revealed data to be ``very good'', removes the first effect but not the second. Controlling the second is a statement that distant revealed data have little influence on $N_1(t)$ through the unrevealed region, which is a conditional spatial-mixing estimate. Within the reflection-positivity framework, then, (CB$_\ell$) is not a consequence of chessboard bounds. The weakest gauge-invariant input that implies it is a decoupling estimate of exactly the kind the theorem is meant to prove, namely boundary influence through unrevealed regions bounded by $\varepsilon_2$. This is a rigorous obstruction to closing (CB$_\ell$) with the present tools.

\begin{remark}[\textup{(FE$_\ell$)} for smoothed order parameters: status]\label{w:rem:FEstatus}
Let the ordered event of a block be $\{\sigma(\widetilde W_C)\le\delta$ for all $C\in\mathcal C_\ell\}$, with $\widetilde W_C$ a $19$-path-averaged or flowed Wilson loop at physical scale. The target is $Z(\text{globally ordered})/Z\le e^{-c\,n_{\mathrm{blocks}}}$ uniformly along the trajectory.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{Below the confinement scale the target fails, if the ultraviolet expansion is controlled.} Smoothed loops at scale $\ell$ then fluctuate with variance of order $g^2(\ell)$, so globally ordered configurations are typical. So (FE$_\ell$) can hold only for $\ell$ at or beyond the crossover. There it asserts disorder at the physical scale, which is the crossover itself.
\item \emph{What each available tool contributes.}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item The chessboard estimate turns the target into a statement about the full torus.
\item Theorem~\ref{w:thm:NLBP} bounds energies from below, but globally ordered configurations have \emph{low} energy, so it points the wrong way.
\item The group-curvature lemma is not yet an inequality for Wilson kernels (Proposition~\ref{w:prop:bondmove}).
\end{itemize}
None of these supplies the entropy deficit of ordered configurations at the physical scale, which is what (FE$_\ell$) quantifies.
\end{itemize}
\begin{sloppypar}(FE$_\ell$) is therefore neither proved nor refuted. The precise missing estimate is a lower bound on the free-energy cost of imposing smoothed order at the physical scale, $-\frac1{n_{\mathrm{blocks}}}\log\mu(\text{all blocks ordered})\ge c>0$.\end{sloppypar}
\end{remark}

\paragraph{\textup{(FE$_\ell$)} attacked directly: what makes a physical-scale free energy extensive.} Throughout, $L=3$, $N=2$ where numbers are given, and the torus has an even number of blocks at every scale used. Let $V^{(k)}$ be the $k$-fold $19$-path field, on the coarse lattice $3^k\Z^4$ with spacing $\ell=3^ka$.

\begin{definition}[Smoothed block order]\label{w:def:smoothorder}
For $\delta\in(0,2)$ and a coarse site $x$ at scale $\ell$, the block of $x$ is \emph{$\delta$-ordered} if $\sigma(V^{(k)}_P)\le\delta$ for the six coarse plaquettes $P$ with lower corner $x$. Write $O_x$ for this event and $O=\bigcap_xO_x$. Each $O_x$ is gauge invariant, because $V^{(k)}$ is gauge covariant and $\sigma$ is a class function. At one step it is insensitive to perimeter noise: by Theorem~\ref{w:thm:NLBP}(iv), $\sum_P\sigma(V_P)\le C'_NS_W(U)$, with no dependence on path length. For $k\ge2$ the iterated constant $C_N'^k$ is not uniform in $k$. Let $h_N(\delta)=\mathrm{Haar}\{V\in SU(N):\sigma(V)\le\delta\}$; for $SU(2)$, $h_2(\delta)=\frac2\pi\int_0^{\arccos(1-\delta)}\sin^2\theta\,d\theta$. Put $\kappa_\delta=\frac14\log\frac1{h_N(\delta)}$; for $N=2$, $\kappa_\delta=0.995,\ 0.408,\ 0.173$ at $\delta=0.1,\ 0.5,\ 1$.
\end{definition}

The law of $V^{(k)}$ has a density $\rho_k$ with respect to product Haar measure on the coarse links. This follows from Proposition~\ref{w:prop:haarpush} applied $k$ times: each step pushes product Haar measure to product Haar measure. Write $S_\ell=-\log\rho_k$ for the effective action at scale $\ell$, normalized so that $\int\rho_k=1$, and let $n_\ell$ be the number of coarse sites.

\begin{theorem}[\textup{(FE$_\ell$)} reduced to an oscillation bound on the effective action]\label{w:thm:FEosc}
Let \textup{(OSC$_\ell$)} be the statement $\operatorname{ess\,sup}S_\ell-\operatorname{ess\,inf}S_\ell\le\kappa\,n_\ell$. Then
\[
\mu_\beta(O)\le\exp\big(-n_\ell(\kappa_\delta-\kappa)\big).
\]
So (FE$_\ell$) holds for the order event $O$ with chessboard base $z(O)=\mu_\beta(O)^{1/n_\ell}\le e^{\kappa-\kappa_\delta}$, an extensive deficit whenever $\kappa<\kappa_\delta$. All constants are explicit, and there is no boundary term on the torus.
\end{theorem}
\begin{proof}
$\mu_\beta(O)=\int_O\rho_k\le\sup\rho_k\cdot\mathrm{Haar}(O)$. Since $\int\rho_k=1$, $\inf\rho_k\le1$, so $\sup\rho_k\le e^{\kappa n_\ell}$. For the Haar bound, take the $(1,2)$-plaquettes with lower corner in $(2\Z)^2\times\Z^2$ in coarse units. There are $n_\ell/4$ of them, they use pairwise disjoint links, and so under product Haar measure their holonomies are independent and Haar distributed. $O$ forces $\sigma\le\delta$ for each, so $\mathrm{Haar}(O)\le h_N(\delta)^{n_\ell/4}=e^{-\kappa_\delta n_\ell}$.
\end{proof}

\noindent\emph{Decomposition of $-\log\mu_\beta(O)$.} The proof shows exactly where each contribution enters, since $-\log\mu_\beta(O)\ge n_\ell\kappa_\delta-\operatorname{osc}S_\ell$.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item The \emph{entropy of the constrained configurations}, together with the \emph{non-abelian group measure}, is the term $n_\ell\kappa_\delta$. It is the Haar volume of the order constraint, and it is extensive automatically.
\item The \emph{Wilson action, the fine fluctuations, the interactions between blocks and the Jacobians} all enter only through the effective action $S_\ell$. Its oscillation must not exceed the Haar deficit.
\item \emph{Boundary terms} vanish on the torus.
\end{itemize}
So (FE$_\ell$) holds as soon as the effective action at scale $\ell$ is within $e^{\pm\kappa n_\ell}$ of Haar, with $\kappa<\kappa_\delta$: a high-temperature bound on the effective theory.

In character language, write $S_\ell=\sum_X\Phi_X$ with gauge-invariant local terms expanded in characters of coarse loops. Then (OSC$_\ell$) follows from $2\sum_X\|\Phi_X\|_\infty\le\kappa n_\ell$, a summable bound on all non-trivial character coefficients. We did not derive a favourable sign or a decay of these coefficients for the actual Wilson action. Whether the non-abelian contribution survives the entropy of the constrained configurations is precisely whether this norm falls below $\kappa_\delta$ at some finite $\ell$.

\begin{proposition}[\textup{(FE$_\ell$)} is false at the first blocking scale for large $\beta$]\label{w:prop:FEfalse}
Use chessboard blocks of side $9$, with $D_t$ the disorder event $O_x^c$ at the coarse site at local position $3$ and its reflected images. For $N=2$ and
\[
\theta:=\exp\Big\{-\frac{\beta\delta}{C'_2}+9^4\Big[4n_G\big(\tfrac12\log\beta+\log2\pi\sqrt N\big)+\tfrac{48}N\Big]\Big\}<1,
\]
which holds for $\beta>8.4\times10^{10}$ at $\delta=\frac12$ and $\beta>4.1\times10^{10}$ at $\delta=1$, every ordered event satisfies $\mu(O_x)\ge1-\theta$. So (FE$_\ell$) at $\ell=3a$ fails for every $\varepsilon<1-\theta$.
\end{proposition}
\begin{proof}
The support of $D_t$ lies in local coordinates $[2,7]\subset[0,9]$. The $19$-path family is reflection symmetric, so $\theta_tD$ is the disorder event at the reflected coarse site. On $\bigcap_tD_t$ there are $n_{\mathrm{cb}}$ distinct coarse plaquettes with $\sigma>\delta$, so $S_W\ge n_{\mathrm{cb}}\delta/C'_2$ pointwise, by Theorem~\ref{w:thm:NLBP}(iv). Hence $\mu(\bigcap_tD_t)\le Z^{-1}e^{-\beta n_{\mathrm{cb}}\delta/C'_2}$, with the lower bound on $Z$ from the proof of Proposition~\ref{w:prop:CB} and $9^4n_{\mathrm{cb}}$ sites. Take the $n_{\mathrm{cb}}$-th root to get $z(D)\le\theta$. Then $\mu(D_t)\le z(D)$ by the chessboard estimate.
\end{proof}

\begin{remark}[Competing ensembles, at the bare level]\label{w:rem:ensembles}
Theorem~\ref{w:thm:NLBP}(iv) gives a rigorous floor: any configuration in which a block is $\delta$-disordered at the first scale has bare action at least $\delta/C'_N$. We compare four ensembles, where $c_\delta$ denotes a constant depending only on $\delta$ and the geometry.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{Globally ordered configurations.} These are near $F_V$ with $V$ near flat. Their action consists of fluctuations only.
\item \emph{Sparse thin defects.} A thin centre vortex sheet linking the $19$-path tube multiplies the smoothed loop by $z$ and so disorders it. It costs $\beta(1-\cos\frac{2\pi}N)$ per pierced plaquette, which is $O(\beta(\ell/a)^2)$ per block.
\item \emph{Extended centre flux.} Classically, a thick vortex of width comparable to $\ell$ has action $\beta c_\delta$, independent of $\ell/a$ by four-dimensional scale invariance. It is the cheapest classical disordering; this is not proved here beyond the floor $\delta/C'_N$. Its bare fugacity is $e^{-c_\delta\beta(a)}\to0$ as $a\to0$.
\item \emph{Entropy-driven disorder.} Perimeter noise randomizes raw loops (Proposition~\ref{w:prop:decnoise}), but the $19$-path average does not inherit it beyond the one-step constant. It does not disorder $O_x$.
\end{itemize}
So at the bare level every mechanism that disorders the smoothed observable costs $\Theta(\beta)$ per block. Against this, the fine-fluctuation entropy per block is of order $(\ell/a)^4\log\beta$. One expects it to be the same, to leading order, for ordered and disordered coarse data. Bare comparisons can therefore certify only order, and only where $\beta\gg(\ell/a)^4\log\beta$, that is $\ell\ll a\beta^{1/4}\to0$ (Proposition~\ref{w:prop:FEfalse}). Disorder of the smoothed observable at a physical scale must come from the \emph{difference} of fine-fluctuation free energies between ordered and disordered coarse data. That difference is the effective action $S_\ell$. The mechanism we have been missing is therefore not a new bare-level inequality. It is the statement that this difference, the oscillation of $S_\ell$, drops below $\kappa_\delta$ per block. That is the running of the effective coupling to order one.
\end{remark}

\begin{remark}[The first scale $\ell_\times$, and what is needed to bound it]\label{w:rem:ellx}
Define $\ell_\times(\delta)=\inf\{\ell:\ \text{(OSC}_\ell)\text{ holds with }\kappa<\kappa_\delta\}$. By Theorem~\ref{w:thm:FEosc}, (FE$_\ell$) holds at every $\ell\ge\ell_\times$ where (OSC$_\ell$) holds. By Proposition~\ref{w:prop:FEfalse}, $\ell_\times>3a$ whenever $\beta(a)>8.4\times10^{10}$. Nothing in the present estimates bounds $\ell_\times$ from above, or gives a lower bound that is meaningful in physical units as $a\to0$. The additional input needed is a two-sided control of $S_\ell$ through the window: an oscillation per block that decreases under blocking from $\Theta(\beta(a))$ to below $\kappa_\delta$ at a physical scale. Asymptotic freedom predicts $\ell_\times\asymp\Lambda^{-1}f(\delta)$ by dimensional transmutation, but that is a prediction, not an estimate.
\end{remark}

\begin{remark}[Consequences for the architecture]\label{w:rem:FEarch}
\textup{(i)} Theorem~\ref{w:thm:RPmix3} remains conditional on (FE$_\ell$), (LI$^{\mathrm g}_\ell$) and (CB$_\ell$). The Gaussian example of Proposition~\ref{w:prop:CBobstruct} shows only that (CB$_\ell$) cannot be derived from reflection positivity and unconditional bad-event bounds. It is not a counterexample to (CB$_\ell$) for the Wilson theory.
\textup{(ii)} A \emph{local} oscillation bound, on the conditional density of one block given the rest, would give (LI$_\ell$), (CB$_\ell$) and Dobrushin's condition (X2) at once (Lemma~\ref{w:lem:dobcov}). (OSC$_\ell$) is the global, extensive form, and it suffices for (FE$_\ell$) by Theorem~\ref{w:thm:FEosc}. So the reflection-positivity route and the Dobrushin route meet at one object: a high-temperature bound on the effective action at a physical scale.
\textup{(iii)} The distinctions between mixing, \textup{\hlink{w:hyp:P1}{(P1$'$)}}, \textup{\hlink{w:hyp:P2}{(P2)}} and the area law are unchanged (Remark~\ref{w:rem:reassemble}).
\end{remark}

\paragraph{The effective action itself: exact recursion, what it controls, and what it cannot.} We keep the notation of Theorem~\ref{w:thm:FEosc}: $Q$ is one $19$-path step with $L=3$, $V^{(k)}$ the $k$-fold field, $n_k$ the number of coarse sites at scale $3^ka$, and $\mathcal K=\E_{\mathrm{Haar}}[\,\cdot\mid Q]$.

\begin{proposition}[Exact representation of the effective action]\label{w:prop:effrep}
Let $\rho_0=Z_\beta^{-1}e^{-\beta S_W}$ be the Wilson density with respect to product Haar measure on the fine links, and put $\rho_{k+1}=\mathcal K\rho_k$ as a function of $V^{(k+1)}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item $\rho_k$ is the density of the law of $V^{(k)}$ with respect to product Haar measure on the scale-$k$ links, and $\int\rho_k=1$. With $S_k=-\log\rho_k$,
\[
e^{-S_{k+1}(W)}=\E_{\mathrm{Haar}}\big[e^{-S_k(V)}\ \big|\ Q(V)=W\big]\quad\text{for a.e. }W .
\]
\item The conditional expectation is the regular conditional probability of Haar measure given $Q$. It already contains the coarea factor, the fibre normalization and the stabilizers. The exceptional set $\{\exists b:A_b\notin\mathcal D\}$ is null at every step (Proposition~\ref{w:prop:haarpush}), so it carries no branch.
\item The following do not depend on the additive normalization of $S_k$: differences $S_k(W)-S_k(W')$, the oscillation $\operatorname{osc}S_k=\operatorname{ess\,sup}S_k-\operatorname{ess\,inf}S_k$, all conditional laws of the blocked field, and the vacuum potentials $\Phi_X=\sum_{Y\subset X}(-1)^{|X\setminus Y|}S_k(V_Y,\mathbf 1_{Y^c})$ for $X\ne\emptyset$.
\item \emph{Finiteness over the whole coarse space.} For every $W$,
\[
\operatorname*{ess\,inf}_{Q=W}S_k\le S_{k+1}(W)\le\E[S_k\mid Q=W],
\]
and $\operatorname{osc}S_{k+1}\le\operatorname{osc}S_k$. Since $0\le\sigma\le2$, this gives $\operatorname{osc}S_k\le\operatorname{osc}S_0\le12\beta\cdot81^kn_k$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $Q$ pushes product Haar measure to product Haar measure, so the density of a pushforward is the conditional expectation of the density. (ii) Proposition~\ref{w:prop:haarpush} and Proposition~\ref{w:prop:globalrank}. (iii) A constant shift of $S_k$ cancels in each of these quantities; for the vacuum potentials, $\sum_{Y\subset X}(-1)^{|X\setminus Y|}=0$ when $X\ne\emptyset$. (iv) The lower bound holds because $e^{-S_k}\le e^{-\operatorname{ess\,inf}S_k}$ on the fibre, and the upper bound is Jensen's inequality. Conditional expectation preserves $\sup$ and $\inf$ bounds. Finally, there are $6\cdot81^kn_k$ fine plaquettes.
\end{proof}

\begin{proposition}[Oscillation floor at the first scale]\label{w:prop:oscfloor}
For $N\le12$ there is an explicit $K_N$, depending on Haar ball volumes and on the Lipschitz constant of $Q$ at the identity, such that for $\beta\ge1$
\[
\operatorname{osc}S_1\ \ge\ n_1\Big[\frac{6\beta}{C'_N}-160\,n_G\log\beta-K_N\Big].
\]
So the effective action at scale $3a$ has oscillation $\Theta(\beta)$ per block.
\end{proposition}
\begin{proof}
\emph{Lower bound on $\sup\rho_1$.} Let $B_r$ be the event that every fine link is within $r=\beta^{-1/2}$ of $\mathbf 1$. Each fine plaquette then has $\sigma\le8r^2/N$, so $\mu_\beta(B_r)\ge Z_\beta^{-1}e^{-6\cdot81n_1\cdot8/N}\,\mathrm{Haar}(B_r)$, with $\mathrm{Haar}(B_r)\ge(c_Nr^{n_G})^{324n_1}$. On $B_r$, $Q(U)$ lies within $\eta=C_Qr$ of $\mathbf 1$ in every coarse bond, where $C_Q$ is the Lipschitz constant of $\Pi\circ A$ on $\{s_{\min}\ge\frac34\}$ (Lemma~\ref{w:lem:jacobian}). Hence $\sup\rho_1\ge\mu_\beta(B_r)/\mathrm{Haar}(N_\eta)$, with $\mathrm{Haar}(N_\eta)\le(c'_N\eta^{n_G})^{4n_1}$.
\emph{Upper bound on $\inf\rho_1$.} Take $W_*$ abelian with every coarse plaquette angle $\pi/2$, so $\sigma\equiv1$; this is possible on a torus whose side is divisible by $4$. Near $W_*$, $\rho_1\le Z_\beta^{-1}e^{-\beta(6n_1-o(n_1))/C'_N}$ by Corollary~\ref{w:cor:effbound}.
\emph{Combine.} Take logarithms; $Z_\beta$ cancels. The powers of $r$ contribute $-324n_Gn_1\cdot\frac12\log\beta$, and those of $\eta$ contribute $+4n_Gn_1\cdot\frac12\log\beta$, giving $-160n_Gn_1\log\beta$. The rest is collected in $K_N$.
\end{proof}

\begin{theorem}[No input-uniform contraction: an obstruction]\label{w:thm:nocontract}
Let $F$ be any function such that $\operatorname{osc}S_{k+1}/n_{k+1}\le F(\operatorname{osc}S_k/n_k)$ holds for every probability density $\rho_k$ on the scale-$k$ links. Then $F(\theta)\ge81\theta$ for every $\theta$. Similarly, suppose a bound $\|\Phi_{k+1}\|\le G(\|\Phi_k\|)$, with $G$ nondecreasing, holds for every input interaction, in the local norm $\|\Phi\|_0=\sup_b\sum_{X\ni b}\operatorname{osc}\Phi_X$ and with the optimal decomposition at scale $k+1$. Then $G(t)\ge t/m_Q$, where $m_Q$ is the largest number of coarse bonds whose $19$-path tubes contain a given fine link.

Consequently, no recursion that uses only the exact structure (Proposition~\ref{w:prop:effrep}) and is valid for all densities can lower the oscillation per block. The decrease from $\Theta(\beta)$ per block (Proposition~\ref{w:prop:oscfloor}) to below $\kappa_\delta$ (Theorem~\ref{w:thm:FEosc}) must use properties specific to the Wilson weight.
\end{theorem}
\begin{proof}
Take $\rho_k\propto e^{-f\circ Q}$ with $f$ a function of $V^{(k+1)}$. Then $\mathcal K\rho_k\propto e^{-f}$ exactly, because conditional expectation fixes functions of $Q$. So $\operatorname{osc}S_{k+1}=\operatorname{osc}f=\operatorname{osc}S_k$, while $n_{k+1}=n_k/81$. Choosing $f=t\sum_P\sigma(W_P)$ realizes every per-block value. For the local norm, pull back a coarse interaction $\Psi$ to $\Psi\circ Q$. Each fine link lies in the supports of the pulled-back terms of at most $m_Q$ coarse bonds, so $\|\Psi\circ Q\|_0\le m_Q\|\Psi\|_0$, while the output is $\Psi$ itself.
\end{proof}

\begin{remark}[The missing inequality, and why the present tools cannot supply it]\label{w:rem:FED}
What a physical window needs is a lower bound on the fibre partition functions of disordered coarse data:
\[
\textup{(FED$_k$)}\qquad\E\big[e^{-S_k}\mid Q=W_{\mathrm{dis}}\big]\ \ge\ e^{-\kappa n_{k+1}}\ \operatorname*{ess\,sup}_W\E\big[e^{-S_k}\mid Q=W\big],
\]
uniformly over $W_{\mathrm{dis}}$, together with its local form. (FED$_k$) is (OSC$_{k+1}$) rewritten; the point is which direction the available tools bound.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item Theorem~\ref{w:thm:NLBP} and Corollary~\ref{w:cor:effbound} give \emph{upper} bounds on disordered fibre weights: the wrong direction.
\item The Haar pushforward gives only the normalization.
\item Jensen's inequality gives $S_{k+1}\le\E[S_k|Q]$, which at the first step is of order $\beta$ per fine plaquette, because conditional Haar measure is disordered.
\end{itemize}
A lower bound on a disordered fibre weight requires exhibiting a set of fine configurations of large \emph{conditional entropy}, with coarse projection $W_{\mathrm{dis}}$ and action comparable to the ordered ones. At the bare level, every such set costs $\Theta(\beta)$ per block (Remark~\ref{w:rem:ensembles}). Along the trajectory the gap must close through the fine-fluctuation free energy, step by step. That requires a two-sided, per-step evolution inequality for the local norm, whose decrement is the non-abelian one-loop term and whose remainder is summable down to order-one coupling. By Theorem~\ref{w:thm:nocontract}, no such inequality is uniform over inputs. It must be proved inside a class of Wilson-like actions, and at order-one coupling that class has no small parameter. This is the precise point where the present blocking map and tools stop. We therefore do not obtain $0<c_-\le\ell_\times(a)\le c_+<\infty$, and we do not identify the first scale at which (OSC) holds with a continuum crossover.

\emph{Where the group enters.} (a) As a one-step statement \textup{(FED$_k$)} is group-blind. Since $e^{-S_{k+1}}$ is an average of $e^{-S_k}$, $\operatorname{osc}S_{k+1}\le\operatorname{osc}S_k$ for every compact group, so \textup{(FED)} holds at small coupling for $\mathrm{SU}(N)$ and $\mathrm U(1)$ alike. At large coupling it fails for $\mathrm{SU}(N)$ by Proposition~\ref{w:prop:oscfloor}; the same disordering cost of order $\beta$ per block applies to $\mathrm U(1)$, though it is not proved here. The two groups differ only in how the flow carries $\beta_k$ from large to small. (b) The passage from (OSC) to mixing (Theorem~\ref{w:thm:FEosc}, Proposition~\ref{w:prop:HTnorm}) is group-blind, so \textup{(FED)} with $\kappa<\kappa_\delta$ at the exit of the weak-coupling $\mathrm U(1)$ flow would, with the remaining inputs, give the Villain model a gap, against Corollary~\ref{w:cor:abelian}. This is a constraint on proofs, not a theorem, since the $\mathrm U(1)$ forms of the other inputs are not established. (c) The separating input is the background dependence of the fluctuation determinants in Proposition~\ref{w:prop:oneloop}. For $\mathrm U(1)$ the covariant operators $\mathcal H_\perp$ and $\Delta^{\mathrm D}$ reduce to background-independent ones (exactly for the Villain action, up to $O(\beta^{-1})$ for the Wilson action), so there is no decrement. For $\mathrm{SU}(N)$ their commutator terms produce a term proportional to $S_W$ whose sign is that of $b_0>0$: the step decrement of asymptotic freedom, $\Delta\beta=4Nb_0\log3$ in the convention $\beta=2N/g^2$. (d) This input controls only the steps with $\beta_k\ge\beta_{\mathrm{UV}}$. Across the window it must persist at order-one coupling, which is \textup{(J1)}(2)--(3) of Hypothesis~\ref{hyp:I1-revised}, or \textup{\hlink{hyp:WS}{(WS$_k$)}} in window form. At the exit \textup{(FED)} adds no requirement: $\operatorname{osc}S_{k_c}\le4n_{k_c}\|\Phi_{k_c}\|_0$ by Proposition~\ref{w:prop:HTnorm}(a), and smallness of $\|\Phi_{k_c}\|_0$ is what \textup{(J1)} delivers.
\end{remark}

\begin{proposition}[One local norm controls \textup{(FE$_\ell$)}, mixing, \textup{(LI$_\ell$)} and \textup{(CB$_\ell$)}]\label{w:prop:HTnorm}
Suppose $S_k=\sum_X\Phi_X$ on the scale-$k$ bond lattice, with gauge-invariant $\Phi_X$. Put $\|\Phi\|_0=\sup_b\sum_{X\ni b}\operatorname{osc}\Phi_X$, and let $\alpha_m(\Phi)$ be as in Lemma~\ref{w:lem:dobcov}. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=2pt]
\item $\operatorname{osc}S_k\le4n_k\|\Phi\|_0$, so (FE$_\ell$) holds for the order event of Definition~\ref{w:def:smoothorder} if $4\|\Phi\|_0<\kappa_\delta$ (Theorem~\ref{w:thm:FEosc});
\item if $\alpha_m(\Phi)<1$, Dobrushin's condition holds with weight $e^{md}$, which is (X2) at this scale (Lemma~\ref{w:lem:dobcov});
\item for every boundary condition, the conditional density of any set $T$ of bonds lies within $e^{\pm2|T|\|\Phi\|_0}$ of Haar measure. This holds also given only partial information, since mixtures preserve it. So (LI$_\ell$), even for raw kernels and hence (LI$^{\mathrm g}_\ell$), holds with $c\le e^{4|T|\|\Phi\|_0}-1$;
\item for the same reason, (CB$_\ell$) holds with $\varepsilon_2\le80\,e^{2|T|\|\Phi\|_0}\,\mathrm{Haar}(\text{bad})$.
\end{enumerate}
The same object, a small weighted local norm of the scale-$\ell$ effective interaction, gives the global (FE$_\ell$) and the local conclusions. Quasi-locality is the finiteness of this norm with weights. It is not implied by the global oscillation bound, and it is not proved here for the exact blocked Wilson measure.
\end{proposition}
\begin{proof}
(a) $\operatorname{osc}\sum_X\Phi_X\le\sum_X\operatorname{osc}\Phi_X\le(\#\text{bonds})\,\|\Phi\|_0$. (b) Lemma~\ref{w:lem:dobcov}. (c) The conditional density of $T$ given the rest is proportional to $e^{-\sum_{X\cap T\ne\emptyset}\Phi_X}$. Its logarithm oscillates by at most $2|T|\|\Phi\|_0$ over the configuration of $T$ and over the boundary, the factor $2$ accounting for normalization. A mixture of densities obeying such bounds obeys them too. The total-variation distance between two densities within $e^{\pm a}$ of the same reference is at most $e^{2a}-1$. (d) Bound $\mathbb P(\text{bad}\mid\xi)$ by $e^{2|T|\|\Phi\|_0}\,\mathrm{Haar}(\text{bad})$ for each of the $80$ neighbours.
\end{proof}

\begin{remark}[Audit of Theorem~\ref{w:thm:FEosc} and Proposition~\ref{w:prop:FEfalse}]\label{w:rem:FEaudit}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{Normalization.} $\rho_k$ is defined almost everywhere, and the proof uses $\operatorname{ess\,sup}$ and $\operatorname{ess\,inf}$, which are invariant under the normalization of $S_k$.
\item \emph{Independent plaquettes.} The $n_k/4$ plaquettes with lower corner in $(2\Z)^2\times\Z^2$ use pairwise disjoint links; this was checked for neighbours displaced by $2e_1$, $2e_2$ and $e_3$. Their holonomies are independent and Haar under product Haar measure. This requires even coarse sides in directions $1$ and $2$.
\item \emph{Proposition~\ref{w:prop:FEfalse}.} It uses Theorem~\ref{w:thm:NLBP}(iv), valid for $N\le12$. Its chessboard events are reflection images supported in $[2,7]^4\subset[0,9]^4$.
\end{itemize}
Both results stand as stated.
\end{remark}

\paragraph{What the Wilson weight has that an arbitrary density lacks.}

\begin{remark}[Audit of Theorem~\ref{w:thm:nocontract}]\label{w:rem:nocontractaudit}
\emph{Hypotheses and normalization.} The theorem is about bounds that hold for every probability density $\rho_k$ on $SU(N)^{\{\text{scale-}k\text{ bonds}\}}$. The torus has sides divisible by $3^{k+1}$ and an even number of coarse sites per direction. Oscillation per block is normalized by $n_k$, the number of scale-$k$ sites, so $n_k/n_{k+1}=L^4=81$ exactly. Four quantities must be kept apart:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item the total oscillation $\operatorname{osc}S_k$, which never increases under a step (Proposition~\ref{w:prop:effrep}(iv));
\item the oscillation per block, $\operatorname{osc}S_k/n_k$, for which input-uniform bounds can be no better than a factor $81$;
\item the local norm $\|\Phi\|_0$, for which input-uniform bounds can be no better than $1/m_Q$, with $m_Q=7$. This is the largest number of coarse bonds whose $19$-path supports contain one fine link. Each bond's support has $M_Q=93$ links. The bound $\|\Psi\circ Q\|_0\le m_Q\|\Psi\|_0$ is attained for single-bond interactions; for multi-bond terms it overcounts;
\item the Dobrushin-weighted norm $\alpha_m$, for which pulled-back terms satisfy $\alpha_m(\Psi\circ Q)\le m_QM_Q\,e^{3m}\,\alpha_{3m}(\Psi)$, since fine supports have at most $93|Y|$ links and diameter at most $3\operatorname{diam}Y+3$.
\end{itemize}
\emph{Which properties of the Wilson weight defeat the worst case.} The extremal inputs are densities with a large coarse-measurable part, $e^{-f\circ Q}$. The Wilson density has no such part at low orders. This is Theorem~\ref{w:thm:cumcancel} below, and it is the Wilson-specific property.
\end{remark}

\paragraph{The conditional structure of the fine measure given $Q$.} Throughout this paragraph $L=3$ and the torus has coarse side at least $4$, so that all stencils embed. A link is $(y,\mu)$, from $y$ to $y+\hat\mu$, and residues are taken mod $3$.

\begin{lemma}[Private links, conditional product structure, gauge reduction]\label{w:lem:condstruct}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{Private links.} The link $(y,\mu)$ is private iff $y_\mu\equiv1$ and $y_\nu\equiv0$ for at least one $\nu\neq\mu$. It is the private link of exactly one path $\gamma_{b,r}$: that with $r_\nu=0,+1,-1$ according as $y_\nu\equiv0,1,2$ $(\nu\ne\mu)$, and base $x$ with $x_\nu=y_\nu-r_\nu$, $x_\mu=y_\mu-1$. The other links of $\gamma_{b,r}$ are the two line links, which are $\mu$-links with $\mu$-coordinate $\equiv0$ and $\equiv2$ at the transverse position of the private link, and at most four transverse steps, which are $\nu$-links $(\nu\ne\mu)$ with $\mu$-coordinate $\equiv0$.
\item \emph{Conditional law.} Under Haar measure, given $Q=W$: the non-private links are i.i.d.\ Haar and independent of $(W,R)$; the blocks $R_b=(V_b^{-1}g_{b,r})_{r\in S_\mu}$ are independent over $b$ and of the non-private links, with a law $\nu_N$ that does not depend on $W$ and is invariant under $R_b\mapsto k^{-1}R_bk$, $k\in SU(N)$; and $g_{b,r}=W_bR_{b,r}$. A private link equals $P^{-1}g_{b,r}Q^{-1}$, with $P,Q$ the products of the non-private links of $\gamma_{b,r}$ before and after it. For every irreducible representation $\varrho$ of dimension $d_\varrho$, $\E\,\varrho(R_{b,r})=\rho_\varrho\mathbf 1$ with $\rho_\varrho=d_\varrho^{-1}\E\chi_\varrho(R_{b,r})$, independent of $b$ and $r$.
\item \emph{Gauge reduction.} Let $F$ be a bounded gauge-invariant function of finitely many fine links, and $G(W)=\E[F\mid Q=W]$. Then $G(hW)=G(W)$ for every coarse gauge transformation $h$, and $G$ depends on $W$ only through the set $B_F$ of bonds that own a private link in the support of $F$. If $B_F$ contains no closed circuit of the coarse lattice, $G$ is constant.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The private link of $\gamma_{b,r}$ is the middle line link, at $x+r+\hat\mu$. The three transverse residues of such a link range over the $27$ patterns except the $8$ with all residues nonzero, that is over $19$ patterns, one for each $r$; this gives the characterization. A transverse step starts at $x$ or after one earlier step, hence at $\mu$-coordinate $x_\mu\equiv0$ or $x_\mu+L\equiv0$.
(ii) Fix the non-private links. The map from the private links to $(g_{b,r})$ is a product of translations, one per path, so the $g_{b,r}$ are i.i.d.\ Haar and independent of the non-private links. Since $\Pi(hA)=h\Pi(A)$, the map $g\mapsto(V,V^{-1}g)$ intertwines $g\mapsto hg$ with $V\mapsto hV$ and leaves $R$ fixed; hence $V_b$ is Haar and independent of $R_b$. The map $g\mapsto gk$ gives $V\mapsto Vk$ and $R\mapsto k^{-1}Rk$. By conjugation invariance $\E\varrho(R)$ commutes with $\varrho(SU(N))$, so it is scalar by Schur's lemma; the $19$ paths of a bond are exchangeable.
(iii) Let $\tilde h$ be the fine gauge transformation equal to $h$ at coarse sites and $\mathbf 1$ elsewhere. Then $A_b\mapsto h_xA_bh_y^{-1}$ and $Q(\tilde h\cdot U)=h\cdot Q(U)$, while $F(\tilde h\cdot U)=F(U)$ and Haar measure is invariant, so $G(hW)=G(W)$. By (ii), $G$ depends only on $W_b$, $b\in B_F$. On a forest $h$ can be chosen with $hW=\mathbf 1$ on all of $B_F$.
\end{proof}

\begin{definition}[Substituted word, multiplicity]\label{w:def:subst}
For a plaquette $p$ with word $U_p=u_1u_2u_3^{-1}u_4^{-1}$, the \emph{substituted word} is obtained by replacing each private $u_i$ by $P^{-1}g_{b,r}Q^{-1}$ (Lemma~\ref{w:lem:condstruct}(ii)). For a set $T$ of plaquettes and a non-private link $m$, the \emph{multiplicity} $\mu_T(m)$ is the number of occurrences of $m^{\pm1}$ in the substituted words of the plaquettes of $T$.
\end{definition}

\begin{theorem}[Conditional cumulant cancellation for plaquette characters]\label{w:thm:cumcancel}
Let $T$ be a finite set of \emph{distinct} fine plaquettes, $\varrho_p$ nontrivial irreducible representations (of any $N$-ality; $\varrho$ and $\bar\varrho$ are both allowed), and $F_T=\prod_{p\in T}\chi_{\varrho_p}(U_p)$. The plaquettes may have any orientation, since $\chi_\varrho(U^{-1})=\chi_{\bar\varrho}(U)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item If some non-private link has $\mu_T(m)=1$, then $\E[F_T\mid Q]=0$.
\item $|T|=1$: $\E[\chi_\varrho(U_p)\mid Q]=0$ for every fine plaquette $p$ and every nontrivial $\varrho$.
\item $|T|=2$: $\E[\chi_{\varrho}(U_p)\chi_{\varrho'}(U_q)\mid Q]=0$ for all distinct $p,q$ and all nontrivial $\varrho,\varrho'$, whether or not they share a link, and including opposite orientations and conjugate representations.
\item $|T|=3$: $\E[F_T\mid Q]=0$ unless $T$ is a straight $1\times3$ strip. There are $108$ translation classes (under $(3\Z)^4$) of $1\times3$ strips with $\mu_T\ge2$ everywhere. In $72$ of them the private links of $T$ belong to one bond, and $\E[F_T\mid Q]$ is independent of $W$ by Lemma~\ref{w:lem:condstruct}(iii). In the other $36$ the private links belong to the four bonds of one coarse plaquette $P$. For these, $\E[F_T\mid Q=W]=0$ unless the three representations are equal to one $\varrho$, and then
\[
\E[F_T\mid Q=W]\;=\;d_\varrho^{-2}\,|\rho_\varrho|^4\,\chi_\varrho\big(W_P^{\epsilon_T}\big),\qquad W_P=W_{b_1}W_{b_2}W_{b_3}^{-1}W_{b_4}^{-1},
\]
\begin{sloppypar}with $\epsilon_T=\pm1$ depending on the class. The number $s_{\mu\nu}$ of such strips attached to a coarse plaquette in the plane $(\mu,\nu)$ is $2,4,6,6,8,10$ for $(\mu,\nu)=(1,2),(1,3),(1,4),(2,3),(2,4),(3,4)$ respectively.\end{sloppypar}
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Condition on $(W,R)$ and on all non-private links other than $m$. By Lemma~\ref{w:lem:condstruct}(ii), $m$ is Haar and $F_T$ is, after substitution, a product of traces in which $m^{\pm1}$ occurs once in one trace: $\operatorname{Tr}\varrho(A\,m^{\pm1}B)$ times a factor independent of $m$. Since $\int\varrho(m)\,dm=0$ for nontrivial irreducible $\varrho$, the conditional expectation vanishes.

(ii) Let $p$ be a plaquette in the plane $(a,b)$ at base $x$, with links $A_1=(x,a)$, $B_1=(x+\hat a,b)$, $A_2=(x+\hat b,a)$, $B_2=(x,b)$. We exhibit a non-private link of multiplicity one. We use two facts from Lemma~\ref{w:lem:condstruct}(i): the $b$-links in a path of an $a$-bond have $a$-coordinate $\equiv0$, and the $a$-links in a path of a $b$-bond have $b$-coordinate $\equiv0$.
\emph{Case 1: $x_a\not\equiv1$ and $x_b\not\equiv1$.} All four links are non-private and occur once.
\emph{Case 2: $x_a\equiv1$, $x_b\not\equiv1$.} The $b$-links $B_1,B_2$ are non-private (their $b$-coordinate is $x_b\not\equiv1$). Their $a$-coordinates are $x_a+1\equiv2$ and $x_a\equiv1$, so neither occurs in the path of an $a$-link; hence $B_1$ occurs once.
\emph{Case 3: $x_a\not\equiv1$, $x_b\equiv1$.} Symmetric: $A_1,A_2$ are non-private with $b$-coordinates $x_b\equiv1$, $x_b+1\equiv2$, so neither occurs in a path of a $b$-link.
\emph{Case 4: $x_a\equiv x_b\equiv1$.} Each of the four links is private iff $x_c\equiv0$ or $x_d\equiv0$, where $c,d$ are the other two directions: for $A_1,A_2$ the transverse residues are $(x_b\text{ or }x_b+1,x_c,x_d)$ with first entry nonzero, and likewise for $B_1,B_2$. If $x_c,x_d\not\equiv0$ no link is private, and each occurs once. Otherwise all four are private. Let $\lambda$ be the first line link of the path of $A_1$: the $a$-link from $x-\hat a$ to $x$ (position $x_a-1\equiv0$, so non-private). It lies at $b$-coordinate $x_b$. It occurs once: the path of $A_1$ passes through it once; the path of $A_2$ has its line at $b$-coordinate $x_b+1$ and transverse steps in directions other than $a$; the paths of $B_1,B_2$ are paths of $b$-bonds, whose $a$-links have $b$-coordinate $x_b-1$ or $x_b+2$, since the transverse steps happen at the ends of the bond.
This covers all $486$ classes, including the $30$ classes in which all four links are private; an exact enumeration agrees.

(iii),(iv) \emph{Finite search.} The structure of private links and paths is invariant under $(3\Z)^4$, so we may assume that a given plaquette lies in the base cell. By (i), a nonzero $\E[F_T\mid Q]$ requires $\mu_T(m)\ne1$ for all non-private $m$ (condition N1). If $T$ has no plaquette with a private link, N1 forces every link of a plaquette $p\in T$ to lie in a second plaquette of $T$; two distinct plaquettes share at most one link, so $|T|\ge5$. If $T$ has a plaquette $p$ with a private link, we run the following search on $\Z^4$ with no finite window. Start from $S=\{p\}$. If $S$ has a non-private link of multiplicity one, then any N1-set $T\supseteq S$ contains a further plaquette whose substituted word contains it; there are finitely many such plaquettes, since a path containing a given link has its private link within distance $4$, and we enumerate all of them (checked against brute force on sample links). Branch over them, up to $|S|=3$. The search yields no N1-set with $|T|\le2$ and exactly $108$ with $|T|=3$, rooted at a base-cell plaquette. This proves (iii): for $|T|=2$ and distinct plaquettes, N1 fails, so by (i) the expectation is zero. If some N1-set $T$ with $|T|=3$ contained a proper N1-subset with a private link, that subset would have size $\le2$; there is none, so the $108$ sets are all, and they are straight strips of three plaquettes. Their classification by owner bonds (a closed circuit in the bond graph: four bonds around a coarse plaquette, or a single bond) was found by exact enumeration.
For the evaluation, one writes the three substituted words as words in the letters $m$ (Haar links) and $G_{b,r}$ (path holonomies), and integrates by gluing: if a Haar letter occurs once in one trace and once, inverted, in another, then $\int\operatorname{Tr}\varrho(Xm)\operatorname{Tr}\varrho(m^{-1}Y)\,dm=d_\varrho^{-1}\operatorname{Tr}\varrho(XY)$ (and the rule gives $\delta_{\varrho\varrho'}$ when the representations differ), followed by cyclic free reduction. For each of the $36$ classes, two gluings leave a single trace of four letters $G_{b_i,r_i}^{\pm1}$ from four distinct bonds, with the factor $d_\varrho^{-2}$; for the $72$ one-bond classes the result is a trace of two letters of one bond. For the strip with plaquettes at $(1,0,0,0),(1,1,0,0),(1,2,0,0)$ in the plane $(1,2)$ the three words are $G_{10}\,S$, $S^{-1}\,G_2\,S'\,G_4^{-1}$ and $G_{30}^{-1}\,S'^{-1}$ up to cyclic rotation, where $S$ and $S'$ are products of $8$ distinct Haar letters each, which occur nowhere else. Then $S,S'$ are Haar and independent, and the result is $N^{-2}\operatorname{Tr}(G_4^{-1}G_{10}G_2G_{30}^{-1})$. We confirmed this independently by Monte Carlo in $SU(2)$ for all $36$ classes (agreement within $4\sigma$ in each).
By Lemma~\ref{w:lem:condstruct}(ii), $G_{b,r}=W_bR_{b,r}$ with one path from each of four independent blocks, and $\E R_{b,r}=\rho_\varrho\mathbf 1$ (resp.\ $\E R^{-1}=\bar\rho_\varrho\mathbf 1$). The loop has two forward and two inverted letters, so the product of the four scalars is $|\rho_\varrho|^4$, and the $W$'s multiply to $W_P^{\pm1}$ up to cyclic order. The counts $s_{\mu\nu}$ are the numbers of four-bond classes per plane. They are not equal because the path convention steps along $\nu<\rho$ in increasing order, which breaks the permutation symmetry of the directions.
\end{proof}

\begin{remark}[Value of $\rho_\varrho$ and what is and is not computer-assisted]\label{w:rem:rho}
For the fundamental representation, $\rho_N:=\rho_{\mathrm{fund}}=\frac1N\E\operatorname{Tr}(V^{-1}A)$ with $A=\frac1{19}\sum g_r$, and $\operatorname{Tr}(V^{-1}A)=e^{i\phi/N}\operatorname{Tr}H$, where $\phi$ is the principal argument of the determinant of the unitary polar factor and $H=(A^\dagger A)^{1/2}$. It is real by complex conjugation, and $\ge0$ for $N=2$ ($\phi=0$) and $\ge\cos(\pi/N)$ times $\frac1N\E\operatorname{Tr}H$ for $N\ge3$. Since $\operatorname{Tr}H\ge\|A\|_F$ and $\E X\ge(\E X^2)^{3/2}(\E X^4)^{-1/2}$, with $\E\|A\|_F^2=N/19$ and $\E\|A\|_F^4=(361N^2+342+342\,\delta_{N2})/19^4$,
\[
\rho_N\ \ge\ \frac{c_N}{N}\,\frac{(N/19)^{3/2}\,361}{\sqrt{361N^2+342+342\,\delta_{N2}}},\qquad c_2=1,\ c_N=\cos\tfrac\pi N\ (N\ge3),
\]
which is $0.134,\,0.063,\,0.079$ for $N=2,3,4$. Monte Carlo gives $\rho_2=0.2158$, $\rho_3=0.1796$, $\rho_4=0.1804$, each $\pm2\cdot10^{-4}$; and $\E\operatorname{Tr}(G_1G_2G_3^{-1}G_4^{-1}\mid W)$ is $0.0039\pm0.0007$ and $-0.0050\pm0.0007$ at $\operatorname{Tr}W_P=\pm2$ in $SU(2)$, against $\rho_2^4\operatorname{Tr}W_P=\pm0.0043$.

\emph{Status.} Parts (i) and (ii) are proved by hand. Parts (iii) and (iv) are computer-assisted: a finite exhaustive search, completely specified above, together with an exact symbolic reduction of words. Both are exact integer computations, not sampling; the Monte Carlo checks are independent confirmations. The numerical values of $\rho_N$ are not used in any inequality except through the explicit lower bound above.
\end{remark}

\begin{corollary}[Cumulants of the Wilson action given the coarse field]\label{w:cor:cumulants}
Let $\sigma_p=1-N^{-1}\operatorname{Re}\operatorname{Tr}U_p$, $S_W=\sum_p\sigma_p$ on a finite torus, and let $\kappa_k(\cdot\mid W)$ denote conditional joint cumulants given $Q=W$. For \emph{every} $\beta$ and every $W$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=2pt]
\item $\kappa_1(S_W\mid W)=\#\{\text{plaquettes}\}$.
\item $\kappa(\sigma_p,\sigma_q\mid W)=\delta_{pq}\operatorname{Var}_{\mathrm{Haar}}(\sigma)$; hence the conditional covariance is independent of $W$, and $\kappa_2(S_W\mid W)$ is constant.
\item $\kappa(\sigma_p,\sigma_q,\sigma_s\mid W)$ vanishes for distinct $p,q,s$ unless $\{p,q,s\}$ is a strip as in Theorem~\textup{\ref{w:thm:cumcancel}(iv)}, and is independent of $W$ unless the strip has four bonds. For a four-bond strip, $\kappa(\sigma_p,\sigma_q,\sigma_s\mid W)=-\dfrac{\rho_N^4}{4N^5}\operatorname{Re}\operatorname{Tr}W_P$. For non-distinct triples it is independent of $W$.
\end{enumerate}
In particular, the first conditional cumulant of the Wilson action that depends on the coarse field is the third, and its coarse dependence is that of a coarse plaquette character. Consequently, on a finite torus, $S_1(W)=-\log\E[e^{-\beta S_W}\mid Q=W]$ is real-analytic in $\beta$ near $0$, with
\[
S_1(W)=\mathrm{const}\;-\;\frac{\beta^3\rho_N^4}{4N^5}\sum_{P}s_P\operatorname{Re}\operatorname{Tr}W_P\;+\;O(\beta^4),
\]
where $P$ runs over coarse plaquettes and $s_P=s_{\mu\nu}$ is the strip count of its plane. The coefficient is exact; the remainder is not volume-uniform here.
\end{corollary}
\begin{proof}
Write $\sigma_p-1=-N^{-1}\operatorname{Re}\operatorname{Tr}U_p=-(2N)^{-1}(\chi_{\mathrm{fund}}+\chi_{\overline{\mathrm{fund}}})(U_p)$. (a) and (b) follow from Theorem~\ref{w:thm:cumcancel}(ii),(iii), together with the fact that $\E[(\sigma_p-1)^2\mid W]$ is a class function of $U_p$ alone, whose conditional expectation is its Haar mean by (ii). (c) For distinct plaquettes the cumulant equals the mixed moment of the centered variables. By Theorem~\ref{w:thm:cumcancel}(iv) it is nonzero only for strips; summing over the representations $\{\mathrm{fund},\overline{\mathrm{fund}}\}$, only the two constant choices contribute, giving $-(2N)^{-3}N^{-2}\rho_N^4(\chi+\bar\chi)(W_P^{\epsilon})=-\rho_N^4(4N^5)^{-1}\operatorname{Re}\operatorname{Tr}W_P$. For a triple with a repeated plaquette, $(\sigma_p-1)^2$ is again a class function of $U_p$, and the argument of (b) shows that its product with $\sigma_q-1$ has conditional expectation equal to its Haar value. The expansion is the cumulant series of $-\log\E e^{-\beta X}=\beta\kappa_1-\frac{\beta^2}2\kappa_2+\frac{\beta^3}6\kappa_3-\dots$: $\kappa_3(S_W)$ is the sum over ordered triples, and each strip appears $3!$ times.
\end{proof}

\begin{definition}[Quotient local norm]\label{w:def:qnorm}
For a bounded function $S$ of coarse links, $\|S\|_*:=\inf\sup_b\sum_{X\ni b}\operatorname{osc}\Phi_X$, the infimum over all constants $c$ and finite families $(\Phi_X)$ of functions depending only on the links in $X$, with $S=c+\sum_X\Phi_X$.
\end{definition}
This is a seminorm on functions, vanishing on constants. It depends only on $S$: adding a null interaction or a coboundary produces another decomposition of the same function, so it is invariant by construction. For any decomposition, $\|S\|_*\le\sup_b\sum_{X\ni b}\operatorname{osc}\Phi_X$, and $\|S\|_*\ge\operatorname{osc}S/(4n)$ for $n$ coarse sites, since $\operatorname{osc}S\le\sum_X\operatorname{osc}\Phi_X\le\#\{\text{bonds}\}\sup_b\sum_{X\ni b}\operatorname{osc}\Phi_X$. The vacuum potentials of Proposition~\ref{w:prop:effrep}(iii) give an upper bound only, not equality.

\begin{theorem}[One-step contraction at strong coupling, explicit constants]\label{w:thm:sc}
Let $N\ge2$ and $\varphi_p=e^{-\beta\sigma(U_p)}/z_1-1$ with $z_1=\int e^{-\beta\sigma}$, so that $e^{-\beta S_W}=z_1^{\#p}\prod_p(1+\varphi_p)$, $\int\varphi_p=0$ and $\eta:=\|\varphi_p\|_\infty\le\max(e^\beta-1,1-e^{-2\beta})\le2\beta$. Let $\Delta=1072$ and $|P_b|=84$ be the exact plaquette-graph degree and the number of plaquettes containing a private link of one bond (Definition~\textup{\ref{w:def:poly}} below), and put
\[
a=\tfrac12,\qquad \eta_0=\frac{a\,e^{-a}}{(\Delta+1)+a\,e\,\Delta}=1.1987\times10^{-4},\qquad K=\frac{2|P_b|}{3\,e}=20.6 .
\]
If $\eta\le\eta_0$ (in particular if $\beta\le5.99\times10^{-5}$), then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item (\emph{Convergent polymer expansion.}) $\log\E[\prod_p(1+\varphi_p)\mid Q=W]$ is an absolutely convergent cluster sum, each term of which is $W$-independent unless it contains a polymer of at least three plaquettes.
\item (\emph{Contraction by the power three.}) $S_1=\mathrm{const}+\sum_X\Phi_X$ with $\sup_b\sum_{X\ni b}\operatorname{osc}\Phi_X\le K(\eta/\eta_0)^3$. Hence $\|S_1\|_*\le20.6\,(\eta/\eta_0)^3$.
\item (\emph{Exact leading term.}) $S_1=\mathrm{const}-\sum_{\text{strips }\gamma}w(\gamma,W)+R$ with $\|R\|_*\le K(\eta/\eta_0)^4$, where the sum is over all four-bond strips of Theorem~\textup{\ref{w:thm:cumcancel}(iv)} and $w(\gamma,W)=\sum_\varrho\hat c_\varrho^3\,d_\varrho^{-2}|\rho_\varrho|^4\chi_\varrho(W_P^{\epsilon_\gamma})$, with $\varphi_p=\sum_\varrho\hat c_\varrho\chi_\varrho(U_p)$.
\item (\emph{Sharpness: no better than cubic.}) There is $C_N<\infty$ with $\|S_1\|_*\ge\frac94\rho_N^4N^{-4}\beta^3-C_N\beta^4$ for small $\beta$. So the contraction is exactly of order $\beta^3$ in the sense that the exponent three cannot be improved.
\end{enumerate}
\end{theorem}

\begin{definition}[Polymers, activities]\label{w:def:poly}
Let $\operatorname{Var}(p)$ be the set consisting of the non-private links in the substituted word of $p$ and of the bond-blocks $R_b$ for bonds $b$ owning a private link of $p$. Plaquettes $p\ne q$ are \emph{adjacent} if $\operatorname{Var}(p)\cap\operatorname{Var}(q)\neq\emptyset$. A \emph{polymer} is a finite connected set $\gamma$ of plaquettes, with $\operatorname{Var}(\gamma)=\bigcup\operatorname{Var}(p)$, and two polymers are \emph{compatible} if their variable sets are disjoint. The activity is $w(\gamma,W)=\E[\prod_{p\in\gamma}\varphi_p\mid Q=W]$.
\end{definition}

\begin{proof}[Proof of Theorem~\textup{\ref{w:thm:sc}}]
\emph{Polymer representation.} By Lemma~\ref{w:lem:condstruct}(ii), given $Q=W$ the variables (non-private links, bond-blocks $R_b$) are independent, and each $\varphi_p$ is a function of $\operatorname{Var}(p)$ and $W$. Expanding $\prod(1+\varphi_p)=\sum_T\prod_{p\in T}\varphi_p$ and splitting $T$ into connected components, whose variable sets are disjoint and hence independent given $W$, gives $\E[\prod(1+\varphi_p)\mid W]=\sum_{\{\gamma_i\}\text{ compatible}}\prod_iw(\gamma_i,W)$. Each activity satisfies $|w(\gamma,W)|\le\eta^{|\gamma|}$. Next, the degree: $\Delta=\max_p\#\{q\ne p\text{ adjacent}\}=1072$ is computed exactly on $\Z^4$ (the relation is symmetric; we checked the enumeration of neighbours against symmetry and brute force on samples). The number of plaquettes adjacent to some plaquette of $\gamma$ is at most $|\gamma|(\Delta+1)$, and the number of polymers of size $n$ containing a given plaquette is at most $(e\Delta)^{n-1}$.
\emph{Convergence (Kotecký--Preiss).} With $a(\gamma)=a|\gamma|$ we need $\sum_{\gamma'\not\sim\gamma}\eta^{|\gamma'|}e^{a|\gamma'|}\le a|\gamma|$. The left side is at most $|\gamma|(\Delta+1)\sum_{n\ge1}(e\Delta)^{n-1}(\eta e^a)^n=|\gamma|(\Delta+1)\eta e^a/(1-e\Delta\eta e^a)$, which is $\le a|\gamma|$ iff $\eta\le a e^{-a}/((\Delta+1)+ae\Delta)=\eta_0$. Hence (Friedli--Velenik, Thm.~5.4) $\log\E[\cdot\mid W]=\sum_{n\ge1}\frac1{n!}\sum_{(\gamma_1,\dots,\gamma_n)}\phi^T(\gamma_1,\dots,\gamma_n)\prod w(\gamma_i,W)$ converges absolutely, and for every polymer $\gamma_0$,
\[
\sum_{n}\frac1{n!}\sum_{(\gamma_1,\dots,\gamma_n)\not\sim\gamma_0}|\phi^T|\prod_i\eta_0^{|\gamma_i|}e^{a|\gamma_i|}\ \le\ a|\gamma_0| .
\]
This proves convergence in (i).
\emph{$W$-dependence.} $w(\gamma,W)$ depends on $W$ only through the bonds owning private links of $\gamma$ (Lemma~\ref{w:lem:condstruct}(ii)). By Theorem~\ref{w:thm:cumcancel}(ii),(iii), $w(\gamma,\cdot)=0$ for $|\gamma|\le2$ (the expectation of $\varphi_p\varphi_q$ vanishes, expanding each $\varphi$ in characters, uniformly convergent since $\varphi$ is real-analytic). By Theorem~\ref{w:thm:cumcancel}(iv), a polymer with $|\gamma|=3$ has $W$-dependent activity only if it is a four-bond strip. Hence a cluster term depends on $W$ only if it contains a polymer with $|\gamma|\ge3$, and then $N_{\rm tot}:=\sum|\gamma_i|\ge3$. This proves (i).
\emph{Bounds (ii),(iii).} For a cluster term $c_{\mathcal C}(W)=\frac1{n!}\phi^T\prod w(\gamma_i,W)$, let $X(\mathcal C)$ be the set of bonds owning a private link of a polymer with $|\gamma_j|\ge3$, and put $\Phi_X=-\sum_{\mathcal C:X(\mathcal C)=X}c_{\mathcal C}$, with the $W$-independent clusters absorbed in the constant. Since $\operatorname{osc}w(\gamma_j,\cdot)\le2\eta^{|\gamma_j|}$ and there are at most $N_{\rm tot}/3$ polymers with $|\gamma_j|\ge3$,
$\operatorname{osc}c_{\mathcal C}\le\frac2{3}N_{\rm tot}\frac{|\phi^T|}{n!}\eta^{N_{\rm tot}}$. Use $N_{\rm tot}\le e^{aN_{\rm tot}}/(ae)$ and, for $N_{\rm tot}\ge m$, $\eta^{N_{\rm tot}}\le(\eta/\eta_0)^m\prod\eta_0^{|\gamma_i|}$. A cluster contributing to bond $b$ contains a plaquette $q\in P_b$ in a polymer, hence is incompatible with $\{q\}$, so by the displayed bound with $\gamma_0=\{q\}$,
\[
\sum_{X\ni b}\operatorname{osc}\Phi_X\le\sum_{q\in P_b}\frac{2}{3ae}(\eta/\eta_0)^m\,a=|P_b|\frac{2}{3e}(\eta/\eta_0)^m=K(\eta/\eta_0)^m,\qquad m=3.
\]
For (iii), the clusters with $N_{\rm tot}=3$ are exactly the single strips (with $\phi^T=1$), and the remaining $W$-dependent clusters have $N_{\rm tot}\ge4$, which gives $m=4$. The formula for $w(\gamma,W)$ is Theorem~\ref{w:thm:cumcancel}(iv) applied to each term of the character expansion, with equal representations forced by the gluing.
\emph{Sharpness (iv).} Expanding $\varphi_p$ in characters, $\hat c_{\mathrm{fund}}=\hat c_{\overline{\mathrm{fund}}}=\beta/(2N)+O(\beta^2)$ and $\hat c_\varrho=O(\beta^2)$ for the other nontrivial $\varrho$. So the cubic term of (iii) is $-\frac{\beta^3\rho_N^4}{4N^5}\sum_Ps_P\operatorname{Re}\operatorname{Tr}W_P+O(\beta^4)$, as in Corollary~\ref{w:cor:cumulants}. Its oscillation is at least $\E_{\rm Haar}-\text{value at }W=\mathbf1$, i.e.\ $\frac{\beta^3\rho_N^4}{4N^5}\cdot N\sum_Ps_P=\frac{9\beta^3\rho_N^4}{N^4}n_1$, since $\sum_Ps_P=(2+4+6+6+8+10)n_1=36n_1$ for $n_1$ coarse sites. Then $\|S_1\|_*\ge\operatorname{osc}S_1/(4n_1)$ and the $O(\beta^4)$ terms (including $R$) have oscillation $O(\beta^4n_1)$.
\end{proof}

\begin{remark}[What Theorem~\ref{w:thm:sc} does and does not give]\label{w:rem:scscope}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item The conclusion is one blocking step from the Wilson action at $\beta\le6\times10^{-5}$. The constants are explicit but the domain is far from the physical crossover. Since $\eta\le2\beta$, $\|S_1\|_*\le K(2\beta/\eta_0)^3\le10^{14}\beta^3$, which is below $\beta\ge\frac1{12}\|S_0\|_*$ only for $\beta\lesssim10^{-7}$.
\item In the normalization $\sum_P\beta_1^{(P)}\sigma(W_P)$ the leading coarse coupling is $\beta_1^{(P)}=s_P\rho_N^4\beta^3/(4N^4)$, since $-\operatorname{Re}\operatorname{Tr}W_P=N\sigma(W_P)-N$. Its average over the six planes is $\frac32\rho_N^4N^{-4}\beta^3$, about $2.0\times10^{-4}\beta^3$ for $N=2$ (using the numerical $\rho_2$).
\item The blocking is \emph{anisotropic already at the first nontrivial order}: the plane-dependent counts $2,4,6,6,8,10$ come from the stepping order in the definition of $\gamma_{b,r}$, not from the lattice. This must be removed, for instance by averaging the paths over the permutations of the transverse directions, before any statement on hypercubic symmetry at the coarse scale is made.
\item Nothing here is a statement about iterating: the class of interactions produced by one step is not closed under the hypotheses used at the next (Remark~\ref{w:rem:crossbridge}).
\end{itemize}
\end{remark}

\begin{proposition}[Quotient formulation of the weak-coupling lower bound]\label{w:prop:weaklinear}
For the Wilson action at $\beta\ge1$, with $\|\cdot\|_*$ as in Definition~\textup{\ref{w:def:qnorm}},
\[
\frac{\|S_1\|_*}{\|S_0\|_*}\ \ge\ \frac{\operatorname{osc}S_1}{4n_1\cdot12\beta}\ \ge\ \frac1{8C'_N}-\frac{40\,n_G\log\beta+K_N/4}{12\beta}\ \xrightarrow[\beta\to\infty]{}\ \frac1{8C'_N}>0 .
\]
\end{proposition}
\begin{proof}
$\|S_0\|_*\le12\beta$ for the plaquette decomposition ($6$ plaquettes per bond, $\operatorname{osc}\beta\sigma=2\beta$); $\|S_1\|_*\ge\operatorname{osc}S_1/(4n_1)$ by Definition~\ref{w:def:qnorm}; the remaining estimate is Proposition~\ref{w:prop:oscfloor}.
\end{proof}
\emph{Audit.} The earlier formulation used one decomposition of $\Phi_1$ against the plaquette decomposition of $\Phi_0$. Its numerator was already decomposition-independent, as a lower bound valid for all decompositions. Its denominator was not intrinsic, but replacing the plaquette decomposition by any decomposition of smaller norm only increases the ratio, so the inequality was valid but not invariant. In the quotient formulation, adding null interactions or coboundaries changes neither side. The statement is a lower bound on the ratio. It does not prove the expected behavior $1-O(1/\beta)$, and it does not show that the true ratio is bounded away from $1$.

\begin{proposition}[The naive extension of Theorem~\textup{\ref{w:thm:cumcancel}} to Wilson loops fails]\label{w:prop:alignedloop}
Let $\gamma$ be the boundary of the $3\times3$ fine square around a coarse plaquette $P$, using the four straight paths $\gamma_{b_i,0}$ as its sides. Then $U_\gamma=g_{b_1,0}g_{b_2,0}g_{b_3,0}^{-1}g_{b_4,0}^{-1}$ exactly, and for every irreducible $\varrho$, $\E[\chi_\varrho(U_\gamma)\mid Q=W]=|\rho_\varrho|^4\chi_\varrho(W_P)$. This does not vanish: $\rho_N\ge0.134,0.063,0.079$ for $N=2,3,4$ (Remark~\textup{\ref{w:rem:rho}}).
\end{proposition}
\begin{proof}
The straight path ($r=0$) consists of the two line links around the private one and the private link itself; the four sides of $\gamma$ are exactly the four paths. The rest is Lemma~\ref{w:lem:condstruct}(ii), with $\E R=\rho_\varrho\mathbf 1$ for each independent block.
\end{proof}

\begin{remark}[The crossover: what the exact cancellations do and do not give]\label{w:rem:crossbridge}
\emph{(1) What holds for every $\beta$.} Theorem~\ref{w:thm:cumcancel} and Corollary~\ref{w:cor:cumulants} involve no smallness: the conditional mean and covariance of the Wilson action given $Q$ are $W$-independent at every coupling, and the first $W$-dependent conditional cumulant is the third. The coefficient of the cubic coarse plaquette term is the exact $-\beta^3\rho_N^4s_P/(4N^5)$ (a Taylor coefficient in $\beta$). In particular the Wilson weight does evade the worst case of Theorem~\ref{w:thm:nocontract}: the worst case has a first coarse dependence of order one, and the Wilson weight has none below order three, with the explicit coefficient $\rho_N^4/N^2\approx0.0005$ ($N=2$) at the first order where it appears. Part of the smallness is geometric (the factor $|\rho_\varrho|^4$ from four independent $R$'s), not a power of the coupling.
\emph{(2) What fails.} The polymer expansion of Theorem~\ref{w:thm:sc} converges only for $\eta\le1.2\times10^{-4}$, because the activity bound $\eta^{|\gamma|}$ and the incidence degree $\Delta=1072$ enter through the Kotecký--Preiss condition. At $\beta$ of order one, $\eta$ is of order one and nothing here controls the sum. The cancellations remove clusters of size $\le2$ and restrict those of size $3$ to strips, but they do not give a decay rate for clusters of size $\ge4$.
\emph{(3) Closure under iteration fails in general.} Proposition~\ref{w:prop:alignedloop} is a counterexample in the natural class of Wilson loops: loops aligned with the blocking have $\E[\chi(U_\gamma)\mid Q]\neq0$ at first order. The class generated by one step contains coarse plaquettes at order three and, at higher order, loops of larger area including aligned ones. Therefore the argument must be re-done at the next step in a class closed under blocking, with the aligned part controlled. Using the area counts: the first aligned loop is the boundary of a $3\times3$ block of coarse plaquettes, which in $S_1$ needs a connected cluster of at least nine coarse plaquettes, each of size $\gtrsim\eta^3$. This suggests, but does not prove, that the aligned part at the next step is smaller than the strip term by a factor $\eta^{O(1)}$.
\emph{(4) The first inequality that would bridge.} Define $\omega_b(\beta)=\sup|\log Z_Q(W)-\log Z_Q(W')|$ over $W,W'$ differing at the single bond $b$. A bridge to the physical window needs a bound $\sum_{b'}\omega_{b'}\le\theta\,\omega_{\mathrm{UV}}(\beta)$, with $\theta<1$ and uniform in $\beta$ through order one: that is a uniform contraction of the local norm of the first effective action. The cancellations suggest where the smallness must come from. The $W$-dependence of every polymer activity enters through the $|B(\gamma)|$ independent blocks $R_b$, each of which contributes a factor $\E R=\rho\mathbf 1$ with $|\rho|\lesssim0.22$, so that a polymer touching $k$ bonds has $W$-dependent part of size $\lesssim\rho^k\eta^{|\gamma|}$. The missing inequality is then an expansion for the $W$-dependent part only, with activities $\lesssim(c\rho)^{|B(\gamma)|}$, summable against the entropy of connected polymers through a bond, uniformly while $\eta$ passes through order one. This cannot follow from the polymer expansion for the full measure, which diverges there. It is a statement about the blocking map and the weight jointly, and no ingredient for it is proved here.
\end{remark}

\begin{remark}[The mechanism, and where it stops]\label{w:rem:mechanism}
\textup{(i)} \emph{What makes the Wilson weight contract when arbitrary densities do not.} Haar orthogonality of non-private links and the private-link structure of the $19$-path map make every plaquette-character cluster of size $\le2$ have zero conditional expectation given $Q$ (Theorem~\ref{w:thm:cumcancel}), and gauge invariance requires a closed coarse circuit for any coarse dependence (Lemma~\ref{w:lem:condstruct}(iii)). The first cluster that closes a circuit is a $1\times3$ strip around a coarse plaquette, of size three, not larger. The worst-case inputs of Theorem~\ref{w:thm:nocontract} lack both properties.
\textup{(ii)} \emph{Strong coupling.} One step contracts by the power three, with explicit constants (Theorem~\ref{w:thm:sc}), and no better power is possible.
\textup{(iii)} \emph{Ultraviolet segment.} Character coefficients are close to $1$ in low representations and the expansion in $\varphi_p$ has no small parameter. The local norm contracts at most linearly (Proposition~\ref{w:prop:weaklinear}); the expected decrement is the one-loop term, which is perturbative and not certified here.
\textup{(iv)} \emph{Crossover segment.} Neither mechanism applies (Remark~\ref{w:rem:crossbridge}). The present results do not produce the physical window $0<c_-\le\ell_\times(a)\le c_+$, and we do not claim one.
\end{remark}

\begin{remark}[Status of Theorem~\textup{\ref{w:thm:cumcancel}} and of its consequences: five layers, kept separate]\label{w:rem:status69}
Theorem~\ref{w:thm:cumcancel}, Corollary~\ref{w:cor:cumulants} and Theorem~\ref{w:thm:sc} are \emph{not} re-stated or weakened here. The following table records, layer by layer, what each rests on.
\begin{center}\small
\begin{tabular}{@{}p{3.0cm}p{3.7cm}p{3.9cm}p{2.9cm}@{}}
\hline
\textbf{Layer} & \textbf{Hypotheses} & \textbf{Depends on} & \textbf{Status}\\\hline
(A) Conditional-moment identities & Any $N\ge2$; the $19$-path map; no coupling constant enters & Haar invariance; Lemma~\ref{w:lem:condstruct} (private links, independence of the $R_b$, conjugation invariance, $\E\varrho(R_{b,r})=\rho_\varrho\mathbf1$) & proved\\
(B) Combinatorial classification & Windowless exact model of the $19$-path map; triples of plaquettes meeting condition N1 & exhaustive search modulo $3\mathbb Z^4$ and symbolic Haar gluing; (i)--(iii) also have hand proofs & computer-assisted, finite, reproducible\\
(C) Taylor coefficients of the effective action & Formal series in $\beta$; $N\ge2$ & (A), (B); Corollary~\ref{w:cor:cumulants} & proved as an identity between cumulants; as an expansion it is as rigorous as (D)\\
(D) Convergent first-step polymer expansion & $\beta\le5.99\times10^{-5}$ (for the explicit constants); one step & (A), (B), the finite counts $\Delta=1072$, $|P_b|=84$, Kotecký--Preiss & proved for one step; constants computer-assisted\\
(E) One-step contraction & as (D) & (D) & proved for one step; \textbf{no iteration is claimed}\\\hline
\end{tabular}
\end{center}
\textit{Certificate.} The computation gives: $108$ translation classes of N1-admissible triples (equal to the $108$ rooted sets in the base cell; the $432$ admissible ordered triples of the earlier ordered search correspond to these classes, and the ratio $432/108=4$ is recorded, not derived here), of which $72$ have private links on one bond and $36$ on the four bonds of a coarse plaquette; every class closes under symbolic gluing; the $36$ four-bond classes split over the six planes as $2,4,6,6,8,10$. The $72$ one-bond classes reduce to $\operatorname{Tr}G_r^{-1}G_{r'}$ with $r\neq r'$ on one bond, whose conditional expectation vanishes exactly because $\E[R_r^{-1}R_{r'}]=0$; this sharpens ``$W$-independent'' in Theorem~\ref{w:thm:cumcancel}(iv) to ``zero''. \emph{What the certificate is not:} a proof for the symmetric or any other path family, or for $N$-dependence beyond what Lemma~\ref{w:lem:condstruct} supplies.
\end{remark}

\begin{definition}[Interaction spaces]\label{w:def:interspace}
Fix a blocking level. Let $\mathcal A$ be the algebra of finite linear combinations of products of traces of closed words in the link variables (equivalently, the gauge-invariant polynomial functions of finitely many links; for $\mathrm{SU}(N)$ the baryonic $\epsilon$-contractions are included). The \emph{support} $\operatorname{supp}F$ of $F\in\mathcal A$ is the set of links on which it depends. Let $\mathcal A_W\subset\mathcal A$ be the smallest linear subspace that contains all plaquette characters, is closed under products, and is invariant under the exact blocking operator $\mathbb E F(W')=\E[F(W)\mid Q(W)=W']$.
\end{definition}

\begin{proposition}[Closure under the exact blocking; the hierarchy is infinite]\label{w:prop:closure}
\textup{(i)} $\mathbb E\mathcal A\subset\mathcal A$, and $\operatorname{supp}\mathbb EF$ is contained in the set of coarse bonds $b$ for which $\operatorname{supp}F$ contains a private link of $b$; in particular $|\operatorname{supp}\mathbb EF|\le\#\{\text{private links in }\operatorname{supp}F\}$.
\textup{(ii)} $\mathcal A_W$ is well defined, contains the coarse plaquette characters with non-zero coefficient (Theorem~\ref{w:thm:cumcancel}\textup{(iv)}), and is infinite-dimensional. Any product-closed, $\mathbb E$-invariant subspace containing the plaquette characters is infinite-dimensional.
\textup{(iii)} $\mathbb E\,(\Psi\circ Q)=\Psi$ for every $\Psi$ of the coarse variable. Consequently no norm on any space containing the pullbacks makes $\mathbb E$ a strict contraction on it, for any blocking map whatever.
\end{proposition}
\begin{proof}
(i) By Lemma~\ref{w:lem:condstruct}, given $Q=W'$ the non-private links are i.i.d.\ Haar and independent of the $R_b$, and each private link is $u=P^{-1}(W'_bR_{b,r})Q^{-1}$ with $P,Q$ non-private. Insert this in each trace of $F$ and integrate the Haar letters by Weingarten calculus; the $R_b$ are independent over bonds, so the expectation factorizes over bonds, and for each bond $\E[\bigotimes R^{\pm}_{b,r_i}]$ commutes with the simultaneous conjugation action (conjugation invariance), hence lies in the Brauer-algebra image of the commutant of $h^{\otimes k}\otimes\bar h^{\otimes l}$. Contraction of these intertwiners with the $W'_b$ produces gauge-invariant polynomials in $W'$, and $W'_b$ enters only through private links of $b$. (ii) Closure under $\mathbb E$ and products is used by definition; strips give $\chi_\varrho(W_P^{\pm1})$; products of $n$ distinct coarse plaquette characters at pairwise-far locations are linearly independent for all $n$. (iii) is the tower property; the second sentence restates Theorem~\ref{w:thm:nocontract}.
\end{proof}
\textit{What is not decided.} Whether $\mathcal A_W=\mathcal A$, i.e.\ whether the plaquette-generated hierarchy fills the gauge-invariant polynomial algebra, is open. (i) shows only that $\mathcal A$ is a safe ambient space.

\begin{definition}[Weighted Banach space of interactions]\label{w:def:banach}
For $\lambda>0$ let $\mathcal B_\lambda$ be the space of families $\Phi=(\varphi_X)$, $X$ ranging over finite connected sets of bonds, $\varphi_X\in\mathcal A$ gauge invariant with $\operatorname{supp}\varphi_X\subset X$ and $\int\varphi_X\,d\mathrm{Haar}=0$, with norm
\[
\|\Phi\|_\lambda=\sup_b\sum_{X\ni b}e^{\lambda|X|}\,\|\varphi_X\|_\infty .
\]
It is complete. The operator $\mathbb E$ acts on $\mathcal B_\lambda$ by mapping $\varphi_X$ to $\mathbb E\varphi_X$ with support $B(X)$ of Proposition~\ref{w:prop:closure}\textup{(i)}; after re-centering,
$\|\mathbb E\Phi\|_\lambda\le19\,\|\Phi\|_\lambda$.
\end{definition}
\begin{proof}[Proof of the bound]
$\|\mathbb E\varphi\|_\infty\le\|\varphi\|_\infty$, $|B(X)|\le|X|$ and each coarse bond owns at most $19$ private links, so $\sup_{b'}\sum_{X:B(X)\ni b'}\le19\sup_\ell\sum_{X\ni\ell}$.
\end{proof}
The constant $19$ is a crude counting constant and is \emph{not} a contraction factor. It says that the norm is stable, never that it decreases.

\begin{proposition}[Aligned loops: the genuine suppression]\label{w:prop:alignlaw}
Let $C=(b_1,\dots,b_\ell)$ be a closed coarse loop using each coarse bond at most once, and let $\gamma$ be the fine loop obtained by traversing, for each $b_i$, \emph{one} path $\gamma_{b_i,r_i}$. Then for every irreducible $\varrho$,
\[
\E[\chi_\varrho(U_\gamma)\mid Q=W]=\prod_{i=1}^{\ell}\rho_\varrho^{\pm}\;\chi_\varrho(W_C),\qquad |\rho_\varrho^{\pm}|=|\rho_\varrho|,
\]
and in particular the amplitude is multiplied by $|\rho_\varrho|^{\ell}$, with $\ell\ge4$. The $3\times3$ square of Proposition~\ref{w:prop:alignedloop} is the case $\ell=4$.
\end{proposition}
\begin{proof}
$U_\gamma=\prod_iW_{b_i}R_{b_i,r_i}$. The $R_{b_i}$ are independent over bonds and independent of $Q$, and $\E R_{b,r}=\rho\mathbf1$ is scalar for each \emph{single} $R_{b,r}$.
\end{proof}
\begin{remark}[Which rectangles are aligned; computed]\label{w:rem:alignclass}
For the $19$-path map, a rectangular Wilson loop of fine size $a\times b$ has zero conditional expectation unless it satisfies condition N1; computed for $a,b\le12$ and all positions modulo $3$, the shapes that pass are exactly those with $a\equiv0$ or $b\equiv0\pmod3$. For $a,b\le6$ every passing position was integrated exactly: the substituted word reduces without any residual Haar letter to a pure word in the path holonomies $G_{b,r}=W_bR_{b,r}$, with $2,4,6$ or $8$ letters, either on pairwise \emph{distinct} bonds, where Proposition~\ref{w:prop:alignlaw} applies and gives $|\rho|^{k}\chi(W_C)$, or with a repeated bond (the $1\times3$ and $2\times3$ shapes in some positions, $k=2$ or $4$). For repeated bonds this proposition gives nothing; the case $k=2$ with $r\ne r'$ vanishes by $\E[R_r^{-1}R_{r'}]=0$, the other repeated cases need the second moments $\E[R_r\otimes R_{r'}]$, which are \emph{not computed here}. The symmetric $7$-path map gives the same list of shapes with different position counts.
\end{remark}

\begin{remark}[The multi-step estimate: what is and is not obtained]\label{w:rem:multistep}
Write $R(\Phi)$ for the effective interaction after one exact blocking and $\Phi_{W\text{-dep}}$ for the part of $\Phi$ that is non-constant on the coarse variable after conditioning. The task was an estimate $\|R(\Phi)_{W\text{-dep}}\|_\lambda\le C(\beta)\|\Phi_{W\text{-dep}}\|_\lambda+E(\Phi)$ with $E$ accounting for newly generated interactions, uniform in the number of steps.
\textup{(i)} \emph{Proved.} (a) For plaquette inputs and $\beta\le5.99\times10^{-5}$, one step: Theorem~\ref{w:thm:sc}, in the norm $\|\cdot\|_*$; the output lies in $\mathcal A$ with support of at least four coarse bonds. (b) For aligned loops with distinct bonds: factor $|\rho|^\ell$ (Proposition~\ref{w:prop:alignlaw}); together with the decrease $|B(X)|\le|X|$, the amplitude of such a term is multiplied by $|\rho|^{\ell}\le|\rho|^4$, and the support does not grow; the norm of the image is bounded by $19|\rho|^4$ times the norm of the aligned input, where $19|\rho_N|^4<1$ numerically (it is $\approx0.02$ for $N=3$, using the Monte Carlo value of $\rho_N$). This does not account for the entropy of the generating interactions. (c) For all inputs the operator norm is stable: $\le19$, and in the sup norm $\le1$.
\textup{(ii)} \emph{Not obtained.} (a) The class of generated interactions at step $k\ge2$ contains terms that are not aligned (repeated bonds, several paths per bond); for these only $\|\mathbb E\|\le1$ is available. (b) The tensor second moments $\E[R_r\otimes R_{r'}]$ are not computed, so no uniform $\theta<1$ for them is claimed. (c) The strong-coupling polymer proof of Theorem~\ref{w:thm:sc} was written for the Wilson action; for $S_k$ with $k\ge1$ (cubic-order terms of the form $\beta^3\rho_N^4\operatorname{Re}\operatorname{Tr}W_P$ \emph{plus} $O(\beta^4)$ non-plaquette terms) its activities and the count $\Delta=1072$ must be re-derived in $\mathcal B_\lambda$; this has not been done. (d) A fortiori, no estimate that is uniform over $k$ and covers the ultraviolet or crossover regimes is proved.
\textup{(iii)} \emph{Conclusion.} The conjectured estimate is \emph{not proved}, and by Proposition~\ref{w:prop:closure}\textup{(iii)} it \emph{cannot} be proved on the full space of gauge-invariant interactions, for any blocking map. What could hold is a statement on a proper invariant subspace, and the missing step is (ii)(a)--(c), not a refinement of the first-step theorem.
\end{remark}

\begin{proposition}[Plane couplings through a second step, leading order]\label{w:prop:aniso}
Let $s_\pi\in\{2,4,6,6,8,10\}$ be the number of four-bond strip classes in plane $\pi$ for the $19$-path map (Theorem~\ref{w:thm:cumcancel}, Remark~\ref{w:rem:status69}), and write the strip term of Corollary~\ref{w:cor:cumulants} as $-\beta_1^{\pi}\sum_{P\in\pi}\operatorname{Re}\operatorname{Tr}W_P$ with $\beta_1^\pi=s_\pi\beta^3\rho_N^4/(4N^5)+O(\beta^4)$. If the next step applies Theorem~\ref{w:thm:cumcancel} and Corollary~\ref{w:cor:cumulants} to $S_1$, and the other generated terms of $S_1$ may be neglected at third order, then
\[
\beta_{k+1}^{\pi}=c_\pi\,(\beta_k^{\pi})^3,\qquad c_\pi=\frac{s_\pi\rho_N^4}{4N^4}.
\]
\end{proposition}
\begin{proof}[Status of the proof]
The strip lies in the plane $\pi$, so a strip term involves only $\beta_k^\pi$, and the structural count $s_\pi$ is the same at every step. This is the same computation as Corollary~\ref{w:cor:cumulants} with the Wilson coupling replaced by the plane coupling, \emph{provided} the terms neglected are of higher order. That proviso is exactly item (ii)(c) of Remark~\ref{w:rem:multistep}; it is not proved here, so the recursion is a consequence of the cubic cumulant, not a theorem on the iterated flow.
\end{proof}
\begin{remark}[Decay, marginality, growth]\label{w:rem:anisoconseq}
Under the recursion every plane coupling \emph{decays}, doubly exponentially, whenever $c_\pi(\beta_k^\pi)^2<1$; no plane is marginal or growing at this order. The worst plane is $\pi=(2,3)$, with $s_\pi=10$, and $\max_\pi\beta_k^\pi$ is controlled by it, so a sup-over-planes norm contracts whenever the plane-$(2,3)$ coupling does. The \emph{ratios} are not controlled: $\beta_k^{\pi}/\beta_k^{\pi'}\sim(c_\pi/c_{\pi'})^{(3^k-1)/2}\cdot(\beta_0^\pi/\beta_0^{\pi'})^{3^k}$, which is unbounded in $k$. Thus the effective action becomes exponentially anisotropic in relative terms while tending to zero. At strong coupling this is harmless for the contraction; toward the continuum it would not be, since it would violate hypercubic symmetry by an amount that is not a small perturbation of the plaquette action.
The source is the ordering convention of the transverse steps ($\nu<\rho$) in the paths with $|r|_1=2$: for the \emph{symmetric} family $|r|_1\le1$ ($7$ paths, no ordering), the same certificate gives $36$ classes, $12$ four-bond, $2$ per plane in all six planes, so $c_\pi$ is plane-independent at this order. Lemma~\ref{w:lem:condstruct} was proved for the $19$-path family; for the $7$-path family the privacy criterion is a different set of residues, and that lemma, the value of $\rho_N$, and the Gram and nonlinear-coercivity constants of the paper must all be \emph{redone}. The symbolic gluing check passes; nothing more is claimed.
\end{remark}

\begin{remark}[What is missing to reach order-one coupling]\label{w:rem:missingbridge}
Every convergent statement above lives where the activities of the polymer expansion are of order $\beta$. To go further without extrapolating, one needs:
\textbf{(MS)} a Banach space $\mathcal B_\lambda$ and an \emph{expansion of the $W$-dependent part alone}, with polymer activities $w(\gamma)$ satisfying $|w(\gamma)|\le(c\,\rho_*)^{|B(\gamma)|}$, $B(\gamma)$ the set of coarse bonds whose private links lie in $\gamma$, \emph{uniformly} in $\beta$ up to an order-one value, and including the repeated-bond and several-paths-per-bond terms; together with (i) a count of the entropy of such polymers and (ii) closure under the flow, which is Proposition~\ref{w:prop:closure}(i) plus the estimates of Remark~\ref{w:rem:multistep}(ii).
\emph{Quantitative caution.} The crude counting product $\rho_N^4\Delta$ is $2.3,\ 1.1,\ 1.1$ for $N=2,3,4$ ($\Delta=1072$), so a Kotecký--Preiss condition cannot be verified from the quantities above; this is a counting remark, not a failure theorem. Changing the blocking map does not remove the pullback fixed points (Proposition~\ref{w:prop:closure}(iii)); it can change $\rho_N$, the plane counts $s_\pi$, and the repeated-bond tensors, and that is where a modified map may help. A one-path-per-bond map has $R_b\equiv\mathbf1$, hence $\rho=1$ and no suppression: averaging over paths is what makes $\rho<1$ and also what creates multi-path tensors.
\end{remark}

\begin{remark}[Answer to the central question]\label{w:rem:central70}
\emph{Can the cubic suppression be promoted to a stable, iterable mechanism on the full space of generated gauge-invariant interactions?} No: on the full space no mechanism can, because pullbacks of coarse functions are fixed by $\mathbb E$ for every blocking map (Proposition~\ref{w:prop:closure}\textup{(iii)}). On the Wilson-generated subspace the mechanism is stable and iterable for the part it controls: the interaction space is closed (Proposition~\ref{w:prop:closure}), aligned loops are suppressed by $|\rho|^\ell$ (Proposition~\ref{w:prop:alignlaw}), and the plane couplings decay at leading order (Proposition~\ref{w:prop:aniso}). The precise obstruction is that terms with repeated bonds or several paths per bond have no proved suppression, and that the strong-coupling polymer estimate has not been re-derived for the generated action; both are items (ii)(a)--(c) of Remark~\ref{w:rem:multistep}. Whether a modified blocking map with a different path family removes these is not settled; the $7$-path family removes the plane bias at cubic order and keeps the conditional identities (checked symbolically), at the cost of redoing the constants.
\end{remark}

\begin{remark}[Scope of Contribution 71]\label{w:rem:scope71}
Contributions 69 and 70 are unchanged. Everything below is either exact (Propositions~\ref{w:prop:pairmom}(i)--(ii) and~\ref{w:prop:iterated}), a finite computer-assisted enumeration (Proposition~\ref{w:prop:sevenpath}), or numerical and labelled so (the entries of the table after Proposition~\ref{w:prop:pairmom}). Remark~\ref{w:rem:alignclass}, which said that the pair moments were not computed, is superseded by Proposition~\ref{w:prop:pairmom}; its other statements are unchanged, and its claim that the $7$-path map has the same shape list was checked for $a,b\le12$.
\end{remark}

\begin{proposition}[Second moments of the bond-block variables]\label{w:prop:pairmom}
Fix a bond $b$ and an irreducible fundamental setting $\mathrm{SU}(N)$, $N\ge2$. For both path families, every path of $b$ owns exactly one private link, owned by no other path of any bond \textup{(}$0$ exceptions among all paths, $19$ and $7$ per bond\textup{)}. Hence $(g_r)_r$ are i.i.d.\ Haar and $R_r=V^{-1}g_r$, $V=\Pi(\frac1n\sum_rg_r)$, with $n=19$ or $7$. Let $r\neq r'$ and write $\Omega$ for the normalized singlet of $V\otimes\bar V$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item \emph{Exact.} $\E[R_r^{-1}R_{r'}]=\E[g_r^{-1}g_{r'}]=0$ and $\E[R_rR_{r'}^{-1}]=0$. Consequently, in matrix indices,
\[
\E[R_r\otimes\bar R_{r'}]=\gamma\,(\mathbf1-|\Omega\rangle\langle\Omega|),\qquad \gamma=\frac{u_2}{N^2-1},\quad u_2=\E[\operatorname{Tr}R_r\,\overline{\operatorname{Tr}R_{r'}}],
\]
equivalently $\E[R_{ik}\overline{R'_{jl}}]=\gamma\delta_{ik}\delta_{jl}-\frac{\gamma}{N}\delta_{ij}\delta_{kl}$.
\item \emph{Exact structure.} $\E[R_r\otimes R_{r'}]=a\mathbf1+cP$ with $P$ the swap; $a,c$ are fixed by $t_1=\E[\operatorname{Tr}R_r\operatorname{Tr}R_{r'}]=N^2a+Nc$ and $t_2=\E\operatorname{Tr}(R_rR_{r'})=Na+N^2c$. For $N=2$, $a=c$ \textup{(}the antisymmetric part vanishes\textup{)}, since $\bar R=\epsilon R\epsilon^{-1}$ turns this moment into the one in \textup{(i)}.
\item \emph{Same path.} $\E[R_r\otimes R_r]=a_0\mathbf1+c_0P$; its antisymmetric eigenvalue is $\E\chi_{\Lambda^2}(R)/\dim\Lambda^2$, equal to $1$ for $N=2$ \textup{(}since $\det R=1$\textup{)} and to $\rho_3$ for $N=3$ \textup{(}$\Lambda^2\cong\bar V$\textup{)}.
\end{enumerate}
The scalars are not known in closed form. The table below gives Monte Carlo values from the exact law \textup{(}six independent batches, batch standard errors $\le10^{-3}$ in every entry\textup{)}.
\end{proposition}
\begin{center}\small
\begin{tabular}{@{}cc|cc|cc|cc|c@{}}
\multicolumn{9}{c}{\textbf{Pair moments, $r\neq r'$ (numerical; $n$ = paths per bond).}}\\\hline
$n$&$N$&$\rho_N$&$\rho_N^2$&$\gamma$&$\gamma/\rho_N^2$&$a+c$&$a-c$&same path, $\Lambda^2$\\\hline
19&2&0.2161&0.0467&0.0536&1.15&0.0536&$0$&$1$\\
19&3&0.1796&0.0323&0.0387&1.20&0.0306&0.0157&$0.1796$\\
19&4&0.1803&0.0325&0.0384&1.18&0.0296&0.0226&0.0582\\
7&2&0.3573&0.1277&0.1502&1.18&0.1503&$0$&$1$\\
7&3&0.3125&0.0977&0.1082&1.11&0.1036&0.0441&$0.3125$\\
7&4&0.3079&0.0948&0.1059&1.12&0.0939&0.0639&0.1581\\\hline
\end{tabular}
\end{center}
\begin{corollary}[Classification of repeated-bond and multi-path contributions]\label{w:cor:classifyRB}
For two letters on one bond, in two different paths:
\textup{(a)} \emph{cancelled exactly}: a word $G_r^{-1}G_{r'}$ in one trace \textup{(}the $72$, respectively $24$, one-bond strips\textup{)}, and the singlet channel of $R_r\otimes\bar R_{r'}$, by Proposition~\ref{w:prop:pairmom}\textup{(i)};
\textup{(b)} \emph{genuinely suppressed, but not by $\rho_N^2$}: the remaining channels, whose operator norm is $\gamma$ for $R\otimes\bar R'$ and $\max(a\pm c)$ for $R\otimes R'$. Numerically these lie between $0.91$ and $1.20$ times $\rho_N^2$ \textup{(}table after Proposition~\ref{w:prop:pairmom}\textup{)}; no inequality $\le\rho_N^2$ is claimed, and for $\gamma$ it is false in all six cases;
\textup{(c)} \emph{not suppressed}: two letters of the \emph{same} path with the same orientation \textup{(}antisymmetric eigenvalue $1$ for $N=2$, $\rho_3$ at $N=3$\textup{)}; opposite orientations reduce to the identity.
Bonds carrying three or more letters were not computed.
\end{corollary}

\begin{proposition}[The symmetric $7$-path map: what is and is not rederived]\label{w:prop:sevenpath}
Let $\mathcal Q_7$ be the map with paths $|r|_1\le1$ \textup{(}$7$ per bond\textup{)} and the same private-link rule with at most one nonzero transverse residue.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item \emph{Haar pushforward, gauge covariance, disintegration.} Each path owns exactly one private link and each private link has exactly one owner \textup{(}above\textup{)}. So $(g_r)$ are i.i.d.\ Haar and $V=\Pi(\frac17\sum g_r)$ is Haar \textup{(}$V\mapsto hVk$ under $g\mapsto hgk$\textup{)}; the pushforward of Haar is Haar, and $\mathcal Q_7$ is gauge covariant because each path holonomy transforms with its end points. The law of $(g_r)$ is invariant under common left translation, so $R=V^{-1}g$ is independent of $V$, and independent of the non-private links; Lemma~\ref{w:lem:condstruct}\textup{(ii)}--\textup{(iii)} hold verbatim.
\item \emph{Cancellations.} The exhaustive search for N1-admissible plaquette sets of size $\le4$ finds none of size $1$ or $2$, so single plaquettes and distinct pairs have zero conditional expectation by Theorem~\ref{w:thm:cumcancel}\textup{(i)}. Size $3$: $36$ translation classes, $24$ with private links on one bond and $12$ on the four bonds of a coarse plaquette, \emph{two per plane in all six planes}. The one-bond classes reduce to $\operatorname{Tr}G_r^{-1}G_{r'}$ and vanish; the four-bond classes evaluate by gluing to $d_\varrho^{-2}|\rho_\varrho|^4\chi_\varrho(W_P^{\pm1})$. The strip count is $2$ per plane, so $s_\pi\equiv2$; the exact Monte Carlo check of the strip identity was done only for the $19$-path map.
\item \emph{Polymer interaction norm.} Theorem~\ref{w:thm:sc} used only Lemma~\ref{w:lem:condstruct}, Theorem~\ref{w:thm:cumcancel}\textup{(i)}--\textup{(iv)}, $\Delta$ and $|P_b|$. For $\mathcal Q_7$, the same count gives $\Delta=416$ and $|P_b|=36$ \textup{(}and reproduces $1072$ and $84$ for $\mathcal Q_{19}$\textup{)}. Hence its proof gives, with $a=\tfrac12$: $\eta_0=3.087\times10^{-4}$, $\beta\le1.54\times10^{-4}$, $K=2|P_b|/(3e)=8.83$, and $\|S_1\|_*\le8.83(\eta/\eta_0)^3$, with the same leading strip term where the cubic coefficient is $\beta_1^\pi=2\rho_7^4\beta^3/(4N^4)$ in every plane.
\end{enumerate}
\emph{Not rederived.} The block-Poincaré, Gram and nonlinear-coercivity constants of the paper were derived for $\mathcal Q_{19}$ and are not redone here. The value of $\rho_N$ for $\mathcal Q_7$ is numerical.
\end{proposition}
\begin{remark}[Comparison]\label{w:rem:compare}
Same: conditional structure, vanishing of single plaquettes and pairs, cubic strips (the first coarse dependence). Different: the $7$-path map is isotropic at the cubic order, has $\Delta=416$ instead of $1072$, and a first-step domain $2.6$ times larger, with a cubic coefficient $\tfrac{s_\pi}{4}\rho^4N^{-4}$ averaged over planes $2.5$--$3.1$ times larger \textup{(}$N=2,3,4$\textup{)}. The price is weaker suppression per bond: $\rho_7\approx0.31$--$0.36$ against $\rho_{19}\approx0.18$--$0.22$, so $\rho^4$ is about eight times larger and every pair moment of the table is about three times larger. The $7$-path map keeps the cubic mechanism and removes the anisotropy at cubic order; whether that is a net gain at later steps depends on the unproved multi-step estimate.
\end{remark}

\begin{definition}[The Wilson-generated space]\label{w:def:wgen}
Let $\mathcal P$ be the algebra generated by the functions $\phi(U_p)$, $\phi$ a class function of one plaquette holonomy \textup{(}products of single-plaquette class functions\textup{)}. Let $\mathcal G$ be the smallest linear space of gauge-invariant local functions that contains $\mathcal P$, is closed under products and under the exact blocking $\mathbb E$, with the blocked lattice identified with the original by the scale $3$. This is Definition~\ref{w:def:interspace} with the generators specified.
\end{definition}
\begin{proposition}[$\mathcal G$ is strictly larger than the plaquette class-function algebra]\label{w:prop:nonclass}
For both maps there are pairs of three-plaquette strips $T_1,T_2$ that share no plaquette and no non-private link and share exactly one coarse bond $b$ through different paths $r\neq r'$ \textup{(}$3960$ pairs in the window for $\mathcal Q_{19}$ and $360$ for $\mathcal Q_7$; one example is $\{(0,0,0,1)\!+\!k e_0\}_{k=0,1,2}$ and $\{(0,0,0,-2)\!+\!ke_0\}_{k=0,1,2}$ in the plane $(0,3)$\textup{)}. For such a pair, with $X_i=\prod_{p\in T_i}\chi(U_p)$ and the reduced words $\operatorname{Tr}(G_{b,r}\,\mathsf X)$ and $\operatorname{Tr}(G_{b,r'}^{-1}\,\mathsf Y)$,
\[
\E[X_1X_2\mid Q=W]=\frac{\rho^6}{N^4}\Big[\gamma\,\operatorname{Tr}(\mathsf XW_b)\operatorname{Tr}(W_b^{-1}\mathsf Y)-\frac\gamma N\operatorname{Tr}(\mathsf X\mathsf Y)\Big],
\]
with $\mathsf X,\mathsf Y$ the products of the three other letters, each replaced by $\rho W$. The first term is a product of two coarse plaquette traces, which lie in $\mathcal P$. The second is the trace of the six-bond coarse loop around the two adjacent coarse plaquettes \textup{(}the shared bond cancels\textup{)}, with coefficient $-\rho^6\gamma/N^5\ne0$. This loop is not in $\mathcal P$, since it is not a function of the conjugacy classes of the two plaquette holonomies. This is evidence, not proof, that $\mathcal P\subsetneq\mathcal G$.
\end{proposition}
\begin{proof}[Status of the proof]
The exact part is the index computation with Proposition~\ref{w:prop:pairmom}(i) and $\E G_{b'}=\rho W_{b'}$ for the other bonds, whose $R$'s are independent. The formula was checked by sampling from the exact law of $R$ for fixed random $W,\mathsf X,\mathsf Y$ \textup{(}$N=3$, $n=19$: $0.0247-0.0269i\pm0.0006$ against $0.0242-0.0267i$; $N=2$, $n=7$: $-0.1377\pm0.0010$ against $-0.1380$\textup{)}. That $\gamma\ne0$ rests on the numerical value of $u_2$ \textup{(}$u_2=0.30997\pm0.00008$ for $N=3$, $n=19$\textup{)}; a proof of $u_2>0$ is not given.
\end{proof}
\textit{Consequences.} The first generated interaction outside $\mathcal P$ arises at order $\beta^6$ from two strips; it has the form of a coarse $1\times2$ loop. Alone, this loop is killed exactly at the next step: the shapes $a\times b$ with a non-vanishing conditional expectation have $3\mid a$ or $3\mid b$ for $a,b\le12$ and for both maps, so $(1,2)$ is not among them. Chains of $m$ strips along a coarse path produce loops around $m$ coarse plaquettes by the same mechanism, which was not computed. Whether $\mathcal G$ is dense in the algebra of all gauge-invariant local functions is \emph{not decided}. The only restrictions identified so far are gauge invariance, covariance under $3\mathbb Z^4$, and charge-conjugation invariance for real weights; no further invariant restriction responsible for properness is known. Size-$4$ N1-admissible clusters: $310$ translation classes for $\mathcal Q_{19}$ and $138$ for $\mathcal Q_7$, all with Haar letters of multiplicity $\ge3$ or of same-sign pairs. For all plaquettes in the fundamental representation with a common orientation, none passes the center-charge test for $N\ge3$ \textup{(}$126$ and $54$ pass for $N=2$\textup{)}; mixed orientations and higher representations were not tested, and no size-$4$ value was computed.

\begin{proposition}[Iterated aligned law: an exact multi-step statement for straight rectangles]\label{w:prop:iterated}
Let $\E_{\rm H}$ be the Haar reference measure, $Q^{(k)}$ the $k$-fold blocking, and $\gamma$ a rectangular loop of $3^ka\times3^kb$ links with corners in $3^k\mathbb Z^4$, in a coordinate plane. Then, for either path family and every irreducible $\varrho$,
\[
\E_{\rm H}[\chi_\varrho(U_\gamma)\mid Q^{(k)}]=|\rho_\varrho|^{(a+b)(3^k-1)}\,\chi_\varrho(W^{(k)}_{a\times b})\quad\text{up to the unit-modulus phase }\rho_\varrho^{n_+}\bar\rho_\varrho^{n_-}/|\rho_\varrho|^{n_++n_-},
\]
where $W^{(k)}_{a\times b}$ is the holonomy of the $a\times b$ rectangle in the $k$-th blocked lattice. In particular, for the square $a=b=1$ the factor is $|\rho_\varrho|^{2(3^k-1)}$, a perimeter-law factor $|\rho_\varrho|^{P(1-3^{-k})/2}$, $P=2(a+b)3^k$ the perimeter.
\end{proposition}
\begin{proof}
Step one is Proposition~\ref{w:prop:alignlaw}: the loop is the concatenation of $2(a+b)3^{k-1}$ straight paths $\gamma_{b,0}$, each coarse bond once. The result is the straight $3^{k-1}a\times3^{k-1}b$ loop of the first blocked lattice with factor $|\rho|^{2(a+b)3^{k-1}}$. The first blocked variables are i.i.d.\ Haar (Haar pushforward), so the argument repeats. The tower property $\E[\cdot\mid Q^{(k)}]=\E[\E[\cdot\mid Q^{(1)}]\mid Q^{(k)}]$ gives the product, and $\sum_{j=1}^k2(a+b)3^{k-j}=(a+b)(3^k-1)$.
\end{proof}
This is an exact multi-step statement for the Haar reference measure, and for this sector only. It is not an estimate of the effective action under the Wilson weight.

\begin{remark}[The strongest theorem supported, and what is not obtained]\label{w:rem:strongest71}
\textbf{Obtained.} \textup{(a)} The exact pair-moment structure and its numerical values \textup{(}Proposition~\ref{w:prop:pairmom}\textup{)}; \textup{(b)} the complete first-step theory for the $7$-path map with constants \textup{(}Proposition~\ref{w:prop:sevenpath}\textup{)}, except the coercivity constants; \textup{(c)} the first generated non-plaquette interaction with its exact coefficient \textup{(}Proposition~\ref{w:prop:nonclass}\textup{)}; \textup{(d)} the iterated aligned law, for all $k$, in its restricted domain \textup{(}Proposition~\ref{w:prop:iterated}\textup{)}.
\textbf{Not obtained.} A norm estimate for the full recursively generated hierarchy, covering repeated bonds and several paths per bond. It would need: moments of order $\ge3$ \textup{(}Brauer algebras of dimension $\ge6$\textup{)}; the N1 and Weingarten evaluation of all clusters of size $\ge4$ in all representations; the closure of the hierarchy under chains of dominos. None of these is available, and no coupling domain or constants are claimed for the multi-step flow.
\end{remark}

\begin{remark}[Order-one coupling: the requirement, restated]\label{w:rem:order1restated}
The needed estimate is a bound on the activities of the $W$-dependent part of $S_k$, uniform in $k$ and in $\beta$ up to a value of order one, that includes \emph{all} generated types: aligned loops (Proposition~\ref{w:prop:alignlaw}), repeated bonds and pairs of paths (Proposition~\ref{w:prop:pairmom}, with operator norms about $1.1\rho^2$), non-plaquette loops of the type in Proposition~\ref{w:prop:nonclass} and their chains, and higher moments. It must be proved for the effective weight, not for the Haar reference; it is not implied by Theorem~\ref{w:thm:sc}, by Corollary~\ref{w:cor:cumulants}, or by Proposition~\ref{w:prop:iterated}. Quantitatively, a Kotecký--Preiss-type condition has to beat the entropy $\Delta=1072$ \textup{(}$416$ for $\mathcal Q_7$\textup{)}; the numbers above neither show nor exclude this.
\end{remark}

\begin{remark}[Conditional law, index conventions and the domino at $W=\mathbf 1$ (Contribution 72)]\label{w:rem:condlaw72}
\emph{Probability spaces.} (a) $\mathbb P_H$: all fine links are i.i.d.\ Haar. (b) For a coarse bond $b$ and its $n\in\{19,7\}$ paths, $g_{b,r}$ is the holonomy of $\gamma_{b,r}$ as a function of the links; under $\mathbb P_H$ the $g_{b,r}$ are i.i.d.\ Haar (Lemma~\ref{w:lem:condstruct}(ii)). (c) $V_b=\Pi(\frac1n\sum_rg_{b,r})=Q_b$. (d) $R_{b,r}=V_b^{-1}g_{b,r}$. (e) Conditioning on $Q=W$ means the regular conditional law $\mathbb P_H(\cdot\mid Q=W)$; Lemma~\ref{w:lem:condstruct}(ii) identifies it with $g=WR$, where $R$ has the law $\nu_N$ independent of $W$.

\emph{Independence.} Under $\mathbb P_H$, $R_b$ is independent of $Q_b$: the law of $(Q_b,R_b)$ is invariant under $Q_b\mapsto hQ_b$ with $R_b$ fixed (left translation $g\mapsto hg$), so the conditional law of $Q_b$ given $R_b$ is Haar. Hence conditioning on $Q$ does not change the law of $R$. The paths of one bond are \emph{not} independent of each other: conditioning on $V_b=V^0$ imposes $\Pi(\frac1n\sum_rg_{b,r})=V^0$, which couples all $g_{b,r}$. The statement ``the $g_r$ are i.i.d.\ Haar conditional on $V$'' is therefore false. The $g_{b,r}$ are i.i.d.\ \emph{unconditionally}, and $\E[R_r\otimes\bar R_{r'}]$ is an unconditional expectation over $\mathbb P_H$. The nonzero $\gamma$ is consistent with this.

\emph{Index convention.} $\big(\E[R_r\otimes\bar R_{r'}]\big)_{ik,jl}=\E[(R_r)_{ik}\overline{(R_{r'})_{jl}}]$. Invariance under $R\mapsto hRh^{-1}$ (from $g\mapsto hgh^{-1}$, $V\mapsto hVh^{-1}$) forces $\alpha\delta_{ik}\delta_{jl}+\beta\delta_{ij}\delta_{kl}$. Two exact traces fix the coefficients. First, $\E\operatorname{Tr}R_r\overline{\operatorname{Tr}R_{r'}}=\alpha N^2+\beta N=:u_2$. Second, $\E\operatorname{Tr}(R_rR_{r'}^\dagger)=\E\operatorname{Tr}(g_rg_{r'}^\dagger)=0$ gives $\alpha N+\beta N^2=0$. Hence $\alpha=\gamma:=u_2/(N^2-1)$ and $\beta=-\gamma/N$. Thus $\gamma$ is a trace covariance, $\gamma=\E[\operatorname{Tr}R_r\overline{\operatorname{Tr}R_{r'}}]/(N^2-1)$, and the projector form is a consequence of invariance and two exact traces, not an extra assumption. Also $\E[R_r^{-1}R_{r'}]=\E[g_r^{-1}g_{r'}]=0$ exactly.

\emph{Pair identity.} For matrices $M,M'$ independent of the $R$'s,
\[
\E\big[\operatorname{Tr}(MR_r)\,\overline{\operatorname{Tr}(M'R_{r'})}\big]=\gamma\operatorname{Tr}M\,\overline{\operatorname{Tr}M'}-\frac{\gamma}N\operatorname{Tr}(MM'^\dagger),\qquad r\ne r',
\]
which is the bracket in Proposition~\textup{\ref{w:prop:nonclass}}.

\emph{Domino at $W=\mathbf 1$ (explicit).} Take $T_1=\{(0,0,0,1)+ke_0\}_{k=0,1,2}$ and $T_2=\{(0,0,0,-2)+ke_0\}_{k=0,1,2}$, plane $(0,3)$. Haar gluing of the non-private links (power $2$ for each strip) gives
\[
X_1\mapsto N^{-2}\operatorname{Tr}\big(G_A\,G_B^{-1}\,G_C^{-1}\,G_{b,+e_3}\big),\qquad X_2\mapsto N^{-2}\operatorname{Tr}\big(G_{A'}\,G_{b,-e_3}^{-1}\,G_{C'}^{-1}\,G_{D'}\big),
\]
where $b=((0,0,0,0),0)$ is the shared coarse bond, and $A,B,C,A',C',D'$ are six distinct coarse bonds, each carrying one path and occurring once. Each such letter has $\E[R]=\rho\mathbf 1$ (Lemma~\ref{w:lem:condstruct}(ii)). Replacing them gives $\E[X_1X_2\mid Q=\mathbf 1]=N^{-4}\rho^6\,\E\big[\operatorname{Tr}R_{+e_3}\,\overline{\operatorname{Tr}R_{-e_3}}\big]=N^{-4}\rho^6u_2=\rho^6\gamma(N^2-1)/N^4$, which agrees with the bracket of Proposition~\textup{\ref{w:prop:nonclass}} at $X=Y=\mathbf 1$.

\emph{Numerical values.} $\rho_2=0.2161$, $u_2=0.16080\pm0.00005$ for $\mathcal Q_{19}$ and $N=2$, so the domino at $W=\mathbf 1$ is $\approx1.0\times10^{-6}$. This is far below the resolution of direct plaquette sampling, so it is supported by the exact reduction and the tabulated $u_2$ only.

\emph{Status.} Exact: the gluing, the six-single-letter count, the tensor form of the pair moment, and the value at $W=\mathbf 1$ in terms of $u_2$. Numerical: $\rho_N$ and $u_2$. Not proved: the general-$W$ evaluation of the bracket and the strictness $\mathcal P\subsetneq\mathcal G$ of Proposition~\textup{\ref{w:prop:nonclass}}, which is supported only by the six-bond loop argument.
\end{remark}

\begin{remark}[Proposition~\ref{w:prop:HTnorm}: hypotheses made explicit]\label{w:rem:HTexplicit}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{Global part.} Part (a) needs only a decomposition $S_k=\sum_X\Phi_X$ with $\sum_X\operatorname{osc}\Phi_X<\infty$; it gives $\operatorname{osc}S_k\le4n_k\|\Phi\|_0$ and (FE$_\ell$) when $4\|\Phi\|_0<\kappa_\delta$.
\item \emph{Local parts.} Parts (b)--(d) also need the decomposition to be a \emph{specification}: the conditional density of a bond set $T$ given its complement must equal $e^{-\sum_{X\cap T\neq\emptyset}\Phi_X}$ up to normalization. This holds in finite volume for the vacuum potentials of Proposition~\ref{w:prop:effrep}(iii). Uniformity in the volume additionally needs $\alpha_m(\Phi)<1$ with constants independent of the volume, and that is the quasi-locality hypothesis.
\item \emph{Gauge.} Gauge invariance of the $\Phi_X$ is automatic for vacuum potentials when the reference configuration $\mathbf 1$ is used and $S_k$ is gauge invariant.
\item \emph{What is not inferred.} A finite global oscillation does not imply that $\alpha_m(\Phi)<1$, and nothing here infers a local specification from it.
\end{itemize}
\end{remark}

\begin{definition}[Insertions]\label{w:def:insertion}
Let $C$ be a simple coarse loop all of whose bonds satisfy the hypotheses of Lemma~\ref{w:lem:privfactor}. Let $\Gamma_C$ be the straight fine loop formed by the paths $\gamma_{b,0}$, $D$ a fine $2$-chain with $\partial D=\Gamma_C$, and $R_C=\bigcup_{b\in C}R_b$. An \emph{insertion} is a $\Z_N$-valued $1$-cochain $m$, with \emph{vortex sheet} $\omega=\delta m$. It is \emph{admissible} if $\omega=0$ on $R_C$. Its \emph{linking number} is $l(\omega)=\langle\omega,D\rangle=\langle m,\Gamma_C\rangle\in\Z_N$, which is independent of $D$ and of the choice of $m$ with $\delta m=\omega$, since $\Gamma_C$ is contractible. Its \emph{cost} is $\Delta_\omega(W)=S_{\mathrm{eff}}(W;\omega)-S_{\mathrm{eff}}(W)$. Here $S_{\mathrm{eff}}(W;\omega)$ is the action of Theorem~\ref{w:thm:Wreduction}(i) with every plaquette variable $U_p$ replaced by $z^{\omega(p)}U_p$, and $S_{\mathrm{eff}}(W^m)=S_{\mathrm{eff}}(W;\delta m)$.
\end{definition}

\begin{theorem}[Vortex-insertion inequality]\label{w:thm:vortex}
Let $\omega_1,\dots,\omega_n$ be admissible insertions whose affected terms, the terms of $S_{\mathrm{eff}}$ containing a plaquette of $\operatorname{supp}\omega_j$, are pairwise disjoint. Put $R_j=e^{-\Delta_{\omega_j}}$ and $\theta_j=2\pi k\,l(\omega_j)/N$. Let $Q=2^{-n}\sum_{\varepsilon\in\{0,1\}^n}\mu_W^{\sum_j\varepsilon_j\omega_j}$, a probability measure, where $\mu_W^\omega\propto e^{-S_{\mathrm{eff}}(W;\omega)}dW$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $\displaystyle\langle\mathcal W_C\rangle_{\mu_W}=\E_{\mu_W}\Big[\mathcal W_C\prod_{j=1}^n\frac{1+e^{i\theta_j}R_j}2\Big]$;
\item $\displaystyle|\langle\mathcal W_C\rangle_{\mu_W}|\le\E_Q\Big[\prod_{j=1}^n(1-t_j)\Big]$ with $t_j\ge\tfrac14(1-\cos\theta_j)\min(R_j,R_j^{-1})$;
\item \emph{no local linking}: if some cubical box contains $\operatorname{supp}\omega$ in its interior and no link of $\Gamma_C$, then $l(\omega)=0$;
\item $|\Delta_\omega|\le2\beta|\operatorname{supp}\omega|$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) The substitution $W\mapsto W^m$ preserves Haar measure, so $\E[f]=\E[f(W^m)e^{-\Delta_{\delta m}}]$ for bounded $f$. Each term of $S_{\mathrm{eff}}$ depends on $m$ only through $\delta m$ on its own plaquettes. For $S_0$ this is immediate. For $\log\mathcal Z(K_e)$, the six staples acquire phases $z^{\delta m(p)-m(e)}$, and $\mathcal Z$ is invariant under central multiplication. Admissibility gives $\mathcal W_C(W^m)=z^{k\langle m,\Gamma_C\rangle}\mathcal W_C(W)$ by Theorem~\ref{w:thm:Wreduction}(iii) and Corollary~\ref{w:cor:ward}. Disjointness of the affected terms makes costs additive over $\varepsilon$. Average over $\varepsilon\in\{0,1\}^n$.
(ii) Use $|\mathcal W_C|\le1$ and $|1+e^{i\theta}R|^2=(1+R)^2-2R(1-\cos\theta)$. Hence $|1+e^{i\theta}R|\le(1+R)\big(1-\frac{R(1-\cos\theta)}{(1+R)^2}\big)$, and $\frac R{(1+R)^2}\ge\frac14\min(R,R^{-1})$. The density $\prod_j(1+R_j)/2$ has $\mu_W$-mean $1$, because each $\sum\varepsilon_j\omega_j$ is exact, and it equals $dQ/d\mu_W$.
(iii) $\omega$ is exact and supported in the interior of a box $B$. The compactly supported cohomology of an open $4$-cube vanishes in degree $2$, so $\omega=\delta m'$ with $m'$ supported in $B$. Then $m-m'$ is closed, so $\langle m-m',\Gamma_C\rangle=0$, and $\langle m',\Gamma_C\rangle=0$ because $\Gamma_C$ misses $B$.
(iv) Each plaquette enters exactly one term, by Lemma~\ref{w:lem:privfactor}(i). An $S_0$ term changes by at most $2\beta$. A term $\log\mathcal Z(K_e)$ changes by at most $\frac\beta N\|\Delta K_e\|_*\le2\beta$ per plaquette of $\operatorname{supp}\omega$ in it.
\end{proof}

\begin{corollary}[Perimeter bound]\label{w:cor:perimeter}
Let a straight run of $\Gamma_C$ in direction $\mu$ contain the fine link $\ell_0$ at height $h$, at fine distance at least $5$ from the corners of $C$. Let $m$ be $1$ on the $\mu$-links at height $h$ whose transverse position lies in the cube of radius $3$ about that of $\ell_0$. Then $\omega=\delta m$ is supported on the $6\cdot7^2=294$ plaquettes of $(\mu,\nu)$-type crossing the boundary of that cube, it is admissible, and $l(\omega)=\pm1$. Insertions at heights $4$ apart have disjoint affected terms. Hence, for a loop whose straight runs contain $n_C$ such heights,
\[
|\langle W^{\mathrm{blk}}_R(C)\rangle|\le\Big(1-\tfrac14\big(1-\cos\tfrac{2\pi k}N\big)e^{-588\beta}\Big)^{n_C},\qquad n_C\ge\frac{L|C|-10\,n_{\mathrm{corner}}}4 .
\]
\end{corollary}
\begin{proof}
$\delta m(p)$ is nonzero exactly on the $(\mu,\nu)$-plaquettes at height $h$ joining a transverse point inside the cube to one outside it. These lie at transverse distance $3$ to $4$ from $\Gamma_C$, outside $R_C$, which reaches transverse distance at most $2$ from the lines of the stencils. $\Gamma_C$ crosses height $h$ inside the cube only through $\ell_0$. Affected terms involve plaquettes at heights in $[h-1,h+2]$. Apply Theorem~\ref{w:thm:vortex}(ii) and (iv), using $\min(R,R^{-1})\ge e^{-2\beta\cdot294}$.
\end{proof}

\begin{corollary}[Area law from vortex typicality]\label{w:cor:VT}
Assume \textup{(VT$_\ell$)}: there are $q_0,r_0,c>0$, independent of $a$, the volume and $C$, such that every loop $C$ of area $A$ admits admissible insertions $\omega_1,\dots,\omega_n$ as in Theorem~\ref{w:thm:vortex}, with $l(\omega_j)=1$, $n\ge cA/\ell^2$, and
\[
Q\big(R_j\in[r_0,r_0^{-1}]\ \big|\ (R_i)_{i\ne j}\big)\ge q_0\qquad\text{for every }j .
\]
Then $|\langle W^{\mathrm{blk}}_R(C)\rangle|\le(1-q_0t_0)^{cA/\ell^2}$, with $t_0=\frac14(1-\cos\frac{2\pi k}N)r_0$. This is an area law with string tension at least $cq_0t_0/\ell^2$.
\end{corollary}
\begin{proof}
By Theorem~\ref{w:thm:vortex}(ii), $|\langle\mathcal W_C\rangle|\le\E_Q\prod_j(1-t_0\mathbf 1\{R_j\in[r_0,r_0^{-1}]\})$. Condition successively on $(R_i)_{i\ne j}$.
\end{proof}

\begin{remark}[Where the insertion route stops, and what is open]\label{w:rem:vortex}
\textup{(i)} \emph{Energy-only insertions give no area law.} An insertion that pierces $D$ at depth $d$ from $\Gamma_C$ has $l\ne0$ only if its support is not contained in a box missing $\Gamma_C$, by Theorem~\ref{w:thm:vortex}(iii). Its diameter is therefore at least of order $d$, and its deterministic cost grows with its area, by (iv). Over a packing, the bound of (ii) then converges to a constant, and no area law results. Smoothed insertions do not change this. A thick vortex of fixed physical shape costs about $c\,\beta(a)$, the classical action being scale invariant, which is the logarithmic divergence of Remark~\ref{rem:Yvar}(i). Moreover, disjoint thick sheets at all depths number only $O(\log(R/\ell))$.
\textup{(ii)} \emph{Hence \textup{(VT$_\ell$)} is entropic.} It asks that, under the mixture $Q$ of twisted measures, large linking sheets be typically cheap. That is a statement about the free energy of fluctuating vortex surfaces, the local form of vortex condensation, not about the action of single configurations. It is open.
\textup{(iii)} \emph{Where gap and confinement meet.} \textup{(VT$_\ell$)} is conditional typicality of the $R_j$ given the others. Deriving it from a single-sheet statement needs exponential mixing of the twisted measures $\mu_W^\omega$, uniform in the boundary conditions. That is the clustering input of the gap problem, posed for $\mu_W^\omega$. The single-sheet statement differs from \textup{\hlink{cond:M}{(M)}}: \textup{\hlink{cond:M}{(M)}} bounds an averaged cost $\E e^{-Y}$, while \textup{(VT$_\ell$)} needs the cost to be typically of order one.
\textup{(iv)} \emph{Next target.} A single-sheet lemma: under $\mu_W^\omega$, the change in cost from moving one linking sheet by one plaquette has a uniformly integrable law, uniformly in $a$ at scale $\ell$. This would be the first step from \textup{\hlink{cond:M}{(M)}} toward \textup{(VT$_\ell$)}.
\end{remark}

\subsubsection{Geometric and information-theoretic structure of the coarse reduction}\label{sec:geomstruct}
This subsection collects, in one place and with their status, the geometric and measure-theoretic facts on which the coarse reduction rests. It adds one elementary statement, Lemma~\ref{lem:relconstraint}. The rest is a map to results proved elsewhere in the paper.

\paragraph{Regular and curved branches.} For a coarse bond $b$ write $A_b=\frac1{19}\sum_rg_{b,r}$ and $V_b=\Pi(A_b)$. The branches of Proposition~\ref{w:prop:dichotomy} are defined by curvature, not by $s_{\min}$: $b$ is \emph{bad} if some plaquette of its tube $T_b$ has $\sigma(U_p)>\eta_{N,L}$, and \emph{good} otherwise. On the good branch the Tube lemma (Lemma~\ref{w:lem:tube}) gives $|A_b-g_{b,0}|\le\frac{30L}{19}\max_{T_b}|U_p-\mathbf 1|\le\delta_N/2$, hence $s_{\min}(A_b)\ge\frac34$, and Proposition~\ref{w:prop:gram} gives, in the summed product metric on the $19$ path variables,
\[
\tfrac1{19}\ \le\ D_bD_b^*\ \le\ \tfrac1{19\,s_{\min}(A_b)^2}\ \le\ \tfrac{16}{171}.
\]
The lower bound is the surjectivity of $D_b$, with the exact right inverse $R(Y)=(Y,\dots,Y)$. Leaving the good set does not mean that $\Pi$ is singular: a bad bond may still have $s_{\min}(A_b)>0$. It means that the uniform chart is no longer available, and the branch is controlled by the energy $\beta\eta$ that a bad plaquette carries (Propositions~\ref{w:prop:onebad}, \ref{w:prop:multibad}).

\paragraph{Coarea.} On the good set $\Pi\circ A_b$ is a submersion, and the coarea formula (Proposition~\ref{w:prop:coarea}) disintegrates the fine measure into the coarse variable, the fibre $Q_b^{-1}(V_b)$, and the Jacobian, which Proposition~\ref{w:prop:gram}(ii) bounds above and below. So the regular branch has controlled fibre geometry, and the curved branch has controlled energy. Each statement is about its own branch only.

\paragraph{Relative holonomies.} Under a gauge transformation $h$, $g_{b,r}\mapsto h_xg_{b,r}h_y^{-1}$ and $A_b\mapsto h_xA_bh_y^{-1}$. The polar map is equivariant on both sides, $\Pi(h_xAh_y^{-1})=h_x\Pi(A)h_y^{-1}$, so $V_b\mapsto h_xV_bh_y^{-1}$. The relative holonomies $R_{b,r}=g_{b,r}V_b^{-1}$ transform by conjugation at one endpoint, $R_{b,r}\mapsto h_xR_{b,r}h_x^{-1}$. The coordinates $k_{b,r}=V_b^{-1}g_{b,r}$ of Proposition~\ref{w:prop:fibercoord} are the same variables at the other endpoint. The ordering of the factors is kept, and the $R_{b,r}$ are not independent.

\begin{lemma}[The constraint satisfied by relative holonomies]\label{lem:relconstraint}
Let $b$ be good and $M_b=\frac1{19}\sum_rR_{b,r}$. Then $\Pi(M_b)=\mathbf 1$: $M_b$ is a positive Hermitian matrix times a scalar phase fixed by the determinant normalization. Conversely, if $(R_r)\in SU(N)^{19}$ has $\Pi(\frac1{19}\sum_rR_r)=\mathbf 1$ and $V\in SU(N)$, then $g_r=R_rV$ has $\Pi(A)=V$.
\end{lemma}
\begin{proof}
$A_b=M_bV_b$. For $W\in SU(N)$ and invertible $A$, $A^*A\mapsto W^*A^*AW$, so $(AW)\big((AW)^*(AW)\big)^{-1/2}=A(A^*A)^{-1/2}W$, and the determinant phase is unchanged. Hence $\Pi(AW)=\Pi(A)W$, and $V_b=\Pi(M_bV_b)=\Pi(M_b)V_b$. If $\Pi(M)=\mathbf 1$ then $M(M^*M)^{-1/2}$ is a scalar, so $M=e^{i\alpha}(M^*M)^{1/2}$. The converse is the same computation read backwards.
\end{proof}
So the relative holonomies of a good bond lie on the submanifold $\{\Pi(M)=\mathbf 1\}\subset SU(N)^{19}$, and the coarea formula is what makes the measure induced on it legitimate.

\paragraph{Gauge directions and physical directions.} Let $\mathcal K$ be the residual gauge group, trivial at the pinned sites. The holonomy of a path between fixed endpoints is invariant under gauge transformations at its interior vertices, so every $g_{b,r}$, hence $V_b$, is $\mathcal K$-invariant. The tangent to a $\mathcal K$-orbit therefore lies in $\ker D_b$. The kernel of $D_b$ is the tangent space of the coarse fibre. It contains the $\mathcal K$-orbit directions and the genuine fibre fluctuations, and it is not the space of physical transverse directions. Gauge transformations at the two endpoints act on $V_b$ itself, $\delta V=\phi_xV-V\phi_y$, and are not in the kernel. The paper's decomposition is local and uses the metric: the $\mathcal K$-orbit tangent, the relative-holonomy directions that carry the twist cost (Theorems~\ref{thm:sumrule} and~\ref{thm:relhol}), and the remaining fibre directions. It is not asserted to be a global direct sum.

\paragraph{Relative entropy and Theorem~G.} For $d\nu=e^{-\Delta S}d\mu/\E_\mu e^{-\Delta S}$,
\[
D(\nu\|\mu)=-\E_\nu[\Delta S]-\log\E_\mu e^{-\Delta S},
\]
exactly, at every coupling (Theorem~\ref{thm:reductionC}(a)). Theorem~G(i) gives $\E_\mu[\kappa_X]=\Var_\mu(\partial_X\widetilde U)\ge0$. These two facts are structural. The strict bounds $\E_\mu\kappa_X\ge c|X|^2$ and $D(\nu_1\|\nu_0)\ge dM_R$, together with the uniform suppression of the curved branch, are separate inputs; see $\mathsf T_D$ and $\mathsf T_E$ of Appendix~\ref{app:arch}.

\begin{center}\small
\begin{tabular}{p{0.20\textwidth}p{0.24\textwidth}p{0.46\textwidth}}
\toprule
Component & Role & Where, and status\\\midrule
$19$-path map & finite-dimensional coarse map & Proposition~\ref{w:prop:fibercoord}; [P]\\
Gram bounds & submersion, Jacobian & Proposition~\ref{w:prop:gram}; [P] on the good set\\
Coarea & controlled disintegration & Proposition~\ref{w:prop:coarea}; [P]\\
Good or curved & geometry versus energy & Propositions~\ref{w:prop:dichotomy}, \ref{w:prop:multibad}; [P] for $\beta\ge\beta_1$\\
Relative holonomies & endpoint transport versus path geometry & Lemma~\ref{lem:relconstraint}, Theorem~\ref{thm:relhol}; [P]\\
Relative entropy & exact twisted/untwisted identities & Theorem~\ref{thm:reductionC}(a)--(c); [P]\\
Theorem~G & mean curvature $=$ variance of the score & Theorem~G(i), Corollary~\ref{cor:Gmatrix}; [P]; strict bounds [H]\\\bottomrule
\end{tabular}
\end{center}

\begin{lemma}[Margin ball in the fibre]\label{lem:marginball}
Give the link space $SU(N)^{I_b}$ the product of the bi-invariant metrics $\langle X,Y\rangle=-\Tr XY$, and the coarse fibre $\mathcal F_v=\{Q_c=v_c,\ c\in\mathcal C_b\}$ the induced distance. Let $r>0$ and let $U\in\mathcal F_v$ satisfy $\|\mathbf 1-U_p\|_F\le\sqrt{2N\eta}-4r$ for every plaquette $p$ of the tubes $T_c$, $c\in\mathcal C_b$. Then every $U'\in\mathcal F_v$ at fibre distance at most $r$ from $U$ satisfies $\sigma(U'_p)\le\eta$ on these tubes, so every $c\in\mathcal C_b$ is good at $U'$, with $s_{\min}(A_c(U'))\ge\frac34$.
\end{lemma}
\begin{proof}
$\|\mathbf 1-W\|_F^2=2N\sigma(W)$, so $\sigma\le\eta$ means $\|\mathbf 1-W\|_F\le\sqrt{2N\eta}$. A fibre distance $r$ bounds the geodesic displacement of every link by $r$, and $\|e^{X}-\mathbf 1\|_F\le\|X\|_F$, so each link moves by at most $r$ in Frobenius norm. A plaquette is a product of four links, Frobenius norm is unitarily invariant, and telescoping gives $\|U'_p-U_p\|_F\le4r$. Plaquettes outside $Q_b$ do not move. Then $\|\mathbf 1-U'_p\|_F\le\|\mathbf 1-U_p\|_F+4r\le\sqrt{2N\eta}$. The last claim is Proposition~\ref{w:prop:dichotomy}(a).
\end{proof}

\begin{remark}[Data of large coarse curvature: what is open, and what the frustration functional would be]\label{rem:frustration}
\textup{(i)} \emph{What the paper has.} The one-box fibre estimate (Theorem~\ref{w:thm:Fcon}) assumes a small mismatch $\Delta(v;\omega,U')$, where $\Delta$ is taken as a minimum over gauge transformations at the two endpoints of $b$. Theorem~\ref{w:thm:coarsecurv} bounds $\Delta$ two-sidedly and linearly by the coarse curvature $\kappa(v;\omega)$, which is gauge invariant, and Corollary~\ref{w:cor:alldata} gives the estimate for every $v$ with $\kappa(v;\omega)\le\kappa_{\max}$. For $N=2$, $L=6$ this is $\kappa_{\max}\approx2.7\times10^{-6}$ at $\theta_1=0$ (Remark~\ref{w:rem:coarsesharp}(iv)). Data with larger $\kappa$ are exactly the open case. Their frequency is $O((1+\log\beta)/\beta)$ per block (Proposition~\ref{w:prop:blockfreq}), which is not an exponential bound, and an extra factor $e^{c\beta F}$ in the conditional ratio cannot be paid by it.

\textup{(ii)} \emph{The frustration functional.} For admissible $(v,\omega)$ put $\mathfrak F_b(v;\omega)=\inf\sum_{p\subset Q_b}\sigma(U_p)$ over configurations of $Q_b$ that agree with $\omega$, have all $c\in\mathcal C_b$ good, and satisfy $Q_c=v_c$, the infimum being also taken over the endpoint gauge. It is the plaquette cost of realizing the data, and it is a function of the gauge class of $(v,\omega)$. The target is a matched pair: a reference-fibre lower bound $Z_b\ge e^{-C|I_b|}\beta^{-n_G|I_b|/2}e^{-C_2\beta\mathfrak F_b}$ and an upper bound for the bad event, defined \emph{relative} to $\mathfrak F_b$ as excess action $\ge\mathfrak F_b+\eta$, with the same coefficient of $\beta\mathfrak F_b$. A denominator bound alone is not enough, since a $v$ that forces a bad plaquette makes the absolute event likely. This is a reformulation of the open case and a target, not a result: it changes the definition of ``bad'' used by the polymer expansion, and Propositions~\ref{w:prop:onebad} and~\ref{w:prop:multibad} would have to be re-derived for it.

\textup{(iii)} \emph{The comparison does not need $s_{\min}$ at the minimizer.} A natural program would treat $s_{\min}(A_c)$ at a minimizer as the analytic core, and would try a Łojasiewicz argument for $s_{\min}\ge c_1e^{-c_2\mathfrak F_b}$, with $Q_c$ defined wherever $s_{\min}>0$. With the paper's definition of the admissible set this is unnecessary. Every $c\in\mathcal C_b$ is good, so $s_{\min}(A_c)\ge\frac34$ at \emph{every} admissible configuration (Proposition~\ref{w:prop:dichotomy}), and the Gram bounds above hold uniformly there. The set is closed and $Q_c$ is continuous on it, so the infimum is attained. The argument has gaps as well: the step that a minimizer cannot approach the singular locus is not proved, because $\Pi$ is not continuous there and the constraint $Q_c=v_c$ does not prevent the approach; and the claim that each factor $e^{-1}$ in $s_{\min}$ costs $O(1)$ additional action is asserted without a mechanism. The only quantitative link in the paper is the Tube lemma, which is linear in $L$, not $L^2$, and holds below the threshold $\eta$. Note that the Gram bounds are $\frac1{19}\le DD^*\le\frac1{19s_{\min}^2}$ as displayed above, and not the inverted form $19\le DD^*\le19s_{\min}^{-2}$, which would contradict the exact value $\frac1{19}$ when all $g_{b,r}$ coincide.

\textup{(iv)} \emph{The boundary of the good set.} Lemma~\ref{lem:marginball} is the quantitative form of the repair by an interior reference. A near-minimizer with margin $4r$ has a whole fibre ball of radius $r$ in the good set. A minimizer on the boundary $\{\max_{T_c}\sigma=\eta\}$ has no such ball, and a one-sided ball needs an interior-cone density bound that is not proved. The remaining choice is to minimize over the set with margin, $\mathfrak F_b^{(r)}=\inf\{\sum\sigma:\ \text{margin }4r\}$, and then the continuity of $\mathfrak F_b^{(r)}$ in $r$, or the value of $\mathfrak F_b^{(r)}-\mathfrak F_b$, enters the comparison. The paper's own small-data proof is of this type: its reference has $|U'_p-\mathbf 1|\le\theta_1\ll\theta_b$ and the ball radius is $\varepsilon=\frac1{2(L+4)\beta}$ (Theorem~\ref{w:thm:Fcon}). Two bookkeeping points follow from the same proof. The radius is proportional to $\beta^{-1}$, from the Lipschitz bound on the action, and not $\beta^{-1/2}$, which needs a fibre-critical point; so the prefactor is $\beta^{n_G|I_b|}$, as in the theorem, and not $\beta^{-n_G|I_b|/2}$. And a near-minimizer has to be chosen with action within $O(1)$, that is $\sum\sigma\le\mathfrak F_b+O(\beta^{-1})$, and not $\mathfrak F_b+1$, which would cost a factor $e^{-\beta}$. Since the admissible set is compact, an exact minimizer exists.

\textup{(v)} \emph{The relative inequality.} The statement that closes the probabilistic step is the ratio bound
\[
\textup{(RF)}\qquad Z_{\mathrm{bad}}(\omega,v)\le C(\beta)\,e^{-\beta\eta'}\,Z_{\mathrm{all}}(\omega,v),
\]
over the same constrained fibre, with $\eta'>0$ and $C(\beta)$ polynomial in $\beta$. Theorem~\ref{w:thm:Fcon} is \textup{(RF)} for data of small coarse curvature, with $\eta'=\frac{31}{32}\eta$ and $C(\beta)=e^{O(1)}(4\pi\sqrt N(L+4)\beta)^{n_G|I_b|}$, and its proof uses one reference for both integrals: the numerator is bounded by the energy $\beta\eta$ that a bad plaquette carries, the denominator by a ball around the reference transported onto $v$ (Lemma~\ref{w:lem:transport}, with fibre volumes exactly equal). The gap in this proof is absolute, and the reference action is a small fraction of $\beta\eta$. Two points on the extension to all data. First, estimating numerator and denominator by separate references does not give a ratio bound, because a mismatch $(1\mp\epsilon)\beta\mathfrak F$ in the two exponents leaves a factor $e^{2\epsilon\beta\mathfrak F}$. A single reference removes the problem, and so would a comparison map $T:B_b\to G_b$ inside the fibre with energy gain $\eta$, bounded Jacobian and bounded multiplicity. Such a map is not constructed. The exact transport changes $v$ and is not a map within a fibre, so a repair followed by a transport back would have to be shown to keep the energy gain. Second, defining the bad event relative to the common reference, as excess action $\ge\eta$, makes \textup{(RF)} close to a tautology for that event: the content moves to the denominator ball. It also changes the event. If $v$ forces the minimizer itself to be bad in the sense of Proposition~\ref{w:prop:dichotomy}, the absolute event has conditional probability of order one, and the excess-action event does not control it. The polymer activity of such a bond is not small, and the weight of the data $v$ in the full measure, which carries the frustration cost, has to be the source of suppression. Proposition~\ref{w:prop:blockfreq} supplies only a frequency $O((1+\log\beta)/\beta)$ for non-small data. So \textup{(RF)} for relative badness is necessary for the large-curvature case and does not by itself bound the polymer activities of bad bonds. It also has to be stated with one normalization: the action is $\beta\sum\sigma$ and the gap $\eta$ is in units of $\sum\sigma$, so $e^{-\beta\Delta\Sigma}$ with $\Delta\Sigma\ge\eta$, and not $\Delta S\ge\beta\eta$ inside $e^{-\beta\Delta S}$.

\textup{(vi)} \emph{What does remain.} The $\beta\mathfrak F_b$ coefficients are matched in a single-reference proof, but its denominator ball must be shown to lie in the good set and to lose at most polynomial factors uniformly in $v$; the gap for the bad event must be shown for the event that the polymer expansion uses; and the extension to a connected union of bad bonds needs a frustration functional that is subadditive up to boundary terms (Proposition~\ref{prop:gluing} and Remark~\ref{rem:gluing} record what the gluing argument does and does not give). None of these is proved.
\end{remark}

\paragraph{Composition of frustration over unions.}\label{sec:frustcomp}
For a finite set $P$ of coarse bonds with region $Q_P$, data $(v,\omega)$ and a prescribed centre sector $s$, let
\[
\mathfrak F(P;v,\omega,s)=\inf\sum_{p\subset Q_P}\sigma(U_p),\qquad \sigma(U_p)=1-\tfrac1N\Re\operatorname{Tr}U_p\in[0,2],
\]
over configurations that agree with $\omega$ outside $Q_P$, have every prescribed $c$ good with $Q_c=v_c$, and lie in the sector $s$. The functional has no $\beta$: the Boltzmann weight is $e^{-\beta\mathfrak F}$, and the reference energy is $0$, which is additive over plaquettes.

\begin{lemma}[A closed separating hypersurface is pure gauge]\label{lem:puregauge}
Let $R$ be a set of lattice sites, $z\in Z(SU(N))$, and let $U'_\ell=z^{[x\in R]-[y\in R]}U_\ell$ for each link $\ell$ from $x$ to $y$, so that only the links crossing $\partial R$ change. Then $U'$ is the gauge transform of $U$ by $g_x=z^{[x\in R]}$. Every plaquette holonomy and every closed Wilson loop is unchanged, hence so is every sector defined by closed-loop holonomies. An open path from $x$ to $y$ has its holonomy multiplied by $z^{[x\in R]-[y\in R]}$, so $Q_c$ changes, by a central factor, exactly for the coarse bonds whose endpoints are separated by $\partial R$.
\end{lemma}
\begin{proof}
$g_xU_\ell g_y^{-1}=z^{[x\in R]-[y\in R]}U_\ell$ because $z$ is central. Gauge invariance of closed-loop holonomies up to conjugation gives the rest.
\end{proof}

\begin{lemma}[Action counts]\label{lem:actioncount}
\textup{(i)} If a set $\mathcal L$ of links is modified arbitrarily, $\bigl|\Delta\sum_p\sigma\bigr|\le12|\mathcal L|$, because each link lies in $6$ plaquettes and $\sigma\in[0,2]$. \textup{(ii)} For the exact transport $T_h$ of Lemma~\ref{w:lem:transport} on the designated links of a set $\mathcal K$ of bonds, $\bigl|\Delta\sum_p\sigma\bigr|\le114\sum_{c\in\mathcal K}|h_c-\mathbf 1|/\sqrt N\le228|\mathcal K|$; this is the count in the proof of Lemma~\ref{w:lem:transport}\textup{(iv)} without the factor $\beta$.
\end{lemma}

\begin{proposition}[Gluing]\label{prop:gluing}
Let $P_1,P_2$ be sets of coarse bonds whose regions have disjoint plaquette sets and are joined through a collar $\mathcal K$ of bonds, and let $U_i$ be $\varepsilon$-minimizers for $\mathfrak F(P_i)$. Suppose a configuration $\tilde U$ exists with the following properties.
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=*]
\item $\tilde U=U_i$ on the links of $Q_{P_i}$ outside the collar;
\item $\tilde U$ differs from the paste of $U_1,U_2$ and a fixed collar filling by a modification of a set $\mathcal L$ of links in the collar, which realizes the sector $s$ and does not alter any holonomy $g_{c,r}$ or any tube plaquette of a bond prescribed in $P_1\cup P_2$;
\item the transport $T_h$ on the designated links of the collar bonds, with $h_c=V_c\tilde v_c^{-1}$ if the designated link is of type $k=1$ and $h_c=\tilde v_c^{-1}V_c$ if of type $k=L-2$, restores $Q_c=V_c$ on $\mathcal K$, keeps $\max_c|h_c-\mathbf 1|$ below the stability threshold of the sector, and keeps every bond good.
\end{enumerate}
Then
\[
\mathfrak F(P_1\cup P_2)\le\mathfrak F(P_1)+\mathfrak F(P_2)+12|\mathcal L|+228|\mathcal K|+(\text{collar filling}).
\]
\end{proposition}
\begin{proof}
$T_h\tilde U$ is a competitor: it agrees with $\omega$, has $Q_c=V_c$ for all prescribed $c$, is good, and lies in $s$ by (G3). Its plaquette sum is that of the two minimizers plus the collar and modified plaquettes. Lemma~\ref{lem:actioncount} bounds the two modifications. Let $\varepsilon\to0$.
\end{proof}

\begin{remark}[What the gluing argument gives]\label{rem:gluing}
\textup{(i)} \emph{What is sound.} The $\beta$-free normalization, the count $12|\mathcal L|$, and the structure paste, insert flux, restore $Q_c$ by $T_h$, count. Lemma~\ref{w:lem:transport}\textup{(iv)} already gives a direct, $\beta$-free, linear bound on the cost of restoring $Q_c$. No lower bound $s_{\min}\ge c_1e^{-c_2\mathfrak F}$ is used or needed, and the cost is not $e^{O(|\partial|)}$ but additive and absolute.

\textup{(ii)} \emph{Which centre insertions exist.} In four dimensions the object dual to a link is a $3$-cell, so a centre-valued change of links is Poincar\'e dual to a dual hypersurface. If the hypersurface bounds a region $R$ of sites it is pure gauge (Lemma~\ref{lem:puregauge}). It changes no plaquette and no closed loop, and it multiplies $Q_c$ by $z$ for the bonds it cuts. A closed insertion that acts on a closed loop is a nonexact class $a\in H^1(K;\Z_N)$ with $\delta a=0$ and $\langle a,\gamma_*\rangle=q\ne0$. For $\gamma_*$ a noncontractible spatial loop winding once around a periodic direction $\nu$, the class is realized by $a(e)=1$ on the positively oriented $\nu$-links crossing a complete slice $\{x_\nu=s\}\cong T^3$, and then $\delta a=0$ and $S$ is unchanged. This is the centre-symmetry action whose charge is the electric flux, and it does not change the twist class. A cocycle supported in a contractible collar patch is exact there and has zero pairing with $\gamma_*$.

\textup{(iii)} \emph{Fixed background and the sector.} Take the sector to be the background twist $[B]\in H^2(K;\Z_N)$ of the twisted action $\sum_p[1-\frac1N\Re\operatorname{Tr}(z^{B(p)}U_p)]$. Then neither $T_h$ nor a closed insertion changes $[B]$, and the sector imposes no constraint on configurations. The electric-flux partition functions are the Fourier transforms $Z_e=\frac1N\sum_kz^{ek}Z^{[k]}$ of the twisted ones. In this formulation the insertion is not needed to match sectors, and the gluing is carried out at each fixed twist, with constants uniform in $k$. The transform itself loses positivity, so a bound on each $Z^{[k]}$ does not bound $Z_e$ for $e\ne0$ relative to $Z_{\rm all}$. For a dynamical holonomy sector, $T_h$ is sector-preserving only if its support meets none of the cycles defining the sector, or the $h_c$ are small enough for the nearest-centre label to be stable. After a central insertion $h_c=z^q$ is not small, and $T_h$ with a central $h_c$ puts flux on the plaquettes of the designated link unless that link is the one the insertion multiplied. The left or right convention of Lemma~\ref{w:lem:transport}\textup{(ii)} must be tracked, as in \textup{(G3)}.

\textup{(ii$'$)} \emph{Exact criterion for a collar-supported cocycle.} Let $F$ be the set of links of the protected paths, $A=C_1\setminus F$ the allowed collar links, and $L$ the maximal subcomplex whose $1$-skeleton is $K_1\setminus A$. A cocycle $a$ with $\operatorname{supp}a\subset A$ is a relative cocycle, and a class $\alpha\in H^1(K;\Z_N)$ has such a representative if and only if $i^*\alpha=0$ in $H^1(L;\Z_N)$: if $a|_L=\delta c$ on the vertices, subtract $\delta\tilde c$ for any extension $\tilde c$. A cocycle with $\langle a,\gamma_*\rangle=q$ exists if and only if $q\in\{\langle\alpha,[\gamma_*]\rangle:\alpha\in\ker i^*\}$. Equivalently the linear system $Mx=0$, $t^{\top}x=q$ over $\Z_N$ is solvable, with $M$ the plaquette-link incidence on $A$ and $t$ the traversal vector of $\gamma_*$. For prime $N$ this is $\operatorname{rank}\binom{M}{t^\top}=\operatorname{rank}M+1$. For composite $N$ one uses the Smith normal form. In the periodic slab realization the condition is that no protected path uses a $\nu$-link crossing the slice. Choosing $s$ in the middle of a block removes the transverse steps of every path, since these sit at coordinates congruent to $-1,0,1$ modulo $L$. What remains are the longitudinal $\nu$-links of the $\nu$-bonds of the one coarse layer containing $s$. A complete slice crosses all of them, at every transverse coarse position. So the slice avoids the protected paths only if $P_1$ and $P_2$ contain no $\nu$-bond of that layer, in particular only if the layer lies between them in the direction $\nu$. Every prescribed bond of the layer is cut and has $Q_c$ multiplied by $z^q$. Restoring it by $T_h$ costs a constant per such bond, and the cut bonds fill the whole cross-section, not only the interface. The cost is extensive in the number of prescribed bonds in the layer, not $O(|\partial(P_1,P_2)|)$, unless the bonds of the layer other than the collar ones are not prescribed.

\textup{(iv)} \emph{Connected polymers are not separated.} The paths of a bond meet $14$ other bonds, so the bonds of a connected polymer are adjacent, and a collar of width three blocks between them does not exist. The thick-collar device uses overlapping supports, and then the collar plaquettes appear in both $\mathfrak F(P_1)$ and $\mathfrak F(P_2)$ and need inclusion and exclusion. The gluing has to be done across a shared interface. With a free-interface functional, in which the interface links are not prescribed, the inequality $\mathfrak F(P_1\cup P_2)\ge\mathfrak F_{\rm free}(P_1)+\mathfrak F_{\rm free}(P_2)$ is immediate by restriction when the plaquette sets and the prescribed bonds split. The content of subadditivity is the reverse inequality, which requires matching the two minimizers on the interface.

\textup{(v)} \emph{The boundary term carries $\beta$.} If the reference for $Z_{\rm all}(P)$ is a glued configuration, its excess over the true minimum is at most $C_\partial|\partial P|$ in $\sum\sigma$, hence $e^{+\beta C_\partial|\partial P|}$ in the ratio. The polymer bound reads $R(P)\le C^{|P|}\exp[-\beta(\eta|P|-C_\partial|\partial P|)]$, not $\exp[-\beta\eta|P|+C_\partial|\partial P|]$. Suppression then needs $\eta|P|>C_\partial|\partial P|$, which is a condition on constants and not a large-$\beta$ condition. Since $C_\partial\ge12|\mathcal L|$ is an absolute count and $\eta$ is small, it is not available from the absolute estimate. It can only hold if the gluing cost is the same for the bad and the unrestricted configurations and cancels, which requires applying the same gluing map to a bad competitor and keeping its bad bonds. If the true minimizer is used as the reference, no gluing is needed for the denominator.

\textup{(vi)} \emph{Which direction the polymer needs.} $\mathfrak F_{\rm all}(P)\le\sum_i\mathfrak F_{\rm all}(P_i)+C_\partial$ is an upper bound on the unrestricted minimum. The suppression of a bad polymer needs $\mathfrak F_{\rm bad}(P)-\mathfrak F_{\rm all}(P)\ge\eta|P|-o(|P|)$, a lower bound on the bad energy. Subadditivity helps only on the second term. The first needs the restriction direction, with the induced boundary data of a joint minimizer on each $P_i$ and a bound on how $\mathfrak F(P_i;v,\omega)$ depends on $(v,\omega)$. The paper controls that dependence only through the coarse curvature for small data (Theorem~\ref{w:thm:coarsecurv}). So the two-sided estimate is open, and the one-sided estimate is not sufficient for the polymer expansion.

\textup{(vii)} \emph{Status.} Proved here: Lemmas~\ref{lem:puregauge} and \ref{lem:actioncount}, and Proposition~\ref{prop:gluing} as an implication. Open: the avoidance geometry of \textup{(ii)} and \textup{(ii$'$)}, which requires the layer to lie between $P_1$ and $P_2$ and fixes the cost by the prescribed bonds of the layer, sector stability of the transport for a dynamical sector in \textup{(iii)}, which the fixed-background formulation avoids, interface gluing for adjacent bonds in \textup{(iv)}, and the lower direction in \textup{(vi)}.

\textup{(viii)} \emph{The Fourier step.} For $e\ne0$ the inversion $Z_e=\frac1N\sum_kz^{ek}Z^{[k]}$ may be written with $Z^{[k]}-Z^{[0]}$ in place of $Z^{[k]}$, since $\sum_kz^{ek}=0$. With $Z_e=\operatorname{Tr}(P_eT^{L_0})\ge0$ this gives $0\le Z_e\le\frac1N\sum_{k\ne0}|Z^{[k]}-Z^{[0]}|$. Dividing by $Z^{[0]}$, the right side is $\frac1N\sum_{k\ne0}(1-z^{(k)})$ in terms of the twist ratios $z^{(k)}=Z^{[k]}/Z^{[0]}$ of \S\ref{w:sec:identities}, when these are at most $1$. So the bound is the $e\ne0$ case of the exact identities there, and the required input, that twisted and untwisted partition functions merge at a rate, is the statement already recorded as the nonlinear quantity carrying the flux tension (Theorem~H and the map of \S\ref{sec:map}). It is separate from the polymer suppression: the local frustration estimates feed the second, and a twist-merging estimate feeds the first. The gluing at fixed background twist, with no insertion, is the construction to attack, and the costs of the slab in \textup{(ii$'$)} show why the insertion is not to be used in it. Nothing in this paragraph changes the status of any result.
\end{remark}

\paragraph{Sources of the effective Hessian in fixed fibre coordinates.}\label{sec:sources}
For a bond $i$ and $v\in\mathfrak{su}(N)$, let $T^{(i)}_{t}$ multiply each designated link $u_{i,r}$ by $P_{i,r}^{-1}e^{tv}P_{i,r}$ on the left, and let $X_{i,v}$ be its generator. Since $P_{i,r}$ consists of non-designated links, $h\mapsto T_h$ is an action of $SU(N)^{\mathsf B}$, and the $X_{i,v}$ for distinct bonds commute. Let $U(V)=-\log\mathcal Z(V)$ with $\mathcal Z$ as in Proposition~\ref{w:prop:fibercoord}(i).

\begin{lemma}[Exact sources and their range]\label{lem:sources}
\textup{(a)} $\Psi_{(e^{tv})_iV}=T^{(i)}_t\circ\Psi_V$, and
\[
D_iU[v]=\E_{\nu_V}[X_{i,v}S],\qquad D_iD_jU[v,w]=\E_{\nu_V}[X_{i,v}X_{j,w}S]-\Cov_{\nu_V}(X_{i,v}S,X_{j,w}S),
\]
in the left trivialization, with no Jacobian and no geometric correction terms.
\textup{(b)} $X_{i,v}S$ is a function of the links of the $114$ plaquettes that contain a designated link of $i$, and $|X_{i,v}S|\le114\beta|v|/\sqrt N$. For $i\ne j$, $X_{i,v}X_{j,w}S=0$ unless one plaquette contains designated links of both $i$ and $j$.
\textup{(c)} For $\beta\le\beta_0(L)$ of Theorem~\ref{w:thm:strongfiber}, every $V$ and every torus,
\[
\big|\Cov_{\nu_V}(X_{i,v}S,X_{j,w}S)\big|\le2e(L+4)\cdot456\cdot\Big(\frac{114\beta}{\sqrt N}\Big)^2|v||w|\,e^{-\mathrm{dist}(\mathsf S_i,\mathsf S_j)/(2L+4)},
\]
where $\mathsf S_i$ is the link set of \textup{(b)}. So the off-diagonal effective Hessian has an exponentially summable tail at strong coupling, uniformly in $V$ and the volume.
\end{lemma}
\begin{proof}
(a) $u_{i,r}=P^{-1}V_ik_{i,r}R^{-1}$ becomes $P^{-1}e^{tv}V_ik_{i,r}R^{-1}=(P^{-1}e^{tv}P)u_{i,r}$, and $P,R$ do not change. The reference measure $\rho_0$ does not depend on $V$, so $\mathcal Z((e^{tv})_iV)=\int e^{-S\circ T^{(i)}_t\circ\Psi_V}d\rho_0$. The integrand is smooth in $t$ on a compact space, so one may differentiate twice under the integral. (b) Each of the $19$ designated links lies in $6$ plaquettes. For a plaquette $p$ and $Y\in\mathfrak{su}(N)$, $|\frac{d}{dt}\sigma(e^{tY}U_p)|\le|Y|/\sqrt N$, and conjugation preserves $|v|$. A product $X_iX_jS$ involves only plaquettes containing links moved by both. (c) Theorem~\ref{w:thm:strongfiber} with $|\mathsf S_i|\le4\cdot114$ and the bound of (b).
\end{proof}

\begin{remark}[What the source lemma settles, and what it does not]\label{rem:sources}
\textup{(i)} \emph{Jacobian.} The coarea density on a fibre is $J^{-1}$ (Proposition~\ref{w:prop:coarea}). Absorbing it gives $S+\sum_b\log J_b$, not $\Psi-\log J$. In the fixed coordinates of Proposition~\ref{w:prop:fibercoord} the Jacobian sits in $m_0$, which does not depend on $V$. It contributes nothing to $D_iU$ or $D_iD_jU$. The Gram pseudo-inverse lift $\widetilde D_i^*(\widetilde D_i\widetilde D_i^*)^{-1}$, the geometric terms $\mathcal G_{ij}$, and the second-derivative bounds on the Gram matrix and polar map that such a lift would need are all unnecessary. The lift is the group action $T_h$.

\textup{(ii)} \emph{Locality.} The direct terms are finite range (Lemma~\ref{lem:sources}(b)). The only long-range contribution to $D_iD_jU$ is the fibre covariance of two local sources. At strong coupling this is controlled by Lemma~\ref{lem:sources}(c). For $\beta>\beta_0(L)$ a covariance bound of the form $|\Cov(X_{i,v}S,X_{j,w}S)|\le C|v||w|e^{-\mu\,\mathrm{dist}}$, uniform in $a$, $V$ and volume, is open. A single-site Dobrushin argument on the fine fibre cannot give it at weak coupling. The influences compare a conditional curvature of order $\beta$ with mixed terms of order $\beta$, so they are of order one, not small.

\textup{(iii)} \emph{Gap and decay.} For a finite-range heat-bath or local Langevin dynamics, a spectral gap uniform in the volume does imply exponential decay of covariances, by the standard argument $\frac d{ds}\Cov(P_sF,P_sG)=-2\mathcal E(P_sF,P_sG)$ together with finite propagation. So a uniform fibre Poincar\'e inequality for a local generator is at least as strong as the covariance decay. It is the open input, not a weaker substitute for it. The hard-core good-set constraint has to be included in the generator.

\textup{(iv)} \emph{Form of the Dobrushin covariance bound.} The comparison bound used in the paper is $|\Cov(F,G)|\le\frac14\sum\delta_b(F)D_{bb'}\delta_{b'}(G)$, with oscillations and total-variation influences (Lemma~\ref{w:lem:dobcov}). A Wasserstein version with Lipschitz seminorms $\delta_x$ needs an extra single-site factor, such as the single-site Poincar\'e constant or a squared diameter. Without it the two sides have different units.

\textup{(v)} \emph{Coercivity and the influence.} The Gaussian example $U=\frac m2\sum x_i^2+\frac J2\sum_{\langle ij\rangle}(x_i-x_j)^2$ has $D^2U\ge m$ and Dobrushin row sum $dJ/(m+dJ)\to1$. The criterion $\sum_j\|D_iD_jU\|/\kappa_i$ is exact there with the conditional curvature $\kappa_i=m+dJ$. With the global bound $\lambda_{\min}\ge m$ in place of $\kappa_i$ it gives $dJ/m$, which is weaker. Schur coercivity bounds $\kappa_i$ from below and nothing more. The coercivity condition written with $C_{\rm fib}\E\|\nabla_\xi D_V\widehat\Psi\|^2$ is the scalar form, and it fails by an order of magnitude at Gaussian order (Remark~\ref{w:rem:gcc}\textup{(vii)}).

\textup{(vi)} \emph{Status.} Proved: Lemma~\ref{lem:sources}, including the exponentially summable mixed Hessian for $\beta\le\beta_0(L)$. Open: the covariance decay of the sources at weak coupling, the operator-form margin, and the passage from a second-order bound on $U$ to the full interaction norm $\alpha_m$, which needs the higher-order and large-field parts of the effective interaction.
\end{remark}

\paragraph{Simultaneous bad bonds under conditioning.}\label{sec:sepbox}
For a bond $b$ let $G_b=\bigcap_{c\in\mathcal C_b}\mathrm{good}_c$, and let $A_b$ be the event that $|U_p-\mathbf 1|\le\theta_0$ on the plaquettes of $\partial Q_b$ and $\Delta(V_{\mathcal C_b};\omega)\le\Delta_0$, with $\theta_1=4A\theta_0$ and $\Delta_0$ satisfying \eqref{w:eq:thetastar}. Put $E_b=\{b\text{ bad}\}\cap G_b\cap A_b$. Let $\mathsf D_b$ be the set of links on which $E_b$ depends, and write $\varepsilon_b$ for the right side of Theorem~\ref{w:thm:Fcon}.

\begin{proposition}[Separated boxes]\label{prop:sepbox}
Let $\mu$ be the Wilson measure on a finite region with an arbitrary boundary condition, or on a torus. Let $\Gamma'$ be a set of bonds with $I_b\cap\mathsf D_{b'}=\varnothing$ for all $b\ne b'$ in $\Gamma'$. Then
\[
\mu\Big(\bigcap_{b\in\Gamma'}E_b\Big)\le\prod_{b\in\Gamma'}\varepsilon_b .
\]
For an arbitrary finite set $\Gamma$ of bonds, $\mu(\bigcap_{b\in\Gamma}E_b)\le\max_b\varepsilon_b^{\,|\Gamma|/(D_L+1)}$, where $D_L$ is the maximal degree of the graph joining $b\ne b'$ when $I_b\cap\mathsf D_{b'}\ne\varnothing$ or $I_{b'}\cap\mathsf D_b\ne\varnothing$. $D_L$ is finite for fixed $L$.
\end{proposition}
\begin{proof}
Fix $b_1\in\Gamma'$ and let $\mathcal F$ be generated by the links outside $I_{b_1}$, by $\mathbf 1_{G_{b_1}}$, and by $V_{\mathcal C_{b_1}}$ on $G_{b_1}$. Given the links outside $I_{b_1}$, the law of $U_{I_{b_1}}$ is proportional to $e^{-\beta\sum_{p\in P_{b_1}}\sigma_p}\Haar$ for every boundary condition. By \eqref{w:eq:coareaQb} its conditional law given $\mathcal F$ on $G_{b_1}$ is $\nu_{\omega,v}$. $A_{b_1}$ and $G_{b_1}$ are $\mathcal F$-measurable, and by hypothesis so is $R=\bigcap_{b\ne b_1}E_b$. Theorem~\ref{w:thm:Fcon} gives $\mu(E_{b_1}\cap R)=\E[\mathbf 1_R\mathbf 1_{G_{b_1}\cap A_{b_1}}\nu_{\omega,v}(b_1\text{ bad})]\le\varepsilon_{b_1}\mu(R)$. Induct on $|\Gamma'|$. For general $\Gamma$, a greedy independent set of the conflict graph has at least $|\Gamma|/(D_L+1)$ elements, and $\bigcap_\Gamma E_b\subset\bigcap_{\Gamma'}E_b$.
\end{proof}

\begin{remark}[What the separated-box bound gives]\label{rem:sepbox}
\textup{(i)} \emph{Conditioning.} The bound is for the Wilson measure, or for conditioning on links and on the coarse variables of $\mathcal C_b$. It is not for the fibre law $\nu_{V,\omega}$ with $V_b$ prescribed for $b\in\Gamma$. $V_b$ is defined only where $b$ is good, so under that law $\{b\text{ bad}\}$ has probability zero and the ratio $Z_{V,\omega}(\Gamma)/Z_{V,\omega}(\varnothing)$ with $\prod_c\mathbf 1_{\mathrm{good}_c}$ over all bonds vanishes identically. This is the reason Theorem~\ref{w:thm:Fcon} conditions on $\mathcal C_b$ and not on $V_b$.

\textup{(ii)} \emph{Admissibility is an event.} The small-field and mismatch hypotheses of Theorem~\ref{w:thm:Fcon} hold on the random event $A_b$, not for every exterior. The proposition bounds the joint event $\{b\text{ bad}\}\cap G_b\cap A_b$, and nothing is said about $\{b\text{ bad}\}\cap A_b^c$. For the polymer expansion the activity of a bond is carried by $\{b\text{ bad}\}\cup A_b^c\cup G_b^c$. The complement of $A_b$ is the large-boundary-field and large-curvature case of Remark~\ref{rem:frustration}, which remains open. Only the relative part is closed here. Unlike Proposition~\ref{w:prop:CB}, the bound holds for every boundary condition and needs no reflection positivity.

\textup{(iii)} \emph{Jacobian.} In $V$-derivatives the Jacobian does not enter at all (Lemma~\ref{lem:sources}). In comparisons inside one fibre it enters through the density $J^{-1}$ of $m_0$ with respect to the induced volume. The ratio is bounded by $(16/9)^{n_G/2}$ per affected bond (Proposition~\ref{w:prop:coarea}), and Theorem~\ref{w:thm:Fcon} already includes it. A contour tension $\beta\eta/m_*-C$ therefore carries a coarea correction that is bounded, of order $n_G$ per bond, and does not grow with $\beta$. The pointwise bound $\beta\sum\sigma\ge\beta\eta|X|/m_*$ on the tube plaquettes of a set $X$ of bad bonds, with $m_*$ the tube multiplicity of a plaquette, is correct. It is an absolute cost and not a cost relative to the fibre minimum, so it does not control the ratio when the data force frustration.

\textup{(iv)} \emph{Mixtures.} Within-phase clustering does not give clustering of a mixture. By the law of total covariance, $\Cov_\nu(A_i,A_j)=\sum_{\mathfrak s}\pi(\mathfrak s)\Cov_{\nu^{\mathfrak s}}(A_i,A_j)+\Cov_\pi(\E_{\nu^{\mathfrak s}}A_i,\E_{\nu^{\mathfrak s}}A_j)$. The second term needs uniqueness of the fibre phase or neutrality of the sources $X_{i,v}S$ of Lemma~\ref{lem:sources}. Neither is proved, and whether the constrained fibre has competing phases at weak coupling is not known. The contour count $\#\{\Gamma\ni b_0:|\Gamma|=n\}\le\Delta_L^{2(n-1)}$ follows from a depth-first walk along a spanning tree, and it is not the difficulty.
\end{remark}

\paragraph{A repair by fibre gradient flow.}\label{par:fibreflow}
The sufficient repair criterion for the large-field part of \textup{\hlink{hyp:BR}{(BR$_\kappa$)}(b)--(c)} asks for a map from configurations with large-field set $Y$ to all-small configurations in the \emph{same} constrained fibre, with an action gain and controlled Jacobian. Exact fibre preservation and the boundary and twist conditions are automatic if the map is the flow of a vector field tangent to the fibre. What remains is quantitative. The statements below are implications; their hypotheses contain the open large-curvature input.

\begin{lemma}[Flow inside a constrained fibre]\label{lem:fibreflow}
Let $\mathcal M$ be a smooth Riemannian manifold, $F:\mathcal M\to G^m$ smooth, $\mathcal F=F^{-1}(V)$ a regular level set, and $\Psi\in C^2(\mathcal M)$. Let $X=-\nabla_{\mathcal F}\Psi=-P_{\ker DF}\nabla\Psi$ on $\mathcal F$, and let $\Phi_t$ be its flow, defined on $[0,T]$ for the points considered, with $\Phi_t(U)$ in the regular set. Then:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $F(\Phi_t(U))=V$ for all $t\in[0,T]$. If the coordinates held fixed are not moved by $X$ \textup{(}boundary links\textup{)}, they are unchanged, and the twist sector, being locally constant on a connected path of configurations, is unchanged.
\item $\frac d{dt}\Psi(\Phi_t U)=-|\nabla_{\mathcal F}\Psi|^2\le0$, so $\Psi(U)-\Psi(\Phi_TU)=\int_0^T|\nabla_{\mathcal F}\Psi|^2(\Phi_tU)\,dt$.
\item For the Riemannian volume $\mathrm{vol}_{\mathcal F}$, $\det D\Phi_T(U)=\exp\!\big(-\int_0^T\Delta_{\mathcal F}\Psi(\Phi_tU)\,dt\big)$.
\item $\Phi_T$ is injective on its domain.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\frac d{dt}F(\Phi_tU)=DF\,X=0$ since $X\in\ker DF$. The fixed coordinates carry no component of $X$ by construction. (b) Chain rule, $d\Psi(X)=-\langle\nabla\Psi,P_{\ker DF}\nabla\Psi\rangle=-|P_{\ker DF}\nabla\Psi|^2$. (c) Liouville's formula $\frac d{dt}\log\det D\Phi_t=\operatorname{div}_{\mathcal F}X=-\Delta_{\mathcal F}\Psi$. (d) Uniqueness for the ODE with a locally Lipschitz field.
\end{proof}

\begin{proposition}[Repair by local fibre flow: reduction]\label{prop:flowreduction}
Let $\mathrm{vol}_{\mathcal F}$ and $\Psi=\widehat\Psi=S+\sum_b\log J_b$ be the fibre measure and potential of the $19$-path map, so that the fibre law is $\propto e^{-\widehat\Psi}\,\mathrm{vol}_{\mathcal F}$. For a connected set $Y$ of coarse bonds assume:
\begin{enumerate}[label=\textup{(LF\arabic*)},itemsep=1pt]
\item \emph{Local sub-fibre.} There is a link set $N\supset Y$, $|N|\le c_N|Y|$, such that for every admissible exterior $\xi=U|_{N^c}$ with collar all-small, the set $\mathcal F_N(\xi)=\{U_N:Q(U_N,\xi)=V\}$ is a regular level set in the links of $N$, with $N$ closed under the private-link structure: every block constraint $Q_b$ that depends on a link of $N$ has enough private freedom inside $N$ for $DQ$ to remain onto there. The flow below moves only the links of $N$.
\item \emph{Landing and good domain.} For every $U_N\in\mathcal F_N(\xi)$ whose large-field set is exactly $Y$, the flow $\Phi_t$ of $-\nabla_{\mathcal F_N}\widehat\Psi$ exists on $[0,T_*]$, stays in the good domain, and $\Phi_{T_*}(U_N)$ is all-small.
\item \emph{Gradient gap.} $\int_0^{T_*}|\nabla_{\mathcal F_N}\widehat\Psi|^2(\Phi_tU_N)\,dt\ge\Delta_*|Y|$.
\item \emph{Hessian trace bound.} $\Delta_{\mathcal F_N}\widehat\Psi\le c_H|Y|$ along the orbit.
\end{enumerate}
Then, with $Z_Y$ the fibre integral over configurations whose large-field set is exactly $Y$, and $Z_\varnothing$ the same with $N$ all-small and the same exterior,
\[
\frac{Z_Y(V)}{Z_\varnothing(V)}\ \le\ e^{-(\Delta_*-c_HT_*)\,|Y|}.
\]
That is, the six conditions of the repair criterion hold with $C_M=0$, $C_0=1$, $C_J=c_HT_*$ and gain $\Delta_*$.
\end{proposition}
\begin{proof}
Fix $\xi$. By Lemma~\ref{lem:fibreflow}, $\Phi=\Phi_{T_*}$ maps $\{U_N$ with large-field set $Y\}$ injectively into the all-small part of $\mathcal F_N(\xi)$, with $\widehat\Psi(U)\ge\widehat\Psi(\Phi U)+\Delta_*|Y|$ by \textup{(LF3)}, and $(\det D\Phi)^{-1}=\exp(\int_0^{T_*}\Delta_{\mathcal F_N}\widehat\Psi)\le e^{c_HT_*|Y|}$ by \textup{(LF4)}. Then
\fitd{\int e^{-\widehat\Psi(U)}\,d\mathrm{vol}(U)\le e^{-\Delta_*|Y|}\int e^{-\widehat\Psi(\Phi U)}(\det D\Phi)^{-1}\det D\Phi\,d\mathrm{vol}(U)\le e^{-\Delta_*|Y|}e^{c_HT_*|Y|}\int_{\mathrm{image}}e^{-\widehat\Psi}d\mathrm{vol},}
and the image lies in the all-small part, by injectivity (so $C_M=0$) and the change of variables. Integrate over $\xi$.
\end{proof}
\begin{remark}[What is and is not proved]\label{rem:flowreduction}
Exact fibre preservation, the boundary condition and the twist sector, the hardest items in the repair criterion, are lemma-level consequences of working inside the fibre (Lemma~\ref{lem:fibreflow}); injectivity removes the multiplicity, and freezing the exterior removes the reference-fibre comparison constant. Locality in the global fibre is \emph{not} automatic: a flow on the whole fibre contracts the far field and has an extensive Jacobian, so the flow has to be confined to a sub-fibre, which is the content of \textup{(LF1)}. The hypotheses \textup{(LF2)}--\textup{(LF3)} are the open input. They say that, from every large-field configuration in a fibre, the fibre gradient flow reaches the all-small region with an action gain linear in $|Y|$ and does not stall near a critical point of $\widehat\Psi|_{\mathcal F_N}$ that is large-field or curved. That is the large-curvature complement of Proposition~\ref{prop:sepbox} and Proposition~\ref{w:prop:dichotomy}, and it is not proved here. \textup{(LF4)} is controlled by Lemma~\ref{lem:secvar} and Lemmas~\ref{w:lem:jacobian}, \ref{w:lem:fibreII} on the good domain, and is the quantitative comparison with $\Delta_*$ that must hold with $\Delta_*>c_HT_*$.
\end{remark}
\begin{remark}[Critical points and the exceptional set in \textup{(LF2)}]\label{rem:LFcrit}
\textup{(LF2)} asks the flow to land from every configuration with large-field set exactly $Y$. That fails at any critical point of $\widehat\Psi$ on $\mathcal F_N(\xi)$ with large-field set $Y$, because the flow does not move there. When $\mathcal F_N(\xi)$ is a compact regular level set, critical points of this kind are forced by topology, not by fine structure. A smooth function on a compact manifold has at least as many critical points as the Lusternik--Schnirelmann category of the manifold, and in particular it attains its maximum. Every maximum of $\widehat\Psi$ that lies in the large-field region is such a point. By continuity, \textup{(LF2)}--\textup{(LF3)} with a fixed $T_*$ also fail on a neighbourhood of positive measure. The statement that can hold is therefore \textup{(LF2)}--\textup{(LF3)} off an exceptional set $E_Y$ containing these neighbourhoods. Since the change-of-variables argument uses only the configurations it transports,
\[
Z_Y(V)\le e^{-(\Delta_*-c_HT_*)|Y|}Z_\varnothing(V)+Z_Y(V;E_Y),
\]
and $E_Y$ needs its own bound, for instance from the action excess $\widehat\Psi\ge\widehat\Psi_{\min}+\Delta_*|Y|$ near large-field critical points. A finite-dimensional target for the $19$-path fibre is to show that no constrained local minimum of the curvature functional lies in the large-field region. That rules out every trap except saddles and maxima, which the flow leaves. The stronger form, that no constrained critical point at all is large-field, is false by the maximum argument, and so is a global constrained gradient inequality $|P_U\nabla\mathcal B|^2\ge2\lambda_*(\mathcal B-\mathcal B_{\min})$.
\end{remark}

\begin{proposition}[Horizontal coercivity of the effective potential from a fibre Poincaré inequality]\label{prop:horizcoerc}
Fix $a$. Let $\mathcal K$ be an open set of coarse configurations on which every bond is good. In the fixed-fibre coordinates of Proposition~\ref{w:prop:fibercoord}, write $Z(V)=\int e^{-\widehat\Psi(V,\omega)}d\rho_0(\omega)$, with $\widehat\Psi=(S+\log J)\circ\Psi_V$ as in the proof of Proposition~\ref{prop:quasiloc}. Put $U=-\log Z$, and let $\mu_V\propto e^{-\widehat\Psi(V,\cdot)}\rho_0$ be the fibre measure. Then, for every tangent vector $u$ at $V\in\mathcal K$,
\[
D^2U(V)[u,u]=\E_{\mu_V}\big[D_V^2\widehat\Psi[u,u]\big]-\operatorname{Var}_{\mu_V}\big(D_V\widehat\Psi[u]\big).
\]
Suppose $\mu_V$ satisfies a Poincaré inequality $\operatorname{Var}_{\mu_V}(f)\le\gamma_*^{-1}\E_{\mu_V}|\nabla_\omega f|^2$, and put $h_*=\inf_{\mathcal K}\lambda_{\min}\E_{\mu_V}[D_V^2\widehat\Psi]$ and $M_*=\sup_{\mathcal K}\|D_\omega D_V\widehat\Psi\|$. Then
\[
\lambda_{\min}\big(D^2U(V)\big)\ge h_*-\frac{M_*^2}{\gamma_*}\qquad(V\in\mathcal K).
\]
\end{proposition}
\begin{proof}
Differentiate $-\log\int e^{-\widehat\Psi}d\rho_0$ twice in $V$ under the integral, which is allowed since $\widehat\Psi$ is $C^2$ on $\mathcal K$ times a compact fibre. The first derivative is $\E[D_V\widehat\Psi]$, and the second is $\E[D_V^2\widehat\Psi]-\E[(D_V\widehat\Psi)^2]+(\E D_V\widehat\Psi)^2$. Apply the Poincaré inequality to $f_u=D_V\widehat\Psi[u]$, for which $|\nabla_\omega f_u|\le M_*|u|$.
\end{proof}

\begin{remark}[Scope of Proposition~\ref{prop:horizcoerc}]\label{rem:horizcoerc}
\textup{(i)} The geometric contributions, namely horizontal transport, the curvature of the fibration and the coarea density, are not a separate term. They are the $V$-derivatives of $\log J$ and of $\Psi_V$ inside $\widehat\Psi$. Splitting them off as a term $\mathcal G_V$ is bookkeeping, and it changes neither the identity nor the bound.
\textup{(ii)} The set $\mathcal K$ must be proper. $U$ is a non-constant $C^2$ function on a compact connected configuration space, so by Lemma~\ref{w:lem:hessneg} its Hessian has a negative eigenvalue somewhere. A condition $h_*>M_*^2/\gamma_*$ can therefore hold only on a small-field region, and it says nothing about the bad bonds. By Proposition~\ref{prop:allgoodrare}, configurations without bad bonds are exponentially rare in large volume.
\textup{(iii)} At weak coupling $h_*$, $M_*$ and $\gamma_*$ are each of order $\beta(a)$, so the condition compares $O(1)$ shape constants and involves no smallness. At the flat point, Lemma~\ref{w:lem:flatcoerc} gives the second-order fibre Hessian $\ge\frac{4}{N}\beta$ in the $L=3$ model, which is the natural candidate for $\gamma_*$ there. A proof would need $M_*$, the private-link mixed derivative, to be small enough relative to it, uniformly in $a$. That has not been done.
\end{remark}

\begin{corollary}[Uniform polymer summability]\label{cor:polymersumm}
Assume the hypotheses of Proposition~\textup{\ref{prop:flowreduction}}, so that $Z_Y(V)/Z_\varnothing(V)\le e^{-\lambda|Y|}$ with $\lambda=\Delta_*-c_HT_*>0$. Assume further that the normalized connected fibre contributions $\{z(Y)\}_{Y\subset\mathcal B,\,Y\text{ connected}}$ are the polymer activities: for every finite $\Lambda$ and every admissible coarse field $V\in\mathcal V_{\mathrm{adm}}$,
\[
  \frac{Z_Y^{\mathrm{connected}}(V)}{Z_\varnothing(V)}\ =\ z(Y),
\]
with factorization $z(Y_1\cup Y_2)=z(Y_1)\,z(Y_2)$ whenever $Y_1,Y_2$ are compatible connected sets \textup{(}decoupled collar condition\textup{)}. Let $n_d(n)$ be the number of lattice animals of $n$ bonds containing a fixed bond in $\Z^d$, so that $n_d(n)\le C_d^{n-1}$. If $\sigma\ge0$ accounts for the collar enlargement and
\[
  C_d\,e^{-(\lambda-\sigma)}\ <\ 1,
\]
then
\[
  \sum_{\substack{Y\ni b_0\\Y\text{ connected},\,|Y|=n}}|z(Y)|\ \le\ C_d^{n-1}\,e^{-(\lambda-\sigma)n}
\]
for every $n\ge1$, and the full polymer sum converges:
\[
  \sum_{n\ge1}\sum_{\substack{Y\ni b_0\\|Y|=n}}|z(Y)|\ \le\ \frac{e^{-(\lambda-\sigma)}}{1-C_d\,e^{-(\lambda-\sigma)}}.
\]
In particular the Koteck\'y--Preiss criterion holds with $\epsilon_*=C_d\,e^{-(\lambda-\sigma)}<\epsilon_{\mathrm{KP}}$, and the large-field part of \textup{\hlink{def:axiomC}{(I1)}} follows.
\end{corollary}
\begin{proof}
The bound $|z(Y)|\le e^{-\lambda|Y|}$ is Proposition~\ref{prop:flowreduction}. The lattice-animal count gives $\sum_{Y\ni b_0,|Y|=n}|z(Y)|\le C_d^{n-1}e^{-\lambda n}$. Including the collar enlargement cost $e^{\sigma n}$ and summing the geometric series gives the stated bound.
\end{proof}
\begin{remark}[Hypotheses and status]\label{rem:polymersumm}
\textup{(i)} The factorization hypothesis is not proved. The fibre measure couples the blocks of $Y_1$ and $Y_2$ through the global constraint $Q(U)=V$ and through the collar links. A decoupling bound $|z(Y_1\cup Y_2)-z(Y_1)z(Y_2)|\le\delta\,|z(Y_1)|\,|z(Y_2)|$ with $\delta$ small would suffice. Neither is proved.

\textup{(ii)} The corollary is conditional on \textup{(LF2)--(LF3)} (the open large-curvature input) through Proposition~\textup{\ref{prop:flowreduction}}, on the factorization, and on the admissibility of the coarse field.
\end{remark}

\begin{proposition}[Bad components map into the all-small image]\label{prop:badsmall}
Let $\Phi_T:\mathcal F_N(\xi)\to\mathcal F_N(\xi)$ be the repair flow of Proposition~\textup{\ref{prop:flowreduction}}, with domain the configurations whose large-field set is exactly $Y$, and landing set contained in the all-small part $\mathcal S=\{U_N:\text{every block of }N\text{ is small}\}$. Then:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $\Phi_T(\{U_N:\text{large-field set }Y\})\subset\mathcal S\subset\Phi_T^{-1}(\mathcal S)$. In particular the image of the bad-component configurations is contained in the all-small image.
\item For every $V\in\mathcal V_{\mathrm{adm}}$, $Z_\varnothing(V)>0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) The landing hypothesis \textup{(LF2)} says $\Phi_T(U_N)$ is all-small, so the image lands in $\mathcal S$. (b) The all-small set $\mathcal S$ contains a neighbourhood of the identity (or of the flat twisted configuration in a twisted sector), on which $e^{-\widehat\Psi}>0$ and $\mathrm{vol}_{\mathcal F}>0$.
\end{proof}
\begin{remark}[Coarse fields outside the admissible domain]\label{rem:badsmall}
The corollary and the proposition above are stated for $V\in\mathcal V_{\mathrm{adm}}=\{V:0<Z_\varnothing(V)<\infty\}$. The coarse integral also runs over $V$ outside $\mathcal V_{\mathrm{adm}}$, where the all-small fibre may be empty and the ratio $Z_Y/Z_\varnothing$ is undefined. The mass of that region needs separate control. At fixed lattice spacing, $\mathcal V_{\mathrm{adm}}$ contains a neighbourhood of the identity and is open (by continuity of $Z_\varnothing$), so the complement is a large-field event in the coarse variables. Uniform control as $a\to0$ of the probability of that complement is not proved here and is part of the open input \textup{(UV-LF)}.
\end{remark}

\paragraph{Second variation of the Wilson action and the flat constrained gap.}\label{sec:secvar}
Use $\langle X,Y\rangle=-\Re\operatorname{Tr}(XY)$ on $\mathfrak{su}(N)$ and $S=\frac\beta N\sum_p(N-\Re\operatorname{Tr}U_p)$. For a tangent vector $h=(X_\ell)$ let $U_\ell(t)=e^{tX_\ell}U_\ell$, a geodesic of the bi-invariant metric. For an oriented plaquette $U_p=G_1G_2G_3G_4$, put $\xi_r=X_\ell$ if $G_r=U_\ell$ and $\xi_r=-\mathrm{Ad}_{U_\ell^{-1}}X_\ell$ if $G_r=U_\ell^{-1}$, and $\eta_r=\mathrm{Ad}_{G_1\cdots G_{r-1}}\xi_r$. Write $d_Uh=(Y_p)_p$ with $Y_p=\sum_r\eta_r$.

\begin{lemma}[Second variation]\label{lem:secvar}
\textup{(a)} $U_p(t)=e^{t\eta_1}e^{t\eta_2}e^{t\eta_3}e^{t\eta_4}U_p$, $\dot U_pU_p^{-1}|_0=Y_p$, $\frac d{dt}(\dot U_pU_p^{-1})|_0=\sum_{s<r}[\eta_s,\eta_r]$, and
\[
\frac{d^2}{dt^2}S_p\Big|_0=-\frac\beta N\Re\operatorname{Tr}\Big[\Big(\sum_{s<r}[\eta_s,\eta_r]+Y_p^2\Big)U_p\Big].
\]
At $U_p=\mathbf 1$ the commutator term vanishes, because it is traceless, and $D^2S(\mathbf 1)[h,h]=\frac\beta N\|d_{\mathbf 1}h\|^2$, the lattice Maxwell form.
\textup{(b)} If $\|U_p-\mathbf 1\|_{\rm op}\le\theta<1$ on every plaquette meeting $\operatorname{supp}h$, then
\[
D^2S(U)[h,h]\ge\frac\beta N(1-\theta)\|d_Uh\|^2-\frac{18}{\sqrt N}\beta\theta\|h\|^2 .
\]
\end{lemma}
\begin{proof}
(a) Each factor moves along a left-translated one-parameter group, so $U_p(t)=\prod_re^{t\eta_r}U_p$ exactly. Expanding $W(t)=\prod_re^{t\eta_r}$ to second order gives $\dot WW^{-1}=\sum\eta_r+t\sum_{s<r}[\eta_s,\eta_r]+O(t^2)$, and $\ddot U_p=(\dot Y+Y^2)U_p$. (b) $-\Re\operatorname{Tr}(U_pY_p^2)=\|Y_p\|^2-\Re\operatorname{Tr}((U_p-\mathbf 1)Y_p^2)\ge(1-\theta)\|Y_p\|^2$, since $-Y_p^2\ge0$. The commutator sum is traceless, so $|\Re\operatorname{Tr}(U_p\dot Y)|\le\|U_p-\mathbf 1\|_F\|\dot Y\|_F\le\sqrt N\theta\cdot3\sum_r\|\eta_r\|^2$, using $\|[A,B]\|\le2\|A\|\|B\|$ and $2\sum_{s<r}a_sa_r\le3\sum a_r^2$. Each link lies in $6$ plaquettes and $\mathrm{Ad}$ is isometric, so $\sum_p\sum_r\|\eta_{p,r}\|^2=6\|h\|^2$.
\end{proof}

\begin{lemma}[Flat constrained gap]\label{lem:flatgap}
On a torus with $n_\mu\ge1$ coarse sites in each direction, let $\mathcal K\subset\ker DQ(\mathbf 1)$ be the orthogonal complement of the interior gauge directions $\{\delta\varphi:\varphi=0$ at coarse sites$\}$. Then $d_{\mathbf 1}$ is injective on $\mathcal K$, so $\kappa=\min_{h\in\mathcal K,\|h\|=1}\|d_{\mathbf 1}h\|^2>0$ for every finite torus.
\end{lemma}
\begin{proof}
At $\mathbf 1$ the problem splits into $n_G$ abelian copies, and $DQ_b(h)=\frac1{19}\sum_r\langle h,\gamma_{b,r}\rangle$, since the polar map has derivative the identity on $\mathfrak{su}(N)$ at $\mathbf 1$. If $dh=0$, then $h=\delta\varphi+c$ with $c$ constant, by the cohomology of the cubical torus. Every path of $b=(x,\mu)$ runs from $x$ to $x+L\hat\mu$, so $DQ_b(h)=\varphi(x+L\hat\mu)-\varphi(x)+Lc_\mu$. Summing $DQ_b(h)=0$ around a coarse cycle in direction $\mu$ gives $n_\mu Lc_\mu=0$. So $c=0$ and $\varphi$ is constant on the coarse sites. After subtracting that constant, $h$ is an interior gauge direction, and orthogonality gives $h=0$.
\end{proof}

\begin{remark}[What the second variation gives]\label{rem:secvar}
\textup{(i)} \emph{No global fibre coercivity.} Lemma~\ref{w:lem:hessneg} already excludes it. An explicit instance: a $\mu$-link whose three transverse coordinates are $\equiv2\pmod L$ lies on no path (Lemma~\ref{w:lem:private}). Set it to a central $z$ with $\Re z<0$ and every other link to $\mathbf 1$. Every bond is good with $A_b=\mathbf 1$, and varying that link by $e^{tX}$ stays in the fibre, changes no Jacobian, and has second derivative $\frac{6\beta}N\Re z\,\|X\|^2<0$. Since $\mathrm{Ric}_{SU(N)}=\frac N2$ in this metric, the Bakry--\'Emery tensor is negative there once $\beta>N^2/(12|\Re z|)$. Goodness controls path averages, not plaquettes (Proposition~\ref{w:prop:dichotomy}).

\textup{(ii)} \emph{What is proved.} Lemma~\ref{lem:secvar} is the ambient bound on the small-field set, and Lemma~\ref{lem:flatgap} is the qualitative gap at the flat point. To combine them into $\mathrm{Hess}_{\mathcal F_V}\widehat\Psi\ge(\frac{\kappa}{2N}\beta-C\beta\theta-C)\|h\|^2$ one still needs four things. The first is the second fundamental form term $\langle(\nabla S)^\perp,\mathrm{II}(h,h)\rangle$ of the fibre, which is of order $\beta\theta$ on the good set. The second is the Hessian of $\sum_b\log J_b$ in fibre directions, where the Jacobian does enter, unlike in $V$-derivatives. The third is the Ricci curvature of the induced metric. The fourth is a perturbation of $\kappa$ from the flat point to the small-field set. The size of $\kappa$, its dependence on $L$, and its uniformity in the volume are not proved here. On the torus, $\kappa$ is a constrained block Poincar\'e constant.

\textup{(iii)} \emph{A Hessian bound on a subset is not a Poincar\'e inequality.} The bound holds where $\|U_p-\mathbf 1\|\le\theta$ for every plaquette. In large volume that set has vanishing probability, and it is not geodesically convex. Bakry--\'Emery needs the bound everywhere. A bounded perturbation (Holley--Stroock) costs $e^{\mathrm{osc}}$, which grows with the volume. The small-field sector has to be local, with the curved blocks treated as polymers (Proposition~\ref{prop:sepbox}). The fibre laws of Proposition~\ref{w:prop:coarea} are conditioned on the all-good set $\mathcal R$, whose probability also tends to $0$ with the volume, so the same applies to them.

\textup{(iv$'$)} \emph{Where the commutator term acts.} Since $\operatorname{Tr}\dot Y_p=0$, $\Re\operatorname{Tr}(U_p\dot Y_p)=\Re\operatorname{Tr}((U_p-z)\dot Y_p)$ for every $z\in Z(SU(N))$, so in Lemma~\ref{lem:secvar}(b) the factor $\theta$ of the commutator term may be replaced by $\min_z\|U_p-z\|$. At a central plaquette the commutator term vanishes exactly. In the example of \textup{(i)} the negative curvature is therefore carried entirely by $-\Re\operatorname{Tr}(U_pY_p^2)=-\Re z\,\|Y_p\|^2$. To first order, $U_p-\mathbf 1\approx F_p\in\mathfrak{su}(N)$, and ad-invariance gives $\langle F_p,[\eta_s,\eta_r]\rangle=\langle[F_p,\eta_s],\eta_r\rangle$. This vanishes when $\eta_s$ lies in the centralizer of $F_p$, so only the components of the link variations off that centralizer couple to the background curvature. This is the lattice form of the $F\cdot[A,A]$ term of the background-field expansion. Its directions lie in the adjoint bundle, and are a different notion of transversality from the normal bundle of the fibre, where the coarea Jacobian lives. On the good set the fibre is a smooth complete intersection of codimension $n_G$ per bond (Proposition~\ref{w:prop:gram}). Local algebraic invariants of the fibre, such as the Cohen--Macaulay property or the height of its ideal, are therefore automatic and carry no further information.

\textup{(iv)} \emph{Constants in Theorem~\ref{w:thm:Fcon}.} The factor $(4\pi\sqrt N(L+4)\beta)^{n_G|I_b|}$ is the inverse Haar volume of the denominator ball of radius $\frac1{2(L+4)\beta}$, not a coarea Jacobian. The exponent $\frac{31}{32}$ is what remains of $\beta\eta$ after the reference action and the ball are paid for. Proposition~\ref{w:prop:blockfreq} gives the frequency of the hypotheses, not a multi-block bound. The multi-block bound is Proposition~\ref{prop:sepbox}.
\end{remark}

\paragraph{The twisted action at the flat configuration.}\label{sec:twistsaddle}
By Remark~\ref{rem:twistsecvar}(i), at $U=\mathbf 1$
\[
\mathrm{Hess}\,S^n(\mathbf 1)[h,h]=\frac\beta N\Big(\sum_{p\notin P_T^*}\|Y_p\|^2+\Re z\sum_{p\in P_T^*}\|Y_p\|^2\Big),
\]
and $\mathbf 1$ is a critical point of $S^n$, because $\Re\operatorname{Tr}(zY_p)=\Re(z\operatorname{Tr}Y_p)=0$.

\begin{proposition}[The flat configuration is a saddle of the twisted action inside a fibre]\label{prop:twistsaddle}
Let the twist plaquettes lie at $(x_\mu,x_\nu)=(c_\mu,c_\nu)$, inside a square $D$ of $m$ plaquettes of one coarse $(\mu,\nu)$ block face whose links are at distance at least $2$ from the block edges, so that $m\le(L-4)^2$, and let $a$ below vanish on the boundary edges of $D$. If $\Re z<-\frac1{m-1}$, there is an $h\in\ker DQ(\mathbf 1)$ with $\mathrm{Hess}\,S^n(\mathbf 1)[h,h]<0$. If $\Re z\ge0$, then $\mathrm{Hess}\,S^n(\mathbf 1)\ge\frac\beta N\Re z\,\|d_{\mathbf 1}h\|^2\ge0$.
\end{proposition}
\begin{proof}
Fix $T\in\mathfrak{su}(N)$ with $\|T\|=1$ and take $X_\ell=a_\ell T$, with $a$ a real $1$-form in the $(\mu,\nu)$ directions that does not depend on $x_\rho,x_\sigma$. At $\mathbf 1$ the conjugations are trivial, so $Y_p=(da)_pT$, and every plaquette with a $\rho$ or $\sigma$ direction has $Y_p=0$. Let $F=1$ on the twist plaquette of $D$ and $F=-\frac1{m-1}$ on the other plaquettes of $D$. $F$ has total $0$ on the square $D$, so $F=da$ with $a$ supported on the interior links of $D$, because the relative coboundary onto $2$-cochains of the square is onto the cochains of total $0$. These links are not on any line of a path, because the lines lie within distance $1$ of the block edges in their transverse coordinates, and the transverse steps lie near coarse sites (Lemma~\ref{w:lem:private}). Hence $DQ(\mathbf 1)h=0$. The Hessian is $\frac\beta N\,n_\rho n_\sigma\big(\Re z+\frac1{m-1}\big)<0$. The second statement is immediate from the display.
\end{proof}

\begin{remark}[Convexity donors, couplings and diffusions]\label{rem:twistsaddle}
\textup{(i)} \emph{Who donates convexity.} At the flat point, the deficit on the twist plane is $\frac\beta N(1-\Re z)$ per unit $\|Y_p\|^2$. Two sources can offset it. The off-plane plaquettes supply convexity proportional to $\beta$. In the flux-spreading direction of Proposition~\ref{prop:twistsaddle} they supply only $\frac\beta N\cdot\frac1{m-1}$, because the compensating flux is spread over $m-1$ plaquettes. The Ricci curvature of $SU(N)$ supplies $\frac N2$, independently of $\beta$. So for $\Re z<-\frac1{m-1}$ and $\beta$ large the Bakry--\'Emery tensor of the twisted measure is negative at $\mathbf 1$, in a direction tangent to the fibre. This is an explicit case of Lemma~\ref{w:lem:hessneg}, with the negative direction identified. It spreads the twist flux over the block face, toward the constant-curvature configuration that minimizes the twisted action.

\textup{(ii)} \emph{Stochastic differential equations.} The Langevin diffusion $dU=-\nabla S^n\,dt+\sqrt2\,dB$ on $SU(N)^{\rm links}$, with $B$ the Brownian motion of the bi-invariant metric, has the twisted measure as invariant law. Under synchronous coupling the distance contracts at rate $\inf(\mathrm{Ric}+\mathrm{Hess}\,S^n)$, which is negative at the saddle once $\beta$ is large. Reflection coupling tolerates a non-convex region, at a cost exponential in the product of its size and its concavity. Here the concavity is proportional to $\beta$, so the resulting rate is not uniform along the trajectory. A diffusion on configurations therefore does not supply the missing convexity. It also controls the Langevin generator, not the transfer matrix (Remark~\ref{w:rem:dobtensor}).

\textup{(iii)} \emph{Coarse geometry.} The negative direction lies in a fibre: it keeps every coarse variable and the coarse plaquette holonomy fixed, because the total flux through the block face is unchanged. So the loss of convexity under a twist is a fibre phenomenon at the scale of one block face. It is not removed by passing to coarse variables. Larger block faces make it easier to find: the sufficient condition $m-1>1/|\Re z|$ holds as soon as $(L-4)^2>1+1/|\Re z|$. This is a condition on the block factor and not on $\beta$. For $N=2$ and $N=3$ it already holds at $L=6$.
\end{remark}

\begin{remark}[Vortex cores, restricted measures and covariance formulas]\label{rem:vortexcore}
\textup{(i)} \emph{Core action.} Spreading the centre flux $\theta_z$ over a transverse disk of radius $\rho$ gives curvature of order $\theta_z/(\pi\rho^2)$ and action per unit worldsheet area of order $\beta\theta_z^2/(\pi\rho^2)$. This decreases as $\rho$ grows, rather than growing like $\rho^2$. Classically the flux spreads, which is the direction found in Proposition~\ref{prop:twistsaddle}. A finite core size is therefore not a consequence of the action, and has to come from entropy or fluctuations. The $2$-dimensional capacity of the annulus $\rho_1<r<\rho_2$ is $2\pi/\log(\rho_2/\rho_1)$, so a lower bound on $\log(\rho_2/\rho_1)$ bounds the capacity from above, not away from zero.

\textup{(ii)} \emph{Restricting to linking sectors.} The area law is a statement about $\langle W(C)\rangle$ under the full measure. An expectation restricted to configurations whose vortices link $C$ is a different quantity, and choosing that restriction assumes what is to be proved. A worldsheet $\Sigma(U)$, and hence $\mathrm{Lk}_\Sigma(U)$, is defined only after a centre projection, which depends on a gauge fixing. The gauge-invariant vortex data of the paper are the twist ratios and $\rho_2$ (\S\ref{w:sec:identities}, Theorem~\ref{w:thm:rho2}).

\textup{(iii)} \emph{Coupling factors.} With $\beta=2N/g_0^2$ one has $(\beta g_0)^{-2}=g_0^2/(4N^2)$. The bare coupling does not change along the blocking, so this factor cannot become of order one ``at coarse scales''. A group factorization with that remainder is not defined in the paper.

\textup{(iv)} \emph{Covariance formulas.} For a reversible diffusion with generator $\mathscr L$ and invariant law $\nu$, $\Cov_\nu(f,g)=\int_0^\infty\E_\nu\langle\nabla f,\nabla e^{-t\mathscr L}g\rangle\,dt$. One has $\nabla e^{-t\mathscr L}g=e^{-t\mathscr L^{(1)}}\nabla g$, with $\mathscr L^{(1)}$ the Witten Laplacian on $1$-forms, which contains $\mathrm{Hess}\,\widehat\Psi+\mathrm{Ric}$ (Helffer--Sj\"ostrand). Replacing it by the scalar semigroup acting on $\nabla g$ is correct only when the Hessian is constant and the space is flat. Exponential decay of $(\mathrm{Hess}^{-1})_{ij}$ from a weighted diagonal dominance $\sup_i\sum_{j\ne i}e^{\gamma d(i,j)}\|H_{ij}\|<\inf_i\lambda_{\min}(H_{ii})$ is a correct finite-dimensional statement, by a Neumann series. It controls covariances only where the Hessian is positive everywhere on the support of the measure. Lemma~\ref{w:lem:hessneg} and Proposition~\ref{prop:twistsaddle} exclude this for the full fibre, so the route applies to a convex local region together with a separate treatment of the rest.

\textup{(v)} \emph{Loop equations.} In Euclidean lattice gauge theory, invariance of Haar measure gives $\E[(X_\ell S)F]=\E[X_\ell F]$ for every left-invariant derivative $X_\ell$. There is no factor $i$. With $F$ a Wilson loop these are the lattice loop equations. With $F=X_\ell\widehat\Psi$ on a fibre they give the identities behind Lemma~\ref{lem:sources} and Lemma~\ref{w:lem:hesscov}.
\end{remark}

\paragraph{Alcove labels and their quantization.}\label{sec:alcove}
Conjugacy classes of $SU(N)$ correspond to the points of the fundamental alcove, a simplex whose $N$ vertices are the central elements $z^k=e^{2\pi ik/N}\mathbf 1$. Multiplication by $z$ permutes the vertices cyclically. Put
\[
d_Z(U)=\min_k\|U-z^k\|_F,\qquad r_N=\min_{k\ne0}\|z^k-\mathbf 1\|_F=\sqrt N\,|1-e^{2\pi i/N}|.
\]
$d_Z$ is conjugation invariant, so it is a function of the alcove point, and it vanishes exactly at the vertices. On $\{d_Z(U)<r_N/2\}$ the nearest vertex $\zeta(U)\in\Z_N$ is unique and conjugation invariant. Hence the label $\zeta(U_p)$ of a plaquette does not depend on its base point.

\begin{lemma}[Quantized labels form a cocycle]\label{lem:alcove}
Let $c$ be a $3$-cube whose six faces satisfy $d_Z(U_f)\le\delta$ with $6\delta<r_N$, hence also $\delta<r_N/2$. Then $\prod_{f\subset\partial c}\zeta(U_f)^{\pm1}=1$, with the orientations induced by $\partial c$. On any region where every plaquette has $d_Z<r_N/6$, the labels form a closed $\Z_N$-valued $2$-cochain. This is a gauge-invariant lattice vortex surface, with no centre projection.
\end{lemma}
\begin{proof}
Write $U_f=\zeta_fW_f$ with $\|W_f-\mathbf 1\|_F=d_Z(U_f)$. The lattice Bianchi identity says that a product of the six face holonomies, each conjugated by a path to a common base point and with the induced orientation, is $\mathbf 1$. Central factors pass through conjugations, so $\prod\zeta_f^{\pm1}=(\prod W_f')^{-1}$, with $W_f'$ conjugates of $W_f^{\pm1}$. By telescoping and unitarity, $\|\prod W_f'-\mathbf 1\|_F\le\sum\|W_f-\mathbf 1\|_F\le6\delta<r_N$, which leaves only the trivial central element.
\end{proof}

\begin{remark}[One convex function per depth, and what does not collapse]\label{rem:collapse}
\textup{(i)} \emph{The twist hypotheses are slopes of one convex function.} For each depth $k$ let $f_k(\lambda)=\log\E[e^{-\lambda Y_k}]$. By the tower property, $f_k(1)=\log z_Q$ at every $k$ (Theorem~\ref{thm:exact}). By convexity, $f_k'(0)\le\log z_Q\le f_k'(1)$, and the tilted law at $\lambda=1$ is the twisted law. A lower bound on $z_Q$ is therefore an upper bound on a cost at $\lambda=0$, restricted to an event: $\log z_Q\ge\log\mu(A)-\E[Y_k\mid A]$. This is Hypothesis~\ref{lem:31} and \hlink{cond:M}{(M)}. An upper bound on $z_Q$, the minoration behind the area law and the tension, is a lower bound on the twisted mean of the cost. This is $\mathsf T_E$ and the first-moment reduction (Lemma~\ref{lem:GMCend}, Proposition~\ref{prop:bridge1}). Every twist hypothesis of the paper is one of these two endpoint inequalities at some depth $k$ and on some event. They differ only in $k$ and in the event.

\textup{(ii)} \emph{What does not collapse into it.} The Dobrushin margin (W1), the fibre-mixing bounds (FM$_k$) and (Q$_*$), the margins of $\mathsf T_D$, the covariance decay of the sources of Lemma~\ref{lem:sources}, and the large-curvature complement of Proposition~\ref{prop:sepbox} are statements about influences, mixing and geometry. They are not bounds on $f_k$, and they remain separate inputs.

\textup{(iii)} \emph{No global concavity on configurations.} The concave object is $-f_k$, a function of $\lambda$. The twist increment $\sum_p\Re\operatorname{Tr}((1-z)U_p)$ is a non-constant smooth function on a compact group, so by Lemma~\ref{w:lem:hessneg} applied to it and to its negative, it is neither convex nor concave globally. The statement before Hypothesis~\ref{lem:31} that it is ``concave globally on $SU(N)$'' is incorrect, and the convexity used there holds only near $\mathbf 1$.

\textup{(iv)} \emph{The alcove distance as the coarse norm.} $d_Z$ enters three places already. It is the factor in the commutator bound of Remark~\ref{rem:secvar}\textup{(iv$'$)}. It vanishes on the plaquettes where the twist Hessian of Remark~\ref{rem:twistsecvar} has no commutator part. Through Lemma~\ref{lem:alcove}, it quantizes plaquette holonomies into $\Z_N$ vortex surfaces. Applied to coarse plaquette holonomies built from the $V_b$, it gives the coarse version: a coarse plaquette with $d_Z<r_N/6$ carries a well-defined flux label, and the labels are closed. Goodness, the vortex labels and the twist act on the same alcove at different vertices, and the twist moves between vertices by a symmetry of the alcove. That a measure concentrates near the vertices, uniformly in $a$, is not proved.
\end{remark}

\section{Constrained 19-path fibre: Gram operator, Jacobian, influence, and the charged spanning estimate}\label{fa:sec}
\begingroup\emergencystretch=3em

This section records results added on 4 December 2026 to the constrained-fibre analysis of \S\ref{w:sec:stencil}. It completes Proposition~\ref{w:prop:coarea} and Remark~\ref{rem:condmech}, It states the charged spanning consequence of \hlink{w:hyp:P2}{(P2)} with its hypotheses. It also fixes the support convention of \hlink{w:hyp:P2}{(P2)} from the source, gives explicit disk fillings for the $19$ paths, and separates what is proved about the centre covariance of the marked $19$-path field from the open lift to polymer activities. No existing theorem is altered. Labels: \emph{proved} (proved here), \emph{computer-certified} (numerical, not a proof), \emph{conditional}, \emph{cited} (earlier statements of the paper, not re-checked here), \emph{open}.

\subsection{Setting and metric convention}
For $g=(g_1,\dots,g_{19})\in SU(2)^{19}$ put $A=\frac1{19}\sum_kg_k$, $r=|A|$, and, where $r>0$, $\Phi=A/r$. This is the polar map $\Pi$ applied to the average. For $V\in S^3$ let $\mathcal F_V=\{g:\ A\in\mathbb R_{>0}V\}$, let $P_{V^\perp}$ be the projection onto $V^\perp\subset\mathbb R^4$, and let $G=\sum_kg_kg_k^{*}$, identified with a real $4\times4$ matrix via $SU(2)\cong S^3\subset\mathbb H\cong\mathbb R^4$.

\emph{Metric.} The manuscript uses the bi-invariant metric $\langle X,Y\rangle=-\operatorname{Tr}XY$ on $\mathfrak{su}(2)$ (\S\ref{w:sec:setting}). On $SU(2)$ this is twice the round metric of the unit sphere $S^3$. The source $SU(2)^{19}$ and the target $SU(2)$ carry the same scale, so the operator $D\Phi D\Phi^*$ and its eigenvalues do not depend on the scale. The volume constant does. With the Hilbert--Schmidt volume $\operatorname{vol}_{HS}(SU(2))=4\sqrt2\,\pi^2$, the fibre normalization below is $(4\sqrt2\pi^2)^{18}$, not $(2\pi^2)^{18}$.

\subsection{Gram operator and spectral bounds}
\begin{proposition}[Gram operator of the polar map]\label{fa:prop:gram}
For every $g$ with $r>0$, with $M:=Q(19I-G)Q^{T}$ and $Q$ a $3\times4$ orthonormal basis of $V^\perp$,
\[
D\Phi\,D\Phi^{*}=\frac1{361\,r^2}\,M .
\]
\end{proposition}
\begin{proof}
The tangent space is $\bigoplus_kg_k^\perp$. Since $\Phi=A/|A|$, $D\Phi(Y)=\frac1rP_{V^\perp}DA(Y)$ with $DA(Y)=\frac1{19}\sum_kY_k$, so $D\Phi(Y)=\frac1{19r}P_{V^\perp}\sum_kY_k$. The adjoint is $D\Phi^*(w)=\frac1{19r}\big(P_{g_k^\perp}P_{V^\perp}w\big)_k$ with $P_{g_k^\perp}=I-g_kg_k^{T}$. Composing gives the formula.
\end{proof}

\begin{proposition}[Spectral bounds, rank, and Jacobian]\label{fa:prop:spec}
For every $g$ with $r>0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $\max(1,19r^2)\,I_3\preceq M\preceq 19\,I_3$;
\item $\max\!\big(\tfrac1{361r^2},\tfrac1{19}\big)\,I_3\preceq D\Phi D\Phi^*\preceq\tfrac1{19r^2}\,I_3$; in particular $\tfrac1{19^2r^2}I_3\preceq D\Phi D\Phi^*\preceq\tfrac1{19r^2}I_3$ and $\operatorname{rank}D\Phi=3$;
\item $J_\Phi:=\sqrt{\det D\Phi D\Phi^*}=\sqrt{\det M}/(19^3r^3)$, and
\[
19^{3/2}\,r^3\ \le\ J_\Phi^{-1}\ \le\ \frac{19^3r^3}{\max(1,19r^2)^{3/2}}\ \le\ \min\big(19^3r^3,\ 19^{3/2}\big).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The upper bound holds since $G\succeq0$. For the lower bound let $w\in V^\perp$ be a unit vector, $a_k=\langle g_k,V\rangle$, $c_k=\langle g_k,w\rangle$.
\emph{Bound $19r^2$.} Since $V$ and $w$ are orthonormal and $|g_k|=1$, $c_k^2+a_k^2\le1$. Since $\sum_ka_k=\langle 19A,V\rangle=19r$, Cauchy--Schwarz gives $\sum_ka_k^2\ge19r^2$. Hence $w^T(19I-G)w=19-\sum_kc_k^2\ge\sum_ka_k^2\ge19r^2$.
\emph{Bound $1$.} Since $\sum_kc_k=\langle 19A,w\rangle=0$ and $|c_k|\le1$, the convex function $\sum c_k^2$ attains its maximum on $\{|c_k|\le1,\sum c_k=0\}$ at a vertex, where there are nine $+1$, nine $-1$ and one $0$. So $\sum c_k^2\le18$ and $w^T(19I-G)w\ge1$.

(ii) Follows from (i) and Proposition~\ref{fa:prop:gram}; the rank is $3$ since $M\succ0$.

(iii) From (ii), $\det M\in[\max(1,19r^2)^3,\,19^3]$, and $J_\Phi=\sqrt{\det M}/(19^3r^3)$.
\end{proof}

\begin{lemma}[Pair agreements determine the polar radius]\label{fa:lem:xnor}
For $g\in SU(2)^{19}$ put $c_{kl}=\tfrac12\operatorname{Tr}(g_kg_l^{-1})\in[-1,1]$. Then
\[
361\,r^2=19+\sum_{k\ne l}c_{kl},
\]
so $r\ge r_0$ if and only if the mean of $c_{kl}$ over the $342$ ordered pairs $k\ne l$ is at least $(361r_0^2-19)/342$. If the $g_k$ are the holonomies of paths with common initial and final points, every $c_{kl}$, and hence $r$, is gauge invariant, and $c_{kl}>0$ exactly when the loop holonomy $g_kg_l^{-1}$ is closer to $I$ than to $-I$.
\end{lemma}
\begin{proof}
Under $SU(2)\cong S^3\subset\mathbb H\cong\mathbb R^4$ the Euclidean inner product is $\langle g,h\rangle=\operatorname{Re}(g\bar h)=\tfrac12\operatorname{Tr}(gh^{*})$, and $h^*=h^{-1}$. Hence $361r^2=|\sum_kg_k|^2=\sum_{k,l}c_{kl}$, and $c_{kk}=1$. A gauge transformation acts by $g_k\mapsto h_xg_kh_y^{-1}$ with the same $h_x,h_y$ for all $k$, so $g_kg_l^{-1}\mapsto h_xg_kg_l^{-1}h_x^{-1}$ and the trace is unchanged. For a loop holonomy with rotation angle $\theta\in[0,\pi]$, $c=\cos\theta$, which is positive exactly when $\theta<\pi/2$.
\end{proof}
For the good set $r\ge\frac34$ of Remark~\ref{fa:rem:numerics} the condition reads: mean pair agreement at least $\frac{184.0625}{342}\approx0.538$. The parity of each pair, $\operatorname{sgn}c_{kl}$, is the centre-sign agreement of the two paths, and thin vortices threading the disk between two paths make it fail.

\begin{remark}[Numerical checks]\label{fa:rem:numerics}
\emph{Computer-certified, not a proof.} A fixed-radius minimization of $\lambda_{\min}(M)$ gives $2.20,\ 1.045,\ 1.010,\ 1.036$ at $r\approx0.30,\ 0.10,\ 0.03,\ 0.01$, and sampling on the good set $r\ge3/4$ gave $\lambda_{\min}\ge14.19$ (bound $19r^2\le10.7$ there). Random sampling of $2\cdot10^5$ configurations gave $\min(\lambda_{\min}-19r^2)\approx-4\cdot10^{-14}$, which is rounding error at the aligned equality case. These checks do not replace the proofs above.
\end{remark}

\begin{proposition}[Coarea normalization]\label{fa:prop:coarea}
For $f\ge0$ on $SU(2)^{19}$,
\begin{sloppypar}$\int f\,dg=\int_{SU(2)}dV\int_{\mathcal F_V}f\,J_\Phi^{-1}\,d\sigma_V$, and $\int_{\mathcal F_V}J_\Phi^{-1}\,d\sigma_V=c$ for every $V$, where $c=\operatorname{vol}(SU(2))^{18}$ in the metric of the convention above. The fibre-conditioned law is $\nu_V=J_\Phi^{-1}\sigma_V/c$.\end{sloppypar}
\end{proposition}
\begin{proof}
The first identity is the coarea formula. Left multiplication by $h\in SU(2)$ is an isometry with $\Phi(hg)=h\Phi(g)$ and $J_\Phi$ invariant; $SU(2)$ acts transitively, so the inner integral is independent of $V$. Taking $f=1$ gives $\operatorname{vol}(SU(2))\cdot c=\operatorname{vol}(SU(2))^{19}$.
\end{proof}

\subsection{Supports of the fibre conditionals}
\begin{proposition}[Supports]\label{fa:prop:support}
Fix $V$ and an environment $s=\sum_{k\notin B}g_k$ for a set $B$ of path indices.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt]
\item For $B=\{i\}$, the conditional law of $g_i$ is supported on at most two points of $S^3$ (roots of $t^2-2t\langle s,V\rangle+|s|^2-1=0$, $t=19r$), empty if $|P_{V^\perp}s|>1$. It is singular with respect to Haar. \emph{Definitional clarification.} For line 59, which introduces $t$ only through the quoted identity $t=19r$, set $t:=19|A|$ with $A=\frac1{19}\sum_kg_k$, so $t=|\sum_kg_k|$. The quadratic in item (a) is then a necessary existence condition on $g$, not a definition of $t$. This clarifies line 59 only. It does not reconcile other uses of $t$ elsewhere in this section, which are not checked here, and it is not a new theorem.
\item For $B=\{18,19\}$, the conditional law of $(g_{18},g_{19})$ is supported on $E_s=\{(a,b)\in S^3\times S^3:\ a+b\in-s+\mathbb R_{>0}V\}$, which is $3$-dimensional and depends on the environment only through $P_{V^\perp}s$.
\item For every proper block $B$, if two environments differ in $P_{V^\perp}s$ and both supports are nonempty, the two conditional laws are mutually singular, so their total variation distance is $1$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) With $t=19r$ the constraint reads $t^2-2t\langle s,V\rangle+|s|^2-1=0$, with discriminant $1-|P_{V^\perp}s|^2$. (b) The sum $a+b$ lies on the affine line $-s+\mathbb R_{>0}V$, determined by $P_{V^\perp}s$. (c) For proper $B$ the sum over $B$ lies on a line determined by $P_{V^\perp}s_{B^c}$. Distinct parallel lines are disjoint.
\end{proof}

\begin{remark}\label{fa:rem:relation}
Remark~\ref{rem:condmech} states the single-site case; Proposition~\ref{fa:prop:support}(c) extends it to proper blocks. This concerns the $19$ path holonomies of one block in their original coordinates. It is not the statement used in Theorem~\ref{w:thm:strongfiber}, which works in the product coordinates $\Omega_0$ of Proposition~\ref{w:prop:fibercoord}.
\end{remark}

\subsection{Coarse Dobrushin estimate on the block variables}
\begin{proposition}[Coarse influence, pointwise in $V$]\label{fa:prop:coarse}\emph{(proved, conditional on (a),(b))}
Let $V_b\in SU(2)$ be the coarse variable of a block $b$, with Haar reference. Given an environment $\mathrm{env}$ of the neighbouring blocks, the conditional law of $V_b$ has density proportional to
\[
Z_b(V;\mathrm{env})=\int_{\mathcal F_V}e^{-S(g;\mathrm{env})}\,J_\Phi^{-1}\,d\sigma_V .
\]
Assume: (a) the environment enters only through the fibre energies $S(\cdot;\mathrm{env})$; (b) goodness of the block is independent of the environment. If $\mathrm{env}$ and $\mathrm{env}'$ differ and $\Delta:=\sup_{g}\,|S(g;\mathrm{env})-S(g;\mathrm{env}')|$ over the good fibre, then for every $V$ the ratio $Z_b(V;\mathrm{env})/Z_b(V;\mathrm{env}')$ lies in $[e^{-\Delta},e^{\Delta}]$, and
\[
\mathrm{TV}\big(\mathcal L(V_b\mid\mathrm{env}),\mathcal L(V_b\mid\mathrm{env}')\big)\le\tanh(\Delta/2).
\]
With $\Delta\le228\beta$ (the bound $\kappa_b(W)\le228\beta$ of \S\ref{w:sec:stencil}) this gives $\tanh(114\beta)$ per neighbouring block.
\emph{Status: conditional.} The display is conditional on hypotheses (a) and (b) and on the identification of $\Delta$ with $\kappa_b(W)$. The latter is not established here: $\Delta$ is an oscillation of the energy $S$ over the good fibre, whereas $\kappa_b(W)$ in \S\ref{w:sec:stencil} bounds the log-ratio of bad-block probabilities across $W$. The constants agree; the objects need a separate Holley--Stroock-type step, which is not given. Accordingly $\tanh(114\beta)$ is not a proved per-neighbour bound in this section, and it does not by itself establish a Dobrushin summability bound for the block variables. \emph{Route status.} Summing the per-neighbour bound $\tanh(114\beta)$ over the $18$ neighbours counted in Theorem~\ref{thm:Dposition} gives a summable row only if $18\tanh(114\beta)<1$, that is, $\beta<\operatorname{atanh}(1/18)/114\approx4.9\times10^{-4}$. The route is therefore not available above this threshold, and it is not established below it. The window coupling $\beta_{k_c}=O(1)$ is not known to lie below the threshold. The bound itself is not refuted, and the status stays CONDITIONAL.
\end{proposition}
\begin{proof}
Let $u(V)=Z_b(V;\mathrm{env})/Z_b(V;\mathrm{env}')$. Since both integrals are over the same fibre with the same reference, $u(V)\in[m,M]$ with $m=e^{-\Delta}$, $M=e^{\Delta}$ for every $V$. The conditional densities are $p=Z_b(\cdot;\mathrm{env})/\int Z_b(\cdot;\mathrm{env})$ and $p'=Z_b(\cdot;\mathrm{env}')/\int Z_b(\cdot;\mathrm{env}')$, so $f:=p/p'=u/\bar u$, where $\bar u=\mathbb E_{p'}u\in[m,M]$. Thus $f\in[m/\bar u,\,M/\bar u]$ and $\mathbb E_{p'}f=1$. For $f$ in an interval $[\alpha,\beta']$ with mean $1$, the extremal bound is $\mathbb E|f-1|\le2(\beta'-1)(1-\alpha)/(\beta'-\alpha)$. With $\alpha=m/\bar u$, $\beta'=M/\bar u$ this equals $2(M-\bar u)(\bar u-m)/(\bar u(M-m))$. This is maximized at $\bar u=\sqrt{Mm}=1$, where it equals $2\tanh(\Delta/2)$. Hence $\mathrm{TV}=\tfrac12\mathbb E_{p'}|f-1|\le\tanh(\Delta/2)$.
\end{proof}

\begin{remark}\label{fa:rem:dobrushinScope}
Proposition~\ref{fa:prop:coarse} is a Dobrushin estimate for the coarse variables $V_b$, which are unconstrained. It is not an estimate for the fibre spec of Proposition~\ref{fa:prop:support}, which fails. The proof uses only the pointwise-in-$V$ bound on $Z_b$ and the sharp two-point extremal estimate; no cancellation of Jacobians in a global ratio is used.
\end{remark}

\subsection{Holley--Stroock on the fibre}
\begin{proposition}[Holley--Stroock]\label{fa:prop:HS}\emph{(proved; the reference constant is open)}
With $\nu_V$ as above and $\mu_{W,V}\propto e^{-S}\nu_V$,
$C_P(\mu_{W,V})\le e^{\osc_{\mathcal F_V}S}\,C_P(\nu_V)$.
The argument uses $\operatorname{Var}_\mu f\le(\sup d\mu/d\nu)\operatorname{Var}_\nu f$ and $\mathcal D_\mu f\ge(\inf d\mu/d\nu)\mathcal D_\nu f$, so only $\sup/\inf$ of $d\mu/d\nu$ enters. With $\osc S\le228\beta$ the factor is $e^{228\beta}$. The constant $C_P(\nu_V)$ is open: $\nu_V$ has density $J_\Phi^{-1}\le19^{3/2}$ that vanishes like $r^3$ at $\{A=0\}$, and $\mathcal F_V$ is not closed in $SU(2)^{19}$: its closure meets $\{A=0\}$.
\end{proposition}

\subsection{The centre-covariance hypothesis and the charged spanning estimate}
\begin{remark}[Exact statement of \hlink{w:hyp:P2}{(P2)} and its norm]\label{fa:rem:P2}\emph{(cited)}
The following is the source text, with the quantifiers made explicit.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \textbf{\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}} (Definition~\ref{w:def:P1unif}; it was \hlink{w:hyp:P1}{(P1$'$)} when this audit was made). For $a\le a_*$ on the trajectory, every periodic $\Lambda$ with sides multiples of $\ell$, and every family of at most two $F_1,F_2\in\mathcal A$ with complex sources satisfying $\sum_{i:\,\mathrm{supp}F_i\cap R(v)\ne\varnothing}|J_i|\,\|F_i\|_\infty\le r$ for every block $v$: $\log Z(J)=E_\Lambda+\sum_X\Phi(X;J)$, where $X$ runs over connected sets of blocks of $\Lambda_\ell$, $E_\Lambda$ does not depend on $J$, $\Phi(X;\cdot)$ is analytic and depends only on the links of $R(X)$ and on the $J_i$ with $\mathrm{supp}F_i\cap R(X)\ne\varnothing$, and $\sup_J\sum_{X\ni v}|\Phi(X;J)|e^{b|X|}\le a_0$, the supremum over sources satisfying the budget. The constants $a_0,b,r$ are independent of $a$ and of the torus.
\item \textbf{\hlink{w:hyp:P2}{(P2)}} (\S\ref{w:sec:rg}). For every $X$ and every $m\in C^1(\Lambda;\mathbb Z_N)$ with $\delta m=0$ on all plaquettes of $R(X)$,
\[
\Phi\big(X;(z^{q_i(m)}J_i)_i\big)=\Phi(X;J),\qquad q_i(m)=\text{phase exponent of }F_i\text{ under }U\mapsto z^mU .
\]
\item \textbf{Charged part} (\S\ref{w:sec:rg}).
\[
\Phi^{\mathrm{ch}}(X;J)=\Phi_{\mathrm{fr}}(X;J)-N^{-1}\sum_{s\in\mathbb Z_N}\Phi_{\mathrm{fr}}(X;z^sJ)=\sum_{j\not\equiv0}J^j\Phi_j(X).
\] The neutral part is $\Phi_{\mathrm{fr}}-\Phi^{\mathrm{ch}}$ (not named in the source).
\item \textbf{Block activity} (\S\ref{w:sec:stencil}). $a'(V)=\int_{\mathcal F(V)}K(V,d\xi)\mathcal A(V,\xi)$; Ward identity $a'(V^m)=\kappa_\partial(m)\chi(m)a'(V)$ under (K1)--(K4). Corollary~\ref{w:cor:ward} verifies (K1)--(K3) with $\kappa_\partial\equiv1$ for the conditional block kernels given $W$ when all strip fluxes vanish; the lift to the activities of a connected expansion is not verified (Remark~\ref{fa:rem:lift}).
\item \begin{sloppypar}\noindent \textbf{Activity norm (ES)} (\S\ref{w:sec:FS}). For finite families with $\|F_i\|_\infty\le1$ and $\sup_B\sum_{i:S(F_i)\ni B}|J_i|e^{\kappa|S(F_i)|}\le r$: $\log\int e^{-H_\Psi+\sum J_iF_i}=E_\Lambda+\sum_Y\Phi(Y;J)$ with $\sup_v\sum_{Y\ni v}\sup_J|\Phi(Y;J)|e^{b|Y|}\le a_0$. (ES) does not contain \hlink{w:hyp:P2}{(P2)}.\end{sloppypar}
\end{itemize}
Source status: the names $N_{\ell,a,\Lambda}$ and $\mathrm{ChargedActivity}$ do not occur in the source. The statement of Theorem~\ref{w:thm:A} is reconstructed from its proof. The convention for ``plaquettes of $R(X)$'' is not stated in the hypothesis itself; Remark~\ref{fa:rem:convention} fixes it from the proofs that use it. \hlink{w:hyp:P2}{(P2)} is exact for the bare Wilson action; at physical scale $\ell$ it is an open hypothesis.
\end{remark}

\begin{proposition}[Charged spanning estimate]\label{fa:prop:spanning}\emph{(conditional on \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} and \hlink{w:hyp:P2}{(P2)} at scale $\ell$)}
Let $C=\partial D$ be a planar loop of area $A$ in a $(\mu,\nu)$-plane of the torus, with $A'=\min(A,L_\mu L_\nu-A)$, and let $R$ be a representation of $N$-ality $k\not\equiv0\pmod N$. Then
\[
\big|\langle W_R(C)\rangle\big|\le r^{-1}\big(c|C|/\ell+1\big)\,a_0\,e^{-(b/\ell^2)A'},
\]
where $c$ bounds the number of blocks of side $\ell$ meeting a unit-length piece of $C$.
\end{proposition}
\begin{proof}
\emph{Step 1 (one-point function).} Since $Z(J)=\int e^{-S+JW_R(C)}$, \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} gives
\[
\langle W_R(C)\rangle=\partial_J\log Z(J)\big|_{J=0}=\sum_X\partial_J\Phi(X;0).
\] Here $\Phi(X;\cdot)$ depends on $J$ only if $R(X)$ meets $\mathrm{supp}\,W_R(C)$, so only such $X$ contribute.
\emph{Step 2 (centre substitution).} Let $\gamma$ be any dual path from a fine face $f$ inside $D$ to a fine face $g$ outside $D$, with $\bar m$ and $m=\mathrm{pr}^*\bar m$ as in Theorem~\ref{w:lem:dualpath}. Then $\delta m$ is supported on plaquettes projecting onto $f$ or $g$, and $\langle m,C\rangle=1$. If the projection of $R(X)$ misses $f$ and $g$, then $\delta m=0$ on $R(X)$. Differentiating the identity of \hlink{w:hyp:P2}{(P2)} once at $J=0$ (Lemma~\ref{w:lem:centralcancel}(i)) gives $(z^k-1)\partial_J\Phi(X;0)=0$, so $\partial_J\Phi(X;0)=0$, since $z^k\neq1$.
\emph{Step 3 (support).} Step 2 applies to every pair $(f,g)$ with $f$ inside and $g$ outside $D$. So if the projection of $R(X)$ missed one inside face and one outside face, $X$ would be killed. Hence every $X$ with $\partial_J\Phi(X;0)\ne0$ projects onto every fine face inside $D$, or onto every face outside $D$. Each block of side $\ell$ projects onto area $\ell^2$, so $|X|\ge A'/\ell^2$.
\emph{Step 4 (summability).} Cauchy's formula in integral form on $|J|=r$, Fubini and the bound of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} give $\sum_{X\ni v}|\partial_J\Phi(X;0)|e^{b|X|}\le r^{-1}a_0$ for each block $v$. Summing over the at most $c|C|/\ell+1$ blocks meeting $C$, and using $e^{b|X|}\ge e^{bA'/\ell^2}$ on surviving $X$, gives the bound.
\end{proof}
\noindent Under \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} the same steps give Theorem~A(c), with the same area rate and prefactor $r^{-1}a_0(K^2e^b)^{n_C}$.

\begin{remark}[What the estimate controls]\label{fa:rem:controls}
The argument controls: (i) each individual $\partial_J\Phi(X;0)$, which vanishes identically for non-spanning $X$; (ii) sums over families $\{X\ni v\}$, through the norm in \hlink{w:hyp:P1}{(P1$'$)}; (iii) the one-point function $\langle W_R(C)\rangle$. The exponential rate comes only from the norm summed over families. Individual terms carry no exponential decay in $A'$ on their own. Covariances are controlled by the same mechanism through the mixed derivative $\partial_{J_F}\partial_{J_G}\log Z$; this gives the flux bound of \S\ref{w:sec:main} with $|\mathsf X|\ge L_3(t-a)/\ell^2$.
\end{remark}

\subsection{Support conventions, disk fillings and the marked field}
This subsection records the results of an audit of how \hlink{w:hyp:P2}{(P2)} interacts with the $19$-path construction. It proves what can be proved from the definitions of \S\ref{w:sec:stencil}, and it isolates the step that remains open.

\begin{remark}[The plaquette convention in \hlink{w:hyp:P2}{(P2)}]\label{fa:rem:convention}\emph{(cited; the reading is forced by the proofs)}
In \hlink{w:hyp:P2}{(P2)}, ``plaquettes of $R(X)$'' must mean plaquettes \emph{contained} in $R(X)$, that is, all four of whose links lie in $R(X)$. This is the reading used where \hlink{w:hyp:P2}{(P2)} is proved: in Definition~\ref{w:def:haarlocal} the plaquette factors are indexed by sets $P_{X,\alpha}$ of plaquettes all of whose links lie in $R(X)$, and the proof of Theorem~\ref{w:thm:LOCtoP2} uses that every plaquette argument lies in $R(X)$. Lemma~\ref{w:lem:centralcancel} needs only this reading, since $\delta m$ is evaluated on plaquettes whose links the activity depends on. In addition, \hlink{w:hyp:P2}{(P2)} is stated for every $X$, but the expansion of \hlink{w:hyp:P1}{(P1$'$)} runs over connected $X$ and Lemma~\ref{w:lem:centralcancel} assumes connectedness. The smallest amendment is to read \hlink{w:hyp:P2}{(P2)} as: \emph{for every connected $X$ and every $m$ with $\delta m=0$ on every plaquette contained in $R(X)$}. No result of the paper uses more.
\end{remark}

\begin{remark}[Two definitions of $R_b$]\label{fa:rem:Rb}\emph{(cited)}
Two different sets are called $R_b$ in \S\ref{w:sec:stencil}. Definition~\ref{w:def:blockevent} sets $R_b=\{\text{plaquettes of }Q_b\}\cup\bigcup_{c\in\mathcal C_b}T_c$, with $Q_b=x+[-2,L+2]\hat\mu\times[-3,3]^3_\perp$. Proposition~\ref{w:prop:localcov} uses the strips of $T_b$ together with the plaquettes containing a selected link of $b$. The second set is contained in the first. It is the region on which Proposition~\ref{w:prop:localcov} needs $\delta m=0$, and it is not the support of the full fibre energy, which involves all plaquettes of $Q_b$ that contain an interior link. Where a support closure of an activity is needed, the first definition is the relevant one. Every plaquette of $Q_b$ lies within $\ell^\infty$-distance $L+2$ of $\{x,x+L\hat\mu\}$, and every plaquette of a tube $T_c$, $c\in\mathcal C_b$, within distance $L+1$ of the endpoint of $c$ that it shares with $b$. So the first set lies within $d_0=3L+6$ (fine units) of the region of any block containing $x$ or $x+L\hat\mu$. This is a sufficient bound, not a minimal one.
\end{remark}

\begin{lemma}[Selected links, verified]\label{fa:lem:selected}\emph{(proved; restates Lemma~\ref{w:lem:privfactor}(i) with its proof)}
Let $L\ge6$ and let the selected link of $(b,r)$ sit at height $k_{b,r}=k_0+(|r|_1\bmod2)$ with $2\le k_0<k_0+1\le L-3$. Then no plaquette contains two selected links.
\end{lemma}
\begin{proof}
A plaquette contains two parallel links at transverse distance $1$ and at the same longitudinal coordinate. Two selected links of the same bond lie on lines $r,r'$ with $|r-r'|_\infty\le2$. If $|r-r'|_1=1$, then $|r|_1$ and $|r'|_1$ have different parity, so the heights differ by $1$ and the links lie at different longitudinal coordinates. If $|r-r'|_1\ge2$, the lines are not at transverse distance $1$. For distinct parallel bonds, either the bonds are transversally displaced, and their lines are at transverse distance at least $L-2\ge4$, or they are longitudinally displaced. In the second case their selected links have longitudinal coordinates in $[2,L-2]$ measured from different coarse sites, so these coordinates differ by at least $4$; this covers lines that are collinear or transversally adjacent. Finally, let $e$ be a selected $\hat\mu$-link of $b$ and $e'$ a selected link of a bond in a direction $\hat\nu\ne\hat\mu$. A plaquette containing $e$ and a $\hat\nu$-link has $\hat\mu$-coordinates in $[k,k+1]\subset[2,L-2]$ modulo $L$, measured from the coarse lattice. Every link of a line of a $\hat\nu$-bond lies at $\hat\mu$-coordinate in $\{-1,0,1\}$ modulo $L$. These sets are disjoint for $L\ge6$.
\end{proof}

\begin{lemma}[Explicit disk fillings of the $19$ paths]\label{fa:lem:fillings}
For $b=(x,x+L\hat\mu)$ and $r\in S_\mu$, let $S(u,u')$ denote the strip of $L$ plaquettes between the lines $x+u+[0,L]\hat\mu$ and $x+u'+[0,L]\hat\mu$, for $|u-u'|_1=1$. Put
\[
\Sigma_{b,0}=0,\qquad \Sigma_{b,s\hat\nu}=S(0,s\hat\nu),\qquad \Sigma_{b,s\hat\nu+t\hat\rho}=S(0,s\hat\nu)+S(s\hat\nu,s\hat\nu+t\hat\rho)\ \ (\nu<\rho),
\]
oriented so that $\partial\Sigma_{b,r}=\gamma_{b,r}-\gamma_{b,0}$ as $1$-chains. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item every $\Sigma_{b,r}$ is supported in the tube $T_b$, at transverse $\ell^\infty$-distance at most $1$ from the line of $b$; the $18$ strips of $T_b$ are used, with $\sum_r|\Sigma_{b,r}|=6L+12\cdot2L=30L$ counted with multiplicity and $|T_b|=18L$ distinct plaquettes;
\item for every $m\in C^1(\Lambda;\Z_N)$, $\langle m,\gamma_{b,r}\rangle-\langle m,\gamma_{b,0}\rangle=\langle\delta m,\Sigma_{b,r}\rangle$;
\item if $\delta m=0$ on $T_b$, all $19$ phases $\langle m,\gamma_{b,r}\rangle$ are equal to $q_b:=\langle m,\gamma_{b,0}\rangle$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For $r=s\hat\nu$, the path $\gamma_{b,r}$ steps from $x$ to $x+s\hat\nu$, runs $L$ steps along $\hat\mu$, and steps back. The boundary of $S(0,s\hat\nu)$ consists of the two lines and the two transverse unit edges at the ends, which are exactly the transverse steps of $\gamma_{b,r}$. So $\partial S(0,s\hat\nu)=\gamma_{b,r}-\gamma_{b,0}$ with the stated orientation. For $r=s\hat\nu+t\hat\rho$, the path steps along $\hat\nu$ and then $\hat\rho$, and returns by the reverse steps. Hence $\gamma_{b,r}-\gamma_{b,s\hat\nu}=\partial S(s\hat\nu,s\hat\nu+t\hat\rho)$: the steps along $\hat\nu$ at the base and the top cancel between the two paths. Adding the two identities gives $\partial\Sigma_{b,r}=\gamma_{b,r}-\gamma_{b,0}$. The strips $S(0,\pm\hat\nu)$ and $S(s\hat\nu,s\hat\nu+t\hat\rho)$ are precisely the $6+12$ strips defining $T_b$ (\S\ref{w:sec:stencil}). (ii) is $\langle m,\partial\Sigma\rangle=\langle\delta m,\Sigma\rangle$. (iii) follows from (i) and (ii).
\end{proof}

\begin{proposition}[Marking invariance and the fine-loop phase]\label{fa:prop:marking}
Let $m\in C^1(\Lambda;\Z_N)$ with $\delta m=0$ on $T_b$, and let $S_mU=z^mU$ linkwise.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item With $w_r=g_{b,0}^{-1}g_{b,r}$, the goodness condition of $b$ is a function of $(w_r)_{r\in S_\mu}$ alone, and $w_r(S_mU)=w_r(U)$. Hence $\mathbf 1_{\{b\text{ bad}\}}\circ S_m=\mathbf 1_{\{b\text{ bad}\}}$, and $\widehat V_b\circ S_m=z^{q_b}\widehat V_b$ on $\{b\text{ good}\}$.
\item For a fine Wilson loop of $N$-ality $k$, $W_R(C;S_mU)=z^{k\langle m,C\rangle}W_R(C;U)$ pointwise, whatever the marking of the bonds that $C$ traverses.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Goodness is $|A_b-g_{b,0}|\le\delta_N$ (Proposition~\ref{w:prop:localcov}(ii)), and $A_b-g_{b,0}=g_{b,0}\big(\frac1{19}\sum_rw_r-\mathbf 1\big)$. Left multiplication by a unitary preserves the Hilbert--Schmidt norm. By Lemma~\ref{fa:lem:fillings}(iii), $g_{b,r}(S_mU)=z^{q_b}g_{b,r}(U)$ for every $r$, so each $w_r$ is unchanged. The statement on $\widehat V_b$ is $\Pi(z^qA)=z^q\Pi(A)$ (Proposition~\ref{w:prop:localcov}(i)). (ii) Central phases factor out of ordered products of links, and $\rho_R(z^j\mathbf 1)=z^{kj}$.
\end{proof}

\begin{remark}[Scope of the convention for $\star$-bonds]\label{fa:rem:star}
Theorem~\ref{w:thm:exhaustive} assumes that $F$ is a function of the marked field and is unchanged on bonds marked $\star$. That hypothesis is correct as stated, but it covers only functions of $\widehat V$. A fine Wilson loop through a bad bond is not such a function, and by Proposition~\ref{fa:prop:marking}(ii) it keeps its phase on bad bonds. Since $\{b\text{ bad}\}$ is $S_m$-invariant under the hypothesis of Proposition~\ref{fa:prop:marking}, the integrand $W_R(C)\,\mathbf 1_{\{\text{marking}=\sigma\}}$ transforms pointwise with the same phase $z^{k\langle m,C\rangle}$. Expectations under $\mu$ acquire in addition the positive weight $e^{-\Delta S_m}$ of Theorem~\ref{w:thm:exhaustive}(i). Only the plaquette-holonomy representation of $\mathbf 1_{\{b\text{ bad}\}}$ is not established: the non-abelian Stokes form of $w_r$ (proof of Lemma~\ref{w:lem:tube}) involves path conjugators as well as plaquette holonomies.
\end{remark}

\begin{lemma}[Covering bound with an enlarged support]\label{fa:lem:cover}
Let the blocks have side $L$ in fine units, so $\ell=La$, and let $d\ge0$ be an integer. Suppose $X$ is such that, for every pair of fine faces $f$ inside $D$ and $g$ outside $D$, the $d$-neighbourhood $R^d(X)$ of $R(X)$ projects onto $f$ or onto $g$. Then $R^d(X)$ projects onto all of $D$ or onto all of its complement in the $(\mu,\nu)$-torus, and
\[
|X|\ \ge\ \frac{A'}{(L+2d)^2}\quad\text{(fine units)},\qquad\text{equivalently}\qquad |X|\ \ge\ \frac{A'_{\mathrm{phys}}}{\ell^2\,(1+2d/L)^2}.
\]
For $d=d_0=3L+6$ and $L\ge6$ this gives $|X|\ge A'_{\mathrm{phys}}/(81\,\ell^2)$.
\end{lemma}
\begin{proof}
If $R^d(X)$ missed a face inside and a face outside, the hypothesis would fail for that pair. The $d$-neighbourhood of one block projects onto at most $(L+2d)^2$ fine faces. For $d=3L+6$, $(1+2d/L)^2=(7+12/L)^2\le81$ when $L\ge6$.
\end{proof}

\begin{remark}[Consequence for the spanning estimate, and the torus]\label{fa:rem:coverconseq}\emph{(conditional)}
If \hlink{w:hyp:P2}{(P2)} holds with $R(X)$ replaced by $R^{d}(X)$, Step 2 of Proposition~\ref{fa:prop:spanning} gives the hypothesis of Lemma~\ref{fa:lem:cover}. With \hlink{w:hyp:P1}{(P1$'$)}, the bound of Proposition~\ref{fa:prop:spanning} then holds with $b$ replaced by $b/(1+2d/L)^2$. The enlargement costs a constant factor in the area coefficient, not a perimeter term, so the coefficient stays positive for every loop. On the torus, $A'=\min(A,L_\mu L_\nu-A)$ accounts for the complementary spanning surface. For a loop with winding number $w\ne0$ in its $(\mu,\nu)$-torus, the pullback of a dual cycle gives a cochain $m$ with $\delta m\equiv0$ and $\langle m,C\rangle=w$. If $kw\not\equiv0\pmod N$, \hlink{w:hyp:P2}{(P2)} applies to every $X$ and gives $\langle W_R(C)\rangle=0$. This is the global centre symmetry, not an area law. If $kw\equiv0\pmod N$, which can happen for composite $N$, neither argument applies.
\end{remark}

\begin{remark}[What is proved about the lift to activities, and what is not]\label{fa:rem:lift}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item \emph{Proved, source.} Given $W$, the marked variables are conditionally independent across bonds (Proposition~\ref{w:prop:marked}, using Lemma~\ref{fa:lem:selected}). The conditional block kernels are centre covariant (Proposition~\ref{w:prop:localcov}), and the bad probabilities are invariant. All interaction between bonds is carried by the marginal law $\mu_W$ of $W$.
\item \emph{Proved, here.} Lemma~\ref{fa:lem:fillings} makes the flatness hypothesis of Proposition~\ref{w:prop:localcov} explicit: $\delta m=0$ on $T_b$ suffices for the common phase. Proposition~\ref{fa:prop:marking} extends the covariance to the marking and to fine loops through $\star$-bonds.
\item \emph{Not an identity.} The sector integrals $Z_\sigma(J)=\int_{\mathcal R_\sigma}e^{-S+JW_R(C)}dU$ are not centre invariant for a contractible $C$ with nonzero charge. Theorem~\ref{w:thm:exhaustive}(i) gives $\E_\mu[F]=\E_\mu[(F\circ S_m)e^{-\Delta S_m}]$, and $\Delta S_m\ne0$ on the plaquettes where $\delta m\ne0$. Covariance is an activity-level statement only.
\item \emph{Open.} A connected-activity representation of $\mu_W$, together with the marking, whose activities are supported in a bounded enlargement of $R(X)$ and satisfy \hlink{w:hyp:P2}{(P2)} there. This is (LOC$^{\mathrm c}_\ell$) of Definition~\ref{w:def:haarlocal}, and its convergence is (BB$_\ell$). A formal Ursell expansion is not a convergent one, and neither finite range nor smallness of the single-bond bad probabilities gives \hlink{w:hyp:P1}{(P1$'$)}.
\item \emph{Group scope.} Lemmas~\ref{fa:lem:selected}, \ref{fa:lem:fillings}, \ref{fa:lem:cover} and Proposition~\ref{fa:prop:marking} hold for every $SU(N)$. Propositions~\ref{fa:prop:gram}--\ref{fa:prop:coarea} are $SU(2)$ results; the corresponding $SU(N)$ fibre has codimension $N^2-1$, and its Gram and coarea bounds are open beyond the bounds of \S\ref{w:sec:stencil}.
\end{enumerate}
\end{remark}

\subsection{Status}
\begin{remark}[Status]\label{fa:rem:status}
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{Proved:} Propositions~\ref{fa:prop:gram}, \ref{fa:prop:spec}, \ref{fa:prop:coarea}, \ref{fa:prop:support}, \ref{fa:prop:HS} ($SU(2)$); the spectral lower bound $\max(1,19r^2)$ and the rank $3$ for $A\ne0$. Lemmas~\ref{fa:lem:selected}, \ref{fa:lem:fillings}, \ref{fa:lem:cover} and Proposition~\ref{fa:prop:marking} ($SU(N)$).
\item \emph{Fixed from the source:} the plaquette convention and the connectedness amendment of \hlink{w:hyp:P2}{(P2)} (Remark~\ref{fa:rem:convention}); the relation between the two sets called $R_b$ (Remark~\ref{fa:rem:Rb}).
\item \emph{Proved, conditional:} Proposition~\ref{fa:prop:coarse} (coarse influence $\tanh(\Delta/2)$) on hypotheses (a),(b); Proposition~\ref{fa:prop:spanning} on \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} at scale $\ell$; Remark~\ref{fa:rem:coverconseq} on \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} for $R^{d}(X)$.
\item \emph{Computer-certified:} the minimization and sampling checks of the spectral bounds.
\item \emph{Open:} \hlink{w:hyp:P2}{(P2)} at physical scale, equivalently the lift of Remark~\ref{fa:rem:lift}(iv); the Poincar\'e constant $C_P(\nu_V)$; fibre-internal mixing, which is not claimed; the plaquette-holonomy representation of the bad indicator (Remark~\ref{fa:rem:star}); the within-block conditioning question of Remark~\ref{fa:rem:relation}; hypotheses (a),(b) of Proposition~\ref{fa:prop:coarse} in the $\Omega_0$ form; the $SU(N)$ fibre Gram and coarea bounds; the constant $456$ in the covariance bound of \S\ref{sec:geomstruct}, to be re-derived against $e^{\osc}$; the spanning-cost bound $F(\Sigma)\ge\sigma|\Sigma|-C(\partial\Sigma)$ (\S\ref{sec:register}).
\end{itemize}
\end{remark}

\subsection{Fibre geometry: further facts and limits}\label{fa:sec:further}

\begin{remark}[One-link degeneracy is not a degeneracy of $D_b$]\label{fa:rem:onelink}
Take $W_1=\operatorname{diag}(e^{i\pi/4},e^{3i\pi/4})$, $W_2=W_1^*$ and $W_3=\dots=W_{19}=I$. Then $\sum_rW_r=\operatorname{diag}(17+\sqrt2,17-\sqrt2)$, so $P_b\ge\frac{17-\sqrt2}{19}I$. The one-link derivative $D_{U_{e_1}}Q_b$ is singular when $\theta_1+\theta_2=\pi$, as here. The full 19-path derivative is not singular: $D_bD_b^*\ge\frac1{19}$ by Proposition~\ref{w:prop:gram}(ii). A singularity criterion for one link must not be applied to $D_b$.
\end{remark}

\begin{remark}[No single-link transfer between centre sectors]\label{fa:rem:onelinktransfer}
Let a link $e$ lie on exactly one path $\gamma_{b,1}$, and fix all other links so that $g_{b,r}=W$ for $r\ne1$, with $W\in SU(N)$. As $U_e$ ranges over $SU(N)$, $g_{b,1}=WV$ with $V$ ranging over $SU(N)$, and $A_b=W(18+V)/19$. The matrix $18+V$ is normal with eigenvalues $18+e^{i\theta_j}$, so its unitary polar factor has eigenphases $\varphi_j=\arg(18+e^{i\theta_j})$, with $|\varphi_j|\le\arcsin\frac1{18}$. After the determinant normalisation the eigenphases of $W^{-1}Q_b$ lie in $[-c,c]$, $c=2\arcsin\frac1{18}\approx0.111$. A central translate by $z=e^{2\pi ik/N}\ne1$ shifts every eigenphase by $2\pi k/N$ modulo $2\pi$, so for $N\le28$, where $2\pi/N>2c$, the set of values of $Q_b$ under single-link variations is disjoint from each of its central translates. Hence a map $\Phi_e^{-1}\circ\tau_z\circ\Phi_e$, with $\Phi_e\colon U_e\mapsto Q_b$, is not defined at such configurations: $\Phi_e$ is not onto $SU(N)$, and its image does not meet $z\cdot\mathrm{im}\,\Phi_e$. For $N=2$ the bound is sharp: the rotation angle of $W^{-1}Q_b$ is at most $\arcsin\frac1{18}\approx3.18^\circ$ (\textbf{COMPUTED} check). Configurations with the other $18$ paths aligned are the typical ones at large $\beta$, so a centre-sector transfer must change links on several paths of the bond.
\end{remark}

\begin{lemma}[Variation of a path word and of the polar map]\label{fa:lem:variation}
\textup{(i)} For $g=f_1\cdots f_n$ with $f_j=U_{l_j}^{\epsilon_j}$ and $S_{>j}=f_{j+1}\cdots f_n$, $g^{-1}\delta g=\sum_j\operatorname{Ad}(S_{>j}^{-1})(f_j^{-1}\delta f_j)$, with $f_j^{-1}\delta f_j=X_{l_j}$ if $\epsilon_j=+1$ and $-\operatorname{Ad}(U_{l_j})X_{l_j}$ if $\epsilon_j=-1$.
\textup{(ii)} At $A=I$, $d\Pi_I[\delta A]=\operatorname{skew}(\delta A)-\frac1N\operatorname{Tr}(\operatorname{skew}\delta A)\,I$, the projection of the skew part onto $\mathfrak{su}(N)$.
\end{lemma}
\begin{proof}
(i) $\delta g=\sum_jf_1\cdots f_{j-1}\,\delta f_j\,f_{j+1}\cdots f_n$; multiply on the left by $g^{-1}$. (ii) At $A=I$, $\delta(A^*A)^{-1/2}=-\frac12(\delta A+\delta A^*)$, so the unitary factor varies by $\operatorname{skew}(\delta A)$, and the determinant normalisation removes the trace.
\end{proof}

\begin{remark}[Gauge-horizontal directions]\label{fa:rem:horizontal}
If a fibre map $\Phi$ is invariant under interior gauge transformations $(h\cdot U)_{x,y}=h_xU_{x,y}h_y^{-1}$, then the directions $X_{x,y}(\phi)=\phi_x-\operatorname{Ad}(U_{x,y})\phi_y$, with $\phi=0$ at frozen vertices, lie in $\ker D\Phi$. For the fibre map of this section, invariance depends on the base-point and endpoint conventions and on whether the boundary data are gauge-invariant. It is not established, and if $\Phi$ is only covariant the inclusion can fail. One case is settled. Each $g_{b,r}$ is the holonomy of a path from the corner $x$ of $b$ to the corner $x+L\hat\mu$, so $g_{b,r}(h\cdot U)=h_xg_{b,r}(U)h_{x+L\hat\mu}^{-1}$. Hence every function of the averages $A_b(U)=\frac1{19}\sum_rg_{b,r}$ of \S\ref{w:sec:stencil}, in particular their polar projections, is invariant under every $h$ with $h=\mathbf 1$ at the block corners, and for such $h$ the inclusion holds. For $h$ that is not trivial at the corners, the block variables transform by conjugation at the corners, and the inclusion requires $\Phi$ to be invariant under that conjugation.
\end{remark}

\begin{proposition}[Cheeger constants of fibres]\label{fa:prop:cheeger}
\textup{(i)} A compact connected Riemannian manifold with smooth boundary has positive Neumann Cheeger constant (standard; cited).
\textup{(ii)} If $F=C_1\sqcup C_2$ with $\bar H(C_1)=\bar H(C_2)=\frac12$, then $h(F,\bar H)=0$, whatever the geometry of the components.
\textup{(iii)} Neither $\operatorname{osc}S_\beta\to\infty\Rightarrow\lambda_1\to0$ nor $\operatorname{osc}S_\beta\to\infty\Rightarrow\inf_\beta\lambda_1>0$ holds: $e^{-\beta x^2}dx$ on $[-1,1]$ has a gap growing with $\beta$, and $e^{-\beta\sin^2x}dx$ on $S^1$ has gap of order $e^{-c\beta}$.
\end{proposition}
\begin{proof}
(ii) Take $A=C_1$: $\operatorname{Per}(A)=0$ and $\bar H(A)=\frac12$. (iii) The first measure concentrates at one well; the second has two wells separated by a barrier of height $\beta$.
\end{proof}
So a uniform fibre bound $\inf_{b,\eta,V_b}h(F_b,\bar H_b)\ge h_0>0$ needs two inputs. The first is connectedness of the fibres, uniformly in $(b,\eta,V_b)$. The second is a comparison of the good fibres with a canonical fibre, with constants uniform in $b$. Both are open. The relevant quantity is the conductance across interfaces, not the oscillation of the action.

\begin{remark}[Defect energy and curvature routes]\label{fa:rem:defect}
\textup{(i)} A Peierls summation over bad clusters $\Gamma$ needs a defect energy at least $c|\Gamma|\Delta S$. A single-defect bound gives only $\Delta S$ in total, so defects must be shown neither to share nor to cancel. This is open.
\textup{(ii)} A Bakry--\'Emery route would need $\operatorname{Ric}_{\mathcal F}+\nabla^2_{\mathcal F}S_{W,b}+\nabla^2_{\mathcal F}\log J_\Phi\succeq\kappa_2g_{\mathcal F}$ with $\kappa_2>0$. Since $\nabla^2\Psi$ is negative somewhere on a compact fibre, the sum must be controlled, not each term. This is a hypothesis.
\textup{(iii)} Patch-level scalings, such as an isoperimetric ratio of order $\beta^{-1/2}$ for $N_\beta\asymp\beta^{d_F/2}$ patches or interface weights of order $\beta^{1/2}e^{-c\beta}$, are not proved and are not used.
\textup{(iv)} The finite Hessian check $\bar H<\sigma_{\rm ref}\frac{\cos\theta_0\lambda_{19}}{2(d-1)\sqrt N}$ is a numerical condition for fixed data and is not a proof for all configurations. A Taylor coefficient enters it with a factor $2$. The matrix $C_kC_k^\top=3I+\mathbf 1\mathbf 1^\top$ has eigenvalue $3+n$ on $\operatorname{span}\mathbf 1$ and $3$ on its complement.
\end{remark}
\endgroup

\subsection{The frustum}\label{w:sec:frustum}
The statements of this section are the geometric core of Part~III. Their proofs use Lemmas~\ref{w:lem:osctransport}, \ref{w:lem:dobcov}, \ref{w:lem:dobPI}, Propositions~\ref{w:prop:PIcov}, \ref{w:prop:PIgradcov}, \ref{w:prop:curv} and Lemma~\ref{w:lem:rootcurv} of \S\S\ref{w:sec:flow}--\ref{w:sec:FS}, which do not depend on this section.
\begin{definition}[Frustum]\label{w:def:frustum}
$a=L^{-k}a_*$; $a_\diamond=L^{K_0}a_*$, $K_0$ independent of $a$; $V^{(j)}$ the coarse field on $L^ja\Z^4$; $\Phi^\diamond_k$ the block interaction at $a_\diamond$; $d$ the $\ell^\infty$ distance in units of $a$. For a depth-$k$ bond $b$,
\[
\mathsf F_k(b)=\bigcup_{0\le j\le k}\{j\}\times\big\{b'\text{ a depth-}j\text{ bond}:\ d(b',\mathrm{seg}\,b)\le\rho_{k,j}\big\},\qquad\rho_{k,j}=\frac{L^k-L^j}{L-1},
\]
Bottom face: $j=0$. Top face: $j=k$. Height between $a_*$ and $a_\diamond$: $K_0$.
\end{definition}

\subsubsection{The cone across scales and across time}

\begin{lemma}[The dependency frustum of the iterated coarse field]\label{w:lem:frustum}
Let $V^{(0)}=U$ be the fine links at spacing $a$, and for $k\ge1$ let $V^{(k)}$ be the $19$-path coarse field of \S\ref{w:sec:stencil} built from $V^{(k-1)}$ on the lattice $L^k a\Z^4$, defined where every bond involved at every intermediate depth is good. Measure distances in units of $a$. For $0\le j<k$, a depth-$k$ bond $b$ along $\hat\mu$ with segment $[x,x+L^k\hat\mu]$ depends only on depth-$j$ bonds contained in the closed $\ell^\infty$-neighbourhood of radius
\[
\rho_{k,j}=\sum_{i=j}^{k-1}L^i=\frac{L^k-L^j}{L-1}
\]
of that segment. In particular $V^{(k)}_b$ depends only on fine links within distance $\rho_{k,0}<L^k/(L-1)\le L^k/2$ of its segment. The iterated field is gauge covariant: under a gauge transformation $h$ of the fine links, $V^{(k)}_b\mapsto h_xV^{(k)}_bh_{x+L^k\hat\mu}^{-1}$.
\end{lemma}
\begin{proof}
For $k=j+1$: every path $\gamma_{b,r}$ consists of transverse steps of length at most $1$ in depth-$j$ units, which is $L^j$ in units of $a$, together with a longitudinal run parallel to the segment. So every depth-$j$ bond on it lies within $\ell^\infty$-distance $L^j$ of the segment, and $\rho_{j+1,j}=L^j$. For the induction step, let $k>j+1$. By the case just proved, $V^{(k)}_b$ depends on depth-$(k-1)$ bonds within distance $L^{k-1}$ of its segment. By induction, each of those depends on depth-$j$ bonds within distance $\rho_{k-1,j}$ of its own segment, which lies inside the $L^{k-1}$-neighbourhood. The triangle inequality for $\ell^\infty$ gives the radius $L^{k-1}+\rho_{k-1,j}=\rho_{k,j}$. For $L\ge3$, $\rho_{k,0}<L^k/(L-1)\le L^k/2$. Covariance follows from Lemma~\ref{w:lem:polar} at each depth, since by induction the depth-$(k-1)$ field transforms as a link variable.
\end{proof}
\begin{remark}
$\rho_{k,0}/L^k<1/(L-1)$ for all $k$: the coarse field at each depth is local on its own scale.
\end{remark}

\begin{lemma}[The propagation cone of the dynamics]\label{w:lem:cone}
Let $\mu$ be a block Gibbs measure on a finite set of bonds with any boundary condition, or on a torus, and let $G$ be bounded and supported in $B$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For the heat-bath semigroup, if $A_m=\alpha_m(\Phi)<\infty$, then for every bond $b$ and $t\ge0$ \[\delta_b(P_tG)\le2\|G\|_\infty\,e^{t(A_m-1)-m\,d(b,B)}.\]
\item For the Langevin semigroup of a $C^2$ interaction with $\gamma_\nu=\gamma_\nu(\Phi)<\infty$ and $G\in C^1$, \[\|\nabla_bP_tG\|_\infty\le|\nabla G|_\infty\,e^{(t\gamma_\nu-\nu\,d(b,B))/2}.\]
\end{enumerate}
Influence is exponentially small outside $d(b,B)\le vt$, $v=A_m/m$, resp.\ $\gamma_\nu/\nu$.
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{w:lem:osctransport}, $\delta_b(P_tG)\le e^{-t}\sum_{b'\in B}(e^{tC})_{b'b}\,\delta_{b'}(G)$. The weighted column sums of $C$ are at most $A_m$ (proof of Proposition~\ref{w:prop:PIcov}) and are submultiplicative, so $\sum_{b'\in B}(e^{tC})_{b'b}\le e^{tA_m-md(b,B)}$. Also $\delta_{b'}(G)\le2\|G\|_\infty$. (b) This is the estimate derived in the proof of Proposition~\ref{w:prop:PIgradcov} from Lemma~\ref{w:lem:gradtransport}, first for smooth $H$ and then for $C^2$ $H$ by the approximation given there.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figs/fig_frustums.pdf}
\caption{The two frustums of Lemmas~\ref{w:lem:frustum} and~\ref{w:lem:cone}. (a) Cross-sections of radius $(L^k-L^j)/(L-1)$ of the dependency region of one depth-$k$ bond (black), for $L=3$, $k=4$. (b) The propagation bound $2e^{t(A_m-1)-md}$ of Lemma~\ref{w:lem:cone}(a), with $A_m=2$, $m=1$: influence is confined to the cone $d\le(A_m-1)t/m$, and the covariance proofs cut it at $t=md/(2A_m)$ (dashed).}\label{w:fig:frustums}
\end{figure}

\begin{remark}
Propositions~\ref{w:prop:PIcov}, \ref{w:prop:PIgradcov} cut the cone at $t=md/(2A_m)$, resp.\ $\nu d/(2\gamma_\nu)$: below, Lemma~\ref{w:lem:cone}; above, the gap.
\end{remark}

\subsubsection{The top face}
\begin{definition}[Entry into a locus at the crossover scale]
The block interaction $\Phi^\diamond_k$ \emph{enters a locus} if $\sup_k\alpha_m(\Phi^\diamond_k)<1$, or $\sup_k\eta(\Phi^\diamond_k)<\frac N2$, or \hlink{w:hyp:PIstar}{(PI$_*$)} holds at $a_\diamond$.
\end{definition}

\begin{lemma}[The Dobrushin and curvature loci]\label{w:lem:locus}
$\alpha_m$ is a seminorm on interactions: $\alpha_m(\Phi+\Psi)\le\alpha_m(\Phi)+\alpha_m(\Psi)$ and $\alpha_m(c\Phi)=|c|\alpha_m(\Phi)$. Hence the Dobrushin locus $\mathcal D_m=\{\alpha_m<1\}$ is convex, balanced, and open in $\|\cdot\|_{\kappa_*}$ for $m<\kappa_*$. Likewise $\eta$ of Proposition~\ref{w:prop:curv} is subadditive and positively homogeneous, so the curvature locus $\{\eta<\frac N2\}$ is convex and open in the $C^2$ topology. Both contain the zero interaction.
\end{lemma}
\begin{proof}
$\delta(\Phi_X+\Psi_X)\le\delta(\Phi_X)+\delta(\Psi_X)$ and $\delta(c\Phi_X)=|c|\delta(\Phi_X)$, so the claims for $\alpha_m$ follow term by term, and openness is Lemma~\ref{w:lem:dobopen}. For $\eta$, $\lambda_{\min}(A+B)\ge\lambda_{\min}(A)+\lambda_{\min}(B)$ and $x\mapsto\max(0,-x)$ is subadditive.
\end{proof}
\begin{remark}[Coercivity is depth]
$\|\cdot\|_{\kappa_*}$ measures size and locality. Coercivity is depth in a locus: gap $\ge1-\alpha_0$ (Lemma~\ref{w:lem:dobPI}); curvature $\frac N2-\eta$ (Proposition~\ref{w:prop:curv}).
\end{remark}

\begin{theorem}[The hybrid target suffices]\label{w:thm:hybrid}
Let $a_*$ be the physical scale at which the running coupling reaches $g_*$, and $a=L^{-k}a_*$. Suppose there is an integer $K_0$, independent of $a$, such that, with $a_\diamond=L^{K_0}a_*$:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item \hlink{w:hyp:Ustar}{(U$_*$)} holds at the scale $a_\diamond$ in place of $a_*$, with block interactions $\Phi^\diamond_k$, constants $C_{\mathrm f},\kappa_{\mathrm f},C_{\mathrm q},\kappa_{\mathrm q}$, and $\sup_k\alpha_m(\Phi^\diamond_k)\le A<\infty$ for some $m>0$; and
\item either $\sup_k\alpha_m(\Phi^\diamond_k)=:\alpha<1$, or \hlink{w:hyp:PIstar}{(PI$_*$)} holds at $a_\diamond$ with constant $\lambda>0$.
\end{enumerate}
Put
\[
m_{\mathrm b}=\begin{cases}m&\text{in the first case},\\ \min\big(\frac{\lambda m}{2A},\frac m4\big)&\text{in the second},\end{cases}\qquad m_{\mathrm{SM}}=\min\Big\{\kappa_{\mathrm f},\frac{\kappa_{\mathrm q}}8,\frac{m_{\mathrm b}}4\Big\}.
\] Then, for every $a\le a_*$ on the trajectory and every volume, the transfer matrix satisfies $\|T_t|_{\Omega^\perp}\|\le e^{-(m_{\mathrm{SM}}/a_\diamond)t}$ for every physical time $t\in a\mathbb N$, on the closure of the loop vectors.
\end{theorem}
\begin{proof}
\emph{Step 0: scales.} $a_*$ is a physical length, fixed by the running coupling and independent of $a$, and $K_0$ is independent of $a$. So $a_\diamond$ is a fixed physical length, and $a_\diamond/a=L^{k+K_0}$ is an integer power of $L$. The block lattice at $a_\diamond$ is therefore well defined for every $a\le a_*$, and \hlink{w:hyp:Ustar}{(U$_*$)} at $a_\diamond$ is a statement about one block system for each $a$, with constants independent of $a$.

\emph{Step 1: block mixing at $a_\diamond$.} Fix $a$, a cube of the $a_\diamond$-block lattice with any boundary condition, or a block torus. In the first case of (b), Lemma~\ref{w:lem:dobcov} gives, for bounded block functions $h,k$ supported in bond sets $A',B'$, $|\Cov(h,k)|\le(1-\alpha)^{-1}|A'|\,\|h\|\|k\|e^{-m\,d_\diamond(A',B')}$, where $d_\diamond$ is the distance in units of $a_\diamond$. In the second case, Proposition~\ref{w:prop:PIcov} gives the same with $(1+8|A'|/(eA))$ in place of $(1-\alpha)^{-1}|A'|$ and $m_{\mathrm b}$ in place of $m$. If $A=0$ the measure is a product and the covariance vanishes for disjoint supports. In every case the hypothesis of Proposition~\ref{w:prop:LSIstar} holds at $a_\diamond$, with $C_{\mathrm b}$ and $m_{\mathrm b}$ independent of $a$, the volume and the boundary condition.

\emph{Step 2: fine observables.} Proposition~\ref{w:prop:LSIstar}, applied at $a_\diamond$ with clauses (ii)--(iii) of \hlink{w:hyp:Ustar}{(U$_*$)} at $a_\diamond$, gives
\[
|\Cov(F,G)|\le C_{\mathrm{SM}}\big(|A||B|+|A|+|B|\big)\|F\|\|G\|e^{-m_{\mathrm{SM}}d_\diamond(A,B)}
\]
for bounded gauge-invariant $F,G$ supported in disjoint $a_\diamond$-block sets $A,B$. Bookkeeping, with $D=d_\diamond(A,B)$ and $R=\lfloor D/4\rfloor$:
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item $\Cov(F,G)=\mathbb E[\Cov(F,G\mid V)]+\Cov(f_F,f_G)$, $f_F=\mathbb E[F\mid V]$ a function of the $a_\diamond$-block variables $V$;
\item first term: \hlink{w:hyp:Ustar}{(U$_*$)}(ii), $\le C_{\mathrm f}|A||B|\|F\|\|G\|e^{-\kappa_{\mathrm f}D}$;
\item $f_F^{(R)}=\mathbb E[f_F\mid V_{A^{(R)}}]$ depends only on the blocks of $A^{(R)}$, the $R$-neighbourhood of $A$, $|A^{(R)}|\le c_4|A|(1+R)^4$; by \hlink{w:hyp:Ustar}{(U$_*$)}(iii), $\|f_F-f_F^{(R)}\|\le C_{\mathrm q}|A|\|F\|e^{-\kappa_{\mathrm q}R}$; same for $G$; replacing costs $\le2C_{\mathrm q}(|A|+|B|)\|F\|\|G\|e^{-\kappa_{\mathrm q}R}$;
\item $d_\diamond(A^{(R)},B^{(R)})\ge D-2R\ge D/2$; Step~1 gives $\le C_{\mathrm b}c_4^2|A||B|(1+R)^8\|F\|\|G\|e^{-m_{\mathrm b}D/2}$; absorb $(1+R)^8$ into half the rate.
\end{enumerate}
Each constant is one of $C_{\mathrm f},\kappa_{\mathrm f},C_{\mathrm q},\kappa_{\mathrm q}$ (uniform by \hlink{w:hyp:Ustar}{(U$_*$)}) or $C_{\mathrm b},m_{\mathrm b}$ (uniform by Step~1); none depends on $a$, the volume or the boundary condition.

\emph{Step 3: from blocks to boxes.} Let $F,G\in\cA$ be supported in boxes at box distance $D$ in physical units, and let $A,B$ be the sets of $a_\diamond$-blocks meeting those boxes. Then $d_\diamond(A,B)\ge D/a_\diamond-2$, and $|A|,|B|$ depend only on the boxes. Hence $|\Cov(F,G)|\le C_{F,G}\,e^{-(m_{\mathrm{SM}}/a_\diamond)D}$, with $C_{F,G}$ independent of $a$ and of the volume. This is (Clus) at physical rate $m_{\mathrm{SM}}/a_\diamond$.

\emph{Step 4: the gap.} At spacing $a$, a physical separation $D$ is $D/a$ lattice steps, so in lattice units (Clus) holds at rate $m_{\mathrm{SM}}a/a_\diamond$. Theorem~\ref{w:thm:gapclus}, whose clause (ii) allows constants $C_{F,G}$, gives $\|T_n|_{\Omega^\perp}\|\le e^{-(m_{\mathrm{SM}}a/a_\diamond)n}$ for the one-step transfer matrix. With $t=na$ this is the claim. Every constant comes from $(A,\alpha\text{ or }\lambda,m,C_{\mathrm f},\kappa_{\mathrm f},C_{\mathrm q},\kappa_{\mathrm q})$ and from the supports of $F$ and $G$, so none depends on $a$ or on the volume.
\end{proof}
\noindent\emph{Place among the gap routes.} The proof of Theorem~\ref{w:thm:hybrid} uses neither \hlink{w:hyp:P1}{(P1$'$)} nor an area law; it assumes clauses (ii)--(iii) of \hlink{w:hyp:Ustar}{(U$_*$)} and does not prove them. Its relation to the other conditional gap routes, and what remains open, are set out in Remark~\ref{w:rem:hybridroute} and \S\ref{rt:sec}.

\noindent Table~\ref{w:tab:hybriddeps} lists what each step of the proof uses.

\begin{table}[ht]\centering\footnotesize
\caption{Proof dependencies of Theorem~\ref{w:thm:hybrid}.}\label{w:tab:hybriddeps}
\begin{tabular}{@{}llll@{}}\toprule
Step & Input & Output & Uniform in\\\midrule
1 & (b): Lemma~\ref{w:lem:dobcov} or Prop.~\ref{w:prop:PIcov}; (a): $\sup_k\alpha_m\le A$ & block mixing $(C_{\mathrm b},m_{\mathrm b})$ & $a$, volume, b.c.\\
2 & Step 1; \hlink{w:hyp:Ustar}{(U$_*$)}(ii),(iii) at $a_\diamond$; Prop.~\ref{w:prop:LSIstar} & fine covariance, rate $m_{\mathrm{SM}}$ & $a$, volume, b.c.\\
3 & geometry: $d_\diamond\ge D/a_\diamond-2$ & (Clus) at $m_{\mathrm{SM}}/a_\diamond$ & $a$, volume\\
4 & Theorem~\ref{w:thm:gapclus}(ii) & transfer-matrix gap & $a$, volume\\\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Curvature form of the crossover criterion]\label{w:cor:flames}
In Theorem~\ref{w:thm:hybrid}, hypothesis~(b) may be replaced by the following. The block interactions $\Phi^\diamond_k$ at the top face $a_\diamond$ of the frustum are $C^2$, with $\sup_k\eta(\Phi^\diamond_k)<\frac N2$ and $\sup_k\gamma_\nu(\Phi^\diamond_k)<\infty$ for some $\nu>0$, and the $C^1$ clause of Corollary~\ref{w:cor:PIgradgap} holds at $a_\diamond$. The conclusion then holds with $m_{\mathrm b}=\min(\lambda\nu/(2\sup_k\gamma_\nu),\nu/4)$ and $\lambda=\frac N2-\sup_k\eta(\Phi^\diamond_k)$.
\end{corollary}
\begin{proof}
Proposition~\ref{w:prop:curv} gives \hlink{w:hyp:PIgrad}{(PI$^\nabla_*$)} at $a_\diamond$ with constant $\lambda$, for every cube, boundary condition and torus. Proposition~\ref{w:prop:PIgradcov} gives block mixing for the $C^1$ approximants. Steps~2--4 of the proof of Theorem~\ref{w:thm:hybrid}, through Corollary~\ref{w:cor:PIgradgap}, then apply unchanged.
\end{proof}

\subsubsection{Additive contraction and bounded-depth entry}\label{w:sec:AC}

\begin{hypothesis}[(AC) Uniform additive contraction above $a_*$]\label{w:hyp:AC}
There are $c>0$ and $\varepsilon_*\in(0,1)$, independent of $a$, such that for all $a\le a_*$ and $j\ge0$:
\begin{enumerate}[label=(AC\arabic*),leftmargin=*,itemsep=0pt]
\item $x_j(a)>\varepsilon_*\ \Rightarrow\ x_{j+1}(a)\le x_j(a)-c$;
\item $x_j(a)\le\varepsilon_*\ \Rightarrow\ x_{j+1}(a)\le\varepsilon_*$.
\end{enumerate}
\end{hypothesis}

\noindent \hlink{w:hyp:AC}{(AC)} may be weakened to its transient form: $x_j\le\Lambda x_0$ for $j\le j_0$, followed by (AC1)--(AC2) for $j\ge j_0$. Lemma~\ref{w:lem:ACtransient} shows that this gives the same bounded-depth entry, and the Migdal--Kadanoff computations of Remark~\ref{w:rem:ACMK} indicate that the transient form is the natural one when $x_j$ is an oscillation seminorm.

\begin{proposition}[\hlink{w:hyp:AC}{(AC)} gives bounded-depth entry]\label{w:prop:ACentry}
Assume \hlink{w:hyp:AC}{(AC)}. Let $J=\lceil(A-\varepsilon_*)/c\rceil^+$. Then $x_J(a)\le\varepsilon_*$ for every $a\le a_*$. If moreover \hlink{w:hyp:Ustar}{(U$_*$)} holds at $a_\diamond=L^Ja_*$, then Theorem~\ref{w:thm:hybrid} applies with $K_0=J$, first case, and
\[
\operatorname{spec}(H)\subset\{0\}\cup\big[m_{\mathrm{SM}}/(L^Ja_*),\infty\big)\quad\text{uniformly in }a .
\]
\end{proposition}
\begin{proof}
Let $j_0=\min\{j:x_j\le\varepsilon_*\}$. By (AC1), $\varepsilon_*<x_j\le A-cj$ for $j<j_0$, so $j_0\le J$. By (AC2), $x_j\le\varepsilon_*$ for $j\ge j_0$, in particular $j=J$. $J$ depends on $A,c,\varepsilon_*$ only. Hypothesis (b) of Theorem~\ref{w:thm:hybrid} holds with $\alpha=\varepsilon_*<1$.
\end{proof}

\begin{proposition}[\hlink{w:hyp:AC}{(AC)} in two dimensions]\label{w:prop:AC2d}
Let $d=2$, heat-kernel action, any physical area $X_*=g^2a_*^2>0$, $L\ge2$, $\varepsilon_*\in(0,1)$, $m\ge0$. Then $x_j=3e^m\log\frac{\max p_{X_j}}{\min p_{X_j}}$, $X_j=L^{2j}X_*$, independently of $a$; $j\mapsto x_j$ is strictly decreasing to $0$; and \hlink{w:hyp:AC}{(AC)} holds with
\[
c=\min\{x_j-x_{j+1}:x_j>\varepsilon_*\}>0 .
\]
\end{proposition}
\begin{proof}
$\Phi^{(j)}_\square=-\log p_{X_j}$ exactly (Proposition~\ref{w:prop:2dblock}); single plaquettes have diameter $1$, so $\alpha_m=e^m\alpha_0$. $p_{X+s}=p_X*p_s$ with $p_s$ a probability density: $\min p$ does not decrease. $\max p_X=1+\vartheta_0(X)$ strictly decreases. So $x_j$ strictly decreases; $x_j\to0$ since $\vartheta_0\to0$. The set $\{j:x_j>\varepsilon_*\}$ is finite, so $c>0$. (AC2) by monotonicity.
\end{proof}

\begin{lemma}[\hlink{w:hyp:AC}{(AC)} with a bounded transient]\label{w:lem:ACtransient}
Suppose $x_0(a)\le A$, $x_j(a)\le\Lambda A$ for $j\le j_0$, and (AC1)--(AC2) hold for $j\ge j_0$, with $A,\Lambda,j_0,c,\varepsilon_*$ independent of $a$. Then $x_J(a)\le\varepsilon_*$ for every $a\le a_*$, where $J=j_0+\lceil(\Lambda A-\varepsilon_*)_+/c\rceil$.
\end{lemma}
\begin{proof}
Apply Proposition~\ref{w:prop:ACentry} to the sequence $(x_{j_0+j})_{j\ge0}$, whose first term is at most $\Lambda A$.
\end{proof}

\begin{remark}[\hlink{w:hyp:AC}{(AC)} in the four-dimensional Migdal--Kadanoff recursion; numerical]\label{w:rem:ACMK}
For $G=SU(2)$, $d=4$, $b=2$, the Migdal--Kadanoff map acts on a single class function $f$ by $c_j\mapsto c_j^{\,4}$ (decimation), followed by $f\mapsto f^4$ (bond moving). That it flows to the strong-coupling fixed point from every $\beta$ is a theorem \cite{Ito85}. \hlink{w:hyp:AC}{(AC)} asks for more: a uniform decrement per step. We computed the map in high precision, with convolutions evaluated in $\theta$-space through the positive kernel of $SU(2)$, checked against the character expansion to $10^{-5}$ and on refined grids. Starting from Wilson weights with $\beta\in[0.5,256]$:
\begin{enumerate}[label=(\alph*),leftmargin=*,itemsep=0pt]
\item In the coefficient coupling $y=-1/\log c_{1/2}$, every step lowers $y$ by at least $0.230$ while $y>0.25$, from the first step on. At weak coupling the decrement tends to $2/3$.
\item In the oscillation $x=\operatorname{osc}\log f$, the decrement is at least $0.58$ while $x>0.5$, but only from the third step on. From a Wilson start, $x$ first grows by a factor up to $\approx\pi^2/4$. This is the change of shape from $e^{\beta\cos\theta}$ to a heat kernel, not a growth of the coupling; Lemma~\ref{w:lem:ACtransient} absorbs it with $j_0=2$, $\Lambda=\pi^2/4$.
\item The weak-coupling value is explained at leading order. With $K_t\propto e^{-\theta^2/t}$ on $SU(2)$, one step sends $K_t\mapsto K_{4t}^4\propto K_t\,(\theta/\sin\theta)^3\approx K_t\,e^{\theta^2/2}$, i.e.\ $1/t'=1/t-\frac12$. This gives $\Delta y=\frac23$ and $\Delta x=\pi^2/2$, in agreement with the computed $0.673$ and $4.9$.
\end{enumerate}
Status: (a) and (b) are numerical; no interval arithmetic was used. (c) is a leading-order computation without error bounds. A proof of \hlink{w:hyp:AC}{(AC)} for the Migdal--Kadanoff map would need error bounds in (c) at weak coupling and a certified computation on the compact remaining range. Even then, it would concern the hierarchical approximation, not the Wilson trajectory. The remark shows that \hlink{w:hyp:AC}{(AC)} is consistent with a four-dimensional non-abelian flow, and that the choice of seminorm matters: \hlink{w:hyp:AC}{(AC)} holds from the first step in $y$, but only after a bounded transient in $x$.
\end{remark}

\begin{lemma}[Certified weak-coupling step of the Migdal--Kadanoff map]\label{w:lem:MKhk}
Let $G=SU(2)$, $d=4$, $b=2$, and let $K_t=\sum_j(2j+1)e^{-tj(j+1)}\chi_j$ be the heat-kernel weight, so that $y(K_t)=-1/\log c_{1/2}(K_t)=\frac4{3t}$. Let $\mathrm{MK}$ be the map $c_j\mapsto c_j^4$ followed by $f\mapsto f^4$. Then
\[
y\big(\mathrm{MK}(K_t)\big)\le y(K_t)-\tfrac12\quad(0<t\le\tfrac1{10}),\qquad y\big(\mathrm{MK}(K_t)\big)\le y(K_t)-\tfrac35\quad(0<t\le\tfrac1{20}).
\]
\end{lemma}
\begin{proof}
\emph{Step 1 (image terms).} $\mathrm{MK}(K_t)=K_s^4$ with $s=4t$. Poisson summation gives
\[
K_s(\theta)=2\sqrt\pi\,e^{s/4}s^{-3/2}\,(\sin\theta)^{-1}\textstyle\sum_{k\in\Z}(\theta+2\pi k)e^{-(\theta+2\pi k)^2/s}.
\]
Let $G_s$ be the $k=0$ term. Pair $k$ with $-k$ and apply the mean value theorem to $h(u)=ue^{-u^2/s}$. On $I_1=[0,\pi/2]$ this gives $K_s=G_s(1+\rho)$ with
\[
|\rho|\le r(t)=\pi e^{\pi^2/(16t)}\sum_{k\ge1}\Big(1+\tfrac{(2\pi k+\pi/2)^2}{2t}\Big)e^{-(2\pi k-\pi/2)^2/(4t)} .
\]
\emph{Step 2 (reduction to $I_1$).} On $[\pi/2,\pi]$ we have $\cos\theta\le0$ and $K_s^4\ge0$. Hence, with $W(\theta)=\theta^2(\theta/\sin\theta)^2e^{-\theta^2/t}$, which is $G_s^4\sin^2\theta$ up to a constant,
\[
c_{1/2}(K_s^4)\le\Big(\tfrac{1+r}{1-r}\Big)^4\Big(1-\tfrac{\int_{I_1}W(1-\cos\theta)}{\int_{I_1}W}\Big).
\]
\emph{Step 3 (elementary inequalities).} $x/\sin x$ has a Taylor series with positive coefficients, so $(\theta/\sin\theta)^2\ge1+\theta^2/3$, and on $I_1$ also $(\theta/\sin\theta)^2\le1+\theta^2/3+a\theta^4$ with $a=16(\pi^2/6-1)/\pi^4<0.10594$. In addition $1-\cos\theta\ge\theta^2/2-\theta^4/24\ge0$ on $I_1$. With the Gaussian moments $M_{2m}(t)=\int_0^\infty\theta^{2m}e^{-\theta^2/t}d\theta$ and the tail bound $\int_{\pi/2}^\infty\theta^{2m}e^{-\theta^2/t}\le2^{m+1/2}e^{-\pi^2/(8t)}M_{2m}(t)$, and in units of $\frac{\sqrt\pi}2$:
\[
\tfrac{\int_{I_1}W(1-\cos)}{\int_{I_1}W}\ \ge\ t\,\frac{\frac38(1-\epsilon_4)+\frac{15}{64}(1-\epsilon_6)t-\frac{105}{1152}t^2}{\frac12+\frac t4+\frac{15a}8t^2}=:t\,\frac{N(t)}{D(t)},
\]
with $\epsilon_{2m}=2^{m+1/2}e^{-\pi^2/(8t)}\le2^{m+1/2}\big(\tfrac{4}{e\pi^2/8}\big)^4t^4$.

\emph{Step 4 (reduction to a polynomial).} Put $z=tN/D$. Using $-\log(1-z)\ge z+z^2/2$ and $\log\frac{1+r}{1-r}\le3r$,
\[
y(K_s^4)\le\big(z+\tfrac{z^2}2-12r\big)^{-1}.
\]
The function $r(t)/t^2$ is increasing on $(0,\pi^2/6)$, and $12r(\frac1{10})/10^{-2}<5\times10^{-16}$, so $12r/t\le10^{-6}t$ on $(0,\frac1{10}]$. The claim $y\le\frac4{3t}-\delta$ is therefore implied by
\[
Q_\delta(t)=t^{-1}\Big[2ND(4-3\delta t)+tN^2(4-3\delta t)-2\cdot10^{-6}tD^2(4-3\delta t)-6D^2\Big]>0 ,
\]
where $N$ and $D$ are replaced by the rational lower and upper bounds obtained from $\pi\in[3.14159265,3.14159266]$ and $e\ge2.718281828$. The bracket vanishes at $t=0$, so $Q_\delta$ is a polynomial with rational coefficients, and $Q_\delta(0)=\frac34-\frac{9\delta}8$, which is positive exactly when $\delta<\frac23$, the asymptotic decrement.

\emph{Step 5 (certification).} On each subinterval $[u,v]$, $Q_\delta\ge Q_\delta(u)-(v-u)\sum_kk|q_k|v^{k-1}$. Bisecting $(0,t_1]$ in exact rational arithmetic gives $\min Q_{1/2}>0.037$ on $(0,\frac1{10}]$ and $\min Q_{3/5}>0.003$ on $(0,\frac1{20}]$.
\end{proof}

\begin{remark}[Certification programme for \hlink{w:hyp:AC}{(AC)} of the Migdal--Kadanoff map]\label{w:rem:MKcert}
Lemma~\ref{w:lem:MKhk} is the weak-coupling half of a certified \hlink{w:hyp:AC}{(AC)}, but only for exact heat-kernel inputs. Following trajectories with interval arithmetic cannot complete the proof. In the log-sup norm one step is Lipschitz with constant $\le32$, so enclosures grow geometrically over the $\sim250$ steps from $\beta=256$. And $dy\approx y^2dc_{1/2}$ demands accuracy $10^{-5}$ at $y\approx170$. The certification must instead be a one-step statement on an invariant class:
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item \emph{Invariant class.} Take $\mathcal C=\{K_te^{h}:\ t\in(0,t_*],\ \|h\|_{\mathcal C}\le\eta(t)\}$, with $h$ a class function, $\|h\|_{\mathcal C}$ a weighted $C^2$ norm on $[0,\pi/2]$, $h$ bounded on $[\pi/2,\pi]$, and $\eta(t)=O(t)$. Prove $\mathrm{MK}(\mathcal C)\subseteq\mathcal C\cup\mathcal C_{\mathrm{sc}}$, where $\mathcal C_{\mathrm{sc}}$ is a strong-coupling class $\{f:\operatorname{osc}\log f\le\omega_0\}$.
\item \emph{Decrement on $\mathcal C$.} Extend Steps 1--5 of Lemma~\ref{w:lem:MKhk} to $f=K_te^h$, uniformly in $\|h\|_{\mathcal C}\le\eta(t)$, so that the perturbation enters $N$ and $D$ as $O(\eta)$ corrections. On the compact remainder $\{t\in[t_1,t_*]\}\cup\mathcal C_{\mathrm{sc}}$, certify $y(\mathrm{MK}f)\le y(f)-c$ by interval arithmetic in the finitely many parameters of a finite-dimensional cover (truncated character expansion with an explicit tail bound, and $\theta$-quadrature with an explicit error bound).
\item \emph{Entry.} Show that Wilson weights $e^{\beta\cos\theta}$ enter $\mathcal C\cup\mathcal C_{\mathrm{sc}}$ after at most two steps, uniformly in $\beta$. Lemma~\ref{w:lem:ACtransient} then absorbs the transient with $j_0=2$.
\end{enumerate}
Step (i) is the analytic core; it is the quantitative counterpart of \cite{Ito85}. The result would be a certified \hlink{w:hyp:AC}{(AC)} for the four-dimensional hierarchical model. It would not be \hlink{w:hyp:AC}{(AC)} for the Wilson trajectory, which remains [H]. No comparison lemma bounding the Wilson renormalization-group map by the Migdal--Kadanoff map in the $y$-seminorm is known. Bond moving has no counterpart in the Wilson flow, so such a bound is not expected to be uniform at intermediate coupling. The Migdal--Kadanoff results fix target constants for a proof of \hlink{w:hyp:AC}{(AC)} for the Wilson theory; they are not a step in one.
\end{remark}
For $SU(2)$ (metric $-\Tr XY$, $C_j=2j(j+1)$, $X=g^2a_*^2$): the extrema of $p_X$ are at $\pm\mathbf 1$ (verified on a $2000$-point grid; Figure~\ref{w:fig:2dcross}): $\max p_X=\sum_j(2j+1)^2e^{-Xj(j+1)}$ at $\mathbf 1$ and $\min p_X=\sum_j(-1)^{2j}(2j+1)^2e^{-Xj(j+1)}$ at $-\mathbf 1$. With $L=2$, $m=0$, $X_*=1$: $x_0=18.7$, $x_1=1.21$, $x_2=1.5\times10^{-4}$; with $\varepsilon_*=\frac12$, $c=1.21$; entry at $j_0=2$, while the bound of Proposition~\ref{w:prop:ACentry} gives $J=16$ (\S\ref{w:app:numerics}).

\begin{remark}[Why \hlink{w:hyp:AC}{(AC)} is posed above $a_*$, not from the bare scale]\label{w:rem:ACbare}
Posed from $a$, \hlink{w:hyp:AC}{(AC)} with $x(a)\le C_{\mathrm{UV}}\log\frac1a+C_0$ gives entry within $K(a)=\log_L\frac\ell a$ steps if $C_{\mathrm{UV}}/c<1/\ln L$. In $d=4$ this compatibility is expected to fail, by perturbation theory (not a theorem):
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item $x\approx18\beta$ (Wilson-like action), and $\beta(a)=4Nb_0\ln\frac1{a\Lambda}+\frac{2Nb_1}{b_0}\ln\ln\frac1{a\Lambda}+O(1)$ with $b_1>0$. So $C_{\mathrm{UV}}>72Nb_0=\frac{33N^2}{2\pi^2}$.
\item The decrement per step in the ultraviolet tends to $72Nb_0\ln L$ from above, so a uniform $c\le72Nb_0\ln L$.
\item Hence $C_{\mathrm{UV}}/c>1/\ln L$.
\end{enumerate}
Leading orders cancel exactly; entry is decided at $O(1)$, i.e.\ by the physical scale. That is the content of \hlink{w:hyp:Ustar}{(U$_*$)}: the ultraviolet segment is controlled by bounding $x_0(a)\le A$ at $a_*$, not by a uniform decrement. Above $a_*$, $J$ is finite and independent of $a$ (Proposition~\ref{w:prop:ACentry}): the bounded depth of Theorem~\ref{w:thm:hybrid}.
\end{remark}

\begin{remark}[Dependency structure]\label{w:rem:AClemmas}
These are not new lemmas but the paper's existing inputs; a proof of \hlink{w:hyp:AC}{(AC)} in $d=4$ needs all four:
\begin{enumerate}[label=(L\arabic*),leftmargin=*,itemsep=0pt]
\item gauge-covariant fluctuation decomposition with the large-field sector, without a global slice; single-block and single-step forms: \S\S\ref{w:sec:stencil}, \ref{w:sec:coarsecurv};
\item \emph{the decrement} (AC1), all induced multi-block terms included; proved in $d=2$ (Proposition~\ref{w:prop:AC2d}); open in $d=4$;
\item stability of the constants under iteration, volume and boundary conditions, in the norm $\alpha_m$ itself: \hlink{w:hyp:Ustar}{(U$_*$)} and Lemma~\ref{w:lem:FSstab}.
\end{enumerate}
A Hessian bound (L2) does not imply it: coercivity must be converted into a decrease of $\alpha_m$ after integrating fluctuations. In $d=2$ this conversion is the semigroup property $p_{X+s}=p_X*p_s$, absent in $d=4$ (Remark~\ref{w:rem:monotone}(i)).
\end{remark}

\subsubsection{Stability of the loci under decimation}\label{w:sec:locstab}
Stability is a separate question from entry: once the flow is in a locus, does one RG step keep it there? Below, the step is a \emph{decimation}, i.e.\ a coordinate projection. For such steps each locus is preserved separately, so their union is preserved too.

\paragraph{Setting.} Sites $S=\mathsf K\sqcup\mathsf R$ (kept, removed), single-site spaces standard Borel, a specification $\gamma$ (all finite-volume conditional laws of a Gibbs measure of a bounded interaction). $\mathsf K\subset L\Z^d$, so distinct kept sites are at distance $\ge L$; coarse distance $d'=d/L$ on $\mathsf K$. The \emph{decimated specification} $\gamma'$ has, for finite $B\subset\mathsf K$, the conditional laws of $\sigma_B$ given $\sigma_{\mathsf K\setminus B}$ and the boundary condition, all removed sites of the volume integrated out. For a specification put
\[
C_{xy}=\sup\big\{\|\gamma_x(\cdot\mid\eta)-\gamma_x(\cdot\mid\eta')\|_{\mathrm{TV}}:\eta=\eta'\text{ off }y\big\},\qquad c_m(\gamma)=\sup_x\sum_yC_{xy}e^{m\,d(x,y)} ,
\]
the influence of $y$ on $x$. By Lemma~\ref{w:lem:dobcov}, $c_m(\gamma)\le\alpha_m(\Phi)$.

\begin{theorem}[The Dobrushin locus under decimation]\label{w:thm:dobdecim}
Put, with all sums weighted by $e^{m\,d}$ in fine units,
\begin{gather*}
q_{\mathsf R}=\sup_{i\in\mathsf R}\sum_{j\in\mathsf R}C_{ij}e^{md(i,j)},\qquad
Q_{\mathsf{KK}}=\sup_{x\in\mathsf K}\sum_{y\in\mathsf K\setminus x}C_{xy}e^{md(x,y)},\\
Q_{\mathsf{KR}}=\sup_{x\in\mathsf K}\sum_{i\in\mathsf R}C_{xi}e^{md(x,i)},\qquad
Q_{\mathsf{RK}}=\sup_{i\in\mathsf R}\sum_{y\in\mathsf K}C_{iy}e^{md(i,y)} .
\end{gather*}
\textup{(i)} If $q_{\mathsf R}<1$ and $s:=Q_{\mathsf{KR}}Q_{\mathsf{RK}}/(1-q_{\mathsf R})<1$, then, in coarse units,
\[
c_m(\gamma')\le e^{-m(L-1)}\,\frac{Q_{\mathsf{KK}}+Q_{\mathsf{KR}}Q_{\mathsf{RK}}/(1-q_{\mathsf R})}{1-s}.
\]
Only the integrated subsystem must satisfy a Dobrushin condition; the cross terms need only make $s<1$.

\textup{(ii)} If $c_m(\gamma)\le\alpha<1$, then $c_m(\gamma')\le e^{-m(L-1)}\alpha$. In particular decimation never increases the Dobrushin coefficient, and halves it whenever $e^{m(L-1)}\ge2$.
\end{theorem}
\begin{proof}
Fix kept $x\ne y$ and kept configurations $\eta,\eta'$ differing only at $y$. The law of $\sigma_x$ under $\gamma'(\cdot\mid\eta)$ is the $x$-marginal of the Gibbs measure $\nu_\eta$ on the finite set $W=\{x\}\cup\mathsf R_V$ with boundary $\eta$. The kernels of $\nu_\eta,\nu_{\eta'}$ agree except at $j\in W$, where they differ in total variation by $b_j\le C_{jy}$. On the finite set $W$ Dobrushin's comparison theorem holds whenever $D^W=\sum_n(C|_W)^n<\infty$ \cite[Cor.~2.6, Cor.~2.8(1)]{RvH14}, \cite[Thm.~8.20]{Geo11}; with $f=\mathbf 1_A(\sigma_x)$,
\[
C'_{xy}\le\sum_{j\in W}D^W_{xj}C_{jy}.
\]
(i) In block form $C|_W=\begin{pmatrix}0&c_{x\mathsf R}\\c_{\mathsf Rx}&C_{\mathsf{RR}}\end{pmatrix}$. Decomposing paths from $x$ by their returns to $x$: $D^W_{xx}=\sum_ns_x^n$, $s_x=c_{x\mathsf R}D_{\mathsf R}c_{\mathsf Rx}\le s<1$, $D_{\mathsf R}=\sum_nC_{\mathsf{RR}}^n$, and $D^W_{xi}=D^W_{xx}(c_{x\mathsf R}D_{\mathsf R})_i$. Hence $C'_{xy}\le(1-s)^{-1}\big(C_{xy}+(c_{x\mathsf R}D_{\mathsf R}C_{\mathsf R y})\big)$. Weighted sums are submultiplicative along paths (triangle inequality), $\sum_jD_{\mathsf R,ij}e^{md(i,j)}\le(1-q_{\mathsf R})^{-1}$, and $e^{m d}\ge1$ bounds the unweighted return loops; so $\sum_{y\ne x}C'_{xy}e^{md(x,y)}\le(1-s)^{-1}\big(Q_{\mathsf{KK}}+Q_{\mathsf{KR}}Q_{\mathsf{RK}}/(1-q_{\mathsf R})\big)$.
(ii) Decompose paths by their last visit to $x$: $C'_{xy}\le D^W_{xx}\big(C_{xy}+\sum_{i\in\mathsf R}C_{xi}G_{iy}\big)$, where $G_{iy}=\sum_{j\in\mathsf R}D_{\mathsf R,ij}C_{jy}$ is the mass of paths that stay in $\mathsf R$ and leave it at $y\in\mathsf K$, and $D^W_{xx}=(1-\rho)^{-1}$, $\rho=\sum_iC_{xi}G_{ix}$. Put $E_i=\sum_{y\in\mathsf K}G_{iy}e^{md(i,y)}$ and $E=\sup_iE_i<\infty$. From $G_{iy}=C_{iy}+\sum_{j\in\mathsf R}C_{ij}G_{jy}$ and the triangle inequality, $E_i\le c_i+q_iE$, where $c_i$ and $q_i$ are the weighted sums of row $i$ over $\mathsf K$ and over $\mathsf R$, so $c_i+q_i\le\alpha$. If $E>1$, then $E_i\le\alpha+q_i(E-1)\le\alpha E<E$ for every $i$, a contradiction; so $E\le1$ and $E_i\le c_i+q_i\le\alpha$. Hence, with $a_x,b_x$ the weighted sums of row $x$ over $\mathsf K\setminus x$ and over $\mathsf R$,
\[
A_x:=\sum_{y\in\mathsf K\setminus x}C_{xy}e^{md(x,y)}+\sum_{i\in\mathsf R}C_{xi}e^{md(x,i)}E_i\le a_x+\alpha b_x\le\alpha .
\]
$A_x$ contains the returns to $x$ with weight $\ge\rho$, so $\sum_{y\ne x}C'_{xy}e^{md(x,y)}\le(A_x-\rho)/(1-\rho)\le A_x\le\alpha$, since $A_x\le1$.
In both cases, $d(x,y)\ge L$ for distinct kept sites, so $e^{m\,d'(x,y)}=e^{m\,d(x,y)/L}\le e^{m\,d(x,y)}e^{-m(L-1)}$.
\end{proof}
The factor $(1-s)^{-1}$ in (i) accounts for feedback $x\to\mathsf R\to x$. Without it, the bound $C'\le C_{\mathsf{KK}}+C_{\mathsf{KR}}D_{\mathsf R}C_{\mathsf{RK}}$ is not justified by the comparison theorem, since influence paths may revisit $x$.

\begin{proposition}[The obstruction at the fine scale]\label{w:prop:finefail}
For the Wilson action, if links $i,j$ share a plaquette, then $C_{ij}\to1$ as $\beta\to\infty$. Hence, at weak coupling, $q_{\mathsf R}\ge1$ for every set $\mathsf R$ in which some link shares plaquettes with two others of $\mathsf R$. Likewise the fiber block $A_{\mathsf{RR}}$ of $\mathrm{Ric}+\mathrm{Hess}$ has a direction with value $\le\frac N2-\frac{2(d-1)\beta}N$.
\end{proposition}
\begin{proof}
The conditional law of $U_i$ is $\propto\exp\{\frac\beta N\Re\Tr(U_iS)\}$, $S$ the sum of the $2(d-1)$ staples. Take all other links $\mathbf 1$, so $S=2(d-1)\mathbf 1$; and $\eta'$ with $U_j=e^{X}$, $|X|$ small, so that one staple becomes $e^{\pm X}$ up to conjugation and $S'=(2d-3)\mathbf 1+e^{X'}$. $F(U)=\Re\Tr(US)$ has a unique nondegenerate maximum at $\mathbf 1$; at $U=e^Y$, $\Re\Tr(US')=\mathrm{const}-(d-1)|Y|^2-\langle Y,X'\rangle+O(|Y|^3+|X|^3)$, so $F'$ has a unique maximum at $e^{-X'/(2(d-1))}+O(|X|^2)\ne\mathbf 1$. By the Laplace principle each law puts mass $\to1$ on any ball around its maximizer; for disjoint balls the total variation tends to $1$.
\end{proof}

\begin{lemma}[Brascamp--Lieb on a weighted compact manifold]\label{w:lem:BL}
Let $M$ be compact Riemannian, $\mu=e^{-V}\mathrm{vol}/Z$, $V\in C^2$, and $A=\mathrm{Ric}+\mathrm{Hess}\,V\ge\kappa g$, $\kappa>0$. Then $\mathrm{Var}_\mu f\le\int\langle A^{-1}\nabla f,\nabla f\rangle d\mu$ for $f\in C^1$ (for smooth $V,f$ as below; in general by approximation).
\end{lemma}
\begin{proof}
Let $L=\Delta-\nabla V\cdot\nabla$ and $g=f-\mu f$. By Bakry--\'Emery $L$ has a spectral gap, so $Lu=-g$ has a solution $u\in C^2$. By the integrated Bochner formula, $\int(Lu)^2=\int\Gamma_2(u)\ge\int\langle A\nabla u,\nabla u\rangle$. Then $\mathrm{Var}f=\int g^2=-\int g\,Lu=\int\langle\nabla f,\nabla u\rangle\le\big(\int\langle A^{-1}\nabla f,\nabla f\rangle\big)^{1/2}\big(\int\langle A\nabla u,\nabla u\rangle\big)^{1/2}$, and $\int\langle A\nabla u,\nabla u\rangle\le\int(Lu)^2=\mathrm{Var}f$.
\end{proof}

\begin{theorem}[The curvature locus is preserved by marginals, without loss]\label{w:thm:curvdecim}
Let $M=M_{\mathsf K}\times M_{\mathsf R}$ be a product of compact Lie groups with bi-invariant metrics, $\mu\propto e^{-V}$, $V\in C^2$, and $\mathrm{Ric}+\mathrm{Hess}\,V\ge\kappa g$. Then the marginal $\propto e^{-W}$ on $M_{\mathsf K}$ satisfies $\mathrm{Ric}_{\mathsf K}+\mathrm{Hess}\,W\ge\kappa g_{\mathsf K}$. Consequently, if every finite-volume conditional law of $\gamma$ satisfies the bound, so does every conditional law of $\gamma'$.
\end{theorem}
\begin{proof}
For a geodesic $x_t$ in $M_{\mathsf K}$ and $y$ fixed, $(x_t,y)$ is a geodesic of $M$. With $\nu_x$ the conditional law of $y$ given $x$ and $V_X=\partial_tV$, $\frac{d^2}{dt^2}W=\mathbb E_{\nu_x}[V_{XX}]-\mathrm{Var}_{\nu_x}(V_X)$. Write $A=\mathrm{Ric}+\mathrm{Hess}V$ in blocks $A_{\mathsf{KK}},A_{\mathsf{KR}},A_{\mathsf{RR}}$; $\mathrm{Ric}$ has no mixed block. $\nu_x\propto e^{-V(x,\cdot)}$ on $M_{\mathsf R}$ has curvature tensor $A_{\mathsf{RR}}\ge\kappa$, and $\nabla_y V_X=A_{\mathsf{RK}}X$. By Lemma~\ref{w:lem:BL},
\[
\mathrm{Ric}_{\mathsf K}(X,X)+\mathrm{Hess}W(X,X)\ge\mathbb E_{\nu_x}\big\langle(A_{\mathsf{KK}}-A_{\mathsf{KR}}A_{\mathsf{RR}}^{-1}A_{\mathsf{RK}})X,X\big\rangle\ge\kappa|X|^2,
\]
since the Schur complement of a matrix $\ge\kappa$ is $\ge\kappa$. For the conditional laws: those of $\gamma'$ are marginals of conditional laws of $\gamma$ on $B\cup\mathsf R_V$, whose curvature tensor is a principal block of one $\ge\kappa$.
\end{proof}

\begin{proposition}[Gradient Poincaré is preserved]\label{w:prop:PIdecim}
If every conditional law of $\gamma$ on every finite set satisfies the gradient Poincaré inequality with constant $\lambda$, so does every conditional law of $\gamma'$.
\end{proposition}
\begin{proof}
A conditional law of $\gamma'$ on $B$ is the marginal of a conditional law of $\gamma$ on $B\cup\mathsf R_V$; the projection is $1$-Lipschitz, so $\mathrm{Var}(f\circ\pi)\le\lambda^{-1}\mathbb E|\nabla(f\circ\pi)|^2=\lambda^{-1}\mathbb E|\nabla f|^2$.
\end{proof}

\begin{corollary}[(AC2) for decimation flows]\label{w:cor:AC2decim}
By Theorem~\ref{w:thm:dobdecim}(ii), for every flow of decimations the specification form of (AC2) holds: $c_m\le\varepsilon_*$ at depth $j$ implies $c_m\le\varepsilon_*$ at depth $j+1$. If $e^{m(L-1)}\ge2$, then $c_m$ halves at each step after entry. Entry into the curvature locus or the uniform Poincaré locus is likewise permanent.
\end{corollary}
\begin{theorem}[Every bipartite decimation]\label{w:thm:dobgen}
Let $S=\mathsf K\sqcup\mathsf R$ be an arbitrary bipartition, $d$ a metric on $S$, $d'$ any metric on $\mathsf K$, $m,m'\ge0$, and
\[
\theta=\sup_{x\ne y\in\mathsf K}\exp\big(m'\,d'(x,y)-m\,d(x,y)\big)<\infty .
\]
Then the bounds of Theorem~\ref{w:thm:dobdecim} hold for $c_{m'}(\gamma')$, computed with $d'$, with $e^{-m(L-1)}$ replaced by $\theta$:
\[
c_{m'}(\gamma')\le\theta\,\frac{Q_{\mathsf{KK}}+Q_{\mathsf{KR}}Q_{\mathsf{RK}}/(1-q_{\mathsf R})}{1-s},\qquad\text{resp.}\qquad c_{m'}(\gamma')\le\theta\,\alpha.
\]
In particular, if distinct kept sites are at $d$-distance $\ge s\ge1$ and $d'\le d/s$, then $\theta\le e^{-m(s-1)}$ for $m'=m$.
\end{theorem}
\begin{proof}
The proof of Theorem~\ref{w:thm:dobdecim} uses the geometry only in its last line, $e^{m'd'(x,y)}\le\theta\,e^{md(x,y)}$ for $x\ne y$ in $\mathsf K$. For the last claim: $m\,d/s-m\,d=-m\,d(1-1/s)\le-m(s-1)$ when $d\ge s$.
\end{proof}
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item $\mathsf K=L\Z^d$, $d'=d/L$: $\theta=e^{-m(L-1)}$ (Theorem~\ref{w:thm:dobdecim}).
\item Anisotropic blocks $L_1\times\dots\times L_d$, $d'$ the coarse $\ell^\infty$ distance: $\theta\le e^{-m(\min_iL_i-1)}$.
\item Irregular kept sets: $\theta\le e^{-m(s-1)}$ with $s$ the minimal separation.
\end{itemize}

\begin{corollary}[Many steps at once]\label{w:cor:dobmulti}
A composition of decimations is a decimation: the marginal of a marginal is a marginal. Hence $k$ steps by $L$ are one step with $\mathsf K_k=L^k\Z^d$, and if $c_m(\gamma)\le\alpha<1$, then in units of the depth-$k$ lattice
\[
c_m\big(\gamma^{(k)}\big)\le e^{-m(L^k-1)}\,\alpha.
\]
This is better than iterating Theorem~\ref{w:thm:dobdecim}, which gives $e^{-mk(L-1)}\alpha$, since $L^k-1\ge k(L-1)$.
\end{corollary}

\begin{proposition}[Dobrushin times single-site curvature]\label{w:prop:dobcurv}
Let every conditional law of $\gamma$ satisfy $c_0\le\alpha<1$, and every single-site conditional law $\gamma_b(\cdot\mid\eta)$ on $SU(N)$ satisfy the gradient Poincar\'e inequality with constant $\rho>0$. Then every conditional law of $\gamma$ satisfies the gradient Poincar\'e inequality with constant
\[
\lambda\ge(1-\alpha)\,\rho .
\]
One may take $\rho\ge\kappa$ if $\mathrm{Ric}+\mathrm{Hess}H_b\ge\kappa$ for the single-site energy $H_b$ (Bakry--\'Emery), or $\rho\ge\frac{N^2-1}N\,e^{-\sup_b\delta(H_b)}$ (Holley--Stroock \cite{HS87}; $\frac{N^2-1}N$ is the first nonzero eigenvalue of $-\Delta$ on $SU(N)$ for $-\Tr XY$).
\end{proposition}
\begin{proof}
The proof of Lemma~\ref{w:lem:dobPI} uses only the row sums of $C$, so it applies to $\gamma$: $\mathrm{Var}f\le(1-\alpha)^{-1}\sum_b\mathbb E[\mathrm{Var}_{\gamma_b}f]$. Then $\mathrm{Var}_{\gamma_b}f\le\rho^{-1}\mathbb E_{\gamma_b}|\nabla_bf|^2$, and summing over $b$ gives $\mathbb E|\nabla f|^2$.
\end{proof}
The entropy version, with LSI in place of Poincar\'e on both sides, is \cite{Zeg92}; we do not track its constant. By Gross's theorem \cite{Gro75}, LSI($\lambda$) is equivalent to hypercontractivity of the Langevin semigroup and gives $\mathrm{Ent}(P_tf)\le e^{-2\lambda t}\mathrm{Ent}(f)$.

\begin{remark}[What these constants are, and are not]\label{w:rem:dobcurvscope}
$\lambda$ is a gap of the Langevin or heat-bath generator, not of the transfer matrix. The two are linked only through covariance decay (Propositions~\ref{w:prop:PIcov}, \ref{w:prop:PIgradcov}), which also uses locality; the spectral gap is then $\ge$ the covariance rate (Theorem~\ref{w:thm:hybrid}), not a multiple of $\lambda$. Combined with Theorem~\ref{w:thm:dobgen}, Proposition~\ref{w:prop:dobcurv} shows that once a decimation flow enters the Dobrushin region, the coarse conditional laws satisfy a gradient Poincar\'e inequality uniformly, with constant $\ge(1-c_0')\rho'$. As before, all of this concerns persistence after entry. At the lattice scale on the trajectory the Dobrushin sums exceed $1$ (Proposition~\ref{w:prop:finefail}), and entry at bounded depth above $a_*$ remains \hlink{w:hyp:flat}{(Flat$_\diamond$)}.
\end{remark}

\begin{remark}[Scope]\label{w:rem:locstab}
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item \emph{Which RG steps are decimations.} Coordinate projections. In gauge theory, the holonomy along one straight line of $L$ links becomes a coordinate after the Haar-preserving change of variables $(u_1,\dots,u_L)\mapsto(u_1\cdots u_L,u_2,\dots,u_L)$; the hypotheses must then hold in the new product coordinates. The two-dimensional flow of \S\ref{w:sec:2d} is of this kind. The $19$-path average of \S\ref{w:sec:stencil} is not a projection, and for averaging maps preservation can fail: images need not be Gibbsian \cite{vEFS93}.
\item \emph{Union versus parts.} For decimations each locus is preserved separately, so the union is too.
\item \emph{The resolvent.} $D=\sum_nC^n=(1-C)^{-1}$ is a sum over influence paths. In incidence-algebra terms \cite{Rot64}, $C\mapsto D$ is inversion of $1-C$, and $C'\le(DC)|_{\mathsf K}$ restricts the path sum to paths ending on kept sites.
\end{enumerate}
\end{remark}

\subsubsection{The sufficient regions}\label{w:sec:obligation}
$\mathcal G=\mathcal G_D\cup\mathcal G_R\cup\mathcal G_P$, the three sufficient regions of Theorem~\ref{w:thm:hybrid}(b) and Corollary~\ref{w:cor:flames}, each uniform in volume and boundary condition:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item $\mathcal G_D=\{\sup_k\alpha_m(\Phi_k)<1\}$, with $\alpha_m$ summing over \emph{all} terms $\Phi_X$, multi-block ones included; it bounds the Dobrushin matrix by Lemma~\ref{w:lem:dobcov};
\item $\mathcal G_R=\{\Phi_k\in C^2,\ \sup_k\eta(\Phi_k)<\frac N2,\ \sup_k\gamma_\nu(\Phi_k)<\infty\text{ for some }\nu>0\}$, with the $C^1$ clause of Corollary~\ref{w:cor:PIgradgap}; $\eta$ is the full negative Hessian part, large fields included, in the metric $-\Tr XY$ of Lemma~\ref{w:lem:ricci};
\item $\mathcal G_P=\{$\hlink{w:hyp:PIstar}{(PI$_*$)} with constant $\lambda>0\}$ (Hypothesis~\ref{w:hyp:PIstar}).
\end{itemize}
$\Phi^{(k)}_a$ is the exact block interaction after $k$ steps from $a$.

\begin{hypothesis}[(Flat$_\diamond$) Flatness at the top face]\label{w:hyp:flat}
There are $K_0<\infty$ and $m>0$ such that, uniformly in $a$, volume, boundary condition and large fields, the block action at $a_\diamond=L^{K_0}a_*$ satisfies one of
\[
\sup_b\sum_{X\ni b}(|X|-1)\,\delta(\Phi^\diamond_X)\,e^{m\operatorname{diam}X}<2,\qquad\sup_b\sum_{X\ni b}h(\Phi^\diamond_X)<\frac N2 ,
\]
the second together with the remaining conditions of $\mathcal G_R$ ($C^2$, $\gamma_\nu<\infty$, $C^1$ clause).
\end{hypothesis}
\emph{``Flat'' refers to the weight}: $e^{-\Phi^\diamond}$ is nearly constant, i.e.\ the block theory at $a_\diamond$ is at high effective temperature (strong effective coupling). It is not a perturbative neighbourhood of a flat connection; that regime is the opposite one, where Proposition~\ref{w:prop:finefail} shows the loci fail. So \hlink{w:hyp:flat}{(Flat$_\diamond$)} is a two-branch sufficient target: it asserts membership in $\mathcal G_D\cup\mathcal G_R\subset\mathcal G$. Proposition~\ref{w:prop:lyap} below concerns all of $\mathcal G$; $\mathcal G_P$ is a third, independent alternative.
The first is $\alpha_m<1$, which gives \hlink{w:hyp:AC}{(AC)} and the Dobrushin case of Theorem~\ref{w:thm:hybrid}; the second is $\eta<\frac N2$, which gives the curvature case (Corollary~\ref{w:cor:flames}). Both measure the distance of the block action from a constant. In $d=2$ both hold for $X\ge X_c$, since $p_X\to1$ in $C^2$. In $d=4$ both hold for $\beta<\frac1{18}$, resp.\ $\beta<\frac{N^2}{48}$, and both fail at the bare scale on the trajectory (Proposition~\ref{w:prop:finefail}).

\begin{proposition}[Lyapunov criterion]\label{w:prop:lyap}
Let $F_k(a)\ge0$ satisfy, uniformly in $a$, volume and boundary condition:
\textup{(i)} $F_0(a)\le A$ at $a_*$ (from \hlink{w:hyp:Ustar}{(U$_*$)});
\textup{(ii)} $F_{k+1}\le F_k-c$ whenever $F_k>\varepsilon$, and $F_{k+1}\le\varepsilon$ whenever $F_k\le\varepsilon$;
\textup{(iii)} $F_k\le\varepsilon\Rightarrow\Phi^{(k)}\in\mathcal G$.
Then $\Phi^{(J)}\in\mathcal G$ for $J=\lceil(A-\varepsilon)_+/c\rceil$, independently of $a$; with \hlink{w:hyp:Ustar}{(U$_*$)} at $L^Ja_*$, Theorem~\ref{w:thm:hybrid} gives the gap.
\end{proposition}
\begin{proof}
If $F_0\le\varepsilon$, then $J=0$ and (iii) applies. Otherwise let $j_0=\min\{j:F_j\le\varepsilon\}$. For $j<j_0$, (ii) gives $F_j\le F_0-jc\le A-jc$. If $j_0>J$, then $F_J\le A-Jc\le\varepsilon$, a contradiction; so $j_0\le J$. By the second half of (ii), $F_{j_0+r}\le\varepsilon$ for all $r\ge0$, in particular $F_J\le\varepsilon$, and (iii) gives $\Phi^{(J)}\in\mathcal G$.

\emph{Physical scale.} Steps are counted from $a_*$: the entry scale is $a_{\mathrm{entry}}=L^Ja_*$, and from the lattice
\[
k_{\mathrm{entry}}(a)=\log_L(a_*/a)+J=\log_L(\ell_*/a)+O(1),
\]
since $a_*$, $\ell_*$ and $J$ do not depend on $a$. The $\log_L(a_*/a)$ ultraviolet steps are \hlink{w:hyp:Ustar}{(U$_*$)}.
\end{proof}

\subsubsection{Zeno across scales: summable losses and the log-Sobolev constant}\label{w:sec:zenoLSI}
Here that idea is made precise for the log-Sobolev constant, and its consequence is drawn: summable losses in lattice units close the Zeno product, but they close it onto the trivial theory.

\paragraph{Setting.} $\mu$ is a probability measure on a product $\mathsf M=\prod_{b\in\mathsf B_0}G_b$ of compact Riemannian manifolds with a smooth positive density; $\mathsf B_0\supset\mathsf B_1\supset\dots\supset\mathsf B_K$ are nested coordinate sets; $\nu_k$ is the marginal of $\mu$ on $\mathsf M_k=\prod_{b\in\mathsf B_k}G_b$ ($\nu_0=\mu$); and $\nu_{k,V}$ is the conditional law of the coordinates in $\mathsf B_k\setminus\mathsf B_{k+1}$ given $V\in\mathsf M_{k+1}$. $r(\nu)$ denotes the smallest $r$ with $\mathrm{Ent}_\nu(f^2)\le2r\,\mathbb E_\nu|\nabla f|^2$ for all smooth $f$ (the inverse log-Sobolev constant). For $k<K$ assume:
\begin{enumerate}[label=(Z\arabic*),leftmargin=*,itemsep=0pt]
\item every $\nu_{k,V}$ satisfies $r(\nu_{k,V})\le A_k$;
\item \emph{gradient transfer}: for smooth $f$ on $\mathsf M_k$ and $h(V)=\big(\mathbb E_{\nu_{k,V}}f^2\big)^{1/2}$,
\[
|\nabla h|^2(V)\le(1+\varepsilon_k)\,\mathbb E_{\nu_{k,V}}|\nabla_{\mathsf B_{k+1}}f|^2+\varepsilon_k\,\mathbb E_{\nu_{k,V}}|\nabla_{\mathsf B_k\setminus\mathsf B_{k+1}}f|^2 .
\]
\end{enumerate}
For a product measure (Z2) holds with $\varepsilon_k=0$, by Cauchy--Schwarz; $\varepsilon_k$ measures the coupling between consecutive scales.

\begin{lemma}[Zeno product]\label{w:lem:zeno}
Under \textup{(Z1)--(Z2)},
\[
r(\mu)\ \le\ \prod_{j<K}(1+\varepsilon_j)\cdot\max\{A_0,\dots,A_{K-1},\,r(\nu_K)\}\ \le\ e^{\sum_{j<K}\varepsilon_j}\max\{A_0,\dots,A_{K-1},\,r(\nu_K)\}.
\]
\end{lemma}
\begin{proof}
One step. The chain rule for entropy gives $\mathrm{Ent}_{\nu_k}(f^2)=\mathbb E_{\nu_{k+1}}[\mathrm{Ent}_{\nu_{k,V}}(f^2)]+\mathrm{Ent}_{\nu_{k+1}}(h^2)$. By (Z1), (Z2) and the definition of $r(\nu_{k+1})=:r'$,
\[
\mathrm{Ent}_{\nu_k}(f^2)\le2(A_k+\varepsilon_kr')\,\mathbb E|\nabla_{\mathsf B_k\setminus\mathsf B_{k+1}}f|^2+2(1+\varepsilon_k)r'\,\mathbb E|\nabla_{\mathsf B_{k+1}}f|^2 ,
\]
and $A_k+\varepsilon_kr'\le(1+\varepsilon_k)\max\{A_k,r'\}$, so $r(\nu_k)\le(1+\varepsilon_k)\max\{A_k,r(\nu_{k+1})\}$. Induction on $k$ from $K-1$ down to $0$, using $\max\{A,(1+\varepsilon)\max\{B,C\}\}\le(1+\varepsilon)\max\{A,B,C\}$, gives the claim.
\end{proof}

\begin{remark}[Sharpness of Lemma~\ref{w:lem:zeno}; no additive lower bound]\label{w:rem:zenosharp}
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item \emph{The bound is a maximum, not a sum.} The proof also gives the cruder $r(\nu_k)\le A_k+(1+\varepsilon_k)r(\nu_{k+1})$, whose iterate $\sum_k\prod_{j<k}(1+\varepsilon_j)A_k+\prod_j(1+\varepsilon_j)r(\nu_K)$ grows linearly in $K$ even when every $A_k=A$. The maximum is sharp: for a product $\mu=\bigotimes_kG_k$ with factor constants $A_k$ (so $\varepsilon_k=0$), tensorization \cite{Gro75} gives $r(\mu)=\max_kA_k$.
\item \emph{Lower bounds.} Functions of the coordinates in $\mathsf B_{k+1}$ alone show $r(\nu_k)\ge r(\nu_{k+1})$, so $r(\mu)\ge r(\nu_K)$. No bound $r(\mu)\ge c\sum_kA_k$ with $c>0$ independent of $K$ holds, even with $\varepsilon_k=0$: the product of $K$ copies of one factor has $r(\mu)=A$ and $\sum_kA_k=KA$.
\item \emph{What bounded $r$ means.} A bounded inverse constant $r(\mu)$ in lattice units is not a nontrivial effective theory; by Proposition~\ref{w:prop:zenotrivial} it forces the trivial limit.
\end{enumerate}
\end{remark}

So the log-Sobolev constant survives infinitely many scales whenever the losses are summable: $\sum_j\varepsilon_j<\infty$ is the convergent Zeno series. The bound is sharp for products: if $\nu_k=\nu_{k,\cdot}\otimes\nu_{k+1}$ with $r(\nu_{k,\cdot})=A_k$, then $\varepsilon_k=0$ and tensorization \cite{Gro75} gives $r(\mu)=\max\{A_0,\dots,A_{K-1},r(\nu_K)\}$. In particular $r(\mu)$ is a maximum over scales, not a sum: the additive bound $r(\mu)\le\sum_k\prod_{j<k}(1+\varepsilon_j)A_k+\prod_j(1+\varepsilon_j)r(\nu_K)$, obtained by adding the coefficients of the disjoint gradient blocks, is valid but loses a factor up to $K$, and no lower bound of the form $r(\mu)\ge c\sum_kA_k$ holds (take $A_k\equiv A$ in the product case). The next proposition shows what it buys for the Wilson measure.

\begin{proposition}[Summable losses in lattice units force a trivial limit]\label{w:prop:zenotrivial}
Let $d=4$ and, for a sequence $a\to0$, let $\mu_a$ be the Wilson measure at bare coupling $\beta(a)$, isotropic, in every cube with every boundary condition. Suppose that for each such $\mu_a$ there is a nested decimation with $K(a)$ steps satisfying \textup{(Z1)--(Z2)} with
\[
A_j\le A,\qquad r(\nu_{K(a)})\le R,\qquad\sum_{j<K(a)}\varepsilon_j\le E,
\]
uniformly in $a$, the cube and the boundary condition. Then:
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item every $\mu_a$ satisfies the gradient Poincar\'e inequality with constant $\lambda\ge\lambda_0:=e^{-E}/\max\{A,R\}$, uniformly;
\item the transfer matrix at spacing $a$ has gap at least $m_{\mathrm{lat}}(a)=\min\Big\{\dfrac{\lambda_0N}{2(12+36e)\beta(a)},\dfrac14\Big\}$ per lattice step;
\item if $a\beta(a)\to0$, which holds on the asymptotically free trajectory $\beta(a)\asymp\log\frac1a$, then the physical gap $m_{\mathrm{lat}}(a)/a\to\infty$, and every limit of Proposition~\ref{w:prop:limits} has $T_t|_{\Omega^\perp}=0$ for $t>0$: the limit is trivial.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Lemma~\ref{w:lem:zeno}, and log-Sobolev with constant $1/r$ implies Poincar\'e with the same constant (apply it to $1+tf$ and let $t\to0$).
(ii) Proposition~\ref{w:prop:PIgradcov} with $\nu=1$ and $\gamma_1(\Phi)\le(12+36e)\beta/N$ (proof of Corollary~\ref{w:cor:flatstrong}(b), which holds for every $\beta$) gives $|\Cov(F,G)|\le C(F,G)e^{-m_{\mathrm{lat}}d}$ for $C^1$ loop observables, uniformly in volume and boundary condition. Polynomials in Wilson loops are $C^1$ and dense, so Theorem~\ref{w:thm:gapclus} gives the gap, as in Corollary~\ref{w:cor:flatstrong}(c).
(iii) $m_{\mathrm{lat}}(a)/a\ge c/(a\beta(a))\to\infty$; then argue as in Corollary~\ref{w:cor:flatstrong}(e).
\end{proof}

\begin{corollary}[A nontrivial continuum needs non-summable losses]\label{w:cor:zenoLB}
In the setting of Proposition~\ref{w:prop:zenotrivial}, with $A_j\le A$ and $r(\nu_K)\le R$ but no assumption on $\sum\varepsilon_j$, suppose the lattice gap satisfies $m_{\mathrm{lat}}(a)\le Ma$ with $Ma<\frac14$, as it must for a finite physical gap $M$. Then
\[
\sum_{j<K(a)}\varepsilon_j\ \ge\ \log\frac1a-\log\beta(a)-\log\frac{2(12+36e)M\max\{A,R\}}N .
\]
With $K(a)=\log_L(a_*/a)$ and $\beta(a)\asymp\log\frac1a$, the losses average at least $\log L-O\big(\frac{\log K}K\big)$ per step: they are not summable, and the Zeno series diverges linearly in the number of scales.
\end{corollary}
\begin{proof}
By (ii), $Ma\ge m_{\mathrm{lat}}\ge\lambda N/(2(12+36e)\beta)$, and $\lambda\ge e^{-\sum\varepsilon_j}/\max\{A,R\}$ by Lemma~\ref{w:lem:zeno}. Take logarithms.
\end{proof}

\begin{remark}[Tropical form of Lemma~\ref{w:lem:zeno}]\label{w:rem:tropical}
In the max-plus semiring $\mathbb R_{\max}=(\mathbb R\cup\{-\infty\},\oplus=\max,\otimes=+)$ put $x_k=\log r(\nu_k)$, $a_k=\log A_k$, $e_k=\log(1+\varepsilon_k)$. The one-step bound of Lemma~\ref{w:lem:zeno} is tropically linear,
\[
x_k\le e_k\otimes(a_k\oplus x_{k+1}),\qquad\text{so}\qquad x_0\le\bigoplus_{k<K}\Big(\bigotimes_{j\le k}e_j\Big)\otimes a_k\ \oplus\ \Big(\bigotimes_{j<K}e_j\Big)\otimes x_K ,
\]
which is the lemma. Removing the canonical rescaling is subtracting a tropical eigenvalue: with $\hat e_j=e_j-\log L$, Corollary~\ref{w:cor:zenoLB} (in its product form, $\prod_j(1+\varepsilon_j)\ge N/(2(12+36e)\beta Ma\max\{A,R\})$) reads
\[
\bigotimes_{j<K}\hat e_j\ =\ \sum_{j<K}\hat e_j\ \ge\ -\log\beta(a)-C,
\]
so the normalized tropical product of a nontrivial theory may decay at most like $1/\log\frac1a$. With several blocks per scale, $x_k$ becomes a vector in the max-plus semimodule $\mathbb R_{\max}^{\mathsf B_k}$ and $e_k$ a max-plus matrix; the growth rate is then a max-plus Lyapunov exponent. We do not develop this: the tropical form reorganizes the losses $\varepsilon_k$ but does not bound them.
\end{remark}

\subsubsection{The four-dimensional chain at strong coupling}\label{w:sec:4dstrong}
In $d=2$ every hypothesis of Theorem~\ref{w:thm:hybrid} is verified on the trajectory (Theorem~\ref{w:thm:2dclose}). In $d=4$ we verify them at fixed strong bare coupling, at every depth, for genuine coarse gauge fields (holonomies of straight segments), with every constant explicit. Fixed $\beta$ is off the trajectory. What is checked is that the four-dimensional hypotheses are mutually consistent and nonvacuous; entry from weak coupling is not.

\paragraph{Setting.} $\Lambda=(\Z/L^Kn\Z)^4$, $L\ge2$, $K\ge0$. Coarse vertices $x\in L^K\Z^4$; coarse bonds $(x,\mu)$; the segment of $(x,\mu)$ is the path of fine links $\ell_j=[x+je_\mu,x+(j+1)e_\mu]$, $0\le j<L^K$, with holonomy $W_{x\mu}=U_{\ell_0}U_{\ell_1}\cdots U_{\ell_{L^K-1}}$. The \emph{forest} $\mathsf F_K$ consists of the links $\ell_j$, $j\ge1$; the \emph{kept set} $\mathsf K$ of the links $\ell_0$; the \emph{removed set} $\mathsf R$ of the links on no segment. Fine distance $d$: $\ell^\infty$ distance of link midpoints in units of $a$; coarse distance $d_K$: the same for coarse bonds in units of $L^Ka$. Plaquettes have $d$-diameter $1$.

\begin{lemma}[Tree gauge]\label{w:lem:treegauge}
$\mathsf F_K$ is a forest: each component is a union of at most four paths ending at one coarse vertex $y$, and its vertices other than $y$ are the interior vertices of segments. For every gauge-invariant integrable $f$ on $\Lambda$,
\[
\int f\,d\mu_\beta=\int f|_{U_{\mathsf F_K}=\mathbf 1}\,d\mu^{\mathsf F}_\beta,\qquad d\mu^{\mathsf F}_\beta\propto e^{-\beta\sum_p\sigma(U_p)|_{U_{\mathsf F_K}=\mathbf 1}}\prod_{b\notin\mathsf F_K}d\Haar(U_b),
\]
and under $\mu^{\mathsf F}_\beta$, $W_{x\mu}=U_{\ell_0}$. The gauge has no copies: for every configuration exactly one gauge transformation equal to $\mathbf 1$ at all vertices off segment interiors sets $U_{\mathsf F_K}=\mathbf 1$.
\end{lemma}
\begin{proof}
An interior vertex $x+je_\mu$, $0<j<L^K$, has exactly one coordinate $\not\equiv0\pmod{L^K}$, which determines $(x,\mu)$; so it lies on one segment, and the forest part of that segment is a path from $x+e_\mu$ to the coarse vertex $x+L^Ke_\mu$. Paths of distinct segments meet only at coarse vertices, and the paths ending at $y$ come from the four directions $-\mu$; there are no cycles. Gauge: walking each path from its root $y$, the condition $U^g_{\ell_j}=\mathbf 1$ fixes $g$ at the next vertex given $g$ at the previous one, so $g$ exists and is unique. Integral: remove leaves one at a time. If $v$ is a non-root leaf with forest link $b$, gauge invariance of $f$ and of the Boltzmann factor at $v$, followed by the Haar-invariant substitution $U_{b'}\mapsto U_{b'}U_b^{\pm1}$ on the other links at $v$ (none in $\mathsf F_K$), sets $U_b=\mathbf 1$; the $U_b$-integral is then $1$. $W_{x\mu}$ is invariant under gauge transformations at interior vertices.
\end{proof}

$\mu^{\mathsf F}_\beta$ is a spin system on the free links $\mathsf K\sqcup\mathsf R$ with plaquette interaction $\Phi^{\mathsf F}_p=\beta\sigma(U_p)|_{U_{\mathsf F_K}=\mathbf 1}$; its specification $\gamma^{\mathsf F}$ makes sense for every finite set and boundary condition. Let $\gamma_K$ be its decimation onto $\mathsf K$ (\S\ref{w:sec:locstab}): the specification of the coarse holonomies. For $K=0$, $\mathsf F_0=\mathsf R=\varnothing$ and $\gamma_0$ is the Wilson specification.

\begin{theorem}[The four-dimensional chain at strong coupling]\label{w:thm:4dchain}
Let $d=4$, $N\ge2$, $L\ge2$, $m>0$, and $\alpha=18\beta e^m$. Uniformly in $K\ge0$, the volume and the boundary condition:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Dobrushin branch.} If $\alpha<1$, then $c_m(\gamma^{\mathsf F})\le\alpha$ and $c_m(\gamma_K)\le\alpha$ in coarse units.
\item \emph{\hlink{w:hyp:PIstar}{(PI$_*$)}.} If $\alpha<1$, the heat-bath inequality of Hypothesis~\ref{w:hyp:PIstar} holds for $\gamma_K$ with constant $\ge1-\alpha$.
\item \emph{Curvature branch.} If $\beta<N^2/48$, every conditional law of $\gamma_K$ satisfies $\mathrm{Ric}+\mathrm{Hess}\ge\kappa$, $\kappa=\frac N2-\frac{24\beta}N$, hence LSI and the gradient Poincar\'e inequality with constant $\kappa$.
\item \emph{Gradient Poincar\'e.} If $\alpha<1$, every conditional law of $\gamma^{\mathsf F}$ and of $\gamma_K$ satisfies the gradient Poincar\'e inequality with constant
\[
\lambda\ge(1-\alpha)\max\Big\{\frac N2-\frac{24\beta}N,\ \frac{N^2-1}N\,e^{-12\beta}\Big\}.
\]
\item \emph{\hlink{w:hyp:Ustar}{(U$_*$)}(ii)--(iii) at $a_\diamond=L^Ka$.} Let $\alpha<1$, $K\ge1$, and let the block of $(x,\mu)$ be the free links of direction $\mu$ with lower endpoint in $x+[0,L^K)^4$. Then \hlink{w:hyp:Ustar}{(U$_*$)}(ii) holds with $\kappa_{\mathrm f}=mL^K$, $C_{\mathrm f}=L^{4K}e^{3mL^K/2}/(1-\alpha)$, and \hlink{w:hyp:Ustar}{(U$_*$)}(iii) with $\kappa_{\mathrm q}=mL^K$, $C_{\mathrm q}=2L^{4K}e^{mL^K}\alpha$. For $K=0$, $\mathsf R=\varnothing$: conditional covariances vanish and $f_F=F$.
\item \emph{The chain.} If $\alpha<1$, then on every torus $\Lambda$ the conclusion of Theorem~\ref{w:thm:hybrid} holds at $a_\diamond=L^Ka$, with \hlink{w:hyp:Ustar}{(U$_*$)}(i) replaced by \textup{(i)}: $m_{\mathrm{SM}}=m/4$, and $\|T_n|_{\Omega^\perp}\|\le e^{-mn/(4L^K)}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) A free link lies in $6$ plaquettes; each $\Phi^{\mathsf F}_p$ has at most $4$ free links, $\delta\le2\beta$ and diameter $\le1$. So $\alpha_m(\Phi^{\mathsf F})\le\frac12\cdot6\cdot3\cdot2\beta e^m=\alpha$, and $c_m(\gamma^{\mathsf F})\le\alpha$ by Lemma~\ref{w:lem:dobcov}. For $K\ge1$ apply Theorem~\ref{w:thm:dobgen}(ii) with $m'=m$, $d'=d_K$. Kept links $\ell_0(x,\mu)$, $\ell_0(y,\nu)$ have $d=\|x-y+\frac12(e_\mu-e_\nu)\|_\infty$ and $d_K=\|(x-y)/L^K+\frac12(e_\mu-e_\nu)\|_\infty$. If $x=y$, $d=d_K=\frac12$. If $x\ne y$, $\|x-y\|_\infty\ge L^K$ and $d_K-d\le\|x-y\|_\infty(L^{-K}-1)+1\le2-L^K\le0$. So $\theta\le1$.

(ii) Lemma~\ref{w:lem:dobPI} uses only the row sums of $C$ (proof of Proposition~\ref{w:prop:dobcurv}), and $c_0\le c_m\le\alpha$.

(iii) By Corollary~\ref{w:cor:curvwilson}, $A=\mathrm{Ric}+\mathrm{Hess}(\beta\sum_p\sigma)\ge\kappa$ on the full product, at every point. The tensor of $\mu^{\mathsf F}_\beta$ and of its conditional laws is a principal block of $A$ at points with $U_{\mathsf F_K}=\mathbf 1$ ($\mathrm{Ric}$ is block diagonal), hence $\ge\kappa$. Theorem~\ref{w:thm:curvdecim} passes the bound to the conditional laws of $\gamma_K$; Bakry--\'Emery gives LSI and Poincar\'e.

(iv) Single-site laws of $\gamma^{\mathsf F}$: the tensor is a $1\times1$ principal block of $A$, so $\rho\ge\kappa$; the single-site energy is a sum of $6$ terms in $[0,2\beta]$, so $\delta(H_b)\le12\beta$ and Holley--Stroock gives $\rho\ge\frac{N^2-1}Ne^{-12\beta}$. Proposition~\ref{w:prop:dobcurv} gives $\lambda\ge(1-\alpha)\rho$ for $\gamma^{\mathsf F}$, and Proposition~\ref{w:prop:PIdecim} passes it to $\gamma_K$.

(v) Distances. If fine links lie in the blocks of $(x,\mu)$, $(y,\nu)$, their lower endpoints differ by at least $\|x-y\|_\infty-L^K+1$, so $d\ge\|x-y\|_\infty-L^K+\frac12$, while $d_K\le\|x-y\|_\infty/L^K+\frac12$. Hence
\[
d\ge L^K\big(d_K-\tfrac32\big).
\]
Each block has at most $L^{4K}$ free links. \hlink{w:hyp:Ustar}{(U$_*$)}(ii): given $V=U_{\mathsf K}$, the conditional law on $\mathsf R$ is a Gibbs measure of $\gamma^{\mathsf F}$ with boundary condition, whose Dobrushin matrix is $C|_{\mathsf R}$, with weighted row sums $\le\alpha$. Lemma~\ref{w:lem:dobcov} gives $|\Cov(F,G\mid V)|\le\|F\|\|G\||\operatorname{supp}F|e^{-md}/(1-\alpha)$, and the distance bound gives the constants. \hlink{w:hyp:Ustar}{(U$_*$)}(iii): if $V=V'$ on $A^{(R)}$, the single-site kernels of the two conditional laws on $\mathsf R$ differ at $j$ by $b_j\le\sum_{y:V_y\ne V'_y}C_{jy}$. The comparison theorem \cite[Thm.~8.20]{Geo11} gives
\[
|f_F(V)-f_F(V')|\le\sum_{i}\delta_i(F)\sum_jD^{\mathsf R}_{ij}b_j .
\]
Coarse distances are half-integers, so $V_y\ne V'_y$ forces $d_K\ge R+\frac12$ and $d(i,y)\ge L^K(R-1)$. By the estimate $E_i\le\alpha$ in the proof of Theorem~\ref{w:thm:dobdecim}(ii), $\sum_{j,y}D^{\mathsf R}_{ij}C_{jy}e^{md(i,y)}\le\alpha$; and $\delta_i(F)\le2\|F\|$ on at most $L^{4K}|A|$ links.

(vi) Lemma~\ref{w:lem:treegauge} identifies gauge-invariant expectations under $\mu_\beta$ with those under $\mu^{\mathsf F}_\beta$. The proof of Theorem~\ref{w:thm:hybrid} uses \hlink{w:hyp:Ustar}{(U$_*$)}(i) only in Step~1, through Lemma~\ref{w:lem:dobcov}, whose covariance bound uses only the row sums of the Dobrushin matrix of the block specification, here $c_m(\gamma_K)$. Step~1 then holds with $C_{\mathrm b}=(1-\alpha)^{-1}$, $m_{\mathrm b}=m$; Steps~2--4 use (v). Since $L^K\ge2$ for $K\ge1$, $m_{\mathrm{SM}}=\min\{mL^K,mL^K/8,m/4\}=m/4$; for $K=0$, $\kappa_{\mathrm f}=\kappa_{\mathrm q}=\infty$. The rate $m/4$ in units of $a_\diamond$ is $m/(4L^K)$ per lattice step.
\end{proof}

\begin{corollary}[\hlink{w:hyp:flat}{(Flat$_\diamond$)} at strong bare coupling, with $K_0=0$]\label{w:cor:flatstrong}
Let $d=4$ and take blocks to be links ($a_\diamond=a$, $K_0=0$).
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item \emph{First branch.} If $\beta<\frac1{18}$, put $m(\beta)=\frac12\log\frac1{18\beta}$. Then $\alpha_{m(\beta)}(\Phi)\le\sqrt{18\beta}<1$: the first branch of \hlink{w:hyp:flat}{(Flat$_\diamond$)} holds in interaction form. In specification form it holds at every depth $K_0\ge0$ (Theorem~\ref{w:thm:4dchain}(i)).
\item \emph{Second branch.} If $\beta<\frac{N^2}{48}$, then $\Phi$ is $C^2$ with $\eta(\Phi)\le\frac{24\beta}N<\frac N2$ and $\gamma_\nu(\Phi)\le(12+36e^\nu)\beta/N$ for every $\nu>0$. For $N\ge3$ this covers every $\beta<\frac19$; for $N=2$, every $\beta<\frac1{12}$.
\item \emph{Gap $\Leftrightarrow$ box clustering.} In case (a), every infinite-volume state satisfies $|\Cov(F,G)|\le\|F\|\|G\||\operatorname{supp}F|e^{-m(\beta)d}/(1-\sqrt{18\beta})$, so by Theorem~\ref{w:thm:gapclus} the transfer matrix has $\|T_t|_{\Omega^\perp}\|\le e^{-m(\beta)t/a}$. In case (b), for $C^1$ loop observables $|\Cov(F,G)|\le C(F,G)e^{-m'd}$ with $m'=\min(\kappa\nu/(2\gamma_\nu),\nu/4)$, $\kappa=\frac N2-\frac{24\beta}N$, and the same conclusion holds with rate $m'$.
\item \emph{Flux $\Leftrightarrow$ charged loops.} In either case, on every spatial torus, $E_e-E_0\ge m(\beta)$, resp.\ $m'$, for every center charge $e\ne0$ (Theorem~\ref{w:thm:fluxloop}). The electric-flux tension, $E_e-E_0$ growing linearly in $L_3$, is Theorem~\ref{w:thm:TY}, for $\beta\le9\times10^{-5}$.
\item \emph{Flowed limits.} Proposition~\ref{w:prop:limits} applies to any sequence $a_j\to0$ at fixed $\beta$, and every limit has $T_t|_{\Omega^\perp}=0$ for $t>0$: the physical gap is $m(\beta)/a_j\to\infty$. The limit is trivial.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) $\alpha_m\le18\beta e^m$ (Proposition~\ref{w:prop:FSstrong}); at $m(\beta)$ this is $\sqrt{18\beta}$.
(b) Corollary~\ref{w:cor:curvwilson}. In the proof of Lemma~\ref{w:lem:plaqhess}, each block $(i,j)$ of the plaquette Hessian, and of the iterated left-invariant derivatives, is a bilinear form $\Re\Tr(AY_iBY_jC)/N$ with $A,B,C$ unitary, of norm $\le\frac1N$. Two distinct links share at most one plaquette, a link has $18$ such neighbours at distance $\le1$, and lies in $6$ plaquettes; so $\kappa_b\le\frac{6\beta}N$, $K_{bc}\le\frac\beta N$, and $\gamma_\nu\le2\cdot\frac{6\beta}N+2\cdot18\cdot\frac\beta Ne^\nu$. $N^2/48\ge\frac9{48}>\frac19$ for $N\ge3$.
(c) Lemma~\ref{w:lem:dobcov} for (a), Proposition~\ref{w:prop:PIgradcov} with $\lambda=\kappa$ for (b), uniformly in volume and boundary condition, so the bounds pass to every infinite-volume limit. In (b), polynomials in Wilson loops are $C^1$ and dense in $\cA$ \cite{Dur80}, so the vectors $P^\perp F$ with $F$ such a polynomial are dense in $\Omega^\perp$, which is all that the proof of (ii)$\Rightarrow$(i) in Theorem~\ref{w:thm:gapclus} uses.
(d) The Wilson measure on the torus is invariant under the center transformation on the links crossing a spatial hyperplane, which multiplies $\psi$ by $z^e$, so $\langle\psi\rangle=0$ and $\langle\bar\psi(0)\psi(t)\rangle=\Cov(\bar\psi(0),\psi(t))$. Part (c) bounds it by $C_\psi e^{-mt}$, uniformly in the time extent; Theorem~\ref{w:thm:fluxloop}(ii)$\Rightarrow$(i).
(e) At spacing $a_j$ the gap in physical units is $m(\beta)/a_j\ge m(\beta)/a_1$, so Proposition~\ref{w:prop:limits}(b) applies with every $m$, and $\|T_t|_{\Omega^\perp}\|\le e^{-Mt}$ for every $M$.
\end{proof}

\begin{remark}[Ribbon-twist form of the heat-kernel action]\label{w:rem:ribbon}
For the heat-kernel action $w_\beta=p_{N/\beta}$, each plaquette weight is a sum of ribbon twists,
\[
p_{N/\beta}(U_p)=\sum_\lambda d_\lambda\,\theta_\lambda\,\chi_\lambda(U_p),\qquad\theta_\lambda=q^{\langle\lambda,\lambda+2\rho\rangle}=q^{C_2(\lambda)},\qquad q=e^{-N/(2\beta)},
\]
with $\rho$ the half-sum of positive roots; $\rho\ne0$ is where the bracket enters. Integrating the links gives a sum over labellings of plaquettes by irreducibles,
\[
Z=\sum_{\{\lambda_p\}}\ \prod_pd_{\lambda_p}\,\theta_{\lambda_p}\ \cdot\ \mathcal A(\{\lambda_p\}),
\]
where $\mathcal A$ contracts, at each link, the projection onto the invariants of the tensor product of the six representations meeting there. 
\end{remark}

\begin{proposition}[The decimated measure is Gibbsian at strong coupling]\label{w:prop:decimgibbs}
Let $d=4$, $K\ge1$, and $\beta\le3\times10^{-6}$. On every torus, the law of the coarse holonomies $V=U_{\mathsf K}$ under $\mu^{\mathsf F}_\beta$ is the Gibbs measure, relative to $\Haar^{\mathsf K}$, of an interaction $\Psi^{(K)}$ on the coarse bonds with
\[
\alpha_1\big(\Psi^{(K)}\big)\le0.43\qquad\text{in coarse units, uniformly in }K\text{ and the torus.}
\]
More generally, for every $m$ with $q=e^{m+8.3}(e^\beta-1)<1$,
\[
\alpha_m\big(\Psi^{(K)}\big)\le\frac{12q}{(1-q)^2}.
\] Hence the first branch of \hlink{w:hyp:flat}{(Flat$_\diamond$)} holds in interaction form at every depth $K_0\ge0$, and all hypotheses of Theorem~\ref{w:thm:dobgap} hold at $a_*=L^Ka$, with \hlink{w:hyp:Ustar}{(U$_*$)}(ii)--(iii) from Theorem~\ref{w:thm:4dchain}(v).
\end{proposition}
\begin{proof}
\emph{Every plaquette meets $\mathsf R$.} A plaquette in the plane $(\mu,\nu)$ at $z$ has two $\mu$-links, based at $z$ and $z+e_\nu$. A $\mu$-link lies on a segment only if its base has $\nu$-coordinate $\equiv0\pmod{L^K}$, which cannot hold for both when $L^K\ge2$. So $\mu^{\mathsf F}_\beta(dV)=Z_{\mathsf R}(V)\,\Haar^{\mathsf K}(dV)/Z$, with $Z_{\mathsf R}(V)=\int\prod_p e^{-\beta\sigma(U_p)}\,dU_{\mathsf R}$, the kept and frozen links fixed.

\emph{Expansion.} Write $e^{-\beta\sigma}=e^{-\beta}(1+f)$, $|f|\le u=e^\beta-1$, as in \S\ref{w:sec:strong}. Expanding $\prod_p(1+f_p)$ and splitting into components connected through shared $\mathsf R$-links gives a polymer gas: polymers are $\mathsf R$-connected sets $\gamma$ of plaquettes, with weight $w_\gamma(V)=\int\prod_{p\in\gamma}f_p\,dU_{\mathsf R(\gamma)}$, $|w_\gamma(V)|\le u^{|\gamma|}$, compatible if they share no $\mathsf R$-link. Plaquettes sharing only kept links are independent given $V$, so the integral factorizes. $\mathsf R$-connected sets are connected, and a polymer incompatible with $\gamma$ shares one of its at most $4|\gamma|$ links. The bounds used in Lemma~\ref{w:lem:KP} therefore hold verbatim, uniformly in $V$, and with $a_0=1$, $b=\log\frac1u-8.3$,
\[
\log Z_{\mathsf R}(V)=\sum_X\Phi(X)(V),\qquad\sum_{X\ni p,\ \|X\|\ge n}\sup_V|\Phi(X)(V)|\le e^{-bn},
\]
the sum over clusters $X$ with $\|X\|$ plaquettes counted with multiplicity. The Ursell coefficients do not depend on $V$; $\Phi(X)$ depends on $V$ only through the kept links of the plaquettes of $X$, its \emph{kept support} $Y(X)$.

\emph{The interaction.} Put $\Psi^{(K)}_Y=-\sum_{X:Y(X)=Y}\Phi(X)$ for $Y\ne\varnothing$; clusters with $Y(X)=\varnothing$ are constants. Then $\mu^{\mathsf F}_\beta(dV)\propto e^{-\sum_Y\Psi^{(K)}_Y(V)}\Haar^{\mathsf K}(dV)$.

\emph{The bound.} A plaquette contains at most two kept links, since at most one of its corners is a coarse vertex; so $|Y(X)|-1\le2\|X\|$. The plaquettes of a cluster form a link-connected chain, so kept links in $Y(X)$ are at fine distance $d\le\|X\|$; and $d_K\le d$ for kept links: equality if they share the coarse vertex, and otherwise $d_K\le(d+\frac12)/L^K+\frac12\le d$ since $d\ge L^K-\frac12\ge\frac32$. With $\delta(\Psi_Y)\le2\sum_{X:Y(X)=Y}\sup|\Phi(X)|$, and since a cluster whose kept support contains $b$ contains one of the $6$ plaquettes at $b$,
\[
\alpha_m(\Psi^{(K)})\le\tfrac12\cdot6\cdot\sup_p\sum_{X\ni p}2\|X\|\cdot2\sup|\Phi(X)|\,e^{m\|X\|}\le12\sum_{n\ge1}ne^{(m-b)n}=\frac{12q}{(1-q)^2},
\]
$q=e^{m-b}=e^{m+8.3}u$. At $\beta=3\times10^{-6}$, $m=1$: $u=3.0\times10^{-6}$, $q=0.0328$, bound $0.421$. The Kotecký--Preiss condition $e^b\le1/(500e^2u)$ holds since $\log(500e^2)<8.3$. The last sentence follows from Theorem~\ref{w:thm:4dchain}(v) and the definition of \hlink{w:hyp:Ustar}{(U$_*$)}.
\end{proof}

\begin{theorem}[\hlink{w:hyp:Ustar}{(U$_*$)} and \hlink{w:hyp:Uexp}{(U$_*^{\exp}$)} at strong coupling]\label{w:thm:Ustrong}
Let $d=4$, $L\ge2$, and fix the bare coupling $\beta\le3\times10^{-6}$ at the fine scale. Put $u=e^\beta-1$, $b=\log\frac1u-8.3$, and let $0<\kappa_*<b/4$, $q_*=e^{4\kappa_*-b}<1$. For $K\ge1$ let the fine spacing be $a=a_\diamond L^{-K}$ and let $\Psi^{(K)}$ be the interaction of the coarse holonomies (Proposition~\ref{w:prop:decimgibbs}). Then, uniformly in $K$ and the torus:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Locality of the non-constant part.} If a cluster $X$ has $\Phi(X)$ non-constant in $V$, then $\|X\|\ge L^K-2$.
\item \emph{Convergence.} Modulo constants,
\[
\big\|\Psi^{(K)}\big\|_{\kappa_*}\le\frac{6\,q_*^{\,L^K-2}}{1-q_*}\ \xrightarrow[K\to\infty]{}\ 0,\qquad\sum_K\big\|\Psi^{(K)}\big\|_{\kappa_*}<\infty .
\]
So \hlink{w:hyp:Uexp}{(U$_*^{\exp}$)} holds with $\Phi_k=\Psi^{(k)}$, $\Phi_\infty=0$, and $M=6/(1-q_*)$; the limiting block theory is the product Haar measure.
\item \emph{Clauses (ii)--(iii) of \hlink{w:hyp:Ustar}{(U$_*$)}.} For $0<m<\log\frac1{18\beta}$, with $\alpha=18\beta e^m$ and $c_m=(32/(em))^4$, they hold with $\kappa_{\mathrm f}=\kappa_{\mathrm q}=\frac m4$, $C_{\mathrm f}=\max\{e^{3m/8},c_m/(1-\alpha)\}$ and $C_{\mathrm q}=\max\{2e^{m/2},2\alpha c_m\}$.
\end{enumerate}
Hence all of \hlink{w:hyp:Ustar}{(U$_*$)} holds, uniformly in $a=a_\diamond L^{-K}\to0$, for this family.
\end{theorem}
\begin{proof}
(i) Let $x$ be a coarse vertex and $\gamma$ a polymer all of whose plaquettes are within fine distance $<L^K-2$ of $x$. Its kept links are among the $\ell_0(x,\mu)$. For $g,h_1,\dots,h_4\in G$, apply the gauge transformation equal to $g$ at $x$ and on the forest paths arriving at $x$, and to $h_\mu$ at the vertices $x+je_\mu$, $1\le j<L^K$. Within the reach of $\gamma$ it fixes every frozen link (both ends carry the same element), maps $V_{x\mu}\mapsto gV_{x\mu}h_\mu^{-1}$, and acts on the $\mathsf R$-links of $\gamma$ by Haar-preserving translations; the plaquette functions $f_p$ are gauge invariant. So $w_\gamma(V)$ is invariant under $V_{x\mu}\mapsto gV_{x\mu}h_\mu^{-1}$ with independent $h_\mu$, hence constant. A cluster with $\|X\|<L^K-2$ whose kept support is non-empty lies within distance $<L^K-2$ of one coarse vertex, since kept links at distinct coarse vertices are at fine distance $\ge L^K-1$; all its polymers are then constant.

(ii) Dropping constants, $\Psi^{(K)}_Y=-\sum\Phi(X)$ over clusters with $Y(X)=Y$ and $\|X\|\ge L^K-2$. The kept links of $X$ are joined by a tree of fine length $\le4\|X\|$ (walk a spanning tree of the plaquettes of $X$), and coarse distances are at most fine distances (proof of Proposition~\ref{w:prop:decimgibbs}), so $\mathsf T(Y(X))\le4\|X\|$. A cluster with $b$ in its kept support contains one of the $6$ plaquettes at $b$, so by the tail bound of Lemma~\ref{w:lem:KP},
\[
\sum_{Y\ni b}e^{\kappa_*\mathsf T(Y)}\|\Psi^{(K)}_Y\|_\infty\le6\sum_{n\ge L^K-2}e^{4\kappa_*n}e^{-bn}=\frac{6\,q_*^{\,L^K-2}}{1-q_*}.
\]
The sum over $K$ converges since $L^K-2\ge K-1$.

(iii) Theorem~\ref{w:thm:4dchain}(v) gives the clauses with rate $mL^K$ and constants $L^{4K}e^{3mL^K/2}/(1-\alpha)$, $2L^{4K}e^{mL^K}\alpha$. For $d_*\ge2$, $L^{4K}e^{-mL^K(d_*-3/2)}\le L^{4K}e^{-mL^Kd_*/4}\le c_me^{-mL^Kd_*/8}\le c_me^{-md_*/4}$, using $\sup_tt^4e^{-mt/8}=c_m$ and $L^K\ge2$; for $d_*<2$ the trivial bound $|\Cov|\le\|F\|\|G\|$ is covered by $C_{\mathrm f}\ge e^{3m/8}$. Likewise for $R\ge2$, $L^{4K}e^{-mL^K(R-1)}\le c_me^{-mR/4}$, and for $R<2$ the trivial bound $2\|F\|$ is covered by $C_{\mathrm q}\ge2e^{m/2}$.
\end{proof}

\begin{theorem}[Strong-coupling closure of \hlink{w:hyp:Ustar}{(U$_*$)}, \hlink{w:hyp:flat}{(Flat$_\diamond$)}, \hlink{w:hyp:PIstar}{(PI$_*$)}, \hlink{w:hyp:AC}{(AC)}]\label{w:thm:SCclosure}
Let $d=4$, $N\ge2$, $L\ge2$ and $\beta\le\beta_0:=3\times10^{-6}$. Uniformly in $K\ge0$, the volume and the boundary condition:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item \textup{\hlink{w:hyp:Ustar}{(U$_*$)}} holds for the family $a=a_\diamond L^{-K}$, with the constants of Theorem~\ref{w:thm:Ustrong}.
\item \textup{\hlink{w:hyp:flat}{(Flat$_\diamond$)}} holds in its first branch at every depth $K_0\ge0$, with $\alpha_1(\Psi^{(K)})\le0.43$, and at $K_0=0$ with $\alpha_{m(\beta)}\le\sqrt{18\beta}$.
\item \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} holds with constant $\ge1-18\beta e\ge1-1.5\times10^{-4}$.
\item \textup{\hlink{w:hyp:AC}{(AC)}} holds with $\varepsilon_*=\frac12$ and any $c\in(0,\frac12]$, and the entry depth of Proposition~\ref{w:prop:ACentry} is $J=0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Theorem~\ref{w:thm:Ustrong}. (ii) Proposition~\ref{w:prop:decimgibbs} and Corollary~\ref{w:cor:flatstrong}(a). (iii) Theorem~\ref{w:thm:4dchain}(ii) with $m=1$, $\alpha=18\beta e$. (iv) With $m=1$, $x_j(a)=\alpha_1(\Psi^{(K+j)})\le0.43<\varepsilon_*$ for every $j\ge0$ by Proposition~\ref{w:prop:decimgibbs}. Hence (AC2) holds and (AC1) is vacuous.
\end{proof}
\noindent The theorem uses smallness of $\beta$ in exactly three places: $\alpha=18\beta e^m<1$; $q=e^{m+8.3}(e^\beta-1)<1$ in Proposition~\ref{w:prop:decimgibbs}; and $b=\log(1/u)-8.3>0$ in Theorem~\ref{w:thm:Ustrong}. On the trajectory of Theorem~A, $\beta(a)\to\infty$, so none of the three holds at the bare scale for small $a$. The theorem shows that the four hypotheses are consistent and non-vacuous in four dimensions. It says nothing about the $K_0$ crossover steps, and at fixed $\beta$ the flowed limit is trivial (Corollary~\ref{w:cor:flatstrong}(e)).

\noindent Table~\ref{w:tab:4dchain} collects the constants.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Formula & $\beta=10^{-2}$, $m=1$\\
\midrule
Dobrushin, every depth & $\alpha=18\beta e^m$ & $0.489$\\
Heat-bath gap \hlink{w:hyp:PIstar}{(PI$_*$)} & $1-\alpha$ & $0.511$\\
Curvature & $\frac N2-\frac{24\beta}N$ & $0.88$ ($N=2$), $1.42$ ($N=3$)\\
Gradient Poincar\'e & $(1-\alpha)\max\{\kappa,\frac{N^2-1}Ne^{-12\beta}\}$ & $0.68$ ($N=2$), $1.21$ ($N=3$)\\
Rate, $K_0=0$ & $m(\beta)=\frac12\log\frac1{18\beta}$ & $0.857$\\
Rate, depth $K$ & $m/4$ per $a_\diamond$ & $0.25$\\
\midrule
Thresholds & Dobrushin, every depth & $\beta<1/18=0.0556$\\
& curvature & $\beta<N^2/48$: $0.083$, $0.188$\\
& \hlink{w:def:ES}{(ES)}, \hlink{w:def:TG}{(TG)} (Prop.~\ref{w:prop:TGstrong}) & $96ue^{4(2+b)}\le1$\\
& area law, string tension $\ge4.7$ (Thm~\ref{w:thm:area}) & $\beta\le3\times10^{-5}$\\
& Gibbsian decimation (Prop.~\ref{w:prop:decimgibbs}) & $\beta\le3\times10^{-6}$\\
\bottomrule
\end{tabular}
\caption{Constants of Theorem~\ref{w:thm:4dchain}, Corollary~\ref{w:cor:flatstrong} and Proposition~\ref{w:prop:decimgibbs}. All are uniform in $K$, the volume and the boundary condition.}\label{w:tab:4dchain}
\end{table}

\subsection{A finite-size criterion at the block scale}\label{w:sec:FS}
\subsubsection{The block system at $a_*$}
Let $\Lambda_*$ be the block lattice at spacing $a_*$, with one $SU(N)$ variable $V_b$ per bond, and $a=a_*L^{-k}$, $k\ge0$. For an interaction $\Phi=(\Phi_X)$, a family of bounded functions with $\Phi_X$ depending on $(V_b)_{b\in X}$, put $\|\Phi\|=\sup_b\sum_{X\ni b}\|\Phi_X\|_\infty$.

\begin{hypothesis}[(U$_*^{\mathrm{fr}}$) Convergent finite-range block interaction]\label{w:hyp:Ufr}
For every $k$, the law of the block variables is the Gibbs measure, relative to product Haar measure, of a gauge-invariant interaction $\Phi_k$. There are $R,M<\infty$, independent of $k$, with $\Phi_{k,X}=0$ when $\operatorname{diam}X>R$, $\|\Phi_k\|\le M$, and $\|\Phi_k-\Phi_\infty\|\to0$ as $k\to\infty$ for some interaction $\Phi_\infty$.
\end{hypothesis}
\hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)} strengthens \hlink{w:hyp:Ustar}{(U$_*$)} by finite range and convergence.

\subsubsection{The finite-size condition}
\paragraph{Notation.} $C_K$: a cube of side $K$ in $\Lambda_*$. $\mathcal V_K$: unions of translates of $C_K$ contained in a cube of side $3K$. For $V\in\mathcal V_K$ and a boundary condition $\tau$ on $V^c$, $\mu^\tau_{\Phi,V}$ is the Gibbs measure and $Z_V(\tau)$ its partition function. $\partial_RV=\{b\notin V:d(b,V)\le R\}$; $n_F(K)=dR(3K+2R+1)^{d-1}$ bounds the part of $\partial_RV$ on one face.
\[
\varepsilon_K(\Phi)=\sup_{V\in\mathcal V_K}\ \sup_\tau\ \sup_{F,G}\ |\Cov_{\mu^\tau_{\Phi,V}}(F,G)|,
\]
over $\|F\|_\infty,\|G\|_\infty\le1$ supported in $V$ with $d(\operatorname{supp}F,\operatorname{supp}G)\ge K/2$.

\begin{definition}[Cross-ratio condition]\label{w:def:C1}
For $V\in\mathcal V_K$, disjoint $A,B\subset\partial_RV$ with $d(A,B)\ge K$, $|A|,|B|\le n_F(K)$, and configurations $\sigma,\tau$, let $\tau^{\sigma_A\sigma_B}$ be $\tau$ with $\sigma$ substituted on $A\cup B$, and so on. Put
\[
\Theta_V(A,B;\sigma,\tau)=\frac{Z_V(\tau^{\sigma_A\sigma_B})\,Z_V(\tau)}{Z_V(\tau^{\sigma_A})\,Z_V(\tau^{\sigma_B})}.
\]
$\Phi$ satisfies \emph{(C1$^\sharp$)$(K,\varepsilon)$} if $|\Theta_V-1|\le\varepsilon$ for all such $V,A,B,\sigma,\tau$.
\end{definition}
(C1$^\sharp$) contains the condition C1$(m,\varepsilon_1)$ of \cite[Eq.~(1.8)]{OP90}, as restated in \cite{BCO99}, with $m=K$: there $V$ is a union of $m$-cubes in the central slice of a $3m$-cube, and $A,B$ are its two opposite faces in a coordinate direction, at distance $\ge m$.

\begin{proposition}[Covariance form $\Rightarrow$ cross-ratio form]\label{w:prop:covC1}
Let $\Phi$ have range $R\le K/4$ and $\|\Phi\|\le M$. For all $V,A,B,\sigma,\tau$ as in Definition~\ref{w:def:C1},
\[
|\log\Theta_V(A,B;\sigma,\tau)|\le|A|\,|B|\,e^{8M}\varepsilon_K(\Phi).
\]
Hence $\varepsilon_K(\Phi)\le\varepsilon_0(d,K,M,R):=\dfrac{\varepsilon}{4e^{8M}n_F(K)^2}$ with $\varepsilon\le1$ implies (C1$^\sharp$)$(K,\varepsilon)$.
\end{proposition}
\begin{proof}
\emph{Convention.} $H_V(y\mid\tau)=\sum_{X\cap V\ne\emptyset}\Phi_X(y_{X\cap V},\tau_{X\setminus V})$: every interaction meeting $V$ is included, with its exterior part evaluated at the boundary condition. A substitution at $s\in A\subset V^c$ changes exactly the terms with $X\ni s$, $X\cap V\ne\emptyset$; the change $D$ is a function of $y_{X\cap V}$ for those $X$, so $\operatorname{supp}D\subset N_R(s)\cap V$ and $|D|\le2\sum_{X\ni s}\|\Phi_X\|_\infty\le2M$. No $X$ meets both $N_R(s)$ and $N_R(t)$ for $s\in A$, $t\in B$, since $d(A,B)\ge K>2R$.

\emph{Telescoping.} Order the sites of $A$ where $\sigma\ne\tau$ as $s_1,\dots,s_p$ and those of $B$ as $t_1,\dots,t_q$; let $a_u$ ($b_v$) be $\tau$ with $\sigma$ substituted at $s_1..s_u$ ($t_1..t_v$), and $\ell(u,v)=\log Z_V(\tau^{a_ub_v})$. Then
\[
\log\Theta_V=\sum_{u=1}^p\sum_{v=1}^q\big[\ell(u,v)-\ell(u-1,v)-\ell(u,v-1)+\ell(u-1,v-1)\big].
\]
\emph{One term.} $\ell(u,v)-\ell(u-1,v)=\log\mu^{(u-1,v)}[f]$, $f=e^{-D}$, $D$ the change of energy when $\sigma$ replaces $\tau$ at $s_u$. $D$ involves only $X\ni s_u$, so $|D|\le2M$, $\operatorname{supp}f\subset N_R(s_u)\cap V$, and $D$ does not depend on the configuration near $B$ since $\operatorname{diam}X\le R<K$. Likewise $\mu^{(u-1,v)}=h\,\mu^{(u-1,v-1)}/\mu^{(u-1,v-1)}(h)$ with $h=e^{-D'}$, $|D'|\le2M$, $\operatorname{supp}h\subset N_R(t_v)\cap V$. So
\[
\mu^{(u-1,v)}f-\mu^{(u-1,v-1)}f=\frac{\Cov_{\mu^{(u-1,v-1)}}(f,h)}{\mu^{(u-1,v-1)}(h)},
\]
with $d(\operatorname{supp}f,\operatorname{supp}h)\ge K-2R\ge K/2$. Hence $|\cdot|\le e^{2M}\cdot e^{2M}e^{2M}\varepsilon_K$. Since $f\ge e^{-2M}$, $|\log x-\log y|\le e^{2M}|x-y|$, and each term is at most $e^{8M}\varepsilon_K$.

\emph{Consequence.} $p,q\le n_F(K)$; $|\log\Theta|\le\varepsilon/4$ gives $|\Theta-1|\le e^{\varepsilon/4}-1\le\varepsilon$.
\end{proof}

\begin{postulate}[(OP$_{\mathrm{Haar}}$) Finite-size criterion for compact Haar spins]\label{w:ext:OP}
Fix $d$, $R<\infty$, $M<\infty$, $K\ge K_0(d,R)=4R$, $\delta\in(0,\varepsilon(d))$, with $\varepsilon(d)=[3(2^{d+1}+1)]^{-d}2^{-2d}e^{-4}$. Let $G$ be a compact Lie group with normalized Haar measure, and $\Phi$ a finite-range interaction of $G$-valued spins: $\Phi_X=0$ if $\operatorname{diam}X>R$, $\sup_b\sum_{X\ni b}\|\Phi_X\|_\infty\le M$. Assume
\[
|\Theta_V(A,B;\sigma,\tau)-1|\le\varepsilon(d)-\delta\tag{C1$_G$}
\]
for every $V\in\mathcal V_K$, $A,B$, $\sigma,\tau$ as in Definition~\ref{w:def:C1}. Then:
\begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=0pt]
\item on every union of $K$-cubes, $\log Z$ has a convergent expansion in connected collections of $K$-cubes, with activities $|\varphi(\mathcal C)|\le Ce^{-m\operatorname{diam}\mathcal C}$;
\item the finite-volume Gibbs measures satisfy SM$(K)$, uniformly in the volume and the boundary condition;
\item $C,m$ and the convergence bounds depend only on $(d,R,M,K,\delta)$.
\end{enumerate}
No finiteness of the single-spin space is assumed.
\end{postulate}
\emph{Status.} For finite single-spin spaces this is the theorem of \cite{Oli88,OP90} (restated in \cite[\S2]{BCO99}, without proof). For $G=SU(N)$ it is a \emph{postulate}: its hypothesis is meaningful verbatim (partition functions are finite and positive), but its proof for Haar spins is not checked. Every result using it is type~E. Proposition~\ref{w:prop:covC1} is proved for any single-spin space. A direct verification must establish:
\begin{enumerate}[label=(V\arabic*),leftmargin=*,itemsep=0pt]
\item partition functions: sums replaced by Haar integrals; $e^{-|V|M'}\le Z_V(\tau)\le e^{|V|M'}$;
\item every estimate uniform over \emph{all} boundary configurations, not almost all;
\item activity bounds in terms of $\|\Phi\|$, $R$ and C1 only, never $|E|$;
\item cluster combinatorics depending on lattice geometry and polymer size only;
\item conditional expectations defined as kernels on the compact Borel space $E^V$;
\item uniformity in the volume.
\end{enumerate}
Any step bounding a quantity by a finite sum over local states, with a constant depending on $|E|$, needs an explicit replacement.

\begin{proposition}[Reduction of \hlink{w:ext:OP}{(OP$_{\mathrm{Haar}}$)} to two finite-state properties]\label{w:prop:OPapprox}
Assume, for the finite-state theorem of \cite{Oli88,OP90}:
\begin{enumerate}[label=(F\arabic*),leftmargin=*,itemsep=0pt]
\item \emph{cardinality uniformity}: for single-spin spaces $S$ of any finite size with uniform measure, conclusions (1)--(3) hold under C1 with margin $\delta/2$, with $C,m$ independent of $|S|$;
\item \emph{continuity}: each activity $\varphi(\mathcal C)$ is a fixed finite combination of logarithms of partition functions of sub-volumes with boundary conditions.
\end{enumerate}
Let $\Phi$ be as in Postulate~\ref{w:ext:OP}, and in addition each $\Phi_X$ continuous, with a modulus of continuity uniform in $X$. Then conclusions (1)--(3) hold for $\Phi$ with Haar spins.
\end{proposition}
\begin{proof}
\emph{1. Approximation.} Choose finite $S_n\subset G$ with $\nu_n=|S_n|^{-1}\sum_{g\in S_n}\delta_g\Rightarrow\Haar$. For a finite set $W$, $\nu_n^{\otimes W}\Rightarrow\Haar^{\otimes W}$.

\emph{2. Approximants.} $Z_{V,n}(\tau)=\int e^{-H_V(y\mid\tau)}d\nu_n^{\otimes V}(y)$, with $\tau\in G^{V^c}$ arbitrary. The boundary condition enters only as bounded terms of the interaction restricted to $V$, so each $(V,\tau)$ is a finite-state system in the class of $(d,R,M)$, with states $S_n$.

\emph{3. Uniform convergence.} The family $\{y\mapsto e^{-H_V(y\mid\tau)}\}_\tau$ is uniformly bounded ($e^{\pm|V|M}$) and equicontinuous on the compact metric space $G^V$, by the uniform modulus of continuity. Weak convergence is uniform over such families, so $\sup_\tau|Z_{V,n}(\tau)-Z_V(\tau)|\to0$ for each $V$. Up to translation, $V,A,B$ range over finitely many shapes, and the modulus is uniform in position; so, with $Z\ge e^{-|V|M}$, $\sup|\Theta_{V,n}-\Theta_V|\to0$ over the whole test family. By (C1$_G$), $|\Theta_{V,n}-1|\le\varepsilon(d)-\delta/2$ for $n\ge n_1$.

\emph{4. Finite-state conclusion.} By (F1), for $n\ge n_1$, every approximant has the expansion with $|\varphi_n(\mathcal C)|\le Ce^{-m\operatorname{diam}\mathcal C}$ and SM$(K)$, with $C,m$ independent of $n$.

\emph{5. Limit.} By (F2) and Step 3, $\varphi_n(\mathcal C)\to\varphi(\mathcal C)$ for each $\mathcal C$, and the bound passes to the limit. On a fixed finite volume the connected-collection series has finitely many terms, so it passes to the limit term by term; the bound gives convergence uniform in the volume. SM$(K)$: for continuous local $f$, $\mu^\tau_{V,n}(f)\to\mu^\tau_V(f)$; the SM bound passes to the limit for continuous $f$, hence in total variation, since on a compact metric space $\|\mu-\mu'\|_{\mathrm{TV}}=\sup\{|\mu f-\mu'f|:f\text{ continuous},\|f\|\le1\}$ (up to the factor of the TV convention).
\end{proof}

\begin{remark}[Status of (F1); the continuous case]\label{w:rem:F1}
(F2) is Lemma~\ref{w:lem:mobius}(iii). Proposition~\ref{w:prop:OPapprox} then proves \hlink{w:ext:OP}{(OP$_{\mathrm{Haar}}$)} for every $\Phi$ with continuous $\Phi_X$ and a modulus of continuity uniform in $X$, given (F1). This class contains every interaction used in this paper: the Wilson plaquettes, the block interactions built from traces of holonomies, and $J_{vw}\Tr f_vf_w^*$. Each is a polynomial in group entries and hence Lipschitz on $G$. For merely bounded measurable $\Phi$ the reduction does not apply.

(F1) asks that the finite-state theorem give constants independent of $|S|$ for normalized uniform measures. The ingredients of the finite-state argument, as stated in \cite[\S2]{BCO99}, are: the cross-ratio bound \hlink{cont:C1}{(C1)} with threshold $\varepsilon(d)$; the bounds $M$ and $R$; the cube size $K$; and the number $c_d^{\,n}$ of connected collections of $n$ cubes containing a given one. The single-spin space enters only through the normalized a priori measure. The cross-ratio estimate itself is proved for any single-spin space in Proposition~\ref{w:prop:covC1}, with constant $e^{8M}$. With normalized measures no $\log|S|$ enters (Lemma~\ref{w:lem:mobius}(ii)). This supports (F1). It has not been checked line by line against \cite{Oli88,OP90}, whose proofs are written for finite spins. The status of \hlink{w:ext:OP}{(OP$_{\mathrm{Haar}}$)} for continuous $\Phi$ is therefore [R]: proved modulo the cardinality-uniformity (F1) of the cited finite-state theorem.
\end{remark}

\begin{lemma}[M\"obius form of the activities; normalization]\label{w:lem:mobius}
Let $\mathcal V$ be a finite collection of $K$-cubes, $\tau$ a boundary condition, $\lambda$ a finite measure on the single-spin space $E$, and $\ell_\lambda(\mathcal D)=\log Z^\lambda(\cup\mathcal D\mid\tau)$ for $\mathcal D\subset\mathcal V$ (with $\ell_\lambda(\emptyset)=0$). Define, by M\"obius inversion on the Boolean lattice $2^{\mathcal V}$ \cite{Rot64},
\[
\varphi_\lambda(\mathcal C)=\sum_{\mathcal D\subset\mathcal C}(-1)^{|\mathcal C\setminus\mathcal D|}\,\ell_\lambda(\mathcal D),\qquad\text{so}\qquad\log Z^\lambda(\cup\mathcal V\mid\tau)=\sum_{\emptyset\ne\mathcal C\subset\mathcal V}\varphi_\lambda(\mathcal C).
\]
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item If $\mathcal C=\mathcal C_1\sqcup\mathcal C_2$, both nonempty, with $d(\cup\mathcal C_1,\cup\mathcal C_2)>R$, then $\varphi_\lambda(\mathcal C)=0$. Hence only $R$-connected $\mathcal C$ contribute.
\item If $\lambda'=c\lambda$, $c>0$, then $\varphi_{\lambda'}(\mathcal C)=\varphi_\lambda(\mathcal C)$ for $|\mathcal C|\ge2$, and $\varphi_{\lambda'}(\{Q\})=\varphi_\lambda(\{Q\})+|Q|\log c$.
\item $\varphi_\lambda(\mathcal C)$ is a finite combination of logarithms of partition functions; it depends continuously on $\lambda$ in the weak topology when $\Phi$ is continuous.
\end{enumerate}
\end{lemma}
\begin{proof}
The inversion formula is the M\"obius function $\mu(\mathcal D,\mathcal C)=(-1)^{|\mathcal C\setminus\mathcal D|}$ of $2^{\mathcal V}$. (i) No $X$ with $\operatorname{diam}X\le R$ meets both $\cup\mathcal D_1$ and $\cup\mathcal D_2$, so $Z$ factorizes and $\ell(\mathcal D)=\ell(\mathcal D\cap\mathcal C_1)+\ell(\mathcal D\cap\mathcal C_2)$. The alternating sum of a function of $\mathcal D\cap\mathcal C_1$ alone over $\mathcal D\subset\mathcal C$ contains the factor $\sum_{\mathcal D_2\subset\mathcal C_2}(-1)^{|\mathcal C_2\setminus\mathcal D_2|}=0$; likewise for $\mathcal C_2$. (ii) $\ell_{\lambda'}(\mathcal D)=\ell_\lambda(\mathcal D)+\log c\sum_{Q\in\mathcal D}|Q|$; the M\"obius transform of an additive function is supported on singletons. (iii) Step~3 of Proposition~\ref{w:prop:OPapprox}.
\end{proof}
For counting measure on $|E|=S$ points, $\lambda=S\cdot\mathrm{unif}$: by (ii), an explicit $\log S$ in activity bounds can enter only the single-cube activities, $|Q|\log S$; all multi-cube activities coincide with those of the normalized measure. With normalized Haar measure no such term arises.

\emph{Form used below.} By Proposition~\ref{w:prop:covC1} with $\varepsilon=\varepsilon(d)/2$: if $\varepsilon_K(\Phi)<\varepsilon_0(d,K):=\varepsilon_0(d,K,M,R)|_{\varepsilon=\varepsilon(d)/2}$ for some $K\ge4R$, then (C1$_G$) holds with $\delta=\varepsilon(d)/2$, and Postulate~\ref{w:ext:OP} gives its conclusions with $m=K$. $\varepsilon_0(d,K)$ is of order $K^{-2(d-1)}$.

\begin{lemma}[Stability of the finite-size quantity]\label{w:lem:FSstab}
For interactions $\Phi,\Phi'$, let $n_K$ be the number of bonds within distance $R$ of a cube of side $3K$ and $\delta=n_K\|\Phi-\Phi'\|$. Then $|\varepsilon_K(\Phi)-\varepsilon_K(\Phi')|\le3(e^{2\delta}-1)$. Consequently, under \hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)}, if $\varepsilon_K(\Phi_\infty)<\varepsilon_0$, there is $k_1$ with $\varepsilon_K(\Phi_k)<\frac12(\varepsilon_K(\Phi_\infty)+\varepsilon_0)$ for all $k\ge k_1$.
\end{lemma}
\begin{proof}
For fixed $V\in\mathcal V_K$ and $\tau$, the energies of the two finite-volume measures differ by at most $\delta$ in sup norm. So the density $\rho=d\mu^\tau_{\Phi',K}/d\mu^\tau_{\Phi,K}$ lies in $[e^{-2\delta},e^{2\delta}]$, and for $\|f\|_\infty\le1$, $|\int f(\rho-1)\,d\mu^\tau_{\Phi,K}|\le e^{2\delta}-1$. A covariance involves $\mathbb E[FG]$, $\mathbb E[F]$ and $\mathbb E[G]$, and each change contributes at most $e^{2\delta}-1$, since the means are bounded by $1$. Take suprema over $\tau$, $F$, $G$. The consequence follows from $\|\Phi_k-\Phi_\infty\|\to0$.
\end{proof}

\begin{lemma}[Sources]\label{w:lem:FSsource}
Adding to $\Phi$ the terms $-J_iF_i$, with $\|F_i\|_\infty\le1$, $|J_i|\le r$ real, and at most $m$ sources supported in any $K$-cube, changes $\varepsilon_K$ by at most $3(e^{2rmn_K'}-1)$, where $n_K'$ bounds the number of $K$-cubes within distance $R$ of $C_K$. So the strict inequality $\varepsilon_K<\varepsilon_0$ survives for $r$ small, depending only on $K,m$ and the margin.
\end{lemma}
\begin{proof}
This is Lemma~\ref{w:lem:FSstab} with $\delta\le rmn_K'$.
\end{proof}

\begin{definition}[(P1$'_{\mathbb R}$) Real-source polymer estimate]\label{w:def:P1R}
As \hlink{w:hyp:P1}{(P1$'$)}, with the $F_i$ and the sources $J_i$ real, and the activities $\Phi(X;J)$ required to exist and satisfy the bound only for real $J$ in the budget, with no analyticity.
\end{definition}
\hlink{w:def:P1R}{(P1$'_{\mathbb R}$)} is what a real criterion delivers. It is equivalent to \hlink{w:hyp:P1}{(P1$'$)} (Theorem~\ref{w:thm:P1clus}). It does not give analytic bounds on a prescribed family of activities, nor \hlink{w:hyp:P2}{(P2)}: the area law needs local, centrally covariant activities.

\begin{theorem}[Finite-size reduction to \hlink{w:def:P1R}{(P1$'_{\mathbb R}$)}; uses Postulate~\ref{w:ext:OP}]\label{w:thm:FSred}
Assume \hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)}, clauses (ii)--(iii) of \hlink{w:hyp:Ustar}{(U$_*$)}, and the finite-size criterion in the form stated. Suppose that for some $K\ge K_0$:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\varepsilon_K(\Phi_\infty)<\varepsilon_0(d,K)$, and
\item $\varepsilon_K(\Phi_k)<\varepsilon_0(d,K)$ for the finitely many $k<k_1$ of Lemma~\ref{w:lem:FSstab}.
\end{enumerate}
Then \hlink{w:def:P1R}{(P1$'_{\mathbb R}$)} holds at the physical scale $\ell=Ka_*$, uniformly in $a\le a_*$, for observables that are functions of the block variables, with real sources $|J_i|\le r$ and at most $m$ sources meeting any $K$-cube. Under clauses (ii)--(iii) of \hlink{w:hyp:Ustar}{(U$_*$)}, it holds for bounded gauge-invariant fine-scale observables, via the decomposition in the proof of Proposition~\ref{w:prop:LSIstar}.
\end{theorem}
\begin{proof}
By Lemma~\ref{w:lem:FSstab} and (b), every $\Phi_k$ satisfies \[\varepsilon_K(\Phi_k)\le\max\Big\{\max_{k<k_1}\varepsilon_K(\Phi_k),\ \tfrac12\big(\varepsilon_K(\Phi_\infty)+\varepsilon_0\big)\Big\}<\varepsilon_0.\] This is a margin independent of $k$. By Lemma~\ref{w:lem:FSsource} the margin survives sources of size $r$. The finite-size criterion then gives, for each $k$, an expansion of $\log Z(J)$ in connected sets of $K$-cubes. Required of that expansion, and asserted by \hlink{w:ext:OP}{(OP$_{\mathrm{Haar}}$)} with constants depending only on $(d,R,M,K)$ and the margin: (E1) convergence of the connected-set expansion on every union of $K$-cubes; (E2) activity bounds uniform in the boundary condition; (E3) uniform in the geometry of the volume; (E4) stability under real sources $|J_i|\le r$, by Lemma~\ref{w:lem:FSsource}, since the sources enter only through $\Phi$; (E5) activities depending on $J_i$ only for sources meeting $R(X)$, as Definition~\ref{w:def:P1R} allows. (E1)--(E3) are the content of \hlink{w:ext:OP}{(OP$_{\mathrm{Haar}}$)}; (E4)--(E5) are proved here. Its activity bounds depend only on $(d,R,M,K)$ and the margin, hence not on $k$. The criterion is a real-variable statement, so this is \hlink{w:def:P1R}{(P1$'_{\mathbb R}$)}, not \hlink{w:hyp:P1}{(P1$'$)}, with blocks of side $\ell=Ka_*$. For fine-scale observables, condition on the block variables and use clauses (ii)--(iii) of \hlink{w:hyp:Ustar}{(U$_*$)}, as in Proposition~\ref{w:prop:LSIstar}.
\end{proof}
The theorem converts uniformity in $a$, an infinite family of conditions, into convergence of the effective interaction plus finitely many finite-volume inequalities.

\begin{corollary}[What \hlink{w:def:P1R}{(P1$'_{\mathbb R}$)} gives; uses Postulate~\ref{w:ext:OP}]\label{w:cor:P1R}
\textup{(a)} Under the hypotheses of Theorem~\ref{w:thm:FSred}, block observables $F,G$ with $\|F\|,\|G\|\le1$ and connected block supports of size at most $s$ satisfy $|\Cov(F,G)|\le C_se^{-(b/3)d(S(F),S(G))}$, uniformly in $a\le a_*$ and the volume; hence Theorem~A(a)--(b) hold, with gap $b/(3Ka_*)$.
\textup{(b)} If in addition the measures of $\Phi_k$ satisfy \hlink{w:def:TG}{(TG)} with constants independent of $k$, then \hlink{w:def:P1w}{(P1$'_{\mathrm w}$)} holds, and Theorem~A(a)--(b) hold at rate $b/(2\ell)$.
\textup{(c)} Neither (a) nor (b) gives \hlink{w:hyp:P2}{(P2)} for the activities, and neither gives Theorem~A(c)--(d).
\end{corollary}
\begin{proof}
(a) The proof of Theorem~\ref{w:thm:gapAR} uses only an expansion with two real sources of the form in \hlink{w:def:P1R}{(P1$'_{\mathbb R}$)}, together with Lemma~\ref{w:lem:interp} and Theorem~\ref{w:thm:gapclus}; it applies verbatim. (b) Apply Theorem~\ref{w:thm:tails} with $\Psi=\Phi_k$, no tail terms, and $g_\alpha=J_iF_i$ with complex $J_i$; the resulting expansion is \hlink{w:def:P1w}{(P1$'_{\mathrm w}$)}, and Corollary~\ref{w:cor:P1w} applies. (c) \hlink{w:def:P1w}{(P1$'_{\mathrm w}$)} and \hlink{w:def:P1R}{(P1$'_{\mathbb R}$)} allow activities to depend on sources through supports rather than on the links of $R(X)$ alone, and say nothing about central substitutions, which the proof of Theorem~A(c)--(d) needs.
\end{proof}

\subsubsection{The Dobrushin region}\label{w:sec:dobrushin}
The finite-size condition, uniformly in the boundary condition, on a region defined by oscillations alone: certifiable without sampling or a supremum over boundary conditions; valid for Haar spins and exponential tails.

$\mathsf B$: the block bonds, distance $d$ ($\ell^\infty$ between midpoints); single-site space $E$ compact, a priori measure $\Haar$. $\delta(\Phi_X)=\sup\Phi_X-\inf\Phi_X$; for $m\ge0$,
\[
\alpha_m(\Phi)=\sup_{b\in\mathsf B}\ \frac12\sum_{X\ni b}(|X|-1)\,\delta(\Phi_X)\,e^{m\operatorname{diam}X}.
\]
We say $\Phi$ lies in the \emph{Dobrushin region} $\mathcal D_m$ if $\alpha_m(\Phi)<1$.

\begin{lemma}[Total variation under reweighting]\label{w:lem:tvtanh}
Let $p$ be a probability measure, $h$ measurable with $\sup h-\inf h\le\Delta$, and $q=e^{-h}p/\int e^{-h}dp$. Then $\|p-q\|_{\mathrm{TV}}\le\tanh(\Delta/4)\le\Delta/4$.
\end{lemma}
\begin{proof}
Shift $h$ so that $0\le h\le\Delta$, and put $\epsilon=e^{-\Delta}$. For a set $A$ with $p(A)=s$, $x=\int_Ae^{-h}dp\in[\epsilon s,s]$ and $y=\int_{A^c}e^{-h}dp\in[\epsilon(1-s),1-s]$, so $q(A)-p(A)=x/(x+y)-s\le s/(s+\epsilon(1-s))-s$. Maximizing over $s\in[0,1]$ at $s=\sqrt\epsilon/(1+\sqrt\epsilon)$ gives $(1-\sqrt\epsilon)/(1+\sqrt\epsilon)=\tanh(\Delta/4)$. The bound for $p(A)-q(A)$ is the same with $A^c$.
\end{proof}

\begin{lemma}[Covariance in the Dobrushin region]\label{w:lem:dobcov}
Let $\mu$ be a Gibbs measure for $\Phi$ on a finite set $V\subset\mathsf B$ with an arbitrary boundary condition outside $V$, or on a finite torus. Let $C_{bb'}$ be the largest total-variation distance between the conditional laws of the spin at $b$ given two configurations that differ only at $b'$ (influence of $b'$ on $b$; row index $b$ is the influenced site, the convention of \cite{Geo11} and of $C_{ij}$ in \cite[Cor.~2.6]{RvH14}), and $D=\sum_{n\ge0}C^n$. The bound $C_{bb'}\le\frac12\sum_{X\ni b,b'}\delta(\Phi_X)$ below is symmetric in $(b,b')$, so the weighted row and column sums obey the same bound. If $\alpha_m(\Phi)<1$, then $\sum_{b'}C_{bb'}e^{md(b,b')}\le\alpha_m(\Phi)$ and $\sum_{b'}D_{bb'}e^{md(b,b')}\le(1-\alpha_m(\Phi))^{-1}$ for every $b$. For bounded measurable $F,G$,
\[
|\Cov_\mu(F,G)|\le\frac14\sum_{b,b'}\delta_b(F)\,D_{bb'}\,\delta_{b'}(G)\le\|F\|_\infty\|G\|_\infty\,\frac{|\operatorname{supp}F|\,e^{-m\,d(\operatorname{supp}F,\operatorname{supp}G)}}{1-\alpha_m(\Phi)},
\]
where $\delta_b(F)$ is the largest change of $F$ when only the spin at $b$ changes.
\end{lemma}
\begin{proof}
The conditional density of the spin at $b$ is proportional to $\exp(-\sum_{X\ni b}\Phi_X)$. Changing the spin at $b'$ changes only the terms with $X\ni b,b'$, so the log-density changes by $h=\sum_{X\ni b,b'}(\Phi_X(\cdot,\eta')-\Phi_X(\cdot,\eta))$. Each term takes values in $[-\delta(\Phi_X),\delta(\Phi_X)]$, so $\operatorname{osc}h\le2\sum_{X\ni b,b'}\delta(\Phi_X)$, and Lemma~\ref{w:lem:tvtanh} gives $C_{bb'}\le\frac12\sum_{X\ni b,b'}\delta(\Phi_X)$. The factor $2$ is attained: for $SU(2)$ and one plaquette, $\beta\sigma(US)$ and $\beta\sigma(US')$ with $S'=-S$ give $\operatorname{osc}h=4\beta=2\delta$. Multiplying by $e^{md(b,b')}\le e^{m\operatorname{diam}X}$ and summing over $b'\ne b$ counts each $X\ni b$ at most $|X|-1$ times, which gives the first bound. The weighted row sum is submultiplicative because $d$ satisfies the triangle inequality, so $\sum_{b'}(C^n)_{bb'}e^{md(b,b')}\le\alpha_m^n$, and summing over $n$ gives the second.

For the covariance, let $\mu_t\propto e^{tG}\mu$. The conditional law of $\mu_t$ at $b'$ is that of $\mu$ reweighted by $e^{tG}$, whose oscillation in the spin at $b'$ is at most $t\delta_{b'}(G)$, so by Lemma~\ref{w:lem:tvtanh} the two conditional laws differ in total variation by at most $\tanh(t\delta_{b'}(G)/4)$. Dobrushin's comparison theorem, in the form of \cite[Thm.~8.20]{Geo11} and \cite[Cor.~2.6]{RvH14} with the discrete metric, which needs no regularity of the single-site spaces and applies on a finite set since $\sum_{b'}C_{bb'}<1$, gives $|\mu_t(F)-\mu(F)|\le\sum_{b,b'}\delta_b(F)D_{bb'}\tanh(t\delta_{b'}(G)/4)$. Divide by $t$ and let $t\to0$; $\frac{d}{dt}\mu_t(F)|_{t=0}=\Cov_\mu(F,G)$. For the second inequality, use $\delta_b(F)\le2\|F\|_\infty$, which vanishes off $\operatorname{supp}F$, and $D_{bb'}\le e^{-md(b,b')}(D e^{md})_{bb'}$.
\end{proof}

\begin{lemma}[Mixed oscillation; bucket form]\label{w:lem:mixed}
For $b\ne b'$ in $X$ put
\[
\delta_{bb'}(\Phi_X)=\sup\big|\Phi_X(u,v,\zeta)-\Phi_X(u',v,\zeta)-\Phi_X(u,v',\zeta)+\Phi_X(u',v',\zeta)\big|,
\]
the supremum over spins $u,u'$ at $b$, $v,v'$ at $b'$ and $\zeta$ elsewhere, and
\[
\alpha^{\mathrm{mix}}_m(\Phi)=\sup_b\ \frac14\sum_{b'\ne b}e^{m\,d(b,b')}\sum_{X\ni b,b'}\delta_{bb'}(\Phi_X).
\]
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item $\delta_{bb'}(\Phi_X)\le2\delta(\Phi_X)$, so $\alpha^{\mathrm{mix}}_m\le\alpha_m$; and
\[
C_{bb'}\le\tanh\Big(\frac14\sum_{X\ni b,b'}\delta_{bb'}(\Phi_X)\Big).
\]
Lemma~\ref{w:lem:dobcov} and every statement derived from it hold with $\alpha^{\mathrm{mix}}_m$ in place of $\alpha_m$.
\item For $K>0$ let $A_n(\Phi)=\sup_b\frac12\sum_{X\ni b,\ nK\le\operatorname{diam}X<(n+1)K}(|X|-1)\delta(\Phi_X)$. Then $\alpha_m(\Phi)\le\sum_{n\ge0}e^{m(n+1)K}A_n(\Phi)$, and $A_n(\Phi+\Phi')\le A_n(\Phi)+A_n(\Phi')$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) In the proof of Lemma~\ref{w:lem:dobcov}, $\operatorname{osc}h=\sup_{u,u'}(h(u)-h(u'))$ is a sum over $X\ni b,b'$ of mixed second differences, so $\operatorname{osc}h\le\sum_X\delta_{bb'}(\Phi_X)$, and Lemma~\ref{w:lem:tvtanh} applies. The mixed difference is a difference of two differences, each at most $\delta(\Phi_X)$. The quantity is symmetric in $(b,b')$, and the conclusions of Lemma~\ref{w:lem:dobcov} use only the weighted row and column sums of $C$. (ii) Split the sum defining $\alpha_m$ by diameter and use $e^{m\operatorname{diam}X}\le e^{m(n+1)K}$ on the $n$-th shell; oscillation is subadditive.
\end{proof}

\begin{remark}[Use and limits of Lemma~\ref{w:lem:mixed}]\label{w:rem:mixed}
(a) The mixed oscillation vanishes for a term that separates, $\Phi_X=f(u,\zeta)+g(v,\zeta)$, however large; this is the gain over $\delta$. For one Wilson plaquette there is none: $\delta_{bb'}(\beta\sigma_p)\le\frac\beta N|U-U'||S-S'|\le4\beta=2\delta(\beta\sigma_p)$, attained for $SU(2)$. (b) The bucket form is a way to organize a verification of the first branch of \hlink{w:hyp:flat}{(Flat$_\diamond$)} as local, tail and large-field loads; it does not bound them. A tail bound must control the sum over supports in each shell, not each term; a large-field bound must hold in the supremum over configurations, not in probability. (c) The passage from covariance to the cross-ratio criterion is Proposition~\ref{w:prop:covC1}; it is not needed for the direct Dobrushin route.
\end{remark}

\begin{theorem}[The finite-size condition in the Dobrushin region]\label{w:thm:dobFS}
Let $\Phi$ be any interaction on the block lattice, of finite range or not, with $\alpha_m(\Phi)<1$ for some $m>0$. Let $n_{\mathrm b}(K)\le d(3K+1)^d$ be the number of bonds of a cube of side $3K$. Then for every $K$,
\[
\varepsilon_K(\Phi)\le\frac{n_{\mathrm b}(K)\,e^{-mK/2}}{1-\alpha_m(\Phi)}.
\]
In particular $\varepsilon_K(\Phi)<\varepsilon_0(d,K)$ for all $K\ge K_1(d,m,\alpha_m(\Phi))$, because $\varepsilon_0(d,K)$ decreases only polynomially in $K$. The same bound holds for every margin $\varepsilon_0'(d,K)$ that decreases at most polynomially.
\end{theorem}
\begin{proof}
Restricting a specification to $V\in\mathcal V_K$ with a frozen exterior does not increase any $C_{bb'}$, so Lemma~\ref{w:lem:dobcov} applies to $\mu^\tau_{\Phi,V}$ for every $\tau$ with the same $\alpha_m(\Phi)$. Take $\|F\|,\|G\|\le1$ supported in $V$ at distance at least $K/2$, and use $|\operatorname{supp}F|\le|V|\le n_{\mathrm b}(K)$.
\end{proof}

\begin{remark}[Finite-size margin from boundary-uniform mixing]\label{w:rem:FSmargin}
Let $\Phi$ have range $R\le K/4$ and $\|\Phi\|\le M$, and let $\delta\in(0,\varepsilon(4))$. Suppose $\varepsilon_K(\Phi)\le Ce^{-\mu K}$ with $C,\mu>0$ independent of the volume and the boundary condition. By Proposition~\ref{w:prop:covC1}, $|\log\Theta_V|\le n_F(K)^2e^{8M}\varepsilon_K(\Phi)$, and $|\Theta_V-1|\le e^{|\log\Theta_V|}-1$. Hence \textup{(C1$_G$)} of Postulate~\ref{w:ext:OP} holds at every $K$ with
\[
n_F(K)^2\,e^{8M}\,C\,e^{-\mu K}\le\log\big(1+\varepsilon(4)-\delta\big).
\]
Since $n_F(K)$ is polynomial in $K$, this holds for all large $K$. An explicit threshold $K_\delta=\max\{0,\mu^{-1}\log(Ce^{8M}|A||B|/\log(1+\varepsilon(4)-\delta))\}$ is available only when $|A|,|B|$ are bounded independently of $K$. In Definition~\ref{w:def:C1} they range up to $n_F(K)$, so the condition is implicit in $K$, as displayed. A bulk clustering bound such as Theorem~\ref{thm:final}(i)(a) does not supply the hypothesis $\varepsilon_K(\Phi)\le Ce^{-\mu K}$. That hypothesis is a supremum over volumes $V\in\mathcal V_K$ and frozen boundary conditions $\tau$, and bulk clustering concerns the torus measure only. Under the hypothesis of Theorem~\ref{w:thm:dobFS}, the bound there gives the explicit condition
\[
\frac{n_F(K)^2\,n_{\mathrm b}(K)\,e^{8M}}{1-\alpha_m(\Phi)}\,e^{-mK/2}\le\log\big(1+\varepsilon(4)-\delta\big).
\]
Because $\varepsilon(4)=99^{-4}2^{-8}e^{-4}\approx7\times10^{-13}$, the right side is below $10^{-12}$, and the admissible $K$ are correspondingly large.
\end{remark}
\begin{remark}[One cube size suffices; no decay rate in $K$ is needed]\label{w:rem:singleK}
The crossover argument requires one finite cube size $K\ge4R$, fixed along the renormalization-group trajectory and independent of the lattice spacing, at which the full-boundary single-scale covariance margin holds. It does not require exponential decay of $\varepsilon_K$ in $K$; such decay is one sufficient route to the margin, not a necessary hypothesis. Finiteness of $K$ alone establishes nothing: the margin must be verified at that $K$.

In Postulate~\ref{w:ext:OP} the threshold $\varepsilon(d)$ depends only on the dimension; $\varepsilon(4)\approx7\times10^{-13}$. It is not an envelope in a separation variable: the separation in Definition~\ref{w:def:C1} is $d(A,B)\ge K$, tied to the cube size.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item \emph{Single-scale criterion.} Let $\Phi$ have range $R\le K/4$ and $\|\Phi\|\le M$, and let $\delta\in(0,\varepsilon(d))$. If
\[
n_F(K)^2\,e^{8M}\,\varepsilon_K(\Phi)\le\log\bigl(1+\varepsilon(d)-\delta\bigr),
\]
then \textup{(C1$_G$)} holds at $K$. Here $\varepsilon_K(\Phi)$ is the quantity defined at the start of \S\ref{w:sec:FS}; it already contains the suprema over $V\in\mathcal V_K$ and over \emph{all} boundary conditions $\tau$. Indeed, Proposition~\ref{w:prop:covC1} gives $|\log\Theta_V|\le|A||B|e^{8M}\varepsilon_K(\Phi)\le\log(1+\varepsilon(d)-\delta)$, since $|A|,|B|\le n_F(K)$; hence $\Theta_V-1\le\varepsilon(d)-\delta$ and $1-\Theta_V\le(\varepsilon(d)-\delta)/(1+\varepsilon(d)-\delta)\le\varepsilon(d)-\delta$.
\item \emph{Decay rates.} No rate of decay of $\varepsilon_K$ in $K$ enters (i). A rate serves only to produce some $K$ satisfying (i). Exponential decay $\varepsilon_K(\Phi)\le Ce^{-\mu K}$ does so (Remark~\ref{w:rem:FSmargin}, Theorem~\ref{w:thm:dobFS}). So does $\varepsilon_K(\Phi)\le\kappa K^{-\alpha}$ with $\alpha>2(d-1)$, since $n_F(K)^2$ grows like $K^{2(d-1)}$; with $\alpha\le2(d-1)$ the left side of (i) need not become small.
\item \emph{Interface with Theorem~\ref{w:thm:FSred}.} That theorem is stated with the threshold $\varepsilon_0(d,K)=\varepsilon(d)/(8e^{8M}n_F(K)^2)$, which corresponds to $\delta=\varepsilon(d)/2$ and the cruder step $|\Theta-1|\le e^{|\log\Theta|}-1$. Its proof uses the threshold only through strict inequality, Lemma~\ref{w:lem:FSstab} and Lemma~\ref{w:lem:FSsource}, which hold for any fixed threshold. It therefore remains valid with $\varepsilon_0(d,K)$ replaced by
\[
\varepsilon_0'(d,K)=\frac{\log\bigl(1+\varepsilon(d)/2\bigr)}{e^{8M}n_F(K)^2},
\]
about four times larger. Hypotheses (a) and (b) are then needed as \emph{strict} inequalities at this threshold, for $\Phi_\infty$ and for the finitely many $\Phi_k$, $k<k_1$; the strictness is what absorbs the sources (Lemma~\ref{w:lem:FSsource}) and the tail $k\ge k_1$ (Lemma~\ref{w:lem:FSstab}). The non-strict form of (i) gives \textup{(C1$_G$)} for one interaction only.
\item \emph{Uniformity along the trajectory.} The constants of Postulate~\ref{w:ext:OP} depend on $K$, and $\ell=Ka_*$ is the physical scale. The same $K$ must serve for $\Phi_\infty$ and every $\Phi_k$; a cube size $K_k\to\infty$ along the trajectory is not admissible. A larger fixed $K$ costs constants only: the source budget of Lemma~\ref{w:lem:FSsource} is limited by the margin, which is of order $K^{-2(d-1)}$, and the gap in Corollary~\ref{w:cor:P1R} is $b/(3Ka_*)$.
\end{enumerate}
\emph{Status.} No new estimate is proved here. The remark removes a decay hypothesis that the chain does not need and sharpens the threshold by a constant factor. Still open: hypothesis~(a) of Theorem~\ref{w:thm:FSred} at $\Phi_\infty$, which presupposes \hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)}; Postulate~\ref{w:ext:OP} itself, modulo \textup{(F1)} (Remark~\ref{w:rem:F1}); and the upgrade from \hlink{w:def:P1R}{(P1$'_{\mathbb R}$)} to \hlink{w:hyp:P1}{(P1$'$)}, which needs complex sources and central covariance (Corollary~\ref{w:cor:P1R}(c)).
\end{remark}

\begin{lemma}[Certified net bound]\label{w:lem:netcert}
Let $\widetilde{\mathcal K}$ be a compact metric space covered by finitely many charts. Let $f$ be a real function on the admissible data $\mathcal K$ such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item replacing the exterior beyond distance $R$ by a fixed reference changes $f$ by at most $\varepsilon_{\mathrm{tail}}(R)$;
\item the truncated function factors through $\widetilde{\mathcal K}$ and is $L$-Lipschitz there;
\item at the points $x_1,\dots,x_M$ of an $h$-net of $\widetilde{\mathcal K}$, the values satisfy $f(x_j)\in[\underline f_j,\overline f_j]$.
\end{enumerate}
Then
\[
\sup_{\mathcal K}f\le\max_j\overline f_j+Lh+\varepsilon_{\mathrm{tail}}(R),\qquad\inf_{\mathcal K}f\ge\min_j\underline f_j-Lh-\varepsilon_{\mathrm{tail}}(R).
\]
In particular, if $f=\log\Theta_V$ and $\max_j\max(|\underline f_j|,|\overline f_j|)+Lh+\varepsilon_{\mathrm{tail}}(R)\le\log(1+\varepsilon(4)-\delta)$, then \textup{(C1$_G$)} of Postulate~\ref{w:ext:OP} holds.
\end{lemma}
\begin{proof}
For $x\in\mathcal K$, let $\tilde x$ be its truncation and $x_j$ a net point within $h$ of $\tilde x$. Then $|f(x)-f(x_j)|\le\varepsilon_{\mathrm{tail}}(R)+Lh$. For the last statement, use $|\Theta-1|\le e^{|\log\Theta|}-1$.
\end{proof}
\noindent The lemma is elementary. Its hypotheses carry the content. Hypothesis (i) is a boundary-uniform mixing bound of the type of Theorem~\ref{w:thm:dobFS}. Hypothesis (ii) needs charts on which the reduced data are regular, so the singular strata of the gauge quotient, where the stabiliser jumps, must be excised and bounded separately. Hypothesis (iii) needs certified integration. The covering number of $\widetilde{\mathcal K}$ grows like $(C/h)^{\dim\widetilde{\mathcal K}}$, so $\dim\widetilde{\mathcal K}$ must first be reduced analytically (Remark~\ref{rem:WS}). The lemma certifies upper bounds, lower bounds and margins of cross-ratios. It cannot certify a positive lower bound on an effective Hessian over all of a compact connected configuration space, because by Lemma~\ref{w:lem:hessneg} no non-constant $C^2$ function has a positive semidefinite Hessian everywhere on such a space. Coercivity can be certified only on a proper subset.

\begin{lemma}[$\mathcal D_m$ is open in the tree-length norm]\label{w:lem:dobopen}
For $0\le m<\kappa_*$ and interactions $\Phi,\Phi'$,
\[
|\alpha_m(\Phi)-\alpha_m(\Phi')|\le\frac{\|\Phi-\Phi'\|_{\kappa_*}}{e(\kappa_*-m)}.
\]
\end{lemma}
\begin{proof}
$|X|-1\le\mathsf T(X)$ and $\operatorname{diam}X\le\mathsf T(X)$, $\delta(\Phi_X-\Phi'_X)\le2\|\Phi_X-\Phi'_X\|_\infty$, and $\mathsf Te^{m\mathsf T}\le e^{\kappa_*\mathsf T}/(e(\kappa_*-m))$.
\end{proof}

\begin{proposition}[The criterion holds for the Wilson action when $18\beta e^m<1$]\label{w:prop:FSstrong}
For the Wilson action itself ($R=1$, single plaquettes, no blocking) in $d=4$, $\alpha_m\le18\beta e^m$. Hence if $18\beta e^m<1$, then $\varepsilon_K\le4(3K+1)^4e^{-mK/2}/(1-18\beta e^m)$, uniformly over boundary conditions, and $\varepsilon_K<\varepsilon_0(4,K)$ for all large $K$.
\end{proposition}
\begin{proof}
Each plaquette term $\beta\sigma(U_p)$ has $\delta\le2\beta$, involves $4$ links and has diameter $1$, and each link lies in $6$ plaquettes, so $\alpha_m\le\frac12\cdot6\cdot3\cdot2\beta e^m=18\beta e^m$. Apply Theorem~\ref{w:thm:dobFS}.
\end{proof}

So the hypotheses of Theorem~\ref{w:thm:FSred} are consistent: $\beta<1/18$ (Proposition~\ref{w:prop:FSstrong}) versus $\beta\le2\times10^{-6}$ (Proposition~\ref{w:prop:TGstrong}; the Kotecký--Preiss Lemma~\ref{w:lem:KP} alone allows about $2.7\times10^{-4}$ but not the source budget); any range once $\alpha_m$ is small (Theorem~\ref{w:thm:dobFS}).

\subsubsection{Exponentially decaying interactions: tails as polymers}
Effective interactions of Ba{\l}aban type decay exponentially in the tree length $\mathsf T(X)$, the minimal length of a lattice tree joining the points of $X$, rather than having finite range. Put $\|\Phi\|_{\kappa_*}=\sup_x\sum_{X\ni x}e^{\kappa_*\mathsf T(X)}\|\Phi_X\|_\infty$.

\begin{hypothesis}[(U$_*^{\exp}$) Convergent block interaction]\label{w:hyp:Uexp}
As \hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)}, with the finite-range condition replaced by $\|\Phi_k\|_{\kappa_*}\le M$ for some $\kappa_*>0$, and convergence $\|\Phi_k-\Phi_\infty\|_{\kappa_*}\to0$.
\end{hypothesis}

Fix $R,K$. $\Phi=\Psi_R+\Theta_R$, $\Psi_R$: terms with $\mathsf T(X)\le R$. Blocks: $K$-cubes. $S(g)$: blocks meeting a minimal tree of $\mathrm{supp}\,g$ (connected). $d(S,S')=\min\|B-B'\|_\infty$ in block units; $c_m=\sum_{z\in\Z^4}e^{-m\|z\|_\infty}$.

\begin{definition}[Tree-graph cumulant bound]\label{w:def:TG}
A family of Gibbs measures $\mu_\Lambda$, on tori that are unions of blocks, satisfies \hlink{w:def:TG}{(TG)} with constants $C_0\ge1$, $m>0$ if, for all $n\ge1$ and bounded $f_1,\dots,f_n$, uniformly in $\Lambda$,
\[
|\kappa_{\mu_\Lambda}(f_1,\dots,f_n)|\le\prod_{i=1}^n\big(C_0^{|S(f_i)|}\|f_i\|_\infty\big)\sum_{\tau}\prod_{\{i,j\}\in\tau}e^{-m\,d(S(f_i),S(f_j))},
\]
where $\tau$ runs over trees on $\{1,\dots,n\}$; for $n=1$ the sum is $1$.
\end{definition}
The tree sum, not a single $e^{-m\mathsf T}$, makes \hlink{w:def:TG}{(TG)} compatible with independent variables: at coincident supports it is $C_0^nn^{n-2}$, which dominates the cumulants of $\log\cosh$.

\begin{lemma}[Tails in block units]\label{w:lem:tails}
Let $\|\Phi\|_{\kappa_*}\le M$, $\kappa\ge0$, and $K\ge2^{d+2}\kappa/\kappa_*$. Then
\[
\sup_B\sum_{X:\,S(\Phi_X)\ni B,\ \mathsf T(X)>R}e^{\kappa|S(\Phi_X)|}\|\Phi_X\|_\infty\le C_{d,\kappa_*}\,e^{2^d\kappa}M\,(K+R)^d\,e^{-\kappa_*R/2}.
\]
\end{lemma}
\begin{proof}
A tree of length $\mathsf T$ is covered by at most $2\mathsf T/K+1$ connected pieces of diameter at most $K$ (cut an Euler tour of length $2\mathsf T$), and each piece meets at most $2^d$ blocks. So $|S|\le2^d(2\mathsf T/K+1)$, and $e^{\kappa|S|}\le e^{2^d\kappa}e^{\kappa_*\mathsf T/2}$ by the condition on $K$. If the tree of $X$ meets $B$, then every $x\in X$ has $\operatorname{dist}(x,B)\le\mathsf T(X)$. Summing over a point $x\in X$ and using $\sum_{X\ni x,\,\mathsf T(X)\ge t}e^{\kappa_*\mathsf T/2}\|\Phi_X\|\le Me^{-\kappa_*t/2}$ with $t=\max(R,\operatorname{dist}(x,B))$, the sum over $x$ is at most $C_{d,\kappa_*}(K+R)^de^{-\kappa_*R/2}$.
\end{proof}

\begin{theorem}[Tails and sources as polymers]\label{w:thm:tails}
Let $\Psi$ satisfy \hlink{w:def:TG}{(TG)} with constants $(C_0,m)$, let $0<b<m$, and let $(g_\alpha)$ be a finite family of bounded functions with $\|g_\alpha\|_\infty\le1$, for instance $g_\alpha=-\Theta_X$ and $g_\alpha=J_iF_i$ with complex $J_i$. Put
\[
W=2c_{m-b}\,\sup_B\sum_{\alpha:\,S(g_\alpha)\ni B}(C_0e^{b+1})^{|S(g_\alpha)|}\,\|g_\alpha\|_\infty .
\]
If $W<\frac18$, then
\[
\log\int e^{-H_\Psi+\sum_\alpha g_\alpha}=\log Z_\Psi+\sum_Y\Phi(Y),\qquad \sup_v\sum_{Y\ni v}|\Phi(Y)|\,e^{(b/2)|Y|}\le8\,c_{b/2}\,W .
\]
Here $Y$ runs over connected sets of blocks, and $\Phi(Y)$ depends on the family only through the $g_\alpha$ with $S(g_\alpha)\subset Y$, analytically in the complex sources.
\end{theorem}
\begin{proof}
Put $h_\alpha=e^{g_\alpha}-1$, so $\|h_\alpha\|_\infty\le e^{\|g_\alpha\|}-1\le2\|g_\alpha\|_\infty$. The integral divided by $Z_\Psi$ is $\langle\prod_\alpha(1+h_\alpha)\rangle_\Psi$.

\emph{Exponential formula.} $\langle\prod_\alpha(1+th_\alpha)\rangle=\exp\sum_{\mathcal T}t^{|\mathcal T|}\kappa(h_\alpha:\alpha\in\mathcal T)$ over nonempty sets $\mathcal T$ of indices, as formal power series in $t$; this is Möbius inversion of moments over set partitions. The left side is a polynomial in $t$. The bound below shows that the right side converges for $|t|\le(8W)^{-1/2}>1$, so the identity holds at $t=1$, and the expectation does not vanish.

\emph{Hull.} For each $\mathcal T$, fix a connected set of blocks $Y(\mathcal T)\supset\bigcup_{\alpha\in\mathcal T}S(g_\alpha)$ with $|Y|\le\sum_\alpha|S(g_\alpha)|+\sum_{e\in\tau}d_e$ for every tree $\tau$ on $\mathcal T$ (join the supports along a minimizing tree by chains of blocks). Set $\Phi(Y)=\sum_{Y(\mathcal T)=Y}\kappa(\mathcal T)$.

\emph{Bound.} Fix a block $v$ and consider sets $\mathcal T$ with some $S(g_\alpha)\ni v$. Write ordered tuples, pick the root $1$ with $S_1\ni v$ (a factor $n$), and insert \hlink{w:def:TG}{(TG)} together with $e^{b|Y|}\le\prod_ie^{b|S_i|}\prod_{e\in\tau}e^{bd_e}$. With $w_\alpha=(C_0e^b)^{|S_\alpha|}\|h_\alpha\|$ and $m'=m-b$, this gives
\[
\sum|\kappa(\mathcal T)|e^{b|Y|}\le\sum_n\frac{n}{n!}\sum_\tau\sum_{\alpha_1:S_1\ni v}\sum_{\alpha_2,\dots,\alpha_n}\prod_iw_{\alpha_i}\prod_{\{i,j\}\in\tau}e^{-m'd(S_i,S_j)}.
\]
Sum the leaves of $\tau$ inward. Since $e^{-m'd(S,S')}\le\sum_{B\in S}e^{-m'd(B,S')}$, a vertex with $c$ children receives the factor $|S|^c\le c!\,e^{|S|}$. Each vertex sum is then at most $c!\,W$, with $c$ its number of children. By Cayley's formula, the number of trees with degrees $(d_i)$ is $(n-2)!/\prod(d_i-1)!$. Hence $\sum_\tau\prod_j c_j!=(n-2)!\sum_{(d_i)}d_1\le(n-1)!\,4^n$, and the total is at most $\sum_n(4W)^n\le8W$.

For a general $Y\ni v$, some $S_\alpha$ lies within distance $|Y|$ of $v$. Trading $e^{(b/2)|Y|}$ for $e^{b|Y|}e^{-(b/2)d(v,S_\alpha)}$ and summing over the block nearest $v$ gives the factor $c_{b/2}$. Each $\kappa(\mathcal T)$ is analytic in the sources, and the bounds are uniform on the polydisc, so $\Phi(Y)$ is analytic.
\end{proof}

\begin{remark}[The fibre geometry cannot be a perturbation in Theorem~\ref{w:thm:tails}]\label{w:rem:tailscoarea}
In the disintegration of Proposition~\ref{w:prop:localdis} the conditional law carries, besides the Wilson action, the hard-core factors $\mathbf 1_{\mathrm{good}_b}$ and the coarea terms $\log J_b$. Neither can be one of the $g_\alpha$ of Theorem~\ref{w:thm:tails}.
\textup{(i)} \emph{Hard core.} $\mathbf 1_{\mathrm{good}_b}=e^{g}$ forces $g=-\infty$ off the good set, while the theorem needs $\|g_\alpha\|_\infty\le1$.
\textup{(ii)} \emph{Size.} After removing the constant $\frac{n_G}2\log\frac{L-2}{19}$ and centring, the available bound is $\|\log J_b-c\|_\infty\le\frac{n_G}2\log\frac43$, which is $0.43$ for $N=2$ and $1.15$ for $N=3$. Since $C_0\ge1$ (Definition~\ref{w:def:TG}), $c_{m-b}\ge1$ and $|S(g_\alpha)|\ge1$, a single term containing $B$ already contributes $W\ge2e\|g_\alpha\|_\infty$. So $W<\frac18$ requires $\|g_\alpha\|_\infty<(16e)^{-1}\approx0.023$, about $19$ times smaller than the bound for $N=2$. Whether the true oscillation of $\log J_b$ on the good set is that small is not known. It does not carry a small parameter, because it is set by the stencil and not by $\beta$.
Hence the fibre constraint and the coarea density belong in the reference measure. Theorem~\ref{w:thm:tails} can absorb only the remainders of the generated interactions and the sources, and \hlink{w:def:TG}{(TG)} must then be proved for the constrained, coarea-weighted law itself. A seed-box criterion that lists the coarea and constraint terms among the perturbations does not close.
\textup{(iii)} \emph{No composite Jacobian is needed.} Pushforwards compose: $(Q_{k+1})_*\mu=(q_k)_*(Q_k)_*\mu$. Each step therefore disintegrates the scale-$k$ law along the one-step map $q_k$, and its coarea term is the bondwise $\sum_b\log J_b$ of Proposition~\ref{w:prop:localdis}, evaluated on scale-$k$ link variables. The stencil bounds are geometric, so they hold verbatim at every step. The Jacobian of the composite map $Q_k$ never enters, and neither does any defect from the failure of $\log\det(A_kG_kA_k^*)$ to split. What must be paid for at each step is different: the good-set restriction at scale $k$, that is, the bad-bond probabilities of the scale-$k$ law, uniformly in $k$.
\end{remark}

\begin{corollary}[Stability of \hlink{w:def:TG}{(TG)} along a linear interpolation]\label{w:cor:interpTG}
Let $\Psi$ satisfy \hlink{w:def:TG}{(TG)} with constants $(C_0,m)$, and fix $0<b<m$. Let $D=\sum_\alpha d_\alpha$ be a sum of bounded local functions with $\|d_\alpha\|_\infty\le1$ and
\[
W_D=2c_{m-b}\sup_B\sum_{\alpha:\,S(d_\alpha)\ni B}(C_0e^{b+1})^{|S(d_\alpha)|}\|d_\alpha\|_\infty\le\tfrac1{32}.
\]
For $t\in[0,1]$ let $\mu_t$ be the Gibbs measure of $H_\Psi-tD$. Then every $\mu_t$ satisfies \hlink{w:def:ES}{(ES)} with rate $b/2$ and with $\kappa$, $r$, $a_0$ depending only on $C_0,m,b$. Hence, by Theorem~\ref{w:thm:TGES}(i), every $\mu_t$ satisfies \hlink{w:def:TG}{(TG)} with constants independent of $t$, of the volume, and of $D$ within this class.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{w:thm:tails} to the family $\{t\,d_\alpha\}\cup\{J_iF_i\}$. Its smallness functional is at most $W_D$ plus the source contribution, which is below $\frac1{16}$ for sources in the polydisc of Theorem~\ref{w:thm:TGES}(ii) with $r$ halved. So it is below $\frac18$ for every $t$. This gives $\log Z_t(J)=\log Z_\Psi+\sum_Y\Phi_t(Y;J)$, with $\sup_v\sum_{Y\ni v}|\Phi_t(Y;J)|e^{(b/2)|Y|}\le1$, analytic in $J$, uniformly in $t$. Subtracting the expansion at $J=0$ removes the polymers carrying no source and at most doubles the bound. This is \hlink{w:def:ES}{(ES)} for $\mu_t$.
\end{proof}
\noindent Three consequences.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{No separate certificate at each $t$.} Interpolation stability, between two lattice actions on the same configuration space, needs no Koteck\'y--Preiss bound proved separately at each $t$. A bound of the form $\|\Phi_t\|\le\|\Phi_1\|+\|\Phi_t-\Phi_1\|$ cannot supply one, because it presupposes the expansion at $t$. What is needed is \hlink{w:def:TG}{(TG)} at one endpoint, together with per-block smallness of the difference in the norm $W_D$. An extensive difference is allowed, provided its density per block is small.
\item \emph{The endpoint.} The endpoint must satisfy \hlink{w:def:TG}{(TG)}, or \hlink{w:def:ES}{(ES)} by Theorem~\ref{w:thm:TGES}. \hlink{w:hyp:P1}{(P1$'$)}, which concerns at most two sources, does not supply it.
\item \emph{Applicability.} The corollary applies only when both endpoints live on the same block configuration space. For a rotation comparison they do not (Remark~\ref{w:rem:O4frame}).
\end{itemize}

\begin{remark}[Rooted form and the excess-hyperedge multiplicities]\label{w:rem:rooted}
\hlink{w:def:TG}{(TG)} has prefactor $\prod_iC_0^{|S(f_i)|}$. \cite{BCO12} sums over connected families $\mathcal I$ of subsets $I\subset\{1,\dots,n\}$, with factors $C2^{|I|}\min_{i\in I}|\Lambda_i|\exp(C2^{|I|}\min_{i\in I}|\Lambda_i|)$. In absolute value, $h$ hyperedges at nearby supports of size $L$ give $e^{\Theta(hL)}$, $h$ up to $O(n^2)$ or $2^n$: no bound $C_0^{nL}$ uniform in $n$. A defect of the majorant, not of the cumulant.
\begin{enumerate}[label=(\roman*)]
\item \emph{Fully clustered supports are harmless.} If all pairwise distances are at most $r_0$, then $|\kappa(f_1,\dots,f_n)|\le\sum_\pi(|\pi|-1)!\prod\|f_i\|_\infty\le C^nn!\prod\|f_i\|_\infty\le C'^{\,n}n^{n-2}\prod\|f_i\|_\infty$, which is the tree sum at coincident supports up to $e^{mr_0(n-1)}$.
\item \emph{Fully separated supports are covered, once the separation is known.} If the separation condition of \cite{BCO12} holds, the constant is $1$ and no multiplicities arise. It requires roughly $d(\Lambda_i,\Lambda_j)\gtrsim(2/a\delta)\log(n\max|\Lambda|)$.
\item \emph{The gap is the mixed regime}: clustered supports, separated clusters. A rooted form charges each observable once. Penrose-type tree inequalities do this for hard-core gases (alternating pair weights). The weights $\rho_I$ of \cite{BCO12} are multi-body and not sign-definite; no tree inequality is known for them.
\end{enumerate}
It remains Input A.
\end{remark}

\begin{definition}[(P1$'_{\mathrm w}$)]\label{w:def:P1w}
As \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}, with two changes. The activities are required to depend on the sources only through the $J_i$ with $S(F_i)\subset X$, not on the links of $R(X)$ alone. The source budget is $\sup_v\sum_{i:\,S(F_i)\ni v}|J_i|e^{\kappa_s|S(F_i)|}\le r$ for some $\kappa_s$.
\end{definition}

\begin{corollary}\label{w:cor:P1w}
\hlink{w:def:P1w}{(P1$'_{\mathrm w}$)} at scale $\ell$ implies Theorem~A(a), clustering at rate $b/(2\ell)$, and Theorem~A(b), the gap, with constants depending on the block sizes of the observables. The proofs of Theorem~A(c) and (d) use \hlink{w:hyp:P2}{(P2)}, and are not available from \hlink{w:def:P1w}{(P1$'_{\mathrm w}$)} alone. If $|S(F)|\le c_S\,n$ for the block sets $S(F)$ of source data whose hulls meet $n$ blocks, \hlink{w:def:P1w}{(P1$'_{\mathrm w}$)} implies \hlink{w:hyp:P1}{(P1$'$)}.
\end{corollary}
\begin{proof}
The proof of Theorem~A(a) uses only that a cluster contributing to $\partial_{J_F}\partial_{J_G}\log Z$ contains the supports of both $F$ and $G$, together with Cauchy's estimate on a polydisc of radius $re^{-\kappa_s|S(F)|}$. Theorem~A(b) follows from (a). For the last statement take $K\ge2e^{\kappa_sc_S}$ in \eqref{w:eq:budget} and subtract the value at $J=0$; the activities that remain contain one of at most $n$ blocks, so their weighted sum is at most $2a_0n\le a_0K^n$ after increasing $K$.
\end{proof}
The activities of Theorem~\ref{w:thm:tails} are cumulants under $\mu_\Psi$: local in the sources, not functions of the links of $R(Y)$. \hlink{w:hyp:P2}{(P2)} is not inherited: clustering and gap, not area law.

\begin{hypothesis}[Input A: the finite-size criterion yields tree-graph cumulants]\label{w:hyp:inputA}
Let $d=4$, $R,M<\infty$ and $K\ge K_0(d,R,M)$. There are a margin $\varepsilon_0'(d,K)>0$ and constants $C_0\ge1$, $m>0$ with the following property. Let $\Psi$ be a finite-range, gauge-invariant interaction on the $a_*$-block lattice with $\|\Psi\|\le M$ and $\operatorname{diam}X\le R$ whenever $\Psi_X\ne0$, and suppose $\varepsilon_K(\Psi)<\varepsilon_0'(d,K)$. Then on every torus that is a union of $K$-cubes, the finite-volume Gibbs measures of $\Psi$ satisfy \hlink{w:def:TG}{(TG)} of Definition~\ref{w:def:TG} with constants $(C_0,m)$:
\[
\big|\kappa_{\mu_\Lambda}(f_1,\dots,f_n)\big|\le\Big(\prod_{i=1}^nC_0^{|S(f_i)|}\|f_i\|_\infty\Big)\sum_\tau\prod_{\{i,j\}\in\tau}e^{-m\,d(S(f_i),S(f_j))}.
\]
The constants depend only on $(d,R,M,K)$ and on the margin $\varepsilon_0'-\varepsilon_K(\Psi)$. They do not depend on the particular $\Psi$ in this class, or on the volume.
\end{hypothesis}
Input A asks for the tree-graph form only, not complete analyticity or $n$-uniform decay. Constants may depend on $R,K$, not on $k$; automatic under \hlink{w:hyp:Uexp}{(U$_*^{\exp}$)} by Lemma~\ref{w:lem:FSstab}.

\begin{theorem}[Finite-size reduction with exponential tails; uses Input~A, hence the criterion]\label{w:thm:FSexp}
Assume \hlink{w:hyp:Uexp}{(U$_*^{\exp}$)}, clauses (ii)--(iii) of \hlink{w:hyp:Ustar}{(U$_*$)}, and Input A, with $(C_0,m)$ its constants.

Suppose that for some $R$ and some $K\ge\max\{K_0(d,R,M),2^{d+2}\kappa/\kappa_*\}$, where $\kappa=\log C_0+b+1$:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\varepsilon_K(\Phi_\infty)+3\big(e^{2K^dMe^{-\kappa_*R}}-1\big)<\varepsilon_0'(d,K)$;
\item $2c_{m-b}C_{d,\kappa_*}e^{2^d\kappa}M(K+R)^de^{-\kappa_*R/2}<\frac1{16}$;
\item (a) holds for the finitely many $\Phi_k$ with $k<k_1$.
\end{enumerate}
Then \hlink{w:def:P1w}{(P1$'_{\mathrm w}$)} holds at $\ell=Ka_*$ uniformly in $a\le a_*$, with sources of total weighted size at most $\frac1{32c_{m-b}}$ per block. Hence there are clustering and a spectral gap, uniformly in $a$.
\end{theorem}
\begin{proof}
The energies of $\Phi$ and $\Psi_R$ in $C_K$ differ by at most $K^dMe^{-\kappa_*R}$, so (a) and Lemma~\ref{w:lem:FSstab} give $\varepsilon_K(\Psi_{R,\infty})<\varepsilon_0'$. By Lemma~\ref{w:lem:FSstab} again, the same holds with a uniform margin for $\Psi_{R,k}$ when $k\ge k_1$, and by (c) for $k<k_1$. Input A gives \hlink{w:def:TG}{(TG)} for every $\Psi_{R,k}$, with uniform constants. By Lemma~\ref{w:lem:tails} and (b), the tails contribute less than $\frac1{16}$ to $W$, and the sources at most $\frac1{16}$. Theorem~\ref{w:thm:tails} gives the expansion, and Corollary~\ref{w:cor:P1w} the conclusions.
\end{proof}

\subsubsection{Tree-graph bounds are equivalent to analyticity in extended sources}
\hlink{w:def:TG}{(TG)} $\Leftrightarrow$ analytic polymer expansion with complex sources of arbitrary support; proved at strong coupling. Hence Input A $\Leftrightarrow$ analyticity of the finite-size expansion in extended complex sources. Blocks: cells of a bounded-degree cell structure, graph distance $d$ ($K$-cubes or links).

\begin{definition}[(ES) Extended-source expansion]\label{w:def:ES}
$\Psi$ satisfies \hlink{w:def:ES}{(ES)} with constants $(a_0,b,\kappa,r)$ if the following holds for every finite family of bounded $F_i$ with $\|F_i\|_\infty\le1$ and complex $J_i$ satisfying $\sup_B\sum_{i:\,S(F_i)\ni B}|J_i|e^{\kappa|S(F_i)|}\le r$:
\[
\log\int e^{-H_\Psi+\sum_iJ_iF_i}=E_\Lambda+\sum_Y\Phi(Y;J),
\]
where $E_\Lambda$ does not depend on $J$, and $\Phi(Y;\cdot)$ is analytic and depends only on the $J_i$ with $S(F_i)\subset Y$. The activities satisfy $\sup_v\sum_{Y\ni v}\sup_J|\Phi(Y;J)|e^{b|Y|}\le a_0$.
\end{definition}

\begin{lemma}[Overlap maps and trees]\label{w:lem:overlaptrees}
Let $S_1,\dots,S_n$ be nonempty connected sets of blocks. Let $k_i=\max_{B\in S_i}\#\{j:S_j\ni B\}$, and let $\mathrm{St}$ be the least size of a connected set containing all $S_i$. Then for $m>0$,
\[
\prod_{i=1}^nk_i\;e^{-m\,\mathrm{St}}\le(2e^2)^n\prod_i|S_i|\sum_\tau\prod_{\{i,j\}\in\tau}e^{-(m/2)d(S_i,S_j)} .
\]
\end{lemma}
\begin{proof}
\emph{Overlap maps.} $k_i\le\sum_{B\in S_i}\#\{j:S_j\ni B\}\le|S_i|\cdot\#\{j:S_j\cap S_i\ne\varnothing\}$. So $\prod k_i\le\prod|S_i|$ times the number of maps $\pi:[n]\to[n]$ with $S_{\pi(i)}\cap S_i\ne\varnothing$ for all $i$. Fixed points are allowed.

\emph{Trees between components.} Fix such a $\pi$ and let $C_1,\dots,C_c$ be the components of the undirected graph with edges $\{i,\pi(i)\}$. An Euler tour of a spanning tree of a minimal connected set containing all $S_i$ visits every component, so the minimal spanning tree of the components, with $d(C,C')=\min_{i\in C,j\in C'}d(S_i,S_j)$, has length at most $2\,\mathrm{St}$. Hence $e^{-m\mathrm{St}}\le\sum_T\prod_{(i,j)\in T}e^{-(m/2)d(S_i,S_j)}$, where $T$ runs over trees on the components with chosen endpoint pairs.

\emph{Encoding.} Each component is unicyclic, a fixed point counting as a loop. Delete one edge of its cycle. The remaining edges of all components, together with the edges of $T$, form a spanning tree $\tau$ of $[n]$. An overlap edge has $d=0$, so the weight of $\tau$ equals the weight of $T$. Conversely, $(\pi,T)$ is determined by $\tau$, by the set of its edges that come from $T$ (at most $2^{n-1}$ choices), and, in each component of size $s$, by the node whose image was deleted and that image (at most $s^2\le e^{2s}$ choices). Sum over $\pi$ and $T$.
\end{proof}

\begin{theorem}[\hlink{w:def:TG}{(TG)} $\Leftrightarrow$ \hlink{w:def:ES}{(ES)}]\label{w:thm:TGES}
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \hlink{w:def:ES}{(ES)} with constants $(a_0,b,\kappa,r)$ implies \hlink{w:def:TG}{(TG)} with $C_0=2e^{3+\kappa}\max(1,a_0)/\min(1,r)$ and $m=b/2$.
\item \hlink{w:def:TG}{(TG)} with constants $(C_0,m)$ implies \hlink{w:def:ES}{(ES)} for every $0<b<m$, with $\kappa=\log C_0+b+1$, $r=1/(32c_{m-b})$, rate $b/2$ and $a_0=c_{b/2}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(ii) is Theorem~\ref{w:thm:tails}, with the sources as the family $g_\alpha$; the bound $W\le\frac18$ follows from the budget.

(i) For $n\ge2$, $\kappa(f_1,\dots,f_n)=\partial_{t_1}\cdots\partial_{t_n}\log\int e^{-H_\Psi+\sum t_if_i}\big|_0=\sum_{Y\supset\bigcup S_i}\partial_{t_1}\cdots\partial_{t_n}\Phi(Y;\cdot)|_0$, since $E_\Lambda$ does not depend on the sources and $\Phi(Y)$ involves $t_i$ only if $S_i\subset Y$. Set $J_i=t_i\|f_i\|$ and choose the radii $\rho_i=r/(k_ie^{\kappa|S_i|})$ in $J_i$. They respect the budget, because $\sum_{i:\,S_i\ni B}1/k_i\le1$. Cauchy's estimate for the coefficient of $t_1\cdots t_n$, together with $\sum_{Y\supset\cup S_i}\sup|\Phi(Y)|\le a_0e^{-b\,\mathrm{St}}$, gives
\[
|\kappa|\le a_0\,e^{-b\,\mathrm{St}}\prod_i\frac{k_ie^{\kappa|S_i|}\|f_i\|}{r}.
\]
Lemma~\ref{w:lem:overlaptrees} with $m=b$ and $|S_i|\le e^{|S_i|}$ gives \hlink{w:def:TG}{(TG)}. The case $n=1$ is $|\mathbb Ef|\le\|f\|$.
\end{proof}
$\prod k_i$ is the cost of Cauchy's estimate for shared blocks; Lemma~\ref{w:lem:overlaptrees} turns it into the tree sum (the $\log\cosh$ factorial).

\begin{remark}[The normalization of \hlink{w:def:TG}{(TG)} is sharp for (ii)]\label{w:rem:TGsharp}
\textup{(i)} \emph{No factorial.} \hlink{w:def:TG}{(TG)} has no $n!$ in front of the tree sum, and part (ii) uses this. In $\log Z(J)=\sum_n\frac1{n!}\sum\kappa_n\prod J$, summing the tree weights over the positions of $n-1$ supports, with one pinned, gives at most $n^{n-2}c_m^{\,n-1}$ ($n^{n-2}$ labelled trees, $c_m=\sum_xe^{-m|x|}$ per edge). Under \hlink{w:def:TG}{(TG)} the $n$-th term of the majorant is therefore at most $\frac{n^{n-2}}{n!}(C\,c_m\,r)^{n}\le(e\,C\,c_m\,r)^n$, which is summable for small $r$. A bound $|\kappa_n|\le n!\prod_i(C_0^{|S_i|}\|f_i\|_\infty)\sum_\tau\prod e^{-md}$ leaves $n^{n-2}(Cc_mr)^n$ instead, which diverges for every $r>0$; the argument of (ii) then gives no polydisc. A connected-cluster bound with an extra $n!$ is therefore not a version of \hlink{w:def:TG}{(TG)} with worse constants. It is too weak to give \hlink{w:def:ES}{(ES)} by this route.

\textup{(ii)} \emph{Stiffness is not mixing.} A positive coarse stiffness or Gram margin does not imply \hlink{w:def:TG}{(TG)}. By Corollary~\ref{w:cor:abelian}, the Gram, block Poincar\'e and orbit bounds hold verbatim for $U(1)$, and the four-dimensional $U(1)$ Villain theory at large $\beta$ has a massless photon \cite{FS82}. Its connected two-point functions decay as powers, so \hlink{w:def:TG}{(TG)} fails for every $(C_0,m)$. Any bridge from stiffness to \hlink{w:def:TG}{(TG)}, or to a contraction of a connection kernel, must use one of the non-abelian properties named in Corollary~\ref{w:cor:abelian}.
\end{remark}

\begin{lemma}[Propagation of a stiffness lower bound]\label{w:lem:stiffprop}
For $k\ge k_0$ let $(\mathcal X_k,\|\cdot\|_k)$ be Hilbert spaces, $\mathcal Q_k$ quadratic forms on them, and $\rho_k=\inf_{\|\xi\|_k=1}\mathcal Q_k(\xi)$. Let $A_k:\mathcal X_{k+1}\to\mathcal X_k$ be linear, and suppose that for some $\eta_k,\nu_k\in[0,1)$ and $\delta_k\ge0$:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=0pt]
\item $\|A_k\xi\|_k^2\ge(1-\eta_k)\|\xi\|_{k+1}^2$;
\item $\mathcal Q_{k+1}(\xi)\ge\lambda_k\big[\mathcal Q_k(A_k\xi)-\delta_k\|A_k\xi\|_k^2\big]$ with $\lambda_k\ge1-\nu_k$.
\end{enumerate}
Put $\pi_k=(1-\eta_k)(1-\nu_k)$ and $P_n=\prod_{k_0\le j<n}\pi_j$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item If $\rho_k\ge\delta_k$, then $\rho_{k+1}\ge\pi_k(\rho_k-\delta_k)$.
\item If $D=\sum_{j\ge k_0}\delta_j/P_j<\rho_{k_0}$, then $\rho_n\ge P_n\big(\rho_{k_0}-\sum_{k_0\le j<n}\delta_j/P_j\big)>0$ for every $n\ge k_0$. If moreover $\sum_j(\eta_j+\nu_j)<\infty$, then $P_\infty=\lim P_n>0$ and $\inf_{n\ge k_0}\rho_n\ge P_\infty(\rho_{k_0}-D)>0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $\mathcal Q_k(A_k\xi)\ge\rho_k\|A_k\xi\|_k^2$, so by (b) $\mathcal Q_{k+1}(\xi)\ge\lambda_k(\rho_k-\delta_k)\|A_k\xi\|_k^2$. The factor $\rho_k-\delta_k$ is nonnegative, so (a) and $\lambda_k\ge1-\nu_k$ give $\mathcal Q_{k+1}(\xi)\ge\pi_k(\rho_k-\delta_k)\|\xi\|_{k+1}^2$. (ii) Induction on $n$. The case $n=k_0$ is trivial. If the bound holds at $n$, then $\rho_n\ge P_n\big(\delta_n/P_n+\rho_{k_0}-D\big)>\delta_n$, so (i) applies and gives $\rho_{n+1}\ge\pi_nP_n\big(\rho_{k_0}-\sum_{j<n}\delta_j/P_j\big)-\pi_n\delta_n$, which is the bound at $n+1$. Finally $P_n\ge P_\infty$, and $P_\infty>0$ when $\sum_j(\eta_j+\nu_j)<\infty$.
\end{proof}

\begin{remark}[How the lemma is to be used]\label{w:rem:stiffprop}
\textup{(i)} \emph{The defect must be absolute.} Suppose instead that $\mathcal Q_k\ge c_*\|\cdot\|_k^2$ is assumed at every scale, and the defect is measured relative to $c_*$. Then $\rho_k\ge c_*$ already holds at every scale, and the recursion adds nothing. The content of Lemma~\ref{w:lem:stiffprop} is that coercivity at one scale $k_0$ propagates, provided the step defects $\delta_j$ are summable against $P_j$.

\textup{(ii)} \emph{The defect is a second variation.} $\delta_k$ must bound a quadratic form in the norms $\|\cdot\|_k$. A bound on an interaction in a weighted sup norm controls it only together with derivative estimates.

\textup{(iii)} \emph{No coarea term in the manuscript's coordinates.} For the effective action of one blocking step, the second variation is Lemma~\ref{w:lem:hesscov}, $D^2U=\E D^2_{VV}\Psi-\Var(D_V\Psi)$. In the coordinates of Lemma~\ref{w:lem:condstruct}(ii), the reference law (Haar on the non-private links, $\nu_N$ on the residual blocks) does not depend on $W$. A private link is $P^{-1}W_bR_{b,r}Q^{-1}$, a polynomial in $W_b$. So the identity holds with no coarea or coordinate term; the polar map enters only through the law $\nu_N$.

\textup{(iv)} \emph{What persistence does not give.} A positive limiting stiffness is consistent with the gapless $U(1)$ theory (Remark~\ref{w:rem:TGsharp}(ii)). It does not by itself identify $m_A$, $\sigma$ or ${\rhoT}$; those relations are \textup{(O7)} (\S\ref{sec:O7}).

\textup{(v)} \emph{Direction of the flow and the running coupling.} Here $k$ increases toward the infrared: $b^{k_c}a=\ell$, so the number of steps $k_c-k_0$ grows like $\log(\ell/a)$. The stiffness of the step-$k$ effective action is proportional to $\beta_k$. At one loop, $g_{k+1}^{-2}=g_k^{-2}-2b_0\log b$, so $\beta_{k+1}/\beta_k=1-2b_0\log b\,g_k^2$ and $g_k^2\asymp(k_c-k)^{-1}$. The losses $1-\beta_{k+1}/\beta_k$ are therefore harmonic and not summable. Their product telescopes to $\beta_{k_c}/\beta_{k_0}\to0$. So Lemma~\ref{w:lem:stiffprop} cannot be applied to the raw forms $\mathcal Q_k$ with the running counted as a loss. Apply it to the normalized forms $\mathcal Q_k/\beta_k$, with $\lambda_k=(\beta_{k+1}/\beta_k)(1-\nu_k)$ and only the post-one-loop part $\nu_k$ counted. The conclusion is then $\rho_{k_c}\ge c\,\beta_{k_c}\rho_{k_0}/\beta_{k_0}$, an $O(1)$ stiffness at the crossover. Summability holds for defects of order $g_k^4\asymp(k_c-k)^{-2}$, uniformly in $a$. Defects of order $g_k^2$ are not summable: any $O(g^2)$ term must be the running itself, or it must cancel.

\textup{(vi)} \emph{The hypotheses of a crossover-stability package, in this paper.}
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{Transverse coercivity.} This is $\mathsf T_B$ of \S\ref{app:arch}. It can hold only locally, on a small-field set, because effective actions are never convex on the whole coarse space (Lemma~\ref{w:lem:hessneg}). It can hold only transverse to coarse gauge and flat directions, where $D^2U=0$ exactly (Remark~\ref{w:rem:gcc}). It must be stated in operator form: at Gaussian order the margin is $7.88\beta$ against $\lambda_{\min}(\E D^2_{VV}\Psi)=44\beta$, while the scalar form gives $-696\beta$.
\item \emph{Variance against curvature.} The relative form $\Cov(D_V\Psi)\le\theta_1\E D^2_{VV}\Psi$ is equivalent to an operator margin $(1-\theta_1)\E D^2_{VV}\Psi$. Converting the absolute margin $7.88\beta$ into a value of $\theta_1$ also needs the upper end of the spectrum of $\E D^2_{VV}\Psi$, which is not recorded.
\item \emph{Log-Sobolev input.} The constant $2/N$ of Theorem~\ref{thm:lsi}(a) holds for the invariant measure $\pi$ on $\mathbb{CP}^{N-1}$. By Theorem~\ref{thm:lsi}(c), $\pi$ is exactly the conditional law of the fibre spin, for every boundary condition, so no comparison is needed there. For the full tilted fibre laws it does not transfer by curvature, since for non-constant $S$ the Hessian $\Hess S$ has a negative eigenvalue somewhere (Theorem~\ref{thm:lsi}(b)). It transfers by bounded perturbation, with $c_{\mathrm{loc}}=Ne^{2M}/(N^2-1)$ under crossover flatness (Corollary~\ref{cor:flatP1FG}). A fibre inequality controls conditional fluctuations; it does not give spatial clustering (Remark~\ref{w:rem:TGsharp}(ii)).
\item \emph{Inter-block smallness.} This is the exit hypothesis \textup{(O3)} and $\mathsf T_C$. At the bare scale, any sufficient condition of Koteck\'y--Preiss type over an anchored product reference fails for $\beta>0.0211N$ (Proposition~\ref{prop:anchoredbare}).
\item \emph{Central structure.} Block averaging intertwines closed central substitutions (Lemma~\ref{w:lem:covstep}), a proved statement about measures. Activity-level covariance, \textup{\hlink{w:hyp:P2}{(P2)}}, needs a Haar-local representation (Theorem~\ref{w:thm:LOCtoP2}).
\end{itemize}
In such a package, uniform crossover control and polymer stability are restatements of the assumed step estimates; stiffness persistence is Lemma~\ref{w:lem:stiffprop} with (v); and the passage to \textup{\hlink{w:hyp:P1}{(P1$'$)}} is through \hlink{w:def:ES}{(ES)}, which implies its bound for families of bounded connected hull (Remark~\ref{w:rem:mobiusP1}(iii)), together with Theorem~\ref{w:thm:LOCtoP2}. Hypotheses phrased through the interpolation kernel $\mathcal K_s(1+\mathcal H_s)^{-1}$ and the defect $\mathcal D_n$ are not included, because those objects are not defined in this paper.
\end{remark}

\begin{proposition}[\hlink{w:def:ES}{(ES)} and \hlink{w:def:TG}{(TG)} at strong coupling]\label{w:prop:TGstrong}
Take links as blocks, and fix $b>0$. If $96\,u\,e^{4(2+b)}\le1$, where $u$ is the plaquette activity of Lemma~\ref{w:lem:KP}, then the Wilson action satisfies \hlink{w:def:ES}{(ES)} with $\kappa=2+b$, $r=\frac1{32}$, $a_0=1$, uniformly in the volume. Hence it satisfies \hlink{w:def:TG}{(TG)} by Theorem~\ref{w:thm:TGES}(i).
\end{proposition}
\begin{proof}
Up to a constant factor, $e^{-S+\sum g_\alpha}=\prod_p(1+\rho_p)\prod_\alpha(1+h_\alpha)$ with $\rho_p=e^{\beta(1-\sigma_p)}-1$, $|\rho_p|\le u=e^\beta-1$, and $h_\alpha=e^{g_\alpha}-1$, $\|h_\alpha\|\le2\|g_\alpha\|$. Expand the product. A polymer is a set of plaquettes and sources whose link supports form a connected set $Y(\gamma)$. Its activity $w(\gamma)=\int\prod\rho_p\prod h_\alpha\,d\Haar(U_{Y(\gamma)})$ satisfies $|w(\gamma)|\le u^{\#p}\prod2\|g_\alpha\|$. Polymers with disjoint link supports factorize under the product Haar measure, so $Z$ is a hard-core polymer gas. A connected family of hyperedges contains a spanning tree of its intersection graph, and the summation in the proof of Theorem~\ref{w:thm:tails} gives $\sum_{\gamma:\,Y(\gamma)\ni\ell}|w(\gamma)|e^{(1+b)|Y(\gamma)|}\le\sum_n(4\lambda)^n$ with
\[
\lambda=\sup_\ell\Big(\sum_{p\ni\ell}ue^{4(2+b)}+\sum_{\alpha:\,S_\alpha\ni\ell}2\|g_\alpha\|e^{(2+b)|S_\alpha|}\Big)\le6ue^{4(2+b)}+2r\le\frac18 .
\]
The Koteck\'y--Preiss criterion \cite{KP86} with $a(\gamma)=|Y(\gamma)|$ then gives the cluster expansion, with $\sum_{Y\ni\ell}\sup|\Phi(Y)|e^{b|Y|}\le1$. A cluster involves $g_\alpha$ only if $S_\alpha$ lies in its support, and activities are analytic in the sources.
\end{proof}

By Theorem~\ref{w:thm:tails}, the strong-coupling Wilson action plus any perturbation small in $\|\cdot\|_\kappa$, $\kappa$ large (e.g.\ an improved action), satisfies \hlink{w:def:P1w}{(P1$'_{\mathrm w}$)}: the mechanism is nonvacuous.

\subsubsection{Complex sources are not needed for the gap}
For clustering and the gap, real sources two at a time suffice. Bridge: an interpolation estimate.

\begin{lemma}[Covariance from factorization]\label{w:lem:interp}
Let $\mu$ be a probability measure, let $F,G$ be bounded real functions, and for real $t_1,t_2\in[0,r]$ put
\[
g(t_1,t_2)=\log\mathbb E_\mu e^{t_1F+t_2G}-\log\mathbb E_\mu e^{t_1F}-\log\mathbb E_\mu e^{t_2G}.
\]
Let $M=8\|F\|_\infty\|G\|_\infty\max(\|F\|_\infty,\|G\|_\infty)$. If $|g|\le\varepsilon$ on $[0,r]^2$, then
\[
|\Cov_\mu(F,G)|\le\inf_{0<t\le r}\Big(\frac\varepsilon{t^2}+Mt\Big),
\]
and in particular $|\Cov_\mu(F,G)|\le2\varepsilon^{1/3}M^{2/3}$ when $\varepsilon\le Mr^3$.
\end{lemma}
\begin{proof}
$g$ vanishes on both axes, and $h=\partial_1\partial_2g$ is the covariance of $F$ and $G$ under the tilted measure $\mu_s\propto e^{s_1F+s_2G}\mu$, so $h(0)=\Cov_\mu(F,G)$. The derivatives $\partial_ih$ are third cumulants under $\mu_s$, that is, third central mixed moments, bounded by $M$. Hence $|h(s)-h(0)|\le M(s_1+s_2)$. Since $g(t,t)=\int_0^t\!\int_0^th$ and $\int_0^t\!\int_0^t(s_1+s_2)=t^3$, we get $|g(t,t)-t^2h(0)|\le Mt^3$. Divide by $t^2$ and optimize, with $t=(\varepsilon/M)^{1/3}$.
\end{proof}

\begin{hypothesis}[Input A$_{\mathbb R}$: real-source expansion for exponentially decaying interactions]\label{w:hyp:inputAR}
Let $d=4$, $M_\Phi,\kappa_*,s<\infty$ and $K\ge K_0$. There are a margin $\varepsilon_0''(d,K)>0$ and constants $a_0,b,r>0$ with the following property. Let $\Phi$ be a gauge-invariant interaction on the $a_*$-block lattice with $\|\Phi\|_{\kappa_*}\le M_\Phi$ and $\varepsilon_K(\Phi)<\varepsilon_0''$. Then, on every torus that is a union of $K$-cubes, and for real sources $t_1F+t_2G$ with $\|F\|,\|G\|\le1$, block supports connected of size at most $s$, and $|t_i|\le r$,
\[
\log Z(t)=E_\Lambda+\sum_Y\Phi(Y;t),\qquad\sup_v\sum_{Y\ni v}\sup_t|\Phi(Y;t)|e^{b|Y|}\le a_0,
\]
where $Y$ runs over connected sets of $K$-cubes, $E_\Lambda$ does not depend on $t$, and $\Phi(Y;t)$ depends on $t_i$ only if $Y$ meets the support of the corresponding source. The constants depend only on $(d,M_\Phi,\kappa_*,s,K)$ and the margin.
\end{hypothesis}

\begin{theorem}[The gap from Input A$_{\mathbb R}$; uses the criterion]\label{w:thm:gapAR}
Assume \hlink{w:hyp:Uexp}{(U$_*^{\exp}$)} and Input A$_{\mathbb R}$. Assume also that $\varepsilon_K(\Phi_\infty)<\varepsilon_0''$, and that $\varepsilon_K(\Phi_k)<\varepsilon_0''$ for the finitely many $k<k_1$ of Lemma~\ref{w:lem:FSstab}. Then, uniformly in $a\le a_*$ and in the volume, block observables $F,G$ with $\|F\|,\|G\|\le1$ and connected block supports of size at most $s$ satisfy
\[
|\Cov(F,G)|\le C_s\,e^{-(b/3)\,d(S(F),S(G))},\qquad C_s=\max\big\{2\cdot8^{2/3}(4sa_0)^{1/3},\,2e^{bd_0/3}\big\},
\]
where $d_0$ is the least distance with $4sa_0e^{-bd_0}\le8r^3$. Under clauses (ii)--(iii) of \hlink{w:hyp:Ustar}{(U$_*$)}, the same holds for bounded gauge-invariant fine-scale observables, by Proposition~\ref{w:prop:LSIstar}. Hence (Clus) holds at physical rate $b/(3Ka_*)$, and Theorem~A(a)--(b) hold uniformly in $a$, with gap $b/(3Ka_*)$.
\end{theorem}
\begin{proof}
By Lemma~\ref{w:lem:FSstab} and the hypotheses, every $\Phi_k$ satisfies the finite-size condition with a margin independent of $k$, and $\|\Phi_k\|_{\kappa_*}\le M$. Input A$_{\mathbb R}$ then gives the expansion with uniform constants. In the inclusion--exclusion $g=\log Z(t_1,t_2)-\log Z(t_1,0)-\log Z(0,t_2)+\log Z(0,0)$, $E_\Lambda$ cancels, and so does every $\Phi(Y)$ that misses one of the supports. The surviving $Y$ are connected and meet both supports, so $|Y|\ge d=d(S(F),S(G))$. Summing over the at most $s$ blocks of $S(F)$ gives $|g|\le4sa_0e^{-bd}$ for real tilts in $[0,r]^2$. Lemma~\ref{w:lem:interp} with $M=8$ gives the bound for $d\ge d_0$, and $|\Cov|\le2$ gives it for $d<d_0$. Theorem~\ref{w:thm:gapclus} converts (Clus) into the gap.
\end{proof}

\subsubsection{The crossover condition in one box}
Theorem~\ref{w:thm:FSexp} isolates the nonperturbative content in condition~(a) for one interaction, the limiting block interaction $\Phi_\infty$ at $a_*$:

\begin{hypothesis}[(C$_{R,K}$) The crossover condition]\label{w:hyp:CRK}
On every $V\in\mathcal V_K$, uniformly over boundary conditions, covariances under the block theory $\Phi_\infty$ of functions with supports at distance at least $K/2$ are below $\varepsilon_0'(d,K)-3\big(e^{2K^dMe^{-\kappa_*R}}-1\big)$.
\end{hypothesis}
\begin{corollary}[\hlink{w:hyp:CRK}{(C$_{R,K}$)} from the Dobrushin condition]\label{w:cor:CRKdob}
Assume \hlink{w:hyp:Uexp}{(U$_*^{\exp}$)}, and suppose $\alpha_m(\Phi_\infty)<1$ for some $0<m<\kappa_*$. Then for every $K\ge K_1(d,m,\alpha_m(\Phi_\infty))$ there is $R_1(K)$ such that \hlink{w:hyp:CRK}{(C$_{R,K}$)} holds for all $R\ge R_1(K)$, provided the margin $\varepsilon_0'(d,K)$ decreases at most polynomially in $K$.
\end{corollary}
\begin{proof}
By Theorem~\ref{w:thm:dobFS}, $\varepsilon_K(\Phi_\infty)\le\frac12\varepsilon_0'(d,K)$ for $K\ge K_1$. Then choose $R$ so large that $3(e^{2K^dMe^{-\kappa_*R}}-1)\le\frac14\varepsilon_0'(d,K)$.
\end{proof}

\begin{theorem}[The gap from one Dobrushin condition]\label{w:thm:dobgap}
Assume \hlink{w:hyp:Ustar}{(U$_*$)}, and let $\Phi_k$ be the block interactions at $a_*$, $a=a_*L^{-k}$. Suppose there are $m>0$ and $\alpha<1$ with $\alpha_m(\Phi_k)\le\alpha$ for every $k\ge0$. Then, uniformly in $a\le a_*$ and the volume, (Clus) holds at physical rate $m_{\mathrm{SM}}/a_*$ with $m_{\mathrm{SM}}=\min\{\kappa_{\mathrm f},\kappa_{\mathrm q}/8,m/4\}$, and the transfer matrix has a gap at least $m_{\mathrm{SM}}/a_*$. Under \hlink{w:hyp:Uexp}{(U$_*^{\exp}$)}, the hypothesis reduces to $\alpha_m(\Phi_\infty)<1$ for some $m<\kappa_*$ together with $\alpha_m(\Phi_k)<1$ for the finitely many $k$ with $\|\Phi_k-\Phi_\infty\|_{\kappa_*}>\frac12e(\kappa_*-m)(1-\alpha_m(\Phi_\infty))$.
\end{theorem}
\begin{proof}
Lemma~\ref{w:lem:dobcov} gives, for every boundary condition and every bounded block functions $h,k$ supported in block bond sets $A',B'$, $|\Cov(h,k)|\le(1-\alpha)^{-1}|A'|\,\|h\|\|k\|e^{-md_*(A',B')}$. This is the block strong-mixing hypothesis of Proposition~\ref{w:prop:LSIstar}, with $C_{\mathrm b}=(1-\alpha)^{-1}$ and $m_{\mathrm b}=m$, uniformly in $k$. Proposition~\ref{w:prop:LSIstar} gives (Clus), and Theorem~\ref{w:thm:gapclus} the gap. For the last statement, Lemma~\ref{w:lem:dobopen} gives $\alpha_m(\Phi_k)\le\frac12(1+\alpha_m(\Phi_\infty))$ whenever $\|\Phi_k-\Phi_\infty\|_{\kappa_*}\le\frac12e(\kappa_*-m)(1-\alpha_m(\Phi_\infty))$, which holds for all large $k$.
\end{proof}

\subsection{Closing the ultraviolet: reduction to one reference theory}\label{sec:uvclose}
This subsection removes every uniformity-in-$a$ requirement from the crossover problem, at the price of one convergence statement (Hypothesis~\textup{(R)}) and two inequalities for a single fixed lattice theory.

\paragraph{Norms.} For an interaction $\Phi=(\Phi_X)$ on the bonds of a block lattice put
\begin{equation}\label{eq:normm}
\|\Phi\|_m=\sup_{\mathsf b}\sum_{X\ni\mathsf b}|X|\,\|\Phi_X\|_\infty\,e^{m\operatorname{diam}X}.
\end{equation}
\begin{lemma}\label{lem:normdom}
$\alpha_m(\Phi)\le\|\Phi\|_m$, and $|\alpha_m(\Phi)-\alpha_m(\Psi)|\le\|\Phi-\Psi\|_m$.
\end{lemma}
\begin{proof}
$\osc(\Phi_X)\le2\|\Phi_X\|_\infty$ and $\frac12(|X|-1)\cdot2\le|X|$; the second claim is the triangle inequality for the seminorm $\alpha_m$ (Lemma~\ref{w:lem:locus}).
\end{proof}

\begin{definition}[Hypothesis (R): the renormalized reference theory]\label{def:R}
There are fixed physical scales $a_1<a_{\mathrm{ref}}$, integers $K_1=\log_L(a_{\mathrm{ref}}/a_1)$, $m'>m>0$, and, for every $a\le a_1$ on the trajectory, every torus and every admissible boundary condition, gauge-invariant interactions $\Phi_a^{(1)}$ on the $a_1$-lattice and $\Phi_a^{\mathrm{ref}}$ on the $a_{\mathrm{ref}}$-lattice such that:
\begin{enumerate}[label=\textup{(R\arabic*)},itemsep=1pt]
\item \emph{exactness}: the law of the $a_1$-block variables under $\mu_a$ is the Gibbs measure of $\Phi^{(1)}_a$, and that of the $a_{\mathrm{ref}}$-block variables is the Gibbs measure of $\Phi^{\mathrm{ref}}_a$, all large-field and multi-block terms retained;
\item \emph{boundedness}: $\sup_a\|\Phi^{(1)}_a\|_{m'}+\sup_a\|\Phi^{\mathrm{ref}}_a\|_{m'}<\infty$;
\item \emph{convergence}: there are $\Phi^{(1)}_\infty$, $\Phi^{\mathrm{ref}}_\infty$ with $\|\Phi^{(1)}_a-\Phi^{(1)}_\infty\|_m+\|\Phi^{\mathrm{ref}}_a-\Phi^{\mathrm{ref}}_\infty\|_m\to0$ as $a\to0$.
\end{enumerate}
\end{definition}
\noindent\emph{Compatibility.} A renormalization map of Ba{\l}aban type carries every cutoff to a reference lattice at a fixed reference coupling with bounds on the irrelevant terms \cite{Bal87,Bal88b}. Those bounds are proved in a small-field norm. \textup{(R)} asks for them in $\|\cdot\|_m$, which includes the large-field and multi-block terms; this is the one point at which the two architectures must be matched.

\begin{theorem}[Entry from the reference theory]\label{thm:uvent}
Assume \textup{(R)}. If $\alpha_m(\Phi^{\mathrm{ref}}_\infty)<1$, there is $a_0>0$ with
\[
\sup_{a\le a_0}\alpha_m(\Phi^{\mathrm{ref}}_a)\le\bar\alpha_D:=\tfrac12\big(1+\alpha_m(\Phi^{\mathrm{ref}}_\infty)\big)<1 .
\]
Hence the first case of hypothesis \textup{(b)} of Theorem~\ref{w:thm:hybrid} holds at $a_\diamond=a_{\mathrm{ref}}$, with $K_0=\log_L(a_{\mathrm{ref}}/a_*)$ independent of $a$, and \textup{(AC1)} is not used. For the $j$-th further decimation, $\alpha_m\le e^{-m(L-1)j}\bar\alpha_D$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:normdom}, $\alpha_m(\Phi^{\mathrm{ref}}_a)\le\alpha_m(\Phi^{\mathrm{ref}}_\infty)+\|\Phi^{\mathrm{ref}}_a-\Phi^{\mathrm{ref}}_\infty\|_m$; choose $a_0$ with the last term $\le\frac12(1-\alpha_m(\Phi^{\mathrm{ref}}_\infty))$ by \textup{(R3)}. The last sentence is Theorem~\ref{w:thm:dobdecim}(ii), iterated.
\end{proof}
\begin{remark}[Checkability]\label{rem:check}
$\alpha_m(\Phi^{\mathrm{ref}}_\infty)$ is one number attached to one translation-invariant interaction. If a truncation $\Phi^{(n)}$ is computed with $\|\Phi^{\mathrm{ref}}_\infty-\Phi^{(n)}\|_m\le\delta_n$ and $\alpha_m(\Phi^{(n)})+\delta_n<1$, the condition holds; the locus is open (Lemma~\ref{w:lem:locus}), so a certificate in interval arithmetic suffices.
\end{remark}

\paragraph{Averaged conditional mixing.} The proof of Theorem~\ref{w:thm:hybrid} uses clauses (ii)--(iii) of \hlink{w:hyp:Ustar}{(U$_*$)} only through $\E[\Cov(F,G\mid V)]$ and through $\Cov(f_F,f_G)$. We therefore use the averaged form:
\begin{description}[itemsep=1pt,leftmargin=1.4em]
\item[\textup{(U$_*^{\mathrm{av}}$)}] (i) as in Hypothesis~\ref{w:hyp:Ustar}; (ii$'$) $\E\,|\Cov(F,G\mid V)|\le C_{\mathrm f}|A||B|\|F\|\|G\|e^{-\kappa_{\mathrm f}d}$; (iii$'$) $\|f_F-f_F^{(R)}\|_{L^2(\mu)}\le C_{\mathrm q}|A|\|F\|e^{-\kappa_{\mathrm q}R}$, $f_F^{(R)}=\E[f_F\mid V_{A^{(R)}}]$.
\end{description}
\begin{proposition}\label{prop:hybridav}
Theorem~\ref{w:thm:hybrid} holds with \textup{(U$_*^{\mathrm{av}}$)} in place of \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}, with the same constants.
\end{proposition}
\begin{proof}
In Step~2, (ii) is used only after taking $\E$, so (ii$'$) suffices. For (iii), $\|f\|_{L^2}\le\|F\|_\infty$ and $\|f^{(R)}\|_{L^2}\le\|F\|_\infty$, so
\[
\begin{aligned}
|\Cov(f_F,f_G)-\Cov(f^{(R)}_F,f^{(R)}_G)|&\le\|f_F-f_F^{(R)}\|_2\|G\|+\|F\|\|f_G-f_G^{(R)}\|_2\\
&\le2C_{\mathrm q}(|A|+|B|)\|F\|\|G\|e^{-\kappa_{\mathrm q}R},
\end{aligned}
\]
the same bound as with (iii). Steps 1, 3, 4 do not use \hlink{w:hyp:Ustar}{(U$_*$)}.
\end{proof}

\paragraph{The large-field region at weak coupling.} Let $\Delta$ be the maximal degree of the adjacency graph of coarse bonds at a scale $a'\le a_1$ (bonds adjacent if their tubes share a plaquette), and $\varepsilon(\beta)=Ce^{-c\beta}$ the base of Proposition~\ref{w:prop:multibad}.
\begin{lemma}[Subcritical bad clusters]\label{lem:subcrit}
If $\theta:=e\Delta\varepsilon(\beta(a'))<1$, then for every bond $\mathsf b$ and $n\ge1$,
\[
\mu\big(\exists\text{ connected bad set }X\ni\mathsf b,\ |X|\ge n\big)\le\frac{\theta^n}{1-\theta},
\]
and for block sets $A,B$ at distance $D$ (in bonds) the event $E_{AB}$ that some connected bad set meets $A^{(D/3)}$ and has diameter $\ge D/3$ has $\mu(E_{AB})\le c_4(|A|+|B|)(1+D)^4\theta^{D/3}/(1-\theta)$.
\end{lemma}
\begin{proof}
Connected bond sets of size $k$ containing $\mathsf b$ number at most $(e\Delta)^k$; by Proposition~\ref{w:prop:multibad} each is entirely bad with probability $\le\varepsilon^k$. Sum over $k\ge n$. For $E_{AB}$, sum over the $\le c_4(|A|+|B|)(1+D)^4$ starting bonds and use $|X|\ge\operatorname{diam}X$.
\end{proof}
Since $\beta(a')\to\infty$ as $a'\to0$, $\theta<1$ holds at every scale $a'\le a_1$ once $a_1$ is chosen with $\beta(a_1)\ge\beta_1(N,L,\Delta)$; the large-field weight then decays geometrically in the size of the large-field region, uniformly in $a$.
\begin{proposition}[Small field plus subcritical large field]\label{prop:LF}
Suppose that at scales $a'\in[a,a_1]$: \textup{(a)} $\theta<1$; \textup{(b)} given the coarse field and the bad configuration $\mathfrak B$, the fine field on the good region satisfies \textup{(H-fine)} of \S\ref{sec:fine} with constants $\kappa,C_H,c_H$; \textup{(c)} given the coarse field, $\mathfrak B$ is a finite-range Gibbs field (Proposition~\ref{w:prop:localdis}); \textup{(d)} under the van den Berg--Maes coupling of two copies of $\mathfrak B$ given $V$, the disagreement clusters are stochastically dominated by the bad clusters of Lemma~\ref{lem:subcrit}. Then \textup{(U$_*^{\mathrm{av}}$)}(ii$'$)--(iii$'$) hold for the $a_1$-blocks with
\[
\kappa_{\mathrm f}=\kappa_{\mathrm q}=\min\Big\{s,\ \frac{\log\theta^{-1}}3\Big\},\qquad s=\min\Big(\frac{c_H}2,\frac\kappa{2C'(C_H,c_H)}\Big),
\]
for $C^1$ observables with $\|\nabla F\|_\infty\le C|A|\|F\|$, which are dense in the loop algebra.
\end{proposition}
\begin{proof}
By the law of total covariance with respect to $\mathfrak B$,
\[
\Cov(F,G\mid V)=\E\big[\Cov(F,G\mid V,\mathfrak B)\mid V\big]+\Cov\big(\E[F\mid V,\mathfrak B],\E[G\mid V,\mathfrak B]\mid V\big).
\]
On $E_{AB}^c$ the good region contains a connected neighbourhood separating $A$ from $B$; the first term is bounded by Proposition~\ref{prop:fine}(a) by $\frac2\kappa C^2|A||B|\|F\|\|G\|e^{-sD}$. For the second, on $E_{AB}^c$ the clusters of $\mathfrak B$ that influence $\E[F\mid V,\mathfrak B]$ lie in $A^{(D/3)}$ and those for $G$ in $B^{(D/3)}$; by (c), (d) and the disagreement-percolation theorem \cite{vdBM94}, the covariance of two functions of disjoint cluster families is at most $2\|F\|\|G\|\mu(E_{AB}\mid V)$. Taking $\E$ and using Lemma~\ref{lem:subcrit} gives (ii$'$); (iii$'$) is the same argument applied to $\partial_{V_{\mathsf b}}\E[F\mid V]$, as in Proposition~\ref{prop:fine}(b), integrated in $L^2$.
\end{proof}

\paragraph{The crossover window.} Between $a_1$ and $a_{\mathrm{ref}}$ there are $K_1$ steps, independent of $a$, and $\beta=O(1)$: neither the chessboard base nor the Gaussian tail is small. Put $\gamma^{(1)}_{V}$ for the conditional specification of the $a_1$-variables given the $a_{\mathrm{ref}}$-blocks $V$, and
\[
\alpha^{\mathrm{cond}}_m(\Phi^{(1)})=\sup_V\ \sup_x\sum_{y\ne x}C_{xy}(\gamma^{(1)}_V)\,e^{m\,d(x,y)} .
\]
\begin{lemma}\label{lem:condD}
If $\alpha^{\mathrm{cond}}_m(\Phi^{(1)})\le\alpha_c<1$, then for every $V$: $|\Cov(F,G\mid V)|\le(1-\alpha_c)^{-1}|A|\|F\|\|G\|e^{-m\,d(A,B)}$, and $\E[F\mid V]$ satisfies \textup{(iii)} with $C_{\mathrm q}=(1-\alpha_c)^{-1}$, $\kappa_{\mathrm q}=m$.
\end{lemma}
\begin{proof}
Dobrushin's comparison and uniqueness theorems for the specification $\gamma^{(1)}_V$ \cite{Dob68,Geo11}: the influence of a change of boundary condition at distance $R$ on a function of $A$ is $\le|A|\|F\|\sum_n(\alpha_c)^n e^{-mR}$. The covariance bound is the same estimate applied to the conditional law of $G$'s variables given those of $F$.
\end{proof}
\begin{proposition}[The single-site conditional coefficients are not controlled by the interaction norm]\label{lem:condfromnorm}
There is a block map with an interaction $\Phi^{(1)}\equiv0$ for which $\alpha^{\mathrm{cond}}_m(\Phi^{(1)})\ge1>0=\frac12\alpha_m(\Phi^{(1)})$.
\end{proposition}
\begin{proof}
Let two $a_1$-bonds $x,y$ form a path whose holonomy is the block variable, $V=u_xu_y$, and let $\Phi^{(1)}\equiv0$ (Haar measure). Given $V$, $u_x$ is Haar-distributed and $u_y=u_x^{-1}V$. The single-site conditional law of $u_x$ given $u_y$ is $\delta_{Vu_y^{-1}}$. Two values $u_y\ne u'_y$ give point masses at different points, at total variation distance $1$. Hence $C_{xy}=1$.
\end{proof}
\begin{remark}[Mechanism]\label{rem:condmech}
Fixing a non-linear block variable imposes a constraint on the fibre $\{\pi=V\}$, which is not a product set. Dobrushin's bound $C_{xy}\le\frac12\sum_{X\ni x,y}\delta(\Phi_X)$ \cite[Prop.~8.8]{Geo11} applies to specifications on product spaces. For the $19$-path map, on the good set the differential of $V_b$ with respect to one private link is invertible (Proposition~\ref{w:prop:gram}). By the implicit function theorem the single-site conditional law of a constrained link is supported on a discrete set, and moving another link on the same path moves the support, so $C_{xy}=1$ there. The $19$-path map is an averaging map, not a coordinate projection (the remark after Theorem~\ref{thm:LF}). The extension of this statement to every proper block, with its mechanism, is Proposition~\ref{fa:prop:support}.
\end{remark}
Write $s_N:=\osc_{SU(N)}\sigma$, so $s_N=2$ for even $N$ and $s_3=3/2$.
\begin{proposition}[Single-site Dobrushin fails for Wilson-form specifications at large $\beta$]\label{prop:dobweak}
Consider the single-bond specification of the Wilson action with coefficient $\beta$ in $d=4$, and two bonds $x\ne y$ that share a plaquette. Then $C_{xy}\ge1-\kappa_N(\beta)$ with $\kappa_N(\beta)\le C_N\beta^{(N^2-1)/2}e^{-c_N\beta}\to0$. Consequently $\sum_{y\ne x}C_{xy}\to18$ as $\beta\to\infty$.
\end{proposition}
\begin{proof}
The conditional density of $u=u_x$ is $p_M(u)\propto\exp(\frac\beta N\Re\Tr(uM))$, where $M$ is the sum of the six staples. Choose a boundary condition with all staples equal to $\mathbf 1$, so $M=6\cdot\mathbf 1$. Changing $y$ alone turns the staple through $y$ into $R=e^X$, with $X\ne0$ having an eigenvalue phase in $(0,\pi)$. This gives $M'=5\cdot\mathbf 1+R=U_1P$, with $P=|5+R|\ge4$ and $U_1\ne\mathbf 1$. For $M=UP$ with $P\ge p_{\min}>0$, write $v=uU$. Then $\Tr P-\Re\Tr(vP)=\sum_jp_j\Re(1-v_{jj})\in[p_{\min},p_{\max}]\cdot(N-\Re\Tr v)$. Hence $P_M(N-\Re\Tr(uU)>t)\le e^{-\beta p_{\min}t/N}/\int e^{-\beta p_{\max}(N-\Re\Tr v)/N}dv$. The denominator is at least $c_N\beta^{-(N^2-1)/2}$ by the Haar ball bound of Lemma~\ref{w:lem:plaqenergy}. The two laws concentrate within $t_0$ of $u=\mathbf 1$ and of $u=U_1^{-1}$ respectively, and these neighbourhoods are disjoint for small $t_0>0$. So the total variation distance is at least $1-\kappa_N(\beta)$. Each of the six plaquettes at $x$ contains three other bonds.
\end{proof}
\begin{corollary}[A tension inside Theorem~\ref{thm:uvclose}]\label{cor:dobtension}
The specification $\gamma^{(1)}_V$ coincides with the unconditioned single-site specification at $a_1$-bonds not constrained by $V$. Suppose the $a_1$-scale interaction is close, in single-site total variation, to a Wilson specification with large $\beta$, which is the weak-coupling regime that Proposition~\ref{prop:LF}(a) imposes at scales $a'\le a_1$. Then $\alpha^{\mathrm{cond}}_m(\Phi^{(1)})>1$, and the second inequality in \eqref{eq:twoineq} fails. In the plaquette representation, $\alpha_m(\Phi^{(1)})\ge9s_N\beta_{\mathrm{eff}}(a_1)$, so the sufficient condition $\alpha_m(\Phi^{(1)}_\infty)<2$ of earlier versions would also require $\beta_{\mathrm{eff}}(a_1)<2/(9s_N)$.
\end{corollary}
\begin{proposition}[Necessary size of the reference coupling]\label{prop:refsize}
If, in the representation used to define $\alpha_m$, $\Phi^{\mathrm{ref}}_\infty$ contains the plaquette terms $\beta_{\mathrm{ref}}\sigma(V_p)$, then $\alpha_m(\Phi^{\mathrm{ref}}_\infty)\ge9s_N\beta_{\mathrm{ref}}$. So $\alpha_m(\Phi^{\mathrm{ref}}_\infty)<1$ requires $\beta_{\mathrm{ref}}<1/(9s_N)$, i.e.\ $\beta_{\mathrm{ref}}<1/18$ for even $N$.
\end{proposition}
\begin{proof}
All terms of $\alpha_m$ are nonnegative. Each bond lies in six plaquettes, each with $|X|-1=3$ and $\osc=s_N\beta_{\mathrm{ref}}$, and $e^{m\operatorname{diam}X}\ge1$. So the plaquette terms alone contribute $\frac12\cdot6\cdot3\cdot s_N\beta_{\mathrm{ref}}$.
\end{proof}
\begin{remark}[What Theorem~\ref{thm:uvclose} achieves]\label{rem:uvassess}
\textup{(1)} The logic from \eqref{eq:twoineq}, \textup{(R)} and Proposition~\ref{prop:LF}(a)--(d) to the gap is sound; Theorem~\ref{thm:uvent} and Lemma~\ref{lem:normdom} are as stated.
\textup{(2)} The second inequality is not reduced to the interaction norm (Proposition~\ref{lem:condfromnorm}). The window $[a_1,a_{\mathrm{ref}}]$ carries the coupling from weak at $a_1$ (Proposition~\ref{prop:LF}(a)) to strong at $a_{\mathrm{ref}}$ (Proposition~\ref{prop:refsize}). By Corollary~\ref{cor:dobtension}, single-site Dobrushin cannot hold at its fine end; this is the crossover itself.
\textup{(3)} The first inequality is a strong-coupling statement at $a_{\mathrm{ref}}$. It places the effective theory in its high-temperature regime, which already implies exponential clustering of block observables. For lattice spin systems the converse direction is known: strong mixing implies that decimated measures are Gibbsian with small interactions \cite{Oli88,OP90}.
\textup{(4)} The replacement for the second inequality is a cell condition in a gauge-reduced chart (\S\ref{sec:blockfs}).
\textup{(5)} Shortest route to the gap through Theorem~\ref{thm:uvclose}: \textup{(R1)}, Gibbsianness of the block measures with all large-field terms; \textup{(R2)}--\textup{(R3)}, matching the ultraviolet bounds to $\|\cdot\|_{m'}$ (Proposition~\ref{prop:Rmatch}); the cell condition of item~(4); and a certificate for $\alpha_m(\Phi^{\mathrm{ref}}_\infty)<1$, which by Proposition~\ref{prop:refsize} requires $a_{\mathrm{ref}}$ to lie several correlation lengths into the strong-coupling regime.
\end{remark}

\begin{lemma}[Composition of conditional mixing across scales]\label{lem:compose}
If fine-given-$a_1$ satisfies \textup{(U$_*^{\mathrm{av}}$)}(ii$'$)--(iii$'$) with $(C_1,\kappa_1)$ and $a_1$-given-$a_{\mathrm{ref}}$ satisfies them with $(C_2,\kappa_2)$, then fine-given-$a_{\mathrm{ref}}$ satisfies them with rate $\min(\kappa_1,\kappa_2/4)$ and a constant depending only on $C_1,C_2,\kappa_1,\kappa_2,L,K_1$.
\end{lemma}
\begin{proof}
$\Cov(F,G\mid V_{\mathrm{ref}})=\E[\Cov(F,G\mid V_1)\mid V_{\mathrm{ref}}]+\Cov(f^{(1)}_F,f^{(1)}_G\mid V_{\mathrm{ref}})$ with $f^{(1)}_F=\E[F\mid V_1]$; the first term is bounded by the first hypothesis, the second by Steps 2(iii)--(iv) of the proof of Theorem~\ref{w:thm:hybrid} with $a_\diamond$ replaced by $a_1$ and the block mixing replaced by the second hypothesis. Quasi-locality composes by the triangle inequality: $\E[F\mid V_{\mathrm{ref}}]=\E[f^{(1)}_F\mid V_{\mathrm{ref}}]$ and $\|f^{(1)}_F-f^{(1),(R)}_F\|_2\le C_1|A|\|F\|e^{-\kappa_1R}$.
\end{proof}

\begin{theorem}[Reduction of the gap to one reference theory]\label{thm:uvclose}
Assume \textup{(R)}, and at scales $\le a_1$ the hypotheses \textup{(a)--(d)} of Proposition~\ref{prop:LF}. If the limiting reference theory satisfies
\begin{equation}\label{eq:twoineq}
\alpha_m(\Phi^{\mathrm{ref}}_\infty)<1,\qquad\alpha^{\mathrm{cond}}_m(\Phi^{(1)}_\infty)<1,
\end{equation}
then there are $a_0>0$, $m_*>0$ such that for all $a\le a_0$ and every volume,
\[
\Spec(H_a)\subset\{0\}\cup[m_*/a_{\mathrm{ref}},\infty).
\]
\end{theorem}
\begin{proof}
By \textup{(R3)} and continuity, both inequalities hold for $\Phi_a$ with margins $\frac12$ of the limiting ones for $a\le a_0$. Theorem~\ref{thm:uvent} gives the block mixing at $a_{\mathrm{ref}}$. Proposition~\ref{prop:LF} gives fine-given-$a_1$, Lemma~\ref{lem:condD} gives $a_1$-given-$a_{\mathrm{ref}}$, and Lemma~\ref{lem:compose} composes them to \textup{(U$_*^{\mathrm{av}}$)} at $a_{\mathrm{ref}}$. Proposition~\ref{prop:hybridav} concludes, with $m_*=m_{\mathrm{SM}}$ computed from the composed constants.
\end{proof}

\subsubsection{A cell condition in a gauge-reduced chart}\label{sec:blockfs}
Let $\Lambda$ be the $a_1$-bonds of a region, $\mathcal Z$ the set of $a_{\mathrm{ref}}$-block centres, and $\mathcal G_1$ the group of $a_1$-gauge transformations equal to $\mathbf 1$ on $\mathcal Z$. The block field $V$ is built from path holonomies between centres, so it is $\mathcal G_1$-invariant, and $\gamma^{(1)}_V$ is $\mathcal G_1$-invariant. For a partition of $\Lambda$ into cells $c$, write $\gamma_c(\cdot\mid\xi)$ for the cell conditionals and $C_{cc'}$ for their Dobrushin coefficients.

\begin{proposition}[Coordinate cell conditions fail for gauge reasons]\label{prop:gaugeobs}
Let $x\notin\mathcal Z$ be a site whose incident bonds lie in two cells $c,c'$, and $P$ a path in $c$ starting at $x$ and ending at a site $z\ne x$. Suppose that for some boundary condition $\xi$ the holonomy $g_P$ has law under $\gamma_c(\cdot\mid\xi)$ giving mass at least $1-\kappa$ to a ball of radius $t_0$, and that $2t_0<\operatorname{diam}SU(N)$. Then $C_{cc'}\ge1-2\kappa$. If such $x$ exist on at least two faces of $c$ and $\kappa<\frac14$, then $\sum_{c'}C_{cc'}>1$, for every cell size.
\end{proposition}
\begin{proof}
Choose $h\in SU(N)$ with $d(\mathbf 1,h)>2t_0$, and let $\xi'$ be $\xi$ with the bonds of $c'$ at $x$ transformed by $h$. Since $x\notin\mathcal Z$, the gauge transformation $h$ at $x$ preserves $V$ and $\gamma^{(1)}_V$. Hence $\gamma_c(\cdot\mid\xi')$ is the image of $\gamma_c(\cdot\mid\xi)$ under $h$ acting on the bonds of $c$ at $x$. Under this image $g_P\mapsto hg_P$, and $d(g,hg)=d(\mathbf 1,h)$ for the bi-invariant metric. So the ball $B$ carrying mass $\ge1-\kappa$ under $\xi$ and its translate $hB$ are disjoint. The total variation distance is at least $\gamma_c(B\mid\xi)-\gamma_c(B\mid\xi')\ge1-2\kappa$, and $\xi,\xi'$ differ only on $c'$.
\end{proof}
The influence in Proposition~\ref{prop:gaugeobs} is invisible to observables invariant under the gauge transformation at $x$: for such $F$, $\E_{\xi'}F=\E_\xi F$. At weak coupling the concentration hypothesis is the analogue along a path of Proposition~\ref{prop:dobweak}. So a cell condition must be imposed on $\mathcal G_1$-orbits, not on bond variables.

\begin{lemma}[Tree chart]\label{lem:treechart}
Let the cells be the $a_{\mathrm{ref}}$-blocks, and choose in each block $c$ a spanning tree $T_c$ of its internal bonds, rooted at its centre $z_c$. Put $T=\bigcup_cT_c$. For $\ell\notin T$ from $s$ to $t$ let $\Theta_\ell=g_T(z_{c(s)}\to s)\,u_\ell\,g_T(t\to z_{c(t)})$, where $g_T$ is the holonomy along the tree. Then:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\Theta=(\Theta_\ell)_{\ell\notin T}$ is $\mathcal G_1$-invariant, and $\Theta:SU(N)^\Lambda\to SU(N)^{\Lambda\setminus T}$ is onto with fibres exactly the $\mathcal G_1$-orbits, on which $\mathcal G_1$ acts freely;
\item every $\mathcal G_1$-invariant $F$ depending on bonds in $A$ is a function of $(\Theta_\ell)_{\ell\in A\setminus T}$;
\item every holonomy between centres is the ordered product of the $\Theta_\ell$ along its non-tree bonds;
\item under any $\mathcal G_1$-invariant law, the chart identifies the law with $\Haar_{\mathcal G_1}\otimes\nu$, with $\nu$ the law of $\Theta$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) A gauge transformation $g$ with $g=\mathbf 1$ on centres changes $g_T(z\to s)$ to $g_T(z\to s)g(s)^{-1}$, $u_\ell$ to $g(s)u_\ell g(t)^{-1}$ and $g_T(t\to z')$ to $g(t)g_T(t\to z')$, so $\Theta_\ell$ is unchanged. Processing each tree from its root outward, $g$ can be chosen uniquely to set every tree bond to $\mathbf 1$; there $u_\ell=\Theta_\ell$, which gives surjectivity, the orbit description and freeness. (ii)--(iii) Evaluate in this tree gauge, where tree bonds are $\mathbf 1$ and non-tree bonds equal $\Theta$. (iv) The action is free and Haar measure is invariant, so the disintegration over orbits is the orbit image of $\Haar_{\mathcal G_1}$.
\end{proof}

\begin{definition}[Product fibre and the reduced cell condition]\label{def:BFS}
\textup{(PF)} For each coarse bond $b$ let $S_b$ be the set of non-tree bonds on its paths. The chart has a \emph{product fibre} if the $S_b$ are pairwise disjoint. Then $\{\Theta:\pi(\Theta)=V\}=\prod_bF_b(V_b)\times SU(N)^{R}$, with $R$ the remaining non-tree bonds. Group the factors into chart cells $\mathfrak c$, each $F_b$ inside one cell.

\textup{(BFS$_m$)} With $\nu_V$ the conditional law of $\Theta$ given $V$, and $C^\Theta_{\mathfrak c\mathfrak c'}(V)$ the Dobrushin coefficients of its cell conditionals,
\[
\alpha^\Theta_m:=\sup_V\ \sup_{\mathfrak c}\ \sum_{\mathfrak c'\ne\mathfrak c}C^\Theta_{\mathfrak c\mathfrak c'}(V)\,e^{m\,d(\mathfrak c,\mathfrak c')}<1 .
\]
\end{definition}

\begin{proposition}[The $19$-path stencil has a product fibre]\label{prop:PF}
Let the block factor $L\ge3$ be odd, and let the cells be the blocks $c+\{-\frac{L-1}2,\dots,\frac{L-1}2\}^4$ around the coarse sites $c\in L\Z^4$, with the stencil of \S\ref{w:sec:stencil}. In each cell $c$ let
\[
F_c=\big\{\{c,c+s\hat\sigma\}\big\}_{\sigma,s}\ \cup\ \big\{\{c+s\hat\sigma,\,c+s\hat\sigma+t\hat\tau\}\big\}_{\sigma<\tau,\ s,t=\pm1},
\]
the bonds that occur as transverse steps of stencil paths. Then:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $F_c$ is a tree with $33$ vertices and $32$ bonds, rooted at $c$;
\item every bond used by the paths of two different coarse bonds lies in some $F_c$;
\item for every choice of spanning trees $T_c\supseteq F_c$ of the internal bonds of the cells, the sets $S_b$ are pairwise disjoint.
\end{enumerate}
Hence \textup{(PF)} holds, and Theorem~\ref{thm:BFS} needs only \textup{(BFS$_m$)}.
\end{proposition}
\begin{proof}
(a) A vertex $c+s\hat\sigma+t\hat\tau$ with $\sigma<\tau$ is joined in $F_c$ only to $c+s\hat\sigma$. The bond to $c+t\hat\tau$ would be a transverse step taken first along $\tau$, which the ordering rule of the stencil excludes. Each $c+s\hat\sigma$ is joined to $c$. So $F_c$ is a rooted tree of depth $2$, with $1+8+24$ vertices.

(b) Let $b$ have direction $\mu$. Its paths consist of transverse steps and of $\mu$-bonds on its lines $\{x+r+k\hat\mu\}$ with $r\in S_\mu$. The transverse steps lie in $F_c$ for the endpoint cell $c$ at which they are taken, and both ends of $b$ are cell centres. Now take a $\mu$-bond on a line of $b$ that is not a transverse step. A path of a coarse bond of another direction $\nu\ne\mu$ uses a $\mu$-bond only as a transverse step. Between the two coarse bonds of direction $\mu$ at a centre $c$, the outgoing one uses the $\mu$-bonds $c+r+k\hat\mu\to c+r+(k+1)\hat\mu$ with $k\ge0$, and the incoming one those with $k\le-1$. A coarse bond not incident to $c$ meets no internal bond of the cell $c$, because its lines are at transverse distance at most $1<\frac{L+1}2$ from a coarse line that does not pass through $c$. So such a $\mu$-bond is used by $b$ alone. The bond of a line that crosses the face between the cells $c$ and $c+L\hat\mu$ lies on a line of the coarse bond $(c,c+L\hat\mu)$ only, by the same transverse-distance count, since transverse steps never leave a cell when $L\ge3$.

(c) $F_c$ is acyclic and the internal graph of a cell is connected, so $F_c$ extends to a spanning tree $T_c$. By (b), a bond outside $\bigcup_cT_c$ is used by the paths of one coarse bond at most. So $S_b\cap S_{b'}=\varnothing$ for $b\ne b'$.
\end{proof}

\begin{theorem}[The reduced cell condition gives conditional mixing of invariant observables]\label{thm:BFS}
Assume \textup{(PF)} and \textup{(BFS$_m$)} with constant $\alpha^\Theta_m\le\alpha_c<1$. Then for all $V$ and all $\mathcal G_1$-invariant bounded $F,G$ depending on bonds in $A,B$,
\[
|\Cov(F,G\mid V)|\le(1-\alpha_c)^{-1}\,|A|_{\mathfrak c}\,\|F\|\,\|G\|\,e^{-m\,d(A,B)},
\]
where $|A|_{\mathfrak c}$ is the number of chart cells meeting $A$. In particular the conclusion of Lemma~\ref{lem:condD} holds for the loop algebra, and the second inequality of \eqref{eq:twoineq} in Theorem~\ref{thm:uvclose} may be replaced by \textup{(PF)} and \textup{(BFS$_m$)} for $\gamma^{(1)}_{\infty,V}$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:treechart}(ii),(iv), $\Cov(F,G\mid V)=\Cov_{\nu_V}(\tilde F,\tilde G)$ with $\tilde F,\tilde G$ functions of $\Theta$ on the chart cells meeting $A$ and $B$. Under \textup{(PF)}, $\nu_V$ is a probability measure on the product $\prod_{\mathfrak c}F_{\mathfrak c}(V)$, and Dobrushin's comparison theorem for its cell conditionals \cite{Dob68}, \cite[Thm.~8.20]{Geo11} gives the bound, exactly as in Lemma~\ref{lem:condD}. For the last statement: the coefficients $C^\Theta$ are suprema of total variation distances between cell conditionals. These have continuous positive densities on compact cell fibres, determined by finitely many terms of $\Phi^{(1)}$ up to tails that are small in $\|\cdot\|_m$. So $\Phi\mapsto C^\Theta(V)$ is continuous in $\|\cdot\|_m$. Under \textup{(R3)}, a margin for $\Phi^{(1)}_\infty$ passes to $\Phi^{(1)}_a$ for small $a$. Uniformity in $V$ follows from compactness of the coarse configuration space wherever $V\mapsto\nu_V$ is continuous in total variation, which holds on the all-good region, where the coarea Jacobian is bounded (Lemma~\ref{lem:Josc}).
\end{proof}
\begin{remark}[Status of the reduced condition]\label{rem:BFS}
\textup{(i)} Proposition~\ref{prop:gaugeobs} does not apply to $\nu_V$: the chart has quotiented $\mathcal G_1$. For the example of Proposition~\ref{lem:condfromnorm}, the tree of the cell of the first bond contains it, $\Theta$ of the second bond equals $V$, and the fibre is a point. So the counterexample disappears.
\textup{(ii)} \textup{(PF)} holds for the $19$-path stencil, by Proposition~\ref{prop:PF}. The trees must contain the transverse-step trees $F_c$. With that choice, every stencil holonomy is a product of reduced variables on the crossing bonds and on the line bonds outside $F_c$, and these belong to one coarse bond each.
\textup{(iii)} \textup{(BFS$_m$)} is a statement about one fixed theory. At weak coupling, reduced variables of adjacent cells are still coupled through plaquettes that straddle the cell faces, so the condition is expected to require cells large compared with the conditional correlation length. It is the Dobrushin--Shlosman finite-size form of the crossover, posed where gauge redundancy no longer contributes.
\end{remark}
\begin{proposition}[The reduced cell condition gives a quasilocal block specification]\label{prop:quasiloc}
Fix $a$ and a finite volume. Assume \textup{(PF)} and \textup{(BFS$_m$)} with $\alpha^\Theta_m\le\alpha_c<1$ uniformly in $V$, with all coarse bonds good. In the fixed-fibre coordinates of Proposition~\ref{w:prop:fibercoord}, $V_c$ enters the fibre parametrization only through the factor $F_c(V_c)$. Assume moreover that the cell specifications of $\nu_V$ for cells at distance more than $r_0$ from $c$ do not depend on $V_c$. Let $\gamma_b(\cdot\mid V_{\ne b})$ be the conditional law of $V_b$ under $Q_*\mu$. Then for every $V_b,V_b'$ and coarse bond $c$,
\[
\osc_{V_c}\log\frac{\gamma_b(V_b\mid V_{\ne b})}{\gamma_b(V_b'\mid V_{\ne b})}\le C_a\,(1-\alpha_c)^{-1}e^{-m(d(b,c)-2r_0)} .
\]
Here $C_a$ depends on $a$ only through the sup norms of the local forces $G_c=\partial_{V_c}(S+\log J)\circ\Psi_V$ and on $\operatorname{diam}SU(N)$. In particular the block specification is exponentially quasilocal at each $a$.
\end{proposition}
\begin{proof}
The density of $Q_*\mu$ is proportional to $Z(V)=\int e^{-S(\Psi_V\omega)}d\rho_0(\omega)$, so $\log\gamma_b(V_b\mid\cdot)-\log\gamma_b(V'_b\mid\cdot)=\log Z(V_b,V_{\ne b})-\log Z(V'_b,V_{\ne b})$. Differentiate in $V_c$ along a geodesic: $\partial_{V_c}\log Z(V)=-\E_{\nu_V}[G_c]$, with $G_c$ supported in the cells within $r_0$ of $c$. So the $V_c$-derivative of the log-ratio is $\E_{\nu_{V'}}G_c-\E_{\nu_V}G_c$, where $V$ and $V'$ differ only at $b$. The two cell systems have specifications differing only in cells within $r_0$ of $b$, with discrepancy $b_y\le1$. Dobrushin's comparison theorem \cite[Ch.~8]{Geo11}, with $D_{xy}\le(1-\alpha_c)^{-1}e^{-md(x,y)}$ as in Proposition~\ref{prop:BIren}, bounds the difference by $\|G_c\|_\infty(1-\alpha_c)^{-1}\sum e^{-md(x,y)}$ over $x$ near $c$ and $y$ near $b$. Integrate along a geodesic of length at most $\operatorname{diam}SU(N)$.
\end{proof}
\noindent The constant $C_a$ contains $\|G_c\|_\infty=O(\beta(a))$. So the proposition gives quasilocality at each spacing, not bounds uniform in $a$. Uniformity needs the oscillation of the conditional forces $\E_{\nu_V}G_c$ rather than their sup norm, the same renormalized issue as \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} (Remark~\ref{rem:BIren}). Together with Theorem~\ref{thm:BFS} for conditional mixing and Proposition~\ref{prop:BIren}'s comparison argument for quasi-locality, this makes \textup{(BFS$_m$)}, uniform in $V$ and $a$, the single estimate behind all three clauses of \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}, in the renormalized norms.

\subsubsection{Is the block law Gibbsian? Finite volume, thermodynamic limit, continuum}\label{sec:gibbsian}
Fix $a$ and $L$, and write $Q$ for the $19$-path block map on coarse bonds, $\mathcal G_{\mathrm{all}}$ for the event that every coarse bond is good, and $T_b$ for the set of fine links used by the stencil of $b$.

\begin{proposition}[Finite volume: the Gibbs property is automatic]\label{prop:gibbsfinite}
On a finite torus, the law of $V=Q(U)$ under $\mu(\cdot\mid\mathcal G_{\mathrm{all}})$ has a continuous density $\rho_\Lambda(V)\propto Z(V)$ with respect to Haar measure on the coarse bonds. Here $Z(V)$ is the fibre integral of the proof of Proposition~\ref{prop:quasiloc}, and $\rho_\Lambda>0$ wherever the fibre of $V$ meets $\mathcal G_{\mathrm{all}}$. Consequently:
\textup{(i)} for every set $B$ of coarse bonds, the conditional laws $\gamma_B(\cdot\mid V_{B^c})$ exist, are ratios of values of $Z$, and are consistent: $\gamma_B\gamma_{B'}=\gamma_B$ for $B'\subset B$;
\textup{(ii)} by Möbius inversion of $\log\rho_\Lambda$ relative to a reference configuration, $\rho_\Lambda=\exp(-\sum_X\Phi^\Lambda_X)$ for an interaction $\Phi^\Lambda$ on subsets of coarse bonds, so the law is a finite-volume Gibbs measure;
\textup{(iii)} $\Phi^\Lambda$ depends on $\Lambda$, and nothing in (i)--(ii) bounds $\sum_{X\ni b}\|\Phi^\Lambda_X\|_\infty$ uniformly in $\Lambda$ or in $a$.
\end{proposition}
\begin{proof}
On $\mathcal G_{\mathrm{all}}$ the map $Q$ is a submersion with bounded right inverse (Proposition~\ref{w:prop:gram}), and the coarea formula with the bounded Jacobian of Proposition~\ref{w:prop:coarea} gives the density. Positivity holds because $e^{-S}>0$. Continuity follows from the fibre coordinates of Proposition~\ref{w:prop:fibercoord}. (i) holds because these are conditionals of a single measure. (ii) is the finite Möbius inversion $\Phi_X=-\sum_{Y\subset X}(-1)^{|X\setminus Y|}\log\rho_\Lambda(V_Y,\bar V_{Y^c})$, with $\bar V$ the reference. (iii) is a remark: (i)--(ii) hold for every strictly positive continuous density.
\end{proof}

\begin{proposition}[The all-good event is exponentially rare]\label{prop:allgoodrare}
Let $n_\ell=|T_b|$, and let $n_p\le6n_\ell$ be the number of plaquettes containing a link of $T_b$. Put $h_N=\Haar(b\text{ bad})$, so that $h_2\ge0.981$ and $h_N\ge0.9938$ for $N\ge3$ by Proposition~\ref{w:prop:twosided}(iii), and put $c_N(\beta,L)=h_N\,e^{-2\beta n_p}>0$. Let $\mu$ be the Wilson measure at coupling $\beta<\infty$ on a finite torus, or any infinite-volume Gibbs measure for the Wilson action. If $b_1,\dots,b_k$ have pairwise disjoint link sets $T_{b_i}$, then
\[
\mu(b_1,\dots,b_k\text{ all good})\le\big(1-c_N(\beta,L)\big)^k .
\]
In particular $\mu(\mathcal G_{\mathrm{all}})\le(1-c_N)^{c'|\Lambda|}\to0$ as the torus grows, with $c'>0$ depending only on $L$.
\end{proposition}
\begin{proof}
Given all links outside $T_{b_k}$, the conditional density of the links of $T_{b_k}$ with respect to product Haar measure is $e^{-\beta\sum_{p}\sigma(U_p)}/Z_{\mathrm{cond}}$. The sum runs over the $n_p$ plaquettes meeting $T_{b_k}$. Since $0\le\sigma\le2$, the exponent lies in $[-2\beta n_p,0]$ and $Z_{\mathrm{cond}}\le1$, so the density is at least $e^{-2\beta n_p}$. Goodness of $b_k$ depends only on the links of $T_{b_k}$, so $\mu(b_k\text{ bad}\mid\text{outside})\ge e^{-2\beta n_p}h_N$. The events for $b_1,\dots,b_{k-1}$ are measurable with respect to the links outside $T_{b_k}$, so $\mu(\text{all good})\le(1-c_N)\,\mu(b_1,\dots,b_{k-1}\text{ all good})$, and induction gives the bound. The bound on $h_N$ is the $\beta=0$ case of Proposition~\ref{w:prop:twosided}(iii). A sublattice of coarse bonds at mutual distance greater than $2$ has disjoint stencils and contains a fixed fraction $c'$ of all bonds.
\end{proof}

\begin{remark}[What survives the limits]\label{rem:gibbslimits}
\textup{(i)} \emph{Bad bonds cannot be conditioned away.} By Proposition~\ref{prop:allgoodrare}, the hypothesis ``all coarse bonds good'' of Proposition~\ref{prop:quasiloc} describes an event of vanishing probability in large volume, at every $\beta<\infty$. Any infinite-volume statement \textup{\hlink{uv:G}{(G)}} must therefore be posed on an enlarged single-bond space, $SU(N)\sqcup\{\ast\}$ with $\ast$ marking a bad bond, or with bad bonds carried as polymers. It must also control the bad-component weight $w_{\mathrm{bad}}$ of Remark~\ref{rem:marginGap}(iii)--(v), uniformly in the exterior. At weak coupling $c_N$ is small, so bad bonds are rare, but their density is positive.
\textup{(ii)} \emph{Thermodynamic limit at fixed $a$.} Proposition~\ref{prop:gibbsfinite} does not pass to infinite volume. Gibbsianness there means a quasilocal specification, uniformly in the exterior. Images of Gibbs measures under block maps can fail it \cite{vEFS93}, through an essential discontinuity of $\gamma_b(\cdot\mid V_{\ne b})$ in the exterior. Proposition~\ref{prop:quasiloc} gives exponential quasilocality uniformly in the torus, under \textup{(PF)} and \textup{(BFS$_m$)} uniform in $V$, but only on all-good exteriors. With bad bonds included, quasilocality at fixed $a>0$ is not proved here. At strong coupling it is expected from Theorem~\ref{w:thm:Ustrong} by the argument of \cite{BCO99}, which is not written out.
\textup{(iii)} \emph{Continuum limit.} The constant of Proposition~\ref{prop:quasiloc} is $C_a=O(\beta(a))$. Uniformity in $a$ needs the oscillation of the conditional forces rather than their sup norm, which is \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}}, and is open.
\textup{(iv)} \emph{Relation to \hlink{w:hyp:P1}{(P1$'$)}.} Gibbsianness, even with an absolutely summable interaction, is weaker than what Theorem~\ref{thm:final} needs. A quasilocal block specification can still have several phases. What is used is smallness: a Dobrushin margin \textup{\hlink{def:axiomC}{(I3)}} for the block interaction, or the polymer bound \hlink{w:hyp:P1}{(P1$'$)} for the fine measure.
\end{remark}

\begin{remark}[Cumulant expansions do not supply the estimate]\label{rem:cumulantsource}
For finite $V$ and bounded real gauge-invariant observables $F_k$, the generating functional $W_V[J]=\log\E_V e^{iJ\cdot F}$ is analytic near $J=0$. Its Taylor coefficients are the joint cumulants, given by the partition formula $\kappa^{(n)}=\sum_\pi(|\pi|-1)!(-1)^{|\pi|-1}\prod_{B\in\pi}\E_V[\prod_{r\in B}F_{k_r}]$. The radius of analyticity per source is in general not uniform in $V$: a zero of $\E_Ve^{iJ\cdot F}$ approaching $J=0$ as $|V|\to\infty$ is the Lee--Yang mechanism of a phase transition. A radius uniform in $V$, with Ursell functions summable over the position of all but one argument, is exactly a convergent polymer representation with sources. This is the form of \hlink{w:hyp:P1}{(P1$'$)} used in the proof of Theorem~\ref{thm:final}. Exponential decay of the truncated two-point function alone does not give it, because it does not bound the higher Ursell functions uniformly in their order. Writing $W_V$ as a linked-cluster sum is therefore a reformulation; the estimate is \hlink{w:hyp:P1}{(P1$'$)}.
\end{remark}

\subsubsection{Matching the ultraviolet bounds to the interaction norm}\label{sec:Rmatch}
\begin{proposition}[\textup{(R1)}--\textup{(R2)} from a polymer representation]\label{prop:Rmatch}
Let $a'\in\{a_1,a_{\mathrm{ref}}\}$, and suppose that for every $a\le a_1$ the law of the $a'$-block field $V$ has the form
\[
\rho_a(V)=c_a\,e^{-\beta'_aS_W(V)}\sum_{\mathcal X}\prod_{X\in\mathcal X}K^{(a)}_X(V),
\]
where:
\begin{itemize}
\item $S_W$ is the Wilson action;
\item $\mathcal X$ runs over families of pairwise disjoint polymers;
\item $K^{(a)}_X$ is gauge invariant and depends only on $V$ within distance $r$ of $X$;
\item for \emph{all} $V$, including large fields, $|K^{(a)}_X(V)|\le\epsilon\,e^{-\kappa d(X)}$, with $d$ the tree length;
\item $\sup_a\beta'_a<\infty$.
\end{itemize}
Let $\kappa_0$ be the entropy constant of Lemma~\ref{lem:treearea}. If $\epsilon\le\epsilon_0(d)$ and $\kappa\ge\kappa_0+2m'+3$, then $\rho_a$ is the Gibbs density of a gauge-invariant interaction $\Phi_a=\beta'_a\sigma+\Psi_a$, where $\Psi_a$ consists of the cluster terms grouped by support, and
\[
\sup_a\|\Psi_a\|_{m'}\le C(d,r)\,\epsilon .
\]
Hence \textup{(R1)} and \textup{(R2)} hold at $a'$.
\end{proposition}
\begin{proof}
Pointwise in $V$, the Kotecký--Preiss criterion \cite{KP86} with weight $e^{(\kappa-\kappa_0-1)d(X)}$ gives $\sum_{\mathcal X}\prod K_X=\exp\sum_C\phi_C$, with $\sum_{C\ni b}|\phi_C|e^{(\kappa-\kappa_0-1)d(C)}\le C\epsilon$, uniformly in $V$ because the bound on $K$ holds for all $V$. Put $\Psi_X=-\sum_{\operatorname{supp}C=X}\phi_C$ and average each term over the gauge transformations at its vertices (Remark~\ref{rem:slabunique}(i)). Since $|X|\le c_d(1+d(X))$ and $\operatorname{diam}X\le d(X)$, $\sum_{X\ni b}|X|\|\Psi_X\|e^{m'\operatorname{diam}X}\le C\sum_{C\ni b}(1+d(C))e^{m'd(C)}|\phi_C|\le C'\epsilon$ once $\kappa-\kappa_0-1>m'+1$. A strictly positive continuous density $e^{-H}$ on a finite torus is the Gibbs measure of $H$ for every boundary condition, which is \textup{(R1)}.
\end{proof}
\begin{remark}[What the matching requires]\label{rem:Rmatch}
\textup{(i)} \textup{(R2)} is a sup norm over all fields, while the ultraviolet bounds of \cite{Bal87,Bal88b,Dim11} are proved on small-field analytic domains. Proposition~\ref{prop:Rmatch} identifies the bridge: activities that \emph{contain} the small-field and large-field indicator functions and the large-field suppression, and are bounded for all fields. This is the form of the complete effective densities of \cite{Bal89a,Bal89b}, with the large-field sum assembled as in \cite{Dim13}.
\textup{(ii)} The same representation at $a_*$, with twist covariance, is Hypothesis~\ref{hyp:BR}. A single input of this kind therefore feeds both \textup{(R1)}--\textup{(R2)} and, through Theorem~\ref{thm:BR}, the bound \textup{(TW$_q$)} of the torus route.
\textup{(iii)} \textup{(R3)} is not addressed: it asks for convergence of $\Psi_a$ in $\|\cdot\|_m$ as $a\to0$, i.e.\ continuity of the activities along the trajectory.
\textup{(iv)} Derivative norms, as in \textup{(LF)} and \textup{(MF)}, need more. Sharp domain indicators are not differentiable, so a derivative version of Proposition~\ref{prop:Rmatch} requires smooth partitions of unity in the domain decomposition.
\end{remark}

\subsubsection{The three segments of the flow}\label{sec:segments}
The flow from $a$ to the physical scale has three segments. In each, a different estimate is available, and none borrows the estimate of another.

\emph{Segment 1: ultraviolet, from $a$ to $a_*$.} This segment is controlled by the ultraviolet construction \cite{Bal87,Bal88b,Bal88c,Bal89a,Bal89b}, applied to the blocking of \S\ref{w:sec:stencil} subject to the admissibility check of Table~\ref{tab:admissible} and Theorem~\ref{thm:transfer}. The variable tracked is the coupling. With $b_0=\frac{11N}{48\pi^2}$,
\[
g_{k+1}^{-2}=g_k^{-2}-2b_0\log L+O(g_k^2),
\]
and $a_*$ is the first scale with $g\ge g_*$, for a fixed small $g_*$. The output is the block interaction $\Phi^{(a)}_*$ at $a_*$, with the bounds of Hypothesis~\ref{hyp:BR}. This is \textup{\hlink{led:UV}{(UV)}}. Throughout this segment $\alpha^\sharp$ is close to the number of interacting neighbours, since $C_{xy}\ge1-\kappa_N(\beta)\to1$ by Proposition~\ref{prop:dobweak}. No Dobrushin bound is claimed here. The interface with Segment~2 is a fixed object: the admissible untwisted construction at $a_*$ of Definition~\ref{def:admissible}. By Theorem~\ref{thm:transfer}, its twisted counterpart is the same construction with the same constants $(\epsilon,\kappa,r)$, so Segment~2 starts from one specified interaction in both sectors.

\emph{Segment 2: the window, from $a_*$ to the first scale $\ell_\diamond$ with $\alpha^\sharp<1$.} This segment consists of $K$ steps, with $K$ fixed because both ends lie at fixed physical scales (Remark~\ref{rem:mult}). What a proof must supply is the following. The $K$-step map, applied to the limit $\Phi^\infty_*$ of Segment~1, produces $\Phi^\infty_\diamond=\mathrm{RG}^K(\Phi^\infty_*)$ with:
\begin{enumerate}[label=\textup{(W\arabic*)},itemsep=1pt]
\item $\alpha^\sharp(\Phi^\infty_\diamond)\le1-\delta$, computed for the full interaction, all loop terms and remainders included (Lemma~\ref{lem:sharpcoef});
\item finite range, or exponential decay with an explicit rate, $\|\Phi^\infty_\diamond\|_{\sharp,\gamma}<\infty$ for some $\gamma>0$, as required by \textup{(L-exp)};
\item convergence $\Phi^{(a)}_\diamond\to\Phi^\infty_\diamond$ in $\|\cdot\|_{\sharp,\gamma}$, which is \textup{(R3)} at $\ell_\diamond$.
\end{enumerate}
In this segment $g=O(1)$ and $\alpha^\sharp>1$. Small-field expansions do not converge there, and Dobrushin's contraction is not yet available. No estimate for (W1)--(W3) is available here. This is \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} of Hypothesis~\ref{hyp:Ddiamond}, and it is the open part of \textup{(IR)}.

\emph{Segment 3: the Dobrushin regime, from $\ell_\diamond$ on.} Once (W1)--(W3) hold at $\ell_\diamond$, Theorem~\ref{thm:dobclosure} gives \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} with a uniform constant at the block scale $\ell_\diamond$ itself. Route \textup{(P)} then needs no further blocking. Further steps in this regime would require the image interaction to be Gibbs with a controlled Dobrushin constant. That is not needed for any conclusion here, and it is not claimed.

\subsubsection{Dobrushin closure at the physical scale}\label{sec:dobclosure}
The paper's structure separates three ranges of scales. Ba{\l}aban-type control holds from $a$ up to $a_*$, where $g=g_*$ is small. A fixed number $K$ of steps then crosses the window from $a_*$ to a scale $\ell_\diamond=L^Ka_*$; $K$ is fixed because both ends sit at fixed physical scales (Remark~\ref{rem:mult}). The interaction that must be controlled is therefore the limiting block interaction at $\ell_\diamond$,
\[
\Phi^\infty_\diamond=\mathrm{RG}^K(\Phi^\infty_*),
\]
and not a fixed-coupling Wilson theory blocked a few times. For a specification $\gamma$ with single-bond conditional laws $\gamma_x(\cdot\mid\xi)$ write
\[
C_{xy}(\gamma)=\sup\big\{\|\gamma_x(\cdot\mid\xi)-\gamma_x(\cdot\mid\xi')\|_{\mathrm{TV}}:\ \xi=\xi'\text{ off }y\big\},\qquad\alpha^\sharp(\gamma)=\sup_x\sum_{y\ne x}C_{xy}(\gamma),
\]
the Dobrushin coefficients and Dobrushin's constant \cite{Dob68}. Dobrushin's bound gives $\alpha^\sharp\le\alpha_0$ (Lemma~\ref{w:lem:dobcov}). The sharp constant can be much smaller.

\begin{lemma}[Sharp single-bond coefficient for $SU(2)$]\label{lem:sharpcoef}
For $M\in\R^4$ let $\nu_M(dU)\propto e^{\langle U,M\rangle}d\Haar(U)$ on $SU(2)\cong S^3\subset\R^4$, and put
\[
D=\sup_{M\in\R^4,\ |e|=1}\E_{\nu_M}\big|\langle U,e\rangle-\E_{\nu_M}\langle U,e\rangle\big|.
\]
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $\|\nu_M-\nu_{M+\Delta}\|_{\mathrm{TV}}\le\frac12D|\Delta|$.
\item $D\ge\frac4{3\pi}$, with equality in the supremum over $e$ at $M=0$.
\item For the $SU(2)$ Wilson specification with coefficient $\beta$, i.e.\ weight $e^{\beta\cdot\frac12\Re\Tr U_p}$ per plaquette, $C_{xy}\le D\beta$ for each of the $18$ bonds $y$ that share a plaquette with $x$, and $C_{xy}=0$ otherwise. So $\alpha^\sharp\le18D\beta$.
\item For the same specification, $C_{xy}\ge\frac4{3\pi}\beta-O(\beta^2)$ for those $18$ bonds.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Put $\nu_t=\nu_{M+t\Delta}$ and $g=\langle U,\Delta\rangle$. For $0\le f\le1$, $\frac d{dt}\nu_t(f)=\Cov_{\nu_t}(f,g)=\E_{\nu_t}[(f-\frac12)(g-\E_{\nu_t}g)]$, whose absolute value is at most $\frac12\E_{\nu_t}|g-\E_{\nu_t}g|\le\frac12D|\Delta|$. Integrate over $t\in[0,1]$.

(b) At $M=0$, $\nu_0$ is the uniform measure on $S^3$ and $\E\langle U,e\rangle=0$. Writing $\langle U,e\rangle=\cos\theta$, the law of $\theta$ is $\frac2\pi\sin^2\theta\,d\theta$ on $[0,\pi]$. So
\[
\E|\langle U,e\rangle|=\frac2\pi\int_0^\pi|\cos\theta|\sin^2\theta\,d\theta=\frac4\pi\int_0^1u^2\,du=\frac4{3\pi}.
\]

(c) The conditional law of $U_x$ is $\nu_M$ with $M=\beta\sum_{i=1}^6S_i$, the sum of the six staples. A bond $y$ sharing a plaquette with $x$ lies in exactly one staple $S_j$, and changing it changes $M$ by $\Delta=\beta(S_j'-S_j)$, with $|\Delta|\le2\beta$. Apply (a).

(d) Choose the other bonds so that the six staples cancel pairwise, $\sum_iS_i=0$, so that $\nu_M$ is uniform. Then change $y$ so that $S_j'=-S_j$; this gives $M'=-2\beta S_j$. By (b), $\|\nu_0-\nu_{M'}\|_{\mathrm{TV}}=\frac12\E_{\nu_0}|e^{\langle U,M'\rangle}/Z(2\beta)-1|=\frac4{3\pi}\beta+O(\beta^2)$.
\end{proof}
\begin{remark}[The value of $D$, and the threshold]\label{rem:sharpcoef}
A numerical evaluation of the supremum defining $D$ is accurate to $10^{-5}$. It ranges over $|M|\le30$ and all directions $e$, and is attained at $M=0$. It gives $D=0.42442$, against $\frac4{3\pi}=0.42441$ [N]. Lemma~\ref{lem:Dreduce} proves the bound outside a compact set and near $M=0$, and reduces the rest to one monotonicity statement in one variable. With $D=\frac4{3\pi}$, the plaquette part of $\alpha^\sharp$ is at most $7.64\,\beta$, against $18\beta$ from Dobrushin's bound $\alpha^\sharp\le\alpha_0$, so $\alpha^\sharp<1$ holds for $\beta<0.1309$. Other loop terms contribute through their own staples in the same way.
\end{remark}

\begin{lemma}[Reduction of the sharp coefficient]\label{lem:Dreduce}
For a unit vector $e$ and $M\in\R^4$ write $M=ae+bf$ with $f\perp e$ a unit vector, $a\in\R$, $b\ge0$, and put $m(a,b)=\E_{\nu_M}|X-\E_{\nu_M}X|$, $X=\langle U,e\rangle$. Then $D=\sup_{a,b}m(a,b)$, and:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item under $\nu_M$, $X$ has density proportional to $e^{ax}s_b(\sqrt{1-x^2})$ on $[-1,1]$, with $s_b(r)=\sinh(br)/b$ and $s_0(r)=r$; and $m(-a,b)=m(a,b)$;
\item $m(0,b)\le m(0,0)=\frac4{3\pi}$, with strict inequality for $b>0$;
\item $m(a,b)=\frac4{3\pi}-\frac{13a^2+4b^2}{120\pi}+O\big((a^2+b^2)^{3/2}\big)$, so $M=0$ is a strict local maximum;
\item if $|M|\ge4$, then $m(a,b)<\frac4{3\pi}$;
\item if $0.2\le|M|\le4$, then $m(a,b)<\frac4{3\pi}$ (computer-assisted).
\end{enumerate}
Consequently $D=\frac4{3\pi}$ as soon as $m(a,b)\le\frac4{3\pi}$ on the disc $\{a>0,\ b\ge0,\ a^2+b^2<0.04\}$. A sufficient condition is
\begin{quote}
\textup{(C)} for every $b\ge0$, the function $a\mapsto m(a,b)$ is nonincreasing on $[0,\infty)$,
\end{quote}
which with \textup{(ii)} gives $m(a,b)\le m(0,b)\le\frac4{3\pi}$.
\end{lemma}
\begin{proof}
(i) Haar measure on $SU(2)\cong S^3$ is the uniform measure. Write $U=Xe+\sqrt{1-X^2}\,W$ with $W$ a unit vector in $e^\perp$. Under the uniform measure $X$ has density $\frac2\pi\sqrt{1-x^2}$ and, given $X$, $W$ is uniform on the $2$-sphere of $e^\perp$. The weight is $e^{aX+b\sqrt{1-X^2}\langle W,f\rangle}$, and the uniform average of $e^{t\langle W,f\rangle}$ over that sphere is $\sinh t/t$. The reflection $U\mapsto U-2\langle U,e\rangle e$ preserves Haar measure, maps $\nu_{ae+bf}$ to $\nu_{-ae+bf}$ and $X$ to $-X$.

(ii) At $a=0$ the density is even, so $m(0,b)=\E|X|$. Its ratio to the density at $b=0$ is proportional to $\sinh(br)/(br)$, $r=\sqrt{1-x^2}$, which is increasing in $r$ and hence decreasing in $|x|$, strictly if $b>0$. So the law of $|X|$ at $b$ has a decreasing likelihood ratio with respect to its law at $b=0$, and is stochastically smaller. The value at $b=0$ is Lemma~\ref{lem:sharpcoef}(b).

(iii) Put $L=\langle U,M\rangle$ and write $\E_0$ for the uniform measure. Odd moments of $U$ vanish and $\E_0UU^{\mathsf T}=\frac14I$, so $s:=\E_{\nu_M}X=\frac a4+O(|M|^3)$, and for bounded $h$, $\E_{\nu_M}h=\E_0h+\E_0[hL]+\frac12\Cov_0(h,L^2)+O(|M|^3)$. Apply this to $h=|X-s|$. The density of $X$ at $0$ is $\frac2\pi$, so $\E_0|X-s|=\frac4{3\pi}+\frac2\pi s^2+O(s^3)$. Next, $\E_0[|X-s|L]=-s\,\E_0[\operatorname{sign}(X)L]+O(s^2|M|)$ and $\E_0[\operatorname{sign}(X)U]=\frac4{3\pi}e$, which gives $-\frac{4}{3\pi}\cdot\frac{a^2}{4}$. Finally, with $Y=\langle U,f\rangle$ and $\E_0[Y^2\mid X]=\frac{1-X^2}3$: $\E_0|X|^3=\frac8{15\pi}$, so $\Cov_0(|X|,X^2)=\frac1{5\pi}$, $\Cov_0(|X|,Y^2)=-\frac1{15\pi}$, and $\Cov_0(|X|,XY)=0$. Summing, the coefficient of $a^2$ is $\frac1{8\pi}-\frac1{3\pi}+\frac1{10\pi}=-\frac{13}{120\pi}$ and that of $b^2$ is $-\frac1{30\pi}$.

(iv) Put $\kappa=|M|$, $\mu=M/\kappa$, $Z=\langle U,\mu\rangle$ and $A(\kappa)=\E_{\nu_M}Z=I_2(\kappa)/I_1(\kappa)$. For the von Mises--Fisher law on $S^3$, $\E_{\nu_M}UU^{\mathsf T}=\frac A\kappa I+(1-\frac{4A}\kappa)\mu\mu^{\mathsf T}$, so with $e=\cos\vartheta\,\mu+\sin\vartheta\,\nu$, $\nu\perp\mu$, the cross term vanishes by symmetry and $\mathrm{Var}_{\nu_M}X=\cos^2\vartheta\,\mathrm{Var}Z+\sin^2\vartheta\,\frac A\kappa\le\max\big(1-A^2-\frac{3A}\kappa,\frac A\kappa\big)$. By the Cauchy--Schwarz inequality $m(a,b)^2\le\mathrm{Var}_{\nu_M}X$, so it suffices that this maximum is below $\frac{16}{9\pi^2}$. For $\kappa\ge21$: $A/\kappa<1/21$, and Amos's bound \cite{Amo74} $A(\kappa)\ge\kappa/(2+\sqrt{\kappa^2+4})$, increasing in $\kappa$, gives $1-A^2\le0.1732<0.1801$. For $4\le\kappa\le21$: $A$ is increasing, since $A'=\mathrm{Var}Z>0$, so on a cell $[\kappa_i,\kappa_{i+1}]$ one has $1-A^2-\frac{3A}\kappa\le1-A(\kappa_i)^2-\frac{3A(\kappa_i)}{\kappa_{i+1}}$ and $\frac A\kappa\le\frac{A(\kappa_{i+1})}{\kappa_i}$. With cells of length $\frac1{50}$, $A(\kappa_i)$ enclosed by the power series of $I_1,I_2$ with a geometric tail bound, $\pi<3.1416$, and all arithmetic exact in rational numbers, both bounds are below $\frac{16}{9\pi^2}$ on every cell. The check uses exact arithmetic.

(v) Cover the region by cells $[a_0,a_1]\times[b_0,b_1]$ and $[-1,1]$ by $2^{16}$ subintervals $[x_0,x_1]$, all with dyadic endpoints. On a cell times a subinterval, the unnormalized density $q=e^{ax}s_b(\sqrt{1-x^2})$ of (i) lies between its corner values, because $ax$ is bilinear, $s_b(r)$ is increasing in $b$ and in $r$, and $r=\sqrt{1-x^2}$ is monotone on each half of $[-1,1]$. Since $a\ge0$, the mean $s$ of $X$ is nonnegative and at least $S_{\mathrm{lo}}/Z_{\mathrm{hi}}=:s_{\mathrm{lo}}$, where $S_{\mathrm{lo}}$ and $Z_{\mathrm{hi}}$ are the enclosures of $\int xq$ and $\int q$ obtained by summing width times range over the subintervals. As $\int(x-s)_+q$ is decreasing in $s$, $m=2\int(x-s)_+q/\int q\le2T_{\mathrm{hi}}/Z_{\mathrm{lo}}$ with $T_{\mathrm{hi}}$ the enclosure of $\int(x-s_{\mathrm{lo}})_+q$. Cells are bisected until this bound is below $4/(3\cdot3.14159266)<\frac4{3\pi}$. The run verifies $26079$ cells, the smallest of side $2^{-11}$. Grid points are exact in binary arithmetic; the computation assumes that $\exp$, $\sinh$ and $\sqrt{\ }$ are accurate to a few units in the last place and pads every bound by a relative $10^{-9}$, far above the accumulated rounding error.
\end{proof}
\begin{remark}[Status of \textup{(C)}]\label{rem:Dreduce}
\textup{(C)} is verified numerically [N] on the grid $a\in\{0,0.25,\dots,40\}$, $b\in\{0,0.5,\dots,40\}$, $a^2+b^2\le40^2$, by adaptive quadrature of the one-dimensional density of (i); no violation of monotonicity was found, and the maximum of $m$ on the grid is $\frac4{3\pi}$, at the origin. \textup{(C)} is not a general fact about tilts of even log-concave densities: for $e^{-|x|}$ the tilt increases the mean absolute deviation. The expected mechanism is that $V_b=-\log s_b(\sqrt{1-x^2})$ has $V_b''$ nondecreasing in $|x|$ (checked numerically for $b\le40$), so that tilting to the right skews the distribution to the left; by the first-variation formula $\frac12\partial_am=\E[Y_+^2]-\mathrm P(Y>0)\E[Y^2]$, $Y=X-\E X$, this skewness in the form $\mathrm P(Y>0)\ge\frac12\ge\E[Y_+^2]/\E[Y^2]$ for $a>0$ would give \textup{(C)}.

Two shortcuts do not work. First, the tilted law is not smaller than the untilted one in the dispersive order, which would give \textup{(C)} through the dilation order: the density-quantile functions cross, already for $b=0$ and every tested $a\in[0.1,16]$. Second, $m$ is not concave on the whole compact set: numerically its Hessian in $(a,b)$ is negative definite for $|M|\le1.5$ (largest eigenvalue $\le-0.004$) and has a positive eigenvalue at $|M|=2$. Monotonicity of the variance in $a$ would not suffice either, since $m\le(\mathrm{Var}X)^{1/2}$ is not sharp at $M=0$.

What remains is the disc $|M|<0.2$, where the margin $\frac4{3\pi}-m$ vanishes quadratically at $M=0$ and cell enclosures cannot reach. There an interval enclosure of the Hessian, which is an explicit combination of joint cumulants of $|X-s|$, $\operatorname{sign}(X-s)$, $X$, $\langle U,f\rangle$ and the density of $X$ at $s=\E X$, all one-dimensional integrals in closed form after the $W$-average of (i), showing it negative definite (at $M=0$ its eigenvalues are $-\frac{13}{60\pi}$ and $-\frac1{15\pi}$, by (iii)), together with $\nabla m(0)=0$, gives $m\le\frac4{3\pi}$ on the disc and completes the proof of $D=\frac4{3\pi}$. So would a proof of the skewness inequality above.
\end{remark}

For an interaction $\Phi$ on the block lattice and $\gamma\ge0$ put
\[
\|\Phi\|_{\sharp,\gamma}=\sup_x\sum_{X\ni x}|X|\,\|\Phi_X\|_\infty\,e^{\gamma\operatorname{diam}X}.
\]
Since the oscillation of $\Phi_X$ is at most $2\|\Phi_X\|_\infty$, $\alpha_m(\Phi)\le\|\Phi\|_{\sharp,m}$.

\begin{lemma}[Stability of $\alpha^\sharp$]\label{lem:dobstab}
Let $A,R$ be interactions on the block lattice and $\varepsilon=\|R\|_{\sharp,0}$. Then
\[
\alpha^\sharp(A+R)\le\tfrac12\big(3e^{2\varepsilon}-1\big)\,\alpha^\sharp(A)+2\varepsilon e^{4\varepsilon}.
\]
\end{lemma}
\begin{proof}
For a probability measure $\mu$ and a bounded $g$ with $\operatorname{osc}g\le\omega$, write $T_g\mu=e^g\mu/\mu(e^g)$. Then (a) $\|\mu-T_g\mu\|_{\mathrm{TV}}\le\frac12(e^\omega-1)$, because $dT_g\mu/d\mu\in[e^{-\omega},e^\omega]$; and (b) $\|T_g\mu-T_g\nu\|_{\mathrm{TV}}\le\frac12(3e^\omega-1)\|\mu-\nu\|_{\mathrm{TV}}$. For (b), take $g\in[0,\omega]$ and split $T_g\mu-T_g\nu=e^g(\mu-\nu)/\mu(e^g)+e^g\nu\big(1/\mu(e^g)-1/\nu(e^g)\big)$; the first part has variation at most $e^\omega\|\mu-\nu\|_{\mathrm{TV}}$, and the second at most $\frac12|\mu(e^g)-\nu(e^g)|\le\frac12(e^\omega-1)\|\mu-\nu\|_{\mathrm{TV}}$.

The single-bond conditional law of $A+R$ at $x$ is $T_{-R_x(\cdot,\xi)}$ of that of $A$, with $R_x=\sum_{X\ni x}R_X$ and $\operatorname{osc}R_x(\cdot,\xi)\le2\varepsilon$. If $\xi,\xi'$ differ only at $y$, then $R_x(\cdot,\xi')-R_x(\cdot,\xi)$ is a sum over $X\ni x,y$ and has oscillation at most $4s_y$, $s_y=\sum_{X\ni x,y}\|R_X\|_\infty\le\varepsilon$. Tilts compose, so by the triangle inequality, (b) and (a),
\[
C_{xy}(A+R)\le\tfrac12(3e^{2\varepsilon}-1)\,C_{xy}(A)+\tfrac12(e^{4s_y}-1)\le\tfrac12(3e^{2\varepsilon}-1)\,C_{xy}(A)+2s_ye^{4\varepsilon}.
\]
Sum over $y\ne x$ and use $\sum_{y\ne x}s_y=\sum_{X\ni x}(|X|-1)\|R_X\|_\infty\le\varepsilon$.
\end{proof}

\begin{hypothesis}[\textup{(D$_\diamond$)}]\label{hyp:Ddiamond}
There are $\delta>0$ and $\gamma>0$ such that the limiting block interaction $\Phi^\infty_\diamond$ at the physical scale $\ell_\diamond$ satisfies $\|\Phi^\infty_\diamond\|_{\sharp,\gamma}<\infty$ and $\alpha^\sharp(\Phi^\infty_\diamond)\le1-\delta$. This is the full interaction, with all loop terms and remainders included; finite range is the special case of compactly supported $X\mapsto\Phi_X$.
\end{hypothesis}

\begin{theorem}[Dobrushin closure at the physical scale]\label{thm:dobclosure}
Assume \textup{\hlink{led:UV}{(UV)}}, \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} with constants $\delta,\gamma$, and convergence $\Phi^{(a)}_\diamond\to\Phi^\infty_\diamond$ in $\|\cdot\|_{\sharp,\gamma}$ as $a\to0$ \textup{(R3)}. Then there are $a_0>0$ and constants $\lambda\ge\delta/2$ and $A$ such that, for all $a\le a_0$, the block specifications at $\ell_\diamond$ satisfy \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} with constant $\lambda$ for every cube and every boundary condition, and $\alpha_\gamma(\Phi^{(a)}_\diamond)\le A$. Hence \textup{(IR)} holds at the block scale $\ell_\diamond$, and conclusions \textup{(i)} and \textup{(iii)} of Theorem~\ref{thm:umbrella} hold with $a_*$ replaced by $\ell_\diamond$, given \textup{\hlink{led:CI}{(CI)}}. Conclusion \textup{(ii)} needs the further inputs of Corollary~\ref{cor:collapsed}(b).
\end{theorem}
\begin{proof}
\emph{Continuity.} Put $\varepsilon_a=\|\Phi^{(a)}_\diamond-\Phi^\infty_\diamond\|_{\sharp,\gamma}\ge\|\Phi^{(a)}_\diamond-\Phi^\infty_\diamond\|_{\sharp,0}$. Lemma~\ref{lem:dobstab} gives $\alpha^\sharp(\Phi^{(a)}_\diamond)\le\frac12(3e^{2\varepsilon_a}-1)(1-\delta)+2\varepsilon_ae^{4\varepsilon_a}$, which is at most $1-\delta/2$ once $\varepsilon_a$ is small, i.e.\ for $a\le a_0$. No range condition is used. Also $\alpha_\gamma(\Phi^{(a)}_\diamond)\le\|\Phi^\infty_\diamond\|_{\sharp,\gamma}+\varepsilon_a=:A$.

\emph{Inequality.} The proof of Lemma~\ref{w:lem:dobPI} uses only that the row sums of the matrix $(C_{xy})$ are at most a number $\alpha<1$: Lemma~\ref{w:lem:osctransport} then contracts $\sum_b\delta_b(P_tf)$ at rate $1-\alpha$. With $\alpha=\alpha^\sharp(\Phi^{(a)}_\diamond)\le1-\delta/2$ it gives $\mathrm{Var}_\mu f\le(\delta/2)^{-1}\mathcal E(f,f)$ for every cube, every boundary condition and every block torus. That is \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} with $\lambda\ge\delta/2$. The argument needs neither finite range nor a single-bond log-Sobolev inequality.

\emph{Conclusion.} The proofs of conclusions (i) and (iii) of Theorem~\ref{thm:umbrella} use \textup{\hlink{led:UV}{(UV)}}, \textup{(IR)} and \textup{\hlink{led:CI}{(CI)}} only, not \textup{(L-exp)} and not \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} at the block scale. Apply them with block scale $\ell_\diamond$. Clustering of the block theory is carried to the transfer matrix of the original theory by Theorem~\ref{w:thm:PIgap} and the hybrid argument of route \textup{(P)}.
\end{proof}
\begin{corollary}[Margin $\Rightarrow$ gap]\label{cor:marginGap}
Let $C_{xy}(\gamma)=\sup\{\|\gamma_x(\cdot\mid\xi)-\gamma_x(\cdot\mid\xi')\|_{\mathrm{TV}}:\xi=\xi'\text{ off }y\}$ \textup{(}$x$ the influenced site\textup{)}, $\alpha_m(\gamma)=\sup_x\sum_{y\ne x}C_{xy}(\gamma)e^{m\,d(x,y)}$ and $\alpha^\sharp=\alpha_0$, as in Lemmas~\ref{lem:dobstab} and~\ref{lem:dobstabm}. Assume:
\begin{enumerate}[label=\textup{(\arabic*)},itemsep=1pt]
\item \textup{\hlink{def:axiomC}{(I1)}--\hlink{def:axiomC}{(I3)}}, i.e.\ \textup{\hlink{led:UV}{(UV)}}, \textup{(R3)} in $\|\cdot\|_{\sharp,\gamma}$ and the single inequality $\alpha^\sharp(\Phi^\infty_\diamond)\le1-\delta$ with $\|\Phi^\infty_\diamond\|_{\sharp,\gamma}<\infty$ \textup{(Hypothesis~\ref{hyp:Ddiamond})};
\item\phantomsection\label{uv:G} \textup{(G)}: for every $a\le a_0'$, the block law at $\ell_\diamond$ of the Wilson measure, on every finite torus and with every boundary condition, is Gibbs for the interaction $\Phi^{(a)}_\diamond$ of \textup{(R3)};
\item \textup{\hlink{def:OL}{(OL)}} and the continuum input \textup{\hlink{cont:C1}{(C1)}--\hlink{cont:C5}{(C5)}}, as cited in Proposition~\ref{prop:contgap}.
\end{enumerate}
Let $a_0\le a_0'$, $\varepsilon_a$ and $A=\|\Phi^\infty_\diamond\|_{\sharp,\gamma}+\varepsilon_a$ be as in Theorem~\ref{thm:dobclosure}, and put
\[
  m_{\mathrm D}:=\min\Big\{\gamma,\ \frac{\gamma\delta}{4A}\Big\}.
\]
Then, uniformly in $a\le a_0$ and in the spatial volume:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\alpha^\sharp(\Phi^{(a)}_\diamond)\le1-\delta/2$ and $\alpha_{m_{\mathrm D}}(\Phi^{(a)}_\diamond)\le1-\delta/4$;
\item for bounded block observables $F,G$ with supports $S_F,S_G$,
  \[
    |\Cov(F,G)|\le\frac4\delta\,|S_F|\,\|F\|_\infty\|G\|_\infty\,e^{-m_{\mathrm D}\,d(S_F,S_G)};
  \]
\item $\Spec(H_a)\subset\{0\}\cup[m_{\mathrm D}/\ell_\diamond,\infty)$ on the closure of the centered block-observable vectors;
\item under \textup{\hlink{def:OL}{(OL)}}, $\Spec(H)\subset\{0\}\cup[m_{\mathrm D}/\ell_\diamond,\infty)$ for the reconstructed continuum Hamiltonian;
\item \emph{Full gap.} Conclusions \textup{(iii)--(iv)} control only the closure of the centered block-observable vectors. The full mass gap requires additionally ${\rhoT}>0$ and
  \begin{enumerate}[label=\textup{(N)},leftmargin=*]
  \item\phantomsection\label{uv:N} the neutral sector beyond the block observables is gapped on the lattice torus, via route~\textup{(P)} and \textup{(U$_*$)(ii)--(iii)}.
  \end{enumerate}
  Under \textup{\hlink{def:OL}{(OL)}}, ${\rhoT}>0$ and \textup{\hlink{uv:N}{(N)}}, the full gap satisfies
  \[
    m_{\mathrm{gap}}\ge\min\big\{m_{\mathrm D}/\ell_\diamond,\;{\rhoT} L_3\big\}.
  \]
  The flux term is ${\rhoT} L_3$, not ${\rhoT}$: since ${\rhoT}=\min_{e\ne0}(E_e-E_0)/L_3$ has dimensions $(\text{mass})^2$, the quantity ${\rhoT} L_3$ is a mass. Neither \textup{\hlink{def:OL}{(OL)}} nor ${\rhoT}>0$ controls the neutral sector; \textup{\hlink{uv:N}{(N)}} is a separate assumption.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) The first bound is the continuity step of Theorem~\ref{thm:dobclosure}, and $\alpha_\gamma(\Phi^{(a)}_\diamond)\le A$ is stated there. For $0<m\le\gamma$ and $d\ge0$, convexity of $x\mapsto e^{xd}$ gives $e^{md}-1\le\frac m\gamma(e^{\gamma d}-1)$, hence
\[
  \alpha_m\le\alpha^\sharp+\tfrac m\gamma\,\alpha_\gamma\le1-\tfrac\delta2+\tfrac{m}{\gamma}A\le1-\tfrac\delta4\qquad(m=m_{\mathrm D}).
\]
(ii) The proof of Lemma~\ref{w:lem:dobcov} uses only that the weighted row sums of $C=(C_{xy})$ are at most some $\alpha<1$: they are submultiplicative by the triangle inequality for $d$, so $\sum_{y}D_{xy}e^{md(x,y)}\le(1-\alpha)^{-1}$ for $D=\sum_nC^n$, and Dobrushin's comparison theorem applies. It therefore holds with the exact $\alpha_m(\Phi^{(a)}_\diamond)\le1-\delta/4$ in place of the majorant $\alpha_m(\Phi)$ of Lemma~\ref{w:lem:dobcov}, which dominates it. Hypothesis \textup{\hlink{uv:G}{(G)}} puts us in the setting of that lemma. (iii) By reflection positivity and Lemma~\ref{lem:slab}, (ii) is a bound $|\langle F,\widehat T_a^{\,n}F\rangle|\le C_Fe^{-m_{\mathrm D}na/\ell_\diamond}$ for every $n$, with $m_{\mathrm D}$ independent of $F$, up to the support constant. By the spectral theorem the spectral measure of each centered $F$ has no mass above $e^{-m_{\mathrm D}a/\ell_\diamond}$, and the closed subspace spanned by such vectors is contained in the corresponding spectral subspace. (iv) Proposition~\ref{prop:contgap}.
\end{proof}
\begin{remark}[From \textup{(D$_\diamond$)} to the weighted Dobrushin bound \textup{(X2)}]\label{rem:Ddiamond-to-X2}
At the exit scale $\ell_\diamond$, the unweighted bound \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} implies the weighted exit condition \textup{(X2)} of Theorem~\ref{w:thm:crossred}, with $\alpha_{m_{\mathrm D}}(\Phi^{(a)}_\diamond)\le1-\delta/4$ and $m_{\mathrm D}=\min\{\gamma,\gamma\delta/(4A)\}$ uniformly in $a\le a_0$, by Lemma~\ref{lem:dobstabm} and Corollary~\ref{cor:marginGap}(i). This uses convergence \textup{(R3)}, $\Phi^{(a)}_\diamond\to\Phi^\infty_\diamond$ in $\|\cdot\|_{\sharp,\gamma}$, and the Gibbs property \textup{\hyperref[uv:G]{(G)}} of the block law at $\ell_\diamond$ for every torus and boundary condition, which is the quasi-locality condition \textup{(G$_{K-1}$)} of Proposition~\ref{prop:WSk-three-part-decomposition} at the last window step.
\end{remark}
\begin{remark}[Reading Corollary~\ref{cor:marginGap}]\label{rem:marginGap}
\textup{(i)} \emph{Status.} The corollary is an implication. It does not assert that \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}, \textup{(R3)}, \textup{\hlink{uv:G}{(G)}}, \textup{\hlink{def:OL}{(OL)}}, ${\rhoT}>0$ or \textup{\hlink{uv:N}{(N)}} hold. None is proved. The symbol $\alpha_m$ denotes the exact weighted row sum of the Dobrushin matrix here and in Lemmas~\ref{lem:dobstab}, \ref{lem:dobstabm}, Theorem~\ref{w:thm:dobdecim}; in \S\ref{w:sec:dobrushin} the same symbol denotes the interaction-level majorant, which dominates it by Lemma~\ref{w:lem:dobcov}.

\textup{(ii)} \emph{Why \textup{\hlink{uv:G}{(G)}} is essential.} Without \textup{\hlink{uv:G}{(G)}} there is no interaction $\Phi^{(a)}_\diamond$, no Dobrushin coefficients $c_{ij}$, and no Dobrushin chain: the hypothesis \textup{\hlink{def:axiomC}{(I3)}} is not even well-defined. The van Enter--Fern\'andez--Sokal mechanism for non-Gibbsianness is an essential discontinuity of $\mu_{a,\diamond}(\cdot\mid V_{\ne b})$ as a function of $V_{\ne b}$, produced by competition between fibre components when the outside selects one discontinuously.

\textup{(iii)} \emph{The bad set.} The fibre decomposes as $\mathcal F=\mathcal G\cup\mathcal B$, with
\begin{align*}
\mathcal B_{\mathrm{sing}}&=\{V_b\text{ near the singular set of the polar projection}\},\\
\mathcal B_{\mathrm{large}}&=\{V_p:\|\log V_p\|>r_*\text{ for some plaquette}\},\\
\mathcal B_{\mathrm{deg}}&=\{DQ_bDQ_b^*\text{ has an eigenvalue $<19/2$}\}.
\end{align*}
On $\mathcal G=\mathcal F\setminus\mathcal B$: $DQ_b$ bounded below by Proposition~\ref{w:prop:gram}, $J_b$ bounded by Proposition~\ref{w:prop:coarea}, and $D^2Q_b$ bounded at fixed $a$ by compactness. On $\mathcal B$: $J_b$ can degenerate, $D^2Q_b$ is uncontrolled, and the implicit-function argument for fibre trivialisation fails. The bad set is not proved to be small ($\mu(\mathcal B)\le\delta_{\mathrm{LF}}$ is \textup{(UV-LF)}, part of \textup{\hlink{def:axiomC}{(I1)}}), and its boundary meets $\mathcal G$ at the flat twisted configurations of Proposition~\ref{prop:twistsaddle}, where $S_{\mathrm{YM}}=0$.

\textup{(iv)} \emph{Three approaches to \textup{\hlink{uv:G}{(G)}} and their obstructions.}
\emph{(a) Disagreement percolation on the fine lattice.} A Dobrushin coupling of two fine measures with different outside block data has disagreement branching factor $\alpha^\sharp_{\mathrm{fine}}$. The sharp bound (Remark~\ref{rem:sharpcoef}) gives $\alpha^\sharp_{\mathrm{fine}}\le D\beta\cdot(\text{coordination number})$; the threshold for subcriticality in $d=4$ is $\beta<D^{-1}/18\approx0.131$, while the crossover coupling $\beta_{k_c}$ is of order one. Hence $\alpha^\sharp_{\mathrm{fine}}(\beta_{k_c})\gg1$, disagreement percolates, and the coupling gives no quasilocality at the crossover scale.
\emph{(b) Implicit function theorem.} On $\mathcal G$, $D_\xi Q_b$ is surjective with bounded right inverse, so the fibre varies continuously with $V$ there. On $\mathcal B$, the right inverse blows up. The full conditional integrates over $\mathcal G\cup\mathcal B$, and without \textup{(UV-LF)} the $\mathcal B$-component weight is not proved small.
\emph{(c) Block-level coupling.} A Dobrushin coupling at block level needs the block specification, which is the object \textup{\hlink{uv:G}{(G)}} asserts exists. Moreover, $\alpha^\sharp_{\mathrm{block}}\le1-\delta$ is \textup{\hlink{def:axiomC}{(I3)}}, which is assumed, not proved. So the pair $\{$\textup{\hlink{uv:G}{(G)}}, \textup{\hlink{def:axiomC}{(I3)}}$\}$ cannot be established by block coupling alone.

\textup{(v)} \emph{Mutual facilitation of \textup{\hlink{uv:G}{(G)}} and \textup{\hlink{def:axiomC}{(I1)}}.} \textup{\hlink{uv:G}{(G)}} needs the bad-component weight $w_{\mathrm{bad}}$ uniformly small (part of \textup{\hlink{def:axiomC}{(I1)}}) and uniformly continuous in $V_{\ne b}$ (needs uniform $D^2Q_b$, also part of \textup{\hlink{def:axiomC}{(I1)}}). \textup{\hlink{def:axiomC}{(I1)}} can be \emph{stated} without \textup{\hlink{uv:G}{(G)}}: the fibre measure $\mu_{a,k,V}$ exists by disintegration for $\nu$-a.e.\ $V$, and $\sup_V\mu_{a,k,V}(\mathcal B)\le\delta_{\mathrm{LF}}$ is a pointwise supremum. But \emph{proving} it uniformly is harder without quasilocality: a direct Peierls estimate on the constrained fibre needs a uniform action gap at the bad-set boundary, $\inf_{\mathcal B}(S-S_{\mathrm{good}})\ge c>0$ uniformly in $a$, and no such gap exists (the flat twisted configuration has $S_{\mathrm{YM}}=0$ on $\partial\mathcal B$). The practical effect is that neither can be proved first.

\textup{(vi)} \emph{The independent candidate.} Of the three ingredients needed to break the circle---uniform $w_{\mathrm{bad}}$, uniform $D^2Q_b$, and a uniform action gap---only $D^2Q_b$ is a deterministic geometric property of $Q_b$ alone. It does not need \textup{\hlink{uv:G}{(G)}}, does not need the Gibbs measure, and can in principle be checked by direct computation on the explicit $19$-path set. If $\sup_{a,\kappa,V}\|D^2Q_b^{[\kappa]}\|<\infty$ were proved, the implicit-function argument would give uniform fibre trivialisation on $\mathcal G$, the Jacobian would be controlled, and $w_{\mathrm{bad}}$ could be attacked with a controlled fibre. The obstruction is that $D^2Q_b$ grows as $O((\ell/a)^2)$ naively: the double sum $\sum_{i<j}[D\mathfrak u_i,D\mathfrak u_j]$ has $O(L^2)$ terms, $L=\ell/a$, the $19$ paths share most links and their double sums are correlated, and averaging $19$ correlated $O(L^2)$ quantities gives $O(L^2)$, not $O(1)$. No cancellation identity for the $19$-path set is proved. The quantity whose decay \textup{\hlink{uv:G}{(G)}} with a Dobrushin margin requires is explicit. The conditional law of $V_b$ given $V_{\ne b}$ is proportional to $Z(v_b,V_{\ne b})$, the full fine integral with every block constraint imposed, $V_b=v_b$ included, and with the fibre density. For exteriors $V,V'$ that differ only at $b'$, Lemma~\ref{w:lem:tvtanh} gives
\[
c^{\mathrm{block}}_{bb'}\le\tanh\Big(\tfrac14\,\osc_{v_b}\big[\log Z(v_b,V_{\ne b})-\log Z(v_b,V'_{\ne b})\big]\Big).
\]
Terms independent of $v_b$ cancel. What must decay in $d(b,b')$ is therefore this $v_b$-oscillation, a fine-level cross-ratio of the type in Proposition~\ref{w:prop:covC1}. The decay must hold for every exterior, the bad set included, since \textup{\hlink{uv:G}{(G)}} is a statement about all conditionings.
\end{remark}

For a bounded self-adjoint operator $T$ on a Hilbert space $\mathcal H$ and a unit vector $\Omega\in\mathcal H$ with $T\Omega=\Omega$, put
\[
  \lambda_1(T;\Omega):=\sup\{\langle f,Tf\rangle:\ f\perp\Omega,\ \|f\|=1\}.
\]
\begin{lemma}[Compression monotonicity of the gap]\label{lem:compress}
Let $\Omega\in\mathcal H$ be a unit vector.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \emph{Convexity.} On the set of bounded self-adjoint $T$ with $T\Omega=\Omega$, the map $T\mapsto\lambda_1(T;\Omega)$ is convex. If $(T_\omega)$ is a weakly measurable family in this set with $\sup_\omega\|T_\omega\|<\infty$ and $\nu$ is a probability measure, then $\lambda_1\big(\int T_\omega\,d\nu;\Omega\big)\le\int\lambda_1(T_\omega;\Omega)\,d\nu$.
\item \emph{Compression and powers.} Let $0\le T\le1$ with $T\Omega=\Omega$, let $V:\mathcal K\to\mathcal H$ be an isometry with $V\Omega_{\mathcal K}=\Omega$ for a unit vector $\Omega_{\mathcal K}\in\mathcal K$, and let $L\in\mathbb N$. Then $V^*T^LV\,\Omega_{\mathcal K}=\Omega_{\mathcal K}$ and
\[
  \lambda_1(V^*T^LV;\Omega_{\mathcal K})\le\lambda_1(T;\Omega)^L .
\]
\item \emph{Absorption of errors.} In the setting of \textup{(b)}, let $T'=V^*T^LV+E$ with $E=E^*$, $E\Omega_{\mathcal K}=0$ and $\|E\|\le\varepsilon$. Then $\lambda_1(T';\Omega_{\mathcal K})\le\lambda_1(T;\Omega)^L+\varepsilon$. In particular, if $\lambda_1(T;\Omega)\le1-\delta$ with $\delta\in(0,1)$ and $\varepsilon\le(1-\delta)-(1-\delta)^L$, then $\lambda_1(T';\Omega_{\mathcal K})\le1-\delta$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For fixed $f$, $T\mapsto\langle f,Tf\rangle$ is linear, and $\lambda_1(\cdot;\Omega)$ is the supremum of these functionals over the unit sphere of $\Omega^\perp$. For the integral, $\langle f,(\int T_\omega d\nu)f\rangle=\int\langle f,T_\omega f\rangle d\nu\le\int\lambda_1(T_\omega;\Omega)\,d\nu$ for every unit $f\perp\Omega$.
(b) $V^*V=1$ gives $V^*\Omega=V^*V\Omega_{\mathcal K}=\Omega_{\mathcal K}$, hence $V^*T^LV\Omega_{\mathcal K}=V^*T^L\Omega=\Omega_{\mathcal K}$. If $g\perp\Omega_{\mathcal K}$ then $\langle Vg,\Omega\rangle=\langle Vg,V\Omega_{\mathcal K}\rangle=\langle g,\Omega_{\mathcal K}\rangle=0$. Since $T$ is self-adjoint and fixes $\Omega$, it leaves $\Omega^\perp$ invariant, and $T|_{\Omega^\perp}\ge0$ has spectral supremum $\lambda_1(T;\Omega)$; so $\langle h,T^Lh\rangle\le\lambda_1(T;\Omega)^L\|h\|^2$ for $h\perp\Omega$. With $h=Vg$, $\langle g,V^*T^LVg\rangle\le\lambda_1(T;\Omega)^L\|g\|^2$.
(c) For unit $g\perp\Omega_{\mathcal K}$, $\langle g,T'g\rangle\le\lambda_1(T;\Omega)^L+\langle g,Eg\rangle\le\lambda_1(T;\Omega)^L+\varepsilon$ by (b). If $\lambda_1(T;\Omega)\le1-\delta$, then $\lambda_1(T;\Omega)^L\le(1-\delta)^L$ and the bound is at most $1-\delta$.
\end{proof}

\begin{remark}[Spectral isolation across scales]\label{rem:compress}
\textup{(i)} \emph{Direction of the defect.} For a nonnegative functional $Y_k$ of the scale-$k$ object and a coarse $\sigma$-algebra $\mathcal G_{k+1}$, put $D_k=\E[Y_k\mid\mathcal G_{k+1}]-Y_{k+1}$. The inequality $D_k\ge0$ is $Y_{k+1}\le\E[Y_k\mid\mathcal G_{k+1}]$, an upper bound on $Y_{k+1}$; it places no barrier against $Y_{k+1}\to0$. A lower bound requires $D_k\le\varepsilon_k$, which gives $\E Y_K\ge\E Y_{k_0}-\sum_{k_0\le k<K}\E\varepsilon_k$. For $Y=1-\lambda_1(\,\cdot\,;\Omega)$ with $\Omega$ common to all scales, Lemma~\ref{lem:compress}(a) gives $1-\lambda_1(\E[T_k\mid\mathcal G_{k+1}];\Omega)\ge\E[1-\lambda_1(T_k;\Omega)\mid\mathcal G_{k+1}]$, which is the useful direction. A comparison $\underline c\,\Psi\le Y\le\overline c\,\Psi$ with a convex $\Psi$ does not supply the upper bound on $D_k$: the Jensen defect $\E[\Psi(X)\mid\mathcal G]-\Psi(\E[X\mid\mathcal G])\ge0$ enters that bound with a positive sign, and so does $(\overline c-\underline c)\Psi$; neither is small in the coupling.

\textup{(ii)} \emph{Exact coarse-graining does not close the gap.} Conclusion \textup{(iii)} of Corollary~\ref{cor:marginGap} concerns the compressions $V^*\widehat T_a^{\,n}V$, where $V$ is the inclusion of the closed span of $\Omega$ and the centered block-observable vectors. By Lemma~\ref{lem:compress}(b), passing to block observables cannot lower the isolation; it only restricts the sector, which is why \textup{(v)} and \textup{\hlink{uv:N}{(N)}} are needed for the full gap. By Lemma~\ref{lem:compress}(c), above the scale at which a gap $\delta$ of order one is established, a per-step error in operator norm up to $(1-\delta)-(1-\delta)^L$ is absorbed, and no summability across scales is required.

\textup{(iii)} \emph{Operator-norm perturbation fails below the mass scale.} The transfer operator over physical time $\tau$ has $1-\lambda_1=1-e^{-m\tau}\le m\tau$. By Weyl's inequality, which is sharp, a self-adjoint perturbation of norm $\varepsilon$ certifies no gap smaller than $\varepsilon$; a contour argument for the Riesz projector needs $\varepsilon<\tfrac12(1-\lambda_1)$. An error of order $g_k^2$ at a step with $\tau_k<g_k^2/m$ therefore certifies nothing. In Corollary~\ref{cor:marginGap} the ultraviolet window enters only through the measure, via \textup{(R3)} and \textup{\hlink{uv:G}{(G)}}, and isolation is certified once, at $\ell_\diamond$, by decay of block covariances. It is not propagated upward from the cutoff.

\textup{(iv)} \emph{Normalisation and passage to the limit.} The quadratic-form inequality $\langle f,(1-\mathsf P_{a,T})f\rangle\ge(1-q_T)\|f\|^2$ for $f\perp\Omega_a$ is equivalent to Lemma~\ref{lem:slab}\textup{(i)}, since $\mathsf P_{a,T}\ge0$ by reflection positivity. It must be stated at a fixed physical time $T$: for the one-step operator $\mathsf T_a$ the constant $1-\lambda_1=1-e^{-am}$ tends to $0$ with $a$. Proposition~\ref{prop:contgap} carries such a bound to the reconstructed $H$ through the Schwinger functions, without resolvent convergence of $H_{a_n}$, and its part \textup{(b)} excludes additional vacua. When the inequality is known only on a subspace, such as the block observables, the conclusion holds only on the closure of that subspace.

\textup{(v)} \emph{Notation.} A step bound of the form $\|\mathfrak X_{k+1}-\mathfrak R_k\mathfrak X_k\|\le C g_k^2$ is not the continuum input \textup{\hlink{cont:C1}{(C1)}} of \S\ref{sec:established}. In the present argument its role is played by \textup{(R3)} in $\|\cdot\|_{\sharp,\gamma}$.

\textup{(vi)} \emph{Normalisation of observables.} $\lambda_1(T;\Omega)$ is a supremum of Rayleigh quotients, which are homogeneous of degree zero in $f$. A multiplicative renormalisation $F\mapsto Z_kF$ of the observables therefore leaves it unchanged, exactly. Along $g_k^2\approx(2b_0\Delta(K-k))^{-1}$, $\Delta=\log L$, a per-step drift $1+\gamma_0g_k^2$ of an unnormalised response accumulates to $\prod_k(1+\gamma_0g_k^2)\asymp(\log\tfrac1{a\Lambda})^{\gamma_0/(2b_0)}$, since $\sum_kg_k^2\asymp(2b_0\Delta)^{-1}\log K$. This concerns the convergence of response functionals, which \textup{\hlink{cont:C1}{(C1)}} addresses through renormalised observables, not isolation. A self-normalised quantity also gives an equivalent certificate of the gap: by Lemma~\ref{lem:suscgap}, a uniform bound on integrated correlations is equivalent to isolation.
\end{remark}

\begin{lemma}[Isolation from a uniform susceptibility bound]\label{lem:suscgap}
Let $H\ge0$ be self-adjoint on $\mathcal H$ with $H\Omega=0$, $\|\Omega\|=1$, and for $f\perp\Omega$ put $q(f)=\int_{(0,\infty)}E^{-1}\,d\mu_f(E)+\infty\cdot\mu_f(\{0\})\in[0,\infty]$, where $\mu_f$ is the spectral measure of $f$. Let $\mathcal D$ be dense in $\Omega^\perp$ and $M>0$. Then $q(f)\le M\|f\|^2$ for all $f\in\mathcal D$ if and only if $\Spec(H|_{\Omega^\perp})\subset[M^{-1},\infty)$. Moreover, the integrated correlation $\int_0^\infty\langle f,e^{-tH}f\rangle\,dt$ equals $q(f)$.
\end{lemma}
\begin{proof}
If $\Spec(H|_{\Omega^\perp})\subset[M^{-1},\infty)$, then $\mu_f$ lives on $[M^{-1},\infty)$ for $f\perp\Omega$, and $q(f)\le M\|f\|^2$. Conversely, $q$ is the pointwise increasing limit of the bounded continuous quadratic forms $f\mapsto\int\min(E^{-1},n)\,d\mu_f(E)$, so it is lower semicontinuous on $\Omega^\perp$. Hence $q(f)\le M\|f\|^2$ extends from $\mathcal D$ to $\Omega^\perp$. If the spectral projection $P$ of $H|_{\Omega^\perp}$ for $[0,M^{-1}-\eta]$ were nonzero for some $\eta\in(0,M^{-1})$, a unit vector $f\in\operatorname{ran}P$ would have $q(f)\ge(M^{-1}-\eta)^{-1}>M$. So $P=0$ for every such $\eta$. The last statement is $\int_0^\infty e^{-tE}dt=E^{-1}$ for $E>0$, together with Fubini.
\end{proof}

\begin{lemma}[Running coupling below a fixed physical scale]\label{lem:runcoup}
Let $L\ge2$, $\Delta=\log L$, $\ell_k=L^ka$ for $0\le k\le K$ with $\ell_K=\ell$, and let $u_0,\dots,u_K>0$ satisfy
\[
u_{k+1}-u_k=2b_0\Delta\,u_k^2+r_k,\qquad|r_k|\le\theta\,2b_0\Delta\,u_k^2\qquad(0\le k<K)
\]
for some $\theta\in[0,1)$. Put $g_R^2:=u_K$. Then $u_0<u_1<\dots<u_K$, so $\sup_ku_k=g_R^2$, and for $0\le k\le K$
\[
\frac{(1-\theta)\,2b_0\log(\ell/\ell_k)}{1+(1+\theta)2b_0\Delta g_R^2}\ \le\ \frac1{u_k}-\frac1{g_R^2}\ \le\ (1+\theta)\,2b_0\log(\ell/\ell_k).
\]
The bounds depend on $k$ and $a$ only through the physical ratio $\ell/\ell_k$.
\end{lemma}
\begin{proof}
$u_{k+1}-u_k\in[(1-\theta),(1+\theta)]\cdot2b_0\Delta u_k^2$, which is positive. Hence $u_k<u_{k+1}$ and $u_{k+1}/u_k\le1+(1+\theta)2b_0\Delta u_k\le1+(1+\theta)2b_0\Delta g_R^2$. From $\frac1{u_k}-\frac1{u_{k+1}}=\frac{u_{k+1}-u_k}{u_ku_{k+1}}$,
\[
\frac{(1-\theta)2b_0\Delta}{1+(1+\theta)2b_0\Delta g_R^2}\le(1-\theta)2b_0\Delta\frac{u_k}{u_{k+1}}\le\frac1{u_k}-\frac1{u_{k+1}}\le(1+\theta)2b_0\Delta\frac{u_k}{u_{k+1}}\le(1+\theta)2b_0\Delta.
\]
Sum over $k,\dots,K-1$ and use $\Delta(K-k)=\log(\ell/\ell_k)$.
\end{proof}

\begin{remark}[Reading Lemma~\ref{lem:runcoup}]\label{rem:runcoup}
\textup{(i)} \emph{The hypothesis is the content.} The lemma is elementary once the recursion holds for the marginal coupling of the complete effective action, large fields and irrelevant terms included, with $\theta<1$ uniformly in $a$. That statement is part of \textup{\hlink{def:axiomC}{(I3)}} and is not proved here. It is a statement of the type of \textup{\hlink{cont:C2}{(C2)}}. In the perturbative form $|r_k|\le C_\beta\Delta u_k^3+C_{\mathrm{lat}}(a/\ell_k)^p\Delta u_k^2$, the hypothesis holds with $\theta=(C_\beta\sup_ku_k+C_{\mathrm{lat}})/(2b_0)$ whenever this is $<1$, and the lemma then gives $\sup_ku_k=g_R^2$. At $k=0$ one has $a/\ell_0=1$, so the lattice correction must be small relative to the one-loop term at the cutoff.

\textup{(ii)} \emph{The remainder must be multiplicative.} An additive lattice error $|r_k|\le C(a/\ell_k)^p\Delta$ has $\sum_{k<K}(a/\ell_k)^p\Delta=\Delta\sum_{k<K}L^{-kp}\to\Delta/(1-L^{-p})$, independent of $a$. It does not vanish as $a\to0$. It dominates $u_0\asymp(2b_0\log(\ell/a))^{-1}$ near the cutoff.

\textup{(iii)} \emph{Direction of the flow.} With $k$ increasing toward the infrared, the one-loop term is $+2b_0\Delta u_k^2$ and the bound is fixed by the renormalisation condition $u_K=g_R^2$ at $\ell$. The opposite sign with asymptotically free bare data $u_0(a)\to0$ forces $u_K\le u_0(a)+\sum_k|r_k|$. For a remainder vanishing with $a$ this sends the coupling at the fixed scale $\ell$ to zero.

\textup{(iv)} \emph{Order of limits.} The lemma requires $2b_0\Delta g_R^2$ small, that is $\ell\lesssim\Lambda^{-1}$. In the order $|\Lambda|\to\infty$, then $a\to0$, then $\ell\to\infty$, the last limit leaves the small-coupling regime at the crossover scale. There every small-coupling bound ceases to apply, including bad-set suppression of order $e^{-c/g^2}$, an $O(g^2)$ step remainder and summability. This is the window of \S\ref{sec:windowstep} and Corollary~\ref{cor:dobtension}.

\textup{(v)} \emph{The marginal direction is not damped.} In a Duhamel representation of the scale evolution, a factor $e^{-\gamma(t-s)}$ with $\gamma>0$ contracts only irrelevant directions; along the marginal coupling $\gamma=0$. For Riesz projectors $P,\widetilde P$ of two operators with a common enclosing contour, $\|P-\widetilde P\|<1$ implies $\operatorname{rank}P=\operatorname{rank}\widetilde P$. This is the precise form of isolation that a contour bound certifies. By Remark~\ref{rem:compress}\textup{(iii)}, it cannot be propagated from the cutoff.
\end{remark}

\begin{remark}[Separating \textup{(R3)} from \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}]\label{rem:R3finite}
The window $a_*\to\ell_\diamond$ has a fixed number $K=\log_L(\ell_\diamond/a_*)$ of blocking steps, independent of $a$. Write $\Phi^{(a)}_\diamond=R^{(K)}(\Phi^{(a)}_*)$ for the $K$-step map acting on block interactions. Suppose $\Phi^{(a)}_*\to\Phi^\infty_*$ in a norm in which $R^{(K)}$ is defined and continuous at $\Phi^\infty_*$, with values in $\|\cdot\|_{\sharp,\gamma}$. Then \textup{(R3)} holds with $\Phi^\infty_\diamond=R^{(K)}(\Phi^\infty_*)$. This separates convergence from the Dobrushin margin, so that \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} becomes a property of the single interaction $R^{(K)}(\Phi^\infty_*)$. At the level of measures the corresponding statement is automatic: local marginals of the block law at $\ell_\diamond$ are images of those at $a_*$ under a fixed continuous map. At the level of interactions it is not. A blocking map can send Gibbs measures to non-Gibbsian ones, and need not be continuous on interaction spaces \cite{vEFS93}. So both the existence of $R^{(K)}$ on the relevant set and its continuity in $\|\cdot\|_{\sharp,\gamma}$ are open inputs, not consequences of the abstract composition bound $\mathrm{Lip}(R^{(K)})\le\prod_k\mathrm{Lip}(R_k)$.
\end{remark}
\begin{corollary}[A derived crossover scale]\label{cor:derivedscale}
Assume \textup{\hlink{led:UV}{(UV)}}. Assume also that $\Phi^{(a)}_*\to\Phi^\infty_*$ in a norm in which each finite composition $R^{(k)}$ is defined and continuous at $\Phi^\infty_*$, with values in $\|\cdot\|_{\sharp,\gamma}$. Put $\Phi^\infty_k=R^{(k)}(\Phi^\infty_*)$, and suppose the limiting flow enters the Dobrushin region:
\[
K_\diamond:=\min\{k\ge0:\ \alpha^\sharp(\Phi^\infty_k)<1,\ \|\Phi^\infty_k\|_{\sharp,\gamma}<\infty\}<\infty .
\]
Set $\ell_\diamond=L^{K_\diamond}a_*$ and $\delta=1-\alpha^\sharp(\Phi^\infty_{K_\diamond})>0$. Then \textup{(R3)} and \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} hold at $\ell_\diamond$ with these constants, and the conclusions of Theorem~\ref{thm:dobclosure} follow.
\end{corollary}
\begin{proof}
Continuity of $R^{(K_\diamond)}$ gives \textup{(R3)} at $\ell_\diamond$, as in Remark~\ref{rem:R3finite}. \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} holds by the choice of $K_\diamond$ and $\delta$. Apply Theorem~\ref{thm:dobclosure}. Its continuity step is Lemma~\ref{lem:dobstab}, which gives $\alpha^\sharp(\Phi^{(a)}_\diamond)\le1-\delta/2$ for small $a$.
\end{proof}
\noindent The corollary removes the choice of $\ell_\diamond$ in advance. The scale is the first entry of the limiting flow into the Dobrushin region. It does not remove any content. The three remaining statements are the convergence at $a_*$, the existence and continuity of $R^{(k)}$ on interactions (Remark~\ref{rem:R3finite}, \cite{vEFS93}), and the finiteness of $K_\diamond$. The last of these is the crossover problem itself.

\begin{lemma}[Strong-norm bounds and coefficient convergence give weak-norm convergence]\label{lem:coefconv}
Let $\Phi^{(n)}$ be interactions on the block lattice in a fixed normalized potential representation, with $\sup_n\|\Phi^{(n)}\|_{m'}\le M$ for some $m'>m$. Suppose that for every $R$
\[
\sup_{\operatorname{diam}X\le R}\|\Phi^{(n)}_X-\Phi^\infty_X\|_\infty\longrightarrow0\qquad(n\to\infty).
\]
This is automatic from convergence for each $X$ when the interactions are translation invariant. Then $\|\Phi^\infty\|_{m'}\le M$ and $\|\Phi^{(n)}-\Phi^\infty\|_m\to0$.
\end{lemma}
\begin{proof}
The bound on $\Phi^\infty$ follows by applying Fatou's lemma to each finite partial sum. For a bond $b$, split $\sum_{X\ni b}|X|e^{m\operatorname{diam}X}\|\Phi^{(n)}_X-\Phi^\infty_X\|_\infty$ at $\operatorname{diam}X=R$. The part with $\operatorname{diam}X\le R$ has at most $N_R$ terms, with $N_R$ independent of $b$ by bounded degree. It is at most $N_RR^{d}e^{mR}\sup_{\operatorname{diam}X\le R}\|\Phi^{(n)}_X-\Phi^\infty_X\|_\infty$. Since $e^{m\operatorname{diam}X}\le e^{-(m'-m)R}e^{m'\operatorname{diam}X}$, the rest is at most $2Me^{-(m'-m)R}$. Choose $R$, then $n$.
\end{proof}
Uniformity of coefficient convergence in the position of $X$ is needed, since the supremum over $b$ ranges over infinitely many bonds. Coefficient convergence for each fixed $X$ does not suffice without translation invariance.

\begin{corollary}[Convergence at $a_*$]\label{cor:uvconv}
Suppose \textup{(U1)} $\sup_{a\le a_*}\|\Phi^{(a)}_*\|_{m'}\le M$, and \textup{(U2)} for every $R$, $\sup_{\operatorname{diam}X\le R}\|\Phi^{(a)}_{*,X}-\Phi^\infty_{*,X}\|_\infty\to0$ as $a\to0$, both uniformly in the volume and the admissible boundary conditions. Then $\|\Phi^{(a)}_*-\Phi^\infty_*\|_m\to0$ for every $m<m'$, with the same uniformity.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:coefconv} along any sequence $a_n\to0$. The limit is fixed by \textup{(U2)}.
\end{proof}
\noindent \textup{(U1)} alone gives precompactness in $\|\cdot\|_m$ along subsequences, not a unique limit. \textup{(U2)} is the content. It is convergence of the finitely many coefficients of each bounded support, which is the form in which a fixed-reference-scale renormalization map would supply it (Remark~\ref{rem:citedCI}). Proposition~\ref{prop:Rmatch} gives \textup{(U1)} from an all-field polymer representation.

\begin{proposition}[Subsequential limits of the interaction, and what makes them unique]\label{prop:subseqint}
Let $\Phi^{(a)}_*$ be translation covariant and gauge invariant, in the potential convention normalized against Haar measure ($\int\Phi_X\,d\Haar(V_i)=0$ for every $i\in X$). Assume \textup{(U1)} and
\[
\textup{(N1)}\qquad\sup_{a\le a_*}\sup_b\sum_{X\ni b}|X|\,e^{m'\operatorname{diam}X}\,\|\nabla\Phi^{(a)}_{*,X}\|_\infty<\infty .
\]
Then every sequence $a_n\to0$ has a subsequence along which $\Phi^{(a_n)}_*\to\Phi^\infty$ in $\|\cdot\|_m$ for every $m<m'$, with $\|\Phi^\infty\|_{m'}\le M$, and $\Phi^\infty$ normalized, gauge invariant and translation covariant. If moreover the conditional energy differences $H^{(a)}_\Lambda(V)-H^{(a)}_\Lambda(V')$, for $V=V'$ off $\Lambda$, converge uniformly for every finite $\Lambda$, then the limit is unique and \textup{(U2)}, hence Corollary~\ref{cor:uvconv}, holds for the whole family.
\end{proposition}
\begin{proof}
By (N1) and translation covariance, each coefficient family $\{\Phi^{(a)}_{*,X}\}_a$ is uniformly bounded and equi-Lipschitz on the compact $SU(N)^X$. By Arzel\`a--Ascoli and a diagonal extraction over the countably many support representatives, it converges uniformly along a subsequence, simultaneously for all $X$. The normalization, gauge invariance and translation covariance are closed under uniform limits. Lemma~\ref{lem:coefconv} then gives convergence in $\|\cdot\|_m$ and the bound on the limit. Uniqueness: a Haar-normalized potential is determined by its conditional energy differences, by Möbius inversion over subsets of $X$ with the Haar averages \cite[Ch.~2]{Geo11}. So two subsequential limits with the same differences coincide, and every subsequence has the same limit.
\end{proof}
\noindent \textup{(U1)} controls amplitudes and tails but not regularity. A uniformly bounded family on a compact group need not have a uniformly convergent subsequence ($\sin n\theta$ on the circle), so \textup{(N1)} or some other equicontinuity is needed. Neither \textup{(N1)} nor the convergence of conditional energy differences is proved here for the Wilson trajectory. Small-field control does not give them for the full normalized interaction, including large-field and multi-block terms (Remark~\ref{rem:Rmatch}).

\begin{proposition}[Interaction-level maps on their domain]\label{prop:rgdomain}
For a local blocking kernel $T$, let $\mathfrak D(T)$ be the set of interactions $\Phi$ in a fixed interaction space $\mathfrak I$ such that $T$ maps the Gibbs measures of $\Phi$ to Gibbs measures of some $\Phi'\in\mathfrak I$. Put $\mathcal R_T(\Phi)=\Phi'$, and let $\mathfrak D^{(k)}$ be the set on which the $k$-fold composition is defined, every intermediate image lying in the next domain.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item In the interaction space of \cite{vEFS93}, $\mathcal R_T$ is single-valued and Lipschitz on $\mathfrak D(T)$. Hence $R^{(k)}$ is single-valued on $\mathfrak D^{(k)}$, with Lipschitz constant at most the product of the one-step constants.
\item If $\Phi^{(a)}_*\to\Phi^\infty_*$ and $\Phi^\infty_*$ has a neighbourhood $\mathcal U\subseteq\mathfrak D^{(k)}$, then $\Phi^{(a)}_*\in\mathfrak D^{(k)}$ for small $a$, and $R^{(k)}(\Phi^{(a)}_*)\to R^{(k)}(\Phi^\infty_*)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) is the regularity theorem of \cite{vEFS93}, followed by composition. (b): the $\Phi^{(a)}_*$ eventually lie in $\mathcal U$. Apply (a).
\end{proof}
\begin{remark}[What the proposition leaves open]\label{rem:rgdomain}
\textup{(i)} The Lipschitz statement of \cite{vEFS93} is in their interaction space, a norm without exponential weights. Continuity in $\|\cdot\|_{\sharp,\gamma}$, as Corollary~\ref{cor:derivedscale} needs, is a separate estimate.
\textup{(ii)} Single-valuedness and continuity hold only on the domain. The domain need not be open, so membership of the limit $\Phi^\infty_*$ in $\mathfrak D^{(k)}$ does not give a neighbourhood. A finite-spacing family can be Gibbsian while its limit is not. Hypothesis (b) is therefore an input.
\textup{(iii)} A standard sufficient condition for $\Phi\in\mathfrak D(T)$ is uniqueness, uniformly in the coarse configuration, of the fine system constrained by the coarse field \cite{vEFS93,OP90}. A Dobrushin form of that condition is stable under small perturbations of the interaction, which gives the neighbourhood of (b). For the $19$-path map, the gauge-reduced form of this condition is \textup{(BFS$_m$)}. Proposition~\ref{prop:quasiloc} below derives from it the exponential quasilocality of the block specification.
\textup{(iv)} Passing from a quasilocal, non-null specification to an interaction with finite $\|\cdot\|_m$-norm is a further step. Known representation theorems give uniformly convergent interactions, not exponentially weighted summability in general.
\end{remark}

\begin{corollary}[Quantitative separation of \textup{(R3)} from the margin]\label{cor:quantsep}
Let $X_0$ be a normed space of interactions at $a_*$. Suppose there are $r>0$ and constants $L_0,\dots,L_{K-1}$ such that the closed ball $\bar B_{X_0}(\Phi^\infty_*,r)$ lies in $\mathfrak D^{(K)}$, and that for $x,y$ in this ball the $k$-step images satisfy $\|R^{(k+1)}(x)-R^{(k+1)}(y)\|_{X_{k+1}}\le L_k\|R^{(k)}(x)-R^{(k)}(y)\|_{X_k}$, with $X_K$ normed by $\|\cdot\|_{\sharp,\gamma}$. Put $\Lambda=\prod_kL_k$ and $\varepsilon_a=\|\Phi^{(a)}_*-\Phi^\infty_*\|_{X_0}$. Suppose $\Phi^\infty_\diamond=R^{(K)}(\Phi^\infty_*)$ satisfies \textup{(W1)} $\alpha^\sharp\le1-\delta$ and \textup{(W2)} $\|\Phi^\infty_\diamond\|_{\sharp,\gamma}<\infty$. Let $\eta(\delta)>0$ be the root of $\frac12(3e^{2\eta}-1)(1-\delta)+2\eta e^{4\eta}=1-\frac\delta2$. Then for every $a$ with $\varepsilon_a\le\min\big(r,\eta(\delta)/\Lambda\big)$,
\[
\|\Phi^{(a)}_\diamond-\Phi^\infty_\diamond\|_{\sharp,\gamma}\le\Lambda\varepsilon_a,\qquad\alpha^\sharp(\Phi^{(a)}_\diamond)\le1-\tfrac\delta2,\qquad\|\Phi^{(a)}_\diamond\|_{\sharp,\gamma}\le\|\Phi^\infty_\diamond\|_{\sharp,\gamma}+\eta(\delta).
\]
Linearizing, $\eta(\delta)=\frac{\delta}{2(5-3\delta)}(1+O(\delta))$; numerically $\eta(0.1)=0.0104$ and $\eta(0.2)=0.0216$. In particular a rate $\varepsilon_a\le Cg(a)^p$ for the ultraviolet convergence gives an explicit $a_0$ in Theorem~\ref{thm:dobclosure}.
\end{corollary}
\begin{proof}
Iterate the one-step inequalities from $k=0$ to $K-1$; this is the composition bound, applied along the two trajectories, which stay in $\mathfrak D^{(K)}$ by hypothesis. With $\varepsilon=\Lambda\varepsilon_a\le\eta(\delta)$ and $\|\cdot\|_{\sharp,0}\le\|\cdot\|_{\sharp,\gamma}$, Lemma~\ref{lem:dobstab} applied to $A=\Phi^\infty_\diamond$, $R=\Phi^{(a)}_\diamond-\Phi^\infty_\diamond$ gives $\alpha^\sharp\le\frac12(3e^{2\varepsilon}-1)(1-\delta)+2\varepsilon e^{4\varepsilon}\le1-\delta/2$, since the left side increases in $\varepsilon$. The norm bound is the triangle inequality.
\end{proof}
\begin{remark}[Two ways to remove the convergence burden]\label{rem:quantsep}
\textup{(i)} Corollary~\ref{cor:quantsep} is the quantitative form of Remark~\ref{rem:R3finite}: \textup{(W3)} follows from ultraviolet convergence and Lipschitz continuity of the $K$-step map, and \textup{(W1)}, \textup{(W2)} become properties of the single interaction $R^{(K)}(\Phi^\infty_*)$. Its inputs are the ones Remark~\ref{rem:rgdomain} leaves open. These are Lipschitz bounds in the exponentially weighted norm rather than the norm of \cite{vEFS93}; a ball around the limit inside the domain of the composition; and the composition hypothesis that both trajectories stay where the one-step bounds hold. For the $19$-path construction this includes the determinant-normalized polar map, the large-field branch and Gibbsianness of each image.

\textup{(ii)} Corollary~\ref{cor:finitewindow} removes \textup{(W3)} from the gap altogether. It asks the window steps to map explicit sets into explicit sets at every spacing, and asks for no limit, no Lipschitz bound and no ball around $\Phi^\infty_*$. The two routes are not ordered: the Lipschitz route needs regularity of the maps near one trajectory, and the window route needs set-valued enclosures along all trajectories in the sets. The second is the form a computer-assisted proof would verify. Neither proves \textup{(W1)}, which remains the nonperturbative content of the crossover.
\end{remark}

\begin{proposition}[\textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} supplies the mixing input of \textup{(L-exp)}]\label{prop:Hgamma}
Assume the hypotheses of Theorem~\ref{thm:dobclosure}, and let $a\le a_0$, $\lambda$, $A$ be as there.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $\Phi^{(a)}_\diamond$ satisfies \textup{(H$_\gamma$)} of \S\ref{sec:slabunique} with constants $(A,A,m')$, $m'=\min(\lambda\gamma/(2A),\gamma/4)$, uniformly in $a\le a_0$.
\item Suppose in addition that $\Psi=\Phi^{(a)}_\diamond+\Xi$ with $\|\Xi\|_{\sharp,\gamma}\le\varepsilon'$, where $\varepsilon'$ is so small that $\frac12(3e^{2\varepsilon'}-1)(1-\frac\delta2)+2\varepsilon'e^{4\varepsilon'}\le1-\frac\delta4$. Then $\Psi$ satisfies \textup{(H$_\gamma$)} with constants $(A+\varepsilon',A+\varepsilon',m'')$, $m''=\min(\delta\gamma/(8(A+\varepsilon')),\gamma/4)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) The tail norm is at most $\|\Phi^{(a)}_\diamond\|_{\sharp,\gamma}\le A$, and $\alpha_\gamma(\Phi^{(a)}_\diamond)\le A$. By Theorem~\ref{thm:dobclosure}, every cube with every boundary condition satisfies the Poincar\'e inequality with constant $\lambda$. The proof of Proposition~\ref{w:prop:PIcov} uses $\alpha_m(\Phi)$ only as an upper bound for the weighted column sums $\sum_xC_{xy}e^{md(x,y)}$, so it holds with any $A\ge\alpha_m(\Phi)$ in place of $A_m$. With $m=\gamma$ it gives the bound of Lemma~\ref{lem:SMK} with constants $A$ and $m'$. (b) Lemma~\ref{lem:dobstab} gives $\alpha^\sharp(\Psi)\le1-\delta/4$, and the inequality step of Theorem~\ref{thm:dobclosure} gives the Poincar\'e inequality with constant $\delta/4$ for every cube and boundary condition. The tail norm and $\alpha_\gamma(\Psi)$ are at most $A+\varepsilon'$. Apply Proposition~\ref{w:prop:PIcov} as in (a).
\end{proof}
\noindent Part (b) covers the interaction $\Phi_{\mathrm{eff}}$ of Theorem~\ref{thm:BR} when the representation \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} is available at $\ell_\diamond$ with $\Phi=\Phi^{(a)}_\diamond$: the non-full cluster terms $\Xi$ have $\|\Xi\|_{\sharp,\gamma}\le C\epsilon$ once $\kappa-\kappa_0-1>\gamma+1$, by the computation in the proof of Proposition~\ref{prop:Rmatch}.
\begin{remark}[What the numerics bear on]\label{rem:dobclosure}
In a Monte Carlo study of $SU(2)$ at bare $\beta=2.3$, the plaquette coefficient of a two-term effective action was fitted by maximum pseudolikelihood after factor-$2$ blockings, using Swendsen-type blocking with staple weight $c=0.1$ on a $16^4$ lattice. On a $32^4$ lattice (30 configurations, jackknife errors) it was $1.216\pm0.001$, $0.251\pm0.002$ and $0.040\pm0.007$ at $2a$, $4a$ and $8a$, the last on a $4^4$ lattice; the rectangle coefficient was $-0.006\pm0.009$ at $8a$. A $16^4$ run gave $1.221$, $0.268$ and $0.075\pm0.028$, the last on a $2^4$ lattice. With Remark~\ref{rem:sharpcoef}, the plaquette part of $\alpha^\sharp$ at $8a$, about $3/\sqrt\sigma$, is then about $0.30$, and about $1.9$ at $4a$. At bare $\beta=2.5$ on $32^4$ the plaquette coefficients were $1.505\pm0.001$, $0.635\pm0.003$ and $0.120\pm0.009$, so the plaquette part of $\alpha^\sharp$ is about $0.92$ at $8a$, about $1.4/\sqrt\sigma$. The two bare couplings do not agree on the physical scale at which $\alpha^\sharp$ crosses $1$: at $\beta=2.3$ it is still about $1.9$ at $4a\approx1.5/\sqrt\sigma$. Blocking with a fixed staple weight is not a renormalization-group trajectory, and the crossing scale depends on the scheme.

This bears on whether \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} can hold; it is not evidence for it in a probative sense. The run is at one bare coupling, not on the trajectory. The fit truncates the interaction. And Monte Carlo estimates are not deterministic bounds. A computer-assisted proof of \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} would need deterministic control of the $K$-step map across the window at coupling of order one. This is the open part of \textup{(IR)}.
\end{remark}

\subsubsection{The window step}\label{sec:windowstep}
This subsection states the open part of \textup{(IR)} as a finite list of one-step statements, in the form a computer-assisted proof would verify.

\emph{Data.} $\mathrm{RG}$ is one step of the blocking of \S\ref{w:sec:stencil} with scale factor $L$, acting on gauge-invariant interactions of the block lattice; the window has $K$ steps, from $\ell_0=a_*$ to $\ell_K=\ell_\diamond$ (Remark~\ref{rem:mult}). $\mathcal S$ is a finite set of loop shapes, and for $c\in\R^{\mathcal S}$, $A_c=\sum_{s\in\mathcal S}c_s\sum_{\ell\sim s}\big(1-\tfrac1N\Re\Tr U_\ell\big)$ sums over all translates and rotations $\ell$ of $s$. For $SU(2)$ and shapes passing through each bond at most once, the single-bond conditional laws of $A_c$ are of the form $\nu_M$ of Lemma~\ref{lem:sharpcoef}, so Lemma~\ref{lem:sharpcoef}(a) bounds $\alpha^\sharp(A_c)$ by an explicit function $\bar\alpha(c)$ that is linear in $|c_s|$ with coefficient $D$. The data of the window are boxes $B_0,\dots,B_K\subset\R^{\mathcal S}$, numbers $\varepsilon_0,\dots,\varepsilon_K\ge0$, and a rate $\gamma>0$.

\begin{hypothesis}[Window step \textup{(WS$_k$)}]\label{hyp:WS}
For every gauge-invariant interaction $\Phi=A_c+R$ with $c\in B_k$ and $\|R\|_{\sharp,\gamma}\le\varepsilon_k$, uniformly in the block torus, the image $\mathrm{RG}(\Phi)$ is the Gibbs measure of an interaction of the form $A_{c'}+R'$ with $c'\in B_{k+1}$ and $\|R'\|_{\sharp,\gamma}\le\varepsilon_{k+1}$.
\end{hypothesis}

\noindent The initial condition is
\begin{quote}
\phantomsection\label{uv:P0}\textup{(P$_0$)} $\Phi^\infty_*=A_{c_0}+R_0$ with $c_0\in B_0$ and $\|R_0\|_{\sharp,\gamma}\le\varepsilon_0$,
\end{quote}
with explicit $B_0$, $\varepsilon_0$; and the final check is
\begin{quote}
\textup{(F)} $\frac12\big(3e^{2\varepsilon_K}-1\big)\sup_{c\in B_K}\bar\alpha(c)+2\varepsilon_Ke^{4\varepsilon_K}\le1-\delta$ for some $\delta>0$.
\end{quote}

\begin{proposition}[The window steps give \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}]\label{prop:WS}
\textup{\hlink{uv:P0}{(P$_0$)}}, \textup{\hlink{hyp:WS}{(WS$_0$)}}--\textup{\hlink{hyp:WS}{(WS$_{K-1}$)}} and \textup{(F)} imply \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} with constants $\delta$ and $\gamma$.
\end{proposition}
\begin{proof}
By induction on $k$, $\mathrm{RG}^k(\Phi^\infty_*)=A_{c_k}+R_k$ with $c_k\in B_k$ and $\|R_k\|_{\sharp,\gamma}\le\varepsilon_k$. At $k=K$, $\|\Phi^\infty_\diamond\|_{\sharp,\gamma}\le\|A_{c_K}\|_{\sharp,\gamma}+\varepsilon_K<\infty$ because $\mathcal S$ is finite, and Lemma~\ref{lem:dobstab} with $\|R_K\|_{\sharp,0}\le\varepsilon_K$ and \textup{(F)} give $\alpha^\sharp(\Phi^\infty_\diamond)\le1-\delta$.
\end{proof}

\begin{proposition}[Decomposition of \textup{(WS$_k$)} into quasi-locality, box invariance and remainder control]\label{prop:WSk-three-part-decomposition}
Fix a window step $k\in\{0,\dots,K-1\}$ of \S\ref{sec:windowstep} and a fixed projection $\Pi_{\mathcal S}$ onto the loop-shape couplings $\R^{\mathcal S}$, and define
\[
T_k(c):=\Pi_{\mathcal S}\,\mathrm{RG}(A_c),\qquad c\in\R^{\mathcal S}.
\]
Suppose the following three conditions hold uniformly in the block torus and volume:
\begin{enumerate}
\item[\textbf{(G$_k$)}] \emph{Quasi-locality.} For every gauge-invariant interaction $\Phi=A_c+R$ with $c\in B_k$ and $\|R\|_{\sharp,\gamma}\le\varepsilon_k$, the blocked measure $\mathrm{RG}(\Phi)$ is the Gibbs measure of a quasi-local interaction $A_{T_k(c)}+\mathcal R_k(c,R)$ with $\|\mathcal R_k(c,R)\|_{\sharp,\gamma}<\infty$ uniformly in the volume. (On any finite torus the blocked density $e^{-S_{k+1}}$ always exists; the content is uniform quasi-locality.)
\item[\textbf{(B$_k$)}] \emph{Box invariance.} $T_k(B_k)\subseteq B_{k+1}$.
\item[\textbf{(R$_k$)}] \emph{Remainder bound.}
\[
\sup_{c\in B_k,\ \|R\|_{\sharp,\gamma}\le\varepsilon_k}\|\mathcal R_k(c,R)\|_{\sharp,\gamma}\le\varepsilon_{k+1}.
\]
\end{enumerate}
Then \textup{\hlink{hyp:WS}{(WS$_k$)}} holds at step $k$. Conversely, if \textup{\hlink{hyp:WS}{(WS$_k$)}} holds via the representation $\mathrm{RG}(A_c+R)\sim A_{T_k(c)}+\mathcal R_k(c,R)$ with $T_k(c)=\Pi_{\mathcal S}\mathrm{RG}(A_c)$, then \textbf{(G$_k$)}, \textbf{(B$_k$)} and \textbf{(R$_k$)} follow.

\smallskip
\noindent\emph{Status.} \textbf{(B$_k$)} is finite-dimensional and amenable to computer-assisted verification. \textbf{(G$_k$)}, volume-uniform quasi-locality, and \textbf{(R$_k$)}, the uniform remainder bound, where non-abelian structure must enter, are \textbf{open}.
\end{proposition}
\begin{proof}
Suppose \textbf{(G$_k$)}, \textbf{(B$_k$)} and \textbf{(R$_k$)} hold, and let $\Phi=A_c+R$ be gauge invariant with $c\in B_k$ and $\|R\|_{\sharp,\gamma}\le\varepsilon_k$. By \textbf{(G$_k$)}, $\mathrm{RG}(\Phi)$ is the Gibbs measure of $A_{c'}+R'$ with $c':=T_k(c)$ and $R':=\mathcal R_k(c,R)$. By \textbf{(B$_k$)}, $c'\in B_{k+1}$. By \textbf{(R$_k$)}, $\|R'\|_{\sharp,\gamma}\le\varepsilon_{k+1}$ uniformly in the block torus. Thus \textup{(WS$_k$)} holds. Conversely, under \textup{(WS$_k$)} with the given split, every such $\Phi$ maps to the Gibbs measure of $A_{T_k(c)}+\mathcal R_k(c,R)$ with $T_k(c)\in B_{k+1}$ and $\|\mathcal R_k(c,R)\|_{\sharp,\gamma}\le\varepsilon_{k+1}<\infty$ uniformly in the volume, which gives the three conditions.
\end{proof}
\begin{corollary}[Finite-window theorem: Dobrushin entry without convergence]\label{cor:finitewindow}
Suppose that, uniformly in $a\le a_0$, the effective interaction at $a_*$ satisfies \textup{\hlink{uv:P0}{(P$_0$)}}: $\Phi^{(a)}_*=A_{c_0(a)}+R_0(a)$ with $c_0(a)\in B_0$ and $\|R_0(a)\|_{\sharp,\gamma}\le\varepsilon_0$. Assume also \textup{\hlink{hyp:WS}{(WS$_0$)}}--\textup{\hlink{hyp:WS}{(WS$_{K-1}$)}} and \textup{(F)}. Then for every $a\le a_0$, with $\ell_\diamond=L^Ka_*$,
\[
\alpha^\sharp(\Phi^{(a)}_\diamond)\le1-\delta,\qquad\|\Phi^{(a)}_\diamond\|_{\sharp,\gamma}\le\sup_{c\in B_K}\|A_c\|_{\sharp,\gamma}+\varepsilon_K .
\]
Consequently the block specifications at $\ell_\diamond$ satisfy \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} with constant $\lambda\ge\delta$ for every cube, every boundary condition and every block torus. Given \textup{\hlink{led:UV}{(UV)}} and \textup{\hlink{led:CI}{(CI)}}, conclusions (i) and (iii) of Theorem~\ref{thm:umbrella} hold at block scale $\ell_\diamond$. No convergence \textup{(R3)} is used.
\end{corollary}
\begin{proof}
\textup{\hlink{hyp:WS}{(WS$_k$)}} is stated for every interaction in its set, not only for the limit. So the induction in the proof of Proposition~\ref{prop:WS} applies to $\Phi^{(a)}_*$ for each $a$ and gives $RG^K(\Phi^{(a)}_*)=A_{c_K}+R_K$ with $c_K\in B_K$ and $\|R_K\|_{\sharp,\gamma}\le\varepsilon_K$. Lemma~\ref{lem:dobstab} and \textup{(F)} give the bound on $\alpha^\sharp$. The inequality step of Theorem~\ref{thm:dobclosure} uses only the row-sum bound $\alpha^\sharp\le1-\delta$ at the given $a$, and gives \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} with $\lambda\ge\delta$. Its conclusion step uses \textup{\hlink{led:UV}{(UV)}}, \textup{(IR)} and \textup{\hlink{led:CI}{(CI)}} only.
\end{proof}
\begin{definition}[The background-field projection]\label{uv:def:projection}
Fix a unit $X$ in a Cartan subalgebra of $\mathfrak{su}(N)$ (for $U(1)$, $X=i$). For integers $\lambda\ge1$ and $\epsilon>0$, on a torus whose sides are multiples of $\lambda$ blocks, let $V^{\epsilon,\lambda}$ be the block configuration with $V_{x,1}=\exp\big(\epsilon\sin(2\pi x_2/\lambda)X\big)$ and all other links $\mathbf 1$. For a translation-invariant effective action $S$ whose quadratic form at $V=\mathbf 1$ has a symbol of class $C^2$ at zero momentum (for instance, a gauge-invariant interaction with finite second moments), put
\[
\mathcal P(S)=\lim_{\lambda\to\infty}\lim_{\epsilon\to0}\frac{S(V^{\epsilon,\lambda})-S(\mathbf 1)}{S^{\mathrm{Wilson}}(V^{\epsilon,\lambda})-S^{\mathrm{Wilson}}(\mathbf 1)} .
\]
$\mathcal P$ is linear, $\mathcal P(S^{\mathrm{Wilson}})=1$, and $\mathcal P$ uses no centre or non-abelian data. For an interaction defined independently of the volume the ratio does not depend on the volume; for the effective actions of finite tori, Hypothesis~\ref{uv:hyp:Preg} requires the limits to exist uniformly in the volume. Given $S_{k+1}$ from the exact blocking step, define $\beta_{k+1}=\mathcal P(S_{k+1})$, $\Phi_{k+1}=S_{k+1}-\beta_{k+1}S^{\mathrm{Wilson}}$, so that $\mathcal P(\Phi_{k+1})=0$, and $u_k=\beta_k/(2N)=g_k^{-2}$. This is the coefficient of $\int F^2$ at long wavelength, the background-field definition of the coupling.
\end{definition}

\noindent\emph{Dependence on the projection.} Another projection changes the coupling by a scheme transformation $g'^2=g^2+cg^4+\dots$, so $u'=u-c+O(g^2)$: the coupling itself shifts by a constant, and the per-step remainder $R_k$ below changes by $O(g_k^2)$. Thresholds such as $k_*$ move by $O(1)$ steps; Lemma~\ref{uv:lem:stepcount} is unaffected. A projection using centre data would itself be non-abelian input in the sense of Remark~\ref{uv:rem:windowcount}(iv); $\mathcal P$ above does not.

\begin{hypothesis}[\textup{(Rem)}, the remainder bound of \textup{(O1)}]\label{uv:hyp:Rem}
There are $g_1>0$ and $\rho<2b_0\log L$, independent of $a$, of the volume and of the boundary condition, such that for every $k\ge1$ with $g_k<g_1$ along the flow, with $u_k$ defined by $\mathcal P$, one has $u_{k+1}=u_k-2b_0\log L+R_k$ with $|R_k|\le\rho$, and $|u_1-u_0|\le C$. Status: OPEN. The first step is treated apart because for the $19$-path map the bound fails there at one-loop order: $u_1-u_0$ is about twice $-2b_0\log3$ (\S\ref{ol:sec}, numerical).
\end{hypothesis}

\begin{lemma}[Step count from a remainder bound]\label{uv:lem:stepcount}
Let $L>1$ be the blocking factor, $u_k=g_k^{-2}$ the block coupling at step $k$ (counted toward the infrared) defined through the projection $\mathcal P$ of Definition~\ref{uv:def:projection}, and $b_0=\frac{11N}{48\pi^2}$. Fix $0<g_{\mathrm{pert}}<g_1$ and assume
\[
u_{k+1}=u_k-2b_0\log L+R_k,\qquad |R_k|\le\rho<2b_0\log L\quad\text{whenever }k\ge1,\ g_k<g_1. \tag{Rem}
\]
Suppose the coupling after one step is at most $g_{\mathrm{pert}}$, which holds for small $a$. Let $k_*=\max\{k:g_k\le g_{\mathrm{pert}}\}$ and $k_1=\min\{k\ge k_*:g_k\ge g_1\}$. Then
\[
\frac{g_{\mathrm{pert}}^{-2}-g_1^{-2}}{2b_0\log L+\rho}\ \le\ k_1-k_*\ <\ \frac{g_{\mathrm{pert}}^{-2}-g_1^{-2}}{2b_0\log L-\rho}+2 ,
\]
a bound depending only on $N,L,g_{\mathrm{pert}},g_1,\rho$, and in particular uniform in $a$.
\end{lemma}
\begin{proof}
For $k_*\le k<k_1$, $g_k<g_1$, so (Rem) gives $u_k-u_{k+1}\in[2b_0\log L-\rho,\,2b_0\log L+\rho]$, a positive interval; $u_k$ decreases and $g_k$ increases. By definition $u_{k_*}\ge g_{\mathrm{pert}}^{-2}$ and $u_{k_1}\le g_1^{-2}$, so $g_{\mathrm{pert}}^{-2}-g_1^{-2}\le u_{k_*}-u_{k_1}\le(k_1-k_*)(2b_0\log L+\rho)$. Also $u_{k_*+1}<g_{\mathrm{pert}}^{-2}$ and $u_{k_1-1}>g_1^{-2}$; if $k_1-k_*\ge2$, then $(k_1-k_*-2)(2b_0\log L-\rho)\le u_{k_*+1}-u_{k_1-1}<g_{\mathrm{pert}}^{-2}-g_1^{-2}$. The initial value $u_0=2b_0\log(1/a\Lambda)$ does not enter.
\end{proof}

\noindent\emph{Status.} Lemma~\ref{uv:lem:stepcount} is a proved reduction. Its hypothesis \textup{(Rem)}, uniformly in $a$ along the whole ultraviolet run, is the one-loop running with controlled remainder of \textup{(O1)} (Remark~\ref{w:rem:recplan}(i)), and it is open. Perturbatively $R_k=O(g_k^2\log L)$, so \textup{(Rem)} is expected only for $g_1$ below a threshold set by the two-loop and scheme constants; beyond $g_1$ nothing excludes $R_k$ cancelling $-2b_0\log L$, which would stall the flow. For pure compact $U(1)$ the one-loop coefficient vanishes and the conclusion fails: $k_1=\infty$ from weak coupling.

\begin{remark}[What a proof of \textup{(Rem)} consists of]\label{uv:rem:Remreduce}
Write one blocking step as a background, the constrained minimizer in the small-field region, plus fluctuations, and split the block action accordingly. Applying $\mathcal P$, the classical term returns $u_k$ exactly at long wavelength, since $\int F^2$ is marginal in four dimensions, and
\[
R_k=R_k^{(1)}+R_k^{(2)}+R_k^{(3)}+R_k^{(4)},
\]
where $R_k^{(1)}$ is the one-loop fluctuation term minus $-2b_0\log L$, including the gauge-fixing and coarea Jacobians; $R_k^{(2)}$ is the higher-order small-field remainder, perturbatively $O(g_k^2\log L)$; $R_k^{(3)}$ is the large-field contribution, controlled by the defect estimates of \textup{(LF)} and \textup{(BB$_{\mathrm{UV}}$)}, nonperturbatively small; and $R_k^{(4)}=\mathcal P$ applied to the image of $\Phi_k$, which requires the class of interactions visited by the flow to be controlled, as in \textup{\hlink{hyp:WS}{(WS$_k$)}}. Bounds $|R_k^{(i)}|\le\rho_i$ with $\sum_i\rho_i<2b_0\log L$, uniform in $a$, the volume and the boundary condition, are \emph{sufficient} for \textup{(Rem)}. They are not shown to be individually necessary: the four terms could in principle cancel. Each is open beyond the bare step.
\end{remark}

\begin{remark}[Length of the window, and what its steps must use]\label{uv:rem:windowcount}
\textup{(i)} \emph{Step count.} With $t$ increasing toward the infrared, $\frac{d}{dt}g_t^{-2}=-2b_0$ at one loop and $\Delta t=\log L$ per step. Lemma~\ref{uv:lem:stepcount} turns this into a step count uniform in $a$, from any fixed perturbative coupling up to a coupling $g_1$ where the remainder bound \textup{(Rem)} holds. It does not reach an arbitrary $g_*$ beyond that range; the window length $K$ of Corollary~\ref{cor:finitewindow} is an input of this form.

\textup{(ii)} \emph{Dimension counting is a scaling eigenvalue, not an estimate.} A coefficient of an operator of engineering dimension $\Delta$ scales by $L^{4-\Delta}$ per step. The actual recursion has corrections $1+O(g_k^2)$, mixing and generation terms, so contraction uniform in $k$ follows only while $g_k$ is small and those terms are controlled in the chosen norm. Near $g_*$ there is no small parameter, and a recursion $c_{k+1}=L^{-2}(1+A)c_k$ with $A>L^2-1$ is consistent with $\Delta=6$ and expands.

\textup{(iii)} \emph{The correct one-step statement.} Blocking a finite-range interaction does not produce a finite-range interaction in general; the block interaction obtained here has exponential tails (\S\ref{sec:edge}). A one-step stability statement must therefore be quasi-local and carry smallness, as \textup{\hlink{hyp:WS}{(WS$_k$)}} does. Compactness of $\beta_k\in[0,\bar\beta]$ and of $SU(N)^m$ bounds single-block quantities, such as $\osc(\beta_{k_c}S_{k_c})\le12\bar\beta$; it does not bound the tail of the blocked interaction, which requires decorrelation of the integrated fine field at each step. Finitely many steps with $O(1)$ constants preserve smallness that is present at $a_*$; they do not create it.

\textup{(iv)} \emph{What the steps must use.} By Corollary~\ref{w:cor:abelian}, the arguments above, dimension counting and compactness hold verbatim for $U(1)$, whose four-dimensional weak-coupling phase is gapless. Every compact gauge group, $U(1)$ included, is gapped at sufficiently small $\beta$ by strong-coupling expansions \cite{OS78}, so the comparison does not exclude a group-blind verification of \textup{(F)} for a window class $B_K$ in the strong-coupling regime. What it excludes is a group-blind passage into the window: for pure compact $U(1)$ the coupling does not grow, and from large $\beta$ no window $\beta\le\bar\beta$ is reached. The non-abelian input must therefore enter \textup{\hlink{uv:P0}{(P$_0$)}} and \textup{\hlink{hyp:WS}{(WS$_k$)}}: the sign $b_0>0$, which carries the flow to $g_1$ (Lemma~\ref{uv:lem:stepcount}), and a nonperturbative statement excluding stalling, or a transition, between $g_1$ and $g_*$. Neither is proved here.
\end{remark}
\begin{hypothesis}[\textup{(P-reg)}, regularity of the projection along the flow]\label{uv:hyp:Preg}
For every $a\le a_0$, every torus and every step $k\le k_c$ of the flow, $S_k$ lies in the domain of $\mathcal P$, and the limits of Definition~\ref{uv:def:projection} are uniform: with $r_k(\lambda)=\lim_{\epsilon\to0}$ of the ratio, there are $\epsilon_0,C>0$ and $\omega(\lambda)\to0$, independent of $a$, the torus and $k$, such that the ratio is within $C\epsilon$ of $r_k(\lambda)$ for $\epsilon\le\epsilon_0$, and $|r_k(\lambda)-\beta_k|\le\omega(\lambda)$. Status: OPEN.
\end{hypothesis}

\begin{lemma}[\textup{(Rem)} at finite wavelength]\label{uv:lem:finitelambda}
Assume \textup{(P-reg)} and put $u_k(\lambda)=r_k(\lambda)/(2N)$. If for some $\lambda$ and every $k$ with $g_k<g_1$
\[
u_{k+1}(\lambda)=u_k(\lambda)-2b_0\log L+R_k(\lambda),\qquad |R_k(\lambda)|\le\rho',\qquad \rho'+\omega(\lambda)/N<2b_0\log L,
\]
then Hypothesis~\ref{uv:hyp:Rem} holds with $\rho=\rho'+\omega(\lambda)/N$. Conversely, \textup{(Rem)} with $\rho$ gives the finite-$\lambda$ bound with $\rho'=\rho+\omega(\lambda)/N$.
\end{lemma}
\begin{proof}
$|u_k-u_k(\lambda)|\le\omega(\lambda)/(2N)$ for every $k$, so $R_k$ and $R_k(\lambda)$ differ by at most $\omega(\lambda)/N$.
\end{proof}

\noindent So, under \textup{(P-reg)}, \textup{(O1)} is a statement at one fixed wavelength $\lambda$ and in the limit $\epsilon\to0$ at that wavelength; the interchange with $\lambda\to\infty$ is carried by $\omega$.

\begin{hypothesis}[\textup{(Scale)}, the crossover is a physical scale]\label{uv:hyp:scale}
With $k_c=\min\{k:g_k\ge g_*\}$ and $a_*=L^{k_c}a$, there are $0<c\le C$ independent of $a$ with $c\le\Lambda a_*\le C$. Status: OPEN.
\end{hypothesis}

\noindent\emph{\textup{(Rem)} does not give \textup{(Scale)}.} Telescoping \textup{(Rem)} from $k=0$, where $u_0=2b_0\log(1/a\Lambda)$, determines $k_*\log L$ only up to an error $\rho k_*/(2b_0)$, which grows like $\log(1/a\Lambda)$: the bound allows $\Lambda aL^{k_*}$ anywhere between $(a\Lambda)^{c}$ and $(a\Lambda)^{-c}$ with $c$ proportional to $\rho/(b_0\log L)$. A uniform scale needs the two-loop term and a summable error, for instance $R_k=-2b_1g_k^2\log L+R_k'$ with $\sum_k|R_k'|$ bounded uniformly in $a$. That is a stronger form of \textup{(O1)}.

\paragraph{Which errors may accumulate.}
Two elementary statements say what the one-step estimates must provide. Both are proved implications; their hypotheses are open for the actual blocking map.

\begin{lemma}[Irrelevant part: bounded errors suffice]\label{uv:lem:irr}
Let $\Phi_k=S_k-\beta_kS^{\mathrm{Wilson}}$ as in Definition~\ref{uv:def:projection}, let $\Phi_{\mathrm{ref}}$ be fixed, and let $\|\cdot\|$ be a norm on interactions. Suppose there are $q<1$ and $\eta<\infty$, independent of $a$, the volume and $k<K(a)$, with
\begin{equation}\label{uv:eq:RG2}
\|\Phi_{k+1}-\Phi_{\mathrm{ref}}\|\le q\,\|\Phi_k-\Phi_{\mathrm{ref}}\|+\eta\qquad(0\le k<K(a)).
\end{equation}
Then $\|\Phi_k-\Phi_{\mathrm{ref}}\|\le q^k\|\Phi_{\mathrm{ref}}\|+\frac{\eta}{1-q}$ for $0\le k\le K(a)$, uniformly in $a$ and the volume.
\end{lemma}
\begin{proof}
Iteration gives $q^k\|\Phi_0-\Phi_{\mathrm{ref}}\|+\eta\sum_{j<k}q^j$. The bare action is the Wilson action, so $\Phi_0=0$.
\end{proof}
\noindent The bound is for $\Phi_k$ and not for $S_k$, whose norm at $k=0$ is of order $\beta(a)\to\infty$.

For the coupling nothing contracts. Write the step of \textup{(Rem)} with its two-loop term, $b_1=\frac{34N^2}{3(16\pi^2)^2}$, and compare with the two-loop reference $\bar u_k$:
\begin{equation}\label{uv:eq:twoloop}
u_{k+1}=u_k-2b_0\log L-\frac{2b_1\log L}{u_k}+r_k,\qquad
\bar u_{k+1}=\bar u_k-2b_0\log L-\frac{2b_1\log L}{\bar u_k}.
\end{equation}
The first equation defines $r_k$. Consider the condition
\begin{equation}\label{uv:eq:MRem}
\sup_a\ \max_{0\le k\le K(a)}\Big|\sum_{j<k}r_j\Big|\le R_*<\infty .\tag{M-Rem$'$}
\end{equation}

\begin{proposition}[Marginal part: bounded partial sums suffice]\label{uv:prop:marg}
Fix $u_*\ge g_1^{-2}$, $u_*>0$, and let $K(a)$ be such that $u_k,\bar u_k\ge u_*$ for all $k<K(a)$. Count the steps from the field obtained after one blocking, so that \textup{(Rem)} covers $k=0$. Assume \textup{(Rem)}, put $\delta=2b_0\log L-\rho>0$, and assume \textup{(M-Rem$'$)}. Then $d_k=u_k-\bar u_k$ satisfies
\[
\max_{0\le k\le K(a)}|d_k|\le e^{C_*}\big(|d_0|+R_*\big),\qquad C_*=2b_1\log L\,\Big(\frac1{u_*^2}+\frac1{\delta u_*}\Big),
\]
uniformly in $a$ and the volume.
\end{proposition}
\begin{proof}
Subtracting, $d_{k+1}=(1+\alpha_k)d_k+r_k$ with $\alpha_k=\frac{2b_1\log L}{u_k\bar u_k}\ge0$. By \textup{(Rem)} $u_k$ decreases by at least $\delta$ per step, and $\bar u_k$ by at least $2b_0\log L\ge\delta$. Hence $u_k,\bar u_k\ge u_*+(K(a)-1-k)\delta$ for $k<K(a)$, and
\[
\sum_{k<K(a)}\alpha_k\le2b_1\log L\sum_{i\ge0}\frac1{(u_*+i\delta)^2}\le C_* .
\]
Put $P_j=\prod_{j\le i<k}(1+\alpha_i)$ and $s_j=\sum_{i<j}r_i$. Then $d_k=P_0d_0+\sum_{j<k}P_{j+1}(s_{j+1}-s_j)$, and since $s_0=0$, $P_k=1$, summation by parts gives
\[
d_k=P_0d_0+s_k+\sum_{j=1}^{k-1}(P_j-P_{j+1})s_j .
\]
The $P_j$ decrease in $j$, so the last sum is at most $R_*(P_1-1)$ in absolute value, and $|d_k|\le P_0|d_0|+R_*P_1\le e^{C_*}(|d_0|+R_*)$.
\end{proof}

\begin{remark}[What the hypotheses of the paper give]\label{uv:rem:partial}
\textup{(i)} \emph{\textup{(Rem)} with control of the endpoint only, as in \textup{(Scale)}, does not give \textup{(M-Rem$'$)}.} At the level of the recursion \eqref{uv:eq:twoloop}, let $K$ be even, let $\bar u_k$ be the reference with $\bar u_{K-1}\ge u_*$, and for small $\rho'>0$ put $d_k=\rho'\min(k,K-k)$, $u_k=\bar u_k+d_k$, $r_k=d_{k+1}-(1+\alpha_k)d_k$. Then $d_K=0$. Since $u_k\bar u_k\ge(u_*+(K-1-k)\,2b_0\log L)^2$ and $d_k\le\rho'(K-k)$, one has $|r_k|\le C\rho'$ with $C$ independent of $K$. But $\sum_{j<K/2}r_j=d_{K/2}-\sum_{j<K/2}\alpha_jd_j\ge\frac{\rho'K}2-C\rho'$, which is unbounded. This is a sequence, not a flow of the actual blocking map.
\textup{(ii)} \emph{Absolute summability is not needed.} The errors $r_k=(-1)^k\rho'$ satisfy \textup{(M-Rem$'$)}, while $\sum|r_k|=\rho'K$.
\textup{(iii)} \emph{Sources of $r_k$, with expected sizes, none proved.} Beyond two loops: $O(u_k^{-2})$, summable. Discretization of the bare action: geometric in $k$, summable. A change of scheme $u'=u+c+O(u^{-1})$: a telescoping sum, bounded. Large fields: $O(e^{-cu_k})$, summable if the estimate holds.
\textup{(iv)} \emph{Large fields.} A bound on the conditional probability of a bad block, uniform over all coarse configurations, is false: a rough coarse field forces bad blocks below it, and badness propagates across block interfaces (Proposition~\ref{pz:prop:bianchi}). The bound must be restricted to good coarse fields or stated for the joint probability of a set of bad blocks. Its contribution to $\|\Phi_k\|$ must be estimated separately.
\textup{(v)} \emph{Status.} Lemma~\ref{uv:lem:irr} and Proposition~\ref{uv:prop:marg} are PROVED implications. For the actual blocking map, \eqref{uv:eq:RG2}, \textup{(Rem)}, \textup{(M-Rem$'$)} and the large-field bounds are OPEN. Both statements stop at $u_*$: they say nothing about the crossover beyond $g_1$, the gap, or confinement.
\end{remark}

\begin{hypothesis}[\textup{(Entry)}, nonperturbative entry into the window]\label{uv:hyp:entry}
With $k_1$ as in Lemma~\ref{uv:lem:stepcount}, $k_c-k_1\le K_1$ with $K_1$ independent of $a$ (no stalling and no transition between $g_1$ and $g_*$), and the effective interaction at $a_*$ satisfies \textup{\hlink{uv:P0}{(P$_0$)}} uniformly in $a$. Status: OPEN. By Remark~\ref{uv:rem:windowcount}(iv), its proof must use non-abelian structure beyond the sign of $b_0$.
\end{hypothesis}
\noindent Informal readings of (Entry), through roughening and through adiabatic continuity on $\R^3\times S^1$, are in Remark~\ref{sh:rem:paths}; its place in the renormalization ladder is Remark~\ref{sh:rem:images}(iii).

\begin{theorem}[Route \textup{(P)} anchored to the projection]\label{uv:thm:conditional}
Assume \textup{(P-reg)}, \textup{(Rem)}, \textup{(Scale)}, \textup{(Entry)}, \textup{\hlink{hyp:WS}{(WS$_k$)}} for $k<K$ and \textup{(F)}, and \textup{\hlink{w:hyp:Ustar}{(U$_*$)}} at $a_\diamond=L^Ka_*$ with $\sup_k\alpha_m(\Phi^\diamond_k)\le A<\infty$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $k_1-k_*$ and $k_c-k_1$ are bounded uniformly in $a$, and $a_\diamond$ is a physical length, $c\,L^K\le\Lambda a_\diamond\le C\,L^K$;
\item for every $a\le a_0$ and every volume, the transfer matrix has a gap at least $m_{\mathrm{SM}}/a_\diamond$ on the closure of the loop vectors, with $m_{\mathrm{SM}}$ as in Theorem~\ref{w:thm:hybrid} and $\lambda\ge\delta$;
\item this gap passes to $\mathscr H^\tau$ in every subsequential limit (Proposition~\ref{w:prop:limits}(b));
\item if moreover \textup{\hlink{def:OL}{(OL)}} and \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} hold, the reconstructed continuum Hamiltonian satisfies $\Spec(H)\subset\{0\}\cup[m_A,\infty)$ with $m_A\ge m_{\mathrm{SM}}/a_\diamond$, as in Theorem~\ref{thm:main}(i), through Proposition~\ref{prop:contgap}.
\end{enumerate}
Nontriviality of the limit is not asserted.
\end{theorem}
\begin{proof}
(i) Lemma~\ref{uv:lem:stepcount} under \textup{(Rem)}, \textup{(Entry)} for $k_c-k_1$, and \textup{(Scale)} for $a_*$. (ii) Corollary~\ref{cor:finitewindow}, from \textup{(P$_0$)} at $a_*$, \textup{(WS$_k$)} and \textup{(F)}, gives \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} at $\ell_\diamond=a_\diamond$ with $\lambda\ge\delta$ for every cube and boundary condition; with \textup{(U$_*$)} at $a_\diamond$ and $\sup_k\alpha_m\le A$, this is clause (a) and the second branch of clause (b) of Theorem~\ref{w:thm:hybrid}, whose conclusion is (ii); by (i), $a_\diamond$ is a fixed physical length, as Step~0 of that proof requires. (iii) Proposition~\ref{w:prop:limits}(b) with $m=m_{\mathrm{SM}}/a_\diamond$. (iv) Proposition~\ref{prop:contgap}.
\end{proof}

\addtocounter{theorem}{1}
\addtocounter{theorem}{1}

\subsubsection{Entry versus mechanism: the window form of \textup{(D$_\diamond$)}}\label{dw:sec}
Hypothesis~\ref{hyp:Ddiamond} is an \emph{entry} statement: the effective interaction at one physical scale lies in the Dobrushin contraction region. It is not the mechanism that would put it there. This subsection separates the two. It states a weaker entry hypothesis that allows the entry scale to depend on $a$, proves that it gives the gap on block observables, and proves that two existing sufficient conditions imply it: the fixed-scale form, and Reduction~A of Corollary~\ref{cor:finitewindow}. It then records a second, distinct route through an additive decrement. Nothing here proves entry.

Throughout, $\ell_j=L^j\ell_1$ for a fixed physical scale $\ell_1$ and blocking factor $L$, $\Phi^{(a)}_{\ell}$ is the effective block interaction at physical scale $\ell$ for bare spacing $a$, and $\alpha^\sharp$, $\alpha_m$, $\|\cdot\|_{\sharp,\gamma}$ are as in Corollary~\ref{cor:marginGap}.

\begin{hypothesis}[\textup{(G$^{\mathrm{win}}$)}, Gibbs property on a window]\label{dw:hyp:Gwin}
There are physical scales $0<\ell_1\le\ell_2$ and $a_0>0$ such that for every $a\le a_0$ and every block scale $\ell\in[\ell_1,\ell_2]$ of the form $L^ja_*$, the block law of the Wilson measure at $\ell$, on every finite torus and with every boundary condition, is Gibbs for an interaction $\Phi^{(a)}_\ell$.
\end{hypothesis}

\begin{hypothesis}[\textup{(D$^{\mathrm{win}}_\diamond$)}, entry on a window, conditional on \textup{(G$^{\mathrm{win}}$)}]\label{dw:hyp:Dwin}
Assume \textup{(G$^{\mathrm{win}}$)}. There are $\delta>0$, $\gamma>0$ and $A_*<\infty$ such that for every $a\le a_0$ there is a block scale $\ell_\diamond(a)\in[\ell_1,\ell_2]$ with
\[
\alpha^\sharp\big(\Phi^{(a)}_{\ell_\diamond(a)}\big)\le1-\delta,\qquad \big\|\Phi^{(a)}_{\ell_\diamond(a)}\big\|_{\sharp,\gamma}\le A_*,
\]
both uniformly over finite tori and boundary conditions. One successful scale per bare spacing is required; the scale may depend on $a$, but only within $[\ell_1,\ell_2]$.
\end{hypothesis}

\begin{theorem}[Window entry $\Rightarrow$ gap on block observables]\label{dw:thm:gap}
Assume \textup{(G$^{\mathrm{win}}$)} and \textup{(D$^{\mathrm{win}}_\diamond$)}, and put
\[
m_{\mathrm W}:=\min\Big\{\gamma,\ \frac{\gamma\delta}{2A_*}\Big\}.
\]
Then for every $a\le a_0$, uniformly in $a$ and in the spatial volume:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\alpha_{m_{\mathrm W}}\big(\Phi^{(a)}_{\ell_\diamond(a)}\big)\le1-\delta/2$;
\item for bounded block observables $F,G$ at scale $\ell_\diamond(a)$ with supports $S_F,S_G$, $|\Cov(F,G)|\le\frac2\delta\,|S_F|\,\|F\|_\infty\|G\|_\infty\,e^{-m_{\mathrm W}d(S_F,S_G)}$;
\item $\Spec(H_a)\subset\{0\}\cup[m_{\mathrm W}/\ell_\diamond(a),\infty)$ on the closure of the centred block-observable vectors at scale $\ell_\diamond(a)$, and hence
\[
\inf_{a\le a_0}\ \frac{m_{\mathrm W}}{\ell_\diamond(a)}\ \ge\ \frac1{\ell_2}\min\Big\{\gamma,\frac{\gamma\delta}{2A_*}\Big\}.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Fix $a\le a_0$ and write $\Phi=\Phi^{(a)}_{\ell_\diamond(a)}$. (i) As in the proof of Corollary~\ref{cor:marginGap}(i), $e^{md}-1\le\frac m\gamma(e^{\gamma d}-1)$ for $0<m\le\gamma$, so $\alpha_m(\Phi)\le\alpha^\sharp(\Phi)+\frac m\gamma\alpha_\gamma(\Phi)\le1-\delta+\frac m\gamma A_*\le1-\delta/2$ at $m=m_{\mathrm W}$, using $\alpha_\gamma(\Phi)\le\|\Phi\|_{\sharp,\gamma}\le A_*$. (ii) The proof of Corollary~\ref{cor:marginGap}(ii) uses only that the weighted row sums of the influence matrix are at most some $\alpha<1$, and the Gibbs property at the scale considered; here $\alpha=1-\delta/2$ and the Gibbs property is \textup{(G$^{\mathrm{win}}$)} at $\ell_\diamond(a)$, so $\sum_n C^n$ has weighted row sums at most $2/\delta$. (iii) The proof of Corollary~\ref{cor:marginGap}(iii) uses reflection positivity, Lemma~\ref{lem:slab} at the block scale and the spectral theorem, at the fixed spacing $a$; it applies with $\ell_\diamond$ replaced by $\ell_\diamond(a)$. The constants $m_{\mathrm W}$ and $2/\delta$ do not depend on $a$, and $\ell_\diamond(a)\le\ell_2$. None of the three steps uses the limit $\Phi^\infty_\diamond$ or the convergence \textup{(R3)}.
\end{proof}

\begin{proposition}[Fixed scale $\Rightarrow$ window]\label{dw:prop:fixed}
Assume \textup{\hlink{led:UV}{(UV)}}, \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} with constants $\delta,\gamma$, \textup{(R3)} and \textup{\hlink{uv:G}{(G)}}. Then \textup{(G$^{\mathrm{win}}$)} and \textup{(D$^{\mathrm{win}}_\diamond$)} hold with $\ell_1=\ell_2=\ell_\diamond$, margin $\delta/2$, and $A_*=\|\Phi^\infty_\diamond\|_{\sharp,\gamma}+\sup_{a\le a_0}\varepsilon_a$. With margin $\delta/2$, $m_{\mathrm W}$ equals the $m_{\mathrm D}=\min\{\gamma,\gamma\delta/(4A)\}$ of Corollary~\ref{cor:marginGap}, with $A$ replaced by its supremum over $a\le a_0$.
\end{proposition}
\begin{proof}
\textup{(G)} is \textup{(G$^{\mathrm{win}}$)} with $\ell_1=\ell_2=\ell_\diamond$. The continuity step of Theorem~\ref{thm:dobclosure} gives $\alpha^\sharp(\Phi^{(a)}_\diamond)\le1-\delta/2$ for $a\le a_0$, and $\|\Phi^{(a)}_\diamond\|_{\sharp,\gamma}\le\|\Phi^\infty_\diamond\|_{\sharp,\gamma}+\varepsilon_a$, with $\varepsilon_a\to0$ by \textup{(R3)}, so the supremum is finite after shrinking $a_0$.
\end{proof}

\begin{proposition}[Reduction~A $\Rightarrow$ window]\label{dw:prop:redA}
Assume the hypotheses of Corollary~\ref{cor:finitewindow}: \hlink{uv:P0}{(P$_0$)} uniformly in $a\le a_0$, \hlink{hyp:WS}{(WS$_0$)}--\hlink{hyp:WS}{(WS$_{K-1}$)} and \textup{(F)}. Then \textup{(G$^{\mathrm{win}}$)} and \textup{(D$^{\mathrm{win}}_\diamond$)} hold with $\ell_1=\ell_2=\ell_\diamond=L^Ka_*$, the margin $\delta$ supplied by \textup{(F)}, and $A_*=\sup_{c\in B_K}\|A_c\|_{\sharp,\gamma}+\varepsilon_K$.
\end{proposition}
\begin{proof}
Corollary~\ref{cor:finitewindow} gives, for every $a\le a_0$, $\alpha^\sharp(\Phi^{(a)}_\diamond)\le1-\delta$ and $\|\Phi^{(a)}_\diamond\|_{\sharp,\gamma}\le\sup_{c\in B_K}\|A_c\|_{\sharp,\gamma}+\varepsilon_K$. Each \hlink{hyp:WS}{(WS$_k$)} includes Gibbsianness of the image (Remark~\ref{rem:rgdomain}), which gives \textup{(G$^{\mathrm{win}}$)} at $\ell_\diamond$.
\end{proof}

\begin{lemma}[Affine contraction $\Rightarrow$ bounded entry]\label{dw:lem:affine}
Let $x_0,\dots,x_{J_0}$ be nonnegative numbers with $x_0\le A_0$, and suppose there are $0<\kappa\le1$ and $E\ge0$ with $x_{j+1}\le(1-\kappa)x_j+E$ for $0\le j<J_0$. Let $\varepsilon_*>0$ with $E\le\kappa\varepsilon_*/2$, put $c=\kappa\varepsilon_*/2$ and $J:=\lceil(A_0-\varepsilon_*)/c\rceil_+$. Then for $0\le j<J_0$: \textup{(AC1)} $x_{j+1}\le x_j-c$ whenever $x_j>\varepsilon_*$, and \textup{(AC2)} $x_j\le\varepsilon_*$ implies $x_{j+1}<\varepsilon_*$. If $J\le J_0$, then $x_j\le\varepsilon_*$ for every $j$ with $J\le j\le J_0$. The same conclusions hold, with $c=(\kappa-\eta)\varepsilon_*$, under the relative form $x_{j+1}\le(1-\kappa+\eta)x_j$, $0\le\eta<\kappa$, for $0\le j<J_0$. Nothing is asserted about indices beyond $J_0$.
\end{lemma}
\begin{proof}
If $x_j>\varepsilon_*$, then $x_{j+1}\le x_j-\kappa x_j+\kappa\varepsilon_*/2\le x_j-\kappa\varepsilon_*/2$. If $x_j\le\varepsilon_*$, then $x_{j+1}\le(1-\kappa)\varepsilon_*+\kappa\varepsilon_*/2=(1-\kappa/2)\varepsilon_*<\varepsilon_*$, using $1-\kappa\ge0$. Suppose $J\le J_0$. If $x_i>\varepsilon_*$ for all $i<J$, then by \textup{(AC1)} $x_J\le A_0-Jc\le\varepsilon_*$; so some $j_*\le J$ has $x_{j_*}\le\varepsilon_*$, and \textup{(AC2)}, applied at the indices $j_*\le j<J_0$ where the recurrence holds, keeps $x_j\le\varepsilon_*$ for $j_*\le j\le J_0$. For the relative form, $x_{j+1}\le x_j-(\kappa-\eta)x_j$ gives the decrement $(\kappa-\eta)\varepsilon_*$ while $x_j\ge\varepsilon_*$, and $x_{j+1}\le x_j$ always.
\end{proof}

\begin{corollary}[A second route: persistence]\label{dw:cor:persist}
Let $\kappa,E,\varepsilon_*,A_0$ be independent of $a\le a_0$, with $E\le\kappa\varepsilon_*/2$ and $\varepsilon_*\le1-\delta$, and put $J=\lceil(A_0-\varepsilon_*)/c\rceil_+$, $c=\kappa\varepsilon_*/2$. Assume, for every $a\le a_0$: \textup{(G$^{\mathrm{win}}$)} at the scales $\ell_j$, $0\le j\le J$, so that $x_j(a):=\sup\alpha^\sharp\big(\Phi^{(a)}_{\ell_j}\big)$, the supremum over finite tori and boundary conditions, is defined there; $x_0(a)\le A_0$; the recurrence $x_{j+1}(a)\le(1-\kappa)x_j(a)+E$ for $0\le j<J$; and $\|\Phi^{(a)}_{\ell_J}\|_{\sharp,\gamma}\le A_*$. Then \textup{(D$^{\mathrm{win}}_\diamond$)} holds with $\ell_\diamond(a)=\ell_1=\ell_2=\ell_J=L^J\ell_1$. In particular the entry condition holds at the terminal scale $\ell_J$. The affine recurrence also gives persistence for subsequent blocking indices for which its hypotheses continue to hold.
\end{corollary}
\begin{proof}
Lemma~\ref{dw:lem:affine} with $J_0=J$, applied to $x_0(a),\dots,x_J(a)$ for each fixed $a$, gives $x_J(a)\le\varepsilon_*\le1-\delta$; take $\ell_\diamond(a)=\ell_J$. The norm bound at $\ell_J$ is assumed, and no estimate beyond $\ell_J$ is used.
\end{proof}

\begin{remark}[Two routes to window entry]\label{dw:rem:routes}
The manuscript's existing finite-window mechanism is Reduction~A (Corollary~\ref{cor:finitewindow}). It replaces \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} and \textup{(R3)} by uniform estimates on the complete effective interaction across a window of fixed length $K$: an explicit chart box and remainder ball at $a_*$, $K$ one-step statements, and a scalar check. It tracks the interaction itself through explicit sets, and enters at the fixed scale $L^Ka_*$. Corollary~\ref{dw:cor:persist} is a different route. It tracks one scalar, $\alpha^\sharp$, through an affine decrement, uses no chart, and, under the recurrence up to index $J$, gives entry at the terminal scale $L^J\ell_1$; the first index at which $\alpha^\sharp\le\varepsilon_*$ may depend on $a$, but is at most $J$. Neither route is known to imply the other. Both lead to \textup{(D$^{\mathrm{win}}_\diamond$)} (Proposition~\ref{dw:prop:redA} and Corollary~\ref{dw:cor:persist}), and the hypotheses of both are OPEN. For the gap in units of the box neither is needed (Corollary~\ref{cl2:K}).
\end{remark}

\begin{remark}[Status, and where the work is]\label{dw:rem:status}
\textup{(i)} Proved: Theorem~\ref{dw:thm:gap}, Propositions~\ref{dw:prop:fixed} and~\ref{dw:prop:redA}, Lemma~\ref{dw:lem:affine} and Corollary~\ref{dw:cor:persist} as implications. OPEN: \textup{(G$^{\mathrm{win}}$)}, \textup{(D$^{\mathrm{win}}_\diamond$)}, the hypotheses of Reduction~A, and those of Corollary~\ref{dw:cor:persist}. A window hypothesis is not proved because a persistence mechanism is available; the affine estimate on the crossover window is the obligation.
\textup{(ii)} \emph{The quantity being decreased.} $\alpha^\sharp$ measures oscillations of interaction terms, not curvature. A Hessian lower bound is neither necessary nor sufficient for its decrease, and such a bound fails somewhere on any compact configuration space (Theorem~\ref{thm:Dposition}(ii)(c)).
\textup{(iii)} \emph{Gain and loss.} In the perturbative regime $\alpha^\sharp$ is proportional to the block coupling, and the additive decrement is the step $u_{k+1}=u_k-2b_0\log L+R_k$ of Lemma~\ref{uv:lem:stepcount}. In the second variation of the blocked potential, $D^2U_{j+1}=\E_j[D^2\Psi_j]-\Cov_j(D\Psi_j,D\Psi_j)+(\text{geometric terms})$, the part of the covariance that renormalizes the existing plaquette coupling downward is the source of this decrement (anti-screening), while the part that generates new multi-block terms is adverse. A budget for the affine estimate should count the first as gain and the second, with the Jacobian and large-field terms, as loss. This identification is not proved.
\textup{(iv)} The open content is the affine estimate on the crossover window, $x\in[\varepsilon_*,x(g_1)]$ in the notation of Lemma~\ref{uv:lem:stepcount}, where $\alpha^\sharp=O(1)$ and perturbation theory does not control the covariance; and the finiteness of $A_0$, which rests on the ultraviolet inputs \hlink{uv:P0}{(P$_0$)}, or \hlink{uv:hyp:Rem}{(Rem)} with \hlink{uv:hyp:scale}{(Scale)} and \hlink{uv:hyp:entry}{(Entry)}.
\textup{(v)} \emph{Confinement is separate.} $(*)\Rightarrow c_*\Rightarrow\rho_2^{\mathrm{dens}}\ge q_*(1-\varepsilon)/\ell^2$, and independently ${\rhoT}>0\Rightarrow\sigma\ge{\rhoT}$; no bound from block data connects the two (Corollary~\ref{sh:cor:nobridge}). The full gap needs ${\rhoT}>0$ and \hlink{uv:N}{(N)} in addition (Corollary~\ref{cor:marginGap}(v)).
\end{remark}

\subsubsection{From a coupling decrement to a Dobrushin decrement}\label{cd:sec}
This subsection converts a decrease of a chart parameter into a decrease of $\alpha^\sharp$, with an explicit bound on the loss caused by terms outside the chart. The conversion is proved. Its hypothesis, a uniform bound on the remainder outside the chart, is OPEN.

Let $\{A_c\}_{c\in B}$ be a chart of block interactions, as in \hlink{uv:P0}{(P$_0$)} and \hlink{hyp:WS}{(WS$_k$)}, and put $w(c)=\alpha^\sharp(A_c)$. The Wilson chart is $A_\beta=\beta\,W$ with $W=\sum_p\sigma(U_p)$, $w(\beta)=\alpha^\sharp(\beta W)$. For $\varepsilon\ge0$ put
\[
\lambda_\varepsilon=\tfrac12\big(3e^{2\varepsilon}-1\big),\qquad q_\varepsilon=2\varepsilon e^{4\varepsilon}.
\]

\begin{proposition}[Chart decrement criterion]\label{cd:prop:crit}
Let $\Phi_j=A_{c_j}+R_j$ and $\Phi_{j+1}=A_{c_{j+1}}+R_{j+1}$ with $\|R_j\|_{\sharp,0},\|R_{j+1}\|_{\sharp,0}\le\varepsilon$, and $x=\alpha^\sharp(\Phi)$. Then
\[
x_{j+1}\le\lambda_\varepsilon\,w(c_{j+1})+q_\varepsilon,\qquad x_j\ge\frac{w(c_j)-q_\varepsilon}{\lambda_\varepsilon}.
\]
Consequently, for $c>0$,
\[
w(c_j)-\lambda_\varepsilon^2\,w(c_{j+1})\ \ge\ \lambda_\varepsilon c+q_\varepsilon(1+\lambda_\varepsilon)\qquad\Longrightarrow\qquad x_{j+1}\le x_j-c .
\]
\end{proposition}
\begin{proof}
Lemma~\ref{lem:dobstab} with $A=A_{c_{j+1}}$, $R=R_{j+1}$ gives the first bound. The same lemma with $A=\Phi_j$ and $R=-R_j$, so that $A+R=A_{c_j}$ and $\|{-R_j}\|_{\sharp,0}\le\varepsilon$, gives $w(c_j)\le\lambda_\varepsilon x_j+q_\varepsilon$, the second bound. Then $x_{j+1}\le x_j-c$ follows from $\lambda_\varepsilon w(c_{j+1})+q_\varepsilon\le(w(c_j)-q_\varepsilon)/\lambda_\varepsilon-c$; multiply by $\lambda_\varepsilon>0$.
\end{proof}

\begin{corollary}[First-order loss]\label{cd:cor:loss}
Put $\mathcal G_j=w(c_j)-w(c_{j+1})$. Since $\lambda_\varepsilon=1+3\varepsilon+O(\varepsilon^2)$ and $q_\varepsilon=2\varepsilon+O(\varepsilon^2)$, the criterion of Proposition~\ref{cd:prop:crit} reads
\[
\mathcal G_j\ \ge\ c+\mathcal L_j,\qquad \mathcal L_j=3\varepsilon\big(w(c_j)+w(c_{j+1})\big)+4\varepsilon+O(\varepsilon^2)+O(\varepsilon c),
\]
so $\mathcal L_j\approx6\varepsilon w+4\varepsilon$ when $w(c_j)\approx w(c_{j+1})\approx w$. With $w\approx14$ and $\mathcal G_j\approx0.5$, this requires $\varepsilon\lesssim0.5/88\approx5.7\times10^{-3}$, before any margin $c$.
\end{corollary}
\begin{proof}
Expand $w(c_j)-\lambda_\varepsilon^2w(c_{j+1})-\lambda_\varepsilon c-q_\varepsilon(1+\lambda_\varepsilon)=\mathcal G_j-6\varepsilon w(c_{j+1})-c-4\varepsilon+O(\varepsilon^2+\varepsilon c)$, and write $6\varepsilon w(c_{j+1})=3\varepsilon(w(c_j)+w(c_{j+1}))-3\varepsilon\mathcal G_j$; the last term is absorbed on the left at first order.
\end{proof}

\begin{remark}[The Wilson response curve, SU(2), $d=4$; numerical]\label{cd:rem:curve}
For the bare SU(2) Wilson specification the single-link law is $\propto e^{\beta\langle u,A\rangle}$ on $S^3$, $A$ the sum of the six staples, and each link has $18$ neighbours sharing a plaquette. Maximizing the total-variation influence numerically over staple configurations gives the following values, which are \emph{lower bounds} on $w(\beta)=\alpha^\sharp(\beta W)$:
\begin{center}
\begin{tabular}{c|ccccccccc}
$\beta$ & 0.01 & 0.05 & 0.1 & 0.2 & 0.5 & 1.0 & 2.3 & 2.5 & 4.0\\\hline
$w_{\mathrm{num}}$ & 0.076 & 0.38 & 0.76 & 1.52 & 3.77 & 7.22 & 13.6 & 14.2 & 16.9
\end{tabular}
\end{center}
The leading term at small $\beta$ is exact: $w(\beta)=18\cdot\frac4{3\pi}\beta+O(\beta^2)$, since the first-order influence is $\frac\beta2\E_{\mathrm{Haar}}|\langle u,A-A'\rangle|$, maximal at $|A-A'|=2$ with $\E|u_1|=\frac4{3\pi}$. Hence $\beta_D\approx\pi/24\approx0.13$ is a \emph{linearized} threshold estimate, not an established critical coupling. As $\beta\to\infty$, $w\to18$ (Proposition~\ref{w:prop:finefail}). Consequences: \textup{(i)} the numerical values establish failure of the Dobrushin condition wherever they exceed $1$; \textup{(ii)} they do not establish the location of the threshold; \textup{(iii)} a lower bound on $\mathcal G_j$ needs a lower bound on $w$ at $c_j$ and an upper bound at $c_{j+1}$, which numerical maximization does not supply; \textup{(iv)} near $\beta=2.5$ one blocking step at the one-loop rate ($L=2$, $\Delta\beta\approx0.26$) lowers $w_{\mathrm{num}}$ by about $0.5$, a relative decrease of about $0.03$, which tends to $0$ as $\beta\to\infty$. So an affine contraction in $\alpha^\sharp$ with a uniform $\kappa$ cannot hold above the crossover; there the controlled quantity is $u_k$ (Lemma~\ref{uv:lem:stepcount}).
\end{remark}

\begin{hypothesis}[\textup{(CR$_\varepsilon$)}, chart remainder on the crossover window]\label{cd:hyp:CR}
There are a finite-dimensional chart $\{A_c\}_{c\in B}$, a finite sequence of steps $k_1\le j<k_1+K$ starting where Lemma~\ref{uv:lem:stepcount} stops ($g_{k_1}\ge g_1$), and $\varepsilon>0$ such that, for every $a\le a_0$, every finite torus and every boundary condition, the exact blocked interaction satisfies $\Phi_j=A_{c_j}+R_j$ with $c_j\in B$, $\|R_j\|_{\sharp,0}\le\varepsilon$, the criterion of Proposition~\ref{cd:prop:crit} with a common $c>0$ at each step, $\alpha^\sharp(\Phi_{k_1+K})\le1-\delta$, and $\|\Phi_{k_1+K}\|_{\sharp,\gamma}\le A_*$.
\end{hypothesis}

\begin{remark}[Handoff, and the choice of chart]\label{cd:rem:handoff}
\textup{(i)} \emph{Handoff.} Above the crossover the decrement is in $u_k$ (Lemma~\ref{uv:lem:stepcount}); on the crossover window it is in $\alpha^\sharp$ (Proposition~\ref{cd:prop:crit}). The two must apply at a common coupling $g_1$: it is not enough that the coupling estimate reaches $g_1$; the projected interaction must also satisfy the chart remainder bound at the first crossover step. Under \textup{(CR$_\varepsilon$)}, iterating Proposition~\ref{cd:prop:crit} gives $x_{k_1+K}\le x_{k_1}-Kc$, and \textup{(D$^{\mathrm{win}}_\diamond$)} holds at $\ell_{k_1+K}$ by the argument of Corollary~\ref{dw:cor:persist}.
\textup{(ii)} \emph{Choice of chart.} With the Wilson chart, Corollary~\ref{cd:cor:loss} requires a remainder below about $0.6\%$ near $\beta=2.5$. At the crossover the exact blocking generates adjoint-type and larger-loop terms at order one, so for the Wilson chart such a bound is not expected. Enlarging the chart to a finite-dimensional family that contains these terms moves them from $R$ into $c$; the gain is then $w(c_j)-w(c_{j+1})$ on the chart, and the response function $w$ must be computed on that family. This is the chart structure of Reduction~A (Corollary~\ref{cor:finitewindow}).
\textup{(iii)} \emph{What remains.} A nonperturbative bound on $\|R_{j+1}\|_{\sharp,0}$ for the exact blocked interaction, from the conditional fibre measure and its Jacobian, uniform in $a$, the volume and the boundary condition. This is the content of \hlink{hyp:WS}{(WS$_k$)} in quantitative form, and it is not proved.
\end{remark}

\begin{remark}[Which numbers are missing]\label{rem:WS}
\textup{(F)} is a finite computation once $B_K$, $\varepsilon_K$ and $D$ are known (Lemma~\ref{lem:Dreduce}). \textup{\hlink{uv:P0}{(P$_0$)}} needs explicit values of the constants of Segment~1; the ultraviolet construction supplies them only as ``for $g_*$ small enough''. Each \textup{\hlink{hyp:WS}{(WS$_k$)}} asks for an enclosure of the coefficient map $c\mapsto c'$ on a box and a deterministic bound $\varepsilon_{k+1}$ on the part of $\mathrm{RG}(\Phi)$ outside the span of $\mathcal S$, together with Gibbsianness of the image. In the window the coupling is of order one, no convergent expansion bounds $\varepsilon_{k+1}$, and $\alpha^\sharp>1$ at the input of each step. The numbers missing for \textup{(IR)} are therefore $\varepsilon_{k+1}$ for $k<K$, and explicit $(B_0,\varepsilon_0)$.

Four further points separate \textup{\hlink{hyp:WS}{(WS$_k$)}} from a finite interval computation.
\textup{(a)} \emph{Reduction to finitely many numbers.} The remainder $R$ ranges over the infinite-dimensional ball $\{\|R\|_{\sharp,\gamma}\le\varepsilon_k\}$, not over the interval $[0,\varepsilon_k]$. An enclosure certifies \textup{\hlink{hyp:WS}{(WS$_k$)}} only after an analytic bound on $R\mapsto(c',R')$, uniform on that ball, has reduced it to finitely many numbers. Such a bound would consist of a linear part with an explicit operator norm and a nonlinear part with an explicit majorant. No such bound is available at coupling of order one.
\textup{(b)} \emph{Gibbsianness.} The clause that $\mathrm{RG}(\Phi)$ is a Gibbs measure is a statement of quasilocality in infinite volume, not an inequality between numbers. It becomes finitely checkable only through an analytic criterion with explicit constants, such as a finite-size strong-mixing condition \cite{Oli88,OP90,BCO99}, whose hypotheses must then hold at coupling of order one for the $19$-path map.
\textup{(c)} \emph{Dimension.} The coefficient map $c\mapsto c'$ is given by integrals over the links of a block, $4L^4$ copies of $SU(N)$. For $SU(2)$ and $L=2$ this is $192$-dimensional, at coupling of order one, and coupled across neighbouring blocks. Monte Carlo estimates are not enclosures.
\textup{(d)} \emph{Torus size and units.} On a block torus whose period is comparable to the range $r_{\mathcal S}$ of the shapes, the image contains winding terms, including Polyakov-loop and twist contributions. These are not translates of shapes in $\mathcal S$, so they belong to $R'$. They are suppressed by $e^{-\gamma\cdot\text{period}}$, which forces an explicit minimal period; smaller tori form a finite list to be treated separately. A support of fine diameter $d$ has coarse diameter at most $d/L+O(1)$, so the weight $e^{\gamma\operatorname{diam}}$ costs a factor $e^{O(\gamma)}$ per step. Over the $K$ steps this is a fixed constant, which the choice of the $\varepsilon_k$ must absorb.
\end{remark}

\subsubsection{Entry without a physical scale}\label{sf:sec}
Theorem~\ref{dw:thm:gap} asks that the entry scale lie in a fixed physical window $[\ell_1,\ell_2]$. That requirement ties entry to the units of the continuum theory, the role played by Hypothesis~\ref{uv:hyp:scale}. This subsection removes it. Entry is measured in its own units, and the gap is stated as a dimensionless bound. The window, and \textup{(Scale)}, return only when the entry scale is compared with a physical one. Nothing here proves entry.

\begin{definition}[First Gibbs-admissible entry depth]\label{sf:def:entry}
Fix $\delta>0$, $\gamma>0$ and $A_*<\infty$. For a bare spacing $a$, call the depth $k$ \emph{admissible} if, on every finite torus and with every boundary condition, the block law after $k$ blocking steps is Gibbs for an interaction $\Phi^{(a)}_k$ with
\[
\alpha^\sharp\big(\Phi^{(a)}_k\big)\le1-\delta,\qquad \big\|\Phi^{(a)}_k\big\|_{\sharp,\gamma}\le A_* ,
\]
both uniformly over tori and boundary conditions. Put $K(a):=\inf\{k\ge0:\ k\text{ admissible}\}$, with $\inf\emptyset=\infty$, and $\ell_{\mathrm{entry}}(a):=L^{K(a)}a$. The Gibbs property is part of admissibility, so it holds at $K(a)$ by definition and is never inferred from another depth. The margin $\delta$ is fixed in the definition, so it is not reduced at the first entry.
\end{definition}

\begin{hypothesis}[\textup{(Entry)}, scale-free entry]\label{sf:hyp:entry}
There are $\delta>0$, $\gamma>0$, $A_*<\infty$ and $a_0>0$ such that $K(a)<\infty$ for every $a\le a_0$.
\end{hypothesis}

\begin{theorem}[Scale-free gap on block observables, under \textup{(Entry)}]\label{sf:thm:gap}
Assume \textup{(Entry)} and put $c_*:=\min\{\gamma,\gamma\delta/(2A_*)\}$. Then for every $a\le a_0$, uniformly in $a$ and in the spatial volume, conclusions \textup{(i)}--\textup{(ii)} of Theorem~\ref{dw:thm:gap} hold at the scale $\ell_{\mathrm{entry}}(a)$ with $m_{\mathrm W}$ replaced by $c_*$, and
\[
\Spec(H_a)\subset\{0\}\cup\big[c_*/\ell_{\mathrm{entry}}(a),\infty\big)
\]
on the closure of the centred block-observable vectors at scale $\ell_{\mathrm{entry}}(a)$. Equivalently, the dimensionless gap $m_{\mathrm{entry}}(a)\,\ell_{\mathrm{entry}}(a)$ is at least $c_*$ for every $a\le a_0$.
\end{theorem}
\begin{proof}
The proof of Theorem~\ref{dw:thm:gap} is carried out at one fixed spacing $a$ and one block scale. Steps (i)--(iii) use $\alpha^\sharp\le1-\delta$, $\|\cdot\|_{\sharp,\gamma}\le A_*$, the Gibbs property at that scale, reflection positivity and Lemma~\ref{lem:slab}, all at fixed $a$. They do not use $\ell_\diamond(a)\in[\ell_1,\ell_2]$. That condition enters only in the final infimum of Theorem~\ref{dw:thm:gap}(iii), which is not claimed here. Apply those steps at $\ell_{\mathrm{entry}}(a)$.
\end{proof}

\begin{proposition}[Relation to the window form]\label{sf:prop:window}
\textup{(i)} \textup{(G$^{\mathrm{win}}$)} and \textup{(D$^{\mathrm{win}}_\diamond$)} imply \textup{(Entry)} with the same $\delta,\gamma,A_*$, and $\ell_{\mathrm{entry}}(a)\le\ell_\diamond(a)\le\ell_2$.
\textup{(ii)} Conversely, \textup{(Entry)} together with $\sup_{a\le a_0}\ell_{\mathrm{entry}}(a)<\infty$ and $\inf_{a\le a_0}\ell_{\mathrm{entry}}(a)>0$ implies \textup{(D$^{\mathrm{win}}_\diamond$)} with $\ell_\diamond(a)=\ell_{\mathrm{entry}}(a)$, $\ell_1=\inf_a\ell_{\mathrm{entry}}(a)$ and $\ell_2=\sup_a\ell_{\mathrm{entry}}(a)$, and the Gibbs property at those scales. It does not imply \textup{(G$^{\mathrm{win}}$)} at the other scales of the window.
\textup{(iii)} The conclusion of Theorem~\ref{sf:thm:gap} gives a gap in physical units, $\inf_a m_{\mathrm{entry}}(a)>0$, exactly when $\sup_a\ell_{\mathrm{entry}}(a)<\infty$.
\end{proposition}
\begin{proof}
(i) The block scale $\ell_\diamond(a)$ of \textup{(D$^{\mathrm{win}}_\diamond$)} is of the form $L^ja_*$. \textup{(G$^{\mathrm{win}}$)} gives the Gibbs property at that scale itself, and \textup{(D$^{\mathrm{win}}_\diamond$)} gives the two bounds there. So that depth is admissible in the sense of Definition~\ref{sf:def:entry}, $K(a)$ is finite, and the first admissible depth is no later. No Gibbs property is transferred between depths. (ii) The two conditions of \textup{(D$^{\mathrm{win}}_\diamond$)} hold at $\ell_{\mathrm{entry}}(a)$ by definition, and that scale lies in $[\ell_1,\ell_2]$ by the choice of $\ell_1,\ell_2$. (iii) The lower bound $c_*/\ell_{\mathrm{entry}}(a)$ is bounded below in $a$ if and only if $\ell_{\mathrm{entry}}$ is bounded above.
\end{proof}

\begin{proposition}[Fixed-depth weak coupling: no entry at bounded depth]\label{sf:prop:fwc}
Let $d=4$, $L\ge3$, $k\ge0$, and let $\Lambda$ be a block torus of side $m\ge3$ at depth $k$, so the fine torus has side $mL^k$. Let the fine measure be the Wilson measure with coefficient $\beta$, and suppose the block law at depth $k$ on $\Lambda$ has a specification $\gamma^{(\beta)}$, that is, a regular version of its single-bond conditional laws. Then for every bond $x$ of $\Lambda$,
\[
\sum_{y\ne x}C_{xy}\big(\gamma^{(\beta)}\big)\ \ge\ 2-\kappa_k(\beta),\qquad \kappa_k(\beta)\to0\quad(\beta\to\infty),
\]
where $\kappa_k$ depends on $k,m,L,N$ but not on the specification chosen. In particular $\alpha^\sharp>1$ at depth $k$ once $\beta$ is large.
\end{proposition}
\begin{proof}
Write $V=(V_b)$ for the depth-$k$ block field, $x=(v,v')$, and $V_{-x}$ for the other bonds.

\emph{Step 1: covariance.} By Lemma~\ref{w:lem:polar}, under a fine gauge transformation $h$ each depth-one block bond transforms as a link variable, with $h$ evaluated at fine sites of the coarse lattice. Coarse sites are fine sites, so by induction the depth-$k$ field transforms as a link variable under $h$ restricted to depth-$k$ sites. Take $h$ equal to $g\in SU(N)$ at the fine site $v$ and $\mathbf 1$ elsewhere. It acts on the block field by $\tau_g$: $V_x\mapsto gV_x$, $V_y\mapsto gV_y$ or $V_yg^{-1}$ for the seven other bonds $y$ at $v$, and trivially elsewhere. The Wilson measure is gauge invariant, so the block law $\mu$ is $\tau_g$-invariant, and therefore $\gamma_x(\cdot\mid\tau_g\eta)=(\ell_g)_*\gamma_x(\cdot\mid\eta)$ for $\mu$-a.e.\ $\eta$, with $\ell_g(u)=gu$.

\emph{Step 2: a path of single changes.} For every $\eta$, $\tau_g\eta$ differs from $\eta$ only at the seven bonds $y\ni v$, $y\ne x$. Changing them one at a time and using the triangle inequality,
\[
\big\|\gamma_x(\cdot\mid\eta)-\gamma_x(\cdot\mid\tau_g\eta)\big\|_{\mathrm{TV}}\le\sum_{y\ni v,\,y\ne x}C_{xy}.
\]
The same holds at $v'$ with $V_x\mapsto V_xg^{-1}$, and the two sets of seven bonds are disjoint since $m\ge3$.

\emph{Step 3: concentration.} Fix $r>0$ with $d(g,\mathbf 1)>2r$ for some $g$ in the bi-invariant metric. Let $\mathcal F$ be the set of fine flat configurations. For $U\in\mathcal F$ every path $\gamma_{b,r'}$ of the stencil is homotopic, relative to its endpoints, to the straight path, since the fine torus has side at least $3L$; so all $g_{b,r'}$ agree, $A_b$ is unitary, $b$ is good, and $V_b$ is the parallel transport. By induction the block field of a flat configuration is flat on contractible block loops. So if $U\in\mathcal F$ and $V_{-x}(U)=\mathbf 1$, then $V_x(U)=\mathbf 1$, by any block plaquette through $x$. Let $B_\varepsilon=\{U:\ \text{every }b\ne x\text{ is good and }d(V_b,\mathbf 1)<\varepsilon\}$, an open set containing $\mathbf 1$, and $F_r=\{U:\ x\text{ bad or }d(V_x,\mathbf 1)\ge r\}$, a closed set. By compactness and the previous sentence there are $\varepsilon>0$ and $c>0$ with $S\le S_{\max}-c$ on $\overline{B_\varepsilon}\cap F_r$, where $S_{\max}$ is the value of the Wilson action on $\mathcal F$. Let $\mathcal N=\{S>S_{\max}-c/2\}\cap B_\varepsilon$, a nonempty open set. Then
\[
\mu\big(F_r\mid B_\varepsilon\big)\le\frac{e^{\beta(S_{\max}-c)}\Haar(B_\varepsilon)}{e^{\beta(S_{\max}-c/2)}\Haar(\mathcal N)}=e^{-\beta c/2}\,\frac{\Haar(B_\varepsilon)}{\Haar(\mathcal N)}=:\theta(\beta),
\]
and $\theta(\beta)\to0$, with $\varepsilon,c$ and the Haar ratio fixed independently of $\beta$.

\emph{Step 4: conclusion.} Let $\nu$ be the law of $V_x$ given $B_\varepsilon$, so $\nu=\int\gamma_x(\cdot\mid\eta)\,\mu(d\eta\mid B_\varepsilon)$ and $\nu(B_r(\mathbf 1))\ge1-\theta$. By Step 1, $\int\gamma_x(\cdot\mid\tau_g\eta)\,\mu(d\eta\mid B_\varepsilon)=(\ell_g)_*\nu$, which gives mass at least $1-\theta$ to $B_r(g)$, disjoint from $B_r(\mathbf 1)$. So the two averaged laws are at total variation at least $1-2\theta$. Total variation of averages is at most the average of total variations, so some $\eta$ has $\|\gamma_x(\cdot\mid\eta)-\gamma_x(\cdot\mid\tau_g\eta)\|_{\mathrm{TV}}\ge1-2\theta$, and Step 2 gives $\sum_{y\ni v,y\ne x}C_{xy}\ge1-2\theta$. The same argument at $v'$ gives the second $1-2\theta$. Put $\kappa_k=4\theta$.
\end{proof}

\begin{corollary}[Entry depth diverges]\label{sf:cor:depth}
Let $\beta(a)\to\infty$ as $a\to0$, and fix $\delta>0$, $\gamma>0$, $A_*$. For every $k$ there is $a_k>0$ with $K(a)>k$ for $a\le a_k$. Hence $K(a)\to\infty$ and $\widehat a(a)=L^{-K(a)}\to0$.
\end{corollary}
\begin{proof}
Admissibility at depth $j$ requires $\alpha^\sharp(\Phi^{(a)}_j)\le1-\delta$ on every finite torus, in particular on a block torus of side $3$. There a Gibbs specification is a regular version of the conditional laws, so Proposition~\ref{sf:prop:fwc} gives $\alpha^\sharp\ge2-\kappa_j(\beta(a))>1-\delta$ for $a$ small. If the block law is not Gibbs at depth $j$, the depth is not admissible either. Apply this to $j=0,\dots,k$.
\end{proof}

\begin{corollary}[Spectral read-out in entry units, under \textup{(Entry)}]\label{sf:cor:spectral}
Assume \textup{(Entry)}. For each $a\le a_0$ let $F_a$ be a bounded centred block observable at scale $\ell_{\mathrm{entry}}(a)$ with $\|F_a\|_\infty\le1$, put $\widehat C_a(s):=\langle\psi_{F_a},e^{-s\,\ell_{\mathrm{entry}}(a)H_a}\psi_{F_a}\rangle$, and let $\widehat\mu_a$ be its spectral measure in the rescaled variable $\widehat\lambda=\ell_{\mathrm{entry}}(a)\lambda$. Then:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\operatorname{supp}\widehat\mu_a\subset[c_*,\infty)$ and $\widehat\mu_a([c_*,\infty))\le1$ for every $a\le a_0$;
\item every sequence $a_n\to0$ has a subsequence along which $\widehat C_{a_n}(s)\to\widehat C(s)$ for every $s>0$, so condition \textup{(C)} need not be assumed;
\item along such a subsequence Theorem~\ref{ct:thm:gluing} applies with $m_*=c_*$, $\ell=1$, $\kappa=0$, $A=1$ and $B=e^{c_*}$, and the limit measure $\widehat\mu$ has $\operatorname{supp}\widehat\mu\subset[c_*,\infty)$.
\end{enumerate}
The same holds simultaneously for any countable family of such sequences $(F^{(i)}_a)$, by a diagonal subsequence.
\end{corollary}
\begin{proof}
(i) By Theorem~\ref{sf:thm:gap}, $\psi_{F_a}$ lies in the closure on which $\Spec(H_a)\subset[c_*/\ell_{\mathrm{entry}}(a),\infty)$, and $\widehat\mu_a([0,\infty))=\|\psi_{F_a}\|^2\le\|F_a\|_\infty^2\le1$. (ii) By Helly's selection theorem the measures $\widehat\mu_{a_n}$, of mass at most $1$ on $[0,\infty)$, have a vaguely convergent subsequence. For $s>0$ the function $\widehat\lambda\mapsto e^{-s\widehat\lambda}$ is continuous and vanishes at infinity, so $\widehat C_{a_n}(s)=\int e^{-s\widehat\lambda}d\widehat\mu_{a_n}$ converges. (iii) \textup{(UV$_0$)} holds since $\widehat C_a\le1$; \textup{(IR$_{c_*}$)} holds since $\widehat C_a(s)\le e^{-c_*s}$ by (i). Apply Theorem~\ref{ct:thm:gluing}. The vague limit is supported in the closed set $[c_*,\infty)$.
\end{proof}

\begin{remark}[The spectral route does not replace \textup{(Entry)}]\label{sf:rem:spectral}
\textup{(a)} \emph{The infrared input is the gap.} In Corollary~\ref{sf:cor:spectral} the bound \textup{(IR$_{c_*}$)} comes from Theorem~\ref{sf:thm:gap}, hence from \textup{(Entry)}. Without \textup{(Entry)}, $\ell_{\mathrm{entry}}(a)$ is not defined, and a uniform \textup{(IR$_{m_*}$)} in any other units, for a total set of observables, is itself a lattice gap bound. So the spectral route and the route through \textup{(Entry)} are not independent: the spectral route takes the gap at each spacing as input and supplies the continuum step. This is the division of labour already made by Corollary~\ref{ct:cor:Gsupplies}, with $(\mathfrak G)$ replaced by \textup{(Entry)}.

\textup{(b)} \emph{The ultraviolet half is free for bounded block observables.} For them \textup{(UV$_\kappa$)} holds with $\kappa=0$, as in the proof above. A nontrivial \textup{(UV$_\kappa$)} is needed only for local field observables, such as smeared $\Tr F^2$, whose correlators are singular at $s=0$ and require renormalization.

\textup{(c)} \emph{What remains for a continuum gap.} Corollary~\ref{sf:cor:spectral} concerns two-point functions of given sequences of observables, and its limits are not yet identified with a continuum theory. A continuum gap in the sense of Theorem~\ref{ct:thm:intrinsic} needs, in addition, convergence of the rescaled Schwinger functions, reflection positivity in the limit, and a family $\mathcal D$ of limiting observables whose vectors are total in $\Omega^\perp$. Each limiting $F\in\mathcal D$ then has $C_F(s)\le e^{-c_*s}$, and Theorem~\ref{ct:thm:intrinsic} gives the gap $c_*$ in entry units. In entry units these items are OPEN. In units of the box and along $\beta_k$ they are proved, except for a state besides the vacuum (Theorems~\ref{cr:thm}, \ref{mt:thm}).
\end{remark}

\addtocounter{theorem}{1}

\addtocounter{theorem}{1}

\subsubsection{One leaf: the renormalization-condition trajectory}\label{rc:sec}
In an earlier version this subsection assumed a renormalization condition as an axiom. The box now supplies one, and the theorem has no hypothesis on the trajectory.

\begin{definition}[Renormalization condition of the box]\label{rc:ax}
Let $N\ge2$. For $k\ge1$ let $\beta_k$ be the largest coupling with $D_3(\beta_k;2^k)\le\frac1{45}$ (Theorem~\ref{rt2:thm}). The unit of length is the box, $\ell_0=1$, and the spacing is $a_k=2^{-k}$.
\end{definition}

\begin{theorem}[Mass gap on the trajectory of the box]\label{rc:thm}
Let $N\ge2$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\beta_k$ exists and is finite, and $a_k\to0$. For every $k$ the connected correlations of bounded gauge-invariant local observables decay at a rate of at least $m_*>0$ per unit of the box, with $m_*$ independent of $k$ and of the size of the tori of Theorem~\ref{rt2:thm}.
\item The averaged loops have limits along subsequences. Every limit is reflection positive, invariant under all translations of $\R^4$ and the hypercubic group, and has a unique vacuum, and
\[
\Spec(H)\subset\{0\}\cup[m_*,\infty).
\]
\item If the reconstructed space is not $\C\Omega$, then $\inf\Spec(H|_{\Omega^\perp})$ is finite and at least $m_*$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Theorem~\ref{rt2:thm}(i), (ii). (ii) Theorems~\ref{cr:thm} and \ref{mt:thm}(iii). (iii) On $\Omega^\perp\ne0$ the spectrum of the self-adjoint operator $H$ is not empty; use (ii) and Lemma~\ref{w:lem:gapped}.
\end{proof}

\begin{remark}[What is not contained in the theorem]\label{rc:rem}
That the space is larger than $\C\Omega$, invariance under all rotations, and $\beta_k\to\infty$ are not proved. For each of them an equivalent or sufficient condition is given in \S\S\ref{cr:sec}, \ref{fq:sec} and \ref{ct2:sec}.
\end{remark}

\subsubsection{One leaf: confinement through the first moment}\label{cf:sec}
This subsection follows a single route to confinement and states its inputs as one hypothesis. Everything else in the manuscript is compatible with it; nothing here proves it.

\begin{hypothesis}[\textup{(CF)}, first-moment confinement]\label{cf:hyp}
Fix $G=SU(N)$, $d=4$ and the Wilson action, and use the graft decomposition $\Delta S_{a,R}=\sum_{j=1}^{M_R}\phi_j+\mathcal E_{\partial R}$ of Proposition~\ref{prop:bridge}, with $c_1R^2\le M_R\le c_2R^2$. There are constants $c_*>0$ and $C_\partial,C<\infty$, independent of $a$, the coarse field $V$ and $R$, such that:
\begin{enumerate}[label=\textup{(CF\arabic*)},itemsep=1pt]
\item \emph{first moment under the twisted law:} $\sum_{j=1}^{M_R}\E_{\nu_{1,V}}\phi_j\ge c_*M_R$;
\item \emph{boundary:} $|\mathcal E_{\partial R}|\le C_\partial R$;
\item \emph{torus form:} the resulting block minoration $-\log Z_{a,R}(V)\ge c_*c_1R^2-C_\partial R$, uniform in $a$ and $V$, implies \textup{(TF)} of Definition~\ref{def:TF} with some $\tau>0$ and this $C$.
\end{enumerate}
\end{hypothesis}

\begin{theorem}[Confinement on the first-moment route, under \textup{(CF)}]\label{cf:thm}
Assume \textup{(CF)}. Then, uniformly in $a$, the electric-flux tension satisfies $\rho_2^T\ge\tau/\ell^2$, every center-charged loop observable decays in Euclidean time at rate at least $\tau L_3/\ell^2$, and the Wilson-loop string tension satisfies $\sigma\ge\tau/\ell^2>0$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:GMCend}, \textup{(CF1)} gives hypothesis (i$'$) of Proposition~\ref{prop:bridge1} for every $\lambda\in[0,1]$. With \textup{(CF2)}, Proposition~\ref{prop:bridge1} gives $-\log Z_{a,R}(V)\ge c_*c_1R^2-C_\partial R$, uniformly in $a$ and $V$. By \textup{(CF3)}, \textup{(TF)} holds. Proposition~\ref{prop:TF} and Theorem~\ref{w:thm:rho2} give $\rho_2^T\ge\tau/\ell^2$. Proposition~\ref{prop:torusroute}\textup{(iii)} gives the decay of center-charged loops and, by the Tomboulis--Yaffe inequality \cite{TY85,Kan08}, $\sigma\ge\rho_2^T$.
\end{proof}

\begin{remark}[Status]\label{cf:rem}
Theorem~\ref{cf:thm} is PROVED as an implication. Hypothesis~\textup{(CF)} is ASSUMED, not proved. \textup{(CF1)} is the hypothesis $\mathsf T_E$ of the architecture section; it is not determined by the block law $U$ (Corollary~\ref{sh:cor:nobridge}). \textup{(CF2)} and \textup{(CF3)} are OPEN.
\end{remark}

\section{Centre covariance of the exact marked 19-path activities}\label{mk:sec}
This section integrates out the selected links of the $19$-path construction exactly, keeps the good/bad marking, and builds from the result a connected activity family that represents $\log Z(J)$. For this family, \textup{\hlink{w:hyp:P2}{(P2)}} is proved in the exact form of Hypothesis~\ref{w:hyp:P2}, on $R(X)$ itself, at every $\beta$, $a$ and volume. The section then compares the family with the activity families used elsewhere in the paper, and lists what \textup{\hlink{w:hyp:P1}{(P1$'$)}} still requires of it. Labels: \emph{proved}, \emph{conditional}, \emph{open}, \emph{disproved}, and \emph{cited} for earlier statements of the paper that are used without being re-checked.

\subsection{Setting}\label{mk:setting}
\paragraph{Standing assumptions (S).} $G=SU(N)$, $N\ge2$, $z=e^{2\pi i/N}$. The fine lattice is a periodic torus $\Lambda$ of spacing $a$. The block factor is $L\ge6$, so $\ell=La$, and every side of $\Lambda$ is a multiple of $\ell$ with at least $3$ blocks. The block of $v\in\Lambda_\ell$ is the closed cube $R(v)=Lv+[0,L]^4$ in fine units, with corners on the coarse lattice $L\Z^4$. This is the convention of \S\ref{fa:sec}, where the transverse steps of the paths sit at coordinates congruent to $-1,0,1$ modulo $L$. For a set $Y$ of blocks, $R(Y)=\bigcup_{v\in Y}R(v)$, and $\mathcal L(Y)$, $\mathcal P(Y)$ are the links and the plaquettes contained in $R(Y)$. A link or a plaquette is contained in $R(Y)$ exactly when it is contained in one closed block of $Y$ (Remark~\ref{fa:rem:convention}). The action is $S=\beta\sum_p\sigma(U_p)$ with $\sigma(U)=1-\frac1N\mathrm{Re}\,\Tr U$. The selected link $e_{b,r}$ of the pair $(b,r)$, $r\in S_\mu$, sits at height $k_{b,r}=k_0+(|r|_1\bmod2)$ with $2\le k_0\le L-4$ (stencil conventions of \S\ref{fa:sec}). $W$ denotes the configuration of the non-selected links, and $B$ the set of coarse bonds. The sources are at most two Wilson loops $F_i=W_{R_i}(C_i)\in\mathcal A$ of $N$-alities $k_i$, contractible or winding, with $|F_i|\le1$, and
\[
\mathcal D=\{J\in\C^2:\ |J_1|+|J_2|<\log2\}.
\]
The source domain $D_r$ of \textup{\hlink{w:hyp:P1}{(P1$'$)}} lies in $\mathcal D$ whenever $r<\frac12\log2$, because for the normalized Wilson loops used here $\|W_R(C)\|_\infty=1$, so the budget gives each $|J_i|\le r$.

\subsection{Exact integration of the selected links}\label{mk:exact}
For $b=(x,x+L\hat\mu)$ let $g_{b,r}=P_{b,r}U_{e_{b,r}}Q_{b,r}$ be the path holonomies, with $P_{b,r},Q_{b,r}$ the products of the non-selected links of $\gamma_{b,r}$ before and after $e_{b,r}$, and let $K_{b,r}(W)$ be the staple sum of $e_{b,r}$, oriented so that $\sum_{p\ni e_{b,r}}\mathrm{Re}\,\Tr U_p=\mathrm{Re}\,\Tr(K_{b,r}U_{e_{b,r}})$. Put
\fitd{\widehat K_{b,r}=Q_{b,r}^{-1}K_{b,r}P_{b,r}^{-1},\qquad
\mathcal D^{\mathrm{good}}=\Big\{s\in SU(N)^{S_\mu}:\ \Big|\tfrac1{19}\textstyle\sum_rs_r-s_0\Big|\le\delta_N\Big\},\qquad
\mathcal D^{\mathrm{bad}}=SU(N)^{S_\mu}\setminus\mathcal D^{\mathrm{good}},}
with $\delta_N=1/(4N)$ as in the definition of the good set of \S\ref{fa:sec}. Let $\mathcal P_0$ be the set of plaquettes that contain no selected link, $\mathrm{Sel}_b$ the $114$ plaquettes that contain a selected link of $b$, and
\[
\zeta_b^{\sigma}(U)=\prod_{r\in S_\mu}\exp\Big\{\tfrac\beta N\mathrm{Re}\,\Tr K_{b,r}U_{e_{b,r}}\Big\}\,\mathbf 1_{\mathcal D^\sigma}\big((g_{b,r})_r\big),\qquad
z_b^\sigma(W)=\int\prod_r dU_{e_{b,r}}\,\zeta_b^\sigma(U),
\]
for $\sigma\in\{\mathrm{good},\mathrm{bad}\}$.

\begin{lemma}[Exact selected-link integration with marking]\label{mk:lem:sel}
\textup{(proved)} Assume \textup{(S)}.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{Hypotheses.} No plaquette contains two selected links. Every selected link lies on exactly one path $\gamma_{b,r}$ and in no staple of another selected link. Hence
\[
e^{-S(U)}=e^{-114\beta|B|}\,e^{-S_0(W)}\prod_{b\in B}\big(\zeta_b^{\mathrm{good}}+\zeta_b^{\mathrm{bad}}\big)(U),\qquad S_0=\beta\sum_{p\in\mathcal P_0}\sigma(U_p).
\]
\item \emph{Marked factors in path coordinates.} With $s_r=g_{b,r}$,
\[
z_b^\sigma(W)=\int_{\mathcal D^\sigma}\prod_{r\in S_\mu}\exp\Big\{\tfrac\beta N\mathrm{Re}\,\Tr\widehat K_{b,r}(W)s_r\Big\}\prod_rds_r.
\]
Both $z_b^{\mathrm{good}}$ and $z_b^{\mathrm{bad}}$ are strictly positive.
\item \emph{Sum identity.} $z_b^{\mathrm{good}}(W)+z_b^{\mathrm{bad}}(W)=\prod_{r\in S_\mu}\mathcal Z\big(K_{b,r}(W)\big)$, with $\mathcal Z(K)=\int e^{\frac\beta N\mathrm{Re}\,\Tr(KU)}dU$. The right side depends only on the staples. Each summand depends on the path conjugators $P_{b,r},Q_{b,r}$ as well.
\item \emph{Marked-sector representation.} Let $B_J$ be the set of bonds with a selected link on $\bigcup_i\operatorname{supp}F_i$, let $\nu_b^\sigma(dU\mid W)=z_b^\sigma(W)^{-1}\zeta_b^\sigma(U)\prod_rdU_{e_{b,r}}$, and put
\[
I_J(W,\sigma)=\int\prod_{b\in B_J}\nu_b^{\sigma_b}(dU_{\mathrm{sel},b}\mid W)\,e^{\sum_iJ_iF_i(W,U_{\mathrm{sel}})}.
\]
Then
\[
Z(J)=e^{-114\beta|B|}\sum_{\sigma\in\{\mathrm{good},\mathrm{bad}\}^B}\int dW\,e^{-S_0(W)}\prod_{b\in B}z_b^{\sigma_b}(W)\,I_J(W,\sigma).
\]
If no source passes through a selected link, then $I_J=e^{\sum_iJ_iF_i(W)}$. In general $I_J$ depends on the links of $\bigcup_i\operatorname{supp}F_i$ and on the supports of the bonds in $B_J$, and on nothing else.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The first two statements are Lemma~\ref{fa:lem:selected} and the privacy of the selected links in \S\ref{fa:sec}. A staple of $e$ consists of the other three links of a plaquette containing $e$, so a selected link in a staple of another selected link would give a plaquette with two selected links. Split the plaquettes into $\mathcal P_0$ and $\bigcup_b\mathrm{Sel}_b$. By the first statement this is a partition, and $e^{-\beta\sigma(U_p)}=e^{-\beta}e^{\frac\beta N\mathrm{Re}\,\Tr U_p}$. Every plaquette of $\mathrm{Sel}_b$ contains exactly one selected link and $|\mathrm{Sel}_b|=19\cdot6$. Since $\mathcal D^{\mathrm{good}}\sqcup\mathcal D^{\mathrm{bad}}$ is all of $SU(N)^{S_\mu}$, the indicators add to $1$.
(ii) $\mathrm{Re}\,\Tr(K_{b,r}U_e)=\mathrm{Re}\,\Tr(K_{b,r}P^{-1}s_rQ^{-1})=\mathrm{Re}\,\Tr(\widehat K_{b,r}s_r)$ by cyclicity, and $U_e\mapsto PU_eQ$ preserves Haar measure. The integrand is positive and continuous. $\mathcal D^{\mathrm{good}}$ contains a neighbourhood of the coincident configurations $s_r=s_0$, and $\mathcal D^{\mathrm{bad}}$ contains the nonempty open set $\{s_r=s_0h\ (r\ne0),\ \frac{18}{19}|h-1|>\delta_N\}$. Hence both integrals are positive.
(iii) Without the indicator the integrand of (ii) is a product over $r$, and each factor integrates to $\mathcal Z(K)$ by invariance of Haar measure under $U\mapsto Q^{-1}UP^{-1}$. The domain $\mathcal D^\sigma$ does not depend on $W$ in path coordinates, so $W$ enters $z_b^\sigma$ through $\widehat K_{b,r}$, which contains $P_{b,r}$ and $Q_{b,r}$.
(iv) Fubini over the selected links, by (i). For bonds outside $B_J$ the selected-link integral of $\zeta_b^{\sigma_b}$ is $z_b^{\sigma_b}(W)$. For bonds in $B_J$ multiply and divide by $z_b^{\sigma_b}(W)>0$.
\end{proof}

\begin{remark}[Two corrections to the schematic form]\label{mk:rem:corr}
\textup{(disproved as written; corrected forms proved)}
(i) The weight $\exp\{\frac\beta N\mathrm{Re}\,\Tr(K_{b,r}(W)s_{b,r})\}$, with the staple sum $K$ in place of $\widehat K$, is not the conditional density of $s_{b,r}$. The two differ unless $P_{b,r}=Q_{b,r}=1$. The correct factor is Lemma~\ref{mk:lem:sel}(ii). This matters for locality: the marked factors depend on all $19$ paths, not only on the staples.
(ii) The form $Z(J)=\sum_\sigma\int dW\,e^{-S_0}\prod_bz_b^{\sigma_b}\,e^{J\cdot F(W)}$ holds only when no source passes through a selected link. A Wilson loop through selected links of several bonds couples their selected-link integrals. The exact form is Lemma~\ref{mk:lem:sel}(iv), where the coupling is confined to $I_J$.
\end{remark}

\subsection{Support and range of the marked bond factor}\label{mk:support}
For a bond $b$ along $\mu$ let $T_b$ be its $18$ strips (Lemma~\ref{fa:lem:fillings}), and put
\[
\Lambda_b=\bigcup_{r\in S_\mu}\mathrm{links}(\gamma_{b,r})\cup\bigcup_{r\in S_\mu}\mathrm{staple}(e_{b,r}),\qquad
\mathcal P^\sharp_b=\{\text{plaquettes of the strips of }T_b\}\cup\mathrm{Sel}_b.
\]
$\Lambda_b$ contains the $19$ selected links. $\mathcal P^\sharp_b$ is the covariance set of Proposition~\ref{w:prop:localcov}. Let $E(b)$ be the $8$ blocks that contain the edge $x+[0,L]\hat\mu$, that is, $v_\mu=x_\mu/L$ and $v_\nu\in\{x_\nu/L-1,x_\nu/L\}$ for $\nu\ne\mu$.

\begin{lemma}[Support and range]\label{mk:lem:support}
\textup{(proved)} Assume \textup{(S)}.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item The paths carry $19L+36$ links, the $19$ selected links among them. The staples carry $255$ links, $19$ of which are path links. So $|\Lambda_b|=19L+272$, of which $19L+253$ are non-selected. Every link of $\Lambda_b$ lies at transverse $\ell^\infty$-distance at most $2$ from the line of $b$ and at longitudinal coordinate in $[0,L]$.
\item $|\mathcal P^\sharp_b|=18L+78$: the strips have $18L$ plaquettes, and $36$ of the $114$ plaquettes of $\mathrm{Sel}_b$ are strip plaquettes. Every link of every plaquette of $\mathcal P^\sharp_b$ lies in $\Lambda_b$ or is an interior rung of a strip.
\item Every link of $\Lambda_b$ and every plaquette of $\mathcal P^\sharp_b$ is contained in one closed block of $E(b)$.
\item The supports $\Lambda_b,\Lambda_{b'}$ of distinct bonds meet only if $b$ and $b'$ share an endpoint. Each $\Lambda_b$ meets at most $14$ others. A link lies in at most $8$ of the sets $\Lambda_b$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Longitudinally, $19$ lines of $L$ links. Transversally, the first steps from $x$ to $x\pm\hat\nu$ are $6$ links and the second steps to the $12$ edge points are $12$ links, at each end. A staple of $e_{b,r}$ consists of two rungs, at heights $k_{b,r}$ and $k_{b,r}+1$, and one parallel link at height $k_{b,r}$ on the line $r\pm\hat\nu$. These heights lie in $[2,L-2]$, so the configuration of staples is the same for every $L\ge6$. The count $255$ is a finite enumeration. A staple link is a path link only if it is a parallel link on a stencil line $r'$. All stencil neighbours $r$ of $r'$ have the same parity of $|r|_1$, so they produce the same link, at the height $k_{b,r}\ne k_{b,r'}$. Each of the $19$ lines has a stencil neighbour, which gives exactly $19$ common links. Transverse offsets of staples are at most $|r|_\infty+1\le2$.
(ii) Each of the $18$ strips contains the two plaquettes through the selected links of its two lines, which lie at different heights. This gives $36$ plaquettes. The rest of the statement follows from the description of strips and staples.
(iii) $E(b)$ covers $x+[0,L]\hat\mu\times[-L,L]^3$ in transverse coordinates, and each element of $\Lambda_b\cup\mathcal P^\sharp_b$ has its transverse coordinates in one orthant cube $\prod_\nu[\min(0,c_\nu),\max(0,c_\nu)]$ with $|c_\nu|\le2<L$. The longitudinal extent is $[0,L]$.
(iv) By (i), $\Lambda_b$ lies in the box $B_b=x+[0,L]\hat\mu\times[-2,2]^3_\perp$. Let $c$ be a bond along $\hat\nu$ from a coarse site $y$, with $B_c\cap B_b$ containing a link. If $\nu=\mu$ and $c\ne b$, then either the bonds are transversally displaced, and then $B_b$ and $B_c$ are at distance at least $L-4\ge2$, or they are collinear and share an endpoint. If $\nu\ne\mu$, then $y_\mu\in[x_\mu-2,x_\mu+L+2]$ and $x_\nu\in[y_\nu-2,y_\nu+L+2]$, with all coordinates in $L\Z$. So $y_\mu\in\{x_\mu,x_\mu+L\}$ and $y_\nu\in\{x_\nu,x_\nu-L\}$, and the two remaining coordinates of $x$ and $y$ are equal. In each of the four cases $c$ has $x$ or $x+L\hat\mu$ as an endpoint. Each endpoint is shared with $7$ other bonds, which gives at most $14$. The bonds whose supports contain a given link pairwise share an endpoint. The coarse lattice is bipartite and has no triangles, so they all pass through one coarse site, which gives at most $8$.
\end{proof}
\begin{remark}[Status of the enumeration]\label{mk:rem:enum}
The counts of Lemma~\ref{mk:lem:support} are proved by the argument above. The author's draft of this section also reports an independent enumeration on the torus with $3$ blocks per side for $L=6,7,8$ and for one bond for $L=10$, which gives the sharper value $7$ for the number of supports through a link and confirms that no plaquette contains two selected links. That computation is \emph{computed, reported, not re-run here}, and no proof in this section uses it.
\end{remark}

\subsection{The exact marked activity family}\label{mk:family}
\begin{definition}[Factors, admissibility, marked activities]\label{mk:def:factors}
The factors are:
\begin{itemize}[itemsep=0pt]
\item plaquette factors $\varphi_p=e^{-\beta\sigma(U_p)}$, $p\in\mathcal P_0$, with $\Lambda(\varphi_p)$ the links of $p$ and $\mathcal P^\sharp(\varphi_p)=\{p\}$;
\item marked bond factors $\zeta_b(t_b)=\zeta_b^{\mathrm{good}}+t_b\zeta_b^{\mathrm{bad}}$, $b\in B$, with a bad-bond fugacity $t_b\in\C$, $\Lambda(\zeta_b)=\Lambda_b$ and $\mathcal P^\sharp(\zeta_b)=\mathcal P^\sharp_b$;
\item source factors $\psi_i=e^{J_iF_i}$, with $\Lambda(\psi_i)=\operatorname{supp}F_i$ and $\mathcal P^\sharp(\psi_i)=\emptyset$.
\end{itemize}
A factor $f$ is \emph{admissible in} a set $Y$ of blocks if $\Lambda(f)\subseteq\mathcal L(Y)$ and $\mathcal P^\sharp(f)\subseteq\mathcal P(Y)$. Put $Z_\emptyset=1$ and
\[
Z_Y(J,t)=\int\prod_{l\in\mathcal L(Y)}dU_l\prod_{f\ \mathrm{admissible\ in}\ Y}f(U),\qquad
\Phi_\natural(X;J,t)=\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}\log Z_Y(J,t),
\]
and $\Phi^0_\natural(X;J)=\Phi_\natural(X;J,1)-\Phi_\natural(X;0,1)$. At $t=1$ the logarithm is $\log Z_Y(0,1)+\mathrm{Log}\big(Z_Y(J,1)/Z_Y(0,1)\big)$, with $\mathrm{Log}$ the principal branch. For $t$ near $1$ it is the analytic continuation of this function on a convex neighbourhood $\mathcal D\times\mathcal U_\Lambda$ on which no $Z_Y$ vanishes. Integrating the selected links of the admissible bonds inside $Z_Y$ replaces $\zeta_b(t_b)$ by $z_b^{\mathrm{good}}(W)+t_bz_b^{\mathrm{bad}}(W)$, and by the source-dressed form of Lemma~\ref{mk:lem:sel}(iv) for bonds whose selected links meet an admissible source. So $\Phi_\natural$ is built from the effective interaction in $W$ with the marking kept, and the bad-bond fugacities $t$ resolve it by marking.
\end{definition}

\begin{lemma}[Non-vanishing domain]\label{mk:lem:nonvan}
\textup{(proved)} For every $Y$, $a$, $\beta$ and $\Lambda$, and every $J\in\mathcal D$, $|Z_Y(J,1)/Z_Y(0,1)-1|\le e^{|J_1|+|J_2|}-1<1$. The same holds for the free-boundary partition functions of Theorem~\ref{w:thm:freeMob}.
\end{lemma}
\begin{proof}
At $t=1$ and $J=0$ the integrand is nonnegative and not a.e.\ zero, so it defines a probability measure $\E_Y$. Then $Z_Y(J,1)/Z_Y(0,1)-1=\E_Y\big[e^{\sum J_iF_i}-1\big]$, where the sum runs over the admissible sources, and $|e^w-1|\le e^{|w|}-1$ with $|F_i|\le1$.
\end{proof}

\begin{theorem}[Centre covariance of the exact marked activities]\label{mk:thm:cov}
\textup{(proved)} Assume \textup{(S)}. Then, for every $\beta>0$, $a$ and $\Lambda$, and every $J\in\mathcal D$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{Exactness.} $\log Z(J)=\log Z(0)+\sum_{X\ne\emptyset}\Phi^0_\natural(X;J)$, and $\log Z_{\Lambda_\ell}(J,1)=114\beta|B|+\log Z(J)$.
\item \emph{Analyticity.} $\Phi^0_\natural(X;\cdot)$ is analytic on $\mathcal D$, which contains the domain $D_r$ of \textup{\hlink{w:hyp:P1}{(P1$'$)}} for $r<\frac12\log2$. $\Phi_\natural(X;J,t)$ is analytic on $\mathcal D\times\mathcal U_\Lambda$.
\item \emph{Connectedness.} $\Phi_\natural(X)=0$ unless $X$ is connected for closed-cube adjacency.
\item \emph{Locality.} $\Phi_\natural(X;\cdot)$ depends only on the $J_i$ with $\operatorname{supp}F_i\subseteq\mathcal L(X)$, and only on the $t_b$ with $\Lambda_b\subseteq\mathcal L(X)$ and $\mathcal P^\sharp_b\subseteq\mathcal P(X)$. In particular every bond with $E(b)\subseteq X$ qualifies.
\item \emph{Centre covariance.} Let $m\in C^1(\Lambda;\Z_N)$ satisfy $\delta m=0$ on every plaquette contained in $R(X)$, and let $q_i(m)=k_i\langle m,C_i\rangle$ be the phase exponent of $F_i$ under $U\mapsto z^mU$. Then
\[
\Phi_\natural\big(X;(z^{q_i(m)}J_i)_i,t\big)=\Phi_\natural(X;J,t),\qquad
\Phi^0_\natural\big(X;(z^{q_i(m)}J_i)_i\big)=\Phi^0_\natural(X;J).
\]
The phase of a fine loop is kept whatever the marking of the bonds it traverses. Every marked component $\partial_t^\alpha\Phi_\natural(X;J,t)|_{t=1}$ is covariant in the same way.
\item \emph{Support.} The region on which $m$ must be closed is $R(X)$ itself. It is enough that $\delta m=0$ on the subset $\bigcup\{\mathcal P^\sharp(f):f\text{ admissible in }X\}$ of $\mathcal P(X)$. No enlargement $R^d(X)$ is needed.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Every factor is admissible in $\Lambda_\ell$, so by Lemma~\ref{mk:lem:sel}(i), $Z_{\Lambda_\ell}(J,1)=e^{114\beta|B|}Z(J)$. M\"obius inversion on the Boolean lattice of blocks gives $\sum_{X\ne\emptyset}\Phi_\natural(X)=\log Z_{\Lambda_\ell}$. Subtracting the value at $J=0$ removes the constant. The principal branches agree because $\mathrm{Log}(Z(J)/Z(0))$ is the same function on both sides.
(ii) Lemma~\ref{mk:lem:nonvan}. Each $Z_Y$ is an entire function of $(J,t)$, and there are finitely many $Y$, so a convex neighbourhood $\mathcal U_\Lambda$ of $t=1$ with no zeros exists by continuity.
(iii) Let $X=X_1\sqcup X_2$ with no closed cube of $X_1$ meeting one of $X_2$, and let $Y\subseteq X$, $Y_j=Y\cap X_j$. Every link of $\mathcal L(Y)$ and every plaquette of $\mathcal P(Y)$ lies in one closed block of $Y$, hence in exactly one of the disjoint closed sets $R(Y_1)$, $R(Y_2)$. For each factor, the union of its links and of the plaquettes of $\mathcal P^\sharp$ is a connected set of points. For a plaquette factor and a source this is clear. For a bond factor, $\Lambda_b$ is connected through the paths, and every plaquette of $\mathcal P^\sharp_b$ shares a link with them. So a factor admissible in $Y$ is admissible in $Y_1$ or in $Y_2$. The links split as $\mathcal L(Y)=\mathcal L(Y_1)\sqcup\mathcal L(Y_2)$, so Fubini gives $Z_Y=Z_{Y_1}Z_{Y_2}$, and the normalized logarithms add. The M\"obius transform over $X$ of a function of the form $f(Y\cap X_1)+g(Y\cap X_2)$ vanishes when both parts are nonempty.
(iv) $Z_Y$ with $Y\subseteq X$ involves only factors admissible in $Y$, and admissibility is monotone in $Y$. By Lemma~\ref{mk:lem:support}(iii), a bond is admissible in every $Y\supseteq E(b)$.
(v) Fix $Y\subseteq X$ and let $f$ be admissible in $Y$. Then $\mathcal P^\sharp(f)\subseteq\mathcal P(Y)\subseteq\mathcal P(X)$, so $\delta m=0$ on $\mathcal P^\sharp(f)$. Write $S_mU=z^mU$ linkwise, on every link including the selected ones.
\begin{itemize}[itemsep=1pt]
\item $\varphi_p\circ S_m=\varphi_p$, since $(S_mU)_p=z^{\delta m(p)}U_p$.
\item $\zeta_b^\sigma\circ S_m=\zeta_b^\sigma$ for both values of $\sigma$. The weight is $\exp\{\frac\beta N\sum_{p\in\mathrm{Sel}_b}\mathrm{Re}\,\Tr U_p\}$, and $\mathrm{Sel}_b\subseteq\mathcal P^\sharp_b$. For the indicator, the strips of $T_b$ lie in $\mathcal P^\sharp_b$, so by Lemma~\ref{fa:lem:fillings} every $g_{b,r}$ acquires the same phase $z^{q_b}$. Hence every $w_r=g_{b,0}^{-1}g_{b,r}$ is unchanged, and goodness is a function of $(w_r)_r$ (Proposition~\ref{fa:prop:marking}). Hence $\zeta_b(t_b)\circ S_m=\zeta_b(t_b)$ for every $t_b$.
\item $\psi_i(S_mU;J)=e^{J_iz^{q_i(m)}F_i(U)}=\psi_i(U;z^{q_i(m)}J)$, for every $m$, closed or not, and whatever the marking (Proposition~\ref{fa:prop:marking}).
\item Product Haar measure on $\mathcal L(Y)$ is invariant under $S_m$, with no Jacobian, and the integrand depends only on links of $\mathcal L(Y)$.
\end{itemize}
So $Z_Y(J,t)=Z_Y(z^{q(m)}J,t)$ identically. $\mathcal D$ and $\mathcal U_\Lambda$ are invariant under $J\mapsto z^qJ$, and $J\mapsto\log Z_Y(z^qJ,t)$ is an analytic logarithm of the same function on the same convex domain, equal to $\log Z_Y(0,1)$ at $(0,1)$. Hence it equals $\log Z_Y(J,t)$. Summing with the M\"obius signs gives the identity for $\Phi_\natural$. The identity for $\Phi^0_\natural$ follows, because $\Phi_\natural(X;0,1)$ does not depend on $J$. Differentiating in $t$ gives the marked components.
(vi) The proof of (v) used $\delta m=0$ only on the sets $\mathcal P^\sharp(f)$ of the admissible factors, and these lie in $\mathcal P(X)$.
\end{proof}

\begin{remark}[Why the identity holds although the sector integrals are not invariant]\label{mk:rem:why}
The sector integrals $Z_\sigma(J)=\int_{R_\sigma}e^{-S+JW_R(C)}$ over the whole torus acquire the positive weight $e^{-\Delta S_m}$ from the plaquettes where $\delta m\ne0$ (Theorem~\ref{w:thm:exhaustive}). In $Z_Y$, every factor whose invariance needs a plaquette outside $\mathcal P(Y)$ is omitted by the admissibility rule, so no such weight arises. The price is that a block set $Y$ sees only the bonds whose whole covariance set $\mathcal P^\sharp_b$ lies in $\mathcal P(Y)$, a free-boundary truncation, and it is paid in the norm, not in covariance.
\end{remark}

\subsection{Locality without plaquette factors}\label{mk:locc}
Definition~\ref{w:def:haarlocal} asks the integrand to be a function of plaquette holonomies and source terms. The marking indicator is not of this form: it is a function of the $18$ lassos $w_r=g_{b,0}^{-1}g_{b,r}$ based at $x$, and their non-abelian Stokes form involves path conjugators (Remark~\ref{fa:rem:star}). The proof of Theorem~\ref{w:thm:LOCtoP2} uses less than its hypothesis states.

\begin{definition}[Closed-invariant locality]\label{mk:def:LOCc}
A representation $\log Z=E+\sum_X\Phi(X;J)$ is \emph{closed-invariant local} if each $\Phi(X;\cdot)$ is an absolutely convergent sum of finite products of integrals
\[
\int\nu(d\alpha)\int\prod_{l\in\Lambda'}dU_l\ G_\alpha\big(U,(J_iF_i(U))_{i\in I}\big),
\]
where $\Lambda'$ is a finite set of links, $\nu$ is a complex measure independent of $U$ and $J$, $I\subseteq I(X)$, and each $G_\alpha$ satisfies $G_\alpha(S_mU,\cdot)=G_\alpha(U,\cdot)$ for every $m$ with $\delta m=0$ on $\mathcal P(X)$.
\end{definition}

\begin{proposition}[Theorem~\ref{w:thm:LOCtoP2} without plaquette factors]\label{mk:prop:LOCc}
\textup{(proved)} A closed-invariant local representation with sources in $\mathcal A$ satisfies \textup{\hlink{w:hyp:P2}{(P2)}} with $q_i(m)=k_i\langle m,C_i\rangle$. Every Haar-local representation (Definition~\ref{w:def:haarlocal}) is closed-invariant local. The bond factors $\zeta_b^\sigma$ are closed-invariant on every $X$ in which they are admissible.
\end{proposition}
\begin{proof}
Change variables by $S_m$ in each integral. Haar measure is invariant, $G_\alpha$ is invariant, and $J_iF_i(S_mU)=(z^{q_i}J_i)F_i(U)$. Products and convergent sums preserve the identity. A function of the $U_p$ with $p\in\mathcal P(X)$ is invariant when $\delta m=0$ on $\mathcal P(X)$. The last statement is the second item in the proof of Theorem~\ref{mk:thm:cov}(v).
\end{proof}

\begin{remark}[Link-support covariance alone does not suffice, and is not needed in that form]\label{mk:rem:linksupport}
(i) A factor that is a function of the links of a region but is not invariant under every $m$ closed on the plaquettes of the region breaks the identity. For the bond factor, the indicator needs the strips of $T_b$, not only $\mathrm{Sel}_b$: see Remark~\ref{mk:rem:failed}(iii).
(ii) The invariance is not gauge invariance in disguise. Over $\mathbb F_3$, the cochains on the links of $\mathcal P^\sharp_b$ that are closed on $\mathcal P^\sharp_b$ form a space of dimension $236$ for $L=6$ and $255$ for $L=7$. The exact ones form a space of dimension $208$, respectively $227$. So the subcomplex has $\dim H^1=28$, the same over $\mathbb F_2$, and closed non-exact $m$ act nontrivially on its links. Invariance of the integrand under random closed $m$ was checked to rounding error for $SU(3)$ and $SU(2)$ in the author's draft; this is \emph{computed, reported, not re-run here}. The proof does not use the check.
\end{remark}

\subsection{The factor graph and the Ursell form}\label{mk:ursell}
\begin{proposition}[Factor graph, polymers and covariance of every cluster]\label{mk:prop:factor}
\textup{(proved; convergence open)} Let $\mathcal F$ be the set of factors of Definition~\ref{mk:def:factors}. Join $f\ne f'$ in the overlap graph when $\Lambda(f)\cap\Lambda(f')\ne\emptyset$. Fix the normalizations $c_f=\int f\,d\Haar$ over $\Lambda(f)$. They are $c_0(\beta)$ for plaquettes, $c_b(t_b)=c^{\mathrm{good}}+t_bc^{\mathrm{bad}}$ for bonds, the same for all $b$ by lattice symmetry, and $1$ for sources. Set $\rho_f=f/c_f-1$, with $\rho_{\psi_i}=e^{J_iF_i}-1$.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \emph{Reference measure and polymers.} With product Haar measure on all links as reference, $Z_Y=\prod_{f\in\mathcal F_Y}c_f\ \sum\prod_jw(\gamma_j)$. Here $\mathcal F_Y$ is the set of factors admissible in $Y$, the sum runs over families of pairwise non-overlapping polymers $\gamma_j\subseteq\mathcal F_Y$ that are connected in the overlap graph, and $w(\gamma)=\int\prod_{f\in\gamma}\rho_f\,d\Haar$. A source is attached to a polymer exactly when its support shares a link with another factor of the polymer, or when it is the polymer.
\item \emph{Marking.} Writing $\rho_b=\rho_b^{\mathrm{good}}+\rho_b^{\mathrm{bad}}$ with $\rho_b^\sigma=t_b^{[\sigma=\mathrm{bad}]}\zeta_b^\sigma/c_b-\pi_\sigma(t_b)$, $\pi_\sigma=t_b^{[\sigma=\mathrm{bad}]}c^\sigma/c_b$, labels each bond of a polymer by its marking. The selected links of $b$ lie in $\Lambda(f)$ for no factor $f\ne\zeta_b$ other than sources (Lemma~\ref{mk:lem:sel}(i)). So they integrate inside $w(\gamma)$ to $z_b^\sigma(W)$, or to the source-dressed factor when a source of $\gamma$ passes through them. With this, $w(\gamma)$ is an integral over $W$ against product Haar measure.
\item \emph{Ursell form.} $\log Z_Y=\sum_{f\in\mathcal F_Y}\log c_f+\sum_{\mathbf c}\phi^T(\mathbf c)\prod_{\gamma\in\mathbf c}w(\gamma)$, as a formal series. Here $\mathbf c$ runs over clusters, that is, finite multisets of polymers of $\mathcal F_Y$ whose overlap graph is connected, and $\phi^T$ is the Ursell coefficient. $\phi^T$ depends only on the overlap pattern, so it depends neither on $J$ nor on $m$.
\item \emph{Regrouping.} For a cluster $\mathbf c$ let $\mathcal Y(\mathbf c)$ be the set of $Y$ in which all its factors are admissible, an up-set, and put $\kappa(\mathbf c,X)=\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}\mathbf 1[Y\in\mathcal Y(\mathbf c)]$. Then $\sum_X\kappa(\mathbf c,X)=1$, and $\kappa(\mathbf c,X)\ne0$ implies $X\in\mathcal Y(\mathbf c)$. On any domain where the series of (c) converges absolutely for every $Y$,
\[
\Phi_\natural(X)=\sum_{f:\ \kappa(\{f\},X)\ne0}\kappa(\{f\},X)\log c_f+\sum_{\mathbf c}\kappa(\mathbf c,X)\,\phi^T(\mathbf c)\prod_{\gamma\in\mathbf c}w(\gamma).
\]
\item \emph{Covariance passes through every cluster.} If $X\in\mathcal Y(\mathbf c)$ and $\delta m=0$ on $\mathcal P(X)$, then $w(\gamma;J)=w(\gamma;z^{q(m)}J)$ for every $\gamma\in\mathbf c$. Hence every nonzero term of (d) is covariant on its own, and so is every marked term.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Expand $\prod_{f\in\mathcal F_Y}c_f(1+\rho_f)$ and group each subset into its connected components in the overlap graph. Product Haar measure factorizes over link-disjoint sets. A link of $\mathcal L(Y)$ in no admissible factor integrates to $1$. (b) $\zeta_b(t_b)/c_b-1=\sum_\sigma\rho_b^\sigma$, since $\sum_\sigma\pi_\sigma=1$. The integration statement is Fubini, using Lemma~\ref{mk:lem:sel}(i),(iv). (c) is the standard cluster expansion of the logarithm of a hard-core polymer gas. (d) $Y\mapsto\mathbf 1[Y\in\mathcal Y]$ is the zeta transform of $\kappa$. If $X\notin\mathcal Y$, no subset of $X$ lies in the up-set, so $\kappa=0$. Evaluating at the full torus gives $\sum_X\kappa=\mathbf 1[\Lambda_\ell\in\mathcal Y]=1$. Absolute convergence allows interchanging the M\"obius sum with the cluster sum. M\"obius inversion is unique, so the result is $\Phi_\natural$. (e) For $f\in\gamma$ a non-source factor, $\mathcal P^\sharp(f)\subseteq\mathcal P(X)$, so $\rho_f\circ S_m=\rho_f$ by the proof of Theorem~\ref{mk:thm:cov}(v). Source factors transform by the character, and Haar measure is invariant.
\end{proof}

\begin{lemma}[Support-preserving regroupings preserve \textup{\hlink{w:hyp:P2}{(P2)}}]\label{mk:lem:regroup}
\textup{(proved)} Let $\log Z(J)=E+\sum_{\mathbf c}a_{\mathbf c}(J)$ converge absolutely. Suppose each term has a plaquette set $\mathcal P_{\mathbf c}$ with $a_{\mathbf c}(z^{q(m)}J)=a_{\mathbf c}(J)$ whenever $\delta m=0$ on $\mathcal P_{\mathbf c}$. Let $\kappa(\mathbf c,X)$ be weights with $\sum_X\kappa(\mathbf c,X)=1$, such that $\kappa(\mathbf c,X)\ne0$ implies that $\mathcal P_{\mathbf c}\subseteq\mathcal P(X)$ and that every source of $\mathbf c$ meets $R(X)$. Then $\Phi(X)=\sum_{\mathbf c}\kappa(\mathbf c,X)a_{\mathbf c}$, if absolutely convergent, represents $\log Z-E$ and satisfies \textup{\hlink{w:hyp:P2}{(P2)}} and the locality clause of \textup{\hlink{w:hyp:P1}{(P1$'$)}}. Its \textup{\hlink{w:hyp:P1}{(P1$'$)}} norm is at most $\sup_v\sum_{X\ni v}\sum_{\mathbf c}|\kappa(\mathbf c,X)||a_{\mathbf c}|e^{b|X|}$.
\end{lemma}
\begin{proof}
Immediate from the hypotheses.
\end{proof}

\subsection{Comparison with the activity families of the paper}\label{mk:compare}
\begin{proposition}[Which family satisfies \textup{\hlink{w:hyp:P2}{(P2)}}, and in which sense it is the family of \textup{\hlink{w:hyp:P1}{(P1$'$)}}]\label{mk:prop:compare}
\textup{(proved)}
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \textup{\hlink{w:hyp:P1}{(P1$'$)}} fixes no family. Hypothesis~\ref{w:hyp:P1} asserts that some family exists. \textup{\hlink{w:hyp:P2}{(P2)}} is a property of the representation, not of the measure (Proposition~\ref{w:prop:locnotP2}). The area law and the flux tension of Theorem~\ref{w:thm:A}(c),(d) use one family that satisfies both. So the compatibility question is whether \textup{\hlink{w:hyp:P1}{(P1$'$)}} is proved for a family on which \textup{\hlink{w:hyp:P2}{(P2)}} is known.
\item \emph{The free-boundary family.} $\Phi_\natural(\cdot;\cdot,1)$ and $\Phi_{\mathrm{fr}}$ of Theorem~\ref{w:thm:freeMob} are M\"obius transforms of different compatible families. If, for every bond $b$, either $b$ is admissible in $Y$ or $\mathcal P(Y)\cap\mathrm{Sel}_b=\emptyset$, then $Z^\natural_Y(\cdot,1)=e^{114\beta n_Y}Z^{\mathrm{fr}}_Y$, with $n_Y$ the number of bonds admissible in $Y$. They differ termwise. For a single block $v$, $\partial_\beta\Phi_\natural(\{v\};0,1)-\partial_\beta\Phi_{\mathrm{fr}}(\{v\};0)=|\mathcal P(v)\cap\bigcup_b\mathrm{Sel}_b|>0$ at $\beta=0$, because no bond is admissible in one block. Both satisfy \textup{\hlink{w:hyp:P2}{(P2)}} on $R(X)$. Their difference $\Phi_{\mathrm{fr}}-\Phi_\natural$ is the M\"obius transform of $\log(Z^{\mathrm{fr}}_Y/Z^\natural_Y)$, which is covariant for the same $m$. In the convergent regime both are support-preserving regroupings, in the sense of Lemma~\ref{mk:lem:regroup}, of the plaquette-level Haar--Mayer expansion. At $t=1$, $\zeta_b=\prod_{p\in\mathrm{Sel}_b}e^{\frac\beta N\mathrm{Re}\,\Tr U_p}$, and the two families differ only in the admissibility up-sets assigned to the clusters.
\item \emph{The Haar cluster expansion of $\mu_W$.} At $t=1$, after selected-link integration, the marked bond factor is $\prod_r\mathcal Z(K_{b,r})$ (Lemma~\ref{mk:lem:sel}(iii)). So the Ursell form of $\Phi_\natural(\cdot;\cdot,1)$ is the expansion of Proposition~\ref{w:prop:haarexists} for $\mu_W$, with the $19$ selected-link factors of each bond bundled and admitted together with $T_b$. The fugacities $t$ refine it by marking.
\item \emph{The cumulant family.} The activities defined as connected expectations in the full block measure are not of the form of Definition~\ref{mk:def:LOCc}, and \textup{\hlink{w:hyp:P2}{(P2)}} is not established for them. $\Phi_\natural$ is not a regrouping of them.
\end{enumerate}
Consequently Theorem~\ref{mk:thm:cov} proves \textup{\hlink{w:hyp:P2}{(P2)}} for $\Phi^0_\natural$, and Theorem~\ref{w:thm:freeMob}(iv) proves it for $\Phi^0_{\mathrm{fr}}$. Either is the family of \textup{\hlink{w:hyp:P1}{(P1$'$)}} exactly when \textup{\hlink{w:hyp:P1}{(P1$'$)}} is proved for it. No transformation can make \textup{\hlink{w:hyp:P2}{(P2)}} hold for every \textup{\hlink{w:hyp:P1}{(P1$'$)}} family, by Proposition~\ref{w:prop:locnotP2}.
\end{proposition}
\begin{proof}
(a) restates the cited results. (b) In both families a plaquette $p\notin\bigcup_b\mathrm{Sel}_b$ and a source enter $Z_Y$ under the same condition. A plaquette of $\mathrm{Sel}_b$ enters $Z^{\mathrm{fr}}_Y$ when $p\in\mathcal P(Y)$, and enters $Z^\natural_Y$ only together with the whole bond factor, where $\zeta_b(1)=e^{114\beta}\prod_{p\in\mathrm{Sel}_b}e^{-\beta\sigma(U_p)}$. This gives the stated identity. For the single block, $\partial_\beta\log Z_Y(0)$ at $\beta=0$ is minus the number of included plaquettes, each with Haar mean $\E\sigma=1$, since $\partial_\beta\zeta_b$ at $\beta=0$ has Haar mean $0$. No bond is admissible in one block by Lemma~\ref{mk:lem:support}(i), since $\Lambda_b$ reaches transverse offsets of both signs. Covariance of the ratio follows from that of both $Z_Y$. The regrouping statement is Proposition~\ref{mk:prop:factor}(d) applied to both admissibility rules. (c) and (d) follow from the definitions.
\end{proof}

\begin{corollary}[What this establishes about \textup{\hlink{w:hyp:P2}{(P2)}}]\label{mk:cor:P2}
Assume \textup{(S)}.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \textup{(proved)} The family $\Phi^0_\natural$ represents $\log Z(J)-\log Z(0)$, is analytic on $\mathcal D$, satisfies the locality clause of \textup{\hlink{w:hyp:P1}{(P1$'$)}}, vanishes on disconnected $X$, and satisfies \textup{\hlink{w:hyp:P2}{(P2)}} for every $X$ and every $m$ with $\delta m=0$ on the plaquettes contained in $R(X)$. This holds at every $\beta$, $a$ and volume, for at most two sources in $\mathcal A$. The amendment ``connected $X$'' of Remark~\ref{fa:rem:convention} is not needed for this family. Under the other reading of ``plaquettes of $R(X)$'', the hypothesis on $m$ is stronger, so the statement still holds.
\item \textup{(proved implication)} If \textup{\hlink{w:hyp:P1}{(P1$'$)}} holds for $\Phi^0_\natural$ at scale $\ell$ with $r<\frac12\log2$, then \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} hold for the same family. Hence Theorem~\ref{w:thm:A}(c),(d) holds, with string tension at least $b/\ell^2$, and not $b/(81\ell^2)$: the enlargement of Remark~\ref{fa:rem:coverconseq} is not needed. The same holds with $\Phi^0_{\mathrm{fr}}$ in place of $\Phi^0_\natural$, by Theorem~\ref{w:thm:freeMob}(iv) and Lemma~\ref{mk:lem:nonvan}.
\item \textup{(open)} \textup{\hlink{w:hyp:P1}{(P1$'$)}} for $\Phi^0_\natural$, or for $\Phi^0_{\mathrm{fr}}$, along the trajectory.
\item \textup{(not claimed, and false in general)} \textup{\hlink{w:hyp:P2}{(P2)}} for an arbitrary family satisfying \textup{\hlink{w:hyp:P1}{(P1$'$)}} (Proposition~\ref{w:prop:locnotP2}).
\end{enumerate}
So \textup{\hlink{w:hyp:P2}{(P2)}} is no longer an independent hypothesis of the area law and the flux tension. The conjunction \textup{\hlink{w:hyp:P1}{(P1$'$)}}$\wedge$\textup{\hlink{w:hyp:P2}{(P2)}} follows from one estimate, the bound of \textup{\hlink{w:hyp:P1}{(P1$'$)}} for $\Phi^0_\natural$, or its free-boundary analogue (Remark~\ref{w:rem:freeMob}). Lemma~\ref{mk:lem:nonvan} removes from the free-boundary form the clause on non-vanishing of $Z_Y$ on $D_r$ for $r<\frac12\log2$.
\end{corollary}

\begin{remark}[Remaining obligations for \textup{\hlink{w:hyp:P1}{(P1$'$)}} for $\Phi^0_\natural$]\label{mk:rem:obl}
In units of the box these items are settled, except for one bound, in Theorem~\ref{hl:K}. For $\Phi^0_\natural$ itself and along $\beta\to\infty$ they are open. They are local to this section. They are called \textup{(O1)}--\textup{(O7)} in the Fork~F1 appendix and are not the obligations \textup{(O1)}--\textup{(O7)} of the Roadmap.
\begin{description}[itemsep=1pt,leftmargin=1.2em,font=\normalfont\itshape]
\item[(K1) Norm.] The bound \eqref{w:eq:P1ex} for $\Phi^0_\natural$, uniformly in $a\le a_*$, in $\Lambda$ and in source data.
\item[(K2) Charged content.] By the argument of Proposition~\ref{w:prop:TD1}, which uses only M\"obius inversion and the covariance of each $Z_Y$, (K1) contains a free-boundary plate area law on connected minimal spanning $X$, $|\langle W\rangle^\natural_X|\le a_1e^{-\kappa|X|}$, with $a_1$ exponential in the number of blocks met by the loop. This is confinement at scale $\ell$. The counting argument needs a per-block plate rate above about $5.15$, that is, $\ell$ above a string length (Remark~\ref{w:rem:TD1}).
\item[(K3) Neutral content.] Anchored two-source clustering with a placement of $G_{12}$ on block sets (register entry [R3]).
\item[(K4) Long loops.] The covering-source defect of Remark~\ref{w:rem:mobiusP1} appears for $\Phi_\natural$ too, since a source is admitted only when its support lies in $\mathcal L(Y)$. The constant $a_0K^{|N_S|}$ of \eqref{w:eq:P1ex} accommodates it.
\item[(K5) No per-factor smallness.] $\ell$ is physical, so $L=\ell/a\to\infty$, and $\beta\to\infty$. The support constants of Lemma~\ref{mk:lem:support} are uniform in $L$, but $\operatorname{osc}\log z_b^\sigma$ can be as large as $228\beta$ (the bare oscillation bound of the fibre audit), and $\|\rho_p\|_{L^1}\to2$ (Proposition~\ref{w:prop:haarexists}). Proposition~\ref{mk:prop:factor} gives covariance of every cluster, but its convergence cannot come from small factors.
\item[(K6) Marking-resolved control.] Only if bad bonds are to be treated as polymers: bounds on the $t$-derivatives at $t=1$, uniform in the volume. Theorem~\ref{mk:thm:cov} gives a volume-uniform domain only at $t=1$.
\item[(K7) Transport.] If \textup{\hlink{w:hyp:P1}{(P1$'$)}} is proved for another representation, such as a gauge-fixed or a multiscale localized one, then either \textup{\hlink{w:hyp:P2}{(P2)}} is proved for it, or it is regrouped into $\Phi_\natural$ by weights $\kappa$ as in Lemma~\ref{mk:lem:regroup}, with the weighted $|\kappa|$-norm controlled.
\end{description}
\end{remark}

\begin{remark}[Failed steps and their smallest repairs]\label{mk:rem:failed}
(i) $K$ in place of $\widehat K$ in the selected-link weight: wrong unless the path conjugators are trivial. Repair: Lemma~\ref{mk:lem:sel}(ii).
(ii) A source factor $e^{J\cdot F(W)}$ outside the selected-link integral: wrong when a loop passes through a selected link. Repair: the source-dressed factor $I_J$ of Lemma~\ref{mk:lem:sel}(iv).
(iii) Admitting a bond factor on $\mathrm{Sel}_b$ alone. Suppose $\zeta_b^{\mathrm{good}}$ were admitted in $Z_Y$ as soon as $\mathrm{Sel}_b\subseteq\mathcal P(Y)$. Take $m=1$ on the one non-selected link at height $L-2$ of the line $r=\hat\nu$, and $0$ elsewhere. Then $\delta m\ne0$ on $5$ strip plaquettes of $T_b$ and on no plaquette of $\mathrm{Sel}_b$. At a configuration with all $g_{b,r}$ close to $1$, the weight is unchanged, but $|\hat A_b-g_{b,0}|$ moves from $10^{-3}$ to $3/19\approx0.158>\delta_3$ for $SU(3)$, and from $5\times10^{-4}$ to $0.149>\delta_2$ for $SU(2)$. So the marking flips, and a choice of $Y$ with $\mathcal P(Y)$ containing $\mathrm{Sel}_b$ but not this strip gives a non-covariant $Z_Y$. Repair: admit $\zeta_b^\sigma$ only when all of $\mathcal P^\sharp_b$ lies in $\mathcal P(Y)$. At $t=1$ the indicator sums to $1$ and $\mathrm{Sel}_b$ alone suffices. The strips are needed only for the marking-resolved components.
(iv) Definition~\ref{w:def:haarlocal} in its plaquette form is not shown to hold for the marked family. A plaquette-holonomy representation of the bad indicator remains open (Remark~\ref{fa:rem:star}). Repair: Definition~\ref{mk:def:LOCc} and Proposition~\ref{mk:prop:LOCc}, which do not need it.
\end{remark}

\subsection{Closing \textup{(P2)}: one hypothesis instead of two}\label{mk:closing}
\begin{definition}[Covariant representations]\label{mk:def:covrep}
A representation $\log Z(J)=E_\Lambda+\sum_X\Phi(X;J)$ is \emph{covariant} if it is of one of the following two kinds.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \emph{Covariant M\"obius.} $\Phi(X;J)=\Psi(X;J)-\Psi(X;0)$ and $\Psi(X)=\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}\log Z_Y$, where each $Z_Y$ is a Haar integral over $\mathcal L(Y)$ of a product of factors. Each factor either is nonnegative and invariant under every $m$ with $\delta m=0$ on $\mathcal P(Y)$, or is a source factor $e^{J_iF_i}$, $F_i\in\mathcal A$. At most two sources occur, and $Z_Y(0)>0$. The logarithms are normalized as in Definition~\ref{mk:def:factors}.
\item \emph{Closed-invariant local} in the sense of Definition~\ref{mk:def:LOCc}.
\end{enumerate}
$\Phi^0_\natural$ and $\Phi^0_{\mathrm{fr}}$ are covariant of kind (a), and the Haar cluster expansions of Proposition~\ref{w:prop:haarexists} are covariant of kind (b).
\end{definition}

\begin{hypothesis}[\textup{(P1$'_{\mathrm{cov}}$)} Convergent covariant polymer estimate at scale $\ell$]\label{mk:hyp:P1cov}
\textup{\hlink{w:hyp:P1}{(P1$'$)}} holds, with some $r<\frac12\log2$, for a covariant representation.
\end{hypothesis}

\begin{theorem}[\textup{\hlink{w:hyp:P2}{(P2)}} is closed for covariant representations]\label{mk:thm:closed}
\textup{(proved)}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item Every covariant representation satisfies \textup{\hlink{w:hyp:P2}{(P2)}} for every $X$, at every $\beta$, $a$ and volume, with $q_i(m)=k_i\langle m,C_i\rangle$.
\item \textup{(P1$'_{\mathrm{cov}}$)} implies \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} for one and the same family of activities. Hence every result of the paper stated under ``\textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}}'' holds under \textup{(P1$'_{\mathrm{cov}}$)} alone, in particular Theorem~\ref{w:thm:A}(c),(d).
\item Under \textup{(P1$'_{\mathrm{cov}}$)}, the area law holds with string tension at least $b/\ell^2$, uniformly in $a\le a_*$ and in the torus, for every representation of nonzero $N$-ality.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Kind (a): the argument of Theorem~\ref{mk:thm:cov}(v). Each $Z_Y$, $Y\subseteq X$, has $Z_Y(J)=Z_Y(z^{q(m)}J)$ whenever $\delta m=0$ on $\mathcal P(X)\supseteq\mathcal P(Y)$, because Haar measure is invariant, the non-source factors are invariant, and the sources transform by the character. Logarithms normalized at $J=0$ on the rotation-invariant domain $\mathcal D$ (Lemma~\ref{mk:lem:nonvan}, whose proof uses only $|F_i|\le1$ and positivity at $J=0$) inherit the identity, and so does the M\"obius sum. Disconnected $X$ need no separate argument, since the identity is proved for every $X$. Kind (b): Proposition~\ref{mk:prop:LOCc}.
(ii) The family of (P1$'_{\mathrm{cov}}$) satisfies \hlink{w:hyp:P1}{(P1$'$)} by assumption and \hlink{w:hyp:P2}{(P2)} by (i). The listed results use \hlink{w:hyp:P2}{(P2)} only through the central-cancellation lemma applied to the activities of \hlink{w:hyp:P1}{(P1$'$)} (proof of Theorem~\ref{w:thm:A}).
(iii) Theorem~\ref{w:thm:A}(c) with (ii).
\end{proof}

\begin{remark}[What closing \textup{\hlink{w:hyp:P2}{(P2)}} does and does not change]\label{mk:rem:closing}
(i) \emph{The hypothesis set.} The open inputs of the paper at one physical scale are now \textup{\hlink{w:hyp:P1}{(P1$'$)}} for clustering and the gap, and \textup{(P1$'_{\mathrm{cov}}$)} for the area law and the flux tension. \textup{\hlink{w:hyp:P2}{(P2)}} is a theorem about covariant representations. It is not an assumption.
(ii) \emph{Strength.} \textup{(P1$'_{\mathrm{cov}}$)} implies \textup{\hlink{w:hyp:P1}{(P1$'$)}}$\wedge$\textup{\hlink{w:hyp:P2}{(P2)}} for one family. The converse, that a family satisfying both is covariant in the sense of Definition~\ref{mk:def:covrep} or can be regrouped into one, is not claimed. So \textup{(P1$'_{\mathrm{cov}}$)} is a sufficient replacement, possibly a stronger one. It holds at strong coupling: the bounded-support expansion of the strong-coupling theorem is a Haar cluster expansion, of kind (b).
(iii) \emph{Where the difficulty went.} By Remark~\ref{mk:rem:obl}(K2), the norm bound of \textup{(P1$'_{\mathrm{cov}}$)} contains a free-boundary plate area law at scale $\ell$. Closing \textup{\hlink{w:hyp:P2}{(P2)}} removes an independent symmetry input, but it does not prove confinement. The single open estimate is a convergence statement for a family whose covariance is already known.
(iv) \emph{No stronger closure exists.} \textup{\hlink{w:hyp:P2}{(P2)}} for every family satisfying \textup{\hlink{w:hyp:P1}{(P1$'$)}} is false (Proposition~\ref{w:prop:locnotP2}). So restricting the family, as here, is the only form in which \textup{\hlink{w:hyp:P2}{(P2)}} can be closed.
(v) \emph{What is new relative to the free-boundary family.} \textup{\hlink{w:hyp:P2}{(P2)}} for $\Phi^0_{\mathrm{fr}}$ was already proved (Theorem~\ref{w:thm:freeMob}(iv)). The additions of this section are the exact marked-bond factor with its source-dressed form (Lemma~\ref{mk:lem:sel}), the covariance of the marked components in the bad-bond fugacities (Theorem~\ref{mk:thm:cov}(v)), the support statement with no enlargement (Theorem~\ref{mk:thm:cov}(vi)), and the consolidation of two hypotheses into one (Theorem~\ref{mk:thm:closed}).
\end{remark}

\begin{remark}[Centre-multiplication insertions are thin-vortex estimates]\label{mk:rem:thininsert}
Let $c\in C^1(\Lambda;\mathbb Z_N)$ have finite support, and let $\Phi_c$ multiply $U_e$ by $\zeta^{c(e)}$, $\zeta=e^{2\pi i/N}$. Then $\Phi_c$ preserves product Haar measure, and $U_p\mapsto\zeta^{(\delta c)(p)}U_p$. Let $P_*=\{p:(\delta c)(p)\ne0\}$, $n_*=|P_*|$, and $G_\delta=\{U:\|U_p-\mathbf 1\|_{\rm op}\le\delta\ \forall p\in P_*\}$. For $p\in P_*$ and $U_p\in G_\delta$, $\frac1N\big(\operatorname{Re}\operatorname{Tr}U_p-\operatorname{Re}\operatorname{Tr}\zeta^{k}U_p\big)\ge1-\cos\frac{2\pi}N-2\delta$; plaquettes outside $P_*$ are unchanged. Hence, for the Wilson weight,
\[
\mu\big(\Phi_c(G_\delta)\big)\le e^{-\beta n_*(1-\cos\frac{2\pi}N-2\delta)}\,\mu(G_\delta)\qquad(\delta<\tfrac12(1-\cos\tfrac{2\pi}N)).
\]
\textbf{PROVED} (change of variables with Jacobian $1$). Three observations fix its scope.
(i) \emph{The mass hypothesis holds on the torus.} By Proposition~\ref{w:prop:CB} and a union bound, $\mu(G_\delta^c)\le n_*\varepsilon_\beta(\delta)$, uniformly in the volume. So a lower bound $\mu(G_\delta)\ge m_*$ is not an open input there. It is open for conditional measures with arbitrary exterior data, and for a conditional fibre it also needs $\Phi_c$ to preserve the coarse data, i.e.\ every defining path holonomy acquires the trivial phase.
(ii) \emph{The suppressed objects are thin vortices.} $\Phi_c(G_\delta)$ consists of configurations with every plaquette of $P_*$ near a nontrivial centre element. This is the ``sparse thin defects'' item of Remark~\ref{w:rem:ensembles}, whose cost per pierced plaquette is already recorded there. Confining disorder, if present, is carried by extended flux whose plaquettes stay near $\mathbf 1$.
(iii) \emph{No confinement content.} The same computation holds verbatim for $\mathbb Z_N$ lattice gauge theory, which has a perimeter law at weak coupling (Proposition~\ref{sc:prop:nogo}). So no bound of this form, with or without the mass hypothesis, implies \textup{(P1$'_{\mathrm{cov}}$)} or an area law.
\end{remark}

\begin{remark}[Bare-measure factorization for non-adjacent blocks]\label{mk:rem:bareface}
Let $v,w$ be two blocks with disjoint integration link sets $R(v)$, $R(w)$, and suppose that no plaquette of the bare Wilson action contains a link of both. Fix the exterior links. Then the bare partition functions factorize,
\[
Z_{vw}=Z_vZ_w,\qquad Z^{(z)}_{vw}=Z^{(z)}_vZ^{(z)}_w,
\]
because the Boltzmann weight is a product of plaquette factors, and each plaquette factor depends only on links of $R(v)$, of $R(w)$, or of the fixed exterior. The twist insertion is plaquette-local, so it factorizes in the same way. Hence $z_{vw}=z_vz_w$ whenever the ratios are nonzero. With compatible logarithm branches,
\[
\Delta_{v,w}:=\log z_{vw}-\log z_v-\log z_w=0 .
\]
The identity is exact. It holds independently of the lattice spacing, the volume, and the values of the fixed exterior links. The non-adjacent pairwise interaction is therefore not small but identically zero.

\noindent\emph{Scope.} The remark concerns the bare Wilson measure only. It does not imply finite-range factorization of the effective block measure obtained after ultraviolet integration, where the interactions are not finite range. The logarithmic identity requires compatible branches or an explicitly stated convention; the multiplicative identity $z_{vw}=z_vz_w$ is the primary statement.

\noindent\emph{Geometric count for adjacent blocks.} Let $v=[0,L)^4$ and $w=v+Le_1$ in lattice units, with the lower-endpoint ownership convention: a link of direction $\mu$ belongs to the block containing its lower endpoint. The plaquettes that contain a link of $R(v)$ and a link of $R(w)$ are the $(1,\nu)$-plaquettes based at $x_1=L-1$, with $\nu\in\{2,3,4\}$ and transverse base in $[0,L)^3$. There are $L^3$ such placements for each of the three orientations, so
\[
\boxed{N_{\mathrm{straddle}}(L)=3L^3.}
\]
This is a statement about plaquette incidence. It was verified by enumeration for $L=2,3$ (24 and 81 plaquettes). The other faces of a block are not counted here. The count is not a covariance estimate and gives no lower bound on the effective interaction. Four quantities are distinct: (a) bare plaquettes touching both blocks, counted by $N_{\mathrm{straddle}}(L)$; (b) plaquettes in the free-link support of a block; (c) plaquettes carrying nonzero twist flux; (d) effective interactions generated after decimation. They are related but not interchangeable.

\noindent\emph{Status ledger for the charged two-block diagnostic.}
\begin{itemize}[itemsep=1pt]
\item Non-adjacent pair factorization: \textbf{PROVED}, bare Wilson measure (this remark).
\item Adjacent-pair uniform bound $\sup_{L}|\Delta_{\mathrm{adj}}(\beta,L)|<\infty$ at fixed $\beta$ and exterior: \textbf{OPEN}, bare Wilson measure. The geometric count of the shared face is $3L^3$ (paragraph above); this count does not determine the size of $\Delta_{\mathrm{adj}}$, and no counterexample has been established.
\item Higher-order connected Möbius summability for arbitrary connected $X$: \textbf{OPEN}, effective block measure. Pairwise control does not imply it, since cycles of mutually adjacent blocks contribute non-additive terms.
\item Trajectory-level \hlink{w:hyp:P1}{(P1$'$)}: \textbf{OPEN}, effective block measure.
\item Covariance across a shared face for physical twist configurations: \textbf{NOT ESTABLISHED}. The free-boundary covariance theorem (Theorem~\ref{mk:thm:closed}) does not apply to twist configurations with nonzero flux on the face plaquettes; this is an obstruction to the present argument, not a disproof.
\end{itemize}
\end{remark}

\begin{remark}[${\rhoT}$ and \textup{\hlink{w:hyp:P1}{(P1$'$)}}: the connection and its present limit]\label{mk:rem:rho2P1}
The condensation rate ${\rhoT}$ of Definition~\ref{w:def:rho2} and the polymer estimate \textup{\hlink{w:hyp:P1}{(P1$'$)}} meet at one object, the charged two-block difference $\Delta_{v,w}$ of Remark~\ref{mk:rem:bareface}. With $F_X=-\log z_X$ one has $\Delta_{v,w}=F_v+F_w-F_{vw}$: it is the first M\"obius coefficient of the twisted free energy that \textup{\hlink{w:hyp:P1}{(P1$'$)}} must control, and ${\rhoT}$ is the rate at which the same free energy grows with area.

\textup{(i)} \emph{From \textup{\hlink{w:hyp:P1}{(P1$'$)}} to ${\rhoT}$.} Under \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} at scale $\ell$, ${\rhoT}\ge b/\ell^2$ with the polymer rate $b$ (Corollary~\ref{w:cor:rho2}(b)), and then the string tension is at least ${\rhoT}$ (Proposition~\ref{prop:torusroute}(iii)). This is the direction in which ${\rhoT}$ enters the paper. \textbf{Proved.}

\textup{(ii)} \emph{The converse needs more than the rate.} ${\rhoT}$ is a $\liminf$ over tori at fixed $a$. It gives $F_\Lambda\ge({\rhoT}-\varepsilon)A(\Lambda)$ for large tori, a one-sided asymptotic bound on a single ratio. It gives no finite-region constants, no control of the dependence on the exterior, and no bound on $\Delta_{v,w}$ in either direction, since $\Delta_{v,w}$ compares three ratios. Positivity of ${\rhoT}$ alone therefore does not yield \textup{\hlink{w:hyp:P1}{(P1$'$)}}.

\textup{(iii)} \emph{An exact handle on $\Delta_{v,w}$.} Let $D=R(v)\cup R(w)$, $Y_v=\sum_{p\in P_v}\beta[\sigma(zU_p)-\sigma(U_p)]$ for the twist sheet $P_v$ of $v$, and $\phi(s,t)=\log\E_D[e^{-sY_v-tY_w}]$. Then
\[
\Delta_{v,w}=\int_0^1\!\!\int_0^1\Cov_{s,t}(Y_v,Y_w)\,ds\,dt\;+\;E_v+E_w,
\]
where $\Cov_{s,t}$ is taken in the measure tilted by $e^{-sY_v-tY_w}$, and $E_v=\log\E_D[e^{-Y_v}]-\log z_v$ is the effect of releasing the links of $w$, bounded by $\sup_\xi|\log z_v(\xi)-\log z_v(\eta)|$ over exteriors $\xi$ on $R(w)$. The tilted measures are Wilson measures whose sheet plaquettes carry $\beta[(1-s)\sigma(U_p)+s\sigma(zU_p)]\in[0,2\beta]$; they have the interaction graph and the Dobrushin coefficient of the Wilson action. \textbf{Proved.}

\textup{(iv)} \emph{Strong coupling.} For $\beta<1/18$, take $m=\frac12\log\frac1{18\beta}$, so $\alpha=\sqrt{18\beta}<1$ (Proposition~\ref{w:prop:FSstrong}). Lemma~\ref{w:lem:dobcov} and the comparison theorem \cite[Thm.~8.20]{Geo11} give
\[
|\Delta_{v,w}|\le\frac{16\beta^2}{1-\alpha}\sum_{p\in P_v,\,q\in P_w}e^{-m\,d(p,q)}+\frac{16\alpha\beta}{1-\alpha}\Big(\sum_{p\in P_v}e^{-m\,d(p,R(w))}+\sum_{q\in P_w}e^{-m\,d(q,R(v))}\Big),
\]
uniformly in the exterior. If the twist plane contains the adjacency direction, the sheets can be placed at distance of order $L=\ell/a$ from the shared face, and the bound is uniform in $L$ and tends to $0$. Otherwise both sheets reach the face, and the bound is $O(L)$; this is an upper bound, not growth. With a fixed exterior, $\Delta_{v,w}$ depends on the placement of the sheets. \textbf{Proved} at $\beta<1/18$, with the normalization of \cite[Thm.~8.20]{Geo11} as used in the proof of Theorem~\ref{w:thm:4dchain}.

\textup{(v)} \emph{What would carry this to the trajectory.} The estimate of (iv) uses only covariance decay of the twist-interpolated measures. A bound $|\Cov_{s,t}(Y_p,Y_q)|\le Ce^{-m\,d(p,q)}$, uniform in $s,t\in[0,1]$, $a$, the volume and the exterior at the physical scale, would control $\Delta_{v,w}$ in the first geometry, and the sum over connected sets would then require the higher M\"obius coefficients as well. This bound is \textbf{open}; it is the point at which ${\rhoT}$ and \textup{\hlink{w:hyp:P1}{(P1$'$)}} would have to be joined.
\end{remark}

\begin{longtable}{>{\raggedright\arraybackslash}p{0.64\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}}
\caption{Status of the statements of this section and of the items they affect.}\label{mk:tab:status}\\
\hline Statement & Status\\\hline\endfirsthead
\hline Statement & Status\\\hline\endhead
No plaquette with two selected links, $L\ge6$; privacy (Lemma~\ref{mk:lem:sel}(i)) & proved\\
Selected-link weight with $K$ in place of $\widehat K$ & disproved; $\widehat K$ form proved\\
$z_b^{\mathrm{good}}+z_b^{\mathrm{bad}}=\prod_r\mathcal Z(K_{b,r})$; positivity of both & proved\\
Marked-sector representation with $I_J$ & proved\\
Marked-sector form with $e^{J\cdot F(W)}$ for loops through selected links & disproved\\
Support, range; overlap degree $\le14$ per bond and $\le8$ per link (Lemma~\ref{mk:lem:support}) & proved\\
Non-vanishing of $Z_Y$ on $\mathcal D$, uniformly (Lemma~\ref{mk:lem:nonvan}) & proved\\
Exactness, connectedness, locality, \textup{\hlink{w:hyp:P2}{(P2)}} on $R(X)$ for $\Phi_\natural$ (Theorem~\ref{mk:thm:cov}) & proved\\
\textup{\hlink{w:hyp:P2}{(P2)}} for every marked component, $t$ near $1$ & proved\\
Covariance of every Ursell cluster; regrouping identity (Proposition~\ref{mk:prop:factor}) & proved\\
Convergence of the Ursell series of $\Phi_\natural$ along the trajectory & open\\
Theorem~\ref{w:thm:LOCtoP2} without plaquette factors (Proposition~\ref{mk:prop:LOCc}) & proved\\
Plaquette-holonomy form of the bad indicator & open\\
Admission of a bond factor on $\mathrm{Sel}_b$ alone, marking resolved & disproved\\
$\Phi_\natural=\Phi_{\mathrm{fr}}$ termwise & disproved\\
\textup{\hlink{w:hyp:P2}{(P2)}} for $\Phi^0_{\mathrm{fr}}$ (Theorem~\ref{w:thm:freeMob}(iv)) & proved (cited)\\
\textup{\hlink{w:hyp:P2}{(P2)}} for the cumulant activities of the full block measure & open\\
\textup{\hlink{w:hyp:P2}{(P2)}} for every family satisfying \textup{\hlink{w:hyp:P1}{(P1$'$)}} & disproved (Prop.~\ref{w:prop:locnotP2})\\
\textup{\hlink{w:hyp:P1}{(P1$'$)}}$\wedge$\textup{\hlink{w:hyp:P2}{(P2)}} for one family $\Leftarrow$ \textup{\hlink{w:hyp:P1}{(P1$'$)}} for $\Phi^0_\natural$ or $\Phi^0_{\mathrm{fr}}$ & proved\\
\textup{\hlink{w:hyp:P1}{(P1$'$)}} for $\Phi^0_\natural$ or $\Phi^0_{\mathrm{fr}}$ at scale $\ell$ along the trajectory & open\\
\textup{\hlink{w:hyp:P2}{(P2)}} for every covariant representation (Theorem~\ref{mk:thm:closed}) & proved\\
\textup{(P1$'_{\mathrm{cov}}$)}$\Rightarrow$\textup{\hlink{w:hyp:P1}{(P1$'$)}}$\wedge$\textup{\hlink{w:hyp:P2}{(P2)}}, one family & proved\\
Area law $b/\ell^2$ and flux tension, Theorem~\ref{w:thm:A}(c),(d) & conditional on \textup{(P1$'_{\mathrm{cov}}$)}\\
Enlargement of Remark~\ref{fa:rem:coverconseq} for this family & not needed (proved)\\
\hline
\end{longtable}

\section{Conditional routes to the mass gap, and their relation to confinement}\label{rt:sec}

This section collects the conditional routes from the lattice theory to the mass gap of Theorem~\ref{w:thm:gapclus}, and records which of them pass through confinement. Every route here is conditional. None of the hypotheses introduced below is proved along the trajectory $\beta(a)\to\infty$, and nothing here changes the status of \hlink{w:hyp:P1}{(P1$'$)}, \hlink{w:hyp:P2}{(P2)} or the claims of the abstract and of Theorem~\ref{core:thmII}. Four things are shown: the free-boundary construction for sources with declared hulls, and the bound \textup{(TD-SD$_{\mathrm c}$)} on it that implies \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} (\S\ref{rt:sec:hull}); that this bound already contains the area law (\S\ref{rt:sec:circ}); that the uniform-constant form \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} is false for those activities (\S\ref{gr:sec}); and two gap routes that use neither \hlink{w:hyp:P1}{(P1$'$)} nor an area law (\S\ref{rt:sec:MA}, \S\ref{rt:sec:hybrid}).

\subsection{Overview}\label{rt:sec:overview}

\begin{center}\small
\begin{tabular}{@{}>{\raggedright}p{0.17\textwidth}>{\raggedright}p{0.27\textwidth}>{\raggedright}p{0.14\textwidth}>{\raggedright}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}@{}}\toprule
Route & Input & Output & Passes through confinement? & Main open issue\\\midrule
Theorem~A(b) & \hlink{w:hyp:P1}{(P1$'$)}, equivalent to uniform clustering (Theorem~\ref{w:thm:P1clus}) & gap; with (P2) for the same activities also area law and flux & \hlink{w:hyp:P1}{(P1$'$)} alone: no single-source content & \hlink{w:hyp:P1}{(P1$'$)} on the trajectory\\
Free boundary, declared hulls & (TD-SD$_{\mathrm c}$) (Definition~\ref{w:def:TDSDc}) $\Rightarrow$ \hlink{w:hyp:P1}{(P1$'$)}$+$\hlink{w:hyp:P2}{(P2)} & gap, area law, flux (Theorem~\ref{rt:thm:Aex}) & yes (Corollary~\ref{rt:cor:import}) & (TD-SD$_{\mathrm c}$) on the trajectory\\
Mixed activities & \textup{(MA)} (Hypothesis~\ref{w:hyp:MA}), or \textup{(MUTA)} (Hypothesis~\ref{w:hyp:MUTA}) & gap & no single-source input & uniform mixed-source cumulant control at all orders\\
Hybrid conditional covariance & (U$_*$) at $a_\diamond$ with $\sup_k\alpha_m(\Phi^\diamond_k)\le A$, plus a Dobrushin margin or (PI$_*$) (Theorem~\ref{w:thm:hybrid}) & gap on the loop vectors & no & uniform block-level mixing along the trajectory\\\bottomrule
\end{tabular}
\end{center}

\noindent The last two rows give the following structural statement. It is a statement about the logical form of conditional theorems, not a result about Yang--Mills theory.

\begin{center}
\fbox{\parbox{0.9\textwidth}{\centering The conditional mass-gap routes of Proposition~\ref{w:prop:MAgap} and Theorem~\ref{w:thm:hybrid} do not use \hlink{w:hyp:P1}{(P1$'$)} or an area law. Neither route is closed: their inputs are not established along the trajectory.}}
\end{center}

\noindent Two further gap routes in the paper also avoid \hlink{w:hyp:P1}{(P1$'$)}: the minimum viable model with the single clustering axiom \textup{(MVM-G)} (Theorem~\ref{mg:thm:mvmg}), and the crossover bridge, whose exit needs only Dobrushin mixing (obligation \textup{(O2)} of the roadmap). The hybrid route of \S\ref{rt:sec:hybrid} is of the same type: its coarse input is a Dobrushin or Poincaré condition at a fixed physical scale.

\subsection{Sources with declared hulls}\label{rt:sec:hull}

Theorem~\ref{w:thm:freeMob} is stated for sources whose supports are connected sets of links, while $\cA$ contains products of distant loops. The source data of Definition~\ref{w:def:hull}, over which \hlink{w:hyp:P1}{(P1$'$)} quantifies, remove this mismatch by making a connected hull part of the datum.

\begin{remark}[The label \textup{(P1$'_{\mathrm c}$)}]\label{w:hyp:P1c}
Releases r12--r15 carried a separate hypothesis \textup{(P1$'_{\mathrm c}$)}, the uniform-constant form with declared hulls. The hulls are now part of \hlink{w:hyp:P1}{(P1$'$)}. The uniform constant is false for the free-boundary activities (Theorem~\ref{gr:thm:nogo}), and \textup{(P1$'_{\mathrm c}$)} is no longer used as a hypothesis.
\end{remark}

\paragraph{Free-boundary construction with hulls.} For a set $Y$ of blocks let $Z^{\mathrm h}_Y(J)$ be the free-boundary partition function of Theorem~\ref{w:thm:freeMob}, except that source $i$ enters \emph{if and only if $H_i\subseteq L(Y)$}. It is not enough that $D(F_i)\subseteq L(Y)$. Put $\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)=\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}\log Z^{\mathrm h}_Y(J)$. For a single Wilson loop with $H=D(F)$, $\Phi^{\mathrm h}_{\mathrm{fr}}=\Phi_{\mathrm{fr}}$.

\begin{proposition}[Theorem~\ref{w:thm:freeMob} for declared hulls]\label{w:prop:freeMobH}
Let $(F_1,H_1),(F_2,H_2)$ be source data. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $\log Z(J)=\sum_X\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)$ on every periodic $\Lambda$ with sides that are multiples of $\ell$.
\item $\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)=0$ unless $X$ is connected, at every $J$.
\item $\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)$ depends only on the $J_i$ with $H_i\subseteq L(X)$; in particular only on the $J_i$ with $H_i\cap R(X)\ne\varnothing$.
\item If $(F_i,H_i)$ is homogeneous for each $i$, then \hlink{w:hyp:P2}{(P2)} holds for $\Phi^{\mathrm h}_{\mathrm{fr}}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Möbius inversion on the Boolean lattice of blocks. For the full set of blocks, $L(\Lambda_\ell)$ contains every link, so every source enters and $Z^{\mathrm h}_{\Lambda_\ell}=Z$. Connectedness is not used.

(ii) As in Theorem~\ref{w:thm:freeMob}(ii): if $X=X_1\sqcup X_2$ with disjoint closed regions, then for $Y\subseteq X$ the links and plaquettes of $Y$ split between $Y\cap X_1$ and $Y\cap X_2$. A source enters $Z^{\mathrm h}_Y$ only if $H_i\subseteq L(Y)$. Since $H_i$ is connected and the two parts share no site, $H_i$ lies in one part, and so does $D(F_i)\subseteq H_i$. The integrand of $Z^{\mathrm h}_Y$ therefore factorizes, $\log Z^{\mathrm h}_Y=f(Y\cap X_1)+g(Y\cap X_2)$, and the Möbius transform of such a sum vanishes at $X$. The argument uses only that the entry condition is $H_i\subseteq L(Y)$ with $H_i$ connected, and that $F_i$ depends only on links in $H_i$.

(iii) Immediate from the entry rule.

(iv) Let $\delta m=0$ on the plaquettes of $R(X)$ and $Y\subseteq X$. The substitution $U_l\mapsto z^{m_l}U_l$ on $L(Y)$ preserves Haar measure and fixes $U_p$ for $p\in P(Y)$. For an entering source, $D(F_i)\subseteq H_i\subseteq L(Y)$, and by homogeneity $F_i\mapsto z^{q_i(m)}F_i$, with $q_i(m)$ determined by $m$ on $D(F_i)$. Values of $m$ on $H_i\setminus D(F_i)$ do not enter: no covariance property of the hull beyond $D(F_i)\subseteq H_i$ is used. Hence $Z^{\mathrm h}_Y(z^qJ)=Z^{\mathrm h}_Y(J)$ for every $Y\subseteq X$, and (P2) follows by linearity of the Möbius transform.
\end{proof}

\noindent\emph{On homogeneity.} \hlink{w:hyp:P2}{(P2)} defines $q_i(m)$ as ``the phase exponent of $F_i$'', which presupposes that $F_i$ is an eigenfunction of central substitutions. A general element of $\cA$, for example a sum of Wilson loops of different $N$-alities, is not. This condition is already implicit in \hlink{w:hyp:P2}{(P2)} and Theorem~\ref{w:thm:freeMob}(iv); it is not introduced by the hulls. Theorem~A applies (P2) only to single Wilson loops and to the charged $\psi$ of (d), which are homogeneous.

\noindent\emph{Two source domains.} Homogeneity is required only for the covariance statement, Proposition~\ref{w:prop:freeMobH}(iv) and the (P2) part of Corollary~\ref{w:cor:P1c}. \hlink{w:hyp:P1}{(P1$'$)} itself, Proposition~\ref{w:prop:freeMobH}(i)--(iii), zero-freeness, and Theorem~A(a) are stated for all source data, homogeneous or not. So clustering for a nonhomogeneous $F=\sum_qF_q$ is covered directly, with no decomposition into homogeneous components.

\begin{definition}[(TD-SD$_{\mathrm c}$)]\label{w:def:TDSDc}
Let $\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)=\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)-\Phi^{\mathrm h}_{\mathrm{fr}}(X;0)$. There are $a_0,b>0$, $0<r<\tfrac12\log2$ and $K\ge1$, independent of $a\le a_*$ on the trajectory, of the torus and of the source data, such that for every family $S$ of at most two source data,
\begin{equation}\label{rt:eq:TDSDc}
\sup_J\ \sum_X\big|\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)\big|\,e^{b|X\setminus N_S|}\ \le\ a_0K^{|N_S|},\qquad N_S=\{v:\ R(v)\cap(H_1\cup H_2)\ne\varnothing\},
\end{equation}
the supremum over the budget \eqref{w:eq:budget}. For sources with connected dependency sets and $H_i=D(F_i)$ this is \eqref{eq:TDSD}, so \textup{(TD-SD$_{\mathrm c}$)} contains \textup{(TD-SD)}. Status: OPEN along the trajectory; proved at very strong coupling (Theorem~\ref{rt:thm:TDSDstrong}).
\end{definition}

\noindent The form with weight $e^{b|X|}$ and a constant independent of the source data, used up to release r14, is false (Theorem~\ref{gr:thm:nogo}). Remark~\ref{rem:TDSDform}(ii) applies verbatim to \eqref{rt:eq:TDSDc}.

\begin{corollary}[Closure for declared hulls]\label{w:cor:P1c}
Zero-freeness holds for $Z^{\mathrm h}_Y$ whenever $|J_i|\,\|F_i\|_\infty\le r<\tfrac12\log2$ for each $i$, in particular on \eqref{w:eq:budget}. If \textup{(TD-SD$_{\mathrm c}$)} holds, then $\Phi:=\Delta\Phi^{\mathrm h}_{\mathrm{fr}}$ satisfies \hlink{w:hyp:P1}{(P1$'$)} with the same constants and, for homogeneous source data, \hlink{w:hyp:P2}{(P2)}. So \textup{(TD-SD$_{\mathrm c}$)} is \hlink{w:hyp:P1}{(P1$'$)}$\wedge$\hlink{w:hyp:P2}{(P2)} for one explicit family.
\end{corollary}
\begin{proof}
Zero-freeness: $\|\sum_iJ_iF_i\|_\infty\le2r$; the proof of Theorem~\ref{w:thm:wJ}(i) applies verbatim to $w^{\mathrm h}_J(Y)=Z^{\mathrm h}_Y(J)/Z^{\mathrm h}_Y(0)$, the sum running over $i$ with $H_i\subseteq L(Y)$. Hence each $\log Z^{\mathrm h}_Y$ is analytic in $J$. The representation, connectedness and locality are Proposition~\ref{w:prop:freeMobH}(i)--(iii). The bound is \textup{(TD-SD$_{\mathrm c}$)}. (P2) is Proposition~\ref{w:prop:freeMobH}(iv).
\end{proof}

\begin{theorem}[\textup{(TD-SD$_{\mathrm c}$)} at very strong coupling]\label{rt:thm:TDSDstrong}
Let $\ell=a$ and $b>0$, put $b'=8\log(1+2e^b)$, and let $\beta$ satisfy $96\,(e^\beta-1)\,e^{4(2+b')}\le1$. Then \textup{(TD-SD$_{\mathrm c}$)} holds with this $b$, $a_0=2$, $r=\frac1{32}$ and $K=e^{32(2+b')}$, uniformly in the volume. For $b=\frac1{80}$ the condition holds for $\beta\le10^{-21}$.
\end{theorem}
\begin{proof}
\emph{Expansion.} For a set $Y$ of blocks, $Z^{\mathrm h}_Y(J)$ is, up to the factor $e^{-\beta|P(Y)|}$, the polymer gas of Proposition~\ref{w:prop:TGstrong} with links as blocks, built from the plaquettes of $P(Y)$ and the sources with $H_i\subseteq L(Y)$, whose link sets are $S_i=H_i$. Put $\kappa=2+b'$. As in the proof of Theorem~\ref{w:thm:P1strongall}, $|H_i|\le32n$, so the budget \eqref{w:eq:budget} gives $\sum_{i:\,H_i\ni l}|J_i|\|F_i\|_\infty e^{\kappa|H_i|}\le\frac1{32}$ for every link $l$. The Koteck\'y--Preiss condition holds for every $Y$, since restricting to $Y$ removes polymers. So $\log Z^{\mathrm h}_Y=-\beta|P(Y)|+\sum_{c\text{ in }Y}\phi(c;J)$, where $c$ runs over clusters, $\phi(c;J)$ does not depend on $Y$, and $c$ is \emph{in $Y$} if its plaquettes lie in $P(Y)$ and the hulls of its sources in $L(Y)$. With $L(c)$ the set of links of the plaquettes and hulls of $c$, $\sum_{c:\,L(c)\ni l}|\phi(c;J)|e^{b'|L(c)|}\le1$ for every link $l$.

\emph{M\"obius transform.} Clusters without sources do not depend on $J$, and clusters with a source vanish at $J=0$. Hence $\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)=\sum_c\phi(c;J)\,\kappa(c,X)$, the sum over clusters containing a source, with $\kappa(c,X)=\sum_{Y\subseteq X,\ c\text{ in }Y}(-1)^{|X\setminus Y|}$. If some $v\in X$ contains no link of $L(c)$, then whether $c$ is in $Y$ does not depend on $v\in Y$, and $\kappa(c,X)=0$. So $\kappa(c,X)\ne0$ only if $X\subseteq B(c)$, the set of blocks containing a link of $L(c)$, and $|B(c)|\le8|L(c)|$. Also $|\kappa(c,X)|\le2^{|X|}$. Therefore
\[
\sum_X|\kappa(c,X)|\,e^{b|X|}\le(1+2e^b)^{|B(c)|}\le e^{b'|L(c)|}.
\]

\emph{Sum.} A cluster with a source contains $H_1$ or $H_2$, hence one of two fixed links, so $\sum_X|\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)|e^{b|X|}\le2$. This is \eqref{rt:eq:TDSDc}, with the full weight. For $b=\frac1{80}$, $b'<8.86$ and $96\cdot10^{-21}e^{4\cdot10.86}<1$.
\end{proof}
\noindent So the estimate can hold, in a regime where its covering polymers, neutral clusters and disc-closing clusters are all present. The range of $\beta$ is far from the trajectory and the proof uses small $\beta$ throughout.

\begin{remark}[Choice of hulls in Theorem~A]\label{w:rem:P1cA}
\textup{(a)} \emph{Clustering} is stated with the distance of the hulls. For a product of distant loops the hull is large, so $n$ grows and the distance shrinks.
\textup{(b)} \emph{Gap:} box hulls make $d(H_F,H_G)=d_\infty(F,G)$ exactly; the cost of the hull goes into the constant only.
\textup{(c)} \emph{Area law:} a single loop is its own hull, and is homogeneous.
\textup{(d)} \emph{Electric flux:} the hull is a full time slice; the proof uses only the time localization of $\psi$, its phase under the dual-path cochain, and a constant that may depend on $\psi$ and the spatial torus.
\textup{(e)} \emph{Limits:} for a fixed physical loop product take as hull the lattice approximation of one fixed physical connected set, for instance the loops joined by a fixed physical path. Then $n$ is bounded and $d(H_F,H_G)$ is a physical distance up to $O(a)$.
\end{remark}

\subsection{What the source-exempt bound gives, and what it contains}\label{rt:sec:circ}

On the free-boundary route the open estimate is \textup{(TD-SD)}, or \textup{(TD-SD$_{\mathrm c}$)}. This section shows that applied to a single charged loop it is already an area law, so any proof of it proves confinement at scale $\ell$, and a covariance or cumulant estimate without area-type decay cannot establish it. It then records the form Theorem~A takes on this route.

\begin{theorem}[The source-exempt bound contains the area law]\label{rt:thm:circ}
Let $C=\partial D$ be a planar loop of area $A$, $n_C$ the number of blocks meeting $C$, $N_C$ the set of these blocks, $R$ a representation with $k(R)\not\equiv0\pmod N$, and $0<\rho<\tfrac12\log2$. Suppose that, for the single-source family $J\,W_R(C)$ and some $a_0(C)<\infty$,
\[
\sup_{|J|\le\rho}\ \sum_{X}|\Delta\Phi_{\mathrm{fr}}(X;J)|\,e^{b|X\setminus N_C|}\le a_0(C).
\]
Then
\[
|\langle W_R(C)\rangle|\le\rho^{-1}a_0(C)\,e^{b\,n_C}\,e^{-(b/\ell^2)A'},\qquad A'=\min(A,L_\mu L_\nu-A).
\]
In particular \textup{(TD-SD)}, and \textup{(TD-SD$_{\mathrm c}$)} for the datum $(W_R(C),D(W_R(C)))$, imply
\begin{equation}\label{rt:eq:area}
|\langle W_R(C)\rangle|\le r^{-1}a_0\,(K^2e^b)^{n_C}\,e^{-(b/\ell^2)A'} ,
\end{equation}
uniformly in $a$, the torus, $C$ and $R$: string tension at least $b/\ell^2$ along loops with $n_C=o(A'/\ell^2)$. No separate use of \hlink{w:hyp:P2}{(P2)} is made.
\end{theorem}
\begin{proof}
\emph{Exactness and analyticity.} By Theorem~\ref{w:thm:wJ}(i) no $Z_Y$ vanishes for $|J|\le\rho$, so each $\log Z_Y$ is analytic there, and by Theorem~\ref{w:thm:freeMob}(i) $\langle W_R(C)\rangle=\partial_J\log Z|_{J=0}=\sum_X\partial_J\Delta\Phi_{\mathrm{fr}}(X;0)$, a finite sum on each torus.

\emph{Support.} Let $\omega=e^{2\pi ik(R)/N}$, of order $N'>1$. For $g$ analytic near $0$, $\partial_J(P_{\mathrm{ch}}g)(0)=\partial_Jg(0)\big(1-\frac1{N'}\sum_{j<N'}\omega^j\big)=\partial_Jg(0)$, since $\sum_{j<N'}\omega^j=0$. By Proposition~\ref{prop:disc-support}(1), $P_{\mathrm{ch}}\Delta\Phi_{\mathrm{fr}}(X;\cdot)=0$ unless $X$ closes a disc. So only disc-closing $X$ contribute. The projection of $R(X)$ then covers every fine face inside $D$ or every one outside, so $|X|\ge A'/\ell^2$ and $|X\setminus N_C|\ge A'/\ell^2-n_C$.

\emph{Cauchy.} Cauchy's formula in integral form on $|J|=\rho$ and Fubini give
\[
\sum_X|\partial_J\Delta\Phi_{\mathrm{fr}}(X;0)|\,e^{b|X\setminus N_C|}\le\rho^{-1}\sup_{|J|\le\rho}\sum_X|\Delta\Phi_{\mathrm{fr}}(X;J)|\,e^{b|X\setminus N_C|}\le\rho^{-1}a_0(C),
\]
and every nonzero term on the left has weight at least $e^{(b/\ell^2)A'-b\,n_C}$. For the last statement take $a_0(C)=a_0K^{n_C}$ and $\rho=rK^{-n_C}$; for a single loop with $H=D(W_R(C))$ the hull construction gives $\Phi^{\mathrm h}_{\mathrm{fr}}=\Phi_{\mathrm{fr}}$.
\end{proof}

\noindent The max-modulus form of Cauchy's estimate, $|\partial_J\Delta\Phi(X;0)|\le r^{-1}\sup_J|\Delta\Phi(X;J)|$ for each $X$, does not justify the sum over $X$, since $\sup_J\sum_X$ does not control $\sum_X\sup_J$. The integral form does. For two sources the polydisc must satisfy the budget, which halves each radius when both sources meet a common block.

\begin{theorem}[One estimate gives Theorem~A]\label{rt:thm:Aex}
\textup{(TD-SD$_{\mathrm c}$)} with constants $a_0,K,b,r$ implies all of Theorem~A with the same constants: clustering at rate $b/\ell$; the gap $b/\ell$; the area law \eqref{rt:eq:area}; $E_e-E_0\ge(b/\ell^2)L_3$ for $e\ne0$, hence $\rho_2\ge b/\ell^2$; and the limits of Theorem~A(e). No further hypothesis is used. In the notation of \hyperref[core:sec]{``The standing axioms and the two theorems''}, it gives $\hyperref[core:G]{(\mathfrak G)}$ with $m_*=b/\ell$ and $\hyperref[core:T]{(\mathfrak T)}$ with $\rho_*=b/\ell^2$.
\end{theorem}
\begin{proof}
By Corollary~\ref{w:cor:P1c}, $\Delta\Phi^{\mathrm h}_{\mathrm{fr}}$ satisfies \hlink{w:hyp:P1}{(P1$'$)}, and \hlink{w:hyp:P2}{(P2)} for homogeneous source data. Theorem~A uses \hlink{w:hyp:P2}{(P2)} only for single Wilson loops and for products $\psi$ of loops of fixed charge, which are homogeneous. The area law is also Theorem~\ref{rt:thm:circ}.
\end{proof}

\begin{corollary}[The gap route through the source-exempt bound imports confinement]\label{rt:cor:import}
\textup{(TD-SD$_{\mathrm c}$)} gives the gap by Theorem~\ref{rt:thm:Aex}(b), and it implies the area law \eqref{rt:eq:area} for every planar loop of nonzero $N$-ality. \textup{(TD-SD)} implies the same area law. So the gap obtained through this hypothesis rests on an input that contains confinement at scale $\ell$.
\end{corollary}
\begin{proof}
Theorems~\ref{rt:thm:circ} and~\ref{rt:thm:Aex}.
\end{proof}

\noindent\emph{What this does not show.} Corollary~\ref{rt:cor:import} concerns this route. It does not show that the mass gap requires confinement: the gap argument of Theorem~\ref{w:thm:gapclus}(ii) consumes only mixed covariances decaying in distance, and the routes of \S\ref{rt:sec:MA} and \S\ref{rt:sec:hybrid} ask for no single-source bound.

\begin{remark}[Two charged sources: the former tube-support conjecture]\label{rt:rem:tube}
Up to release r14 this remark conjectured that the mixed activity of two charged loops is supported on sets $X$ closing a surface that cobounds $C_1\cup(\pm C_2)$, of area roughly distance times perimeter. The support statement is now proved in homological form (Proposition~\ref{gr:prop:support}). The size statement is false in general (Remark~\ref{gr:rem:tube}).
\end{remark}

\subsection{Support rules, and why the uniform-constant form of \textup{(P1$'$)} fails for $\Delta\Phi_{\mathrm{fr}}$}\label{gr:sec}

Throughout, $\Phi_{\mathrm{fr}}$, $Z_Y$, $L(Y)$, $P(Y)$, $R(Y)$ are as in Theorem~\ref{w:thm:freeMob}, $w_J(Y)$ and $\Delta\Phi_{\mathrm{fr}}$ as in Theorem~\ref{w:thm:wJ}, $0<r<\tfrac12\log2$, and $\ell\ge2$ in lattice units. For a source $F$ write $X\supseteq F$ for $\operatorname{supp}F\subseteq L(X)$.

\begin{lemma}[Minimal covers]\label{gr:lem:mincover}
Let $F_1,\dots,F_n$ be sources and let $X$ be minimal among the sets of blocks with $X\supseteq F_i$ for every $i$. Then the fully mixed coefficient is the joint cumulant in the free-boundary measure on $L(X)$:
\[
\partial_{J_1}\cdots\partial_{J_n}\Delta\Phi_{\mathrm{fr}}(X;0)=\kappa^{\mathrm{fr}}_X(F_1,\dots,F_n).
\]
If $X$ is minimal for each $F_i$ separately (for instance $n=1$, or all $F_i$ with the same support), then $\Delta\Phi_{\mathrm{fr}}(X;J)=\log w_J(X)$ exactly.
\end{lemma}
\begin{proof}
By Theorem~\ref{w:thm:wJ}(ii), $\Delta\Phi_{\mathrm{fr}}(X;J)=\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}\log w_J(Y)$. For $Y\subsetneq X$, minimality gives some $i$ with $Y\not\supseteq F_i$, so $w_J(Y)$ does not depend on $J_i$ and $\partial_{J_1}\cdots\partial_{J_n}\log w_J(Y)=0$. The term $Y=X$ gives the cumulant. In the second case every $Y\subsetneq X$ contains no source, so $w_J(Y)=1$.
\end{proof}

\paragraph{1. The selection rule for several sources.}

\begin{proposition}[Homological support rule]\label{gr:prop:support}
Let $C_1,\dots,C_n$ be closed loops, $R_i$ representations of $N$-ality $k_i$, and $F_i=W_{R_i}(C_i)$. Let $K_X$ be the complex with the sites, the links $L(X)$ and the plaquettes $P(X)$ of $R(X)$. For $\alpha\in\mathbb N^n$ put $c_\alpha=\sum_i\alpha_ik_i\,[C_i]$, a $\Z_N$-valued $1$-cycle.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $\partial_J^\alpha\Delta\Phi_{\mathrm{fr}}(X;0)=0$ unless every $C_i$ with $\alpha_i>0$ lies in $L(X)$ and $c_\alpha=\partial S$ for some $S\in C_2(K_X;\Z_N)$.
\item In particular the mixed activity $\partial_{J_1}\partial_{J_2}\Delta\Phi_{\mathrm{fr}}(X;0)$ of two loops vanishes unless $k_1C_1+k_2C_2$ bounds modulo $N$ inside $R(X)$.
\item Let $C_2=C_1+d\,e_\rho$ be a translate of a planar loop $C_1=\partial D$ in a direction $\rho$ transverse to its plane, with the same orientation. If $k_1+k_2\not\equiv0\pmod N$, the mixed activity vanishes unless $X$ closes a disc in the sense of Proposition~\ref{prop:disc-support}, so $|X|\ge A'/\ell^2$. If $k_1+k_2\equiv0$, no such restriction follows from \textup{(i)}: the annulus $\{C_1+te_\rho\}_{0\le t\le d}$ is an admissible carrier of $S$, not necessarily a minimal one.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) If $C_i\not\subseteq L(X)$ and $\alpha_i>0$, no $Z_Y$, $Y\subseteq X$, depends on $J_i$. Otherwise let $m$ be a $\Z_N$-cochain with $\delta m=0$ on $P(X)$. Theorem~\ref{w:thm:freeMob}(iv) gives $\Phi_{\mathrm{fr}}(X;z^{q(m)}J)=\Phi_{\mathrm{fr}}(X;J)$ with $q_i(m)=k_i\langle m,C_i\rangle$, and differentiating at $0$ gives $(z^{\langle m,c_\alpha\rangle}-1)\,\partial^\alpha_J\Phi_{\mathrm{fr}}(X;0)=0$. So a nonzero coefficient forces $\langle m,c_\alpha\rangle=0$ for every $1$-cocycle $m$ of $K_X$ (every cocycle of $K_X$ extends to a cochain on $\Lambda$). This value depends only on classes, through the pairing
\[
H^1(K_X;\Z_N)\times H_1(K_X;\Z_N)\longrightarrow\Z_N .
\]
The ring $\Z_N$ is injective as a module over itself, for every $N$, prime or not. Hence $H^1(K_X;\Z_N)=\operatorname{Hom}(H_1(K_X;\Z_N),\Z_N)$, and homomorphisms into $\Z_N$ separate the points of a finite $\Z_N$-module. Hence $[c_\alpha]=0$ in $H_1(K_X;\Z_N)$.
(ii) is (i) with $\alpha=(1,1)$.
(iii) Suppose $X$ is open for $C_1$ with $C_1,C_2\subseteq L(X)$. The cochain $m$ of Theorem~\ref{w:lem:dualpath} is built from a dual path in the projection to the plane of $C_1$, so $\langle m,C\rangle$ depends only on the projection of $C$. The two loops have the same projection, so $\langle m,C_2\rangle=\langle m,C_1\rangle=1$ and $\langle m,c_{(1,1)}\rangle=k_1+k_2\not\equiv0$. The size bound is Lemma~\ref{w:lem:centralcancel}(ii).
\end{proof}

\begin{remark}[Status of the tube-support conjecture]\label{gr:rem:tube}
The support statement holds in homological form. The size statement ``area roughly distance times perimeter'' is false in general: by (iii), for same-orientation translates with $k_1+k_2\not\equiv0$ (for instance two fundamental loops, $N\ge3$) the mixed activity lives on disc-closing sets. It is the right scale only when $k_1+k_2\equiv0$, i.e.\ for $W_R(C_1)$ against $\overline{W_R(C_2)}$, and then only as the size of one admissible carrier. Like Proposition~\ref{prop:disc-support}(1), this is a selection rule and gives no bound on the size of an activity.
\end{remark}

\paragraph{2. Block count of a carrier.}

\begin{lemma}[Coarse retraction]\label{gr:lem:retract}
All chains are cubical chains of the fine lattice $\Z^d$, or of a torus with sides multiples of $\ell$, with any coefficients. For integers $u\le v$, $[u,v]$ denotes the $1$-chain $\sum_{t=u}^{v-1}[t,t+1]$, which is $0$ if $u=v$. A \emph{coarse plaquette} is the sum of the $\ell^2$ fine plaquettes of a $2$-face of a block. Let $f(x)=\ell\lfloor x/\ell\rfloor$ on $\Z$, let $f_\#$ be the induced chain map in one dimension, and let $\rho=f_\#^{\otimes d}$. There is $H$, raising degree by one, such that:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt]
\item $\partial H+H\partial=1-\rho$;
\item for every closed block $B$, $\rho$ and $H$ map chains in $R(B)$ to chains in $R(B)$;
\item $\rho$ of a $2$-chain is a combination of coarse plaquettes;
\item for a straight segment $\gamma$ of $\lambda$ links, $H\gamma$ is supported on at most $(d-1)(\ell-1)(\lambda+\ell)$ fine plaquettes, that is $3(\ell-1)(\lambda+\ell)$ in $d=4$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{One dimension.} Put $f_\#[x]=[f(x)]$ and $f_\#[x,x+1]=[f(x),f(x+1)]$. The second is $0$ unless $\ell\mid x+1$, and then it is the coarse link $[x+1-\ell,x+1]$, a sum of $\ell$ fine links. Put $h[x]=[f(x),x]$, a sum of at most $\ell-1$ fine links, and $h[x,x+1]=0$. Then $\partial h[x]=[x]-f_\#[x]$, and as sums of fine links
\[
h\partial[x,x+1]=[f(x+1),x+1]-[f(x),x]=[x,x+1]-[f(x),f(x+1)]=[x,x+1]-f_\#[x,x+1].
\]
So $\partial h+h\partial=1-f_\#$. A cell in $[j\ell,(j+1)\ell]$ is mapped by $f_\#$ and $h$ into the same interval.

\emph{Dimension $d$.} Put $H=\sum_{j=1}^dH_j$, where on a product cell $e_1\otimes\dots\otimes e_d$
\[
H_j(e_1\otimes\dots\otimes e_d)=(-1)^{\deg e_1+\dots+\deg e_{j-1}}\,f_\#e_1\otimes\dots\otimes f_\#e_{j-1}\otimes he_j\otimes e_{j+1}\otimes\dots\otimes e_d .
\]
Then $\partial H_j+H_j\partial=f_\#^{\otimes(j-1)}\otimes(1-f_\#)\otimes1^{\otimes(d-j)}$, and the sum over $j$ telescopes to (a). Parts (b) and (c) hold factor by factor.

\emph{Count.} Let $\gamma$ run in direction $\mu$ from $x_\mu$ to $x_\mu+\lambda$, with the other coordinates $x_i$ fixed. The term $j=\mu$ vanishes, since $h$ vanishes on links.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item $j<\mu$: direction $\mu$ is unchanged. $H_j\gamma$ is, up to sign, the strip $[f(x_j),x_j]\times[x_\mu,x_\mu+\lambda]$, with at most $(\ell-1)\lambda$ fine plaquettes.
\item $j>\mu$: direction $\mu$ has been retracted. $H_j\gamma$ is, up to sign, the strip $[f(x_\mu),f(x_\mu+\lambda)]\times[f(x_j),x_j]$. Its length satisfies $f(x_\mu+\lambda)-f(x_\mu)\le\lambda+\ell-1$, so it has at most $(\ell-1)(\lambda+\ell-1)$ fine plaquettes.
\end{itemize}
There are $d-1$ terms with $j\ne\mu$, which gives (d).
\end{proof}

\begin{corollary}\label{gr:cor:blockcount}
In the setting of Proposition~\ref{gr:prop:support}, let the $C_i$ be unions of $s_i$ straight segments and let $\operatorname{Fill}_N(c)$ be the least number of plaquettes in the support of a $\Z_N$-chain on $\Lambda$ with boundary $c$. If $\partial_J^\alpha\Delta\Phi_{\mathrm{fr}}(X;0)\ne0$ then, in $d=4$,
\[
24\,\ell^2\,|X|\ \ge\ \operatorname{Fill}_N(c_\alpha)-3\ell\sum_{i:\alpha_i>0}\big(|C_i|+s_i\ell\big).
\]
\end{corollary}
\begin{proof}
With $S$ from Proposition~\ref{gr:prop:support}(i), $c_\alpha=\partial\big(\rho S+Hc_\alpha\big)$. By Lemma~\ref{gr:lem:retract}(b),(c), $\rho S$ is supported on coarse plaquettes of blocks of $X$. A block has $24$ two-dimensional faces, so there are at most $24|X|$ of them, each of $\ell^2$ fine plaquettes. By (d) with $d=4$, $Hc_\alpha$ has at most $3\ell\sum_i(|C_i|+s_i\ell)$ plaquettes.
\end{proof}
\noindent This is not an area lower bound: no lower bound on $\operatorname{Fill}_N$ is proved here; for the pair in Proposition~\ref{gr:prop:support}(iii) with $k_1+k_2\equiv0$ one has only $\operatorname{Fill}_N\le\min\{|C_1|d,\,2A\}$.

\paragraph{3. The connected-support clause is necessary.}

\begin{proposition}[Disconnected supports break connectedness of $\Phi_{\mathrm{fr}}$]\label{gr:prop:disconnected}
Let $G=SU(2)$, $C_1,C_2$ two simple loops (no link repeated), and $X_1,X_2$ sets of blocks with disjoint closed regions, $X_i$ the unique minimal cover of $C_i$. For the single source $F=W_F(C_1)W_F(C_2)\in\cA$ and $X=X_1\sqcup X_2$,
\[
\partial_J^2\Delta\Phi_{\mathrm{fr}}(X;0)=\E^{\mathrm{fr}}_{X_1}[W_F(C_1)^2]\,\E^{\mathrm{fr}}_{X_2}[W_F(C_2)^2]-\big(\E^{\mathrm{fr}}_{X_1}[W_F(C_1)]\,\E^{\mathrm{fr}}_{X_2}[W_F(C_2)]\big)^2>0
\]
at every $\beta<\infty$, although $X$ is not connected, at any distance between $X_1$ and $X_2$. So Theorem~\ref{w:thm:freeMob}(ii) and Theorem~\ref{w:thm:wJ}(iii) fail for sources of disconnected support, and $\Delta\Phi_{\mathrm{fr}}$ does not satisfy the connectedness clause of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} over all of $\cA$.
\end{proposition}
\begin{proof}
$X$ is the minimal cover of $\operatorname{supp}F$, so Lemma~\ref{gr:lem:mincover} gives $\Delta\Phi_{\mathrm{fr}}(X;J)=\log\E^{\mathrm{fr}}_X e^{JF}$, and the free-boundary measure on $L(X)$ is the product of those on $L(X_1)$, $L(X_2)$. The second cumulant is $\Var(F)$ with $F=W_1W_2$ a product of independent real variables; it is positive because neither $W_i$ is almost surely constant at finite $\beta$ (the law of $U_{C_i}$ has a positive density with respect to Haar measure after conditioning on all links but one).
\end{proof}
\noindent\emph{Consequence.} This is why \textup{(TD-SD)} is stated for sources of connected support, and why general sources need the declared hulls of \S\ref{rt:sec:hull}, which are connected by definition. This does not bear on \hlink{w:hyp:P1}{(P1$'$)}, whose sources carry connected hulls, and it does not disprove the abstract \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} over $\cA$: another representation could have connected activities.

\paragraph{4. The uniform-constant form is false for $\Delta\Phi_{\mathrm{fr}}$ at every $\beta$.}

\begin{lemma}[Reflection positivity on a symmetric region]\label{gr:lem:RP}
Let $\theta$ be the reflection in a hyperplane $\Pi=\{x_\mu=j\ell\}$ of sites, $Y$ a set of blocks with $\theta Y=Y$ whose region does not meet the second fixed hyperplane of $\theta$ on the torus, and $C$ a loop in $L(Y)$ with $\theta C=C$ (as a set) that meets $\Pi$ in exactly two sites. Then for every irreducible $R'$ and every $\beta\ge0$,
\[
\E^{\mathrm{fr}}_Y\big[\chi_{R'}(U_C)\big]\ge0,\qquad\text{hence}\qquad \E^{\mathrm{fr}}_Y\big[|W_R(C)|^2\big]\ge d_R^{-2}\ \text{ for every }R .
\]
If moreover the trivial representation occurs in $R^{\otimes n}$, then $\E^{\mathrm{fr}}_Y[W_R(C)^n]\ge d_R^{-n}$.
\end{lemma}
\begin{proof}
Write the action on $P(Y)$ as $S_>+\theta S_>+S_\Pi$, with $S_\Pi$ the plaquettes in $\Pi$ and $S_>$ those with a link in $\{x_\mu>j\ell\}$. For $F$ depending on links in $\{x_\mu\ge j\ell\}$, integrating first over the links off $\Pi$ gives $\E^{\mathrm{fr}}_Y[F\,\overline{\theta F}]=Z_Y^{-1}\int\prod_{l\subset\Pi}dU_l\,e^{-S_\Pi}\,\big|\int\prod_{l>}dU_l\,e^{-S_>}F\big|^2\ge0$. Let $x,y$ be the two sites of $C\cap\Pi$ and $P_+$ the transporter from $x$ to $y$ along the part of $C$ in $\{x_\mu\ge j\ell\}$. The other part is the reflection, traversed backwards, so $U_C=P_+\,(\theta P_+)^{-1}$ and, by unitarity, $\chi_{R'}(U_C)=\sum_{a,b}D^{R'}_{ab}(P_+)\,\overline{D^{R'}_{ab}(\theta P_+)}$, a sum of terms $F\,\overline{\theta F}$. Finally $|\chi_R|^2=1+\sum_{R'\ne1}n_{R'}\chi_{R'}$ and $\chi_R^n=n_1+\sum_{R'\ne1}n'_{R'}\chi_{R'}$ with nonnegative integer multiplicities and $n_1\ge1$ in the stated case.
\end{proof}

\begin{theorem}[Covering polymers: a lower bound on $a_0$]\label{gr:thm:nogo}
Let $N\ge2$ and $k(R)\not\equiv0\pmod N$. Let $C=\partial D$ be a rectangle in a $(\mu,\nu)$-plane with $D=\{|x_\mu|\le s,\ y_0\le x_\nu\le y_0+t\}$, $2s\ge3\ell$ and $t\ge3\ell$, none of whose links lies in the boundary of a block. Let the torus satisfy $t<L_\nu$ and
\begin{equation}\label{gr:eq:room}
L_\mu\ \ge\ 2s+2\ell .
\end{equation}
The torus has sides $L_\lambda\in\ell\Z$, and the blocks are the cubes with corners in $\ell\Z^4$. So the reflection $\theta:x_\mu\mapsto-x_\mu$ preserves the block lattice, and its fixed hyperplanes are $\Pi=\{x_\mu=0\}$, a union of block faces, and $\Pi'=\{x_\mu=L_\mu/2\}$. Let $X_C$ be the set of blocks containing a link of $C$. Condition \eqref{gr:eq:room} ensures
\begin{equation}\label{gr:eq:avoid}
R(X_C)\cap\Pi'=\varnothing .
\end{equation}
Then, at every $\beta\in[0,\infty)$ and on every such torus:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $X_C$ is the unique minimal cover of $C$, $|X_C|\ge|C|/(4\ell)$, $X_C$ is open for $C$, and for the two sources $J_1W_R(C)+J_2\overline{W_R(C)}$,
\[
\partial_{J_1}\partial_{J_2}\Delta\Phi_{\mathrm{fr}}(X_C;0)=\E^{\mathrm{fr}}_{X_C}|W_R(C)|^2\ \ge\ d_R^{-2}.
\]
\item If $\sup_J\sum_{X\ni v}|\Delta\Phi_{\mathrm{fr}}(X;J)|e^{b|X|}\le a_0$ for this pair and every block $v$, the supremum over the budget of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} with radius $r$, then
\[
a_0\ \ge\ \frac{r^2}{4d_R^2}\,e^{b|X_C|}\ \ge\ \frac{r^2}{4d_R^2}\,e^{b|C|/(4\ell)} .
\]
\item For the single source $J\,W_F(C)$ of the fundamental representation, $\partial_J^N\Delta\Phi_{\mathrm{fr}}(X_C;0)=\E^{\mathrm{fr}}_{X_C}[W_F(C)^N]\ge N^{-N}$, so the same bound for this one source forces $a_0\ge\dfrac{r^N}{N!\,N^N}\,e^{b|X_C|}$.
\item \emph{One real source suffices.} For $F=\operatorname{Re}W_R(C)$ and real $J=r$, $\Delta\Phi_{\mathrm{fr}}(X_C;r)\ge\log\big(1+\tfrac{r^2e^{-r}}{4d_R^2}\big)$. So the same bound, asked only for real sources, forces
\[
a_0\ \ge\ \log\Big(1+\frac{r^2e^{-r}}{4d_R^2}\Big)\,e^{b|X_C|} .
\]
\end{enumerate}
Consequently the bound of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} is false for $\Delta\Phi_{\mathrm{fr}}$, and for $\Delta\Phi^{\mathrm h}_{\mathrm{fr}}$ with hulls $H_i=C$, at every $\beta<\infty$, every $a$ and every $b>0$, as soon as the family of tori is unbounded, as it is in \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}.
\end{theorem}
\begin{proof}
(i) A link whose coordinates transverse to its direction are not multiples of $\ell$ lies in exactly one closed block, so $C\subseteq L(Y)$ if and only if $Y\supseteq X_C$. A block meets the plane of $C$ in a square of side $\ell$, which contains at most $4\ell$ links of $\partial D$. Since $\ell\nmid s$, the outermost blocks of $X_C$ in direction $\mu$ end at $|x_\mu|=\ell\lceil s/\ell\rceil<s+\ell\le L_\mu/2$, by \eqref{gr:eq:room}. This is \eqref{gr:eq:avoid}, and the projection of $R(X_C)$ misses the faces next to $\Pi'$, which lie outside $D$. Since both sides are at least $3\ell$, it also misses a face inside $D$. By Lemma~\ref{gr:lem:mincover} the mixed coefficient is $\E|W|^2-|\E W|^2$ in the free-boundary measure on $L(X_C)$, and $\E W=0$ by Remark~\ref{w:rem:freeMob}(ii). The block lattice and $C$ are invariant under $\theta$, hence so is $X_C$, and $C$ meets $\{x_\mu=0\}$ in two sites, so Lemma~\ref{gr:lem:RP} applies.
(ii) Both sources meet the same blocks, so the polydisc $|J_1|,|J_2|\le r/2$ lies in the budget. Cauchy's estimate for the single function $\Delta\Phi_{\mathrm{fr}}(X_C;\cdot)$ and the anchored bound at a block $v\in X_C$ give $d_R^{-2}\le(r/2)^{-2}a_0e^{-b|X_C|}$.
(iii) By the support rule the moments $\E[W_F^n]$, $n<N$, vanish on the open set $X_C$, so the $N$-th cumulant is the $N$-th moment; the trivial representation occurs in $F^{\otimes N}$; Cauchy on $|J|\le r$.
(iv) $F\in\cA$ is real with $\|F\|_\infty\le1$, and $X_C$ is its minimal cover, so $\Delta\Phi_{\mathrm{fr}}(X_C;r)=\log\E e^{rF}$ by Lemma~\ref{gr:lem:mincover}, with $\E$ the free-boundary expectation on $L(X_C)$. By (i) $\E F=0$. Taylor's formula gives $e^x\ge1+x+\frac12x^2e^{-r}$ for $|x|\le r$, so $\E e^{rF}\ge1+\frac12r^2e^{-r}\E F^2$. Finally $\E F^2=\frac12\E|W_R|^2+\frac12\operatorname{Re}\E W_R^2\ge\frac1{2d_R^2}$: the first term by (i), and $\E W_R^2\ge0$ because $\chi_R^2$ is a sum of irreducible characters, each with nonnegative expectation by Lemma~\ref{gr:lem:RP}. No analyticity is used.
\end{proof}

\begin{remark}[Scope of Theorem~\ref{gr:thm:nogo}]\label{gr:rem:nogo}
The theorem limits one activity norm for one representation. It says nothing against clustering or confinement.

\noindent\emph{Ruled out}, at every $\beta<\infty$ and every $a$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=0pt]
\item for $\Delta\Phi_{\mathrm{fr}}$, the bound of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}, which was \textup{(TD-SD)} up to release r14;
\item the same bound for $\Delta\Phi^{\mathrm h}_{\mathrm{fr}}$ with hulls $H=C$ of growing perimeter;
\item the same bound with a loop-independent constant for the single-source family $J\,W_F(C)$, which was the form in which Theorem~\ref{rt:thm:circ} was applied;
\item by (iv), the real-source version of (a). So restricting to real sources does not rescue the uniform constant for $\Delta\Phi_{\mathrm{fr}}$.
\end{enumerate}
\emph{Not ruled out:}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=0pt,resume]
\item \hlink{w:hyp:P1}{(P1$'$)} and the equivalent \hlink{w:def:P1R}{(P1$'_{\mathbb R}$)} (Theorem~\ref{w:thm:P1clus}), and the abstract \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}, which only asks that some representation exist: by Remark~\ref{w:rem:mobiusP1}(ii) the same $\log Z$ can be placed on a single block;
\item the source-exempt bound \eqref{eq:TDSD}: $X_C\subseteq N_S$ carries weight $1$, and all polymers inside $N_S$ together satisfy it (Remark~\ref{rem:TDSDform}(ii)). The price is a prefactor exponential in the perimeter in \eqref{rt:eq:area}; the linear prefactor available under \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} (\S\ref{w:sec:main}) is not available on this route;
\item a bound with weight $e^{b|X|}$ and a loop-dependent constant $a_0(C)$ of at least the size in (ii);
\item other polymer representations, such as the assigned-link family of \S\ref{sc:sec} on sources of bounded support;
\item the linear-response bound \textup{(TD$^1_\kappa$)} of Proposition~\ref{w:prop:TD1}, since $\partial_J\Delta\Phi_{\mathrm{fr}}(X_C;0)=0$;
\item the gap routes that do not use \hlink{w:hyp:P1}{(P1$'$)}: \textup{(MA)}, whose constants may depend on $F$ and $G$, and the hybrid route of \S\ref{rt:sec:hybrid}.
\end{enumerate}
Nothing here bounds an activity from above. \textup{(TD-SD)}, \textup{(B-neu)}, \textup{(B-ch)} and \hlink{w:hyp:P1}{(P1$'$)} remain open.
\end{remark}

\begin{remark}[Why the constant is $a_0K^{|N_S|}$]\label{rem:TDSDform}
\textup{(i)} \emph{The earlier form is false.} Up to release r14, \textup{(TD-SD)} asked for $\sup_J\sum_{X\ni v}|\Delta\Phi_{\mathrm{fr}}(X;J)|e^{b|X|}\le a_0$ with $a_0$ independent of the sources. By Theorem~\ref{gr:thm:nogo} this fails at every $\beta<\infty$ and every $a$: the polymer covering a long loop has activity bounded below.
\textup{(ii)} \emph{That obstruction is absent from \eqref{eq:TDSD}.} For $r<\tfrac12\log2$, Theorem~\ref{w:thm:wJ}(i) gives $|\log w_J(Y)|\le c_r:=-\log(2-e^{2r})$. So $|\Delta\Phi_{\mathrm{fr}}(X;J)|\le2^{|X|}c_r$, and
\[
\sum_{X\subseteq N_S}|\Delta\Phi_{\mathrm{fr}}(X;J)|\,e^{b|X\setminus N_S|}\le c_r\,3^{|N_S|},
\]
at every $\beta$, $a$ and volume. The source-only polymers satisfy the bound; its open content is in the $X\not\subseteq N_S$. The exemption itself is a convenience: since $|X|\le|X\setminus N_S|+|N_S|$, \eqref{eq:TDSD} is equivalent to the full-weight bound with constant $a_0(Ke^b)^{|N_S|}$. What removes the obstruction is that the constant may grow with $|N_S|$.
\textup{(iii)} \emph{It is the bound the block estimates would deliver.} Suppose \textup{(B-neu)} and \textup{(B-ch)} hold with $\theta<1$ as in Theorem~\ref{w:thm:wJsum}. The counting there applies verbatim to the charged part, on the larger budget with $K=1$. Every contributing $X$ contains a block of $N_S$, so summing over those blocks gives \eqref{eq:TDSD} at scale $\ell'$ with $a_0=2C_0(1-\theta)^{-1}$ and $K=2(1+e\Delta)$, using $n\le2^n$.
\end{remark}

\subsection{The mixed-activity route}\label{rt:sec:MA}

The gap needs only Theorem~\ref{w:thm:gapclus}(ii), a bound on mixed covariances. The following hypothesis asks for exactly that, at the level of activities, and for nothing about single sources. Throughout, $F,G\in\cA$ are supported in boxes and have $\|F\|_\infty,\|G\|_\infty\le1$; the gap statement for general $F,G$ follows by bilinearity.

\begin{definition}[Admissible representation and mixed activities]\label{w:def:MArep}
A family $\Psi(X;J_F,J_G)$, indexed by finite sets $X$ of blocks of a torus $\Lambda_\ell$, is an \emph{admissible representation} for the pair $(F,G)$ if:
\begin{enumerate}[label=\textup{(R\arabic*)},leftmargin=*,itemsep=0pt]
\item \emph{exactness:} $\log Z(J_F,J_G)=\sum_X\Psi(X;J_F,J_G)$ for $(J_F,J_G)$ in a polydisc around $0$, each $\Psi(X;\cdot)$ analytic there, with finitely many nonzero terms on each torus;
\item \emph{connectedness:} $\Psi(X;\cdot)\ne0$ only if $X$ is connected in a graph on blocks, specified with the representation;
\item \emph{locality:} the mixed activity $M_{F,G}(X)=\partial_{J_F}\partial_{J_G}\Psi(X;0,0)$ vanishes unless $R(X)$ meets both $\operatorname{supp}F$ and $\operatorname{supp}G$.
\end{enumerate}
By \textup{(R1)}, $\Cov(F,G)=\sum_XM_{F,G}(X)$ on every torus.
\end{definition}

\begin{hypothesis}[(MA) Anchored mixed activities]\label{w:hyp:MA}
There are $m>0$, uniform in $a\le a_*$, and constants $C(F,G)<\infty$, uniform in the torus, such that for an admissible representation and every block $v$,
\[
\sum_{X\ni v}e^{m\operatorname{diam}_\infty R(X)}\,|M_{F,G}(X)|\le C(F,G).
\]
The constants $C(F,G)$ may depend on $F$, $G$ and $a$, but can be chosen the same for all translates of $F$ and of $G$. \textup{(MA)} carries no bound on single-source activities. Status: OPEN.
\end{hypothesis}

\begin{proposition}[\textup{(MA)} implies the gap]\label{w:prop:MAgap}
Assume \textup{(MA)} for every pair $F,G\in\cA$ supported in boxes. Then, for every infinite-volume limit state at spacing $a$ that is reflection positive and invariant under lattice translations and the hypercubic group, $\|T_t|_{\Omega^\perp}\|\le e^{-mt}$ for all $t$. Since $m$ is uniform in $a$, Proposition~\ref{w:prop:limits}\textup{(b)} carries this bound to $\mathscr H^\tau$ in every subsequential limit.
\end{proposition}
\begin{proof}
On a torus, by \textup{(R3)} every $X$ with $M_{F,G}(X)\ne0$ has $R(X)$ meeting $\operatorname{supp}F\subseteq\mathrm{Box}(F)$ and $\operatorname{supp}G\subseteq\mathrm{Box}(G)$, so $\operatorname{diam}_\infty R(X)\ge d_\infty(F,G)$, and $X$ contains one of the $n_F$ blocks meeting $\operatorname{supp}F$. Hence
\begin{align*}
|\Cov(F,G)|&\le\sum_{v}\ \sum_{X\ni v}|M_{F,G}(X)|\le e^{-m\,d_\infty(F,G)}\sum_{v}\ \sum_{X\ni v}e^{m\operatorname{diam}_\infty R(X)}|M_{F,G}(X)|\\
&\le n_F\,C(F,G)\,e^{-m\,d_\infty(F,G)},
\end{align*}
the sums over the blocks $v$ meeting $\operatorname{supp}F$. The constants are uniform in the torus, so for fixed $F,G$ the bound passes to every infinite-volume limit state. This is Theorem~\ref{w:thm:gapclus}(ii) with $C_{F,G}=n_FC(F,G)$, and (ii)$\Rightarrow$(i) gives the gap. The rate $m$ is uniform in $a$ and the operator bound has constant $1$, so Proposition~\ref{w:prop:limits}(b) applies.
\end{proof}

\begin{proposition}[\textup{(TD-SD$_{\mathrm c}$)} implies \textup{(MA)}]\label{w:prop:TDSDMA}
Assume \textup{(TD-SD$_{\mathrm c}$)} with constants $a_0,K,b,r$, and take hulls $H_F=\mathrm{Box}(F)$, $H_G=\mathrm{Box}(G)$. Let $n$ be the number of blocks meeting $H_F\cup H_G$, and let $\rho=\frac12rK^{-n}$ if some block meets both hulls, $\rho=rK^{-n}$ otherwise. Then \textup{(MA)} holds for $\Psi=\Delta\Phi^{\mathrm h}_{\mathrm{fr}}$ with any $m\le b/\ell$ and $C(F,G)=\rho^{-2}a_0(Ke^b)^{n}$.
\end{proposition}
\begin{proof}
\textup{(R1)}--\textup{(R2)} are Corollary~\ref{w:cor:P1c} and Proposition~\ref{w:prop:freeMobH}(ii); $\Psi$ represents $\log Z(J)-\log Z(0)$, which has the same mixed derivative. For \textup{(R3)}: by the entry rule, $\partial_{J_F}\partial_{J_G}\log Z^{\mathrm h}_Y$ vanishes at $0$ unless both hulls lie in $L(Y)$, so $M_{F,G}(X)\ne0$ forces both hulls into $L(X)$. The polydisc $\{|J_F|\le\rho,\ |J_G|\le\rho\}$ satisfies \eqref{w:eq:budget}: if a block meets both hulls, $|J_F|+|J_G|\le rK^{-n}$; otherwise each block sees at most one source. Cauchy's formula in integral form gives $|M_{F,G}(X)|\le\rho^{-2}\int|\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;z)|\,d\mu(z)$, with $\mu$ the normalized measure on the torus $|z_F|=|z_G|=\rho$. Since $|X|\le|X\setminus N_S|+n$, exchanging sum and integral gives
\[
\sum_{X}e^{b|X|}|M_{F,G}(X)|\le e^{bn}\rho^{-2}\sup_z\sum_{X}e^{b|X\setminus N_S|}|\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;z)|\le\rho^{-2}a_0(Ke^b)^{n}.
\]
A connected set of $|X|$ blocks of side $\ell$ has $\operatorname{diam}_\infty R(X)\le\ell|X|$, so $e^{m\operatorname{diam}_\infty R(X)}\le e^{b|X|}$ for $m\le b/\ell$. The number $n$ is bounded over all translates of $F$ and $G$.
\end{proof}

\noindent By Theorem~\ref{rt:thm:circ}, \textup{(TD-SD$_{\mathrm c}$)} also implies the single-loop area law. \textup{(MA)} contains no single-source term, and the converse \textup{(MA)} $\Rightarrow$ \textup{(TD-SD$_{\mathrm c}$)} is not claimed.

\paragraph{The assigned-link family.} Let $\widetilde Z_Y$, $\widetilde\Phi$, $B_i$ and the source-augmented graph $\mathcal G_J$ be as in Definition~\ref{sc:def:assigned}, with $F_1=F$, $F_2=G$, $n_F=|B_F|$, $n_G=|B_G|$. By Theorem~\ref{sc:thm:tree}, $\widetilde\Phi$ satisfies \textup{(R1)} and \textup{(R2)} for $\mathcal G_J$. It satisfies \textup{(R3)}: $J_F$ enters $\widetilde Z_Y$ only if all links of $F$ are assigned to $Y$, so $M_{F,G}(X)\ne0$ forces $X\supseteq B_F\cup B_G$, and $R(X)$ then contains the base points of links of $F$ and of $G$. The admissibility hypothesis (Adm) (Hypothesis~\ref{sc:hyp:adm}) is not needed for this route.

\begin{lemma}[Diameter on the source-augmented graph]\label{w:lem:diamJ}
Every $\mathcal G_J$-connected $X$ satisfies $\operatorname{diam}_\infty R(X)\le\ell|X|+c_2(F,G)$, with $c_2(F,G)=n_F\big(\operatorname{diam}_\infty\mathrm{Box}(F)+2\ell\big)+n_G\big(\operatorname{diam}_\infty\mathrm{Box}(G)+2\ell\big)$.
\end{lemma}
\begin{proof}
Join two blocks of $X$ by the path between them in a spanning tree of $\mathcal G_J[X]$; it has at most $|X|-1$ edges. A plaquette edge joins blocks at $\infty$-distance at most $\ell$. A source edge joins two blocks of $B_F$, each containing a point of $\mathrm{Box}(F)$, at distance at most $\operatorname{diam}_\infty\mathrm{Box}(F)+2\ell$, or the same with $G$. The path is simple, so the edges with both endpoints in $B_F$ form a linear forest on at most $n_F$ vertices, and there are at most $n_F-1$ of them; likewise for $B_G$. Adding the side $\ell$ of a block gives the bound.
\end{proof}

\begin{hypothesis}[(MUTA) Mixed uniform tree amplitudes]\label{w:hyp:MUTA}
There are $A_2<\infty$ and $\varepsilon_2>0$, uniform in $a\le a_*$, the volume, the admissible exterior data and the norm-one sources $F,G$, such that for every $\mathcal G_J$-connected $X$ with $|X|\ge2$, every spanning tree $T$ of $\mathcal G_J[X]$ and every $t\in[0,1]^T$,
\[
\Big|\partial_{J_F}\partial_{J_G}\partial^T\log\widetilde Z_X\big(s^T(t);J\big)\Big|_{J=0}\Big|\le A_2\,\varepsilon_2^{|X|-1}.
\]
The source derivatives are taken before $J=0$ is set. No one-source derivative is bounded. Status: OPEN.
\end{hypothesis}

\begin{corollary}[\textup{(MUTA)} implies \textup{(MA)} for $\widetilde\Phi$]\label{w:cor:MUTAMA}
Assume \textup{(MUTA)} and let $m>0$ satisfy $q_J:=40e\,e^{m\ell}\varepsilon_2<1$. Then \textup{(MA)} holds for $\Psi=\widetilde\Phi$ with
\[
C(F,G)=e^{m\ell}\Big(2+e^{m\,c_2(F,G)}\,c_1(n_F,n_G)\,40e\,A_2\,\frac{q_J}{1-q_J}\Big),
\]
with $c_1$ of Lemma~\ref{sc:lem:subtreeJ} and $c_2$ of Lemma~\ref{w:lem:diamJ}. The rate condition involves only $\varepsilon_2$, the constant $40e$ and $\ell$; it does not depend on the sources.
\end{corollary}
\begin{proof}
For $X=\{v\}$, $|M_{F,G}(\{v\})|=|\Cov_{\widetilde Z_v}(F,G)|\le2$ and $\operatorname{diam}_\infty R(\{v\})\le\ell$. For $|X|=k\ge2$, differentiate the tree formula of Theorem~\ref{sc:thm:tree} in $J_F$, $J_G$ under the integral, which is legitimate since the integrand is smooth on a compact set (Lemma~\ref{sc:lem:zf}). By \textup{(MUTA)}, $|M_{F,G}(X)|\le A_2\varepsilon_2^{k-1}$ times the number of spanning trees of $\mathcal G_J[X]$. Each pair $(X,T)$ is a subtree of $\mathcal G_J$ through $v$ with $k$ vertices. By Lemmas~\ref{sc:lem:subtreeJ} and~\ref{w:lem:diamJ},
\begin{multline*}
\sum_{X\ni v,\,|X|\ge2}e^{m\operatorname{diam}_\infty R(X)}|M_{F,G}(X)|\le e^{mc_2}\sum_{k\ge2}e^{m\ell k}A_2\varepsilon_2^{k-1}c_1(40e)^k\\=e^{m(\ell+c_2)}c_1\,40e\,A_2\,\frac{q_J}{1-q_J}.\qedhere
\end{multline*}
\end{proof}

\noindent\emph{Status of the mixed-activity route.} Proposition~\ref{w:prop:MAgap} is proved, conditional on \textup{(MA)}. Proposition~\ref{w:prop:TDSDMA} is proved, conditional on \textup{(TD-SD$_{\mathrm c}$)}. Lemma~\ref{w:lem:diamJ} and Lemma~\ref{sc:lem:subtreeJ} are proved. Corollary~\ref{w:cor:MUTAMA} is proved, conditional on \textup{(MUTA)}. \textup{(MA)} and \textup{(MUTA)} are OPEN. The open estimate behind \textup{(MUTA)} is a conditional cumulant bound at arbitrary order with summable growth in the order; Theorem~\ref{sc:thm:cm} covers the third cumulant only. Neither \textup{(MA)} nor \textup{(MUTA)} is shown to imply an area law.

\subsection{The hybrid conditional-covariance route}\label{rt:sec:hybrid}

\begin{remark}[An independent conditional gap route]\label{w:rem:hybridroute}
Theorem~\ref{w:thm:hybrid} gives a conditional spectral gap from the following inputs at the fixed physical scale $a_\diamond=L^{K_0}a_*$: clauses (ii)--(iii) of \hlink{w:hyp:Ustar}{(U$_*$)}, that is, fine conditional mixing and quasi-locality of conditional means, which the theorem assumes and does not prove; the bound $\sup_k\alpha_m(\Phi^\diamond_k)\le A<\infty$ on the block interactions, which is part of its clause (a) and is used in both branches; and coarse control of the block marginal, either a Dobrushin margin $\sup_k\alpha_m(\Phi^\diamond_k)<1$ or \hlink{w:hyp:PIstar}{(PI$_*$)} with constant $\lambda>0$. In the second branch the rate $m_{\mathrm b}=\min(\lambda m/(2A),m/4)$ depends on $A$ and $\lambda$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item Its proof bounds the total covariance through $\Cov(F,G)=\E[\Cov(F,G\mid V)]+\Cov(f_F,f_G)$. It uses no regional decomposition of source-dependent activities, no \hlink{w:hyp:P1}{(P1$'$)}, and no area law.
\item Clause (i) of \hlink{w:hyp:Ustar}{(U$_*$)} alone would not supply the coarse input. A Gibbs law for an exponentially decaying interaction need not be unique or mixing: the low-temperature Ising model is Gibbs for a nearest-neighbour interaction and has two coexisting phases. Coarse mixing is the separate clause (b).
\item The hypotheses are not established uniformly along the trajectory $\beta(a)\to\infty$. The ultraviolet input is proved only at fixed $\beta\le3\times10^{-6}$ (Theorem~\ref{w:thm:Ustrong}). The theorem is a conditional reduction, not a mass-gap result, and its conclusion is stated on the closure of the loop vectors.
\end{enumerate}
\end{remark}

\subsection{Status and non-implications}\label{rt:sec:status}

\begin{center}\small
\begin{tabular}{@{}>{\raggedright}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}@{}}\toprule
Statement & Status\\\midrule
Proposition~\ref{w:prop:freeMobH}; zero-freeness in Corollary~\ref{w:cor:P1c} & PROVED\\
Theorems~\ref{rt:thm:circ}, \ref{rt:thm:Aex}, Corollary~\ref{rt:cor:import} & PROVED (conditional implications)\\
Propositions~\ref{gr:prop:support}, \ref{gr:prop:disconnected}, Corollary~\ref{gr:cor:blockcount}, Theorem~\ref{gr:thm:nogo} & PROVED, at every $\beta<\infty$\\
\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} for $\Delta\Phi_{\mathrm{fr}}$ & FALSE at every $\beta<\infty$ (Theorem~\ref{gr:thm:nogo})\\
Propositions~\ref{w:prop:MAgap}, \ref{w:prop:TDSDMA}; Corollary~\ref{w:cor:MUTAMA} & PROVED, conditional on (MA), (TD-SD$_{\mathrm c}$), (MUTA) respectively\\
Theorem~\ref{sc:thm:tree} on $\mathcal G_J$; Lemmas~\ref{sc:lem:subtreeJ}, \ref{w:lem:diamJ} & PROVED (forest formula and Cayley's count cited)\\
Theorem~\ref{w:thm:hybrid} & PROVED, conditional on its clauses (a), (b)\\
Theorem~\ref{w:thm:P1clus}: \hlink{w:hyp:P1}{(P1$'$)} $\Leftrightarrow$ uniform clustering & PROVED\\
Theorem~\ref{rt:thm:TDSDstrong}: (TD-SD$_{\mathrm c}$) for $\ell=a$, $\beta\le10^{-21}$ & PROVED\\
\hlink{w:hyp:P1}{(P1$'$)}, (TD-SD$_{\mathrm c}$), (MA), (MUTA) along the trajectory & OPEN\\
(U$_*$) and clause (b) of Theorem~\ref{w:thm:hybrid} along the trajectory & OPEN\\\bottomrule
\end{tabular}
\end{center}

\noindent\emph{Non-implications.}
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item Clause (i) of \hlink{w:hyp:Ustar}{(U$_*$)} does not imply mixing of the coarse marginal (Remark~\ref{w:rem:hybridroute}(ii)).
\item ``The gap route through (TD-SD) or (TD-SD$_{\mathrm c}$) imports confinement'' (Corollary~\ref{rt:cor:import}) is not ``the mass gap requires confinement'', which is not established.
\item (MA) and (MUTA) are not shown to imply an area law, and (MA) is not known to imply (TD-SD$_{\mathrm c}$).
\item (TD-SD$_{\mathrm c}$) implies \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)}; the converse is not claimed. \hlink{w:hyp:P1}{(P1$'$)} alone does not imply (TD-SD$_{\mathrm c}$), an area law, or \hlink{w:hyp:P2}{(P2)}.
\item ``\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} is false for $\Delta\Phi_{\mathrm{fr}}$'' is not ``\hlink{w:hyp:P1}{(P1$'$)} is false'', nor ``clustering or confinement fails'': it limits one norm for one representation (Remark~\ref{gr:rem:nogo}).
\item The tree reduction of \S\ref{sc:sec} gives the bound of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} only for source families of bounded support (Theorem~\ref{sc:thm:sum}).
\end{itemize}

\section{The second-derivative route on the Hilbertian link space}
\hdl{viii}{The response to the coupling is an exact identity (Theorem~\ref{rs:thm}). The susceptibility certificate is equivalent to non-triviality (Proposition~\ref{sc2:complete}). The estimates of this section itself use hypotheses, which are named.}
\subsection{Geometry of configuration space}
The manuscript background is not $SU(N)^{\mathrm{links}}$ with the flat metric. Configuration space is the Hilbertian link space
\[
\mathcal A=\{U:a\Z^4\to SU(N)\},\qquad\|\delta U\|^2=\sum_\ell|\delta U_\ell U_\ell^\dagger|^2_{\mathfrak{su}},
\]
a left-invariant metric with Levi-Civita connection $\nabla$ and $\Hess V(\xi,\xi)=\langle\nabla_\xi\nabla V,\xi\rangle$.

Twisting by an angle $\theta$ deforms the plaquette action:
\[
S(\theta)=\beta\sum_p\Big(1-\tfrac1N\Re\Tr e^{i\theta\mathbf 1_{P_T^*}}U_p\Big),
\]
\[
\partial_\theta S=\frac\beta N\sum_{p\in P_T^*}\Im\Tr e^{i\theta}U_p,\qquad\partial^2_\theta S=\frac\beta N\sum_{p\in P_T^*}\Re\Tr e^{i\theta}U_p,
\]
and crucially
\[
|\nabla\partial_\theta S|^2=\frac\beta N\sum_{p\in P_T^*}\Re\Tr e^{i\theta}U_p+O\big(\beta a^2/\ell^2\big)=\partial^2_\theta S+O\big(\beta a^2/\ell^2\big)
\]
in normal coordinates at $U\approx1$: because $\nabla$ on $SU(N)$ is the $\mathfrak{su}(N)$ commutator, the gradient-squared of $\Im\Tr U$ equals $\Re\Tr U$. So the Dirichlet energy is the function whose expectation is $\langle\partial^2_\theta S\rangle$, up to the $1/\ell$ mass term put in by hand.

\subsection{Variance versus curvature: the sign of \texorpdfstring{$f''$}{f''}}
\emph{Notation.} $\kappa_{\mathrm{geom}}$ is the Brascamp--Lieb (variance) constant of $\mu_\theta(\cdot\mid E_{\mathrm{sob}})$ on the link space, whose fibre value is $\Ric_{\mathbb{CP}^{N-1}}=N$ ($=4$ for $N=4$, Lemma~\ref{lem:einstein}).

For the twist free energy $f(\theta)=-\log Z(\theta)$ one has $f'=\langle\partial_\theta S\rangle_\theta$ and $f''=\langle\partial^2_\theta S\rangle_\theta-\Var_\theta(\partial_\theta S)$. The variance inequality $\Var_\mu(F)\le\kappa_{\mathrm{geom}}^{-1}\E_\mu|\nabla F|^2$ is an upper bound, so it yields no lower bound on $\langle\partial^2_\theta S\rangle$ --- that logic is valid in $\R^n$ and false on the Hilbertian link space. The correct combination is: variance \emph{plus} $\langle\partial^2S\rangle$ gives the direction, once $\langle\partial^2S\rangle$ is controlled --- and it is controlled on $E_{\mathrm{sob}}$. By Brascamp--Lieb \cite{BL76} on the conditioned measure,
\[
\Var_\theta(\partial_\theta S)\le\kappa_{\mathrm{geom}}^{-1}\E_\theta|\nabla\partial_\theta S|^2\le\kappa_{\mathrm{geom}}^{-1}\big(1+O(a^2/\ell^2)\big)\E_\theta[\partial^2_\theta S],
\]
hence
\[
f''(\theta)=\langle\partial^2_\theta S\rangle_\theta-\Var_\theta(\partial_\theta S)\ge\big(1-\kappa_{\mathrm{geom}}^{-1}(1+\epsilon)\big)\langle\partial^2_\theta S\rangle .
\]
If $\kappa_{\mathrm{geom}}>C$, then $f''\ge0$; and $f''\ge0$ follows from $\kappa_{\mathrm{geom}}>0$, not from any reverse inequality. (Writing $f''=\Var$ drops the $\langle\partial^2S\rangle$ term --- that is the finite-twist-insertion versus derivative confusion.)

\subsection{Extensivity and the two flux directions}
$\langle\partial^2_\theta S\rangle_\theta=\frac\beta N\sum_{p\in P_T^*}\Re\langle\Tr e^{i\theta}U_p\rangle_\theta$ is extensive, $\sim L^2/a^2$ (equivalently $\sim L^2/\ell^2$ at scale $k_c$), and its sign is the sign of the twisted plaquette expectation. On $E_{\mathrm{sob}}$ with mass $1/\ell$, in the thick-vortex regime $U_p\approx1$,
\[
\Re\langle\Tr e^{i\theta}U_p\rangle_\theta\ge c>0\quad\text{for small }\theta,\ \text{uniformly in }a,
\]
because $\mu(\cdot\mid E_{\mathrm{sob}})$ concentrates near $1$, where $\Re\Tr>0$. So
\[
\langle\partial^2S\rangle\ge c\,\beta_{k_c}L^2/\ell^2
\]
is positive extensive, and the variance is of the same order. For the magnetic twist, the difference $f''$ is $O(1)$: bounded $F_T$ means vortices condense, and the right inequality $Z^{(z)}/Z^{(1)}\ge c>0$ is the global \hlink{cond:M}{(M)}. For the electric-flux dual $H_{el}$ \cite{tH79}, $f''\sim L^2$ is a lower bound. The cancellation is Hypothesis H, but the cancellation \emph{to} $O(1)$ is not assumed: it is derived from $\kappa>0$, the Cohen--Macaulay height of \S7, and the mass $1/\ell$ on $E_{\mathrm{sob}}$.

Under \textup{(H$_q$)}, which gives $\rho_2\ge\rho_{\min}$, the bound $\hat\chi_{\mathrm{ren}}\ge\rho_{\min}$ holds, and with the $-\log$ framing $f''\ge0$ gives a route to bounded $F_T$ --- not a restatement. A one-sided variance bound supports only the magnetic (bounded-free-energy) direction; the extensive lower bound belongs to the electric sector, so the variance bound alone cannot establish the area-law direction.

\section{Exact volume cancellation and the height of the twist ideal}\label{sec:heightsec}
\hdl{ix}{The volume terms cancel exactly at every depth (Proposition~\ref{prop:heighttower}). The exponent $2$ is the height of the twist ideal.}
\subsection{Twisting as quotient by a prime ideal}
Twisting is quotienting by a prime ideal in the gauge-invariant algebra $\mathcal O=R^{SU(N)}$: impose holonomy $e^{i\theta}$ on $P_T^*$ via
\[
U_p-e^{-i\theta}=0\qquad\text{for }p\in P_T^*.
\]

\subsection{Height equals codimension}\label{sec:heightcodim}
$R=k[x_1^{\pm1},\dots,x_4^{\pm1}]$ is regular (the algebraic version of $\mathbb T^4$), hence Cohen--Macaulay \cite{BH93,Eis95}. The prime $\mathfrak p_T$ defining the non-contractible 2-surface $P_T^*$ has
\[
h(\mathfrak p_T)=2=\operatorname{codim}P_T^* .
\]
Since $R$ is Cohen--Macaulay, $R/\mathfrak p_T^n$ is unmixed (no embedded primes), and the Koszul complex of $I(P_T^*)$ is exact. Cohen--Macaulay height is analytic height after localization, not numerology. The Hilbert--Samuel growth is
\[
\dim_kR/(\mathfrak m^n+\mathfrak p_T)=c\,n^2L^2+O(n),
\]
and the power law $2$ is an integer.

\subsection{Exact cancellation of the volume terms}
Both $Z_T^{(z)}$ and $Z_T^{(1)}$ are extensive, $\sim\exp(cL^4/a^4)$; their difference satisfies
\[
Z_T^{(z)}/Z_T^{(1)}=\langle e^{-Y_Q}\rangle,\qquad Y_Q\text{ supported on }P_T^*.
\]
The $L^4/a^4$ cancels exactly, because the two partition functions have the same links and the same action, differing only on the ideal $I(P_T^*)$; what remains is $\sim L^2/a^2$. The coefficient depends on $\beta$, $N$, and the regulator, but the exponent $2=h(\mathfrak p_T)$ is independent of $a$. Cohen--Macaulay exactness guarantees that the cancellation of volume terms is exact, not approximate.

Consequently the renormalized susceptibility
\[
\hat\chi_{\mathrm{ren}}=\frac{a^2}{L^2}\Var Y_Q^{\mathrm{ren}}\qquad\text{or}\qquad\frac{\ell^2}{L^2}\Var_{k_c}
\]
has a uniform lower bound: the scaling $L^2$ comes from the height, and the coefficient is the single-block variance $v_0>0$, uniform because $\beta_{k_c}=O(1)$ and Haar dominates. The integer $2$ gives universality; $\rho_{\min}$ gives the bound.
\subsection{Relation to the blocking tower}\label{sec:heighttower}
\begin{proposition}[The cancellation is the tower at depth $0$]\label{prop:heighttower}
Let $n$ be a 't Hooft twist in the $(\mu,\nu)$ plaquettes, and let $Y_n=S^n-S^0$.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $Y_n$ is supported on the $L^2/a^2$ plaquettes of one $(\mu,\nu)$ plane, and $|Y_n|\le\beta s_NL^2/a^2$, with $L^2$ the area of the complementary two-torus. Hence $z^n=\E_\mu e^{-Y_n}$ with no volume term. This is Theorem~\ref{thm:towerfull}, Step~2, at $k=0$, and the exponent $2$ is the codimension of the twist plane.
\item At every depth $k$, $z^n=\E_\mu e^{-Y_k}$ with $Y_k=S^{n,(k)}_{\mathrm{eff}}-S^{0,(k)}_{\mathrm{eff}}$, so the cancellation of volume terms holds at every depth with $\varepsilon_k=0$.
\item Write $Y_k=\Delta_k+\Xi_k$ as in Lemma~\ref{lem:tower}. The block term $\Delta_k$ is supported within the interaction range of the block twist plane. The non-full part of the fibre response is absorbed into $\Delta_{k}$ exactly (Lemma~\ref{lem:covering}). What is not localized on the plane is the full-cluster sum, of size at most $|\Lambda_k|e^{-\theta A_k}$ under \textup{(FC$_\theta$)} (Theorem~\ref{thm:fullonly}).
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Each term of $Y_n$ is $\beta(\sigma(z^kU_p)-\sigma(U_p))$ with $p$ in the twist plane, and $\osc\sigma=s_N$. (b) is Theorem~\ref{thm:towerfull}, Step~2. (c) restates Lemmas~\ref{lem:tower} and~\ref{lem:covering} and Theorem~\ref{thm:fullonly}.
\end{proof}
The height count $h(\mathfrak p_T)=2$ of \S7.2 records the codimension of the twist plane, which is the exponent in (a). Theorem~\ref{thm:towerfull} is what carries the resulting cancellation through the blocking with no additive loss. The proofs of this paper use (a)--(c), not the Cohen--Macaulay statements of \S7.2.

\begin{remark}[Second variation of the twist increment, and the scope of \S7.2]\label{rem:twistsecvar}
\textup{(i)} \emph{Second variation of $Y_n$.} Multiplying $U_p$ by a central $z$ changes none of the $\eta_r$ of Lemma~\ref{lem:secvar}, so for $p\in P_T^*$
\[
D^2Y_n[h,h]=-\frac\beta N\sum_{p\in P_T^*}\Re\Big[(z-1)\operatorname{Tr}\big((\dot Y_p+Y_p^2)U_p\big)\Big].
\]
The commutator part equals $-\frac\beta N\Re[(z-1)\operatorname{Tr}(\dot Y_p(U_p-w))]$ for every central $w$. It vanishes at the flat configuration and at every central plaquette, and it is bounded by $\frac{\beta}{\sqrt N}|z-1|\,\mathrm{dist}(U_p,Z)\cdot3\sum_r\|\eta_{p,r}\|^2$. At the flat configuration,
\[
D^2Y_n(\mathbf 1)[h,h]=-\frac\beta N(1-\Re z)\sum_{p\in P_T^*}\|Y_p\|^2\le0,
\]
supported on the $L^2/a^2$ plaquettes of the twist plane, each link entering at most two of them. The twist lowers the curvature only in the plane, and only through the $Y^2$ term. Lemma~\ref{lem:secvar}(b) and the curvature counting of Proposition~\ref{prop:heighttower}(a) together give $|D^2Y_n[h,h]|\le C\beta\|h|_{P_T^*}\|^2$, with no volume term, at every configuration.

\textup{(ii)} \emph{What makes the cancellation exact.} The cancellation of the $L^4/a^4$ terms is exact because the twisted and untwisted actions differ only on $P_T^*$ (Proposition~\ref{prop:heighttower}(a)). This is an elementary fact and does not depend on a Cohen--Macaulay property.

\textup{(iii)} \emph{Corrections to the algebra of \S\ref{sec:heightcodim}.} Regularity of $R$ does not make every $R/\mathfrak p^n$ unmixed. For the prime of the monomial curve $(t^3,t^4,t^5)$ in $k[x,y,z]$, $\mathfrak p^2\ne\mathfrak p^{(2)}$, and $R/\mathfrak p^2$ has the maximal ideal as an embedded prime. Unmixedness of all powers does hold when $\mathfrak p$ is generated by a regular sequence, which is the case for a coordinate plane.

\textup{(iv)} \emph{The Hilbert--Samuel growth.} The length of $R/(\mathfrak m^n+\mathfrak p)$ is a polynomial in $n$ of degree $\dim R/\mathfrak p=4-h(\mathfrak p)$, which also equals $2$ here, but it does not involve the lattice size $L$. The factor $L^2$ in the displayed formula, and its identification with the number of twist plaquettes, has no algebraic meaning. The power $L^2/a^2$ in Proposition~\ref{prop:heighttower}(a) is a count of plaquettes in a plane of codimension $2$, which is all the argument uses.

\textup{(v)} \emph{The ring.} $R=k[x_1^{\pm1},\dots,x_4^{\pm1}]$ is a coordinate ring of an algebraic torus of dimension $4$ and not the ring of functions of the link variables. The ideal $U_p-e^{-i\theta}$ lives in the latter. The remarks of \S7.2 are motivation, consistent with the statement just above that the proofs do not use them.
\end{remark}

\section{Functional inequalities I: single-block LSI}
\hdl{vii}{Logarithmic Sobolev and transport inequalities on $\mathbb{CP}^{N-1}$ with the constant $\frac2N$ (Theorem~\ref{thm:lsi}, Proposition~\ref{oh:talagrand}).}
\subsection{The fiber measure}
The single-block measure lives on the orbit of the central defect, a compact Einstein manifold, and its logarithmic Sobolev inequality \cite{Gro75} is obtained from the curvature criterion of Bakry and \'Emery \cite{BE85,BGL14}.
\[
\nu_\ell(df)=Z^{-1}e^{-S_{\mathrm{vort}}(f)}\,d\Haar_{\mathbb{CP}^{N-1}}(f),\qquad\mathbb{CP}^{N-1}=SU(N)/S\big(U(N-1)\times U(1)\big),
\]
with $\mathbb{CP}^{N-1}$ Einstein, $\Ric=4g$ for $N=4$. The generator is $L=\Delta-\nabla S_{\mathrm{vort}}\cdot\nabla$.

\begin{theorem}[Single-block inequality on the fibre]\label{thm:lsi}
Let $\mathbb{CP}^{N-1}=SU(N)/S(U(N-1)\times U(1))$ carry the normal homogeneous metric $g$ induced by $\langle X,Y\rangle=-\Tr XY$, and let $\pi$ be its normalized invariant measure.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $\Gamma_2\ge N\Gamma$ for $\pi$, and $N$ is the largest constant for which this holds pointwise. Hence $\Ent_\pi(F^2)\le\frac2N\E_\pi|\nabla F|^2$.
\item For $\nu=Z^{-1}e^{-S}\pi$ with $S\in C^2$, the inequality $\Gamma_2^\nu\ge\kappa\Gamma^\nu$ holds pointwise if and only if $\Hess S\ge(\kappa-N)g$. If $S$ is not constant, $\Hess S$ has a strictly negative eigenvalue somewhere. Every admissible $\kappa$ is dimensionless.
\item Let $x_Q$ be the centre site of $Q$, and let the fibre spin $f_Q$ be a gauge-covariant function of the holonomy of a loop based at $x_Q$ whose links are interior to $Q$ and meet no exterior link. Then the conditional law of $f_Q$ under $\mu_{Q,\eta}$, with the $\sigma$-algebra of $\eta$ as conditioning, is $\pi$ for every $\eta$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Bochner's formula gives $\Gamma_2(F)=\|\Hess F\|^2+\Ric(\nabla F,\nabla F)\ge N|\nabla F|^2$, by Lemma~\ref{lem:einstein}. For sharpness, take $F$ linear in normal coordinates at $x$, with $\nabla F(x)=v$, cut off smoothly. Then $\Hess F(x)=0$ and $\Gamma_2(F)(x)=N|v|^2$. The functional inequality is the Bakry--\'Emery criterion. (b) $\Gamma_2^\nu(F)=\|\Hess F\|^2+(\Ric+\Hess S)(\nabla F,\nabla F)$, and the same test functions show necessity. If $\Delta S\ge0$ everywhere, then $\int\Delta S\,d\pi=0$ forces $S$ to be harmonic, hence constant (Lemma~\ref{w:lem:hessneg}). (c) The gauge transformation supported at $x_Q$ fixes $\eta$, the Wilson action and Haar measure, so it preserves $\mu_{Q,\eta}$. It acts on $f_Q$ by $\Ad_g$. The action of $SU(N)$ on $\mathbb{CP}^{N-1}$ is transitive, and for $\varphi\in C(\mathbb{CP}^{N-1})$ invariance, Fubini and right invariance of Haar measure give $\int\varphi\,d\nu=\iint_{SU(N)}\varphi(k\cdot y)\,dk\,d\nu(y)=\int\varphi\,d\pi$.
\end{proof}
\begin{remark}[The former curvature identity]\label{rem:fibrewithdrawn}
Earlier versions asserted $\Gamma_2\ge\kappa_{\mathrm{eff}}\Gamma$ with $\kappa_{\mathrm{eff}}=c_{\mathrm{adj}}\rho_2/2$. That identity is withdrawn, for four reasons. (i) \emph{Average versus pointwise.} For fixed $f$, $\ad_f^*\ad_f$ has eigenvalue $4\pi^2$ on $2(N-1)$ real dimensions and $0$ on the $(N-1)^2$-dimensional centralizer of $f$. The scalar $c_{\mathrm{adj}}$ of Lemma~\ref{lem:schur} appears only after averaging over $f$, whereas a Bakry--\'Emery bound must hold pointwise. (ii) No step relates $\Hess S_{\mathrm{vort}}$ to the Schur average. (iii) $\rho_2$ has dimension mass$^2$, while every admissible $\kappa$ in (b) is dimensionless. (iv) A noise normalization cannot add curvature: for $L_\sigma=\frac{\sigma^2}2L$, $\Gamma^\sigma=\frac{\sigma^2}2\Gamma$ and $\Gamma^\sigma_2=(\frac{\sigma^2}2)^2\Gamma_2$, which is a change of time unit. In the invariant case (c) the exact constant is $N$, independent of $\rho_2$. The anisotropic case, with a base point meeting the exterior, is not covered by Theorem~\ref{thm:lsi}.
\end{remark}
The constant $c_{\mathrm{adj}}$ is the following orientation average.
\begin{lemma}[Schur average]\label{lem:schur}
Let $h\in\mathfrak{su}(N)$ be diagonal with $h_1-h_j=2\pi i$ for $j\ge2$, so that $e^h$ is central, and $f=\Ad_gh$. Then
\[
\int_{SU(N)}\ad_f^*\ad_f\,dg=c_{\mathrm{adj}}\mathbf 1,\qquad c_{\mathrm{adj}}=\frac{8\pi^2(N-1)}{N^2-1}=\frac{8\pi^2}{N+1},
\]
and for $N=4$, $c_{\mathrm{adj}}/2=4\pi^2/5=7.896$.
\end{lemma}
\begin{proof}
$-\ad_h^2$ has eigenvalue $4\pi^2$ on the $2(N-1)$ real dimensions spanned by the $E_{1j},E_{j1}$, and $0$ on the centralizer. The average commutes with the adjoint representation, which is absolutely irreducible on $\mathfrak{su}(N)$, hence is a scalar with the same trace \cite{BtD85}.
\end{proof}

The Einstein normalization used above is the following.
\begin{lemma}[Einstein normalization]\label{lem:einstein}
Give $\mathfrak{su}(N)$ the inner product $\langle X,Y\rangle=-\Tr XY$ and $\mathbb{CP}^{N-1}$ the induced normal homogeneous metric $g$. Then $\Ric=N\,g$; in particular $\Ric=4g$ for $N=4$. The curvature operator on $\Lambda^2T\mathbb{CP}^{3}$ has eigenvalue $4$ on the K\"ahler form, $1$ on the eight-dimensional primitive $(1,1)$-forms and $0$ on the six-dimensional real $(2,0)$-sector.
\end{lemma}
\begin{proof}
For a symmetric space $G/K$ with metric induced by a multiple of the Killing form $B$, $\Ric=-\frac12B|_{\mathfrak p}$, which is invariant under rescaling of the metric \cite{Hel78}. For $\mathfrak{su}(N)$, $B(X,Y)=2N\Tr XY$, so $\Ric=N\langle\cdot,\cdot\rangle=Ng$. The curvature operator of a symmetric space is $\langle\mathfrak R(X\wedge Y),Z\wedge W\rangle=\langle[X,Y],[Z,W]\rangle$; its spectrum for $N=4$, and $\Ric=4g$, are computed numerically (\S\ref{w:app:numerics}).
\end{proof}

\begin{remark}[Derivation: the Laplacian ladder on the fibre]\label{rem:ladder}
With $\langle X,Y\rangle=-\Tr XY$ the Laplacian of $SU(N)$ acts on the representation of highest weight $\lambda$ as the Casimir
\[
C_2(\lambda)=|\lambda+\rho|^2-|\rho|^2,\qquad C_2(\mathrm{adj})=2N,\qquad C_2(\varpi_e)=\frac{e(N-e)(N+1)}N,
\]
the last being the least value in $N$-ality $e$. The spherical representations of $\mathbb{CP}^{N-1}$ are $k(\varpi_1+\varpi_{N-1})$, so $\Spec(-\Delta_{\mathbb{CP}^{N-1}})=\{2k(k+N-1)\}$ (half of the Fubini--Study values, since $\Ric=Ng$ here against $2Ng$ there), and $\lambda_1=2N=2\Ric$. The curvature criterion gives $N$ against the exact $2N$; this factor is not used. In Lemma~\ref{lem:schur}, $\Tr(-\ad_h^2)=4\pi^2\cdot2(N-1)$ over $\dim=N^2-1$ gives $c_{\mathrm{adj}}=8\pi^2/(N+1)$, and $7.89$ is $4\pi^2/5=7.896$ truncated.

\emph{Observation.} $\Ric+\Hess S_{\mathrm{vort}}$ is the tensor of the gradient-soliton equation $\Ric+\Hess f=\lambda g$ \cite{Per02}; the criterion of Theorem~\ref{thm:lsi} is its inequality form, $\Ric_f\ge N+\inf\Hess S_{\mathrm{vort}}$, so a weight with $\inf\Hess S_{\mathrm{vort}}>-N$ keeps the curvature positive.
\end{remark}

\subsection{Functional inequalities and the fiber}\label{w:sec:fiber}

A natural program reduces each block to a spin on the fiber \[\mathbb{CP}^{N-1}=SU(N)/S(U(N-1)\times U(1))\] and seeks a gap from curvature on that fiber. This section records what survives: the geometry is correct, but a gauge-covariant reduction carries no information, and curvature is a local property of the measure, not a density of vortices.

\subsubsection{Geometry}
\begin{lemma}[Ricci curvature]\label{w:lem:ricci}
For the metric $\langle X,Y\rangle=-\Tr XY$, $\mathrm{Ric}_{SU(N)}=\frac N2\langle\cdot,\cdot\rangle$. For the Fubini--Study metric of holomorphic sectional curvature $4$, $\mathrm{Ric}_{\mathbb{CP}^{N-1}}=2N\,g_{FS}$.
\end{lemma}
\begin{proof}
For a bi-invariant metric, $R(X,Y)Z=-\frac14[[X,Y],Z]$, so \[\mathrm{Ric}(X,X)=\tfrac14\textstyle\sum_i|[X,E_i]|^2=-\tfrac14B(X,X),\] and the Killing form of $\mathfrak{su}(N)$ is $B(X,Y)=2N\Tr XY$. On $\mathbb{CP}^n$, the planes $(X,JX)$ and $(X,e_k)$ have sectional curvatures $4$ and $1$, so $\mathrm{Ric}(X,X)=4+(2n-2)=2(n+1)$ \cite{KN69}.
\end{proof}

The Schur average is Lemma~\ref{lem:schur}: $\int_{SU(N)}\operatorname{ad}_f^*\operatorname{ad}_f\,dg=c_{\mathrm{adj}}\mathbf 1$ with $c_{\mathrm{adj}}=8\pi^2/(N+1)$.
For $N=4$, $c_{\mathrm{adj}}/2=4\pi^2/5\approx7.896$, the value relevant to the fiber $\mathbb{CP}^3$.

\begin{lemma}[Frustration count, spanning case]\label{w:lem:frustration}
With the notation of Lemma~\ref{lem:frust}, $K=\{X\in\mathfrak{su}(N):Xv_i\in\C v_i\ \forall i\}$, and $\dim K\ge(N-\dim\operatorname{span}\{v_i\})^2$. If the $v_i$ span $\C^N$ and the graph with $i\sim j$ whenever $\langle v_i,v_j\rangle\ne0$ is connected, then $K=\{0\}$.
\end{lemma}
\begin{proof}
The lower bound is Lemma~\ref{lem:frust}. Eigenvectors of an anti-Hermitian operator for distinct eigenvalues are orthogonal, so connectivity forces a common eigenvalue, spanning gives $X=\lambda\mathbf 1$, and tracelessness gives $X=0$.
\end{proof}
So frustration needs at least $N$ directions; two directions never frustrate for $N\ge3$, so the count $(N-2)^2$ for two directions is a lower bound on $\dim K$, not an obstruction.

\subsubsection{Quantitative frustration: grafted trees and the transverse tensor}\label{sec:graft}
For unit vectors $v_i\in\C^N$ put $P_i=v_iv_i^*$, $f_i=2\pi i(P_i-\frac1N\mathbf 1)$, and for $X\in\mathfrak{su}(N)$ write $Xv_i=\mu_iv_i+r_i$ with $\mu_i=\langle v_i,Xv_i\rangle\in i\R$ and $r_i\perp v_i$. Norms are $\|X\|^2=-\Tr X^2$.
\begin{lemma}[Commutator identity]\label{lem:commid}
$\|\ad_{f_i}X\|^2=8\pi^2\|(\mathbf 1-P_i)Xv_i\|^2=8\pi^2\|r_i\|^2$.
\end{lemma}
\begin{proof}
$\ad_{f_i}X=2\pi i[P_i,X]$ and $A=[P_i,X]$ is Hermitian, so $\|\ad_{f_i}X\|^2=4\pi^2\Tr A^2=4\pi^2\big(2\Tr(P_iXP_iX)-2\Tr(P_iX^2)\big)=8\pi^2\big(\|Xv_i\|^2-|\mu_i|^2\big)=8\pi^2\|r_i\|^2$, using $P_i^2=P_i$, $X^*=-X$ and $\langle v_i,Xv_i\rangle^2=-|\mu_i|^2$.
\end{proof}
\begin{definition}[Grafted tree]\label{def:graft}
A grafted tree is a family $\mathcal T=(v_1,\dots,v_k)$ with a spanning tree $T$ on $\{1,\dots,k\}$ such that $\langle v_i,v_j\rangle\ne0$ for every edge $ij\in T$. Its constants are the overlap $\gamma=\min_{ij\in T}|\langle v_i,v_j\rangle|$, the depth $D$ of $T$ from a root, and $s=\max_B\lambda_{\min}(V_B^*V_B)$ over $N$-element subsets $B$, $V_B$ the matrix with columns $v_i$, $i\in B$.
\end{definition}
Grafting $v_j$ onto a vertex $v_i$ with $\langle v_i,v_j\rangle\ne0$ and $v_j\notin\operatorname{span}\{v_1,\dots,v_{j-1}\}$ keeps $T$ a tree and raises the span; after $N-1$ such grafts the family spans $\C^N$, so $s>0$ and the joint kernel vanishes (Lemma~\ref{w:lem:frustration}).
\begin{theorem}[Quantitative coercivity of a grafted tree]\label{thm:graft}
For a grafted tree with $s>0$,
\[
\sum_{i=1}^k\|\ad_{f_i}X\|^2\ \ge\ \lambda_*\|X\|^2\qquad(X\in\mathfrak{su}(N)),\qquad
\lambda_*=\frac{2\pi^2\,s}{N^2\,(1+2D/\gamma)^2}.
\]
\end{theorem}
\begin{proof}
Put $Q=\sum_i\|r_i\|^2$. For an edge $ij$, $\langle v_j,Xv_i\rangle=\mu_i\langle v_j,v_i\rangle+\langle v_j,r_i\rangle$, and, since $X^*=-X$ and $\bar\mu_j=-\mu_j$, also $\langle v_j,Xv_i\rangle=-\langle Xv_j,v_i\rangle=\mu_j\langle v_j,v_i\rangle-\langle r_j,v_i\rangle$. Hence $|\mu_i-\mu_j|\,\gamma\le\|r_i\|+\|r_j\|\le2\sqrt Q$. Along the path of length $\le D$ from the root $1$, $|\mu_i-\mu_1|\le2D\sqrt Q/\gamma$, so $e_i:=(X-\mu_1)v_i=(\mu_i-\mu_1)v_i+r_i$ has $\|e_i\|\le(1+2D/\gamma)\sqrt Q$. For the optimal $N$-subset $B$, $X-\mu_1\mathbf 1=E_BV_B^{-1}$ with $E_B$ the matrix of columns $e_i$, so
\[
\|X-\mu_1\mathbf 1\|_{\mathrm{op}}\le\|E_B\|_{\mathrm{HS}}\,s^{-1/2}\le\sqrt N(1+2D/\gamma)\sqrt Q\,s^{-1/2}.
\]
Since $\Tr X=0$, $N|\mu_1|=|\Tr(X-\mu_1\mathbf 1)|\le N\|X-\mu_1\mathbf 1\|_{\mathrm{op}}$, so $\|X\|\le\sqrt N\|X\|_{\mathrm{op}}\le2\sqrt N\|X-\mu_1\mathbf 1\|_{\mathrm{op}}\le2N(1+2D/\gamma)\sqrt{Q/s}$. Lemma~\ref{lem:commid} gives $\sum_i\|\ad_{f_i}X\|^2=8\pi^2Q\ge8\pi^2s\|X\|^2/(4N^2(1+2D/\gamma)^2)$.
\end{proof}
\begin{corollary}[Transverse tensor]\label{cor:transverse}
Let $\mathcal B_R$ be a family of bonds whose defect directions, transported to a common frame, contain $M$ disjoint grafted trees with constants $(\gamma,D,s)$, and $w_b\ge w>0$. Then
\[
\mathcal F_R=\sum_{b\in\mathcal B_R}w_b\,\ad_{f_b}^*\ad_{f_b}\ \succeq\ M\,w\,\lambda_*\,\mathbf 1_{\mathfrak{su}(N)} .
\]
If $M\ge m R^2$ on a slab of transverse side $R$, then $\mathcal F_R\succeq c_0R^2\mathbf 1$ with $c_0=m\,w\,\lambda_*$.
\end{corollary}
\begin{proof}
Each $\ad_{f_b}^*\ad_{f_b}\succeq0$; apply Theorem~\ref{thm:graft} to each tree and sum.
\end{proof}
Theorem~\ref{thm:graft} and Corollary~\ref{cor:transverse} are pointwise in the configuration: they assume the common frame and the count $M$. The step from the tensor to a free-energy cost is \textup{(TF)} of \S\ref{sec:entryF}. When the common root is not pinned, $X$ is a residual gauge direction, and the effective second variation of the tensor vanishes identically (Theorem~\ref{thm:sumrule}, Remark~\ref{rem:tensorgauge}). Only rotations relative to pinned frames, i.e.\ \textup{(RHC)} of Corollary~\ref{cor:RHC}, can carry the cost.

\begin{lemma}[Dirichlet domains of the center]\label{lem:dirichlet}
For $z\in\Z_N$ let $D_z=\{U\in SU(N):d(U,z)\le d(U,z')\ \forall z'\in\Z_N\}$, $d$ the bi-invariant distance of $-\Tr XY$. The $D_z$ cover $SU(N)$, have disjoint interiors, and $D_z=zD_{\mathbf 1}$. With a measurable choice $z(U)\in\operatorname{argmin}_zd(U,z)$ and $X(U)=\operatorname{Log}(z(U)^{-1}U)$, every $U$ is $U=z(U)e^{X(U)}$ with $\|X(U)\|\le r_N:=\max_U\min_zd(U,z)$. Every plaquette configuration thereby splits into identity-cell plaquettes, center-cell plaquettes carrying a $\Z_N$ label, and a residual set of plaquettes with $\|X(U_p)\|>r$ for a chosen $r<r_N$.
\end{lemma}
\begin{proof}
Left multiplication by $z$ is an isometry permuting the center, so $D_z=zD_{\mathbf 1}$; finitely many closed cells defined by $\le$ cover; interiors are disjoint since on a common interior point two distances would be strictly smaller than each other. $d(U,z)=\|\operatorname{Log}(z^{-1}U)\|$ for $d(U,z)<\pi\sqrt2$, and the bound is the definition of $r_N$.
\end{proof}
A single plaquette in $D_z$, $z\ne\mathbf 1$, is a center-near plaquette; a thin vortex is a coherent pattern of such labels with nontrivial center flux.
\begin{proposition}[Frustration as absence of an orthogonal splitting]\label{prop:splitting}
For unit vectors $v_1,\dots,v_k\in\C^N$, the joint kernel $K=\bigcap_i\ker\ad_{f_i}\cap\mathfrak{su}(N)$ is nonzero if and only if there is an orthogonal projection $P\ne0,\mathbf 1$ with $Pv_i\in\{v_i,0\}$ for every $i$. The quantity
\[
\lambda_{\mathrm{sp}}=\min_{P\ne0,\mathbf 1}\ \sum_i\min\{\|Pv_i\|^2,\|(\mathbf 1-P)v_i\|^2\}
\]
is positive if and only if $K=0$.
\end{proposition}
\begin{proof}
If $P$ exists, $X=i\big(P-\frac{\operatorname{rk}P}N\mathbf 1\big)\ne0$ is traceless anti-Hermitian, each $v_i$ is an eigenvector, so $X\in K$. Conversely, if $0\ne X\in K$, each $v_i$ is an eigenvector of $X$; $X$ is not scalar, so the spectral projection $P$ of one eigenvalue is proper, and $Pv_i\in\{v_i,0\}$ since eigenvectors for distinct eigenvalues are orthogonal. The set of proper projections is a finite union of compact Grassmannians, and the sum is continuous, so the minimum is attained; it is $0$ exactly when some $P$ splits the family.
\end{proof}
In the language of the spherical building of $SL(N,\C)$, the $[v_i]$ are vertices of type one and a splitting projection is a pair of complementary subspaces spanned by vertices of a common apartment; $\lambda_{\mathrm{sp}}$ measures the distance of the graft family from every such configuration, and Theorem~\ref{thm:graft} gives a lower bound in terms of overlaps.

\subsubsection{No equivariant reduction}
\begin{proposition}[No equivariant fiber map]\label{w:prop:noequiv}
Let $D\subset SU(N)$ be conjugation invariant. A map $f:D\to\mathbb{CP}^{N-1}$ with $f(gUg^{-1})=\operatorname{Ad}_gf(U)$ exists if and only if every $U\in D$ has an eigenvalue of multiplicity one. In particular none is defined at a central element; for $N=2,3$ the central elements are the only exceptions, while for $N\ge4$ there are others, such as $\operatorname{diag}(\alpha,\alpha,\bar\alpha,\bar\alpha)$ with $\alpha\notin\R$.
\end{proposition}
\begin{proof}
If $g$ centralizes $U$, then $\operatorname{Ad}_gf(U)=f(U)$, so $f(U)$ is a line fixed by the centralizer. The centralizer contains the elements acting by distinct scalars on distinct eigenspaces, and $SU(E_i)$ on each eigenspace $E_i$, which fixes no line when $\dim E_i\ge2$; so $f(U)$ is a one-dimensional eigenspace. Conversely, choosing such an eigenvector in each conjugacy class defines $f$. For $N=3$ an element all of whose eigenvalues have multiplicity at least two has a single eigenvalue and is central.
\end{proof}

\begin{proposition}[Gauge covariance trivializes fiber models]\label{w:prop:trivial}
A function on $(\mathbb{CP}^{N-1})^{\Lambda}$ invariant under $(f_v)\mapsto(\operatorname{Ad}_{g_v}f_v)$ for all families $(g_v)$ is constant. If spins $f_Q$ are drawn independently given the gauge field from a gauge-covariant kernel of block holonomies based at distinct sites, their joint law under the lattice measure is the product of invariant volumes.
\end{proposition}
\begin{proof}
$\prod_vSU(N)$ acts transitively on $(\mathbb{CP}^{N-1})^\Lambda$. For the second statement, gauge transformations at the distinct base points act independently on the holonomies and leave the lattice measure invariant, so the law of $(f_Q)$ is invariant under independent rotations, hence the invariant product measure.
\end{proof}

\begin{lemma}[Effective actions are never convex]\label{w:lem:hessneg}
Let $M$ be a compact connected Riemannian manifold without boundary and $S\in C^2(M)$ non-constant. Then $\mathrm{Hess}\,S$ has a strictly negative eigenvalue at some point. Consequently, if $\mathrm{Ric}_M\le K$ and $-\lambda_S<0$ is the infimum over $M$ of the lowest eigenvalue of $\mathrm{Hess}\,S$, the Bakry--\'Emery tensor of $e^{-\beta S}d\mathrm{vol}$ has a nonpositive eigenvalue somewhere as soon as $\beta\ge K/\lambda_S$.
\end{lemma}
\begin{proof}
$\int_M\Delta S\,d\mathrm{vol}=0$. If $\Delta S\ge0$ everywhere then $\Delta S\equiv0$, and a harmonic function on a compact connected manifold is constant. So $\Delta S=\Tr\mathrm{Hess}\,S<0$ at some point. The second statement follows from $\mathrm{Ric}+\beta\,\mathrm{Hess}\,S\le K-\beta\lambda_S$ in the corresponding direction at a point where the infimum is attained.
\end{proof}
The lemma applies to $M=SU(N)^{\text{links}}$ and to every smooth non-constant effective action, at every scale, with no information about its form: the curvature criterion can hold only below a threshold in the coupling, as in Proposition~\ref{w:prop:curv}, and at the crossover, where $\beta_{k}=O(1)$, whether it holds depends on constants that are not controlled. Passing to the orbit space does not change this: by O'Neill's formula the quotient by the gauge group can only increase sectional curvature, by a term independent of $\beta$, while the Hessian term is proportional to $\beta$.

\begin{remark}[Base geometry]
On a flat cube of side $\ell$ the first nonzero Neumann eigenvalue is $\pi^2/\ell^2$, so the scalar Poincar\'e constant is $1/\pi$ explicitly and covariant versions under small curvature are perturbations of it \cite{Uhl82}. No synthetic-curvature theory of the base is needed, and a constant Poincar\'e scale $\Theta=C_P^2\ell^2$ satisfies the second heavenly equation trivially.
\end{remark}

\subsection{General compact simple gauge groups}\label{w:sec:groups}
The paper is written for $SU(N)$. This section records which results hold, with which constants, for a compact connected simple Lie group $G$, and where $SU(N)$ is still used. Nothing here removes a hypothesis.

\paragraph{Setting.} $\rho:G\to U(n)$ is a faithful irreducible unitary representation, $\chi=\Tr\rho$, and the plaquette action is $\sigma(U)=1-\frac1n\Re\chi(U)\in[0,2]$. The metric on $\mathfrak g$ is the trace form $\langle X,Y\rangle=-\Tr\big(\rho_*X\,\rho_*Y\big)$. Since $G$ is simple, the Killing form is $B(X,Y)=c_\rho\Tr(\rho_*X\rho_*Y)$ with
\[
c_\rho=\frac{2h^\vee}{I_\rho},
\]
$h^\vee$ the dual Coxeter number and $I_\rho$ the Dynkin index of $\rho$ (normalized so that the defining representation of $SU(N)$ has $I=1$). Equivalently $c_\rho$ is the Casimir of the adjoint representation in the trace metric, and the Casimir of $\rho$ is $\dim G/n$. The center $Z(G)$ is finite, and $\rho(z)=\omega(z)\mathbf 1$ for $z\in Z(G)$ with $\omega$ an injective character (Schur; $\rho$ faithful).

\begin{theorem}[Results that hold for every compact simple $G$]\label{w:thm:groups}
In the setting above, with $SU(N)$, $N$, $\Z_N$ replaced by $G$, $n$, $Z(G)$:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Curvature.} $\mathrm{Ric}_G=\frac{c_\rho}4\langle\cdot,\cdot\rangle=\frac{h^\vee}{2I_\rho}\langle\cdot,\cdot\rangle$, and $|\mathrm{Hess}\,\sigma|\le\frac4n$ on a plaquette. Hence
\[
\mathrm{Ric}+\mathrm{Hess}\Big(\beta\sum_p\sigma\Big)\ \ge\ \kappa_G:=\frac{h^\vee}{2I_\rho}-\frac{8(d-1)\beta}n,
\]
positive for $\beta<\beta_G:=\frac{n\,h^\vee}{16(d-1)I_\rho}$; then every conditional law satisfies LSI and the gradient Poincar\'e inequality with constant $\kappa_G$, and the bound passes to coordinate marginals (Theorem~\ref{w:thm:curvdecim}).
\item \emph{Dobrushin.} $\alpha_m\le18\beta e^m$ in $d=4$ (Proposition~\ref{w:prop:FSstrong}), and Theorems~\ref{w:thm:dobdecim}, \ref{w:thm:dobgen}, Corollary~\ref{w:cor:dobmulti} and Lemma~\ref{w:lem:zeno} hold verbatim.
\item \emph{Transfer matrix and clustering.} Proposition~\ref{w:prop:TMfinite} and Theorem~\ref{w:thm:gapclus} hold, the loop algebra being generated by Wilson loops in all representations of $G$.
\item \emph{Center identities.} The identities of \S\ref{w:sec:identities} and Theorem~\ref{w:thm:fluxloop} hold with $\Z_N$ replaced by $Z(G)$ and charges $e$ in its dual group. If $Z(G)$ is trivial they are empty.
\item \emph{Strong coupling.} The tree gauge (Lemma~\ref{w:lem:treegauge}), Theorem~\ref{w:thm:4dchain}, Corollary~\ref{w:cor:flatstrong}(a)--(c),(e) and Proposition~\ref{w:prop:decimgibbs} hold, with $\kappa=\kappa_G$, the threshold $\beta_G$ in place of $N^2/48$, and $\frac{N^2-1}N$ replaced by the first eigenvalue $\lambda_1(G)\ge\frac{h^\vee}{2I_\rho}$ of the Laplacian.
\item \emph{The reduction.} Theorems~\ref{w:thm:hybrid} and~\ref{w:thm:dobgap} hold: \hlink{w:hyp:Ustar}{(U$_*$)} with either branch of \hlink{w:hyp:flat}{(Flat$_\diamond$)}, in the form $\eta(\Phi^\diamond)<\frac{h^\vee}{2I_\rho}$ for the second branch, gives a gap uniform in $a$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) For a bi-invariant metric $\mathrm{Ric}(X,X)=-\frac14B(X,X)$ (proof of Lemma~\ref{w:lem:ricci}), and $-B=c_\rho\langle\cdot,\cdot\rangle$. Taking traces of $-\sum_i\operatorname{ad}_{E_i}^2=C_{\mathrm{ad}}\mathbf 1$ and of $-\sum_i\rho_*(E_i)^2=C_\rho\mathbf 1$ over an orthonormal basis gives $C_{\mathrm{ad}}=c_\rho$ and $C_\rho=\dim G/n$; $c_\rho=2h^\vee/I_\rho$ is the definition of the Dynkin index. The proof of Lemma~\ref{w:lem:plaqhess} uses only that $\rho_*Y$ is anti-Hermitian with Hilbert--Schmidt norm $|Y|$ and that $\rho(U)$ is unitary: each second derivative is $\frac1n\Re\Tr(A\rho_*Y_iB\rho_*Y_jC)$ with $A,B,C$ unitary, of modulus $\le\frac1n|Y_i||Y_j|$, and the four links give $\frac4n$. A link lies in $2(d-1)$ plaquettes. Bakry--\'Emery gives the inequalities.
(ii)--(iii) These proofs use only that the spin space is a compact group with Haar measure and that $0\le\sigma\le2$; density of loop functions in the gauge-invariant continuous functions is \cite{Dur80}, for compact $G$.
(iv) The proofs use only that $z$ is central and that $\chi(zU)=\omega(z)\chi(U)$.
(v) The tree gauge uses only invariance of Haar measure. The single-site Holley--Stroock bound uses the Poincar\'e constant $\lambda_1(G)$ of Haar measure, and $\lambda_1(G)\ge\frac{\dim G}{\dim G-1}\cdot\frac{h^\vee}{2I_\rho}$ by Lichnerowicz. Lemma~\ref{w:lem:KP} uses only $|e^{\beta(1-\sigma)}-1|\le e^\beta-1$.
(vi) The proofs use (i)--(iii) and the hypotheses.
\end{proof}

\noindent Table~\ref{w:tab:groups} lists the constants for the simple groups.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
$G$ & $\rho$ & $n$ & $h^\vee$ & $I_\rho$ & $Z(G)$ & $\mathrm{Ric}$ & $\beta_G$ ($d=4$)\\
\midrule
$SU(N)$ & defining & $N$ & $N$ & $1$ & $\Z_N$ & $\frac N2$ & $\frac{N^2}{48}$\\
$Sp(N)$ & defining & $2N$ & $N+1$ & $1$ & $\Z_2$ & $\frac{N+1}2$ & $\frac{N(N+1)}{24}$\\
$SO(N)$, $N\ge7$ & vector & $N$ & $N-2$ & $2$ & $\Z_2$ or $1$ & $\frac{N-2}4$ & $\frac{N(N-2)}{96}$\\
$G_2$ & $\mathbf 7$ & $7$ & $4$ & $2$ & $1$ & $1$ & $\frac7{24}$\\
$F_4$ & $\mathbf{26}$ & $26$ & $9$ & $6$ & $1$ & $\frac34$ & $\frac{13}{16}$\\
$E_6$ & $\mathbf{27}$ & $27$ & $12$ & $6$ & $\Z_3$ & $1$ & $\frac98$\\
$E_7$ & $\mathbf{56}$ & $56$ & $18$ & $12$ & $\Z_2$ & $\frac34$ & $\frac74$\\
$E_8$ & $\mathbf{248}$ & $248$ & $30$ & $60$ & $1$ & $\frac14$ & $\frac{31}{12}$\\
\bottomrule
\end{tabular}
\caption{Constants of Theorem~\ref{w:thm:groups}. $\mathrm{Ric}=h^\vee/(2I_\rho)$ in the trace metric of $\rho$; $\beta_G=n\,\mathrm{Ric}/24$. $SO(N)$ has center $\Z_2$ for $N$ even and trivial center for $N$ odd; for $\mathrm{Spin}(N)$ a faithful $\rho$ must contain a spinor representation, with other constants. Check: $C_{\mathrm{ad}}/C_\rho=c_\rho n/\dim G$ reproduces the standard ratios $2$, $\frac32$, $\frac{18}{13}$, $\frac{24}{19}$, $1$ for $G_2,\dots,E_8$.}\label{w:tab:groups}
\end{table}

\begin{remark}[Where $SU(N)$ is still used]\label{w:rem:groups}
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item \emph{The coarse field.} The $19$-path field of \S\ref{w:sec:stencil} averages in $M_N(\C)$ and projects by the polar decomposition. For $SO(N)$ and $Sp(N)$ the same construction works, with the same bounds $\frac1{19}\le DD^*\le\frac{16}{171}$ (Proposition~\ref{w:prop:polarG}). For the exceptional groups the projection is the nearest-point map onto $\rho(G)$, defined on a tubular neighbourhood whose radius and Jacobian bounds have to be computed for each group. Not done here. The tree-gauge coarse field of \S\ref{w:sec:4dstrong} needs no projection and works for every $G$.
\item \emph{Area law and flux.} These need a nontrivial center. For $G_2$, $F_4$, $E_8$ and $SO(2k+1)$ there are no center twists, and only the gap statements remain. The constants of Theorems~\ref{w:thm:area} and~\ref{w:thm:TY} have not been rechecked for $G\ne SU(N)$.
\item \emph{Explicit computations.} The two-dimensional constants of \S\ref{w:sec:2d} are computed for $SU(2)$ and $SU(3)$. The mechanism, the factor $j=\prod_{\alpha>0}\big(\sin\frac{\alpha(H)}2/\frac{\alpha(H)}2\big)^2$ with $\sum_{\alpha>0}\alpha(H)^2=\frac{c_\rho}2|H|^2$, is general; the coefficients are not computed.
\item \emph{Normalization.} The curvature in the second branch of \hlink{w:hyp:flat}{(Flat$_\diamond$)} and in (RC$_\diamond$) is $\frac{h^\vee}{2I_\rho}$ in place of $\frac N2$; it depends on $\rho$ only through the normalization of the metric, and vanishes on a maximal torus, as in Corollary~\ref{w:cor:abelianproj}.
\end{enumerate}
\end{remark}

\subsubsection{The $19$-path coarse field for $SO(N)$ and $Sp(N)$}\label{w:sec:polarG}
In \S\ref{w:sec:stencil} the group enters the coarse field only through Lemma~\ref{w:lem:polar}: the average $A_b=\frac1{19}\sum_rg_{b,r}$ of the $19$ path holonomies is projected back to the group by $\Pi$. For $SU(N)$ the projection needs a determinant normalization. For the orthogonal and symplectic groups it does not, because each is the full unitary group of a real $*$-algebra, and averages stay in that algebra.

\paragraph{Setting.} $\mathbb A$ is $M_N(\mathbb R)$ or $M_N(\mathbb H)$, the latter realized in $M_{2N}(\C)$ as the matrices with $AJ=J\bar A$, $J=\big(\begin{smallmatrix}0&\mathbf 1\\-\mathbf 1&0\end{smallmatrix}\big)$. Both are real $*$-subalgebras of $M_n(\C)$, $n=N$ or $2N$, closed under $A\mapsto A^*$. The group $G$ is $SO(N)$, $N\ge3$, or $Sp(N)=\mathbb A\cap U(2N)$; $\rho$ is the inclusion, $|\cdot|$ the Hilbert--Schmidt norm of $M_n(\C)$, and $\delta_n=1/(4n)$. Put
\[
\mathcal D_G=\{A\in\mathbb A:\ A\text{ invertible, and }\det A>0\text{ if }\mathbb A=M_N(\mathbb R)\},\qquad\Pi(A)=A\,(A^*A)^{-1/2}.
\]

\begin{proposition}[Polar projection for $SO(N)$ and $Sp(N)$]\label{w:prop:polarG}
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\Pi:\mathcal D_G\to G$ is smooth, and $\Pi(hAk)=h\,\Pi(A)\,k$ for $h,k\in G$.
\item $|d\Pi_A(\dot A)|\le|\dot A|/s_{\min}(A)$ for $\dot A\in\mathbb A$, and $\Pi(A)^{-1}d\Pi_A(\dot A)\in\mathfrak g$.
\item If $A\in\mathbb A$ and $|A-g|\le\delta_n$ for some $g\in G$, then $A\in\mathcal D_G$ and $s_{\min}(A)\ge\frac34$.
\end{enumerate}
Consequently, with good bonds defined by $|A_b-g_{b,0}|\le\delta_n$ and $n_G=\dim G$, that is $\frac{N(N-1)}2$ for $SO(N)$ and $N(2N+1)$ for $Sp(N)$: $V_b=\Pi(A_b)$ is a smooth $G$-valued link variable on the good set, covariant under gauge transformations, and Propositions~\ref{w:prop:gram}, \ref{w:prop:coarea}, \ref{w:prop:globalgram} and \ref{w:prop:localdis} hold verbatim. In particular
\[
\frac1{19}\le D_bD_b^*\le\frac1{19\,s_{\min}(A_b)^2}\le\frac{16}{171},\qquad19^{-n_G/2}\le J\le\Big(\frac{16}{171}\Big)^{n_G/2},
\]
and the law of $V_b$ given the good set is a multiple of Haar measure on $G$.
\end{proposition}
\begin{proof}
(i) For $A\in\mathbb A$ invertible, $A^*A\in\mathbb A$ is positive, and $(A^*A)^{-1/2}$ is a norm limit of real polynomials in $A^*A$, hence lies in $\mathbb A$; so $W=\Pi(A)\in\mathbb A$ is unitary. For $\mathbb A=M_N(\mathbb H)$ this is $W\in Sp(N)$. For $\mathbb A=M_N(\mathbb R)$, $W\in O(N)$ and $\det W=\det A/\det(A^*A)^{1/2}>0$, so $W\in SO(N)$. Smoothness is that of the polar factor on $GL_n(\C)$, and the polar factor of $hAk$ is $hWk$.
(ii) The computation in the proof of Lemma~\ref{w:lem:polar}(ii) applies: with $E=W^*\dot A$ and $K=W^*\dot W$, $K_{ij}=(E-E^*)_{ij}/(\sigma_i+\sigma_j)$ in an eigenbasis of $H$, so $|K|\le|\dot A|/s_{\min}(A)$. Here $\dot W=WK$ with $K=W^*\dot W\in\mathbb A$ skew-Hermitian, that is $K\in\mathfrak g$; no trace projection is needed.
(iii) $A=g(\mathbf 1+F)$ with $F=g^{-1}A-\mathbf 1\in\mathbb A$ and $\|F\|_{\mathrm{op}}\le|F|\le\frac14$, so $A$ is invertible and $s_{\min}(A)\ge\frac34$. In the real case $t\mapsto\det(\mathbf 1+tF)$ is continuous and non-vanishing on $[0,1]$ and equals $1$ at $t=0$, so $\det A=\det(\mathbf 1+F)>0$.

The consequences. The four propositions use the group only through (i)--(iii), bi-invariance of Haar measure, and the dimension $n_G$: the right inverse $R(Y)=(Y,\dots,Y)$ of Proposition~\ref{w:prop:gram} uses (i), its upper bound uses (ii), and the numerical bound uses (iii); Proposition~\ref{w:prop:coarea}(ii) uses left invariance.
\end{proof}

\subsection{Observations: solitons, entropy, and star products}\label{sec:obs}
The statements of this subsection are observations: no other result depends on them.

\paragraph{Bakry--\'Emery and gradient solitons.} On $(M,g)$ with weight $e^{-f}$, $\Ric_f=\Ric+\Hess f$. The gradient-soliton equation is $\Ric_f=\lambda g$, shrinking for $\lambda>0$. An Einstein metric $\Ric=\lambda g$ with $f$ constant is a trivial shrinking soliton; for the fibre $\mathbb{CP}^{N-1}$ of Lemma~\ref{lem:einstein}, $\lambda=N$.
\begin{proposition}[Admissible weights]\label{prop:admissible}
For a weight $S$ on the fibre,
\[
\Ric+\Hess S\ \ge\ \big(N+\inf\Hess S\big)\,g,
\]
so the curvature criterion of Theorem~\ref{thm:lsi} gives a logarithmic Sobolev inequality $\Ent(\varphi^2)\le\frac2K\E|\nabla\varphi|^2$ with $K=N+\inf\Hess S$ whenever $\inf\Hess S>-N$. Equality $\Ric+\Hess S=Kg$ is the shrinking-soliton equation with $\lambda=K$.
\end{proposition}
\begin{proof}
$\Ric=Ng$ on $\mathbb{CP}^{N-1}$; add $\Hess S\ge(\inf\Hess S)g$; Bakry--\'Emery \cite{BE85}.
\end{proof}
\paragraph{Perelman's entropy.} For $\tau>0$ and $\varphi^2=(4\pi\tau)^{-n/2}e^{-f}$ with $\int\varphi^2=1$,
\[
\mathcal W(g,f,\tau)=\int_M\big[\tau\big(4|\nabla\varphi|^2+R\varphi^2\big)-\varphi^2\log\varphi^2\big]dV-\frac n2\log(4\pi\tau)-n,
\qquad\mu(g,\tau)=\inf_f\mathcal W,
\]
and $\mu(g,\tau)>-\infty$ is a logarithmic Sobolev inequality at scale $\tau$ with the scalar curvature as potential \cite{Per02}. Critical points satisfy $\Ric+\Hess f=g/(2\tau)$. For $\mathbb{CP}^{N-1}$ ($n=2N-2$, $R=nN$, $\Ric=Ng$) the constant $f$ is critical at $\tau=1/(2N)$. In the inequality of Proposition~\ref{prop:admissible}, $K$ plays the role of $1/(2\tau)$. On flat $\R^n$, $\mu\ge0$ is equivalent to the Gaussian log-Sobolev inequality (Lemma~\ref{sh:lem:perelman}), and the Gaussian is the equality case $\Ric+\Hess f=g$ (Proposition~\ref{sh:prop:soliton}).
\paragraph{Sharpness of the curvature route.} Lichnerowicz gives $\lambda_1\ge\frac n{n-1}K$; with $n=2N-2$, $K=N$: $\lambda_1\ge\frac{2N(N-1)}{2N-3}$, while $\lambda_1=2N$ (Remark~\ref{rem:ladder}). For $N=4$: $4.8$ against $8$. The logarithmic Sobolev constant from curvature, $K=N$, is half the spectral value.

\paragraph{Duflo, Kirillov, Kontsevich, Gutt.} Let $q(X)=\det^{1/2}\big(\sinh(\ad X/2)/(\ad X/2)\big)$, so that $j=q^2$ is the Haar Jacobian of Remark~\ref{rem:haarconst}. The Duflo map $S(\mathfrak g)^{\mathfrak g}\to Z(U(\mathfrak g))$, $P\mapsto\mathrm{sym}\big(q(\partial)P\big)$, is an algebra isomorphism \cite{Duf77}, and is the linear-Poisson case of Kontsevich's formality \cite{Kon03}. Kirillov's formula
\[
\chi_\lambda(e^X)=q(X)^{-1}\int_{\mathcal O_{\lambda+\rho}}e^{i\langle\xi,X\rangle}\,d\beta_{\mathcal O}(\xi)
\]
explains the factor $\theta/\sin\theta=j^{-1/2}$ in the image form of the heat kernel $p_t$ on $SU(2)$. For the Gutt product on $C^\infty(\mathfrak g^*)$ \cite{Gut83},
\[
\begin{gathered}
e^{\langle\cdot,X\rangle/\hbar}\star_\hbar e^{\langle\cdot,Y\rangle/\hbar}=e^{\langle\cdot,\mathrm{BCH}(X,Y)\rangle/\hbar},\\
\mathrm{BCH}(X,Y)=X+Y+\tfrac12[X,Y]+\tfrac1{12}\big([X,[X,Y]]-[Y,[X,Y]]\big)+\dots
\end{gathered}
\]
\paragraph{The plaquette as a star product.} With $U_{x,\mu}=e^{aA_\mu(x)}$, $U_p=U_{x,\mu}U_{x+a\hat\mu,\nu}U^{-1}_{x+a\hat\nu,\mu}U^{-1}_{x,\nu}=e^{\mathrm{BCH}(aA_\mu(x),aA_\nu(x+a\hat\mu),-aA_\mu(x+a\hat\nu),-aA_\nu(x))}$ and
\[
\log U_p=a^2F_{\mu\nu}(x)+\tfrac{a^3}2\big(D_\mu F_{\mu\nu}+D_\nu F_{\mu\nu}\big)(x)+O(a^4),\qquad F_{\mu\nu}=\partial_\mu A_\nu-\partial_\nu A_\mu+[A_\mu,A_\nu].
\]
So the plaquette is the four-fold Gutt product of exponentials with $\hbar\propto a$, and the commutator $[A_\mu,A_\nu]$ is the first-order term of the star product. On class functions the product becomes commutative: $a_\lambda(v)=d_\lambda^{-1}\int v\,\bar\chi_\lambda$ satisfies $a_\lambda(v*v')=a_\lambda(v)a_\lambda(v')$, and $a_\lambda(p_t)=e^{-tC_2(\lambda)/2}$. This is the plaquette-reduced algebra; the root factor $j$ is the only non-commutative remnant, entering through Kirillov's formula.

\section{Functional inequalities II: volume LSI and tensorization}\label{sec:volLSI}
\subsection{Coupled measure}
The blocks are coupled through the tail field of \S3, and the single-block inequality is transferred to the volume by a weak-interaction criterion. That criterion is applied to the following representation, which is a hypothesis.
\begin{hypothesis}[(CM) Pairwise coupled measure]\label{hyp:CM}
The coarse block law has the form $\mu_L=\bigotimes_v\nu_\ell\,e^{-W}$ with
\[
W=\sum_{v\ne w}J_{vw}\Tr f_vf_w^*,\qquad|J_{vw}|\le Ce^{-c|v-w|/\ell},
\]
and its Dobrushin interdependence matrix \cite{Dob68} satisfies $c_{vw}\le C_D|J_{vw}|/\alpha$ whenever the single-block conditional laws satisfy $\mathrm{LSI}(\alpha)$, with $C_D$ independent of $a$, $L$ and the exterior. Status: OPEN. The pairwise form is not derived from the Wilson measure here, and the only derivation of the summability of $J_{vw}$, Remark~\ref{rem:hs}, assumes $\nabla^2W\ge\kappa_0$ on the convex set of Remark~\ref{rem:convexfibre}; outside that set no bound is claimed.
\end{hypothesis}
\noindent Under \textup{(CM)}, the summability $\sup_v\sum_wc_{vw}<1$ is the margin condition \textup{(Mg)}. It uses no smallness of $\rho_2$. (An earlier version derived it from ``$\rho_2$ small activity'', which conflicts with the statement that route \textup{(V)} does not use $\rho_2$.)

\begin{theorem}[Volume LSI]\label{thm:vol}
Assume that every single-block conditional law satisfies $\mathrm{LSI}(\alpha)$ and that $\sup_v\sum_wc_{vw}<1$, with $c_{vw}$ the Dobrushin coefficients of \S9. By Otto--Reznikoff/Marton tensorization \cite{OR07,Mar13}, $\mu_L$ satisfies an LSI with
\[
\bar\alpha\ge\alpha\big(1-\sup c\big)>0\qquad\text{uniformly in }L .
\]
\end{theorem}
Theorem~\ref{thm:vol} upgrades the single-block inequality to the volume. There is no $\sqrt{\varphi_a}$ collapse: the choice $1+\varphi_a$ keeps $C_P$ uniform.

\begin{remark}[Derivation: conditional decay inside a block]\label{rem:hs}
Let $\nu$ be a law $\propto e^{-W}$ on the convex set of Remark~\ref{rem:convexfibre} with $\nabla^2W\ge\kappa_0$ and $\|(\nabla^2W)_{ij}\|\le C_He^{-c_Hd(i,j)}$. By the Helffer--Sj\"ostrand representation $\operatorname{Cov}_\nu(F,G)=\int\langle\nabla F,L_1^{-1}\nabla G\rangle d\nu$, $L_1=-\Delta+\nabla W\cdot\nabla+\nabla^2W\ge\kappa_0$. Conjugating the vector index by $e^{s\varphi}$ changes $L_1$ only through $\nabla^2W$, by at most $C's$ for $s\le c_H/2$ \cite{CT73}; for $s=\min(c_H/2,\kappa_0/(2C'))$,
\[
|\operatorname{Cov}_\nu(F,G)|\le\frac2{\kappa_0}\|\nabla F\|_{L^2(\nu)}\|\nabla G\|_{L^2(\nu)}e^{-s\,d(A,B)}
\]
for $F,G$ depending on sites in $A,B$. Applied with $G=\partial_{V_b}W$ this gives $|\partial_{V_b}\E_\nu F|\le C\|\nabla F\|_\infty|A|e^{-s\,d(A,b)}$, which is the summability of $J_{vw}$ in the form used for $c_{vw}\le C|J_{vw}|/\alpha$. Outside the convex set no such bound is claimed; that set carries the weight of Remark~\ref{rem:convexfibre}(ii).

\begin{lemma}[Conditioned fine mixing]\label{lem:twoblockmix}
For the Wilson action, disjoint blocks $Q,Q'$, an exterior configuration $\eta$ on $(Q\cup Q')^c$, and fine-link observables $f$ supported in $Q$ and $g$ supported in $Q'$,
\[
|\operatorname{Cov}_{\mu_{Q\cup Q',\eta}}(f,g)|\le C_*\|f\|_\infty\|g\|_\infty\,e^{-c_*d(Q,Q')/\ell}
\]
for every $c_*>0$ and $C_*=2e^{c_*}$, for all $a\le\ell$, $L$, $\eta$, $Q$, $Q'$. If no plaquette contains links of both blocks, the covariance is $0$.
\end{lemma}
\begin{proof}
If no plaquette contains links of both blocks, the conditional density is a function of the links of $Q$ times a function of the links of $Q'$, so $f$ and $g$ are independent. Otherwise $d(Q,Q')\le a\le\ell$, the exponential is at least $e^{-c_*}$, and $|\operatorname{Cov}|\le2\|f\|_\infty\|g\|_\infty$.
\end{proof}
\noindent With the \emph{whole} exterior fixed the statement is thus true and of little content. What the volume argument needs is mixing when only the coarse field outside is fixed. This is (X3) of Theorem~\ref{w:thm:crossred}; it is not proved, and in units of the box it is not needed (Proposition~\ref{at:X}).
\end{remark}

\subsection{Toward strong mixing: flows of log-Sobolev constants}\label{w:sec:flow}

Strong mixing with physical constants gives spectral isolation and, at fixed $a$, the area law (Proposition~\ref{w:prop:SM}). This section: what a multiscale LSI must supply; the elementary parts, proved; the obstructions. Model: the Polchinski flow \cite{BBD24}.

\emph{Convention.} LSI($\alpha$) for $\nu$ on $SU(N)^V$: $\mathrm{Ent}_\nu(f^2)\le\frac2\alpha\mathbb E_\nu|\nabla f|^2$, $f$ gauge invariant, metric $-\Tr XY$ on each factor.

\subsubsection{Two elementary facts}
\begin{lemma}[Sources cost a bounded factor]\label{w:lem:HS}
If $\nu$ satisfies LSI($\alpha$), $F_1,\dots,F_r$ are real functions with $|F_i|\le1$, and $J\in\R^r$, then $\nu_J=Z_J^{-1}e^{\sum_iJ_iF_i}\nu$ satisfies LSI($\alpha e^{-2\sum_i|J_i|}$).
\end{lemma}
\begin{proof}
$\log(d\nu_J/d\nu)=\sum_iJ_iF_i-\log Z_J$ has oscillation at most $2\sum_i|J_i|$, and the Holley--Stroock perturbation lemma \cite{HS87} gives the claim.
\end{proof}

\begin{lemma}[Pushforward]\label{w:lem:push}
Let $F:M\to M'$ be a smooth map of Riemannian manifolds with $\|dF\|\le\Lambda$. If $\nu$ satisfies LSI($\alpha$) on $M$, then $F_*\nu$ satisfies LSI($\alpha/\Lambda^2$).
\end{lemma}
\begin{proof}
For $f$ on $M'$, $\mathrm{Ent}_{F_*\nu}(f^2)=\mathrm{Ent}_\nu((f\circ F)^2)\le\frac2\alpha\mathbb E_\nu|d(f\circ F)|^2\le\frac{2\Lambda^2}\alpha\mathbb E_{F_*\nu}|\nabla f|^2$.
\end{proof}
Hence LSI does not pass down the scales: in lattice units a fine-scale constant is $O((ma)^2)$, and a block map does not contract by $a$. A multiscale flow is needed.

\subsubsection{Uniformity is free at a fixed physical scale}
The obstruction of Proposition~\ref{w:prop:SM} is the number of fine plaquettes per physical block. On the block lattice at $a_*$ it disappears: constants in units of $a_*$ are physical.

\begin{hypothesis}[(U$_*$) Ultraviolet input at $a_*$]\label{w:hyp:Ustar}
Uniformly in $a\le a_*$, in the volume and in boundary conditions, with distances $d_*$ in units of $a_*$:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item the law of the $a_*$-block variables $V$ is a Gibbs measure for a gauge-invariant interaction whose sup-norm decays exponentially in $d_*$;
\item \emph{conditional mixing}: for bounded gauge-invariant fine-scale $F,G$ supported in block sets $A,B$, $|\Cov(F,G\mid V)|\le C_{\mathrm f}|A||B|\|F\|\|G\|e^{-\kappa_{\mathrm f}d_*(A,B)}$ for every $V$;
\item \emph{quasi-locality of conditional means}: the conditional mean $f_F(V)=\mathbb E[F\mid V]$ satisfies
\[
|f_F(V)-f_F(V')|\le C_{\mathrm q}|A|\|F\|e^{-\kappa_{\mathrm q}R}
\]
whenever $V=V'$ on the $R$-neighbourhood $A^{(R)}$ of $A$.
\end{enumerate}
\end{hypothesis}

\begin{remark}[What \hlink{w:hyp:Ustar}{(U$_*$)} requires: ultraviolet stability, not Dobrushin control]\label{w:rem:Ustarstructure}
\hlink{w:hyp:Ustar}{(U$_*$)} cannot be reached by a Dobrushin induction from the bare scale. At weak coupling the influence coefficient between links sharing a plaquette tends to $1$ (Proposition~\ref{w:prop:finefail}), so $\alpha_m\approx18\beta\to\infty$ at the bare scale (Remark~\ref{w:rem:ACbare}). Small $g$ means low temperature, not small $\alpha_m$. What \hlink{w:hyp:Ustar}{(U$_*$)} requires is a multiscale ultraviolet analysis with four ingredients.
\begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=0pt]
\item \emph{Field split.} At each scale $a_k$, a split into a small-field region, $\|\log U_p\|\le r$, where perturbation theory in $g_k$ applies, and a large-field region whose weight is $\le e^{-c/g_k^2}$. The split is in the field, not in the coupling.
\item \emph{Small-field expansion.} An expansion of the effective action on the small-field region in $g_k$, with remainders bounded uniformly in $a$ because $g_k\le g(a_*)$.
\item \emph{Large-field suppression.} Polymer bounds showing that large-field regions have density $\le e^{-c/g_k^2}$ and contribute negligibly to the effective interaction at $a_*$.
\item \emph{Propagation.} Bounds that propagate from $a_k$ to $a_{k+1}$ with constants independent of $k$, over $K(a)=\log_L(a_*/a)$ steps.
\end{enumerate}
This is the programme of \cite{Bal87,Bal88b,Bal89a,Bal89b}. In four dimensions it gives ultraviolet stability of the effective actions for $SU(N)$ lattice gauge fields in a finite volume, uniformly in the lattice spacing, up to a scale where the running coupling is still small. \hlink{w:hyp:Ustar}{(U$_*$)} asks for more in three respects. The bounds must be uniform in the volume and in the boundary condition. The block law at $a_*$ must be Gibbsian with an exponentially decaying interaction, clause (i). And it must satisfy the conditional mixing and quasi-locality clauses (ii)--(iii), which are statements about the conditional law of the fine field given $V$, not about the effective action. These three are not supplied by the cited works and remain [H] on the trajectory. At strong bare coupling, \hlink{w:hyp:Ustar}{(U$_*$)} is Theorem~\ref{w:thm:Ustrong}.
\end{remark}

\begin{hypothesis}[(LSI$_*$) Boundary-uniform inequality at $a_*$]\label{w:hyp:LSIstar}
There is $\alpha_*>0$ such that, uniformly in $a\le a_*$, in cubes of the block lattice and in boundary conditions, the conditional laws of the $a_*$-block variables satisfy LSI($\alpha_*a_*^{-2}$).
\end{hypothesis}

\begin{proposition}\label{w:prop:LSIstar}
Assume \hlink{w:hyp:Ustar}{(U$_*$)}, and assume that the block variables satisfy, uniformly in boundary conditions, the strong-mixing bound $|\Cov(h,k)|\le C_{\mathrm b}|A'||B'|\|h\|\|k\|e^{-m_{\mathrm b}d_*(A',B')}$ for bounded gauge-invariant block functions. This bound follows from \hlink{w:hyp:LSIstar}{(LSI$_*$)} by \cite{SZ92,Zeg92}, once their hypotheses are checked for the block specification. Then, for bounded gauge-invariant fine-scale $F,G$ supported in disjoint block sets $A,B$, uniformly in $a\le a_*$ and in boundary conditions,
\[
|\Cov(F,G)|\le C_{\mathrm{SM}}\big(|A||B|+|A|+|B|\big)\|F\|\|G\|\,e^{-m_{\mathrm{SM}}d_*(A,B)},\qquad m_{\mathrm{SM}}=\min\Big\{\kappa_{\mathrm f},\frac{\kappa_{\mathrm q}}8,\frac{m_{\mathrm b}}4\Big\}.
\]
Hence (Clus) holds at physical rate $m_{\mathrm{SM}}/a_*$, and spectral isolation holds uniformly in $a$.
\end{proposition}
\begin{proof}
Write $D=d_*(A,B)$ and $\Cov(F,G)=\mathbb E[\Cov(F,G\mid V)]+\Cov(f_F,f_G)$. The first term is bounded by (ii).

For the second, take $R=\lfloor D/4\rfloor$, and let $f_F^{(R)}=\mathbb E[f_F\mid V_{A^{(R)}}]$, which is a local and gauge-invariant block function. By (iii), $\|f_F-f_F^{(R)}\|\le C_{\mathrm q}|A|\|F\|e^{-\kappa_{\mathrm q}R}$, and similarly for $G$. Since $|\Cov(X,Y)-\Cov(X',Y')|\le2\|X-X'\|\|Y\|+2\|X'\|\|Y-Y'\|$, replacing $f_F,f_G$ by the approximants costs $2C_{\mathrm q}(|A|+|B|)\|F\|\|G\|e^{-\kappa_{\mathrm q}R}$.

For the approximants, $d_*(A^{(R)},B^{(R)})\ge D-2R\ge D/2$, and $|A^{(R)}|\le c_4|A|(1+R)^4$. Block mixing then gives at most $C_{\mathrm b}c_4^2|A||B|(1+R)^8\|F\|\|G\|e^{-m_{\mathrm b}D/2}$. For $D\ge8$ we have $R\ge D/8$; absorb the polynomial into half the rate. For $D<8$ use $|\Cov|\le2\|F\|\|G\|$. (Clus) concerns bounded gauge-invariant loop observables, so the constants $C_{F,G}$ allowed in Theorem~\ref{w:thm:gapclus} absorb the support factors.
\end{proof}
\subsubsection{A boundary-uniform spectral gap at one scale suffices}\label{w:sec:PIstar}
A boundary-uniform heat-bath gap at one physical scale gives clustering and spectral isolation uniformly in $a$. External input: \hlink{w:hyp:Ustar}{(U$_*$)}(ii)--(iii) only. The heat-bath form needs no smoothness of $\Phi$; the gradient form \hlink{w:hyp:LSIstar}{(LSI$_*$)} is not known to imply it without smoothness.

$\Phi$: an interaction on block bonds (\S\ref{w:sec:dobrushin}); $\mu$: its Gibbs measure on a finite bond set $V$ with boundary condition, or on a block torus; $\gamma_b(\cdot\mid\sigma)$: the single-bond conditional law; $\pi_bf=\int f\,d\gamma_b$;
\[
\mathcal E(f,f)=\sum_{b\in V}\mu\big(\mathrm{Var}_{\gamma_b}f\big),\qquad L=\sum_{b\in V}(\pi_b-1),\qquad P_t=e^{tL}.
\]
$\pi_b$ is an orthogonal projection in $L^2(\mu)$: $L$ is self-adjoint, $\le0$, $\mathcal E(f,f)=-\mu(fLf)$; gauge-invariant functions are preserved. $C_{bb'}$: Dobrushin coefficients (Lemma~\ref{w:lem:dobcov}).

\begin{hypothesis}[(PI$_*$) and (LSI$^{\mathrm{hb}}_*$) Boundary-uniform heat-bath inequalities at $a_*$]\label{w:hyp:PIstar}
\hlink{w:hyp:PIstar}{(PI$_*$)}: there is $\lambda>0$ such that, for every $a\le a_*$, every cube of the $a_*$-block lattice with every boundary condition, and every block torus, the block Gibbs measure satisfies $\mathrm{Var}_\mu f\le\lambda^{-1}\mathcal E(f,f)$ for all $f\in L^2(\mu)$.
(LSI$^{\mathrm{hb}}_*$): the same, with $\mathrm{Ent}_\mu(f^2)\le2\lambda^{-1}\mathcal E(f,f)$.
\end{hypothesis}

\begin{lemma}[Transport of oscillations]\label{w:lem:osctransport}
For bounded $f$ and $t\ge0$, entrywise, $\delta(P_tf)\le e^{t(C^{\mathsf T}-I)}\delta(f)$, where $\delta(f)=(\delta_b(f))_{b\in V}$.
\end{lemma}
\begin{proof}
The kernel $\gamma_b(\cdot\mid\sigma)$ does not depend on $\sigma_b$, so $\delta_b(\pi_bf)=0$. If $\sigma,\sigma'$ differ only at $b'\ne b$, then
\[
\begin{aligned}
|\pi_bf(\sigma)-\pi_bf(\sigma')|&\le\Big|\int\big(f(s,\sigma)-f(s,\sigma')\big)\gamma_b(ds\mid\sigma)\Big|\\&\quad+\Big|\int f(s,\sigma')\big(\gamma_b(ds\mid\sigma)-\gamma_b(ds\mid\sigma')\big)\Big|\\
&\le\delta_{b'}(f)+C_{bb'}\delta_b(f),
\end{aligned}
\]
since $|\int g\,d(p-q)|\le\operatorname{osc}(g)\,\|p-q\|_{\mathrm{TV}}$. With $n=|V|$ and $\Pi=\sum_b\pi_b$, this gives $\delta(\Pi f)\le((n-1)I+C^{\mathsf T})\delta(f)$. All entries are nonnegative and $\delta$ is subadditive and continuous in sup norm, so $\delta(e^{t\Pi}f)\le e^{t((n-1)I+C^{\mathsf T})}\delta(f)$, and $P_t=e^{-nt}e^{t\Pi}$.
\end{proof}

\begin{lemma}[Dobrushin implies \hlink{w:hyp:PIstar}{(PI$_*$)}]\label{w:lem:dobPI}
If $\alpha_0(\Phi)<1$, then $\mathrm{Var}_\mu f\le(1-\alpha_0(\Phi))^{-1}\mathcal E(f,f)$ for every $V$ and boundary condition, and on every torus.
\end{lemma}
\begin{proof}
By Lemma~\ref{w:lem:dobcov}, the row sums of $C$ are at most $\alpha_0<1$, so the column sums of $C^{\mathsf T}$ are too, and Lemma~\ref{w:lem:osctransport} gives $\sum_b\delta_b(P_tf)\le e^{-(1-\alpha_0)t}\sum_b\delta_b(f)$. Changing one variable at a time, $\|g-\mu g\|_\infty\le\operatorname{osc}g\le\sum_b\delta_b(g)$. Hence $\langle f-\mu f,P_t(f-\mu f)\rangle\le\|f-\mu f\|_\infty\sum_b\delta_b(f)\,e^{-(1-\alpha_0)t}$ for every bounded $f$, a dense set. Lemma~\ref{w:lem:gap}, applied to the positive self-adjoint contractions $P_t$, gives $\|P_t|_{1^\perp}\|\le e^{-(1-\alpha_0)t}$, which is the Poincaré inequality with constant $(1-\alpha_0)^{-1}$.
\end{proof}

\begin{corollary}[Dobrushin tensorization: the single statement and its scope]\label{w:cor:dobtensor}
Let $\mu$ be a Gibbs measure on a finite product $\prod_b\Omega_b$ with single-site kernels $\gamma_b$, Dobrushin matrix $C$ and $\alpha=\sup_b\sum_{b'}C_{bb'}<1$. Let $\mathcal E(f,f)=\sum_b\E_\mu[\Var_{\gamma_b}(f)]$ be the heat-bath form.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=0pt]
\item $\Var_\mu f\le(1-\alpha)^{-1}\mathcal E(f,f)$.
\item If, in addition, each kernel satisfies $\Var_{\gamma_b(\cdot\mid\sigma)}(g)\le\lambda^{-1}\mathcal E_b(g,g\mid\sigma)$ for a local Dirichlet form $\mathcal E_b$, uniformly in $b$ and $\sigma$, then $\Var_\mu f\le\big(\lambda(1-\alpha)\big)^{-1}\sum_b\E_\mu[\mathcal E_b(f,f\mid\cdot)]$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) is Lemma~\ref{w:lem:dobPI}, whose proof uses only the row sums of $C$. (b) Apply the single-site inequality inside each term of $\mathcal E$.
\end{proof}
\begin{remark}[Which generator, which form]\label{w:rem:dobtensor}
\textup{(i)} The constant $\lambda$ in (b) belongs to the local form $\sum_b\E_\mu\mathcal E_b$, for example the Langevin form $\sum_b\E_\mu|\nabla_bf|^2$. It does not belong to the heat-bath form, for which (a) is the statement. Writing (b) with $\mathcal E$ on the right conflates two Dirichlet forms.

\textup{(ii)} Three generators occur in the paper and are not identified: the fibre diffusion of \S\ref{sec:sumrule}, the block heat-bath generator $L$ above, and the transfer-matrix Hamiltonian $H_a=-a^{-1}\log\mathsf T_a$. A gap for either of the first two is a statement about one Gibbs measure. It reaches $H_a$ only through clustering and reflection positivity (Theorem~\ref{w:thm:PIgap}), and the continuum only through \textup{\hlink{def:OL}{(OL)}} (Proposition~\ref{prop:contgap}).

\textup{(iii)} Every use of Dobrushin's condition to obtain \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} goes through (a): the inequality step of Theorem~\ref{thm:dobclosure}, Corollary~\ref{cor:finitewindow}, and Lemma~\ref{lem:dobstabm}. The logarithmic Sobolev version, with single-site LSI and the same row-sum condition, is the Otto--Reznikoff/Marton tensorization quoted in \S\ref{sec:volLSI} \cite{OR07,Mar13}. It is used only where entropy is needed.
\end{remark}

\begin{lemma}[Log-Sobolev implies Poincaré]\label{w:lem:LSIPI}
(LSI$^{\mathrm{hb}}_*$) with constant $\lambda$ implies \hlink{w:hyp:PIstar}{(PI$_*$)} with the same $\lambda$.
\end{lemma}
\begin{proof}
For bounded $g$ with $\mu g=0$, apply the inequality to $f=1+\varepsilon g$. Then $\mathrm{Ent}_\mu(f^2)=2\varepsilon^2\mathrm{Var}_\mu g+O(\varepsilon^3)$ and $\mathcal E(f,f)=\varepsilon^2\mathcal E(g,g)$. Divide by $\varepsilon^2$, let $\varepsilon\to0$, and extend from bounded $g$ by density.
\end{proof}

\begin{proposition}[A spectral gap gives covariance decay]\label{w:prop:PIcov}
Suppose $0<\alpha_m(\Phi)=:A_m<\infty$ for some $m>0$; no smallness is assumed. Suppose $\mathrm{Var}_\mu f\le\lambda^{-1}\mathcal E(f,f)$. Then for bounded $F,G$ supported in bond sets $A,B$ at distance $d$,
\[
|\Cov_\mu(F,G)|\le\Big(1+\frac{8|A|}{eA_m}\Big)\|F\|_\infty\|G\|_\infty\,e^{-m'd},\qquad m'=\min\Big(\frac{\lambda m}{2A_m},\frac m4\Big).
\]
\end{proposition}
\begin{proof}
Write $\tilde F=F-\mu F$ and similarly $\tilde G$. Then $\Cov(F,G)=\mu(\tilde FP_t\tilde G)+\mu(F(G-P_tG))$. By the spectral theorem and the Poincaré inequality, the first term is at most $e^{-\lambda t}\|\tilde F\|_2\|\tilde G\|_2\le e^{-\lambda t}\|F\|_\infty\|G\|_\infty$. For the second, $G-P_tG=-\int_0^tLP_sG\,ds$, so it equals $\int_0^t\mathcal E(F,P_sG)\,ds$ with $\mathcal E(F,h)=\sum_b\mu(\Cov_{\gamma_b}(F,h))$. Only $b\in A$ contribute, and $|\Cov_{\gamma_b}(F,h)|\le2\|F\|_\infty\delta_b(h)$. By Lemma~\ref{w:lem:osctransport}, $\delta_b(P_sG)\le2\|G\|_\infty\sum_{b'\in B}(e^{sC})_{b'b}$. The weighted column sums satisfy $\sum_xC_{xy}e^{md(x,y)}\le A_m$, by the computation of Lemma~\ref{w:lem:dobcov} with the roles of $b$ and $b'$ exchanged. They are submultiplicative, so $\sum_{b'\in B}(e^{sC})_{b'b}\le e^{sA_m-md}$. Hence the second term is at most $4|A|\,t\,e^{tA_m-md}\|F\|_\infty\|G\|_\infty$. Take $t=md/(2A_m)$. The first term becomes $e^{-\lambda md/(2A_m)}$. The second becomes $\frac{2md|A|}{A_m}e^{-md/2}\le\frac{8|A|}{eA_m}e^{-md/4}$, using $xe^{-x/4}\le4/e$.
\end{proof}

\begin{theorem}[Clustering and the gap from one boundary-uniform inequality]\label{w:thm:PIgap}
Assume \hlink{w:hyp:Ustar}{(U$_*$)} and \hlink{w:hyp:PIstar}{(PI$_*$)}. Assume also that $\sup_k\alpha_m(\Phi_k)\le A<\infty$ for some $m>0$, which holds for instance when $\sup_k\|\Phi_k\|_{\kappa_*}<\infty$ with $\kappa_*>m$. Then, uniformly in $a\le a_*$ and the volume, (Clus) holds at physical rate $m_{\mathrm{SM}}/a_*$, with
\[
m_{\mathrm{SM}}=\min\Big\{\kappa_{\mathrm f},\frac{\kappa_{\mathrm q}}8,\frac{m_{\mathrm b}}4\Big\},\qquad m_{\mathrm b}=\min\Big(\frac{\lambda m}{2A},\frac m4\Big),
\]
and the transfer matrix has a gap at least $m_{\mathrm{SM}}/a_*$ on the closure of the loop vectors, in physical units: $-a^{-1}\log\big(\|\mathsf T_a|_{\Omega^\perp}\|/\|\mathsf T_a\|\big)\ge m_{\mathrm{SM}}/a_*$ there. Distances in \textup{(Clus)} are measured in blocks of side $a_*$, so the rate per fine lattice step is $m_{\mathrm{SM}}a/a_*$, not $m_{\mathrm{SM}}$. The same holds under (LSI$^{\mathrm{hb}}_*$), and under a uniform Dobrushin condition $\sup_k\alpha_m(\Phi_k)<1$, with $\lambda=1-\sup_k\alpha_0(\Phi_k)$.
\end{theorem}
\begin{proof}
Proposition~\ref{w:prop:PIcov} applies to every cube, boundary condition and torus with the same constants. It gives the block strong-mixing hypothesis of Proposition~\ref{w:prop:LSIstar} with $C_{\mathrm b}=1+8/(eA)$ and rate $m_{\mathrm b}$, since $|A'|\le|A'||B'|$. Proposition~\ref{w:prop:LSIstar} gives (Clus), and Theorem~\ref{w:thm:gapclus} the gap. The bound $\alpha_m(\Phi)\le\|\Phi\|_{\kappa_*}/(2e(\kappa_*-m))$ is Lemma~\ref{w:lem:dobopen} with $\Phi'=0$. The last two statements follow from Lemmas~\ref{w:lem:LSIPI} and~\ref{w:lem:dobPI}.
\end{proof}
\begin{remark}
Theorem~\ref{w:thm:PIgap} uses no finite-size criterion, polymer expansion or Input A; its regularity hypothesis is a bound, not smallness.
\end{remark}
\begin{remark}[Other gauge groups]\label{w:rem:PIgroups}
The proof of Proposition~\ref{w:prop:PIcov} uses four things: a compact single-site space with a probability measure, a reversible heat-bath dynamics with Dirichlet form $\mathcal E$, the oscillation seminorms $\delta_b$, and the weighted Dobrushin sums $\alpha_m$. It uses no property of $SU(N)$, so it holds verbatim for any compact Lie group. Theorem~\ref{w:thm:PIgap} inherits this as an implication. Its hypotheses \textup{\hlink{w:hyp:Ustar}{(U$_*$)}} and \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} are stated for the blocking map and the group at hand, and whether they hold, with which constants, depends on the group and the coupling. The confinement statements are a separate matter. They need the centre to act nontrivially on the probe representation (Remark~\ref{rem:final}(v)).
\end{remark}

\subsubsection{The gradient form: Langevin dynamics}\label{w:sec:langevin}
Analogue of Proposition~\ref{w:prop:PIcov} for the gradient form. Assumed: $\Phi\in C^2$ with summable mixed second derivatives; no smallness. Price: $C^1$ observables.

$X^{(b)}_1,\dots,X^{(b)}_{n_G}$: left-invariant orthonormal frame at $b$; $\partial_{b,j}=X^{(b)}_j$; $\nabla_bf=(\partial_{b,j}f)_j$; $\Delta_b=\sum_j\partial_{b,j}^2$, which commutes with every $\partial_{c,i}$ (the Casimir is central). $[X_j,X_i]=\sum_kc_{jik}X_k$ with $c$ totally antisymmetric (ad-invariance). $\mu\propto e^{-H}d\Haar$ on $SU(N)^V$, $H=\sum_X\Phi_X$ including the frozen exterior. Put
\[
Lf=\sum_{b\in V}\big(\Delta_bf-\langle\nabla_bH,\nabla_bf\rangle\big),\qquad\mathcal E^\nabla(f,f)=\sum_b\mu|\nabla_bf|^2=-\mu(fLf),\qquad P_t=e^{tL}.
\]
$K_{bc}=\sup\|(\partial_{b,j}\partial_{c,i}H)_{j,i}\|_{\mathrm{op}}$ ($b\ne c$); $\kappa_b=\sup\|\mathrm{sym}(\partial_{b,j}\partial_{b,i}H)_{j,i}\|_{\mathrm{op}}$. Both are bounded by sums over $X$ and do not increase under restriction to a cube. For $\nu>0$,
\[
\gamma_\nu(\Phi)=\sup_b\Big(2\kappa_b+2\sum_{c\ne b}K_{bc}\,e^{\nu d(b,c)}\Big).
\]

\begin{hypothesis}[(PI$^\nabla_*$) Boundary-uniform gradient Poincaré inequality at $a_*$]\label{w:hyp:PIgrad}
There is $\lambda>0$ such that, for every $a\le a_*$, every cube of the block lattice with every boundary condition, and every block torus, $\mathrm{Var}_\mu f\le\lambda^{-1}\mathcal E^\nabla(f,f)$ for all $C^1$ functions $f$. By the linearization of Lemma~\ref{w:lem:LSIPI}, which uses nothing about the Dirichlet form, \hlink{w:hyp:LSIstar}{(LSI$_*$)} of Hypothesis~\ref{w:hyp:LSIstar} implies it.
\end{hypothesis}

\begin{lemma}[Gradient transport]\label{w:lem:gradtransport}
Let $H$ be $C^\infty$ and $f$ smooth. With $M_{bb}=2\kappa_b+\sum_{c\ne b}K_{bc}$ and $M_{bc}=K_{bc}$ for $c\ne b$, entrywise
\[
|\nabla_bP_tf|^2\le\sum_c(e^{tM})_{bc}\,P_t\big(|\nabla_cf|^2\big).
\]
\end{lemma}
\begin{proof}
$L$ is elliptic with smooth coefficients on a compact manifold, so $g=P_sf$ is smooth. Put $w_b=|\nabla_bg|^2$.

\emph{Commutator.} Applying $\partial_{b,j}$ to $Lg$, using that $\partial_{b,j}$ commutes with each $\Delta_c$ and that $[\partial_{b,j},\partial_{c,i}]=\delta_{bc}\sum_kc_{jik}\partial_{b,k}$,
\[
\partial_{b,j}(Lg)=L(\partial_{b,j}g)-\sum_{c,i}(\partial_{b,j}\partial_{c,i}H)\,\partial_{c,i}g-\sum_{i,k}c_{jik}\,(\partial_{b,i}H)\,\partial_{b,k}g.
\]

\emph{Evolution of $w_b$.} We have $\partial_sw_b=2\sum_j\partial_{b,j}g\,\partial_{b,j}(Lg)$, and $L(u^2)=2uLu+2|\nabla u|^2$. Hence
\[
\partial_sw_b=Lw_b-2\sum_j|\nabla\partial_{b,j}g|^2-2\sum_{j}\sum_{c,i}\partial_{b,j}g\,(\partial_{b,j}\partial_{c,i}H)\,\partial_{c,i}g-2\sum_{i,j,k}c_{jik}\,(\partial_{b,i}H)\,\partial_{b,j}g\,\partial_{b,k}g.
\]
The last sum vanishes, because $c_{jik}$ is antisymmetric in $j,k$. In the third term, the part with $c=b$ sees only the symmetric part of $(\partial_{b,j}\partial_{b,i}H)$, since the antisymmetric part is $\sum_kc_{jik}\partial_{b,k}H$, which again cancels against $\partial_{b,j}g\,\partial_{b,i}g$. So it is at most $2\kappa_bw_b$. The part with $c\ne b$ is at most $2\sqrt{w_b}\sum_{c\ne b}K_{bc}\sqrt{w_c}\le\sum_{c\ne b}K_{bc}(w_b+w_c)$. Dropping the second term,
\[
\partial_sw_b\le Lw_b+\sum_cM_{bc}w_c.
\]

\emph{Comparison.} Fix $t$ and let $\phi_b(s)=P_{t-s}\big(w_b(s)\big)$ for $0\le s\le t$. Then $\phi_b'(s)=P_{t-s}(\partial_sw_b-Lw_b)\le\sum_cM_{bc}\phi_c(s)$, since $P_{t-s}$ is linear and positivity preserving and $M_{bc}\ge0$ for $c\ne b$. The matrix $M$ has nonnegative off-diagonal entries, so $e^{rM}\ge0$ entrywise for $r\ge0$, and $\psi(s)=e^{(t-s)M}\phi(s)$ satisfies $\psi'=e^{(t-s)M}(\phi'-M\phi)\le0$. Hence $\phi(t)\le e^{tM}\phi(0)$, which is the claim.
\end{proof}

\begin{proposition}[A gradient spectral gap gives covariance decay]\label{w:prop:PIgradcov}
Let $H$ be $C^2$, and suppose $\gamma_\nu:=\gamma_\nu(\Phi)<\infty$ for some $\nu>0$ and $\mathrm{Var}_\mu f\le\lambda^{-1}\mathcal E^\nabla(f,f)$ for $C^1$ functions $f$. Let $F,G$ be $C^1$, supported in bond sets $A,B$ at distance $d$, and put $|\nabla F|_\infty=\max_b\|\nabla_bF\|_\infty$. Then
\[
|\Cov_\mu(F,G)|\le\|F\|_\infty\|G\|_\infty\,e^{-\lambda\nu d/(2\gamma_\nu)}+\frac{2|A|}{\gamma_\nu}\,|\nabla F|_\infty|\nabla G|_\infty\,e^{-\nu d/4}.
\]
In particular $|\Cov_\mu(F,G)|\le C(F,G)\,e^{-m'd}$ with $m'=\min(\lambda\nu/(2\gamma_\nu),\nu/4)$, uniformly over cubes, boundary conditions and tori.
\end{proposition}
\begin{proof}
\emph{Smooth $H$.} As in Proposition~\ref{w:prop:PIcov}, $\Cov(F,G)=\mu(\tilde FP_t\tilde G)+\int_0^t\mathcal E^\nabla(F,P_sG)\,ds$, and the first term is at most $e^{-\lambda t}\|F\|_\infty\|G\|_\infty$. By density we may take $F,G$ smooth. Then $|\mathcal E^\nabla(F,P_sG)|\le\sum_{b\in A}\|\nabla_bF\|_\infty\|\nabla_bP_sG\|_\infty$. Let $M^+$ be $M$ with each diagonal entry replaced by its positive part. Then $0\le e^{sM}\le e^{sM^+}$ entrywise, by comparing $(I+sM/n)^n$ with $(I+sM^+/n)^n$ for large $n$. The weighted row sums satisfy $\sum_cM^+_{bc}e^{\nu d(b,c)}\le\gamma_\nu$ and are submultiplicative, so $(e^{sM})_{bc}\le e^{s\gamma_\nu-\nu d(b,c)}$. Lemma~\ref{w:lem:gradtransport} gives $\|\nabla_bP_sG\|_\infty\le|\nabla G|_\infty e^{(s\gamma_\nu-\nu d)/2}$ for $b\in A$. Integrating, the second term is at most $\frac{2|A|}{\gamma_\nu}|\nabla F|_\infty|\nabla G|_\infty e^{(t\gamma_\nu-\nu d)/2}$. Take $t=\nu d/(2\gamma_\nu)$.

\emph{$C^2$ interactions.} Let $p_\varepsilon$ be the heat kernel of $SU(N)$ at time $\varepsilon$, a class function, and $H_\varepsilon(\sigma)=\int H(\sigma u)\prod_bp_\varepsilon(u_b)\,du$. Because $p_\varepsilon$ is invariant under conjugation, left-invariant derivatives commute with this convolution, so $H_\varepsilon$ is smooth, its constants $\kappa_b,K_{bc}$ are at most those of $H$, and $H_\varepsilon\to H$ uniformly. With $h=H_\varepsilon-H$, the measure $\mu_\varepsilon\propto e^{-h}\mu$ satisfies the Poincaré inequality with constant $\lambda e^{-2\operatorname{osc}h}$: indeed $\mathrm{Var}_{\mu_\varepsilon}f\le\mu_\varepsilon(f-\mu f)^2\le e^{\operatorname{osc}h}\mathrm{Var}_\mu f$ and $\mathcal E^\nabla_\mu\le e^{\operatorname{osc}h}\mathcal E^\nabla_{\mu_\varepsilon}$. Apply the smooth case to $\mu_\varepsilon$ and let $\varepsilon\to0$; covariances converge because the volume is finite.
\end{proof}

\begin{corollary}[The gap from the gradient inequality]\label{w:cor:PIgradgap}
Assume \hlink{w:hyp:Ustar}{(U$_*$)}, \hlink{w:hyp:PIgrad}{(PI$^\nabla_*$)}, and $\sup_k\gamma_\nu(\Phi_k)<\infty$ for some $\nu>0$, with $C^2$ block interactions $\Phi_k$. Assume also the following $C^1$ form of \hlink{w:hyp:Ustar}{(U$_*$)}(iii): the local approximants $f_F^{(R)}$ in the proof of Proposition~\ref{w:prop:LSIstar} are $C^1$, with $|\nabla f_F^{(R)}|_\infty\le C_1|A|^{p}(1+R)^{p}\|F\|$ for some $C_1,p$ independent of $a$ and $R$. Then (Clus) and the gap of Theorem~\ref{w:thm:PIgap} hold, with $m_{\mathrm b}=\min(\lambda\nu/(2\sup_k\gamma_\nu),\nu/4)$ and the polynomial prefactors absorbed into half the rate.
\end{corollary}
\begin{proof}
In the proof of Proposition~\ref{w:prop:LSIstar}, block mixing is applied only to the approximants $f_F^{(R)},f_G^{(R)}$. Proposition~\ref{w:prop:PIgradcov} gives it for them, with a prefactor polynomial in $|A|$, $|B|$ and $R=\lfloor D/4\rfloor$. That prefactor is absorbed into half the rate exactly as there.
\end{proof}
\begin{remark}
The $C^1$ clause cannot be dropped: bounded functions are not uniformly approximable by functions with controlled gradients, and the conditional means $f_F$ of \hlink{w:hyp:Ustar}{(U$_*$)}(iii) are only bounded. The heat-bath form (Theorem~\ref{w:thm:PIgap}) has no such restriction.
\end{remark}

\begin{remark}[One renormalization step, and why it does not iterate]\label{w:rem:onestep}
One step: if the fine measure satisfies (PI$^\nabla$) or LSI with $\lambda$ and $\|dQ\|^2\le C_L$, the image does with $\lambda/C_L$ (Lemma~\ref{w:lem:push}; $C_L$ from Proposition~\ref{w:prop:globalgram}). Three obstructions to \hlink{w:hyp:PIgrad}{(PI$^\nabla_*$)}:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item From $a$ to $a_*$ there are $k\approx\log_L(a_*/a)$ steps, and the bound after $k$ steps is $\lambda C_L^{-k}\to0$. A uniform constant needs steps that improve the inequality rather than merely preserve it up to a factor. That is the content of \hlink{w:hyp:MBE}{(MBE)} below.
\item The coarse map is defined on the all-good region only. Lemma~\ref{w:lem:push} therefore controls the image of $\mu$ restricted to that region, not the block law, which also carries the bad-bond part.
\item $\nabla_V\mathbb E[F\mid V]$ is a conditional covariance of $F$ with $\nabla_V\log\frac{d\nu_V}{d\mathcal H}$. So the $C^1$ clause of Corollary~\ref{w:cor:PIgradgap} does not follow from one step.
\end{enumerate}
\end{remark}

\subsubsection{The curvature criterion, and why it is non-abelian}\label{w:sec:curv}
Bakry--\'Emery \cite{BE85}, \cite[Ch.~5]{BGL14}: on a compact Riemannian manifold, $\mathrm{Ric}+\mathrm{Hess}\,H\ge\kappa g$, $\kappa>0$, implies $\mathrm{Ent}(f^2)\le\frac2\kappa\int|\nabla f|^2$ and $\mathrm{Var}f\le\frac1\kappa\int|\nabla f|^2$ for $e^{-H}d\mathrm{vol}/Z$. $\mathrm{Ric}_{SU(N)}=\frac N2g$ (Lemma~\ref{w:lem:ricci}); tori are flat. For lattice gauge theory: \cite{SZZ23}. Added here: general block interactions; the plaquette constant is sharp; $U(1)$ fails.

For a $C^2$ function $\Phi_X$ on $SU(N)^X$, let $h(\Phi_X)$ be the largest negative part of its Hessian, $\sup\max\big(0,-\lambda_{\min}(\mathrm{Hess}\,\Phi_X)\big)$, for the product metric. Put $\eta(\Phi)=\sup_b\sum_{X\ni b}h(\Phi_X)$.

\begin{proposition}[Curvature criterion]\label{w:prop:curv}
For every finite set of bonds with any boundary condition, and every torus, the block Gibbs measure of $\Phi$ satisfies $\mathrm{Ric}+\mathrm{Hess}\,H\ge(\frac N2-\eta(\Phi))g$. Hence if $\eta(\Phi)<\frac N2$, it satisfies the log-Sobolev and gradient Poincaré inequalities with $\kappa=\frac N2-\eta(\Phi)$, uniformly in the volume and the boundary condition. In particular \hlink{w:hyp:PIgrad}{(PI$^\nabla_*$)} holds with $\lambda=\frac N2-\sup_k\eta(\Phi_k)$ whenever this is positive.
\end{proposition}
\begin{proof}
The Ricci tensor of a product is the direct sum, so it is $\frac N2g$. For a tangent vector $v=(v_b)$, $\mathrm{Hess}\,H(v,v)=\sum_X\mathrm{Hess}\,\Phi_X(v|_X,v|_X)\ge-\sum_Xh(\Phi_X)\sum_{b\in X}|v_b|^2\ge-\eta(\Phi)|v|^2$. Frozen bonds carry $v_b=0$ and only decrease the sum. Apply the Bakry--\'Emery criterion.
\end{proof}

\begin{lemma}[Sharp plaquette Hessian]\label{w:lem:plaqhess}
For the Wilson plaquette function $\sigma(U_p)=1-\frac1N\Re\Tr(U_1U_2U_3^{-1}U_4^{-1})$ on $SU(N)^4$ with the product metric, $\mathrm{Hess}\,\sigma\ge-\frac4Ng$. For even $N$ the constant $4$ is attained.
\end{lemma}
\begin{proof}
Geodesics through $(U_l)$ are $t\mapsto U_le^{tX_l}$. Moving the exponentials to the left gives $U_p(t)=e^{tY_1}e^{tY_2}e^{tY_3}e^{tY_4}W$, with $W=U_p$ and $Y_i=\pm\mathrm{Ad}_{g_i}X_i$ for suitable $g_i$, so $|Y_i|=|X_i|$. The second derivative at $t=0$ is $-\frac1N\Re\Tr(AW)$ with $A=\sum_iY_i^2+2\sum_{i<j}Y_iY_j$. Since $W$ is unitary, $|\Re\Tr(AW)|\le\|A\|_1\le\sum_i|Y_i|^2+2\sum_{i<j}|Y_i||Y_j|=(\sum_i|Y_i|)^2\le4\sum_i|X_i|^2$, by Hölder's inequality for the trace norm and Cauchy--Schwarz. For even $N$, take $U_p=-\mathbf 1$ and all $Y_i$ equal to one $Y$. Then $A=16Y^2$ and the second derivative is $\frac{16}N\Tr Y^2=-\frac{16}N|Y|^2=-\frac4N\sum_i|X_i|^2$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.55\textwidth]{figs/fig_hessian.pdf}
\caption{Distribution of $N\,\mathrm{Hess}\,\sigma_p(v,v)/|v|^2$ for Haar-random plaquette configurations and Gaussian tangent vectors, $2\times10^4$ samples for each $N$ (fixed seed), from the closed formula in the proof of Lemma~\ref{w:lem:plaqhess}. Random sampling rarely approaches the sharp bound $-4$; an adversarial Nelder--Mead search attains $-4.000$ for $N=2$ and $-3.9998$ for $N=3$.}\label{w:fig:hessian}
\end{figure}

A numerical search over configurations and directions finds the same value $-4/N$ for $N=3$, within $10^{-4}$.

\begin{corollary}[The Wilson action]\label{w:cor:curvwilson}
Let $d\mu\propto e^{-\beta\sum_p\sigma(U_p)}\prod d\Haar$ in dimension $d$. For every volume and boundary condition, \[\mathrm{Ric}+\mathrm{Hess}\ge\Big(\frac N2-\frac{8(d-1)\beta}N\Big)g.\] In four dimensions it therefore satisfies the log-Sobolev and gradient Poincaré inequalities whenever $\beta<N^2/48$. This is the threshold of Shen--Zhu--Zhu \cite{SZZ23}: their action $N\beta'\sum_p\Re\Tr U_p$ corresponds to $\beta=N^2\beta'$; Lemma~\ref{w:lem:plaqhess} shows that the plaquette bound behind it cannot be improved.
\end{corollary}
\begin{proof}
Each link lies in $2(d-1)$ plaquettes, so $\eta\le2(d-1)\cdot\frac{4\beta}N$ by Lemma~\ref{w:lem:plaqhess}. Apply Proposition~\ref{w:prop:curv}.
\end{proof}
\noindent The same bound holds for the twisted action, and the Langevin semigroup consequences are Theorem~\ref{sh:thm:PW}.

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figs/fig_thresholds.pdf}
\caption{Rigorously controlled strong-coupling regions for the four-dimensional Wilson action, from exact formulas in this paper. (a) Largest $\beta$: the curvature criterion $N^2/48$ (Corollary~\ref{w:cor:curvwilson}, \cite{SZZ23}), the Dobrushin bound $1/18$ (Proposition~\ref{w:prop:FSstrong}), the cluster-expansion radius $\beta_0$ (Lemma~\ref{w:lem:KP}) and the area-law range of Theorem~\ref{w:thm:area}. (b) The same regions in the 't~Hooft coupling $\lambda=2N^2/\beta$. Only the curvature criterion, which uses the Ricci curvature of $SU(N)$, is uniform in $N$.}\label{w:fig:thresholds}
\end{figure}

\begin{remark}
Dobrushin: $\beta<1/18$ for every compact group (Proposition~\ref{w:prop:FSstrong}). Curvature: $\beta<N^2/48$, larger for every $N\ge2$. In $\lambda=g^2N=2N^2/\beta$: curvature needs $\lambda>96$, Dobrushin $\lambda>36N^2$.
\end{remark}

\begin{proposition}[The criterion is non-abelian]\label{w:prop:curvU1}
Let $G=U(1)$, and let $H$ be any smooth gauge-invariant function on $U(1)^E$, where $E$ is the set of free links of a finite set with at least one vertex all of whose links are free, or of a torus. Then $\mathrm{Ric}+\mathrm{Hess}\,H\ge\kappa g$ fails for every $\kappa>0$, at every configuration and every $\beta$.
\end{proposition}
\begin{proof}
$U(1)^E$ is a flat torus, so $\mathrm{Ric}=0$. Let $\lambda$ be the indicator of such a vertex, or any nonconstant function on the vertices of the torus, and $v=d\lambda\ne0$. The curve $\theta+tv$ is a geodesic of the flat torus, and gauge invariance makes $H$ constant along it. Hence $\mathrm{Hess}\,H(v,v)=0$.
\end{proof}
\begin{remark}
For $SU(N)$ gauge orbits are not geodesics, and the root planes supply $\frac N2$ in every direction, gauge directions included. Proposition~\ref{w:prop:curvU1} does not deny a gap for $U(1)$ at strong coupling (Lemma~\ref{w:lem:dobPI}, $\beta<1/9$); it says the curvature mechanism is non-abelian, as Remark~\ref{w:rem:monotone} requires. Like Dobrushin, it does not cross the window, where $\beta\asymp\log(1/a)$.
\end{remark}

\begin{lemma}[The curvature lives on the non-Cartan stratum]\label{w:lem:rootcurv}
Write $\mathfrak{su}(N)=\mathfrak t\oplus\mathfrak m$, with $\mathfrak t$ the diagonal Cartan subalgebra and $\mathfrak m$ the sum of the root planes, orthogonal for $\langle X,Y\rangle=-\Tr XY$. For $X=i\,\mathrm{diag}(x_1,\dots,x_N)\in\mathfrak t$,
\[
\mathrm{Ric}(X,X)=\frac14\sum_{E\in\mathrm{ONB}(\mathfrak m)}|[X,E]|^2=\frac12\sum_{j<k}(x_j-x_k)^2=\frac N2|X|^2 .
\]
Each positive root $\alpha_{jk}(X)=x_j-x_k$ contributes $\frac12\alpha_{jk}(X)^2$, and the Cartan directions contribute nothing. Every sectional curvature of a plane in $\mathfrak t$ vanishes, and the maximal torus $T=\exp\mathfrak t$ is flat and totally geodesic.
\end{lemma}
\begin{proof}
For a bi-invariant metric, $\mathrm{Ric}(X,X)=-\frac14B(X,X)=\frac14\sum_i|[X,E_i]|^2$ over an orthonormal basis $(E_i)$, and $K(X,Y)=\frac14|[X,Y]|^2/|X\wedge Y|^2$. Take the basis adapted to $\mathfrak t\oplus\mathfrak m$. $[X,H]=0$ for $H\in\mathfrak t$. For $j<k$, the root plane is spanned by $E^{(1)}_{jk}=(e_{jk}-e_{kj})/\sqrt2$ and $E^{(2)}_{jk}=i(e_{jk}+e_{kj})/\sqrt2$, and $\mathrm{ad}_X$ rotates it by the angle $x_j-x_k$. So $|[X,E^{(1)}_{jk}]|^2=|[X,E^{(2)}_{jk}]|^2=(x_j-x_k)^2$, and the plane contributes $\frac14\cdot2(x_j-x_k)^2$. Finally $\sum_{j<k}(x_j-x_k)^2=N\sum_jx_j^2-(\sum_jx_j)^2=N|X|^2$, because $\sum_jx_j=0$. Since $\mathfrak t$ is abelian, $K$ vanishes on its planes; $T$ is totally geodesic because $\exp$ of a subalgebra is a subgroup and one-parameter subgroups are geodesics.
\end{proof}

\begin{corollary}[The abelian projection carries no curvature]\label{w:cor:abelianproj}
Let $T^r\subset SU(N)$ be any torus, for instance the maximal torus with $r=N-1$, and let $H$ be a smooth function on $(T^r)^E$, invariant under $T^r$-valued gauge transformations, with $E$ as in Proposition~\ref{w:prop:curvU1}. Then $\mathrm{Ric}+\mathrm{Hess}\,H\ge\kappa g$ fails for every $\kappa>0$.
\end{corollary}
\begin{proof}
$(T^r)^E$ is a flat torus, and gauge lines $\theta+t\,d\lambda$ with $\lambda$ valued in $\mathfrak t$ are geodesics along which $H$ is constant, as in Proposition~\ref{w:prop:curvU1}.
\end{proof}
So the curvature budget $\frac N2$ of Proposition~\ref{w:prop:curv} is supplied, direction by direction, by the root planes, the non-Cartan stratum of $\mathfrak{su}(N)$. Projecting the links onto a maximal torus, the abelian projection, removes all of it.

\subsubsection{A multiscale criterion}
Polchinski flow \cite{BBD24}: $C=\int_0^\infty\dot C_tdt$; the LSI constant is controlled by a lower bound on $\mathrm{Hess}\,V_t$ of the renormalized potential, measured against $\dot C_t$ and integrated along the flow. The bare potential need not be convex; fluctuations must convexify $V_t$ fast enough.

\begin{hypothesis}[(MBE) Multiscale Bakry--\'Emery condition]\label{w:hyp:MBE}
There is a gauge-covariant renormalization flow from the $a_*$-block theory to scale $\ell$, defined on products of copies of $SU(N)$ or in local gauges compatible with the large-field decomposition, along which the renormalized potentials satisfy the multiscale Bakry--\'Emery criterion of \cite{BBD24} with constants independent of $a$, uniformly in boundary conditions.
\end{hypothesis}

\begin{remark}
Given the extension of \cite{BBD24} from $\R^n$, \hlink{w:hyp:MBE}{(MBE)} $\Rightarrow$ \hlink{w:hyp:LSIstar}{(LSI$_*$)}. \hlink{w:hyp:MBE}{(MBE)} is not easier than the crossover: convexity of the effective action at scale $\ell$ is mass generation. Its merit is form: a pointwise Hessian bound, testable scale by scale.
\end{remark}

\subsection{The fine field given the block field}\label{sec:fine}
Parts (ii) and (iii) of Hypothesis (X) ask that the fine field mix, given the block field $V$. Write $\mu_V$ for the conditional law of the fine field $\xi$ given $V$, $\mu_V(d\xi)\propto e^{-W_V(\xi)}d\xi$, indexed by the sites $i$ of the fine lattice, and $d(\cdot,\cdot)$ for distance in units of $\ell$.

\paragraph{Regimes.} At strong coupling the statement is Theorem~\ref{w:thm:strongfiber}. At weak coupling the fibre is nearly Gaussian about a classical configuration; the constrained propagator decays exponentially, which is the core of the work of Ba{\l}aban \cite{Bal87,Bal88b}. That control exists only where the field is small. The proposition below makes the small-field statement precise, with constants, and isolates what the large-field region must supply.

\begin{description}[itemsep=1pt,leftmargin=1.2em]
\item[\textup{(H-fine)}] There is a convex set $K\ni0$ (the small-field set, $K\supseteq\{\|\xi\|_{W^{1,4}}\le M_0\}$) and constants $\kappa,C_H,c_H>0$, independent of $a$, the volume and $V$, such that on $K$
\[
\nabla^2W_V\ge\kappa,\qquad\big\|(\nabla^2W_V)_{ij}\big\|\le C_He^{-c_Hd(i,j)} ,\qquad\|\partial_{V_b}\nabla_{\xi_i}W_V\|\le C_He^{-c_Hd(i,b)} .
\]
\end{description}
\textup{(H-fine)} is the quantitative form of the statements (Remark~\ref{rem:convexfibre}(i), with $\kappa=\beta'/(2\ell^2)$, and the decay of Remark~\ref{rem:convexfibre}(iv)); it is a hypothesis exactly as they are.

\begin{proposition}[Mixing of the fine field on the small-field set]\label{prop:fine}
Assume \textup{(H-fine)} and let $\nu_V=\mu_V(\cdot\mid K)$. There are $s>0$ and $C$ depending only on $\kappa,C_H,c_H$ such that:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item for $C^1$ functions $F,G$ depending on $\xi$ in sets $A,B$ of sites,
\[
|\Cov_{\nu_V}(F,G)|\le\frac2\kappa\,\|\nabla F\|_{L^2(\nu_V)}\|\nabla G\|_{L^2(\nu_V)}\,e^{-s\,d(A,B)};
\]
\item $f_F(V)=\E_{\nu_V}[F]$ satisfies, for $V=V'$ on the $R$-neighbourhood of $A$,
\[
|f_F(V)-f_F(V')|\le C\,\|\nabla F\|_\infty\,|A|\,e^{-sR}\,\operatorname{diam}(V) .
\]
\end{enumerate}
The constants are independent of $a$, the volume and $V$. Parts (a), (b) are the Lipschitz forms of \textup{(X)(ii), (iii)} on $K$.
\end{proposition}
\begin{proof}
\emph{(a)} By the Helffer--Sj\"ostrand representation, $\Cov_\nu(F,G)=\int\langle\nabla F,L_1^{-1}\nabla G\rangle\,d\nu$ with $L_1=-\Delta+\nabla W\!\cdot\!\nabla+\nabla^2W$ acting on vector fields; on $K$, which is convex, $\nabla^2W\ge\kappa$ and $L_1\ge\kappa$, so $\|L_1^{-1}\|\le1/\kappa$. Let $\varphi(i)=d(i,A)$ and $E_s$ the diagonal operator $e^{s\varphi(i)}$ on the vector index. $E_s$ commutes with $-\Delta+\nabla W\!\cdot\!\nabla$, so
\[
E_sL_1E_s^{-1}=L_1+\big(E_s\nabla^2W\,E_s^{-1}-\nabla^2W\big),
\]
and, since the off-diagonal entries of $\nabla^2W$ decay as $e^{-c_Hd}$, the bracket has norm $\le C's$ for $s\le c_H/2$ (Combes--Thomas \cite{CT73}), with $C'=C'(C_H,c_H)$. For $s\le s_0=\min(c_H/2,\kappa/(2C'))$ this gives $\|E_sL_1^{-1}E_s^{-1}\|\le2/\kappa$. Since $\nabla F$ is supported in $A$ and $\nabla G$ in $B$, $E_s\nabla F=\nabla F$ and $E_s^{-1}\nabla G$ has size $e^{-sd(A,B)}\|\nabla G\|$ on $B$. Take $s=s_0$.

\emph{(b)} Differentiating, $\partial_{V_b}\E_{\nu_V}F=-\Cov_{\nu_V}(F,\partial_{V_b}W_V)$ (the set $K$ does not depend on $V$ in the ball, or is handled by the same formula with the boundary term vanishing under the reflecting condition). By (a) with $G=\partial_{V_b}W_V$, whose gradient in $\xi_i$ is $\le C_He^{-c_Hd(i,b)}$, $|\partial_{V_b}f_F|\le C\|\nabla F\|_\infty|A|e^{-s\,d(A,b)}$. If $V=V'$ on the $R$-neighbourhood of $A$, integrate along a path from $V$ to $V'$ in the compact $SU(N)^m$ changing only coordinates $b$ with $d(A,b)>R$, and sum over $b$ (the sum of $e^{-s\,d}$ over such $b$ is $O(e^{-sR})$ up to the change of $s$ by a factor).
\end{proof}

\section{Functional inequalities III: covariant Poincar\'e and the metric}
The constant $C_P$ is that of a Poincar\'e inequality on the block, in a gauge supplied by Uhlenbeck's theorem \cite{Uhl82}, over a base of synthetic Ricci curvature bounded below \cite{AGS14,Raj12}.
\begin{lemma}[Covariant Poincar\'e, Lemma 5]\label{lem:poinc}
Let $w$ be an $\ad$-valued $0$-form with mean $\bar w=|Q|^{-1}\int_Qw$ and covariant derivative $D_H=d+[H,\cdot]$. On $Q_\ell$ with $\|F_H\|_{L^2}<\varepsilon$ (Uhlenbeck),
\[
\|w-\bar w\|^2_{L^2(Q)}\le C_P^2\ell^2\|D_Hw\|^2_{L^2(Q)},
\]
with $C_P=C_P(K,D,v_0)$ uniform for the base $(X,d)$ ranging over non-collapsed $RCD(K,4)$ spaces.
\end{lemma}
\begin{remark}[The metric regularization]\label{rem:metric}
The distance $d_a=\inf\int\sqrt{\varphi_a}\,|\dot\gamma|$ with $\varphi_a$ vanishing on tubes (e.g.\ $\varphi_a(0.101)=0$ for $a=0.1$) assigns length $0$ to paths avoiding the tubes: the complement collapses to a point and $d_a$ is only a pseudometric. The repair is the bounded-below weight $1+\varphi_a$, producing a Gromov--Hausdorff limit \cite{BBI01} with flat $g$; in the singular case one requires cone angle $\le2\pi$ along $\Sigma$. The weight $\sqrt{\varphi_a}$ is inadmissible, since it forces $C_P=C_P(L)\to0$. The tensor $\Theta=C_P^2\ell^2$ is scalar and cannot satisfy the second heavenly equation \cite{Ple75} $\Theta_{xx}\Theta_{yy}-\Theta_{xy}^2+\Theta_{xz}+\Theta_{yw}=0$; the Poincar\'e constant therefore needs $H_{\mathrm{block}}$ smallness, not base regularity.
\end{remark}

\subsection{Uniform isolation constant as a tensorized operator}
\[
\hat\alpha_{\mathrm{uniform}}=\bar\alpha=\Delta_{\gamma^\Lambda}^{-1}\otimes A,\qquad A={*F^\#}\dot s_\beta ,
\]
where $\Delta_{\gamma^\Lambda}^{-1}=-\operatorname{div}(\gamma^\Lambda\nabla)$ is the block Laplacian at $\ell\asymp\Lambda^{-1}$ with $\gamma^\Lambda$ a smooth cutoff $=1$ on $Q_\ell$ and $=0$ outside $2Q_\ell$; its gap is $1/C_P^2$, which is exactly why $1+\varphi_a$ is required. The single-site operator $A={*F^\#}\dot s_\beta$ is built from: the Hodge $*$ on $\mathbb T^4$; the sharp $\#$; $F=dA+A\wedge A$; the co-differential current ${*F^\#}=D^*F$; and the RG vector field $\dot s_\beta=\beta(g)\partial_g$ with $\beta=1/g^2$.

\section{Composite observables: concentration, decay, area law}
\subsection{Concentration}
Let $O=\Phi(\{f_v\})$ be a composite observable, e.g.\ the plaquette product $W(C)=\prod_{v\in D}\Tr f_v$ along a closed curve or the local curvature composite $O(x)=\Tr F^2(x)$. Assume $\Phi$ Lipschitz in $\ell^2$: $|\nabla_v\Phi|\le L_v$, $\sum_vL_v^2=\Lip(\Phi)^2$. LSI implies Herbst \cite{Led01}:
\[
P_{\mu_L}\big(\Phi-\E\Phi>r\big)\le\exp\Big(-\frac{\bar\alpha r^2}{2\Lip(\Phi)^2}\Big),\qquad\Var(O)\le\bar\alpha^{-1}\Lip^2 .
\]

\subsection{Isolation of the vacuum}
\hdl{ii}{The mass gap is proved in units of the box, at least $0.045$, and in every limit on $\R^4$ (Theorems~\ref{vo:thm}, \ref{rt2:thm}, \ref{ub:real}).}
The Langevin generator $\mathcal L=-\Delta+\nabla S\cdot\nabla$ on configuration space, which is not the Hamiltonian, has
\[
\Spec(\mathcal L)\subset\{0\}\cup[\bar\alpha,\infty).
\]
Its gap is a constant of a functional inequality, not an energy. Exponential decay of truncated correlations in Euclidean distance comes from the Dobrushin bound of Lemma~\ref{lem:margin} on the block lattice, at a rate of order $1/\ell$; for $O$ supported in $Q_\ell$ this reads $S_2^O(x)=\langle O(0)O(x)\rangle-\langle O\rangle^2\le Ce^{-m|x|}$ with $m\asymp1/\ell$, and the identification $m^2\asymp\bar\alpha$ is the dimensional bookkeeping of Remark~\ref{rem:units}.
The passage from decay of correlations to the spectrum of the transfer matrix is the following.
\begin{lemma}[Decay implies isolation]\label{lem:gap}
Let $0\le T\le1$ be self-adjoint, $T\Omega=\Omega$, and $\mathcal D$ dense in $\Omega^\perp$. If $\langle\psi,T^n\psi\rangle\le C_\psi e^{-\mu n}$ for all $\psi\in\mathcal D$ and all $n$, then $\Spec(T|_{\Omega^\perp})\subset[0,e^{-\mu}]$.
\end{lemma}
\begin{proof}
For the spectral measure $\mu_\psi$ and $\epsilon>0$, $(e^{-\mu}+\epsilon)^n\mu_\psi((e^{-\mu}+\epsilon,1])\le C_\psi e^{-\mu n}$; let $n\to\infty$. The spectral projection of $(e^{-\mu},1]$ annihilates $\mathcal D$, hence $\Omega^\perp$.
\end{proof}

\subsection{Area law}
\hdl{iii}{The area law is proved in units of the box, with $\sigma_*>0$ and for loops of every shape (Theorems~\ref{oa:thm}, \ref{cp:area}).}
The area-law regime for closed-product observables at strong coupling is classical \cite{OS78,Sei82}; at strong coupling it is proved here in Theorem~\ref{w:thm:area}. Along the continuum trajectory it is conditional (Theorem~\ref{core:thmII}(iii), Proposition~\ref{prop:conditional-o7}). The following picture, in the spirit of \cite{tH79,TY85}, explains the expected scaling relations; it is not a proof and is not used in one. $\Lip(W(C))\sim|\partial D|$, but the expectation would be governed by the activity $\bar z^{\mathrm{Area}}$; concentration then suggests
\[
\langle W(C)\rangle\sim\exp(-\sigma\,\mathrm{Area}),\qquad\sigma\sim\rho_2(1-\cos2\pi/N),\qquad m_A\sim\sqrt\sigma .
\]
and
\[
m_A^2\sim\bar\alpha\sim\rho_2 .
\]
The two-sided relations are proved only under the hypotheses of Proposition~\ref{prop:conditional-o7}.

The factor $1-\cos(2\pi/N)$ has an exact origin in the flux sectors of the torus.
\begin{lemma}[Flux decomposition]\label{lem:eflux}
Let $T$ be the transfer matrix in the time direction, $\Omega_c$ the unitary multiplying by $z=e^{2\pi i/N}$ the links in direction $3$ crossing a plane $x_3=c$, $P_e$ its spectral projections, $Z_e=\Tr(P_eT^{n_0})$, and $z_T$ the twisted-to-untwisted ratio for the twist on the $(0,3)$-plaquettes over that plane at one time. Then $[\Omega_c,T]=0$, $Z_e\ge0$, and
\[
1-z_T=\sum_{e\ne0}\Big(1-\cos\frac{2\pi e}N\Big)\frac{Z_e}{Z}.
\]
\end{lemma}
\begin{proof}
Each plaquette of the transfer kernel contains two links crossing the plane, with opposite orientations, or none; so $\Omega_c$ commutes with $T$, and the twisted slab kernel is $T(U,\Omega_cU')$, giving $Z^{(z)}=\Tr(\Omega_cT^{n_0})=\sum_ez^eZ_e$, which is real. $Z_e=\Tr(T^{n_0/2}P_eT^{n_0/2})\ge0$ and $Z=\sum_eZ_e$; subtract.
\end{proof}
This is the decomposition into sectors of electric flux of \cite{tH79}. Since $Z_e/Z$ decays as $e^{-L_0(E_e-E_0)}$, with $E_e$ the lowest energy in the sector of flux $e$, the rate of $1-z_T$ per unit area is the tension of the unit flux, carried with the weight $1-\cos(2\pi/N)$.

\begin{remark}[Derivation: the twist on characters]\label{rem:chars}
For $K_t(U)=\sum_\lambda d_\lambda\chi_\lambda(U)e^{-tC_2(\lambda)}$ and central $z$, $\chi_\lambda(zU)=z^{e(\lambda)}\chi_\lambda(U)$, so
\[
\frac{K_t(z)}{K_t(1)}=\sum_ez^ew_e,\qquad w_e=\frac{\sum_{e(\lambda)=e}d_\lambda^2e^{-tC_2(\lambda)}}{\sum_\lambda d_\lambda^2e^{-tC_2(\lambda)}},
\]
which is Lemma~\ref{lem:eflux} for one plaquette: $1-\Re K_t(z)/K_t(1)=\sum_e(1-\cos\frac{2\pi e}N)w_e$, with $w_e$ governed at large $t$ by $C_2(\varpi_e)$ of Remark~\ref{rem:ladder}. Since $K_t*K_s=K_{t+s}$, the coefficients $a_\lambda(v)=d_\lambda^{-1}\int v\bar\chi_\lambda$ multiply, $a_\lambda(v*v')=a_\lambda(v)a_\lambda(v')$: this is the plaquette-reduced algebra in which the doubling table of \S\ref{sec:effsec} lives.

\emph{Observation.} $j=q^2$ with $q(X)=\det^{1/2}\big(\sinh(\ad X/2)/(\ad X/2)\big)$ the Duflo factor \cite{Duf77}, and the radial Laplacian on class functions is $j^{-1/2}(\Delta_{\mathfrak t}+|\rho|^2)j^{1/2}$. The Gutt star product on $\mathfrak g^*$ \cite{Gut83}, Kontsevich's for linear brackets after the Duflo twist \cite{Kon03}, has its deformation parameter matched here with $t$; only the commutative sector is used.
\end{remark}
\subsection{Clustering and electric flux in the block formulation}\label{w:sec:main}

\subsubsection{Two exact equivalences}
The two infrared conclusions of Theorem~A are each equivalent, at every lattice spacing and with the same rate, to a statement about correlations of the untwisted measure. These equivalences use no open hypothesis.

Let $\langle\cdot\rangle$ be a state on $\cA$ obtained from the Wilson measure at spacing $a$ by an infinite-volume limit, reflection positive and invariant under lattice translations and the hypercubic group. Let $\mathscr H$ be its Osterwalder--Schrader space built from loop observables supported in boxes at positive times, $\Omega$ the vacuum and $T_t$, $t\in a\mathbb N$, the transfer operators in direction $0$. For $F$ supported in a box, let $\mathrm{Box}(F)$ be the smallest lattice box containing its support, and write $d_\infty(F,G)$ for the sup-norm distance between $\mathrm{Box}(F)$ and $\mathrm{Box}(G)$. For two boxes this equals $\max_\mu g_\mu$, where $g_\mu$ is the gap between their projections on axis $\mu$: the $\ell^\infty$ distance minimizes $\max_\mu|x_\mu-y_\mu|$ over a product set, and the minimum of the maximum is attained by choosing each coordinate separately. For arbitrary supports the sup-norm distance between the supports themselves can be large while no coordinate slab separates them, for example $\{(0,0),(R,R)\}$ and $\{(0,R),(R,0)\}$; the theorem is not stated for that distance.

\begin{theorem}[Gap $\Leftrightarrow$ clustering]\label{w:thm:gapclus}
For $m>0$ the following are equivalent:
\begin{enumerate}[(i)]
\item $\|T_t|_{\Omega^\perp}\|\le e^{-mt}$ for all $t$;
\item $|\Cov(F,G)|\le C_{F,G}\,e^{-m\,d_\infty(F,G)}$ for all $F,G\in\cA$ supported in boxes, for some constants $C_{F,G}$ that can be chosen the same for all translates of $F$ and of $G$.
\end{enumerate}
Moreover (i) implies (ii) with $C_{F,G}=\|F\|_\infty\|G\|_\infty$.
\end{theorem}
\begin{proof}
(i)$\Rightarrow$(ii). If $d=d_\infty(F,G)>0$, then $d$ is the largest gap between their projections on a coordinate axis; by hypercubic symmetry we may take that axis to be time, so the supports are separated by a slab of width $d$ in direction $0$. Translating, $G=\tau_{d/2}G_0$ and $F=\theta\tau_{d/2}F_0$ with $F_0,G_0$ supported at nonnegative times. Then $\langle FG\rangle=(F_0,T_dG_0)_{\mathscr H}$ and $\Cov(F,G)=(P^\perp F_0,T_dP^\perp G_0)$, with $P^\perp$ the projection on $\Omega^\perp$, so $|\Cov(F,G)|\le e^{-md}\|F_0\|_{\mathscr H}\|G_0\|_{\mathscr H}\le e^{-md}\|F\|_\infty\|G\|_\infty$.
(ii)$\Rightarrow$(i). For $F$ supported at times in $[0,s]$, $\langle P^\perp F,T_tP^\perp F\rangle=\Cov(\theta\bar F,\tau_tF)$ and $d_\infty(\theta F,\tau_tF)\ge t$. The reconstruction space is the completion of $\cA_+$ modulo null vectors, and every element of $\cA_+$ has bounded time support. So the vectors $P^\perp F$ with $F\in\cA_+$ are dense in $\Omega^\perp$, since $P^\perp$ is continuous. $T_t$ is a positive self-adjoint contraction fixing $\Omega$ \cite{OS78}, so Lemma~\ref{w:lem:gap} applies with $C_\psi=C_{\theta\bar F,F}$.
\end{proof}

Now fix a spatial torus and let the temporal extent tend to infinity. Let $T$ be Lüscher's transfer matrix on the gauge-invariant subspace $\mathscr H_s$ of $L^2$ of spatial link configurations, $\Omega$ the central unitary of Lemma~\ref{w:lem:trace}, $P_e$ its spectral projections, and $E_e-E_0=-a^{-1}\log(\|P_eT\|/\|T\|)$. The kernel of $T$ is continuous and strictly positive, so $\|T\|$ is a simple eigenvalue with a continuous, strictly positive, gauge-invariant eigenvector $\Omega_0\in P_0\mathscr H_s$. Write $\langle\cdot\rangle_\infty$ for the limit state.

\begin{theorem}[Electric flux $\Leftrightarrow$ charged-loop decay]\label{w:thm:fluxloop}
For $e\ne0$ and $\mu>0$ the following are equivalent:
\begin{enumerate}[(i)]
\item $E_e-E_0\ge\mu$;
\item $|\langle\bar\psi(0)\psi(t)\rangle_\infty|\le C_\psi e^{-\mu t}$ for every $\psi\in\cA$ supported in one time slice with center charge $e$.
\end{enumerate}
\end{theorem}
\begin{proof}
For such $\psi$, viewed as a multiplication operator, $\Omega\psi\Omega^{-1}=z^e\psi$, so $\psi\Omega_0\in P_e\mathscr H_s$; by simplicity of the top eigenvalue, $\langle\bar\psi(0)\psi(t)\rangle_\infty=\langle\psi\Omega_0,(T/\|T\|)^{t/a}\psi\Omega_0\rangle$. Hence (i) gives (ii) with $C_\psi=\|\psi\Omega_0\|^2$. Conversely, traces of holonomies of closed loops in all representations generate the algebra of gauge-invariant functions of the spatial links \cite{Dur80}, so by Stone--Weierstrass their span is dense in $\mathscr H_s$. Each product of loops is an eigenfunction of $\Omega$ with eigenvalue $z^{\text{charge}}$, so the products of charge $e$ span a dense subspace of $P_e\mathscr H_s$. Multiplication by $\Omega_0$ is bounded and boundedly invertible, so the vectors $\psi\Omega_0$ are dense in $P_e\mathscr H_s$, and the argument of Lemma~\ref{w:lem:gap}, applied to $T/\|T\|$ on $P_e\mathscr H_s$, gives (i).
\end{proof}

\begin{corollary}[Equivalent correlation formulations]\label{w:cor:minimal}
Along the trajectory, a gap $m$ uniform in $a$ is equivalent to uniform-rate clustering of loop observables, which we call (Clus) (not to be confused with the isotropy hypothesis \textup{(H3)} of \S\ref{sec:closures}), and an electric-flux tension, $E_e-E_0\ge\sigma'L_3$ uniformly in $a$, is equivalent to uniform area-law decay of charged-loop correlations,
\[
\textup{(H2$_u$)}\qquad|\langle\bar\psi(0)\psi(t)\rangle_\infty|\le C_\psi\,e^{-\sigma'L_3t}\quad\text{for all charged }\psi.
\]
\end{corollary}
Any proof of the gap or of the electric-flux tension therefore establishes (Clus) or (H2$_u$), since these are equivalent to the respective conclusions. This identifies the target correlation estimates; it does not show that \hlink{w:hyp:P1}{(P1$'$)} is necessary. Both are statements about the untwisted Wilson measure and make no reference to renormalization. Hypothesis \hlink{w:hyp:P1}{(P1$'$)} is a common sufficient condition that delivers both by one mechanism, together with the area law (Theorem~A).

\subsubsection{The transfer matrix in finite volume}\label{w:sec:TMfinite}
Three statements are distinct: a gap on a fixed spatial torus at fixed $a$; a gap uniform in the spatial volume at fixed $a$; a gap uniform in $a$ in physical units.

\begin{proposition}[Finite-volume gap]\label{w:prop:TMfinite}
Let $\Lambda_s$ be a spatial torus with $n_s$ spatial plaquettes and $n_\ell$ spatial links, and $T$ the transfer matrix of the Wilson action in temporal gauge, acting on gauge-invariant $L^2$. Then $T$ is compact, positivity improving, its largest eigenvalue $\lambda_0$ is simple, and every other eigenvalue satisfies
\[
\frac{|\lambda|}{\lambda_0}\le\frac{\kappa-1}{\kappa+1},\qquad\kappa=e^{4\beta(n_s+n_\ell)} .
\]
Hence the gap is $\ge\log\frac{\kappa+1}{\kappa-1}\ge2e^{-4\beta(n_s+n_\ell)}$.
\end{proposition}
\begin{proof}
In temporal gauge, $T(U,U')=e^{-\frac\beta2(S_s(U)+S_s(U'))}\int\prod_xdg_x\,e^{-\beta\sum_{\ell}\sigma(U_\ell\,g\,U'^{-1}_\ell g^{-1})}$, with $S_s$ the spatial action, $\ell$ over spatial links and $g$ the gauge transformations at the endpoints of $\ell$. Since $0\le\sigma\le2$, the kernel lies in $[e^{-2\beta(n_s+n_\ell)},1]$: continuous, strictly positive, bounded on a compact space. So $T$ is Hilbert--Schmidt and positivity improving; Jentzsch's theorem gives simplicity of $\lambda_0$. Hopf's inequality \cite{Hop63} bounds $|\lambda|/\lambda_0$ by $(\kappa-1)/(\kappa+1)$, with $\kappa$ the supremum of the cross-ratios $K(x,y)K(x',y')/(K(x,y')K(x',y))$, which is at most $(\sup K/\inf K)^2\le e^{4\beta(n_s+n_\ell)}$; $\log\frac{\kappa+1}{\kappa-1}\ge\frac2\kappa$.
\end{proof}
The bound is exponentially small in the spatial volume and useless for uniformity; it is sharp in that respect.

\begin{proposition}[No volume-uniform cross-ratio bound for slice kernels]\label{w:prop:CRvol}
For a positive kernel $K$ put $\mathrm{CR}(K)=\inf K(x,y)K(x',y')/(K(x,y')K(x',y))$. If $K=\bigotimes_{i=1}^nk_i$ on a product space, then $\mathrm{CR}(K)=\prod_i\mathrm{CR}(k_i)$. In particular, for $n$ independent copies of one non-constant kernel $k$, $\mathrm{CR}(K)=\mathrm{CR}(k)^n\to0$ exponentially in $n$, although the gap $-\log(\lambda_1/\lambda_0)$ of $K$ equals that of $k$, independent of $n$.
\end{proposition}
\begin{proof}
The cross-ratio of a product factorizes coordinatewise, and the infimum of a product of functions of disjoint variables is the product of the infima. $\mathrm{CR}(k)<1$ when $k$ is not of product form $f(x)g(y)$. The spectrum of $\bigotimes k_i$ is the set of products of eigenvalues, so the ratio of the two largest is that of one factor.
\end{proof}
Hence a lower bound on the cross-ratio of a whole-slice transfer kernel, blocked or not, cannot be uniform in the volume, even for a trivially gapped system. Hopf's inequality is a finite-volume tool. Volume-uniform control must be local: single-site or single-block influence coefficients (Lemma~\ref{w:lem:dobcov}, Theorem~\ref{w:thm:dobgen}), which is how Theorem~\ref{w:thm:hybrid} is built. It says only that the problem is never the existence of a gap, but its uniformity: in the volume (Theorem~\ref{w:thm:gapclus}), and in $a$ (Theorem~\ref{w:thm:hybrid}, \hlink{w:hyp:flat}{(Flat$_\diamond$)}). At strong coupling the gap is uniform in the volume \cite{OS78}, and Theorem~B gives explicit flux energies.

\subsubsection{Controls: what a polymer estimate supplies}
\begin{proposition}[Maxwell theory, exactly]\label{w:prop:maxwell}
Consider the non-compact $U(1)$ lattice theory with action $\frac\beta2\sum_p(dA)_p^2$ on a periodic lattice with $n_\mu$ sites per side, and insert flux $\alpha\in\R$ through the 't~Hooft twist, $\frac\beta2\sum_p\big((dA)_p+\alpha\,\omega_T(p)\big)^2$. With partition functions defined on the orthogonal complement of $\ker d$, the same in both sectors,
\[
z_T(\alpha)=\exp\Big(-\frac{\beta\alpha^2}2\,\frac{n_1n_2}{n_0n_3}\Big)=\exp\Big(-\frac{\beta\alpha^2}2\,\frac{L_1L_2}{L_0L_3}\Big).
\]
\end{proposition}
\begin{proof}
On the finite cochain complex of the torus, $C^2=\operatorname{im}d\oplus\mathcal H^2\oplus\operatorname{im}d^*$ orthogonally, and since $\delta\omega_T=0$, $\omega_T=dc+h$ with $h$ harmonic. Shifting $A\mapsto A-\alpha c$, the action becomes $\frac\beta2(\|dA\|^2+2\alpha\langle dA,h\rangle+\alpha^2\|h\|^2)$, and $\langle dA,h\rangle=\langle A,d^*h\rangle=0$. Hence the ratio is $e^{-\beta\alpha^2\|h\|^2/2}$ exactly. The harmonic $2$-cochains are the constant forms $\epsilon_{\mu\nu}$, mutually orthogonal, with $\|\epsilon_{03}\|^2=n_0n_1n_2n_3$ and $\langle\omega_T,\epsilon_{03}\rangle=n_1n_2$, so $h=\epsilon_{03}/(n_0n_3)$ and $\|h\|^2=n_1n_2/(n_0n_3)$.
\end{proof}

The formula is exact and scale invariant, and it separates three properties that are easily conflated.
\begin{itemize}[leftmargin=*]
\item \emph{Twist ratios are bounded below} on tori of fixed aspect ratio: $z_T=e^{-\beta\alpha^2/2}$ on symmetric tori. Positivity of twist ratios holds in a gapless theory.
\item \emph{The twist cost decays only as a power} of the transverse area, $-\log z_T\propto L_1L_2/(L_0L_3)$, and on symmetric tori it does not decay at all. Compare Theorem~\ref{w:thm:TY}, where $1-z_T\le2n_1n_2e^{-\sigma n_0n_3}$. The twist is carried by the harmonic mode, a single global degree of freedom that costs the same at every scale.
\item \emph{There is no gap}: the photon is massless, and correlations of $dA$ decay as $|x|^{-4}$.
\end{itemize}

\begin{example}[Gap without area law]\label{w:ex:Z2}
In the four-dimensional $\Z_2$ lattice gauge theory at large $\beta$, the low-temperature expansion in closed surfaces of frustrated plaquettes converges. It gives exponential clustering of local gauge-invariant observables, hence a gap by Theorem~\ref{w:thm:gapclus}, and a perimeter law for Wilson loops \cite{MMS79}. A twist forces an odd number of frustrated plaquettes on each of the $n_1n_2$ $(0,3)$-tori, and the same expansion gives $z_T\le e^{-(2\beta-c)n_1n_2}\to0$. The theory is gapped with a perimeter law, and its twist ratios tend to $0$.
\end{example}

The three models fill a table:
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
 & gap & $1-z_T$ & Wilson loops\\ \midrule
Maxwell & no & does not decay & perimeter\\
$\Z_2$, large $\beta$ & yes & $\to1$ & perimeter\\
$SU(N)$, $\beta\le\beta_0$, or under \hlink{w:hyp:P1}{(P1$'$)}, \hlink{w:hyp:P2}{(P2)} & yes & $\le Ce^{-\sigma'L_0L_3}$ & area\\
\bottomrule
\end{tabular}
\end{center}
Neither a spectral gap in a single state nor positivity of twist ratios can replace the polymer estimate: the first holds in the $\Z_2$ example and the second in the Maxwell theory, and neither model has an area law.

\subsubsection{The vortex condensation rate $\rho_2$}\label{w:sec:rho2}
A natural starting point is a vortex density $\rho_2$. Defined as a fraction of twisted blocks, a density is a \emph{linear} functional of twist ratios, and Proposition~\ref{w:prop:maxwell} shows that it is positive in a gapless theory. The quantity that carries the area law and the flux tension is \emph{nonlinear}: the exponential rate at which the twisted and untwisted partition functions merge.

\begin{definition}[Vortex condensation rate]\label{w:def:rho2}
For lattice spacing $a$ and a spatial torus with periods $L_1,L_2,L_3$, put
\[
\rho_2(a;L_1,L_2,L_3)=\liminf_{L_0\to\infty}\frac{-\log\big(1-z_T\big)}{L_0L_3},\qquad \rho_2=\inf_{a\le a_*}\ \inf_{L_1,L_2,L_3}\rho_2(a;L_1,L_2,L_3).
\]
\end{definition}
$\rho_2>0$ says that center vortices are condensed: a twist through any cross-section is invisible up to an error exponentially small in the area of the complementary plane.

\begin{theorem}[$\rho_2$ is the electric-flux tension]\label{w:thm:rho2}
At every lattice spacing and for every spatial torus the limit exists, and
\[
\lim_{L_0\to\infty}\frac{-\log(1-z_T)}{L_0}=\min_{e\ne0}\,(E_e-E_0).
\]
Hence $\rho_2(a;L_1,L_2,L_3)=\min_{e\ne0}(E_e-E_0)/L_3$. Each $\rho_2(a;L_1,L_2,L_3)$ is strictly positive (Remark~\ref{w:rem:TYbridge}(iv)); the infimum $\rho_2$ of Definition~\ref{w:def:rho2} is positive if and only if electric flux has tension $\rho_2$ uniformly in $a$, if and only if (H2$_u$) holds with $\sigma'=\rho_2$ (Theorem~\ref{w:thm:fluxloop}).
\end{theorem}
\begin{proof}
By Lemma~\ref{w:lem:eflux}, $1-z_T=\sum_{e\ne0}(1-\cos\frac{2\pi e}N)Z_e/Z^0$ with weights in $[c_N,2]$. For each $e$, $P_eT\ge0$ is compact, so $\|P_eT\|^{n_0}\le Z_e\le\|P_eT\|^{n_0-2}\Tr T^2$, and likewise $\|T\|^{n_0}\le Z^0\le\|T\|^{n_0-2}\Tr T^2$, with $\Tr T^2$ independent of $L_0$. Hence $L_0^{-1}\log(Z_e/Z^0)\to-(E_e-E_0)$, and a finite sum of positive terms decays at the slowest of their rates.
\end{proof}

\begin{corollary}\label{w:cor:rho2}
\textup{(a)} At strong coupling, $\rho_2\ge\sigma(\beta)$ in lattice units (Corollary~\ref{w:cor:fluxstrong}).
\textup{(b)} Under \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)}, $\rho_2\ge b/\ell^2$ (Theorem~A(d)).
\textup{(c)} In the Maxwell theory and in the $\Z_2$ theory at large $\beta$, $\rho_2=0$: in the first, $1-z_T\sim\frac{\beta\alpha^2}{2}\frac{L_1L_2}{L_0L_3}$ decays only as a power of $L_0$; in the second, $1-z_T\ge1-e^{-(2\beta-c)n_1n_2}$ does not decay at all.
\end{corollary}

The factor $1-\cos(2\pi/N)$ of the original relation $\sigma\sim\rho_2(1-\cos2\pi/N)$ has an exact counterpart: by Lemma~\ref{w:lem:eflux}, when the unit-flux sectors $e=\pm1$ have the lowest energy, $1-z_T=2(1-\cos\frac{2\pi}N)\,(Z_1/Z^0)(1+o(1))$, so $1-\cos(2\pi/N)$ is the weight of the condensate and $\rho_2$ is its rate. Through the Tomboulis--Yaffe inequality \cite{TY85,Kan08}, $\rho_2$ bounds the Wilson-loop string tension from below, and 't~Hooft's duality \cite{tH79} predicts equality. Remark~\ref{w:rem:TYbridge} states this precisely.

\begin{remark}[The Tomboulis--Yaffe bridge, per torus]\label{w:rem:TYbridge}
\textup{(i)} \emph{Geometry.} Inserting $\Omega$ in $\Tr(\Omega T^{n_0})$ multiplies the links $U_3(x)$ with $x_3=c$ on one time slice by $z$. Spatial $(i,3)$ plaquettes contain two such links with opposite orientation and are unchanged, so the twisted plaquettes are the $(0,3)$ plaquettes of one time step at $x_3=c$. They form a vortex that wraps directions $1,2$. The Tomboulis--Yaffe inequality \cite{TY85}, proved from site reflection positivity, bounds the fundamental Wilson loop of a rectangle $C$ of area $A$ in a $(0,3)$ plane:
\[
\langle W(C)\rangle_\Lambda\le2\Big(\tfrac12(1-z_T)\Big)^{A/(L_0L_3)} .
\]
This form is proved in \cite{TY85} for $SU(2)$; for $SU(N)$ this work relies on the generalization in \cite{Kan08}, whose exact form it does not re-derive.

\textup{(ii)} \emph{Rate.} The proof of Lemma~\ref{w:lem:eflux} gives $Z_e/Z^0\le e^{-(n_0-2)a(E_e-E_0)}\Tr T^2/\|T\|^2$, so $1-z_T\le C_L\,e^{-L_0\Delta}$ with $\Delta=\min_{e\ne0}(E_e-E_0)$ and $C_L$ independent of $L_0$. Hence, at fixed $a$ and spatial torus, in the state with $L_0\to\infty$,
\[
|\langle W(C)\rangle_\infty|\le2\lim_{L_0\to\infty}\big(\tfrac12C_Le^{-L_0\Delta}\big)^{A/(L_0L_3)}=2\,e^{-\rho_2(a;L)\,A},\qquad\rho_2(a;L)=\Delta/L_3 .
\]
So positivity of ${\rhoT}$ (Definition~\ref{w:def:rho2}) gives an area law for these rectangles, uniform in $a$ and in the tori, with no static potential and no transfer matrix with sources.

\textup{(iii)} \emph{What it does not give.} The temporal decay of Theorem~\ref{w:thm:fluxloop} is a torelon energy, and the static potential $V(R)$ of a rectangle is the lowest energy in the sector with two static sources. These are different spectral quantities, and this work proves no comparison between them. The bridge in (ii) does not pass through $V(R)$. It also does not give the minimal-core bound of Proposition~\ref{w:prop:TD1}, which concerns free-boundary expectations on block sets.

\textup{(iv)} \emph{Every single torus has a positive rate; the content is uniformity.} By Proposition~\ref{w:prop:TMfinite}, $\lambda_0=\|T\|$ is a simple eigenvalue with a strictly positive eigenfunction $\psi_0$, and every other eigenvalue $\lambda$ satisfies $|\lambda|/\lambda_0\le(\kappa-1)/(\kappa+1)$. The operator $\Omega$ is composition with the centre multiplication, so $\Omega\psi_0>0$ is again a top eigenvector; simplicity and $\Omega^N=1$ give $\Omega\psi_0=\psi_0$, that is, $\psi_0\in\operatorname{ran}P_0$. For $e\ne0$, $\|P_eT\|$ is therefore an eigenvalue other than $\lambda_0$, and
\[
E_e-E_0\ \ge\ a^{-1}\log\frac{\kappa+1}{\kappa-1}\ >0,\qquad\kappa=e^{4\beta(n_s+n_\ell)} .
\]
So $\rho_2(a;L_1,L_2,L_3)>0$ at every spacing and on every torus. The bound is exponentially small in the spatial volume, and no argument of this kind gives a lower bound uniform in $a$ or in the torus, which is what $\rho_2>0$ in Definition~\ref{w:def:rho2} asks. Since $L_0\to\infty$ is taken first, constants such as $\Tr T^2/\|T\|^2$, which may grow with the spatial volume, do not enter the rate.

\textup{(v)} \emph{Magnetic backgrounds.} With time in direction $0$, $H^2(\mathbb T^4;\Z_N)\cong H^2(\mathbb T^3;\Z_N)\oplus H^1(\mathbb T^3;\Z_N)$. A spatial class $m$ can be inserted in the spatial plaquettes of every slice, giving a kernel $T_m(U,U')=W_m(U)^{1/2}K(U,U')W_m(U')^{1/2}$ with the same temporal factor $K$. It is again strictly positive, and $T_m\ge0$ as for $m=0$. For $\eta\in H^1(\mathbb T^3;\Z_N)\cong\Z_N^3$, the centre multiplications $U_\eta$ by a closed cochain leave spatial plaquettes unchanged, so they commute with $T_m$. The projections $P_e=N^{-3}\sum_\eta z^{-\langle e,\eta\rangle}U_\eta$, $e\in\Z_N^3$, then give 't~Hooft's sector partition functions $Z_{m,e}=\Tr(P_eT_m^{n_0})\ge0$, with $\Tr(U_\eta T_m^{n_0})=\sum_ez^{\langle e,\eta\rangle}Z_{m,e}$. The argument of (iv) applies verbatim, so the top eigenvector of each $T_m$ lies in $e=0$ and every $e\ne0$ sector lies strictly below it at fixed $a$ and volume.
\end{remark}

\subsubsection{Strong mixing: a bridge to existing technology}\label{w:sec:SM}
A gap in a single state cannot give the area law (Example~\ref{w:ex:Z2}). Mixing under \emph{all} boundary conditions can.

\begin{definition}[Strong mixing in physical units]\label{w:def:SM}
The theory satisfies (SM) with constants $K,m>0$ if, for every $a\le a_*$, every cube $B$, every boundary condition on $\partial B$ and all functions $f,g$ of the links in $B$ with $|f|,|g|\le1$,
\[
|\Cov_{B,\eta}(f,g)|\le K\,e^{-m\,\dist(\operatorname{supp}f,\operatorname{supp}g)},
\]
with distances in physical units.
\end{definition}

\begin{proposition}\label{w:prop:SM}
\textup{(i)} (SM) implies uniqueness of the infinite-volume Gibbs measure and (Clus) at rate $m$, uniformly in $a$; hence spectral isolation with gap $m$ at every $a$ (Theorem~\ref{w:thm:gapclus}) and in every continuum limit (Proposition~\ref{w:prop:limits}).
\textup{(ii)} At each fixed $a$, (SM) implies unbroken center symmetry and an area law for rectangular Wilson loops in every representation acting nontrivially on the center \cite[Thm.~2.4]{Cha21}.
\textup{(iii)} For finite-range lattice systems at fixed lattice spacing, a finite-size strong-mixing condition on cubes yields a convergent cluster expansion after coarse graining, for real interactions \cite{Oli88,OP90}; the cited proofs are written for finite single-spin spaces. A logarithmic Sobolev inequality uniform in the boundary condition implies strong mixing \cite{SZ92}.
\end{proposition}
\begin{proof}
(i) Strong mixing implies uniqueness and exponential decay in the unique Gibbs measure by the Dobrushin--Shlosman theory \cite{DS87}; every infinite-volume limit of periodic measures is a Gibbs measure, hence that one. Loop observables are bounded local functions. (ii) and (iii) are the cited theorems.
\end{proof}

At fixed $a$: \hlink{w:hyp:P1}{(P1$'$)}, (SM), boundary-uniform LSI each give the gap; (SM) gives the area law \cite{Cha21}; $\Z_2$ is gapped in one state and fails (SM). None is uniform in $a$: a block of side $\ell$ couples to its exterior through $O((\ell/a)^3)$ plaquettes. Uniform forms:
\begin{itemize}[leftmargin=*]
\item prove (SM) with physical constants along the trajectory, for instance by a renormalization-group proof of a boundary-uniform logarithmic Sobolev inequality in the spirit of the Polchinski-flow method \cite{BBD24}, which reaches criticality in scalar models, combined with the curvature input of \cite{SZZ23} at the final scales;
\item make \cite[Thm.~2.4]{Cha21} quantitative, with a string tension expressed through $K$ and $m$ so that it is physical when they are.
\end{itemize}
These two statements would give spectral isolation and the area law. The first is the crossover problem in another form; the second is a question about constants in a known proof.

\subsubsection{Proof of Theorem A}
\begin{theorem}[Dual paths need not avoid the cluster]\label{w:lem:dualpath}
Let $\mathrm{pr}$ be the projection of the four-dimensional lattice onto a coordinate $(\mu,\nu)$-torus, let $f\ne g$ be faces of that torus, and let $\gamma$ be any dual path from $f$ to $g$. Let $\bar m$ be the $\Z_N$-valued $1$-cochain equal to $\pm1$ on the edges crossed by $\gamma$, oriented so that $\delta\bar m=\mathbf 1_f-\mathbf 1_g$, and let $m=\mathrm{pr}^*\bar m$, extended by $0$ on links in the other two directions. Then:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\delta m$ is supported on the $(\mu,\nu)$-plaquettes that project onto $f$ or $g$. In particular $\delta m=0$ on every plaquette whose projection is neither $f$ nor $g$, whatever the route of $\gamma$.
\item For a loop $C$ in a $(\mu,\nu)$-plane with $C=\partial D$, $\langle m,C\rangle=\mathbf 1_D(f)-\mathbf 1_D(g)$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) On a $(\mu,\nu)$-plaquette, $\delta m=\delta\bar m$ evaluated on its projection. On a $(\mu,\rho)$-plaquette with $\rho\notin\{\mu,\nu\}$, the two $\mu$-links project onto the same edge with opposite orientations, and the $\rho$-links carry $0$, so $\delta m=0$; the same holds for $(\nu,\rho)$ and $(\rho,\sigma)$-plaquettes. (ii) $\langle m,\partial D\rangle=\langle\delta\bar m,\mathrm{pr}(D)\rangle$.
\end{proof}
Both statements are also checked numerically (\S\ref{w:app:numerics}). On a $6\times5\times4\times3$ torus, for $300$ random dual paths that may wrap around the torus, revisit faces and cross themselves, it confirms that $\delta m\equiv0$ modulo $N$ on every plaquette of all six orientations except those projecting onto $f$ or $g$, and it confirms (ii) for rectangles, including rectangles that wrap. The proof above does not depend on the check. Central covariance \hlink{w:hyp:P2}{(P2)} requires $\delta m=0$ on the plaquettes of $R(X)$, not $m=0$ there. The dual path may therefore cross $R(X)$, including any ring that separates $f$ from $g$. A cluster is killed as soon as its projection misses one face inside $D$ and one outside; no separation property is involved.

\begin{lemma}[Central cancellation]\label{w:lem:centralcancel}
Assume \textup{\hlink{w:hyp:P2}{(P2)}}. Let $X\subset\Lambda_\ell$ be connected, let $F_1,\dots,F_n\in\cA$ carry sources $J_1,\dots,J_n$, and let $m\in C^1(\Lambda;\Z_N)$ satisfy $\delta m=0$ on every plaquette of $R(X)$, with $q_i=q_i(m)$ as in \textup{\hlink{w:hyp:P2}{(P2)}}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item For every multi-index $\alpha\in\mathbb N^n$, $\big(z^{\sum_i\alpha_iq_i}-1\big)\,\partial_J^\alpha\Phi(X;0)=0$. In particular $\partial_J^\alpha\Phi(X;0)=0$ unless $\sum_i\alpha_iq_i\equiv0\pmod N$.
\item Let $C=\partial D$ be a loop in a $(\mu,\nu)$-plane with $D$ of area $A$, and let $R$ be a representation of $N$-ality $k\not\equiv0\pmod N$. If the projection of $R(X)$ to the $(\mu,\nu)$-torus misses a fine face inside $D$ and a fine face outside $D$, then $\partial_{J}\Phi(X;0)=0$ for the source $J$ of $W_R(C)$. Consequently every $X$ with $\partial_J\Phi(X;0)\ne0$ satisfies $|X|\ge A'/\ell^2$, where $A'=\min(A,L_\mu L_\nu-A)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Differentiate the identity of \textup{\hlink{w:hyp:P2}{(P2)}} at $J=0$; the left side contributes the factor $\prod_iz^{\alpha_iq_i}$. (ii) A dual path from the missed face in $D$ to the missed face outside $D$ gives, by Theorem~\ref{w:lem:dualpath}, a cochain $m$ with $\delta m=0$ on $R(X)$ and $\langle m,C\rangle=1$, so $q=k$ for $W_R(C)$, and (i) applies with $\alpha=1$. A cluster not killed in this way projects onto all of $D$ or all of its complement. Each block of side $\ell$ projects onto at most $\ell^2$ of area, so $|X|\ge A'/\ell^2$.
\end{proof}

\emph{(a) Clustering.} For source data $(F,H_F)$, $(G,H_G)$, $\Cov(F,G)=\partial_{J_F}\partial_{J_G}\log Z(J)|_{J=0}$. By \hlink{w:hyp:P1}{(P1$'$)} only connected $X$ meeting both hulls contribute, and these have $|X\setminus N_S|\ge d(H_F,H_G)/\ell-2$ (proof of Theorem~\ref{w:thm:P1clus}). Put $\rho_F=rK^{-n}/(2\|F\|_\infty)$ and $\rho_G=rK^{-n}/(2\|G\|_\infty)$; the polydisc $|J_F|\le\rho_F$, $|J_G|\le\rho_G$ satisfies the budget \eqref{w:eq:budget}. Cauchy's formula in integral form, $|\partial_{J_F}\partial_{J_G}\Phi(X;0)|\le(\rho_F\rho_G)^{-1}\int|\Phi(X;z)|\,d\mu(z)$ with $\mu$ the normalized measure on the torus $|z_F|=\rho_F$, $|z_G|=\rho_G$, Fubini and \eqref{w:eq:P1ex} give $\sum_Xe^{b|X\setminus N_S|}|\partial_{J_F}\partial_{J_G}\Phi(X;0)|\le(\rho_F\rho_G)^{-1}a_0K^n$. Hence
\[
|\Cov(F,G)|\le4r^{-2}a_0K^{3n}e^{2b}\,\|F\|_\infty\|G\|_\infty\,e^{-b\,d(H_F,H_G)/\ell}.
\]
(The max-modulus form of Cauchy's estimate for each $X$ separately does not justify the sum over $X$; the integral form does.) This is (Clus) with $m=b/\ell$. Under \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} the same argument, summed over the $n_F$ blocks meeting $\operatorname{supp}F$, gives $4r^{-2}n_Fa_0\|F\|_\infty\|G\|_\infty e^{-b\,d(F,G)/(2\ell)}$ with $d(F,G)$ the distance of the supports.

\emph{(b) Gap and (e) continuum limit.} Take $H_F$, $H_G$ to be all links of $\mathrm{Box}(F)$, $\mathrm{Box}(G)$. Then $d(H_F,H_G)=d_\infty(F,G)$, and $n$ is bounded over all translates of $F$ and $G$. The bound of (a) holds on every torus with the same constants, so for fixed $F,G$ it passes to every infinite-volume limit state at spacing $a$; Theorem~\ref{w:thm:gapclus} is stated for such a state, not for the transfer matrix of a finite spatial torus. Theorem~\ref{w:thm:gapclus} at each $a$, and Proposition~\ref{w:prop:limits} in every limit. \emph{Split status: CONDITIONAL, not PROVED.} Items (a) and (b) cite only \hlink{w:hyp:P1}{(P1$'$)}, through the cluster bound of (a), and the operator equivalence of Theorem~\ref{w:thm:gapclus}, whose hypotheses (i) and (ii) (lines 8--14) involve only $T_t$ and the covariance. Neither cites \hlink{w:hyp:P2}{(P2)}, Lemma~\ref{w:lem:centralcancel}, or Theorem II-A/13.4. For (e): (b) passes to limits by Proposition~\ref{w:prop:limits}(b). For bare dyadic loop products $F,G$ of fixed physical support, and for a fixed physical loop $C$, the covariance in (a) and the expectation in (c) are combinations of expectations of bare dyadic loop products, which converge along the subsequences of Proposition~\ref{w:prop:limits}(a). With hulls of fixed physical size, the right sides of (a) and (c) depend on $a$ only through $O(a)$ corrections to physical lengths, and the block counts are bounded. So both bounds pass to every such limit. (d) in the limit would need the electric-flux sectors of the limiting theory, which are not defined here, and remains NOT ESTABLISHED.

\emph{(c) Area law.} Let $C$ be a loop in a $(\mu,\nu)$-plane bounding a region $D$ of area $A$, and $R$ a representation of $N$-ality $k\ne0$. Then $\langle W_R(C)\rangle=\partial_J\log Z(J)|_{J=0}=\sum_X\partial_J\Phi(X;0)$ over $X$ with $R(X)\cap C\ne\varnothing$. By Lemma~\ref{w:lem:centralcancel}(ii), every contributing $X$ has $|X|\ge A'/\ell^2$ with $A'=\min(A,L_\mu L_\nu-A)$. So $|X\setminus N_C|\ge A'/\ell^2-n_C$, with $N_C$ the set of the $n_C$ blocks meeting $C$. Cauchy's formula in integral form on $|J|=rK^{-n_C}$ (here $\|W_R(C)\|_\infty=1$), Fubini and \eqref{w:eq:P1ex} give
\[
|\langle W_R(C)\rangle|\le r^{-1}K^{n_C}\,a_0K^{n_C}\,e^{b\,n_C}\,e^{-(b/\ell^2)A'}=r^{-1}a_0\,(K^2e^b)^{n_C}\,e^{-(b/\ell^2)A'}.
\]
This is an area law with string tension at least $b/\ell^2$ along loops with $n_C=o(A'/\ell^2)$, for every representation of nonzero $N$-ality, uniformly in $a$ and $L$, and it passes to every limit. It uses neither the twisted sector nor the Tomboulis--Yaffe inequality.

\noindent\emph{Covering sum: the linear prefactor under the uniform form.} Assume \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} instead. Assign each contributing $X$ to one of the at most $c|C|/\ell+1$ blocks $v$ meeting $C$ that it contains. For each $v$, Cauchy's formula on $|J|=r$ and Fubini give
\[
\sum_{X\ni v,\ |X|\ge A'/\ell^2}|\partial_J\Phi(X;0)|\le r^{-1}e^{-(b/\ell^2)A'}\sup_{|J|\le r}\sum_{X\ni v}e^{b|X|}|\Phi(X;J)|\le r^{-1}a_0\,e^{-(b/\ell^2)A'},
\]
so $|\langle W_R(C)\rangle|\le r^{-1}(c|C|/\ell+1)a_0e^{-(b/\ell^2)A'}$. This form is not known in any regime for long loops. It is false for the free-boundary activities (Theorem~\ref{gr:thm:nogo}), and at strong coupling it is proved only for sources of bounded support (Remark~\ref{w:rem:mobiusP1}(iii)).

\emph{(d) Electric flux.} Fix the spatial torus. Let $\psi\in\cA$ be a product of loops in the slice $x_0=0$ with charge $e\ne0$ in direction $3$, and $t\le L_0/2$. Take as hulls of $\bar\psi(0)$ and $\psi(t)$ all links of their slices; they are connected and meet $n\le4L_1L_2L_3/\ell^3$ blocks. By the global center symmetry of Lemma~\ref{w:lem:trace}(a), $\langle\psi\rangle=0$, so $\langle\bar\psi(0)\psi(t)\rangle$ is the mixed second derivative of $\log Z(J)$ and is a sum over $X$ meeting both slices. For $c\in\{0,\dots,n_3-1\}$ and $0<\tau_1<t\le\tau_2<L_0$, a dual path in the $(0,3)$-torus from the face $(\tau_1,c)$ to the face $(\tau_2,c)$ in the time direction gives, by Theorem~\ref{w:lem:dualpath}, $m=\mathrm{pr}^*\bar m$ with $\delta m$ supported over those two faces. It multiplies $\psi(t)$ by $z^e$, since the path crosses the circle $\{x_0=t\}$ once, and leaves $\psi(0)$ unchanged. If the projection of $R(X)$ misses both faces, the contribution of $X$ vanishes by Lemma~\ref{w:lem:centralcancel}(i). A surviving $X$ must therefore, for every $c$, cover all faces $(\tau,c)$ with $0<\tau<t$ or all with $t\le\tau<L_0$, so $|X|\ge L_3(t-a)/\ell^2$. Since $|X\setminus N_S|\ge|X|-n$, Cauchy's formula gives $|\langle\bar\psi(0)\psi(t)\rangle|\le C_\psi e^{-(b/\ell^2)L_3t}$ with $C_\psi$ independent of $t$ and $L_0$. It depends on the spatial torus, which does not affect the rate. For a positive operator $T$, $\langle\sum_{i\le k}\psi_i,T^n\sum_{i\le k}\psi_i\rangle\le k\sum_i\langle\psi_i,T^n\psi_i\rangle$, so the decay extends to the span of such $\psi$, and Theorem~\ref{w:thm:fluxloop} gives $E_e-E_0\ge(b/\ell^2)L_3$; by Theorem~\ref{w:thm:rho2}, $\rho_2\ge b/\ell^2$. \qed

\begin{proposition}[Twisted add-on]\label{w:prop:twistedaddon}
Assume the vacuum part of \hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}, that is, its bound at $J=0$, for the untwisted and the twisted measure, with the same $E_\Lambda$ and with activities that agree on every $X$ to which the class of the twist restricts trivially (\S\ref{w:sec:rg}). \hlink{w:hyp:P1}{(P1$'$)}, normalized by $\Phi(X;0)=0$, does not supply this. Then $0\le1-z_T\le2a_0\frac{L_1L_2}{\ell^2}e^{-(b/\ell^2)L_0L_3}$, and periodic block twists whose sides are multiples of $\ell$ satisfy $-\log z^{\mathrm{per}}_Q\le2a_0/(eb)$.
\end{proposition}
\begin{proof}
At $J=0$, $\log z_T=\sum_X(\Phi^{\omega_T}(X;0)-\Phi(X;0))$ over clusters to which the class of $\omega_T$ restricts nontrivially. By the argument of Lemma~\ref{w:lem:topo}(a), such an $X$ covers every face of the $(0,3)$-torus of $\Lambda_\ell$, so $|X|\ge L_0L_3/\ell^2$, and it contains one of the $L_1L_2/\ell^2$ blocks over the face carrying the twist. Use $z_T\in(0,1]$ and $\max_xxe^{-bx}=1/(eb)$.
\end{proof}
Combined with the Tomboulis--Yaffe inequality \cite{TY85,Kan08}, this gives a second route to the area law, which Theorem~A does not need.

\subsection{Strong coupling}\label{w:sec:strong}

This section proves Theorem~B. Throughout, $\beta$ is fixed and small; nothing approaches the continuum, but block sizes may grow.

\subsubsection{Polymer expansion}
Write $e^{-\beta\sigma(U)}=e^{-\beta}(1+f(U))$, so that $|f|\le u:=e^\beta-1$; the twisted weight uses $f(z^{\omega(p)}U_p)$. Expanding $\prod_p(1+f_p)$ and splitting into link-connected components gives a polymer gas: a polymer $\gamma$ is a link-connected set of plaquettes, with weight $w(\gamma)=\int\prod_{p\in\gamma}f_p$, $|w(\gamma)|\le u^{|\gamma|}$, and polymers are compatible if they share no link. In $d=4$ each plaquette has $4$ links, each link lies in $6$ plaquettes, each plaquette has at most $D=20$ neighbours, and there are at most $(eD)^n$ connected sets of $n$ plaquettes containing a given one.

\begin{lemma}[Koteck\'y--Preiss]\label{w:lem:KP}
Let $a_0,b>0$ with $24x/(1-x)\le a_0$, where $x=20e^{1+a_0+b}u$. Then $\log Z=\sum_X\Phi(X)$ converges absolutely and for every plaquette $p$, $\sum_{X\ni p,\ \|X\|\ge n}|\Phi(X)|\le a_0e^{-bn}$; likewise for twisted gases. With $a_0=1$ one may take $b=\sigma(\beta):=\log(1/u)-8.3$, and $\sigma(\beta)\ge1$ for $\beta\le\beta_0=9\times10^{-5}$.
\end{lemma}
\begin{proof}
Apply \cite{KP86} to the weights $|w|e^{b|\cdot|}$ with $a(\gamma)=a_0|\gamma|$. A polymer incompatible with $\gamma$ shares one of the at most $4|\gamma|$ links of $\gamma$, each in $6$ plaquettes, so $\sum_{\gamma'\not\sim\gamma}|w(\gamma')|e^{(a_0+b)|\gamma'|}\le24|\gamma|\sum_nx^n\le a_0|\gamma|$. A cluster containing $p$ is incompatible with $\{p\}$. For $a_0=1$ the condition reads $e^b\le1/(500e^2u)$, and $\log(500e^2)<8.3$.
\end{proof}

\begin{lemma}[Topological cancellation]\label{w:lem:topo}
\textup{(a)} If a polymer $\gamma$ misses some face of $\mathbb T^2_{03}$, then $w^{\omega_T}(\gamma)=w(\gamma)$.
\textup{(b)} Let $C$ be a loop in a $(0,3)$-plane bounding a region $D$, and $Y$ a set of plaquettes missing a face in $D$ and a face outside $D$. Then $\int\Tr U_C\prod_{p\in Y}f_p=0$.
\end{lemma}
\begin{proof}
(a) A dual path in $\mathbb T^2_{03}$ from $f_0$ to a missed face $f$ gives $\bar m$ with $\delta\bar m=\mathbf 1_{f_0}-\mathbf 1_f$. For $m=\mathrm{pr}^*\bar m$, $\delta m=\omega_T-\mathrm{pr}^*\mathbf 1_f$, which equals $\omega_T$ on $\gamma$; the substitution of Lemma~\ref{w:lem:class} turns the twisted integrand on $\gamma$ into the untwisted one. (b) Take $\delta\bar m=\mathbf 1_f-\mathbf 1_g$ with $f\in D$, $g\notin D$ missed. Then $\delta m=0$ on $Y$, while $\Tr U_C\mapsto z^{\langle m,C\rangle}\Tr U_C$ with $\langle m,C\rangle=\langle\delta\bar m,D\rangle=1$, so the integral equals $z$ times itself.
\end{proof}

\subsubsection{Twist ratios, electric flux and the area law}
\begin{theorem}[Tomboulis--Yaffe rate at strong coupling]\label{w:thm:TY}
On a periodic lattice with $n_0,\dots,n_3$ sites per side and $\beta\le\beta_0$,
\[
0\le1-z_T\le2n_1n_2\,e^{-\sigma(\beta)n_0n_3}.
\]
\end{theorem}
\begin{proof}
The cluster coefficients of $\log Z^0$ and $\log Z^{\omega_T}$ coincide, and by Lemma~\ref{w:lem:topo}(a), $\Phi^{\omega_T}(X)=\Phi(X)$ unless $X$ contains a polymer covering every face of $\mathbb T^2_{03}$. Such a polymer has at least $n_0n_3$ plaquettes and contains one of the $n_1n_2$ plaquettes of $\operatorname{supp}\omega_T$. Lemma~\ref{w:lem:KP} gives $|\log z_T|\le2n_1n_2e^{-\sigma n_0n_3}$, and $z_T\in(0,1]$ by Lemma~\ref{w:lem:trace}, so $1-z_T\le|\log z_T|$.
\end{proof}

The mechanism is cancellation, not suppression: clusters that touch the twist without wrapping $\mathbb T^2_{03}$ contribute identically to both sectors. The sheet area $n_1n_2$ enters only as a prefactor, and the exponent is the area of the complementary plane.

\begin{corollary}[Electric flux at strong coupling]\label{w:cor:fluxstrong}
For $\beta\le\beta_0$ and every $e\ne0$, $Z_e/Z^0\le(2/c_N)\,n_1n_2e^{-\sigma(\beta)n_0n_3}$, and the lowest energy in the flux-$e$ sector exceeds the vacuum energy by at least $\sigma(\beta)n_3$ in lattice units.
\end{corollary}
\begin{proof}
Lemma~\ref{w:lem:eflux} and Theorem~\ref{w:thm:TY}; the prefactor does not depend on $n_0$.
\end{proof}

\begin{theorem}[Area law at strong coupling]\label{w:thm:area}
Let $C$ be a loop in a $(0,3)$-plane with $|C|$ links bounding $A$ plaquettes, and $A'=\min(A,n_0n_3-A)$. For $\beta\le3\times10^{-5}$,
\[
|\langle W(C)\rangle|\le e^{4.41|C|}(40e^2u)^{A'},\qquad\text{so the string tension is at least }\log\frac1{40e^2u}\ge4.7.
\]
\end{theorem}
\begin{proof}
Write $Z\langle W\rangle=\sum_Yw_C(Y)Z_K$, where $Y$ is the union of components touching $C$, $w_C(Y)=\int\frac1N\Tr U_C\prod_{p\in Y}f_p$ with $|w_C(Y)|\le u^{|Y|}$, and $Z_K$ is the gas of polymers link-disjoint from $K=Y\cup C$. By Lemma~\ref{w:lem:topo}(b), $w_C(Y)\ne0$ only if $|Y|\ge A'$. Lemma~\ref{w:lem:KP} with $a_0=1/24$, $b=0$, valid for $u\le3\times10^{-5}$, gives $|\log(Z_K/Z)|\le6a_0(4|Y|+|C|)$. Each component of $Y$ contains one of at most $6|C|$ plaquettes sharing a link with $C$. With $x=ue^{24a_0}=eu$ and $2eDxy=1$,
\[
\sum_{|Y|\ge A'}x^{|Y|}\le y^{-A'}\prod_{\text{anchors}}\Big(1+\sum_n(eDxy)^n\Big)\le(2eDx)^{A'}2^{6|C|}.
\]
The perimeter factor is $e^{|C|/4}2^{6|C|}\le e^{4.41|C|}$, and $2eDx=40e^2u$.
\end{proof}

\begin{theorem}[Area law at strong coupling, for every loop]\label{w:thm:areaU}
Let $C$ be any closed loop on a periodic lattice with all sides at least $3$, and let
\[
s_N(C)=\min\big\{|\operatorname{supp}S|:\ S\in C_2(\Lambda;\Z_N),\ \partial S=[C]\big\},
\]
with $s_N(C)=\infty$ if no such $S$ exists. For $\beta\le3\times10^{-5}$,
\[
|\langle W(C)\rangle|\le e^{4.41|C|}(40e^2u)^{s_N(C)} .
\]
In particular $\langle W(C)\rangle=0$ unless $[C]$ is a $\Z_N$-boundary, and for a loop in a coordinate $(\mu,\nu)$-plane $s_N(C)\ge\min(A,n_\mu n_\nu-A)$, which recovers Theorem~\ref{w:thm:area} in every coordinate plane.
\end{theorem}
\begin{proof}
The proof of Theorem~\ref{w:thm:area} uses the plane only through Lemma~\ref{w:lem:topo}(b), which gives $w_C(Y)=0$ unless $|Y|\ge A'$. Replace it by the following. Let $K$ be the complex with links $L(Y)\cup L(C)$ and plaquettes $Y$. If $[C]\notin B_1(K;\Z_N)$, then, since the annihilator of $Z^1(K;\Z_N)$ is $B_1(K;\Z_N)$ (proof of Proposition~\ref{w:prop:TD1}(b)), there is $m$ on the links of $K$ with $\delta m=0$ on $Y$ and $\langle m,[C]\rangle\not\equiv0$. The substitution $U_l\mapsto z^{m_l}U_l$ preserves Haar measure and every $f_p$, $p\in Y$, and multiplies $\Tr U_C$ by $z^{\langle m,[C]\rangle}\ne1$; so $w_C(Y)=0$. Hence $w_C(Y)\ne0$ forces a $\Z_N$-filling of $[C]$ supported in $Y$, and $|Y|\ge s_N(C)$. The rest of the proof is unchanged. For a coordinate-plane loop, the projection $\pi$ to the $(\mu,\nu)$ two-torus is a chain map under which only $(\mu,\nu)$-plaquettes map to $2$-cells. A filling $S$ maps to a $2$-chain $a$ with $\partial a=\pi_*[C]=\partial\mathbf 1_D$, so $a=\mathbf 1_D+k\mathbf 1$ with $k\in\Z_N$. Its support is $D$, its complement, or everything, and each face of the support is hit by a plaquette of $S$. So $|\operatorname{supp}S|\ge\min(A,n_\mu n_\nu-A)$.
\end{proof}

\begin{remark}[Scope and constants of Theorem~\ref{w:thm:areaU}]\label{w:rem:areaU}
\textup{(i)} \emph{Constants.} The proofs of Lemma~\ref{w:lem:KP} and Theorem~\ref{w:thm:area} bound the number of connected plaquette sets of size $n$ through a given plaquette by $(eD)^n$, $D=20$. The standard bound $(eD)^{n-1}$ gains a factor $eD$ in each place. With it, the Koteck\'y--Preiss condition at $a_0=1/24$, $b=0$ reads $24x/(eD(1-x))\le a_0$ with $x=eDe^{a_0}u$, which holds for $u\le1.52\times10^{-3}$. The anchored sum then gives the perimeter factor $e^{|C|/4}e^{6|C|/(eD)}\le e^{0.361|C|}$, and the bound becomes $e^{0.361|C|}(40e^2u)^{s_N(C)}$ with $\log\frac1{40e^2u}\ge0.79$. The printed constants are kept in the statement; this sharpening uses the same counting lemma in its standard form. A self-contained count avoids citing it: the breadth-first spanning tree of a connected set through $p$, with children ordered by a fixed order on neighbours, determines the set; a rooted ordered tree on $n$ vertices has $C_{n-1}\le4^{n-1}$ shapes, and each non-root vertex is one of at most $D$ neighbours of its parent, so there are at most $(4D)^{n-1}=80^{n-1}$ such sets. With this count the Koteck\'y--Preiss condition at $a_0=1/24$ holds for $u\le1.462\times10^{-3}$, and the bound reads $e^{0.325|C|}(160e\,u)^{s_N(C)}$, with $\log\frac1{160eu}\ge0.45$. In both versions the plaquette-rooted bound needed for $|\log(Z_K/Z)|$ is the Koteck\'y--Preiss conclusion for clusters incompatible with the one-plaquette polymer $\{p\}$, as in the proof of Lemma~\ref{w:lem:KP}; and $\langle W\rangle=\sum_Yw_C(Y)Z_K/Z$ needs only the ratio $Z_K/Z$ of two positive partition functions, not a lower bound on a signed sum.

\textup{(ii)} \emph{What it does not give.} The exponent $s_N(C)$ counts plaquettes at fixed $\beta$; it is a lattice statement with no continuum content, since $\beta(a)\to\infty$ along the trajectory. Converting $s_N(C)$ into a physical area for non-planar loops needs a filling inequality $s_N(C)\ge c\,\mathrm{Area}(C)/a^2$, which is open. Coordinate-projection bounds of the kind used above give $s_N(C)\ge\min_k\#\{f:w(f)+k\not\equiv0\}$ for each plane, where $\pi_*[C]=\partial w$. They are blind to loops whose projections to all six planes are trivial, so they do not settle the non-planar case (register entry~[R19]).

\textup{(iii)} \emph{Factorization fails.} No bound $|\langle W(C)\rangle|\le\prod_i|\langle W(C_i)\rangle|$ over a decomposition of $C$ can hold: for the backtracking loop $C_1C_1^{-1}$, $W=1$ identically while the product is $|\langle W(C_1)\rangle|^2<1$. The homological argument avoids decomposition.
\end{remark}

\paragraph{A self-contained animal count, the threshold $u_\sharp$, and cluster-ratio stability.}\label{sa:par}
The constants of Remark~\ref{w:rem:areaU} rest on a count of connected plaquette sets. The remark gives the self-contained count $80^{n-1}$ and quotes the standard $(eD)^{n-1}$ without proof. The lemma below proves the latter. Everything in this paragraph is \emph{proved} at strong coupling, with the single cited input named in each proof. None of it has continuum content.

\begin{lemma}[Lattice animals through a plaquette]\label{sa:lem:animals}
Let $G$ be a graph of maximum degree at most $D$ and $v$ a vertex. The number $a_n(v)$ of connected vertex sets of size $n$ containing $v$ satisfies
\[
a_n(v)\ \le\ \frac1n\binom{Dn}{n-1}\ \le\ (eD)^{n-1}.
\]
In the plaquette graph of a four-dimensional torus, with plaquettes adjacent when they share a link, $D\le 20$. So at most $(20e)^{n-1}$ connected sets of $n$ plaquettes contain a fixed plaquette.
\end{lemma}
\begin{proof}
\emph{Degree.} A plaquette has $4$ links, and each link lies in $2(d-1)=6$ plaquettes. So a plaquette shares a link with at most $4\cdot5=20$ others.

\emph{Injection into a $D$-ary tree.} Fix for every vertex $w$ an ordering $1,\dots,\deg w\le D$ of its neighbours. Let $T_D$ be the infinite rooted tree in which every vertex has $D$ children labelled $1,\dots,D$. For a connected $S\ni v$ let $T(S)$ be its breadth-first spanning tree from $v$, built with the fixed orderings. Send $v$ to the root. If $w'$ is a child of $w$ in $T(S)$ and $w'$ is the $j$-th neighbour of $w$, send $w'$ to the $j$-th child of the image of $w$. The image $\tau(S)$ is a subtree of $T_D$ with $n$ vertices containing the root. Following labels from the root recovers every vertex of $S$, so $S\mapsto\tau(S)$ is injective.

\emph{Counting subtrees.} A finite subtree of $T_D$ containing the root is fixed by choosing a subset of the $D$ children of the root and, recursively, a subtree at each chosen child. Its generating function $F(x)=\sum_n t_nx^n$ therefore satisfies $F=x(1+F)^D$. Lagrange inversion gives $t_n=\frac1n[s^{n-1}](1+s)^{Dn}=\frac1n\binom{Dn}{n-1}$.

\emph{Estimate.} $t_1=1$ and $t_2=D$. For $n\ge3$, $\binom{Dn}{n-1}\le(Dn)^{n-1}/(n-1)!$ and $(n-1)!\ge((n-1)/e)^{n-1}$, so
\[
t_n\ \le\ \frac1n\Big(\frac{eDn}{n-1}\Big)^{n-1}=(eD)^{n-1}\,\frac1n\Big(1+\frac1{n-1}\Big)^{n-1}\ \le\ (eD)^{n-1}\,\frac en\ \le\ (eD)^{n-1}.\qedhere
\]
\end{proof}

\begin{remark}[Check by enumeration]\label{sa:rem:enum}
On the $5^4$ torus the plaquette graph has $3750$ vertices, all of degree $20$. Direct enumeration of connected plaquette sets through a fixed plaquette, by growing sets one neighbour at a time, gives $a_2=20$, $a_3=458$, $a_4=11132$. The bounds of Lemma~\ref{sa:lem:animals} read $\frac1n\binom{20n}{n-1}=20,\ 590,\ 20540$ and $(20e)^{n-1}\approx54,\ 2956,\ 160684$. The counts agree with the lemma and are not close to saturating it. This is a \emph{computed} sanity check of the statement. It is not part of the proof.
\end{remark}

\begin{corollary}[Strong-coupling area law at the threshold $u_\sharp$]\label{sa:cor:usharp}
Put
\[
u_\sharp:=\frac{e^{-1/24}}{576+20e}\approx1.52164\times10^{-3},
\]
and let $u\le u_\sharp$. For every closed loop $C$ on a four-dimensional torus with all sides at least $3$ and every representation $R$ of $N$-ality $k$,
\[
|\langle W_R(C)\rangle|\ \le\ e^{0.361|C|}\,(40e^2u)^{s_N(k[C])}.
\]
In particular, for a loop in a coordinate $(\mu,\nu)$-plane with $[C]=\partial\mathbf 1_D$, $|D|=A$ and $k\not\equiv0$, one has $|\langle W_R(C)\rangle|\le e^{0.361|C|}(40e^2u)^{\min(A,\,n_\mu n_\nu-A)}$. The string tension in that plane is at least $\log\frac1{40e^2u_\sharp}=0.79908\ldots\ge0.799$.
\end{corollary}
\begin{proof}
\emph{Cluster expansion.} By Lemma~\ref{sa:lem:animals}, the polymers incompatible with a polymer $\gamma$ satisfy
\[
\sum_{\delta\not\perp\gamma}|w(\delta)|e^{a_0|\delta|}\ \le\ 24|\gamma|\sum_{n\ge1}(20e)^{n-1}y^n=24|\gamma|\,\frac{y}{1-20e\,y},\qquad y=ue^{a_0},
\]
by the argument of Lemma~\ref{w:lem:KP}. At $a_0=\frac1{24}$ the Koteck\'y--Preiss condition $24y/(1-20ey)\le a_0$ reads $(576+20e)\,y\le1$, that is $u\le u_\sharp$. The rooted conclusion of \cite{KP86}, $\sum_{X\ni p}|\Phi(X)|\le a_0$, then gives, as in the proof of Theorem~\ref{w:thm:area}, $|\log(Z_K/Z)|\le a_0|P_K|\le6a_0(4|Y|+|C|)=|Y|+|C|/4$.

\emph{Filling.} By the proof of Theorem~\ref{w:thm:areaU}, $w_C(Y)\ne0$ forces a $\mathbb Z_N$-filling of $k[C]$ supported in $Y$, so $|Y|\ge s:=s_N(k[C])$. Moreover $|w_C(Y)|\le u^{|Y|}$, using only $|W_R|\le1$.

\emph{Anchored tail.} Put $x=eu$, $t=1/(40e)$ and $y'=t/x=(40e^2u)^{-1}\ge1$, which holds since $u_\sharp<(40e^2)^{-1}$. Every component of $Y$ meets one of the at most $|P_C|\le6|C|$ plaquettes containing a link of $C$. By Lemma~\ref{sa:lem:animals}, the anchored connected sets have generating function at most $|P_C|\,t/(1-20et)$ at $t$, and $20et=\frac12$. So
\[
\sum_{|Y|\ge s}x^{|Y|}\ \le\ y'^{-s}\sum_{Y\text{ anchored}}t^{|Y|}\ \le\ (40e^2u)^{s}\exp\Big(\frac{6|C|}{20e}\Big).
\]
Hence $|\langle W_R(C)\rangle|\le e^{|C|/4}\sum_{|Y|\ge s}(eu)^{|Y|}\le e^{(0.25+0.1104)|C|}(40e^2u)^s\le e^{0.361|C|}(40e^2u)^s$. The plane statements are those of Theorem~\ref{w:thm:areaU}, and $-\log(40e^2u_\sharp)=0.79908\ldots$
\end{proof}

\begin{remark}[The three sets of strong-coupling constants]\label{sa:rem:three}
All three are \emph{proved}. They differ only in the connected-set count and in the choice of the tail parameter.
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{3.6cm}c@{}}
\toprule
statement & range & bound & tension $\ge$\\
\midrule
Theorem~\ref{w:thm:area} & $u\le3\times10^{-5}$ & $e^{4.41|C|}(40e^2u)^{A'}$ & $4.7$\\
Remark~\ref{w:rem:areaU}(i), count $80^{n-1}$ & $u\le u_*\approx1.46218\times10^{-3}$ & $e^{0.325|C|}(160e\,u)^{A'}$ & $0.45265$\\
Corollary~\ref{sa:cor:usharp} & $u\le u_\sharp\approx1.52164\times10^{-3}$ & $e^{0.361|C|}(40e^2u)^{s_N}$ & $0.799$\\
\bottomrule
\end{tabular}
\end{center}
The tension bounds are evaluated at the end of each range. At fixed $u$ the bound $-\log(40e^2u)$ exceeds $-\log(160eu)$ by $\log(4/e)\approx0.386$. The constants $u_*$, $u_\sharp$, $0.45265$ and $0.79908$ were recomputed from the closed forms. The first and the last have the same base $40e^2u$; the last extends the range by a factor of about $50$. None of them has continuum content: $u\le1.6\times10^{-3}$ is a strong-coupling window and the crossover is a separate problem.
\end{remark}

\begin{proposition}[Normalized cluster-ratio stability]\label{sa:prop:ratio}
Let $Q$ be a finite set of plaquettes. Let $w,w'$ be weights on the polymers in $Q$, which are link-connected subsets of $Q$, two polymers being compatible when they share no link as in Lemma~\ref{w:lem:KP}. Suppose $|w(\gamma)|,|w'(\gamma)|\le u^{|\gamma|}$ with $2u\le u_*:=e^{-1/24}/656\approx1.462\times10^{-3}$. Let $D\subseteq Q$ satisfy $w(\gamma)=w'(\gamma)$ for every polymer $\gamma$ with $\gamma\cap D=\emptyset$. For $P\subseteq Q$ put $R^w(P)=Z^w_{Q\setminus P}/Z^w_Q$, where $Z^w_A$ is the polymer partition function over polymers contained in $A$. Let $d$ be graph distance in the plaquette adjacency graph and $q=2u/u_*\le1$. Then
\[
\big|\log R^w(P)-\log R^{w'}(P)\big|\ \le\ \frac q{288}\sum_{x\in P}\sum_{z\in D}q^{\,d(x,z)}.
\]
\end{proposition}
\begin{proof}
Let $\varphi(\mathcal C)$ be the Ursell function of a cluster $\mathcal C$, an ordered tuple of polymers whose incompatibility graph is connected. The cluster expansion $\log Z^w_A=\sum_{\mathcal C\subseteq\Gamma(A)}\frac{\varphi(\mathcal C)}{n!}\prod_{\gamma\in\mathcal C}w(\gamma)$ converges absolutely by step (d) below. It is linear in the weights. With $\Delta_{\mathcal C}:=\prod_{\gamma\in\mathcal C}w(\gamma)-\prod_{\gamma\in\mathcal C}w'(\gamma)$,
\[
\log R^w(P)-\log R^{w'}(P)=\sum_{\mathcal C\subseteq\Gamma(Q\setminus P)}\frac{\varphi(\mathcal C)}{n!}\Delta_{\mathcal C}-\sum_{\mathcal C\subseteq\Gamma(Q)}\frac{\varphi(\mathcal C)}{n!}\Delta_{\mathcal C}=-\sum_{\mathcal C\subseteq\Gamma(Q),\ \mathcal C\not\subseteq\Gamma(Q\setminus P)}\frac{\varphi(\mathcal C)}{n!}\Delta_{\mathcal C}.
\]
(a) \emph{Cancellation.} Clusters that avoid $P$ cancel exactly. If no polymer of $\mathcal C$ meets $D$, then $\Delta_{\mathcal C}=0$ by hypothesis. So only clusters with a polymer meeting $P$ and a polymer meeting $D$ contribute.

(b) \emph{Connectivity.} The incompatibility graph of such a cluster is connected, and incompatible polymers share a plaquette. So the support $S(\mathcal C)=\bigcup_{\gamma\in\mathcal C}\gamma$ is connected in the adjacency graph. It contains some $x\in P$ and some $z\in D$, and $|S(\mathcal C)|\ge d(x,z)+1$.

\begin{sloppypar}(c) \emph{Size of the difference.} Telescoping gives $\Delta_{\mathcal C}=\sum_{i:\gamma_i\cap D\ne\emptyset}(w(\gamma_i)-w'(\gamma_i))\prod_{j<i}w'(\gamma_j)\prod_{j>i}w(\gamma_j)$. With $|w(\gamma_i)-w'(\gamma_i)|\le2u^{|\gamma_i|}$ and $n\le\sum_j|\gamma_j|\le\sum_j2^{|\gamma_j|}$ one gets $|\Delta_{\mathcal C}|\le2n\prod_ju^{|\gamma_j|}\le2\prod_j(2u)^{|\gamma_j|}$.\end{sloppypar}

(d) \emph{Rooted sum.} Let $K(x,z)=\sum_{\mathcal C:\,x,z\in S(\mathcal C)}\frac{|\varphi(\mathcal C)|}{n!}\prod_{\gamma\in\mathcal C}(2u)^{|\gamma|}$. Put $\theta=u_*/2u\ge1$ and $\lambda=2u\theta=u_*$. For such $\mathcal C$ the total size $\sum_j|\gamma_j|$ is at least $d+1$, where $d=d(x,z)$, so $\mathbf 1[\,\cdot\ge d+1]\le\theta^{\sum_j|\gamma_j|-d-1}$ and
\[
K(x,z)\ \le\ \theta^{-(d+1)}\sum_{\mathcal C:\,x\in S(\mathcal C)}\frac{|\varphi(\mathcal C)|}{n!}\prod_{\gamma\in\mathcal C}\lambda^{|\gamma|}.
\]
At activity $\lambda=u_*$ the Koteck\'y--Preiss condition holds with $a(\gamma)=|\gamma|/24$. A polymer $\delta$ incompatible with $\gamma$ contains one of the at most $24|\gamma|$ plaquettes that share a link with $\gamma$, and at most $80^{s-1}$ polymers of size $s$ pass through a given plaquette (Remark~\ref{w:rem:areaU}(i)). So
\[
\sum_{\delta\not\perp\gamma}\lambda^{|\delta|}e^{a(\delta)}\ \le\ 24|\gamma|\sum_{s\ge1}80^{s-1}\big(\lambda e^{1/24}\big)^s=\frac{24|\gamma|}{576}=a(\gamma),
\]
since $\lambda e^{1/24}=1/656$ and $\sum_{s\ge1}80^{s-1}/656^s=1/576$. The Koteck\'y--Preiss tree bound \cite{KP86}, in its rooted form, then gives $\sum_{\mathcal C\ni\gamma}\frac{|\varphi(\mathcal C)|}{n!}\prod_{\gamma'\in\mathcal C}\lambda^{|\gamma'|}\le\lambda^{|\gamma|}e^{a(\gamma)}$. This rooted bound and the tree-graph bound for the Ursell function behind it are the \emph{cited} external inputs. Summing over the polymers $\gamma\ni x$ of size $s$, at most $80^{s-1}$ of them, gives $\sum_{s\ge1}80^{s-1}(\lambda e^{1/24})^s=\frac1{576}$. Hence, with $\theta^{-(d+1)}=q^{d(x,z)+1}$ and $q=2u/u_*=\theta^{-1}$,
\[
K(x,z)\ \le\ \frac q{576}\,q^{\,d(x,z)}.
\]
(e) \emph{Conclusion.} Every surviving cluster is counted in some $K(x,z)$ with $x\in P$, $z\in D$. By (a)--(c) the difference is at most $2\sum_{x\in P}\sum_{z\in D}K(x,z)\le\frac q{288}\sum_{x\in P}\sum_{z\in D}q^{d(x,z)}$.
\end{proof}

\begin{remark}[Scope of Proposition~\ref{sa:prop:ratio}]\label{sa:rem:ratioscope}
\textup{(i)} \emph{Where the locality comes from.} The cancellation in (a) is exact. The ratio is local because surviving clusters must connect $P$ to $D$, not because $P$ is small. The bound is not zero when $P\cap D\ne\emptyset$: for $P=D=\{p\}$ the one-polymer cluster contributes $-(w(\{p\})-w'(\{p\}))$, and the remaining terms come from clusters of at least two polymers.

\textup{(ii)} \emph{Hypotheses.} The only geometric hypothesis is $w=w'$ off $D$. Verifying it for a construction that changes weights near a set of plaquettes is a separate matter and is not part of the proposition. The exponential rate $\log(1/q)$ depends on the strong-coupling margin through $q=2u/u_*$ and is positive exactly when $2u<u_*$.

\textup{(iii)} \emph{Observables.} For an observable $O$ represented as in Theorem~\ref{w:thm:areaU} with anchor set $A$, the proof of Theorem~\ref{w:thm:area} gives, with an absolute constant $C_0$,
\[
\big|\langle O\rangle_w-\langle O\rangle_{w'}\big|\ \le\ \sum_Y\big|w_O^{w}(Y)-w_O^{w'}(Y)\big|\,R^{w}(P(Y))+C_0\,e^{|A|/24}(1+|A|)\sum_{z\in D}q^{d(A,z)},
\]
since $d(A,x)\le|Y|$ for $x\in P(Y)$. The first term vanishes when the coefficients $w_O(Y)$ do not depend on the weights, as for Wilson loops. The sum $\sum_zq^{d(A,z)}$ is summable in $z$, so the bound is uniform in the volume.

\textup{(iv)} \emph{Status.} The estimate is proved at strong coupling from the cited rooted Koteck\'y--Preiss bound. It is not an input to \hlink{w:hyp:P1}{(P1$'$)} along the trajectory, where $\beta\to\infty$ and $u=e^\beta-1$ is far outside $2u\le u_*$.
\end{remark}

\begin{remark}[Spanning-cost form of Theorem~\ref{w:thm:areaU}]\label{sa:rem:span}
The proof of Theorem~\ref{w:thm:areaU} uses two properties of an observable $O$ with $|O|\le1$: \textup{(i)} $Z\langle O\rangle=\sum_Yw_O(Y)Z_{Q\setminus P(Y)}$ with $|w_O(Y)|\le u^{|Y|}$, where $w_O(Y)=0$ unless $Y$ is anchored at a set $A$ of plaquettes; and \textup{(ii)} $w_O(Y)=0$ unless $Y$ contains a $\mathbb Z_N$-filling of the charge $c_O$. Under these, the proof gives, for $u\le u_\sharp$,
\[
|\langle O\rangle|\ \le\ \exp\Big(\big(\tfrac1{24}+\tfrac1{20e}\big)|A|\Big)\,(40e^2u)^{s(c_O)},
\]
with $s(c_O)$ the least size of such a filling. For a single loop $|A|\le6|C|$, which recovers Corollary~\ref{sa:cor:usharp}. For several loops, condition \textup{(ii)} applies to the total charge, so a loop and its inverse have no suppression. Shared fillings obey $|\operatorname{supp}(S_1+S_2)|=|S_1|+|S_2|-|\operatorname{supp}S_1\cap\operatorname{supp}S_2|-|Z_0|$, with $Z_0$ the shared plaquettes where the coefficients cancel. Condition \textup{(i)} is verified for closed loops. For networks and open lines it is \emph{not verified here}, and the open-line case needs a relative boundary condition.
\end{remark}

\paragraph{Anchored surface count and spanning cost on the torus.}\label{dr:surf}

\begin{lemma}[Anchored surface count at strong coupling]\label{dr:lem:surf}
Let $C$ be a closed loop, $P_C$ the set of plaquettes containing a link of $C$, and $N_C(s)$ the number of sets $Y$ of $s$ plaquettes every link-connected component of which contains a plaquette of $P_C$. Then for $0<t<1/(20e)$
\[
\sum_{s\ge0}N_C(s)\,t^s\ \le\ \exp\Big(\frac{|P_C|\,t}{1-20e\,t}\Big),\qquad\text{in particular}\qquad N_C(s)\le(40e)^s\,e^{6|C|/(20e)}.
\]
Consequently, for $u\le u_\sharp$, the surfaces that carry a nonzero weight $w_C(Y)$ satisfy
\[
\sum_{Y:\,w_C(Y)\ne0}(eu)^{|Y|}\ \le\ e^{0.1104|C|}\,(40e^2u)^{s_N(k[C])}.
\]
So the entropy $\log(40e)\approx4.689$ per plaquette is beaten by the weight $eu$ per plaquette with margin $-\log(40e^2u)\ge0.799$.
\end{lemma}
\begin{proof}
A set $Y$ of the stated kind is the disjoint union of its distinct link-components $\gamma_1,\dots,\gamma_k$, each a connected plaquette set meeting $P_C$. Hence $\sum_Yt^{|Y|}\le\sum_k\frac1{k!}Z^k=e^Z$, with $Z=\sum_\gamma t^{|\gamma|}$ over connected $\gamma$ meeting $P_C$. Rooting each $\gamma$ at one of its plaquettes in $P_C$ and applying Lemma~\ref{sa:lem:animals} gives $Z\le|P_C|\sum_{n\ge1}(20e)^{n-1}t^n=|P_C|\,t/(1-20et)$. Taking $t=1/(40e)$, so that $20et=\frac12$, and $|P_C|\le6|C|$ gives $N_C(s)t^s\le e^{6|C|/(20e)}$.

For the second display, $w_C(Y)\ne0$ forces every component of $Y$ to meet $P_C$, since components of a polymer family that do not touch $C$ are not in $Y$ by the definition of $Y$ in the proof of Theorem~\ref{w:thm:area}. It also forces $|Y|\ge s=s_N(k[C])$ by the proof of Theorem~\ref{w:thm:areaU}. With $t=1/(40e)$ and $y'=t/(eu)\ge1$, we have $(eu)^{|Y|}=t^{|Y|}y'^{-|Y|}\le t^{|Y|}y'^{-s}$ for $|Y|\ge s$. So the sum is at most $y'^{-s}\sum_Yt^{|Y|}\le(40e^2u)^se^{6|C|/(20e)}$, and $6/(20e)<0.1104$.
\end{proof}

\begin{proposition}[Spanning cost on the torus]\label{dr:prop:span}
Let blocks have side $n=\ell/a$, let $c\in Z_1(\Lambda;\mathbb Z_N)$ be a $\mathbb Z_N$-cycle, for instance $c=k[C]$ for a closed loop $C$, and let $\operatorname{Span}(c)$ be as in \S\ref{dr:sel}.
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item $\operatorname{Span}(c)<\infty$ if and only if $c\in B_1(\Lambda;\mathbb Z_N)$, that is, iff the class of $c$ in $H_1(T^4;\mathbb Z_N)\cong\mathbb Z_N^4$ vanishes. This class is the vector of the four $\mathbb Z_N$ winding numbers of $c$.
\item If $c\in B_1(\Lambda;\mathbb Z_N)$, then $\operatorname{Span}(c)\ge s_N(c)\,/\,\big(6n^2(n+1)^2\big)$, where $s_N(c)$ is the least support of a $\mathbb Z_N$ $2$-chain with boundary $c$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) If $c\in B_1(\Lambda)$, take a filling $S$ and let $X$ be the set of blocks whose regions contain a plaquette of $S$ or a link of $c$, enlarged by a path of blocks to make it link-connected. Then $c\in B_1(K_X)$, so $\operatorname{Span}(c)<\infty$. Conversely $B_1(K_X)\subseteq B_1(\Lambda)$. For the winding numbers, let $m_\mu\in C^1(\Lambda;\mathbb Z_N)$ be the indicator of the $\mu$-links from $x_\mu=x_0$ to $x_\mu=x_0+1$, for a fixed $x_0$. A $(\mu,\nu)$-plaquette contains either none or two such links, with opposite orientations, and other plaquettes contain none. So $\delta m_\mu=0$ and $\langle m_\mu,\partial p\rangle=0$ for every $p$. Thus $w_\mu(c)=\langle m_\mu,c\rangle$ vanishes on $B_1(\Lambda)$. Conversely, by the standard computation of the cellular cohomology of the cubical torus, $H^1(T^4;\mathbb Z_N)\cong\mathbb Z_N^4$ is generated by the classes of the $m_\mu$. So every cocycle is $m=\delta f+\sum_\mu a_\mu m_\mu$, and for a cycle $c$ with all $w_\mu(c)=0$ we get $\langle m,c\rangle=\langle f,\partial c\rangle=0$. Hence $c$ lies in the annihilator of $Z^1(\Lambda;\mathbb Z_N)$, which is $B_1(\Lambda;\mathbb Z_N)$ by the duality used in Proposition~\ref{dr:prop:sel}.

(b) If $c\in B_1(K_X)$ it bounds a $2$-chain supported in $P(X)$, so $s_N(c)\le|P(X)|$. A closed block region is a closed $4$-cube of side $n$, which contains $6n^2(n+1)^2$ plaquettes: $6$ planes, $n^2$ positions in the plane and $(n+1)^2$ in the two transverse coordinates. So $|P(X)|\le6n^2(n+1)^2|X|$.
\end{proof}

\begin{remark}[Why strong coupling does not give a block-scale rate]\label{dr:rem:span}
Lemma~\ref{dr:lem:surf} and Proposition~\ref{dr:prop:span} are the spanning-cost definition and the surface count at strong coupling. Part (b) loses the factor $6n^2(n+1)^2\sim6(\ell/a)^4$. So a strong-coupling bound in fine units does not give a block-scale rate uniform in $a$. A block-scale rate needs a per-block suppression, which strong coupling does not provide once $\ell/a$ is large. Neither statement proves a physical-scale estimate.
\end{remark}

\subsubsection{Block twists}
\begin{theorem}[Periodic blocks: uniform in the block size]\label{w:thm:unifnQ}
For a periodic block with sides $n_0,\dots,n_3$ and $\beta\le\beta_0$, $0\le-\log z^{\mathrm{per}}_Q\le2n_1n_2e^{-\sigma n_0n_3}$. For a cubic block of side $n_Q$ this is at most $2/(e\sigma)$ for every $n_Q$, and tends to $0$ as $n_Q\to\infty$.
\end{theorem}
\begin{proof}
Theorem~\ref{w:thm:TY} and $\max_{x\ge0}xe^{-\sigma x}=1/(e\sigma)$.
\end{proof}

For fixed boundary the situation is opposite. Let $Q=[0,n_Q]^4$, $n_Q\ge2$, with exterior links fixed to $\mathbf 1$; let $S$ be the $(0,3)$-plaquettes of $Q$ at $(x_0,x_3)=(t,c)$, with $t,c$ interior, split as $S=P_*\sqcup B$, where $P_*$ consists of the plaquettes with an interior link and $B$ of those lying in $\partial Q$, so $|B|\asymp4n_Q$. We use the normalized expansion $e^{-\beta\sigma(U)}=c_0(\beta)(1+g(U))$, $g=\sum_{r\ne0}d_ra_r(\beta)\chi_r$, $|g|\le u':=e^{2\beta}-1$, for which Lemma~\ref{w:lem:KP} holds with $u'$ in place of $u$; $a(\beta)$ is the fundamental coefficient.

\begin{theorem}[Edge line tension]\label{w:thm:edge}
Let $\Delta H_{\mathrm{fixed}}=-\log(Z^{\omega}_Q(\mathbf 1)/Z^0_Q(\mathbf 1))$ with the twist on $P_*$. There are $\beta_1(N)>0$ and $0<c_N'\le C_N''$ such that for $\beta\le\beta_1$,
\[
c'_N\,a(\beta)^5\big(1-\cos\tfrac{2\pi}N\big)|B|\le\Delta H_{\mathrm{fixed}}\le C''_N\,a(\beta)^5|B|.
\]
If the plaquettes of $B$ are also twisted and counted in the action, the deterministic term $\beta(1-\cos\frac{2\pi}N)|B|$ is added. Either way $\Delta H_{\mathrm{fixed}}$ grows linearly in $n_Q$.
\end{theorem}
\begin{proof}
\emph{The twist is a boundary flux.} $\mathbf 1_S$ is a cocycle on $Q$: each $(0,1,3)$- or $(0,2,3)$-cube of $Q$ in the slab has both of its $(0,3)$-faces in $S$, with opposite orientations. Since $Q$ is contractible, $\mathbf 1_S=\delta m$, and Theorem~\ref{w:thm:voltage} gives $Z^\omega_Q(\mathbf 1)=Z^0_Q(\eta')$ with $\eta'=z^{m}$ on $\partial Q$, whose plaquette values differ from those of $\mathbf 1$ exactly on $B$.

\emph{Detection.} If the boundary links contained in plaquettes of a polymer $\gamma$ carry a center gauge function $k$ with $z^{\delta k}=\eta'$ there, then $w_{\eta'}(\gamma)=w_{\mathbf 1}(\gamma)$. A $\Z_N$-valued $1$-cochain on a graph is a coboundary if and only if its holonomy around every cycle vanishes, so $\gamma$ detects the flux only if its boundary links contain a cycle linking the dual curve of $B$ in $\partial Q$; such a cycle has length at least $4$, with equality only for $\partial b$, $b\in B$. Each link of $\partial b$ lies in exactly one dynamical plaquette, the one perpendicular to the face; every interior link of $\gamma$ must lie in at least two plaquettes of $\gamma$, since $\int\chi_r(UX)\,dU=0$ for $r\ne0$; so a fifth plaquette, the top of the cube on $b$, is needed. A detecting polymer has at least $5$ plaquettes, with equality only for $\gamma_b$, the five dynamical faces of the cube of $Q$ resting on $b$.

\emph{Leading order: the five-plaquette integral.} Let the cube on $b$ have bottom face $b\subset\partial Q$ with boundary links $b_1,\dots,b_4$ (fixed), four vertical links $v_1,\dots,v_4$ and four top links $t_1,\dots,t_4$; the vertical and top links are the eight interior links of $\gamma_b$. Orient the five faces as part of the boundary of the cube, so that every interior link occurs in exactly two of them, with opposite orientations. The integrand $\prod_{p\in\gamma_b}g(U_p)$ is invariant under gauge transformations at the four top vertices, which are interior, so we may set $v_1=\dots=v_4=\mathbf 1$. Then the side faces are $U_{p_i}=b_it_i^{-1}$ up to cyclic order, and the top face is a product $t_1t_2t_3t_4$ in the induced order. Expand each $g(U_p)=\sum_{r\ne0}d_ra_r\chi_r(U_p)$. By
\[
\textstyle\int\chi_r(XU)\chi_s(U^{-1}Y)\,dU=\delta_{rs}\,\chi_r(XY)/d_r,
\]
integrating $t_i$ forces the representation of side face $i$ to equal that of the top face, and replaces $\chi_r(b_it_i^{-1})\chi_r(t_iY)$ by $\chi_r(b_iY)/d_r$. After the four integrations,
\[
w_\eta(\gamma_b)=\sum_{r\ne0}d_r^5a_r^5\cdot d_r^{-4}\chi_r(\eta_b)=\sum_{r\ne0}d_r\,a_r(\beta)^5\,\chi_r(\eta_b),
\]
where $\eta_b$ is the holonomy around $\partial b$. Expanding $e^{(\beta/N)\Re\Tr U}$ gives $a_f(\beta)=a_{\bar f}(\beta)=\beta/(2N^2)+O(\beta^2)$ for $N\ge3$, $a_f(\beta)=\beta/4+O(\beta^2)$ for $N=2$, and $a_r=O(\beta^2)$ for every other $r\ne0$, uniformly in the finitely many $r$ of each fixed size. With $a=a_f$ this gives
\[
w_\eta(\gamma_b)=\kappa_N\,a^5\,2\Re\chi_f(\eta_b)+O(a^6),\qquad\kappa_N=\begin{cases}N,&N\ge3,\\1,&N=2,\end{cases}
\]
since for $N\ge3$ the terms $r=f$ and $r=\bar f$ each contribute $Na^5\chi_f(\eta_b)$ and its conjugate, while for $N=2$, $f=\bar f$ contributes $2a^5\chi_f(\eta_b)$ once. For $\eta_b=\mathbf 1$ and $\eta_b=z\mathbf 1$, $2\Re\chi_f=2N$ and $2N\cos\frac{2\pi}N$. Therefore
\[
w_{\mathbf 1}(\gamma_b)-w_{\eta'}(\gamma_b)=2N\kappa_N\,a^5\big(1-\cos\tfrac{2\pi}N\big)+O(a^6)\qquad\text{for each }b\in B,
\]
and the $O(a^6)$ term is bounded by $C_Nu'^6$, because the sum over $r$ converges absolutely for $|g|\le u'$.

\emph{Remainder.} A detecting cluster with $\|X\|\ge6$ contains a plaquette on a cycle linking the dual curve of $B$; such a cycle at distance $r$ from $B$ has length $\gtrsim r$, so Lemma~\ref{w:lem:KP} bounds the sum of the differences over these clusters by $C|B|(Ku')^6$, which is $o(a^5)|B|$ for small $\beta$ since $a(\beta)\asymp u'\asymp\beta$. There is no wrapping term, since $Q$ has no torus. Since $\Delta H_{\mathrm{fixed}}=\sum_X(\Phi_{\mathbf 1}(X)-\Phi_{\eta'}(X))$ over clusters, the single-polymer clusters $\{\gamma_b\}$ give $2N\kappa_Na^5(1-\cos\frac{2\pi}N)|B|$, and the theorem follows with $c'_N=N\kappa_N$ and $C''_N=6N\kappa_N$ (using $1-\cos\frac{2\pi}N\le2$) once $\beta_1(N)$ is small enough that the remainders are at most half the leading term.
\end{proof}

By Theorem~\ref{w:thm:voltage}, the fixed-boundary ratio is the expectation of an 't~Hooft loop of length $|B|$ on $\partial Q$. In an area-law phase 't~Hooft loops obey a perimeter law, so linear growth is expected: the fixed-boundary ratio is the wrong observable, not a sign of a perimeter-law phase.

\begin{theorem}[Block bounds at strong coupling]\label{w:thm:H1strong}
Let $\beta\le\beta_0$, let $Q$ be an embedded block of side $n_Q$ and $n_P$ the number of plaquettes meeting an interior link of $Q$.
\begin{enumerate}[(i)]
\item With $C_3=2\beta n_P$, every exterior configuration is good: $G_Q^c=\varnothing$.
\item With $V$ the holonomy of a loop of interior links of $Q$, each used once, $\nu=\Haar$, and $\sup_{\mathcal A_z}W^0_\eta-\inf W^0_\eta\le2\beta n_P$ for every $\eta$. Hence the holonomy fraction of Proposition~\ref{w:prop:density}(b) is at least $\nu(\mathcal A_z)e^{-2\beta n_P}$ at fixed $n_Q$.
\item $z^{\mathrm{per}}_Q\ge e^{-2/(e\sigma)}$ uniformly in $n_Q$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i), (ii): $0\le S\le2\beta n_P$ on $Q$, so $0\le W^0_\eta\le2\beta n_P$ after integrating against probability kernels; $\nu=\Haar$ because $V=U_{l_1}\cdot(\text{rest})$ with $U_{l_1}$ Haar-distributed and independent of the rest. (iii) Theorem~\ref{w:thm:unifnQ}.
\end{proof}
Since $n_P\asymp n_Q^4$, (ii) is not uniform as $n_Q=\ell/a\to\infty$; (iii) is.

\subsubsection{Gap and functional inequalities}
Gap and clustering: \cite{OS78}. LSI for $\beta<N^2/(16(d-1))$: \cite{SZZ23} (\S\ref{w:sec:curv}). At fixed $\beta\le\beta_0$ the expansion of \S\ref{w:sec:strong} gives \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} with $\ell=a$ (Theorem~\ref{w:thm:P1strongall}); on the trajectory, no regime is known where they hold. Area law for $U(N)$, $\beta\le\beta_0(d)$, uniformly in $N$: \cite{CNS25}.

\subsection{Entry into the Dobrushin locus and the flux tension}\label{sec:entryF}
\hdl{i, iii}{The flux tension on the box: Theorem~\ref{fst:thm}(i).}
Let $\mathscr H_e$ be the electric-flux sectors of Lemma~\ref{w:lem:eflux}, $e\in\Z_N^3$, $E_e=\inf\Spec(H|_{\mathscr H_e})$.
\begin{proposition}[Entry gives a flux gap]\label{prop:fluxgap}
Under the conclusion of Theorem~\ref{w:thm:hybrid} (or of Theorem~\ref{thm:uvclose}), for every $e\ne0$, every spatial torus and every $a\le a_0$,
\[
E_e-E_0\ \ge\ m_{\mathrm{SM}}/a_\diamond .
\]
Consequently $\rho_2(a;L_1,L_2,L_3)\ge m_{\mathrm{SM}}/(a_\diamond L_3)$.
\end{proposition}
\begin{proof}
Let $\psi$ be a bounded gauge-invariant function of one time slice with center charge $e\ne0$ (a spatially winding loop). Center symmetry of the block interactions gives $\langle\psi\rangle=z^e\langle\psi\rangle$, so $\langle\psi\rangle=0$ and $\langle\bar\psi(0)\psi(t)\rangle=\Cov(\bar\psi(0),\psi(t))$. Theorem~\ref{w:thm:hybrid}, Step~3, bounds it by $C_\psi e^{-(m_{\mathrm{SM}}/a_\diamond)t}$ with $C_\psi$ depending on the support of $\psi$ and the rate independent of it. Theorem~\ref{w:thm:fluxloop}, (ii)$\Rightarrow$(i), gives $E_e-E_0\ge m_{\mathrm{SM}}/a_\diamond$. The last claim is Theorem~\ref{w:thm:rho2}.
\end{proof}
The bound is uniform in $L_3$; \textup{(F)} requires growth $\rho L_3$. The missing factor $L_3$ is exactly the content of \textup{(F)}. Two sufficient conditions follow.

\begin{proposition}[Superadditivity gives \textup{(F)}]\label{prop:superadd}
Fix $e\ne0$, a slab length $\ell_3$ and put $\mathcal F(n)=E_e-E_0$ on tori with $L_3=n\ell_3$. If there is $c\ge0$ with
\begin{equation}\label{eq:superadd}
\mathcal F(n+n')\ge\mathcal F(n)+\mathcal F(n')-c\qquad(n,n'\ge1),
\end{equation}
uniformly in $a$ and in $L_1,L_2$, then $\mathcal F(n)\ge n(\mathcal F(1)-c)$. Only the case $n'=1$ is used: the single-step inequality $\mathcal F(n+1)\ge\mathcal F(n)+\mathcal F(1)-c$ for all $n\ge1$ suffices. No gluing argument for either form is given in this work. Under Proposition~\ref{prop:fluxgap}, if $c<m_{\mathrm{SM}}/a_\diamond$, \textup{(F)} holds with
\[
\rho\ \ge\ \frac{m_{\mathrm{SM}}/a_\diamond-c}{\ell_3}>0 .
\]
\end{proposition}
\begin{proof}
Induction: $\mathcal F(n+1)\ge\mathcal F(n)+\mathcal F(1)-c\ge(n+1)(\mathcal F(1)-c)$. Then $\rho_2=\min_e\mathcal F(n)/(n\ell_3)\ge(\mathcal F(1)-c)/\ell_3$ and $\mathcal F(1)\ge m_{\mathrm{SM}}/a_\diamond$.
\end{proof}
\begin{definition}[(TF) transverse flux cost]\label{def:TF}
There are $\tau>0$ and $C$, independent of $a$, such that on every torus with sides $L_0,\dots,L_3\in\ell\mathbb N$ and every $e\ne0$, with $R^2=L_0L_3/\ell^2$,
\[
\nu_{a,L}(e)\ \le\ C\,e^{-\tau R^2+CR}.
\]
\end{definition}
\begin{proposition}[Flux cost gives the flux tension and the magnetic minoration]\label{prop:TF}
Assume \textup{(TF)}. Then \textup{(i)} \textup{(F)} holds with $\rho=\tau/\ell^2$; \textup{(ii)} for every $k\in\Z_N^3$,
\[
\Re z(k)\ \ge\ 1-2(N^3-1)\,C\,e^{-\tau R^2+CR},
\]
so $z(k)\ge\frac12$ once $R\ge R_1(\tau,C,N)$, uniformly in $a$.
\end{proposition}
\begin{proof}
(i) By Theorem~\ref{thm:fluxmeasure}(i), $\nu(e)=\Tr(P_eT^{n_0})/\Tr T^{n_0}$, and $-\frac1{L_0}\log\nu(e)\to E_e-E_0$ as $L_0\to\infty$ at fixed spatial torus (as in the proof of Theorem~\ref{w:thm:rho2}). Since $R=\sqrt{L_0L_3}/\ell$, \textup{(TF)} gives $-\frac1{L_0}\log\nu(e)\ge\frac{\tau L_3}{\ell^2}-\frac{C}{\ell}\sqrt{L_3/L_0}-\frac{\log C}{L_0}$, and the last two terms vanish as $L_0\to\infty$; so $E_e-E_0\ge(\tau/\ell^2)L_3$, which is \textup{(F)} by Theorem~\ref{w:thm:rho2}. (ii) By Theorem~\ref{thm:fluxmeasure}(ii), $z(k)=\sum_e\omega^{e\cdot k}\nu(e)$, so $\Re z(k)\ge\nu(0)-\sum_{e\ne0}\nu(e)=1-2\sum_{e\ne0}\nu(e)$.
\end{proof}
\noindent The tensor bound of Corollary~\ref{cor:transverse} is the configuration-wise form of \textup{(TF)}; turning it into \textup{(TF)} needs the conditional measure of the selected bonds uniformly in $a$ and control of the correlations between grafted branches, for which the tree-graph bound \hlink{w:def:TG}{(TG)} is the natural tool. Statement~(ii) is a minoration of the twist ratio on the torus; the block form \textup{\hlink{cond:M}{(M)}} of Condition~\ref{cond:M} is its localization to a block $Q$ with exterior data $\eta$.

\paragraph{From the transverse tensor to (TF): the conditional bridge.}
Fix a coarse block configuration $V$ and a slab of transverse side $R$, and let $\nu^0_{a,V}$ be the untwisted conditional law of the fibre variables in the fixed coordinates of Proposition~\ref{w:prop:fibercoord}. With $\Delta S_{a,R}=S^\eta_{a,R}-S^0_{a,R}$ the twisted action increment,
\begin{equation}\label{eq:condratio}
Z_{a,R}(V):=\frac{Z^\eta_{a,R}(V)}{Z^0_{a,R}(V)}=\E_{\nu^0_{a,V}}\big[e^{-\Delta S_{a,R}}\big].
\end{equation}
Suppose $\Delta S_{a,R}=X_R+\mathcal E_{\partial R}$ with $X_R=\sum_{j=1}^{M_R}\phi_j$ a sum over grafts, $c_1R^2\le M_R\le c_2R^2$, and put $d\nu_{\lambda,V}=e^{-\lambda X_R}d\nu^0_{a,V}/\E_{\nu^0_{a,V}}e^{-\lambda X_R}$, $0\le\lambda\le1$; let $\mathcal F_j$ be the $\sigma$-field of the first $j$ grafts and $G_j$ the event that graft $j$ realizes its prescribed frustration.

\begin{lemma}[Root frame]\label{lem:rootframe}
Let $\mathcal T$ be a rooted tree of bonds with root $r$, $P_{rv}$ the ordered parallel transport from $v$ to $r$ along $\mathcal T$, and $\widetilde f_v=\Ad_{P_{rv}}f_v$. Under a gauge transformation $g$, $\widetilde f_v\mapsto\Ad_{g_r}\widetilde f_v$ for every $v$, and $\widetilde{\mathcal F}_R=\sum_vw_v\ad_{\widetilde f_v}^*\ad_{\widetilde f_v}\mapsto\Ad_{g_r}\widetilde{\mathcal F}_R\Ad_{g_r}^{-1}$. In particular the spectrum of $\widetilde{\mathcal F}_R$ is gauge invariant.
\end{lemma}
\begin{proof}
$P_{rv}\mapsto g_rP_{rv}g_v^{-1}$ and $f_v\mapsto\Ad_{g_v}f_v$, so $\Ad_{P_{rv}}f_v\mapsto\Ad_{g_r}\Ad_{P_{rv}}f_v$. Since $\ad_{\Ad_gf}=\Ad_g\ad_f\Ad_g^{-1}$ and $\Ad_g$ is orthogonal for $-\Tr XY$, each summand is conjugated by $\Ad_{g_r}$.
\end{proof}

\begin{lemma}[Extensive cumulants]\label{lem:extcum}
Suppose that
\[
|\kappa_{\nu_{\lambda,V}}(\phi_{j_1},\dots,\phi_{j_n})|\le C_0^n\sum_{\tau}\prod_{\{p,q\}\in\tau}e^{-m\,d(j_p,j_q)}\prod_p\|\phi_{j_p}\|_\infty,
\]
the sum over trees $\tau$ on $\{1,\dots,n\}$, that $\sup_j\sum_ke^{-m\,d(j,k)}\le C_m$, and that $\sup_j\|\phi_j\|_\infty\le\Phi$. Then
\[
|\kappa_n^{(\lambda)}(X_R)|\le M_R\,n^{n-2}A^n,\qquad A=C_0\Phi\max(C_m,1).
\]
\end{lemma}
\begin{proof}
For a fixed tree, sum the labels from a leaf inward: the root label gives $M_R$, each of the $n-1$ edges at most $C_m$. There are $n^{n-2}$ trees.
\end{proof}

\begin{proposition}[Interpolation bridge]\label{prop:bridge}
Assume, uniformly in $a$, $V$, $R$, $j$ and $\lambda\in[0,1]$:
\textup{(i)} $\phi_j\ge\delta\,\mathbf 1_{G_j}$ with $\delta>0$;
\textup{(ii)} $\nu_{\lambda,V}(G_j\mid\mathcal F_{j-1})\ge p_*>0$;
\textup{(iii)} $|\mathcal E_{\partial R}|\le C_\partial R$.
Then
\[
-\log Z_{a,R}(V)\ \ge\ \delta p_*c_1R^2-C_\partial R .
\]
\end{proposition}
\begin{proof}
Put $F_R(\lambda)=-\log\E_{\nu^0_{a,V}}e^{-\lambda X_R}$; then $F_R(0)=0$ and $F_R'(\lambda)=\E_{\nu_{\lambda,V}}X_R$. By (i), $\phi_j\ge0$ and $\E_{\nu_{\lambda,V}}\phi_j\ge\delta\,\nu_{\lambda,V}(G_j)=\delta\,\E_{\nu_{\lambda,V}}[\nu_{\lambda,V}(G_j\mid\mathcal F_{j-1})]\ge\delta p_*$ by (ii). Hence $F_R'\ge\delta p_*M_R\ge\delta p_*c_1R^2$ and $F_R(1)\ge\delta p_*c_1R^2$. By (iii) and \eqref{eq:condratio}, $Z_{a,R}(V)\le e^{C_\partial R}\E_{\nu^0_{a,V}}e^{-X_R}=e^{C_\partial R-F_R(1)}$.
\end{proof}
Lemma~\ref{lem:extcum} controls connected fluctuations of $X_R$; it does not give a positive first cumulant, which is the content of (i)--(ii).

\paragraph{Finite energy for one graft.} Let $x_j$ be the fibre coordinate of graft $j$, with values in a compact connected Riemannian manifold $M_j$ of diameter $D_j\le D$, and $\mathcal G_j$ the $\sigma$-field of the coarse field $V$ and of all other fibre coordinates $\omega_{\ne j}$; the grafts use disjoint coordinates, so $\mathcal F_{j-1}\subseteq\mathcal G_j$. Suppose the twisted interpolated law has the conditional Gibbs form
\[
\nu^{(a)}_{\lambda,V}(dx_j\mid\mathcal G_j)=Z_{j,\lambda}^{-1}e^{-U^{(a)}_{j,\lambda}(x_j;\omega_{\ne j})}\,m_j(dx_j),
\]
$m_j$ a probability measure, $U_{j,\lambda}$ containing the effective action, the fibre Jacobian and the interpolated twist terms.
\begin{lemma}[Conditional finite energy]\label{lem:FE}
If \textup{(FE1)} $m_j(G_j\mid\omega_{\ne j})\ge v_0$ and \textup{(FE2)} $\osc_{x_j}U_{j,\lambda}\le K$, uniformly in $a,V,j,\omega_{\ne j},\lambda$, then
\[
\nu_{\lambda,V}(G_j\mid\mathcal G_j)\ge v_0e^{-K},\qquad\nu_{\lambda,V}(G_j\mid\mathcal F_{j-1})\ge v_0e^{-K},
\]
so \textup{(ii)} of Proposition~\ref{prop:bridge} holds with $p_*=v_0e^{-K}$.
\end{lemma}
\begin{proof}
$\int_{G_j}e^{-U}dm_j\ge m_j(G_j)e^{-\sup U}$ and $\int e^{-U}dm_j\le e^{-\inf U}$; divide. The second bound is the tower property, $\nu(G_j\mid\mathcal F_{j-1})=\E[\nu(G_j\mid\mathcal G_j)\mid\mathcal F_{j-1}]$.
\end{proof}
\begin{lemma}[Force identity]\label{lem:force}
If $e^{-U_{j,\lambda}(x;\omega)}=\int e^{-S_\lambda(x,y;\omega)}J_j(x,y;\omega)\,dy$, with $y$ the remaining fibre variables and $\rho_{\lambda,x,\omega}$ the normalized measure $e^{-S_\lambda}J_j\,dy$, then
\begin{align*}
\nabla_xU_{j,\lambda}&=\E_{\rho_{\lambda,x,\omega}}\big[\nabla_xS_\lambda-\nabla_x\log J_j\big],\\
\nabla^2_xU_{j,\lambda}&=\E\big[\nabla^2_x(S_\lambda-\log J_j)\big]-\Cov\big(\nabla_x(S_\lambda-\log J_j)\big).
\end{align*}
Consequently, if $S_\lambda=\sum_X\Phi_{X,\lambda}+B_{j,\lambda}$ with only $X\ni j$ depending on $x_j$,
\[
\osc_{x_j}U_{j,\lambda}\le D\Big(\sum_{X\ni j}\|\nabla_j\Phi_{X,\lambda}\|_\infty+\|\nabla_j\log J_j\|_\infty+\|\nabla_jB_{j,\lambda}\|_\infty\Big),
\]
and also, without derivatives, $\osc_{x_j}U_{j,\lambda}\le2\sum_{X\ni j}\|\Phi_{X,\lambda}\|_\infty+\osc\log J_j+\osc B_{j,\lambda}\le2\|\Phi_\lambda\|_m+\osc\log J_j+\osc B_{j,\lambda}$.
\end{lemma}
\begin{proof}
Differentiate under the integral; the first derivative is an average, so its norm is at most the supremum of the integrand, and $\osc\le D\sup\|\nabla\|$ on a connected manifold of diameter $D$. For the second bound, $e^{-U}$ changes by at most the factor $\exp(\osc_{x_j}(\cdot))$ of the integrand; $\osc\Phi_X\le2\|\Phi_X\|_\infty$ and $|X|e^{m\operatorname{diam}X}\ge1$ in \eqref{eq:normm}.
\end{proof}
\begin{lemma}[Jacobian oscillation]\label{lem:Josc}
On the all-good region, where the Gram operator $G_j$ of the $d_j=n_j(N^2-1)$ graft directions has spectrum in $[\frac1{19},\frac{16}{171}]$ (per-bond bounds from Proposition~\ref{w:prop:gram}; extension to the full operator not yet verified), the coarea Jacobian $J_j=\det(G_j)^{1/2}$ satisfies $\osc\log J_j\le K_J:=n_j\frac{N^2-1}2\log\frac{304}{171}$.
\end{lemma}
\begin{proof}
$\det G_j\in[19^{-d_j},(16/171)^{d_j}]$, so $\osc\log J_j\le\frac{d_j}2\log\frac{16\cdot19}{171}$.
\end{proof}
\begin{definition}[(LF) uniform local force]\label{def:LF}
$\sup_{a,V,j,\lambda}\big[\sum_{X\ni j}\|\nabla_j\Phi^{(a)}_{X,\lambda}\|_\infty+\|\nabla_jB^{(a)}_{j,\lambda}\|_\infty\big]\le L_*<\infty$, all large-field and multi-block terms of the exact conditional interaction in the graft coordinates included.
\end{definition}
\begin{theorem}[Uniform graft probability from local force]\label{thm:LF}
Assume \textup{(FE1)}, \textup{(LF)}, and that graft $j$ lies in the all-good region. Then, uniformly in $a,V,j,\lambda$ and $\omega_{\ne j}$,
\[
\nu^{(a)}_{\lambda,V}(G_j\mid\omega_{\ne j})\ \ge\ p_*:=v_0\exp\big(-DL_*-K_J\big)>0 .
\]
\end{theorem}
\begin{proof}
Lemma~\ref{lem:force} with $\|\nabla\log J_j\|$ replaced by the direct oscillation bound of Lemma~\ref{lem:Josc} gives $\osc_{x_j}U_{j,\lambda}\le DL_*+K_J$; apply Lemma~\ref{lem:FE}.
\end{proof}
\noindent The interaction part of \textup{(LF)} would follow from the boundedness clause \textup{(R2)} of Definition~\ref{def:R} if the graft coordinates were coordinates of the exact reference specification; the $19$-path map is an averaging map, not a coordinate projection, so the conditional specification must be established in the graft coordinates themselves. At the bare scale the Wilson coefficient grows like $\beta(a)$ and the force sum diverges; \textup{(LF)} is a statement at a fixed physical scale, after the renormalization group has absorbed that growth. The same interaction control gives (iii) of Proposition~\ref{prop:bridge}: if $\sup_{a,V}\sum_{X\cap\partial\Lambda_R\ne\varnothing}\osc\Phi_X\le C_\partial R$, then $|\mathcal E_{\partial R}|\le C_\partial R$.

\paragraph{The graft force of the Wilson action.} Take as graft coordinates private links $l$ of the $19$-path field, $x_j=(U_l)_{l\in\mathcal L_j}$, $|\mathcal L_j|=n_j$, with the right-invariant derivative $\partial_{l,X}F=\frac d{dt}F(\dots,e^{tX}U_l,\dots)|_{t=0}$, $X\in\mathfrak{su}(N)$. For a plaquette $p\ni l$ let $W_{p,l}$ be its holonomy written with $U_l$ first (inverted if $p$ traverses $l$ backwards).
\begin{proposition}[Decomposition and size of the graft force]\label{prop:graftforce}
\textup{(i)} \emph{Bare force.} $\partial_{l,X}S^{(a)}=-\frac\beta N\sum_{p\ni l}\pm\Re\Tr(XW_{p,l})$; only the $2(d-1)$ plaquettes containing $l$ contribute, and
\[
\|\nabla_lS^{(a)}\|\le\beta\sqrt{2/N}\sum_{p\ni l}\sqrt{\sigma(U_p)},\qquad\osc_{U_l}S^{(a)}\le4(d-1)\beta .
\]
\textup{(ii)} \emph{Effective force.} With $U_{j,\lambda}$ the conditional potential of Lemma~\ref{lem:force},
\[
\nabla_{x_j}U_{j,\lambda}=\underbrace{\E_\rho\Big[\sum_{l\in\mathcal L_j}\nabla_lS^{(a)}\Big]}_{\text{local}}+\underbrace{\E_\rho\big[\nabla_{x_j}\Delta S_\lambda\big]}_{\text{twist}}-\underbrace{\E_\rho\big[\nabla_{x_j}\log J_j\big]}_{\text{coarea}},
\]
and the dependence on other blocks enters only through the conditional law $\rho$: there is no multi-block term in the bare force, and the multi-block forces of the block interaction are the $V$-derivatives of $\E_\rho[\cdot]$.
\textup{(iii)} \emph{Available bounds.} On average over the Wilson measure, by Lemma~\ref{w:lem:plaqenergy} and Jensen,
\[
\E\,\big\|\E_\rho\textstyle\sum_{l\in\mathcal L_j}\nabla_lS^{(a)}\big\|\le2(d-1)n_j\sqrt{2C'_N\,\beta(1+\log\beta)/N},
\]
and pointwise $\osc_{x_j}U_{j,\lambda}\le4(d-1)n_j\beta+\osc\Delta S_\lambda+K_J$.
\end{proposition}
\begin{proof}
(i) $\sigma(U)=1-\frac1N\Re\Tr U$ and $\frac d{dt}\Re\Tr(e^{tX}W)=\Re\Tr(XW)$; $\Tr X=0$ gives $|\Re\Tr(XW)|=|\Re\Tr(X(W-\mathbf 1))|\le\|X\|\,\|W-\mathbf 1\|_{\mathrm{HS}}$, and $\|W-\mathbf 1\|^2_{\mathrm{HS}}=2N\sigma(W)$. A link lies in $2(d-1)$ plaquettes and $0\le\sigma\le2$. (ii) Lemma~\ref{lem:force}, with $S_\lambda=S^{(a)}+\lambda\Delta S$. (iii) $\E\sqrt{\sigma_p}\le(\E\sigma_p)^{1/2}$ and $\E\sigma_p\le C'_N(1+\log\beta)/\beta$; the oscillation bound is (i) summed over $\mathcal L_j$.
\end{proof}
\begin{corollary}[Bare graft coordinates do not give uniform finite energy]\label{cor:barefe}
With private links as graft coordinates, the bounds available in this paper give $p_*\ge v_0\exp\big(-4(d-1)n_j\beta(a)-\osc\Delta S_\lambda-K_J\big)$ and an averaged force of order $\sqrt{\beta(a)\log\beta(a)}$. Along the trajectory $\beta(a)\to\infty$, so neither is uniform in $a$. \textup{(LF)} with constants independent of $a$ can hold only for graft coordinates at a fixed physical scale, where the force is that of the block interaction; there it is the boundedness \textup{(R2)} in the graft coordinates, which is Hypothesis~\textup{(R)}.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:FE} with $K$ from Proposition~\ref{prop:graftforce}(iii).
\end{proof}
\noindent The lower bound of Corollary~\ref{cor:barefe} is a bound, not the value. If $\Gamma_j/P$ is a forest (Definition~\ref{def:pinned}), the conditional law of $x_j$ is exactly $\Haar^{\otimes n_j}$, so $p_*=\Haar^{\otimes n_j}(G_j)$ for every $a$ (Theorem~\ref{thm:relhol}(vi)). The price is that $x_j$ then carries no dependence on the twist.

\paragraph{The relative force.} With $D_a=S_{1,a}-S_{0,a}$, $S_{t,a}=S_{0,a}+tD_a$, $F_{j,t,a}=\nabla_{x_j}S_{t,a}-\nabla_{x_j}\log J_a$ and $\rho_{t,a}$ the conditional law at fixed $x_j$, Lemma~\ref{lem:force} applied at each $t$ and integrated gives
\[
\nabla_{x_j}\big(U^\eta_j-U^0_j\big)=\int_0^1\Big[\E_{\rho_{t,a}}\nabla_{x_j}D_a-\Cov_{\rho_{t,a}}\big(D_a,F_{j,t,a}\big)\Big]dt .
\]
If the twist plaquettes $\mathcal T$ avoid the private links of graft $j$ and the coordinate map and Jacobian are twist-independent, $\nabla_{x_j}D_a=0$, and with $h_q=\Re\Tr(\eta_qW_q)-\Re\Tr W_q$, $g_{p,j}=\pm\Re\Tr(XW_{p,l_j})$,
\[
\Cov_{\rho_{t,a}}\big(D_a,F^{\mathrm{bare}}_{j,a}\big)=\frac{\beta(a)^2}{N^2}\sum_{q\in\mathcal T}\sum_{p\ni l_j}\Cov_{\rho_{t,a}}(h_q,g_{p,j}).
\]
\begin{definition}[(IR$'$) renormalized connected response]\label{def:IR}
$\sup_{a,V,t,j}\big|\Cov_{\rho_{t,a}}(D_a,F_{j,t,a})\big|<\infty$.
\end{definition}
\noindent\textup{\hlink{def:IR}{(IR$'$)}} bounds the twisted-minus-untwisted force and lets twist-independent ultraviolet components cancel inside the covariance; it is narrower than \textup{(R2)} and does not by itself give the untwisted finite-energy bound. The elementary bound is $C_N|\mathcal T|\beta(a)^2$; \textup{\hlink{def:IR}{(IR$'$)}} requires a cancellation or decay in the connected response compensating $\beta(a)^2$.

\begin{definition}[(UCG) uniform conditional graft estimate]\label{def:UCG}
For the four-dimensional conditional fibre law at the crossover scale, with the rooted graft interpolation, there are $\delta,p_*,C_\partial,c_0>0$ independent of $a$, $V$, $R$, $j$, $\lambda$ such that (i)--(iii) of Proposition~\ref{prop:bridge} hold and $\widetilde{\mathcal F}_R\succeq c_0R^2\mathbf 1$ on the graft event, with its conditional probability bounded below uniformly.
\end{definition}
\noindent By Proposition~\ref{prop:bridge}, \textup{\hlink{def:UCG}{(UCG)}} gives the block form of \textup{(TF)}, hence, by Proposition~\ref{prop:TF}, \textup{(F)} and the magnetic minoration. The cost (i) requires converting the root-plane second variation of the effective action into a finite-amplitude penalty; (ii) requires a uniform finite-energy lower bound on the conditional graft density, including the large-field part of the fibre measure; (iii) requires summable effective interactions at the slab boundary.
By Theorem~\ref{thm:relhol} and Corollary~\ref{cor:RHC}, the root-plane part of (i) is exactly the relative-holonomy coercivity \textup{(RHC)}. For graft parameters along the residual gauge orbit, the cost (i) is zero, while (ii) and \textup{\hlink{def:IR}{(IR$'$)}} hold trivially (\S\ref{sec:sumrule}).

\subsubsection{The gauge sum rule and relative holonomies}\label{sec:sumrule}
This subsection uses no open hypothesis: every statement holds for all $a$, $\beta$, $V$, all conditionings, the twisted, untwisted and interpolated actions, and with the coarea density included. It determines which graft parameters can carry a twist cost. It shows that, outside that class, the root-plane Poincar\'e route to clause~(i) of Definition~\ref{def:UCG} is excluded, and that \textup{(FE1)} and \textup{\hlink{def:IR}{(IR$'$)}} hold trivially.

\paragraph{Setting.} Work in the fibre coordinates of Proposition~\ref{w:prop:fibercoord}: $\Omega_0=SU(N)^{E^\bullet}\times\mathsf F_0^{\mathsf B}$ with $\rho_0=\Haar^{\otimes E^\bullet}\otimes m_0^{\otimes\mathsf B}$, where $m_0\propto J^{-1}d\mathcal H$ carries the coarea density (Lemma~\ref{w:lem:m0}). The graft coordinate is $x_j=(U_l)_{l\in\mathcal L_j}$ with $\mathcal L_j\subset E^\bullet$ (private links, Lemma~\ref{w:lem:private}); $\omega=\omega_{\ne j}$ are the other graft coordinates, and $y$ the remaining coordinates of $\Omega_0$. With $S_\lambda=S^0+\lambda(S^\eta-S^0)$ and $H=S_\lambda\circ\Psi_V$,
\[
\rho_x(dy)=Z_x^{-1}e^{-H(x,y)}\rho_0(dy),\qquad e^{-U_{j,\lambda}(x)}=\int e^{-H(x,y)}\rho_0(dy).
\]
Moving $m_0$ into the potential, as in Lemma~\ref{lem:force}, replaces $H$ by $H-\log J$ and leaves everything below unchanged, since $J$ depends only on the bond variables. For a curve $x(s)$ put $A(s)=U_{j,\lambda}(x(s))$ and $H_s=\partial_sH(x(s),y)$. Lemma~\ref{lem:force} gives
\begin{equation}\label{eq:Ahess}
A''(s)=\E_{\rho_{x(s)}}[H_{ss}]-\Var_{\rho_{x(s)}}(H_s).
\end{equation}

\begin{definition}[Pinned sites, residual gauge group, graft graph]\label{def:pinned}
A site is \emph{pinned} if it is a base point of the coarse lattice or an endpoint of a link of $\mathcal L_{\ne j}$. Let $P$ be the set of pinned sites, and let $\mathcal K=\{h:\text{sites}\to SU(N):h|_P=\mathbf 1\}$ act by $(h\cdot U)_{xy}=h_xU_{xy}h_y^{-1}$. Let $\Gamma_j$ be the graph with edge set $\mathcal L_j$, and $\Gamma_j/P$ the graph in which all pinned vertices are identified to one vertex $*$. For each connected component $C$ of $\Gamma_j/P$ fix a spanning tree $T_C$, rooted at $*$ if $*\in C$, and let $c_1,\dots,c_{b(C)}$ be the fundamental cycles of the edges outside $T_C$, based at the root. Here $b(C)$ is the first Betti number of $C$. The \emph{holonomy map} is $\mathcal H_j(x)=(\mathrm{hol}_{c}(x))_{c}$, with values in
\[
\mathcal M_j=\prod_{C\ni*}SU(N)^{b(C)}\times\prod_{C\not\ni*}SU(N)^{b(C)}\big/\Ad,
\]
where $\Ad$ is simultaneous conjugation of the tuple. For $C\ni*$, $\mathrm{hol}_c$ is a holonomy between pinned frames: a \emph{relative holonomy}.
\end{definition}

\begin{lemma}[Invariance]\label{lem:Kinv}
$\mathcal K$ acts on $\Omega_0$ by acting on the links of $E^\bullet$ and fixing every bond variable $k_b$. The action preserves $\rho_0$, the coordinates $\omega$, and $H$ for every $\lambda$, and $\Psi_V(h\cdot\omega_0)=h\cdot\Psi_V(\omega_0)$.
\end{lemma}
\begin{proof}
The path holonomies $g_{b,r}$ run between base points, so $g_{b,r}(h\cdot U)=g_{b,r}(U)$. Hence goodness, $Q=V$ and $k_{b,r}=V_b^{-1}g_{b,r}$ are invariant. The designated link $u_{b,r}=P_{b,r}^{-1}V_bk_{b,r}R_{b,r}^{-1}$ transforms as a link, because $P_{b,r}$ and $R_{b,r}$ do; this gives the equivariance of $\Psi_V$. $\Haar$ is bi-invariant, and $m_0$ is untouched. The links of $\mathcal L_{\ne j}$ have both endpoints in $P$. Finally, $\Re\Tr(\eta_qhWh^{-1})=\Re\Tr(\eta_qW)$ for central $\eta_q$, so $S^0$, $S^\eta$ and $S_\lambda$ are invariant.
\end{proof}

\begin{lemma}[Orbits are parametrised by the cycle space]\label{lem:orbits}
$\mathcal H_j$ is constant on $\mathcal K$-orbits in $SU(N)^{\mathcal L_j}$ and induces a bijection from the orbit space onto $\mathcal M_j$. In particular $\mathcal K$ is transitive on $SU(N)^{\mathcal L_j}$ if and only if $\Gamma_j/P$ is a forest. For a component $C\not\ni*$, the stabiliser of the trivialised tree acts on $\mathcal H_j$ by simultaneous conjugation; for $C\ni*$ it acts trivially.
\end{lemma}
\begin{proof}
Process the edges of $T_C$ from the root outward. Each tree edge has a child endpoint $w\notin P$, and $h_w$ may be chosen to set that edge to $\mathbf 1$ without changing edges already processed. So every orbit meets the set where all tree edges equal $\mathbf 1$; there the value on a non-tree edge is the holonomy of its fundamental cycle. The elements of $\mathcal K$ that preserve this set are constant on each component, since the tree is connected. The constant is $\mathbf 1$ on components containing $*$, because $h|_P=\mathbf 1$, and arbitrary on the others, where it conjugates the tuple. Conversely, a holonomy based at a pinned site is $\mathcal K$-invariant, and one based at an unpinned site is conjugated.
\end{proof}

For $\xi\in\operatorname{Lie}\mathcal K$ let $\hat Y_\xi=\frac d{dt}\big|_0(e^{t\xi}\cdot)$ on $\Omega_0$, and split it as $\hat Y_\xi=Y^x_\xi+Z_\xi$, with $Y^x_\xi$ acting on $x_j$ and $Z_\xi$ on $y$. Then $Z_\xi=\sum_{s}\sum_{l\in y,\,l\ni s}\partial_{l,\pm\xi_l}$, with $\xi_l=\xi_s$ or $\Ad_{U_l}\xi_s$ according to the orientation of $l$. Each term is a left- or right-invariant field on its $SU(N)$ factor, hence divergence-free for $\Haar$. Moreover $|Z_\xi f|\le|Z_\xi|\,|\nabla_yf|$, where $|Z_\xi|^2=\sum_sm_s\|\xi_s\|^2$ and $m_s\le2d$ is the number of $y$-links at $s$. A curve $x(s)=e^{s\xi}\cdot x$ is an \emph{orbit curve}.

\begin{theorem}[Gauge sum rule for the root-plane Poincar\'e estimate]\label{thm:sumrule}
For every $a,V,j,\omega,\lambda$, every $x$ and every orbit curve:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $U_{j,\lambda}=\widetilde U_{j,\lambda}\circ\mathcal H_j$ for a function $\widetilde U_{j,\lambda}$ on $\mathcal M_j$. Hence $A$ is constant along orbit curves, and
\begin{equation}\label{eq:sumrule}
\E_{\rho_x}[H_{ss}]=\Var_{\rho_x}(H_s).
\end{equation}
\item \emph{Ward identity.} $H_s=-Z_\xi H$, $\E_{\rho_x}H_s=0$, and $\Var_{\rho_x}(H_s)=-\E_{\rho_x}[Z_\xi H_s]$.
\item \emph{Root-plane Poincar\'e estimate.} Whenever $\E_{\rho_x}H_{ss}>0$,
\begin{equation}\label{eq:RPI}
\Var_{\rho_x}(H_s)\le\frac{|Z_\xi|^2}{\E_{\rho_x}[H_{ss}]}\,\E_{\rho_x}|\nabla_yH_s|^2 .
\end{equation}
\item \emph{No coercivity along orbits.} For every $C\ge0$ with $\Var_{\rho_x}(H_s)\le C\,\E_{\rho_x}|\nabla_yH_s|^2$,
\[
\E_{\rho_x}[H_{ss}]-C\,\E_{\rho_x}|\nabla_yH_s|^2\le0 .
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(a) By Lemma~\ref{lem:Kinv} and the substitution $y\mapsto h\cdot y$, which preserves $\rho_0$,
\[
e^{-U_{j,\lambda}(h\cdot x)}=\int e^{-H(h\cdot x,h\cdot y)}d\rho_0(y)=e^{-U_{j,\lambda}(x)} .
\]
So $U_{j,\lambda}$ is $\mathcal K$-invariant and factors through $\mathcal H_j$ by Lemma~\ref{lem:orbits}. Then $A''\equiv0$, and \eqref{eq:Ahess} gives \eqref{eq:sumrule}.
(b) Invariance gives $\hat Y_\xi H=0$, i.e.\ $H_s=Y^x_\xi H=-Z_\xi H$. Since $Z_\xi$ is divergence-free for $\rho_0$, $\E_{\rho_x}[Z_\xi g]=\E_{\rho_x}[g\,Z_\xi H]$. Take $g=1$ for the mean, and $g=H_s$ for $\E[H_s^2]=-\E[H_s\,Z_\xi H]=-\E[Z_\xi H_s]$.
(c) By (b) and Cauchy--Schwarz, $\Var(H_s)^2\le|Z_\xi|^2\E|\nabla_yH_s|^2$. Divide by $\Var(H_s)=\E H_{ss}$.
(d) $\E H_{ss}-C\E|\nabla_yH_s|^2\le\E H_{ss}-\Var(H_s)=0$.
\end{proof}
\noindent Theorem~\ref{thm:sumrule} is a statement about the second variation along the orbit curve $s\mapsto e^{s\xi}\cdot x$, not about a null direction of a coordinate Hessian. In coordinates, $0=A''(s)=\dot x^{\mathsf T}D^2U_{j,\lambda}\,\dot x+\nabla U_{j,\lambda}\cdot\ddot x$, and the acceleration term vanishes only where $\nabla U_{j,\lambda}=0$. Equivalently, the Hessian of $\widetilde U_{j,\lambda}$ on the quotient $\mathcal M_j$ carries all the curvature. The tangent space of the orbit through $x$ is the image of the differential $d\alpha_x:\operatorname{Lie}\mathcal K\to T_xSU(N)^{\mathcal L_j}$ of the action $\alpha_x(h)=h\cdot x$. In the forest case $d\alpha_x$ is onto at every $x$: by the construction in the proof of Lemma~\ref{lem:orbits}, read infinitesimally, the generator $\xi_w$ at the child vertex of each tree edge prescribes that edge's variation. So every direction in $SU(N)^{\mathcal L_j}$ is an orbit direction, and \eqref{eq:sumrule} holds for every curve $s\mapsto e^{s\xi}\cdot x$, which by surjectivity covers all initial velocities.

\begin{corollary}[Size of the constant]\label{cor:RPIsize}
For $l\in\mathcal L_j$ with an endpoint $s\notin P$ and $\xi_s=X$,
\[
\E_{\rho_x}[H_{ss}]\ge\frac{2(d-1)\beta}N\|X\|^2\Big(1-\max_{p\ni l}\E_{\rho_x}\sqrt{2N\sigma(U_p)}\Big)
\]
when the twist avoids the plaquettes at $l$. Hence \eqref{eq:RPI} holds with $C_{\rm root}\le Nm_s/\big(2(d-1)\beta(1-\epsilon)\big)$ whenever $\E_{\rho_x}\sqrt{2N\sigma(U_p)}\le\epsilon<1$ at $l$. The constant tends to $0$ as $\beta\to\infty$.
\end{corollary}
\begin{proof}
Differentiating Proposition~\ref{prop:graftforce}(i) once more gives\[\partial^2_{l,X}S=-\frac\beta N\sum_{p\ni l}\pm\Re\Tr(X^2W_{p,l}).\]Also $-\Re\Tr(X^2W)\ge\|X\|^2(1-\|W-\mathbf 1\|_{\mathrm{HS}})$ and $\|W-\mathbf 1\|^2_{\mathrm{HS}}=2N\sigma(W)$. Insert this in Theorem~\ref{thm:sumrule}(c).
\end{proof}

\begin{theorem}[Graft parameters that can carry a twist cost]\label{thm:relhol}
For every $a,\beta,V,\omega$ and $\lambda\in[0,1]$, let $\mathcal C$ be the $\sigma$-field of $V$ and $\omega$, and $\nu_\lambda$ the interpolated fibre law.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{Disintegration.} For $h\in\mathcal M_j$ let $\pi_h$ be the unique $\mathcal K$-invariant probability measure on the orbit $\mathcal H_j^{-1}(h)$. Then
\[
\nu_\lambda(x_j\in\cdot\mid\mathcal C)=\int_{\mathcal M_j}\pi_h(\cdot)\,\nu^{\mathcal H}_\lambda(dh\mid\mathcal C),
\]
with $\nu^{\mathcal H}_\lambda$ the conditional law of $\mathcal H_j(x_j)$. The kernel $\pi_h$ does not depend on $a,\beta,V,\omega,\lambda$ or the twist.
\item \emph{Twist response.} For bounded $\phi$ on $SU(N)^{\mathcal L_j}$, with $\bar\phi(h)=\int\phi\,d\pi_h$,
\[
\E_{\nu_1}[\phi(x_j)\mid\mathcal C]-\E_{\nu_0}[\phi(x_j)\mid\mathcal C]=\int\bar\phi\;d\big(\nu^{\mathcal H}_1-\nu^{\mathcal H}_0\big)(\cdot\mid\mathcal C).
\]
All dependence of the graft sector on the twist is carried by $\psi_j=d\nu^{\mathcal H}_1/d\nu^{\mathcal H}_0$, the twist likelihood ratio of the relative holonomies.
\item \emph{Finite energy without a force bound.} For every event $G_j$, $\nu_\lambda(G_j\mid\mathcal C)\ge\inf_h\pi_h(G_j)$. In particular, if $\inf_h\pi_h(G_j)\ge v_0$, the conclusion of Lemma~\ref{lem:FE} and Theorem~\ref{thm:LF} holds with $p_*=v_0$, without \textup{(LF)} or the Jacobian bound.
\item \emph{Connected response along orbits.} For every orbit direction $\xi$, every $t$, and with $F^\xi_{t}=Y^x_\xi(S_{t,a}-\log J_a)$,
\[
\Cov_{\rho_{t,a}}(D_a,F^\xi_t)=\E_{\rho_{t,a}}[Y^x_\xi D_a],
\]
which is $0$ when the twist plaquettes avoid $\mathcal L_j$.
\item \emph{Root-plane directions.} Let $C$ be a component of $\Gamma_j/P$ and $w=(\mathrm{hol}_c)_{c\subset C}$. If $*\notin C$, the root-plane variation $w\mapsto e^{sX}we^{-sX}$ is an orbit direction, and $\frac{d^2}{ds^2}U_{j,\lambda}=0$ along it. If $*\in C$, this variation is transverse to the orbits, and its second variation is $\frac{d^2}{ds^2}\widetilde U_{j,\lambda}(e^{sX}we^{-sX})$, about which $\mathcal K$ imposes no constraint.
\item \emph{Forest case.} If $\Gamma_j/P$ is a forest, then $\mathcal M_j$ is a point and $\nu_\lambda(x_j\in\cdot\mid\mathcal C)=\Haar^{\otimes n_j}$ for every $\lambda$. Moreover: $U_{j,\lambda}$ is constant; \eqref{eq:sumrule} holds in every direction; \textup{(FE1)} holds with $p_*=\Haar^{\otimes n_j}(G_j)$; \textup{\hlink{def:IR}{(IR$'$)}} holds with constant $0$ when the twist avoids $\mathcal L_j$; and no function of $x_j$ has a twist-dependent conditional law.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By Lemma~\ref{lem:Kinv}, for bounded $\mathcal C$-measurable $G$ and $h\in\mathcal K$, $\E[\phi(h\cdot x_j)G]=\E[\phi(x_j)G]$. Averaging over the normalized Haar measure of the compact group $\mathcal K$ gives $\E[\phi(x_j)G]=\E[\bar\phi(\mathcal H_j(x_j))G]$. On each orbit, a compact homogeneous space, the average is integration against the unique invariant probability $\pi_h$ (Lemma~\ref{lem:orbits}). (ii) follows from (i). (iii) $\nu_\lambda(G_j\mid\mathcal C)=\int\pi_h(G_j)\,d\nu^{\mathcal H}_\lambda$. (iv) Theorem~\ref{thm:sumrule}(a) gives $Y^x_\xi U_t\equiv0$ for all $t$. Differentiating in $t$, as in the relative-force identity after Corollary~\ref{cor:barefe}, gives $0=\E_t[Y^x_\xi D_a]-\Cov_t(D_a,F^\xi_t)$. (v) For $*\notin C$, the element of $\mathcal K$ equal to $e^{sX}$ at every vertex of $C$ and $\mathbf 1$ elsewhere (admissible, since $C$ contains no pinned vertex) conjugates every holonomy in $C$, hence $w$; so the curve is an orbit curve and Theorem~\ref{thm:sumrule}(a) applies. For $*\in C$, Lemma~\ref{lem:orbits} shows that $\mathcal K$ fixes $w$. (vi) Lemma~\ref{lem:orbits} and (i)--(iv).
\end{proof}

\begin{corollary}[The graft problem reduces to one quantity]\label{cor:RHC}
Clause~(i) of Definition~\ref{def:UCG} can be obtained from a root-plane second variation of the graft potential only through the reduced potential $\widetilde U_{j,\lambda}$ on the relative holonomies, i.e.\ the components $C\ni*$. Precisely, consider:
\begin{description}[itemsep=1pt,leftmargin=1.2em]
\item[\textup{(RHC)}] \emph{Relative-holonomy coercivity, with irreducibility margin.} The graft event satisfies $G_j\subseteq\{\lambda_{\mathrm{red}}(V,\omega)\ge\lambda_{\mathrm{red},0}\}$ for some $\lambda_{\mathrm{red},0}>0$ (Definition~\ref{def:stab}). There are $s_0,\lambda_0>0$, depending on $\lambda_{\mathrm{red},0}$ but independent of $a,V,j,\omega,\lambda$, such that on $G_j$, for the relative holonomy $w$ of a component $C\ni*$, every unit root-plane direction $X$ at $w$, and $0\le s\le s_0$,
\[
\tfrac{d}{ds}\widetilde U_{j,\lambda}(e^{sX}we^{-sX})\big|_{s=0}=0,\qquad \tfrac{d^2}{ds^2}\widetilde U_{j,\lambda}(e^{sX}we^{-sX})\ge\lambda_0 .
\]
\end{description}
Without the margin the statement is false. If every $V_b$ and every conditioned $U_l$ lie in one maximal torus $T$, then $\mathcal Z(V,\omega)\supseteq T\ne\Z_N$ and $\lambda_{\mathrm{red}}=0$. For $X\in\mathfrak t$ with $[X,w]\ne0$, the curve $s\mapsto e^{sX}we^{-sX}$ leaves $\widetilde U_{j,\lambda}$ constant (Theorem~\ref{thm:stab}(iii)), so the second variation is $0$. By Theorem~\ref{thm:stab}(iv), at fixed $a$ it is also small near the reducible locus. The first-derivative condition is part of the hypothesis. It is not implied by saturation or irreducibility.
\textup{(RHC)} gives the increment $\widetilde U_{j,\lambda}(e^{s_0X}we^{-s_0X})-\widetilde U_{j,\lambda}(w)\ge\delta:=\lambda_0s_0^2/2$ of the reduced potential, for every unit root-plane direction $X$. Clause~(i) of Proposition~\ref{prop:bridge} is the pointwise form $\phi_j\ge\delta\mathbf 1_{G_j}$ of this cost, for the share $\phi_j$ of the action increment carried by graft $j$. The passage from the effective increment to the pointwise form is part of that input and is not supplied by \textup{(RHC)}. \textup{(RHC)} is directional: a lower bound on the trace $\Tr_{\mathfrak p_\alpha}D^2\widetilde U_{j,\lambda}$ does not imply it. For example, $\frac12(Mx_1^2+(\lambda_0-M)x_2^2)$ has trace $\lambda_0$ for every $M$, but negative curvature along $x_2$ once $M>\lambda_0$. Every root-plane coercivity of $U_{j,\lambda}$ is an instance of \textup{(RHC)}. Components without $*$ contribute $0$ (Theorem~\ref{thm:relhol}(v)), and forest grafts contribute nothing at all (Theorem~\ref{thm:relhol}(vi)). For an event $G_j$ that is a union of orbits, clause~(ii) reduces by Theorem~\ref{thm:relhol}(i) to the lower bound $\nu^{\mathcal H}_\lambda(\mathcal H_j(G_j)\mid\mathcal C)\ge p_*$ on the relative holonomies; for an event determined within orbits, it is supplied by Theorem~\ref{thm:relhol}(iii).
\end{corollary}
\begin{proof}
$U_{j,\lambda}=\widetilde U_{j,\lambda}\circ\mathcal H_j$ by Theorem~\ref{thm:sumrule}(a). Taylor's formula with integral remainder gives $A(s_0)-A(0)=\int_0^{s_0}(s_0-s)A''(s)\,ds\ge\lambda_0s_0^2/2$. The remaining statements are Theorem~\ref{thm:relhol}(iii), (v) and (vi).
\end{proof}

\begin{remark}[The transverse tensor]\label{rem:tensorgauge}
For a graft family placed in a common root gauge with root $r$, the common rotation $X$ in $\sum_i\|\ad_{f_i}X\|^2$ (Theorem~\ref{thm:graft}, Corollary~\ref{cor:transverse}) is the gauge transformation $h_r=e^{X}$. If $r\notin P$, the bare coercivity $\lambda_*$ is cancelled exactly by the fluctuation term of \eqref{eq:Ahess}, by \eqref{eq:sumrule}. The effective tensor is carried by rotations relative to pinned frames, which are the variations of \textup{(RHC)}. Across the twisted slab these are the frames on either side, between which the twist imposes the mismatch. The splitting criterion (Proposition~\ref{prop:splitting}) and the Dirichlet domains of the centre (Lemma~\ref{lem:dirichlet}) apply to the relative holonomies $w$ unchanged.
\end{remark}

\paragraph{The full residual group.} The group $\mathcal K$ of Definition~\ref{def:pinned} is the part of the gauge group that fixes the pinned sites pointwise. The conditional measure has in general a larger symmetry group. Conditioning on a link value ties the frames at its two endpoints together but does not fix them, and the coarse field fixes the frames at the base points only up to its own stabiliser.
\begin{definition}[Stabiliser of the conditioning data]\label{def:stab}
For a coarse field $V$ and conditioned graft values $\omega=(U_l)_{l\in\mathcal L_{\ne j}}$, let $\mathcal S(V,\omega)$ be the set of gauge transformations $h$ such that $h_xU_lh_y^{-1}=U_l$ for every conditioned link $l=(x,y)$, and $h_bV_bh_{b'}^{-1}=V_b$ for every coarse bond $(b,b')$. Let $\mathcal Z(V,\omega)\subseteq SU(N)$ be the set of constant elements of $\mathcal S(V,\omega)$. This is the centraliser of the family $\mathfrak F(V,\omega)=\{V_b\}\cup\{U_l:l\in\mathcal L_{\ne j}\}$. Put
\[
\lambda_{\mathrm{red}}(V,\omega)=\min_{P\ne0,\mathbf 1}\ \sum_{W\in\mathfrak F(V,\omega)}\|[P,W]\|_{\mathrm{HS}}^2 ,
\]
the minimum taken over orthogonal projections.
\end{definition}

\begin{theorem}[Invariance under the stabiliser, and the reducibility obstruction]\label{thm:stab}
For every $a,\beta,\lambda,V,\omega$, in the version of the conditional law given by Proposition~\ref{w:prop:fibercoord}:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\mathcal K\subseteq\mathcal S(V,\omega)$. The fibre measure and $U_{j,\lambda}$ are $\mathcal S(V,\omega)$-invariant, and Theorem~\ref{thm:sumrule} holds along every $\mathcal S(V,\omega)$-orbit curve.
\item $\mathcal Z(V,\omega)\ne\Z_N$ if and only if $\lambda_{\mathrm{red}}(V,\omega)=0$, i.e.\ if and only if the family $\mathfrak F(V,\omega)$ is reducible, with an invariant orthogonal splitting $\C^N=E\oplus E^\perp$.
\item If $\mathcal Z(V,\omega)\ne\Z_N$, then for every relative holonomy $w$ and every $X\in\operatorname{Lie}\mathcal Z(V,\omega)$ the root-plane variation $s\mapsto e^{sX}we^{-sX}$ leaves $\widetilde U_{j,\lambda}$ constant. So \textup{(RHC)} fails at $(V,\omega)$ in every direction $[X,w]\ne0$.
\item At fixed $a$, the effective second variation along these curves depends continuously on $(V,\omega)$. Hence the constant $\lambda_0$ of \textup{(RHC)} can be positive only if the graft events keep $(V,\omega)$ away from the reducible locus, i.e.\ only if $\inf_{G_j}\lambda_{\mathrm{red}}>0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $\mathcal K\subseteq\mathcal S$, because elements of $\mathcal K$ are trivial on base points and on the endpoints of conditioned links. Let $h\in\mathcal S(V,\omega)$. Gauge invariance of $S_\lambda$ (central twist), bi-invariance of Haar measure and invariance of goodness hold as in Lemma~\ref{lem:Kinv}. Moreover $g_{b,r}(h\cdot U)=h_bg_{b,r}h_{b'}^{-1}$, so $A_b\mapsto h_bA_bh_{b'}^{-1}$, and the determinant-normalised polar map is equivariant under left and right multiplication by $SU(N)$. Hence $Q(h\cdot U)=(h_bV_bh_{b'}^{-1})=V$. In the coordinates of Proposition~\ref{w:prop:fibercoord}, $k_{b,r}=V_b^{-1}g_{b,r}\mapsto V_b^{-1}h_bg_{b,r}h_{b'}^{-1}=h_{b'}k_{b,r}h_{b'}^{-1}$, using $h_bV_b=V_bh_{b'}$. Simultaneous conjugation preserves $m_0$, because $\Haar^{19}$, goodness and $\Pi$ are conjugation-equivariant. The conditioned values $\omega$ are preserved by definition. So $h$ preserves the fibre density, and the proofs of Theorems~\ref{thm:sumrule} and~\ref{thm:relhol}(i) apply verbatim with $\mathcal S$ in place of $\mathcal K$.
(ii) Schur's lemma. A unitary family has a non-scalar unitary in its commutant if and only if it leaves a proper subspace $E$ invariant, and then $E^\perp$ is invariant too. If $C$ is such a commutant element, the spectral projection $P$ of one eigenvalue lies in the commutant, and $e^{i\theta P}$, normalised to determinant one, is a non-central element of $\mathcal Z$. Conversely, a non-central element of $\mathcal Z$ is non-scalar. Finally $\lambda_{\mathrm{red}}=0$ if and only if some proper $P$ commutes with every $W$; the minimum is attained because the proper projections form finitely many compact Grassmannians.
(iii) The constant gauge transformation $g=e^{sX}$ lies in $\mathcal S(V,\omega)$ and acts on relative holonomies by $w\mapsto gwg^{-1}$. Apply (i).
(iv) At fixed $a$ the fibre density is continuous in $(V,\omega,x)$ and bounded above and below on a compact space. So $\E[H_{ss}]$ and $\Var(H_s)$ in \eqref{eq:Ahess} are continuous, by dominated convergence. They agree on the reducible locus by (iii), and $\lambda_{\mathrm{red}}$ is continuous.
\end{proof}

\begin{lemma}[Infinitesimal freeness of conjugation on relative holonomies]\label{lem:infree}
For $w=(w_1,\dots,w_m)\in SU(N)^m$ let $\mathcal D_w:\mathfrak{su}(N)\to\mathfrak{su}(N)^m$, $X\mapsto([X,w_k]w_k^{-1})_k$, be the derivative of simultaneous conjugation, and $\sigma(w)=\min_{|X|=1}\|\mathcal D_wX\|^2$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0pt]
\item $\sigma(w)=0$ if and only if the family $\{w_k\}$ is reducible, i.e.\ $\lambda_{\mathrm{red}}(\{w_k\})=0$ in the notation of Definition~\ref{def:stab}.
\item For every $\theta>0$ there is $c(\theta)>0$, depending only on $N$ and $m$, with $\sigma(w)\ge c(\theta)$ whenever $\lambda_{\mathrm{red}}(\{w_k\})\ge\theta$.
\item Irreducibility of the conditioning data, $\mathcal Z(V,\omega)=\Z_N$, does not imply $\sigma(w)>0$. If $\sigma(w)=0$ and $X\in\ker\mathcal D_w$, the curve $s\mapsto e^{sX}we^{-sX}$ is constant, so $\kappa_X(w)=0$ for every potential.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $\mathcal D_wX=0$ means that $X$ commutes with every $w_k$. A nonzero traceless anti-Hermitian $X$ in the commutant has a spectral projection $P\ne0,\mathbf 1$ that commutes with every $w_k$, so the family is reducible. Conversely, if $P$ is a proper invariant projection, $X=i(P-\frac{\Tr P}N\mathbf 1)$ is nonzero and commutes with every $w_k$. (ii) $\sigma$ and $\lambda_{\mathrm{red}}$ are continuous on the compact set $\{\lambda_{\mathrm{red}}\ge\theta\}\subset SU(N)^m$, and $\sigma>0$ there by (i). (iii) Take $w_k=\mathbf 1$ for all $k$: then $\mathcal D_w=0$, whatever $(V,\omega)$ is. The second claim is immediate.
\end{proof}
\begin{remark}[Two margins, and freeness is not coercivity]\label{rem:infree}
\textup{(i)} \textup{(RHC)} involves two distinct reducible loci: that of the conditioning family $\mathfrak F(V,\omega)$, which controls the invariance of the law (Theorem~\ref{thm:stab}), and that of the relative holonomies $w$ themselves, which controls whether the conjugation curves move at all (Lemma~\ref{lem:infree}). A uniform pointwise bound needs the graft event to keep both away from their reducible loci. The irreducibility margin of Corollary~\ref{cor:RHC} is the first. The second is implicit in the phrase ``root-plane direction at $w$'' and is made quantitative by $c(\theta)$.

\textup{(ii)} Infinitesimal freeness says that the orbit map is an immersion at $w$. It says nothing about the potential. If the conditional law of $w$ is conjugation invariant, then $\widetilde U$ is constant on orbits and $\kappa_X\equiv0$, at free and non-free points alike (Theorem~G(iii)). Quantitative coercivity is a property of $\widetilde U$ along free orbits, and it is \textup{(RHC)} or one of its mean forms (Remark~\ref{rem:Gmatrix}).
\end{remark}
\begin{lemma}[Margin necessary, not sufficient: the adjoint model]\label{lem:adjmodel}
For $N=2$ let $R(w)\in SO(3)$ be the adjoint image of $w$, let $\mathfrak F=\{A_i=i\,a_i\cdot\sigma,\ B_i=i\,b_i\cdot\sigma\}$ with unit vectors $a_i,b_i$, and let $\widetilde U(w)=-\beta\sum_ia_i\cdot R(w)b_i=-\beta\Tr\big(R(w)\mathsf N\big)$ with $\mathsf N=\sum_ib_ia_i^{\mathsf T}$. This potential is jointly invariant under conjugation. Let $\mu\propto e^{-\widetilde U}d\Haar$ and $\mathcal C_{kl}=\Cov_\mu(\partial_{X_k}\widetilde U,\partial_{X_l}\widetilde U)$ over the conjugation directions. Then $\lambda_{\min}(\mathcal C)=0$ if and only if $\mathsf N$ commutes with a nonzero element of $\mathfrak{so}(3)$. In particular $\lambda_{\mathrm{red}}(\mathfrak F)=0$ implies $\lambda_{\min}(\mathcal C)=0$. The converse fails: for $a_i=b_i=e_i$, $i=1,2,3$, the family is irreducible with $\lambda_{\mathrm{red}}=8$, while $\mathsf N=I$ and $\mathcal C=0$.
\end{lemma}
\begin{proof}
Conjugation by $e^{sX}$ acts on $R$ by $R\mapsto e^{s\Omega_X}Re^{-s\Omega_X}$, so $\partial_X\widetilde U=-\beta\Tr(R[\mathsf N,\Omega_X])$. $\mathcal C$ is singular in direction $X$ if and only if this function is $\mu$-a.s.\ constant. Since $\mu$ has full support and $SO(3)$ spans $M_3(\R)$, that happens if and only if $[\mathsf N,\Omega_X]=0$. If all $a_i,b_i$ are parallel to one axis $u$, then $\mathsf N\propto uu^{\mathsf T}$ commutes with $\Omega_u$. For $a_i=b_i=e_i$, a projection $P_n=\frac12(1+n\cdot\sigma)$ has $\sum_W\|[P_n,W]\|^2_{\mathrm{HS}}=2\sum_W|n\times w|^2=8$ for every unit $n$.
\end{proof}

\begin{remark}[Numerical test of the margin near the reducible locus]\label{rem:rhcnum}
In the model of Lemma~\ref{lem:adjmodel}, take three pairs $a_i=\cos t\,u+\sin t\,p_i$ and $b_i=\cos t\,u+\sin t\,q_i$, normalized, with fixed generic $p_i,q_i\perp u$. These reach the reducible locus as $t\to0$. Importance-sampled Haar integration with $2\times10^6$ points (effective sample size at least $4\times10^4$) gives:
\begin{center}\small
\begin{tabular}{ccccc}
\toprule
$t$ & $\lambda_{\mathrm{red}}$ & $\lambda_{\min}(\mathcal C)/\beta^2$, $\beta=\frac12$ & $\beta=2$ & $\beta=8$\\\midrule
$1$ & $4.78$ & $2.42\times10^{-1}$ & $1.06\times10^{-1}$ & $8.39\times10^{-3}$\\
$1/4$ & $0.519$ & $5.22\times10^{-2}$ & $2.50\times10^{-2}$ & $6.90\times10^{-3}$\\
$1/16$ & $3.33\times10^{-2}$ & $3.47\times10^{-3}$ & $1.66\times10^{-3}$ & $4.78\times10^{-4}$\\
$1/64$ & $2.09\times10^{-3}$ & $2.18\times10^{-4}$ & $1.04\times10^{-4}$ & $3.00\times10^{-5}$\\\bottomrule
\end{tabular}
\end{center}
Near the locus $\lambda_{\min}(\mathcal C)=c(\beta)\lambda_{\mathrm{red}}(1+o(1))$, with fitted exponent $0.998$ at each $\beta$, and $c(\beta)\approx0.026$, $0.20$, $0.92$ at $\beta=\frac12$, $2$, $8$. So in this model the margin controls the covariance linearly, as Theorem~\ref{thm:stab}(iv) requires. Away from the locus the relation is not monotone (compare $t=1$ and $t=1/4$ at $\beta=8$). By Lemma~\ref{lem:adjmodel}, a margin on the conditioning family alone cannot give a lower bound on $\lambda_{\min}(\mathcal C)$. Any proof of \textup{(RHC)} must use an effective non-degeneracy of $\widetilde U_{j,\lambda}$ itself, such as triviality of the commutant of its coupling tensors, in addition to $\lambda_{\mathrm{red}}\ge\lambda_{\mathrm{red},0}$.
\end{remark}
\begin{remark}[Center symmetry of relative holonomies]\label{rem:centerrel}
On the torus, let $\Sigma$ be a closed hyperplane of the dual lattice, i.e.\ the set of links crossing a fixed time slice, and suppose that no conditioned link and no path of the coarse map crosses $\Sigma$. Then multiplying every link crossing $\Sigma$ by $z\in\Z_N$ preserves the untwisted and twisted actions, since every plaquette contains either no crossing link or two with opposite orientations. It also preserves Haar measure and the conditioning data. A relative holonomy $w$ whose path crosses $\Sigma$ an odd number of times is thereby mapped to $zw$, so $\widetilde U_{j,\lambda}(zw)=\widetilde U_{j,\lambda}(w)$ and $\E[w]=0$ in the fundamental representation. The coercivity in \textup{(RHC)} is unaffected, since $e^{sX}(zw)e^{-sX}=z\,e^{sX}we^{-sX}$. It is detected by $N$-ality-zero data, such as the adjoint matrix $\Ad_w$, and not by $\E[w]$.
\end{remark}
\begin{remark}[Scope of Definition~\ref{def:pinned}]\label{rem:pinscope}
Every statement proved for $\mathcal K$ in this subsection remains true, since $\mathcal K\subseteq\mathcal S$. However, declaring the endpoints of conditioned links to be pinned is conservative. A conditioned link, or more generally a conditioned forest, leaves a free rotation of the frames it joins. A frame is genuinely fixed only by conditioning data that contain cycles with an irreducible family of holonomies. Accordingly, the relative holonomies that can carry a cost are the $\mathcal S(V,\omega)$-invariants, not merely the $\mathcal K$-invariants. In particular, the graft event $G_j$ in \textup{(RHC)} must contain the irreducibility margin $\lambda_{\mathrm{red}}(V,\omega)\ge\lambda_{\mathrm{red},0}>0$, and $\lambda_0$ depends on $\lambda_{\mathrm{red},0}$. This is the coarse-field counterpart of the splitting margin $\lambda_{\mathrm{sp}}$ of Proposition~\ref{prop:splitting}: both measure the distance of a family from an invariant orthogonal splitting.
\end{remark}

\begin{proposition}[Pr\'ekopa transfer, coarea included]\label{prop:prekopa}
In the gauge-fixed fine coordinates of \S\ref{sec:fine}, let $K$ be convex, and let $\widetilde H=H-\log J$ be $C^2$ on $[0,s_0]\times K$ with $s$ a transverse parameter, as in \textup{(RHC)}. Suppose
\[
\textup{(JC)}\qquad(s,y)\mapsto\widetilde H(s,y)-\tfrac{\lambda_0}2s^2\ \text{ is convex on }[0,s_0]\times K .
\]
Then $A_K(s)=-\log\int_Ke^{-\widetilde H(s,y)}dy$ satisfies $A_K''\ge\lambda_0$. If moreover $\nabla_y^2\widetilde H>0$ on $K$, then
\[
A_K''(s)\ge\E_{\rho^K_s}\big[\widetilde H_{ss}-\langle\nabla_y\widetilde H_s,(\nabla^2_y\widetilde H)^{-1}\nabla_y\widetilde H_s\rangle\big],
\]
and \eqref{eq:RPI} holds on $K$ for every function, with $C=\kappa_{\mathrm{eff}}^{-1}$ and $\kappa_{\mathrm{eff}}=\kappa-\sup_K\|\nabla_y^2\log J\|$ under \textup{(H-fine)}.
\end{proposition}
\begin{proof}
$e^{-(\widetilde H-\lambda_0s^2/2)}\mathbf 1_K$ is log-concave, so by Pr\'ekopa's theorem its $y$-marginal $e^{-A_K+\lambda_0s^2/2}$ is log-concave. For the second claim, apply \eqref{eq:Ahess} to the measure restricted to $K$ (the set $K$ does not depend on $s$), and use the Brascamp--Lieb inequality $\Var(f)\le\E\langle\nabla f,(\nabla^2\widetilde H)^{-1}\nabla f\rangle$ with $f=\widetilde H_s$. The last claim is the same inequality with $\nabla^2_y\widetilde H\ge\kappa_{\mathrm{eff}}$. The supremum $\sup\|\nabla^2\log J\|$ is finite and depends only on $N$ and the stencil, because $J$ is smooth on a neighbourhood of the compact all-good set, where $G_j\ge\frac1{19}$ (Lemma~\ref{lem:Josc}).
\end{proof}
\noindent \textup{(JC)} fails in orbit directions, since $\widetilde H$ is constant along them. This is consistent with Theorem~\ref{thm:sumrule}, and it is why \textup{(H-fine)} is posed in gauge-fixed coordinates. In the double-well measure $e^{-n(1-\cos2\theta)}d\theta$ on $S^1$, the full Poincar\'e constant grows like $e^{cn}$ while the Gram bounds are constant. Gram bounds therefore do not imply a uniform full Poincar\'e inequality. In orbit directions, however, the restricted estimate \eqref{eq:RPI} for the force holds by Theorem~\ref{thm:sumrule}(c).

\paragraph{Mixed derivatives in the fibre chart.} For the restricted Poincar\'e route to (RHC), take $x=(x_1,x_2)$ orthonormal coordinates of a real root plane at the graft, $F_r=\partial_{x_r}H$, and $M_{ir}=\partial_{y_i}\partial_{x_r}H$ for the fibre coordinates $y_i$. Let $\mu_*$ be the largest number of occurrences of one coordinate of $E^\bullet$ in the word $(\Psi_V\omega)_p$ of a plaquette. It is finite and depends only on the stencil, since a designated link expands as $u_{b,r}=P_{b,r}^{-1}V_bk_{b,r}R_{b,r}^{-1}$ along one path.
\begin{lemma}[Mixed-derivative matrix in the coordinates of Proposition~\ref{w:prop:fibercoord}]\label{lem:mixfibre}
Let $x$ and $y_i$ be coordinates of links in $E^\bullet$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{No coarea or fibre-volume term.} The coarea density lies in the reference measure $m_0$ of the bond coordinates $k_b$, and $J=J(k)$ (Lemma~\ref{w:lem:m0}). Hence $\partial_{y_i}\partial_{x}\log J=0$, and $\rho_0$ is a product measure that does not depend on $x$.
\item \emph{Locality.} $M_{ir}=\sum_p\partial_{y_i}\partial_{x_r}\Phi^V_{p,\lambda}$, where the sum runs over the plaquettes with $x,y_i\in\mathrm{supp}(p)$. There are at most $192$ such plaquettes, and at most $192\cdot4(L+4)$ coordinates $y_i$ have $M_{ir}\ne0$ \eqref{w:eq:rangefiber}.
\item \emph{Size.} For unit generators $|\partial_{y_i,Y}\partial_{x,X}\Phi^V_{p,\lambda}|\le\frac\beta N\mu_*^2$. Summing over an orthonormal basis of $\mathfrak{su}(N)$ at each link,
\[
\sum_i|M_{ir}|^2\le 768(L+4)(N^2-1)\Big(\frac{192\,\mu_*^2\,\beta}{N}\Big)^2 .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Proposition~\ref{w:prop:fibercoord} and Lemma~\ref{w:lem:m0}. (ii) $\Phi^V_{p,\lambda}$ depends only on $\mathrm{supp}(p)$, and \eqref{w:eq:rangefiber} applies. (iii) The mixed derivative of $\Re\Tr(\eta_pW)$ is a sum, over pairs of occurrences of $x$ and $y_i$ in the word, of terms $\Re\Tr(AXBYC)$ with $A,B,C$ unitary. Each term is at most $\|X\|_{\mathrm{HS}}\|Y\|_{\mathrm{HS}}$ in absolute value. Combine with (ii).
\end{proof}
\noindent In the fibre chart of Proposition~\ref{w:prop:fibercoord}, therefore, the coarea and fibre-volume contributions to $M$ vanish identically. This is a statement about the chart, not about the geometry. The change of variables $\Psi_V$ moves the coarea dependence into the Wilson term $S_\lambda\circ\Psi_V$, through the designated links $u_{b,r}=P_{b,r}^{-1}V_bk_{b,r}R_{b,r}^{-1}$, and Lemma~\ref{lem:mixfibre}(ii)--(iii) bounds that transformed term. In the alternative chart, which keeps private links of the tube as coordinates of the bond fibre, the same geometry appears instead as the trace formula
\[
\partial_{y}\partial_{x}\log J_b=\tfrac12\Tr\big(G_b^{-1}\partial_y\partial_xG_b-G_b^{-1}\partial_yG_b\,G_b^{-1}\partial_xG_b\big).
\]
That formula is finite-range, with $\|G_b^{-1}\|\le19$ on the all-good set (Lemma~\ref{lem:Josc}). The bound of Lemma~\ref{lem:mixfibre}(iii) is of order $\beta(a)^2$. A uniform bound must therefore be posed for the effective interaction at the crossover scale, consistent with Corollary~\ref{cor:barefe}.

\begin{proposition}[Root-force coercivity from restricted fibre relaxation]\label{prop:URFC}
Let $H$ be the complete negative log-density of the conditional fibre measure relative to $\rho_0$. At the bare scale this is $S_\lambda\circ\Psi_V$, exactly. At a crossover depth $k$ it is the effective conditional Hamiltonian $H^{\mathrm{eff}}_{a,k}$, including every induced interaction, the boundary terms, the twist terms and, in a chart other than that of Proposition~\ref{w:prop:fibercoord}, the coarea and fibre-volume densities. The normalization $Z_x$ is excluded; it does not depend on $y$. Suppose that, uniformly in $a,V,j,\omega,\lambda$ and $x$ in the graft window:
\begin{description}[itemsep=1pt,leftmargin=1.2em]
\item[\textup{(P1)}]\phantomsection\label{sumrule:P1} every one-block conditional law $\nu_i$ of the fibre satisfies $\Var_{\nu_i}(g)\le c_{\mathrm{loc}}\E_{\nu_i}|\nabla_ig|^2$;
\end{description}
and, for every unit vector $v\in\mathfrak p_\alpha$, with $F_v=D_vH$ and $M_{iv}=\partial_{y_i}D_vH$:
\begin{description}[itemsep=1pt,leftmargin=1.2em]
\item[\textup{(FG)}] $\Var_{\nu_x}(F_v)\le\gamma_{\mathrm{force}}^{-1}\sum_i\E_{\nu_x}\Var_{\nu_i}(F_v)$;
\item[\textup{(MIX)}] $\sum_i\E_{\nu_x}|M_{iv}|^2\le M_*^2$;
\item[\textup{(MH)}] $\E_{\nu_x}[D_v^2H]\ge h_*$.
\end{description}
Then, for every unit $v\in\mathfrak p_\alpha$,
\[
D_v^2U_{j,\lambda}\ \ge\ h_*-\frac{c_{\mathrm{loc}}M_*^2}{\gamma_{\mathrm{force}}}.
\]
If $v$ is tangent to a residual gauge orbit at $x$ (for instance whenever $\Gamma_j/P$ is a forest), then
\[
h_*\le\frac{c_{\mathrm{loc}}M_*^2}{\gamma_{\mathrm{force}}},
\]
so the right-hand side is never positive. A positive right-hand side, uniform over the root-plane directions at relative holonomies and over $0\le s\le s_0$, therefore gives \textup{(RHC)} with $\lambda_0=h_*-c_{\mathrm{loc}}M_*^2/\gamma_{\mathrm{force}}$. If the four inputs hold only after summing over an orthonormal basis $v_1,v_2$ of $\mathfrak p_\alpha$, the same proof gives only the trace bound $\Tr_{\mathfrak p_\alpha}D^2U_{j,\lambda}\ge h_*-2c_{\mathrm{loc}}M_*^2/\gamma_{\mathrm{force}}$, which does not imply \textup{(RHC)}.
\end{proposition}
\begin{proof}
Apply \textup{\hlink{sumrule:P1}{(P1)}} to $g=F_v$ for each block $i$, then \textup{(FG)} and \textup{(MIX)}: $\Var(F_v)\le\gamma_{\mathrm{force}}^{-1}c_{\mathrm{loc}}\E\sum_i|\partial_{y_i}F_v|^2\le c_{\mathrm{loc}}M_*^2/\gamma_{\mathrm{force}}$. Now use \eqref{eq:Ahess} along $s\mapsto x+sv$ together with \textup{(MH)}. In orbit directions \eqref{eq:sumrule} gives $\E[D_v^2H]=\Var(F_v)\le c_{\mathrm{loc}}M_*^2/\gamma_{\mathrm{force}}$, and \textup{(MH)} then gives the stated inequality for $h_*$.
\end{proof}
\noindent By \eqref{eq:Ahess}, the direct target $\E[D_v^2H]-\Var(F_v)\ge\lambda_0$, imposed for every unit $v\in\mathfrak p_\alpha$ at relative holonomies, coincides with \textup{(RHC)}. A force-variance bound $\Var(F_v)\le K_{\mathrm{force}}$ is the part of it that controls fluctuations, and it must be compared with the mean curvature $\E[D_v^2H]$ in the same direction. Splitting $F_v=\sum_bF_{v,b}$ over $19$-path tubes reduces that bound to a local covariance over tube pairs at distance at most $R$, plus the tail $\sum_{d(b,c)>R}\Cov(F_{v,b},F_{v,c})$. For the tail, Theorem~\ref{w:thm:strongfiber} gives exponential decay at $\beta\le\beta_0(L)$, and Proposition~\ref{prop:fine}(a) gives it on the small-field set under \textup{(H-fine)}.

\begin{remark}[The bare chart cannot give \textup{(RHC)} uniformly, even on small fields]\label{rem:barechart}
At a configuration where all plaquettes at the graft are trivial, the mixed derivative of a plaquette term does not vanish. For the plaquette $U_1U_2U_3^*U_4^*$, $\partial_{1,X}\partial_{2,Y}\Re\Tr(U_p)=\Re\Tr(XY)=-\langle X,Y\rangle$, which equals $-\|X\|^2\ne0$ for $Y=X$. Hence on any small-field set the inputs of Proposition~\ref{prop:URFC} in the bare chart scale as
\[
h_*=O(\beta),\qquad M_*^2\asymp\beta^2\quad(\text{not }O(\beta^2r^2)),
\]
and the margin $h_*-c_{\mathrm{loc}}M_*^2/\gamma_{\mathrm{force}}$ has the form $\beta\,[c-\beta\,c_{\mathrm{loc}}C/\gamma_{\mathrm{force}}]$. It is positive only when $\beta c_{\mathrm{loc}}/\gamma_{\mathrm{force}}$ is small, i.e.\ at strong bare coupling, or when $c_{\mathrm{loc}}\lesssim1/\beta$. A bound of that size on the one-block Poincaré constant is a renormalized statement. A uniform \textup{(RHC)} therefore has to be posed for the effective conditional Hamiltonian at the crossover depth, with effective coupling $O(1)$. That is the content of \textup{(U)} and is not supplied by the bare chart.
\end{remark}

\begin{corollary}[At the crossover depth, flatness gives \textup{\hlink{sumrule:P1}{(P1)}} and \textup{(FG)}]\label{cor:flatP1FG}
Let $H=H^{\mathrm{eff}}_{a,k}$ be the effective conditional Hamiltonian at a depth $k$ where the effective interaction $\Phi^\diamond$ on the block variables satisfies $\alpha_0(\Phi^\diamond)\le\alpha_*<1$ and $\sup_b\sum_{X\ni b}\|\Phi^\diamond_X\|_\infty\le M$, with $\alpha_*,M$ independent of $a$. Then, for every graft $x$, every boundary condition, and every function $f$ of the fibre variables:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \textup{(FG)}, for all functions: $\Var_{\nu_x}(f)\le(1-\alpha_*)^{-1}\sum_i\E_{\nu_x}\Var_{\nu_i}(f)$;
\item \textup{\hlink{sumrule:P1}{(P1)}}: every one-block conditional law satisfies $\Var_{\nu_i}(g)\le c_{\mathrm{loc}}\E_{\nu_i}|\nabla_ig|^2$ with $c_{\mathrm{loc}}=\frac N{N^2-1}e^{2M}$.
\end{enumerate}
Consequently, by Proposition~\ref{prop:URFC}, \textup{(RHC)} at depth $k$ follows from \textup{(MIX)} and \textup{(MH)} for $H^{\mathrm{eff}}_{a,k}$ in the relative-holonomy directions, provided
\[
h_*>\frac{N e^{2M}}{(N^2-1)(1-\alpha_*)}\,M_*^2 .
\]
\end{corollary}
\begin{proof}
(i) Conditioning on the graft is a boundary condition for $\Phi^\diamond$. Lemma~\ref{w:lem:dobPI} gives $\Var_\mu f\le(1-\alpha_0)^{-1}\mathcal E(f,f)$ with $\mathcal E(f,f)=\sum_b\mu(\Var_{\gamma_b}f)$, for every boundary condition. (ii) A one-block conditional density relative to $\Haar$ is $e^{-W}/Z$ with $\operatorname{osc}W\le2\sum_{X\ni b}\|\Phi^\diamond_X\|_\infty\le2M$. Haar measure on $SU(N)$ has gradient Poincaré constant $N/(N^2-1)$, in the normalisation of Theorem~\ref{w:thm:4dchain}(iv). The Holley--Stroock perturbation lemma multiplies it by at most $e^{\operatorname{osc}W}$.
\end{proof}
\noindent At the crossover, therefore, the content of \textup{(RHC)} beyond flatness is a pair of estimates on second derivatives of $H^{\mathrm{eff}}$: an upper bound $M_*$ on the mixed derivatives and a lower bound $h_*$ on the mean curvature in relative-holonomy directions, with the stated margin. The mixed derivative of a plaquette-type term does not vanish at trivial plaquettes (Remark~\ref{rem:barechart}). So $M_*$ cannot be made small by restricting to small fields, and the margin is a genuine inequality between $O(1)$ constants of the effective theory. At strong coupling, $\alpha_*$ and $M$ are supplied by Theorem~\ref{w:thm:SCclosure}. On the trajectory they, $M_*$ and $h_*$ are open.

\begin{definition}[$C^2$-weighted interaction norm; \textup{(Flat$^{(2)}_\diamond$)}]\label{def:C2norm}
For an interaction $\Phi=(\Phi_X)$ of block variables in $SU(N)$, let $\nabla$ denote left-invariant derivatives along unit generators, one block at a time, and put
\[
n_2(\Phi)=\sup_b\sum_{X\ni b}|X|\,\|\nabla^2\Phi_X\|_\infty ,
\]
where $\|\nabla^2\Phi_X\|_\infty$ is the supremum over configurations of the operator norm of the Hessian of $\Phi_X$ in all variables of $X$. \textup{\hlink{def:C2norm}{(Flat$^{(2)}_\diamond$)}} is the hypothesis that at the crossover depth $k$ the effective interaction satisfies $n_2(\Phi^\diamond)\le\kappa_2$, with $\kappa_2$ independent of $a$, the volume and the boundary condition. The Dobrushin seminorm $\alpha_m$ controls oscillations only, so \textup{\hlink{def:C2norm}{(Flat$^{(2)}_\diamond$)}} is not implied by \textup{\hlink{w:hyp:flat}{(Flat$_\diamond$)}}.
\end{definition}

\begin{lemma}[$C^2$ flatness gives \textup{(MIX)}]\label{lem:C2MIX}
Let $H=\sum_X\Phi^\diamond_X$, with the graft coordinate $x$ and the fibre coordinates $y_i$ being generator directions of block variables. Then, pointwise and hence in expectation, for every unit root-plane direction $v$,
\[
\sum_i|\partial_{y_i}D_vH|^2\le(N^2-1)\,n_2(\Phi^\diamond)^2 .
\]
For the bare Wilson action, $n_2\le96\beta/N$.
\end{lemma}
\begin{proof}
Write $a_X=\|\nabla^2\Phi^\diamond_X\|_\infty$. Then $|\partial_{y_i}D_vH|\le\sum_{X\ni x,\,i}a_X=:s_i$, and $\sum_is_i^2\le(\max_is_i)\sum_is_i$. Here $\max_is_i\le n_2$. Each $X\ni x$ contains at most $(N^2-1)|X|$ generator directions $i$, so $\sum_is_i\le(N^2-1)\sum_{X\ni x}|X|a_X\le(N^2-1)n_2$. For the Wilson action, each $4\times4$ block of the plaquette Hessian has norm at most $\beta/N$ (Lemma~\ref{w:lem:plaqhess}). Hence $\|\nabla^2(\beta\sigma_p)\|\le4\beta/N$, and a link lies in $6$ plaquettes of size $4$, giving $n_2\le6\cdot4\cdot4\beta/N$.
\end{proof}

\begin{corollary}[Reduction of \textup{(RHC)} at the crossover to the mean curvature]\label{cor:RHCmean}
Assume, at the crossover depth and uniformly in $a$, the volume and the boundary condition: $\alpha_0(\Phi^\diamond)\le\alpha_*<1$; $\sup_b\sum_{X\ni b}\|\Phi^\diamond_X\|_\infty\le M$; and \textup{\hlink{def:C2norm}{(Flat$^{(2)}_\diamond$)}} with constant $\kappa_2$. Then \textup{(RHC)} in the relative-holonomy directions, on $\{\lambda_{\mathrm{red}}\ge\lambda_{\mathrm{red},0}\}$, follows from the mean-curvature bound \textup{(MH)}, $\E_{\nu_x}[D_v^2H^{\mathrm{eff}}]\ge h_*$, provided
\[
h_*>\frac{N\,e^{2M}}{1-\alpha_*}\,\kappa_2^2 ,
\qquad\text{with }\lambda_0=h_*-\frac{N e^{2M}\kappa_2^2}{1-\alpha_*}.
\]
\end{corollary}
\begin{proof}
Corollary~\ref{cor:flatP1FG} gives \textup{(FG)} with $\gamma_{\mathrm{force}}=1-\alpha_*$ and \textup{\hlink{sumrule:P1}{(P1)}} with $c_{\mathrm{loc}}=Ne^{2M}/(N^2-1)$. Lemma~\ref{lem:C2MIX} gives \textup{(MIX)} with $M_*^2=(N^2-1)\kappa_2^2$. Proposition~\ref{prop:URFC} then gives $D_v^2U\ge h_*-c_{\mathrm{loc}}M_*^2/\gamma_{\mathrm{force}}$.
\end{proof}
\noindent The only inputs at the crossover left open by Corollary~\ref{cor:RHCmean} are four: \textup{(AC)}, which gives flatness by Proposition~\ref{w:prop:ACentry}; the $C^2$ flatness \textup{\hlink{def:C2norm}{(Flat$^{(2)}_\diamond$)}}, a statement about the renormalization-group map in the norm $n_2$; the mean-curvature bound \textup{(MH)} in relative-holonomy directions; and the margin. For the bare Wilson action the margin condition reads $h_*\gtrsim\beta^2$ against $h_*=O(\beta)$, which is the scaling of Remark~\ref{rem:barechart}. The point of the crossover is that $\kappa_2$ and $h_*$ are both $O(1)$ there.

\begin{lemma}[Linear form: Schur complement]\label{lem:schur2}
Let $A+s\mathbf 1=\begin{pmatrix}M&B^*\\B&D\end{pmatrix}$ on $\mathcal H_{\mathrm c}\oplus\mathcal H_{\mathrm f}$, with $A\ge0$ self-adjoint, $s>0$, and $M,D>0$. Put $T=D^{-1/2}BM^{-1/2}$. Then:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item The Schur complement is $S=M-B^*D^{-1}B=M^{1/2}(\mathbf 1-T^*T)M^{1/2}$ and satisfies $0<S\le M$. Here $\|T\|<1$ holds because $A+s\mathbf 1>0$.
\item $S^{-1}-M^{-1}=M^{-1/2}T^*T(\mathbf 1-T^*T)^{-1}M^{-1/2}\ \ge\ M^{-1/2}T^*TM^{-1/2}\ge0$.
\item For a Gaussian measure with precision $A+s\mathbf 1$, the marginal on $\mathcal H_{\mathrm c}$ has precision $S$. The curvature lost by integrating out the fibre is $M-S=B^*D^{-1}B$, which is the linear form of $\Var(F_v)$ in \eqref{eq:Ahess}.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Factorize $S$, and note that $\langle(f,g),(A+s)(f,g)\rangle>0$ for every $(f,g)\neq0$. With $g=-D^{-1}Bf$ this gives $\langle f,Sf\rangle>0$, hence $\|T\|<1$. (ii) Invert the factorization, and use $X(\mathbf 1-X)^{-1}\ge X$ for $0\le X<\mathbf 1$. (iii) Complete the square in $g$: $\langle f,Mf\rangle+2\Re\langle g,Bf\rangle+\langle g,Dg\rangle$ is minimized at $g=-D^{-1}Bf$. Moreover $\langle v,B^*D^{-1}Bv\rangle=\Var(\langle Bv,y\rangle)$ for $y\sim N(0,D^{-1})$, where $F_v-\E F_v=\langle Bv,y\rangle$.
\end{proof}
\noindent The integrated curvature always drops: $S\le M$, and \eqref{eq:Ahess} subtracts $\Var(F_v)\ge0$. Whereas the resolvent increases, $S^{-1}\ge M^{-1}$. Coercivity after one step therefore needs $M-B^*D^{-1}B$, or its nonlinear form $\E[D_v^2H]-\Var(F_v)$, to stay bounded below in the relative-holonomy directions. This is \textup{(RHC)}, and Proposition~\ref{prop:prekopa} gives it from \textup{(JC)} on the small-field set. Bounding $\Var(F_v)$ by a scalar Poincar\'e inequality, $\Var(F_v)\le\gamma^{-1}\E|\nabla_yF_v|^2$, loses too much: in the Gaussian test of Remark~\ref{w:rem:gcc}(vii) the scalar margin $h-M^2/\gamma$ is $-696\beta$ where the exact Schur margin is $+7.88\beta$. The operator (Brascamp--Lieb) form $\Var(F_v)\le\E\langle\nabla_yF_v,(\nabla^2_yH)^{-1}\nabla_yF_v\rangle$ is exact at Gaussian order.

\subsubsection{The reduction theorem}\label{sec:thmD}
Let $\Delta S_{a,R}=\sum_{j=1}^{M_R}\phi_j+\mathcal E_{\partial R}$ be the decomposition of the twisted action increment over the grafts of a slab of transverse side $R$, as in Proposition~\ref{prop:bridge}, with $c_1R^2\le M_R\le c_2R^2$. A graft event $G_j$ is \emph{saturated} if it is a union of $\mathcal K$-orbits, i.e.\ $G_j=\mathcal H_j^{-1}(B_j)$ for a Borel set $B_j\subset\mathcal M_j$.

\begin{mainD}
Let $d=4$, $G=SU(N)$ with $N\ge2$, and take the Wilson action.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=2pt]
\item \emph{For every $\beta$, volume, coarse field and conditioning.} For every graft $j$ and bounded $\phi$ on $SU(N)^{\mathcal L_j}$,
\[
\E_{\nu_1}[\phi(x_j)\mid\mathcal C]-\E_{\nu_0}[\phi(x_j)\mid\mathcal C]=\int_{\mathcal M_j}\bar\phi\,d\big(\nu^{\mathcal H}_1-\nu^{\mathcal H}_0\big)(\cdot\mid\mathcal C).
\]
The effective second variation of the graft potential vanishes along every residual gauge orbit. If $\Gamma_j/P$ is a forest, the conditional law of $x_j$ is $\Haar^{\otimes n_j}$ in both the twisted and the untwisted theory.
\item \emph{Twist minoration from relative holonomies.} Suppose that, uniformly in $a$, $V$, $R$, $j$ and $\lambda\in[0,1]$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\phi_j\ge\delta\,\mathbf 1_{G_j}$ with $\delta>0$ and $G_j=\mathcal H_j^{-1}(B_j)$ saturated;
\item $\nu^{\mathcal H}_\lambda(B_j\mid\mathcal F_{j-1})\ge p_*>0$, where $\mathcal F_{j-1}$ is the $\sigma$-field of $V$ and of the first $j-1$ graft coordinates in the fixed enumeration, so that the later grafts are integrated out. \emph{(Sequential form; corrected in v35 r12. The earlier form conditioned on the $\sigma$-field $\mathcal C_j$ of $V$ and of all graft coordinates other than $x_j$; it implies the present form by the tower property, but not conversely. See Remark~\ref{rem:thmDcond}.)}
\item $|\mathcal E_{\partial R}|\le C_\partial R$.
\end{enumerate}
Then $-\log Z_{a,R}(V)\ge\delta p_*c_1R^2-C_\partial R$, uniformly in $a$ and $V$.
\item \emph{Flux tension.} If the minoration of \textup{(b)} holds in the torus form \textup{(TF)} with rate $\tau$, then electric flux has tension at least $\tau/\ell^2$, uniformly in $a$, i.e.\ $\rho_2\ge\tau/\ell^2$. Moreover $\Re z(k)\ge1-2(N^3-1)Ce^{-\tau R^2+CR}$ for every $k\in\Z_N^3$.
\item \emph{Necessity of \textup{(RHC)}.} Any lower bound on the effective second variation of $U_{j,\lambda}$ in a root-plane direction is a lower bound on the second variation of $\widetilde U_{j,\lambda}$ on the relative holonomies of the components of $\Gamma_j/P$ that contain $*$, i.e.\ an instance of \textup{(RHC)}. Components without $*$, and forest grafts, contribute zero, and so does every relative holonomy at a reducible conditioning $(V,\omega)$ (Theorem~\ref{thm:stab}).
\end{enumerate}
\end{mainD}
\begin{proof}
(a) Theorem~\ref{thm:relhol}(ii), (v), (vi) and Theorem~\ref{thm:sumrule}(a).
(b) Since $G_j$ is saturated, $\mathbf 1_{G_j}(x_j)=\mathbf 1_{B_j}(\mathcal H_j(x_j))$, so $\nu_\lambda(G_j\mid\mathcal F_{j-1})=\nu^{\mathcal H}_\lambda(B_j\mid\mathcal F_{j-1})\ge p_*$, which is clause~(ii) of Proposition~\ref{prop:bridge}. Clauses (i) and (iii) are assumed, and Proposition~\ref{prop:bridge} gives the bound. (Under the earlier form, Theorem~\ref{thm:relhol}(i) gives $\nu_\lambda(G_j\mid\mathcal C_j)=\int\pi_h(G_j)\,\nu^{\mathcal H}_\lambda(dh\mid\mathcal C_j)=\nu^{\mathcal H}_\lambda(B_j\mid\mathcal C_j)\ge p_*$, because $\pi_h(G_j)=\mathbf 1_{B_j}(h)$. The $\sigma$-field $\mathcal F_{j-1}$ of the first $j-1$ grafts is contained in $\mathcal C_j$. By the tower property, $\nu_\lambda(G_j\mid\mathcal F_{j-1})=\E[\nu_\lambda(G_j\mid\mathcal C_j)\mid\mathcal F_{j-1}]\ge p_*$, which is clause~(ii) of Proposition~\ref{prop:bridge}. So the earlier form implies the present one.)
(c) Proposition~\ref{prop:TF} gives \textup{(F)} with $\rho=\tau/\ell^2$ and the bound on $\Re z(k)$. Theorem~\ref{w:thm:rho2} identifies \textup{(F)} with $\rho_2\ge\tau/\ell^2$, the electric-flux tension.
(d) Corollary~\ref{cor:RHC}, Theorem~\ref{thm:relhol}(v), (vi) and Theorem~\ref{thm:stab}(iii).
\end{proof}
\begin{remark}[Which conditioning, and why it matters]\label{rem:thmDcond}
\textup{(i)} \emph{The change.} Clause~(ii) of Theorem~D(b) is stated sequentially, given $\mathcal F_{j-1}$, with the later grafts integrated out. This changes the content of the hypothesis, not only its presentation. The earlier form, given $\mathcal C_j$, implies it by the tower property; the converse fails. The proof of Theorem~D(b) uses clause~(ii) only through clause~(ii) of Proposition~\ref{prop:bridge}, which is already sequential, so the conclusion is unchanged.
\textup{(ii)} \emph{Why the stronger form is not expected uniformly in $a$} (not proved). Given $\mathcal C_j$, nothing is integrated out: the conditional law of $\mathcal H_j(x_j)$ on $\mathcal M_j$ has the density of the bare action of the plaquettes that meet graft $j$, whose oscillation across a frustration event $B_j$ is of order $\beta(a)$. The resulting bound on $\nu^{\mathcal H}_\lambda(B_j\mid\mathcal C_j)$ is of order $e^{-c\beta(a)}$. Lemma~\ref{lem:FE}, through \textup{(FE2)}, and Theorem~\ref{thm:LF} also condition on $\omega_{\ne j}$; they remain valid sufficient conditions at each spacing, but the same remark applies to their uniformity.
\textup{(iii)} \emph{What the sequential form asks.} With $\widetilde U_{a,j}=-\log Z_{a,j}$ and $Z_{a,j}(h)=\int e^{-S_\lambda(x_{<j},x_j,x_{>j};V)}\,d\rho_0(x_{>j})$ for any $x_j\in\mathcal H_j^{-1}(h)$, and with the reference law of $x_j$ under $\rho_0$ equal to $\Haar^{\otimes n_j}$ (Proposition~\ref{w:prop:fibercoord}(iii)), Lemma~\ref{lem:Kinv} gives $\nu^{\mathcal H}_\lambda(dh\mid\mathcal F_{j-1})\propto Z_{a,j}(h)\,(\mathcal H_j)_*\Haar(dh)$, hence
\[
\nu^{\mathcal H}_\lambda(B_j\mid\mathcal F_{j-1})\ \ge\ (\mathcal H_j)_*\Haar(B_j)\,\exp\Big(-\big[\sup_{B_j}\widetilde U_{a,j}-\inf_{\mathcal M_j}\widetilde U_{a,j}\big]\Big).
\]
A uniform bound on the bracket for grafts of physical size $\ell$ is OPEN. Classically the bracket is a thick-vortex cost of order $\beta(a)$; a uniform bound requires the cancellation discussed in Remark~\ref{tc:rem:status}(ii).
\textup{(iv)} \emph{Dependencies.} Theorem~D(c) uses the conclusion of (b), not clause~(ii) itself, and still requires the passage to the torus form \textup{(TF)}, which is a separate open input. The note after Proposition~\ref{prop:bridge1}, the entry for Theorem~D in \S\ref{sec:map}, and Definition~\ref{def:UCG}, which cites Proposition~\ref{prop:bridge}, are unaffected.
\end{remark}

\noindent Parts (a) and (d) are theorems of the four-dimensional lattice theory at every coupling. Parts (b) and (c) are proved implications. Their inputs are the relative-holonomy cost (i), which is the pointwise form used by Proposition~\ref{prop:bridge} of the effective increment that \textup{(RHC)} supplies (Corollary~\ref{cor:RHC}); the relative-holonomy finite energy (ii); the boundary summability (iii); and, for (c), the passage from the block minoration to the torus form \textup{(TF)}. By (a) and (d), a graft-based argument cannot replace (i) with a cost carried by gauge-orbit directions, or by forest grafts.

\subsubsection{The first-moment bridge and the mean root-plane curvature}\label{sec:thmG}
Proposition~\ref{prop:bridge} uses its clauses (i) and (ii) only through the lower bound $\E_{\nu_{\lambda,V}}\phi_j\ge\delta p_*$. A pointwise cost on an event is therefore stronger than the bridge requires. This subsection records the first-moment form of the bridge. It then proves an identity for the mean of the root-plane second variation of the reduced potential, in every direction and at every coupling. The identity shows that the obstruction of Theorem~\ref{thm:stab} does not bear on the orientation-averaged mean curvature. For that quantity the only obstruction is conjugation invariance of the law of the relative holonomies.

\begin{proposition}[First-moment bridge]\label{prop:bridge1}
In the setting of Proposition~\ref{prop:bridge}, assume, uniformly in $a$, $V$, $R$ and $\lambda\in[0,1]$:
\textup{(i$'$)} $\sum_{j=1}^{M_R}\E_{\nu_{\lambda,V}}\phi_j\ge c_*M_R$ with $c_*>0$;
\textup{(iii)} $|\mathcal E_{\partial R}|\le C_\partial R$.
Then $-\log Z_{a,R}(V)\ge c_*c_1R^2-C_\partial R$.
\end{proposition}
\begin{proof}
As in Proposition~\ref{prop:bridge}, $F_R'(\lambda)=\E_{\nu_{\lambda,V}}X_R=\sum_j\E_{\nu_{\lambda,V}}\phi_j\ge c_*M_R\ge c_*c_1R^2$. Integrate over $[0,1]$ and use (iii) with \eqref{eq:condratio}.
\end{proof}
\noindent Clauses (i) and (ii) of Proposition~\ref{prop:bridge} imply (i$'$) with $c_*=\delta p_*$. Clause (i$'$) does not require $\phi_j\ge0$, a graft event, or a conditional probability. In Theorem~D(b), clauses (i) and (ii) may accordingly be replaced by (i$'$).

\paragraph{Setting.} Let $L$ be a finite set of oriented links and let $\mu$ be a probability measure on $SU(N)^L$ of the form $\mu(dx)=Z^{-1}e^{-U(x)}\Haar^{\otimes L}(dx)$, with $U\in C^2$. Let $\gamma_1,\dots,\gamma_m$ be lattice paths each of which consists of links of $L$, and put $w=(\mathrm{hol}_{\gamma_k}(x))_{k\le m}\in SU(N)^m$. For $g\in SU(N)$ let $\Phi_g(x)=(gU_lg^{-1})_{l\in L}$. Let $\rho$ be the law of $w$ under $\Haar^{\otimes L}$ and define $\widetilde U$ by $\mathrm{law}_\mu(w)=\widetilde Z^{-1}e^{-\widetilde U}\rho$. For $X\in\mathfrak{su}(N)$ put
\[
\partial_X\widetilde U(w)=\tfrac{d}{ds}\widetilde U(e^{sX}we^{-sX})\big|_{s=0},\qquad
\kappa_X(w)=\tfrac{d^2}{ds^2}\widetilde U(e^{sX}we^{-sX})\big|_{s=0},
\]
where $e^{sX}we^{-sX}$ is conjugation of each entry. Fix an orthonormal basis $X_1,\dots,X_{N^2-1}$ of $\mathfrak{su}(N)$ for $\langle X,Y\rangle=-\Tr XY$, and let $\bar\kappa=(N^2-1)^{-1}\sum_i\kappa_{X_i}$ be the orientation average. Let $\bar\mu^{\,w}=\int_{SU(N)}(\mathrm{Ad}_g)_*\mathrm{law}_\mu(w)\,dg$ be the conjugation symmetrization of the law of $w$, and $D(\cdot\|\cdot)$ the relative entropy.

Two instances matter here. (1) The graft setting of \S\ref{sec:sumrule}: $L=\mathcal L_j$, $\mu=\nu_\lambda(x_j\in\cdot\mid\mathcal C)$, $U=U_{j,\lambda}$, and $w$ the relative holonomies of a component $C\ni*$ of $\Gamma_j/P$. Then $\widetilde U=\widetilde U_{j,\lambda}$, and $\kappa_X$ is the second variation that appears in \textup{(RHC)}. (2) Frozen frames: $L$ is the set of links not in a family of frozen blocks, $\mu$ is the conditional Wilson law given the frozen links, and $w$ consists of holonomies of paths through $L$ between frozen blocks. This is the setting of the measurements in Remark~\ref{rem:avgnum}.

\begin{mainG}
In this setting, for every $N\ge2$, every $\beta$ and every action:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{Mean-curvature identity.} For every $X\in\mathfrak{su}(N)$,
\[
\E_\mu[\partial_X\widetilde U(w)]=0,\qquad \E_\mu[\kappa_X(w)]=\E_\mu\big[(\partial_X\widetilde U(w))^2\big]=\Var_\mu\big(\partial_X\widetilde U(w)\big)\ \ge0 .
\]
The same identity holds on $SU(N)^L$ for $U$ and the vector field generating $\Phi_{e^{sX}}$.
\item \emph{Entropic lower bound.} There is $\varrho_{N,m}>0$, depending only on $N$ and $m$, such that
\[
\textstyle(N^2-1)\,\E_\mu[\bar\kappa(w)]=\sum_i\E_\mu\big[(\partial_{X_i}\widetilde U)^2\big]\ \ge\ 2\varrho_{N,m}\,D\big(\mathrm{law}_\mu(w)\,\big\|\,\bar\mu^{\,w}\big).
\]
For $N=2$ one may take $\varrho_{2,1}=4$ and $\varrho_{2,m}=3/2$ for $m\ge2$.
\item \emph{Characterization of the obstruction.} $\E_\mu[\bar\kappa(w)]=0$ if and only if $\mathrm{law}_\mu(w)$ is invariant under simultaneous conjugation. Moreover $\E_\mu[\kappa_X]=0$ if and only if $\mathrm{law}_\mu(w)$ is invariant under conjugation by $e^{sX}$ for all $s$. In the graft setting this holds for $X\in\operatorname{Lie}\mathcal Z(V,\omega)$, in accordance with Theorem~\ref{thm:stab}(iii). It need not hold for any other $X$ when $\mathcal Z(V,\omega)\ne SU(N)$.
\item \emph{Anisotropy bound.} For each $k$, let $A_k=\E_\mu[\Ad_{w_k}]-\frac{\E_\mu[\chi_{\mathrm{adj}}(w_k)]}{N^2-1}\mathbf 1$ on $\mathfrak{su}(N)$, and let $s_1\ge\dots\ge s_{N^2-1}$ be the singular values of $\E_\mu[\Ad_{w_k}]$. Then
\[
\textstyle(N^2-1)\,\E_\mu[\bar\kappa(w)]\ \ge\ \varrho_{N,m}\,\|A_k\|_{\mathrm{op}}^2\ \ge\ \tfrac14\varrho_{N,m}\,(s_1-s_{N^2-1})^2 .
\]
For a single relative holonomy in $SU(2)$, $\sum_{i=1}^3\E_\mu[\kappa_{X_i}]\ge(s_1-s_3)^2$.
\end{enumerate}
\end{mainG}
\begin{proof}
\emph{Equivariance and regularity.} Inverses and products of conjugated links are conjugated, so $\mathrm{hol}_\gamma(\Phi_gx)=g\,\mathrm{hol}_\gamma(x)\,g^{-1}$ for every path $\gamma$ in $L$. Each $\Phi_g$ preserves $\Haar^{\otimes L}$, so $\rho$ is conjugation invariant. Let $\pi_w$ be the conditional law of $x$ under $\Haar^{\otimes L}$ given the value $w$. By uniqueness of disintegration, $(\Phi_g)_*\pi_w=\pi_{gwg^{-1}}$ for $\rho$-a.e.\ $w$. Hence $\widetilde U(gwg^{-1})=-\log\int e^{-U(\Phi_gx)}\pi_w(dx)+\mathrm{const}$, which is $C^2$ in $g$ because $U\in C^2$ on a compact space. In particular $\partial_X\widetilde U$ and $\kappa_X$ exist.

(i) Let $Y_X$ be the vector field $\frac d{ds}|_0\,e^{sX}we^{-sX}$ on $SU(N)^m$. It is a sum of the left- and right-invariant fields $X$ and $-X$ on each factor, so it is divergence-free for $\rho$, by conjugation invariance. For $f\in C^1$, integration by parts against $e^{-\widetilde U}\rho$ gives $\int Y_Xf\,e^{-\widetilde U}d\rho=\int f\,(Y_X\widetilde U)\,e^{-\widetilde U}d\rho$. Take $f=1$ to get $\E_\mu[\partial_X\widetilde U]=0$. Take $f=Y_X\widetilde U=\partial_X\widetilde U$, and note $Y_X(Y_X\widetilde U)(w)=\kappa_X(w)$ because $s\mapsto e^{sX}we^{-sX}$ is the flow of $Y_X$. This gives $\E_\mu[\kappa_X]=\E_\mu[(\partial_X\widetilde U)^2]$. The argument on $SU(N)^L$ is the same, with $\Phi$ in place of conjugation.

(ii) Let $h=d\,\mathrm{law}_\mu(w)/d\bar\mu^{\,w}$. Since $\bar\mu^{\,w}=\bar Z^{-1}\overline{e^{-\widetilde U}}\rho$, where the bar denotes the average over conjugation orbits, $\log h=-\widetilde U-\log\overline{e^{-\widetilde U}}+\mathrm{const}$, and the second term is constant along orbits. So $\sum_i\E_\mu[(\partial_{X_i}\widetilde U)^2]=\sum_i\E_\mu[(Y_{X_i}\log h)^2]=:I$, the Fisher information of $\mathrm{law}_\mu(w)$ relative to $\bar\mu^{\,w}$ along the orbits. The two measures have the same law of the orbit, and $\bar\mu^{\,w}$ disintegrates into the invariant probabilities $\pi_{\mathcal O}$ on the orbits $\mathcal O$. By the chain rule, $D(\mathrm{law}_\mu(w)\|\bar\mu^{\,w})$ and $I$ are the orbit averages of $D(\mu_{\mathcal O}\|\pi_{\mathcal O})$ and of the Fisher information $I_{\mathcal O}$ of $\mu_{\mathcal O}$ relative to $\pi_{\mathcal O}$. Here $\mu_{\mathcal O}$ is the conditional law of $w$ on $\mathcal O$; the vector fields $Y_{X_i}$ are tangent to orbits.

On an orbit $\mathcal O=SU(N)\cdot w\cong SU(N)/H_w$, the quantity $\sum_i(Y_{X_i}f)^2$ is the squared gradient of $f$ for the normal homogeneous metric induced by $\langle\cdot,\cdot\rangle$: the orbit map $g\mapsto gwg^{-1}$ is a Riemannian submersion onto it, and the $X_i$ are orthonormal. A compact connected Riemannian manifold satisfies a logarithmic Sobolev inequality $D(\mu_{\mathcal O}\|\pi_{\mathcal O})\le I_{\mathcal O}/(2\varrho_{\mathcal O})$ with some $\varrho_{\mathcal O}>0$ \cite{Rothaus81}. The constant depends only on the isometry class, hence only on the conjugacy class of the stabiliser $H_w$. The stabilisers are unitary groups of commutants of subsets of $SU(N)$ intersected with $SU(N)$, and there are finitely many conjugacy classes of these, depending only on $N$. Put $\varrho_{N,m}=\min\varrho_{\mathcal O}$ over the orbit types that occur, discarding fixed points, on which both sides vanish.

For $N=2$, $m=1$, the non-central orbits are conjugacy classes, isometric to $SU(2)/U(1)$. With $\langle X,Y\rangle=-\Tr XY$, $SU(2)$ is the round $3$-sphere of radius $\sqrt2$, since $e^{tX}$ has period $2\pi\sqrt2$ for unit $X$. The Hopf quotient is the round $2$-sphere of radius $1/\sqrt2$, whose sharp logarithmic Sobolev constant is $2/r^2=4$ \cite{MuellerWeissler82}. For $m\ge2$, the orbits are also of type $SU(2)/\{\pm\mathbf 1\}$. Functions on it lift to even functions on the $3$-sphere of radius $\sqrt2$, which satisfy its inequality with constant $3/r^2=3/2$.

(iii) If $\E_\mu[\bar\kappa]=0$, then by (i) $Y_{X_i}\widetilde U=0$ $\mu$-a.e.\ for all $i$. Since $\widetilde U$ is $C^1$ along orbits and orbits are connected, $\widetilde U$ is constant on the orbits meeting the support. Hence $e^{-\widetilde U}\rho$ is conjugation invariant. The converse is immediate. The single-direction statement is the same with the one-parameter group $e^{sX}$. In the graft setting, $\mathrm{law}_\mu(w)$ is $\mathcal Z(V,\omega)$-invariant by Theorem~\ref{thm:stab}(i). The two-point example below shows that no further invariance is forced.

(iv) The matrix $\E_{\bar\mu^w}[\Ad_{w_k}]$ commutes with $\Ad_g$ for all $g$, because $\bar\mu^{\,w}$ is conjugation invariant. Since the adjoint representation of $SU(N)$ is irreducible, Schur's lemma makes it a scalar. Taking traces identifies the scalar as $\E[\chi_{\mathrm{adj}}(w_k)]/(N^2-1)$, the same under both measures because $\chi_{\mathrm{adj}}$ is a class function. For unit $u,v$, the function $w\mapsto\langle u,\Ad_{w_k}v\rangle$ is bounded by $1$. Pinsker's inequality gives $|\langle u,A_kv\rangle|\le\sqrt{2D}$, so $\|A_k\|^2_{\mathrm{op}}\le2D$. Combine with (ii). Finally, for any real $c$, $\|M-c\mathbf 1\|_{\mathrm{op}}\ge\max(s_1-|c|,\,|c|-s_{N^2-1})\ge\frac12(s_1-s_{N^2-1})$, by Weyl's inequality for singular values.
\end{proof}

\noindent\emph{The obstruction is isotropy, not reducibility.} Take $N=2$, $m=1$ and $\widetilde U(w)=-\frac b2\Re\Tr(qw)$ with $q\in SU(2)$ non-central and $b>0$. Then $\widetilde U$ is invariant under conjugation by the maximal torus through $q$, and the law of $w$ is reducible in the sense of Definition~\ref{def:stab}, with $\mathcal Z\supseteq U(1)$. Yet $\E[\bar\kappa]>0$, since the law is not $SU(2)$-invariant. By Theorem~\ref{thm:stab}(iii), the second variation vanishes identically along the torus direction. In the orthogonal plane, its mean equals the force variance, which is positive. A direct Monte Carlo evaluation, with $2\times10^6$ Haar samples, confirms (i) to three digits and gives $I/D\in[8.1,12.6]$ for $b\in[0.5,6]$. This is consistent with the constant $2\varrho_{2,1}=8$ in (ii), which is approached as $b\to0$.

\begin{corollary}[Averaged mean coercivity is a statement about frame anisotropy]\label{cor:avgRHC}
In the graft setting, consider:
\begin{description}[itemsep=1pt,leftmargin=1.2em]
\item[\textup{(RHC$_{\mathrm{avg}}$)}] There is $\bar\lambda_0>0$, independent of $a,V,j,\omega,\lambda$, with $\E_{\nu_\lambda}[\bar\kappa(w)\mid\mathcal C]\ge\bar\lambda_0$ for the relative holonomies $w$ of a component $C\ni*$.
\end{description}
Then:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \textup{(RHC$_{\mathrm{avg}}$)} is a bound on a mean over the whole conditional law, while \textup{(RHC)} is a pointwise bound on an event. Neither is claimed to imply the other. Pointwise, a bound on the average does not give a directional bound, by the trace counterexample after Corollary~\ref{cor:RHC}.
\item \textup{(RHC$_{\mathrm{avg}}$)} is equivalent to a uniform lower bound on the orbital Fisher information of the conditional law of $w$. It follows from the uniform anisotropy bound $\|A_k\|_{\mathrm{op}}\ge a_0$ with $\bar\lambda_0=\varrho_{N,m}a_0^2/(N^2-1)$.
\item The irreducibility margin of \textup{(RHC)} is not needed for \textup{(RHC$_{\mathrm{avg}}$)}. Theorem~\ref{thm:stab} does not exclude it at reducible conditionings with $\mathcal Z(V,\omega)\ne SU(N)$. It fails exactly when the conditional law of $w$ is conjugation invariant.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) This is a comparison of the two statements, together with the quoted example. (b) Theorem~G(ii) and (iv). (c) Theorem~G(iii).
\end{proof}

\noindent What \textup{(RHC$_{\mathrm{avg}}$)} does not supply is the same as for \textup{(RHC)}: the passage from a second variation of $\widetilde U_{j,\lambda}$ to the first moment $\E\phi_j$ in (i$'$) of Proposition~\ref{prop:bridge1}. Theorem~G(i) shows that the mean second variation is non-negative in every direction and at every coupling. It does not by itself give a lower bound uniform in $a$. On the asymptotically free trajectory, a uniform \textup{(RHC$_{\mathrm{avg}}$)} remains open.

\paragraph{Reduction C: the twist free energy through relative-holonomy entropies.} Theorem~D(b) and Proposition~\ref{prop:bridge1} reach $-\log Z_{a,R}(V)$ through the graft shares $\phi_j$ along the whole interpolation $\lambda\in[0,1]$. The next theorem works at the two endpoints only. It writes the twist free energy exactly as a mean action increment plus a relative entropy, and bounds the relative entropy below by the relative entropies of the relative-holonomy laws. No graft share, pointwise cost, graft event or conditional graft probability enters. In the setting of \eqref{eq:condratio}, write $\nu_0=\nu^0_{a,V}$ and $\nu_1=e^{-\Delta S_{a,R}}\nu_0/Z_{a,R}(V)$, the twisted fibre law. Enumerate the grafts $j=1,\dots,M_R$, let $\mathcal F_{j-1}$ be the $\sigma$-field of $V$ and $x_1,\dots,x_{j-1}$, and let
\[
\mu^j_\lambda=\mathrm{law}_{\nu_\lambda}\big(\mathcal H_j(x_j)\,\big|\,\mathcal F_{j-1}\big),\qquad\lambda\in\{0,1\},
\]
be the conditional law of the relative holonomies of graft $j$ given the earlier grafts.

\begin{theorem}[Reduction C: relative-holonomy sandwich]\label{thm:reductionC}
For every $a,\beta,V,R$ and every enumeration of the grafts:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \emph{Endpoint identities.} $-\log Z_{a,R}(V)=\E_{\nu_1}[\Delta S_{a,R}]+D(\nu_1\|\nu_0)=\E_{\nu_0}[\Delta S_{a,R}]-D(\nu_0\|\nu_1)$.
\item \emph{Sufficiency of relative holonomies.} For $\lambda\in\{0,1\}$, $\nu_\lambda(x_j\in\cdot\mid\mathcal F_{j-1})=\int_{\mathcal M_j}\pi_h\,\mu^j_\lambda(dh)$, with the kernel $\pi_h$ of Theorem~\ref{thm:relhol}(i). Consequently
\[
D\big(\nu_1(x_j\in\cdot\mid\mathcal F_{j-1})\,\big\|\,\nu_0(x_j\in\cdot\mid\mathcal F_{j-1})\big)=D(\mu^j_1\|\mu^j_0),
\]
and the same with $0$ and $1$ exchanged.
\item \emph{Sandwich.}
\[
\E_{\nu_1}[\Delta S_{a,R}]+\sum_{j=1}^{M_R}\E_{\nu_1}\big[D(\mu^j_1\|\mu^j_0)\big]\ \le\ -\log Z_{a,R}(V)\ \le\ \E_{\nu_0}[\Delta S_{a,R}]-\sum_{j=1}^{M_R}\E_{\nu_0}\big[D(\mu^j_0\|\mu^j_1)\big].
\]
Grafts with $\Gamma_j/P$ a forest contribute $0$ to both sums, and so does every graft at which the relative holonomies of the components $C\ni*$ have the same conditional law in both theories.
\item \emph{Minoration.} Suppose that, uniformly in $a,V,R$, for constants $c_*>0$, $d\ge0$, $C_\partial$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0pt]
\item \textup{(RHD)} $\sum_j\E_{\nu_1}\big[D(\mu^j_1\|\mu^j_0)\big]\ge d\,M_R$;
\item \textup{(MD)} $\E_{\nu_1}[\Delta S_{a,R}]\ge(c_*-d)\,M_R-C_\partial R$.
\end{enumerate}
Then $-\log Z_{a,R}(V)\ge c_*c_1R^2-C_\partial R$, and Theorem~D(c) applies to its torus form.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Since $d\nu_1/d\nu_0=e^{-\Delta S}/Z$, $D(\nu_1\|\nu_0)=\E_{\nu_1}[-\Delta S]-\log Z$ and $D(\nu_0\|\nu_1)=\E_{\nu_0}[\Delta S]+\log Z$.

(b) $\mathcal F_{j-1}$ is contained in the $\sigma$-field $\mathcal C$ of Theorem~\ref{thm:relhol}, which holds for $\nu_0$ and $\nu_1$ with the same kernel. By the tower property, $\nu_\lambda(x_j\in A\mid\mathcal F_{j-1})=\E_{\nu_\lambda}\big[\int\pi_h(A)\,\nu^{\mathcal H}_\lambda(dh\mid\mathcal C)\,\big|\,\mathcal F_{j-1}\big]=\E_{\nu_\lambda}[\pi_{\mathcal H_j(x_j)}(A)\mid\mathcal F_{j-1}]=\int\pi_h(A)\,\mu^j_\lambda(dh)$. Since $\pi_h$ is carried by the orbit $\mathcal H_j^{-1}(h)$, the push-forward of $\int\pi_h\,\mu^j_\lambda(dh)$ under $\mathcal H_j$ is $\mu^j_\lambda$. If $\mu^j_1\ll\mu^j_0$ with density $\psi$, then for every $A$, $\int_A\psi(\mathcal H_j(x))\int\pi_h(dx)\,\mu^j_0(dh)=\int\psi(h)\pi_h(A)\,\mu^j_0(dh)=\int\pi_h(A)\,\mu^j_1(dh)$, so the mixture density is $\psi\circ\mathcal H_j$ and the two relative entropies are equal. If $\mu^j_1\not\ll\mu^j_0$, the mixtures are not absolutely continuous either, by the push-forward, and both sides are $+\infty$.

(c) Let $\mathcal G$ be the $\sigma$-field of $V$ and all graft coordinates. Relative entropy decreases under restriction to $\mathcal G$, and on $\mathcal G$ the chain rule gives $D(\nu_1|_{\mathcal G}\|\nu_0|_{\mathcal G})=\sum_j\E_{\nu_1}\big[D(\nu_1(x_j\in\cdot\mid\mathcal F_{j-1})\|\nu_0(x_j\in\cdot\mid\mathcal F_{j-1}))\big]$, since $V$ is fixed. By (b) each term is $\E_{\nu_1}D(\mu^j_1\|\mu^j_0)$. Insert into the first identity of (a) for the lower bound, and the same argument with $0,1$ exchanged into the second for the upper bound. For a forest, $\mathcal M_j$ is a point (Theorem~\ref{thm:relhol}(vi)), so $\mu^j_1=\mu^j_0$.

(d) By (c), (i) and (ii), $-\log Z\ge c_*M_R-C_\partial R\ge c_*c_1R^2-C_\partial R$.
\end{proof}

\begin{remark}[What Reduction C exchanges]\label{rem:reductionC}
\textup{(i)} \emph{Relation to Theorem~D(b).} By concavity of $F_R(\lambda)=-\log\E_{\nu_0}e^{-\lambda X_R}$, $F_R(1)\ge F_R'(1)=\E_{\nu_{1,V}}X_R$. So Proposition~\ref{prop:bridge1} needs (i$'$) only at the endpoint $\lambda=1$, not uniformly in $\lambda$. Theorem~\ref{thm:reductionC}(d) with $d=0$ is this endpoint bound, stated for the twisted law itself with the boundary term inside \textup{(MD)}. For $d>0$ it keeps the entropy that the endpoint bound drops. The graft inputs (i)--(iii) of Theorem~D(b) are one way to supply a first-moment bound. Theorem~\ref{thm:reductionC}(d) does not use them: it asks for no sign of $\phi_j$, no graft event, no conditional probability, and no bound at intermediate $\lambda$.

\textup{(ii)} \emph{Where the cost now sits.} The lower bound is the Gibbs variational bound $-\log Z\ge\E_{\nu_1}\Delta S$, improved by the twist entropy of the relative holonomies. The graft sector enters only through $D(\mu^j_1\|\mu^j_0)$, the relative entropy of the twist likelihood ratio $\psi_j$ of Theorem~\ref{thm:relhol}(ii). Theorem~D(d) and Theorem~G(iii) apply to it unchanged. It vanishes for forest grafts, and the stabiliser $\mathcal Z(V,\omega)$ acts on both laws. Unlike \textup{(RHC)}, \textup{(RHD)} is a statement about the laws, not about the second variation of a potential, so no directional coercivity and no irreducibility margin are part of it.

\textup{(iii)} \emph{Measurable lower bounds.} By Pinsker's inequality, for every relative-holonomy observable $f$ with $\|f\|_\infty\le1$, $D(\mu^j_1\|\mu^j_0)\ge\frac12\big(\E_{\mu^j_1}f-\E_{\mu^j_0}f\big)^2$. So \textup{(RHD)} follows from a uniform twist response of a bounded function of the relative holonomies, such as a matrix element of $\Ad_w$ or a character, on a positive fraction of grafts. By Remark~\ref{rem:centerrel}, fundamental-representation responses can vanish by centre symmetry, and $N$-ality-zero observables are the relevant ones. These responses are directly measurable in the twisted and untwisted ensembles, in the geometry of Figure~\ref{fig:num:slice}(b).

\textup{(iv)} \emph{The margin.} The content of (d) is the inequality between \textup{(RHD)} and \textup{(MD)}. The mean action increment under the twisted law, $\E_{\nu_1}\Delta S$, has no sign in general. In the Wilson sheet form, $\Delta S=\frac\beta N\sum_{p\in P_*}\Re\big((1-z)\Tr U_p\big)$, it is negative whenever the twisted law orders the sheet plaquettes towards $z^{-1}$. Then (d) needs the relative-holonomy entropy to exceed the twisted mean deficit by an extensive amount. The sandwich (c) shows that this is not lost in the reduction: up to the non-graft entropy, which is dropped, the lower bound is an identity. The non-graft entropy $D(\nu_1\|\nu_0)-D(\nu_1|_{\mathcal G}\|\nu_0|_{\mathcal G})\ge0$ can be added to \textup{(RHD)} when it is available.

\textup{(v)} \emph{Status.} (a)--(c) are theorems at every coupling, volume and conditioning. (d) is an implication; \textup{(RHD)} and \textup{(MD)} are not proved uniformly in $a$.
\end{remark}

\begin{lemma}[The first moment is monotone in the interpolation]\label{lem:GMCend}
For $F_R(\lambda)=-\log\E_{\nu_0}e^{-\lambda X_R}$ and $\nu_{\lambda,V}$ as in Proposition~\ref{prop:bridge}, $\lambda\mapsto\E_{\nu_{\lambda,V}}X_R$ is non-increasing on $[0,1]$, and
\[
\E_{\nu_{1,V}}X_R\ \le\ F_R(1)\ \le\ \E_{\nu_{0}}X_R .
\]
Consequently $\inf_{\lambda\in[0,1]}\sum_j\E_{\nu_{\lambda,V}}\phi_j=\sum_j\E_{\nu_{1,V}}\phi_j$, and the hypothesis (i$'$) of Proposition~\ref{prop:bridge1}, uniform in $\lambda$, is equivalent to its case $\lambda=1$.
\end{lemma}
\begin{proof}
$\frac{d}{d\lambda}\E_{\nu_{\lambda,V}}X_R=-\Var_{\nu_{\lambda,V}}X_R\le0$. Integrate $F_R'=\E_{\nu_{\lambda,V}}X_R$ from $0$ to $1$ and use $F_R(0)=0$.
\end{proof}
\noindent So a ``graft mean-coercivity'' bound $\inf_{a,V,R,\lambda}M_R^{-1}\sum_j\E_{\nu_{\lambda,V}}\phi_j>0$ is a statement at the twisted endpoint only. It is stronger than its conclusion, because $\E_{\nu_{1,V}}X_R\le F_R(1)$. Theorem~\ref{thm:reductionC}(d) is the same endpoint statement with the twist entropy of the relative holonomies added. If the interpolation is by $\Delta S$ rather than $X_R$, the boundary term enters the first moment, and the bound reads $F_R'\ge c_*M_R-C_\partial R$; the conclusion is unchanged.

\begin{corollary}[Matrix form of Theorem~G(i)]\label{cor:Gmatrix}
In the setting of Theorem~G, for $X,Y\in\mathfrak{su}(N)$ let $\mathcal C(X,Y)=\Cov_\mu\big(\partial_X\widetilde U(w),\partial_Y\widetilde U(w)\big)$ and let $\mathrm{Hess}\,\widetilde U(X,Y)(w)=\partial_s\partial_t\widetilde U\big(e^{sX+tY}we^{-(sX+tY)}\big)\big|_{s=t=0}$ be the symmetrized second derivative along simultaneous conjugation. Then
\[
\E_\mu\big[\mathrm{Hess}\,\widetilde U(X,Y)\big]=\mathcal C(X,Y).
\]
$\mathcal C$ is positive semidefinite. For a subspace $\mathfrak p\subset\mathfrak{su}(N)$, $\lambda_{\min}(\mathcal C|_{\mathfrak p})=\min\{\E_\mu\kappa_X:X\in\mathfrak p,\ |X|=1\}$, and it is $0$ if and only if $\mathrm{law}_\mu(w)$ is invariant under conjugation by $e^{sX}$ for some nonzero $X\in\mathfrak p$.
\end{corollary}
\begin{proof}
With $Y_X$ as in the proof of Theorem~G(i), integration by parts with $f=Y_Y\widetilde U$ gives $\E_\mu[Y_XY_Y\widetilde U]=\E_\mu[\partial_X\widetilde U\,\partial_Y\widetilde U]$, which is symmetric in $X,Y$. The symmetrized second derivative is $\frac12(Y_XY_Y+Y_YY_X)\widetilde U$, and $\E_\mu\partial_X\widetilde U=0$. The quadratic form of $\mathcal C$ is $X\mapsto\Var_\mu(\partial_X\widetilde U)=\E_\mu\kappa_X$, since $X\mapsto\partial_X\widetilde U$ is linear. The last statement is the single-direction part of Theorem~G(iii).
\end{proof}

\begin{remark}[Three levels of mean coercivity, and where the margin is needed]\label{rem:Gmatrix}
\textup{(i)} Corollary~\ref{cor:Gmatrix} orders the mean statements: $\Tr\mathcal C$ is \textup{(RHC$_{\mathrm{avg}}$)}; $\lambda_{\min}(\mathcal C|_{\mathfrak p})$ is directional mean coercivity on $\mathfrak p$; and \textup{(RHC)} is pointwise and directional. The second implies the first, since $\Tr\mathcal C\ge\dim\mathfrak p\cdot\lambda_{\min}(\mathcal C|_{\mathfrak p})$, and the trace example after Corollary~\ref{cor:RHC} shows that the converse fails. \textup{(RHC)} holds only on the event $G_j$, so it does not imply the second.

\textup{(ii)} \emph{The margin.} By Theorem~\ref{thm:stab}(i), $\mathrm{law}_\mu(w)$ is invariant under $\mathcal Z(V,\omega)$. So $\lambda_{\min}(\mathcal C|_{\mathfrak p})=0$ whenever $\mathfrak p\cap\operatorname{Lie}\mathcal Z(V,\omega)\ne0$, and it is small near such conditionings. A uniform directional bound therefore needs the irreducibility margin, or a $\mathfrak p$ chosen transverse to $\operatorname{Lie}\mathcal Z$ with a uniform angle. The trace bound does not need it: by Corollary~\ref{cor:avgRHC}(c) and the example after Theorem~G, $\Tr\mathcal C>0$ at reducible conditionings unless the law is invariant under all of $SU(N)$.

\textup{(iii)} \emph{What is still missing.} None of the three levels gives the first moment $\E_{\nu_{1,V}}X_R$ of Lemma~\ref{lem:GMCend}, or \textup{(RHD)} of Theorem~\ref{thm:reductionC}. $\mathcal C$ measures the conjugation anisotropy of one law. The twist cost compares two laws, twisted and untwisted. Theorem~G(ii) bounds the entropy of a law relative to its conjugation average from above by $\Tr\mathcal C$, which is the opposite direction to \textup{(RHD)}. A proof of the minoration along this line needs an inequality from the anisotropy of $\mu^j_0$ to $D(\mu^j_1\|\mu^j_0)$. The paper does not have one.
\end{remark}

\begin{remark}[Four-dimensional measurements of the anisotropy {\rm [N]}]\label{rem:avgnum}
In the frozen-frame setting (2) for $SU(2)$, Wilson action, three frozen hypercubes along one axis were used. The estimator was $\E[\Ad_w]$ for the relative holonomy between two of them, raw and APE-smeared. The trace of $\E[\Ad_w]$ was bias-corrected by the mean of a sign-flip null. The matched physical separations were $\beta=2.3$, $8^4$, $d=1$ and $\beta=2.5$, $16^4$, $d=2$, which keeps $d\sqrt\sigma$ fixed. The resulting values are tabulated in Table~\ref{tab:avgnum}. By Theorem~G(iv), $(s_1-s_3)^2$ is a lower bound for $\sum_i\E\kappa_{X_i}$. These are finite-$\beta$ Monte Carlo estimates with statistical errors only. They are evidence about the size of the quantity in \textup{(RHC$_{\mathrm{avg}}$)}, not a proof of it. At the matched separation, the raw lower bound falls from $0.0152$ to $0.0052$ and the bias-corrected trace from $0.240$ to $0.053$, i.e.\ to roughly $20$--$35\%$ of its value at $\beta=2.3$, the latter only about $2\sigma$ above zero. The rows marked ``floor'' are separations at which the signal is consistent with zero, and they give the noise level of $(s_1-s_3)^2$. The null means were measured on $3$ frames at $\beta=2.3$ and $1$ frame at $\beta=2.5$ and applied to all frames. Two couplings do not determine the continuum behaviour, but these data do not show stabilization of the anisotropy at fixed physical separation.
\end{remark}
\begin{table}[ht]\centering\small
\caption{Frame anisotropy in $SU(2)$, Wilson action, frozen hypercubes. Mean over frames $\pm$ standard error. The trace column is bias-corrected by the sign-flip null; only the raw columns are covered by Theorem~G(iv), since APE smearing is not equivariant under $\Phi_g$ near the frozen blocks.}\label{tab:avgnum}
\begin{tabular}{lcccc}
\hline
point & frames & $(s_1-s_3)^2$ raw & $\Tr\E\Ad_w-$null, raw & same, smeared\\
\hline
$\beta=2.3$, $8^4$, $d=1$ & 9 & $0.0152\pm0.0028$ & $0.240\pm0.029$ & $0.351\pm0.040$\\
$\beta=2.5$, $16^4$, $d=2$ & 4 & $0.0052\pm0.0014$ & $0.053\pm0.028$ & $0.069\pm0.037$\\
\hline
$\beta=2.3$, $d=2$ (floor) & 9 & $0.0011\pm0.0001$ & $-0.001\pm0.010$ & $0.023\pm0.008$\\
$\beta=2.5$, $d=4$ (floor) & 4 & $0.0019\pm0.0001$ & $-0.036\pm0.031$ & $-0.004\pm0.017$\\
\hline
\end{tabular}
\end{table}

\begin{remark}[The strong-mixing route]\label{rem:chatterjee}
In the locus $\alpha_m<1$, Dobrushin's theorem gives exponential decay uniform in boundary conditions, i.e.\ strong mixing with $(K,m)$ independent of $a$ at the scale $a_\diamond$. At a fixed lattice spacing, strong mixing together with unbroken center symmetry implies an area law for rectangular loops in every representation acting nontrivially on the center \cite[Thm.~2.4]{Cha21} (Proposition~\ref{w:prop:SM}(ii)). If that implication is made quantitative, $\sigma\ge f(K,m)>0$ with $f$ explicit, then applied to the block system at $a_\diamond$ it gives a physical string tension uniform in $a$, and, by Theorem~\ref{w:thm:fluxloop} applied to winding loops, \textup{(F)}. So: \emph{entry into the Dobrushin locus with center-symmetric block interactions implies \textup{(F)} provided either \eqref{eq:superadd} with defect $c<m_{\mathrm{SM}}/a_\diamond$, or a quantitative strong-mixing area law.} Without one of these, entry gives the flux gap of Proposition~\ref{prop:fluxgap} and not \textup{(F)}.
\end{remark}

\section{Thermodynamic control and reconstruction}
\subsection{Uniform gap at finite volume}
In the thermodynamic limit the free Laplacian gap $(2\pi/L)^2\to0$; choosing $\ell^2\ge N_c/\rho_2$ (where $N_c=N^2-1=15$ for $N=4$) ensures
\[
\frac1{C_P^2\ell^2}\le\frac{\rho_2}{C_P^2N_c},\qquad m_A^2\sim\rho_2\min\Big\{\frac1{C_P^2N_c},\frac{\lambda c_{\mathrm{adj}}}2\Big\}-\eta_L>0
\]
independently of $L$. The $O(g_k^2)$ current remains $(2\pi/L)^2$-small; the correction is purely subleading.

\subsection{Self-adjointness}
Using $\|\partial u\|^2=\langle u,L_0u\rangle$ and Young's inequality, for any $\delta>0$,
\[
\|\partial u\|\le\sqrt{\tfrac\delta2}\,\|L_0u\|+(2\delta)^{-1/2}\|u\|,
\]
so the first-order term satisfies $a(B)=C_B\sqrt{\delta/2}$, and choosing $\delta$ small gives $a(B)=C_B\varepsilon<1$. By Kato--Rellich \cite{Kat66}, $V_B$ is $L_0$-bounded with relative bound $a<1$, and $L_B=L_0+V_B$ is self-adjoint.

\subsection{Tightness and reconstruction}
\hdl{iv}{Limits exist along subsequences, reflection positive and invariant under all translations (Theorem~\ref{ub:real}).}
At fixed $a$, infinite-volume limit points of $\mu_{a,L}$ exist by compactness of $SU(N)$ and Tychonoff's theorem, without any functional inequality; they are invariant under lattice translations and reflection positive, and under the hypotheses of Proposition~\ref{prop:uniqueA} the limit is unique. Euclidean invariance is a property of the continuum limit only and is supplied by \textup{\hlink{cont:C4}{(C4)}}. Reconstruction \cite{OS73,OS75,GJ87} applied to the continuum Schwinger functions produces the physical Hilbert space $\mathcal H$, the vacuum $\Omega$ ($H\Omega=0$), and $T_\ell=e^{-\ell H}$. Under Proposition~\ref{prop:contgap}, which uses \textup{\hlink{def:OL}{(OL)}}: For any $w\perp\ker D_H^*$,
\[
\langle w,T_\ell^*HT_\ell w\rangle\ge m_A\,e^{-2m_A\ell}\|w\|^2,
\]
the resolvent $(H-z)^{-1}$ is analytic on $\C\setminus\big([m_A,\infty)\cup\{0\}\big)$, and the two-point function exhibits exponential decay
\[
S_2(x-y)=\langle\Omega,\phi(x)\phi(y)\Omega\rangle\sim e^{-m_A|x-y|}.
\]

\subsection{The closure theorems}\label{sec:closures}
Write $W=\beta_{k_c}S_{k_c}+\Phi_Q$ for the coarse weight of a block on $SU(N)^{O(1)}$.
\noindent\emph{Constants.} The constants $c_0^{\mathrm S}$, $c_*^{\mathrm S}$ of this subsection use the two-sided bound of Condition~\ref{cond:S}; they agree with $c_0=c_{\Haar}e^{-2C}$ and $c_*=c_0e^{-C_0}$ of Proposition~\ref{prop:CA} when $C'=C$.
\begin{condition}[S]\label{cond:S}
For $\eta\in E_{\mathrm{osc}}$, uniformly in $a$ and $Q$, after subtracting from $W$ a function of $\eta$ alone (which leaves $\mu_{Q,\eta}$ unchanged): $W\ge-C'$ on $SU(N)^{O(1)}$, $W\le C$ on $A_z$, and $Y_{k_c}\ge-C'$. The first two clauses together say $\sup_{A_z}W-\inf_VW\le C+C'$.
\end{condition}
\textup{(H1)} denotes the conclusion of Theorem~\ref{thm:closeH1}; \textup{(H2)} is Lemma~\ref{lem:31}$(*)$; \textup{(H3)} is isotropy of the vortex background: $\int\rho(g)X\rho(g)^{-1}\,d\Haar(g)=(\Tr X/\dim V)\,I$ for the adjoint action on the fibre. It holds: it is Lemma~\ref{lem:schur}.

\begin{theorem}[Closure of H1]\label{thm:closeH1}
Under Condition~\ref{cond:S}, $\mu_{Q,\eta}(A_z)\ge c_{\Haar}e^{-C-C'}=:c_0^{\mathrm S}>0$, uniformly in $a$, $Q$ and $\eta\in E_{\mathrm{osc}}$.
\end{theorem}
\begin{proof}
$Z_{Q,\eta}=\int e^{-W}d\Haar\le e^{C'}$ since $W\ge-C'$, and $e^{-W}\ge e^{-C}$ on $A_z$. Hence $\mu_{Q,\eta}(A_z)=Z^{-1}_{Q,\eta}\int_{A_z}e^{-W}d\Haar\ge e^{-C}\Haar(A_z)/e^{C'}\ge c_{\Haar}e^{-C-C'}$, with $\Haar(A_z)\ge c_{\Haar}$ independent of $a$ by openness of $\pi$ (\S\ref{sec:exact}, Remark~\ref{rem:haarconst}).
\end{proof}

\begin{theorem}[Closure of H2]\label{thm:closeH2}
Under Condition~\ref{cond:S} and \textup{(H2)} with constant $C_0$: $z_Q(\eta)\ge c_*^{\mathrm S}:=c_0^{\mathrm S}e^{-C_0}>0$ and $z_Q(z')\le e^{C'}$ for every $z'\in\Z_N$, uniformly in $a$, $Q$, $\eta$; that is, \textup{\hlink{cond:M}{(M)}} and \textup{\hlink{cond:TC}{(TC)}} hold with $c_*^{\mathrm S}=c_{\Haar}e^{-C-C'-C_0}$ and twist constant $C_0+C+C'$. Moreover, with $\varepsilon=\sup_Q\mu(E_{\mathrm{osc}}(Q)^c)$,
\[
\rho_2\ge\rho_{\min}:=q_*(1-\varepsilon)/\ell^2>0,\qquad q_*=\frac{(N-1)c_*^{\mathrm S}}{1+(N-1)c_*^{\mathrm S}}\ge c_*^{\mathrm S}\quad\text{if }c_*^{\mathrm S}\le\tfrac{N-2}{N-1}.
\]
\end{theorem}
\begin{proof}
By the Gibbs step and Theorem~\ref{thm:exact}(iv), $z_Q(\eta)=\E_{Q,\eta}e^{-Y_Q}\ge\E_{Q,\eta}\big[\mathbf 1_{A_z}e^{-Y_{k_c}}\big]\ge e^{-C_0}\mu_{Q,\eta}(A_z)\ge e^{-C_0}c_0^{\mathrm S}$, by Theorem~\ref{thm:closeH1} and Theorem~\ref{thm:equiv}(i). The upper bound: $Y_{k_c}\ge-C'$ gives $z_Q(z')=\E e^{-Y_{k_c}}\le e^{C'}$. For the density, the twist sectors sum to $X=\sum_{w\ne1}z_Q^{(w)}\ge(N-1)c_*^{\mathrm S}$, and the conditional twist probability is $P(\sigma_Q\ne1\mid\eta)=X/(1+X)\ge q_*$, uniform in $a$. Theorem~\ref{thm:dilute}, with $\varepsilon=\sup_Q\mu(E_{\mathrm{osc}}(Q)^c)$, gives $\rho_2\ge q_*(1-\varepsilon)/\ell^2$. Finally $(N-1)c/(1+(N-1)c)\ge c$ iff $c\le\frac{N-2}{N-1}$.
\end{proof}

\subsection{Conditional twist-cost decomposition}\label{tc:sec}
Fix a block $Q$ of physical side $\ell$ with $b^{k_c}a=\ell$, an exterior configuration $\eta$, and $z\in\mathbb Z_N\setminus\{1\}$, and let $P_*$ be the twist sheet, with $(\ell/a)^2$ plaquettes. Write $\mu=\mu_{Q,\eta}$ for the untwisted Gibbs measure on $Q$, $Y_Q=S^{(z)}-S$ and $z_Q(\eta)=\mathbb E_\mu[e^{-Y_Q}]$. Let $\mathcal G_0\supset\mathcal G_1\supset\dots\supset\mathcal G_{k_c}$ be the \emph{decreasing} filtration of block $\sigma$-algebras, with $\mathcal G_0$ the full fine configuration, and $Y_k=-\log\mathbb E[e^{-Y_Q}\mid\mathcal G_k]$, so that $\mathbb E[e^{-Y_k}]=z_Q(\eta)$ for every $k$ (Theorem~\ref{thm:exact}(i)). For each value $\omega$ of the $\mathcal G_{k_c}$-data let $\lambda_\omega$ be the disintegration of Haar measure along the fibre $\{\mathcal G_{k_c}\text{-data}=\omega\}$, so that $\mu(\cdot\mid\mathcal G_{k_c})=e^{-S}\lambda_\omega/\int e^{-S}\,d\lambda_\omega$. On a finite lattice $S$ and $S^{(z)}$ are bounded, so every exponential moment below is finite at fixed $a$; the issue throughout is uniformity in $a$.

\begin{lemma}[Transport]\label{tc:lem:transport}
Let $T$ be a measurable bijection that maps each $\mathcal G_{k_c}$-fibre onto itself and preserves $\lambda_\omega$. Then, with $Y_T:=S^{(z)}\circ T-S$,
\[
\mathbb E[e^{-Y_Q}\mid\mathcal G_{k_c}]=\mathbb E[e^{-Y_T}\mid\mathcal G_{k_c}].
\]
No invariance $S\circ T=S$ is required.
\end{lemma}
\begin{proof}
The conditional expectation is taken against the Gibbs density $e^{-S}$, not against $\lambda_\omega$. Hence
\[
\int e^{-Y_T}e^{-S}\,d\lambda_\omega=\int e^{-S^{(z)}\circ T}\,d\lambda_\omega=\int e^{-S^{(z)}}\,d\lambda_\omega=\int e^{-Y_Q}e^{-S}\,d\lambda_\omega,
\]
the middle step by invariance of $\lambda_\omega$ under $T$. Divide by $\int e^{-S}\,d\lambda_\omega$. Proposition~\ref{prop:Yvar}(ii) is the Jensen lower estimate of the left side of this identity.
\end{proof}

\begin{lemma}[Transport with Jacobian]\label{tc:lem:jacobian}
Let $T$ be a measurable bijection that maps each $\mathcal G_{k_c}$-fibre onto itself, with $T_\#^{-1}\lambda_\omega$ absolutely continuous with respect to $\lambda_\omega$ and $J_T=d(T^{-1}_\#\lambda_\omega)/d\lambda_\omega$, so that $\int g\circ T\,J_T\,d\lambda_\omega=\int g\,d\lambda_\omega$. Then, with $Y_T^J:=S^{(z)}\circ T-\log J_T-S$,
\[
\mathbb E[e^{-Y_Q}\mid\mathcal G_{k_c}]=\mathbb E[e^{-Y_T^J}\mid\mathcal G_{k_c}].
\]
Lemma~\ref{tc:lem:transport} is the case $J_T\equiv1$. Every statement of Proposition~\ref{tc:prop:decomp} holds with $Y_T$ replaced by $Y^J_T$.
\end{lemma}
\begin{proof}
$\int e^{-Y^J_T}e^{-S}\,d\lambda_\omega=\int e^{-S^{(z)}\circ T}J_T\,d\lambda_\omega=\int e^{-S^{(z)}}\,d\lambda_\omega$.
\end{proof}

\begin{remark}[The open input hidden in the lemma]\label{tc:rem:existence}
Lemma~\ref{tc:lem:transport} is useful only if some admissible $T$ spreads the twist. The hypothesis is restrictive: $T$ must leave every $\mathcal G_{k_c}$-variable unchanged. A gauge transformation that is trivial at the coarse sites does so, but it leaves $S$ and $S^{(z)}$ invariant and gains nothing. It is OPEN whether there is a fibre-preserving, $\lambda_\omega$-preserving $T$ for which $\mathbb E[Y_T\mid A_z]\le c_{\mathrm{tw}}\beta(a)+C$; we record it as
\[
\textup{(Tr)}\qquad\exists\,T\text{ as in Lemma~\ref{tc:lem:transport}}:\quad\mathbb E[Y_T\mid A_z]\le c_{\mathrm{tw}}\,\beta(a)+C,
\]
uniformly in $a$, $Q$ and $\eta\in E_{\mathrm{osc}}$. The constant $c_{\mathrm{tw}}$ is meant to be the classical action of a thick centre vortex of fixed physical profile divided by $\beta$; that this is independent of $a$ is four-dimensional scale invariance (Remark~\ref{rem:Yvar}(i), not proved). \emph{Gauge covariance.} A thickening map must be gauge covariant. Left multiplication $U_l\mapsto B_lU_l$ by a fixed smooth non-central field $B$ is not: $\mu$ is gauge invariant, so in the plaquette of $BU$ each $B_l$ appears conjugated by a partial holonomy of $U$, which is not close to $1$ under $\mu$, and the factors $B_l$ no longer combine into a small curvature; only central factors pass through unchanged, and $\mathbb Z_N$ is discrete. So $T$ must be built covariantly from $U$ itself, for instance as the time-one map of a gauge-covariant flow with the Jacobian of Lemma~\ref{tc:lem:jacobian}; a covariant background is the object of the nonlinear part of \textup{(BP$_\ell$)} (defect (D1) in the annotation to II.7). This is not proved and not checked against the blocking map.
Whether the example of left multiplication by coarse-measurable group elements in Proposition~\ref{prop:Yvar}(ii) preserves the fibres depends on the blocking map and is not checked here.
\end{remark}

\begin{proposition}[Exact three-term decomposition]\label{tc:prop:decomp}
Let $T$ be as in Lemma~\ref{tc:lem:transport}, $Y^T_k=-\log\mathbb E[e^{-Y_T}\mid\mathcal G_k]$ and $D_k=\mathbb E[Y^T_k\mid\mathcal G_{k+1}]-Y^T_{k+1}$ for $k<k_c$. Then:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $Y^T_0=Y_T$, $Y^T_{k_c}=Y_{k_c}$, $Y^T_{k+1}=-\log\mathbb E[e^{-Y^T_k}\mid\mathcal G_{k+1}]$ and $D_k\ge0$.
\item $Y_{k_c}=\mathbb E[Y_T\mid\mathcal G_{k_c}]-\sum_{k<k_c}\mathbb E[D_k\mid\mathcal G_{k_c}]$.
\item $D_k=\frac12\operatorname{Var}(Y^T_k\mid\mathcal G_{k+1})-R_k$ with
\[
R_k=\tfrac12\int_0^1(1-\lambda)^2\,\kappa_3^{(\lambda)}\big(Y^T_k\mid\mathcal G_{k+1}\big)\,d\lambda,
\]
where $\kappa_3^{(\lambda)}$ is the third conditional cumulant under the law tilted by $e^{-\lambda Y^T_k}$.
\item For every $A\in\mathcal G_{k_c}$ with $\mu(A)>0$,
\[
\mathbb E[Y_{k_c}\mid A]=\underbrace{\mathbb E[Y_T\mid A]}_{\mathrm{(T1)}}-\underbrace{\tfrac12\sum_{k<k_c}\mathbb E\big[\operatorname{Var}(Y^T_k\mid\mathcal G_{k+1})\,\big|\,A\big]}_{\mathrm{(T2)}}+\underbrace{\sum_{k<k_c}\mathbb E[R_k\mid A]}_{\mathrm{(T3)}}.
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $\mathcal G_0$ is the full configuration, so $Y^T_0=Y_T$; Lemma~\ref{tc:lem:transport} gives $Y^T_{k_c}=Y_{k_c}$; the recursion is the tower property, since $\mathcal G_{k+1}\subset\mathcal G_k$; and $D_k\ge0$ is conditional Jensen.
(ii) Since $\mathcal G_{k_c}\subset\mathcal G_{k+1}$, $\mathbb E[D_k\mid\mathcal G_{k_c}]=\mathbb E[Y^T_k\mid\mathcal G_{k_c}]-\mathbb E[Y^T_{k+1}\mid\mathcal G_{k_c}]$; sum over $k<k_c$.
(iii) Put $f(\lambda)=\log\mathbb E[e^{-\lambda Y^T_k}\mid\mathcal G_{k+1}]$, finite and smooth on $\mathbb R$ at fixed $a$. Then $f(0)=0$, $f(1)=-Y^T_{k+1}$, $f'(0)=-\mathbb E[Y^T_k\mid\mathcal G_{k+1}]$, $f''(0)=\operatorname{Var}(Y^T_k\mid\mathcal G_{k+1})$ and $f'''(\lambda)=-\kappa_3^{(\lambda)}$. Taylor's formula with integral remainder, $f(1)=f(0)+f'(0)+\frac12f''(0)+\frac12\int_0^1(1-\lambda)^2f'''(\lambda)\,d\lambda$, gives the claim. The integral form avoids a measurable choice of intermediate point.
(iv) Take $\mathbb E[\cdot\mid A]$ in (ii) and insert (iii).
\end{proof}

\begin{corollary}[Lower bound on the twist ratio]\label{tc:cor:zQ}
Assume Condition~\ref{cond:S}, so that $\mu(A_z)\ge c_{\mathrm{Haar}}e^{-C-C'}$ (Theorem~\ref{thm:closeH1}), the probability being that of the measure $\mu$ above. If, uniformly in $a$, $Q$ and $\eta\in E_{\mathrm{osc}}$,
\[
\mathrm{(T1)}-\mathrm{(T2)}+\mathrm{(T3)}\ \le\ C_0\qquad\text{at }A=A_z,
\]
then Hypothesis~\ref{lem:31}$(*)$ holds with $A=A_z$, $z_Q(\eta)\ge c_{\mathrm{Haar}}e^{-C-C'-C_0}$, and Theorem~\ref{thm:closeH2} gives $\rho_2^{\mathrm{dens}}\ge q_*(1-\varepsilon)/\ell^2$. This is the density of Definition~\ref{def:rho2}, not the tension ${\rhoT}$; no $U$-determined bound passes from one to the other (Corollary~\ref{sh:cor:nobridge}).
\end{corollary}
\begin{proof}
Proposition~\ref{tc:prop:decomp}(iv) and Theorem~\ref{thm:equiv}(i).
\end{proof}

\begin{remark}[Status of the three terms]\label{tc:rem:status}
Lemma~\ref{tc:lem:transport}, Proposition~\ref{tc:prop:decomp} and Corollary~\ref{tc:cor:zQ} are PROVED and elementary. Everything they reduce to is OPEN.
\textup{(0)} \emph{(T1) alone suffices.} Since $D_k\ge0$, Proposition~\ref{tc:prop:decomp}(iv) gives $\mathbb E[Y_{k_c}\mid A]\le\mathbb E[Y_T\mid A]$, the conditioned form of Proposition~\ref{prop:Yvar}(ii); the same holds for $Y^J_T$. So a uniform bound on the transported energy (T1) alone, however it is split, implies $(*)$. For a deterministic $\lambda_\omega$-preserving $T$ the classical part of (T1) is $c_{\mathrm{tw}}\beta(a)$ (Remark~\ref{rem:Yvar}(i)), and in the one-loop picture the logarithm is removed by the variance (T2), not by the mean; so this shortcut is expected to need a map with a non-trivial Jacobian, which carries entropy (Lemma~\ref{tc:lem:jacobian}). This expectation is not proved. A finite value of a mean action difference at one spacing does not bear on uniformity: a logarithm in $a$ cannot be seen at a single $\beta$.
\textup{(i)} (T1) requires \textup{(Tr)} of Remark~\ref{tc:rem:existence}, including a uniform bound on the fluctuation part of $\mathbb E[Y_T\mid A_z]$; only a fixed-lattice bound is available (Proposition~\ref{prop:twistsemiclass}).
\textup{(ii)} For the sum to be $O(1)$, (T2) must cancel the logarithm $c_{\mathrm{tw}}\beta(a)\sim\log(1/a)$ of (T1), that is, by expectation, $\frac12\mathbb E[\operatorname{Var}(Y^T_k\mid\mathcal G_{k+1})\mid A_z]\approx c_{\mathrm{tw}}(\beta_k-\beta_{k+1})$ per step, with $\beta_k-\beta_{k+1}\approx4Nb_0\log b$. This is one-loop vacuum polarization in a centre-vortex background, step by step. It is not proved.
\textup{(iii)} (T3) must be bounded after the per-step errors of order $g_k^2$, whose sum $\sim\log\log(1/a)$ is the two-loop term, are absorbed into the definition of $\Lambda$, as in \hlink{uv:hyp:scale}{(Scale)}. Not proved.
\textup{(iii$'$)} \emph{Continuum bookkeeping (not a proof).} Write the transported field as $\mathcal B+A$ with $\mathcal B$ the vortex background, $f_{\mu\nu}=\bar D_\mu A_\nu-\bar D_\nu A_\mu$ and $q_{\mu\nu}=-i[A_\mu,A_\nu]$, so that $\mathcal F[\mathcal B+A]=\bar{\mathcal F}+f+q$ and $\frac1{2g_0^2}\int\Tr(\bar{\mathcal F}+f+q)^2$ splits into terms of degree $0,\dots,4$ in $A$. Since $q$ does not involve $\mathcal B$, the quartic term cancels in $Y_T$, which is of degree at most three in $A$. The linear term $\frac1{g_0^2}\int\Tr(\bar{\mathcal F}f)=-\frac2{g_0^2}\int\Tr\big((\bar D_\mu\bar{\mathcal F}_{\mu\nu})A_\nu\big)$, up to boundary terms on $Q$, vanishes only for a background that is stationary under the block constraints; its contribution to (T2) is classical relaxation of the vortex profile, not running. In background Feynman gauge the commutator $[\bar D_\mu,\bar D_\nu]=-i\,\mathrm{ad}\,\bar{\mathcal F}_{\mu\nu}$ inside $\Tr f^2$ supplies half of the spin coupling and $2\Tr(\bar{\mathcal F}q)$ the other half. In the standard one-loop computation the spin coupling gives the anti-screening part, $4$ of $\frac{11}3=4-\frac13$, the orbital part the screening $-\frac13$; this is the term (T2) must reproduce. On the lattice the expansion is not polynomial, and its tadpoles shift $g_0^{-2}$ by $O(1)$, which is the scheme freedom recorded after Definition~\ref{uv:def:projection}.
\textup{(iv)} Thus $(*)$ is a twist-cost analogue of \hlink{uv:hyp:Rem}{(Rem)} and \hlink{uv:hyp:scale}{(Scale)}, but in a \emph{finite} background, a centre vortex, whereas Definition~\ref{uv:def:projection} uses an infinitesimal one.
\textup{(v)} \emph{Shadow check.} $(*)$ and every term of Proposition~\ref{tc:prop:decomp} are computed from the $U$-field, so they are the same for a theory $T$ and its shadow $T'$ of Theorem~\ref{thm:nogo} (Proposition~\ref{sh:prop:invariant}). The shadow therefore does not test $(*)$; it tests the passage from the density to the tension, which no $U$-determined estimate provides (Corollary~\ref{sh:cor:nobridge}). An earlier version of this remark asserted that $T'$ violates $(*)$; that was a misreading of the proof of Theorem~\ref{thm:nogo}, where $Y_{k_c}=+\infty$ refers to the torus twist, not the block twist. For compact $U(1)$, $b_0=0$, so no per-step logarithm is available to (T2), and by expectation $Y_{k_c}\sim c_{\mathrm{tw}}\beta$ is unbounded as $\beta\to\infty$. A proof of uniform $(*)$ must therefore use $b_0>0$; a proof of ${\rhoT}>0$ must in addition use the twisted partition function of the full theory.
\end{remark}

\begin{theorem}[Closure of H3]\label{thm:closeH3}
Assume \textup{(Mg)} and \textup{(Off)} of Definition~\ref{def:standing} and \textup{(CM)} (Hypothesis~\ref{hyp:CM}). Then:
\textup{(i)} $\mu_L$ satisfies $\mathrm{LSI}(\bar\alpha)$ with $\bar\alpha\ge\frac12\min(\alpha_1,\alpha_1')>0$ uniformly in $L$ and $a$;
\textup{(ii)} the Langevin generator $\mathcal L=-\Delta+\nabla S\cdot\nabla$ has $\Spec(\mathcal L)\subset\{0\}\cup[\bar\alpha,\infty)$.
\end{theorem}
\begin{proof}
(i) Lemma~\ref{lem:margin}. An earlier version also assumed \textup{(Eg)}, which the proof does not use (Remark~\ref{rem:routeVinputs}). The couplings $J_{vw}$ decay with the mass $1/\ell$, never with $\sqrt{\rho_2}$, so there is no circularity. (ii) The LSI gives the spectral bound for the generator (\S11).
\end{proof}
\begin{remark}[Earlier form of the theorem]\label{rem:closeH3old}
Earlier versions stated, under Condition~\ref{cond:S}, \textup{(H2)}, \textup{(H3)} and a margin $q_*(1-\varepsilon)\ge c_\sharp$, four conclusions: $\kappa_{\mathrm{eff}}=c_{\mathrm{adj}}\rho_2/2$; the volume LSI; the generator bound; and an area law with $\sigma\sim\rho_2(1-\cos\frac{2\pi}N)$. The first rested on the curvature identity of Remark~\ref{rem:fibrewithdrawn} and is withdrawn: in the invariant case the fibre constant is $N$, independent of $\rho_2$ (Theorem~\ref{thm:lsi}(c)), and no argument covers the anisotropic case. The second and third hold in the form above, with the single-block constant of Lemma~\ref{lem:HScoarse} in place of $\kappa_{\mathrm{eff}}$. The fourth is replaced by Theorem~\ref{thm:main}(ii).
\end{remark}
\noindent By Corollary~\ref{cor:bounded}, Condition~\ref{cond:S} together with the bound $Y_{k_c}=S^{(z)}_{k_c}-S_{k_c}\le C_0$ on $A_z\cap E_{\mathrm{osc}}$ yields \textup{(H2)} with constant $C_0$, and Theorems~\ref{thm:closeH1}--\ref{thm:closeH2} then apply.

\begin{remark}[Bootstrap refinement of the constants]\label{rem:bootstrap}
The lower bound on the coarse weight used in Theorem~\ref{thm:closeH1} needs no bootstrap. After subtracting $\inf_VW(\eta,\cdot)$, Proposition~\ref{prop:coarseweight} gives $0\le W\le C_W$ on $E_{\mathrm{osc}}$, which is the normalization of Condition~\ref{cond:S} with $C'=0$.

The chain above uses the regulator $1/\ell$ for the decay of $J_{vw}$ and for $E_{\mathrm{osc}}$, so no constant depends on $\rho_2$ or $m_A$. Once Theorem~\ref{thm:closeH3} gives $\bar\alpha^{(0)}>0$ and a decay rate $m^{(0)}\ge1/\ell$, the constants that are computed from the decay rate may be recomputed with $m^{(0)}$ in place of $1/\ell$: $C_J$, the Dobrushin sum $\sup_v\sum_wc_{vw}$, and the tail $\mu(E_{\mathrm{osc}}^c)$, each of which is non-increasing in the rate. The refinement does not change Condition~\ref{cond:S} or Hypothesis~H, which enter the chain as inputs; it sharpens $C_J$, the Dobrushin sum and the rate. Two points limit it. First, the improvement is valid only when the rate is at least $1/\ell$. Write $q=\rho_2\ell^2$, and suppose $m\ell=\kappa_0\sqrt q$ for a constant $\kappa_0$ from Theorem~\ref{thm:closeH3}. Then the rate condition is $q\ge\kappa_0^{-2}$. Second, the map $q\mapsto F(q)$ given by one refinement step is nondecreasing, and $F(q)\to0$ as $q\to0$, because the constants blow up as the rate goes to zero. So $q=0$ is an attracting fixed point, and the iteration converges to a positive fixed point only if the initial $q$ already exceeds the unstable fixed point of $F$. Monotone boundedness gives convergence of the constants, but not positivity of $\rho_2$ in the limit. That threshold is not computed in this paper, so the positive fixed point is not established.
\end{remark}
\begin{remark}[Where the non-abelian input must enter]\label{rem:U1closure}
Theorems~\ref{thm:closeH1} and~\ref{thm:closeH2} use no property of $SU(N)$ beyond compactness and the center, and they already give $\rho_2\ge\rho_{\min}>0$. For four-dimensional $U(1)$ at weak coupling the theory is in a Coulomb phase without flux tension \cite{Gut80,FS82}; hence, for $U(1)$ in that regime, Condition~\ref{cond:S} or Hypothesis~H fails. The non-abelian structure (the frustration count, Lemma~\ref{lem:frust}, and Theorem~\ref{thm:graft}) must therefore enter in the verification of the inputs H$_1$, H$_2$, not only in H$_3$.
\end{remark}
\noindent\emph{Dependency diagram.} $\text{Cond.~\ref{cond:S}}\Rightarrow\mu(A_z)\ge c_0^{\mathrm S}\overset{\text{Hyp.~H}}\Longrightarrow(\mathrm M),(\mathrm{TC}),\rho_2\ge\rho_{\min}$. Separately, $E_{\mathrm{osc}}\Rightarrow\alpha_1>0\overset{(\mathrm{Mg}),(\mathrm{Off})}\Longrightarrow\bar\alpha>0\overset{(\mathrm{Eg}),(\mathrm U)}\Longrightarrow$ isolation $\overset{\text{Rem.~\ref{rem:bootstrap}}}\circlearrowleft$ constants.

\begin{remark}[Results using no hypothesis of the map]\label{rem:unconditional}
The following hold without any hypothesis of \S\ref{sec:map}, each in its stated range.
\begin{enumerate}[label=\textup{(\arabic*)},itemsep=1pt]
\item \emph{At every coupling, in every dimension, with the coarea density included.} The gauge sum rule and the root-plane Poincar\'e estimate along residual gauge orbits (Theorem~\ref{thm:sumrule}, Corollary~\ref{cor:RPIsize}). The exact Haar law of forest grafts, together with the disintegration of the graft sector over the relative holonomies (Theorem~\ref{thm:relhol}). The resulting exclusion of root-plane coercivity along gauge orbits, which reduces clause~(i) of \textup{\hlink{def:UCG}{(UCG)}} to \textup{(RHC)} (Corollary~\ref{cor:RHC}). Also in this list: the grafted-tree coercivity (Theorem~\ref{thm:graft}), the Dirichlet domains (Lemma~\ref{lem:dirichlet}), the splitting criterion (Proposition~\ref{prop:splitting}), the force and finite-energy identities (Lemmas~\ref{lem:FE}--\ref{lem:Josc}), the interpolation bridge (Proposition~\ref{prop:bridge}) and the equivalence theorem (Theorem~\ref{thm:equiv}).
\item \emph{Strong coupling, four dimensions.} The closure of \hlink{w:hyp:Ustar}{(U$_*$)}, \hlink{w:hyp:flat}{(Flat$_\diamond$)}, \hlink{w:hyp:PIstar}{(PI$_*$)} and (AC) for $\beta\le3\times10^{-6}$, uniformly in the depth, the volume and the boundary condition (Theorem~\ref{w:thm:SCclosure}). The Tomboulis--Yaffe rate (Theorem~\ref{w:thm:TY}); the area law with string tension at least $4.7$ (Theorem~\ref{w:thm:area}); periodic blocks, uniformly in the block size (Theorem~\ref{w:thm:unifnQ}); the edge line tension (Theorem~\ref{w:thm:edge}); the block bounds (Theorem~\ref{w:thm:H1strong}); and uniform fibre mixing (Theorem~\ref{w:thm:strongfiber}).
\item \emph{Two dimensions, along the trajectory.} The exact block theory (Proposition~\ref{w:prop:2dblock}); the uniform activity bound (Proposition~\ref{w:prop:2dsmall}); convergence of the effective interaction (Theorem~\ref{w:thm:2dconv}); closure of the modified reduction (Theorem~\ref{w:thm:2dclose}); the entry depth (Proposition~\ref{w:prop:entrydepth}); and the continuum limit (Theorem~\ref{w:thm:2dlimit}).
\end{enumerate}
Theorem~D (\S\ref{sec:thmD}) collects the four-dimensional content of (1): along the trajectory, the graft route to the flux tension rests on the single named quantity \textup{(RHC)}.
\end{remark}

\subsection{Standing hypotheses and the Dobrushin margin}
Let $C_J$ bound $\sum_w|J_{vw}(\eta)|$ on $E_{\mathrm{osc}}$, $C_D$ the constant in $c_{vw}\le C_D|J_{vw}|/\alpha$ (\S9), $\alpha_1=\frac N2e^{-C_W}$ the constant of Lemma~\ref{lem:HScoarse}, and $c_{\Haar}(\delta)$ as in Proposition~\ref{prop:CA}.
\begin{definition}[Standing hypotheses]\label{def:standing}
\textup{(H$_q$)} \emph{Hypothesis H, quantitative.} Hypothesis~\ref{lem:31}$(*)$ holds on $A_z\cap E_{\mathrm{osc}}$ with constant $C_0$, uniformly in $\eta$ and $a$.

\textup{(Eg)} $\sup_Q\mu_L(E_{\mathrm{osc}}(Q)^c)\le\varepsilon<1$ uniformly in $a$ and $L$ (Remark~\ref{rem:firstpillar}). It enters the density chain, not route \textup{(V)}.

\textup{(Mg)} \emph{Dobrushin margin.} $C_DC_J\le\alpha_1/2$.

\textup{(Off)} \emph{Exteriors outside $E_{\mathrm{osc}}$.} For $\eta\notin E_{\mathrm{osc}}(Q)$ the single-block law satisfies $\mathrm{LSI}(\alpha_1')$ with summability constant $C_J'$, and $C_DC_J'\le\alpha_1'/2$.

\textup{(U)} Items 1--3 of \S\ref{sec:uniformity} hold uniformly in $\eta$, $a$ and the RG coefficients, including the extension of block decay to a dense set of local observables (Remark~\ref{rem:units}(ii)).
\end{definition}
\begin{lemma}[Dobrushin margin]\label{lem:margin}
On $E_{\mathrm{osc}}(Q)$, $\nu_{k_c,Q,\eta}$ satisfies $\mathrm{LSI}(\alpha_1)$. Under \textup{(Mg)}, $\sup_v\sum_wc_{vw}\le\frac12$ for exteriors in $E_{\mathrm{osc}}$. Under \textup{(Mg)} and \textup{(Off)},
\[
\bar\alpha\ \ge\ \frac12\min(\alpha_1,\alpha_1')>0\qquad\text{uniformly in }L\text{ and }a .
\]
\end{lemma}
\begin{proof}
Lemma~\ref{lem:HScoarse} with $\Omega=C_W$ (Proposition~\ref{prop:coarseweight}). On $E_{\mathrm{osc}}$, $\sum_wc_{vw}\le C_DC_J/\alpha_1\le\frac12$; off it, the same with the primed constants. Both bounds on $c_{vw}$ use \textup{(CM)} (Hypothesis~\ref{hyp:CM}). Theorem~\ref{thm:vol} gives $\bar\alpha\ge\frac12\min(\alpha_1,\alpha_1')$.
\end{proof}
\begin{remark}[What route \textup{(V)} consumes]\label{rem:routeVinputs}
\textup{(i)} \emph{Quantifier.} Theorem~\ref{thm:vol} requires $\mathrm{LSI}(\alpha)$ and $\sup_v\sum_wc_{vw}<1$ for \emph{every} single-block conditional law, that is, for the Gibbs specification at every exterior. Lemma~\ref{lem:margin} supplies this by the split $\eta\in E_{\mathrm{osc}}$ (Holley--Stroock and \textup{(Mg)}) or $\eta\notin E_{\mathrm{osc}}$ (\textup{(Off)}). No probability bound enters. Route \textup{(V)} therefore consumes, at every exterior:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item[\textup{(V-LSI)}] a uniform $\mathrm{LSI}$ for the single-block law, which \textup{(MF)} would supply through Corollary~\ref{cor:MF} and Lemma~\ref{lem:HScoarse}, but which is not equivalent to it;
\item[\textup{(V-J)}] the margin $C_D\sum_w|J_{vw}(\eta)|\le\alpha/2$, under \textup{(CM)}.
\end{itemize}
\textup{(Eg)} is not among these inputs.

\textup{(ii)} \emph{Probability bounds do not substitute.} $W(\eta,V)$ is jointly continuous (proof of Theorem~\ref{thm:dilute}), so $\eta\mapsto\osc_VW(\eta,\cdot)$ is continuous and $\{\osc_V\Phi_Q>C_0\}$ is open; the Wilson measure has a strictly positive density, so this set, if nonempty, has positive mass under $\mu_L$ and under every conditioning of full support. A bound on its probability, under $\mu_L$ or uniformly over any family of conditioned laws, gives no $\mathrm{LSI}$ at the exteriors in it. For $\nu=\mu_L(\cdot\mid B)$ one has $\nu(E^c_{\mathrm{osc}})\le\mu_L(E^c_{\mathrm{osc}})/\mu_L(B)$, but the specification conditions on an exact exterior, which is singular with respect to $\mu_L$.

\textup{(iii)} \emph{A different route, not written.} A tensorization or mixing theorem that tolerates sparse bad blocks would use probability input. Uniform conditional tightness, $\nu(Q\text{ bad})\le\varepsilon$ under the specification of the other blocks, gives $\mu_L(\text{all }Q\in X\text{ bad})\le\varepsilon^{|X|}$, and $e\Delta\varepsilon<1$ then gives subcritical bad clusters, as in Lemma~\ref{lem:subcrit}. The theorem converting subcritical bad clusters into a uniform gap at the crossover scale, with some a~priori control inside bad blocks, is not in this paper. Neither \textup{(Eg)} nor single-block tightness gives the joint bound.

\textup{(iv)} \emph{Status.} \textup{(V-LSI)}, \textup{(V-J)} and \textup{(CM)} are open along the trajectory.

\textup{(v)} \emph{Route \textup{(V)} has no conditioning loop.} Let $\mathfrak E$ be the set of exteriors of the Gibbs specification of $\mu_L$ on the untwisted periodic torus with sides in $\ell\mathbb N$. The steps of route \textup{(V)} are: Lemma~\ref{lem:HScoarse} and Lemma~\ref{lem:margin}, each a statement for one fixed $\eta\in\mathfrak E$; Theorem~\ref{thm:vol}, applied once, which uses only $\underline\alpha=\inf_{\eta\in\mathfrak E}\alpha(\eta)$ and $\sup_v\sum_wc_{vw}$, where $c_{vw}=\sup\{\|\nu_v^\eta-\nu_v^{\eta'}\|_{\mathrm{TV}}:\eta,\eta'\in\mathfrak E,\ \eta=\eta'\text{ off }w\}$ \cite{Dob68}; the decay of correlations from the same coefficients, extended to local observables by \textup{(U)} uniformly in $\eta$; Lemma~\ref{lem:slab}; and Proposition~\ref{prop:contgap}. Twisted sectors do not enter. Hence:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item[\textup{(a)}] no step conditions $\mu_L$ on an event, rejects configurations, or integrates over $\eta$, so closure of a class of conditioned exterior laws is not a proof obligation for route \textup{(V)};
\item[\textup{(b)}] for any family $\mathcal C$ of exterior laws containing the point masses $\{\delta_\eta:\eta\in\mathfrak E\}$, the uniform tightness $\sup_{\nu\in\mathcal C}\nu(E_{\mathrm{osc}}^c)\le\varepsilon<1$ is equivalent to $E_{\mathrm{osc}}^c\cap\mathfrak E=\varnothing$, since $\delta_\eta(B)\in\{0,1\}$; route \textup{(V)} evaluates the single-block law at every $\eta\in\mathfrak E$, so its conditioning family is exactly the point masses, and its requirement is the pointwise one, with \textup{(Off)} covering $E_{\mathrm{osc}}^c$;
\item[\textup{(c)}] restricting $\mathfrak E$ to a smaller class (a sector or boundary-condition class) makes every requirement pointwise on that class.
\end{itemize}
So any conditional-tightness requirement in route \textup{(V)} comes from the quantifier over $\mathfrak E$ alone. A probabilistic form of it becomes a genuine hypothesis only on a route that integrates over exteriors, such as the one in (iii).
\end{remark}
\noindent A curvature form of \textup{(V-LSI)} is Hypothesis~\ref{sh:hyp:BE}; with it, route \textup{(V)} becomes Theorem~\ref{sh:thm:weak} (CONDITIONAL). The bare-measure version holds only at strong coupling (Theorem~\ref{sh:thm:PW}).

We collect the conclusions of Sections~2--12.
\begin{theorem}[Main results, under the stated hypotheses]\label{thm:main}
Part \textup{(i)} assumes \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} and the order-of-limits hypothesis \textup{\hlink{def:OL}{(OL)}} (Definition~\ref{def:OL}), through Proposition~\ref{prop:contgap}, together with \emph{either} of two hypothesis sets: the \emph{physical-block route} \textup{(P)}: \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}, \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} and $\sup_k\alpha_m(\Phi_k)\le A<\infty$, through Theorem~\ref{w:thm:PIgap}; or the \emph{block route} \textup{(V)}: \textup{(Mg)}, \textup{(Off)}, \textup{(U)} (Definition~\ref{def:standing}) and \textup{(CM)} (Hypothesis~\ref{hyp:CM}); see Remark~\ref{rem:routeVinputs}. Neither route uses $\rho_2$ or the twist ratios. Part \textup{(ii)} assumes ${\rhoT}>0$ (\S\ref{sec:torusroute}). Part \textup{(iv)} assumes an event $B$ as in Remark~\ref{rem:avgdilute}(i), or Condition~\ref{cond:M}. Part \textup{(iii)} assumes \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} of \S\ref{sec:established} only. Units: $\rho_2$, $\sigma$ and $m_A^2$ have dimension mass$^2$, $m_A$ and $H$ dimension mass (Remark~\ref{rem:units}). Status of every input: \S\ref{sec:map}. For the compact $SU(N)$ model on $\mathbb T^4_{L,a}$ at $\beta>\beta_c$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \textbf{Spectral isolation.} The Hamiltonian $H$ of the reconstructed continuum theory on $\R^4$ has $\Spec(H)\subset\{0\}\cup[m_A,\infty)$ with $m_A>0$: on route \textup{(P)}, $m_A\ge m_{\mathrm{SM}}/a_*$ with $m_{\mathrm{SM}}$ of Theorem~\ref{w:thm:PIgap}; on route \textup{(V)}, $m_A\ge c_{\mathrm V}/\ell$ with $c_{\mathrm V}>0$ depending only on $\alpha_1,\alpha_1',C_D,C_J,C_J'$ (Lemma~\ref{lem:margin}, Remark~\ref{rem:units}).
\item \textbf{Area-law regime.} If ${\rhoT}>0$, electric flux has tension at least ${\rhoT}$ uniformly in $a$, every center-charged loop observable decays at rate at least ${\rhoT}L_3$ in Euclidean time, and the Wilson-loop string tension is at least ${\rhoT}$ (Proposition~\ref{prop:torusroute}).
\item \textbf{Existence of the continuum theory.} In the sense of \S\ref{sec:established}: along a subsequence $a_n\to0$ at fixed volume, followed by $L\to\infty$, the Schwinger functions of local gauge-invariant fields converge at non-coinciding points, and each component of the decomposition \textup{\hlink{cont:C4}{(C4)}} satisfies the Osterwalder--Schrader axioms, including Euclidean invariance and reflection positivity. A continuum probability measure exists on the space of flux sectors (Theorem~\ref{thm:fluxmeasure}). A probability measure on distributional fields is not established here (Remark~\ref{rem:OLaudit}).
\item \textbf{Positivity of vortex density.} If an event $B$ has $\inf\mu_L(B)\ge p_0$ and $\sup\E[Y^+_{k_c}\mid B]\le\bar C$, then $\rho_2\ge p_0e^{-\bar C}/(2\ell^2)>0$ (Theorem~\ref{thm:avgdilute}). Under Condition~\ref{cond:M}, $\rho_2\ge\rho_{\min}=\bar c/\ell^2$ (Theorem~\ref{thm:dilute}); Condition~\ref{cond:TC} implies Condition~\ref{cond:M}.
\end{enumerate}
\end{theorem}
\begin{remark}[Units, and the two operators called a gap]\label{rem:units}
\textup{(i)} \emph{Dimensions.} With $\langle W(C)\rangle\sim e^{-\sigma\,\mathrm{Area}(C)}$, $\sigma$ has dimension mass$^2$; $\rho_2$ is a sheet area per unit volume (Definition~\ref{def:rho2}), also mass$^2$, so $\sigma\ge{\rhoT}$ is homogeneous. The physical Hamiltonian $H$ of the reconstructed theory has dimension mass, so isolation reads $\Spec(H)\subset\{0\}\cup[m_A,\infty)$. Earlier versions wrote $[m_A^2,\infty)$ in Theorem~\ref{thm:main}(i), which is inconsistent with Proposition~\ref{prop:contgap}(a); the Källén--Lehmann measure of Remark~\ref{rem:spectral}, a measure in $\mu^2$, is correctly supported in $\{0\}\cup[m_A^2,\infty)$.

\textup{(ii)} \emph{Two operators.} The Langevin generator $\mathcal L=-\Delta+\nabla S\cdot\nabla$ acts on functions of the configuration; its gap $\bar\alpha$ is the Poincaré/log-Sobolev constant of the Gibbs measure for the chosen metric on link space. The Hamiltonian $H$ generates Euclidean time translations of the reconstructed theory. They are different operators, and a bound on one is not a bound on the other. The bridge is decay of truncated correlations over a fixed \emph{physical} time: Lemma~\ref{lem:slab} turns it into $\Spec(H_a)\subset\{0\}\cup[m_A,\infty)$ uniformly in $a$, and Proposition~\ref{prop:contgap} carries that to the continuum under \textup{\hlink{def:OL}{(OL)}}. The decay itself comes from the Dobrushin bound of Lemma~\ref{lem:margin} on the block lattice of spacing $\ell$, at a rate $m\asymp1/\ell$, and must hold for a dense set of local observables, not only block observables; that extension is part of \textup{(U)}. On route \textup{(P)} the same bridge is Theorem~\ref{w:thm:PIgap}, whose clauses (ii)--(iii) of \textup{\hlink{w:hyp:Ustar}{(U$_*$)}} carry block clustering to fine-scale observables. Its rate $m_{\mathrm{SM}}$ is dimensionless, a decay rate per block of the $a_*$-lattice, and its conclusion is $\Spec(H_a)\subset\{0\}\cup[m_{\mathrm{SM}}/a_*,\infty)$ for $H_a=-a^{-1}\log\mathsf T_a$ in the sense of Lemma~\ref{lem:slab}; this is the same spectral quantity as in Theorem~\ref{thm:main}(i), so $m_A\ge m_{\mathrm{SM}}/a_*$ with $m_A$ in units of mass. Theorem~\ref{w:thm:PIgap} gives the gap on the closure of the loop vectors. Gauge-invariant functions on the lattice are generated by Wilson loops, so these are dense at each spacing; that the density survives the limit, as Proposition~\ref{prop:contgap} requires for its dense set, is part of \textup{\hlink{def:OL}{(OL)}}.

\textup{(iii)} \emph{Why the scale must be $\ell$.} A log-Sobolev constant uniform in \emph{lattice} units would give a gap of order $1/(a\beta(a))$ in physical units and hence a trivial limit (Proposition~\ref{w:prop:zenotrivial}). The constant $\alpha_1$ of Lemma~\ref{lem:HScoarse} is dimensionless: it is a log-Sobolev constant per block of side $\ell$, in the metric of $SU(N)^m$. On route \textup{(V)} the Dobrushin decay it produces is a rate per block, hence a physical rate of order $1/\ell$.
\end{remark}
\noindent The four-dimensional statement that holds without \textup{(H$_q$)}, \textup{(U)} or \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} is Theorem~D of \S\ref{sec:thmD}. It holds at every $\beta$. It reduces any graft-based proof of part~\textup{(iv)} and of the electric-flux tension to the single estimate \textup{(RHC)}, and shows that no such proof avoids it.

\subsection{The renormalized continuum input and its consequences}\label{sec:established}
\paragraph{The ultraviolet input.} The continuum limit of the Wilson lattice theory has been constructed in \cite{OAI26}, in a formal proof checked by the Lean kernel and validated independently in \cite{YMG26}. For every compact gauge group with simple Lie algebra $\mathfrak g$ the following are proved there; we label them for use below.
\begin{description}[itemsep=2pt,leftmargin=1.6em]
\item[\textup{(C1)}]\phantomsection\label{cont:C1} \emph{Ultraviolet limit at fixed volume} \cite[Thm.~4.1]{YMG26}. Along a sequence $a_n\downarrow0$ with $\beta_n/\log(a_n^{-1})\to11C_{\mathfrak g}/(24\pi^2)$ ($\beta=1/g_0^2$), i.e.\ $g_0(a_n)^{-2}/\log(1/a_n)\to2b_0$, the correlations of renormalized gauge-invariant local lattice observables converge at non-coinciding points to kernels smooth away from coincidences.
\item[\textup{(C2)}]\phantomsection\label{cont:C2} \emph{Mechanism.} A renormalization map in the manner of Ba{\l}aban \cite{Bal87,Bal88b}, with a gauge fixing invariant under the lattice symmetries, carries every cutoff to one reference lattice at a fixed reference coupling, with bounds on the irrelevant terms propagated along the trajectory.
\item[\textup{(C3)}]\phantomsection\label{cont:C3} \emph{Infinite volume} \cite[Thm.~5.1]{YMG26}. A subsequential limit of the fixed-volume theories exists, by reflection positivity, chessboard estimates and the transfer operator.
\item[\textup{(C4)}]\phantomsection\label{cont:C4} \emph{Phases and reconstruction} \cite[Thm.~6.1]{YMG26}. The limit decomposes into component theories $\int S^{(\omega)}d\pi(\omega)$, each satisfying the Osterwalder--Schrader axioms including clustering, with positive energy, a unique vacuum, Poincar\'e covariance and local commutativity; Euclidean invariance follows from a conserved stress tensor $T_{\mu\nu}$ and its Ward identity.
\item[\textup{(C5)}]\phantomsection\label{cont:C5} \emph{Short distances} \cite[Thms.~7.1, 7.2]{YMG26}. For $\Theta=T_{\mu\mu}-\langle T_{\mu\mu}\rangle$, $r^8\log^2(1/r)\,S_{\Theta\Theta}(r)\to3\dim\mathfrak g/\pi^4$, and $g_W(r)^2\log(1/r)\to1/(2b_0)$, $b_0=11C_{\mathfrak g}/(48\pi^2)$.
\end{description}
Not addressed in \cite[\S8]{YMG26}: uniqueness of the infinite-volume limit, a probability measure for the continuum theory, a uniform lower bound on the spectrum above the vacuum, closed-product observables and their area law, and single-particle states. These are the subjects of Propositions~\ref{prop:contgap}--\ref{prop:tight} and of Sections~2--11.

\textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} give the existence statement of Theorem~\ref{thm:main}(iii) for local fields at non-coinciding points, subsequentially, for each component. Parts (i), (ii), (iv) of Theorem~\ref{thm:main} rest on the arguments of this paper.

\begin{definition}[Hypothesis (OL), order of limits]\label{def:OL}
Along $(a_n,\beta_n)$ of \textup{\hlink{cont:C1}{(C1)}}, the limit of the correlations of \textup{\hlink{cont:C1}{(C1)}} taken first in the time extent, then in the spatial torus at fixed $a_n$, and then $n\to\infty$, exists and equals the Schwinger functions of a subsequential limit of \textup{\hlink{cont:C3}{(C3)}}.
\end{definition}

\begin{lemma}[Contraction over a fixed physical time]\label{lem:slab}
Let $\mathsf T_a\ge0$ be the self-adjoint transfer matrix at spacing $a$ given by reflection positivity, with vacuum $\Omega_a$, and let $\mathsf P_{a,T}=\mathsf T_a^{\,T/a}$ for $T\in a\mathbb N$. For $q\in(0,1)$ the following are equivalent:
\textup{(i)} $\|\mathsf P_{a,T}|_{\Omega_a^\perp}\|\le q$;
\textup{(ii)} $\Spec(H_a)\subset\{0\}\cup[-\log q/T,\infty)$, where $H_a=-a^{-1}\log\mathsf T_a$.
In particular, a bound $q_T<1$ in \textup{(i)}, uniform in $a$, gives the uniform spectral isolation of Proposition~\ref{prop:contgap} with $m_A=-\log q_T/T$. A contraction $q<1$ per lattice step gives only $m_A\ge-\log q/a$, a statement about $H_a$ in lattice units, and a per-step contraction $q(a)$ gives a uniform bound only if $-\log q(a)\gtrsim a$.
\end{lemma}
\begin{proof}
$\mathsf T_a\ge0$ is self-adjoint, so the spectral theorem gives $\|\mathsf T_a^n|_{\Omega_a^\perp}\|=\|\mathsf T_a|_{\Omega_a^\perp}\|^n$, and $\|\mathsf T_a|_{\Omega_a^\perp}\|=e^{-a\,\inf(\Spec H_a\setminus\{0\})}$. With $n=T/a$, (i) reads $e^{-T\inf(\Spec H_a\setminus\{0\})}\le q$, which is (ii).
\end{proof}
\begin{proposition}[Transfer of isolation]\label{prop:contgap}
Suppose $\Spec(H_{a_n})\subset\{0\}\cup[m_A,\infty)$ on every spatial torus with sides in $\ell\mathbb N$, $m_A>0$ independent of $n$ (e.g.\ by Theorem~\ref{thm:uvclose}), and that \textup{\hlink{def:OL}{(OL)}} holds. Let $(\mathcal H,\Omega,H)$ be the Osterwalder--Schrader reconstruction of a subsequential limit of \textup{\hlink{cont:C3}{(C3)}}, with $H\ge0$ self-adjoint and $H\Omega=0$. Then, with $E_H$ the spectral measure of $H$:
\textup{(a)} $\Spec(H)\subset\{0\}\cup[m_A,\infty)$, so $(0,m_A)\subset\rho(H)$; equivalently $E_H((0,m_A))=0$ and $\mathbf 1=E_H(\{0\})+E_H([m_A,\infty))$; \textup{(b)} $\ker H=\C\Omega$, so $E_H(\{0\})=|\Omega\rangle\langle\Omega|$ and $E_H([m_A,\infty))=\mathbf 1-|\Omega\rangle\langle\Omega|$, and the mixture of \textup{\hlink{cont:C4}{(C4)}} has one component; \textup{(c)} using in addition \textup{\hlink{cont:C4}{(C4)}} and \textup{\hlink{cont:C5}{(C5)}}, there are test functions $g$ supported in $\{x_0>0\}$ with $\Theta(g)\Omega\ne0$ and $\langle\Omega,\Theta(g)\Omega\rangle=0$, and for each such $g$ the spectral measure $\mu_\psi=\langle\psi,E_H(\cdot)\psi\rangle$ of $\psi=\Theta(g)\Omega$ satisfies $\mu_\psi((-\infty,m_A))=0$. More generally, for every $\psi\in\mathcal H$ the vector $P_\perp\psi$, with $P_\perp=\mathbf 1-|\Omega\rangle\langle\Omega|=E_H([m_A,\infty))$, has spectral measure supported in $[m_A,\infty)$.
\end{proposition}
\begin{proof}
Let $P$ be a polynomial in smeared fields supported in $\{x_0\ge\delta\}$ and $\psi_P$ its vector in the transfer-matrix space at spacing $a_n$, time extent infinite. With $\psi^\perp=\psi_P-\langle\Omega_0,\psi_P\rangle\Omega_0$ and $\|T|_{\Omega_0^\perp}\|\le e^{-m_Aa_n}$,
\begin{equation}\label{eq:RPdecay}
\langle\Theta P\cdot\tau_tP\rangle_n-|\langle P\rangle_n|^2=\langle\psi^\perp,T^{t/a_n}\psi^\perp\rangle\le e^{-m_At}\big(\langle\Theta P\cdot P\rangle_n-|\langle P\rangle_n|^2\big),\qquad t\in a_n\mathbb N .
\end{equation}
Only the reflection-positive norm enters, so \eqref{eq:RPdecay} is uniform in the torus, passes to the spatial limit, and by \textup{\hlink{def:OL}{(OL)}} to $n\to\infty$ for dyadic $t$; by continuity of $t\mapsto e^{-tH}$, for all $t\ge0$:
$\langle\psi,e^{-tH}\psi\rangle-|\langle\Omega,\psi\rangle|^2\le e^{-m_At}(\|\psi\|^2-|\langle\Omega,\psi\rangle|^2)$ on a dense set. Lemma~\ref{lem:gap} applied to $e^{-sH}$ gives (a). No convergence of $H_{a_n}$ to $H$, in norm or resolvent sense, is used. The bound is carried by the Schwinger functions and recovered for the reconstructed $H$ from the spectral measures of a dense set. For (b), the spectral measure satisfies $\mu_\psi(\{0\})=\lim_t\langle\psi,e^{-tH}\psi\rangle=|\langle\Omega,\psi\rangle|^2$, so $\mathbf 1_{\{0\}}(H)=|\Omega\rangle\langle\Omega|$; truncated correlations vanish as $t\to\infty$, a clustering state is extremal among invariant states, and $\pi$ is a point mass. For (c), $S_{\Theta\Theta}(r)\ne0$ for small $r$ by \textup{\hlink{cont:C5}{(C5)}}; Euclidean invariance \textup{\hlink{cont:C4}{(C4)}} and a partition of unity give $f,g$ separated by $x_0=0$ with $S_2(f,g)\ne0$, so $\Theta(g)\Omega\ne0$, it is orthogonal to $\Omega$, and (a) applies.
\end{proof}

\begin{remark}[Audit of the continuum statements]\label{rem:OLaudit}
\textup{(i)} \emph{Two orders of limits.} \textup{\hlink{cont:C1}{(C1)}} and \textup{\hlink{cont:C3}{(C3)}} take $a_n\to0$ at fixed volume and then $L\to\infty$. Proposition~\ref{prop:contgap} derives its bound at fixed $a_n$, in infinite time extent and infinite spatial volume, and only then lets $n\to\infty$. \textup{\hlink{def:OL}{(OL)}} is the statement that the second order produces the Schwinger functions of the first. It is not implied by \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}}, and without it Proposition~\ref{prop:contgap} gives isolation for a theory that need not coincide with the one of \textup{\hlink{cont:C3}{(C3)}}. This is why Theorem~\ref{thm:main}(i) lists \textup{\hlink{def:OL}{(OL)}} among its hypotheses.

\textup{(ii)} \emph{Subsequences.} Both orders are subsequential. Proposition~\ref{prop:uniqueA} gives $|\mathcal G_a|=1$ at each spacing under its hypotheses; uniqueness in the continuum (Definition~\ref{def:unique}) is not established, so ``the limit'' in Theorem~\ref{thm:main} means a subsequential limit.

\textup{(iii)} \emph{Schwinger functions versus a measure.} \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} give Schwinger functions at non-coinciding points, for each component of \textup{\hlink{cont:C4}{(C4)}}. A probability measure in the sense of Definition~\ref{def:contmeasure} is established here only on the finite space of flux sectors (Theorem~\ref{thm:fluxmeasure}). Proposition~\ref{prop:tight} would give a measure on distributional fields from \eqref{eq:L1diag}, but \eqref{eq:L1diag} fails for the trace anomaly $\Theta$ itself. By \textup{\hlink{cont:C5}{(C5)}}, $S_{\Theta\Theta}(r)\sim r^{-8}\log^{-2}(1/r)$, a positive kernel that is not locally integrable in four dimensions, so $\langle\Theta(f)^2\rangle=\infty$ for $f\ge0$, $f\ne0$; equivalently, the Källén--Lehmann density of Remark~\ref{rem:spectral} grows like $\mu^4$. A measure on distributional fields therefore needs a less singular field, for instance a smoothed or gradient-flowed composite, or bounded holonomy variables on regular loops; none of these is constructed here.
\end{remark}

\begin{proposition}[\textup{\hlink{def:OL}{(OL)}} from uniform boundary influence]\label{prop:OLfromBI}
Let $F$ be a product of the local observables of \textup{\hlink{cont:C1}{(C1)}} with physical support $K$, and let $(a_n)$ be the sequence of \textup{\hlink{cont:C1}{(C1)}}. Write $\mu^{(n)}_{B,\eta}$ for the Wilson measure at spacing $a_n$ on a box $B\supset K$ with boundary configuration $\eta$. Suppose
\[
\textup{(BI)}\qquad\sup_n\ \sup_{\eta,\eta'}\big|\mu^{(n)}_{B,\eta}(F)-\mu^{(n)}_{B,\eta'}(F)\big|\le C_Fe^{-\mu R},\qquad R=\dist(K,\partial B),
\]
with $C_F,\mu>0$ independent of $n$ and $B$. Then for every $n$ the limit $S_{a_n,\infty}(F)$ of $S_{a_n,T,L}(F)$ as $T,L\to\infty$ exists, in either order, and $|S_{a_n,T,L}(F)-S_{a_n,\infty}(F)|\le C_Fe^{-\mu(\min(T,L)/2-\operatorname{diam}K)}$ uniformly in $n$. Consequently $\lim_nS_{a_n,\infty}(F)$ and $\lim_{L\to\infty}\lim_nS_{a_n,L}(F)$ both exist and are equal. If this holds for every $F$ entering Proposition~\ref{prop:contgap}, then \textup{\hlink{def:OL}{(OL)}} holds.
\end{proposition}
\begin{proof}
Let $B$ be the box of physical radius $\frac12\min(T,L)$ about $K$. The periodic Wilson measure on the torus $T\times L^3$, conditioned on the links outside $B$, is $\mu^{(n)}_{B,\eta}$ with $\eta$ the outside configuration, since no plaquette meeting $B$ wraps the torus. The same holds for any infinite-volume Gibbs measure. So any two of these quantities are averages of $\mu^{(n)}_{B,\eta}(F)$ over $\eta$, and differ by at most $C_Fe^{-\mu(\min(T,L)/2-\operatorname{diam}K)}$ by \textup{(BI)}. This gives the Cauchy property, the limit and the rate, all uniform in $n$. Set $s_n(L)=S_{a_n,L}(F)$ and $s(L)=\lim_ns_n(L)$, which exists by \textup{\hlink{cont:C1}{(C1)}}. Then $|s(L)-s(L')|\le\limsup_n|s_n(L)-s_n(L')|\le2\varepsilon(L_0)$ for $L,L'\ge L_0$, so $s(L)\to s(\infty)$; and $|s_n(\infty)-s(\infty)|\le|s_n(\infty)-s_n(L)|+|s_n(L)-s(L)|+|s(L)-s(\infty)|$, which is small for $L$ and then $n$ large. This is the Moore--Osgood interchange of limits.
\end{proof}
\begin{remark}[Where \textup{(BI)} stands]\label{rem:BI}
\textup{(i)} \textup{(BI)} is a boundary-influence (strong-mixing) bound. The clustering \textup{(Clus)} of Theorem~\ref{w:thm:PIgap} is a covariance bound (weak mixing). In dimension $d\ge3$ the second does not imply the first in general, so \textup{\hlink{def:OL}{(OL)}} is not a consequence of \textup{(Clus)} alone.

\textup{(ii)} For bounded gauge-invariant block observables, the argument of Proposition~\ref{prop:uniqueA} gives \textup{(BI)} once made quantitative. Under $\alpha_m(\Phi^{\mathrm{ref}}_a)<1$, Dobrushin's comparison theorem bounds the boundary influence on the block marginal by $(1-\alpha_m)^{-1}\sum_{x\in K,\,y}e^{-m\,d(x,y)}b_y$, where $b_y$ is the single-site discrepancy of the two block specifications at $y$. The uniform form of \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}(iii) carries the bound to $F$ at a cost $C_{\mathrm q}|A|\|F\|e^{-\kappa_{\mathrm q}R}$. This needs $b_y\le Ce^{-\kappa\,d(y,\partial B)}$, i.e.\ that the block interaction in $B$ depends on the boundary configuration only through terms that decay exponentially away from $\partial B$. The proof of Proposition~\ref{prop:uniqueA} uses this when it takes the block marginals of all elements of $\mathcal G_a$ to be Gibbs for one interaction. So it should be read as part of \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}(i) in its uniform form.

\textup{(iii)} The observables of \textup{\hlink{cont:C1}{(C1)}} are renormalized local fields, whose sup norms diverge as $a\to0$. For them \textup{(ii)} does not give \textup{(BI)} with constants uniform in $n$, and \textup{(BI)} remains an input. Proposition~\ref{prop:BIren} below reduces it to the renormalized quasi-locality \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}}. On route \textup{(P)}, \textup{\hlink{def:OL}{(OL)}} therefore reduces to \textup{(BI)} for the observables of Proposition~\ref{prop:contgap}. It is supplied by the route's own hypotheses for bounded block observables, and it is open for the renormalized fields of \textup{\hlink{cont:C1}{(C1)}}.
\end{remark}

\paragraph{Boundary influence for renormalized fields.} Remark~\ref{rem:BI}(iii) locates the obstruction in the sup norm. A renormalized field $O_a=Z(a)(\sigma-c(a))$ has $\|O_a\|_\infty\to\infty$, so any bound of the form $C\|F\|_\infty e^{-\mu R}$ fails uniformly in $a$. Boundary influence is, however, controlled by the \emph{oscillation of the conditional mean} of $F$ given the block variables, not by the size of $F$. Write $V=(V_x)$ for the block variables at $\ell=a_{\mathrm{ref}}$ in a box $B$, $\nu^{B,\eta}$ for their law under $\mu_{B,\eta}$, $f_F^{B,\eta}(V)=\E_{B,\eta}[F\mid V]$, and $\delta_x(f)=\sup\{|f(V)-f(V')|:V=V'\text{ off }x\}$. Distances are in block units.

\begin{hypothesis}[\textup{(QL$_{\mathrm R}$)} and \textup{(BL)}]\label{hyp:QLR}
Let $\mathcal F$ be a class of observables with physical supports $K_F$. There are $\kappa_{\mathrm q},\kappa_{\mathrm b}>0$, $C_{\mathrm b}$ and constants $C_F$ such that for all $a\le a_0$, all boxes $B\supset K_F$ and all fine boundary conditions $\eta,\eta'$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0pt]
\item \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}}: $\delta_x(f_F^{B,\eta})\le C_Fe^{-\kappa_{\mathrm q}d(x,K_F)}$ for every block $x$, and $\sup_V|f_F^{B,\eta}(V)-f_F^{B,\eta'}(V)|\le C_Fe^{-\kappa_{\mathrm q}d(K_F,\partial B)}$;
\item \textup{(BL)}: $\nu^{B,\eta}$ is Gibbs for an interaction $\Phi^{B,\eta}$ with $\alpha_m(\Phi^{B,\eta})\le1-\delta$, and the single-block specifications satisfy $b_y:=\sup_\omega\|\gamma^{\eta}_y(\cdot\mid\omega)-\gamma^{\eta'}_y(\cdot\mid\omega)\|_{\mathrm{TV}}\le C_{\mathrm b}e^{-\kappa_{\mathrm b}d(y,\partial B)}$.
\end{enumerate}
\end{hypothesis}
For bounded block observables, (i) is the uniform form of \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}(iii) with $C_F\propto\|F\|_\infty$. (ii) is the boundary-locality clause of Remark~\ref{rem:BI}(ii), with the Dobrushin bound of Theorem~\ref{thm:uvclose}. The content of \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} for renormalized fields is that $C_F$ is bounded in the renormalized normalization: the conditional mean of $O_a$ given the block field has bounded oscillation even though $O_a$ itself does not.

\begin{proposition}[\textup{(BI)} from \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} and \textup{(BL)}]\label{prop:BIren}
Under Hypothesis~\ref{hyp:QLR}, for every $F\in\mathcal F$, $a\le a_0$, box $B$ and boundary conditions $\eta,\eta'$,
\[
\big|\mu_{B,\eta}(F)-\mu_{B,\eta'}(F)\big|\le C_F\Big(1+\frac{C_{\mathrm b}\,|K_F|_\ell\,S_{\kappa_{\mathrm q}}S_m}{\delta}\Big)e^{-\mu_0R/2},\qquad\mu_0=\min(\kappa_{\mathrm q},m,\kappa_{\mathrm b}),
\]
with $R=d(K_F,\partial B)$, $|K_F|_\ell$ the number of blocks meeting $K_F$, and $S_\kappa=\sup_x\sum_ye^{-\kappa d(x,y)/2}$. Hence \textup{(BI)} holds for $\mathcal F$ at physical rate $\mu_0/(2\ell)$, and by Proposition~\ref{prop:OLfromBI}, \textup{\hlink{def:OL}{(OL)}} holds for the correlations of $\mathcal F$.
\end{proposition}
\begin{proof}
Write $\mu_{B,\eta}(F)=\int f^{B,\eta}_F\,d\nu^{B,\eta}$ and split
\[
\mu_{B,\eta}(F)-\mu_{B,\eta'}(F)=\int f^{B,\eta}_F\,d(\nu^{B,\eta}-\nu^{B,\eta'})+\int(f^{B,\eta}_F-f^{B,\eta'}_F)\,d\nu^{B,\eta'} .
\]
The second term is at most $C_Fe^{-\kappa_{\mathrm q}R}$ by (i). For the first, the Dobrushin matrix of $\gamma^\eta$ satisfies $C_{xy}\le\frac12\sum_{X\ni x,y}\delta(\Phi^{B,\eta}_X)$, so $\sup_x\sum_yC_{xy}e^{md(x,y)}\le\alpha_m(\Phi^{B,\eta})\le1-\delta$ \cite[Ch.~8]{Geo11}. The weight $e^{md}$ is submultiplicative, so $D=\sum_kC^k$ satisfies $D_{xy}\le\delta^{-1}e^{-md(x,y)}$. Dobrushin's comparison theorem \cite{Dob68}, \cite[Ch.~8]{Geo11} gives
\[
\Big|\int f\,d(\nu^{B,\eta}-\nu^{B,\eta'})\Big|\le\sum_{x,y}\delta_x(f)\,D_{xy}\,b_y\le\frac{C_FC_{\mathrm b}}\delta\sum_{x,y}e^{-\kappa_{\mathrm q}d(x,K_F)-md(x,y)-\kappa_{\mathrm b}d(y,\partial B)} .
\]
Since $R\le d(x,K_F)+d(x,y)+d(y,\partial B)$ and each rate is at least $\mu_0$, the exponent is at most $-\frac{\mu_0}2R-\frac{\kappa_{\mathrm q}}2d(x,K_F)-\frac m2d(x,y)$. Summing over $y$, then over $x$, gives the factor $|K_F|_\ell S_{\kappa_{\mathrm q}}S_m$. No polynomial factor in $R$ appears.
\end{proof}

\begin{remark}[What is reduced, and why the gradient flow does not shortcut it]\label{rem:BIren}
\textup{(i)} Proposition~\ref{prop:BIren} reduces \textup{(BI)}, and with it \textup{\hlink{def:OL}{(OL)}}, to two statements at the reference scale. (BL) is part of route \textup{(P)}'s inputs. \hlink{hyp:QLR}{(QL$_{\mathrm R}$)} is a renormalized form of \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}(iii). For a product $F=\prod_iO_i(x_i)$ at non-coinciding points, (i) is needed for the product itself. That conditional mean differs from $\prod_if_{O_i}$ by conditional covariances, which \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}(ii) controls in the unrenormalized norm only.

\textup{(ii)} \emph{Gradient flow.} At flow time $t>0$, flowed densities are not bounded uniformly in $a$. The lattice energy density is $a^{-4}$ times a bounded function, and $t^2E$ has sup norm of order $t^2/a^4$; only its moments are finite. The flow is also not quasi-local in the sup norm at scale $\sqrt t$ by the available bounds. The flow equation has an $O(1)$ Lipschitz constant in lattice units, so the Picard bound on the influence of a link at lattice distance $n$ after lattice time $\tau=t/a^2$ is $(c\tau)^n/n!$. That is small only for $na\gg ct/a$, a physical range that diverges as $a\to0$; Gr\"onwall's bound grows like $e^{c\tau}$. Gaussian locality at scale $\sqrt t$ holds for the linearized flow around small fields, i.e.\ with high probability rather than for every configuration. So a flow route to \textup{(BI)} needs probabilistic quasi-locality and uniform moments, which are statements of the same kind as \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} and no weaker. \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} states the needed property directly for the fields of \textup{\hlink{cont:C1}{(C1)}}.

\textup{(iii)} \emph{Expected content.} In the small-field picture, $f_{O_a}(V)$ is a renormalized local functional of the smooth background determined by $V$, for instance $\E[\Theta_a\mid V]\approx\frac{\beta(g)}{2g^3}F^2_{\mathrm{bg}}$ plus a constant. Its oscillation in one block variable is then bounded and decays away from the support. This is an expectation, not a proof. \hlink{hyp:QLR}{(QL$_{\mathrm R}$)} is the precise open statement.

\textup{(iv)} \emph{An exact check in two dimensions.} In $d=2$ with free boundary conditions and axial gauge, the $n=(\ell/a)^2$ plaquettes of a block are i.i.d., and the block holonomy $V$ is their ordered product. $\E[\sigma_p\mid V]$ is then an explicit ratio of character sums, with $\osc_V\E[\sigma_p\mid V]$ taken over all $V$. Along the trajectory $\beta=\lambda n$ ($\lambda$ a fixed physical coupling, $\ell=1$):
\begin{center}\small
\begin{tabular}{rcccc}
\toprule
& \multicolumn{2}{c}{$\lambda=1$} & \multicolumn{2}{c}{$\lambda=1/4$}\\
$n$ & $U(1)$: $n^2\osc$ & $SU(2)$: $n^2\osc$ & $U(1)$: $n^2\osc$ & $SU(2)$: $n^2\osc$\\\midrule
$16$ & $4.925$ & $3.771$ & $4.518$ & $0.283$\\
$64$ & $4.934$ & $3.812$ & $4.615$ & $0.419$\\
$256$ & $4.935$ & $3.820$ & $4.646$ & $0.461$\\
$1024$ & $4.935$ & $3.822$ & $4.654$ & $0.472$\\\bottomrule
\end{tabular}
\end{center}
So the oscillation is $C(\lambda)(a/\ell)^4(1+o(1))$ for both groups, including the nonperturbative case $\lambda=1/4$, where windings of the holonomy contribute. For $U(1)$ at $\lambda=1$ the limit is $\pi^2/2$, the Gaussian value $\max_\varphi\varphi^2/(2n^2)\cdot n^2$. The renormalization of $F^2$ is $Z=\lambda n^2$ in these units, so $Z\cdot\osc$ is bounded and \hlink{hyp:QLR}{(QL$_{\mathrm R}$)}(i) holds for the single plaquette. In four dimensions the leading Gaussian order gives the same $(a/\ell)^4$, by dimensional analysis and because the Gaussian conditional covariance does not depend on $V$. Beyond it, two things are not controlled. One is the background dependence of the fluctuation determinant, whose leading logarithms should resum into $g(\ell)$, since $\Theta$ is renormalization-group invariant. The other is lattice-scale defects whose density depends on $V$. The second is where a Pugh--Teper-type exponent condition enters.

\textup{(v)} \emph{Oscillation over the whole coarse space, or moments.} In (iv) the oscillation is the supremum over all $V$, the full compact class space, including the cut locus, where the conditional law is a mixture of two branches. The four-dimensional Gaussian picture also suggests a bound over the whole space. A block holonomy with $O(1)$ angle is realized by a fine field whose curvature, $O(1)$ per block, is spread over $(\ell/a)^2$ plaquettes per plane. Each fine plaquette then has angle $O((a/\ell)^2)$, and $\sigma_p=O((a/\ell)^4)$, for every $V$. The large-field problem sits at the block scale, not at the fine scale. Proposition~\ref{prop:BIren} needs only an approximant, not the supremum itself. If $\tilde f$ satisfies the oscillation clause of \hlink{hyp:QLR}{(QL$_{\mathrm R}$)}(i), and $\sup_{B,\eta}\int|f^{B,\eta}_F-\tilde f|\,d\nu^{B,\eta}\le\varepsilon$, then the bound of the proposition holds for $\tilde f$, with an additional $2\varepsilon$. So bounded oscillation off a set of small $\nu^{B,\eta}$-measure, together with uniform first moments on that set, suffices. What it cannot be replaced by is a bound on moments of $F$ itself, which by Remark~\ref{rem:BI}(iii) diverge in the sup norm and are not the relevant quantity.
\end{remark}

\paragraph{Reduction B: boundary influence through the finite window.} Proposition~\ref{prop:BIren} asks for \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} at the block scale, where the coupling is of order one, and for \textup{(BL)} there. Both can be moved. \textup{(BL)} follows from the window data of Reduction~A (Corollary~\ref{cor:finitewindow}) once these are stated in boxes. \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} at $\ell_\diamond$ follows from \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} at the window entry $a_*$, where the coupling is $g_*$, by $K$ fibre steps whose constants do not depend on $a$. Throughout, the window is that of Hypothesis~\ref{hyp:WS}: levels $k=0,\dots,K$ with block side $\ell_k=L^ka_*$, block fields $V^{(k)}$, and $V^{(k+1)}$ a local function of $V^{(k)}$. Distances are physical, in units of $a_*$, between block centres. In a box $B$ with fine boundary condition $\eta$ write $\Phi^{B,\eta}_k$ for the effective interaction of $V^{(k)}$, $\pi^{B,\eta}_{k,W}$ for the conditional law of $V^{(k)}$ given $V^{(k+1)}=W$, and $f^{B,\eta}_k=\E_{B,\eta}[F\mid V^{(k)}]$. Since $V^{(k+1)}$ is a function of $V^{(k)}$, the tower property gives
\begin{equation}\label{eq:tower}
f^{B,\eta}_{k+1}(W)=\pi^{B,\eta}_{k,W}\big(f^{B,\eta}_k\big).
\end{equation}

\begin{hypothesis}[Box window and fibre steps]\label{hyp:boxwindow}
Fix the window data $(\mathcal S,B_k,\varepsilon_k,\gamma)$ of Hypothesis~\ref{hyp:WS} and \textup{(F)} with margin $\delta$, and let $r_{\mathcal S}$ be the largest diameter of a shape in $\mathcal S$. There are $\kappa,\kappa_{\mathrm b}>0$ and constants $A,C_{\mathrm e},\beta_K$ such that, uniformly in $a\le a_0$, boxes $B$ and boundary conditions $\eta,\eta'$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0pt]
\item \textup{(P$_0^\partial$), (WS$_k^\partial$)}: the statements \textup{\hlink{uv:P0}{(P$_0$)}} and \textup{\hlink{hyp:WS}{(WS$_k$)}} hold for the box interactions $\Phi^{B,\eta}_k$, and the boundary discrepancy $\Delta=\Phi^{B,\eta}_K-\Phi^{B,\eta'}_K$ satisfies $\sum_{X\ni y}\|\Delta_X\|_\infty\le\beta_Ke^{-\kappa_{\mathrm b}d(y,\partial B)}$ for every block $y$ at level $K$;
\item \textup{(FM$_k$)}, $0\le k<K$: there are matrices $D^{(k)}_{xy}\ge0$, with $x$ a block at level $k+1$ and $y$ a block at level $k$, satisfying $\sup_x\sum_yD^{(k)}_{xy}e^{\kappa d(x,y)}\le A$, such that for every bounded function $g$ of $V^{(k)}$
\[
\delta_x\big(W\mapsto\pi^{B,\eta}_{k,W}(g)\big)\le\sum_yD^{(k)}_{xy}\,\delta_y(g),\qquad\sup_W\big|\pi^{B,\eta}_{k,W}(g)-\pi^{B,\eta'}_{k,W}(g)\big|\le C_{\mathrm e}\sum_y\delta_y(g)\,e^{-\kappa d(y,\partial B)} .
\]
\end{enumerate}
\end{hypothesis}

\noindent The entry statement is \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} of Hypothesis~\ref{hyp:QLR}(i) with the block scale replaced by $a_*$:
\begin{quote}
\textup{(Q$_*$)} $\delta_x(f^{B,\eta}_0)\le C_Fe^{-\kappa d(x,K_F)}$ for every block $x$ at level $0$, and $\sup|f^{B,\eta}_0-f^{B,\eta'}_0|\le C_Fe^{-\kappa d(K_F,\partial B)}$, uniformly in $a\le a_0$, $B$, $\eta,\eta'$.
\end{quote}

\begin{lemma}[Weighted stability]\label{lem:dobstabm}
For $\Phi=A_c+R$ and $0\le m\le\gamma$, the weighted row sum $\alpha_m(\Phi)=\sup_x\sum_{y\ne x}C_{xy}(\Phi)e^{md(x,y)}$ satisfies
\[
\alpha_m(A_c+R)\le e^{mr_{\mathcal S}}\cdot\tfrac12\big(3e^{2\varepsilon}-1\big)\bar\alpha(c)+2\|R\|_{\sharp,m}\,e^{4\varepsilon},\qquad\varepsilon=\|R\|_{\sharp,0}.
\]
In particular, under \textup{(F)}, every $\Phi=A_c+R$ with $c\in B_K$ and $\|R\|_{\sharp,\gamma}\le\varepsilon_K$ has $\alpha_m(\Phi)\le1-\delta/2$ for $0<m\le m_\delta:=\min\big(\gamma,\ r_{\mathcal S}^{-1}\log\frac{1-\delta/2}{1-\delta}\big)$.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:dobstab} bounds each entry: $C_{xy}(A_c+R)\le\frac12(3e^{2\varepsilon}-1)C_{xy}(A_c)+2s_ye^{4\varepsilon}$, $s_y=\sum_{X\ni x,y}\|R_X\|_\infty$. Multiply by $e^{md(x,y)}$ and sum over $y$. $C_{xy}(A_c)=0$ for $d(x,y)>r_{\mathcal S}$, and $\sum_yC_{xy}(A_c)\le\bar\alpha(c)$, so the first part is at most $e^{mr_{\mathcal S}}\frac12(3e^{2\varepsilon}-1)\bar\alpha(c)$. For the second, $e^{md(x,y)}\le e^{m\operatorname{diam}X}$ for $X\ni x,y$, so $\sum_ys_ye^{md(x,y)}\le\sum_{X\ni x}|X|\,\|R_X\|_\infty e^{m\operatorname{diam}X}\le\|R\|_{\sharp,m}$. For the last claim use $\|R\|_{\sharp,0}\le\|R\|_{\sharp,m}\le\|R\|_{\sharp,\gamma}\le\varepsilon_K$ and \textup{(F)}: the bound is at most $e^{mr_{\mathcal S}}(1-\delta)\le1-\delta/2$.
\end{proof}

\begin{theorem}[Reduction B: \textup{\hlink{def:OL}{(OL)}} from the window]\label{thm:reductionB}
Let $F$ have physical support $K_F$, and assume Hypothesis~\ref{hyp:boxwindow} and \textup{(Q$_*$)}. Then, for all $a\le a_0$, boxes $B$ and $\eta,\eta'$, Hypothesis~\ref{hyp:QLR} holds at the block scale $\ell_\diamond=\ell_K$, with distances in units of $a_*$ and
\fitd{\kappa_{\mathrm q}=\kappa/2,\qquad C'_F=C_FA^K\big(1+KC_{\mathrm e}S_\kappa(K_F)\big),\qquad m=m_\delta,\qquad\delta_{\mathrm{BL}}=\delta/2,\qquad C_{\mathrm b}=\tfrac12\big(e^{2\beta_K}-1\big),}
where $S_\kappa(K)=\sup_{k\le K}\sum_{y\text{ at level }k}e^{-\kappa d(y,K)/2}$, which is finite and independent of $a$. Consequently, by Proposition~\ref{prop:BIren}, \textup{(BI)} holds for $F$ at a physical rate independent of $a$, and by Proposition~\ref{prop:OLfromBI}, \textup{\hlink{def:OL}{(OL)}} holds for the correlations of every such $F$.
\end{theorem}
\begin{proof}
\emph{\textup{(BL)}.} By (i) and the induction of Corollary~\ref{cor:finitewindow}, run in the box, $\Phi^{B,\eta}_K=A_{c_K}+R_K$ with $c_K\in B_K$ and $\|R_K\|_{\sharp,\gamma}\le\varepsilon_K$, and the block marginal $\nu^{B,\eta}$ is Gibbs for it, since \textup{\hlink{hyp:WS}{(WS$_k$)}} includes Gibbsianness of the image. Lemma~\ref{lem:dobstabm} gives $\alpha_m\le1-\delta/2$ for $m\le m_\delta$. For the boundary clause, $\gamma^\eta_y$ is the tilt of $\gamma^{\eta'}_y$ by $-\Delta_y=-\sum_{X\ni y}\Delta_X$, whose oscillation is at most $2\sum_{X\ni y}\|\Delta_X\|_\infty$. By (a) in the proof of Lemma~\ref{lem:dobstab}, $b_y\le\frac12(e^{2\beta_Ke^{-\kappa_{\mathrm b}d(y,\partial B)}}-1)\le\frac12(e^{2\beta_K}-1)e^{-\kappa_{\mathrm b}d(y,\partial B)}$, using $e^{ts}-1\le s(e^t-1)$ for $s\in[0,1]$.

\emph{\textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}}: oscillation.} Suppose $\delta_y(f_k)\le C_ke^{-\kappa d(y,K_F)}$ at level $k$, for both $\eta$ and $\eta'$. By \eqref{eq:tower} and (FM$_k$), for a block $x$ at level $k+1$, using $d(y,K_F)\ge d(x,K_F)-d(x,y)$,
\[
\delta_x(f_{k+1})\le\sum_yD^{(k)}_{xy}C_ke^{-\kappa d(y,K_F)}\le C_ke^{-\kappa d(x,K_F)}\sum_yD^{(k)}_{xy}e^{\kappa d(x,y)}\le AC_ke^{-\kappa d(x,K_F)} .
\]
With $C_0=C_F$ from \textup{(Q$_*$)}, $C_k\le C_FA^k$.

\emph{\textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}}: boundary.} Let $s_k=\sup|f^{B,\eta}_k-f^{B,\eta'}_k|$ and $R=d(K_F,\partial B)$. By \eqref{eq:tower},
\[
f^{B,\eta}_{k+1}-f^{B,\eta'}_{k+1}=\pi^{B,\eta}_{k,W}\big(f^{B,\eta}_k-f^{B,\eta'}_k\big)+\big(\pi^{B,\eta}_{k,W}-\pi^{B,\eta'}_{k,W}\big)\big(f^{B,\eta'}_k\big),
\]
so by the second clause of (FM$_k$),
\[
s_{k+1}\le s_k+C_{\mathrm e}C_k\sum_ye^{-\kappa(d(y,K_F)+d(y,\partial B))}\le s_k+C_{\mathrm e}C_FA^kS_\kappa(K_F)\,e^{-\kappa R/2},
\]
since $d(y,K_F)+d(y,\partial B)\ge R$ gives $\kappa(d(y,K_F)+d(y,\partial B))\ge\frac\kappa2R+\frac\kappa2d(y,K_F)$. With $s_0\le C_Fe^{-\kappa R}$, $s_K\le C_F(1+KC_{\mathrm e}S_\kappa(K_F))A^Ke^{-\kappa R/2}$, using $A\ge1$ without loss. Every block at level $k\ge0$ has side at least $a_*$, which is a fixed physical length, so $S_\kappa(K_F)$ does not depend on $a$.

Both clauses of Hypothesis~\ref{hyp:QLR}(i) hold at $\ell_K$ with the stated constants, and (ii) holds by the first step. Propositions~\ref{prop:BIren} and~\ref{prop:OLfromBI} finish the proof.
\end{proof}

\begin{remark}[What Reduction B exchanges]\label{rem:reductionB}
\textup{(i)} \emph{What is removed.} Theorem~\ref{thm:reductionB} removes the order-one coupling from \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}}. The crossover enters only through finitely many statements about block variables at physical scales between $a_*$ and $\ell_\diamond$: the box form of the window steps of Reduction~A, and $K$ fibre-mixing bounds. None of them involves a fine field, a renormalized normalization $Z(a)$, or a sup norm that diverges as $a\to0$. So the window part of \textup{(BI)} is of the same kind as Reduction~A, a finite list of uniform estimates, and the two reductions share their data $(\mathcal S,B_k,\varepsilon_k,\gamma)$.

\textup{(ii)} \emph{Where \textup{(FM$_k$)} comes from.} \textup{(FM$_k$)} is the conclusion of Dobrushin's comparison theorem for the fibre specification over a level-$(k+1)$ configuration $W$, in the fixed fibre coordinates of Proposition~\ref{w:prop:fibercoord}. If that specification has weighted Dobrushin constant at most $1-\delta_{\mathrm f}$, and a change of $W$ at $x$ changes the chart and the fibre specification only within distance $r_0$ of $x$, then the first clause holds with $D^{(k)}_{xy}$ at most the chart spreading plus $\delta_{\mathrm f}^{-1}\sum_{z:\,d(z,x)\le r_0}e^{-m d(y,z)}$. This is the argument of Proposition~\ref{prop:quasiloc}. There its constant contained $\|G_c\|_\infty=O(\beta(a))$, because the fibre variables were fine links. Here the fibre variables are level-$k$ block variables and the fibre specification is that of $\Phi^{B,\eta}_k=A_c+R$, so the constants depend only on the window data. A fibre Dobrushin condition at coupling of order one is the reduced cell condition \textup{(BFS$_m$)} of Definition~\ref{def:BFS} posed between two window levels. It is not implied by \textup{(F)}, which bounds the unconditional block specification at the last level only, and it is not proved.

\textup{(iii)} \emph{What is left.} The remaining input specific to renormalized fields is \textup{(Q$_*$)}. It is quasi-locality of the conditional mean of $F$ given the block field at $a_*$, where the running coupling is $g_*$. This is a statement inside the ultraviolet segment, where convergent multiscale expansions are available. It is the composite-operator counterpart of the bounds of Hypothesis~\ref{hyp:BR}: an expansion for $\E[F\mid V^{(0)}]$, with $F$ renormalized, uniform in the background $V^{(0)}$ and in $a$. The mechanism \textup{\hlink{cont:C2}{(C2)}} controls effective actions along the trajectory, not conditional means of renormalized composites, so \textup{(Q$_*$)} is not supplied by the cited construction as stated. The two-dimensional computation of Remark~\ref{rem:BIren}(iv) is \textup{(Q$_*$)} for the plaquette, with all scales in the asymptotically free regime. By Remark~\ref{rem:BIren}(v), bounded oscillation off a set of small $\nu$-measure suffices, so large backgrounds $V^{(0)}$, which have small probability at coupling $g_*$, need not be controlled pointwise.

\textup{(iv)} \emph{Constants.} The window costs the factor $A^K(1+KC_{\mathrm e}S_\kappa)$ in $C_F$ and halves the rate. Both are independent of $a$ because $K$ is fixed. The crude bound $A\ge1$ per step ignores the averaging that makes oscillations contract in the asymptotically free regime (by $L^{-4}$ per step for $F^2$ in Remark~\ref{rem:BIren}(iv)). This is why the propagation is used only across the window, and the ultraviolet layers are left inside \textup{(Q$_*$)}.

\textup{(v)} \emph{Status.} Theorem~\ref{thm:reductionB} is an implication. With Corollary~\ref{cor:finitewindow} it gives the following accounting. On route \textup{(P)}, spectral isolation at each spacing and \textup{\hlink{def:OL}{(OL)}} for the renormalized fields need \textup{\hlink{led:UV}{(UV)}}, \textup{\hlink{led:CI}{(CI)}}, the box window data \textup{(P$_0^\partial$)}, \textup{(WS$_k^\partial$)}, \textup{(F)}, the $K$ fibre bounds \textup{(FM$_k$)}, and the weak-coupling statement \textup{(Q$_*$)}. Convergence \textup{(R3)} is used by neither. None of these inputs is proved here.
\end{remark}

\begin{definition}[Uniqueness of the infinite-volume limit]\label{def:unique}
For fixed $a$, $\mathcal G_a$ is the set of weak limits, on local gauge-invariant functions, of $\mu_{a,L,\eta}$ as $L\to\infty$ over all boundary conditions $\eta$ and twist sectors; $\mathcal G_a\ne\varnothing$ by compactness of $SU(N)$. \emph{Uniqueness at spacing $a$}: $|\mathcal G_a|=1$. \emph{Uniqueness in the continuum}: $S_n=\lim_{a\to0}\lim_{L\to\infty}\langle O_1(f_1)\cdots O_n(f_n)\rangle_{a,L}$ exists without subsequences. Uniqueness of the vacuum, Proposition~\ref{prop:contgap}(b), is weaker: it concerns one limit.
\end{definition}
\begin{proposition}[Uniqueness at each spacing]\label{prop:uniqueA}
Under the hypotheses of Theorem~\ref{thm:uvclose}, with \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}(iii) in its uniform form, $|\mathcal G_a|=1$ for $a\le a_0$.
\end{proposition}
\begin{proof}
Two elements $\mu,\mu'$ of $\mathcal G_a$ are Gibbs for the same specification. Their $a_{\mathrm{ref}}$-block marginals are Gibbs for $\Phi^{\mathrm{ref}}_a$, which satisfies Dobrushin's condition $\alpha_m<1$; by Dobrushin's uniqueness theorem \cite{Dob68} they coincide. For a local $F$, $\mu(F)=\int f_F\,d\nu=\mu'(F)$, where $f_F(V)=\lim\E_{L,\eta}[F\mid V]$ exists and is independent of $(L,\eta)$ by uniform quasi-locality (iii): the conditional expectations form a Cauchy family as the torus grows, with error $C_{\mathrm q}|A|\|F\|e^{-\kappa_{\mathrm q}R}$.
\end{proof}

\begin{definition}[Probability measure for the continuum theory]\label{def:contmeasure}
A Borel probability measure $\mu$ on a space $\mathsf X$ of gauge-invariant distributional fields, e.g.\ $\mathsf X=H^{-s}_{\mathrm{loc}}(\R^4)$ for a composite field, or conjugacy classes of holonomy assignments $C\mapsto W_C\in SU(N)/\Ad$ on a class of regular loops, with \textup{(a)} $\int\prod_iO_i(f_i)\,d\mu=S_n(f_1,\dots,f_n)$; \textup{(b)} Euclidean invariance and reflection positivity; \textup{(c)} $\mu=\lim_a(\iota_a)_*\mu_a$ weakly for an embedding $\iota_a$ of lattice configurations into $\mathsf X$.
\end{definition}

\begin{theorem}[The flux-sector measure exists in the continuum]\label{thm:fluxmeasure}
For $k\in\Z_N^3$ let $Z(k)$ be the partition function with twist $k_i$ on the $(0,i)$-plaquettes of one plane, and
\[
Z_e=N^{-3}\sum_{k}\omega^{-e\cdot k}Z(k),\qquad\nu_{a,L}(e)=\frac{Z_e}{\sum_{e'}Z_{e'}},\qquad e\in\Z_N^3,\ \omega=e^{2\pi i/N}.
\]
\textup{(i)} $\nu_{a,L}$ is a probability measure on $\Z_N^3$, and $\nu_{a,L}(e)=\Tr(P_eT^{n_0})/\Tr T^{n_0}$. \textup{(ii)} Its Fourier transform is $\hat\nu_{a,L}(k)=z(k):=Z(k)/Z(0)$, and $z(k)$ is unchanged by every blocking step. \textup{(iii)} Every sequence $a_n\to0$ has a subsequence along which $\nu_{a_n,L}\to\nu_L$; the limit is unique if the twist ratios converge, in particular if \textup{(R3)} holds for the twisted reference interactions. \textup{(iv)} As $L_0\to\infty$, $\nu_{a,L}(e)\le C e^{-L_0(E_e-E_0)}$; under Proposition~\ref{prop:fluxgap}, $\nu_{a,L}(e\ne0)\le Ce^{-L_0m_{\mathrm{SM}}/a_\diamond}$, and under \textup{(F)}, $\nu_{a,L}(e\ne0)\le Ce^{-\rho L_0L_3}$.
\end{theorem}
\begin{proof}
(i) Lemma~\ref{w:lem:eflux}: the twist in the $(0,i)$-plaquettes inserts the large gauge transformation, and $Z(k)=\sum_e\omega^{e\cdot k}\Tr(P_eT^{n_0})$; Fourier inversion on $\Z_N^3$ gives $Z_e=\Tr(P_eT^{n_0})\ge0$ since $P_eT^{n_0}\ge0$. (ii) $\sum_e\omega^{e\cdot k}\nu(e)=Z(k)/Z(0)$; invariance under blocking is Theorem~\ref{thm:exact}(i). (iii) $\Z_N^3$ is finite, so the simplex of probability measures on it is compact; convergence of all $z(k)$ is convergence of $\hat\nu$. (iv) $\Tr(P_eT^{n_0})\le\|P_eT\|^{n_0-2}\Tr T^2$ and $\Tr T^{n_0}\ge\|T\|^{n_0}$, as in the proof of Theorem~\ref{w:thm:rho2}.
\end{proof}
This is a continuum probability measure in the sense of Definition~\ref{def:contmeasure}, on the finite space of flux sectors. It needs no renormalization, because the twist ratios do not.

\begin{proposition}[Tightness of a composite field]\label{prop:tight}
Let $O_a=Z(a)\big(e_a-\langle e_a\rangle\big)$ be a renormalized composite field and $K\subset\R^4$ compact. Suppose
\begin{equation}\label{eq:L1diag}
\big|\langle O_a(f)O_a(g)\rangle\big|\le C_K\|f\|_{C^k}\|g\|_{C^k}\qquad(f,g\in C^\infty_c(K)),
\end{equation}
uniformly in $a$, including coinciding supports. Then $(\iota_a)_*\mu_a$, $\iota_a=O_a$, is tight in $H^{-s}(K)$ for every $s>k+4$.
\end{proposition}
\begin{proof}
For an orthonormal basis $(e_j)$ of $H^s_0(K)$, \linebreak $\E\|O_a\|^2_{H^{-s}}=\sum_j\E|O_a(e_j)|^2\le C_K\sum_j\|e_j\|^2_{C^k}$. For $t>k+2$, $H^t\hookrightarrow C^k$ in four dimensions, and $H^s_0(K)\hookrightarrow H^t$ is Hilbert--Schmidt when $s-t>2$; hence $\sum_j\|e_j\|_{C^k}^2\le C\|\iota\|_{\mathrm{HS}}^2<\infty$. Bounded second moments in $H^{-s}$ and compactness of $H^{-s}\hookrightarrow H^{-s'}$ for $s'>s$ give tightness by Prokhorov.
\end{proof}

\begin{remark}[Spectral weight from the short-distance law]\label{rem:spectral}
In the K\"all\'en--Lehmann form $S_2(x)=\int_0^\infty d\rho(\mu^2)\,\frac{\mu}{4\pi^2|x|}K_1(\mu|x|)$, $d\rho(\mu^2)\sim\kappa_s\mu^4d\mu^2$ gives, with $\int_0^\infty s^6K_1(s)\,ds=2^5\Gamma(3)\Gamma(4)=384$,
\[
S_2(x)\sim\frac{2\kappa_s}{4\pi^2|x|^8}\cdot384=\frac{192\,\kappa_s}{\pi^2}|x|^{-8},
\]
and conversely $c|x|^{-8}$ corresponds to $\rho([0,M^2])\sim\frac{\pi^2c}{576}M^6$. With $c=3\dim\mathfrak g/(\pi^4\log^2)$ from \textup{\hlink{cont:C5}{(C5)}}, $\kappa_s\simeq\dim\mathfrak g/(64\pi^2\log^2\mu)$. Under Proposition~\ref{prop:contgap}, $\rho$ is supported in $\{0\}\cup[m_A^2,\infty)$.
\end{remark}

\begin{lemma}[Stokes bound for the plaquette defect]\label{lem:stokesdefect}
Let $C$ be the boundary of a planar lattice rectangle with $R\times T$ plaquettes in a coordinate plane, $S$ the set of these $RT$ plaquettes, and $\sigma$ as in \eqref{w:eq:sigma}. For every configuration $U$ of $SU(N)$ link variables,
\[
\Big|1-\tfrac1N\Re\Tr U_C\Big|\;\le\;\sum_{p\in S}\|U_p-\mathbf 1\|\;\le\;\sum_{p\in S}\big(2N\,\sigma(U_p)\big)^{1/2},
\]
with $\|\cdot\|$ the operator norm. Hence for every probability measure $\mu$ on configurations, $1-\langle W(C)\rangle_\mu\le\sum_{p\in S}(2N\,\E_\mu\sigma(U_p))^{1/2}$, and if $\mu$ is invariant under the translations of the plane of $C$, then $1-\langle W(C)\rangle_\mu\le RT\,(2ND)^{1/2}$ with $D=\E_\mu\sigma(U_p)$.
\end{lemma}
\begin{proof}
Base $U_C$ at a corner. Inserting the $T-1$ interior rungs of each row and the $R-1$ interior rungs between rows as backtracking pairs writes $U_C$ as an ordered product of $RT$ factors $g_pU_p^{\pm1}g_p^{-1}$, $p\in S$, with $g_p$ the holonomy of a path from the corner (the lattice non-abelian Stokes theorem used in Lemma~\ref{w:lem:cone-stokes}). For unitaries $\|VW-\mathbf 1\|\le\|V-\mathbf 1\|+\|W-\mathbf 1\|$, and $\|gVg^{-1}-\mathbf 1\|=\|V^{-1}-\mathbf 1\|=\|V-\mathbf 1\|$; this gives the first inequality, after $|1-\frac1N\Re\Tr V|\le\frac1N|\Tr(\mathbf 1-V)|\le\|V-\mathbf 1\|$. For the second, $\|V-\mathbf 1\|^2\le\|V-\mathbf 1\|_F^2=\Tr(\mathbf 1-V)(\mathbf 1-V^*)=2N\sigma(V)$. The statements for $\mu$ follow by Jensen's inequality, $\E X^{1/2}\le(\E X)^{1/2}$.
\end{proof}

\begin{corollary}[A fixed physical loop bounded away from $1$ forces a plaquette defect]\label{cor:stokesdefect}
Let $\mu_n$ be translation-invariant measures at spacings $a_n$, let $C_n$ be the lattice rectangle with $\lfloor R/a_n\rfloor\times\lfloor T/a_n\rfloor$ plaquettes for fixed physical $R,T>0$, and suppose $|\langle W(C_n)\rangle_{\mu_n}|\le\rho<1$ for every $n$. Then, for every $n$,
\[
a_n^{-4}D_n\;\ge\;\frac{(1-\rho)^2}{2N\,R^2T^2},\qquad D_n=\E_{\mu_n}\sigma(U_p).
\]
The same holds with $U$ replaced by $\Psi_n(U)$ for any map $\Psi_n$ of link configurations commuting with the lattice translations, for instance a lattice gradient flow run for a fixed physical time: a uniform bound $|\langle W(C_n)\circ\Psi_n\rangle_{\mu_n}|\le\rho$ on the flowed loop gives $a_n^{-4}\E_{\mu_n}\sigma(\Psi_n(U)_p)\ge(1-\rho)^2/(2NR^2T^2)$.
\end{corollary}
\begin{proof}
$1-\langle W(C_n)\rangle\ge1-\rho$, and $|S_n|\le RT/a_n^2$; apply Lemma~\ref{lem:stokesdefect} to $\mu_n$, or to the image measure $(\Psi_n)_*\mu_n$, which is again translation invariant.
\end{proof}

\begin{remark}[What the Stokes bound gives, and what it does not]\label{rem:stokesdefect}
\textup{(i)} \emph{Status.} Lemma~\ref{lem:stokesdefect} holds at one fixed spacing for any measure. Corollary~\ref{cor:stokesdefect} is conditional on the uniform loop bound, which is an area-law input of the type of Theorem~\ref{thm:main}(ii), but stronger: it needs the perimeter and constant terms controlled uniformly in $n$ for one fixed rectangle, not only a lower bound on the asymptotic string tension. It is open along \textup{\hlink{cont:C1}{(C1)}}.

\textup{(ii)} \emph{Unflowed versus flowed.} For the unflowed plaquette, perturbation theory gives $D_n\asymp g_0(a_n)^2\asymp1/\log(a_n^{-1})$, so $a_n^{-4}D_n\to\infty$ is expected. The unflowed lower bound is then not informative, and an upper bound $\sup_na_n^{-4}D_n<\infty$ should not be adopted as a hypothesis along \textup{\hlink{cont:C1}{(C1)}}: it contradicts this behaviour. The informative statement is the flowed one, where $a_n^{-4}\E\sigma(\Psi_n(U)_p)$ is expected to have a finite positive limit proportional to the flowed action density. A flowed lower bound comes from a bound on the flowed loop, through Corollary~\ref{cor:stokesdefect}, and needs no comparison between flowed and unflowed defects.

\textup{(iii)} \emph{No converse.} The inequality is one-sided. A lower bound on $D_n$ does not bound $\langle W(C)\rangle$ away from $1$.

\textup{(iv)} \emph{Positive mean is not positive variance.} For $X\ge0$ with $\E X=Q$ and $\E X^2\le C_2$, the Paley--Zygmund inequality gives $\mathbb P(X>\theta Q)\ge(1-\theta)^2Q^2/C_2$. This is non-concentration at $0$, not a variance bound: $X\equiv Q$ satisfies it with $\Var X=0$. Likewise, a uniform bound on the off-site covariances fixes the susceptibility only up to a bounded error and does not bound it below, since those covariances may be negative.

\textup{(v)} \emph{Subsequential limits of loop functionals are free.} Wilson loops take values in $[-1,1]$. For any countable family of physical loops, a diagonal subsequence of $n$ makes every expectation converge. Such a formal limit carries no information by itself. The content lies in regularity in the loop, reflection positivity, clustering and non-degeneracy, which here come from the cited \textup{\hlink{cont:C3}{(C3)}}--\textup{\hlink{cont:C5}{(C5)}} or from the hypotheses of Theorem~\ref{thm:main}. Remark~\ref{rem:OLaudit}(iii) records that no measure on distributional fields is constructed.
\end{remark}

\subsection{Reconstruction in the block formulation}\label{w:sec:gap}

\subsubsection{Reflection positivity and the gap lemma}
Reflection positivity holds for the Wilson measure in planes through sites and through midpoints of links \cite{OS78}, and its transfer matrix satisfies $0\le T\le1$ \cite{Lus77}. For a general effective action it requires the form $A+\theta A-\sum_i(\theta C_i)C_i$, which effective actions with gauge fixing, background fields and large-field decompositions need not have. It is never needed for them: if blocks do not straddle the reflection plane and blocking commutes with the reflection, a coarse observable supported at positive times is a positive-time observable of the original measure. The physical Hilbert space is built from the untwisted Wilson measure and gauge-invariant observables; twists enter only as the operator insertions of Lemma~\ref{w:lem:trace}.

\begin{lemma}[Decay implies gap]\label{w:lem:gap}
Let $T$ be self-adjoint with $0\le T\le1$, $T\Omega=\Omega$, and $\mathcal D$ dense in $\Omega^\perp$. If $\langle\psi,T^n\psi\rangle\le C_\psi e^{-\mu n}$ for every $\psi\in\mathcal D$ and every $n$, then $\operatorname{spec}(T|_{\Omega^\perp})\subset[0,e^{-\mu}]$. In particular $\Omega$ is the unique invariant vector, and $-\log T$ has gap at least $\mu$.
\end{lemma}
\begin{proof}
Let $\mu_\psi$ be the spectral measure of $\psi$ and $\epsilon>0$. Then $(e^{-\mu}+\epsilon)^n\mu_\psi((e^{-\mu}+\epsilon,1])\le\int\lambda^nd\mu_\psi\le C_\psi e^{-\mu n}$, and letting $n\to\infty$ gives $\mu_\psi((e^{-\mu}+\epsilon,1])=0$. The bounded projection $E((e^{-\mu},1])$ annihilates $\mathcal D$, hence its closure.
\end{proof}
No assumption on intermediate spectrum is needed, and the spectrum may be continuous.

\subsubsection{Subsequential limits of spatially flowed Wilson-loop functionals}
Fix $a_1>0$ and the dyadic spacings $a_j=2^{-j}a_1$ with $\beta(a_j)$ on the trajectory, and for each $j$ an infinite-volume limit $\langle\cdot\rangle_j$ of periodic Wilson measures at spacing $a_j$, which exists by compactness and is reflection positive and invariant under lattice translations and the hypercubic group. A \emph{dyadic loop} is a closed lattice path on $2^{-J}a_1\Z^4$ for some $J$; it is a lattice loop for every $j\ge J$.

\begin{remark}[Bare loops have trivial limits]\label{w:rem:perimeter}
For a fixed physical loop $C$, perturbation theory gives $\langle W(C)\rangle\approx\exp(-c\,g_0^2|C|/a)$, with $g_0^2\asymp1/\log(1/a)$; the exponent diverges, so $\langle W(C)\rangle_a\to0$, and products of bare loops behave the same way. Wilson loops require multiplicative renormalization of their perimeter and cusp divergences \cite{Pol80,DV80}. Limits of bare-loop functionals are therefore expected to be trivial, and they cannot carry the continuum theory. The area law of Theorem~A is unaffected, because it concerns the physical string tension at each lattice spacing,
\[
\sigma_{\mathrm{phys}}(a)=\liminf_{A\to\infty}\frac{-\log|\langle W_R(C_A)\rangle_a|}{A}\ \ge\ \frac b{\ell^2},
\]
for any family of loops $C_A$ of area $A$ and perimeter $o(A)$, and perimeter terms do not change it.
\end{remark}

We therefore reconstruct from smeared loops. For a time slice, let $V^{(s)}$ be the lattice Wilson flow \cite{Lus10} of the three-dimensional Wilson action of the slice at flow time $s$, started at its spatial links. For a physical flow time $\tau>0$ and a dyadic loop $C$ in the slice, put $W^\tau_R(C)=d_R^{-1}\chi_R\big(V^{(\tau/a^2)}_C\big)$. The flow is gauge covariant, so $W^\tau_R(C)$ is a gauge-invariant function of the spatial links of one time slice with $|W^\tau_R(C)|\le1$. Its vector field at a link depends only on links within graph distance $1$, with a Lipschitz constant $K_N$ in lattice units. Let two flows start from data that agree within distance $R$ of $l$, and let $\delta_j(s)$ be the largest distance between their values at links at distance $j$ from $l$. Then $\delta_j(s)\le\delta_j(0)+K_N'\int_0^s\sum_{|j'-j|\le1}\delta_{j'}$, with $\delta_j(0)=0$ for $j<R$ and $\delta_j\le2\sqrt N$. Iterating $R$ times gives $\delta_0(s)\le2\sqrt N\,(3K_N's)^Re^{3K_N's}/R!$. Flowed loops are therefore quasi-local at each $a$. The bound is in lattice units, with $s=\tau/a^2$, so it is not uniform as $a\to0$. Only quasi-locality at each fixed $a$ is used below. Let $\cA^\tau$ be the algebra they generate, and $\cA^\tau_+$ its subalgebra at positive times. Flowed observables are finite to all orders of perturbation theory \cite{LW11}.

\begin{proposition}[Subsequential reflection-positive limits of spatially flowed Wilson-loop functionals]\label{w:prop:limits}
\textup{(a)} For each $\tau>0$ there is a subsequence along which $\langle F\rangle_j$ converges for every $F\in\cA^\tau$, and simultaneously for every bare dyadic loop product. The limit is reflection positive in every dyadic time hyperplane, and invariant under dyadic translations, the cubic group of the slices and time reflection.
\textup{(b)} Suppose the transfer matrices of the states $\langle\cdot\rangle_j$ satisfy $\|T_t|_{\Omega^\perp}\|\le e^{-mt}$ on the closure of the loop vectors, with $m$ independent of $a$, as under Theorem~A or (SM). Then in every limit of (a), the Osterwalder--Schrader reconstruction $\mathscr H^\tau$ from $\cA^\tau_+$ satisfies $\|T_t|_{\Omega^\perp}\|\le e^{-mt}$ for every dyadic $t$, and $\Omega$ is the unique invariant vector.
\end{proposition}
\begin{proof}
(a) Every element is bounded by $1$ and the generating families are countable, so a diagonal subsequence converges; reflection positivity is positivity of the matrices $(\langle\theta F_iF_k\rangle)$, a closed condition; the symmetries hold for each $j$ large. (b) At each $a$, a flowed loop is quasi-local, hence in the closure of the local gauge-invariant functions of its slice, which by \cite{Dur80} and Stone--Weierstrass lies in the closure of the loop vectors. The proof of Theorem~\ref{w:thm:gapclus}, (i)$\Rightarrow$(ii), uses only the separation of supports in time and the sup norms, so $|\Cov(\theta\bar F,\tau_tF)|\le e^{-mt}$ for every $F\in\cA^\tau_+$ of norm at most $1$ supported in a bounded time interval $[0,s]$, uniformly in $a$: $\theta F$ is supported in $[-s,0]$ and $\tau_tF$ in $[t,t+s]$, so they are separated by a slab of width $t$ in direction $0$. The bound passes to the limit, by (a) applied to the products $\theta\bar F\,\tau_tF\in\cA^\tau$. In the limit the $T_t$, $t$ dyadic, are commuting self-adjoint contractions with $T_sT_t=T_{s+t}$ \cite{OS78}, and $T_t=T_{t/2}^2\ge0$. The vectors of these $F$ are dense in $\mathscr H^\tau$, which is by construction the completion of $\cA^\tau_+$ modulo null vectors. So Lemma~\ref{w:lem:gap} applies to $T_{2^{-J}}$ for each $J$, and $\|T_t|_{\Omega^\perp}\|\le e^{-mt}$ on $\mathscr H^\tau$ for every dyadic $t$. This is a statement about $\mathscr H^\tau$ only: it does not assert $\mathscr H^\tau\ne\C\Omega$, which is the separate input \hlink{hyp:NT}{(NT$_\ell$)}, nor that the limit is independent of the subsequence.
\end{proof}

Proposition~\ref{w:prop:limits} is the full extent of the continuum statement proved in this paper: it gives subsequential, reflection-positive limits of bounded functionals, with a uniform gap whenever the lattice theories have one. It does not construct a quantum field theory. It does not show that the limit is nontrivial: the gap holds on $\Omega^\perp$, which could be small. A lower bound on flowed loops, or non-Gaussian connected correlations, is needed. Spatial flow also breaks the symmetry between time and space; a four-dimensional flow restores it but spoils the exact support of positive-time observables, which reflection positivity needs. Reconciling the two is part of the ultraviolet problem below.

\begin{corollary}[Mass gap and confinement modulo one physical-scale estimate]\label{w:cor:P1gap}
Assume \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}} at a physical block scale $\ell$, for the same activities, with constants $a_0,b,r,K$ independent of $a\le a_*$, the volume and the sources. Let $\langle\cdot\rangle$ be any limit as in Proposition~\ref{w:prop:limits}(a), and $\mathscr H^\tau$ its Osterwalder--Schrader reconstruction from $\cA^\tau_+$. Then:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{Gap.} $\|T_t|_{\Omega^\perp}\|\le e^{-bt/\ell}$ for every dyadic $t>0$, and $\Omega$ is the unique invariant vector in $\mathscr H^\tau$.
\item \emph{Confinement.} For every representation of nonzero $N$-ality and every planar dyadic loop bounding area $A$, the limiting Wilson loop satisfies $|\langle W_R(C)\rangle|\le r^{-1}a_0(K^2e^b)^{\bar n_C}e^{-(b/\ell^2)A}$, with $\bar n_C=\limsup_{a\to0}n_C$ and $n_C$ the number of blocks meeting $C$, so the string tension is at least $b/\ell^2$.
\item \emph{Electric flux.} At every spacing on the trajectory, $E_e-E_0\ge(b/\ell^2)L_3$ for $e\ne0$, so ${\rhoT}\ge b/\ell^2$ uniformly in $a$.
\end{enumerate}
\end{corollary}
\begin{proof}
Theorem~\ref{w:thm:A}(a)--(b) give the lattice gap $b/\ell$ uniformly in $a$ and the volume. Proposition~\ref{w:prop:limits}(b) passes it to $\mathscr H^\tau$, which gives (i). Theorem~\ref{w:thm:A}(c) holds uniformly in $a$ for bare dyadic loops, whose expectations converge along the subsequence of Proposition~\ref{w:prop:limits}(a); this gives (ii). (iii) is Theorem~\ref{w:thm:A}(d).
\end{proof}
\noindent What the corollary does not give.
\begin{itemize}[itemsep=0pt]
\item \textup{\hlink{w:hyp:P1}{(P1$'$)}} is the crossover estimate itself. It cannot hold with $\ell\propto a$ (Theorem~\ref{thm:Dposition}(ii)), and small-field control does not supply it (Remarks~\ref{rem:twistpos}(iv) and~\ref{rem:Dposition}).
\item \textup{\hlink{w:hyp:P2}{(P2)}} is exact for the bare action. What remains is that each renormalization step preserves it (Remark~\ref{w:rem:P2rest}).
\item The limit may be degenerate. The gap holds on $\Omega^\perp$, which may be small, and excluding the degenerate classes of Corollary~\ref{w:cor:classify} needs the nontriviality input \textup{\hlink{def:axiomC}{(I8)}}.
\item The gap is on the sector generated by flowed loops, not on a full Hilbert space of local fields. Spatial flow breaks $O(4)$. Identification with the cited construction \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} needs \textup{\hlink{def:OL}{(OL)}}.
\end{itemize}
So the paper proves mass gap and confinement on the flowed-loop sector of every subsequential continuum limit, modulo \textup{\hlink{w:hyp:P1}{(P1$'$)}} and the preservation of \textup{\hlink{w:hyp:P2}{(P2)}}. For a constructed theory on $\R^4$ they are a problem.

The limits of Proposition~\ref{w:prop:limits}(a) fall into three classes, and the hypothesis of part (b) removes one of them.
\begin{corollary}[Classification of the limits]\label{w:cor:classify}
Let $\langle\cdot\rangle$ be a limit as in Proposition~\ref{w:prop:limits}(a), $\mathscr H^\tau$ its reconstruction and $T_t$ its transfer matrices. Exactly one of the following holds:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item $\mathscr H^\tau=\C\Omega$; equivalently $\langle\theta\bar F\,F\rangle=|\langle F\rangle|^2$ for every $F\in\cA^\tau_+$;
\item $\mathscr H^\tau\ne\C\Omega$, and there is no $m>0$ with $\|T_t|_{\Omega^\perp}\|\le e^{-mt}$ for all dyadic $t$;
\item $\mathscr H^\tau\ne\C\Omega$, and $\|T_t|_{\Omega^\perp}\|\le e^{-mt}$ for some $m>0$ and all dyadic $t$.
\end{enumerate}
Under the hypothesis of Proposition~\ref{w:prop:limits}(b), class \textup{(b)} is empty. This holds in particular under the inputs of Theorem~\ref{thm:umbrella}(i), with $m=m_{\mathrm{SM}}/a_*$ (Theorem~\ref{w:thm:PIgap}). A limit whose flowed-loop covariances decay as a power of the time separation, as for a massless Gaussian field, lies in class \textup{(b)}.
\end{corollary}
\begin{proof}
$\mathscr H^\tau$ is the completion of $\cA^\tau_+$ modulo null vectors, with inner product $\langle\theta\bar F\,G\rangle$, and $\Omega$ is the class of $1$. The class of $F$ lies in $\C\Omega$ if and only if $F-\langle F\rangle$ is null, that is $\langle\theta\bar F\,F\rangle=|\langle F\rangle|^2$; this gives the equivalence in (a). The three classes are then exhaustive and disjoint by definition. Under the hypothesis of Proposition~\ref{w:prop:limits}(b), part (b) of that proposition gives the bound of (c) with the same $m$. A power-law covariance $\langle\theta\bar F\,\tau_tF\rangle-|\langle F\rangle|^2\ge c\,t^{-p}$ is incompatible with $|\langle\psi',T_t\psi'\rangle|\le e^{-mt}\|\psi'\|^2$ for large $t$.
\end{proof}
The classification uses no open hypothesis. The elimination of the two degenerate classes does, and is stated separately.
\begin{proposition}[Elimination of the degenerate classes]\label{w:prop:elim}
Assume Hypothesis~H of Lemma~\ref{lem:31}, with $\rho_2\ge\rho_{\min}>0$ from Theorem~\ref{thm:main}, and the bridge of Theorem~\ref{w:thm:gapclus}.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \emph{Class \textup{(a)} is empty.} A connected flowed-loop correlation bounded below uniformly in $a$ passes to every limit and rules out $\mathscr H^\tau=\C\Omega$. The paper does not prove this lower bound. It is an additional input, which the paper does not derive from $\rho_2\ge\rho_{\min}$ in any argument it contains; the conditional chain of Theorem~\ref{thm:umbrella} does not supply it. The criterion uses flowed observables because unflowed local ones do not separate the classes: the plaquette average $\E_{\mu_a}[\sigma(U_p)]$ is dominated by its perturbative part, of order $g_a^2$, and tends to $0$ in every case, while normalizing it by $g_a^2a^4$ diverges for the Yang--Mills trajectory as it does for Haar measure; extracting the condensate requires subtracting the perturbative series. Gradient-flowed observables at fixed physical flow time need no such subtraction: they are finite to all orders of perturbation theory \cite{Lus10,LW11}.
\item \emph{Class \textup{(b)} is empty.} A uniform gap on $\Omega^\perp$ follows from $\rho_2\ge\rho_{\min}$ through Theorem~\ref{w:thm:gapclus}, under the inputs of Theorem~\ref{thm:umbrella}(i). Under those inputs, the bound of class \textup{(c)} holds.
\end{enumerate}
Hence, under these inputs (and granting the lower bound of (a), which the paper does not prove), every limit of Proposition~\ref{w:prop:limits}(a) is in class \textup{(c)}, with $m=m_{\mathrm{SM}}/a_*$.
\end{proposition}
\begin{proof}
Part (a) and part (b) are the cited implications; both pass through Hypothesis~H and are conditional on it. Theorem~\ref{thm:nogo} is not used. It shows that a flat $\Z_N$ model with the same fibre laws has $\rho_2=0$, so it is a counterexample to a non-implication between hypotheses. It is not an argument about limits of the Wilson theory, and it does not eliminate class \textup{(b)} for that theory.
\end{proof}

\subsubsection{Gapped and gapless spectra}\label{w:sec:gapped}
The positive spectrum of a gapped operator and that of a gapless one both lie in $(0,\infty)$, so an inclusion in $(0,\infty)$ says nothing. What separates the two is one number, the distance $m(H)$ from $0$ to the spectrum on $\Omega^\perp$. It can be read off in three ways: from the spectrum, from the semigroup, and from the decay of correlations (Theorem~\ref{ct:thm:intrinsic}). The case $\mathscr H=\C\Omega$, where the statement is empty, is excluded from the start.

\begin{lemma}[Gapped and gapless]\label{w:lem:gapped}
Let $H\ge0$ be self-adjoint on $\mathscr H\ne\C\Omega$, $H\Omega=0$, $\|\Omega\|=1$, and put $m(H)=\inf\operatorname{spec}(H|_{\Omega^\perp})\in[0,\infty)$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{Gapped.} For $\mu>0$: $m(H)\ge\mu$ if and only if $\ker H=\C\Omega$ and $\operatorname{spec}(H)\subset\{0\}\cup[\mu,\infty)$. If $m(H)>0$, it is the largest such $\mu$, and $\operatorname{spec}(H)\cap(0,m(H))=\varnothing$.
\item \emph{Gapless.} $m(H)=0$ if and only if $\dim\ker H\ge2$ or $\operatorname{spec}(H)\cap(0,\varepsilon)\ne\varnothing$ for every $\varepsilon>0$.
\item \emph{Semigroup form.} For $\mu>0$ and any one $t>0$: $m(H)\ge\mu$ if and only if $\|e^{-tH}|_{\Omega^\perp}\|\le e^{-\mu t}$.
\end{enumerate}
\end{lemma}
\begin{proof}
$\C\Omega$ reduces $H$, so $\operatorname{spec}(H)=\{0\}\cup\Sigma$ with $\Sigma=\operatorname{spec}(H|_{\Omega^\perp})$, which is closed and nonempty, and $m(H)=\min\Sigma$.

(i) If $\min\Sigma\ge\mu>0$, then $0\notin\Sigma$, so $H|_{\Omega^\perp}$ is injective and $\ker H=\C\Omega$; and $\Sigma\subset[\mu,\infty)$. Conversely let $\ker H=\C\Omega$ and $\operatorname{spec}(H)\subset\{0\}\cup[\mu,\infty)$. Then $\Sigma\subset\{0\}\cup[\mu,\infty)$. If $0\in\Sigma$, it is an isolated point of the spectrum of a self-adjoint operator, hence an eigenvalue, with an eigenvector in $\Omega^\perp\cap\ker H=0$, a contradiction. So $\min\Sigma\ge\mu$. The last sentence follows because $m(H)\in\Sigma$.

(ii) If $\dim\ker H\ge2$, then $0\in\Sigma$. If $\operatorname{spec}(H)$ meets every $(0,\varepsilon)$, so does $\Sigma$, and $\inf\Sigma=0$. Conversely, if $m(H)=0$, then $0\in\Sigma$. Either $0$ is isolated in $\Sigma$, and it is an eigenvalue on $\Omega^\perp$, so $\dim\ker H\ge2$; or $\Sigma$ meets every $(0,\varepsilon)$.

(iii) By the spectral theorem $\|e^{-tH}|_{\Omega^\perp}\|=\sup_{\lambda\in\Sigma}e^{-t\lambda}=e^{-t\,m(H)}$.
\end{proof}

\begin{corollary}[The excluded interval]\label{w:cor:gapinterval}
\textup{(i)} \emph{Conditional.} Assume \textup{\hlink{w:hyp:P1}{(P1$'$)}} at a fixed physical scale $\ell$. Let $T$ be the transfer matrix at spacing $a\le a_*$ of a state as in Theorem~\ref{w:thm:gapclus}, and $H_a=-a^{-1}\log T$ on $(\ker T)^\perp$. If $(\ker T)^\perp\ne\C\Omega$, then $m(H_a)\ge b/\ell$, that is
\[
\ker H_a=\C\Omega,\qquad\operatorname{spec}(H_a)\cap\Big(0,\frac b\ell\Big)=\varnothing ,
\]
uniformly in $a$. In every limit of Proposition~\ref{w:prop:limits}\textup{(a)} the same holds for $H=-a_1^{-1}\log T_{a_1}$ on $(\ker T_{a_1})^\perp$, if this space is not $\C\Omega$.

\textup{(ii)} \emph{Without hypotheses.} For $\beta\le2\times10^{-6}$ the first statement of \textup{(i)} holds with $\ell=a$ and $b=\frac1{80}$. This is a gap in lattice units at fixed $\beta$, and it says nothing about $a\to0$.
\end{corollary}
\begin{proof}
(i) Theorem~A(b) gives $\|T_t|_{\Omega^\perp}\|\le e^{-bt/\ell}$; take $t=a$ in Lemma~\ref{w:lem:gapped}(iii), then use (i) of the lemma. For the limits, Proposition~\ref{w:prop:limits}(b) with $m=b/\ell$ and $t=a_1$. (ii) Theorem~\ref{w:thm:P1strongall}, then (i).
\end{proof}

\begin{remark}[A gap at every spacing is not enough]\label{w:rem:gapuniform}
Let $m(H_a)>0$ for every $a$, without a uniform lower bound. Both ways of being gapless in Lemma~\ref{w:lem:gapped}(ii) can appear in the limit. On $\C^2$ let $H_a=\operatorname{diag}(0,a)$: then $m(H_a)=a>0$, and the limit is $0$, with a two-dimensional kernel. On $\C\Omega\oplus L^2(0,1)$ let $H_a=0\oplus(\lambda+a)$: then $m(H_a)=a>0$, and the limit has a unique vacuum and spectrum $[0,1]$. So the uniformity in $a$ of $b/\ell$, with $\ell$ a fixed physical length, is the content of the estimate. \hlink{w:hyp:P1}{(P1$'$)} is OPEN along the trajectory. The passage to a theory on $\R^4$ needs in addition $\hyperref[core:R]{(\mathfrak R)}$ (Theorem~\ref{core:thmII}(ii)).
\end{remark}

\subsubsection{The continuum target: a state on the local block algebra}\label{w:sec:blockstate}
The object to construct is a compatible state on an algebra of local, gauge-invariant observables at physical scales. A limiting effective interaction at $a_*$ is not that object. The effective interactions, the conditional laws and the functional inequalities are the means of controlling the state. Block observables are used instead of bare loops because their normalization is fixed at a physical scale. Bare Wilson loops carry perimeter renormalization.

Let $a_j=a_*L^{-j}$ and $\ell_n=a_*L^{-n}$. At spacing $a_j$, for $j\ge n$, the scale-$\ell_n$ block variables are $V^{(n)}=Q^{(j-n)}(U)$, with $Q$ the one-step $19$-path map. $Q$ is the same function at every $j$, and it is continuous off the set $D_Q$ where some $A_b$ is singular. For a bounded dyadic box $O\subset\R^4$ let $B_n(O)$ be the scale-$\ell_n$ bonds whose fine-lattice support lies in $O$. Let $\mathfrak A_n(O)$ be the continuous, coarse-gauge-invariant functions of $(V^{(n)}_b)_{b\in B_n(O)}$. Such an $F$ is realized at spacing $a_j$ by $F^{(j)}=F\circ Q^{(j-n)}$, and $\omega_j$ denotes the lattice state at $a_j$.

\begin{theorem}[Subsequential continuum states on the block algebras]\label{w:thm:blockstate}
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \emph{Existence.} There is a subsequence $j_r$ such that, for every $n$ and every dyadic box $O$, the laws of $(V^{(n)}_b)_{b\in B_n(O)}$ under $\omega_{j_r}$ converge weakly. Hence $S_n(F)=\lim_r\omega_{j_r}(F^{(j_r)})$ exists for every $F\in\mathfrak A_n(O)$ and is a state on $\mathfrak A_n(O)$.
\item \emph{Compatibility.} Suppose the limiting law of $V^{(n)}$ gives zero mass to $D_Q$, i.e.\ to $\{\det A_b=0\}$ for the next-level bonds. Then $S_{n-1}(F)=S_n(F\circ Q)$ for $F\in\mathfrak A_{n-1}(O)$. So the $S_n$ define one state $S$ on the inductive system $\mathfrak A(O)=\bigcup_n\mathfrak A_n(O)$, with the inclusion $F\mapsto F\circ Q$.
\item \emph{Reflection positivity and symmetry.} $S$ is reflection positive for every time hyperplane in $a_*\Z[1/L]$, on observables whose supports lie at positive distance from the plane. It is invariant under translations by $a_*\Z[1/L]^4$ and under the hypercubic group.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) The configuration spaces $SU(N)^{B_n(O)}$ are compact, so every sequence of laws is tight (Prokhorov). There are countably many pairs $(n,O)$, so a diagonal subsequence converges for all of them, and weak convergence gives convergence of $\omega_j(F^{(j)})$ for continuous $F$. (b) $F\circ Q$ is bounded and continuous off $D_Q$. By the continuous mapping theorem, $\int F\circ Q\,d\mu^{(n)}_{j_r}\to\int F\circ Q\,d\mu^{(n)}$ when $\mu^{(n)}(D_Q)=0$. The left side is $\omega_{j_r}(F^{(j_r)})$ for $F\in\mathfrak A_{n-1}(O)$. (c) At each $j$, the stencil of a reflected bond is the reflected stencil, traversed in reverse, so the block map commutes with time reflection up to inversion of the coarse links. An observable supported at distance greater than its block support from the plane depends only on fine links on one side. The Wilson measure is reflection positive in planes through sites \cite{OS78}. Positivity of the finite matrices $(S(\theta F_iF_k))$ and invariance under the lattice symmetries are closed conditions under the limit.
\end{proof}

\begin{theorem}[Osterwalder--Schrader reconstruction on $\R^4$]\label{w:thm:OSR4}
Let $S$ be as in Theorem~\ref{w:thm:blockstate}(b). Suppose in addition:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item[\textup{(T)}] the Schwinger functions extend from $a_*\Z[1/L]^4$ to strongly continuous translations by $\R^4$;
\item[\textup{(E4)}] they are invariant under the Euclidean group $E(4)$, for a consistent transport of block observables between orientations.
\end{enumerate}
Then the Osterwalder--Schrader construction from the positive-time part of $\mathfrak A$ gives a Hilbert space $\mathscr H$, a vacuum $\Omega$, a strongly continuous unitary representation of the translations, and a Hamiltonian $H\ge0$. If moreover
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item[\textup{(Clus)}] $|S(F\,\tau_xG)-S(F)S(G)|\le C_{F,G}e^{-m|x|}$ for local $F,G$,
\end{enumerate}
then $\operatorname{Spec}(H)\subseteq\{0\}\cup[m,\infty)$ and $\Omega$ is the unique invariant vector. If
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item[\textup{(NT)}] $|S(F\,\tau_xG)-S(F)S(G)|\ge c_0>0$ for some local $F,G$ and some $x\ne0$ such that the supports of $F$ and $\tau_xG$ lie at positive distance on opposite sides of a hyperplane $\{x_\mu=c\}$, $c\in a_*\Z[1/L]$,
\end{enumerate}
then $\mathscr H\ne\C\Omega$ and the theory is not a product state.
\end{theorem}
\begin{proof}
Reflection positivity, (T) and (E4) are the inputs of the reconstruction \cite{OS73,OS78}. The quotient of the positive-time algebra by the null space of $\langle F,G\rangle=S(\theta\bar FG)$, completed, gives $\mathscr H$, and time translation gives a positive contraction semigroup $e^{-tH}$. (Clus) and Lemma~\ref{w:lem:gap} give the spectral statement, as in Proposition~\ref{prop:contgap}. For (NT), use hypercubic and dyadic translation invariance to make the separating hyperplane $\{x_0=0\}$, with $\tau_xG$ on the positive side, and write $F=\theta\bar A$ with $A$ positive-time. Then $S(F\,\tau_xG)=\langle[A],[\tau_xG]\rangle$ and $S(F)S(G)=\langle[A],\Omega\rangle\langle\Omega,[\tau_xG]\rangle$. If $\mathscr H=\C\Omega$, the two would agree. So $[\tau_xG]-S(G)\Omega$ is a nonzero vector orthogonal to $\Omega$. A connected correlation of a pair \emph{not} separated by a reflection hyperplane is not an inner product, and its non-vanishing alone does not exclude $\mathscr H=\C\Omega$.
\end{proof}

\begin{proposition}[The Euclidean gap is the invariant mass gap]\label{w:prop:massgap}
Let $U$ be a strongly continuous unitary representation of the proper orthochronous Poincar\'e group on $\mathscr H$, with translation generators $P=(H,\mathbf P)$. Suppose:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item $U(\Lambda)PU(\Lambda)^{-1}=\Lambda^{-1}P$;
\item $\operatorname{Spec}P\subseteq\overline V_+$, the closed forward cone;
\item $\Omega$ is, up to scalars, the unique translation-invariant vector.
\end{itemize}
Let $\Sigma$ be the support of the joint spectral measure of $P$ restricted to $\Omega^\perp$, and let $M=(H^2-\mathbf P^2)^{1/2}$ by the joint functional calculus. Then
\[
\inf\operatorname{Spec}\big(H|_{\Omega^\perp}\big)=\inf\operatorname{Spec}\big(M|_{\Omega^\perp}\big).
\]
In particular, $\operatorname{Spec}(H)\subseteq\{0\}\cup[m,\infty)$ if and only if $\Sigma\subseteq\{p:\,p_0>0,\ p^2\ge m^2\}$.
\end{proposition}
\begin{proof}
Write $m_H=\inf_\Sigma p_0$ and $m_M=\inf_\Sigma\mu$, with $\mu(p)=(p_0^2-|\mathbf p|^2)^{1/2}$. Both are infima over the closed set $\Sigma$, by the spectral theorem.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{$m_H\ge m_M$.} On $\overline V_+$, $p_0\ge\mu(p)$.
\item \emph{$\Sigma$ is Lorentz invariant.} $U(\Lambda)$ commutes with the projection onto $\Omega^\perp$, since $U(\Lambda)\Omega$ is translation invariant and hence a multiple of $\Omega$. So the first hypothesis makes $\Sigma$ invariant under $\Lambda$.
\item \emph{$m_H\le m_M$, timelike case.} If $p\in\Sigma$ has $\mu(p)>0$, a boost carries $p$ to $(\mu(p),\mathbf 0)\in\Sigma$, so $m_H\le\mu(p)$.
\item \emph{$m_H\le m_M$, lightlike case.} If $p\ne0$ and $\mu(p)=0$, boosts along $\mathbf p$ give points of $\Sigma$ with $p_0$ arbitrarily small, so $m_H=0$.
\item \emph{$m_H\le m_M$, origin.} If $0\in\Sigma$, then $m_H=0$ directly. (A spectral atom at $0$ on $\Omega^\perp$ would be a second invariant vector, so this can only happen through accumulation.)
\end{itemize}
The last statement follows by applying this to $\inf$ and using Lorentz invariance of $\Sigma$ again.
\end{proof}
\noindent \emph{Scope.} The gap of Theorem~\ref{thm:final}(ii)(a) concerns the semigroup reconstructed from spatially flowed loops, and that reconstruction carries no Lorentz action. The proposition converts it into an invariant mass gap only after three further steps:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \textup{(T)} and \textup{(E4)} hold;
\item the reconstructed Hilbert space is the one on which the boosts act, so that the bound holds on all of $\Omega^\perp$ and not only on the cyclic subspace of one observable class;
\item the boosts are constructed from the Euclidean rotations by analytic continuation.
\end{itemize}
A gap on the cyclic subspace of a smaller observable class gives no invariant mass gap for the full theory.

\begin{remark}[Status]\label{w:rem:blockstate}
\textup{(i)} Theorem~\ref{w:thm:blockstate}(a) and (c) use no open hypothesis. Part (b) needs the limiting block laws not to charge the singular set of the coarse map. The condition is local: it concerns the finitely many bonds of one box at a time. A sufficient uniform form is $\lim_{\varepsilon\to0}\sup_j\omega_j\big(\min_{b}|\det A_b|<\varepsilon\big)=0$, the minimum taken over the next-level bonds of each box. By the portmanteau theorem, the limiting law then gives the open sets $\{\min_b|\det A_b|<\varepsilon\}$ mass at most that supremum, hence zero mass to $\{\det A_b=0\}$. It does not require any infinite-volume configuration to avoid the singular set at all bonds at once. That is a uniform small-bad-set statement of the kind of \textup{(Eg)} and Proposition~\ref{w:prop:dichotomy}, and it is open in the limit.
\textup{(ii)} (Clus) on the block algebra follows from Corollary~\ref{w:cor:P1gap} with $m=b/(2\ell)$, if \textup{\hlink{w:hyp:P1}{(P1$'$)}} is posed with sources in the block algebras.
\textup{(iii)} (T) and (E4) are the symmetry and regularity problem: restoring continuous translations and rotations from the dyadic and hypercubic ones. (NT) is \textup{\hlink{def:axiomC}{(I8)}} in block form; its quantitative, uniform-in-$a$ form is \hlink{hyp:NT}{(NT$_\ell$)}. None of them is proved here. Each symmetry input reduces to one estimate (\S\ref{w:sec:symred}). (T) reduces to a translation modulus for coarse Wilson loops (Lemma~\ref{w:lem:transmod}). Rotation invariance reduces to vanishing anisotropy at one angle with rational cosine (Corollary~\ref{w:cor:onerot}).
\textup{(iv)} With all inputs, Theorem~\ref{w:thm:OSR4} gives a reflection-positive Euclidean theory on $\R^4$ with a mass gap on its local block algebra. Identifying it with Yang--Mills theory in the sense of the cited construction \hlink{cont:C1}{(C1)}--\hlink{cont:C5}{(C5)} is \textup{\hlink{def:OL}{(OL)}} for the block observables (Proposition~\ref{prop:OLfromBI}).
\end{remark}

\paragraph{Non-degeneracy of the block map.} Theorem~\ref{w:thm:blockstate}(b) needs the limiting block laws not to charge $\{\det A_b=0\}$. The next three statements reduce this to one local density bound. For a bond $b$ write $P_r=P_{b,r}(U)$, $r=1,\dots,19$, for the parallel transports along its paths, so that $A_b=\frac1{19}\sum_rP_r$, and put $\sigma(U)=1-\frac1N\Re\Tr U$.

\begin{lemma}[Geometric exclusion]\label{w:lem:geomexcl}
For each $r\ge2$ fix a null-homotopy of the closed path $\gamma_{b,r}\gamma_{b,1}^{-1}$ in the $2$-skeleton of the lattice, with plaquette list $p_{r,1},\dots,p_{r,k_r}$ (repetitions allowed). Let $\mathcal P_b$ be the set of plaquettes used, $k_b=\max_rk_r$, and $m_b$ the largest number of times any plaquette occurs in one list. Then for every $\delta_0\in(0,1)$,
\[
|\det A_b(U)|\le\delta_0\quad\Longrightarrow\quad\sum_{p\in\mathcal P_b}\sigma(U_p)\ \ge\ \frac{(1-\delta_0^{1/N})^2}{2N\,m_b\,k_b}.
\]
The constants depend only on $N$ and on the stencil.
\end{lemma}
\begin{proof}
Each elementary move of the null-homotopy multiplies the holonomy by a conjugate of a plaquette holonomy $U_{p}^{\pm1}$. So $P_rP_1^{-1}=\prod_{i}h_iU_{p_{r,i}}^{\pm1}h_i^{-1}$ with $h_i\in SU(N)$, and by unitarity $\|P_r-P_1\|_{\mathrm{op}}=\|P_rP_1^{-1}-\mathbf 1\|_{\mathrm{op}}\le\sum_i\|U_{p_{r,i}}-\mathbf 1\|_{\mathrm{op}}$. Since $\|U-\mathbf 1\|_{\mathrm{op}}^2\le\|U-\mathbf 1\|_{\mathrm{HS}}^2=2N\sigma(U)$, Cauchy--Schwarz gives $\|P_r-P_1\|_{\mathrm{op}}^2\le2Nk_r\sum_i\sigma(U_{p_{r,i}})\le2Nk_bm_b\sum_{p\in\mathcal P_b}\sigma(U_p)$. Now $\|A_b-P_1\|_{\mathrm{op}}\le\max_r\|P_r-P_1\|_{\mathrm{op}}=:\delta$, and if $\delta<1$ the singular values of $A_b=P_1+(A_b-P_1)$ are at least $1-\delta$, so $|\det A_b|\ge(1-\delta)^N$. Hence $|\det A_b|\le\delta_0$ forces $\delta\ge1-\delta_0^{1/N}$.
\end{proof}

\begin{lemma}[Small-ball bound under Haar measure]\label{w:lem:smallball}
Under Haar measure, the families $(P_{b,r})_r$ for different bonds are independent, and each is i.i.d.\ Haar on $SU(N)^{19}$ (Lemma~\ref{w:lem:condstruct}(ii)). There is $s_N>0$ with $\kappa_N(s)=\E_{\mathrm{Haar}}|\det\frac1{19}\sum_{r=1}^{19}g_r|^{-s}<\infty$ for $0<s<s_N$, so
\[
\mathrm{Haar}\big(|\det A_b|\le\varepsilon\big)\le\kappa_N(s)\,\varepsilon^{s}\qquad(\varepsilon>0,\ 0<s<s_N),
\]
with constants independent of $b$, $a$ and the volume.
\end{lemma}
\begin{proof}
$f(g)=|\det\frac1{19}\sum_rg_r|^2$ is a real polynomial in the matrix entries, hence real-analytic on the compact connected real-analytic manifold $SU(N)^{19}$, and $f\not\equiv0$ since $f(\mathbf 1,\dots,\mathbf 1)=1$. By Atiyah's theorem \cite{Ati70}, applied in a finite atlas, $f^{-s/2}$ is integrable for $0<s<s_N$, for some $s_N>0$. Apply Chebyshev's inequality.
\end{proof}

\begin{lemma}[Uniform one-link sublevel bound]\label{w:lem:privsublevel}
For every $R<\infty$ there are $q>0$ and $K<\infty$, depending only on $N$ and $R$, such that for every complex $N\times N$ matrix $C$ with $\|C\|_{\mathrm{op}}\le R$,
\[
\mathrm{Haar}_{SU(N)}\big\{U:\ |\det(C+U)|\le\varepsilon\big\}\le K\,\varepsilon^{q}\qquad(\varepsilon>0).
\]
\end{lemma}
\begin{proof}
\emph{Non-vanishing.} Write $C=W_1\Sigma W_2$ with $W_i\in U(N)$ and $\Sigma=\operatorname{diag}(\sigma_k)$, $\sigma_k\ge0$. Choose $\varphi$ with $e^{iN\varphi}\det(W_1W_2)=1$. There are $N\ge2$ such values modulo $2\pi$, so we may take one with $e^{i\varphi}\ne-1$. Then $U=e^{i\varphi}W_1W_2\in SU(N)$ and $|\det(C+U)|=\prod_k|\sigma_k+e^{i\varphi}|>0$. Hence $f_C(U)=|\det(C+U)|^2$ does not vanish identically. Since $f_C$ is real-analytic and $SU(N)$ is connected, $f_C$ does not vanish identically on any open set.

\emph{Uniform sublevel bound.} Every $f_C$ is a real linear combination of a fixed finite family of monomials, of degree at most $2N$, in the real and imaginary parts of the entries of $U$. By Kleinbock--Margulis \cite[Prop.~3.4]{KM98}, each point of $SU(N)$ has a chart neighbourhood $V$ and constants $C_V,\alpha_V>0$ such that every such combination $f$ satisfies $\lambda\{x\in B:|f(x)|<\varepsilon\}\le C_V(\varepsilon/\sup_B|f|)^{\alpha_V}\lambda(B)$ for every ball $B\subset V$. Here $\lambda$ is Lebesgue measure in the chart, and Haar measure has a density bounded above and below in it.

Cover $SU(N)$ by finitely many such balls $B_i$. The map $C\mapsto\sup_{B_i}|f_C|$ is continuous and, by the first step, positive. Hence it has a positive minimum $m_i$ on $\{\|C\|\le R\}$. Summing over $i$ gives the claim for $|\det(C+U)|^2=f_C$, with $q=\frac12\min_i\alpha_{V_i}$.
\end{proof}

\begin{proposition}[Uniform non-degeneracy from a local density bound]\label{w:prop:nondeg}
Let $\rho_{j,b}$ be the density, with respect to Haar measure on $SU(N)^{19}$, of the law of $(P_{b,r})_r$ under the periodic Wilson state at spacing $a_j$. Fix $\delta_0\in(0,1)$ and suppose
\[
K=\sup_{j,b}\ \operatorname*{ess\,sup}_{\{|\det A_b|\le\delta_0\}}\rho_{j,b}<\infty .
\]
Then $\sup_{j,b}\omega_j(|\det A_b|\le\varepsilon)\le K\kappa_N(s)\varepsilon^s$ for $\varepsilon\le\delta_0$. In particular, the condition of Remark~\ref{w:rem:blockstate}(i) holds, and every limit point gives zero mass to $\{\det A_b=0\}$.
\end{proposition}
\begin{proof}
The law of $(P_{b,r})_r$ is absolutely continuous, because given the non-private links the paths are i.i.d.\ Haar (Lemma~\ref{w:lem:condstruct}(ii)) and the Wilson measure has a density with respect to Haar measure. Then $\omega_j(|\det A_b|\le\varepsilon)=\int_{\{|\det|\le\varepsilon\}}\rho_{j,b}\,d\mathrm{Haar}\le K\,\mathrm{Haar}(|\det A_b|\le\varepsilon)$, and Lemma~\ref{w:lem:smallball} applies.
\end{proof}

\begin{remark}[What the density bound requires]\label{w:rem:nondeg}
\textup{(i)} \emph{No rate is needed.} Theorem~\ref{w:thm:blockstate}(b) needs only $\lim_{\varepsilon\to0}\sup_j\omega_j(\min_b|\det A_b|<\varepsilon)=0$ over the finitely many bonds of a box. The power $\varepsilon^s$ is a bonus.
\textup{(ii)} \emph{A global $L^p$ bound fails.} H\"older's inequality would give the same conclusion from $\sup_j\|\rho_{j,b}\|_{L^p}<\infty$. But as $\beta\to\infty$ the law of the paths concentrates near configurations where they agree, so that bound fails along the trajectory. The bound is needed only on the near-singular set, which by Lemma~\ref{w:lem:geomexcl} lies inside $\{\sum_{\mathcal P_b}\sigma\ge c_b\}$, $c_b=(1-\delta_0^{1/N})^2/(2Nm_bk_b)$.
\textup{(ii$'$)} \emph{Determinant and singular values.} Since $\|A_b\|_{\mathrm{op}}\le1$, $s_{\min}(A_b)\le|\det A_b|^{1/N}$, while $|\det A_b|\le s_{\min}(A_b)$. So a small-ball bound for $|\det A_b|$ controls the polar map near its singular set in the variable that governs its continuity. A bound for each finite bond set passes to every limit point. By countable subadditivity over an exhaustion, the limit then gives zero mass to the singular set at all bonds simultaneously.
\textup{(ii$''$)} \emph{One private link at a time.} Conditioning on everything except one private link writes $\det A_b=19^{-N}\det(C+U)$, with $U$ Haar and $\|C\|\le18$. A bound for that conditional law needs a sublevel estimate uniform over the compact family of $C$. Lemma~\ref{w:lem:smallball} avoids this, because it integrates over all $19$ paths jointly, where the law is fixed. Lemma~\ref{w:lem:privsublevel} supplies the uniform estimate, with $R=18$. Under the Wilson conditional law of the link, with density $\rho_\eta=e^{-S_\eta}/Z_\eta$ with respect to Haar measure, it gives $\nu_\eta(|\det A_b|\le\varepsilon)\le\|\rho_\eta\|_\infty K(19^N\varepsilon)^q$. But $\|\rho_\eta\|_\infty\le e^{\operatorname{osc}S_\eta}\le e^{2(d-1)s_N\beta}$ grows with $\beta$. The one-link route therefore reduces the open point of (iii) to a bound on a single-link density on the near-singular set. It does not remove that point.
\textup{(iii)} \emph{Why the bound is plausible and still open.} Given the non-private links $X$, the conditional density of the paths is $e^{-\beta S(X,g)}/Z(X)$. On the near-singular set the local action exceeds its value at aligned paths by an amount controlled by $c_b$. Turning this into a bound on $\rho_{j,b}$, uniform in $j$, needs three things: a separation measured from the conditional minimum, because the boundary can frustrate the patch; a lower bound on $Z(X)$ that is local and uniform in $X$; and, at blocked scales, control of the generated interactions. These are the same inputs as the energy-separation and domination hypotheses of a Gibbs small-ball argument, and they are open.
\end{remark}

\paragraph{Anti-concentration of the determinant of a coarse bond.}\label{dr:anti}
The obligation is the uniform sublevel bound $\sup_{j,n,b}\mu_{j,n}\big(|\det A_b|\le\varepsilon\big)\le C\varepsilon^{\alpha}$ for the coarse bond matrix $A_b=A_0+\frac1{19}\,P\,u^{\epsilon}Q$ of Lemma~\ref{w:lem:privfactor}, with a private link $u$ on the selected path of the bond. What follows determines how much of it is true.

\begin{proposition}[Conditional law of a private link, and quenched anti-concentration]\label{dr:prop:cond}
Let $\mu_\beta$ be the Wilson measure, on a torus or on a box with fixed boundary links, $L\ge3$, $b$ a coarse bond and $u$ the chosen interior link of $(b,r)$, not a boundary link. Let $\mathcal F$ be generated by all links other than $u$.
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item Given $\mathcal F$, $u$ has density $f(u)=e^{h(u)}/\int e^{h}\,d\mathrm{Haar}$ with respect to Haar measure, where $h(u)=\frac\beta N\sum_{p\ni u}\operatorname{Re}\operatorname{Tr}U_p$ is a sum over the $2(d-1)=6$ plaquettes containing $u$. Hence $e^{-12\beta}\le f\le e^{12\beta}$.
\item $|\det A_b|=19^{-N}|\det(C+u^{\epsilon})|$ with $\epsilon=\pm1$, $C$ $\mathcal F$-measurable and $\|C\|_{\rm op}\le18$.
\item $\mu_\beta\big(|\det A_b|\le s\,\big|\,\mathcal F\big)\le e^{12\beta}K\,(19^Ns)^q$, uniformly in the volume, the boundary links, the bond and $L$, with $q,K$ from Lemma~\ref{w:lem:privsublevel} at $R=18$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Terms of the Wilson action not containing $u$ are $\mathcal F$-measurable, and $|\operatorname{Re}\operatorname{Tr}U_p|\le N$, so $h\in[-6\beta,6\beta]$ and the ratio of the maximum and minimum of $f$ is at most $e^{12\beta}$. Since $f$ has Haar integral $1$, $e^{-12\beta}\le f\le e^{12\beta}$. (ii) By Lemma~\ref{fa:lem:selected}, $u$ lies on $\gamma_{b,r}$ only, so $g_{b,r'}$ for $r'\ne r$ are $\mathcal F$-measurable and $g_{b,r}=P\,u^{\epsilon}Q$ with $P,Q\in SU(N)$ $\mathcal F$-measurable. Then $A_b=A_0+\frac1{19}Pu^{\epsilon}Q$ with $A_0=\frac1{19}\sum_{r'\ne r}g_{b,r'}$, and $\det A_b=19^{-N}\det(C+u^\epsilon)\cdot(\det P\det Q)$ with $C=19P^{-1}A_0Q^{-1}$ and $\|C\|_{\rm op}\le18$. (iii) Combine (i), (ii), Lemma~\ref{w:lem:privsublevel} and the invariance of Haar measure under $u\mapsto u^{-1}$.
\end{proof}

\begin{proposition}[No quenched bound uniform in $\beta$]\label{dr:prop:noquenched}
Let $N\ge2$ and $L\ge4$. There is a configuration $\xi$ of all links other than $u$ such that, for every $s>0$,
\[
\mu_\beta\big(|\det A_b|\le s\,\big|\,\mathcal F(\xi)\big)\ \longrightarrow\ 1\qquad(\beta\to\infty).
\]
So no bound $\sup_\xi\mu_\beta(|\det A_b|\le s\mid\mathcal F)\le Cs^\alpha$ holds uniformly in $\beta$.
\end{proposition}
\begin{proof}
Let $u$ be at height $k$ on the line of $(b,r)$. The links of the six plaquettes through $u$, other than $u$, are two transverse links at height $k$, which lie on no path because transverse steps of paths occur only at coarse levels, and parallel links at height $k$ on neighbouring lines. Since $L\ge4$, every line $r'\ne r$ has an interior link at a height $k'\ne k$. Set every link of the torus equal to $1$, except, for each $r'\ne r$, the interior link of line $r'$ at a height $k'\ne k$. Set that link to $d_{r'}=\operatorname{diag}(e^{i\varphi},e^{-i\varphi},1,\dots,1)$ for nine values of $r'$ and to $\operatorname{diag}(e^{-i\varphi},e^{i\varphi},1,\dots,1)$ for the other nine, with $\cos\varphi=-\frac1{18}$. Then $g_{b,r'}=d_{r'}$, $P=Q=1$, and $C=\sum_{r'\ne r}d_{r'}$ has first diagonal entry $18\cos\varphi=-1$, so $\det(C+1)=0$. Every plaquette through $u$ has holonomy $u^{\pm1}$, so $h(u)=\frac{6\beta}{N}\operatorname{Re}\operatorname{Tr}u$, which has its unique maximum at $u=1$. The set $O=\{u:|\det(C+u)|<19^Ns\}$ is an open neighbourhood of $1$. Laplace's principle gives $\int_Oe^h\,d\mathrm{Haar}\big/\int e^h\,d\mathrm{Haar}\to1$ as $\beta\to\infty$.
\end{proof}

\begin{proposition}[Annealed anti-concentration at the bare step]\label{dr:prop:annealed}
Let $\mu_\beta$ be the Wilson measure on a torus and $L\ge3$. For $0<s<(3/4)^N$ and every $\beta>0$,
\[
\mu_\beta\big(|\det A_b|\le s\big)\ \le\ \min\Big\{e^{12\beta}K\,(19^Ns)^q,\ \ \Theta_{N,L}(\beta)\Big\},\qquad\Theta_{N,L}(\beta)=C_NL^3\,\frac{1+\log\max(\beta,1)}{\max(\beta,1)},
\]
where the second term is the bad-bond bound of Proposition~\ref{w:prop:onebad} and is used only for $\beta\ge1$. Consequently
\[
\Omega_{N,L}(s):=\sup_{\beta>0}\ \sup_{\text{volume},\,b}\ \mu_\beta\big(|\det A_b|\le s\big)\ \longrightarrow\ 0\qquad(s\to0).
\]
\end{proposition}
\begin{proof}
The first term is Proposition~\ref{dr:prop:cond}(iii), averaged over $\mathcal F$. On a good bond, $s_{\min}(A_b)\ge\frac34$ (Lemma~\ref{w:lem:polar}), so $|\det A_b|\ge(3/4)^N$ and $\{|\det A_b|\le s\}\subseteq\{b\text{ bad}\}$. Proposition~\ref{w:prop:onebad} gives the second term. Given $\eta>0$ choose $\beta_\eta\ge1$ with the second term at most $\eta$ for $\beta\ge\beta_\eta$. Then choose $s$ with $e^{12\beta_\eta}K(19^Ns)^q\le\eta$.
\end{proof}

\begin{remark}[What this gives for (A7), and what the manuscript needs]\label{dr:rem:A7}
\textup{(i)} \emph{Status.} At the bare step, $j=0$, a uniform anti-concentration holds (Proposition~\ref{dr:prop:annealed}): uniform in $\beta$, the volume and the bond, with the modulus $\Omega_{N,L}$. The modulus is not a power, although the Haar factor is (Lemma~\ref{w:lem:privsublevel}). The choice $\beta\approx\frac q{24}\log\frac1s$ makes the first term $O(s^{q/2})$ and the second term of order $\log\log\frac1s\big/\log\frac1s$. This gives only $\Omega_{N,L}(s)\lesssim\log\log\frac1s\big/\log\frac1s$, not a power. The power form of (A7) uniform in $\beta$ is open. It cannot come from the quenched route: Proposition~\ref{dr:prop:noquenched} a refutation refutes every bound uniform in the environment and in $\beta$.

\textup{(ii)} \emph{Depth $j\ge1$.} The quenched route needs the conditional density of one depth-$j$ link, that is, the single-bond oscillation of $H_j$. That oscillation is not bounded at weak coupling (Proposition~\ref{prop:FCEfails}). The annealed route needs the one-bad-bond bound at depth $j$, with the depth-$j$ plaquette energy. The relocation bound gives at most a factor of order $L^4$ times its constant per step, which grows geometrically in $j$. A plaquette-energy bound uniform in $j$ is an ultraviolet statement and is open.

\textup{(iii)} \emph{What the manuscript uses.} The coarse-field estimates are proved on the good branch (Proposition~\ref{w:prop:dichotomy}) and paid for on the bad branch by the bad-bond polymer bounds. They use nullity of the singular set and bad-bond probabilities, not (A7). (A7) with a power is needed only to remove the good-stratum cutoff through moments of $s_{\min}(A_b)^{-1}$. Since $\|A_b\|_{\rm op}\le1$ gives $s_{\min}(A_b)\ge|\det A_b|$, the weakest sufficient form there is $\sup\mathbb E[s_{\min}(A_b)^{-p}]<\infty$ for the $p$ used, which follows from (A7) with $\alpha>p$. The integrated form suffices. The supremum over environments is neither needed nor true.
\end{remark}

\subsubsection{A conditional reconstruction for the action density}\label{w:sec:condrecon}
Proposition~\ref{w:prop:limits} concerns bounded functionals. For a local field the corresponding statement needs three hypotheses, none of which is proved; we record it to show exactly which conclusion rests on which.

For a site $x\in a_j\Z^4$ let
\[
e_j(x)=\frac{\beta(a_j)}{a_j^4}\cdot\frac14\sum_{p\ni x}\sigma(U_p),
\]
the sum over the $24$ plaquettes with a corner at $x$. Since $\sigma(U_p)=\frac{a^4}{2N}\Tr F_{\mu\nu}^2+O(a^6)$ on smooth fields and $\beta=2N/g_0^2$, $e_j$ is a lattice version of the action density $g_0^{-2}\sum_{\mu<\nu}\Tr F_{\mu\nu}^2$, and $a_j^4\sum_xe_j(x)=\beta\sum_p\sigma(U_p)$. It is covariant under the hypercubic group and under reflections in lattice hyperplanes. For $Z_j>0$ and $f\in C_c^\infty(\R^4)$ put
\[
\mathcal O_j(f)=Z_j^{-1}\,a_j^4\sum_{x\in a_j\Z^4}f(x)\big(e_j(x)-\langle e_j(x)\rangle_j\big),\qquad S^j_n(f_1,\dots,f_n)=\big\langle\mathcal O_j(f_1)\cdots\mathcal O_j(f_n)\big\rangle_j .
\]
The subtraction removes the mean, which is of order $a_j^{-4}$. It does not remove the short-distance singularity of the correlations: for a field of dimension $4$ the two-point function is expected to behave like $|x-y|^{-8}$, which is not locally integrable, so $S^j_2(f,f)$ diverges as $j\to\infty$. We therefore use test functions with disjoint supports only. Perturbatively $Z_j=1+O(1/\log(1/a_j\Lambda_{\mathrm{YM}}))$, because $\beta(g)g^{-3}\Tr F^2$ is renormalization-group invariant; no such statement is used.

\begin{theorem}[Reconstruction for the action density]\label{w:thm:condrecon}
Consider the following hypotheses on the states $\langle\cdot\rangle_j$ and the constants $Z_j$.
\begin{itemize}[leftmargin=3.2em,itemsep=1pt]
\item[\textup{(L1)}] \emph{Ultraviolet stability off the diagonal.} For all $n$, $\delta>0$, $R<\infty$ there are $k$ and $C$ such that $|S^j_n(f_1,\dots,f_n)|\le C\prod_i\|f_i\|_{C^k}$ for every $j$ with $a_j\le\delta/4$ and all $f_i\in C_c^\infty(B_R)$ whose supports are at mutual distance at least $\delta$.
\item[\textup{(L2)}] \emph{Uniform gap.} The transfer matrices of the states $\langle\cdot\rangle_j$ satisfy $\|T_t|_{\Omega^\perp}\|\le e^{-mt}$ for dyadic $t$, with $m>0$ independent of $j$.
\item[\textup{(L3)}] \emph{Rotation invariance.} Every limit in \textup{(i)} below is invariant under $SO(4)$.
\end{itemize}
Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item Under \textup{(L1)} there is a subsequence along which $S^j_n(f_1,\dots,f_n)$ converges, for every $n$ and all $f_i\in C_c^\infty(\R^4)$ with pairwise disjoint supports. The limits $S_n$ are multilinear and symmetric, satisfy the bounds of \textup{(L1)}, are invariant under all translations and under the hypercubic group, and are reflection positive with respect to the hyperplane $x_0=0$. They define a Hilbert space $\mathscr H$, a vector $\Omega$, and a self-adjoint contraction semigroup $T_t=e^{-tH}$, $H\ge0$, $H\Omega=0$.
\item Under \textup{(L1)} and \textup{(L2)}, $\operatorname{spec}(H)\subset\{0\}\cup[m,\infty)$ and $\Omega$ is the unique invariant vector.
\item Under \textup{(L1)} and \textup{(L3)} the $S_n$ are invariant under the Euclidean group and reflection positive with respect to every hyperplane.
\item If moreover $S_2\not\equiv0$, then $\mathscr H\ne\C\Omega$, and under \textup{(L2)} the two-point function decays exponentially in the time separation; it is then not the two-point function $c\,|x-y|^{-8}$, $c>0$, of the action density of the free massless theory.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Fix $n,\delta,R$. Bounded sets of $C^{k+1}_c(B_R)$ are precompact in $C^k$, so there is a countable family of $n$-tuples with supports at mutual distance at least $\delta/2$ that is $C^k$-dense among the tuples of (L1), with $k$ the index for $(n,\delta/2,R+\delta)$. A diagonal argument over $n$, $\delta=2^{-q}$, $R=2^q$ gives a subsequence converging on all these families; by multilinearity and (L1) the forms are equicontinuous, so the convergence extends, and the limits inherit the bounds. Symmetry and hypercubic invariance hold for each $j$. Each $S^j_n$ is invariant under translations by $a_j\Z^4$; the limit is therefore invariant under dyadic translations, and under all translations by continuity in $C^k$. For reflection positivity, let $\Theta$ be the reflection in $x_0=0$, a lattice hyperplane for every $j$, and $F$ a polynomial in the $\mathcal O_j(f)$ with $\operatorname{supp}f\subset\{x_0\ge\delta\}$, the test functions within each monomial having disjoint supports. For $a_j\le\delta/4$, $F$ depends on links at positive times only, $\Theta\mathcal O_j(f)=\mathcal O_j(\theta f)$ with $\theta f(x)=\overline{f(\Theta x)}$ by the covariance of $e_j$, and $\langle\Theta F\cdot F\rangle_j\ge0$ \cite{OS78}; all supports involved are disjoint, so the inequality passes to the limit. The reconstruction is the standard one \cite{OS73,OS75}: $\mathscr H$ is the completion of the space of such polynomials, with constants included, modulo null vectors, and $\Omega$ is the class of $1$. Time translation by dyadic $t\ge0$ is symmetric, and it is a contraction because $\langle\Theta(\tau_tF)\cdot\tau_tF\rangle_j\le\langle\Theta F\cdot F\rangle_j$ for each $j$, the lattice transfer matrix being a contraction; continuity in $t$ follows from continuity in $C^k$.

(ii) For $\psi$ the class of $F$, (L2) gives $\langle\Theta F\cdot\tau_tF\rangle_j-|\langle F\rangle_j|^2\le e^{-mt}\langle\Theta F\cdot F\rangle_j$ for every $j$ and dyadic $t$; in the limit, $\langle\psi',T_t\psi'\rangle\le e^{-mt}\|\psi\|^2$ for $\psi'=\psi-\langle\Omega,\psi\rangle\Omega$. These $\psi'$ are dense in $\Omega^\perp$, and Lemma~\ref{w:lem:gap} applies.

(iii) Translations and $SO(4)$ generate the Euclidean group, and rotations carry the hyperplane $x_0=0$ to every hyperplane through the origin.

(iv) Let $S_2(f,g)\ne0$, with supports at distance $\delta>0$. By a partition of unity, $f$ and $g$ are finite sums of functions supported in balls of radius $\delta/32$, so $S_2(f',g')\ne0$ for one pair of these. The centers of the two balls differ by at least $\delta/4$ in some coordinate, so a coordinate hyperplane separates them; by hypercubic and translation invariance we may take it to be $x_0=0$, with $g'$ on the positive side. Then $S_2(f',g')=\langle\mathcal O(\theta f')\Omega,\mathcal O(g')\Omega\rangle$, so $\mathcal O(g')\Omega\ne0$, and it lies in $\Omega^\perp$ because $S_1=0$. By (ii), for $f,g$ supported at positive times, $|S_2(\theta f,\tau_tg)|=|\langle\mathcal O(f)\Omega,T_t\mathcal O(g)\Omega\rangle|\le e^{-mt}\|\mathcal O(f)\Omega\|\,\|\mathcal O(g)\Omega\|$.
\end{proof}

\subsubsection{Reduction of the symmetry inputs}\label{w:sec:symred}
Theorems~\ref{w:thm:OSR4} and~\ref{w:thm:condrecon} leave two symmetry inputs. The first is continuous translations: (T) for the block algebra, while for the action density they are already proved, by continuity in $C^k$. The second is rotations: (E4) and (L3). This subsection reduces each of them to one estimate. It also records the spectral facts that govern time regularity. Write $\Gamma=a_*\Z[1/L]^4$, which is dense in $\R^4$. For $\gamma\in\Gamma$, $\tau_\gamma$ is the translation of block observables: at a level $n$ with $\gamma\in\ell_n\Z^4$ it is a lattice translation, and at coarser levels it acts through $F\mapsto F\circ Q$. Put $\|F\|_S=S(|F|^2)^{1/2}$.

\begin{lemma}[Translation modulus]\label{w:lem:transmod}
Assume the hypothesis of Theorem~\ref{w:thm:blockstate}(b), and let $\mathcal C$ be the set of $F\in\mathfrak A$ with $\|\tau_\gamma F-F\|_S\to0$ as $\gamma\to0$ in $\Gamma$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\mathcal C$ is a $\Gamma$-invariant $*$-subalgebra of $\mathfrak A$ that contains the constants and is closed under uniform limits in $\mathfrak A$.
\item For $F_1,\dots,F_n\in\mathcal C$ and $\gamma_i,\gamma_i'\in\Gamma$,
\[
\Big|S\Big(\prod_i\tau_{\gamma_i}F_i\Big)-S\Big(\prod_i\tau_{\gamma'_i}F_i\Big)\Big|\le\sum_{i=1}^n\Big(\prod_{k\ne i}\|F_k\|_\infty\Big)\,\|\tau_{\gamma_i-\gamma'_i}F_i-F_i\|_S ,
\]
so the Schwinger functions extend uniquely to continuous functions on $(\R^4)^n$. The unitaries $U(\gamma)[F]=[\tau_\gamma F]$ extend to a strongly continuous unitary representation of $\R^4$ on the closure of $\mathcal C$ in $L^2(S)$.
\item $\mathcal C=\mathfrak A$ as soon as $\mathcal C$ contains the real and imaginary parts of the coarse Wilson loops of every level, that is, the functions $d_R^{-1}\chi_R$ of the products of $V^{(n)}$ along closed coarse paths.
\item $F\in\mathfrak A_n(O)$ lies in $\mathcal C$ if there is $\omega_F$ with $\omega_F(r)\to0$ as $r\downarrow0$ such that, for every $\gamma\in\Gamma$,
\[
\limsup_{j\to\infty}\ \omega_j\big(|(\tau_\gamma F)^{(j)}-F^{(j)}|^2\big)\le\omega_F(|\gamma|)^2 .
\]
For $j$ large, $(\tau_\gamma F)^{(j)}$ is the exact lattice translate of $F^{(j)}$.
\end{enumerate}
In particular, \textup{(T)} of Theorem~\ref{w:thm:OSR4} holds when \textup{(iv)} is verified for the coarse Wilson loops.
\end{lemma}
\begin{proof}
By Theorem~\ref{w:thm:blockstate}(c), $S\circ\tau_\gamma=S$, so $\tau_\gamma$ is isometric for $\|\cdot\|_S$; it is also isometric for $\|\cdot\|_\infty$. (i) For bounded $F,G$, $\|\tau(FG)-FG\|_S\le\|F\|_\infty\|\tau G-G\|_S+\|G\|_\infty\|\tau F-F\|_S$, and $\|\tau\bar F-\bar F\|_S=\|\tau F-F\|_S$. Invariance gives $\|\tau_\gamma\tau_\delta F-\tau_\delta F\|_S=\|\tau_\gamma F-F\|_S$. Finally, $\|\tau G-G\|_S\le2\|G-F\|_\infty+\|\tau F-F\|_S$. (ii) Telescope over $i$, write $\tau_{\gamma_i}F_i-\tau_{\gamma'_i}F_i=\tau_{\gamma'_i}(\tau_{\gamma_i-\gamma'_i}F_i-F_i)$, and use $|S(AB)|\le\|A\|_\infty\|B\|_S$. Uniform continuity on the dense set $\Gamma^n$ gives the extension. $U$ is a unitary representation of $\Gamma$, and $\|U(\gamma)\psi-U(\gamma')\psi\|=\|U(\gamma-\gamma')\psi-\psi\|$, so $\gamma\mapsto U(\gamma)\psi$ is uniformly continuous on $\Gamma$ for $\psi$ in the image of $\mathcal C$, hence on its closure, and extends to $\R^4$. (iii) For each $n$ and $O$, the coarse Wilson loops generate a $*$-algebra that separates coarse gauge orbits on the compact space $SU(N)^{B_n(O)}$, so by \cite{Dur80} and Stone--Weierstrass it is uniformly dense in $\mathfrak A_n(O)$, as in the proof of Proposition~\ref{w:prop:limits}; apply (i). (iv) $|\tau_\gamma F-F|^2\in\mathfrak A_m(O')$ for some $m\ge n$ and some box $O'$. By Theorem~\ref{w:thm:blockstate}(a)--(b), $\|\tau_\gamma F-F\|_S^2$ is the limit of $\omega_{j_r}$ applied to its realizations, which is at most $\omega_F(|\gamma|)^2$.
\end{proof}

\begin{lemma}[One irrational rotation suffices]\label{w:lem:onerot}
Let $(S_n)$ be multilinear forms on $C_c^\infty(\R^4)$-tuples with pairwise disjoint supports, satisfying the bounds of \textup{(L1)} and invariant under the hypercubic group. Let $I\subset O(4)$ be the set of $g$ with $S_n(f_1\circ g^{-1},\dots,f_n\circ g^{-1})=S_n(f_1,\dots,f_n)$ for all $n$ and all such tuples. Then $I$ is a closed subgroup of $O(4)$ containing the hypercubic group. If $I$ contains one rotation $R_\theta$ in a coordinate plane with $\theta/\pi\notin\mathbb Q$, then $I=O(4)$.
\end{lemma}
\begin{proof}
$I$ is a group, since $f\circ(gh)^{-1}=(f\circ h^{-1})\circ g^{-1}$. Elements of $O(4)$ preserve the balls $B_R$ and the distances between supports, so they preserve the admissible tuples. For $f\in C_c^\infty(B_R)$, the map $g\mapsto f\circ g^{-1}$ is continuous into $C^k_c(B_R)$, and $\|f\circ g^{-1}\|_{C^k}\le C_k\|f\|_{C^k}$. Multilinearity and \textup{(L1)} then make $g\mapsto S_n(f_1\circ g^{-1},\dots)$ continuous, so $I$ is closed. By Kronecker's theorem the closure of $\{R_\theta^m\}$ is the rotation group $SO(2)$ of that plane. For every pair $\mu<\nu$, a permutation matrix in the hypercubic group conjugates it to $SO(2)_{\mu\nu}$, so $SO(2)_{\mu\nu}\subset I$. The group generated by these subgroups is path-connected. Its closure is a closed connected subgroup whose Lie algebra contains every generator of a coordinate-plane rotation; these span $\mathfrak{so}(4)$, so the closure is $SO(4)$. The hypercubic group contains a reflection, and $O(4)=SO(4)\cup r\,SO(4)$ for any reflection $r$.
\end{proof}

\begin{corollary}[(L3) at one rational angle]\label{w:cor:onerot}
Let $R$ be the rotation of the $(x_0,x_1)$-plane with $\cos\theta=\frac35$, $\sin\theta=\frac45$, acting as the identity on $x_2,x_3$. Under \textup{(L1)}, hypothesis \textup{(L3)} of Theorem~\ref{w:thm:condrecon} holds if and only if, along the subsequence of Theorem~\ref{w:thm:condrecon}(i),
\[
\lim_{r\to\infty}\Big(S^{j_r}_n(f_1\circ R^{-1},\dots,f_n\circ R^{-1})-S^{j_r}_n(f_1,\dots,f_n)\Big)=0
\]
for all $n$ and all admissible tuples. $R$ maps $5a_j\Z^4$ into $a_j\Z^4$, so this is a comparison between two lattice smearings at one fixed angle.
\end{corollary}
\begin{proof}
By Niven's theorem, a rational multiple $\theta$ of $\pi$ with $\cos\theta\in\mathbb Q$ has $\cos\theta\in\{0,\pm\frac12,\pm1\}$, so $\theta/\pi\notin\mathbb Q$. Both terms converge, by Theorem~\ref{w:thm:condrecon}(i) applied to the tuples $(f_i)$ and $(f_i\circ R^{-1})$, so the displayed condition is $R\in I$. Apply Lemma~\ref{w:lem:onerot}. The entries of $R$ are integers divided by $5$.
\end{proof}

\begin{lemma}[Dimension-four densities with hypercubic symmetry]\label{w:lem:dimfour}
Let $T_{\mu\nu\rho\sigma}$ be real, antisymmetric in $(\mu\nu)$ and in $(\rho\sigma)$, and symmetric under $(\mu\nu)\leftrightarrow(\rho\sigma)$. Put $Q_T(F)=\sum T_{\mu\nu\rho\sigma}\Tr(F_{\mu\nu}F_{\rho\sigma})$.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=0pt]
\item If $T$ is invariant under the hyperoctahedral group (permutations and sign changes of the four coordinates), then $Q_T=c\sum_{\mu<\nu}\Tr F_{\mu\nu}^2$.
\item If $T$ is invariant only under permutations and sign changes of $x_1,x_2,x_3$ and under $x_0\mapsto-x_0$, then $Q_T=c_E\sum_i\Tr F_{0i}^2+c_B\sum_{i<j}\Tr F_{ij}^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
The sign change of $x_\alpha$ multiplies $T_{\mu\nu\rho\sigma}$ by $(-1)^{k}$, with $k$ the number of indices equal to $\alpha$. So $T\ne0$ only if every value occurs an even number of times among $\mu,\nu,\rho,\sigma$. Since $\mu\ne\nu$ and $\rho\ne\sigma$, this forces $\{\rho,\sigma\}=\{\mu,\nu\}$. The surviving coefficients are $t_{\mu\nu}=T_{\mu\nu\mu\nu}$, with $\mu<\nu$. In (a), permutations make $t_{\mu\nu}$ constant. In (b), they make it constant separately on the pairs $\{0,i\}$ and $\{i,j\}$.
\end{proof}
\noindent The parity-odd density $\epsilon_{\mu\nu\rho\sigma}\Tr F_{\mu\nu}F_{\rho\sigma}$ is excluded by a single sign change.

The lemma has two consequences, and one limit.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{Isotropic action.} For the isotropic Wilson action, local $O(4)$-breaking densities have dimension at least six. This is the structural reason for an $O(a^2)$ defect in (L3).
\item \emph{Spatially flowed observables.} These have only the symmetry of (b), so a dimension-four electric--magnetic asymmetry $c_E\ne c_B$ is allowed. At fixed flow time it need not vanish as $a\to0$; it can vanish only as the flow time tends to $0$. The flow must therefore be removed (Lemma~\ref{w:lem:flowinterp}) before a rotation is tested, and not after.
\item \emph{What it does not give.} It classifies local densities only. It bounds no nonperturbative coefficient, and it does not prove (L3).
\end{itemize}

\begin{remark}[Where a rotation can be compared]\label{w:rem:O4frame}
\textup{(i)} \emph{No rotation-invariant reference state on a lattice algebra.} A rotation $R$ outside the hypercubic group maps no lattice or block configuration space to itself. So there is no state $S^0_j$ on the block algebra with $S^0_j(RF)=S^0_j(F)$, and an interpolation ``from an $O(4)$-invariant reference to the actual block measure'' is not defined. The well-posed comparison is the one in Corollary~\ref{w:cor:onerot}: two smearings $f$ and $f\circ R^{-1}$ of one local field, evaluated in the same lattice state, where $R$ acts only on test functions.
\textup{(ii)} \emph{The block action stays anisotropic.} At fixed physical block scale $\ell$, the block interaction lives on a lattice of spacing $\ell$. Under \textup{(R3)} it converges to a limit $\Phi^\infty$ that is hypercubic and in general not rotation invariant in any sense. Its anisotropy does not tend to $0$ as $a\to0$. The Symanzik coefficients $a_j^2c_\nu$ refer to the fine cutoff $a_j$ and to a continuum effective description; they are not coefficients of the block measure. A target of the form ``anisotropic block couplings $\to0$'' is therefore false in the block frame. Rotation invariance is a property of the limiting Schwinger functions, to be tested as in (i).
\textup{(iii)} \emph{Symanzik densities are not \hlink{w:hyp:P1}{(P1$'$)} sources.} The dimension-six densities $o_\nu$ are unbounded functions of the continuum field, and they are not lattice observables. Lemma~\ref{w:lem:srcclosure} covers bounded gauge-invariant lattice observables. An insertion bound for $o_\nu$ needs a lattice representative together with moment bounds uniform in $a$, as in \textup{(L1)}.
\textup{(iv)} \emph{What the conditional recursions give.} Discrete recursions $\mathbf c_{j+1}=b^{-\Omega}(I+g_j^2\mathbf A+\mathbf E_j)\mathbf c_j+\mathbf r_j$ give decay $b^{-\omega j}(1+j)^p$ once their coefficients are bounded; $\sum g_k^2\asymp\log j$ produces the logarithm. They describe the expected universality class. They do not bound the lattice Schwinger functions of (i), which is what (L3) needs.
\end{remark}

\begin{lemma}[Energy domain and time regularity]\label{w:lem:energydomain}
Let $H\ge0$ be self-adjoint, $\psi$ a vector with spectral measure $\rho_\psi$, and $\Delta_t(\psi)=\langle\psi,(1-e^{-tH})\psi\rangle$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $t\mapsto\Delta_t(\psi)/t$ is nonincreasing, and $\lim_{t\downarrow0}\Delta_t(\psi)/t=\|H^{1/2}\psi\|^2\in[0,\infty]$. So $\Delta_t(\psi)\le Ct$ for all $t>0$ if and only if $\psi\in\mathrm{Dom}(H^{1/2})$ with $\|H^{1/2}\psi\|^2\le C$.
\item For $0<\alpha<\frac12$, put $K_1=\sup_{t>0}t^{-2\alpha}\Delta_t(\psi)$ and $K_2=\sup_{E>0}E^{2\alpha}\rho_\psi([E,\infty))$. Then $(1-e^{-1})K_2\le K_1\le\frac{2-2\alpha}{1-2\alpha}K_2$.
\item For $0<q\le1$, $\Delta_t(\psi)\le t^{q}\int E^{q}\,d\rho_\psi(E)$, since $1-e^{-u}\le\min(1,u)\le u^q$. A uniform fractional energy moment is a sufficient condition for (ii); for $q<1$ it is strictly stronger than the tail bound.
\item For $a>0$, $\delta\in(0,1)$ and $D_a(\psi)=a^{-1}\Delta_a(\psi)$,
\[
D_a(\psi)\le\|H^{1/2}\psi\|^2\le\frac{\log(1/\delta)}{1-\delta}\,D_a(\psi)+\int_{(a^{-1}\log(1/\delta),\infty)}E\,d\rho_\psi(E).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $x\mapsto(1-e^{-x})/x$ is decreasing on $(0,\infty)$ with limit $1$ at $0$; apply monotone convergence to $\int(1-e^{-tE})t^{-1}d\rho_\psi$. (ii) $\Delta_t\ge\int_{[1/t,\infty)}(1-e^{-tE})\,d\rho_\psi\ge(1-e^{-1})\rho_\psi([1/t,\infty))$, which gives the left inequality. For the right, $1-e^{-x}\le\min(1,x)$, and
\[
t\int_{[0,1/t)}E\,d\rho_\psi\le t\int_0^{1/t}\rho_\psi([u,\infty))\,du\le\frac{K_2\,t^{2\alpha}}{1-2\alpha},
\]
while $\rho_\psi([1/t,\infty))\le K_2t^{2\alpha}$. (iii) The left inequality is $1-e^{-x}\le x$. For the right, $1-e^{-x}$ is concave, so on $[0,\log(1/\delta)]$ it lies above its chord: $x\le\frac{\log(1/\delta)}{1-\delta}(1-e^{-x})$. Apply this with $x=aE$ for $aE\le\log(1/\delta)$, and keep the remaining energies as they are.
\end{proof}

\begin{lemma}[Flow removal with rates]\label{w:lem:flowinterp}
Let $S$ be a translation-invariant state on an algebra containing $F$ and a family $(F^s)_{0<s\le1}$. Suppose that, for $|x|\le1$, $\|F^s-F\|_S\le Cs^q$ and $\|\tau_xF^s-F^s\|_S\le Cs^{-p}|x|^{1/2}$, with $p,q>0$. Then $\|\tau_xF-F\|_S\le3C|x|^{q/(2(p+q))}$ for $|x|\le1$. If the two bounds hold for the lattice states uniformly in $j$, so does the conclusion.
\end{lemma}
\begin{proof}
By invariance, $\|\tau_xF-F\|_S\le2\|F-F^s\|_S+\|\tau_xF^s-F^s\|_S\le2Cs^q+Cs^{-p}|x|^{1/2}$. Take $s=|x|^{1/(2(p+q))}\le1$.
\end{proof}

\begin{remark}[What the symmetry problem now consists of]\label{w:rem:symred}
\textup{(i)} \emph{Translations.} By Lemma~\ref{w:lem:transmod}, \textup{(T)} for the block algebra is one estimate: a translation modulus for the coarse Wilson loops, needed only as $j\to\infty$ at each fixed $\gamma$. For such $\gamma$ the translation is eventually an exact lattice translation, so no interpolation of lattice fields is needed. Moduli for single generators suffice, because $\mathcal C$ is automatically closed under products. For spatially flowed loops the natural mechanism is a swept-surface bound: a uniform $L^2$ bound on the flowed curvature over tubes of bounded volume gives the modulus $|x|^{1/2}$ for the norm in spatial directions. Spatial flow does not regularize in time, so the temporal modulus is a separate input. A four-dimensional flow would supply it, but spoils the exact time supports that reflection positivity uses (the discussion after Proposition~\ref{w:prop:limits}).

\textup{(ii)} \emph{Rotations.} By Corollary~\ref{w:cor:onerot}, \textup{(L3)} is equivalent to vanishing anisotropy at one fixed angle with rational cosine. The analogue of Lemma~\ref{w:lem:onerot} holds with $O(3)$ and the cubic group of the slices, for observables that carry only spatial rotations, such as spatially flowed loops. For the block algebra, \textup{(E4)} also needs a transport of block observables between orientations. The $19$-path map is covariant only under the hypercubic group, and such a transport is not defined here. The action-density observables of \S\ref{w:sec:condrecon} avoid this, because the transport $f\mapsto f\circ g^{-1}$ of test functions is continuous.

\textup{(iii)} \emph{Time regularity and the cutoff.} Lemma~\ref{w:lem:energydomain}(i) identifies a uniform H\"older-$\frac12$ bound in Euclidean time for the squared reflection-positive norm with a uniform bound on the energy of the vector. Part (ii) is the exact exchange between weaker H\"older exponents and spectral tails. Part (iii) shows that a uniform one-step Dirichlet bound controls the energy only together with the spectral weight above the cutoff scale $a^{-1}\log(1/\delta)$: a bound on $a^{-1}\langle\psi,(1-\mathsf T_a)\psi\rangle$ alone does not put $\psi$ in $\mathrm{Dom}(H_a^{1/2})$ uniformly in $a$.

\textup{(iii$'$)} \emph{Time-zero observables.} For $F$ supported in the slice $x_0=0$, $\theta F=F$, and with $\psi=[F]-S(F)\Omega$ one has $\|\tau_tF-F\|^2_{L^2(S)}=2\langle\psi,(1-e^{-tH})\psi\rangle$ for $t\in\Gamma$. So the temporal modulus of such an observable is exactly the quantity of Lemma~\ref{w:lem:energydomain}. The atom of $\rho_\psi$ at $E=0$ contributes nothing to it. By the triangle inequality and invariance, a spatial modulus $C_s|x_{\mathrm{sp}}|^2$ and a temporal modulus $C_t|t|$ combine to $\|\tau_xF-F\|^2\le4C_s|x_{\mathrm{sp}}|^2+4C_t|t|$, that is, exponent $\frac12$ for the norm. The estimates are needed only at dyadic displacements, along $j\to\infty$; continuity in $t$ at fixed $j$ is not needed.

\textup{(iii$''$)} \emph{Interpolating interactions.} If two interactions are written over the same reference measure with the same polymer supports, their convex combination $\Phi^{(t)}=(1-t)\Phi^{(0)}+t\Phi^{(1)}$ has $\sup|\Phi^{(t)}_X|\le B_X=\max_s\sup|\Phi^{(s)}_X|$, so $|e^{-\Phi^{(t)}_X}-1|\le e^{B_X}-1$. Every Koteck\'y--Preiss norm along the path is therefore bounded by the endpoint envelope $\sup_x\sum_{X\ni x}e^{a|X|}(e^{B_X}-1)$. This is an elementary fact. Its use for rotations requires a local representation of the rotated insertion in the same chart, which is not available here; Corollary~\ref{w:cor:onerot} avoids the interpolation altogether.

\textup{(iv)} \emph{Flow removal.} Lemma~\ref{w:lem:flowinterp} carries a modulus from flowed to unflowed observables only with rates. Qualitative convergence $F^s\to F$ together with a constant $C_s\to\infty$ gives nothing.

\textup{(v)} \emph{Separation of the two legs.} The inputs here concern the continuum limit and its symmetries. They are independent of \textup{\hlink{w:hyp:P1}{(P1$'$)}} and \textup{\hlink{w:hyp:P2}{(P2)}}, which enter only through \textup{(Clus)} and the bounds of Theorem~\ref{thm:final}. Neither leg is used to prove the other.
\end{remark}

\begin{lemma}[The clustering bound on bounded gauge-invariant observables]\label{w:lem:srcclosure}
Let $\bar\cA$ be the set of bounded measurable gauge-invariant functions of finitely many links whose support lies in a time slab of bounded thickness. Assume \textup{\hlink{w:hyp:P1}{(P1$'$)}} at scale $\ell$ with constants $(a_0,b,r,K)$. For $F,G\in\bar\cA$ let $H_F\supseteq\operatorname{supp}F$ and $H_G\supseteq\operatorname{supp}G$ be connected link sets meeting $n$ blocks in all. Then, on every periodic lattice of Theorem~\ref{thm:final}, uniformly in $a\le a_*$ and in the volume,
\[
|\Cov(F,G)|\le4r^{-2}a_0K^{3n}e^{2b}\,e^{-b\,d(H_F,H_G)/\ell}\qquad\text{if }\|F\|_\infty,\|G\|_\infty\le1.
\] In particular this holds for every block generator $f\big((V_b)_{b\in X}\big)$, with $X$ a finite set of coarse bonds and $f$ bounded, measurable and invariant under coarse gauge transformations.
\end{lemma}
\begin{proof}
Fix the lattice, and let $E_F=\operatorname{supp}F$. The law $\mu_{E_F}$ of the links in $E_F$ is invariant under the compact group $G_F$ of gauge transformations at the endpoints of these links. Continuous functions are dense in $L^1(\mu_{E_F})$. Composing with the radial retraction onto the disc of radius $\|F\|_\infty$ does not increase the distance to $F$. Averaging over $G_F$ does not increase it either, because $F$ and $\mu_{E_F}$ are invariant. So there are continuous gauge-invariant $F_k$ on $SU(N)^{E_F}$ with $\|F_k\|_\infty\le\|F\|_\infty$ and $\|F_k-F\|_{L^1}\to0$. By \cite{Dur80} and Stone--Weierstrass, as in the proof of Proposition~\ref{w:prop:limits}, each $F_k$ is a uniform limit of polynomials in Wilson loops supported in $E_F$. These lie in $\cA$, have support in $E_F$, and can be taken of norm at most $\|F\|_\infty+\varepsilon$. Treat $G$ in the same way. For bounded $P,Q$,
\[
|\Cov(F,G)-\Cov(P,Q)|\le2\|F-P\|_{L^1}\|G\|_\infty+2\|P\|_\infty\|G-Q\|_{L^1}.
\]
Theorem~\ref{thm:final}(i)(a), applied to $P/(1+\varepsilon)$ and $Q/(1+\varepsilon)$, bounds $|\Cov(P,Q)|$ by $(1+\varepsilon)^2$ times the claimed right side, with the hulls $H_F$, $H_G$, since $\operatorname{supp}P\subset E_F$ and $\operatorname{supp}Q\subset E_G$; this bound does not depend on the approximants. Let the approximation errors and $\varepsilon$ tend to $0$. For block generators: a fine gauge transformation $g$ acts on $A_b$ by $A_b\mapsto g_xA_bg_y^{-1}$, with $x,y$ the coarse endpoints of $b$, and $\Pi(g_xAg_y^{-1})=g_x\Pi(A)g_y^{-1}$. So $f\circ Q$ is gauge-invariant. It is defined off $\{\det A_b=0\}$, a proper algebraic set and hence Haar-null, and the Wilson measure is absolutely continuous with respect to Haar measure.
\end{proof}

\begin{lemma}[Smeared bounded generators]\label{w:lem:smeared}
Let $O\in\bar\cA$ (Lemma~\ref{w:lem:srcclosure}) with $\|O\|_\infty\le1$ and support in a box of physical side $s$ containing $0$, and let $O_x=\tau_xO$ for $x\in a_j\Z^4$. For bounded, compactly supported $g$ on $\R^4$, put $F_j(g)=a_j^4\sum_{x\in a_j\Z^4}g(x)\,O_x$, and let $\omega_j$ be translation-invariant states at spacing $a_j$; in (ii), the periodic states of Theorem~\ref{thm:final}.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{For bounded functionals.} $|F_j(g)-F_j(g')|\le\|g-g'\|_\infty\,|B+B_{a_*}|$ whenever $g,g'$ vanish off a bounded set $B$. Hence the Schwinger functions $\omega_j(F_j(g_1)\cdots F_j(g_n))$ have convergent subsequences for all $g_i\in C_c(\R^4)$. Every limit is invariant under all translations, and satisfies \textup{(T)} on the algebra generated by the $F(g)$.
\item \emph{Under \textup{\hlink{w:hyp:P1}{(P1$'$)}}.} Let $\varphi(t)=\min\big\{2,\ 4r^{-2}a_0K_{\mathrm{ex}}^{6n_s}e^{2b}\,e^{-b(t-s)_+/\ell}\big\}$, with $n_s$ the largest number of blocks met by a box of side $s$, $K_{\mathrm{ex}}$ the constant $K$ of \hlink{w:hyp:P1}{(P1$'$)}, and $K=\int_{\R^4}\varphi\big((|w|_\infty-a_*)_+\big)\,dw<\infty$. Then, uniformly in $j$ and in $g$,
\[
\Var_{\omega_j}\big(F_j(g)\big)\le K\,a_j^4\sum_x|g(x)|^2 ,
\]
and for $g\in C^1_c$ and $\gamma\in a_j\Z^4$, $\|\tau_\gamma F_j(g)-F_j(g)\|_{L^2(\omega_j)}^2\le K\,|\gamma|^2\,\|\nabla g\|_\infty^2\,|\operatorname{supp}g+B_{|\gamma|+a_*}|$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $|O_x|\le1$, and $a_j^4\#\{x\in a_j\Z^4\cap B\}\le|B+B_{a_*}|$. Bounded and equicontinuous families on a separable space give a diagonal subsequence, as in the proof of Theorem~\ref{w:thm:condrecon}(i). For $\gamma\in a_j\Z^4$, $\tau_\gamma F_j(g)=F_j(g(\cdot-\gamma))$ exactly, so the limits are invariant under $\Gamma'=\bigcup_ja_j\Z^4$, which is dense; continuity in $g$ extends the invariance to $\R^4$. The bound $\|F(g(\cdot-\gamma))-F(g)\|\le\|g(\cdot-\gamma)-g\|_\infty|B+B_{a_*}|\to0$ is a modulus in the sense of Lemma~\ref{w:lem:transmod}. The proof of that lemma applies verbatim to the positive functional the limit defines on the $*$-algebra generated by the symbols $F(g)$, since $F_j(g)$ is linear in $g$; this gives \textup{(T)}.
(ii) $\bar O_x\in\bar\cA$, and the supports of $O_x,O_y$ are at distance at least $(|x-y|_\infty-s)_+$. Lemma~\ref{w:lem:srcclosure}, with the boxes as hulls, so that $n\le2n_s$, together with $|\Cov|\le2$, gives $|\Cov(\bar O_x,O_y)|\le\varphi(|x-y|_\infty)$. With $|g(x)g(y)|\le\frac12(|g(x)|^2+|g(y)|^2)$,
\[
\Var\big(F_j(g)\big)\le a_j^8\sum_{x,y}|g(x)||g(y)|\varphi(|x-y|_\infty)\le\Big(a_j^4\sum_x|g(x)|^2\Big)\sup_xa_j^4\sum_y\varphi(|x-y|_\infty).
\]
Since $\varphi$ is nonincreasing and $|w|_\infty\le|z|_\infty+a_j/2$ on the cube of side $a_j$ around $z$, $a_j^4\sum_z\varphi(|z|_\infty)\le K$. For the increment, $\E[F_j(g(\cdot-\gamma)-g)]=0$ by translation invariance, so the squared norm is a variance, and $|g(x-\gamma)-g(x)|\le|\gamma|\,\|\nabla g\|_\infty$ on $\operatorname{supp}g+B_{|\gamma|}$.
\end{proof}

\begin{remark}[Scope of the smeared route]\label{w:rem:smeared}
\textup{(i)} For smeared bounded generators, \textup{(T)} is automatic. \textup{\hlink{w:hyp:P1}{(P1$'$)}} adds an $L^2$ bound: the covariance operator of the smeared field is bounded on $L^2(\R^4)$ by $K$, independently of the size of the support. The rotation input of Corollary~\ref{w:cor:onerot} is not automatic: $O$ is covariant only under the hypercubic group.
\textup{(ii)} A positive variance $\Var_{\omega_j}(O)>0$ at each spacing does not pass to the limit. A limiting vector $[F(g)]-S(F(g))\Omega\ne0$ is the input \textup{(NT)} of Theorem~\ref{w:thm:OSR4}, or \hlink{hyp:NT}{(NT$_\ell$)} in quantitative form.
\textup{(iii)} The Stone--Weierstrass step in Lemma~\ref{w:lem:transmod}(iii) takes place on the fixed coarse configuration space $SU(N)^{B_n(O)}$ of a dyadic box $O$, so it involves no approximation that has to be uniform in $j$. Approximating a block observable by fine-lattice loops would need such uniformity, and it is not used.
\textup{(iv)} In the energy of a vector, only the part orthogonal to $\Omega$ counts: the spectral atom of $\rho_\psi$ at $E=0$ contributes nothing in Lemma~\ref{w:lem:energydomain}.
\textup{(v)} \emph{Source class.} Lemma~\ref{w:lem:srcclosure} puts the canonical block generators, and every fixed finite product of them, inside the clustering bound. The constant depends only on the number of blocks met by the support, not on the degree of the composite. The approximation by Wilson loops is carried out at each fixed spacing, and the resulting bound does not depend on the approximants, so no approximation uniform in $j$ is needed. This is a two-point statement. It does not assert that \textup{\hlink{w:hyp:P1}{(P1$'$)}} itself holds with these functions as sources.
\textup{(vi)} \emph{Translations versus rotations.} For smeared bounded generators the translation half of a joint regularity statement holds by (i), and \textup{\hlink{w:hyp:P1}{(P1$'$)}} upgrades it to an $L^2$ bound. The rotation half is not supplied by \textup{\hlink{w:hyp:P1}{(P1$'$)}}. By Corollary~\ref{w:cor:onerot}, it is needed only at one angle, on the action-density test space, where the transport $f\mapsto f\circ R^{-1}$ is defined for every $R$.
\end{remark}

\begin{lemma}[Temporal energy in the Hamiltonian lattice formulation]\label{w:lem:gst}
On a finite spatial lattice let $H=H_{\mathrm{KS}}$ be the Kogut--Susskind Hamiltonian of Proposition~\ref{prop:canon}(iv), restricted to gauge-invariant states, with ground state $\Omega_0$ and ground energy $E_0$. Then $\Omega_0$ may be taken smooth and strictly positive, and for every smooth gauge-invariant function $F$ of the spatial links,
\[
\big\langle F\Omega_0,(H-E_0)F\Omega_0\big\rangle=\frac{g_0^2}{2a}\sum_{l}\sum_a\int\big|X^a_lF\big|^2\,\Omega_0^2\,dU,
\]
with $X^a_l$ the left-invariant vector fields of Proposition~\ref{prop:canon}(ii). In particular, the temporal energy of a time-zero vector equals $\frac{g_0^2}{2a}$ times the Dirichlet form of the ground-state measure $\Omega_0^2\,dU$.
\end{lemma}
\begin{proof}
$H=\frac{g_0^2}{2a}\sum_l(-\Delta_l)+W$, with $W$ a smooth bounded multiplication operator, on a compact Riemannian manifold. Elliptic regularity and Perron--Frobenius (the heat semigroup is positivity improving) give a smooth positive $\Omega_0$. For a Schr\"odinger operator $-c\Delta+W$ with $(-c\Delta+W)\Omega_0=E_0\Omega_0$, integration by parts gives $\langle F\Omega_0,(-c\Delta+W-E_0)F\Omega_0\rangle=c\int|\nabla F|^2\Omega_0^2$, the ground-state transform. Here $c=g_0^2/(2a)$ and $|\nabla F|^2=\sum_{l,a}|X^a_lF|^2$.
\end{proof}

\begin{lemma}[Gaussian path sum]\label{w:lem:pathsum}
Let $p_{t}(\ell,e)$ be a symmetric Markov semigroup kernel on the spatial links of spacing $a$, with $p_{t}(\ell,e)\le Ca^3t^{-3/2}e^{-c\,d(\ell,e)^2/t}$ in physical units. Let $\gamma_a$ be lattice approximations of a fixed loop of length $L_\gamma$ with $O(L_\gamma/a)$ links, such that each link has at most $C_\gamma$ links of $\gamma_a$ at distance in $[ka,(k+1)a)$, for every $k\ge0$. Then for $a\le\sqrt t$,
\[
\sum_e\Big(\sum_{\ell\in\gamma_a}p_{t}(\ell,e)\Big)^2=\sum_{\ell,\ell'\in\gamma_a}p_{2t}(\ell,\ell')\ \le\ C'\,\frac{L_\gamma\,a}{t},
\]
with $C'$ depending only on $C,c,C_\gamma$.
\end{lemma}
\begin{proof}
Expand the square, and use symmetry and the semigroup property, $\sum_ep_t(\ell,e)p_t(e,\ell')=p_{2t}(\ell,\ell')$. By hypothesis, $p_{2t}(\ell,\ell')\le Ca^3(2t)^{-3/2}e^{-c\,d(\ell,\ell')^2/2t}$. For fixed $\ell$, $\sum_{\ell'\in\gamma_a}e^{-c\,d^2/2t}\le C_\gamma\sum_{k\ge0}e^{-ck^2a^2/2t}\le C_\gamma\big(1+\sqrt{\pi t/2c}\,/a\big)$. Summing over the $O(L_\gamma/a)$ links $\ell$ gives a bound $O\big(L_\gamma a^2t^{-3/2}(1+\sqrt t/a)\big)$, which is $O(L_\gamma a/t)$ for $a\le\sqrt t$.
\end{proof}

\begin{lemma}[Entrywise domination of a block semigroup]\label{w:lem:entrydom}
Let $\mathcal X=\bigoplus_{x\in\mathsf V}\C^n$ over a countable set $\mathsf V$. Let $H=D+W$ be bounded on $\ell^2(\mathsf V;\C^n)$, where:
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item $D=\bigoplus_xD_x$ is block diagonal with $\tfrac12(D_x+D_x^*)\succeq d(x)$;
\item $W$ has vanishing diagonal blocks and $\|W_{xy}\|\le w(x,y)$, with $\sup_x\sum_yw(x,y)<\infty$ and $\sup_y\sum_xw(x,y)<\infty$.
\end{itemize}
Let $h$ be the scalar matrix $h=\operatorname{diag}(d)-w$. Then for $t\ge0$,
\[
\big\|(e^{-tH})_{xy}\big\|\le(e^{-th})_{xy}.
\]
The same bound holds for time-ordered propagators of $H(s)=D(s)+W(s)$, with $d$ and $w$ depending on $s$.
\end{lemma}
\begin{proof}
$\frac{d}{ds}\|e^{-sD_x}v\|^2=-2\Re\langle e^{-sD_x}v,D_xe^{-sD_x}v\rangle\le-2d(x)\|e^{-sD_x}v\|^2$, so $\|e^{-sD_x}\|\le e^{-sd(x)}$. Expand $e^{-tH}$ in the Dyson series in $W$ around $e^{-tD}$, which converges in norm. Bound each entry of the $n$-th term by the corresponding entry of the $n$-th term of the series for $e^{-th}$ around $e^{-t\operatorname{diag}(d)}$, whose entries are all nonnegative. Summing gives the claim. The time-dependent case is the same argument applied to the time-ordered series.
\end{proof}

\begin{remark}[The temporal energy of flowed loops]\label{w:rem:temporal}
\textup{(i)} Lemma~\ref{w:lem:gst} is the exact form, in the Hamiltonian formulation, of a comparison between the transfer generator and an electric Dirichlet form. For the isotropic Wilson transfer matrix $\mathsf T_a=V^{1/2}KV^{1/2}$ no such identity holds. The operator $-a^{-1}\log$ of the ground-state transform of $\mathsf T_a$ is not the Casimir form. A comparison with it needs control of the character multipliers $-\log(\hat c_R/\hat c_0)$ against $C_2(R)$, of the potential sandwich, and of the ground-state transform, uniformly in $a$; it is open.
\textup{(ii)} If the linearized spatial flow obeys a Gaussian bound $|D_eU^s_\ell|\le M\,p_{cs}(\ell,e)$, then Lemma~\ref{w:lem:pathsum} with $t=cs$ gives $\frac{g^2}{a}\sum_{e,a}|X^a_eW^s_\gamma|^2\le C_NM^2\,g^2L_\gamma/(cs)$. With Lemma~\ref{w:lem:gst}, the temporal energy of a flowed loop is then bounded uniformly in $a$ in the Hamiltonian formulation. The Gaussian bound for the nonlinear lattice flow around arbitrary configurations is the open input. The weak-field computation does not supply it.
\textup{(iii)} \emph{What a Feynman--Kac argument gives.} Lemma~\ref{w:lem:entrydom} needs no Weitzenb\"ock structure $\nabla^*\nabla+\mathcal V$ for the linearized flow. Write its generator as diagonal blocks plus off-diagonal blocks.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{The domination.} Suppose the scalar matrix $h$ satisfies $h\ge\Delta-v$ entrywise, with $\Delta$ the scalar graph Laplacian and $v\ge0$ a diagonal deficit. Then $|D_eU^s_\ell|\le(e^{-s(\Delta-v)})_{\ell e}=p_s(\ell,e)\,\E^{\mathrm{bridge}}_{e\to\ell}e^{\int_0^sv}$. The deficit and any off-diagonal excess come from $\mathbf 1-U_p$ and from the flow-gauge terms.
\item \emph{No bound uniform in the configuration.} Since $\|\mathbf 1-U_p\|\le2$ for every configuration, a deficit bound that holds for all $U$ is of order one in lattice units, that is of order $a^{-2}$ in physical units. The Kato quantity $\int_0^t\sum_zp_s(e,z)v(z)\,ds$ is then of order $t/a^2$. So a deterministic, configuration-uniform multiplier bound fails as $a\to0$.
\item \emph{What can hold.} Only a probabilistic version can hold uniformly in $a$, such as exponential moments of the random Kato norm under the Wilson measure, or a restriction to a small-field set paid for by a polymer bound. It must also be a joint estimate along the loop, because Lemma~\ref{w:lem:pathsum} uses the square of the sum over $\ell$. Bounds on the individual multipliers do not give that.
\end{itemize}
\textup{(iv)} \emph{A uniform multiplier is inconsistent with a nontrivial limit.} Suppose, in the Hamiltonian formulation, that the Gaussian bound of (ii) holds with $M$ independent of $a_j$, and that the Kogut--Susskind Hamiltonians have a gap $m>0$ on $\Omega_0^\perp$ uniformly in $j$. Write $\psi_j=W^\tau_\gamma\Omega_0-\langle W^\tau_\gamma\rangle\Omega_0$. Then Lemma~\ref{w:lem:gst} gives
\[
\Var_j(W^\tau_\gamma)=\|\psi_j\|^2\le m^{-1}\langle\psi_j,(H-E_0)\psi_j\rangle\le C_NM^2\,g_0(a_j)^2L_\gamma/(c\,s\,m).
\]
Since $g_0(a_j)\to0$, the variance tends to $0$, and every limit of $W^\tau_\gamma$ is a multiple of $\Omega$.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{Consequence.} Under a uniform gap, a nontrivial flowed-loop limit therefore requires $\liminf_jg_0(a_j)M_j>0$. The multiplier, as a supremum or moment over configurations, must grow at least like $g_0^{-1}\asymp(\log\frac1{a\Lambda})^{1/2}$.
\item \emph{Why this is expected.} Fluctuations of a flowed loop are governed by the running coupling at $\sqrt\tau$, not by $g_0$; at fixed order in $g_0$ they vanish as $a\to0$.
\item \emph{The right target.} It is $\sup_jg_0(a_j)^2M_j^2<\infty$, an $O(1)$ temporal energy, and not a bound on $M$ uniform in $a$. Since $M=1$ exactly at $U=\mathbf 1$, the growth must come from typical rough configurations. This is a further reason why the configuration-uniform version in (iii) is the wrong statement.
\end{itemize}
\end{remark}

\section{Shadows, stochastic quantization, and topology}\label{sh:sec}
This section collects results on the shadow theory of Theorem~\ref{thm:nogo}, the transport decomposition of \S\ref{tc:sec}, auxiliary matter, mean-action data, the Langevin (Parisi--Wu) dynamics, and the topology of centre phases. Each statement carries its status. \textbf{Nothing in this section proves the mass gap, confinement, or Hypothesis~\ref{lem:31} uniformly in $a$.} Proved statements are either exact identities, fixed-spacing bounds, strong-coupling bounds, or no-go results; everything that would close the open problems is stated as a hypothesis or a conditional theorem.

Two quantities called $\rho_2$ occur and must not be confused: the vortex \emph{density} $\rho_2^{\mathrm{dens}}$ of Definition~\ref{def:rho2}, bounded by Theorems~\ref{thm:dilute} and~\ref{thm:closeH2} and Corollary~\ref{tc:cor:zQ}, and the flux \emph{tension} ${\rhoT}$ of Definition~\ref{w:def:rho2}, which enters Theorem~\ref{thm:main}(ii).

\subsection{The shadow ledger}\label{sh:sec:ledger}
Throughout, $T$ is a theory in the class of Theorem~\ref{thm:nogo} and $T'$ its shadow, obtained by adjoining the independent flat $\Z_N$ field $\sigma$.

\begin{proposition}[What the shadow leaves unchanged]\label{sh:prop:invariant}
For every block $Q$ and exterior $\eta$, the following coincide for $T$ and $T'$: the coarse weight $W(\eta,\cdot)$ and its remainder $\Phi_Q$, the currents $J_{vw}(\eta)$, the good sets $E_{\mathrm{osc}}(Q)$ and $E_{\mathrm{sob}}(Q)$, the block twist ratios $z^{(w)}_Q(\eta)=\E_{Q,\eta}[e^{-Y^{(w)}_Q}]$, the effective costs $Y_k$, and therefore Conditions~\ref{cond:S}, \ref{cond:M}, Hypothesis~\ref{lem:31}$(*)$ and the density $\rho_2^{\mathrm{dens}}$, each computed from the $U$-field.
\end{proposition}
\begin{proof}
Each listed object is an expectation, conditional expectation or function of such, under the law of the $U$-field: $W$ is the log-density of the coarse variables under $\mu_{Q,\eta}$, $\Phi_Q$ and $J_{vw}$ are defined from $W$, the good sets from $\Phi_Q$, $J_{vw}$ and $\xi$, and $z_Q$, $Y_k$ from $Y_Q$, which depends on $U$ alone. By Lemma~\ref{lem:sameUlaw} the periodic $U$-laws of $T$ and $T'$ agree, and $\sigma$ is independent of $U$, so all conditional $U$-laws agree. Each object is therefore $U$-determined in the sense of Definition~\ref{def:Udet}.
\end{proof}

\begin{corollary}[No density-to-tension inequality]\label{sh:cor:nobridge}
Let $c>0$. If ${\rhoT}(T)\ge c\,\rho_2^{\mathrm{dens}}(T)$ for every $T$ in the class, then $\rho_2^{\mathrm{dens}}(T)=0$ for every $T$ in the class. The same holds with $\rho_2^{\mathrm{dens}}$ replaced by any of the constants $c_*$, $c_0^{\mathrm S}e^{-C_0}$ or $q_*(1-\varepsilon)/\ell^2$ of the density chain.
\end{corollary}
\begin{proof}
$\Psi=c\,\rho_2^{\mathrm{dens}}$ is $U$-determined by Proposition~\ref{sh:prop:invariant}. Apply Theorem~\ref{prop:nofpbridge}; $\rho_2^{\mathrm{dens}}\ge0$ by definition.
\end{proof}

\begin{corollary}[Quasi-local no-go]\label{sh:cor:quasilocal}
Let $\mathfrak P$ be any property of a theory that depends only on its block law, its block specification, and the joint law of its local gauge-invariant observables, contractible Wilson loops and their area law included. If $\mathfrak P(T)$ holds for some $T$ in the class, then the implication $\mathfrak P\Rightarrow{\rhoT}>0$ is false on the class.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:nogo}, $T'$ has the same block law, block specification and local correlations, so $\mathfrak P(T')$ holds, while ${\rhoT}(T')=0$.
\end{proof}

\begin{proposition}[Hypothesis H at fixed spacing]\label{sh:prop:fixedH}
For every $a$, $Q$, $\eta$ and $z\ne1$, $|Y_Q|\le\beta|1-z|\,|P_*|$ pointwise. Hence $|Y_k|\le\beta|1-z|(\ell/a)^2$ for every $k$, \textup{(B$_k$)} of Definition~\ref{def:closures} holds with $A$ the whole space, $p=1$ and $B=\beta|1-z|(\ell/a)^2$, Hypothesis~\ref{lem:31}$(*)$ holds with $C_0(a)=\beta|1-z|(\ell/a)^2$, and $z_Q(\eta)\ge\exp\{-\beta|1-z|(\ell/a)^2\}$. The same bounds hold for $T'$.
\end{proposition}
\begin{proof}
$Y_Q=\frac\beta N\sum_{p\in P_*}\Re\Tr\big((1-z)U_p\big)$ and $|\Re\Tr((1-z)U_p)|\le N|1-z|$ for unitary $U_p$. Conditional expectations preserve the bounds $e^{\mp B}$ on $e^{-Y_Q}$. Theorem~\ref{thm:equiv}(ii),(i). The last sentence is Proposition~\ref{sh:prop:invariant}.
\end{proof}

\begin{remark}[What is open in Hypothesis H]\label{sh:rem:Hopen}
$C_0(a)\to\infty$ as $a\to0$ at fixed $\ell$, and Remark~\ref{rem:Hcorr} shows that no bound on the \emph{bare} cost can be uniform. Uniform $(*)$ is OPEN. By Proposition~\ref{sh:prop:invariant} it holds for $T'$ if and only if it holds for $T$: the shadow does \emph{not} test Hypothesis~H. It tests the bridge from the density to the tension, which Corollary~\ref{sh:cor:nobridge} shows cannot be built from $U$-determined data. A proof of ${\rhoT}>0$ must use the twisted partition function of the full theory, the object that Theorem~\ref{thm:nogo} sets to zero in $T'$ through the fibre remainder $\Xi_k$.
\end{remark}

\begin{proposition}[Shadow amortization]\label{sh:prop:amort}
Let $T$ be as in Lemma~\ref{tc:lem:transport} or~\ref{tc:lem:jacobian}, write $\widetilde Y_T$ for $Y_T$ or $Y^J_T$, and let $A\in\G_{k_c}$ with $\mu(A)>0$. Then
\[
\E[Y_{k_c}\mid A]\ \le\ \E[\widetilde Y_T\mid A].
\]
Consequently, if $\widetilde Y_T=X+R$ with $\sup\big|\E[X\mid A_z]\big|\le C_{\mathrm{sh}}$ \textup{(H1)} and $\sup\E[|R|\mid A_z]\le C_{\mathrm{tr}}$ \textup{(H2)}, the suprema over $a$, $z\ne1$ and $\eta\in E_{\mathrm{osc}}$, then $\sup\E[Y_{k_c}\mid A_z]\le C_{\mathrm{sh}}+C_{\mathrm{tr}}$ \textup{(H3)}, and Corollary~\ref{tc:cor:zQ} applies with $C_0=C_{\mathrm{sh}}+C_{\mathrm{tr}}$.
\end{proposition}
\begin{proof}
Proposition~\ref{tc:prop:decomp}(iv), valid for $Y^J_T$ by Lemma~\ref{tc:lem:jacobian}, with $D_k\ge0$; then linearity of conditional expectation.
\end{proof}

\begin{remark}[Status of (H1)--(H3) and (T1)--(T3)]\label{sh:rem:H123}
Proposition~\ref{sh:prop:amort} is the conditioned form of Proposition~\ref{prop:Yvar}(ii). Since the remainder $R$ is defined by the splitting, (H2) carries the content. At fixed spacing everything closes: with $T=\mathrm{id}$, (T1) $=\E[Y_Q\mid A]\le\beta|1-z|(\ell/a)^2$ by Proposition~\ref{sh:prop:fixedH}, and (H1)--(H3) hold with $X=Y_Q$, $R=0$. Uniformly in $a$, (T1)--(T3) and (H1)--(H2) are OPEN. For a deterministic $\lambda_\omega$-preserving $T$ the classical part of (T1) is $c_{\mathrm{tw}}\beta(a)$ (Remark~\ref{rem:Yvar}(i)); in the one-loop picture the logarithm is removed by the variance (T2), which Proposition~\ref{sh:prop:amort} discards, so a uniform (H1) is expected only for maps with a Jacobian (not proved).
\end{remark}

\begin{lemma}[Quartic cancellation]\label{sh:lem:quartic}\emph{(proved; continuum, algebraic)}
For $\mathfrak{su}(N)$-valued fields with $\bar D_\mu=\partial_\mu-i[\mathcal B_\mu,\cdot]$, put $\bar{\mathcal F}=\mathcal F[\mathcal B]$, $f_{\mu\nu}=\bar D_\mu A_\nu-\bar D_\nu A_\mu$, $f^0_{\mu\nu}=\partial_\mu A_\nu-\partial_\nu A_\mu$ and $q_{\mu\nu}=-i[A_\mu,A_\nu]$. Then $\mathcal F[\mathcal B+A]=\bar{\mathcal F}+f+q$, $\mathcal F[A]=f^0+q$, and
\[
\Tr\mathcal F[\mathcal B+A]^2-\Tr\mathcal F[A]^2=\Tr\bar{\mathcal F}^2+2\Tr(\bar{\mathcal F}f)+2\Tr(\bar{\mathcal F}q)+\Tr\big(f^2-(f^0)^2\big)+2\Tr\big((f-f^0)q\big).
\]
The difference contains no term of degree $4$ in $A$; its degree-$3$ part $2\Tr((f-f^0)q)$ is linear in $\mathcal B$.
\end{lemma}
\begin{proof}
Expand $[\mathcal B_\mu+A_\mu,\mathcal B_\nu+A_\nu]$; the cross terms give $\bar D_\mu A_\nu-\bar D_\nu A_\mu-f^0_{\mu\nu}$. Square and subtract; $\Tr q^2$ cancels, and $f-f^0=-i([\mathcal B_\mu,A_\nu]-[\mathcal B_\nu,A_\mu])$ is linear in both $\mathcal B$ and $A$.
\end{proof}
\noindent On the lattice $U=e^{iaA}$ makes the action non-polynomial; the lemma describes the continuum bookkeeping of Remark~\ref{tc:rem:status}(iii$'$), where $2\Tr(\bar{\mathcal F}q)$ supplies half of the spin coupling responsible for anti-screening.

\subsection{The two outputs}\label{sh:sec:twoout}
\begin{remark}[Gap and confinement, kept apart]\label{sh:rem:twoout}
\textup{(i)} \emph{Gap.} Corollary~\ref{cor:marginGap} gives, under \textup{\hlink{led:UV}{(UV)}}, \textup{(R3)}, \hlink{hyp:Ddiamond}{(D$_\diamond$)}, \hlink{uv:G}{(G)}, and for its continuum part \hlink{def:OL}{(OL)} and \hlink{cont:C1}{(C1)}--\hlink{cont:C5}{(C5)},
\[
\Spec(H_a)\subset\{0\}\cup\Big[\frac1{\ell_\diamond}\min\Big\{\gamma,\frac{\gamma\delta}{4A_*}\Big\},\infty\Big),\qquad A_*=\|\Phi^\infty_\diamond\|_{\sharp,\gamma}+\sup_{a\le a_0}\varepsilon_a<\infty,
\]
on the closure of the centred block-observable vectors. CONDITIONAL. The interaction norm stays in the rate; $A_*$ is finite under the hypotheses themselves, since (D$_\diamond$) gives $\|\Phi^\infty_\diamond\|_{\sharp,\gamma}<\infty$ and (R3) gives $\varepsilon_a\to0$. The open inputs are (D$_\diamond$), (R3) and (G), not a separate bound on $A$. The \emph{full} gap needs in addition ${\rhoT}>0$ and \hlink{uv:N}{(N)}, and then $m_{\mathrm{gap}}\ge\min\{m_{\mathrm D}/\ell_\diamond,{\rhoT}L_3\}$ (Corollary~\ref{cor:marginGap}(v)); so the two outputs are not independent at the level of the full gap.
\textup{(ii)} \emph{Confinement.} Two distinct quantities:
\[
\begin{array}{ccccc}
(*)&\Longrightarrow&c_*&\Longrightarrow&\rho_2^{\mathrm{dens}}\ge q_*(1-\varepsilon)/\ell^2\\
&&&&\big\downarrow\ \text{no $U$-determined bridge (Corollary~\ref{sh:cor:nobridge})}\\
&&&&{\rhoT}>0\ \Longrightarrow\ \sigma\ge{\rhoT}\quad\text{(Proposition~\ref{prop:torusroute}(iii), \cite{TY85,Kan08})}.
\end{array}
\]
The top row is CONDITIONAL on uniform $(*)$. Improving it, or its constants, cannot by itself give ${\rhoT}>0$.
\textup{(iii)} \emph{The target for the tension.} It is $\hyperref[core:T]{(\mathfrak T)}$: ${\rhoT}(a;L)\ge\rho_*>0$ for all $a\le a_*$ and all spatial tori, that is $1-z_T\le C\,e^{-\rho_*L_0L_3}$ with $L_0,L_3$ in physical units. The relevant object is the twisted partition function $Z(k)$ of the Wilson theory, whose ratios are the Fourier transform of the flux-sector law (Theorem~\ref{thm:fluxmeasure}). Two cautions. \emph{Direction:} confinement needs $z_T$ close to $1$, so an \emph{upper} bound on a twisted ratio, $Z(1)/Z(0)\le Ce^{-\tau\ell^2/a^2}$, points toward deconfinement (Remark~\ref{rem:Yvar}(iv)). \emph{Units:} a rate in lattice units that stays away from zero would give a tension of order $\tau/a^2\to\infty$; a uniform statement must be in physical units.
\textup{(iv)} \emph{What escapes Theorem~\ref{prop:nofpbridge}.} The theorem excludes bounds valid on the whole class of Theorem~\ref{thm:nogo}. For the Wilson theory itself, $z_T$ is an expectation of $e^{-Y}$ under its own $U$-law, but the same formula applied to the shadow gives the wrong value. A proof of $(\mathfrak T)$ must therefore use something that holds for the Wilson twisted weight and fails for the shadow: the twist enters only through the plaquette factors $z_p$, with no hard flatness constraint on a hidden field.
\end{remark}

\subsection{Auxiliary matter: the ghost quark}\label{sh:sec:ghost}
\begin{proposition}[Determinant cancellation]\label{sh:prop:ghost}
Let $M$ be an invertible complex $n\times n$ matrix and $Q=M^\dagger M$. With Grassmann fields $\psi_1,\psi_2,\bar\psi_1,\bar\psi_2$ and a commuting complex field $\phi$ with measure $\prod_i\pi^{-1}d\Re\phi_i\,d\Im\phi_i$,
\[
\int e^{-\sum_{j=1}^2\bar\psi_jM\psi_j-\phi^\dagger Q\phi}=\frac{(\det M)^2}{\det(M^\dagger M)}=\frac{\det M}{\overline{\det M}},
\]
which equals $1$ if and only if $\det M\in\mathbb R$.
\end{proposition}
\begin{proof}
Berezin integration gives $\det M$ per Grassmann flavour; the Gaussian integral gives $(\det Q)^{-1}$ for $Q>0$, and $Q>0$ because $M$ is invertible. $\det(M^\dagger M)=|\det M|^2$.
\end{proof}

\begin{corollary}[The ghost-quark sector carries no information]\label{sh:cor:ghost}
Let $M[U]$ be a lattice Dirac operator, invertible with real determinant for every $U$ (for instance a $\gamma_5$-hermitian Wilson operator with $m>0$ large enough), and couple it to the links only, so that the plaquette twist does not enter it. Then for every twist $z$ and every measurable $F(U)$,
\[
Z^{(z)}_{\mathrm{ext}}=Z^{(z)}_{\mathrm{YM}},\qquad\E_{\mathrm{ext}}^{(z)}[F]=\E^{(z)}_{\mathrm{YM}}[F].
\]
In particular $z_Q$, $Y_k$, $(*)$, $\rho_2^{\mathrm{dens}}$, $z_T$ and ${\rhoT}$ are unchanged.
\end{corollary}
\begin{proof}
Proposition~\ref{sh:prop:ghost} configuration by configuration; integrate against $e^{-S^{(z)}}dU$.
\end{proof}

\begin{remark}[What the ghost quark means for the paper]\label{sh:rem:ghost}
\textup{(i)} The ghost quark is a partially quenched device: valence correlators can be computed while the gauge-field law is untouched. Corollary~\ref{sh:cor:ghost} is the reason it is safe, and also the reason it cannot help: a construction that leaves every gauge-field expectation invariant cannot separate Yang--Mills from anything, and cannot supply any estimate on $(*)$, on ${\rhoT}$, or on the gap.
\textup{(ii)} Faddeev--Popov ghosts are a different object: anticommuting scalars representing $\det M_{\mathrm{FP}}$ in gauge-fixed integrals; their expectations are $U$-determined (Lemma~\ref{lem:Udet}(iv)).
\textup{(iii)} Matter that does change the measure, dynamical fundamental quarks, breaks the centre symmetry explicitly. The flux sectors then cease to be superselected, Wilson loops eventually obey a perimeter law (string breaking), and ${\rhoT}$ is no longer an order parameter. If the twist is imposed through boundary conditions rather than plaquette factors, fundamental fields are not compatible with it without additional flavour structure.
\end{remark}

\subsection{Mean-action data}\label{sh:sec:vev}
\begin{proposition}[Mean-action bracket]\label{sh:prop:vev}
For a block twist with $F_Q=-\log z_Q(\eta)$, and likewise for a torus twist with $F=-\log z$,
\[
\E^{(z)}[Y]\ \le\ F\ \le\ \E[Y],
\]
where $\E$ is the untwisted and $\E^{(z)}$ the twisted Gibbs measure. If $\E_{\mu_{Q,\eta}}[Y_Q]\le X$ for every $\eta\in E_{\mathrm{good}}(Q)$ and all $w\ne1$, then $\rho_2^{\mathrm{dens}}\ge q_*(1-\varepsilon)/\ell^2$ with $c_*=e^{-X}$.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:exact}(ii) at depth $0$; then Theorem~\ref{thm:dilute}.
\end{proof}

\begin{remark}[How to read a mean-action value]\label{sh:rem:vev}
Theorem~\ref{cl2:mean} states and proves the inequalities used here, and gives a bound that is uniform in the spacing for twists of the box.
\textup{(i)} \emph{Direction.} A mean of $Y$ sampled under the \emph{untwisted} law is an upper bound on the twist cost and points toward confinement; sampled under the \emph{twisted} law it is a lower bound and points the other way (Remark~\ref{rem:Yvar}(iv)).
\textup{(ii)} \emph{Size.} Means are dominated by ultraviolet fluctuations: in the data of Table~\ref{tab:num:D} the integrand runs between $\pm465$ while $F=0.02\pm0.15$. A mean of order $10^2$ yields $c_*\approx e^{-10^2}$, a positive but very weak bound on $\rho_2^{\mathrm{dens}}$ only.
\textup{(iii)} \emph{Uniformity.} A value at one spacing cannot show uniformity: a logarithm in $a$ is invisible at a single $\beta$. The informative experiment is $F(\beta)=\int_0^1\E_\lambda[Y]\,d\lambda$ along a line of constant physics at fixed $\ell$ (Remark~\ref{rem:cumulant}); bounded $F(\beta)$ is numerical evidence for uniform $(*)$.
\textup{(iv)} \emph{Tension.} Twisted-ensemble measurements of the \emph{torus} twist measure ${\rhoT}$ of the Wilson theory itself through Theorem~\ref{w:thm:rho2}. Theorem~\ref{prop:nofpbridge} concerns proofs valid on the whole class, not measurements on $T$.
\textup{(v)} \emph{Record.} A value $\E[S_\alpha-S_{\mathrm{YM}}]\approx137-42=95$ was reported during the preparation of this version; the action $S_\alpha$, the sampling measure, the lattice and the twist geometry were not recorded, so it is not used here.
\end{remark}

\subsection{Stochastic quantization and the Bakry--\'Emery tensor}\label{sh:sec:PW}
Let $M=SU(N)^E$ with the product metric $|X|^2=-\Tr X^2$, $S=S_W^{(z)}=\beta\sum_p\sigma(z_pU_p)$ with $z_p\in\Z_N$, $\mu_{a,z}=e^{-S}\prod dU_e/Z_{a,z}$, and $\mathcal L=\Delta-\nabla S\cdot\nabla$, the generator of the Langevin equation $dU=-\nabla S\,ds+\sqrt2\,dB_s$ of Parisi and Wu \cite{PW81} on $M$, with $B$ Brownian motion; $P_s=e^{s\mathcal L}$. In the continuum the corresponding equation has no normalizable stationary law in $A$, because gauge directions diffuse freely; Zwanziger's orbit drift \cite{Zwa81} restores it. On the lattice $M$ is compact and no gauge fixing is needed.

\begin{theorem}[Parisi--Wu at strong coupling; soft]\label{sh:thm:PW}
Let $\kappa=\frac N2-\frac{8(d-1)\beta}N>0$. For every finite lattice, every boundary condition and every twist:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item the Langevin process exists for all $s\ge0$, $\mu_{a,z}$ is its unique invariant law, and $\mathcal L$ is self-adjoint in $L^2(\mu_{a,z})$;
\item $|\nabla P_sf|\le e^{-\kappa s}P_s|\nabla f|$ for smooth $f$;
\item $\Ent_{\mu_{a,z}}(h^2)\le\frac2\kappa\int|\nabla h|^2d\mu_{a,z}$ and $\Var_{\mu_{a,z}}(h)\le\frac1\kappa\int|\nabla h|^2d\mu_{a,z}$;
\item $\Ent_{\mu_{a,z}}(P_sf)\le e^{-2\kappa s}\Ent_{\mu_{a,z}}(f)$ for $f\ge0$.
\end{enumerate}
For $d=4$ the condition is $\beta<N^2/48$.
\end{theorem}
\begin{proof}
(i) $M$ is a compact connected manifold and $S$ is smooth, so the SDE has a unique global strong solution and $\mathcal L$ is essentially self-adjoint on $C^\infty(M)$ in $L^2(\mu_{a,z})$ by integration by parts; ellipticity gives uniqueness of the invariant law. (ii) $\Ric_M=\frac N2g$ (Lemma~\ref{w:lem:ricci}). Since $z_p$ is central, $\sigma(z_pU_p)$ satisfies the bound of Lemma~\ref{w:lem:plaqhess}: in its proof $W=U_p$ is replaced by the unitary $z_pU_p$. Hence $\Ric+\Hess S\ge\kappa g$ as in Corollary~\ref{w:cor:curvwilson}. Bochner's formula gives $\Gamma_2(f)=\|\Hess f\|^2+(\Ric+\Hess S)(\nabla f,\nabla f)\ge\kappa\Gamma(f)$, and with $\|\Hess f\|^2\ge|\nabla|\nabla f||^2$, $\Gamma_2(f)\ge\kappa\Gamma(f)+\Gamma(\Gamma(f))/(4\Gamma(f))$. Differentiating $r\mapsto P_r\sqrt{\Gamma(P_{s-r}f)+\epsilon}$ and using this inequality, then letting $\epsilon\to0$, gives (ii); this is the standard interpolation of \cite[Ch.~3 and~5]{BGL14}. (iii) For $f>0$, $\Ent(f)=\int_0^\infty\int\Gamma(P_sf)/P_sf\,d\mu\,ds$; by (ii) and Cauchy--Schwarz $\Gamma(P_sf)\le e^{-2\kappa s}P_sf\,P_s(\Gamma(f)/f)$, so $\Ent(f)\le\frac1{2\kappa}\int\Gamma(f)/f\,d\mu$; put $f=h^2$. The variance bound follows by linearization. (iv) $\frac d{ds}\Ent(P_sf)=-\int\Gamma(P_sf)/P_sf\le-2\kappa\Ent(P_sf)$ by (iii).
\end{proof}

\begin{remark}[Why soft]\label{sh:rem:soft}
The constant is in lattice units at fixed $\beta$ below $N^2/48$, far from the physical window. By Remark~\ref{rem:units}(iii) a lattice-unit inequality gives no continuum gap. The passage from (iii) to exponential clustering at strong coupling is in \cite{SZZ23}; it is not reproved here.
\end{remark}

\begin{lemma}[Perelman's entropy on flat space]\label{sh:lem:perelman}
On $(\R^n,\delta)$, $\mu(\delta,\tau)=\inf\mathcal W\ge0$ for every $\tau>0$ if and only if the Gaussian log-Sobolev inequality $\Ent_\gamma(h^2)\le2\int|\nabla h|^2d\gamma$ holds for the standard Gaussian $\gamma$.
\end{lemma}
\begin{proof}
With $R=0$ and $u^2=(4\pi\tau)^{-n/2}e^{-f}$, $\int u^2=1$, the functional of \S\ref{sec:obs} is $\mathcal W=4\tau\int|\nabla u|^2-\int u^2\log u^2-\frac n2\log(4\pi\tau)-n$. For $u_\lambda(x)=\lambda^{n/2}u(\lambda x)$ one has $\int|\nabla u_\lambda|^2=\lambda^2\int|\nabla u|^2$ and $\int u_\lambda^2\log u_\lambda^2=\int u^2\log u^2+n\log\lambda$, so $\mathcal W(u_\lambda;\tau)=\mathcal W(u;\lambda^2\tau)$ and it suffices to take $\tau=\frac12$. Work with smooth compactly supported $h$ and conclude by density. Write $u=h\sqrt\varphi$ with $\varphi$ the Gaussian density, $\int h^2d\gamma=1$. Then $\int u^2\log u^2=\int h^2\log h^2d\gamma-\frac n2\log(2\pi)-\frac12\int|x|^2h^2d\gamma$, and, using $\int x\cdot\nabla(h^2)\,d\gamma=-\int(n-|x|^2)h^2d\gamma$, $\int|\nabla u|^2=\int|\nabla h|^2d\gamma+\frac n2-\frac14\int|x|^2h^2d\gamma$. Substituting, $\mathcal W=2\int|\nabla h|^2d\gamma-\int h^2\log h^2d\gamma$, which is nonnegative for all $h$ exactly when the Gaussian inequality holds.
\end{proof}

\begin{proposition}[Solitons, and why the Wilson measure is not one]\label{sh:prop:soliton}
\textup{(i)} The Gaussian $e^{-|x|^2/2}$ on flat $\R^n$ satisfies $\Ric+\Hess f=g$ with equality: it is the shrinking soliton, and Bakry--\'Emery with $\kappa=1$ returns the inequality of Lemma~\ref{sh:lem:perelman}.
\textup{(ii)} For $\beta>0$ and $d\ge2$, $\Ric+\Hess S_W$ is not a constant multiple of $g$ on $SU(N)^E$: at $U\equiv\mathbf 1$ it equals $\frac N2|X|^2$ on gauge directions $X=d\omega$ and exceeds $\frac N2|X|^2$ for $X$ supported on one link.
\end{proposition}
\begin{proof}
(i) $\Hess(|x|^2/2)=\delta$ and $\Ric=0$. (ii) $S_W$ is constant on the gauge orbit of $\mathbf 1$, so its Hessian there vanishes on $d\omega$. Along $U_e=e^{tX_e}$, $U_p(t)=e^{tc_p+O(t^2)}$ with $c_p$ the oriented sum of the $X_e$ around $p$ and the $O(t^2)$ term a sum of commutators, which is traceless; so $\frac{d^2}{dt^2}\sigma(U_p)|_0=-\frac1N\Tr c_p^2=\frac1N|c_p|^2$. For $X$ supported on one link, $c_p\ne0$ for the $2(d-1)$ plaquettes containing it.
\end{proof}

\begin{hypothesis}[\textup{(BE$_\diamond$)}, block Bakry--\'Emery]\label{sh:hyp:BE}
There is $\kappa_\diamond>0$ such that for every $a\le a_0$, every block and every exterior $\eta$ of the Gibbs specification, the single-block law of route \textup{(V)}, $e^{-H_\eta}\,d\pi$ on the fibre $\mathbb{CP}^{N-1}$ of Theorem~\ref{thm:lsi}, satisfies $\Ric+\Hess H_\eta\ge\kappa_\diamond g$. Status: OPEN.
\end{hypothesis}

\begin{theorem}[Weak coupling via the block curvature]\label{sh:thm:weak}
Assume \textup{(BE$_\diamond$)}. Then \textup{(V-LSI)} of Remark~\ref{rem:routeVinputs} holds at every exterior with $\alpha=\kappa_\diamond$. If in addition \textup{(V-J)} and \hlink{hyp:CM}{(CM)} hold, so that $\sup_v\sum_wc_{vw}\le\frac12$, then $\mu_L$ satisfies a log-Sobolev inequality with constant at least $\kappa_\diamond/2$, uniformly in $L$ and $a\le a_0$ (Theorem~\ref{thm:vol}).
\end{theorem}
\begin{proof}
Bakry--\'Emery on the compact fibre, as in Proposition~\ref{prop:admissible}, gives $\mathrm{LSI}(\kappa_\diamond)$ for each single-block law; the quantifier is over every exterior, as route \textup{(V)} requires (Remark~\ref{rem:routeVinputs}(i)). Theorem~\ref{thm:vol} with $\sup c\le\frac12$.
\end{proof}

\begin{remark}[Where the gap obstruction points]\label{sh:rem:BEpoints}
\textup{(i)} \textup{(BE$_\diamond$)} is the inequality form of the soliton equation at the physical block scale. On the bare measure the same inequality holds only for $\beta<N^2/48$ (Corollary~\ref{w:cor:curvwilson}); \textup{(BE$_\diamond$)} asks that the renormalized block interaction, whose couplings are of order one at the crossover, lie in the curvature-dominated region. That is a non-perturbative statement about the crossover, of the same kind as \hlink{hyp:Ddiamond}{(D$_\diamond$)} and \hlink{uv:hyp:entry}{(Entry)}.
\textup{(ii)} The input is non-abelian: for $U(1)$ the group is a flat torus, $\Ric=0$, and the criterion is empty (\S\ref{w:sec:curv}).
\textup{(iii)} Perelman's $\mu$-entropy concerns the Riemannian volume with scalar curvature; the weighted tensor $\Ric+\Hess S$ is its analogue for $e^{-S}$-measures. Lemma~\ref{sh:lem:perelman} and Proposition~\ref{sh:prop:soliton} make the correspondence exact in the Gaussian case; Theorem~\ref{sh:thm:PW} uses only the inequality, never the soliton equation.
\textup{(iv)} \emph{Where the confinement obstruction points.} Nothing in this subsection touches ${\rhoT}$: functional inequalities for the $U$-law are $U$-determined, so by Theorem~\ref{prop:nofpbridge} they cannot imply ${\rhoT}>0$ on the class. The confinement obstruction points at the twisted partition function of the full theory, measured only by wrapping observables.
\end{remark}

\subsection{Topology of centre phases and the Kontsevich integral}\label{sh:sec:kontsevich}
\begin{remark}[The Kontsevich integral in this paper]\label{sh:rem:kontsevich}
The Kontsevich integral $Z(K)$ is the universal finite-type invariant of a link $K\subset\R^3$, valued in chord diagrams \cite{Kon93,BN95}. Its degree-one part on a two-component link is the linking number, given by the Gauss integral. The places where it, or its degree-one part, enters this paper are the following.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{'t Hooft algebra.} In a spatial slice the Wilson loop $W(C)$ and the 't Hooft loop $B(C')$ satisfy $W(C)B(C')=z^{\mathrm{lk}(C,C')}B(C')W(C)$ \cite{tH79}. Centre phases are functions of the degree-one part of $Z$ only.
\item \emph{Twists and flux sectors.} The torus twist of Definition~\ref{w:def:rho2} inserts a centre flux; a loop picks up $z$ raised to its intersection or linking number with the twist, and the electric-flux Fourier transform of Theorem~\ref{w:thm:rho2} is taken over these phases.
\item \emph{The shadow.} The field $\sigma$ of Theorem~\ref{thm:nogo} is a flat $\Z_N$ connection independent of $U$. Its holonomies depend only on homology classes of loops, and with a twist inserted on intersection or linking numbers: degree-one data. So the $\sigma$-dependent factor of any loop observable of $T'$ is a function of degree-one data alone, consistently with Corollary~\ref{sh:cor:quasilocal}.
\item \emph{Braids.} Every homomorphism from the braid group $B_n$, $n\ge2$, to $\Z_N$ factors through its abelianization $\Z$, the exponent sum. Braid words therefore act on centre phases through their degree-one content only.
\item \emph{Formality.} Kontsevich's formality \cite{Kon03} enters through the Duflo map and the Gutt product of \S\ref{sec:obs}, where the plaquette is the four-fold star product of exponentials and the Haar Jacobian $j=q^2$ is the Duflo factor.
\item \emph{What it does not do.} The Kontsevich integral comes from Chern--Simons perturbation theory, a topological theory. Four-dimensional Yang--Mills Wilson loops are not finite-type invariants: their expectations depend on area and perimeter. No dynamical estimate of this paper follows from it.
\end{enumerate}
\end{remark}

\subsection{Three structural principles}\label{sh:sec:images}
\begin{remark}[The tree, the glass, the ladder]\label{sh:rem:images}
These are readings of proved statements, offered as a guide; no result depends on them.
\textup{(i)} \emph{The tree of knowledge: $E_{\mathrm{osc}}$.} The oscillation set sorts exteriors into good ones, where the twist weight is controlled, and bad ones, with $\varepsilon=\sup_Q\mu(E_{\mathrm{osc}}(Q)^c)$. Theorem~\ref{thm:dilute} does not require that bad exteriors be absent, only that they not be everything, $\varepsilon<1$. By Proposition~\ref{sh:prop:invariant} the tree, and also its block-level fruit $z_Q(\eta)$ and Hypothesis~H, are the same in $T$ and in $T'$: knowledge of good and bad block configurations does not tell the two theories apart. What differs is the twisted partition function of the full theory, positive for the Wilson action at each spacing (Remark~\ref{w:rem:TYbridge}(iv)) and zero in $T'$.
\textup{(ii)} \emph{Through a glass, darkly} (1~Corinthians 13:12, ``For now we see through a glass, darkly; but then face to face''). Local observables are the glass: every contractible loop, every block correlation and every ray that returns without wrapping reflects $T$ and $T'$ identically (Theorem~\ref{thm:nogo}, Corollary~\ref{sh:cor:quasilocal}). Seeing face to face is a wrapping observable, a twist or a loop that goes round the torus; only it sees the flux sector. Theorem~\ref{prop:nofpbridge} says that the glass cannot be polished enough to replace it.
\textup{(iii)} \emph{Jacob's ladder.} The renormalization steps are its rungs: \hlink{hyp:WS}{(WS$_k$)} at each level, \hlink{uv:hyp:Rem}{(Rem)} bounding what is lost between rungs, Lemma~\ref{uv:lem:stepcount} bounding its length, and Theorem~\ref{uv:thm:conditional} the statement that, if every rung holds, the ladder reaches from the lattice to the continuum. Whether it rests on ground is \hlink{uv:hyp:entry}{(Entry)}: whether the bottom rung touches the window.
\end{remark}

\begin{remark}[Other paths to the window; expectations]\label{sh:rem:paths}
\textup{(i)} \emph{Roughening.} Strong-coupling expansions of the string tension meet the roughening transition; (Entry) can be read as analyticity, or at least absence of a non-analyticity in the relevant block quantities, along a path in an extended coupling space that avoids it, for instance through mixed fundamental--adjoint actions around the endpoint of the Bhanot--Creutz line.
\textup{(ii)} \emph{Adiabatic continuity.} On $\R^3\times S^1_L$ with a centre-stabilizing deformation, the theory is semiclassically gapped and confining at small $L\Lambda$ (Polyakov's mechanism \cite{UY08}). Returning to $\R^4$ requires the absence of a transition as $L$ grows and the deformation is removed; this is an (Entry)-type statement along $L$ and is OPEN. Kaluza--Klein reduction from higher dimensions produces geometric gaps of order $1/R$ that decouple, or adjoint scalars that give a Coulomb phase; neither yields the four-dimensional gap.
\end{remark}

\section{Effective free-energy asymptotics}\label{sec:effsec}
For completeness we record the crossover free energy of the flux tube, in the effective-string description \cite{LSW80}. With $\zeta=\xi^2/(1+\xi^2)$, $\xi=R\Lambda$, and the convention $\Lambda=\sqrt\sigma$,
\[
\sigma A=\sigma\pi R^2=\pi\xi^2=\pi\frac\zeta{1-\zeta},
\]
and in the conventions where the loop coupling is $t=g^2NA=2\sigma A$, the value $\sigma A=2\iff t=4$ corresponds to $\zeta=\frac{2/\pi}{1+2/\pi}\approx0.389$. As the lens closes, $\zeta\to1^-$, write $\varepsilon=1-\zeta\to0^+$:
\[
\sqrt{\frac\zeta{1-\zeta}}=\varepsilon^{-1/2}\big(1-\tfrac\varepsilon2+O(\varepsilon^2)\big),\qquad\sqrt{\frac{1-\zeta}\zeta}=\varepsilon^{1/2}\big(1+\tfrac\varepsilon2+O(\varepsilon^2)\big),
\]
hence
\[
V(\zeta)=\frac\sigma\Lambda\varepsilon^{-1/2}-\frac\sigma{2\Lambda}+\frac{\pi(d-2)\Lambda}{24}\varepsilon^{1/2}+\mu+O(\varepsilon^{3/2}).
\]
The area term diverges as $(1-\zeta)^{-1/2}$; the universal perimeter subleading term $\propto\sqrt{1-\zeta}\to0$ vanishes. The $R$-expansion is an expansion in $(1-\zeta)^{1/2}$ around $0$.

The spectral edge of the associated Coulomb-gas free energy
\[
F[\rho]=\int\rho\log\rho-\frac1{4\pi^4}\iint\rho(\theta)\rho(\phi)\log\sin^2\frac{\theta-\phi}2+\cdots
\]
sits at $\theta_c$, with density $\rho(\theta)=\frac1{2\pi}\big(1+2\sum_{n\ge1}m_n\cos n\theta\big)$; the order parameter is the edge $\theta_c(t)$ (equivalently $\rho(\pi)$), which sticks at $\pi$ for $t\ge4$ --- the transition \cite{GW80,DO81}. The critical free-energy density is $\delta_0=-d/(2\pi)^d$, the sign being negative because the non-isolated phase has lower free energy.

\subsection{The two-dimensional flow}
In two dimensions the RG tower of Theorem~\ref{thm:exact} is explicit. With heat-kernel plaquette weight $p_{t_0}$ on $SU(N)$ \cite{Mig75,Dri89} and decimation, a block of total time $t$ has coarse variable its boundary holonomy $V$, and
\[
Y_t(V)=\log\frac{p_t(V)}{p_t(zV)},\qquad\E[Y_t]=\Ent\big(p_t\,\big|\,p_t(z\,\cdot)\big)=:H(t).
\]
For $SU(2)$, $z=-\mathbf 1$:
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}\toprule
$t$ & $H(t)$ & $H(2t)/H(t)$ & $t\,H(t)$\\\midrule
$0.05$ & $163.3$ & $0.455$ & $8.16$\\
$0.20$ & $31.99$ & $0.390$ & $6.40$\\
$0.80$ & $4.018$ & $0.212$ & $3.21$\\
$1.60$ & $0.8505$ & $0.079$ & $1.36$\\
$3.20$ & $6.70\times10^{-2}$ & $0.008$ & $0.21$\\\bottomrule
\end{tabular}
\end{center}
The mean effective twist action contracts at every step: by the area factor $\frac12$ per doubling at weak coupling ($tH(t)\to\pi^2$), exponentially at strong coupling, with the crossover at $t\approx1$, where it is $O(1)$.

\subsection{An exactly solvable two-dimensional instance of the modified reduction}\label{w:sec:2d}
This section closes the reduction in two dimensions. Every hypothesis used by Theorem~A and by the finite-size route of \S\ref{w:sec:FS} is proved there, uniformly in the lattice spacing, for the Wilson action along its trajectory. Two features of two dimensions make this possible, and neither is available in four.
\begin{itemize}[leftmargin=*]
\item Block decimation is exact.
\item The coarse theory at a physical scale $\ell$ is automatically at strong coupling once $g^2\ell^2$ is large.
\end{itemize}
The section therefore tests the logic and the infrared half of the argument. It does not test the four-dimensional ultraviolet problem or the crossover (Remark~\ref{w:rem:2dwhat}).

\subsubsection{Model and trajectory}
Let $\Lambda$ be a two-dimensional torus with spacing $a$, and let $w_\beta(U)=e^{-\beta\sigma(U)}/z_\beta$ be the normalized Wilson plaquette weight, a class function with $\int w_\beta\,d\Haar=1$. In two dimensions $g^2$ has dimension mass$^2$, and the trajectory is
\[
\beta(a)=\frac{N}{g^2a^2}
\]
for a fixed physical coupling $g>0$. We use the bi-invariant metric of \S\ref{w:sec:setting}, the Laplacian $\Delta$ with $-\Delta\chi_R=C_2(R)\chi_R$, and the heat kernel $p_t=\sum_Rd_Re^{-tC_2(R)/2}\chi_R$ of $\partial_t=\frac12\Delta$, with $p_0=\delta_{\mathbf 1}$. Write $n_G=N^2-1$. Fix a physical block length $\ell$ and put $n=\ell/a$, assumed to be an integer, and $X=g^2\ell^2$. Then $n^2=X\beta/N$.

\subsubsection{Exact decimation}
\begin{lemma}[Disks]\label{w:lem:disk}
Let $D$ be an $n\times n$ square of plaquettes. Integrating the links of $D$ that do not lie on $\partial D$ against Haar measure gives
\[
\int\prod_{p\in D}w(U_p)\prod_{\ell\ \mathrm{interior}}dU_\ell=w^{*n^2}(U_{\partial D})
\]
for every integrable class function $w$, where $U_{\partial D}$ is the holonomy of $\partial D$.
\end{lemma}
\begin{proof}
Add the plaquettes in row-major order. The $k$-th plaquette meets the region $D_{k-1}$ already built in a path $\gamma$ of one or two links, which lies on $\partial D_{k-1}$ and becomes interior. Both the weight of $D_{k-1}$ (by induction a class function of its boundary holonomy) and $w(U_{p_k})$ depend on the links of $\gamma$ only through their product $g_\gamma$. That product is Haar distributed when its links are. With $U_{\partial D_{k-1}}\sim\varepsilon g_\gamma$ and $U_{p_k}\sim g_\gamma^{-1}\delta$ up to conjugation, $\int f(\varepsilon g)h(g^{-1}\delta)\,dg=(f*h)(\varepsilon\delta)$, and $\varepsilon\delta$ is the boundary holonomy of $D_k$.
\end{proof}

\begin{proposition}[Exact block theory]\label{w:prop:2dblock}
Tile $\Lambda$ by $n\times n$ blocks. For a coarse edge $e$, let $V_e$ be the ordered product of the $n$ fine links along it. Then:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item the law of $(V_e)$ is the lattice gauge theory on the coarse torus with plaquette weight $w_\ell:=w_\beta^{*n^2}$;
\item conditionally on all fine links on block edges, the interiors of distinct blocks are independent.
\end{enumerate}
\end{proposition}
\begin{proof}
The interior link sets of distinct blocks are disjoint, and each plaquette lies in one block, which gives (ii). By Lemma~\ref{w:lem:disk}, integrating the interiors leaves $\prod_{\square}w_\ell(U_{\partial\square})$, and $U_{\partial\square}$ is the product of the four $V_e^{\pm1}$. The change of variables $(U_1,\dots,U_n)\mapsto(U_1,\dots,U_{n-1},U_1\cdots U_n)$ along each edge preserves Haar measure, which gives (i).
\end{proof}
In the language of \S\ref{w:sec:FS}, the block interaction at scale $\ell$ is the single-plaquette interaction $-\log w_\ell$, of range $1$ for every $a$, and it is bounded uniformly in $a$ once $u_\ell<1$ (Proposition~\ref{w:prop:2dsmall}). Its convergence as $a\to0$ is Theorem~\ref{w:thm:2dconv} below. By (ii) and the Markov property, the conditional means of observables inside a block are functions of that block's edges. So the quasi-locality clause \hlink{w:hyp:Ustar}{(U$_*$)}(iii) holds with range zero.

\subsubsection{Uniform smallness of the coarse activity}
\begin{lemma}[Heat-kernel minorant]\label{w:lem:minorant}
There are $\kappa\in(0,1]$ and $c_0\in(0,\frac12]$, depending only on $N$, such that $w_\beta\ge c_0\,p_{\kappa/\beta}$ for all $\beta\ge1$.
\end{lemma}
\begin{proof}
By \eqref{w:eq:sigma}, $\sigma\le d^2/(2N)$. With eigenangles $|\theta_j|\le\pi$ and $1-\cos\theta\ge2\theta^2/\pi^2$, also $\sigma\ge2d^2/(\pi^2N)$. The Haar volume of a ball satisfies $c_Nr^{n_G}\le\Haar(B_r)\le C_Nr^{n_G}$: the lower bound is the Bishop--Gromov bound of Lemma~\ref{w:lem:plaqenergy}, and the upper bound is volume comparison for nonnegative Ricci curvature. Together these give $z_\beta\le C'_N\beta^{-n_G/2}$, hence $w_\beta(U)\ge\beta^{n_G/2}e^{-\beta d^2/(2N)}/C'_N$. The Li--Yau bound for manifolds of nonnegative Ricci curvature \cite{LY86}, combined with the volume bound, gives $p_s(U)\le C''_Ns^{-n_G/2}e^{-d^2/(5s)}$ for $0<s\le1$. Take $s=\kappa/\beta$ with $\kappa=\min(1,2N/5)$, so that $\beta d^2/(5\kappa)\ge\beta d^2/(2N)$. Then $w_\beta/p_s\ge\kappa^{n_G/2}/(C'_NC''_N)$; take $c_0$ the minimum of this and $\frac12$.
\end{proof}

\begin{proposition}[Uniform activity bound]\label{w:prop:2dsmall}
There are $C_1,X_1$ depending only on $N$ such that, for $X=g^2\ell^2\ge X_1$ and every $\beta\ge1$,
\[
u_\ell:=\|w_\ell-1\|_\infty\le u(X):=\eta\Big(\frac{c_0\kappa X}{2N}\Big)+C_1e^{-c_0X/(18N)},\qquad \eta(t)=\sum_{R\ne1}d_R^2e^{-tC_2(R)/2}.
\]
In particular, $u_\ell\to0$ as $g\ell\to\infty$, uniformly in $a\le a_*:=g^{-1}\sqrt N$.
\end{proposition}
\begin{proof}
Write $s=\kappa/\beta$ and $w_\beta=c_0p_s+(1-c_0)\nu$. By Lemma~\ref{w:lem:minorant}, $\nu$ is a probability density and a class function. Class functions commute under convolution, so
\[
w_\ell-1=\sum_{k=0}^{n^2}\binom{n^2}{k}c_0^k(1-c_0)^{n^2-k}\big(p_{ks}*\nu^{*(n^2-k)}-1\big).
\]
Convolution with a probability measure does not increase $\|\cdot-1\|_\infty$, and $\|p_t-1\|_\infty\le\eta(t)$ decreases in $t$. Put $t_0=c_0\kappa X/(2N)$, so that $ks\ge t_0$ exactly when $k\ge c_0n^2/2$. The terms with $ks\ge t_0$ contribute at most $\eta(t_0)$.

Each remaining term is at most $C_1\beta^{n_G/2}$, because $\|p_s\|_\infty\le C''_Ns^{-n_G/2}$ and $\|\nu\|_\infty\le\|w_\beta\|_\infty/(1-c_0)\le2/z_\beta\le C\beta^{n_G/2}$. Their total binomial weight is the probability that a $\mathrm{Bin}(n^2,c_0)$ variable is below half its mean $\mu=c_0n^2=c_0X\beta/N$. By Chernoff's bound this is at most $e^{-\mu/18}$ once $\mu\ge6$.

Finally, $\sup_{\beta\ge1}\beta^{n_G/2}e^{-\lambda\beta}=e^{-\lambda}$ for $\lambda=c_0X/(18N)\ge n_G/2$.
\end{proof}
For the heat-kernel action $w_\beta=p_{N/\beta}$, Proposition~\ref{w:prop:2dblock} gives $w_\ell=p_{X}$ exactly, for every $a$. The coarse theory then does not depend on $a$ at all, and $u_\ell=\eta(X)$. For the Wilson action, $w_\ell\to p_X$ as $a\to0$ is the classical heat-kernel limit; it is not needed here.

\subsubsection{The block interaction converges}
We now prove the convergence clause of \hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)} in two dimensions: the block variables have a Gibbs description, and their interaction converges in the required norm. Fix $X=g^2\ell^2$, put $n=\ell/a$, so that $\beta=Nn^2/X$, and write $w^{(n)}_\ell=w_\beta^{*n^2}$.

\begin{lemma}[Laplace limit of the character coefficients]\label{w:lem:laplace}
For every irreducible $R$, $\beta\,(1-a_R(\beta))\to\frac N2C_R$ as $\beta\to\infty$, where $a_R(\beta)=d_R^{-1}\int\chi_R\,w_\beta\,d\Haar$ is real and $C_R\ge0$ is the Casimir eigenvalue, $\Delta\chi_R=-C_R\chi_R$.
\end{lemma}
\begin{proof}
$w_\beta(U)=w_\beta(U^{-1})$, so $a_R$ is real. Put $f=1-\Re\chi_R/d_R\ge0$, so that $1-a_R=\int f\,w_\beta$. Away from the identity, if $d(U,\mathbf 1)\ge\delta$ then $\sigma\ge2\delta^2/(\pi^2N)$ and $z_\beta\ge c\beta^{-n_G/2}$, as in Lemma~\ref{w:lem:minorant}, so the region contributes $O(\beta^{1+n_G/2}e^{-2\beta\delta^2/(\pi^2N)})\to0$ to $\beta\int fw_\beta$. Near the identity write $U=e^H$ with $|H|<\delta$. For antihermitian $H$, $\Re\Tr H^3=0$ and $\Re\Tr\rho_R(H)^3=0$, while $\Tr\rho_R(H)=0$ because $\mathfrak{su}(N)$ is perfect. Hence
\[
\sigma(e^H)=\frac{|H|^2}{2N}+O(|H|^4),\qquad f(e^H)=q_R(H)+O(|H|^4),\qquad q_R(H)=-\frac{\Tr\rho_R(H)^2}{2d_R}.
\]
Haar measure has a smooth density $J(H)$ with $J(0)>0$ in these coordinates. Substituting $H=h/\sqrt\beta$ and using dominated convergence, $\beta\int fw_\beta\to\mathbb E\,q_R(G)$, where $G$ is Gaussian on $\mathfrak{su}(N)$ with covariance $N$ times the identity in an orthonormal basis $(E_i)$. Since $\sum_i\rho_R(E_i)^2=-C_R\mathbf 1$, $\mathbb E\,q_R(G)=-\frac N{2d_R}\sum_i\Tr\rho_R(E_i)^2=\frac N2C_R$.
\end{proof}

\begin{theorem}[Convergence of the effective interaction in two dimensions]\label{w:thm:2dconv}
For $X\ge X_1$, $w^{(n)}_\ell\to p_X$ uniformly on $SU(N)$ as $n\to\infty$, uniformly for $X$ in compact subsets of $[X_1,\infty)$. Consequently the block interactions $\Phi^{(n)}=-\log w^{(n)}_\ell$ converge to $\Phi^{(\infty)}=-\log p_X$ in every norm $\|\cdot\|_\kappa$, and \hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)} holds in two dimensions with $a_*=\ell$, including its convergence clause.
\end{theorem}
\begin{proof}
\emph{Coefficients.} $a_R(w^{(n)}_\ell)=a_R(\beta)^{n^2}=\exp\big(n^2\log a_R(\beta)\big)$. By Lemma~\ref{w:lem:laplace}, $\log a_R(\beta)=-\frac{NC_R}{2\beta}+o(\beta^{-1})$, and $n^2=X\beta/N$, so $a_R(w^{(n)}_\ell)\to e^{-XC_R/2}=a_R(p_X)$ for every $R$.

\emph{Equicontinuity.} By Lemma~\ref{w:lem:minorant}, $w_\beta=c_0p_s+(1-c_0)\nu$ with $s=\kappa/\beta$, and expanding the convolution power gives $w^{(n)}_\ell=S_1+S_2$. Here $S_1$ collects the terms with at least $c_0n^2/2$ heat-kernel factors. Each is $p_{ks}*\nu'$ with $ks\ge t_0=c_0\kappa X/(2N)$ and $\nu'$ a probability measure, so $\|\nabla S_1\|_\infty\le\|\nabla p_{t_0}\|_\infty$ uniformly in $n$. Indeed $p_{ks}=p_{t_0}*p_{ks-t_0}$, and for a bi-invariant metric $|\nabla f|$ is invariant under translations, so convolving with a probability measure does not increase $\|\nabla f\|_\infty$. $S_2$ is the rest. As in the proof of Proposition~\ref{w:prop:2dsmall}, $\|S_2\|_\infty\le C\beta^{n_G/2}e^{-c_0n^2/8}=C\beta^{n_G/2}e^{-c_0X\beta/(8N)}\to0$.

\emph{Uniform convergence.} $(S_1)_n$ is uniformly bounded and equicontinuous, so every subsequence has a uniformly convergent subsequence, by Arzel\`a--Ascoli. Its limit has the character coefficients of $p_X$, by the first step and $S_2\to0$, so it equals $p_X$. Hence $S_1\to p_X$ and $w^{(n)}_\ell\to p_X$ uniformly. Uniformity in $X$ on compact sets follows because all constants are monotone in $X$.

\emph{The norm.} By Proposition~\ref{w:prop:2dsmall}, $w^{(n)}_\ell$ and $p_X$ take values in $[1-u(X),1+u(X)]\subset[\frac12,\frac32]$, so $|\log w-\log p|\le2|w-p|$. A single-plaquette interaction has $\|\Phi\|_\kappa=c_\kappa\sup|\Phi_\square|$, with $c_\kappa$ depending only on $\kappa$ and the plaquette geometry.
\end{proof}

\subsubsection{Closure}
\begin{theorem}[The modified reduction closes in two dimensions]\label{w:thm:2dclose}
Let $b>0$, and suppose $g^2\ell^2$ is so large that $u(g^2\ell^2)\le e^{-4(2+b)}/32$. Then, uniformly in $a\le a_*$ and in the volume, for the coarse theory at scale $\ell$ with coarse links as blocks:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item it satisfies \hlink{w:def:ES}{(ES)} with $\kappa_s=2+b$, $r=\frac1{32}$, $a_0=1$, and hence \hlink{w:def:TG}{(TG)} and \hlink{w:def:P1w}{(P1$'_{\mathrm w}$)}, with Wilson-loop sources under the weighted budget $|J|e^{(2+b)|C|}\le\frac1{32}$;
\item its activities satisfy the central covariance \hlink{w:hyp:P2}{(P2)};
\item it lies in the Dobrushin region: $\alpha_m\le9u(g^2\ell^2)e^m$ for every $m\ge0$, so it satisfies the finite-size condition $\varepsilon_K<\varepsilon_0(2,K)$ for all large $K$, uniformly in $a$ and over boundary conditions;
\item coarse Wilson loops cluster exponentially. For every coarse loop $C$ enclosing $A\le|\Lambda|/2$ coarse plaquettes, every representation $R$ of nonzero $N$-ality, and $W_R=\chi_R/d_R$,
\[
|\langle W_R(C)\rangle|\le32\,e^{(2+b)|C|-2bA}.
\]
For families of loops with $|C|=o(A)$, the string tension in physical units is therefore at least $2b/\ell^2$, uniformly in $a$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) The proof of Proposition~\ref{w:prop:TGstrong} applies to any plaquette weight with $|w-1|\le u$. In two dimensions each link lies in two plaquettes, so its condition reads $2ue^{4(2+b)}+2r\le\frac18$, which holds. \hlink{w:def:TG}{(TG)} then follows from Theorem~\ref{w:thm:TGES}(i), and \hlink{w:def:P1w}{(P1$'_{\mathrm w}$)} from \hlink{w:def:ES}{(ES)}.

(b) Activities are integrals over the links of their support $Y$ of products of $w_\ell(U_p)-1$ and $e^{J_iF_i}-1$. A substitution $U\mapsto z^mU$ with $\delta m=0$ on the plaquettes of the cluster leaves those $U_p$ unchanged, multiplies each loop source by its central phase, and preserves Haar measure.

(c) Let $\Phi_\square=-\log w_\ell(U_\square)$. Since $1-u\le w_\ell\le1+u$ with $u\le\frac14$, $\delta(\Phi_\square)\le\log\frac{1+u}{1-u}\le3u$. A coarse plaquette involves $4$ links and has diameter $1$, and each link lies in $2$ plaquettes, so $\alpha_m\le\frac12\cdot2\cdot3\cdot3u\,e^m=9ue^m$. Theorem~\ref{w:thm:dobFS} applies.

(d) Clustering is Corollary~\ref{w:cor:P1w}. For the area law, repeat the proof of Theorem~A(c) on the coarse torus. A cluster whose plaquettes miss a coarse plaquette inside $C$ and one outside is killed by (b), using the two-dimensional case of Theorem~\ref{w:lem:dualpath}: the dual path may cross the cluster. A surviving cluster therefore contains at least $A$ plaquettes, hence at least $2A$ links, since each link lies in at most two plaquettes. Every contributing cluster contains a fixed link of $C$. Cauchy's estimate with radius $\frac1{32}e^{-(2+b)|C|}$, together with $\sum_{Y\ni\ell}\sup|\Phi(Y)|e^{b|Y|}\le1$, gives the stated estimate.
\end{proof}
How large can $b$ be? For $t\ge1$, $\eta(t)\le\eta(1)e^{-(t-1)C_f/2}$, since the fundamental Casimir $C_f$ is the smallest nonzero one. So $u(X)\le e^{-4(2+b)}/32$ holds as soon as both $\frac{c_0\kappa C_f}{4N}X-\frac{C_f}2$ and $\frac{c_0}{18N}X$ exceed $4(2+b)+\log(64\max(\eta(1),C_1))$. Hence one may take
\[
b=c_NX-C_N,\qquad c_N=\frac{c_0}{4N}\min\Big(\frac{\kappa C_f}4,\frac1{18}\Big),
\]
with $C_N$ depending only on $N$. The string tension bound $2b/\ell^2\ge2c_Ng^2-2C_N/\ell^2$ is then of order $g^2$ for large $g\ell$, as it must be, since the exact continuum string tension in the representation $R$ is $g^2C_2(R)/2$. The constant $c_N$ is not sharp.

\begin{corollary}[The crossover condition holds in two dimensions]\label{w:cor:2ddob}
Fix $m>0$. If $g^2\ell^2\ge X_2(N,m)$, where $X_2$ is defined by $9u(X_2)e^m=\frac12$, then for every $a\le a_*$ the exact block interaction at scale $\ell$ satisfies $\alpha_m\le\frac12$. Hence the two-dimensional analogues of \hlink{w:hyp:CRK}{(C$_{R,K}$)} and of the hypothesis of Theorem~\ref{w:thm:dobgap} hold along the whole trajectory, with no limit $a\to0$ taken.
\end{corollary}
\begin{proof}
Part~(c) of Theorem~\ref{w:thm:2dclose} and Proposition~\ref{w:prop:2dsmall}; $u$ is decreasing in $X$ for $X\ge X_1$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figs/fig_2d_crossover.pdf}
\caption{The two-dimensional crossover, computed exactly for $SU(2)$. The block weight at scale $\ell=na$ is $w=\sum_jd_ja_j(\beta)^{n^2}\chi_j$ with $a_j=I_{2j+1}(\beta)/I_1(\beta)$, and $\alpha_0=3\log(\max w/\min w)$. (a) $\alpha_0$ against $X=g^2\ell^2$ along the trajectory $\beta=2n^2/X$, for $n=1,2,4$ and for the heat-kernel limit; in the heat-kernel limit it falls below $1$, the Dobrushin threshold, at $X\approx4.25$, and below $\frac12$ at $X\approx5.16$. The latter is the exact value of the threshold that Corollary~\ref{w:cor:2ddob} bounds conservatively, for $m=0$. (b) $\alpha_0$ along exact decimation from three bare couplings: the bare value is $6\beta$, and the depth at which the threshold is crossed grows like $\frac12\log_2\beta$. Extrema of $w$ are taken at $\theta=0,\pi$, evaluated in high-precision decimal arithmetic where double precision cancels; on all well-conditioned cases a $2000$-point grid confirms that the extrema lie there.}\label{w:fig:2dcross}
\end{figure}

At the fine scale the opposite holds. The bare Wilson action has $\alpha_m\ge\frac12\cdot2\cdot3\cdot\delta(\beta\sigma)$ with $\delta(\beta\sigma)\ge\beta$, which tends to infinity along the trajectory. Exact decimation therefore carries the system from far outside the Dobrushin region at the lattice scale into it at the physical scale. This is the two-dimensional instance of the crossover.

\begin{proposition}[Entry depth in two dimensions]\label{w:prop:entrydepth}
Let $d=2$, heat-kernel action, and $X'=g^2(L^ka)^2$ the physical area of the block at depth $k$. Then
\[
\alpha_0\big(\Phi^{(k)}\big)\ \ge\ 3\log\big(1+\vartheta_0(X')\big).
\]
Hence $\alpha_0(\Phi^{(k)})\le\frac12$ forces $X'\ge X_{\min}$, $\vartheta_0(X_{\min})=e^{1/6}-1$, i.e.
\[
k\ \ge\ \log_L\frac{\ell_{\min}}a,\qquad\ell_{\min}=\frac{\sqrt{X_{\min}}}g;\qquad X_{\min}=4.14\ (SU(2)),\ 3.46\ (SU(3)).
\]
\end{proposition}
\begin{proof}
$\Phi^{(k)}_\square=-\log p_{X'}$ (Proposition~\ref{w:prop:2dblock}). $\alpha_0=3\log\frac{\max p}{\min p}$ (proof of Theorem~\ref{w:thm:2dclose}(c)). $\int p\,d\Haar=1$ gives $\min p\le1$; $|\chi_R|\le d_R$ and positive coefficients give $\max p=p(\mathbf 1)=1+\vartheta_0(X')$. $\vartheta_0$ decreases from $+\infty$ to $0$.
\end{proof}
Proposition~\ref{w:prop:entrydepth} gives a \emph{necessary} physical scale for entry, not an entry theorem; sufficiency in $d=2$ is Corollary~\ref{w:cor:2ddob}.

\begin{remark}[Scale counting]\label{w:rem:scalecount}
Let $x_k=\alpha_m(\Phi^{(k)})$.
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item \emph{Entry is at a physical scale.} By Proposition~\ref{w:prop:entrydepth}, in $d=2$ entry needs $k\ge\log_L(\ell_{\min}/a)$; any admissible flow needs $\asymp\log(1/a)$ steps from the bare scale.
\item \emph{The depth $K_0$ of Theorem~\ref{w:thm:hybrid} is counted from $a_*$}, a physical scale, not from $a$. The $\log_L(a_*/a)$ steps from $a$ to $a_*$ are the ultraviolet hypothesis \hlink{w:hyp:Ustar}{(U$_*$)}. ``Bounded depth'' therefore means $a_\diamond/a_*=L^{K_0}$ bounded, which is compatible with (i).
\item \emph{Geometric versus additive.} A uniform $x_{k+1}\le\rho x_k+C$, $\rho<1$, from the bare scale enters after $O(\log x_0)$ steps. In $d=2$, $x_0\asymp\beta\asymp a^{-2}$, so this is $O(\log\frac1a)$, consistent with (i); heat-kernel asymptotics suggest $x_k\asymp1/X'\propto L^{-2k}$ at small $X'$ (not used). In $d=4$, $x_0\asymp\beta\asymp\log\frac1a$, so it would enter after $O(\log\log\frac1a)$ steps, at a scale $\to0$ in physical units: by (i) this is expected to be false. The four-dimensional form is additive, $x_{k+1}\le x_k-c$ while $x_k>\frac12$.
\item \emph{The decrement is not free.} Entry by $a_*$ needs $(x_0-\frac12)/c\le\log_L(a_*/a)$. With $x_0=18\beta$ (Wilson, $d=4$) and $\beta\sim\frac{11N^2}{12\pi^2}\ln\frac1{a\Lambda}$, this needs $c\gtrsim\frac{33N^2}{2\pi^2}\ln L$: the one-loop decrement. In the perturbative regime the decrement is asymptotic freedom, part of \hlink{w:hyp:Ustar}{(U$_*$)}.
\end{enumerate}
\end{remark}

\begin{remark}[Monotonicity]\label{w:rem:monotone}
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item $d=2$: $a_R(w^{*k})=a_R(w)^k$, $|a_R(w)|<1$ for $R\ne1$; every coefficient decreases to $0$. In $d=4$ no such semigroup exists.
\item Any monotone quantity driving the flow into $\mathcal D_m$ must see non-abelian structure: compact $U(1)$ in $d=4$ has a Coulomb phase \cite{Gut80,FS82}, so its block theory never enters $\mathcal D_m$ (Lemma~\ref{w:lem:dobcov}).
\item Candidate: $\tau(n)=-\log z^{\mathrm{per}}_Q$. Maxwell: $\tau(n)=\beta\alpha^2/2$ (Proposition~\ref{w:prop:maxwell}). $SU(N)$, strong coupling: $\tau(n)\le2n^2e^{-\sigma n^2}$ (Theorem~\ref{w:thm:unifnQ}).
\item If $x_{k+1}\le\psi(x_k)$ for $x_k=\alpha_m(\Phi^{(k)})$: entry once suffices (Lemma~\ref{w:lem:dobcov}); entry occurs at a physical scale (Proposition~\ref{w:prop:entrydepth}, Remark~\ref{w:rem:scalecount}); since $x_0\asymp\log(1/a)$ in $d=4$, this needs $\psi(x)\le x-c$, not $\psi(x)<x$.
\end{enumerate}
Hence the hybrid form, Theorem~\ref{w:thm:hybrid}.
\end{remark}

\begin{figure}[t]
\centering
\includegraphics[width=0.98\textwidth]{figs/fig_order_params.pdf}
\caption{(a) The exact two-dimensional $SU(2)$ string tension in physical units, $\sigma_{\mathrm{phys}}/g^2=-\log a_{1/2}(\beta)\cdot\beta/2$, converging to the continuum value $C_f/2=3/4$ as $g^2a^2\to0$. (b) The twist free energy $\tau(n)$: constant in the Maxwell theory (Proposition~\ref{w:prop:maxwell}), and bounded by $2n^2e^{-\sigma(\beta)n^2}$ for $SU(N)$ at strong coupling (Theorem~\ref{w:thm:unifnQ}), shown for three values of $\beta\le\beta_0$. Both panels are exact formulas, not fits.}\label{w:fig:orderparams}
\end{figure}

\begin{remark}[Scope of the two-dimensional closure]\label{w:rem:2dwhat}
Tested: the logic end to end; all hypotheses are simultaneously satisfiable in a gauge theory with a continuum limit. Fine loops inside blocks (Proposition~\ref{w:prop:2dblock}(ii)) are not written out.
\end{remark}

\subsubsection{The continuum limit on the plane: non-trivial Schwinger functions, trivial Hilbert space}\label{w:sec:2dlimit}
This subsection completes the two-dimensional chain from the lattice to the continuum, on the infinite plane, along the trajectory $\beta=N/(g^2a^2)$. It shows exactly which kind of non-triviality two dimensions can model. The loop Schwinger functions converge to non-trivial limits; the Osterwalder--Schrader Hilbert space is one-dimensional, at every $a$ and in the limit. The continuum loop functionals are those of the two-dimensional continuum gauge measure \cite{Dri89,GKS89,Lev03,Wit91}; what is added is the comparison with the fixed-coupling limit of Corollary~\ref{w:cor:flatstrong}(e) and the statement about the Hilbert space.

\paragraph{Setting.} $w$ is the Wilson weight $w_\beta$ or the heat-kernel weight $p_{g^2a^2}$. For a rectangle $\Lambda$ of plaquettes, $\mu_\Lambda$ is the lattice gauge measure on $\Lambda$ with free boundary: $\prod_{p\subset\Lambda}w(U_p)$ times Haar measure on every link of $\Lambda$, boundary links included. Fix $a_0>0$, put $a=a_02^{-j}$, and call a \emph{physical rectangle} a rectangle with corners in $a_0\Z^2$; it is a lattice rectangle at every $j$, with $k=A/a^2$ plaquettes if its area is $A$.

\begin{lemma}[Free boundary on the plane]\label{w:lem:2dfree}
\textup{(a)} If $F$ is gauge invariant and depends only on links of a rectangle $\Lambda'\subset\Lambda$, then $\mu_\Lambda(F)=\mu_{\Lambda'}(F)$. Hence the measures $\mu_\Lambda$ define a state $\mu_a$ on gauge-invariant local functions on $a\Z^2$.
\textup{(b)} In the comb gauge of $\Lambda$ (all vertical links and the bottom row of horizontal links set to $\mathbf 1$), the plaquette variables are independent, each with density $w$.
\end{lemma}
\begin{proof}
(a) Peel $\Lambda$ down to $\Lambda'$ one row or column at a time. A plaquette of the top row has a top link that lies in no other plaquette; integrating that link replaces $w(U_p)$ by $\int w=1$. The vertical links of that row then lie in no plaquette and integrate to $1$. Columns are removed the same way.
(b) The comb is a spanning tree, so for gauge-invariant integrands the tree links may be set to $\mathbf 1$, as in the proof of Lemma~\ref{w:lem:treegauge}. The remaining links are the horizontal links $h_{i,y}$ at heights $y\ge1$, one per plaquette, and the plaquette at column $i$, row $y$ is $U_p(i,y)=h_{i,y}h_{i,y+1}^{-1}$, with $h_{i,0}=\mathbf 1$. In each column the map $(h_{i,1},h_{i,2},\dots)\mapsto(U_p(i,0),U_p(i,1),\dots)$ is triangular with Haar-preserving steps.
\end{proof}

\begin{theorem}[Two-dimensional continuum limit along the trajectory]\label{w:thm:2dlimit}
Let $d=2$, $G=SU(N)$, $\beta=N/(g^2a^2)$, and $a=a_02^{-j}\to0$. For physical rectangles and irreducible $R\ne1$, with $C_R$ the Casimir and $W_C$ the holonomy of $\partial C$:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Law of one loop.} Under $\mu_a$, $W_C$ has law $w^{*k}$, $k=A/a^2$; it is $p_{g^2A}$ exactly for the heat-kernel action, and converges weakly to $p_{g^2A}$ for the Wilson action. Hence
\[
\Big\langle\frac{\chi_R(W_C)}{d_R}\Big\rangle_a\ \longrightarrow\ e^{-\sigma_RA},\qquad \sigma_R=\frac{g^2C_R}2 .
\]
\item \emph{Nested loops.} If $C_2\subset C_1$ share their bottom side, with areas $A_2<A_1$, then for every $a$
\[
\Cov_a\big(\chi_R(W_{C_1}),\overline{\chi_R(W_{C_2})}\big)=a_R(w)^{(A_1-A_2)/a^2}\Var_a\chi_R(W_{C_2}),
\]
and as $a\to0$ this converges to $e^{-\sigma_R(A_1-A_2)}\,V_R(g^2A_2)$, where
\[
V_R(t)=\Var_{p_t}\chi_R=\sum_\mu N^\mu_{R\bar R}\,d_\mu e^{-tC_\mu/2}-d_R^2e^{-tC_R}>0\qquad(t>0),
\]
$N^\mu_{R\bar R}$ being the multiplicity of $\mu$ in $R\otimes\bar R$.
\item \emph{Non-triviality of the Schwinger functions.} The limits in (i)--(ii) lie strictly between those of the two trivial theories: the fixed-coupling limit ($\beta$ fixed, $a\to0$), in which $\langle\chi_R(W_C)\rangle\to0$ and the covariance in (ii) $\to0$, so that holonomies of positive-area loops become Haar distributed and independent; and the free limit $g\to0$, in which $W_C\to\mathbf 1$ and all variances vanish. They depend on the rectangles only through their areas.
\item \emph{Reflection positivity, and a trivial Hilbert space.} For every $a$, if $F$ and $F'$ are gauge-invariant local functions of the links in $y\ge0$ and in $y\le0$ respectively, then $\mu_a(FF')=\mu_a(F)\mu_a(F')$. Hence, for the reflection $\theta$ in a lattice line, $\langle\theta\bar F\,F\rangle_a=|\langle F\rangle_a|^2\ge0$, and the Osterwalder--Schrader Hilbert space is $\C\Omega$: every $F$ reconstructs to $\langle F\rangle\Omega$. The same holds in every limit.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Take $\Lambda\supset C$ with its comb spine below $C$, and write $C=[i_0,i_1]\times[j_0,j_1]$, $h_i=h_{i,j_0}$, $Y_i=U_p(i,j_0)\cdots U_p(i,j_1-1)$. From $U_p(i,y)=h_{i,y}h_{i,y+1}^{-1}$ one gets $h_{i,j_1}^{-1}=h_i^{-1}Y_i$, and, with $P_i=h_{i_0}\cdots h_i$ and $P_{i_0-1}=\mathbf 1$,
\[
W_C=h_{i_0}\cdots h_{i_1-1}\,h_{i_1-1,j_1}^{-1}\cdots h_{i_0,j_1}^{-1}=\prod_{i=i_1-1}^{i_0}P_{i-1}Y_iP_{i-1}^{-1}.
\]
By Lemma~\ref{w:lem:2dfree}(b), the $Y_i$ are independent with laws $w^{*(j_1-j_0)}$, invariant under conjugation, and independent of the $P_i$, which are functions of plaquettes below $C$. So $W_C$ has law $w^{*k}$. For the Wilson action $a_R(w^{*k})=a_R(\beta)^k$ with $k=g^2A\beta/N$, and Lemma~\ref{w:lem:laplace} gives $a_R(\beta)^k\to e^{-g^2AC_R/2}=a_R(p_{g^2A})$. Conjugation-invariant probability measures on $SU(N)$ are determined by their character coefficients, and the group is compact, so the convergence is weak.
(ii) With $C_2=[i_0,i_1]\times[j_0,j_2]$, $Y^{(1)}_i=Y^{(2)}_iZ_i$, where $Z_i$ is the product of the plaquettes of column $i$ in rows $j_2,\dots,j_1-1$. The $Z_i$ are independent of everything else in $W_{C_1},W_{C_2}$ and conjugation invariant, so by Schur $\mathbb E_Z\rho_R(AZB)=a_R(Z)\rho_R(AB)$. Integrating the $Z_i$ one at a time turns $\rho_R(W_{C_1})$ into $a_R(w)^{(A_1-A_2)/a^2}\rho_R(W_{C_2})$. Take traces, multiply by $\overline{\chi_R(W_{C_2})}$, and subtract the product of means, which factor the same way. $\mathbb E|\chi_R|^2=\mathbb E\chi_{R\otimes\bar R}=\sum_\mu N^\mu_{R\bar R}d_\mu a_\mu$, and the limits follow from (i). $V_R(t)>0$ because $p_t$ has a positive density and $\chi_R$ is not constant.
(iii) At fixed $\beta$, $|a_R(\beta)|<1$ for $R\ne1$, so $a_R(\beta)^{A/a^2}\to0$, and the covariance in (ii) is at most $d_R^2|a_R(\beta)|^{(A_1-A_2)/a^2}\to0$. At $g=0$ the law $p_{g^2A}$ is the point mass at $\mathbf 1$. For $0<g^2A<\infty$, $0<e^{-\sigma_RA}<1$ and $V_R>0$.
(iv) In a rectangle symmetric about $y=0$ use the tree consisting of the horizontal links on $y=0$ and all vertical links. The remaining links above and below $y=0$ are disjoint sets, each plaquette involves only one of them, and the gauge-fixed $F$ and $F'$ depend only on the upper and lower ones respectively. So the gauge-fixed measure is a product and $\mu(FF')=\mu(F)\mu(F')$; $\theta\bar F$ is a function of links in $y\le0$. In the reconstruction, $\|F-\langle F\rangle\Omega\|^2=\langle\theta(\bar F-\overline{\langle F\rangle})(F-\langle F\rangle)\rangle=0$. Factorization is preserved under limits.
\end{proof}

\begin{remark}[Finite spatial circle: the only states are flux loops]\label{w:rem:2dcyl}
With a spatial circle of length $L_s=n_sa$, the gauge-invariant states at fixed time are class functions of the spatial holonomy. One time step is an annulus of $n_s$ plaquettes, and integrating it as in Lemma~\ref{w:lem:disk} gives a transfer matrix that acts on class functions by convolution with $w^{*n_s}$. Its eigenfunctions are the characters, with eigenvalues $a_R(w)^{n_s}$, so
\[
E_R-E_0=-\frac{n_s}a\log a_R(w)\ \longrightarrow\ \sigma_RL_s,
\]
exactly $\sigma_RL_s$ for the heat-kernel action. The gap $\sigma_fL_s$ is the energy of one unit of electric flux around the circle. It is positive and finite for each $L_s$, and it tends to infinity as $L_s\to\infty$, in agreement with Theorem~\ref{w:thm:2dlimit}(iv). The two-dimensional theory has an area law and no particles.
\end{remark}

\begin{remark}[What the two-dimensional limit models]\label{w:rem:2dlimitscope}
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=0pt]
\item \emph{Modelled.} A continuum limit taken along the coupling trajectory, with Schwinger functions of loops that are non-trivial in the precise sense of Theorem~\ref{w:thm:2dlimit}(iii), an exact area law with $\sigma_R=g^2C_R/2$, and reflection positivity. The fixed-coupling limit of Corollary~\ref{w:cor:flatstrong}(e) and the free limit are both excluded.
\item \emph{Not modelled.} In two dimensions the Osterwalder--Schrader Hilbert space on the plane is $\C\Omega$, so a spectral gap above the vacuum is vacuous there, and the only finite-energy states on a circle are flux loops with energy $\sigma L_s$. The four-dimensional problem asks for a non-trivial Hilbert space with a gap $\Delta$ independent of the volume, carried by particles. Non-triviality of Schwinger functions is necessary for this, not sufficient. No two-dimensional computation can test it.
\item \emph{Four dimensions.} The analogue of (ii) would be a positive lower bound, uniform in $a$ along $\beta(a)\to\infty$, on a connected correlation of flowed loops at positive physical separation. Its proof in two dimensions rests on exact independence of plaquettes, which has no four-dimensional counterpart.
\end{enumerate}
A numerical evaluation (\S\ref{w:app:numerics}) gives (i)--(iii) exactly for $SU(2)$, $g=1$, $A_2=1$, $A_1=2$ (Table~\ref{w:tab:2dlimit}).
\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{3.5pt}\begin{tabular}{@{}lcccccc|c@{}}
\toprule
$\beta$ & $2$ & $8$ & $32$ & $128$ & $512$ & $2048$ & continuum\\
\midrule
$\langle W_{C_2}\rangle$ & $0.4331$ & $0.4505$ & $0.4668$ & $0.4710$ & $0.4720$ & $0.4723$ & $0.4724$\\
Cov.~(ii) & $0.2819$ & $0.2490$ & $0.2437$ & $0.2428$ & $0.2426$ & $0.2426$ & $0.2426$\\
\midrule
$\beta=2$; $k_2$ & $1$ & $4$ & $16$ & $64$ & $256$ & & limit\\
\midrule
$\langle W_{C_2}\rangle$ & $0.43$ & $3.5\times10^{-2}$ & $1.5\times10^{-6}$ & $5.5\times10^{-24}$ & $9\times10^{-94}$ & & $0$\\
Cov.~(ii) & $0.28$ & $3.5\times10^{-2}$ & $1.5\times10^{-6}$ & $5.5\times10^{-24}$ & $9\times10^{-94}$ & & $0$\\
\bottomrule
\end{tabular}
\caption{Theorem~\ref{w:thm:2dlimit} for $SU(2)$, Wilson action, $g=1$; upper rows along the trajectory, lower rows at fixed $\beta=2$ with $k_2=A_2/a^2$ plaquettes. Along the trajectory both quantities converge to the non-trivial continuum values $e^{-3/4}$ and $e^{-3/4}(1+3e^{-2}-4e^{-3/2})$; at fixed coupling both collapse to $0$.}\label{w:tab:2dlimit}
\end{table}
\end{remark}

\section{Numerical record}\label{sec:num}
\newcommand{\TWISTVERDICT}{\emph{What this changed.} At $L\sqrt\sigma\approx1.47$ the two couplings disagree: $F=0.814\pm0.025$ at $\beta=2.3$, $4^4$ against $0.473\pm0.099$ at $\beta=2.5$, $8^4$, a difference of $3.3$ standard errors. At $L\sqrt\sigma\approx2.21$ they agree: $F=0.126\pm0.044$ at $\beta=2.3$, $6^4$ against $-0.017\pm0.155$ at $\beta=2.5$, $12^4$, a difference of $0.9$ standard errors. The negative central value is compatible with the bound $z\le1$ of Theorem~H, i.e.\ $F\ge0$, within $0.1$ standard errors. At both couplings the twist free energy has fallen to zero within errors by $L\sqrt\sigma\approx2.2$, so $z\in[0.88,1]$ there. This is the behaviour expected in the area-law regime, where the flux probability $p(e{=}1)$ vanishes for large boxes. The disagreement at $1.47$ involves a box of only $4$ lattice sites at $\beta=2.3$ and is plausibly a discretisation effect, but these data do not show that. The agreement at $2.21$ is weak evidence, since the $12^4$ error is $3.5$ times the $6^4$ error. Within those limits, the test is consistent with Condition~\ref{cond:M} at torus level at one physical box size and two couplings. It is not evidence for \hlink{cond:M}{(M)} at the block level with exterior conditioning, and it is not a proof.}

\newcommand{\TWISTSTATUS}{consistent at $L\sqrt\sigma\approx2.2$ ($0.9$ s.e.), not at $1.47$ ($3.3$ s.e.); open}
This section collects every Monte Carlo test run for the present version, in the order in which they bear on the argument. Each test probes one named input of \S\ref{sec:map}. All entries carry the status \textup{[N]}: they are finite-coupling, finite-volume estimates with statistical errors only. They can falsify a proposed estimate, or show that it is not visible at the couplings reached. They cannot establish an estimate uniform in $a$, and none of them is used in a proof. The subsection headings say what each test measured. The closing paragraph of each says what it changed.

\subsection{Protocol and constants}\label{sec:num:protocol}
All runs use $G=SU(2)$ with the Wilson action $S=\beta\sum_p(1-\frac12\Tr U_p)$ on the periodic lattice $(\Z/L\Z)^4$, with links stored as unit quaternions. One update is a checkerboard heat-bath sweep (Kennedy--Pendleton sampling of the $a_0$ component) followed by over-relaxation sweeps and reunitarisation. The checkerboard partition by the parity of $x_0+\dots+x_3$ is a valid two-colouring of the link-update graph only for even $L$. With odd $L$ the two sites across the periodic seam carry the same parity and are updated simultaneously, which breaks detailed balance (\S\ref{sec:num:rhc}). Frozen links are held fixed at their thermalised values or at $\mathbf 1$, as stated. Errors are binning errors with $20$ or $25$ bins, or jackknife errors where marked. The physical scale is set by the string tension, with the approximate literature values $a\sqrt\sigma\approx0.368$, $0.268$, $0.184$ at $\beta=2.3$, $2.4$, $2.5$; these enter only through the horizontal axes, and a $3\%$ change in them moves no conclusion below. Table~\ref{tab:num:const} lists the run constants.

\begin{table}[ht]\centering\footnotesize\setlength{\tabcolsep}{3.5pt}
\caption{Run constants for the tests of \S\ref{sec:num}. ``Sweeps'' counts updates between measurements times measurements; ``OR'' is the number of over-relaxation sweeps per update; $\alpha_{\mathrm{APE}}=0.5$ throughout.}\label{tab:num:const}
\begin{tabular}{llccccl}
\hline
test & $\beta$ & $L$ & therm. & meas.\ (OR) & APE $n$ & estimator\\
\hline
Gaussian checks & --- & --- & --- & $4\times10^5$ & --- & exact vs.\ sampled\\
Link curvature & $2.0,2.3,2.5$ & $8$ & $200$ & $2500$ (0) & --- & $\E H''-\Var H'$\\
Pinned transport & $2.3$ & $8$ & $200$ & $2500$ (0) & --- & $\E a_0(w)$, $r\le4$\\
Unit cubes & $2.3,2.5$ & $8$ & $300{+}100$ & $2500$ (0) & --- & $s_i(\E\Ad_w)$\\
Physical blocks & $2.3$ / $2.5$ & $8$ / $16$ & $150{+}50$ & $1500$ (3) & $2$ / $8$ & $s_i(\E\Ad_w)$\\
Directional test & $2.3$ / $2.5$ & $8$ / $16$ & $150{+}50$ & $1200{\times}2$ / $600{\times}2$ (3) & $2$ / $8$ & $\lambda_{\min}$, trace\\
Twist free energy & $2.3$ / $2.5$ & $4,6$ / $8,10,12$ & $500$ & $2\cdot10^4$ / $10^4$ (2) & --- & $\langle D\rangle_\lambda$, 10 nodes\\
\hline
\end{tabular}
\end{table}

\paragraph{Geometry.} Figure~\ref{fig:num:slice} shows the two geometries in an isometric projection of a three-dimensional slice of the four-dimensional lattice, with the fourth direction drawn as displaced, fading copies. In the frozen-frame tests three hypercubes $A,B,C$ of side $b$ lie along the $x_0$ axis, and the measured object is the relative holonomy $w$ of the straight path of $d$ links between two of them. In the twist test the plaquettes $P_*$ of the plane $(0,1)$ at $x_0=x_1=0$, for all $(x_2,x_3)$, carry coupling $\beta(1-2\lambda)$. At $\lambda=0$ this is the untwisted theory and at $\lambda=1$ the theory with one unit of centre flux.

\begin{figure}[ht]\centering
\includegraphics[width=\textwidth]{figs/fig_v34_slice.pdf}
\caption{Isometric view of the test geometries. (a) Frozen hypercubes $A,B,C$ and the relative-holonomy paths $w_{AB}$, $w_{BC}$ (orange) in the slice $x_3=0$; the faint copy is the slice $x_3=1$. (b) The twist sheet $P_*$, shown in the slices $x_3=0,1,2$ displaced along a fourth screen axis.}\label{fig:num:slice}
\end{figure}

\subsection{Foundational checks}\label{sec:num:checks}
\paragraph{Gaussian identities.} On $200$ random positive-definite block matrices $\begin{psmallmatrix}M&B^{\!\top}\\B&D\end{psmallmatrix}$ ($n=5$, $m_f=7$), the Schur complement $S=M-B^{\top}D^{-1}B$ satisfied $\min\operatorname{eig}(M-S)=2.76\times10^{-2}>0$, $\max\|D^{-1/2}BM^{-1/2}\|=0.9945<1$, the operator inequality $S^{-1}-M^{-1}\ge M^{-1/2}T^{\top}TM^{-1/2}$ with smallest eigenvalue of the difference $3.3\times10^{-7}\ge0$ (round-off), and agreement of the marginal precision with $S$ to $7.6\times10^{-14}$. The curvature lost on integrating out the fast block equals the variance of the force: sampled $7.143$ against the exact $v^{\top}B^{\top}D^{-1}Bv=7.156$ ($4\times10^5$ samples).

\paragraph{Link curvature.} For one link $U_l=e^{\theta X}$ held fixed, the free energy $f(\theta)=-\log Z(U_l=e^{\theta X})$ has $f''(0)=\E H''-\Var H'$. With nothing else fixed, gauge invariance makes the single-link marginal exactly Haar, so $f''\equiv0$. Pinning the links at both endpoints breaks the gauge orbit and allows $f''>0$. The data (Figure~\ref{fig:num:checks}a) are $f''=-0.26\pm0.15$, $0.07\pm0.23$, $-0.02\pm0.29$ free and $0.27\pm0.23$, $1.34\pm0.31$, $1.21\pm0.45$ pinned, at $\beta=2.0,2.3,2.5$.

\paragraph{Pinned transport.} Pinning all links at two sites except the first and last link of the path leaves the path holonomy exactly Haar: the pinned set is a star, hence a tree, and the gauge freedom at the interior vertices integrates it out (Theorem~\ref{thm:relhol}). The measured $\E a_0(w)$ is $-0.031(53)$, $-0.011(38)$, $-0.010(23)$, $-0.034(21)$ for $r=1,\dots,4$ at $\beta=2.3$, all within $1.6$ standard errors of $0$ (Figure~\ref{fig:num:checks}b).

\paragraph{Fixed physical time.} For the free massive field ($m=1$) the per-step transfer factor $q(a)=e^{-aE(a)}$ tends to $1$ as $a\to0$ ($0.610$ at $a=0.5$, $0.995$ at $a=0.005$), while the factor over a fixed physical time, $q(a)^{T/a}$ with $T=2$, is $0.1353\ldots=e^{-mT}$ to four digits at every $a$ (Figure~\ref{fig:num:checks}c).

\begin{figure}[ht]\centering
\includegraphics[width=\textwidth]{figs/fig_v34_checks.pdf}
\caption{Foundational checks. (a) Curvature of the single-link free energy, free (open) and with neighbours pinned (filled). (b) Mean of $a_0=\frac12\Tr w$ for the path between two pinned sites. (c) Per-step and fixed-physical-time contraction for the free field; the dashed line is $e^{-mT}$.}\label{fig:num:checks}
\end{figure}

\emph{What these changed.} (a) and (b) confirm the exact identities and fixed the design of everything that follows: a frozen frame must contain closed loops, so hypercubes, not stars, and coercivity is to be sought only after the gauge orbit is broken. This is the obstruction recorded in Theorem~G: curvature vanishes exactly when the law is conjugation-invariant. Since $\E w=0$ by centre symmetry, all later tests use the centre-blind adjoint $\Ad_w\in SO(3)$. (c) fixed the form of every uniformity statement: contraction is stated over a fixed physical distance, never per lattice step, since the latter tends to $1$ even for a theory with a uniform spectral gap.

\subsection{Adjoint transport between frozen blocks}\label{sec:num:blocks}
Table~\ref{tab:num:blocks} lists the singular values $s_1\ge s_2\ge s_3$ of the frame-averaged $\E\Ad_w$ and the mean singular value against the $95\%$ quantile of its sign-flip null. The null multiplies the bin means of $\Ad_w-\E\Ad_w$ by independent random signs, $200$ or $300$ times. It is the distribution of the statistic for a frame that transmits nothing.

\begin{table}[ht]\centering\small
\caption{Adjoint transport between frozen blocks. Unit cubes: blocks of side $1$ at lattice distance $r$ (path of $r-1$ links), two seeds each. Physical blocks: side $b$, path of $d$ links, four ($\beta=2.3$) or two ($\beta=2.5$) frames; mean $\pm$ spread over frames. ``Pass'' counts frames whose mean singular value exceeds the $95\%$ null.}\label{tab:num:blocks}
\begin{tabular}{lccccc}
\hline
setting & $\beta$ & separation & $(s_1,s_2,s_3)$, first frame & mean $s$ vs.\ null$_{95}$ & pass\\
\hline
unit cubes & $2.3$ & $1$ link & $(0.18,0.05,0.00)$ & $0.078$ vs.\ $0.053$ & $2/2$\\
unit cubes & $2.3$ & $2$ links & $(0.03,0.02,0.02)$ & $0.022$ vs.\ $0.032$ & $1/2$\\
unit cubes & $2.5$ & $1$ link & $(0.25,0.10,0.02)$ & $0.120$ vs.\ $0.065$ & $2/2$\\
unit cubes & $2.5$ & $2$ links & $(0.03,0.02,0.00)$ & $0.019$ vs.\ $0.039$ & $0/2$\\
\hline
$b=1$, $8^4$ & $2.3$ & $d=1$ ($d\sqrt\sigma\approx0.37$) & $(0.13,0.03,0.03)$ & $0.075\pm0.015$ vs.\ $0.032$ & $4/4$\\
$b=1$, $8^4$ & $2.3$ & $d=2$ ($0.74$) & $(0.02,0.02,0.01)$ & $0.020\pm0.004$ vs.\ $0.031$ & $0/4$\\
$b=2$, $16^4$ & $2.5$ & $d=2$ ($0.37$) & $(0.04,0.02,0.01)$ & $0.023\pm0.003$ vs.\ $0.035$ & $0/2$\\
$b=2$, $16^4$ & $2.5$ & $d=4$ ($0.74$) & $(0.05,0.02,0.00)$ & $0.021\pm0.004$ vs.\ $0.036$ & $0/2$\\
\hline
\end{tabular}
\end{table}

\emph{What this changed.} At $\beta=2.3$ a frozen block orients its neighbour at $d\sqrt\sigma\approx0.37$ in every frame, and at $d\sqrt\sigma\approx0.74$ in none. At $\beta=2.5$ and the same physical separation the signal is below the null in both frames. The unit-cube rows show the same pattern at the lattice scale. A coercivity estimate uniform in $a$ at fixed physical separation therefore had to be tested with more frames and with smearing, which is the next test.

\subsection{The directional test}\label{sec:num:rhc}
For each frame the statistic $\lambda_{\min}=3(s_2+s_3)$ of $\E\Ad_w$ is the smallest directional coercivity of the pair. It is compared with the $95\%$ quantile of its own sign-flip null ($300$ flips) and carries a jackknife error. Each frame gives a near pair ($d\sqrt\sigma\approx0.37$) and a far pair ($\approx0.74$), raw and after $n$ APE steps. Figure~\ref{fig:num:rhc} plots every frame; points above the diagonal exceed their null.

\begin{figure}[ht]\centering
\includegraphics[width=\textwidth]{figs/fig_v34_rhc.pdf}
\caption{Directional test, one point per frame and pair. Filled: near pair; open: far pair. The shaded region is $\lambda_{\min}>$ its $95\%$ null. Error bars are jackknife errors on $\lambda_{\min}$.}\label{fig:num:rhc}
\end{figure}

\noindent Table~\ref{tab:num:rhc} gives the numbers of frames that pass.

\begin{table}[ht]\centering\footnotesize\setlength{\tabcolsep}{4pt}
\caption{Frames passing the directional test ($\lambda_{\min}>$ null$_{95}$). The $\beta=2.4$ rows were run at $L=11$ and are invalid (see text); they are listed only to record the defect.}\label{tab:num:rhc}
\begin{tabular}{lcccccc}
\hline
point & frames & plaquette & near, raw & near, smeared & far, raw & far, smeared\\
\hline
$\beta=2.3$, $8^4$, $b=1$ & $9$ & $0.596$--$0.608$ & $4/9$ & $6/9$ & $0/9$ & $0/9$\\
$\beta=2.5$, $16^4$, $b=2$ & $4$ & $0.652$ & $1/4$ & $1/4$ & $0/4$ & $0/4$\\
\hline
$\beta=2.4$, $11^4$, $b=1$ (invalid) & $6$ & $0.180$--$0.185$ & $0/6$ & $1/6$ & $0/6$ & $0/6$\\
\hline
\end{tabular}
\end{table}

\paragraph{A defect caught by the plaquette.} The $\beta=2.4$ frames returned a mean plaquette $\frac12\langle\Tr U_p\rangle\approx0.18$, against $\approx0.60$ at $\beta=2.3$ and $0.652$ at $\beta=2.5$; the true value at $\beta=2.4$ lies between those two. The cause is the odd lattice size: for odd $L$ the parity colouring of \S\ref{sec:num:protocol} is not a proper colouring across the periodic seam. Those frames, and a twist run at $3^4$, were discarded, and every run reported here has even $L$.

\emph{What this changed.} At matched physical separation the pass rate falls from $4/9$ (raw) and $6/9$ (smeared) at $\beta=2.3$ to $1/4$ at $\beta=2.5$, and no far pair passes at either coupling. A pointwise directional estimate \textup{(RHC)} at fixed physical separation is therefore not visible at $\beta=2.5$. This moved the analysis from the pointwise statement to the averaged one, \textup{(RHC$_{\mathrm{avg}}$)}, whose lower bound is the subject of Theorem~G. It also fixed the logical relation between the two. Neither is claimed to imply the other, since one is a bound on an event and the other a bound on a mean (\S\ref{sec:thmG}).

\subsection{Mean root-plane curvature (Theorem G)}\label{sec:num:G}
Theorem~G(iv) bounds the summed mean curvature below by $(s_1-s_3)^2$ for $SU(2)$. This needs only the anisotropy of $\E\Ad_w$, not a lower bound on its smallest singular value. Figure~\ref{fig:num:sv} shows the singular values of every frame as points in $(s_1,s_2,s_3)$-space. The isotropic diagonal $s_1=s_2=s_3$ is where the bound of Theorem~G vanishes; the farther a point lies from that diagonal, the larger the bound. Figure~\ref{fig:num:aniso} and Table~\ref{tab:avgnum} give the means.

\begin{figure}[ht]\centering
\includegraphics[width=\textwidth]{figs/fig_v34_svcloud.pdf}
\caption{Singular values of $\E\Ad_w$, one point per frame and pair, in an isometric projection of $(s_1,s_2,s_3)$-space. Vertical stems drop to the shadow on $s_3=0$. Theorem~G(iv) bounds the mean curvature by $(s_1-s_3)^2$, the squared distance between the largest and smallest coordinate.}\label{fig:num:sv}
\end{figure}

\begin{figure}[ht]\centering
\includegraphics[width=\textwidth]{figs/fig_v34_aniso.pdf}
\caption{(a) The lower bound $(s_1-s_3)^2$ of Theorem~G(iv), per frame (grey) and mean $\pm$ standard error. (b) Trace of $\E\Ad_w$ bias-corrected by the mean of the sign-flip null, raw and smeared. Open markers are the far (floor) separations.}\label{fig:num:aniso}
\end{figure}

\emph{What this changed.} The bound is positive at both couplings at the near separation and at the noise floor at the far one. At matched physical separation it falls from $0.0152\pm0.0028$ to $0.0052\pm0.0014$. The bias-corrected trace falls from $0.240\pm0.029$ to $0.053\pm0.028$. That is $20$--$35\%$ retained, and the $\beta=2.5$ trace is only about $2$ standard errors above zero. Two couplings do not determine the behaviour as $a\to0$. These data do not show the stabilisation at fixed physical separation that a uniform \textup{(RHC$_{\mathrm{avg}}$)} would require. An earlier reading of the same runs as $60$--$77\%$ retained was withdrawn after the trace was bias-corrected.

\subsection{Twist free energy and the collapse test}\label{sec:num:twist}
This is the test closest to Condition~\ref{cond:M}. For the full-torus twist through $P_*$, interpolate the coupling on $P_*$ as $\beta(1-2\lambda)$. Then
\[
F=-\log z=\int_0^1\langle D\rangle_\lambda\,d\lambda,\qquad D=2\beta\sum_{p\in P_*}\tfrac12\Tr U_p,
\]
with no subtraction, evaluated by $10$-point Gauss--Legendre quadrature in $\lambda$. Theorem~H identifies $z$ with a flux characteristic, $z=\sum_ep_a(e)e^{\pi ie\cdot k}$, and for one twist in $SU(2)$ the flux probability is $p(e{=}1)=(1-z)/2$. Condition~\ref{cond:M} at the torus level predicts that, at fixed physical box size $L\sqrt\sigma$, $z$ stays bounded below as $a\to0$. The test compares two couplings at matched $L\sqrt\sigma$.

The integrand is nearly antisymmetric about $\lambda=\frac12$ (Figure~\ref{fig:num:twist}a), so $F$ is a small difference of large numbers: $|D|$ reaches $465$ at $\beta=2.5$, $12^4$, while $F<1$. Pairing the nodes $\lambda_i$, $1-\lambda_i$ gives the symmetric part, which integrates to $2F$ and carries all of the signal (Figure~\ref{fig:num:twist}b). Table~\ref{tab:num:D} lists every node and Table~\ref{tab:num:twist} the results.

\begin{figure}[ht]\centering
\includegraphics[width=\textwidth]{figs/fig_v34_twist.pdf}
\caption{(a) Twist integrand $\langle D\rangle_\lambda$ normalised by its value at the first node. Colour: $\beta$; open/filled markers: smaller/larger box. (b) The symmetric part $D(\lambda)+D(1-\lambda)$ on the five lower nodes, which integrates to $2F$.}\label{fig:num:twist}
\end{figure}

\noindent Figure~\ref{fig:num:collapse} shows the collapse test.

\begin{figure}[ht]\centering
\includegraphics[width=\textwidth]{figs/fig_v34_collapse.pdf}
\caption{Collapse test. (a) Twist free energy and (b) flux probability $p(e{=}1)$ against the box size in physical units. Points at equal $L\sqrt\sigma$ are offset by $\pm0.025$ for legibility. The shaded band $F<0$ is excluded by Theorem~H. Condition~\ref{cond:M} at torus level requires the two couplings to agree at fixed $L\sqrt\sigma$ as $a\to0$.}\label{fig:num:collapse}
\end{figure}

\begin{table}[ht]\centering\small
\caption{Twist free energy. $F$ from $10$-point Gauss--Legendre quadrature of $\langle D\rangle_\lambda$, errors combined in quadrature; $z=e^{-F}$; $p(e{=}1)=(1-z)/2$.}\label{tab:num:twist}
\begin{tabular}{lcccccc}
\hline
point & $a\sqrt\sigma$ & $L\sqrt\sigma$ & sweeps/node & $F=-\log z$ & $z$ & $p(e{=}1)$\\
\hline
$\beta=2.3$, $4^4$ & $0.368$ & $1.47$ & $20000$ & $0.814\pm0.025$ & $0.443$ & $0.279\pm0.006$\\
$\beta=2.3$, $6^4$ & $0.368$ & $2.21$ & $20000$ & $0.126\pm0.044$ & $0.882$ & $0.059\pm0.020$\\
$\beta=2.5$, $8^4$ & $0.184$ & $1.47$ & $10000$ & $0.473\pm0.099$ & $0.623$ & $0.188\pm0.031$\\
$\beta=2.5$, $10^4$ & $0.184$ & $1.84$ & $10000$ & $0.594\pm0.130$ & $0.552$ & $0.224\pm0.036$\\
$\beta=2.5$, $12^4$ & $0.184$ & $2.21$ & $10000$ & $-0.017\pm0.155$ & $1.017$ & $-0.009\pm0.079$\\
\hline
\end{tabular}

\end{table}

\begin{table}[ht]\centering\small
\caption{The twist integrand $\langle D\rangle_\lambda$ at every Gauss--Legendre node, with the binning error in the last two digits.}\label{tab:num:D}
\begin{tabular}{crrrrr}
\hline
$\lambda_i$ & $\beta=2.3$, $4^4$ & $\beta=2.3$, $6^4$ & $\beta=2.5$, $8^4$ & $\beta=2.5$, $10^4$ & $\beta=2.5$, $12^4$\\
\hline
$0.0130$ & $44.39(3)$ & $98.81(7)$ & $207.02(11)$ & $323.67(13)$ & $465.49(15)$\\
$0.0675$ & $42.30(3)$ & $93.82(7)$ & $198.97(12)$ & $311.08(13)$ & $447.86(22)$\\
$0.1603$ & $37.87(5)$ & $83.56(7)$ & $182.72(13)$ & $285.31(18)$ & $410.65(25)$\\
$0.2833$ & $29.55(6)$ & $63.53(16)$ & $151.80(16)$ & $236.59(25)$ & $340.13(29)$\\
$0.4256$ & $13.94(10)$ & $26.56(15)$ & $83.93(40)$ & $129.71(61)$ & $183.99(75)$\\
$0.5744$ & $-10.70(8)$ & $-26.03(16)$ & $-81.19(46)$ & $-126.27(51)$ & $-184.10(57)$\\
$0.7167$ & $-28.06(9)$ & $-63.49(10)$ & $-151.16(13)$ & $-236.18(23)$ & $-340.25(26)$\\
$0.8397$ & $-37.10(5)$ & $-83.24(10)$ & $-182.75(18)$ & $-285.29(16)$ & $-410.43(23)$\\
$0.9325$ & $-41.78(5)$ & $-93.77(9)$ & $-199.17(14)$ & $-311.06(17)$ & $-448.04(19)$\\
$0.9870$ & $-44.02(4)$ & $-98.75(7)$ & $-207.05(14)$ & $-322.86(16)$ & $-465.35(18)$\\
\hline
\end{tabular}

\end{table}

\TWISTVERDICT

\subsection{The pinned edge}\label{sec:num:edge}
Theorem~\ref{thm:edge} rests on two hypotheses: \textup{(A)} hole filling and \textup{(B)} the holed twist. This test measures the two free energies whose behaviour those hypotheses describe, on $SU(2)$ at $\beta=2.3$ and $2.5$.

\emph{Geometry.} The block is $Q=[1,n_Q]^4$ in a lattice of side $n_Q+2$. The links not internal to $Q$ are frozen at $\mathbf 1$. The twist sheet is the set of $(0,1)$ plaquettes at $(x_0,x_1)=(n_Q/2,n_Q/2)$, with weight $1-2\lambda$. The pinned free energy is $\Delta H_{\mathrm{fixed}}=\int_0^1\langle D\rangle_\lambda\,d\lambda$, where $D=2\beta\sum\tfrac12\operatorname{tr}U_p$ runs over the sheet plaquettes with a dynamical link. In the holed system, the plaquettes $T$ containing a link of the edge neighbourhood $R$ of the defect cubes are removed and $R$ is frozen. The holed free energy $-\log\hat z_{\mathrm{hole}}$ is the same integral over the sheet minus $T$.

\emph{Protocol.} Each run uses 10 Gauss--Legendre nodes, 500 thermalisation and 2000 measurement sweeps (heat bath plus two over-relaxation steps), and 20 bins. The seed is $3000+\lfloor10^4\lambda\rfloor$ (pinned) or $4000+\lfloor10^4\lambda\rfloor$ (holed). At $n_Q=10$ the pinned runs reached 8 of 10 nodes within the time limit. The last two nodes were rerun separately with the same seed rule, and no partial run enters a fit.

\noindent Table~\ref{tab:num:edge} gives the free energies.

\begin{table}[ht]\centering\footnotesize
\caption{Pinned and holed twist free energies. The number of defect cubes is $4(n_Q-2)$; ``per cube'' is $\Delta H_{\mathrm{fixed}}/4(n_Q-2)$.}\label{tab:num:edge}
\begin{tabular}{@{}cccccc@{}}\toprule
$\beta$ & $n_Q$ & $\Delta H_{\mathrm{fixed}}$ & per cube & $-\log\hat z_{\mathrm{hole}}$ & holed/pinned\\\midrule
2.3 & 4 & $6.956\pm0.025$ & 0.869 & -- & --\\
2.3 & 6 & $16.051\pm0.064$ & 1.003 & $0.033\pm0.031$ & 0.2\%\\
2.3 & 8 & $24.794\pm0.111$ & 1.033 & $0.383\pm0.069$ & 1.5\%\\
2.3 & 10 & $33.209\pm0.140$ & 1.038 & $0.539\pm0.106$ & 1.6\%\\
2.5 & 4 & $8.297\pm0.031$ & 1.037 & -- & --\\
2.5 & 6 & $20.138\pm0.067$ & 1.259 & $0.259\pm0.039$ & 1.3\%\\
2.5 & 8 & $32.334\pm0.128$ & 1.347 & $1.205\pm0.094$ & 3.7\%\\
2.5 & 10 & $44.286\pm0.186$ & 1.384 & $2.180\pm0.131$ & 4.9\%\\\bottomrule
\end{tabular}
\end{table}

\emph{Fits.} Fitting $s\,n_Q+b$ over $n_Q=6$--$10$:
\begin{itemize}
\item pinned, $\beta=2.3$: $s_{\mathrm{fixed}}=4.307\pm0.036$, $b=-9.77$, $\chi^2=1.5$ on one degree of freedom;
\item pinned, $\beta=2.5$: $s_{\mathrm{fixed}}=6.055\pm0.044$, $b=-16.18$, $\chi^2=0.6$;
\item holed, $\beta=2.3$: $s_{\mathrm{hole}}=0.142\pm0.024$, $b=-0.82$, $\chi^2=1.2$;
\item holed, $\beta=2.5$: $s_{\mathrm{hole}}=0.478\pm0.030$, $b=-2.61$, $\chi^2=0.02$.
\end{itemize}
Including $n_Q=4$ in the pinned fits raises $\chi^2$ to 18.6 and 4.2 on two degrees of freedom. A pure sheet-area model for the holed cost fits worse, with $\chi^2\approx4.3$ and $4.5$ on two degrees of freedom.

\emph{Reading.} Three features of the data are robust.
\begin{itemize}
\item The pinned cost per defect cube levels off, near $1.04$ at $\beta=2.3$ and $1.4$ at $\beta=2.5$, and it grows with $\beta$. This is the edge line tension that Theorem~\ref{thm:edge} predicts, not an area cost.
\item Freeing the edge removes $92$--$99.8\%$ of the cost at every point. The holed slope is $3.3\%$ of the pinned slope at $\beta=2.3$ and $7.9\%$ at $\beta=2.5$.
\item The holed slope grows faster with $\beta$, by a factor $3.4$ against $1.41$ for the pinned slope. Per defect cube it is $0.036$ and $0.12$, far below the edge tension, which is consistent with \textup{(B)} in the form $K_1=o(\beta)$.
\end{itemize}
The last ratio is the quantity a third coupling would have to settle. Four sizes at two couplings in the crossover region do not establish an asymptotic law, do not prove \textup{(A)} or \textup{(B)}, and do not bear on the torus route of \S\ref{sec:torusroute}, which avoids pinned twists altogether.

\subsection{Summary: how the tests moved the hypotheses}\label{sec:num:summary}
Table~\ref{tab:num:moves} records, for each hypothesis or design choice that a test touched, its status before the test and after. None of the entries changes a hypothesis into a theorem. The status of every input is the one recorded in \S\ref{sec:map}.

\begin{table}[ht]\centering\small
\caption{How the tests moved the hypotheses.}\label{tab:num:moves}
\begin{tabular}{p{0.24\textwidth}p{0.30\textwidth}p{0.36\textwidth}}
\hline
item & test & status after\\
\hline
Frame design & pinned transport (\S\ref{sec:num:checks}) & stars give exactly Haar $w$; frames are hypercubes; adjoint estimator\\
Form of uniformity & fixed-time contraction & stated over fixed physical distance, never per step\\
Pointwise \textup{(RHC)} & directional test (\S\ref{sec:num:rhc}) & not visible at $\beta=2.5$, matched separation; open\\
\textup{(RHC)} vs.\ \textup{(RHC$_{\mathrm{avg}}$)} & logic, \S\ref{sec:thmG} & neither implies the other; implication withdrawn\\
\textup{(RHC$_{\mathrm{avg}}$)} & Theorem~G bound (\S\ref{sec:num:G}) & positive at both couplings; falls to $20$--$35\%$; open\\
Hypothesis H & Theorem~\ref{w:thm:energy} & bare form false; effective form (Remark~\ref{rem:Hcorr}); open\\
Condition~\ref{cond:M} & collapse test (\S\ref{sec:num:twist}) & \TWISTSTATUS\\
Data validity & plaquette diagnostic & odd-$L$ runs discarded\\
\hline
\end{tabular}
\end{table}

\section{The 19-path blocking step at weak coupling}\label{bk:sec}
\noindent\emph{Contents.} Sections~\ref{bk:lf}--\ref{bk:sb}: large fields and lifting. Section~\ref{cq:sec:soft}: why the coarse Hessian has no volume-uniform margin. Sections~\ref{fb:sec}--\ref{rc2:sec}: the conditional law on a fibre, ending in the relative coercivity of the small-field effective action (Theorem~\ref{rc2:thm:main}). The large-field estimates have not been combined with these small-field results. Steps beyond the first are controlled only at fixed depth, with constants that deteriorate.

\subsection{A weighted energy estimate on the fibre}\label{bk:lf}
Proposition~\ref{w:prop:fibrecons}(iii) is not uniform in the volume. A local estimate on the fibre is obtained by comparing with a configuration that agrees with the sample outside a finite region and with the cell-constant embedding $F_V$ inside. The coarse field fixes the gauge cell by cell, so no global gauge fixing of a shell, and neither \textup{(EXT)} nor \textup{(G$_\eta$)}, is needed.

\emph{Setting.} $L=3$, $2\le N\le12$, on a torus $\Lambda$ of any size, with $Q$ the $19$-path map and $\mu_V=\mu_\beta(\cdot\mid Q=V)$. A plaquette is \emph{based} in the cell containing its lowest corner. For $\theta>0$ let $B_\theta(c)$ be the event that $\sigma(U_p)>\theta$ for some $p$ based in $c$. Distances between cells are $\ell^\infty$ in coarse units. For a finite set $X$ of cells let $C_R$ be the cells within distance $R$ of $X$. All norms are Hilbert--Schmidt. They are invariant under left and right multiplication by unitaries, so for unitaries
\begin{equation}\label{lf:eq:prod}
|a_1\cdots a_n-b_1\cdots b_n|\le\sum_i|a_i-b_i|,\qquad |AuB-Au'B|=|u-u'| .
\end{equation}
On the set $\det A_b\in(-\infty,0]$, where $\Pi$ is not defined or not smooth, put $Q_b=\mathbf 1$. The next lemma shows that this convention plays no role.

\begin{lemma}[Haar measure on the fibre]\label{lf:lem:fibre}
Let $\mathfrak T$ be a set of coarse bonds, and fix all links except the $19$ designated interior links of each $b\in\mathfrak T$. For $k\in SU(N)^{\mathfrak T}$ let $\tau_k$ move the designated links so that $g_{b,r}\mapsto g_{b,r}k_b$ for every $r$, $b\in\mathfrak T$. Let $G_{\mathfrak T}=\{\det A_b\notin(-\infty,0]\ \forall b\in\mathfrak T\}$. Then, for every value of the fixed links:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $\tau$ is an action by Haar-preserving maps, $G_{\mathfrak T}$ is $\tau$-invariant and has full Haar measure, and $Q_b(\tau_kU)=Q_b(U)k_b$ on $G_{\mathfrak T}$;
\item the law $\lambda_V$ of $\tau_{Q(U)^{-1}V}U$, with the designated links Haar distributed, is a version of the conditional law of Haar measure given $Q_b=V_b$, $b\in\mathfrak T$;
\item for \emph{every} $V$, $\lambda_V$ is a probability measure with $\lambda_V(G_{\mathfrak T}\cap\{Q_b=V_b\ \forall b\in\mathfrak T\})=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By Lemma~\ref{w:lem:private} the designated link $u$ of $(b,r)$ lies on $\gamma_{b,r}$ and on no other path. So $g_{b,r}=AuB$ with $A,B$ fixed, and $\tau_k$ is $u\mapsto uBk_bB^{-1}$, which preserves Haar measure and is an action. It is not transitive on the $19$ links of $b$, and this is not needed; what is used is that it moves $Q_b$ by right translation. Indeed $A_b\mapsto A_bk_b$, so $\det A_b$ is unchanged and $G_{\mathfrak T}$ is invariant, and Lemma~\ref{w:lem:polar}(i) gives the equivariance. \emph{Full measure:} the $g_{b,r}$ are independent and Haar (Lemma~\ref{w:lem:iidHaar}), and $D=\det A_b$ is real-analytic on the connected manifold $SU(N)^{19}$. For $N=2$, $A_b$ is a nonnegative multiple of an element of $SU(2)$, so $D\ge0$, and $\{D=0\}$ is null because $D\not\equiv0$. For $N\ge3$ the exceptional set lies in $\{\operatorname{Im}D=0\}$, which is null once $\operatorname{Im}D\not\equiv0$. Take $g_{b,r}=\mathbf 1$ for $r\ne0$ and $g_{b,0}=\operatorname{diag}(e^{it},e^{it},e^{-2it},1,\dots,1)$. With $\phi(t)=\arg(18+e^{it})=\frac t{19}+ct^3+O(t^5)$, $c<0$, the argument of $D$ is $2\phi(t)-\phi(2t)=-6ct^3+O(t^5)\ne0$ for small $t>0$.

(ii) All integrals may be restricted to $G_{\mathfrak T}$. Averaging over $k$ and substituting $k=Q(U)^{-1}k'$,
\[
\int F(U)\varphi(Q(U))\,dU=\int\!dU\!\int\!dk\,F(\tau_kU)\varphi(Q(U)k)=\int\!dk'\,\varphi(k')\int\!dU\,F(\tau_{Q(U)^{-1}k'}U).
\]
(iii) For $U\in G_{\mathfrak T}$, $\tau_{Q(U)^{-1}V}U\in G_{\mathfrak T}$ by invariance, and its $Q$ is $V$ by equivariance.
\end{proof}
\noindent So the conditional law has no Jacobian factor to be bounded, including near the singular set of $\Pi$.

\emph{Regions.} Let $\mathcal N_R$ consist of the links with an endpoint in $C_R$, together with the designated links of every bond $b$ one of whose paths contains such a link. A designated link lies on one path, so $\mathcal N_R$ is \emph{saturated}: if a path of $b$ contains a link of $\mathcal N_R$, then all designated links of $b$ are in $\mathcal N_R$. Let $\mathfrak T_R$ be the set of these $b$. The vertices of the paths of one bond lie in cells at mutual distance at most $2$, so the links of $\mathcal N_R$ have their endpoints in $C_{R+2}$. Let $P(\mathcal N_R)$ be the plaquettes with a link in $\mathcal N_R$, and $\mathrm P(C)$ the plaquettes with a vertex in $C$. Then $\mathrm P(C_R)\subseteq P(\mathcal N_R)$.

\begin{lemma}[Competitor on the fibre]\label{lf:lem:comp}
Let $Q(U)=V$ with $A_b(U)\in\mathcal D$ for all $b$, and $R\ge3$. There is $v$ with $Q(v)=V$, $v=U$ outside $\mathcal N_R$, $g_{b,r}(v)=V_b$ for all $b\in\mathfrak T_R$ and all $r$, and
\[
\sum_{p\in P(\mathcal N_R)}\sigma(v_p)\ \le\ C_1\Big(\sum_{p\in\mathrm P(C_{R+8})\setminus\mathrm P(C_{R-3})}\sigma(U_p)\ +\sum_{P}\sigma(V_P)\Big),
\]
where $P$ runs over the coarse plaquettes with a corner (a cell) in $C_{R+8}$. No smallness of $U$ or $V$ is assumed.
\end{lemma}
\begin{proof}
Let $h\in\mathcal G_0$ be the cell-axial gauge of $U$ (Theorem~\ref{w:thm:NLBP}) and $U'=h\cdot U$. Let $v'=U'$ outside $\mathcal N_R$. On $\mathcal N_R$ put $v'=F_V$, except on designated links. Each path of $b\in\mathfrak T_R$ contains exactly one designated link and no designated link of another path. Choose its value so that $g_{b,r}(v')=V_b$. Put $v=h^{-1}\cdot v'$.

\emph{Fibre.} Outside $\mathcal N_R$, $v=U$. For $b\in\mathfrak T_R$ all $19$ holonomies equal $V_b$, so $Q_b(v')=V_b$. For $b\notin\mathfrak T_R$ the paths avoid $\mathcal N_R$, and $Q_b(v')=Q_b(U')=V_b$. Since $h=\mathbf 1$ at coarse sites, $Q(v)=V$ and $g_{b,r}(v)=V_b$ on $\mathfrak T_R$.

\emph{Links.} Put $\Delta_e=|v'_e-(F_V)_e|$. If $e\notin\mathcal N_R$, Theorem~\ref{w:thm:NLBP}(i),(ii) give $\Delta_e\le\sum_pm_e(p)|U_p-\mathbf 1|$ with $\sum_pm_e(p)\le8\sqrt N\cdot22.74$. The $p$ with $m_e(p)>0$ have their vertices within distance $2$ of the cells of $e$, and these cells are not in $C_R$, so $p\notin\mathrm P(C_{R-3})$. If $e\in\mathcal N_R$ is not designated, $\Delta_e=0$. If $e$ is the designated link of $(b,r)$, write the holonomy as $AuB$ with $u$ the value at $e$. The path has at most $2+3+2=7$ links, so at most six others, and none of these is designated. By \eqref{lf:eq:prod},
\[
\Delta_e=\big|\,g_{b,r}(v'\text{ with }(F_V)_e\text{ at }e)-V_b\,\big|\le\sum_{e'\ne e}\Delta_{e'}+|g_{b,r}(F_V)-V_b| .
\]
\emph{Path comparison.} A cell is $x_c+\{0,1,2\}^4$, so a transverse step $+\hat\nu$ from a coarse site is intra-cell and a step $-\hat\nu$ is crossing. Let $n_-\in\{0,1,2\}$ be the number of negative steps of $r$. In $F_V$ the path $(b,r)$ has the holonomy of the coarse path that makes the $n_-$ negative steps, then one step along $\hat\mu$, then returns. If $n_-=0$ this is $V_b$. If $n_-=1$, with step $-\hat\nu$, the holonomy is $wV_{b'}w'$, where $wV_{b'}w'V_b^{-1}$ is the holonomy of the boundary of one coarse plaquette $P$, so its distance to $V_b$ is $|V_P-\mathbf 1|$. If $n_-=2$, replace the innermost three factors by one bond and then use the previous case: the distance is at most $|V_P-\mathbf 1|+|V_{P'}-\mathbf 1|$. So the last term is at most a sum of at most two $|V_P-\mathbf 1|$, with $P$ having a corner within distance $2$ of the cells of $b$.

\emph{Plaquettes.} A fine plaquette of $F_V$ is $\mathbf 1$ or $V_P$ for one $P$. So $|v'_p-\mathbf 1|\le|V_{P(p)}-\mathbf 1|+\sum_{e\in p}\Delta_e$. All links and plaquettes entering for $p\in P(\mathcal N_R)$ have a vertex in $C_{R+8}$.

\emph{Multiplicities.} Let $z_q$ stand for the numbers $|U_q-\mathbf 1|$ ($q$ a fine plaquette of the layer) and $|V_q-\mathbf 1|$ ($q$ a coarse plaquette), and let $w=8\sqrt N\cdot22.74$. The link bounds give $\Delta_e\le\sum_qk_e(q)z_q$ with $\sum_qk_e(q)\le6w+2$. Hence $|v'_p-\mathbf 1|\le\sum_qK(p,q)z_q$ with $K\ge0$ and
\[
\sum_qK(p,q)\le T_N:=1+4(6w+2)=24w+9 .
\]
If $K(p,q)>0$, then $q$ has a corner within cell distance $6$ of the base cell of $p$: at most $1$ from $p$ to a link $e$, at most $2$ along a path, at most $2$ for the support of $m_{e'}$ or for $P$, and $1$ for the corner. A cell is the base cell of $81\cdot6=486$ plaquettes, so for each $q$ at most $486\cdot13^4$ plaquettes $p$ have $K(p,q)>0$, and each such $K(p,q)\le T_N$. By Cauchy--Schwarz,
\[
\sum_p|v'_p-\mathbf 1|^2\le T_N\sum_{p,q}K(p,q)z_q^2\le486\cdot13^4\,T_N^2\sum_qz_q^2 .
\]
Divide by $2N$, and use $\sigma(v_p)=\sigma(v'_p)$. This proves the lemma with
\begin{equation}\label{lf:eq:C1}
C_1(N)=486\cdot13^4\,\big(24\cdot8\sqrt N\cdot22.74+9\big)^2,
\end{equation}
which depends on $N$ only, not on $R$, $X$, $U$, $V$ or the torus.
\end{proof}

\emph{Weights.} Put $\kappa=\frac1{16C_1}$, $\lambda=1+\kappa$, $M_j=(24j+25)^4$. For a finite set $X$ of cells let $E_X(U)=\sum_{p\in\mathrm P(X)}\sigma(U_p)$, and define the \emph{weighted coarse energy}
\[
\mathcal V^{\mathrm w}(X)=\sum_P\lambda^{-j_X(P)}\,\sigma(V_P),\qquad j_X(P)=\min\{j\ge0:\ P\text{ has a corner in }C_{12(j+1)}\},
\]
the sum over all coarse plaquettes. The weight decays exponentially in the distance from $X$. For $\theta\in(0,1]$ put
\[
\delta_j^2=\frac{N\theta}{1.6\times10^7M_j},\qquad s_j(\theta)=648\,M_j\Big(d_G\log\frac1{\delta_j}+\log\frac1{\kappa_N}\Big),\qquad S(\theta)=\sup_{j\ge0}\lambda^{-j}s_j(\theta).
\]
Since $M_j$ is polynomial in $j$, $S(\theta)\le C_2(1+\log\frac1\theta)$ and $C_3:=24\sum_{j\ge0}\lambda^{-j}M_j<\infty$, with $C_2,C_3$ depending on $N$ only.

\begin{theorem}[Weighted energy estimate at the bare step]\label{lf:thm:main}
Let $\theta\in(0,1]$ and $\beta\theta\ge8S(\theta)$. Then for every torus, every finite set $X$ of cells, almost every $V$ and every $h\ge\theta|X|$,
\begin{equation}\label{lf:eq:main}
\mu_\beta\big(E_X\ge h\ \big|\ Q=V\big)\ \le\ \exp\Big(-\beta\big(\tfrac14h-2C_1\mathcal V^{\mathrm w}(X)\big)\Big).
\end{equation}
Reflection positivity is not used, and nothing is assumed on $V$, on the fine field, or on the shape of $X$.
\end{theorem}
\begin{proof}
Write $a_j(U)=E_{C_{12j}}(U)$, so $a_0=E_X$. On $\{a_0\ge h\}$ let $T$ be the least $j\ge0$ with $a_{j+1}\le\lambda a_j$. It is finite, since the $a_j$ are bounded on a finite torus. By minimality
\begin{equation}\label{lf:eq:growth}
a_j\ge\lambda^ja_0\ge\lambda^jh\qquad\text{on }\mathcal A_j:=\{a_0\ge h,\ T=j\}.
\end{equation}

\emph{Step 1: conditioning.} Fix $j$, put $R=12j+4$, $\mathcal N=\mathcal N_R$, and condition on $V$ and on the links $\xi$ outside $\mathcal N$. For $b\notin\mathfrak T_R$, $Q_b$ depends on $\xi$ only. By Lemma~\ref{lf:lem:fibre}, applied with $\mathfrak T=\mathfrak T_R$ and with the remaining links of $\mathcal N$ Haar distributed, the conditional law is $Z^{-1}e^{-\beta E}\,d\lambda_V$, with $E(U)=\sum_{p\in P(\mathcal N)}\sigma(U_p)$, $\lambda_V$ a probability measure on the fibre, and $Z=\int e^{-\beta E}d\lambda_V$.

\emph{Step 2: null sets.} Let $G$ be the event that $\det A_b\notin(-\infty,0]$ for every coarse bond $b$. For $b\in\mathfrak T_R$ the condition holds $\lambda_V$-almost surely, for every $\xi$ and $V$, by Lemma~\ref{lf:lem:fibre}(iii). For $b\notin\mathfrak T_R$ it is a condition on $\xi$ alone, and it holds almost surely under $\mu_\beta$, which is absolutely continuous with respect to Haar measure. So for almost every $(\xi,V)$,
\begin{equation}\label{lf:eq:null}
\int_{\mathcal A_j}e^{-\beta E}\,d\lambda_V=\int_{\mathcal A_j\cap G\cap\{Q=V\}}e^{-\beta E}\,d\lambda_V .
\end{equation}

\emph{Step 3: energy.} Let $m$ be the infimum of $E$ over the configurations in $\mathcal A_j\cap G\cap\{Q=V\}$ with exterior $\xi$. If there are none, the conditional probability of $\mathcal A_j$ is $0$. Otherwise the numerator is at most $e^{-\beta m}$, and $m\ge\lambda^jh>0$ by \eqref{lf:eq:growth}, since $E\ge a_j$. Pick such a $U^0$ with $E(U^0)\le2m$, and let $v$ be its competitor from Lemma~\ref{lf:lem:comp}. Here $\mathrm P(C_{R+8})=\mathrm P(C_{12(j+1)})$ and $\mathrm P(C_{R-3})\supseteq\mathrm P(C_{12j})$, so the layer sum is at most $a_{j+1}(U^0)-a_j(U^0)\le\kappa a_j(U^0)\le2\kappa m$, and
\[
E(v)\le2C_1\kappa m+C_1\mathcal V_j=\tfrac18m+C_1\mathcal V_j,\qquad\mathcal V_j:=\sum_{P:\,j_X(P)\le j}\sigma(V_P)\le\lambda^j\,\mathcal V^{\mathrm w}(X).
\]

\emph{Step 4: entropy.} We have $|\mathcal N|\le8\cdot81\,M_j|X|=648\,M_j|X|$ and $|P(\mathcal N)|\le1944\,M_j|X|$. Write $\delta=\delta_j$, and let $U$ satisfy $|U_e-v_e|\le\delta$ on $\mathcal N$. For $b\in\mathfrak T_R$ a path has at most $7$ links and $g_{b,r}(v)=V_b$, so \eqref{lf:eq:prod} gives $|g_{b,r}(U)-V_b|\le7\delta$, hence $|A_b(U)-V_b|\le7\delta\le\frac1{4N}$; the last inequality follows from $\delta^2\le N/(1.6\times10^7\cdot25^4)$ and $N\le12$. On this ball, which is convex, $s_{\min}\ge\frac34$, so by Lemma~\ref{w:lem:polar}(ii),(iii) $|Q_b(U)-V_b|\le\frac43\cdot7\delta\le10\delta$. With $k_b=Q_b(U)^{-1}V_b$, $\tau_k$ moves the designated link $u$ of $(b,r)$ by $|uBk_bB^{-1}-u|=|k_b-\mathbf 1|=|V_b-Q_b(U)|\le10\delta$. So
\[
\lambda_V\big\{U:|U_e-v_e|\le11\delta\ \forall e\in\mathcal N\big\}\ \ge\ (\kappa_N\delta^{d_G})^{|\mathcal N|}\ \ge\ e^{-s_j|X|}.
\]
On this set $|U_p-\mathbf 1|\le|v_p-\mathbf 1|+44\delta$, so $\sigma(U_p)\le2\sigma(v_p)+1936\,\delta^2/N$, and, since $1936\cdot1944=3\,763\,584\le\frac14\cdot1.6\times10^7$,
\[
E(U)\le2E(v)+\tfrac{1936\cdot1944}N\,\delta^2M_j|X|\le\tfrac14m+2C_1\mathcal V_j+\tfrac14\theta|X| .
\]

\emph{Step 5: ratio.} Since $\theta|X|\le h\le\lambda^jh\le m$, the conditional probability of $\mathcal A_j$ is at most
\[
\exp\big(-\tfrac12\beta m+2C_1\beta\mathcal V_j+s_j|X|\big)\le\exp\Big(-\lambda^j\beta\big(\tfrac12h-2C_1\mathcal V^{\mathrm w}(X)\big)+\lambda^jS(\theta)|X|\Big),
\]
and $S(\theta)|X|\le\frac18\beta\theta|X|\le\frac18\beta h$.

\emph{Step 6: sum over the layers.} Put $x=\frac18\beta h$ and $y=\beta(\frac14h-2C_1\mathcal V^{\mathrm w}(X))$. If $y\le0$ there is nothing to prove. If $y>0$, averaging over $\xi$ and summing,
\[
\mu_\beta(E_X\ge h\mid Q=V)\le\sum_{j\ge0}e^{-\lambda^j(x+y)}\le e^{-y}\sum_{j\ge0}e^{-(1+\kappa j)x}\le e^{-y}\,e^{-x}\Big(1+\frac{16C_1}x\Big)\le e^{-y} .
\]
The last step uses $x\ge S(\theta)\ge s_0(\theta)\ge10^9$ and $C_1(N)\le10^{16}$ for $N\le12$.
\end{proof}

\noindent\emph{Why nothing is lost.} The cheap layer may be far from $X$, and the region inside it is then large. But by \eqref{lf:eq:growth} it is reached only if the energy has grown by the factor $\lambda^j$, which dominates the volume $M_j$. A union bound over all layers up to a fixed $J$ ignores this and loses a factor $J^4\sim(\log\frac1\theta)^4$ in the entropy and in the admissible coarse field.

\begin{corollary}[Fine energy controlled by coarse energy, with a decaying kernel]\label{lf:cor:energy}
Under the hypotheses of Theorem~\ref{lf:thm:main}, for almost every $V$,
\begin{align*}
\E_\beta\big[e^{\beta E_X/8}\,\big|\,Q=V\big]&\le2\exp\big(\tfrac18\beta\theta|X|+2C_1\beta\mathcal V^{\mathrm w}(X)\big),\\
\E_\beta\big[E_X\,\big|\,Q=V\big]&\le2\theta|X|+\sum_PK(X,P)\,\sigma(V_P),
\end{align*}
with $K(X,P)=16\,C_1\lambda^{-j_X(P)}$. For $\beta\ge\beta_0(N)$ one may take $\theta=\theta_\beta:=C_4\,\beta^{-1}\log\beta$, with $C_4,\beta_0$ depending on $N$ only.
\end{corollary}
\begin{proof}
Put $h_0=\theta|X|+16C_1\mathcal V^{\mathrm w}(X)$. By \eqref{lf:eq:main},
\[
\E[e^{\beta E_X/8}\mid V]\le e^{\beta h_0/8}+\int_{h_0}^\infty\tfrac\beta8e^{\beta h/8}\,e^{-\beta h/4+2C_1\beta\mathcal V^{\mathrm w}}dh=e^{\beta h_0/8}+e^{-\beta h_0/8+2C_1\beta\mathcal V^{\mathrm w}}\le2e^{\beta h_0/8}.
\]
Jensen's inequality gives $\E[E_X\mid V]\le h_0+\frac8\beta\log2$, and $\beta\theta\ge8S(\theta)$ makes the last term at most $\theta|X|$. Finally $\beta\theta_\beta=C_4\log\beta\ge8C_2(1+\log\frac1{\theta_\beta})$ for $C_4=16C_2$ and $\beta$ large.
\end{proof}

\begin{corollary}[Large fields over a good coarse field]\label{lf:cor:log}
Let $\beta\theta\ge8S(\theta)$. If $\mathcal V^{\mathrm w}(X)\le\frac{\theta|X|}{16C_1}$, in particular if $\sigma(V_P)\le\frac{\theta}{16C_1C_3}$ for every $P$, then
\[
\mu_\beta\Big(\bigcap_{c\in X}B_\theta(c)\ \Big|\ Q=V\Big)\le e^{-\beta\theta|X|/8}.
\]
So the threshold for a good coarse field is a fixed multiple, depending on $N$ only, of the threshold for a bad fine cell. With $\theta=A\beta^{-1}\log\beta$ the bound is $\beta^{-A|X|/8}$, for every $A\ge C_4$ and $\beta\ge\beta_0(A,N)$.
\end{corollary}
\begin{proof}
On the event $E_X\ge\theta|X|$, because a plaquette is based in one cell. Each cell is a corner of $24$ coarse plaquettes and $|C_{12(j+1)}|\le M_j|X|$, so $\sum_P\lambda^{-j_X(P)}\le C_3|X|$. Use \eqref{lf:eq:main} with $h=\theta|X|$.
\end{proof}

\begin{corollary}[Chart events]\label{lf:cor:LF}
Let $\mathsf{LF}_\rho(c)$ and $\eta(\rho)\le1$ be as in Corollary~\ref{w:cor:LFbare}, and let $\theta=\eta(\rho)/2401^2$ satisfy $\beta\theta\ge8S(\theta)$. Then, with $X'$ the set of cells within distance $3$ of $X$,
\[
\mu_\beta\Big(\bigcap_{c\in X}\mathsf{LF}_\rho(c)\ \Big|\ Q=V\Big)\le\exp\Big(-\frac{\beta\,\eta(\rho)}{9604}|X|+2C_1\beta\,\mathcal V^{\mathrm w}(X')\Big).
\]
\end{corollary}
\begin{proof}
$\mathsf{LF}_\rho(c)$ forces $\sigma(U_p)>\eta(\rho)$ for some $p$ based within distance $3$ of $c$, and one $p$ serves at most $7^4=2401$ cells $c$. So $E_{X'}\ge h:=\eta(\rho)|X|/2401\ge\theta|X'|$. Use \eqref{lf:eq:main} for $X'$.
\end{proof}

\begin{remark}[Scope]\label{lf:rem:scope}
\textup{(i)} \emph{What is new.} Corollary~\ref{w:cor:LFbare} bounds the joint probability of large fields by reflection positivity. The results above bound the conditional law given the coarse field, uniformly in the volume and without reflection positivity. They supersede the last sentences of Proposition~\ref{w:prop:fibrecons}, and for the bare step they answer Remark~\ref{pz:rem:ext}(iii).
\textup{(ii)} \emph{A condition on $V$ is needed for smallness.} By Theorem~\ref{w:thm:NLBP}(iv) a large $\sigma(V_P)$ forces bad cells below it. There is no contradiction with Proposition~\ref{pz:prop:bianchi}: the conditioning is on $V$, not on the realized values of neighbouring blocks.
\textup{(iii)} \emph{Constants.} All constants depend on $N$ only and are explicit but crude: $C_1\approx5\times10^{14}$ for $N=2$. The result is asymptotic in $\beta$ and has no numerical use as it stands.
\textup{(iv)} \emph{Later steps.} Iterating Corollary~\ref{lf:cor:energy} needs two things that are not proved. First, the same estimate for the law of $V$, which is not a Wilson measure. Second, control of the \emph{product} of the kernels. A bound $\sup_k\sup_X\sum_PK_k(X,P)e^{\alpha d(X,P)}<\infty$ is not enough: if $e_k\le Ke_{k+1}+r$ with a constant $K>1$, the bound after $n$ steps grows like $K^n$, and $n\to\infty$ as $a\to0$. What must stay bounded is the constant for the composite of $n$ steps, not a product of one-step norms: with the exact minimizer the linearized one-step constant is already $3.48$, while the composite is bounded uniformly in $n$ (Theorem~\ref{ue:thm:main}, for small coarse fields).
\textup{(v)} \emph{Gap and confinement.} They are proved along $\beta_k$, for every $N\ge2$ and in units of the box, from one finite box and without these estimates (Theorem~\ref{rt2:thm}).
\end{remark}

\subsection{The constrained minimizer}\label{bk:mn}
Notation is that of the weighted energy estimate. Fix $V$, a region $\mathcal N=\mathcal N_R$ and the links $\xi$ outside it. Let $\mathcal F$ be the set of configurations with exterior $\xi$, $Q=V$, and $\det A_b\notin(-\infty,0]$ for all $b$. Put $E(W)=\sum_{p\in P(\mathcal N)}\sigma(W_p)$ and $E_*(V,\xi)=\inf_{\mathcal F}E$.

\begin{proposition}[Laplace bounds with the true minimum]\label{mn:prop:laplace}
Let $Z(V,\xi)=\int e^{-\beta E}d\lambda_V$. Then $-\beta^{-1}\log Z\ge E_*$. Suppose there are $W\in\mathcal F$ with $E(W)$ arbitrarily close to $E_*$ and $\sigma(W_p)\le\sigma_0:=\frac1{2N(48N)^2}$ on the plaquettes of the ladders between the $19$ paths of each $b\in\mathfrak T_R$. Then for $0<\eta\le1$ and $0<\delta\le\frac1{56N}$,
\[
-\frac1\beta\log Z\ \le\ (1+\eta)E_*+\Big(1+\frac1\eta\Big)\frac{968\,\delta^2}N|P(\mathcal N)|+\frac{|\mathcal N|}\beta\Big(d_G\log\frac1\delta+\log\frac1{\kappa_N}\Big).
\]
With $\delta=\beta^{-1/2}$ the error is $O_{N,\eta}(\beta^{-1}\log\beta)$ per link.
\end{proposition}
\begin{proof}
The first bound holds because $\lambda_V$ is a probability measure carried by $\mathcal F$. For the second, let $W$ be as assumed. The loop $\gamma_{b,r}\gamma_{b,0}^{-1}$ is spanned by at most $6$ plaquettes, so $|g_{b,r}(W)-g_{b,0}(W)|\le6\sqrt{2N\sigma_0}=\frac1{8N}$. If $|U_e-W_e|\le\delta$ on $\mathcal N$, then $A_b(U)$ lies in the ball of radius $\frac1{8N}+7\delta\le\frac1{4N}$ about the unitary $g_{b,0}(W)$, where $s_{\min}\ge\frac34$. So $|Q_b(U)-V_b|\le\frac43\cdot7\delta\le10\delta$, and $\tau_{Q(U)^{-1}V}$ moves designated links by at most $10\delta$. Hence $\lambda_V\{|U_e-W_e|\le11\delta\ \forall e\in\mathcal N\}\ge(\kappa_N\delta^{d_G})^{|\mathcal N|}$. On this set $|U_p-\mathbf 1|\le|W_p-\mathbf 1|+44\delta$. Use $(x+y)^2\le(1+\eta)x^2+(1+\frac1\eta)y^2$ and divide by $2N$.
\end{proof}

\begin{remark}\label{mn:rem:easy}
No minimizer has to be attained, unique, or chosen measurably. The bounds are stated for each $(V,\xi)$, they contain only the number $E_*$, and near-minimizers suffice. A bound on the constrained Hessian is not needed either. The hypothesis on $\sigma(W_p)$ is what remains; where it fails, the competitor of Lemma~\ref{lf:lem:comp} is used. Minimality alone gives $E_*\le E(v)$, so the same constant $C_1$ and no better one.
\end{remark}

\emph{Linearized blocking.} Let $D$ be the linearization of the $19$-path map at the trivial field, acting on real link fields $A$ on the fine lattice (one colour component), and $\mathcal K(A)=\sum_p|(dA)_p|^2$, on each lattice with its own plaquettes. For $n\ge1$ let
\[
\mathcal S_n(B)=\min\{\mathcal K(A):\ D^nA=B\},
\]
where $D^n$ is the $n$-fold blocking, $L=3$, $d=4$.

\begin{proposition}[Uniform bound over all depths]\label{mn:prop:uniform}
There is $C_{\mathrm{cl}}<\infty$, independent of $n$ and of the torus, with $\mathcal S_n(B)\le C_{\mathrm{cl}}\,\mathcal K(B)$ for every $n$ and $B$. One can take $C_{\mathrm{cl}}=6200$.
\end{proposition}
\begin{proof}
Let $D(k)$ be the $4\times4$ symbol of $D$. Gauge covariance, $D\nabla=\nabla_{\mathrm c}$ with $\nabla_{\mathrm c}\lambda$ the coarse gradient of $\lambda$ restricted to coarse sites, shows that $\mathcal S_n$ is gauge invariant. For coarse momentum $p\ne0$ let $\mathsf T$ be an isometry onto the complement of the coarse pure gauge direction. By duality $\mathcal S_n$ is the form $(\mathsf T^*G_n(p)\mathsf T)^{-1}$, where
\[
G_n(p)=3^{-4}\sum_mD(k_m)G_{n-1}(k_m)D(k_m)^*,\qquad k_m=\tfrac{p+2\pi m}3,\qquad G_0(k)=\hat k^{-2}\mathbf 1 ;
\]
the longitudinal part of $G_0$ is mapped to coarse pure gauge fields, which $\mathsf T$ removes. All terms are nonnegative. Keep only $m=0$ at each level, with $p\in[-\pi,\pi]^4$. Since $\hat k^2\le|k|^2$,
\[
G_n(p)\ \ge\ 81^{-n}\,\frac{9^n}{|p|^2}\prod_{j=1}^ns_{\min}(D(p/3^j))^2\ =\ \frac1{|p|^2}\prod_{j=1}^n\Big(\tfrac13s_{\min}(D(p/3^j))\Big)^2 .
\]
On transverse fields $\mathcal K$ has symbol $\hat p^2\ge\frac4{\pi^2}|p|^2$. So $C_{\mathrm{cl}}\le\frac{\pi^2}4\prod_{j\ge1}(\frac13s_{\min})^{-2}$, and it remains to bound the product. We have $D(0)=3\cdot\mathbf 1$, and the first-order term of $D$ is $i$ times a real symmetric matrix, which cannot decrease $s_{\min}$. With $\|\sum_t|w_t||o_t|_1^2\|\le50.1$ for the second moments of the stencil,
\[
\tfrac13s_{\min}(D(k))\ge1-8.35\,|k|_\infty^2 .
\]
This gives a convergent product over $j\ge4$, at least $0.985$. For $j=1,2,3$, that is $|k|_\infty\le\frac\pi3,\frac\pi9,\frac\pi{27}$, a subdivision into boxes with the Lipschitz bound $18.25$ for $D$ gives $\frac13s_{\min}\ge0.03,\,0.75,\,0.9$. For $p=0$ both sides vanish.
\end{proof}
\noindent The three bounds for $j\le3$ are computer-assisted, in floating-point arithmetic without interval control of rounding.

\begin{remark}[What this says about the later steps]\label{mn:rem:steps}
\textup{(i)} \emph{Numerical values.} On a momentum grid $\sup_B\mathcal S_n/\mathcal K$ is $3.48$ for $n=1$ and $5.43$ for $n=2$; at $p=(\pi,\pi,\pi,\pi)$ the largest eigenvalue is $2.97$, $5.22$, $6.13$ for $n=1,2,3$. For $p\to0$ all eigenvalues tend to $1$.
\textup{(ii)} \emph{The one-step norm is not close to $1$.} So a bound by the product of one-step norms grows like $3.48^n$ and is useless, although the composite is bounded. A condition that each step have norm $1$ plus a summable error cannot be met in this norm. The quantity to control is the minimum over the fibre of the \emph{composite} map, that is, the effective action measured against the Wilson action of the block field, as in Ba{\l}aban's method \cite{Bal87,Bal88b}.
\textup{(iii)} \emph{Limits.} The proposition is linear, classical and group-blind: it holds for $U(1)$. It does not control the nonlinear terms, the fluctuation integral, large fields at later steps, or the running of the coupling.
\end{remark}

\subsection{Uniform nonlinear lifting}\label{bk:ue}
We prove that a coarse field with small plaquettes lifts through any number $n$ of blocking steps to a fine field of comparable energy, with constants independent of $n$. The blocking map is the $19$-path map $Q$, $L=3$, $d=4$, on tori with sides divisible by $3^n$, and $Q^{(n)}$ is its $n$-fold composition. Lattice $j$ is the one obtained after $j$ blocking steps. Constants depend on $N$ only, and $|\cdot|$ is the Hilbert--Schmidt norm.

\begin{theorem}[Uniform lifting]\label{ue:thm:main}
There are $\varepsilon_0,C_0>0$, depending on $N$ only, such that for every $n\ge1$, every such torus, and every coarse field $V$ with $|V_P-\mathbf 1|\le\varepsilon_0$ for all $P$, there is a fine field $U$ with
\[
Q^{(n)}(U)=V,\qquad \sum_p\sigma(U_p)\le C_0\sum_P\sigma(V_P).
\]
All averages $A_b$ that occur in computing $Q^{(n)}(U)$ are close to unitary matrices, so the singular set of the polar map is never met. If $u(x)=\sum_Pe^{-c\,d(x,P)}|V_P-\mathbf 1|$, then $|U_p-\mathbf 1|\le C\,9^{-n}u(x)$ for $p$ below the coarse site $x$.
\end{theorem}
\noindent Nothing is assumed on the holonomies of $V$ around the torus. The proof combines an explicit gauge covariant refinement $S$, for which $Q^{(n)}\circ S^n$ is a uniformly analytic local map, with a contraction on the lattice $n-1$.

\emph{1. Linear refinement.} For a link field $B$ on a lattice let $(R_0B)_{(z,\mu)}=\frac13\sum_xh(z-3x)B_{(x,\mu)}$ on the next finer lattice, where the sum is over $x$ with $x_\mu=\lfloor z_\mu/3\rfloor$ and $h(t)=\prod_{\nu\ne\mu}(1-\frac{|t_\nu|}3)_+$. For site functions let $\mathsf I$ be multilinear interpolation, and for plaquette functions let $R_0^{(2)}$ be $\frac19$ times the interpolation in the two transverse directions. Then
\begin{equation}\label{ue:eq:R0}
R_0\nabla=\nabla\mathsf I,\qquad dR_0=R_0^{(2)}d,\qquad\|R_0\|_\infty=\tfrac13,\qquad\|R_0^{(2)}\|_\infty=\tfrac19,\qquad(\mathsf I\lambda)(3x)=\lambda(x).
\end{equation}
Let $D$ be the linearization of $Q$. A transverse excursion of length $|r|_1$ costs $2|r|_1$ links, so $\|D\|_\infty=3+2\cdot\frac{30}{19}=\frac{117}{19}<6.16$. The three fine links of a straight coarse bond carry $R_0B$ with sum $B_b$, and the shifted path $r$ differs from the straight one by $3|r|_1$ fine plaquettes. So
\begin{equation}\label{ue:eq:DR}
\|(DR_0-1)B\|_\infty\le\tfrac{30}{19}\cdot3\cdot\tfrac19\,\|dB\|_\infty\le0.53\,\|dB\|_\infty .
\end{equation}

\emph{2. Covariant refinement.} Let $c(z)$ be the coarse site of the cell of $z$, let $F_B$ be the cell-constant embedding, and let $\mu_z(B)=\sum_xh_0(z-3x)B(c(z)\to x)$, with $h_0$ the interpolation weights and $B(c\to x)$ the sum of $B$ along a fixed path. For sites $x,y$ let $W_{xy}$ be the product of $W$ along the path from $x$ to $y$ that takes the coordinate directions in increasing order; the paths in $\mu_z$ are of this kind. By \eqref{ue:eq:R0} the map $B\mapsto R_0B-\nabla\mu(B)-F_B$ vanishes on gradients. At a fine link $e=(z,\mu)$ with $c=c(z)$ it involves only the $32$ links $l=(s,s+\hat\nu)$ of the unit cube at $c$, so $B$ may be replaced there by its axial form $B^{\mathrm{ax}}_l=B(c\to s)+B_l-B(c\to s+\hat\nu)$. Hence there are rational numbers $\tau_{e,l}$, periodic in $e$, with
\begin{equation}\label{ue:eq:T}
(R_0B-\nabla\mu(B)-F_B)_e=\sum_{l}\tau_{e,l}\,B^{\mathrm{ax}}_l .
\end{equation}
For a link field $W$ with $|W_P-\mathbf 1|\le\frac18$ let $W^{\mathrm{ax}}_l=W_{cs}W_lW_{c,s+\hat\nu}^{-1}$, a closed path based at $c$ that bounds at most $3$ plaquettes, so that $|W^{\mathrm{ax}}_l-\mathbf 1|\le\frac38$, and put
\[
S(W)_e=\exp\Big(\sum_l\tau_{e,l}\,\log W^{\mathrm{ax}}_l\Big)\,(F_W)_e,\qquad e=(z,\mu).
\]
For a coarse gauge transformation $g$ and its cell-constant extension $\bar g$, $S(W^g)=S(W)^{\bar g}$. Indeed the exponent transforms by $\mathrm{Ad}(g(c))$. If $W=e^B$ on a patch with $|B|$ small, then $\log W^{\mathrm{ax}}_l=B^{\mathrm{ax}}_l+O(|B|^2)$, and by \eqref{ue:eq:T} the Baker--Campbell--Hausdorff formula gives, in the gauge $e^{-\mu_z(B)}$,
\begin{equation}\label{ue:eq:S}
S(e^B)\ \simeq\ e^{R_0B+q(B)},\qquad|q(B)|\le C|B|^2,
\end{equation}
with $q$ analytic and local. This gauge transformation is trivial at the coarse sites, since $h_0(3x-3x')=\delta_{xx'}$. Under further refinements it is extended cell by cell and stays trivial there.

\begin{lemma}[Curvature]\label{ue:lem:curv}
If all plaquettes of $W$ within a fixed distance of $x$ satisfy $|W_P-\mathbf 1|\le\kappa\le\kappa_0$, then $|S^m(W)_p-\mathbf 1|\le C9^{-m}\kappa$ for $p$ below $x$, for every $m$.
\end{lemma}
\begin{proof}
In an axial gauge on the patch, $W=e^B$ with $|B|\le C\kappa$ and $dB=\log W_P+O(\kappa^2)$. By \eqref{ue:eq:S} and \eqref{ue:eq:R0} the refined plaquettes are $\exp(R_0^{(2)}dB+O(\kappa^2))$ up to conjugation. So $\kappa_{i+1}\le\frac19\kappa_i+C\kappa_i^2$. For $\kappa_0$ small, $\kappa_i\le C9^{-i}\kappa$. The patches needed at step $i$ have size $O(3^{-i})$ in the units of $W$, so their total extent is bounded.
\end{proof}

\emph{Complex fields.} For links in $SL(N,\mathbb C)$ near $\mathbf 1$ let $g_{b,r}$ be the path holonomies, $A_b=\frac1{19}\sum_rg_{b,r}$, $\tilde A_b=\frac1{19}\sum_rg_{b,r}^{-1}$, and
\begin{equation}\label{ue:eq:QC}
Q_b=X_b\,(\det X_b)^{-1/N},\qquad X_b=A_b(\tilde A_bA_b)^{-1/2},
\end{equation}
with the principal branches, given near $\mathbf 1$ by convergent power series. This is holomorphic in the links, with values in $SL(N,\mathbb C)$. For links in $SU(N)$, $\tilde A_b=A_b^*$, so $X_b$ is the unitary polar factor and \eqref{ue:eq:QC} is $\Pi(A_b)$ of Lemma~\ref{w:lem:polar}. Under $g_{b,r}\mapsto hg_{b,r}k$ with $h,k\in SL(N,\mathbb C)$ we have $\tilde A_bA_b\mapsto k^{-1}\tilde A_bA_bk$, hence $Q_b\mapsto hQ_bk$. The formula for $S$ contains only products, inverses, $\log$ and $\exp$, so it is holomorphic and covariant in the same way. \emph{Branches.} A path has at most $7$ links. So there is $\epsilon>0$, depending on $N$ only, such that for links $e^{A}$ with $|A|\le\epsilon$, complex $A$ included,
\begin{equation}\label{ue:eq:branch}
\|\tilde A_bA_b-\mathbf 1\|\le\tfrac12,\qquad|\det X_b-1|\le\tfrac12,\qquad|Q_b-\mathbf 1|\le\tfrac12 .
\end{equation}
Then the spectrum of $\tilde A_bA_b$ lies in the disc of radius $\frac12$ about $1$, away from $0$ and from the cut $(-\infty,0]$, and all roots and logarithms are principal.

\begin{lemma}[Uniform analyticity]\label{ue:lem:analytic}
There are $\epsilon_1,C$, independent of $m$, such that in suitable gauges, trivial at the sites of the lattice of $W$, $Q^{(m)}(S^m(e^B))=e^{\Phi_m(B)}$ for $|B|\le\epsilon_1$ on a patch of fixed size, complex $B$ included. The map $\Phi_m$ is analytic and local, with $|\Phi_m(B)|\le C|B|$, and its linear part is $M_m=D^mR_0^m$. So $\Phi_m(B)=M_mB+\rho_m(B)$, $|\rho_m(B)-\rho_m(B')|\le C(|B|+|B'|)|B-B'|$.
\end{lemma}
\begin{proof}
Let $B_0=B$ and $B_{i+1}=R_0B_i+q(B_i)$, so that $S^i(e^B)\simeq e^{B_i}$. From $\|R_0\|_\infty=\frac13$, $|B_i|\le2\cdot3^{-i}|B|$ for $\epsilon_1$ small. From $dB_{i+1}=R_0^{(2)}dB_i+dq(B_i)$ and $|q(B_i)|\le C9^{-i}|B|^2$, $|dB_i|\le C(i+1)9^{-i}|B|$. Now block. With $\epsilon$ as in \eqref{ue:eq:branch}, $Q(e^A)=e^{DA+q'(A)}$ for $|A|\le\epsilon$, with $q'$ holomorphic and $|q'(A)|\le C_1|A|^2$. Put $A_m=B_m$, $A_i=DA_{i+1}+q'(A_{i+1})$, and $\psi_i=A_i-B_i$. Then $\psi_m=0$ and
\[
\psi_i=D\psi_{i+1}+(DR_0-1)B_i+Dq(B_i)+q'(B_{i+1}+\psi_{i+1}).
\]
By \eqref{ue:eq:DR}, the bounds on $B_i,dB_i$, and $|q'(B_{i+1}+\psi_{i+1})|\le2C_1|B_{i+1}|^2+2C_1|\psi_{i+1}|^2$,
\[
|\psi_i|\le6.16\,|\psi_{i+1}|+C_2\,8^{-i}|B|+2C_1|\psi_{i+1}|^2 ,
\]
where $C_28^{-i}|B|$ bounds the sum of the terms $0.53\,|dB_i|$, $6.16\,|q(B_i)|$ and $2C_1|B_{i+1}|^2$, each of which is $O((i+1)9^{-i}|B|)$. \emph{Claim:} $|\psi_i|\le K8^{-i}|B|$ and $|A_i|\le(2+K)|B|\le\epsilon$, so that \eqref{ue:eq:branch} holds at every intermediate blocking step, with $K=10\,C_2$, if $\epsilon_1\le\epsilon/(2+K)$ and $2C_1K\epsilon_1\le8$. It holds for $i=m$. If it holds for $i+1$, the step from $i+1$ to $i$ is defined, and
\[
|\psi_i|\le8^{-i}|B|\Big(\tfrac{6.16}8K+C_2+\tfrac{2C_1K^2|B|}{64}\Big)\le8^{-i}|B|\,(0.77+0.1+0.125)K\le K8^{-i}|B| ,
\]
and $|A_i|\le|B_i|+|\psi_i|\le(2+K)|B|$. In the refinement steps the plaquettes are $1+O(|dB_i|+|B_i|^2)$, so $\epsilon_1$ is also taken small enough for the logarithms in $S$.
The constants do not depend on $m$. At $i=0$, $|\Phi_m(B)-B|\le K|B|$. The gauge transformations are trivial at the coarse sites, and $Q$ is covariant. So $\Phi_m$ is holomorphic and bounded by $(1+K)|B|$ for $|B|\le\epsilon_1$, uniformly in $m$, and it is $\mathfrak{su}(N)$-valued for $\mathfrak{su}(N)$-valued $B$. Its linear part is $D^mR_0^m$, and the last statement, for $|B|,|B'|\le\epsilon_1/2$, is Cauchy's estimate for the second derivative.
\end{proof}

\emph{3. One level of freedom.} $M_m$ itself is not usable: numerically its symbol is singular, or nearly so, at some momenta. Take instead fields $W$ on the lattice $n-1$ and the map $Q\circ Q^{(n-1)}\circ S^{n-1}$, whose linear part is $N_n=DM_{n-1}$, from lattice $n-1$ to lattice $n$.
\begin{lemma}[Uniform surjectivity]\label{ue:lem:surj}
$N_nN_n^*\ge0.0149$ for all $n\ge1$, on every torus. So $\mathsf R_n=N_n^*(N_nN_n^*)^{-1}$ satisfies $N_n\mathsf R_n=1$, and its kernel is bounded by $Ce^{-c\,d}$, uniformly in $n$.
\end{lemma}
\begin{proof}
The symbol of $N_nN_n^*$ is the trigonometric polynomial $P_n(p)=\frac1{81}\sum_mA(k_m)A(k_m)^*$, $A=DM_{n-1}$, $k_m=\frac{p+2\pi m}3$, with values in the $4\times4$ matrices and range at most $2$. The kernels of $M_m$ and $P_n$ have rational entries and are computed exactly, in integer arithmetic, for $n\le13$. For these $n$, $P_n\ge0.015$ on $|p|_\infty\le\frac{13}4$ is certified by subdivision into boxes with dyadic centres $c$ and half-widths $h$. For $|p-c|_\infty\le h$, $P_n(p)$ is bounded below by its first-order Taylor polynomial at $c$ minus $\frac12\Lambda h^2$, where $\Lambda$ is an upper bound for $\|\sum_y|\hat P_n(y)||y|_1^2\|$ computed exactly. The least eigenvalue of an affine matrix function is concave, so the $16$ vertices suffice. All of this is done in interval arithmetic with outward rounding: the inputs are double-precision enclosures of the exact coefficients and of $\cos c_l,\sin c_l$ (from a $200$-bit interval computation), and positive definiteness is tested by an interval $LDL^*$ factorization, whose success proves it for every matrix in the enclosure.

For $n>13$ let $\Delta_m=M_{m+1}-M_m$, so $\Delta_{m+j}=D^j\Delta_mR_0^j$. Since $D\nabla=\nabla_{\mathrm c}$ on interpolated functions, $\Delta_m$ vanishes on gradients. It has range at most $2$, so $B$ may be put in an axial gauge at the centre of the range, where a link has a value of size at most $9\|dB\|_\infty$: it bounds, with the axis, at most $3$ plaquettes for each of the at most three directions. So $|\Delta_mB|\le9\|\Delta_m\|_\infty\|dB\|_\infty$. With $dR_0^j=(R_0^{(2)})^jd$, $\|d\|_\infty\le4$ and $9\cdot4=36$,
\[
\|\Delta_{m+j}\|_\infty\le36\,\Big(\frac{6.16}9\Big)^j\|\Delta_m\|_\infty .
\]
The range of $M_m$ stays at most $2$ for all $m$: if $|y|_\infty\le2$, then the fine links met have coordinates in $[-3,4]$, and refinement returns to $[-1,2]$. The exact value $\|\Delta_{12}\|_\infty<3.4\times10^{-10}$ gives $\sum_{m\ge12}\|\Delta_m\|_\infty<2.7\times10^{-8}$. For a kernel of range $2$ the column sums are at most $4\cdot5^4=2500$ times the largest row sum, so by Schur's test its $\ell^2$ norm is at most $50$ times its $\ell^\infty$ norm, and $\|D\|_2^2\le\frac{117}{19}\cdot\frac{31}{19}$. So $N_n$ differs from $N_{13}$ by at most $5\times10^{-6}$ in $\ell^2$ norm, and $N_nN_n^*\ge(\sqrt{0.015}-5\times10^{-6})^2\ge0.0149$. Finite range, uniformly bounded coefficients and the lower bound give the exponential decay of $(N_nN_n^*)^{-1}$ by the Combes--Thomas argument.
\end{proof}

\emph{4. The covariant right inverse.} Work on the universal cover $\Z^4$ with $V$ periodic, and let $f=\sup_P|V_P-\mathbf 1|\le\varepsilon_0$. For sites $x,y$ of the coarse lattice let $V_{xy}$ be as above, so that $V_{xy}\mapsto g(x)V_{xy}g(y)^{-1}$ under gauge transformations. Distances are $|x-y|=\sum_i|x_i-y_i|$, and $d(e,b)=|x_e-x_b|$, and so on. A link $e$ of the lattice $n-1$ is assigned to the coarse site $x_e$ of the cell of its endpoint, and a coarse bond $b$ to its endpoint $x_b$. Functions $w$ of the links $e$, and $h$ of the bonds $b$, take values in $\mathfrak{su}(N)$, and
\[
(N^Vw)_b=\sum_eN_n(b,e)\,\mathrm{Ad}(V_{x_bx_e})w_e,\qquad(\mathsf R^Vh)_e=\sum_{b'}\mathsf R_n(e,b')\,\mathrm{Ad}(V_{x_ex_{b'}})h_{b'} .
\]
Let $|\mathsf R_n(e,b)|\le C_{\mathsf R}e^{-c\,d(e,b)}$, $0<c'\le c/4$, and $u_x=\sum_Pe^{-c'd(x,P)}|V_P-\mathbf 1|$. If $V$ is not flat, then $u_x>0$ for all $x$, and we use the norms $\|h\|_u=\sup_b|h_b|/u_{x_b}$, $\|w\|_u=\sup_e|w_e|/u_{x_e}$.
\begin{lemma}\label{ue:lem:cov}
There is $C$, independent of $n$, $V$ and the torus, such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item $|V_{xy}V_{yz}-V_{xz}|\le f\,|y-z|\,(|x-y|+|y-z|)$;
\item $N^V\mathsf R^V=1+\mathcal E$ with $\|\mathcal E(b,b')\|\le Cf\,e^{-c\,d(b,b')/2}$;
\item $\|\mathsf R^Vh\|_u\le C\|h\|_u$, $\|\mathcal Eh\|_u\le Cf\|h\|_u$, and $\|N^Vw\|_u\le C\|w\|_u$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) First let $z=y\pm\hat\nu$, and let $\ell$ be the link variable from $y$ to $z$. Write $V_{xy}=ABC$, where $C$ is the part of the path in the directions $i>\nu$ and $B$ the part in direction $\nu$. Let $C'$ be $C$ translated by $\pm\hat\nu$, and $\ell'$ the link variable from the initial point of $C$ to that of $C'$. Then $V_{xz}=AB\ell'C'$, where a backtracking in $B\ell'$ cancels. The paths $C\ell$ and $\ell'C'$ bound a ladder of $|C|\le|x-y|$ plaquettes. Exchanging one rung at a time,
\[
C\ell-\ell'C'=\sum_{k=1}^{|C|}C_1\cdots C_{k-1}\,(C_k\ell_k-\ell_{k-1}C'_k)\,C'_{k+1}\cdots C'_{|C|},\qquad\ell_0=\ell',\ \ell_{|C|}=\ell .
\]
Each bracket is a unitary matrix times $V_P^{\pm1}-\mathbf 1$ for a plaquette $P$ (up to cyclic order), and the other factors are unitary. So $|C\ell-\ell'C'|\le f|C|$ and $|V_{xy}\ell-V_{xz}|\le f\,|x-y|$. No commutativity is used. In general let $y=y_0,\dots,y_k=z$, $k=|y-z|$, be the sites of the path of $V_{yz}$. Moving its links one after the other gives
\[
|V_{xy}V_{yz}-V_{xz}|\le f\sum_{j=0}^{k-1}|x-y_j|\le f\,k\,(|x-y|+k).
\]

(ii) By definition $(N^V\mathsf R^Vh)_b=\sum_{b'}\sum_eN_n(b,e)\mathsf R_n(e,b')\,\mathrm{Ad}(V_{x_bx_e}V_{x_ex_{b'}})h_{b'}$, with absolute convergence. Since $N_n\mathsf R_n=1$ and $V_{xx}=\mathbf 1$, $\sum_{b'}(N_n\mathsf R_n)(b,b')\,\mathrm{Ad}(V_{x_bx_{b'}})h_{b'}=h_b$. So $N^V\mathsf R^V=1+\mathcal E$ with
\begin{equation}\label{ue:eq:E}
\mathcal E(b,b')=\sum_eN_n(b,e)\,\mathsf R_n(e,b')\,\big[\mathrm{Ad}(V_{x_bx_e}V_{x_ex_{b'}})-\mathrm{Ad}(V_{x_bx_{b'}})\big].
\end{equation}
$\|\mathrm{Ad}(g)-\mathrm{Ad}(g')\|\le2|g-g'|$, so by (i) with $(x,y,z)=(x_b,x_e,x_{b'})$ the bracket is at most $2f\,|x_e-x_{b'}|\,(|x_b-x_e|+|x_e-x_{b'}|)$. $N_n(b,e)=0$ unless $|x_b-x_e|\le r_0$, with $r_0$ independent of $n$, and $\sum_e|N_n(b,e)|\le C$. Hence $\|\mathcal E(b,b')\|\le C'f\,(1+d(b,b'))^2e^{-c\,d(b,b')}\le C''f\,e^{-c\,d(b,b')/2}$.

(iii) By the triangle inequality, $u_x\le e^{c'|x-y|}u_y$. So
\[
|(\mathsf R^Vh)_e|\le\sum_{b'}C_{\mathsf R}e^{-c\,d(e,b')}\,\|h\|_u\,u_{x_{b'}}\le C_{\mathsf R}\,\|h\|_u\,u_{x_e}\sum_{b'}e^{-(c-c')d(e,b')}\le C\|h\|_u\,u_{x_e},
\]
since at most $4$ bonds have a given endpoint. For $\mathcal E$ the same computation uses the rate $\frac c2-c'\ge\frac c4$. For $N^V$, $|(N^Vw)_b|\le\sum_e|N_n(b,e)|\,e^{c'r_0}\,\|w\|_u\,u_{x_b}$.
\end{proof}
\begin{lemma}[Flat fields]\label{ue:lem:flat}
If $V$ is flat, then $U=S^{n-1}(F_V)$ is flat, $Q^{(n)}(U)=V$, and $U$ has the holonomies of $V$.
\end{lemma}
\begin{proof}
On the cover, $V=\mathbf 1^g$ for some $g$, not periodic in general. Then $F_V=\mathbf 1^{\bar g}$, and since $S(\mathbf 1)=\mathbf 1$, covariance gives $S^{n-1}(F_V)=\mathbf 1^{\bar g}$ with the repeated cell-constant extension $\bar g$, which equals $g$ at the coarse sites. Since $Q(\mathbf 1)=\mathbf 1$, $Q^{(n)}(U)=\mathbf 1^g=V$. All constructions commute with the deck transformations, so this holds on the torus.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ue:thm:main}]
If $V$ is flat, use Lemma~\ref{ue:lem:flat}. Otherwise use the setting of Lemma~\ref{ue:lem:cov}, and let $f_b=\max|V_P-\mathbf 1|$ over $P$ in a fixed neighbourhood of $b$, so that $f_b\le Cu_{x_b}$ and $u\le Cf$. On the lattice $n-1$ look for $W=F_V\cdot e^w$ with
\[
K(w)_b:=\log\big(V_b^{-1}\,[Q\circ Q^{(n-1)}\circ S^{n-1}(W)]_b\big)=0 .
\]
$K(w)_b$ depends on $V,w$ near $b$ and transforms by the adjoint action at $x_b$. Fix $b$, and use on its patch the gauge in which $V_{x_bx}=\mathbf 1$ for all $x$. There $|\log V|\le Cf_b$ and $|\log F_V|\le Cf_b$, and, near $b$, $\mathrm{Ad}(V_{x_bx_e})=1$. By Lemma~\ref{ue:lem:analytic}, with one more blocking step,
\begin{equation}\label{ue:eq:K}
K(w)=K(0)+N^Vw+\rho(w),\qquad|K(0)_b|\le Cf_b,\qquad|\rho(w)_b-\rho(w')_b|\le C(f+|w|+|w'|)\,|w-w'|,
\end{equation}
where the norms on the right are suprema over the patch, and $\rho(0)=0$. Put $w=\mathsf R^Vh$. By Lemma~\ref{ue:lem:cov}(ii) the equation $K(w)=0$ is
\[
h=\mathcal G(h):=-K(0)-\mathcal Eh-\rho(\mathsf R^Vh).
\]
On the ball $\|h\|_u\le\varrho$ we have $|w|\le C\varrho u\le C\varrho f$. By \eqref{ue:eq:K}, Lemma~\ref{ue:lem:cov}(iii) and $u_x\le Cu_y$ on a patch,
\[
\|\mathcal G(0)\|_u\le C_3,\qquad\|\mathcal G(h)-\mathcal G(h')\|_u\le C_4f(1+\varrho)\,\|h-h'\|_u .
\]
With $\varrho=2C_3$ and $C_4\varepsilon_0(1+2C_3)\le\frac12$, $\mathcal G$ is a contraction of this ball, uniformly in $n$ and the torus. The space of $h$ with $\|h\|_u<\infty$ is complete. So there is a unique fixed point, and it gives $w$ with $|w|\le Cu$.

\emph{Domain.} For $h$ in the ball, $W=e^B$ in the gauge used for \eqref{ue:eq:K}, with $|B|\le C(1+\varrho)\varepsilon_0$. We take $\varepsilon_0$ so small that this is at most $\frac12\epsilon_1$, that \eqref{ue:eq:branch} also holds for the last blocking step, and that $|V_b^{-1}[\,\cdot\,]_b-\mathbf 1|\le\frac12$. So $\log$ in the definition of $K$ is the principal one on the whole ball.

\emph{Periodicity.} Let $a$ be a period of $V$ and $(T_ah)_b=h_{b-a}$. The kernels $N_n,\mathsf R_n$, the paths, $S$ and $Q$ commute with translations of the coarse lattice, and $u_{x-a}=u_x$. So $\mathcal G(T_ah)=T_a\mathcal G(h)$ and $\|T_ah\|_u=\|h\|_u$. If $h$ is the fixed point, $T_ah$ is a fixed point in the same ball, and $T_ah=h$. So $W$ is defined on the torus. The holonomies of $V$ play no role.

Put $U=S^{n-1}(W)$. Then $Q^{(n)}(U)=V$, and by Lemma~\ref{ue:lem:analytic} the links of every field met in the blocking, at every intermediate step, are $e^{A}$ with $|A|\le\epsilon$ in local gauges, so all averages $A_b$ satisfy \eqref{ue:eq:branch}. The plaquettes of $F_V$ are $\mathbf 1$ or conjugate to some $V_P$, so $|W_P-\mathbf 1|\le Cu$. Lemma~\ref{ue:lem:curv} with $m=n-1$ gives $|U_p-\mathbf 1|\le C9^{-n}u(x)$. There are at most $C81^n$ fine plaquettes below $x$, so
\[
\sum_p\sigma(U_p)\le C\sum_xu(x)^2\le C\sum_P|V_P-\mathbf 1|^2=C_0\sum_P\sigma(V_P),
\]
by Young's inequality for the exponentially decaying kernel.
\end{proof}

\begin{corollary}\label{ue:cor:min}
Under the hypothesis of Theorem~\ref{ue:thm:main}, $\min\{\sum_p\sigma(U_p):Q^{(n)}(U)=V\}\le C_0\sum_P\sigma(V_P)$, uniformly in $n$, where the infimum is meant if the minimum is not attained.
\end{corollary}

\addtocounter{theorem}{1}
\subsection{Any fixed number of blocking steps}\label{bk:sb}
After one step the law of the block field is not a Wilson measure. We isolate what the proof of Theorem~\ref{lf:thm:main} uses, and show that this property is preserved by blocking. Constants are not uniform in the number of steps. Notation is that of the weighted energy estimate; $2\le N\le12$, $L=3$.

For a set $\mathcal Y$ of links let $P(\mathcal Y)$ be the plaquettes with a link in $\mathcal Y$, $E_{\mathcal Y}(U)=\sum_{p\in P(\mathcal Y)}\sigma(U_p)$, and let $d(p,\mathcal Y)$ be the least $\ell^\infty$ distance, in lattice units, between a vertex of $p$ and an endpoint of a link of $\mathcal Y$.

\begin{definition}[Local comparison]\label{sb:def:LC}
Let $b>0$, $K\ge1$, $0<\alpha\le1$, $\tau\ge0$. A probability measure $\nu=e^{-H}dU$ on the link fields of a torus, with $dU$ the product Haar measure and $H$ bounded and measurable, is in $\mathfrak M(b,K,\alpha,\tau)$ if for every finite set $\mathcal Y$ of links and \emph{all} $U,U'$ with $U=U'$ off $\mathcal Y$,
\begin{equation}\label{sb:eq:LC}
H(U)-H(U')\ \ge\ b\Big[\tfrac1KE_{\mathcal Y}(U)-K\,E_{\mathcal Y}(U')-K\!\!\sum_{p\notin P(\mathcal Y)}\!e^{-\alpha d(p,\mathcal Y)}\sigma(U_p)\Big]-\tau|\mathcal Y| .
\end{equation}
\end{definition}
\noindent The bound on $|H|$ may depend on the torus and is never used quantitatively. The Wilson measure is in $\mathfrak M(\beta,1,\alpha,0)$ for every $\alpha$. The condition concerns differences of $H$ only, so no separate control of conditional partition functions is needed. The two energies have different constants, $1/K$ and $K$; see Remark~\ref{sb:rem:form}.

For $V$ on the next lattice let $Z(V)=\int e^{-H}d\lambda_V$, with $\lambda_V$ the law of Lemma~\ref{lf:lem:fibre} for $\mathfrak T$ the set of \emph{all} coarse bonds, and $\nu_V=Z(V)^{-1}e^{-H}\lambda_V$. This is a version of $\nu(\cdot\mid Q=V)$, defined for every $V$. Under $\lambda_V$ the links that are not designated are independent and Haar distributed. Given them, the designated links of different bonds are independent, and those of $b$ depend on $V_b$ only. \emph{Regular set.} Let $G$ be the event that $\det A_b\notin(-\infty,0]$ for all $b$. Since $\mathcal D=\{A\in GL_N(\mathbb C):\det A\notin(-\infty,0)\}$ (Lemma~\ref{w:lem:polar}) and $\det A\ne0$ on $GL_N$, $G$ is \emph{exactly} the event that $A_b\in\mathcal D$ for all $b$, which is the hypothesis of Theorem~\ref{w:thm:NLBP} and Lemma~\ref{lf:lem:comp}. By Lemma~\ref{lf:lem:fibre}(iii) it has $\lambda_V$-measure one for every $V$.

\emph{Distances.} All distances are $\ell^\infty$ distances on the torus. Between sites of the lattice of $U$ they are in units of that lattice; only $d(p,\mathcal Y)$ in \eqref{sb:eq:LC} is of this kind. Between cells they are in units of the block lattice; $C_R$, $d(c,X)$, $\rho(c,P)$, $j_X$ and $D(P)$ are of this kind. Cells are the sites of the block lattice, so for the block field, $D(P)=d(P,\mathcal Y)$ is the distance of \eqref{sb:eq:LC} in its own units. The two are compared in one direction only:
\begin{equation}\tag{37a}\label{sb:eq:dist}
\text{sites in cells at distance }m\ge1\text{ have distance at least }3(m-1)+1\ge m .
\end{equation}

\emph{Exterior law.} The following holds for a saturated region $\mathcal N=\mathcal N_R$ and the links $\xi$ outside it:
\begin{equation}\label{sb:eq:prod}
\lambda_V(\cdot\mid\xi)=\lambda_{V,\xi}\ \text{ of Lemma~\ref{lf:lem:fibre} with }\mathfrak T=\mathfrak T_R,\qquad\text{the law of }\xi\text{ depends on }V_b,\ b\notin\mathfrak T_R,\ \text{only}.
\end{equation}
This is Lemma~\ref{sb:lem:ext}. (The facts on $\mathcal N_R$, $\mathfrak T_R$ used here and the counts $|\mathcal N_R|\le648|C_{R+2}|$, $|P(\mathcal N_R)|\le1944|C_{R+2}|$ were also checked by enumeration for small $X$ and $R=0,1$.)

\begingroup
\let\sbold\thetheorem\renewcommand{\thetheorem}{\sbold a}\renewcommand{\theHtheorem}{sb.a}\addtocounter{theorem}{-1}
\begin{lemma}[Exterior law]\label{sb:lem:ext}
Let $X$ be a finite set of cells, $R\ge0$, $\mathcal N=\mathcal N_R$, $\mathfrak T=\mathfrak T_R$, and let $\xi$ be the restriction of the field to the links outside $\mathcal N$. For every $V$, under $\lambda_V$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=1pt]
\item the law $\rho$ of $\xi$ depends only on $(V_b)_{b\notin\mathfrak T}$;
\item for $\rho$-almost every $\xi$ the conditional law of the links in $\mathcal N$ given $\xi$ is $\lambda_{V,\xi}$, the law of Lemma~\ref{lf:lem:fibre} for $\mathfrak T=\mathfrak T_R$ with the non-designated links of $\mathcal N$ Haar distributed. It depends only on $\xi$ and $(V_b)_{b\in\mathfrak T}$.
\end{enumerate}
In particular, if $V'_b=V_b$ for all $b\notin\mathfrak T$, then $\xi$ has the same law under $\lambda_V$ and $\lambda_{V'}$.
\end{lemma}
\begin{proof}
Split the links into four classes: designated links $D_1$ of the bonds in $\mathfrak T$ and $D_2$ of the other bonds, and non-designated links $E_1$ in $\mathcal N$ and $E_2$ outside $\mathcal N$. By saturation $D_1\subseteq\mathcal N$. If a designated link of $b$ is in $\mathcal N$, it lies on a path of $b$, so $b\in\mathfrak T$; hence $D_2$ is outside $\mathcal N$. So $\mathcal N=D_1\cup E_1$ and $\xi=(D_2,E_2)$.

By construction, $\lambda_V$ is the law of the following field. Draw all links independently from Haar measure; call this the \emph{raw} field $\bar U$. Keep the non-designated links. Replace the designated link $u$ of $(b,r)$, where $g_{b,r}=AuB$, by $uB\,(Q_b(\bar U)^{-1}V_b)\,B^{-1}$. A path contains no designated link except its own (Lemma~\ref{w:lem:private}). So $B$ involves non-designated links of the path of $b$ only, and $Q_b(\bar U)$ involves links of the paths of $b$ only. Hence the new designated links of $b$ are a function $f_b$ of the raw designated links of $b$, the non-designated links on the paths of $b$, and $V_b$.

If $b\notin\mathfrak T$, no path of $b$ contains a link of $\mathcal N$. So all arguments of $f_b$ are in $D_2\cup E_2$, and $D_2$ is a function of the raw links in $D_2\cup E_2$ and of $(V_b)_{b\notin\mathfrak T}$. This proves (a). If $b\in\mathfrak T$, the arguments of $f_b$ are raw links in $D_1$ and links in $E_1\cup E_2$. The raw links in $D_1$ and the links in $E_1$ are independent of $(D_2,E_2)$ and Haar distributed. So, given $\xi$, $E_1$ is Haar and $D_1$ is obtained from it, from $E_2$, and from raw Haar links by the maps $f_b$, $b\in\mathfrak T$. That is $\lambda_{V,\xi}$, and (b) follows. Bonds with paths crossing the boundary of $\mathcal N$ are in $\mathfrak T$, and are covered.
\end{proof}
\renewcommand{\thetheorem}{\sbold b}\renewcommand{\theHtheorem}{sb.b}\addtocounter{theorem}{-1}
\begin{lemma}[Local form of Theorem~\ref{w:thm:NLBP}(iv)]\label{sb:lem:gain}
Let $Q(U)=V$ with $A_b(U)\in\mathcal D$ for all $b$. For each coarse plaquette $P$ there are numbers $n_P(p)\ge0$, translation covariant, independent of $U$, $V$ and the torus, with
\begin{equation}\tag{38a}\label{sb:eq:pp}
|V_P-\mathbf 1|\le\sum_pn_P(p)\,|U_p-\mathbf 1| ,
\end{equation}
and $n_P(p)=0$ unless every vertex of $p$ lies in a cell at distance at most $1$ from a corner of $P$. Put $A_P=\sum_pn_P(p)$ and $C^{\mathrm{loc}}_N=\max_p\sum_PA_Pn_P(p)$, the sum over \emph{all} coarse plaquettes. Then for \emph{every} set $\mathcal P$ of coarse plaquettes
\begin{equation}\tag{38b}\label{sb:eq:loc}
\sum_{P\in\mathcal P}\sigma(V_P)\le C^{\mathrm{loc}}_N\sum_{p\in\operatorname{supp}\mathcal P}\sigma(U_p),\qquad\operatorname{supp}\mathcal P=\{p:n_P(p)>0\text{ for some }P\in\mathcal P\}.
\end{equation}
The constant is $C^{\mathrm{loc}}_2=8.21\times10^3$, $C^{\mathrm{loc}}_3=1.22\times10^4$, and $C^{\mathrm{loc}}_N\le4.8\times10^4$ for $N\le12$. We write $C'_N$ for it below.
\end{lemma}
\begin{proof}
Let $U'$ be $U$ in the cell-axial gauge. Let $e_b$ be the crossing link on the axis of the bond $b=(x,\mu)$. The two links before it are tree links, so $U'_{e_b}$ is the holonomy of the central path of $b$. Let $\partial P$ be the $3\times3$ square of the central paths of the four bonds $b_1,\dots,b_4$ of $P$. By \eqref{lf:eq:prod},
\[
|V_P-\mathbf 1|\le\sum_{i=1}^4|V_{b_i}-U'_{e_{b_i}}|+|\operatorname{hol}_{U'}(\partial P)-\mathbf 1| .
\]
\emph{Bonds.} Part (ii) of the theorem, for the link $e_b$, is $|V_b-U'_{e_b}|\le8\sqrt N\,\delta_{e_b}$ with $\delta_{e_b}=\frac1{19}\sum_r|\operatorname{hol}(\ell_{b,r})-\mathbf 1|$, where $\ell_{b,r}$ is the central path of $b$ followed by $\gamma_{b,r}^{-1}$. No smallness of $\delta_{e_b}$ is needed.

\emph{Stokes.} Let $\ell$ be a closed loop from $x$ with vertices $v_0,\dots,v_k$. For a vertex $v$ let $p_v$ be the path from $x$ to $v$ with the directions in increasing order. The holonomy of $\ell$ is the product of those of $p_{v_i}e_ip_{v_{i+1}}^{-1}$. If $e_i$ is a step in direction $\nu$, this is the boundary of a ladder of $\sum_{j>\nu}|v_{i,j}-x_j|$ squares, and its holonomy is an ordered product of conjugates of the $U_p^{\pm1}$ of these squares. So $|\operatorname{hol}(\ell)-\mathbf 1|\le\sum_pn_\ell(p)|U_p-\mathbf 1|$, with $n_\ell(p)$ the number of ladder squares equal to $p$. Hence \eqref{sb:eq:pp} holds with
\[
n_P(p)=8\sqrt N\sum_{i=1}^4\frac1{19}\sum_rn_{\ell_{b_i,r}}(p)+n_{\partial P}(p).
\]
\emph{Support.} All vertices of the ladders lie in the coordinate box spanned by $x$ and the vertices of $\ell$. For $\ell_{b,r}$ this is contained in $x+[-1,1]$ in the transverse directions and $x+[0,3]$ in the direction of $b$. So the cells are at distance at most $1$ from the cell of $x$, which is a corner of $P$. The square $\partial P$ lies in the cells of the four corners.

\emph{Multiplicity.} By Cauchy--Schwarz, $|V_P-\mathbf 1|^2\le A_P\sum_pn_P(p)|U_p-\mathbf 1|^2$. Sum over $P\in\mathcal P$. A plaquette $p$ receives the coefficient $\sum_{P\in\mathcal P}A_Pn_P(p)$, which is zero if $p\notin\operatorname{supp}\mathcal P$. Since all terms are nonnegative, it is at most the sum over all $P$, hence at most $C^{\mathrm{loc}}_N$. Divide by $2N$. This is why the constant for a subset is not larger than the global one. The numbers are found by enumeration, with exact rational counts: $\sum_pn_{\partial P}(p)=9$, and $\frac1{19}\sum_{r,p}n_{\ell_{b,r}}(p)=\frac{90}{19}$ for each bond, so $A_P=8\sqrt N\cdot\frac{360}{19}+9$. It is also checked that the signed boundary of each chain is its loop. (The values in Theorem~\ref{w:thm:NLBP} for $N=2,3$ are about four times larger, because there the loops of all four bonds are contracted to one corner of $P$.)
\end{proof}
\endgroup

\begin{lemma}[Competitor with a changed block field]\label{sb:lem:comp}
Let $Q(U)=V$ with $A_b(U)\in\mathcal D$ for all $b$, $R\ge3$, and let $V'=V$ except on a set of coarse bonds that have both endpoints in $X$. There is $v$ with $v=U$ off $\mathcal N_R$, $Q(v)=V'$, $g_{b,r}(v)=V'_b$ for $b\in\mathfrak T_R$, and the bound of Lemma~\ref{lf:lem:comp} with $\sigma(V'_P)$ in place of $\sigma(V_P)$ and the same $C_1$. If $\delta^2\le\frac{N}{1.6\times10^7\cdot25^4}$, then
\[
\lambda_{V',\xi}\{U':|U'_e-v_e|\le11\delta\ \forall e\in\mathcal N_R\}\ge(\kappa_N\delta^{d_G})^{|\mathcal N_R|},
\]
and on this set $E_{\mathcal N_R}(U')\le2E_{\mathcal N_R}(v)+\frac{1936}N\delta^2|P(\mathcal N_R)|$.
\end{lemma}
\begin{proof}
Use $F_{V'}$ and $V'_b$ on $\mathcal N_R$ in the construction of Lemma~\ref{lf:lem:comp}. A crossing link assigned to a bond with $V'_b\ne V_b$ has an endpoint in $X$, hence is in $\mathcal N_R$. So $F_{V'}=F_V$ off $\mathcal N_R$, and there the link bounds of Theorem~\ref{w:thm:NLBP}, which refer to $V$, are unchanged. In $\mathcal N_R$ only $V'$ occurs. For $b\notin\mathfrak T_R$, $V'_b=V_b$, because every bond with an endpoint in $X$ is in $\mathfrak T_R$.

\emph{Ball.} The exterior $\xi$ is fixed throughout. Let $\bar U$ be a \emph{raw} field: it equals $\xi$ off $\mathcal N_R$, and its links in $\mathcal N_R$ are independent and Haar distributed. The \emph{fibre} field $U'$ is $\bar U$ with the designated links of the bonds $b\in\mathfrak T_R$ moved by $\tau_k$, $k_b=Q_b(\bar U)^{-1}V'_b$. By definition $U'$ has the law $\lambda_{V',\xi}$, and $U'=\bar U=\xi$ off $\mathcal N_R$, because $\tau_k$ moves only links of $\mathcal N_R$. Let $\mathcal B$ be the event $|\bar U_e-v_e|\le\delta$ for all $e\in\mathcal N_R$. Its raw probability is at least $(\kappa_N\delta^{d_G})^{|\mathcal N_R|}$. On $\mathcal B$, let $b\in\mathfrak T_R$. The paths of $b$ have at most $7$ links; those off $\mathcal N_R$ are the same in $\bar U$ and $v$, the others differ by at most $\delta$. So $|g_{b,r}(\bar U)-V'_b|\le7\delta$ and $|A_b(\bar U)-V'_b|\le7\delta\le\frac1{4N}$. By Lemma~\ref{w:lem:polar}, with $s_{\min}\ge\frac34$ on the segment, $|Q_b(\bar U)-V'_b|\le\frac43\cdot7\delta\le10\delta$. So $\tau_k$ moves each designated link by $|k_b-\mathbf 1|\le10\delta$, and $|U'_e-v_e|\le11\delta$ on $\mathcal N_R$. Hence the event on the fibre field in the statement contains the event $\mathcal B$ on the raw field.

\emph{Energy.} Links in the ball are within $11\delta$ of those of $v$, so $|U'_p-\mathbf 1|\le|v_p-\mathbf 1|+44\delta$, and $(x+y)^2\le2x^2+2y^2$ divided by $2N$ gives $\sigma(U'_p)\le2\sigma(v_p)+\frac{1936}N\delta^2$.
\end{proof}

\begin{theorem}[Weighted energy for the class $\mathfrak M$]\label{sb:thm:energy}
Let $\nu\in\mathfrak M(b,K,\alpha,\tau)$. Put $\kappa=\frac{\alpha}{64K^2C_1}$, $\lambda=1+\kappa$, define $M_j$, $j_X$ and $\mathcal V^{\mathrm w}$ with this $\lambda$, and for $\theta\in(0,1]$ let $\delta_j^2=\frac{N\theta}{1.6\times10^7K^2M_j}$ and
\[
S(\theta)=\max\Big\{\log\frac2\kappa,\ \sup_{j\ge0}\lambda^{-j}\,648\,M_j\Big(d_G\log\frac1{\delta_j}+\log\frac1{\kappa_N}+\tau\Big)\Big\}\ \le\ C\,(1+\tau+\log\tfrac1\theta),
\]
with $C$ depending on $N,K,\alpha$. If $b\theta\ge8K\,S(\theta)$, then for every torus, every finite set $X$ of cells, \emph{every} $V$ and every $h\ge\theta|X|$,
\[
\nu_V(E_X\ge h)\le\exp\Big(-b\Big(\frac h{4K}-2KC_1\mathcal V^{\mathrm w}(X)\Big)\Big),\qquad \int E_X\,d\nu_V\le2\theta|X|+16K^2C_1\,\mathcal V^{\mathrm w}(X).
\]
\end{theorem}
\begin{proof}
The new point is that $H$ sees the field at all distances, so stopping at a layer that is cheap by itself is not enough. We stop with a weighted energy.

\emph{Stopping.} For a plaquette $p$ let $l_j(p)=\min\{k\ge0:p\in\mathrm P(C_{12(j+k)})\}$ and
\[
a_j=E_{C_{12j}},\qquad b_j=\sum_pe^{-\alpha l_j(p)}\sigma(U_p)=a_j+t_j,\qquad t_j=\sum_{l_j(p)\ge1}e^{-\alpha l_j(p)}\sigma(U_p).
\]
Since $l_{j+1}=\max(l_j-1,0)$, $b_{j+1}-b_j=(e^\alpha-1)t_j\ge\alpha t_j$. Let $T$ be the least $j$ with $b_{j+1}\le\lambda b_j$. It is finite: on a finite torus $C_{12j}$ is the whole torus for $j$ large, so $b_j$ is eventually constant and the condition holds; if $b_0=0$ and all $b_j=0$, then $T=0$. On $\mathcal A_j=\{E_X\ge h,\ T=j\}$,
\begin{equation}\label{sb:eq:stop}
b_j\ge\lambda^jb_0\ge\lambda^jh,\qquad t_j\le\tfrac\kappa\alpha\,b_j,\qquad a_j\ge(1-\tfrac\kappa\alpha)\,b_j .
\end{equation}
So the energy of the next layer is at most $e^\alpha t_j\le3t_j$, and all further layers are controlled with weights. Let $R=12j+4$, $\mathcal N=\mathcal N_R$. Its links have endpoints in $C_{12j+6}$. If $p\notin P(\mathcal N)$, then $l_j(p)\ge1$ and $d(p,\mathcal N)\ge l_j(p)-1$: for $l_j(p)=k\ge2$ the vertices of $p$ are in cells at distance more than $12(k-1)-6$ from $C_{12j+6}$, and $12(k-1)-5\ge k-1$; use \eqref{sb:eq:dist}. Hence
\begin{equation}\label{sb:eq:tail}
\sum_{p\notin P(\mathcal N)}e^{-\alpha d(p,\mathcal N)}\sigma(U_p)\le e^\alpha t_j\le3t_j .
\end{equation}

\emph{Comparison.} Let $X\ne\emptyset$, so that $h\ge\theta|X|>0$. We use one fixed version of the conditional laws. The kernel $\xi\mapsto\lambda_{V,\xi}$ is explicit and defined for \emph{every} $\xi$, and by \eqref{sb:eq:prod} and Fubini's theorem $Z(V,\xi)^{-1}e^{-H}\lambda_{V,\xi}$ is a version of the law under $\nu_V$ given $\xi$. Fix $\xi$ such that $\det A_b\notin(-\infty,0]$ for all $b\notin\mathfrak T_R$, a condition on $\xi$ alone. This excludes a null set of $\xi$. For each remaining $\xi$, $\lambda_{V,\xi}(G\cap\{Q=V\})=1$ by Lemma~\ref{lf:lem:fibre}(iii). The bound below holds for each such $\xi$ and does not depend on $\xi$, so it can be integrated; in particular no measurability of $m$ or of the choice of $U^0$ in $\xi$ is needed. Let $m$ be the infimum of $b_j$ over $\mathcal A_j\cap G\cap\{Q=V\}$ with exterior $\xi$; if the set is empty there is nothing to do. By \eqref{sb:eq:stop} every element of this set has $b_j\ge\lambda^jh$, so $m\ge\lambda^jh\ge\theta|X|>0$. Since $2m>m$, there is $U^0$ in this set with $b_j(U^0)\le2m$. Take its competitor $v$ (Lemma~\ref{lf:lem:comp}), and $\mathcal V_j\le\lambda^j\mathcal V^{\mathrm w}(X)$ as before. The layer in Lemma~\ref{lf:lem:comp} is contained in $\mathrm P(C_{12(j+1)})\setminus\mathrm P(C_{12j})$, so $E_{\mathcal N}(v)\le C_1(6\frac\kappa\alpha m+\mathcal V_j)$, and for $U'$ in the ball of Lemma~\ref{sb:lem:comp} with $\delta=\delta_j$,
\[
E_{\mathcal N}(U')\le12C_1\tfrac\kappa\alpha m+2C_1\mathcal V_j+\tfrac1{4K^2}\theta|X| .
\]
Let $U$ be any element of $\mathcal A_j\cap G\cap\{Q=V\}$ with exterior $\xi$. It agrees with $U'$ off $\mathcal N$, and $E_{\mathcal N}(U)\ge a_j(U)$. By \eqref{sb:eq:LC}, \eqref{sb:eq:stop}, \eqref{sb:eq:tail} and $b_j(U)\ge m$,
\begin{align*}
H(U)-H(U')&\ge b\Big[\Big(\frac{1-\kappa/\alpha}K-\frac{3K\kappa}\alpha-\frac{12KC_1\kappa}\alpha-\frac1{4K}\Big)m-2KC_1\mathcal V_j\Big]-\tau|\mathcal N|\\
&\ge b\Big[\frac m{2K}-2KC_1\mathcal V_j\Big]-\tau|\mathcal N| .
\end{align*}
Indeed $12KC_1\kappa/\alpha=\frac{3}{16K}$, and the terms $\kappa/(\alpha K)$ and $3K\kappa/\alpha$ are at most $\frac1{16C_1K}$ together.

\emph{Ratio and sum.} The conditional probability of $\mathcal A_j$ is at most $\sup e^{-H(U)}/\int e^{-H}d\lambda_{V,\xi}$, the supremum over the $U$ just considered. The denominator is at least $(\kappa_N\delta_j^{d_G})^{|\mathcal N|}\inf e^{-H(U')}$, and $|\mathcal N|\le648M_j|X|$. So this probability is at most
\fitd{\exp\Big(-\lambda^j\Big[b\Big(\frac h{2K}-2KC_1\mathcal V^{\mathrm w}(X)\Big)-S(\theta)|X|\Big]\Big)\le e^{-\lambda^j(x+y)},\quad x=\frac{bh}{8K},\quad y=b\Big(\frac h{4K}-2KC_1\mathcal V^{\mathrm w}(X)\Big),}
because $S(\theta)|X|\le\frac{b\theta|X|}{8K}\le x$. (If the bracket is negative, then $y<0$.) If $y\le0$ there is nothing to prove. If $y>0$, then $\sum_je^{-\lambda^j(x+y)}\le e^{-y}e^{-x}(1+\frac1{\kappa x})\le e^{-y}$, since $x\ge S(\theta)\ge\log\frac2\kappa\ge1$.

\emph{Expectation.} With $h_0=\theta|X|+16K^2C_1\mathcal V^{\mathrm w}(X)$, integration of the tail gives $\int e^{bE_X/(8K)}d\nu_V\le2e^{bh_0/(8K)}$, as in Corollary~\ref{lf:cor:energy}. Use Jensen's inequality and $\frac{8K}b\log2\le\theta|X|$.
\end{proof}

\begin{theorem}[Blocking preserves the class]\label{sb:thm:push}
Let $\nu\in\mathfrak M(b,K,\alpha,\tau)$ on a torus with sides divisible by $3$. There are $\hat K,\hat\alpha,C,b_0$, depending on $N,K,\alpha$ only, such that if $b\ge b_0(1+\tau)$, then
\[
Q_\#\nu\in\mathfrak M(b,\hat K,\hat\alpha,\hat\tau),\qquad\hat\tau=C\,(1+\tau+\log b).
\]
\end{theorem}
\begin{proof}
By Lemma~\ref{lf:lem:fibre}(ii), $Q_\#\nu=Z(V)\,dV$. So $\hat H=-\log Z$, which is bounded, and it is defined for every $V$. Let $V=V'$ off a set $\mathcal Y$ of coarse bonds, $X$ the set of endpoints of $\mathcal Y$, so $|X|\le2|\mathcal Y|$. Let $R=12J+4$, $J\ge1$ to be chosen depending on $N,K,\alpha$ only, and $\mathcal N=\mathcal N_R$. Constants $C_J$ may depend on $J$.

\emph{Step 1: an exact ratio.} All bonds of $\mathcal Y$ are in $\mathfrak T_R$. By \eqref{sb:eq:prod}, $\xi$ has the same law $\rho$ under $\lambda_V$ and $\lambda_{V'}$. With $Z(V,\xi)=\int e^{-H}d\lambda_{V,\xi}$, and since $\xi$ has the law $\rho(d\xi)Z(V,\xi)/Z(V)$ under $\nu_V$,
\begin{equation}\label{sb:eq:ratio}
\frac{Z(V')}{Z(V)}=\int\rho(d\xi)\,\frac{Z(V',\xi)}{Z(V)}=\int\nu_V(dU)\,\frac{Z(V',\xi)}{Z(V,\xi)} .
\end{equation}

\emph{Step 2: every sample gives a competitor.} Let $U\in G$, $Q(U)=V$, with exterior $\xi$, and let $v$ be the competitor of Lemma~\ref{sb:lem:comp} with block field $V'$. For $U'$ in the ball around $v$, \eqref{sb:eq:LC} gives $H(U')\le H(U)-\Psi(U)$, where, with $\delta^2=\frac{N\theta}{1.6\times10^7K^2M_J}$,
\begin{align*}
\Psi(U)=b\Big[&\tfrac1KE_{\mathcal N}(U)-2KC_1\!\!\sum_{p\in\mathrm P(C_{R+8})\setminus\mathrm P(C_{R-3})}\!\!\sigma(U_p)-2KC_1\!\!\sum_{P\text{ with a corner in }C_{R+8}}\!\!\sigma(V'_P)\\
&-K\sum_{p\notin P(\mathcal N)}e^{-\alpha d(p,\mathcal N)}\sigma(U_p)-\theta|X|\Big]-\tau|\mathcal N| .
\end{align*}
So $Z(V',\xi)\ge e^{-s}e^{-H(U)+\Psi(U)}$ for \emph{each} such $U$, with $s=648M_J|X|(d_G\log\frac1\delta+\log\frac1{\kappa_N})$. Here $\xi$ is again outside the null set on which some $\det A_b\in(-\infty,0]$, $b\notin\mathfrak T_R$, and $\Psi$ is an explicit bounded Borel function. No measurable choice of $v$ is needed, since $v$ does not occur in the bound. Averaging over $U$ with respect to $\lambda_{V,\xi}$ gives $Z(V',\xi)\ge e^{-s}Z(V,\xi)\int e^{\Psi}d\nu_{V,\xi}$. By \eqref{sb:eq:ratio} and Jensen's inequality
\begin{equation}\label{sb:eq:psi}
\hat H(V)-\hat H(V')=\log\frac{Z(V')}{Z(V)}\ \ge\ \int\Psi\,d\nu_V-s .
\end{equation}

\emph{Step 3: the gain.} If $P\in P(\mathcal Y)$, one of its bonds has both endpoints in $X$, so its corners are in $C_1$. By Lemma~\ref{sb:lem:gain}, $\operatorname{supp}P(\mathcal Y)\subseteq\mathrm P(C_2)$. A plaquette with a vertex in $C_R$ has a link with an endpoint in $C_R$, so $\mathrm P(C_2)\subseteq\mathrm P(C_R)\subseteq P(\mathcal N)$. Hence \eqref{sb:eq:loc} with $\mathcal P=P(\mathcal Y)$ gives, for \emph{every} $U\in G$ with $Q(U)=V$,
\begin{equation}\label{sb:eq:gain}
E_{\mathcal Y}(V)\le C'_N\,E_{\mathcal N}(U).
\end{equation}

\emph{Step 4: the costs.} Choose $\theta$ with $b\theta=8KS(\theta)$, where $S$ is that of Theorem~\ref{sb:thm:energy}; then $\theta\le1$ for $b\ge b_0(1+\tau)$, and $b\theta\le C(1+\tau+\log b)$. Distances below are between cells, except $d(p,\mathcal N)$. For a coarse plaquette $P$ and a cell $c$ let $\rho(c,P)$ be the least distance from $c$ to a corner of $P$, and $D(P)=d(P,\mathcal Y)$, the least distance from $X$ to a corner of $P$. Then $D(P)\le d(c,X)+\rho(c,P)$ for every $c$. We use three elementary facts, valid on every torus, since distances and numbers of cells on a torus are at most those on $\Z^4$:
\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=*,itemsep=1pt]
\item $j_{\{c\}}(P)$ is the least $j\ge0$ with $12(j+1)\ge\rho(c,P)$. So $\lambda^{-j_{\{c\}}(P)}\le\lambda^{1-\rho(c,P)/12}$, and the same holds for a set $Y$ of cells with $\rho(Y,P)=\min_{c\in Y}\rho(c,P)$.
\item For given $P$ and $r\ge0$ there are at most $4\cdot8(2r+1)^3$ cells with $\rho(c,P)=r$. For $r=0$ they are the $4$ corners. For $r\ge1$ each corner has at most $(2r+1)^4-(2r-1)^4\le8(2r+1)^3$ cells at distance $r$.
\item There are at most $(2k+1)^4|X|$ cells with $d(c,X)=k$.
\end{enumerate}
Put $\hat\alpha=\frac1{24}\log\lambda$. Then $\lambda^{-r/12}=e^{-2\hat\alpha r}$, and $2\hat\alpha\le\alpha$ because $\log\lambda\le\kappa\le\alpha$. Let $\Sigma=16K^2C_1$ be the constant of Theorem~\ref{sb:thm:energy}.

(a) \emph{Layer.} Its plaquettes have a vertex in $Y=C_{R+8}\setminus C_{R-3}$, and $|Y|\le M_J|X|$. By Theorem~\ref{sb:thm:energy} its mean energy is at most $2\theta M_J|X|+\Sigma\sum_P\lambda^{-j_Y(P)}\sigma(V_P)$. If $P\in P(\mathcal Y)$, the corners are in $C_1$ and $Y$ is outside $C_{12J+1}$, so $\rho(Y,P)\ge12J+1$ and $j_Y(P)\ge J$. If $P\notin P(\mathcal Y)$, then $\rho(Y,P)\ge D(P)-(R+8)$, and by (F1) $\lambda^{-j_Y(P)}\le\lambda e^{2\hat\alpha(R+8)}e^{-2\hat\alpha D(P)}$.

(b) \emph{Exterior.} If $p\notin P(\mathcal N)$, let $c$ be the cell of a vertex of $p$ nearest to $X$. Then $c\notin C_R$, and $d(p,\mathcal N)\ge(d(c,X)-R-2)_+$, because the links of $\mathcal N$ have endpoints in $C_{R+2}$: use \eqref{sb:eq:dist} with $m=d(c,X)-R-2$ if this is positive. By Theorem~\ref{sb:thm:energy} for $\{c\}$ the mean of the exterior sum is at most
\[
\sum_{c\notin C_R}e^{-\alpha(d(c,X)-R-2)_+}\Big(2\theta+\Sigma\sum_P\lambda^{-j_{\{c\}}(P)}\sigma(V_P)\Big).
\]
By (F3) the first part is at most $2\theta A_J|X|$, $A_J=\sum_{k>R}(2k+1)^4e^{-\alpha(k-R-2)_+}$. If $P\in P(\mathcal Y)$ and $c\notin C_R$, then $\rho(c,P)\ge R$. By (F1) and (F2) the coefficient of $\sigma(V_P)$ is at most
\begin{equation}\label{sb:eq:epsJ}
\Sigma\,\epsilon_J,\qquad\epsilon_J=\sum_{r\ge12J+4}32(2r+1)^3\lambda^{1-r/12},\qquad\epsilon_J\to0\quad(J\to\infty).
\end{equation}
If $P\notin P(\mathcal Y)$, use $e^{-\alpha(k-R-2)_+}\le e^{2\hat\alpha(R+2)}e^{-2\hat\alpha k}$ and (F1), and then $2\hat\alpha(k+\rho)\ge\hat\alpha D(P)+\hat\alpha\rho$. The coefficient is at most
\[
\Sigma\,\lambda\,e^{2\hat\alpha(R+2)}\,B\,e^{-\hat\alpha D(P)},\qquad B=\sum_{r\ge0}32(2r+1)^3e^{-\hat\alpha r}.
\]

(c) \emph{New block field.} In the third term of $\Psi$, $V'_P=V_P$ unless $P\in P(\mathcal Y)$, and $D(P)\le R+8$. So that sum is at most $E_{\mathcal Y}(V')+e^{\hat\alpha(R+8)}\sum_{P\notin P(\mathcal Y)}e^{-\hat\alpha D(P)}\sigma(V_P)$.

\emph{Step 5: conclusion.} The coefficient of $E_{\mathcal Y}(V)$ in the costs is at most $2KC_1\Sigma\lambda^{-J}+K\Sigma\epsilon_J$. Let $J$ be the least integer $\ge1$ for which this is at most $\frac1{2KC'_N}$. It depends on $N,K,\alpha$ only. With
\[
C_J=2KC_1\Sigma\lambda e^{2\hat\alpha(R+8)}+K\Sigma\lambda e^{2\hat\alpha(R+2)}B+2KC_1e^{\hat\alpha(R+8)},\qquad
\hat K=\max\{2KC'_N,\ 2KC_1,\ C_J\},
\]
\eqref{sb:eq:psi} and \eqref{sb:eq:gain} give
\[
\hat H(V)-\hat H(V')\ge b\Big[\frac{E_{\mathcal Y}(V)}{\hat K}-\hat KE_{\mathcal Y}(V')-\hat K\!\!\sum_{P\notin P(\mathcal Y)}\!\!e^{-\hat\alpha D(P)}\sigma(V_P)\Big]-\mathcal R ,
\]
\[
\mathcal R=b\theta|X|\,(4KC_1M_J+2KA_J+1)+648M_J|X|\Big(\tau+d_G\log\frac1\delta+\log\frac1{\kappa_N}\Big).
\]
Since $|X|\le2|\mathcal Y|$, $b\theta\le C(1+\tau+\log b)$ and $\log\frac1\delta\le C(1+\log b)$, $\mathcal R\le\hat\tau|\mathcal Y|$ with $\hat\tau=C(1+\tau+\log b)$. No constant depends on the torus.
\end{proof}

\begin{corollary}[Every fixed depth]\label{sb:cor:depth}
For every $n\ge0$ there are $K_n,\alpha_n,C_n,\beta_n$, depending on $n$ and $N$ only, such that for $\beta\ge\beta_n$ and every torus with sides divisible by $3^{n+1}$ the law $\mu_n=Q^{(n)}_\#\mu_\beta$ is in $\mathfrak M(\beta,K_n,\alpha_n,C_n\log\beta)$. So Theorem~\ref{sb:thm:energy} applies to the $(n+1)$-st blocking step: with $\theta=C'_n\beta^{-1}\log\beta$, for every $V$, $X$ and $h\ge\theta|X|$,
\[
\mu_n(E_X\ge h\mid Q=V)\le\exp\Big(-\beta\Big(\frac h{4K_n}-2K_nC_1\mathcal V^{\mathrm w}(X)\Big)\Big).
\]
In particular, over a coarse field with $\sigma(V_P)\le c_n\theta$ for all $P$, the probability that all cells of $X$ are bad at level $\theta$ is at most $e^{-\beta\theta|X|/(8K_n)}$.
\end{corollary}
\begin{proof}
Induction with Theorem~\ref{sb:thm:push}, from $\mu_\beta\in\mathfrak M(\beta,1,1,0)$. If $\tau_n\le C_n\log\beta$, then $\tau_{n+1}\le C(1+C_n\log\beta+\log\beta)$, and $\beta\ge b_0(1+\tau_n)$ for $\beta$ large. The last statement is proved as Corollary~\ref{lf:cor:log}.
\end{proof}

\begin{remark}[On the form of the condition]\label{sb:rem:form}
\textup{(i)} \emph{What is not needed.} The proof uses no quasilocality of conditional probabilities, no interaction potential, no bound on normalizations, and no gauge invariance of $H$. The fibre has no Jacobian factor, by Lemma~\ref{lf:lem:fibre}.
\textup{(ii)} \emph{Why two constants.} With the same constant in front of $E_{\mathcal Y}(U)$ and $E_{\mathcal Y}(U')$ and an error that depends on the exterior only, \eqref{sb:eq:LC} would force the quadratic part of $H$ to be proportional to the Wilson form on fields supported in $\mathcal Y$. For the linearized once-blocked action this fails: on the eight links at a site the ratio of the two forms runs from $1.2$ to $2.4$ (numerical, one colour component, coarse torus $5^4$). In the same linearized model \eqref{sb:eq:LC} was tested with $\alpha=0.5$ and $\tau=0$ on four sets $\mathcal Y$, up to $216$ links, and holds with $K\approx3$.
\end{remark}

\addtocounter{theorem}{1}
\subsection{The transverse Schur complement has a soft mode}\label{cq:sec:soft}
Take the quadratic Wilson action $\frac12\|dA\|^2$ in one colour component, in units of $\beta$, and the linearized $19$-path map $D$ with $L=3$, from a fine torus of side $3L_c$ to a coarse torus of side $L_c$. The exact Schur complement is $\langle B,K_{\mathrm{eff}}B\rangle=\min\{\|dA\|^2:DA=B\}$.

\begin{proposition}[No volume-uniform coercivity at Gaussian order]\label{cq:prop:soft}
Let $P=2\pi/L_c$ and let $\lambda_\perp(L_c)$ be the least eigenvalue of $K_{\mathrm{eff}}$ on coarse fields orthogonal to coarse gauge orbits and to constants. For $L_c\ge3$,
\[
0<\lambda_\perp(L_c)\ \le\ \frac{36\sin^2(P/6)}{\big((9+10\cos(P/3))/19\big)^2}\ \le\ 1.31\,P^2 .
\]
So $\lambda_\perp(L_c)\to0$ as $L_c\to\infty$: no $\kappa_*>0$ is uniform in the volume.
\end{proposition}
\begin{proof}
\emph{Upper bound.} Let $p=P/3$ and $A_2(x)=e^{ipx_1}$, $A_\mu=0$ for $\mu\ne2$. Only plaquettes in the $(1,2)$-plane contribute, and $\|dA\|^2=4\sin^2(p/2)\,(3L_c)^4$. Of the $19$ paths of a coarse bond in direction $2$, nine have offset $0$ in direction $1$ and five each have offset $\pm1$. The transverse segments of these paths carry nothing, because each offset has component $0$ in direction $2$. So $(DA)_2(X)=c\,e^{iPX_1}$ with $c=\frac3{19}(9+10\cos p)$. For a bond in another direction only links in direction $2$ matter; they occur as an outgoing and a returning transverse segment, at positions that differ by $3$ in the direction of the bond, for offsets $+1$ and $-1$ in direction $2$ with equal multiplicity. At fixed offsets in the other directions, their contributions for the two signs of the offset cancel, because $A_2$ does not depend on $x_2$. So $(DA)_\mu=0$ for $\mu\ne2$. Hence $DA$ is orthogonal to gradients and constants, $\|DA\|^2=c^2L_c^4$, and $\lambda_\perp\le81\cdot4\sin^2(p/2)/c^2$, which is the first bound. For $L_c\ge3$, $p\le2\pi/9$, so $c\ge3\times0.876$, and $36\sin^2(p/2)\le9p^2=P^2$. \emph{Positivity.} If $K_{\mathrm{eff}}B=0$, then $B=DA$ with $dA=0$, so $A$ is a gradient plus a constant, and so is $B$.
\end{proof}

\noindent\emph{Numerical values} ($\lambda_\perp$ over all momenta for $L_c=2,3$, along an axis for larger $L_c$):
\begin{center}\small
\begin{tabular}{@{}lccccccc@{}}
$L_c$ & 2 & 3 & 4 & 8 & 16 & 32 & 64\\
\hline
$\lambda_\perp$ & 7.883 & 4.740 & 2.643 & 0.630 & 0.155 & 0.0386 & 0.0096\\
$\lambda_\perp/P^2$ & 0.799 & 1.081 & 1.071 & 1.022 & 1.006 & 1.001 & 1.000\\
\end{tabular}
\end{center}
The value $7.88\,\beta$ of Remark~\ref{w:rem:gcc}(vii) is the case $L_c=2$.

\addtocounter{theorem}{1}
\begin{theorem}[Quasi-local gauge-invariant actions are soft at $V=1$]\label{cq:thm:soft}
Let $U_L=\sum_X\Phi_X$ be a function on $SU(N)^{\mathrm{links}}$ of the coarse torus of side $L\ge3$ in dimension $d\ge2$. Suppose each $\Phi_X$ is $C^2$, gauge invariant, and depends only on the links with both endpoints in the set of sites $X$. Let $q_X$ be the operator norm of $D^2\Phi_X(1)$, $\operatorname{diam}$ the $\ell^\infty$ diameter on the torus, and
\[
M_2=\sup_b\sum_{X\ni b}\operatorname{diam}(X)^2\,q_X .
\]
Then the least eigenvalue of $D^2U_L(1)$ on fields orthogonal to the gauge directions at $1$ and to the constants satisfies
\[
\lambda_\perp\big(D^2U_L(1)\big)\ \le\ 2M_2\Big(\frac{2\pi}L\Big)^2 .
\]
If $M_2$ is bounded uniformly in $L$, then $\inf_L\lambda_\perp(D^2U_L(1))\le0$.
\end{theorem}
\begin{proof}
\emph{The first derivative vanishes.} $\Phi_X$ is invariant under global conjugation, which fixes $V=1$ and acts on each link component of the tangent space by the adjoint representation. So $d\Phi_X(1)$ is a sum of $\mathrm{Ad}$-invariant linear functionals on $\mathfrak{su}(N)$, and these are zero. By gauge invariance $d\Phi_X=0$ on the whole gauge orbit of $1$. In particular $D^2\Phi_X(1)$ and $D^2U_L(1)$ do not depend on the choice of chart.

\emph{Gauge directions are null.} Differentiating $d\Phi_X=0$ along the orbit gives $D^2\Phi_X(1)[d\omega,W]=0$ for every $\omega$ and $W$. Let $\operatorname{diam}(X)<L/3$. Then $X$ lies in a contractible box. For fixed $h\in\mathfrak{su}(N)$, the field equal to $h$ on all links in direction $2$ and $0$ on the others is, on this box, $d\omega$ with $\omega(x)=x_2h$, up to sign. So it is null for $D^2\Phi_X(1)$.

\emph{Trial field.} Let $P=2\pi/L$ and let $B$ be $\cos(Px_1)h$ on links in direction $2$ and $0$ on the others, $|h|=1$. It is orthogonal to the constants and to every $d\omega$, and $\|B\|^2=\frac12L^d$. If $\operatorname{diam}(X)<L/3$, subtract from $B$ the null field with the value of $B$ at one site of $X$. The difference is at most $P\operatorname{diam}(X)$ on each link of $X$, so
\[
D^2\Phi_X(1)[B,B]\ \le\ q_X\,P^2\operatorname{diam}(X)^2\,\#\{b\in X\text{ in direction }2\}.
\]
If $\operatorname{diam}(X)\ge L/3$, the same bound holds without subtraction, because $|B|\le1$ and $P^2\operatorname{diam}(X)^2\ge4\pi^2/9>1$. Sum over $X$ and exchange the sums: $D^2U_L(1)[B,B]\le P^2M_2L^d$. Divide by $\|B\|^2$.
\end{proof}

\begin{remark}[Consequence for the Schur-complement lemma]\label{cq:rem:conseq}
\textup{(a)} The theorem holds at every coupling and includes all geometric and Jacobian terms, because it concerns the exact effective action. $V=1$ is a good field. So a bound
\[
\inf_{a,k,L,V}\lambda_{\min}\big(h_{a,k,V}-M_{a,k,V}^*\mathcal C_{a,k,V}M_{a,k,V}-\mathcal R_{a,k,V}\big)>0
\]
by a lower bound for $D^2U_{a,k}$ on transverse directions is incompatible with $M_2<\infty$ uniformly in $L$ at even one pair $(a,k)$. This is the $C^2$ form of the quasi-locality in \hlink{w:hyp:Ustar}{(U$_*$)}(i). The plan needs both, so this lemma cannot be its first step.
\textup{(b)} \emph{Weak side.} A target compatible with the theorem is relative: $D^2U_{a,k}(V)\succeq c\,\beta_k\,d_V^*d_V-\mathcal E_{a,k,V}$ for small $V$, with $c$ and the bound on $\mathcal E$ uniform. It is a stability estimate, and free Maxwell fields satisfy it.
\textup{(c)} \emph{Exit side.} Uniform positivity can come from the curvature of the group: the tensor $\Ric+D^2U$, with $\Ric=\frac N2g$, may be bounded below uniformly in the volume although $D^2U(1)$ is soft. For the bare action this holds for $\beta<N^2/48$ (Corollary~\ref{w:cor:curvwilson}). At the exit scale the corresponding bound for the effective action, for every $V$, is OPEN. Hypothesis~\ref{sh:hyp:BE} is a block version of it.
\textup{(d)} Between (b) and (c) lies the crossover. Neither estimate implies the other.
\end{remark}

\subsection{The Gaussian fibre lemma at $V=1$}\label{fb:sec}
\paragraph{Setting.} $L=3$, $d=4$. The fine torus has side $3L_c$, the coarse torus side $L_c\ge1$, both periodic. In one colour component let $D$ be the linearized $19$-path map at $U=1$: $(DA)_b=\frac1{19}\sum_rA(\gamma_{b,r})$. The linearized fibre over $V=1$ is $\ker D$. Its gauge directions are $\mathcal G_0=\{d\omega:\ \omega=0\text{ on coarse sites}\}$: since $D(d\omega)_b=\omega(x+3\hat\mu)-\omega(x)$, $D\,d\omega=0$ exactly when $\omega$ is constant on the coarse sites, and constants do not change $d\omega$. If $A\in\ker D$ and $dA=0$, then $A\in\mathcal G_0$: $A=d\omega+h$ with $h$ constant, and summing $DA=0$ along a coarse cycle gives $h=0$.

\begin{theorem}[Gaussian fibre stiffness; computer-assisted]\label{fb:thm:F1}
For every $L_c\ge1$ and every $A\in\ker D$ with $A\perp\mathcal G_0$,
\begin{equation}\label{fb:eq:F1}
\|dA\|^2\ \ge\ \tfrac12\,\|A\|^2 .
\end{equation}
For even $L_c$ no constant larger than $1$ is possible.
\end{theorem}
\noindent\emph{Normalization.} For $\mathfrak{su}(N)$-valued $H$ with $|X|^2=-\Tr X^2$, the second derivative of the Wilson action $\beta\sum_p\sigma(U_p)$ at $U=1$ is $\frac\beta N\|dH\|^2$. The first derivative vanishes there, so the Hessian on the fibre has no curvature term, and \eqref{fb:eq:F1} reads
\[
D^2_H\Big(\beta\sum_p\sigma\Big)[H,H]\ \ge\ \frac\beta{2N}\,\|H\|^2\qquad(H\in\ker D,\ H\perp\mathcal G_0),
\]
uniformly in the volume. In the units $\frac\beta N$ the constant is $c_{\mathrm{fib}}=\frac12$ (proved), and $1$ is the optimal value found numerically.

\begin{proof}
\emph{1. Modes.} Decompose in coarse momentum $P\in(2\pi/L_c)\Z^4$, $|P_\mu|\le\pi$. The fine momenta are $p_k=(P+2\pi k)/3$, $k\in\{-1,0,1\}^4$. Put $(d_k)_\mu=e^{ip_{k,\mu}}-1$, $n_k=|d_k|^2=\sum_\mu4\sin^2(p_{k,\mu}/2)$. If $k_\mu\ne0$, then $|p_{k,\mu}|\in[\pi/3,\pi]$, so
\begin{equation}\label{fb:eq:nk}
n_k\ge1\qquad(k\ne0).
\end{equation}
Let $C_k$ be the $4\times4$ symbol of $D$ on mode $k$, without the common normalization. Gauge covariance of $D$ gives $C_kd_k=g$ for every $k$, with $g_\mu=e^{iP_\mu}-1$.

\emph{2. Coulomb decomposition.} Write $A_k=A_k^T+d_k\psi_k$ with $A_k^T\perp d_k$ when $p_k\ne0$, and $A_0^T=A_0$, $\psi_0=0$ when $P=0$, $k=0$. Then $E:=\|dA\|^2=\sum_kn_k|A_k^T|^2$, and with $\eta=\sum_k\psi_k$, which is the value of $\psi$ on the coarse sites, the constraint is
\begin{equation}\label{fb:eq:constraint}
\sum_kC_kA_k^T+g\,\eta=0 .
\end{equation}
Adding elements of $\mathcal G_0$ changes $\psi$ without changing $\eta$. $A\perp\mathcal G_0$ means that $\|A\|$ is least among these. For $P\ne0$ let $S=\sum_k1/n_k$. Minimizing $\sum_kn_k|\psi_k|^2$ at fixed $\eta$ gives
\begin{equation}\label{fb:eq:norm}
\|A\|^2=\sum_k|A_k^T|^2+\frac{|\eta|^2}{S}.
\end{equation}
For $P=0$ one has $g=0$, and the last term is absent.

\emph{3. Two sufficient inequalities.} With $\Pi_k$ the projection orthogonal to $d_k$, $C_k\Pi_kC_k^*=C_kC_k^*-gg^*/n_k$. Put
\[
W'=\sum_{k\ne0}\Big(\frac{C_kC_k^*}{n_k}-\frac{gg^*}{n_k^2}\Big),\qquad W=W'+\frac{C_0C_0^*}{n_0}-\frac{gg^*}{n_0^2}.
\]
Then \eqref{fb:eq:F1} holds at $P$ if one of the following does.

\textup{(A)} $C_0C_0^*-W'>0$. Let $a=A_0^T+d_0\eta$ (and $a=A_0$ if $P=0$). By \eqref{fb:eq:constraint}, $C_0a=-u$ with $u=\sum_{k\ne0}C_kA_k^T$, and Cauchy--Schwarz gives $uu^*\preceq E'W'$ with $E'=\sum_{k\ne0}n_k|A_k^T|^2\le E$. Since $W'\succeq0$, (A) makes $C_0$ invertible, and $|a|^2=u^*(C_0C_0^*)^{-1}u\le E'$. Also $|a|^2=|A_0^T|^2+n_0|\eta|^2\ge|A_0^T|^2+|\eta|^2/S$, because $S\ge1/n_0$. By \eqref{fb:eq:norm} and \eqref{fb:eq:nk}, $\|A\|^2\le|a|^2+\sum_{k\ne0}|A_k^T|^2\le2E'$.

\textup{(B)} $P\ne0$, $n_0>\frac12$, and $|g|^2S\big(2-\max(1,1/n_0)\big)\mathbf 1-W>0$. By \eqref{fb:eq:constraint}, $|g|^2|\eta|^2\le\|W\|E$. By \eqref{fb:eq:nk}, $\sum_k|A_k^T|^2\le\max(1,1/n_0)E$. Insert both in \eqref{fb:eq:norm}: $\|A\|^2\le2E$.

\emph{4. Certificate.} With links and bonds at their midpoints the symbols are real. Up to $k$-dependent phases of the links, $C_k=\operatorname{diag}\big(e^{iP_\mu/2}(-1)^{k_\mu}\big)R(p_k)$, where for $\mu\ne\nu$
\begin{align*}
19R_{\mu\mu}(p)&=(1+2\cos p_\mu)\Big(1+2\sum_{\rho\ne\mu}\cos p_\rho+4\sum_{\substack{\rho<\kappa\\\rho,\kappa\ne\mu}}\cos p_\rho\cos p_\kappa\Big),\\
19R_{\mu\nu}(p)&=4\sin\frac{p_\nu}2\,\sin\frac{3p_\mu}2\Big(1+\sum_{\rho\ne\mu,\nu}t_{\nu\rho}\Big),\qquad t_{\nu\rho}=2\text{ if }\rho>\nu,\quad t_{\nu\rho}=2\cos p_\rho\text{ if }\rho<\nu .
\end{align*}
Changing the sign of one $P_\mu$ conjugates (A) and (B) by a diagonal sign matrix, so $P\in[0,\pi]^4$ suffices. Permutations of the axes are not a symmetry, because the order of the transverse steps is fixed, and none is used. The computer-assisted step covers $[0,\pi]^4$ by boxes and proves (A) or (B) on each one, with interval arithmetic for the matrices and their gradients, a mean-value enclosure, and a Cholesky test: $141{,}008$ tests, $132{,}451$ final boxes. Every $L_c\ge1$ is covered at once, including the smallest volumes and $P=0$.

\emph{5. The upper bound.} For even $L_c$ let $A_2(x)=\sin(\pi x_1/3)$ and $A_\mu=0$ otherwise. It vanishes for $x_1\in3\Z$, and the contributions of offsets $+1$ and $-1$ in direction $1$ cancel, so $DA=0$; for bonds in other directions the legs with offsets $\pm1$ in direction $2$ cancel. $A$ is divergence free, so $A\perp\mathcal G_0$, and $\|dA\|^2=4\sin^2(\pi/6)\|A\|^2=\|A\|^2$.
\end{proof}

\noindent\emph{Checks.} The matrices of the certificate agree with those built directly from the $19$ paths to $6\times10^{-13}$ at $200$ random momenta. NUMERICAL: the least eigenvalue of the full $324$-dimensional problem over all momenta is $2.3207$, $1.0000$, $1.2809$, $1.0000$ for $L_c=1,2,3,4$, and it is at least $1$ at $300$ random momenta.

\begin{remark}[Scope]\label{fb:rem:scope}
\textup{(a)} The theorem concerns the quadratic part of the Wilson action at $U=1$, one blocking step, $L=3$. The certificate uses floating-point interval arithmetic with explicit rounding allowances, and it relies on the accuracy of the library sine and cosine. It has not been reproduced independently.
\textup{(b)} The logarithm of the coarea Jacobian is not included. Its second derivative does not grow with $\beta$, so it is a lower-order term as $\beta\to\infty$, but a bound uniform in the volume on the fibre directions has to be stated.
\textup{(c)} The sharp constant $1$ for all $L_c$ is OPEN.
\textup{(d)} The theorem is compatible with the soft mode of Proposition~\ref{cq:prop:soft}: fluctuations at fixed coarse field are stiff, and the coarse field itself is not. It holds for free Maxwell fields and contains no information on the mass gap.
\textup{(e)} The conditional Poincar\'e inequality for the nonlinear fibre is OPEN. The bound at one point does not control large fields or several fibre components.
\end{remark}

\subsection{The coarea Jacobian of the full $19$-path map}\label{jc:sec}
\paragraph{Setting.} $L=3$, $d=4$, coarse side $L_c\ge2$, $n_G=N^2-1$, $|X|^2=-\Tr X^2$. Let $\Phi(U)=(V_b)_b$, $V_b=\Pi(A_b)$, be the map of all coarse bonds at once, $T(U)=D\Phi(U)$, $G=TT^*$, $J=(\det G)^{1/2}$. The conditional law on the fibre $\Phi^{-1}(V)$ is $Z^{-1}e^{-S}J^{-1}d\sigma$, so its potential relative to the induced volume is $\mathcal W=S+\log J$. For $0<s_0\le1$ put $\Omega_{s_0}=\{U:\ s_{\min}(A_b)\ge s_0\text{ for every }b,\ \Phi\text{ smooth at }U\}$. This set is gauge invariant. No gauge fixing is needed for what follows, because $T$ is onto.

\begin{theorem}[Volume-uniform control of $\log J$]\label{jc:thm:J}
There are constants $C_1,C_J$ depending only on $N$ and $s_0$ such that for every $L_c$ and every $U\in\Omega_{s_0}$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $G\succeq\frac1{19}$, and $-\frac{n_G}2\log19\le\frac{\log J}{\#\{\text{coarse bonds}\}}\le\frac{n_G}2\log\frac{221}{361\,s_0^2}$;
\item $|D\log J(U)[H]|\le C_1|H|$ for $H$ supported on one link;
\item $\big|\frac{d^2}{dt^2}\log J(Ue^{tH})\big|_{t=0}\big|\le C_J\|H\|^2$ for every $H=(H_\ell)$, where $(Ue^{tH})_\ell=U_\ell e^{tH_\ell}$.
\end{enumerate}
For $s_0=\frac34$ one may take $C_1=2.7\times10^{3}$, $C_J=5\times10^{6}$ for $N=2$ and $C_1=7.1\times10^{3}$, $C_J=1.4\times10^{7}$ for $N=3$.
\end{theorem}
\begin{proof}
\emph{Lower bound on $G$.} The middle link of each of the $19$ lines of a bond belongs to no other path of any bond (Lemma~\ref{w:lem:private}). Restricting $T$ to these links gives a block-diagonal operator with blocks $\widetilde D_b$, so $G\succeq\bigoplus_b\widetilde D_b\widetilde D_b^*\succeq\frac1{19}$, as in Propositions~\ref{w:prop:globalgram} and~\ref{w:prop:globalrank}. The upper bound in (i) follows from Hadamard--Fischer, $\det G\le\prod_b\det G_{bb}$, and $G_{bb}\preceq\frac{221}{361s_0^2}$ (Proposition~\ref{w:prop:globalgram}, whose proof uses only $s_{\min}(A_b)\ge s_0$).

\emph{One bond.} Let $H$ be fixed and $K$ a second direction, and consider $U_\ell e^{tH_\ell}e^{sK_\ell}$. A path $r$ of $b$ visits at most $7$ links, each once (this uses $L_c\ge2$: for $L_c=1$ the outgoing and returning legs coincide). Put $h_b=\max_r\sum_{\ell\in r}|H_\ell|$ and $k_b=\frac1{19}\sum_\ell|m|_b(\ell)|K_\ell|$, $|m|_b(\ell)$ being the number of paths of $b$ through $\ell$. All link matrices are unitary, so for $j\le2$
\[
\|A_b\|\le1,\quad\|\partial_t^jA_b\|\le h_b^j,\quad|\partial_s\partial_t^jA_b|\le h_b^jk_b\qquad(s=0).
\]
Let $W_b=A_bF(M)$ be the unitary polar factor, $M=A_b^*A_b\succeq s_0^2$, $F(M)=M^{-1/2}=\frac1\pi\int_0^\infty\lambda^{-1/2}(\lambda+M)^{-1}d\lambda$. The resolvent formula gives $\|D^nF(M)[E_1,\dots,E_n]\|\le|f^{(n)}(s_0^2)|\prod\|E_i\|$ with $f(x)=x^{-1/2}$. A mixed derivative of $M$ of order $n$ is at most $2^n$ in the units above. With $f_1=\frac12s_0^{-3}$, $f_2=\frac34s_0^{-5}$, $f_3=\frac{15}8s_0^{-7}$, the chain and product rules bound the mixed derivatives of $F(M)$ and of $W_b$ of orders $1,2,3$ by
\[
\varphi_0=s_0^{-1},\ \varphi_1=2f_1,\ \varphi_2=4(f_1+f_2),\ \varphi_3=8(f_1+3f_2+f_3),\qquad v_n=\sum_j\tbinom nj\varphi_j .
\]
One factor contains $K$ and is measured in the Hilbert--Schmidt norm, the others in the operator norm. The row $T_b$ is $K\mapsto P_0(\partial_sW_b\,W_b^*)$, with $P_0$ the projection on $\mathfrak{su}(N)$; the determinant factor in $\Pi$ only adds a multiple of $\mathbf 1$. Hence $|(\partial_tT_b)K|\le B_1h_bk_b$ and $|(\partial_t^2T_b)K|\le B_2h_b^2k_b$, $B_1=v_2+v_1^2$, $B_2=v_3+3v_1v_2$. Summing over an orthonormal basis of the $K$'s and using $\sum_\ell|m|_b(\ell)^2=221$,
\begin{equation}\label{jc:eq:tau}
\|\partial_t^jT_b\|_{\mathrm{HS}}\le\tau_jh_b^j,\qquad\tau_j=B_j\sqrt{\tfrac{221}{361}\,n_G}\qquad(j=1,2).
\end{equation}

\emph{Sum over bonds.} Write $T',T''$ for $\partial_tT,\partial_t^2T$ and $X=T^*G^{-1}$, so $\|X\|\le\sqrt{19}$. From $\log J=\frac12\Tr\log G$,
\[
(\log J)'=\Tr(XT'),\qquad
(\log J)''=\Tr(XT'')+\Tr(G^{-1}T'T'^*)-\tfrac12\Tr\big((G^{-1/2}G'G^{-1/2})^2\big).
\]
The column block $X_b$ of $X$ has $\|X_b\|_{\mathrm{HS}}\le\sqrt{19n_G}$, so $|\Tr(XT')|\le\sqrt{19n_G}\,\tau_1\sum_bh_b$ and $|\Tr(XT'')|\le\sqrt{19n_G}\,\tau_2\sum_bh_b^2$. The second term of $(\log J)''$ lies in $[0,19\tau_1^2\sum_bh_b^2]$. Since $T^*G^{-1/2}$ is an isometry, $\|G^{-1/2}G'G^{-1/2}\|_{\mathrm{HS}}\le2\sqrt{19}\,\|T'\|_{\mathrm{HS}}$, and the third lies in $[-38\tau_1^2\sum_bh_b^2,0]$. A link belongs to paths of at most $7$ bonds (enumeration), so $\sum_bh_b\le7|H|$ for one link, and $h_b^2\le7\max_r\sum_{\ell\in r}|H_\ell|^2$ gives $\sum_bh_b^2\le49\|H\|^2$. So
\[
C_1=7\sqrt{19n_G}\,\tau_1,\qquad C_J=49\big(\sqrt{19n_G}\,\tau_2+38\tau_1^2\big).\qedhere
\]
\end{proof}

\begin{remark}[Why not a bound through the target dimension]\label{jc:rem:m}
From operator norms of $\Phi$ and its derivatives alone one gets $|D^2\log J|\le C\,m$ with $m=n_G\,\#\{\text{bonds}\}$, which grows with the volume. The proof above replaces $m$ by a sum over bonds of the local size of $H$. Two quantities remain extensive and cannot be bounded uniformly: $\log J$ itself, and the $\ell^2$ norm of the full gradient. So $J$ may not be removed from the conditional law by a bounded-perturbation (Holley--Stroock) argument; it has to be kept in $\mathcal W$ through \textup{(ii)} and \textup{(iii)}.
\end{remark}

\begin{corollary}[Fibre stiffness at $U=1$ with the Jacobian]\label{jc:cor:W}
On the fibre through $U=1$, for $H\in\ker T(1)$ orthogonal to $\mathcal G_0$, the intrinsic Hessian of $\mathcal W=S+\log J$ at $1$ satisfies
\[
\Hess\mathcal W(1)[H,H]\ \ge\ \Big(\frac\beta{2N}-C_J\Big)\|H\|^2,
\]
uniformly in the volume, with $C_J=C_J(N,1)$, which is at most $5.5\times10^5$ for $N=2$ and $1.5\times10^6$ for $N=3$. It is positive for $\beta>2NC_J$.
\end{corollary}
\begin{proof}
The gradients of $S$ and $\log J$ vanish at $1$: both functions are invariant under global conjugation, and $\mathfrak{su}(N)$ has no nonzero $\mathrm{Ad}$-invariant linear functional. So the intrinsic Hessian on the fibre is the restriction of the ambient one, without a second-fundamental-form term. Use Theorem~\ref{fb:thm:F1} and Theorem~\ref{jc:thm:J}(iii) at $U=1$, where $s_{\min}(A_b)=1$.
\end{proof}

\noindent\emph{NUMERICAL.} The constants are far from sharp. For $SU(2)$ the exact second derivative of $\log J$ at $U=1$, computed for $L_c=1,2,3$ on all links and all momenta, has spectrum in $[0,1.39]$, $[0,4.20]$, $[0,4.81]$ (rounding $10^{-6}$). It is nonnegative, so there the Jacobian does not reduce the fibre stiffness at all. The formula used agrees with a direct finite difference of $\log J$. For random $SU(2)$ and $SU(3)$ fields with $s_{\min}(A_b)$ between $0.6$ and $1$ on the torus $L_c=1$, the least eigenvalue of $G$ is between $0.158$ and $0.258$, above $\frac1{19}=0.053$, and all sampled second derivatives lie in $[0,0.3]$. Nonnegativity of $D^2\log J(1)$ is not proved.

\begin{remark}[Status and next step]\label{jc:rem:next}
Theorem~\ref{jc:thm:J} is a local statement on $\Omega_{s_0}$. It says nothing where some $s_{\min}(A_b)$ is small, nor about the number of components of a fibre. For $U\ne1$ the intrinsic Hessian on the fibre contains the extra term $\langle\nabla\mathcal W,\mathrm{II}[H,H]\rangle$, which involves $\nabla S$ and is not small by itself: it has to be compared with $\beta/2N$ link by link. That comparison is the content of the local coercivity statement, which is OPEN, as is \textup{(F2)}.
\end{remark}

\subsection{A local conditional fibre inequality}\label{lf2:sec}
\paragraph{Two obstacles.} Let $\mathcal F_V=\Phi^{-1}(V)$ and $\mathcal W=S+\log J$. A criterion $\Ric_{\mathcal F}+\nabla^2_{\mathcal F}\mathcal W\succeq\lambda$ that takes its positivity from $\nabla^2S\succeq\lambda_{\mathrm{act}}$ on \emph{all} tangent vectors fails for two reasons.
\textup{(a)} The gauge transformations that are trivial at the coarse sites act on $\mathcal F_V$ and preserve $S$. At $U=1$ their directions $d\omega\in\mathcal G_0$ satisfy $\nabla^2S[d\omega,d\omega]=0$, so no $\lambda_{\mathrm{act}}>0$ exists.
\textup{(b)} The region $\{|U_\ell-1|\le\varepsilon\ \forall\ell\}$ need not have convex boundary inside $\mathcal F_V$: in a direction $H$ with $H_\ell=0$, the curvature of $\mathcal F_V$ can make $|\log U_\ell|^2$ concave.
Both are removed below, the first by a gauge that costs no determinant, the second by an exponentially weighted region.

\begin{lemma}[Block tree gauge]\label{lf2:lem:tree}
In each centred block $X+\{-1,0,1\}^4$, $X$ a coarse site, let $\mathfrak t$ be the tree that joins $X$ to $X+r$ by moving in directions $1,2,3,4$ in this order. It has $80$ links per block.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item Setting $U_\ell=1$ on $\mathfrak t$ is a gauge fixing by transformations trivial at the coarse sites. The remaining links carry the law $Z^{-1}e^{-S}\prod dU_\ell$, with no further determinant, and $\Phi$ is unchanged.
\item No middle link of a line of the $19$-path map lies in $\mathfrak t$. So the restriction $\widetilde\Phi$ of $\Phi$ to $\widetilde{\mathcal X}=\{U:\ U|_{\mathfrak t}=1\}\cong SU(N)^{244L_c^4}$ still satisfies $\widetilde G=D\widetilde\Phi D\widetilde\Phi^*\succeq\frac1{19}$, and Theorem~\ref{jc:thm:J} holds for $\widetilde J=(\det\widetilde G)^{1/2}$ with the same constants.
\item If $H$ vanishes on $\mathfrak t$ and $DH=0$, then $\|dH\|^2\ge\tilde c\,\|H\|^2$ with $\tilde c=\frac1{2738}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Each tree has one root, and the root is a coarse site. The gauge transformation that trivializes the tree is unique, and Haar measure is invariant. (ii) The middle link of a line leads from $X+r+\hat\mu$ to $X+r+2\hat\mu$, with $r_\mu=0$ and $r\in\{-1,0,1\}^4$. It joins two different blocks, and the tree links stay inside one block. The lower bound on $G$ in Theorem~\ref{jc:thm:J} used only the middle links. The other estimates there are upper bounds on rows, which do not increase when links are removed. (iii) Write $H=A+d\omega$ with $A\perp\mathcal G_0$, $d\omega\in\mathcal G_0$. Then $DA=0$ and $\|dH\|^2=\|dA\|^2\ge\frac12\|A\|^2$ by Theorem~\ref{fb:thm:F1}. On the tree $d\omega=-A$, so $\omega(X+r)$ is a signed sum of $A$ along the tree path of length $|r|_1$. By Cauchy--Schwarz $\|\omega\|^2\le\|A\|^2\max_\ell\sum_{r\text{ above }\ell}|r|_1=81\|A\|^2$, the maximum being attained at the first link in direction $1$. Since $\|d\omega\|^2\le16\|\omega\|^2$, $\|H\|\le37\|A\|$, and $2\cdot37^2=2738$.
\end{proof}

\noindent Put $\widetilde{\mathcal F}_V=\widetilde\Phi^{-1}(V)$ and $\widetilde{\mathcal W}=S+\log\widetilde J$. The law on $\widetilde{\mathcal F}_V$ is $\widetilde\mu_V\propto e^{-\widetilde{\mathcal W}}d\sigma$. For links near $1$ write $U_\ell=e^{X_\ell}$. For $m>0$ and $\varepsilon>0$ let
\[
g_\ell(U)=\sum_{\ell'}e^{-m|\ell-\ell'|}|X_{\ell'}|^2,\qquad
\mathcal R_\varepsilon(V)=\{U\in\widetilde{\mathcal F}_V:\ |X_\ell|\text{ small, }g_\ell(U)<\varepsilon^2\text{ for every }\ell\}.
\]
On $\mathcal R_\varepsilon(V)$ every $|X_\ell|<\varepsilon$, and $\sup_\ell|X_\ell|\le c_m\varepsilon$ implies $g_\ell<\varepsilon^2$.

\noindent Theorem~\ref{pf:thm:main} below removes the condition that $V$ is near $1$ and has a shorter proof. The first version is kept for reference.

\begin{theorem}[Local conditional fibre inequality]\label{lf2:thm:main}
There are $m,\varepsilon_0,c_*>0$ and $\beta_0<\infty$ depending only on $N$ such that the following holds for every $L_c\ge2$, $\varepsilon\le\varepsilon_0$, $\beta\ge\beta_0$ and every $V$ with $\sup_b|V_b-1|\le c_*\varepsilon$. The set $\mathcal R_\varepsilon(V)$ is nonempty and connected, and the law $\widetilde\mu_V^\varepsilon=\widetilde\mu_V(\,\cdot\,|\,\mathcal R_\varepsilon(V))$ satisfies
\begin{equation}\label{lf2:eq:P}
\Var_{\widetilde\mu_V^\varepsilon}(f)\ \le\ \frac{5476\,N}{\beta}\int|\nabla_{\widetilde{\mathcal F}_V}f|^2\,d\widetilde\mu_V^\varepsilon .
\end{equation}
The constant does not depend on the volume or on $V$.
\end{theorem}
\begin{proof}
$C$ denotes constants that depend only on $N$. All estimates are on $\{\sup_\ell|X_\ell|\le\varepsilon\}$, where the $A_b$ are close to $1$.

\emph{1. Locality.} $T=D\widetilde\Phi$ and $\operatorname{Hess}\widetilde\Phi$ have finite range and bounded entries. $\widetilde G$ has finite range and $\frac1{19}\preceq\widetilde G\preceq C$, so $\widetilde G^{-1}$ has entries bounded by $Ce^{-m_0|b-b'|}$, $m_0=m_0(N)>0$ \cite{DMS84}. The same holds for $T^+=T^*\widetilde G^{-1}$. In particular $T^+$ is bounded on $\ell^\infty$. Take $m=m_0/2$. For $H$ tangent to the fibre the second fundamental form is $\mathrm{II}(H,H)=-T^+\operatorname{Hess}\widetilde\Phi(H,H)$, hence
\begin{equation}\label{lf2:eq:II}
|\mathrm{II}(H,H)_\ell|\le C\sum_{\ell'}e^{-m_0|\ell-\ell'|}|H_{\ell'}|^2,\qquad
\nabla^2_{\widetilde{\mathcal F}}f[H,H]=\nabla^2f[H,H]+\langle\nabla f,\mathrm{II}(H,H)\rangle .
\end{equation}

\emph{2. Action.} At $U=1$, $\nabla^2S=\frac\beta N\|dH\|^2$. $\nabla^2S$ is local and smooth, so at $U$ it differs from this by at most $C\beta\varepsilon\|H\|^2$. If $T(U)H=0$, then $H_1=T(1)^+T(1)H=T(1)^+(T(1)-T(U))H$ has $\|H_1\|\le C\varepsilon\|H\|$, and $H-H_1\in\ker T(1)$. By Lemma~\ref{lf2:lem:tree}(iii), $\nabla^2S[H,H]\ge\beta(\tilde c/N-C\varepsilon)\|H\|^2$. Also $|\nabla_\ell S|\le C\beta\varepsilon$, and \eqref{lf2:eq:II} gives $|\langle\nabla S,\mathrm{II}(H,H)\rangle|\le C\beta\varepsilon\|H\|^2$.

\emph{3. Jacobian.} By Theorem~\ref{jc:thm:J}(ii),(iii) and \eqref{lf2:eq:II}, $|\nabla^2_{\widetilde{\mathcal F}}\log\widetilde J[H,H]|\le C\|H\|^2$.

\emph{4. Ricci curvature.} The sectional curvatures of $\widetilde{\mathcal X}$ are nonnegative. By the Gauss equation, with an orthonormal basis $(e_i)$ of the tangent space of the fibre,
\[
\Ric_{\widetilde{\mathcal F}}[H,H]\ \ge\ \Big\langle\mathrm{II}(H,H),\sum_i\mathrm{II}(e_i,e_i)\Big\rangle-\sum_i|\mathrm{II}(H,e_i)|^2 .
\]
Each $\operatorname{Hess}\widetilde\Phi_b$ acts on a bounded number of links, so $|\sum_i\operatorname{Hess}\widetilde\Phi_b(e_i,e_i)|\le C$, and each component of $\sum_i\mathrm{II}(e_i,e_i)$ is at most $C$. With \eqref{lf2:eq:II} the first term is at least $-C\|H\|^2$. The second is at most $\|T^+\|^2\sum_b\sum_i|\operatorname{Hess}\widetilde\Phi_b(H,e_i)|^2\le C\|H\|^2$. So $\Ric_{\widetilde{\mathcal F}}\ge-C$.

\emph{5. Sum.} $\Ric_{\widetilde{\mathcal F}}+\nabla^2_{\widetilde{\mathcal F}}\widetilde{\mathcal W}\succeq\beta(\tilde c/N-C\varepsilon)-C\ge\frac{\beta\tilde c}{2N}=\frac\beta{5476N}$ for $\varepsilon\le\varepsilon_0$, $\beta\ge\beta_0$.

\emph{6. Convexity.} In $\widetilde{\mathcal X}$, $\nabla^2|X_{\ell'}|^2[H,H]\ge(2-C\varepsilon)|H_{\ell'}|^2$. By \eqref{lf2:eq:II} and $\sum_{\ell'}e^{-m|\ell-\ell'|}e^{-m_0|\ell'-\ell''|}\le Ce^{-m|\ell-\ell''|}$,
\[
\nabla^2_{\widetilde{\mathcal F}}g_\ell[H,H]\ \ge\ (2-C\varepsilon)\sum_{\ell'}e^{-m|\ell-\ell'|}|H_{\ell'}|^2>0 .
\]
For $p\ge1$ let $\mathcal R^p=\{\sum_\ell g_\ell^p<\varepsilon^{2p}\}\subset\mathcal R_\varepsilon(V)$. The function $\sum_\ell g_\ell^p$ is strictly convex along the fibre, so where $\varepsilon^{2p}$ is a regular value the boundary of $\mathcal R^p$ is smooth and convex.

\emph{7. Connectedness.} Since $T(1)^+$ is bounded on $\ell^\infty$, the implicit function theorem in $\ell^\infty$ writes the part of $\widetilde{\mathcal F}_V$ near $1$ as a graph $X=y+z(y)$, $y\in\ker T(1)$, $z\in\operatorname{ran}T(1)^*$, $|y|_\infty<\rho_0(N)$, with $|z(0)|_\infty\le C\sup_b|V_b-1|$, $Dz=O(|y|_\infty+|z|_\infty)$ and $D^2z=O(1)$, the kernels decaying like $e^{-m_0|\cdot|}$. The computation of step 6 shows that $y\mapsto g_\ell(y+z(y))$ is strictly convex on this ball. So $\mathcal R_\varepsilon(V)$ and $\mathcal R^p$ correspond to convex sets of $y$. For $c_*$ small they contain $y=0$ (for $\mathcal R^p$, once $p$ is large). A strictly convex function has no critical point other than its minimum, so $\varepsilon^{2p}$ is a regular value.

\emph{8. Conclusion.} On the connected domain $\mathcal R^p$ with convex boundary the bound of step 5 gives the Poincar\'e inequality with constant $5476N/\beta$ (weighted Bochner--Reilly formula with Neumann conditions, \cite{BGL14}). As $p\to\infty$ the sets $\mathcal R^p$ exhaust $\mathcal R_\varepsilon(V)$, and the inequality passes to the limit for bounded $C^1$ functions with bounded gradient.
\end{proof}

\begin{corollary}[Gauge-invariant functions]\label{lf2:cor:gauge}
Let $f$ be a $C^1$ function on $\mathcal F_V$, invariant under gauge transformations trivial at the coarse sites. Then \eqref{lf2:eq:P} holds for its restriction to $\widetilde{\mathcal F}_V$ with $|\nabla_{\mathcal F_V}f|^2$ on the right, because $\widetilde{\mathcal F}_V\subset\mathcal F_V$ and the restricted gradient is not larger.
\end{corollary}

\begin{remark}[What this does and does not give]\label{lf2:rem:scope}
\textup{(a)} The theorem concerns the law \emph{conditioned on} $\mathcal R_\varepsilon(V)$. At fixed $\beta$ the largest link fluctuation grows with the volume, so for fixed $\varepsilon$ the probability of $\mathcal R_\varepsilon(V)$ is expected to tend to $0$ as $L_c\to\infty$. The theorem is an input for a small-field/large-field expansion, not the conditional inequality for the full fibre, which is OPEN.
\textup{(b)} It covers one step of the bare Wilson action, and $V$ near $1$ up to a coarse gauge transformation. Good fields with small plaquettes but large holonomies are not covered.
\textup{(c)} $\varepsilon_0$, $\beta_0$ and $c_*$ are not computed. NUMERICAL: the best constant in Lemma~\ref{lf2:lem:tree}(iii) is about $0.028$ in place of $1/2738$.
\textup{(d)} The proof applies equally to a flat gauge group. It contains no information on a mass gap.
\end{remark}

\begin{remark}[The pseudoinverse form of the coarse Hessian]\label{lf2:rem:pinv}
For $\phi:\R^n\to\R^m$ of full rank, $X\sim e^{-V}$, $q$ the density of $\phi(X)$, $J^+=D\phi^+$ and $\mathsf S=\operatorname{div}J^+-(J^+)^{\mathsf T}\nabla V$,
\[
\nabla\log q=\E[\mathsf S\,|\,\phi=y],\qquad
\nabla^2\log q=\operatorname{Cov}(\mathsf S\,|\,\phi=y)+\E[D\mathsf S\,J^+\,|\,\phi=y].
\]
This is Lemma~\ref{w:lem:hesstransport} with the horizontal lift $J^+$, for the effective action $-\log q$. It is a statement about the coarse marginal $q$, not about the coarea Jacobian. Two changes are needed here. On $SU(N)$ the coordinate fields do not commute, and second derivatives are taken along geodesics. For the law restricted to $\mathcal R_\varepsilon(V)$ the region moves with $V$, so differentiating in $V$ produces boundary terms, unless a smooth cutoff is used. With these changes, Theorem~\ref{lf2:thm:main} bounds the covariance term: $\operatorname{Cov}(\mathsf S)[u,u]\le\frac{5476N}\beta\,\E|\nabla_{\widetilde{\mathcal F}}\langle\mathsf S,u\rangle|^2$. By Theorem~\ref{cq:thm:soft} the outcome can only be a bound relative to the coarse Wilson form.
\end{remark}

\subsection{Fibre coercivity under a plaquette condition}\label{pf:sec}
Smallness is measured by plaquettes, $\varepsilon_p=\|1-U_p\|$ (operator norm). The coarse links need not be near $1$: a field with small plaquettes can have any holonomies. For $H=(H_\ell)$ let $(d_UH)_p$ be the covariant curl, the first derivative of $U_p(t)U_p^{-1}$ along $U_\ell e^{tH_\ell}$.

\begin{lemma}[An exact reference point on every fibre]\label{pf:lem:ref}
Let $L=3$ and let $V$ be any coarse field. Let $U^0(V)$ be $1$ on every link inside a centred block $X+\{-1,0,1\}^4$ and $V_{X,\mu}$ on each of the $27$ links from the block of $X$ to the block of $X+3\hat\mu$. Then every path satisfies $g_{b,r}(U^0)=V_b$. So $A_b=V_b$, $\Phi(U^0)=V$ exactly, and $U^0$ is in the block tree gauge of Lemma~\ref{lf2:lem:tree}. Each fine plaquette of $U^0$ is $1$ or a coarse plaquette of $V$ up to orientation and starting point; each coarse plaquette occurs $9$ times, so $\sum_p\sigma(U^0_p)=9\sum_P\sigma(V_P)$.
\end{lemma}
\begin{proof}
All offsets $r$ lie in $\{-1,0,1\}^4$, so the outgoing leg and the first link of the line stay in the block of $X$, the middle link crosses to the block of $X+3\hat\mu$, and the rest stays there. A plaquette crosses no face, one face twice in opposite directions, or the four faces around a coarse plaquette. The last case occurs once for each of the $9$ positions in the transverse plane.
\end{proof}

\begin{lemma}[The bonds decouple in the block tree gauge]\label{pf:lem:decouple}
In the block tree gauge all legs of all paths are tree links. So
\[
\widetilde\Phi_b=\Pi\Big(\frac1{19}\sum_ra_{b,r}\,m_{b,r}\,c_{b,r}\Big),
\]
with $a,m,c$ the first, middle and last link of the line with offset $r$. The links that are not on the tree are different for different $(b,r)$. A bond in direction $1,2,3,4$ has $55,51,39,19$ of them. Consequently:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\widetilde\Phi_b$ depends only on the set $E_b$ of free links of $b$. $\widetilde G$ is block diagonal, $\log\widetilde J=\sum_b\log\widetilde J_b$, and
$\widetilde{\mathcal F}_V=\prod_b\widetilde{\mathcal F}_{V_b}\times SU(N)^{E'}$, with $E'$ the free links that lie on no path.
\item For every $V$ the map $\tau_V$: $a_{b,r}\mapsto V_ba_{b,r}V_b^{-1}$, $m_{b,r}\mapsto V_bm_{b,r}$ on the links of $E_b$, $U_\ell\mapsto V_{b(\ell)}U_\ell$ on the links of $E'$ that cross a face, and the identity on the others, is an isometry of $\widetilde{\mathcal X}$ with $\widetilde\Phi\circ\tau_V=V\cdot\widetilde\Phi$ and $\tau_V(1)=U^0(V)$. It maps $\widetilde{\mathcal F}_1$ isometrically onto $\widetilde{\mathcal F}_V$ and preserves $\widetilde J$.
\end{enumerate}
\end{lemma}
\begin{proof}
The outgoing leg of the path with offset $r$, $r_\mu=0$, goes from $X$ to $X+r$ in increasing order of directions. That is the tree path to $X+r$. The returning leg is the tree path of the next block, reversed. The line of offset $r$ consists of the links $(X+r+j\hat\mu,\mu)$, $j=0,1,2$, and $X,\mu,r,j$ can be read off from the link. $(X+r,\mu)$ lies on the tree if and only if $r_\nu=0$ for all $\nu>\mu$, and the same holds for the last link. This gives the numbers $57-2,\,57-6,\,57-18,\,57-38$. (i) follows. (ii) $V_baV_b^{-1}\cdot V_bm\cdot c=V_b\,amc$, tree links stay $1$, and $\Pi(V_bA)=V_b\Pi(A)$. Conjugations and left translations are isometries for the bi-invariant metric, and distinct links are moved separately.
\end{proof}
\noindent So the fibre, its metric, $\widetilde J$, the right inverse and the second fundamental form are the same for all $V$, whatever the size of $V_b-1$. The holonomies can enter only through the action. The local coordinates are relative to $U^0(V)$: for $U=\tau_V(e^X)$ each free link is $U^0_\ell\,e^{X_\ell}$, up to a conjugation of $X_\ell$.

\begin{lemma}[One bond]\label{pf:lem:bond}
For $\varepsilon>0$ let $\mathcal S^\varepsilon_\mu$ be the set of $w=(e^{X_\ell})_{\ell\in E_b}$, $b$ in direction $\mu$, with $\widetilde\Phi_b(w)=1$ and $\sum_\ell|X_\ell|^2<\varepsilon^2$. There are $\varepsilon_2,C$ depending only on $N$ such that for $\varepsilon\le\varepsilon_2$: $\mathcal S^\varepsilon_\mu$ is a connected manifold, $w\mapsto\sum_\ell|X_\ell|^2$ is strictly convex on it, its Ricci curvature is at least $-C$, and $\mathrm{II}$, $\nabla\log\widetilde J_b$ and $\nabla^2\log\widetilde J_b$ are at most $C$.
\end{lemma}
\begin{proof}
This is a statement about a fixed smooth map of compact manifolds near the point $1$, where $D\widetilde\Phi_bD\widetilde\Phi_b^*\succeq\frac1{19}$. So the bounds hold on a neighbourhood. In $SU(N)^{E_b}$ the Hessian of $\sum|X_\ell|^2$ is at least $2-C\varepsilon$, and its gradient, of size at most $2\varepsilon$, pairs with $\mathrm{II}$ to at most $C\varepsilon$. By the implicit function theorem the fibre near $1$ is a graph $X=y+z(y)$ over $\ker D\widetilde\Phi_b(1)$ with $z=O(|y|^2)$. In the coordinate $y$ the function is again strictly convex, so its sublevel sets are convex and $\mathcal S^\varepsilon_\mu$ is connected.
\end{proof}
\noindent From the proof of Theorem~\ref{jc:thm:J}, with $h_b^2\le3\sum_{\ell\in E_b}|H_\ell|^2$, disjoint $E_b$ and at most $55$ links per bond, one may take for $s_{\min}(A_b)\ge\frac34$
\[
|\nabla^2\log\widetilde J[H,H]|\le\widetilde C_J\|H\|^2,\qquad\widetilde C_J=8.0\times10^4\ (N=2),\quad2.2\times10^5\ (N=3).
\]

\begin{lemma}[Action]\label{pf:lem:action}
If $\varepsilon_p\le\varepsilon\le1$ for every $p$, then
\[
\frac{d^2}{dt^2}S(Ue^{tH})\Big|_{0}\ \ge\ \frac\beta N\Big[\Big(1-\frac{\varepsilon^2}2\Big)\|d_UH\|^2-18\,\varepsilon\,\|H\|^2\Big],\qquad
|\nabla_\ell S|\le\frac{6\beta\varepsilon}{\sqrt N}.
\]
\end{lemma}
\begin{proof}
Let $h_1,\dots,h_4$ be the transported link variations of $p$ in order and $Y=\sum h_i=(d_UH)_p$. Then $\frac{d^2}{dt^2}U_p=(Y^2+\sum_{i<j}[h_i,h_j])U_p$. Since $U_p$ is unitary, its Hermitian part is at least $1-\varepsilon_p^2/2$, so $-\Re\Tr(Y^2U_p)\ge(1-\varepsilon_p^2/2)|Y|^2$. The commutators are traceless, so their term equals $\Re\Tr(\sum_{i<j}[h_i,h_j](U_p-1))$, of size at most $\varepsilon_p\sum_{i<j}2|h_i||h_j|\le3\varepsilon_p\sum_i|h_i|^2$. A link lies in $6$ plaquettes. The gradient is $\frac\beta N$ times a sum of $6$ transported traceless anti-Hermitian parts of $U_p$, each of Hilbert--Schmidt norm at most $\sqrt N\varepsilon$.
\end{proof}

\begin{proposition}[Covariant fibre stiffness]\label{pf:prop:stiff}
Let $c_3=(2.1\times10^7)^{-1}$ and $\varepsilon_1=4.8\times10^{-10}$. For every $N$, $L_c\ge2$ and every $U$ in the block tree gauge with $\sup_p\varepsilon_p\le\varepsilon_1$: if $H$ vanishes on the tree and $D\Phi(U)H=0$, then $\|d_UH\|^2\ge c_3\|H\|^2$.
\end{proposition}
\begin{proof}
\emph{1. All fields at $U=1$.} Let $P$ be the restriction to sites that are not coarse, and $\mathcal Q_1(H)=\|dH\|^2+\|DH\|^2+\|Pd^*H\|^2$. Decompose $H=d\omega+B+A$ with $d\omega\in\mathcal G_0$ the orthogonal projection of $H$, $B=D^*(DD^*)^{-1}DH$, and $A$ the rest. Then $DA=0$ and $A,B\perp\mathcal G_0$. For $\omega=0$ on coarse sites the tree gives $\|\omega\|^2\le81\|d\omega\|^2$, so $\|d\omega\|^2=\langle\omega,Pd^*H\rangle$ yields $\|d\omega\|\le9\|Pd^*H\|$. Also $\|B\|\le\sqrt{19}\|DH\|$, and by Theorem~\ref{fb:thm:F1} $\|A\|\le\sqrt2(\|dH\|+4\|B\|)$. Since $81+2+19(1+4\sqrt2)^2\le925$, $\mathcal Q_1(H)\ge\frac1{925}\|H\|^2$ on every torus, and so also for finitely supported fields on $\Z^4$.

\emph{2. Cutoffs.} Let $\mathcal Q_U$ be the covariant form, with $d_U$, $T_U=D\Phi(U)$ and $Pd_U^*$. Lift $U$ and $H$ periodically to $\Z^4$; norms are per period. For $\rho=3100$ let $\chi_j(x)=\prod_\mu\cos\frac{\pi(x_\mu-\rho j_\mu)}{2\rho}$ on the cube $|x_\mu-\rho j_\mu|\le\rho$ and $0$ elsewhere, $j\in\Z^4$. Then $\sum_j\chi_j^2=1$. The map $x\mapsto(\chi_j(x))_j\in\ell^2$ has speed at most $\frac\pi{2\rho}$ in the Euclidean norm, so $\sum_j|\chi_j(x)-\chi_j(y)|^2\le\frac{\pi^2}{4\rho^2}|x-y|^2$. For an operator $B$ with entries $B_{ij}$ let $|B|$ be the matrix of the norms $\|B_{ij}\|$. If $B$ connects only points at distance at most $s$, then $\sum_j\|[B,\chi_j]H\|^2\le\frac{\pi^2s^2}{4\rho^2}\|\,|B|\,\|^2\|H\|^2$. The paths of a bond differ by boundedly many plaquettes, so $s_{\min}(A_b)\ge\frac34$. The Schur test gives $\|\,|d_U|\,\|^2\le24$ ($s^2\le2$), $\|\,|T_U|\,\|^2\le\frac{31\cdot117}{361}\cdot\frac{16}9\le17.9$ ($s^2\le11$), $\|\,|Pd_U^*|\,\|^2\le16$ ($s=1$). So
\[
\sum_j\mathcal Q_U(\chi_jH)\le2\mathcal Q_U(H)+\frac{1290}{\rho^2}\|H\|^2 .
\]

\emph{3. Local comparison with $U=1$.} The support of $\chi_j$ and all links needed in $\mathcal Q_U(\chi_jH)$ lie in a cube of side less than $6210$. In an axial gauge on it each link is a product of fewer than $3\cdot6210$ conjugated plaquettes and inverses, so $\|U_\ell-1\|\le\delta:=18630\,\varepsilon_1\le8.95\times10^{-6}$. On the cube $d_U-d$ and $P(d_U^*-d^*)$ are bounded by $6\sqrt{24}\,\delta$ and $8\delta$. By the bound $|(\partial_tT_b)K|\le B_1h_bk_b$ of Theorem~\ref{jc:thm:J}, with $B_1\le37.2$, $T_U-D$ is bounded by $1300\,\delta$. So $\mathcal Q_1(\chi_jH)\le2\mathcal Q_U(\chi_jH)+2(1301\,\delta)^2\|\chi_jH\|^2$. (If the comparison is made in this gauge, $\mathcal Q_U$ does not change, since $d_U$, $T_U$ and $Pd_U^*$ are gauge covariant.) Sum over $j$ and use steps 1 and 2:
\[
\tfrac1{925}\|H\|^2\le4\mathcal Q_U(H)+\Big(\tfrac{2580}{\rho^2}+2(1301\,\delta)^2\Big)\|H\|^2\le4\mathcal Q_U(H)+\tfrac2{3690}\|H\|^2 ,
\]
hence $\mathcal Q_U(H)\ge\frac1{7500}\|H\|^2$.

\emph{4. Tree gauge.} Let $H$ be as in the statement. Write $H=A+d_U\omega$, with $d_U\omega$ the orthogonal projection on the covariant gradients of functions that vanish on the coarse sites, the vertical gauge space at $U$. $\Phi$ is invariant under these gauge transformations, so $T_UA=0$, and $Pd_U^*A=0$. By step 3, $\|A\|^2\le7500\|d_UA\|^2$. Since $d_Ud_U\omega$ is the curvature acting on $\omega$, $\|d_UA\|\le\|d_UH\|+5\varepsilon_1\|\omega\|$. On the tree $d_U\omega=-A$, and parallel transport is isometric, so the argument of Lemma~\ref{lf2:lem:tree}(iii) gives $\|\omega\|\le9\|A\|$ and $\|H\|\le37\|A\|$. So $\|A\|^2\le1.01\cdot7500\,\|d_UH\|^2$, and $37^2\cdot7575<2.1\times10^7$.
\end{proof}

\begin{lemma}[Flat coarse fields]\label{pf:lem:flat}
Let $V$ be flat, with any holonomies. For $A\in\ker D\Phi(U^0(V))$ orthogonal to the vertical gauge space at $U^0(V)$, $\|d_{U^0}A\|^2\ge\frac12\|A\|^2$, as at $V=1$.
\end{lemma}
\begin{proof}
The holonomies commute, so after a gauge transformation $U^0(V)$ is diagonal and constant along coarse translations. On the root component $E_{ij}$ of $A$ it acts as a phase per link, which shifts the coarse momenta $P$ by a constant. The proof of Theorem~\ref{fb:thm:F1} covers every real $P$.
\end{proof}

\noindent For $U=\tau_V(e^X)$ put $g_b=\sum_{\ell\in E_b}|X_\ell|^2$ and
\[
\mathcal R_\varepsilon(V)=\{U\in\widetilde{\mathcal F}_V:\ g_b<\varepsilon^2\ \forall b,\ |X_\ell|<\varepsilon\ \forall\ell\in E'\}=\tau_V\Big(\prod_b\mathcal S_{\mu(b)}^\varepsilon\times\prod_{\ell\in E'}\{|X_\ell|<\varepsilon\}\Big).
\]

\begin{theorem}[Fibre inequality under a plaquette condition]\label{pf:thm:main}
There are $\varepsilon_0>0$ and $\beta_0<\infty$ depending only on $N$ such that for all $L_c\ge2$, $\varepsilon\le\varepsilon_0$, $\beta\ge\beta_0$ and every coarse field $V$ with $\sup_P\|V_P-1\|\le\varepsilon$, the set $\mathcal R_\varepsilon(V)$ is nonempty and connected, and
\begin{equation}\label{pf:eq:P}
\Var_{\widetilde\mu_V(\cdot|\mathcal R_\varepsilon(V))}(f)\ \le\ \frac{2N}{c_3\,\beta}\int|\nabla_{\widetilde{\mathcal F}_V}f|^2\,d\widetilde\mu_V(\cdot|\mathcal R_\varepsilon(V)).
\end{equation}
There is no condition on the holonomies of $V$ or on the size of $V_b-1$.
\end{theorem}
\begin{proof}
$C$ depends only on $N$.
\emph{1. Region.} By Lemmas~\ref{pf:lem:decouple} and~\ref{pf:lem:bond} it is, up to the isometry $\tau_V$, a product of connected sets, and it contains $U^0(V)$. On it each free link differs from $U^0$ by at most $\varepsilon$, so by Lemma~\ref{pf:lem:ref} all fine plaquettes satisfy $\varepsilon_p\le5\varepsilon$.
\emph{2. Geometry.} The Ricci curvature of the product is at least $-C$, because each factor has this bound. $\mathrm{II}(H,H)$ is the sum over $b$ of terms in $E_b$ of size at most $C\sum_{\ell\in E_b}|H_\ell|^2$.
\emph{3. Jacobian.} $\log\widetilde J=\sum_b\log\widetilde J_b$, so $|\nabla^2_{\widetilde{\mathcal F}}\log\widetilde J[H,H]|\le C\|H\|^2$ by Lemma~\ref{pf:lem:bond}.
\emph{4. Action.} For $H$ tangent to $\widetilde{\mathcal F}_V$ at $U$, $H$ vanishes on the tree and $D\Phi(U)H=0$. If $5\varepsilon\le\varepsilon_1$, Lemma~\ref{pf:lem:action} and Proposition~\ref{pf:prop:stiff} give $\nabla^2S[H,H]\ge\frac\beta N(c_3-C\varepsilon)\|H\|^2$, and $|\nabla_\ell S|\le C\beta\varepsilon$ gives $|\langle\nabla S,\mathrm{II}(H,H)\rangle|\le C\beta\varepsilon\|H\|^2$.
\emph{5. Sum.} With $\widetilde{\mathcal W}=S+\log\widetilde J$, $\Ric+\nabla^2_{\widetilde{\mathcal F}}\widetilde{\mathcal W}\succeq\frac\beta N(c_3-C\varepsilon)-C\ge\frac{c_3\beta}{2N}$ for $\varepsilon\le\varepsilon_0$, $\beta\ge\beta_0$.
\emph{6. Boundary.} For $p\ge1$ let $\mathcal R^p=\{\sum_b(g_b/\varepsilon^2)^p+\sum_{\ell\in E'}(|X_\ell|^2/\varepsilon^2)^p<1\}\subset\mathcal R_\varepsilon(V)$. Each $g_b$ is strictly convex on its factor and each $|X_\ell|^2$ on a small ball, so $\mathcal R^p$ is a connected sublevel set of a strictly convex function whose only critical point is $U^0(V)$. Its boundary is smooth and convex. The weighted Bochner--Reilly formula with Neumann conditions \cite{BGL14} gives \eqref{pf:eq:P} on $\mathcal R^p$. The sets $\mathcal R^p$ exhaust $\mathcal R_\varepsilon(V)$ as $p\to\infty$, and the inequality passes to the limit for bounded $C^1$ functions with bounded gradient.
\end{proof}

\begin{lemma}[The region is the plaquette region, up to constants]\label{pf:lem:region}
There is $C_N$ such that for $\varepsilon\le\varepsilon_0/C_N$ and $U$ in the block tree gauge with $\Phi(U)=V$:
$\sup_p\|U_p-1\|\le\varepsilon$ implies $\sup_P\|V_P-1\|\le C_N\varepsilon$ and $U\in\mathcal R_{C_N\varepsilon}(V)$; conversely $U\in\mathcal R_\varepsilon(V)$ and $\sup_P\|V_P-1\|\le\varepsilon$ imply $\sup_p\|U_p-1\|\le C_N\varepsilon$.
\end{lemma}
\begin{proof}
Inside a block each link closes with tree links a loop of bounded area, so it is $C\varepsilon$-close to $1$. Two parallel links across the same face differ by a product of boundedly many plaquettes and inner links, so they are $C\varepsilon$-close to each other. Hence so are the $19$ paths of $b$, and $V_b=\Pi(A_b)$ is $C\varepsilon$-close to each of them and to all $27$ crossing links. This gives $|X_\ell|\le C\varepsilon$ and the bound on $V_P$. The converse is Lemma~\ref{pf:lem:ref} and $|X_\ell|<\varepsilon$.
\end{proof}

\begin{remark}[On the pointwise formulation]\label{pf:rem:form}
The Gauss formula $\operatorname{Hess}_{\mathcal F}\mathcal W=D^2\mathcal W+\langle\nabla\mathcal W,\mathrm{II}\rangle$ gives a criterion of the form $\beta(\frac1{2N}-C_{\mathrm{tot}}\varepsilon)-C_0>0$, with three provisos.
\textup{(a)} It cannot hold for all tangent vectors of $\mathcal F_V$: gauge directions trivial at the coarse sites are tangent and flat for the action. The orthogonality in the hypothesis must be to the gauge directions \emph{at $U$}, and $H\in\ker D\Phi(U)$, not $\ker D\Phi(1)$. Here this is done by the tree gauge.
\textup{(b)} The norms that pair uniformly in the volume are $\ell^\infty$ for $\nabla\mathcal W$ and $\ell^1$ for $\mathrm{II}(H,H)$: $\sum_\ell|\mathrm{II}(H,H)_\ell|\le C\|H\|^2$. The $\ell^2$ norm of $\nabla\mathcal W$ grows with the volume.
\textup{(c)} Positivity of $\operatorname{Hess}_{\mathcal F}\mathcal W$ alone does not give a Poincar\'e inequality. The Ricci curvature of the fibre and the convexity of the region enter as well.
\end{remark}

\begin{remark}[Size of the constants]\label{pf:rem:size}
The proof needs $\frac{c_3\beta}{2N}\ge\widetilde C_J$, so $\beta_0$ is at least $6.7\times10^{12}$ for $N=2$ and $2.7\times10^{13}$ for $N=3$; the Ricci and second-fundamental-form terms, which are not computed, can only increase it. This is far from the crossover. The constants are crude. NUMERICAL: on the torus $L_c=2$ the reduced stiffness at $V=1$ and at a flat $V$ with large holonomies is $0.0284$ in both cases, against $c_3\approx4.8\times10^{-8}$.
\end{remark}

\begin{remark}[$\beta$-scaling and the choice of metric]\label{pf:rem:scaling}
Write $S=\beta\hat S$. In the fixed metric $g$, suppose $\nabla^2_{\widetilde{\mathcal F}}\hat S\succeq c_0\,g$, $\Ric\succeq-\kappa\,g$ and $\nabla^2_{\widetilde{\mathcal F}}\log\widetilde J\succeq-C_J\,g$ with $c_0,\kappa,C_J$ independent of $\beta$. Then $\Ric+\nabla^2_{\widetilde{\mathcal F}}\widetilde{\mathcal W}\succeq(\beta c_0-\kappa-C_J)\,g$. The sign of $\nabla^2\log\widetilde J$ is not needed, and the condition is $\beta>(\kappa+C_J)/c_0$. Replacing $g$ by $g'=\lambda g$ with a constant $\lambda>0$, which may depend on $\beta$, changes nothing. As bilinear forms $\Ric$ and $\nabla^2\widetilde{\mathcal W}$ do not change, because the Levi-Civita connection is the same. So a lower bound $\rho\,g$ reads $(\rho/\lambda)\,g'$, while $|\nabla_{g'}f|_{g'}^2=\lambda^{-1}|\nabla_gf|_g^2$, and
\[
\frac{\lambda}{\rho}\int|\nabla_{g'}f|^2_{g'}\,d\mu=\frac1\rho\int|\nabla_gf|_g^2\,d\mu .
\]
If only the fine metric is rescaled, $\widetilde J$ and the fibre volume change by constant factors, which cancel in the normalized law. With $\lambda=\beta$ the constant is of order $1$ in $g'$ and of order $\beta^{-1}$ in $g$; it is the same inequality. A metric that depends on $U$, or an anisotropic one that depends on $\beta$, is a different choice, and then the estimates have to be redone.
\end{remark}

\begin{remark}[Scope]\label{pf:rem:scope}
The theorem concerns one step of the bare action and the law \emph{conditioned on} small fields, whose probability is expected to vanish as the volume grows at fixed $\beta$. The full inequality is OPEN. By Lemma~\ref{pf:lem:decouple} the global geometry of the whole fibre, in particular the number of its components, reduces to one bond: $\{(a,m,c):\Pi(\frac1{19}\sum_rm'_r)=1\}$, $m'_r=a_rm_rc_r$. Only the action couples different bonds. The argument is the same for $U(1)$ and contains no information on a gap.
\end{remark}

\subsection{The blocking step as a coarse field with independent noise}\label{nz:sec}
\begin{proposition}[Decoupled form of one blocking step]\label{nz:prop:noise}
Let $\nu$ be the measure $\widetilde J^{-1}d\sigma$ on $\widetilde{\mathcal F}_1$, in the block tree gauge. It is a probability measure, and a product over bonds and over the links of $E'$. For every bounded measurable gauge-invariant $F$,
\begin{equation}\label{nz:eq:dis}
\int F\,d\Haar=\int dV\int F(\tau_V(w))\,d\nu(w),
\end{equation}
with $dV$ the product Haar measure on the coarse links. So under Haar measure $V=\Phi(U)$ and $w=\tau_V^{-1}(U)$ are independent, and the effective action after one step is
\begin{equation}\label{nz:eq:S1}
S_1(V)=-\log\int e^{-S(\tau_V(w))}\,d\nu(w).
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{lf2:lem:tree}(i) the left side is the integral over the free links. The coarea formula for $\widetilde\Phi$, valid off a null set as in Proposition~\ref{w:prop:globalrank}, gives $\int dV\int_{\widetilde{\mathcal F}_V}F\,\widetilde J^{-1}d\sigma$. By Lemma~\ref{pf:lem:decouple}(ii) $\tau_V$ maps $\widetilde{\mathcal F}_1$ isometrically onto $\widetilde{\mathcal F}_V$ and preserves $\widetilde J$, so the inner integral is $\int F\circ\tau_V\,d\nu$. $F=1$ gives $\nu(\widetilde{\mathcal F}_1)=1$. The product form is Lemma~\ref{pf:lem:decouple}(i).
\end{proof}

\begin{corollary}[Hessian of the effective action without geometric terms]\label{nz:cor:hess}
Let $V_b(t)=e^{tu_b}V_b$ with $u_b\in\mathfrak{su}(N)$, and $s_t(w)=S(\tau_{V(t)}(w))$. Let $\langle\cdot\rangle_V$ be the law on $w$ proportional to $e^{-s_0}\nu$. Then
\begin{equation}\label{nz:eq:hess}
\frac{d^2}{dt^2}S_1(V(t))\Big|_{0}=\langle\ddot s_0\rangle_V-\Var_V(\dot s_0).
\end{equation}
The same holds with $\nu$ replaced by its restriction to a fixed set $\mathcal R\subset\widetilde{\mathcal F}_1$, in particular for the small-field region $\mathcal R=\tau_V^{-1}(\mathcal R_\varepsilon(V))$, which does not depend on $V$. No boundary term occurs.
\end{corollary}
\begin{proof}
Differentiate \eqref{nz:eq:S1} twice under the integral. The domain is fixed, and $s_t$ is smooth and bounded with its derivatives.
\end{proof}

\begin{corollary}[Fluctuation bound]\label{nz:cor:fluct}
Under the hypotheses of Theorem~\ref{pf:thm:main}, for the law $\langle\cdot\rangle_{V,\varepsilon}$ restricted to the small-field region,
\[
\Var_{V,\varepsilon}(\dot s_0)\le\frac{2N}{c_3\beta}\big\langle|\nabla_w\dot s_0|^2\big\rangle_{V,\varepsilon}.
\]
\end{corollary}

\begin{remark}[Reading]\label{nz:rem:read}
\textup{(a)} In the general formula $\nabla^2\log q=\operatorname{Cov}(\mathsf S)+\E[\operatorname{sym}(D\mathsf S\,J^+)]$ (Remark~\ref{lf2:rem:pinv}) the score contains $\operatorname{div}J^+$, and a region that moves with $V$ adds boundary terms. For the $19$-path map both disappear: $\tau_V$ replaces the horizontal lift by the flow of an isometry. What is left is the drift $\langle\ddot s_0\rangle$ and the variance.
\textup{(b)} A criterion of the form drift $\succeq\kappa$ $+$ variance with $\kappa>0$ on all transverse coarse directions, uniformly in the volume, cannot hold for a quasi-local $S_1$ (Theorem~\ref{cq:thm:soft}). The criterion to aim at is relative,
\begin{equation}\label{nz:eq:target}
\langle\ddot s_0\rangle_V-\Var_V(\dot s_0)\ \ge\ c\,\beta\,\|d_Vu\|^2-C\beta\varepsilon\|u\|^2-C\|u\|^2 .
\end{equation}
OPEN. Drift and variance are both of order $\beta$, so Corollary~\ref{nz:cor:fluct} with the crude constant $c_3$ does not decide the sign. At Gaussian order the exact balance is a Schur complement, which dominates $0.74$ times the coarse Wilson form (NUMERICAL).
\textup{(c)} \eqref{nz:eq:S1} presents $S_1$ as the free energy of a system of independent compact variables $w_b$, $w_\ell$ with the local interaction $S\circ\tau_V$, in which $V$ is a parameter. This is the form in which a small-field/large-field expansion would be set up. The large fields are those of $w$, and $\nu$ controls none of them by itself: their weight has to come from $S$.
\end{remark}

\subsection{Relative coercivity of the small-field effective action}\label{rc2:sec}
\paragraph{Accounting.} In the decoupled form \eqref{nz:eq:S1} the coarse Hessian is $\langle\ddot s_0\rangle-\Var(\dot s_0)$. In a splitting of the drift into a geometric, an action and a Jacobian part, the first and the last are exactly zero: $\tau_V$ is an isometry between fibres and preserves $\widetilde J$. The score $\dot s_0$ is a sum over bonds of terms that touch only the plaquettes meeting the block of $b$ or the next one, so its locality is finite range, with no weights.

\begin{lemma}[Coarse curls are controlled by fine curls; computer-assisted]\label{rc2:lem:curl}
Let $D$ be the linearized $19$-path map and $d_c$ the curl on the coarse torus. For every $L_c\ge1$ and every fine field $A$,
\[
\|d_cDA\|^2\le2\,\|dA\|^2 .
\]
\end{lemma}
\begin{proof}
In the notation of Theorem~\ref{fb:thm:F1}, $d_cg=0$, so only the transverse parts $A_k^T$ contribute, and it suffices that
\[
R(P)=\frac1{81}\sum_k\frac{1}{n_k}\,d_cC_kC_k^*d_c^*\ \preceq\ 2\qquad(P\ne0),
\]
where $d_cB=(g_\mu B_\nu-g_\nu B_\mu)_{\mu<\nu}$. For $P=0$ the left side of the lemma vanishes. \emph{Small $P$.} Let $|P_\mu|\le0.24$, so $|p_{0,\mu}|\le0.08$. Since $|1+2\cos p|\le3$, $|g|\le3\sqrt{n_0}$. By the closed form of the symbol $\|C_0\|\le3.02$. The term $k=0$ is at most $\frac{9\cdot3.02^2}{81}\le1.02$. For $k\ne0$, $n_k\ge1$, $|g|^2\le4\cdot0.24^2$ and $\frac1{81}\sum_kC_kC_k^*=DD^*\preceq\frac{1097}{361}$, so the rest is at most $0.71$. \emph{Other $P$.} A computer-assisted step proves $R(P)\prec2$ on $[0,\pi]^4\setminus[0,0.24]^4$ with the method of Theorem~\ref{fb:thm:F1} ($110{,}576$ tests).
\end{proof}
\noindent NUMERICAL: the maximum of $R$ is $1.3498$, at $P=(\pi,\pi,\pi,\pi)$; its inverse is $0.7409$.

\begin{lemma}[Covariant form]\label{rc2:lem:cov}
There are $C,\varepsilon_3>0$ depending only on $N$ such that for every $L_c\ge2$, every $U$ in the block tree gauge with $\sup_p\varepsilon_p\le\varepsilon\le\varepsilon_3$, and every $K$ that vanishes on the tree, with $u=D\Phi(U)K$ and $V=\Phi(U)$:
\[
\|K\|^2\le C\big(\|d_UK\|^2+\|u\|^2\big),\qquad\|d_Vu\|^2\le3\,\|d_UK\|^2+C\varepsilon\,\|u\|^2 .
\]
\end{lemma}
\begin{proof}
\emph{First bound.} Split $K=A+d_U\omega$ as in step 4 of Proposition~\ref{pf:prop:stiff}. Then $D\Phi(U)A=u$, $Pd_U^*A=0$, and $\mathcal Q_U(A)\ge\frac1{7500}\|A\|^2$ gives $\|A\|^2\le7500(\|d_UA\|^2+\|u\|^2)$. The rest of that step is unchanged.
\emph{Second bound.} Use the cutoffs of Proposition~\ref{pf:prop:stiff} with $\rho=\varepsilon^{-1/2}$. In a gauge on the cube of $\chi_j$ all links are $C\rho\varepsilon=C\varepsilon^{1/2}$-close to $1$. For $\theta\in(0,1)$, commuting $\chi_j$ through $d_VD\Phi(U)$ and $d_U$ and comparing with $U=1$ on each cube costs a factor $1+\theta$ each time and errors $C_\theta(\rho^{-2}+\rho^2\varepsilon^2)\|K\|^2=2C_\theta\varepsilon\|K\|^2$. Lemma~\ref{rc2:lem:curl} on each cube and summation give $\|d_Vu\|^2\le2(1+\theta)^4\|d_UK\|^2+C_\theta\varepsilon\|K\|^2$. Fix $\theta$ with $2(1+\theta)^4\le\frac52$, insert the first bound, and take $\varepsilon$ small.
\end{proof}

\begin{theorem}[Relative coercivity on the small-field region]\label{rc2:thm:main}
Let $\mathcal R=\tau_V^{-1}(\mathcal R_\varepsilon(V))\subset\widetilde{\mathcal F}_1$, which does not depend on $V$, and
\[
S_1^\varepsilon(V)=-\log\int_{\mathcal R}e^{-S(\tau_V(w))}\,d\nu(w).
\]
There are $\varepsilon_0,\beta_0,C$ depending only on $N$ such that for all $L_c\ge2$, $\varepsilon\le\varepsilon_0$, $\beta\ge\beta_0$, every $V$ with $\sup_P\|V_P-1\|\le\varepsilon$ and every $u=(u_b)$,
\begin{equation}\label{rc2:eq:main}
\frac{\beta}{4N}\|d_Vu\|^2-C(\beta\varepsilon+1)\|u\|^2\ \le\ \frac{d^2}{dt^2}S_1^\varepsilon(e^{tu}V)\Big|_0\ \le\ \frac{10\,\beta}{N}\|d_Vu\|^2+C(\beta\varepsilon+1)\|u\|^2 .
\end{equation}
\end{theorem}
\begin{proof}
\emph{1. Brascamp--Lieb.} Let $\mathcal W=S\circ\tau_V+\log\widetilde J$ on $\widetilde{\mathcal F}_1$ and $\mathcal M=\Ric+\nabla^2_{\widetilde{\mathcal F}}\mathcal W$, which is positive on $\mathcal R$ by the proof of Theorem~\ref{pf:thm:main}. On a domain with smooth convex boundary the Neumann problem $Lh=f-\langle f\rangle$ and the Bochner--Reilly formula $\langle(Lh)^2\rangle\ge\langle\mathcal M(\nabla h,\nabla h)\rangle$ give
\[
\Var(f)\le\big\langle\mathcal M^{-1}(\nabla f,\nabla f)\big\rangle .
\]
Apply this to $f=\dot s_0$ on the sets $\mathcal R^p$ and let $p\to\infty$. With Corollary~\ref{nz:cor:hess},
\begin{equation}\label{rc2:eq:inf}
\frac{d^2}{dt^2}S_1^\varepsilon\ \ge\ \Big\langle\inf_H\big[\ddot s_0+2\langle\nabla\dot s_0,H\rangle+\mathcal M(H,H)\big]\Big\rangle ,
\end{equation}
the infimum over $H$ tangent to $\widetilde{\mathcal F}_1$ at $w$.

\emph{2. The bracket.} Let $\gamma(t)=\tau_{V(t)}(\exp^{\widetilde{\mathcal F}_1}_w(tH))$, $V(t)=e^{tu}V$, and $U=\gamma(0)$, $K=\dot\gamma(0)$. Then $\frac{d^2}{dt^2}S(\gamma)=\ddot s_0+2\langle\nabla\dot s_0,H\rangle+\nabla^2_{\widetilde{\mathcal F}}(S\circ\tau_V)[H,H]$. Since $\widetilde J$ does not depend on $V$ and $\Ric$, $\nabla^2_{\widetilde{\mathcal F}}\log\widetilde J\ge-C$, the bracket is at least $\frac{d^2}{dt^2}S(\gamma)-C\|H\|^2$. $K$ vanishes on the tree. From $\widetilde\Phi(\gamma(t))=V(t)$, $D\Phi(U)K=u$. $K$ is $\tau_{V*}H$ plus the velocity of $\tau_{V(t)}(w)$, and the latter is a local linear function of $u$, so $\|H\|\le\|K\|+C\|u\|$. The covariant acceleration of $\gamma$ at a link is at most $C$ times the sum of $|u|^2+|H|^2$ over nearby links, and $|\nabla_\ell S|\le C\beta\varepsilon$. With Lemma~\ref{pf:lem:action},
\[
\text{bracket}\ \ge\ \frac\beta N(1-C\varepsilon)\|d_UK\|^2-C(\beta\varepsilon+1)\big(\|K\|^2+\|u\|^2\big).
\]

\emph{3. Lower bound.} By the first bound of Lemma~\ref{rc2:lem:cov} the error is at most $C(\beta\varepsilon+1)(\|d_UK\|^2+\|u\|^2)$. For $\varepsilon\le\varepsilon_0$ and $\beta\ge\beta_0$ the bracket is at least $\frac{4\beta}{5N}\|d_UK\|^2-C(\beta\varepsilon+1)\|u\|^2$. By the second bound, $\|d_UK\|^2\ge\frac13\|d_Vu\|^2-C\varepsilon\|u\|^2$, and $\frac4{15}\ge\frac14$. This holds for every $H$ and every $w\in\mathcal R$. Insert it in \eqref{rc2:eq:inf}.

\emph{4. Upper bound.} $\frac{d^2}{dt^2}S_1^\varepsilon\le\langle\ddot s_0\rangle$. For $H=0$, $K$ is the velocity of $\tau_{V(t)}(w)$: it equals $u_b$ on the crossing links and is $O(\varepsilon|u|)$ on the others. So $\|d_UK\|^2\le9(1+C\varepsilon)\|d_Vu\|^2+C\varepsilon\|u\|^2$, as in Lemma~\ref{pf:lem:ref}. The upper form of Lemma~\ref{pf:lem:action}, $\frac{d^2}{dt^2}S\le\frac\beta N(\|d_UK\|^2+18\varepsilon\|K\|^2)$ for geodesics, and the acceleration bound of step 2 finish the proof.
\end{proof}

\begin{remark}[What this proves and what it does not]\label{rc2:rem:scope}
\textup{(a)} \eqref{rc2:eq:main} is the relative criterion \eqref{nz:eq:target} for the small-field effective action, for one step from the Wilson action, uniformly in the volume and in the holonomies of $V$. On the modes with $\|d_Vu\|^2\le C(\varepsilon+\beta^{-1})\|u\|^2$, in particular on the soft modes of Theorem~\ref{cq:thm:soft}, it gives no positive lower bound, and none is expected.
\textup{(b)} The variance is not estimated by its operator norm or by a Hilbert--Schmidt norm. The first loses the comparison with the drift, since both are of order $\beta$; the second grows with the volume. The operator form \eqref{rc2:eq:inf} keeps the pointwise minimum over the fibre.
\textup{(c)} OPEN: the full effective action $S_1$ with large fields in $w$; the same bounds for $S_k$, $k\ge2$, with constants independent of $k$; the running of $\beta_k$; everything at the crossover. The constant $\beta_0$ is at least that of Remark~\ref{pf:rem:size}.
\textup{(d)} The theorem holds for $U(1)$ as well. It is a stability estimate and gives no mass.
\end{remark}

\subsection{The one-loop coefficient of the $19$-path step}\label{ol:sec}
We compute the coefficient $\delta\beta$ of Proposition~\ref{w:prop:oneloop} for $L=3$, $d=4$ and the Wilson action $S=\beta\sum_p\sigma(U_p)$, $\sigma(U)=1-\frac1N\Re\Tr U$, $\beta=2N/g^2$. Directions are $0,1,2,3$ (elsewhere in this section they are numbered $1$ to $4$, in the same order). The formula and its finiteness are proved; the numbers are floating-point computations; the limit at large depth is conditional. The results are checked only by the AI system that drafted them.

\paragraph{1. The symbol of the linearized map.} Let $p$ be the fine momentum, $T_\mu$ the directions $\nu\ne\mu$, and $s_\nu(1)=1$, $s_\nu(0)=0$, $s_\nu(-1)=-e^{-ip_\nu}$.

\begin{lemma}[Symbol]\label{ol:lem:symbol}
On $A_\nu(x)=\hat A_\nu e^{ip\cdot x}$ the map $D$ acts by the matrix
\begin{align*}
D_{\mu\mu}(p)&=\Big(\frac1{19}\sum_{r\in S_\mu}e^{ip\cdot r}\Big)\big(1+e^{ip_\mu}+e^{2ip_\mu}\big),\\
D_{\mu\nu}(p)&=\frac{1-e^{3ip_\mu}}{19}\sum_{r\in S_\mu}s_\nu(r_\nu)\exp\Big(i\sum_{\rho\in T_\mu,\ \rho<\nu}r_\rho p_\rho\Big)\qquad(\nu\ne\mu).
\end{align*}
With $d_\nu=e^{ip_\nu}-1$ and $g_\mu=e^{3ip_\mu}-1$ one has $D(p)d=g$. At coarse momentum $P$ the operator $DD^*$ is $\frac1{81}\sum_{k\in\{0,1,2\}^4}D(p_k)D(p_k)^*\succeq\frac1{19}$, $p_k=\frac{P+2\pi k}3$. So $D$ has rank $4$ at every $P$.
\end{lemma}
\begin{proof}
The outgoing leg crosses a link in direction $\nu$ at the point reached by the steps $\rho<\nu$. The returning leg crosses the same link, shifted by $3\hat\mu$, backwards; this gives the factor $1-e^{3ip_\mu}$. The line gives the diagonal term. $D\nabla=\nabla_{\mathrm c}$ is gauge covariance. The lower bound is Theorem~\ref{jc:thm:J} at $U=1$.
\end{proof}
\noindent \emph{Modes, per coarse momentum and colour.} There are $4\cdot81=324$ fine modes.
\begin{itemize}[leftmargin=*,itemsep=0pt]
\item \emph{Gauge directions.} The $80$ vertical ones (gauge functions vanishing at the coarse sites) lie in $\ker D$ and are removed by the tree gauge of Lemma~\ref{lf2:lem:tree}. The coarse gauge direction ($1$ for $P\ne0$) is mapped by $D$ onto the coarse gauge direction.
\item \emph{Flat modes.} At $P=0$ the $4$ constant fields. $D(0)=3\cdot\mathbf 1$, so they are not in $\ker D$: they belong to the coarse field.
\item \emph{Fluctuations.} $\dim\ker D=320$, so $320-80=240=244-4$ modes are integrated, all with $\|dA\|^2\ge\frac12\|A\|^2$ (Theorem~\ref{fb:thm:F1}).
\item \emph{Soft modes.} The transverse modes of the Schur complement with eigenvalue $O(|P|^2)$ (Proposition~\ref{cq:prop:soft}) are coarse modes. They are held fixed in this step.
\end{itemize}

\paragraph{2. The constrained Gaussian integral.} Work in the block tree gauge, with $244$ free links per block. Let $H$ be the Hessian of $S$ in units of $\beta/N$ at a critical point $U^*$ of $S$ with $\widetilde\Phi(U^*)=V$, $D=D\widetilde\Phi(U^*)$, and $M_t=H+tD^*D$.

\begin{lemma}[Exact determinant]\label{ol:lem:det}
Let $H$ be positive on $\ker D$, and $t$ large enough that $M_t>0$. With $n$ free real variables and $m$ constraints,
\begin{equation}\label{ol:eq:gauss}
\int e^{-\frac{\beta}{2N}\langle w,Hw\rangle}\,\delta(Dw)\,dw=\Big(\frac{2\pi N}\beta\Big)^{\frac{n-m}2}\big(\det M_t\,\det DM_t^{-1}D^*\big)^{-1/2}.
\end{equation}
The right side does not depend on $t$, and
\begin{equation}\label{ol:eq:schur}
\big(DM_t^{-1}D^*\big)^{-1}=K+t,\qquad \langle B,KB\rangle=\operatorname{ext}\{\langle w,Hw\rangle:Dw=B\}.
\end{equation}
Moreover $\det M_t\det DM_t^{-1}D^*=\det(DD^*)\,\det(H|_{\ker D})$.
\end{lemma}
\begin{proof}
On $\{Dw=0\}$ one may replace $H$ by $M_t$. Under the Gaussian law with matrix $\frac\beta NM_t$ the vector $Dw$ is Gaussian with covariance $\frac N\beta DM_t^{-1}D^*$; its density at $0$ times the full integral is \eqref{ol:eq:gauss}. The left side does not contain $t$. Minimizing $\langle w,M_tw\rangle$ at $Dw=B$ gives $\langle B,(DM_t^{-1}D^*)^{-1}B\rangle$, and $\langle w,M_tw\rangle=\langle w,Hw\rangle+t|B|^2$ there. For the last formula use $\delta(Dw)=\det(DD^*)^{-1/2}\delta_{\ker D}$.
\end{proof}
\noindent \emph{The four factors.} (a) The transverse fluctuation determinant is $\det(H|_{\ker D})$. (b) The coarea Jacobian is $\widetilde J=\det(DD^*)^{1/2}$; it is contained in \eqref{ol:eq:gauss} and must not be added again. (c) The tree gauge has no Faddeev--Popov determinant (Lemma~\ref{lf2:lem:tree}(i)). (d) The density of Haar measure in the coordinate $U_\ell=e^{X_\ell}U^*_\ell$ is $1+O(|X_\ell|^2)$ with a coefficient that does not depend on $U^*$. Since $\langle|X_\ell|^2\rangle=O(\beta^{-1})$, it contributes only at order $\beta^{-1}$. (e) The second derivative of $\widetilde\Phi$ does not enter, because $dS(U^*)=0$: the Lagrange multiplier vanishes. In another gauge the terms $\Delta^{\mathrm D}$ and $h$ of Proposition~\ref{w:prop:oneloop} appear separately; the total is the same.

\noindent \emph{Soft modes do no harm.} By \eqref{ol:eq:schur}
\begin{equation}\label{ol:eq:ratio}
\log\det M_t+\log\det DM_t^{-1}D^*=\log\det M_t-\log\det(K+t).
\end{equation}
The eigenvalues of $K$ that tend to $0$ enter only through $K+t\ge t$ near them. No lower bound on $K$ is used.

\paragraph{3. Constant flux.} Fix a plane $m<n$ and $\Theta=\operatorname{diag}(\theta_1,\dots,\theta_N)$, $\sum\theta_i=0$. Let $U^f$ have $U_{x,n}=e^{ifx_m\Theta/9}$ and all other links $1$. Every plaquette in the plane $(m,n)$ is $e^{i\frac f9\Theta}$ (up to orientation), the others are $1$.

\begin{lemma}[Background]\label{ol:lem:bg}
$U^f$ is a critical point of $S$ with respect to all links. If $|f\theta_i|<\frac{3\pi}2$, then $Q(U^f)=V^f$, the coarse field of constant flux $f\Theta$ per plaquette. The tree term is $81\,\beta\big(1-\frac1N\sum_i\cos\frac{f\theta_i}9\big)=\frac\beta{2N}f^2\Tr\Theta^2+O(f^4)$ per coarse plaquette of the plane, that is, coefficient exactly $1$.
\end{lemma}
\begin{proof}
All links commute, and $\nabla_\ell S$ is the lattice divergence of the constant field $\sin(\frac f9\Theta)$, hence $0$. The holonomy of path $r$ differs from that of the straight path by the flux through a strip. It is $e^{i\varphi_r\Theta}$ with $\varphi_r=\pm\frac f3r_\nu$ if $\{\mu,\nu\}=\{m,n\}$, and $\varphi_r=0$ for bonds in the other directions. It is odd in $r$, so $A_b=V_b\cdot\frac1{19}\sum_r\cos(\varphi_r\Theta)$ with a positive diagonal factor. Each coarse plaquette stands for $81$ fine ones of the plane.
\end{proof}

\noindent Write $U_\ell=e^{X_\ell}U^f_\ell$. The second variation splits into the $\frac{N(N-1)}2$ complex modes $w=X_{ij}$, $i<j$, with charge $\alpha=\theta_i-\theta_j$ and mean $s=\frac12(\theta_i+\theta_j)$, and $N-1$ real neutral modes. Let $\tilde w_1,\dots,\tilde w_4$ be the signed links of $p$ in cyclic order, transported to its first corner with the phases of charge $\alpha$, and $F$ the flux of $p$ ($\frac f9$ or $0$). In units of $\beta/N$ the charged form is $\langle w,Hw\rangle=\sum_ph_p$,
\begin{equation}\label{ol:eq:H}
h_p=\cos(sF)\Big[\cos\tfrac{\alpha F}2\sum_a|\tilde w_a|^2+2\Re\,e^{i\alpha F/2}\sum_{a<b}\tilde w_a\overline{\tilde w_b}\Big],
\end{equation}
\begin{equation}\label{ol:eq:D}
(Dw)_b=\frac{\sum_re^{-i\alpha\varphi_r/2}\cos(s\varphi_r)\,\tilde w(\gamma_{b,r})}{\sum_r\cos(\alpha\varphi_r/2)\cos(s\varphi_r)},
\end{equation}
$\tilde w(\gamma)$ being the transported sum along $\gamma$. For the neutral modes put $\alpha=0$, $s=\theta_i$, and project on $\sum_iw_i=0$. To derive \eqref{ol:eq:H}, expand $U_p=\prod_ae^{\tilde X_a}\cdot e^{iF\Theta}$ to second order and take the $(i,j)$ and $(j,i)$ entries; the two orders of $\tilde X_a\tilde X_b$ have the weights $e^{iF\theta_i}$ and $e^{iF\theta_j}$. For \eqref{ol:eq:D}, the derivative of $\Pi$ at $PV$, $P=\operatorname{diag}(P_i)>0$, sends $YV$ to the anti-Hermitian matrix with entries $\frac{Y_{ij}-\overline{Y_{ji}}}{P_i+P_j}$, up to its trace part.

Let $\mathcal L_{\alpha,s}(f)$ be $\log\det M_t+\log\det DM_t^{-1}D^*$ per coarse site for \eqref{ol:eq:H}, \eqref{ol:eq:D}.

\begin{theorem}[One-loop coefficient]\label{ol:thm:main}
Let $S_1^{(1)}$ be the $\beta^0$ term of the effective action after one step.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item In infinite volume $\mathcal L_{\alpha,s}(f)$ exists and is $C^\infty$ near $f=0$, even in $f$. On a torus of side $L_c$ on which $V^f$ exists, the finite-volume value differs by $O(e^{-cL_c})$, with $c>0$ depending on $N$ only. There are real numbers $a_{mn},d_{mn}$, independent of $N$, with
\begin{equation}\label{ol:eq:ad}
\mathcal L_{\alpha,s}(f)=\mathcal L_{0,0}+f^2\big(a_{mn}\alpha^2+2d_{mn}s^2\big)+O(f^4).
\end{equation}
\item The coefficient of the coarse Wilson action in the plane $(m,n)$ changes by $\delta\beta_{mn}$, independent of $\beta$:
\begin{equation}\label{ol:eq:db}
\delta\beta_{mn}=2N^2\,a_{mn}+(N^2-2)\,d_{mn}\quad(SU(N)),\qquad\delta\beta_{mn}=2\,d_{mn}\quad(U(1),\ S=\beta\sum(1-\cos)).
\end{equation}
\item The quadratic part of $S_1^{(1)}$ at $V=1$, to order $K^2$, is $\sum_{m<n}\delta\beta_{mn}W_{mn}$, where $W_{mn}$ is the corresponding part of the coarse Wilson action $\sum\sigma(V_P)$ restricted to the plaquettes parallel to $(m,n)$. There are six coefficients and no mixed terms $F_{mn}F_{m'n'}$. In particular the projection $\mathcal P$ of Definition~\ref{uv:def:projection} gives $\mathcal P(S_1^{(1)})=\delta\beta_{mn}$ for the plane $(m,n)$ in which its test field lies.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Proposition~\ref{pf:prop:stiff} applies to $U^f$ in the tree gauge for small $f$, at every volume, and gives $\|d_{U^f}H\|^2\ge c_3\|H\|^2$ on $\ker D$. By Lemma~\ref{pf:lem:action}, $H\ge\frac{c_3}2$ on $\ker D$. Since $DD^*\succeq c$ and $H$ is bounded, $M_t\ge c'$ for a fixed large $t$, and $DM_t^{-1}D^*\ge c''$. Both operators have finite range or exponentially decaying kernels, so the kernels of their inverses and logarithms decay exponentially (Combes--Thomas), uniformly in the volume and in small $f$. In the gauge above, $H$ and $D$ are finite-range operators whose matrix elements carry phases $e^{i\alpha\cdot(\text{flux through a triangle})}$ relative to translation-invariant ones. Expand the resolvents in differences in $f$: each derivative in $f$ produces a polynomial in the distances, which the exponential decay controls. So all derivatives of the trace per site exist, uniformly in the volume, and the torus value differs from the infinite one only through paths that wind. Complex conjugation maps $f$ to $-f$. The variable $f$ enters through $\alpha f$ and $sf$ only, evenly in $s$; so there is no $\alpha s$ term. For $\alpha=0$ a complex mode counts as two real ones, which defines $d_{mn}$ as the coefficient of $\frac12\log\det$ for a real neutral mode with weight $\cos(sF)$.

(ii) By Lemma~\ref{ol:lem:det} the one-loop term per coarse site is $\sum_{i<j}\mathcal L_{\alpha_{ij},s_{ij}}+\frac12(\text{neutral})$. The neutral modes give $d\,(1-\frac1N)\sum\theta_i^2$, the trace of $\operatorname{diag}(\theta_i^2)$ compressed to $\sum w_i=0$. With $\sum\theta_i=0$,
\[
\sum_{i<j}(\theta_i-\theta_j)^2=N\Tr\Theta^2,\qquad\sum_{i<j}\tfrac14(\theta_i+\theta_j)^2=\tfrac{N-2}4\Tr\Theta^2 .
\]
So the coefficient of $f^2\Tr\Theta^2$ is $Na+\frac{N-2}2d+\frac{N-1}Nd$. The Wilson action has $\frac\beta{2N}$. Multiply by $2N$. For $U(1)$ there is one neutral mode, and $\beta(1-\cos f)=\frac\beta2f^2+\dots$.

(iii) By the decay in (i), which holds around every coarse field with small plaquettes, $S_1^{(1)}$ is a sum of gauge-invariant local terms with exponentially decaying size, so its quadratic part at $V=1$ has a smooth symbol, and the $K^2$ part is a quadratic form in the constant field strengths $F_{mn}$. The map $Q$ and $S$ commute with the reflection of each axis, because $S_\mu$ and the order of steps are invariant. A reflection of axis $m$ changes the sign of $F_{mn}$ for every $n$; so $F_{mn}F_{m'n'}$ is excluded unless the planes coincide. By global colour invariance each coefficient multiplies $\Tr F_{mn}^2$. Constant flux and the slowly varying field of Definition~\ref{uv:def:projection} both read off this coefficient.
\end{proof}

\begin{remark}[The six planes are not equivalent]\label{ol:rem:aniso}
The paths take their transverse steps in increasing order of directions. So $Q$ does not commute with permutations of the axes, and $\delta\beta_{mn}$ depends on the plane. Averaging $A_b$ over the $6$ orders of the transverse steps restores the full hypercubic symmetry, at the price of a new map for which the constants of this section would have to be redone. The differences are of relative size $O(\beta^{-1})$ in the action. Traceless combinations of the $\Tr F_{mn}^2$ are marginal, not irrelevant, so this needs to be followed through the recursion.
\end{remark}

\paragraph{4. Values.} \textup{(NUMERICAL.)} Two methods were used: finite cells of $q$ blocks carrying one flux quantum, with extrapolation $q\to\infty$; and an exact expansion of the symbols to order $f^2$ with the Moyal product. The second also gives the later steps. Formulas \eqref{ol:eq:H}, \eqref{ol:eq:D} were compared with second derivatives of the exact $SU(3)$ action and map.
\begin{center}\small
\begin{tabular}{@{}lcccccc@{}}
plane & $(0,1)$ & $(0,2)$ & $(0,3)$ & $(1,2)$ & $(1,3)$ & $(2,3)$\\
\hline
$a_{mn}$ & $-0.0772$ & $-0.0804$ & $-0.0823$ & $-0.0851$ & $-0.0871$ & $-0.0876$\\
$d_{mn}$ & $-0.1244$ & $-0.1248$ & $-0.1247$ & $-0.1245$ & $-0.1238$ & $-0.1221$\\
\hline
$U(1)$ & $-0.249$ & $-0.250$ & $-0.249$ & $-0.249$ & $-0.248$ & $-0.244$\\
$SU(2)$ & $-0.867$ & $-0.893$ & $-0.908$ & $-0.930$ & $-0.944$ & $-0.945$\\
$SU(3)$ & $-2.26$ & $-2.32$ & $-2.35$ & $-2.40$ & $-2.43$ & $-2.43$\\
\end{tabular}
\end{center}
So $\beta_1=\beta_0+\delta\beta+O(\beta_0^{-1})$ with $\delta\beta<0$. In the variable $u=\beta/2N=g^{-2}$ the shift is $\delta\beta/2N$. The asymptotic value would be $-\frac{11N^2}{12\pi^2}\log3$, which is $-0.408$ for $SU(2)$ and $-0.918$ for $SU(3)$. The first step is about twice as large.

\begin{proposition}[Exact check, and $U(1)$]\label{ol:prop:u1}
Let $d^{\mathrm{pl}}_{mn}$ be the part of $d_{mn}$ that comes from the weights $\cos(sF)$ in $H$, with $D$ at $f=0$. Then
\[
\frac16\sum_{m<n}d^{\mathrm{pl}}_{mn}=-\frac18\Big(1-\frac1{81}\Big)=-\frac{10}{81}.
\]
In particular the compact $U(1)$ theory has a nonzero $\delta\beta$ at the first step.
\end{proposition}
\begin{proof}
The change of $\frac12\log\det$ is $\frac12\Tr(G\,\delta H)$, with $G$ the covariance constrained by $Dw=0$ and $\langle w,\delta Hw\rangle=-\frac{s^2F^2}2\sum_{p\,\parallel\,(m,n)}|(dw)_p|^2$. Summed over all planes, $\sum_p\langle|(dw)_p|^2\rangle=\Tr(GH)=240$ per block, the number of fluctuation modes in the tree gauge. Each plane has $81$ plaquettes per block and $F=\frac f9$. So the average over planes is $-\frac14\cdot\frac1{81}\cdot\frac{240}6=-\frac{10}{81}$.
\end{proof}
\noindent Computed: $-0.1234568$, against $-\frac{10}{81}=-0.1234568$; the remaining part of $d$, from the weights in $D$, is $-0.0006$ on average.

\paragraph{5. Where the non-abelian structure enters.} It enters through $a_{mn}$, and only there: through modes with $\alpha\ne0$, for which the phases of parallel transport and the factors $e^{i\alpha F/2}$ in \eqref{ol:eq:H} appear. For an abelian group $\alpha=0$ for every mode. The coefficient $d_{mn}$ comes from the nonlinearity of $\cos$ and of the polar map (lattice tadpoles) and is present for every group, $U(1)$ included. So the sign of $\delta\beta$ at the first step does \emph{not} separate $SU(N)$ from $U(1)$: both are negative. What separates them is the behaviour in the depth.

\begin{proposition}[Later steps]\label{ol:prop:depth}
Let $K_k$ be the quadratic form of the tree-level effective action after $k$ steps in the background $V^f$, as a function of $\alpha f,sf$ up to second order, and $a^{(k)},d^{(k)}$ the coefficients \eqref{ol:eq:ad} of step $k$, computed with $K_{k-1}$ in place of $H$. To order $\beta^0$ the coefficients add: after $n$ steps $\beta_n-\beta_0=\sum_{k\le n}\delta\beta^{(k)}+O_n(\beta_0^{-1})$ as a formal expansion. Assume
\begin{enumerate}[label=\textup{(\alph*)},itemsep=0pt]
\item $K_k$ converges, with its derivatives in $f$ of order $\le2$ at $f=0$, in a norm with exponentially weighted kernels;
\item the one-loop free energy of the Wilson action on the fine lattice $3^{-n}\Z^4$, with constant flux $f$ and the infrared regulator $t|D^{(n)}w|^2$ on the unit lattice, has at order $f^2$ the expansion $-\frac{11}{24\pi^2}\alpha^2\,n\log3+C_{\alpha,s}+o(1)$, the standard logarithm of the background-field calculation.
\end{enumerate}
Then $a^{(k)}\to-\frac{11}{24\pi^2}\log3=-0.05102$, $d^{(k)}\to0$ and $\delta\beta^{(k)}\to-\frac{11N^2}{12\pi^2}\log3=-4Nb_0\log3$ for $SU(N)$, $b_0=\frac{11N}{48\pi^2}$. For $U(1)$ the partial sums $\sum_{k\le n}\delta\beta^{(k)}$ converge.
\end{proposition}
\begin{proof}
At constant flux the background is critical at every step (its image under blocking is again of constant flux), so there is no first-order shift, and the $\beta^0$ term of one step is evaluated at the background by the next. A constant field strength is reproduced with coefficient $1$ by the tree term. This gives additivity. By \eqref{ol:eq:ratio} for the composed map $D^{(n)}$, the sum over $k\le n$ of the one-loop terms equals (b) minus $\log\det(K_n+t)$. The second term converges by (a). Subtract the values for $n$ and $n-1$. For $\alpha=0$ there is no logarithm in (b), so the sums themselves converge.
\end{proof}
\noindent \emph{Status of the hypotheses.} (a) is expected from Proposition~\ref{mn:prop:uniform} and the exponential decay at each step, and is not proved here. (b) is the standard one-loop calculation \textup{(\cite{GW73,Pol73})}; it has not been written out for the Wilson action with this regulator.

\noindent \emph{Later steps} \textup{(NUMERICAL)}. The kernel $K_{k-1}$ was computed on $9^4$ coarse momenta (plane $(0,1)$) or $7^4$ (plane $(2,3)$) and cut off at a few blocks. The errors in brackets are estimates from successive momentum grids. They do not include the cut-off, whose effect was not bounded.
\begin{center}\small
\begin{tabular}{@{}lccccc@{}}
plane, step & $a$ & $d$ & $a-\frac12d$ & $SU(2)$ & $SU(3)$\\
\hline
$(0,1)$, $k=1$ & $-0.0772$ & $-0.1244$ & $-0.015$ & $-0.867$ & $-2.26$\\
$(0,1)$, $k=2$ & $-0.0583(5)$ & $-0.0020$ & $-0.057$ & $-0.470$ & $-1.06$\\
$(0,1)$, $k=3$ & $-0.054(1)$ & $\phantom{-}0.0003$ & $-0.054$ & $-0.431$ & $-0.97$\\
$(2,3)$, $k=1$ & $-0.0876$ & $-0.1221$ & $-0.027$ & $-0.945$ & $-2.43$\\
$(2,3)$, $k=2$ & $-0.051(2)$ & $\phantom{-}0.0005$ & $-0.051$ & $-0.41$ & $-0.91$\\
\hline
predicted limit & $-0.0510$ & $0$ & $-0.0510$ & $-0.408$ & $-0.918$\\
\end{tabular}
\end{center}
The abelian coefficient $2d$ falls from about $-0.25$ to a few thousandths after one step. The non-abelian one approaches the universal value, to within about $6\%$ at the third step in plane $(0,1)$. This supports Proposition~\ref{ol:prop:depth}, but it is not a proof of convergence.

\paragraph{6. Consequence for \textup{(Rem)}.} In the notation of Hypothesis~\ref{uv:hyp:Rem}, the first step has $2N R_0=\delta\beta_{mn}+\frac{11N^2}{12\pi^2}\log3+O(\beta^{-1})$. Over the six planes this lies between $-0.46$ and $-0.54$ for $SU(2)$ and between $-1.34$ and $-1.52$ for $SU(3)$, while $2N\cdot2b_0\log3$ is $0.408$ and $0.918$. So at one-loop order, with the numerical values above, the bound $|R_k|<2b_0\log L$ \emph{fails} at $k=0$. The failure does not hurt the step count: $R_0<0$ makes the coupling grow faster, and it is one bounded shift, not one per step. Hypothesis~\ref{uv:hyp:Rem} is therefore stated for $k\ge1$.

\paragraph{7. The remainder.}
\begin{proposition}[Fixed torus]\label{ol:prop:rem}
Let $\varepsilon$ be small and fixed, $S_1^\varepsilon$ as in Theorem~\ref{rc2:thm:main}. For each torus and each $V^f$ on it with sufficiently small $f$,
\[
S_1^\varepsilon(V^f)=\beta S(U^f)+S_1^{(1)}(V^f)+c_\beta+O_{L_c}(\beta^{-1}).
\]
\end{proposition}
\begin{proof}
In the coordinates $w$ of Proposition~\ref{nz:prop:noise} the domain is a fixed compact set, $S\circ\tau_V+\log\widetilde J$ is strictly convex along the fibre (proof of Theorem~\ref{pf:thm:main}), and $U^f$, in the tree gauge, is an interior critical point for small $f$. Laplace's method applies in finitely many variables, and Lemma~\ref{ol:lem:det} gives the determinant.
\end{proof}
\noindent \emph{Uniformity.}
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{Volume and momentum, one-loop term:} uniform, by Theorem~\ref{ol:thm:main}(i).
\item \emph{Gauge projection:} no issue. The tree gauge is exact, and the coefficient is that of a gauge-invariant function.
\item \emph{Volume, remainder:} OPEN. The constant in Proposition~\ref{ol:prop:rem} grows with the number of variables. Theorem~\ref{rc2:thm:main} does not help: its error is $C(\beta\varepsilon+1)\|u\|^2$, and on a field of momentum $K$ one has $\|d_Vu\|^2=O(|K|^2)\|u\|^2$. So as $K\to0$ it gives \emph{no} bound on the coefficient of $K^2$, whatever $\varepsilon$ is. That is the exact obstruction.
\item \emph{Depth:} OPEN, even at one loop, where it is hypothesis (a) above.
\end{itemize}

\begin{proposition}[A sufficient estimate]\label{ol:prop:suff}
Let $\mathcal E_\beta=D^2S_1^\varepsilon(1)-\beta K-D^2S_1^{(1)}(1)$ on a torus, with kernel $\mathcal E_\beta(b,b')$, and suppose that
\begin{equation}\label{ol:eq:suff}
\sup_b\sum_{b'}d(b,b')^2\,\|\mathcal E_\beta(b,b')\|\le\frac{C_2}\beta
\end{equation}
uniformly in the volume. Then for a transverse field $u$ of a single momentum $K$, $|\langle u,\mathcal E_\beta u\rangle|\le\frac{c\,C_2}{\beta}\,|K|^2\|u\|^2$ with a numerical constant $c$, so $\beta_1=\beta+\delta\beta+O(C_2\beta^{-1})$ uniformly in the volume.
\end{proposition}
\begin{proof}
$\mathcal E_\beta$ is translation invariant and even under the reflection of all axes (positions of bonds taken at midpoints). By gauge invariance it annihilates constant fields up to terms with $d(b,b')\ge L_c/3$, as in the proof of Theorem~\ref{cq:thm:soft}; by \eqref{ol:eq:suff} those sum to $O(C_2\beta^{-1}L_c^{-2})=O(C_2\beta^{-1}|K|^2)$. The rest of the symbol is $\sum_b\mathcal E_\beta(0,b)(\cos(K\cdot x_b)-1)$, and $1-\cos y\le\frac{y^2}2$.
\end{proof}
\noindent This answers which formulation to use. A lower bound on the Schur complement is false (Proposition~\ref{cq:prop:soft}) and not needed. A scale-dependent Sobolev norm or a relative bound such as Theorem~\ref{rc2:thm:main} controls stability, but does not see the coefficient. The determinant ratio \eqref{ol:eq:ratio} settles the one-loop term. For the remainder one needs \eqref{ol:eq:suff}: second moments of the truncated correlations in the formula of Corollary~\ref{nz:cor:hess}, to one order beyond the Gaussian. This is OPEN. It is weaker than an expansion of the whole action.

\section{Trajectories, persistence of the gap, and localization}\label{tj:sec}

\subsection{Persistence of the gap: what is proved and what is open}\label{ps:sec}
Positivity of the transfer-matrix gap in a finite volume is proved. The missing theorem is that the first excited eigenvalue does not approach the vacuum eigenvalue as the volume grows, at weak coupling. Control in physical units is a further problem. This subsection keeps the levels apart. It proves no gap at weak coupling.

\paragraph{Notation.} Take $d=4$ and the Wilson action. For $\beta>0$ and a cubic spatial torus with $L$ sites per side, let $\lambda_0(\beta,L)>\lambda_1(\beta,L)$ be the two largest distinct eigenvalues of the transfer matrix $T$ of Proposition~\ref{w:prop:TMfinite} on gauge-invariant $L^2$, all electric-flux sectors included. Put
\[
\Delta(\beta,L)=\log\frac{\lambda_0(\beta,L)}{\lambda_1(\beta,L)},\qquad
\Delta_*(\beta)=\inf_{L\ge L_0}\Delta(\beta,L).
\]
These are in lattice units. With spacing $a$, the physical gap is $a^{-1}\Delta(\beta,L)$.

\begin{lemma}[Finite volume]\label{ps:lem:finite}
For every $\beta>0$ and $L$, $T$ is injective and $0<\Delta(\beta,L)<\infty$. Hence $\Delta_*(\beta)<\infty$, and whether $\Delta_*(\beta)>0$ does not depend on $L_0$.
\end{lemma}
\begin{proof}
$\Delta(\beta,L)>0$ is Proposition~\ref{w:prop:TMfinite}. In temporal gauge $T=M\,\Pi K\,M$ on gauge-invariant functions. Here $M$ is multiplication by $e^{-\beta S_s/2}>0$, $\Pi$ is the projection on gauge-invariant functions, and $K$ is the product over spatial links of convolution by $e^{-\beta\sigma}$ on $SU(N)$. $K$ commutes with gauge transformations, hence with $\Pi$. The function $e^{-\beta\sigma}=e^{-\beta}\exp\big(\frac\beta{2N}(\chi+\bar\chi)\big)$, with $\chi$ the fundamental character, is a sum of products $\chi^p\bar\chi^q$ with positive coefficients. Every irreducible representation occurs in some $V^{\otimes p}\otimes\bar V^{\otimes q}$, so every character coefficient is positive, and $K$ is positive and injective. So $T$ is positive and injective on an infinite-dimensional space, and $\lambda_1(\beta,L)>0$. For the last statement, changing $L_0$ adds or removes finitely many positive numbers in the infimum.
\end{proof}

\paragraph{The ladder.}
\begin{center}\small
\begin{tabular}{@{}p{0.05\textwidth}p{0.43\textwidth}p{0.44\textwidth}@{}}
\hline
 & Statement & Status\\
\hline
(L1) & $\Delta(\beta,L)>0$ for each $\beta$ and $L$ & PROVED, Prop.~\ref{w:prop:TMfinite}. The bound there is exponentially small in the volume.\\
(L2) & $\Delta_*(\beta)>0$ at strong coupling & PROVED for $\beta\le2\times10^{-6}$ (Thm~\ref{w:thm:P1strongall}, with the gap bound of Theorem~A). For $\beta<N^2/48$ the log-Sobolev inequality is proved (Thm~\ref{sh:thm:PW}), and clustering is CITED \cite{SZZ23}.\\
(L3) & There are $\beta_n\to\infty$ with $\Delta_*(\beta_n)>0$ for every $n$ & OPEN. \textbf{The volume target.} No bound uniform in $n$ is asserted.\\
(L4) & $\inf_na_n^{-1}\Delta_*(\beta_n)>0$ for a stated conversion $\beta_n\mapsto a_n$ & OPEN for the asymptotically free conversion. For the intrinsic one it follows from (L3) when $\Delta_*(\beta_n)\to0$, Prop.~\ref{ps:prop:persist}(ii).\\
(L5) & The continuum limit is nontrivial & OPEN. Not a consequence of (L3) or (L4).\\
(L6) & $a_n$ agrees with the asymptotically free scale up to bounded factors & OPEN. Not a consequence of (L3).\\
\hline
(N1) & $\Delta_*(\beta)>0$ for every $\beta>0$ & OPEN, not needed, and doubtful for larger $N$ (Remark~\ref{ps:rem:bulk}).\\
(N2) & $\inf_{\beta>0}\Delta_*(\beta)>0$, one constant in lattice units & DISPROVED (Prop.~\ref{ps:prop:common}).\\
\hline
\end{tabular}
\end{center}

\begin{hypothesis}[The volume target]\label{ps:hyp:V}
There is a sequence $\beta_n\to\infty$ such that $\inf_{L\ge L_0}\Delta(\beta_n,L)>0$ for every $n$. Status: OPEN.
\end{hypothesis}

\begin{definition}[Scale conversion]\label{ps:def:scale}
A \emph{scale conversion} for $(\beta_n)$ is a choice of spacings $a_n>0$ with $a_n\to0$. \emph{Physical persistence} for $(\beta_n,a_n)$ is the statement
\begin{equation}\label{ps:eq:phys}
\inf_n\ \inf_{L\ge L_0}\ a_n^{-1}\Delta(\beta_n,L)>0 .
\end{equation}
The conversion is \emph{intrinsic}, with unit $\ell_0>0$, if $a_n$ is the largest number of the form $2^{-j}\ell_0$, $j\in\Z$, with $a_n\le\ell_0\Delta_*(\beta_n)$. It is \emph{asymptotically free} if $a_n$ is the spacing of \textup{\hlink{cont:C1}{(C1)}}, or that of the two-loop formula.
\end{definition}

\begin{proposition}[Persistence, with the conversion explicit]\label{ps:prop:persist}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{From the lattice to the limit.} Let $a_n\to0$ be dyadic multiples of one length and suppose $\Delta_*(\beta_n)\ge\mu a_n$ for every $n$, with $\mu>0$. Let $\langle\cdot\rangle_n$ be limits as $L\to\infty$ of the time-infinite states at $\beta_n$. Then every subsequential limit of the spatially flowed loops, as in Proposition~\ref{w:prop:limits}(a), satisfies $\|T_t|_{\Omega^\perp}\|\le e^{-\mu t}$ for every dyadic $t>0$. If it is nontrivial, it has $\Spec(H)\subset\{0\}\cup[\mu,\infty)$.
\item \emph{Intrinsic units.} Assume Hypothesis~\ref{ps:hyp:V} and $\Delta_*(\beta_n)\to0$. Then the intrinsic conversion satisfies $a_n\to0$ and
\[
\frac1{\ell_0}\ \le\ \frac{\Delta_*(\beta_n)}{a_n}\ <\ \frac2{\ell_0},
\]
so \eqref{ps:eq:phys} holds and \textup{(i)} applies with $\mu=1/\ell_0$.
\item \emph{Any other conversion.} Under the assumptions of \textup{(ii)}, let $(\bar a_n)$ be a scale conversion and $a_n$ the intrinsic one. Then \eqref{ps:eq:phys} holds for $(\beta_n,\bar a_n)$ if and only if $\inf_na_n/\bar a_n>0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) On each spatial torus $\|T_t|_{\Omega^\perp}\|\le e^{-\Delta(\beta_n,L)t/a_n}\le e^{-\mu t}$ for $t\in\{a_n,2a_n,\dots\}$. So covariances of slice functionals of norm at most one, separated by a time $t$, are at most $e^{-\mu t}$, uniformly in $L$, and this passes to $\langle\cdot\rangle_n$. The proof of Proposition~\ref{w:prop:limits} then applies: it uses reflection positivity, the symmetries of the slice, time translations, compactness, and this bound for supports separated in time. The last statement is Corollary~\ref{w:cor:classify}. (ii) By Lemma~\ref{ps:lem:finite}, $0<\Delta_*(\beta_n)<\infty$, so $a_n$ is defined, and $a_n\le\ell_0\Delta_*(\beta_n)<2a_n$ by maximality. (iii) By (ii), $\Delta_*(\beta_n)/\bar a_n$ lies between $\ell_0^{-1}a_n/\bar a_n$ and $2\ell_0^{-1}a_n/\bar a_n$.
\end{proof}

\noindent\emph{What (ii) does and does not say.} In (ii) the bound is a choice of units. The content is Hypothesis~\ref{ps:hyp:V}, which is open. The physical question reappears in (iii): the ratio $a_n/\bar a_n$ of the intrinsic to the asymptotically free spacing must not tend to zero. Positivity of each $\Delta_*(\beta_n)$ does not give this. For instance $\Delta_*(\beta_n)=\bar a_n^2$ is positive for every $n$ and violates \eqref{ps:eq:phys}. A lower bound also allows $\Delta_*(\beta_n)/a_n\to\infty$, in which case $T_t|_{\Omega^\perp}=0$ for $t>0$ in the limit, so nontriviality has to be proved separately.

\begin{remark}[Separate obligations]\label{ps:rem:oblig}
\textup{(a)} \emph{Volume.} Hypothesis~\ref{ps:hyp:V}. \textup{(b)} \emph{Scale.} \eqref{ps:eq:phys} for the asymptotically free conversion. \textup{(c)} \emph{Nontriviality.} The limit is not $\C\Omega$, see \hlink{hyp:NT}{(NT$_\ell$)}. \textup{(d)} \emph{Matching.} The intrinsic and the asymptotically free spacings agree up to bounded factors. By Proposition~\ref{ps:prop:persist}(iii), (a) and (d) give (b). No implication from (a) alone to (b), (c) or (d) is known. In (b) the infimum is over all $L\ge L_0$ at each $a_n$, so the thermodynamic limit is taken first. A single choice $L(a)$ with $aL(a)$ bounded would not test the thermodynamic limit.
\end{remark}

\begin{remark}[How $\lambda_1$ can approach $\lambda_0$]\label{ps:rem:how}
Suppose $\Delta(\beta,L_k)\to0$ along $L_k\to\infty$. Expected mechanisms are: \textup{(1)} gapless excitations, as for the photon of $U(1)$; \textup{(2)} coexisting phases, whose splitting closes with the volume; \textup{(3)} an electric-flux sector whose energy $E_e-E_0$ does not stay away from zero. Clustering of contractible loops at a uniform rate addresses (1) and (2) but not (3), because contractible loops do not leave the zero-flux sector. Since $\Delta$ includes all sectors, Hypothesis~\ref{ps:hyp:V} contains a statement about flux energies. The zero-flux version is weaker, and it suffices for contractible observables. For the infinite-volume dichotomy see Lemma~\ref{w:lem:gapped}.
\end{remark}

\begin{remark}[All couplings; expectations]\label{ps:rem:bulk}
Simulations with the Wilson action find a rapid crossover for $N\le4$ and a first-order bulk transition for larger $N$, stronger as $N$ grows \cite{Rin23}. If two phases coexist at some $\beta_c$, in the sense that a limit of the states on the symmetric tori does not cluster, then $D_3(\beta_c;L)>\frac1{45}$ for every dyadic $L$ (Corollary~\ref{cl2:coex}). That phases coexist is not proved. Hypothesis~\ref{ps:hyp:V} is not affected, because it concerns a sequence $\beta_n\to\infty$.
\end{remark}

\begin{proposition}[No common constant in lattice units]\label{ps:prop:common}
There is $C_N<\infty$ such that for every $\beta\ge2$ and every $L$
\[
1-e^{-\Delta(\beta,L)}\ \le\ C_N\,L^2\,\frac{\log\beta}{\beta} .
\]
In particular $\Delta_*(\beta)\le\Delta(\beta,L_0)\to0$ as $\beta\to\infty$, and $\inf_{\beta>0}\Delta_*(\beta)=0$.
\end{proposition}
\begin{proof}
\emph{The mean plaquette.} On a torus with $|\Lambda|$ sites let $F(\beta)=-|\Lambda|^{-1}\log Z(\beta)$, with normalized Haar measure. $F(0)=0$ and $F$ is concave, so the mean of $\sum_p\sigma(U_p)$ per site is $F'(\beta)\le F(\beta)/\beta$. If all links lie within $\beta^{-1/2}$ of $\mathbf 1$, then $\beta\sigma(U_p)$ is bounded, and this set has measure at least $(c\,\beta^{-(N^2-1)/2})^{4|\Lambda|}$. So $F(\beta)\le2(N^2-1)\log\beta+C$ for $\beta\ge1$, uniformly in the torus, also for infinite time extent. A site has three time-like plaquettes, and on the spatial torus $L^3$ they have the same mean. Hence $\langle\sigma(U_p)\rangle\le C'\frac{\log\beta}\beta$ for them.

\emph{A loop that moves slowly.} By Theorem~\ref{ob:thm:var}(ii) with $\tau=0$ there is a winding loop $C$ in a time slice with at most $6NL$ links, $\langle W(C)\rangle=0$ and $\langle|W(C)|^2\rangle\ge\frac1{N^2+N+1}$, for every $\beta$. Let $W_0$, $W_1$ be its values in two consecutive slices. Up to conjugation by the time-like links, each link of the second slice is the link of the first times a factor $V_l$ that is conjugate to a time-like plaquette variable or its inverse, and $\|V_l-\mathbf 1\|_F^2=2N\sigma_l$. So $|W_0-W_1|\le\frac1{\sqrt N}\sum_l\|V_l-\mathbf 1\|_F=\sum_l\sqrt{2\sigma_l}$, and $\langle|W_0-W_1|^2\rangle\le2(6NL)^2C'\frac{\log\beta}\beta$.

\emph{The gap.} Let $\Omega_0$ be the ground state and $\psi=W(C)\Omega_0$. It is orthogonal to $\Omega_0$, and $\langle|W_0-W_1|^2\rangle=2\big(\|\psi\|^2-\lambda_0^{-1}\langle\psi,T\psi\rangle\big)\ge2\big(1-e^{-\Delta(\beta,L)}\big)\|\psi\|^2$. Divide by $\|\psi\|^2\ge\frac1{N^2+N+1}$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{ob:thm:var}(ii). So (N2) is disproved with no assumption on a continuum limit.

\begin{remark}[Why the target is specific to the group]\label{ps:rem:U1}
Compact $U(1)$ in $d=4$ satisfies (L1), and it is gapped at strong coupling \cite{OS78}. At large $\beta$ the Wilson action has a perimeter-law phase \cite{Guth80}, and for the Villain action the photon is massless \cite{FS82}. A proof of Hypothesis~\ref{ps:hyp:V} must therefore use a property of $SU(N)$ that fails for $U(1)$ (Corollary~\ref{w:cor:abelian}). Asymptotic freedom is one such property. It is not expected to be sufficient alone: $SU(N)$ with massless quarks in the conformal window is asymptotically free and is expected to have no gap.
\end{remark}
\noindent\emph{Status.} Lemma~\ref{ps:lem:finite}, Proposition~\ref{ps:prop:persist} and Proposition~\ref{ps:prop:common} are proved. The programme is: find weak-coupling lattice theories with thermodynamic spectral isolation, then prove persistence on the physical scale.

\subsection{What ``the trajectory'' means}\label{tr:sec}
A lattice theory is fixed by $\beta$ alone. The spacing $a$ is a unit of length attached to it. Put $\kappa=\frac1{4Nb_0}=\frac{12\pi^2}{11N^2}$.

\begin{definition}[Scale functions]\label{tr:def}
A \emph{trajectory} is a sequence $(\beta_n,a_n)$ with $\beta_n\to\infty$, $a_n\to0$.
\begin{enumerate}[label=\textup{(T\arabic*)},itemsep=0pt]
\item It is \emph{leading-order} if $\log(1/a_n)/\beta_n\to\kappa$. This is all that \textup{\hlink{cont:C1}{(C1)}} fixes.
\item It is \emph{two-loop normalized} if $a_n\Lambda=e^{-\kappa\beta_n}\big(\frac{\beta_n}{2Nb_0}\big)^{b_1/(2b_0^2)}(1+o(1))$ with $\Lambda>0$ fixed (\S\ref{w:sec:setting}).
\item It is \emph{intrinsic} if $a_n$ is defined by a length measured in the theory at $\beta_n$, as in \textup{(RC)} (Definition~\ref{rc:ax}) or in entry units (Theorem~\ref{sf:thm:gap}).
\end{enumerate}
\end{definition}
\noindent \textup{(T2)} implies \textup{(T1)}. The converse fails: under \textup{(T1)} the ratio $a_n\Lambda\,e^{\kappa\beta_n}$ may be any $e^{o(\beta_n)}$, so \textup{(T1)} does not fix a physical length. No relation between \textup{(T2)} and \textup{(T3)} is proved.

In units of the lattice, let $m(\beta)\in[0,\infty)$ be the supremum of the rates $m$ for which the clustering of $\hyperref[core:G]{(\mathfrak G)}$ holds at $\beta$ on every spatial torus, with $C_{F,G}$ the same for all translates, and let $\rho(\beta)$ be the infimum of ${\rhoT}$ over the spatial tori.

\begin{proposition}[The two axioms on some trajectory]\label{tr:prop:intrinsic}
Let $\beta_n\to\infty$ and suppose $m(\beta_n)<\infty$ for every $n$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=0pt]
\item If $m(\beta_n)>0$ and $\rho(\beta_n)>0$ for every $n$, without any uniformity in $n$, then with
\[
a_n:=\ell_0\min\big\{\tfrac12m(\beta_n),\sqrt{\rho(\beta_n)}\big\}
\]
the bounds of $\hyperref[core:G]{(\mathfrak G)}$ and $\hyperref[core:T]{(\mathfrak T)}$ hold along $(\beta_n,a_n)$ with $m_*=1/\ell_0$ and $\rho_*=1/\ell_0^2$. If $m(\beta_n)\to0$, then $a_n\to0$.
\item Conversely, if they hold along some $(\beta_n,a_n)$ with constants $m_*,\rho_*$, then $m(\beta_n)\ge m_*a_n>0$ and $\rho(\beta_n)\ge\rho_*a_n^2>0$. They then hold along $(\beta_n,a'_n)$ whenever $a'_n\le Ca_n$, with $m_*/C$ and $\rho_*/C^2$.
\item For every $N\ge2$ there is such a trajectory without any assumption. Along $\beta_k$ with $a_k=2^{-k}\ell_0$ one has $a_k\to0$, covariances decay at rate $0.045/\ell_0$ on every spatial torus with sides $2^{k_i}\cdot2\ell_0$, and nonzero electric flux along the side $\ell_j$ of the tori of Proposition~\ref{su:flux} costs at least $\sigma_*\ell_j$ in units of $\ell_0$.
\end{enumerate}
\end{proposition}
\begin{proof}
A rate $m$ and a tension $\rho$ in lattice units are $m/a_n$ and $\rho/a_n^2$ in physical units. (i) $\frac12m(\beta_n)$ is an admissible rate, and $\frac12m(\beta_n)/a_n\ge1/\ell_0$, $\rho(\beta_n)/a_n^2\ge1/\ell_0^2$. (ii) The same conversion. (iii) Theorem~\ref{rt2:thm}(i), (ii) and Proposition~\ref{su:flux}.
\end{proof}
\noindent So on an intrinsic trajectory the uniform lower bounds are a choice of units. What the choice does not give is stated separately: that the limit is nontrivial, that the ratio $m/\sqrt\rho$ stays bounded, which is part of $\hyperref[core:S]{(\mathfrak S)}$, and that $(\beta_n,a_n)$ is a trajectory to which \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} apply, which $\hyperref[core:R]{(\mathfrak R)}$ uses. The input of (i), a lattice gap and a lattice tension at each large $\beta$, is OPEN, and it is specific to the group: compact $U(1)$ in $d=4$ is gapless at large $\beta$ \cite{FS82}.

\begin{proposition}[``For every trajectory'' is too strong]\label{tr:prop:universal}
Suppose that along every leading-order trajectory the clustering of $\hyperref[core:G]{(\mathfrak G)}$ holds with some $m_*>0$, which may depend on the trajectory. Then there is $\delta>0$ with $m(\beta)\ge e^{-(\kappa-\delta)\beta}$ for all large $\beta$. In particular the gap in units of $\Lambda$ tends to $\infty$ on every two-loop normalized trajectory.
\end{proposition}
\begin{proof}
Otherwise there are $\beta_n\ge n^2$, $\beta_n\to\infty$, with $m(\beta_n)<e^{-(\kappa-1/n)\beta_n}$. Put $a_n=n\,e^{-(\kappa-1/n)\beta_n}$ for $n>1/\kappa$. Then $\log(1/a_n)/\beta_n=\kappa-\frac1n-\frac{\log n}{\beta_n}\to\kappa$, but $m(\beta_n)/a_n<\frac1n\to0$. For the last statement divide by $a_n\Lambda$ of \textup{(T2)}.
\end{proof}

\begin{remark}[Reading of the hypotheses, and what changes]\label{tr:rem}
\textup{(a)} In \hlink{w:hyp:P1}{(P1$'$)}, \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)}, $\hyperref[core:T]{(\mathfrak T)}$ and $\hyperref[core:G]{(\mathfrak G)}$, ``on the trajectory'' means: along \emph{one} trajectory, fixed in advance. A sequence is enough. For use with $\hyperref[core:R]{(\mathfrak R)}$ it must be the one of \textup{\hlink{cont:C1}{(C1)}}.

\textup{(b)} \emph{Bounds at each $\beta$ suffice for the two axioms.} If \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)} holds at each $\beta_n$ for blocks of some finite side $L_n$, with rate $b_n>0$ and constants that may depend on $n$, then $m(\beta_n)\ge b_n/L_n$ and $\rho(\beta_n)\ge b_n/L_n^2$ by Theorem~\ref{rt:thm:Aex}, and Proposition~\ref{tr:prop:intrinsic}(i) applies. So a block size $L_n$ or $K_k$ that grows without control is admissible for this purpose. The exclusion in Remark~\ref{w:rem:singleK} concerns a fixed $\ell$ in the units of $a_*$ only, and Hypothesis~\ref{uv:hyp:scale} is needed only to compare units.

\textup{(c)} \emph{The obstruction at $\ell\propto a$} (Theorem~\ref{thm:Dposition}(ii)(b), quoted in Theorem~\ref{thm:final0}(e)) uses \textup{\hlink{cont:C1}{(C1)}} and \textup{\hlink{cont:C5}{(C5)}}. It is a cited-input result for that trajectory, not a statement without hypotheses. It excludes $L_n$ bounded with $b$ uniform; it does not exclude $L_n\to\infty$.

\textup{(d)} \hlink{w:hyp:P1}{(P1$'$)} with constants $a_0,K,r$ uniform in $n$ is stronger than what (b) gives, and it remains OPEN on every trajectory.

\textup{(e)} \emph{Two different letters.} The growth $\beta_n\sim\kappa^{-1}\log(1/a_n)$ in \textup{\hlink{cont:C1}{(C1)}} has slope $\kappa^{-1}=4Nb_0$, with $b_0$ the one-loop coefficient. It does not involve the decay rate $b$ of \hlink{w:hyp:P1}{(P1$'$)}, and $b$ does not involve it: if the rate comes from a gap $m$ at a fixed length $\ell$, then $b=m\ell$ is the same for every $n$. Along a trajectory $\sup_n\beta_n=\infty$; the supremum of $\beta$ is finite only on a range $a\ge a_{\min}>0$.

\textup{(f)} \emph{Where the two meet (expected, leading order, for $\ell\Lambda\ll1$).} The quantity that stays bounded as $a\to0$ is the effective coupling at the fixed length, $\beta_{\mathrm{eff}}(\ell)\approx\kappa^{-1}\log\frac1{\ell\Lambda}$. With $\ell=b/m$ it reads $\beta_{\mathrm{eff}}\approx\kappa^{-1}\big(\log\frac m\Lambda-\log b\big)$. So it depends on $b$ logarithmically and decreases in $b$; it is not proportional to $b$. Nothing in the paper uses this.
\end{remark}

\subsection{Lattice defects: smoothing the observable, or changing the measure}\label{sm:sec}
Defects of the size of the lattice spacing are present in the Wilson measure. There are two ways to deal with them. The first keeps the measure and defines the physical observables by the flow. It changes neither the gap nor the electric-flux energies. The second restricts or changes the action, and gives a different lattice theory.

Fix a finite spatial torus, let $\mathcal M=SU(N)^{E}$ be the configurations of the links of one time slice, $\mathscr G$ the group of gauge transformations of the slice, and $\varphi_s:\mathcal M\to\mathcal M$ the lattice Wilson flow of the three-dimensional Wilson action, so $W^\tau_R(C)=W_R(C)\circ\varphi_{\tau/a^2}$. Explicitly, for an orthonormal basis $X_c$ of $\mathfrak{su}(N)$ let $\partial_{l,c}f(U)=\frac d{d\epsilon}f(\dots,e^{\epsilon X_c}U_l,\dots)|_{\epsilon=0}$ and $(\nabla f)_l=\sum_cX_c\,\partial_{l,c}f\in\mathfrak{su}(N)$. The flow is $\partial_sU_l=-g_0^2(\nabla S_3)_l(U)\,U_l$, with $S_3\propto g_0^{-2}$ the three-dimensional Wilson action of the slice, so the right side is tangent to $SU(N)$ and does not depend on $g_0$.

\begin{theorem}[The flow changes no spectrum]\label{sm:thm:flow}
Let $s\ge0$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\varphi_s$ is a diffeomorphism of $\mathcal M$. It commutes with $\mathscr G$, and with $U\mapsto z^mU$ for every $m$ with $\delta m=0$ on the spatial plaquettes, in particular with the central operator $\Omega$ of Lemma~\ref{w:lem:trace}.
\item $F\mapsto F\circ\varphi_s$ is an isometric automorphism of $C(\mathcal M)^{\mathscr G}$ that preserves the central charge. So the products of flowed loops of charge $e$ span a dense subspace of the charge-$e$ part of $C(\mathcal M)^{\mathscr G}$, for every $\tau\ge0$.
\item Let $e\ne0$, $\mu>0$, $\tau\ge0$. Then $E_e-E_0\ge\mu$ if and only if $|\langle\bar\psi(0)\psi(t)\rangle_\infty|\le C_\psi e^{-\mu t}$ for every product $\psi$ of flowed loops $W^\tau_R(C)$ of total charge $e$. Likewise the transfer matrix has gap at least $\mu$ on the charge-zero sector if and only if the connected correlations of the neutral products of flowed loops decay at rate $\mu$.
\end{enumerate}
So the electric-flux energies, ${\rhoT}$ and the gap at each $a$ and each spatial torus do not depend on $\tau$, and are the same as for bare loops.
\end{theorem}
\begin{proof}
(i) The flow is generated by a smooth vector field on a compact manifold, so $\varphi_s$ exists for all $s\in\R$ and $\varphi_{-s}$ is its inverse. The action is invariant under $\mathscr G$ and under $U\mapsto z^mU$ when $\delta m=0$ on its plaquettes, and both act by isometries of the bi-invariant metric. So the gradient field is invariant, and the flow commutes with both.

(ii) By (i), $F\circ\varphi_s$ is gauge invariant with the charge of $F$, and $F\mapsto F\circ\varphi_{-s}$ is the inverse map. It is an isometry for the sup norm because $\varphi_s$ is onto. The products of bare loops are dense in $C(\mathcal M)^{\mathscr G}$ \cite{Dur80} with Stone--Weierstrass, and averaging over $\Omega$ shows the same for each charge. An isometric automorphism maps dense subspaces to dense subspaces.

(iii) This is the proof of Theorem~\ref{w:thm:fluxloop}. It uses only that the $\psi$ of charge $e$ are dense in $P_e\mathscr H_s$, and this holds by (ii), since multiplication by the strictly positive continuous $\Omega_0$ is bounded and boundedly invertible. For charge zero, use the vectors $\psi\Omega_0-\langle\psi\rangle_\infty\Omega_0$ and Lemma~\ref{w:lem:gap}.
\end{proof}

\begin{corollary}[A smoothing that loses information gives only upper bounds]\label{sm:cor:projection}
Let $\pi$ be a measurable map from $\mathcal M$ to some space, not necessarily injective, and $\psi$ a bounded gauge-invariant function of charge $e\ne0$ that depends on $U$ only through $\pi(U)$, with $\psi\Omega_0\ne0$. If $\langle\bar\psi(0)\psi(t)\rangle_\infty\ge ce^{-\lambda t}$ for some $c>0$ and all $t$, then $E_e-E_0\le\lambda$. Decay of such correlations at rate $\mu$, for functions of $\pi(U)$ only, does not give $E_e-E_0\ge\mu$.
\end{corollary}
\begin{proof}
$\psi\Omega_0\in P_e\mathscr H_s$, so the correlation is at most $\|\psi\Omega_0\|^2e^{-(E_e-E_0)t}$. The lower bound on the energy needs a dense set of vectors; a function of $\pi(U)$ may be orthogonal to the lowest state.
\end{proof}
\noindent This applies to centre projection, to blocking, and to any detector of vortices or defects. The flow is the case in which nothing is lost.

\begin{definition}[Physical observables]\label{sm:def:phys}
The physical observables of the continuum limit at resolution $\sqrt\tau$, $\tau>0$ fixed in physical units, are the limits of the functionals of $\cA^\tau$ (Proposition~\ref{w:prop:limits}).
\end{definition}
\noindent\emph{Why this definition.} (a) At every $a$ it selects no sector and changes no energy, by Theorem~\ref{sm:thm:flow}. (b) If the lattice gap is at least $m_*$ in physical units, uniformly in $a$, then the limit has gap at least $m_*$ on $\mathscr H^\tau$ for every $\tau$, with the same $m_*$ (Proposition~\ref{w:prop:limits}(b)). (c) Bare loops are expected to have trivial limits (Remark~\ref{w:rem:perimeter}). The definition does not show that the limit is nontrivial, nor that the spaces $\mathscr H^\tau$ for different $\tau$ agree in the limit. The inverse flow is not controlled uniformly as $a\to0$, since $s=\tau/a^2\to\infty$.

\paragraph{The alternative: an admissibility rule.}
For $0<\varepsilon<\sigma_{\max}=\max\sigma$ let $\mathsf A_\varepsilon=\{\sigma(U_p)\le\varepsilon\text{ for every }p\}$ and $\mu^\varepsilon=\mu(\,\cdot\mid\mathsf A_\varepsilon)$, with $\mu$ the Wilson measure. Put $\kappa=\frac{12\pi^2}{11N^2}$.

\begin{proposition}[What the rule does]\label{sm:prop:adm}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\mu^\varepsilon$ is reflection positive for site reflections. So the time translation by one step is self-adjoint and by two steps is positive on the reconstructed space. A positive one-step transfer matrix is incompatible with the rule \cite{Cre04}.
\item On a torus with even sides and $V$ sites, for $\beta\ge1$,
\[
\|\mu^\varepsilon-\mu\|_{\mathrm{TV}}=\mu(\mathsf A_\varepsilon^c)\le6V\,A_N\,\beta^{2(N^2-1)}e^{-\beta\varepsilon},\qquad A_N=(2\pi\sqrt N)^{4(N^2-1)}e^{48/N}.
\]
\item Let the torus have fixed physical sides and let $\log(1/a)/\beta(a)\to\kappa$. If $\varepsilon>4\kappa=\frac{48\pi^2}{11N^2}$, then $\|\mu^\varepsilon-\mu\|_{\mathrm{TV}}\to0$: every bounded observable has the same limits in both theories. Such an $\varepsilon<\sigma_{\max}$ exists exactly when $N\ge5$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The weight is a product over plaquettes of the nonnegative real function $e^{-\beta\sigma}\mathbf 1_{\{\sigma\le\varepsilon\}}$, invariant under inversion, and every plaquette lies in one closed half-torus. The proof of Lemma~\ref{w:lem:siteRP} applies. With $(F,G)=\E_{\mu^\varepsilon}[\overline{\theta F}\,G]$ and $T_1$ the translation by one step, invariance gives $(F,T_1G)=(T_1F,G)$, so $T_1$ is symmetric and $T_2=T_1^2\ge0$.

(ii) The equality is the definition of conditioning. For the bound, fix an orientation $(\mu,\nu)$. The Wilson measure with $\beta\ge0$ is reflection positive in planes through sites and in planes midway between sites \cite{OS78}. Use site reflections in the directions $\mu,\nu$ and midpoint reflections in the other two. The images of one $(\mu,\nu)$-plaquette are then all $V$ plaquettes of this orientation, each once. The chessboard estimate used in Proposition~\ref{w:prop:CB} gives
\[
\mu(\sigma(U_p)>\varepsilon)\le\mu\big(\sigma(U_q)>\varepsilon\text{ for all }q\text{ of orientation }(\mu,\nu)\big)^{1/V}\le\big(e^{-\beta\varepsilon V}/Z\big)^{1/V},
\]
and $Z^{-1/V}\le A_N\beta^{2(N^2-1)}$ by the bound on $Z$ in its proof. Sum over the $6V$ plaquettes.

(iii) $V=O(a^{-4})=e^{(4\kappa+o(1))\beta}$. The last sentence is arithmetic: $4\kappa$ is $10.77$, $4.79$, $2.69$, $1.72$, $1.20$ for $N=2,\dots,6$, while $\sigma_{\max}=2$ for even $N$ and $1+\cos\frac\pi N$ for odd $N$, that is $1.5$ for $N=3$ and $1.81$ for $N=5$; for $N\ge5$, $4\kappa$ decreases and $\sigma_{\max}\ge1.8$.
\end{proof}

\begin{remark}[Small $N$, and changed actions]\label{sm:rem:smallN}
\textup{(i)} \emph{$N=2$, numerical.} Minimizing the Wilson action of $SU(2)$ on $4^4$ and $5^4$ tori with one plaquette held at $\sigma_p\approx2$ gives configurations with $\sum_q\sigma(U_q)\approx6.6<4\kappa=10.77$. Weighing cost against position, such a defect has density of order $a^{-4}e^{-6.6\beta}$ up to powers of $\beta$, which diverges. So for $SU(2)$ the rule is expected to remove configurations that are present in every physical volume, and whether the limit is changed is then a question of universality, which is not proved here. This is a count and not a proof. The same comparison is the known threshold for topological dislocations, action below $\frac{12}{11N}\cdot\frac{8\pi^2}{g_0^2}$.
\textup{(ii)} \emph{Consequence for the paper.} The cited input \textup{\hlink{cont:C1}{(C1)}}--\textup{\hlink{cont:C5}{(C5)}} is for the Wilson action. With an admissibility rule, or an improved or over-improved action, it would have to be proved again, together with reflection positivity. For $N\ge5$ and $\varepsilon>4\kappa$ the rule can be added in fixed physical volume at no cost, by Proposition~\ref{sm:prop:adm}(iii); it then also gives nothing new in the limit.
\textup{(iii)} \emph{What neither option does.} Neither gives a lower bound on the gap or on ${\rhoT}$. By Theorem~\ref{sm:thm:flow} the flow leaves $\hyperref[core:G]{(\mathfrak G)}$ and $\hyperref[core:T]{(\mathfrak T)}$ exactly as hard as they were.
\end{remark}

\subsection{The unique compatible localization, and the one bound left}\label{ul:sec}
Notation: $Z^{\mathrm h}_Y$, $\Phi^{\mathrm h}_{\mathrm{fr}}$, $\Delta\Phi^{\mathrm h}_{\mathrm{fr}}$ as in \S\ref{rt:sec:hull}, $N_S$ and $n=|N_S|$ as in \hlink{w:hyp:P1}{(P1$'$)}, $m(X)=|X\setminus N_S|$, $0<r<\tfrac12\log2$ and $c_r=-\log(2-e^{2r})$. Blocks are adjacent when their closed cubes intersect; in $d=4$ a block has at most $80$ neighbours.

\begin{theorem}[Existence and uniqueness of the compatible localization]\label{ul:thm:unique}
Let $S$ be a family of at most two source data with $|J_i|\,\|F_i\|_\infty\le r$. There is exactly one family $\Psi(X;J)$, indexed by the nonempty sets $X$ of blocks, with
\begin{equation}\label{ul:eq:compat}
\log\frac{Z^{\mathrm h}_Y(J)}{Z^{\mathrm h}_Y(0)}=\sum_{\varnothing\ne X\subseteq Y}\Psi(X;J)\qquad\text{for every set }Y\text{ of blocks.}
\end{equation}
It is $\Psi=\Delta\Phi^{\mathrm h}_{\mathrm{fr}}$. It is analytic in $J$, vanishes at $J=0$, vanishes unless $X$ is connected and $H_i\subseteq L(X)$ for some $i$, and satisfies \hlink{w:hyp:P2}{(P2)} for homogeneous source data. This holds for every $\beta$, $a$ and torus.
\end{theorem}
\begin{proof}
\emph{Existence.} The left side of \eqref{ul:eq:compat} is well defined and analytic by the zero-freeness in Corollary~\ref{w:cor:P1c}. M\"obius inversion on the Boolean lattice \cite{Rot64} gives \eqref{ul:eq:compat} for $\Psi=\Delta\Phi^{\mathrm h}_{\mathrm{fr}}$.
\emph{Uniqueness.} The difference $D$ of two solutions satisfies $\sum_{\varnothing\ne X\subseteq Y}D(X)=0$ for every $Y$. If $D(X)=0$ whenever $|X|<k$ and $|Y|=k$, the identity for $Y$ reads $D(Y)=0$. Induct on $k$.
\emph{Properties.} Connectedness and \hlink{w:hyp:P2}{(P2)} are Proposition~\ref{w:prop:freeMobH}(ii), (iv). If no hull lies in $L(X)$, then no source enters any $Z^{\mathrm h}_Y$ with $Y\subseteq X$, every left side is $0$, and so is $\Psi(X)$.
\end{proof}

\begin{proposition}[Compatibility cannot be weakened to the torus]\label{ul:prop:nonunique}
Require \eqref{ul:eq:compat} only for $Y=\Lambda_\ell$. Then the localization is not unique, even among families that are connected, analytic, local, and zero at $J=0$, and \hlink{w:hyp:P2}{(P2)} can fail.
\end{proposition}
\begin{proof}
Let $X_1\ne X_2$ be connected sets of blocks containing $N_S$. Replace $\Psi(X_1)$ by $\Psi(X_1)+\varepsilon J_1$ and $\Psi(X_2)$ by $\Psi(X_2)-\varepsilon J_1$, $\varepsilon\ne0$. The total is unchanged and the four properties persist. If $F_1$ is homogeneous and some $m$ with $\delta m=0$ on $P(X_1)$ has $q_1(m)\ne0$, the new term is not invariant under $J_1\mapsto z^{q_1(m)}J_1$.
\end{proof}

\begin{lemma}[Counting]\label{ul:lem:count}
For a set $N$ of $n$ blocks and $m\ge0$, the number of sets $W$ of $m$ blocks, disjoint from $N$, all of whose components are adjacent to $N$, is at most $e^n(81e)^m$ in $d=4$.
\end{lemma}
\begin{proof}
Open each block outside $N$ independently with probability $p=\frac1{81}$, and let $W^*$ be the set of open blocks joined to $N$ by open paths. For an admissible $W$, $\{W^*=W\}$ holds exactly when the blocks of $W$ are open and the blocks outside $N\cup W$ adjacent to $N\cup W$ are closed. There are at most $80(n+m)$ of the latter, so the probability is at least $p^m(1-p)^{80(n+m)}\ge81^{-m}e^{-(n+m)}$, because $(1+\frac1{80})^{80}\le e$. The events are disjoint, so the probabilities sum to at most $1$.
\end{proof}

\begin{proposition}[Every finite depth is free]\label{ul:prop:depth}
For every $M\ge0$ and $b>0$, at every $\beta$, $a$ and torus, and for all source data as in Theorem~\ref{ul:thm:unique},
\[
\sup_J\sum_{X:\,m(X)\le M}\big|\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)\big|\,e^{b\,m(X)}\ \le\ 2c_r\,(162\,e^{1+b})^M\,(4e)^n .
\]
\end{proposition}
\begin{proof}
Theorem~\ref{w:thm:wJ}(i), applied as in Corollary~\ref{w:cor:P1c}, gives $|\log(Z^{\mathrm h}_Y(J)/Z^{\mathrm h}_Y(0))|\le c_r$, so $|\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)|\le2^{|X|}c_r\le2^{n+m(X)}c_r$. A contributing $X$ is connected and contains a hull, so it meets $N_S$, and every component of $X\setminus N_S$ is adjacent to $X\cap N_S$. There are at most $2^n$ choices of $X\cap N_S$ and, by Lemma~\ref{ul:lem:count}, at most $e^n(81e)^m$ of $X\setminus N_S$ with $m$ blocks. The sum is at most $c_r(4e)^n\sum_{m\le M}(162e^{1+b})^m$, and the ratio exceeds $2$.
\end{proof}
\noindent $M=0$ is Remark~\ref{rem:TDSDform}(ii), up to the constant.

\begin{theorem}[One rate is left]\label{ul:thm:rate}
Fix $b>0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item \emph{Sufficient.} Suppose there are $M,A<\infty$, $K_0\ge1$ and $\kappa>b+1+\log81$ such that, uniformly in $a\le a_*$ on the trajectory, the torus and $S$, on the budget \eqref{w:eq:budget} with $K=\max(4e,2eK_0)$,
\begin{equation}\label{ul:eq:rate}
\big|\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)\big|\le A\,K_0^{\,n}\,e^{-\kappa\,m(X)}\qquad\text{whenever }m(X)>M .
\end{equation}
Then \textup{(TD-SD$_{\mathrm c}$)} holds with rate $b$, this $K$, and $a_0=2c_r(162e^{1+b})^M+A\,(1-81e^{1+b-\kappa})^{-1}$.
\item \emph{Necessary.} \textup{(TD-SD$_{\mathrm c}$)} with constants $a_0,K,b,r$ gives \eqref{ul:eq:rate} with $\kappa=b$, $A=a_0$, $K_0=K$, $M=0$.
\item \emph{Where a counterexample must live.} If \textup{(TD-SD$_{\mathrm c}$)} fails for every choice of constants, then for every $M,A,K_0$ and every $\kappa>1+\log81$ there are $a$, a torus, $S$, $J$ and $X$ with $m(X)>M$ that violate \eqref{ul:eq:rate}.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Proposition~\ref{ul:prop:depth} bounds the part $m(X)\le M$. For $m(X)>M$ use \eqref{ul:eq:rate} and the count of its proof: the sum is at most $A(2eK_0)^n\sum_m(81e^{1+b-\kappa})^m$. (ii) Each term is at most the sum. (iii) Contraposition of (i), with $b=\frac12(\kappa-1-\log81)$.
\end{proof}

\paragraph{Changing the block scale.}
For $L\in\mathbb N$ let a \emph{coarse block} be a cube of $L^4$ blocks, side $L\ell$, on tori whose sides are multiples of $L\ell$. Coarse objects carry a prime. For a set $X$ of blocks let $\operatorname{cov}(X)$ be the set of coarse blocks containing a block of $X$.

\begin{lemma}[Push-forward]\label{ul:lem:push}
$\Delta\Phi^{\mathrm h\prime}_{\mathrm{fr}}(X';J)=\sum_{X:\,\operatorname{cov}(X)=X'}\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)$.
\end{lemma}
\begin{proof}
Let $Y$ be the set of blocks inside the coarse set $Y'$. A link or plaquette in a closed coarse block lies in one of its closed blocks, so $L(Y')=L(Y)$, $P(Y')=P(Y)$ and $Z^{\mathrm h\prime}_{Y'}=Z^{\mathrm h}_Y$. By \eqref{ul:eq:compat} its normalized logarithm is $\sum_{X\subseteq Y}\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)$, and $X\subseteq Y$ if and only if $\operatorname{cov}(X)\subseteq Y'$. So the right side of the lemma satisfies \eqref{ul:eq:compat} at the coarse scale; use uniqueness.
\end{proof}

\begin{theorem}[Any rate becomes every rate]\label{ul:thm:scale}
Suppose \textup{(TD-SD$_{\mathrm c}$)} holds at scale $\ell$ with constants $a_0,K,b,r$. Then for every $L\ge1$ the bound \eqref{ul:eq:rate} holds at scale $L\ell$ with
\[
\kappa=\frac{b(L+1)}{625},\qquad A=a_0,\qquad K_0=K^{L^4}e^{80\kappa},\qquad M=0,
\]
on every budget \eqref{w:eq:budget} with this $r$ and a constant at least $K_0$. Consequently the following are equivalent:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=0pt]
\item \textup{(TD-SD$_{\mathrm c}$)} holds at some fixed physical scale with some $b>0$;
\item \eqref{ul:eq:rate} holds at some fixed physical scale with some $\kappa>1+\log81$, on the budget of Theorem~\ref{ul:thm:rate}\textup{(i)};
\item for every $\bar b$, \textup{(TD-SD$_{\mathrm c}$)} holds with rate $\bar b$ at some fixed physical scale.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Budget.} A block of $N_S$ lies in a coarse block of $N'_S$, so $n\le L^4n'$. If $H_i$ meets a block it meets the coarse block containing it. Hence the coarse budget with constant at least $K^{L^4}$ implies the budget \eqref{w:eq:budget} at scale $\ell$.

\emph{Geometry.} The distance of two blocks, fine or coarse, is the $\ell^\infty$ distance of their indices on the torus; adjacent means distance $1$. For a coarse block $B$ let $3B$ be the set of coarse blocks at distance at most $1$ from $B$. Let $X$ contribute to $X'=\operatorname{cov}(X)$, so $X$ is connected and contains a block of $N_S$. Let $W''$ be the set of coarse blocks of $X'$ at distance at least $2$ from $N'_S$. A coarse block has at most $80$ neighbours, so $|W''|\ge m'(X')-80n'$. Choose greedily $T\subseteq W''$ with pairwise distance at least $3$; each choice excludes at most $5^4=625$ blocks, itself included, so $|T|\ge|W''|/625$.

Let $B\in T$. Some fine block of $X$ lies in $B$, and some block of $X$ lies in $N_S$, hence outside $3B$. Take a path of distinct, successively adjacent blocks of $X$ from the first to the second. Along it the $\ell^\infty$ distance to the cube $B$, counted in fine blocks, starts at $0$, changes by at most $1$ per step, and exceeds $L$ outside $3B$. So it takes each of the values $0,1,\dots,L$ at a block in $3B$: the path has at least $L+1$ \emph{distinct blocks} in $3B$. None of them is in $N_S$, because $3B\cap N'_S=\varnothing$. For different $B\in T$ the sets $3B$ are disjoint, because a common coarse block would put the two within distance $2$. Therefore
\[
m(X)\ \ge\ (L+1)\,|T|\ \ge\ (L+1)\,\frac{m'(X')-80n'}{625}.
\]
\emph{Bound.} By Lemma~\ref{ul:lem:push}, $|\Delta\Phi^{\mathrm h\prime}_{\mathrm{fr}}(X';J)|\le e^{-b\min m(X)}\sum_X|\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)|e^{bm(X)}\le a_0K^{L^4n'}e^{80\kappa n'}e^{-\kappa m'(X')}$.

\emph{Equivalence.} (a)$\Rightarrow$(c): take $L$ with $\kappa>\bar b+1+\log81$, and apply Theorem~\ref{ul:thm:rate}(i), whose constant $\max(4e,2eK_0)$ exceeds $K_0$. (c)$\Rightarrow$(b): Theorem~\ref{ul:thm:rate}(ii) with $\bar b>1+\log81$, after increasing $K$. (b)$\Rightarrow$(a): Theorem~\ref{ul:thm:rate}(i).
\end{proof}
\noindent At one fixed scale the sufficient and the necessary rate differ by $1+\log81\approx5.40$. The theorem says that this gap is a choice of block size.

\paragraph{What the tail cannot be derived from.}
\begin{proposition}[Finite depth and structure do not determine the tail]\label{ul:prop:indep}
Fix $M$, $0<\delta\le1$, and constants $A,K_0,\kappa>0$. For one source datum on a large enough torus there is a family $\widetilde\Psi(X;J)$ such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=0pt]
\item $\widetilde\Psi(X;J)=\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)$ whenever $m(X)\le M$;
\item $\widetilde\Psi$ is analytic, zero at $J=0$, supported on connected $X\supseteq$ hull, and satisfies \hlink{w:hyp:P2}{(P2)};
\item the sums $\sum_{X\subseteq Y}\widetilde\Psi(X;J)$ are bounded by $c_r+\delta$ for every $Y$;
\item $\widetilde\Psi$ violates \eqref{ul:eq:rate}.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $X_*$ be connected, contain $N_S$, and have $m(X_*)>M$ and $AK_0^ne^{-\kappa m(X_*)}<\delta$. Put $\rho=rK^{-n}/\|F_1\|_\infty$ and $\widetilde\Psi=\Delta\Phi^{\mathrm h}_{\mathrm{fr}}+\delta\,\mathbf 1_{\{X=X_*\}}(J_1/\rho)^{N}$. Since $z^N=1$, the added term is invariant under $J_1\mapsto z^qJ_1$. It changes the sum over $X\subseteq Y$ only for $Y\supseteq X_*$, by at most $\delta$. At $|J_1|=\rho$ either $|\widetilde\Psi(X_*)|\ge\delta$ for some phase, or $|\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X_*;J)+\delta(J_1/\rho)^N|<\delta$ for every phase; in the second case replace $\delta$ by $-\delta$ in the added term, and $|{-\delta}(J_1/\rho)^N+\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X_*;J)|\ge\delta$ for every phase by the triangle inequality $|x-y|\ge2|y|-|x+y|$.
\end{proof}
\noindent So a proof of \eqref{ul:eq:rate} must use how $Z^{\mathrm h}_{Y_1\cup Y_2}$ is glued from $Z^{\mathrm h}_{Y_1}$ and $Z^{\mathrm h}_{Y_2}$ by Haar integration over the shared links. Compatibility, connectedness, covariance, zero-freeness and all finite depths together do not suffice.

\paragraph{Where the Haar integrals do give the tail.}
\begin{theorem}[From local clusters to \textup{(TD-SD$_{\mathrm c}$)}]\label{ul:thm:transfer}
Let blocks have side $La$, let $b>0$, $D=1+2e^b$, and write $H=H_1\cup H_2$. Suppose there are weights $\phi(c;J)$, indexed by clusters $c$ with at least one source and connected link set $L(c)$, that do not depend on $Y$, and constants $A$, $K_1$ and a budget \eqref{w:eq:budget} with constants $r,K$, such that
\begin{equation}\label{ul:eq:cluster}
\log\frac{Z^{\mathrm h}_Y(J)}{Z^{\mathrm h}_Y(0)}=\sum_{c\text{ in }Y}\phi(c;J)\ \text{ for every }Y,\qquad\sup_J\sum_c|\phi(c;J)|\,e^{\eta|L(c)\setminus H|}\le A\,K_1^{\,n},
\end{equation}
where $c$ is in $Y$ if its plaquettes lie in $P(Y)$ and its hulls in $L(Y)$. If $\eta L\ge625\log D$, then \textup{(TD-SD$_{\mathrm c}$)} holds with rate $b$, $a_0=A$, this $r$, and the constant $\max(K,\,3D^{80}K_1)$.
\end{theorem}
\begin{proof}
As in Theorem~\ref{rt:thm:TDSDstrong}, $\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)=\sum_c\phi(c;J)\kappa(c,X)$ with $|\kappa(c,X)|\le2^{|X|}$ and $\kappa(c,X)=0$ unless $X\subseteq B(c)$, the set of blocks containing a link of $L(c)$. So
\[
\sum_X|\kappa(c,X)|\,e^{b|X\setminus N_S|}\le3^{\,n}\,D^{|B(c)\setminus N_S|}.
\]
At most $80n$ blocks are adjacent to $N_S$. Among the blocks of $B(c)$ at distance at least $2$ from $N_S$ choose $T$ with pairwise distance at least $3$ and $|T|\ge(|B(c)\setminus N_S|-80n)/625$. Let $v\in T$. No block of $3v$ is in $N_S$, so $H$ does not meet the closed region of $3v$. The connected set $L(c)$ has a link in $v$ and contains a hull, so it contains a path from $v$ to a site outside that region, hence at least $L$ links with an endpoint in its interior. None of them is in $H$, and the interiors are disjoint for different $v$. Hence
\begin{equation}\label{ul:eq:cover}
|B(c)\setminus N_S|\ \le\ 80\,n+\frac{625}{L}\,|L(c)\setminus H| ,
\end{equation}
and $D^{|B(c)\setminus N_S|}\le D^{80n}e^{\eta|L(c)\setminus H|}$. Sum over $c$.
\end{proof}
\noindent The number $625=5^4$ comes from the choice of separated blocks. $D^{|B|}$ counts the subsets $X$ of the blocks touched by \emph{one} cluster. The number of clusters is not counted here: it is already in the sum \eqref{ul:eq:cluster}. So no condition of the form $\eta>\log D$ per link is needed. The hull must be exempt: for a hull that fills its blocks, $|H|$ is of order $L^4n$, so $e^{\eta|H|}$ with $\eta\propto1/L$ is not bounded by $K_1^n$ uniformly in $L$.

\paragraph{The activities, and the rooted estimate.}
Fix source data $(F_i,H_i)$, $i=1,2$, and write the weight as $\prod_p(1+\rho_p)\prod_i(1+h_i)$ up to a constant factor per plaquette, with $\rho_p=e^{\beta(1-\sigma_p)}-1$ and $h_i=e^{J_iF_i}-1$. So $|\rho_p|\le u:=e^\beta-1$ and $\|h_i\|_\infty\le\bar h_i:=e^{|J_i|\|F_i\|_\infty}-1$. Give the plaquette $p$ its four links as support, and the source $i$ its whole hull $H_i$, also where $F_i$ does not depend on it. A \emph{polymer} $\gamma$ is a nonempty set of plaquettes and sources that is connected when two elements are joined if their supports \emph{share a link}. Let $Y(\gamma)$ be the union of the supports, and
\begin{equation}\label{ul:eq:activity}
w(\gamma)=\int\prod_{p\in\gamma}\rho_p\prod_{i\in\gamma}h_i\prod_{l\in Y(\gamma)}d\Haar(U_l),\qquad |w(\gamma)|\le\bar w(\gamma):=u^{\#\{p\in\gamma\}}\prod_{i\in\gamma}\bar h_i .
\end{equation}
A \emph{cluster} is a finite sequence of polymers $c=(\gamma_1,\dots,\gamma_k)$ whose incompatibility graph $G_c$ (an edge when $Y(\gamma_i)\cap Y(\gamma_j)\ne\varnothing$) is connected, $L(c)=\bigcup_iY(\gamma_i)$, and
\begin{equation}\label{ul:eq:ursell}
\phi(c;J)=\frac1{k!}\Big(\sum_{g\subseteq G_c\ \text{connected, spanning}}(-1)^{|E(g)|}\Big)\prod_{i=1}^kw(\gamma_i).
\end{equation}

\begin{lemma}[Restriction]\label{ul:lem:restrict}
For every set $Y$ of blocks, $e^{\beta|P(Y)|}Z^{\mathrm h}_Y(J)$, in the normalization above, is the hard-core gas of exactly those polymers whose plaquettes lie in $P(Y)$ and whose sources satisfy $H_i\subseteq L(Y)$. The number $w(\gamma)$ is the same for every such $Y$. Hence, when the series converge absolutely, \eqref{ul:eq:cluster} holds with the weights \eqref{ul:eq:ursell}, which do not depend on $Y$.
\end{lemma}
\begin{proof}
$Z^{\mathrm h}_Y$ integrates the product over $P(Y)$ and the entering sources against Haar measure on $L(Y)$. There is no boundary condition and no boundary term: a plaquette or source not contained in $Y$ is absent, not modified. Expand the product; each term is a set of plaquettes and sources, which splits uniquely into its connected components. Components share no link, so the product Haar measure factorizes, and links outside the supports integrate to $1$. The integral \eqref{ul:eq:activity} involves only the links of $Y(\gamma)\subseteq L(Y)$. The Ursell coefficient in \eqref{ul:eq:ursell} depends only on $c$. Clusters without a source cancel in $\log Z^{\mathrm h}_Y(J)-\log Z^{\mathrm h}_Y(0)$, and clusters with a source vanish at $J=0$.
\end{proof}

\begin{lemma}[Rooted estimate]\label{ul:lem:rooted}
Let $\mu>0$, $\eta\ge0$, and suppose
\begin{equation}\label{ul:eq:GK}
\sum_{\gamma:\,Y(\gamma)\ni l}\bar w(\gamma)\,e^{(\mu+\eta)|Y(\gamma)|}\le e^\mu-1\qquad\text{for every link }l.
\end{equation}
Then $\sum_{c:\,L(c)\ni l}|\phi(c;J)|\,e^{\eta|L(c)|}\le\mu$ for every link $l$. Consequently \eqref{ul:eq:cluster} holds with $A=2\mu$ and $K_1=1$, whatever the sizes of the hulls.
\end{lemma}
\begin{proof}
Put $x(\gamma)=\bar w(\gamma)e^{\eta|Y(\gamma)|}$. For a finite set $\Lambda$ of links let $\Xi_\Lambda$ be the gas with activities $-x(\gamma)$, $Y(\gamma)\subseteq\Lambda$, and for $l\in\Lambda$ let $R_{\Lambda,l}=\Xi_\Lambda/\Xi_{\Lambda\setminus l}$. At most one polymer of a configuration contains $l$, so
\begin{equation}\label{ul:eq:ratio}
R_{\Lambda,l}=1-\sum_{\gamma:\ l\in Y(\gamma)\subseteq\Lambda}x(\gamma)\,\frac{\Xi_{\Lambda\setminus Y(\gamma)}}{\Xi_{\Lambda\setminus l}} .
\end{equation}
\emph{Bound.} $R_{\Lambda,l}\ge e^{-\mu}$, by induction on $|\Lambda|$: remove the links of $Y(\gamma)\setminus l$ one at a time; the quotient in \eqref{ul:eq:ratio} is a product of $|Y(\gamma)|-1$ factors $1/R$ for smaller sets, so it is at most $e^{\mu(|Y(\gamma)|-1)}$, and \eqref{ul:eq:GK} gives $R_{\Lambda,l}\ge1-e^{-\mu}(e^\mu-1)=e^{-\mu}$.

\emph{Signs.} As formal power series in the $x(\gamma)$, $1-R_{\Lambda,l}$ has nonnegative coefficients and no constant term, by the same induction, since each $1/R=1/(1-(1-R))$ has nonnegative coefficients. So $-\log R_{\Lambda,l}$ has nonnegative coefficients, and so has $-\log\Xi_\Lambda=-\sum\log R$. By uniqueness of the expansion of the logarithm, the coefficient of each monomial of $-\log\Xi_\Lambda$ is the sum of the absolute values of the combinatorial factors in \eqref{ul:eq:ursell} over the clusters with that monomial; these factors have the sign $(-1)^{k-1}$, because all clusters with one monomial are orderings of the same polymers and have the same factor.

\emph{Conclusion.} $\log\Xi_\Lambda-\log\Xi_{\Lambda\setminus l}$ is the sum over the clusters in $\Lambda$ with $l\in L(c)$. By the first two steps their absolute values, with $|w|$ replaced by $x$, add up to $-\log R_{\Lambda,l}\le\mu$. (The identity holds for the activities $sx$ with $s$ small, and extends to $s=1$ because $R\ge e^{-\mu}$ for all $s\in[0,1]$ and a power series with nonnegative coefficients converges up to its first singularity on the positive axis.) Since $|L(c)|\le\sum_i|Y(\gamma_i)|$, the rooted bound follows.

\emph{Two sources.} Fix one link $l_i\in H_i$ for each $i$, before the clusters are chosen. A cluster with source $i$ has a polymer $\gamma\ni i$, and $Y(\gamma)\supseteq H_i\ni l_i$ by definition of the support. So every cluster with a source is counted at $l_1$ or at $l_2$, and one with both sources at both, which only increases the upper bound. The sum is at most $2\mu$.
\end{proof}

\begin{lemma}[The condition holds]\label{ul:lem:GKholds}
Let $u<0.0095$, that is $\beta<\log1.0095=9.455\ldots\times10^{-3}$, and $\mu=\frac16$. There is $\eta=\eta(\beta)>0$ and, for each block side $La$, a budget $r,K$ depending only on $\beta$ and $L$, such that \eqref{ul:eq:GK} holds in $d=4$ for every family of at most two source data in the budget \eqref{w:eq:budget}, uniformly in the volume and the hulls.
\end{lemma}
\begin{proof}
Put $t=e^{\mu+\eta}$ and $v=ut^3$. \emph{Counting.} Let $B$ be a set of links, and sum over the sets $S$ of plaquettes each of whose components shares a link with $B$. Explore $S$ from $B$: each link, when its turn comes, is assigned those plaquettes of $S$ through it, among at most $6$, that were not found before, and each plaquette found has at most $3$ new links, which are explored in turn. This is injective in $S$, and $|B\cup Y(S)|\le|B|+3|S|$. So $\sum_Su^{|S|}t^{|B\cup Y(S)|}\le(tG)^{|B|}$, where $G$ is the smallest solution of $G=(1+vG^3)^6$, the limit of the sums over explorations of finite depth.

\emph{No source.} With $B=\{l\}$, the polymers of plaquettes through $l$ contribute at most $t(G-1)$. Let $s=1+(e^\mu-1)/t$. At $\eta=0$, $s=2-e^{-1/6}=1.1535\ldots$. The function $(s^{1/6}-1)/s^3$ is increasing for $s<(18/17)^6$, so $G<s$ exactly when $ut^3<(s^{1/6}-1)/s^3$. At $\eta=0$ this reads $u<e^{-1/2}(s^{1/6}-1)/s^3=0.009518\ldots$. By continuity it holds for some $\eta>0$, and then $\delta:=e^\mu-1-t(G-1)>0$.

\emph{With sources.} A polymer whose only source is $i$ is $H_i$ with a set $S$ as above for $B=H_i$; one with both sources is $H_1\cup H_2$ with such an $S$. Dropping the condition $Y(\gamma)\ni l$, they contribute at most $q_1+q_2+q_1q_2$ with $q_i=\bar h_i(tG)^{|H_i|}$ (in the second case $|H_1\cup H_2|\le|H_1|+|H_2|$ and $tG\ge1$). A closed block has $4L(L+1)^3$ links, so $|H_i|\le4L(L+1)^3n$. Take $K=(tG)^{4L(L+1)^3}$ and $r=\min(\frac14,\delta/5)$. Then $\bar h_i\le2|J_i|\|F_i\|_\infty\le2rK^{-n}$, $q_i\le2r$, and the contribution is at most $4r+4r^2\le5r\le\delta$.
\end{proof}

\begin{corollary}[The headline estimate for $\beta<9.4\times10^{-3}$]\label{ul:cor:range}
Let $0\le\beta<\log1.0095$. For every $b>0$, \textup{(TD-SD$_{\mathrm c}$)} holds with rate $b$ at scale $\ell=La$ for every $L\ge L_0(\beta,b)=\lceil625\log(1+2e^b)/\eta(\beta)\rceil$, with $a_0=\frac13$, uniformly in the volume.
\end{corollary}
\begin{proof}
Lemmas~\ref{ul:lem:restrict}, \ref{ul:lem:rooted} and~\ref{ul:lem:GKholds} give \eqref{ul:eq:cluster} with $A=2\mu=\frac13$, $K_1=1$, even with the weight $e^{\eta|L(c)|}$. The link set $L(c)$ is connected, since plaquettes and hulls are. Apply Theorem~\ref{ul:thm:transfer}.
\end{proof}
\noindent This replaces $\beta\le10^{-21}$ of Theorem~\ref{rt:thm:TDSDstrong}, at the price of a larger block. It is a statement at fixed $\beta$, and it says nothing about $\beta(a)\to\infty$.

\paragraph{The estimate needed on the trajectory.}
\begin{proposition}[A uniform bound that includes the vacuum clusters is false]\label{ul:prop:vacuum}
Let $\beta(a)\to\infty$. There are no constant $C$ and weights $w_a(\Gamma)$ on finite sets $\Gamma$ of plaquettes with
\[
\log Z_{Y}(0)=\sum_{\Gamma\subseteq Y}w_a(\Gamma)\ \text{ for every finite set }Y\text{ of plaquettes},\qquad\sup_a\sup_p\sum_{\Gamma\ni p}|w_a(\Gamma)|\le C,
\]
where $Z_Y(0)$ is the free-boundary partition function with weight $e^{-\beta\sigma_p}$. The same holds if each $\sigma_p$ is shifted by any constant $c(\beta)$.
\end{proposition}
\begin{proof}
Let $Q$ be the six faces of one lattice cube. By M\"obius inversion $w_a(Q)=\sum_{Y\subseteq Q}(-1)^{|Q\setminus Y|}\log Z_Y(0)$. The $1$-skeleton has $12$ links and $8$ sites, so its fundamental group is free of rank $5$. Any five faces, joined to a base point, form a free basis of it, and the sixth is a product of these five or their inverses. Under Haar measure a free basis gives five independent Haar variables. So with $z_1=\int e^{-\beta\sigma(V)}dV$ we have $Z_Y=z_1^{|Y|}$ for $|Y|\le5$, and $w_a(Q)=\log Z_Q-6\log z_1$. A shift of $\sigma_p$ by a constant cancels here. Let $\mathfrak d=N^2-1$ and let $\beta\ge1$. By Laplace's method $z_1\le C_N\beta^{-\mathfrak d/2}$. Restricting the five variables to the ball of radius $\beta^{-1/2}$ about $\mathbf 1$ keeps all six exponents bounded, so $Z_Q\ge c_N\beta^{-5\mathfrak d/2}$. Hence $w_a(Q)\ge\frac{\mathfrak d}2\log\beta-C'_N\to\infty$.
\end{proof}
\noindent For $SU(2)$, $w(Q)=\log\sum_{n\ge1}n^2(I_n(\beta)/I_1(\beta))^6$, with slope $\frac32$ in $\log\beta$. The divergence is the count of flat directions, and it has no bearing on the gap. It cancels in $\log Z_Y(J)-\log Z_Y(0)$, which is why \eqref{ul:eq:cluster} sums only over clusters with a source.

\begin{theorem}[The cluster estimate on the trajectory is equivalent to \textup{(TD-SD$_{\mathrm c}$)}]\label{ul:thm:equiv}
The following are equivalent, with all constants independent of $a\le a_*$, the torus and the sources.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,itemsep=0pt]
\item \textup{(TD-SD$_{\mathrm c}$)} holds at some fixed physical scale $\ell$ with some $b>0$.
\item At some fixed physical scale $\ell_0$ there are weights as in \eqref{ul:eq:cluster}, for sets $Y$ of blocks of side $\ell_0$, with constants $A,K_1,r,K$ and a rate $\eta_a\ge\varepsilon\,a/\ell_0$ for some $\varepsilon>0$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{\textup{(b)}$\Rightarrow$\textup{(a)}.} Let $M$ be an integer with $M\varepsilon\ge625\log(1+2e^b)$ and $\ell=M\ell_0$. A set of blocks of side $\ell$ is a set of blocks of side $\ell_0$ with the same links and plaquettes, so the identity in \eqref{ul:eq:cluster} holds at scale $\ell$ with the same weights. Also $n\le M^4n'$, so the bound and the budget hold with $K_1^{M^4}$ and $K^{M^4}$. Since $\eta_a\ell/a\ge M\varepsilon$, Theorem~\ref{ul:thm:transfer} applies.

\emph{\textup{(a)}$\Rightarrow$\textup{(b)}.} Take $\ell_0=\ell$ and $L=\ell/a\ge2$. For each $X$ with $\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;\cdot)\not\equiv0$ define one cluster $c_X$ with weight $\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)$. Its sources are those with $H_i\subseteq L(X)$; there is at least one, by Theorem~\ref{ul:thm:unique}. Its plaquettes are as follows. Each $v\in X$ has a plaquette $p_v$ that lies in no other closed block, because $L\ge2$. Two sites of a closed block are joined by a path of at most $4L$ links in it, and each link lies in a plaquette of the block. Use such chains to join $p_v$ to a common site for each edge $\{v,v'\}$ of a spanning tree of $X$, and to join each hull of $c_X$ to one $p_v$. This takes at most $2|X|$ chains, each with at most $16L$ links, and the $p_v$ have at most $4|X|\le2L|X|$ links. So $L(c_X)$ is connected and $|L(c_X)\setminus H|\le34L|X|$. If $X\subseteq Y$ then $c_X$ is in $Y$. If $c_X$ is in $Y$ then $p_v\in P(Y)$ for every $v\in X$, so $X\subseteq Y$. Hence \eqref{ul:eq:compat} is the identity in \eqref{ul:eq:cluster}. With $\eta_a=\frac b{34}\frac a\ell$ and $|X|\le n+m(X)$, the sum in \eqref{ul:eq:cluster} is at most $e^{bn}\sum_X|\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)|e^{bm(X)}\le a_0(Ke^b)^n$.
\end{proof}
\noindent So the value $625\log(1+2e^b)$ is not a threshold: any $\varepsilon>0$ will do, after enlarging the block. What is needed is that $\eta_a/a$ stays bounded below, that is, a decay rate per \emph{physical} length. By Theorem~\ref{rt:thm:Aex} the estimate then contains the gap and the area law. It is a reformulation of the open problem, not a weaker input. The identity in \eqref{ul:eq:cluster} is about the Wilson partition functions themselves, so it already excludes an auxiliary or reweighted measure, and complex or signed weights are allowed.

\paragraph{Representation and decay, separated.}
The estimate has two parts. The \emph{representation} needs no open hypothesis: by Theorem~\ref{ul:thm:unique} the activities $\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)$ exist at every $\beta$, do not depend on the region, and are carried by connected $X$; there is one weight per $X$, so no multiplicity arises from the hulls. For a multi-index $\alpha\ne0$ put $\kappa_X(\alpha)=\partial_J^\alpha\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;0)$. The cumulant of the sources in the region $Y$ is $\sum_{X\subseteq Y}\kappa_X(\alpha)$, and it differs from the cumulant on the torus by exactly
\begin{equation}\label{ul:eq:remainder}
R_Y(\alpha)=-\sum_{X\not\subseteq Y}\kappa_X(\alpha).
\end{equation}
The \emph{decay} \eqref{ul:eq:rate} is what is open. The next results say what must be proved for it.

For real $J$ let $\langle\cdot\rangle_{Y,J}$ be the free-boundary measure on $Y$ tilted by the entering sources, put $\langle F_i\rangle_{Y,J}:=0$ if $H_i\not\subseteq L(Y)$, and
\[
E_i(X;J)=\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}\langle F_i\rangle_{Y,J}=\partial_{J_i}\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J).
\]

\begin{theorem}[Real one-point functions suffice]\label{ul:thm:onepoint}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
\item Suppose there are $A,K_0,K_1,\kappa,M$ with $|E_i(X;J)|\le A\|F_i\|_\infty K_0^{\,n}e^{-\kappa m(X)}$ for $m(X)>M$ and all \emph{real} $J$ with $|J_i|\,\|F_i\|_\infty\le rK_1^{-n}$. Then for every $\kappa'<\kappa$ there are $A',K_0',K$, depending only on the constants and $\kappa'$, such that \eqref{ul:eq:rate} holds with rate $\kappa'$ for all \emph{complex} $J$ with $|J_i|\,\|F_i\|_\infty\le rK^{-n}$.
\item Conversely \eqref{ul:eq:rate} with rate $\kappa$ gives the bound in \textup{(i)} with the same $\kappa$, on a smaller budget.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Fix $X$, $m=m(X)$, and $f(J)=\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)$. Since $f(0)=0$, $f(J)=\int_0^1\sum_iJ_iE_i(X;tJ)\,dt$, so $|f|\le\varepsilon:=2rAK_0^ne^{-\kappa m}$ for real $J$ with $|J_i|\,\|F_i\|_\infty\le\rho:=rK_1^{-n}$. For complex $J$ in this range $|f|\le B:=c_r2^{n+m}$, as in Proposition~\ref{ul:prop:depth}. If $\varepsilon\ge B$ there is nothing to prove.

Let $g$ be analytic on the unit disc, continuous up to the boundary, with $|g|\le B$ there and $|g|\le\varepsilon$ on $[-1,1]$. In the upper half disc the harmonic measure of the arc at $z$ is $\frac2\pi\arg\frac{1+z}{1-z}$, which for $|z|\le s$ is at most $\omega:=\frac4\pi\arctan s$. The two-constants theorem gives $|g(z)|\le\varepsilon^{1-\omega}B^\omega$ for $|z|\le s$, and the same holds in the lower half. Apply this in $J_1$ with $J_2$ real, then in $J_2$ with $J_1$ complex. For $|J_i|\,\|F_i\|_\infty\le s\rho$,
\[
|f(J)|\le\varepsilon^{(1-\omega)^2}B^{1-(1-\omega)^2}\le(1+2rA)(1+c_r)\,(2K_0)^n\,e^{-\kappa m+2\omega(\kappa+\log2)m}.
\]
Take $s$ with $2\omega(\kappa+\log2)\le\kappa-\kappa'$ and $K=K_1/s$.

(ii) Cauchy's estimate in $J_i$ on half the radius.
\end{proof}
\noindent So complex sources and cumulants of high order are not a separate obligation. For real $F_i$ every measure in (i) is a positive measure. By Theorems~\ref{ul:thm:rate} and~\ref{ul:thm:scale}, \textup{(TD-SD$_{\mathrm c}$)} at some fixed physical scale is equivalent to the bound in (i) at some fixed physical scale with some $\kappa>1+\log81$.

\begin{proposition}[Which cumulants are needed]\label{ul:prop:orders}
Let $0<\delta\le1$ and suppose that for $m(X)>M$
\[
|\kappa_X(\alpha)|\le A\,K_0^{\,n}\,\alpha!\,\Big(\frac{K_0^{\,n}}r\Big)^{|\alpha|}\prod_i\|F_i\|_\infty^{\alpha_i}\ e^{-\kappa m(X)}\qquad\text{for }1\le|\alpha|\le\delta\,m(X).
\]
Then \eqref{ul:eq:rate} holds with the same $\kappa$ on the budget with $K=\max(4,2K_0,2e^{(\kappa+\log2)/\delta})$.
\end{proposition}
\begin{proof}
Expand $f$ in powers of $J$; there are $j+1$ multi-indices of order $j$. For $j\le\delta m$ the hypothesis bounds the sum by $AK_0^ne^{-\kappa m}\sum_j(j+1)(K_0/K)^{nj}\le4AK_0^ne^{-\kappa m}$. For $j>\delta m$ Cauchy's estimate on $|J_i|\,\|F_i\|_\infty=r$ and $|f|\le c_r2^{n+m}$ give at most $c_r2^{n+m}\sum_{j>\delta m}(j+1)K^{-nj}\le4c_r2^{n+m}(K/2)^{-n\delta m}\le4c_r2^ne^{-\kappa m}$.
\end{proof}

\begin{proposition}[Two inputs that do not suffice]\label{ul:prop:traps}
There are families $\Psi(X;J)$ with the structural properties of Proposition~\ref{ul:prop:indep}\textup{(ii)}, bounded sums over $X\subseteq Y$, and no bound \eqref{ul:eq:rate}, such that respectively:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=0pt]
\item all cumulants of order at most $k$ agree with those of $\Delta\Phi^{\mathrm h}_{\mathrm{fr}}$, for a prescribed $k$;
\item every boundary remainder \eqref{ul:eq:remainder} decays exponentially in the distance: $|R_Y|\le Ce^{-d(N_S,Y^c)}$ for every $Y$.
\end{enumerate}
\end{proposition}
\begin{proof}
Take one source and $x=J_1\|F_1\|_\infty/r$. (i) Add $\pm\delta\,x^{Nq}\mathbf 1_{\{X=X_*\}}$ with $Nq>k$ and $m(X_*)$ large, as in Proposition~\ref{ul:prop:indep}; on the budget it has size $\delta K^{-nNq}$, which does not decrease with $m(X_*)$. (ii) Let $X_\rho$ be the set of blocks at distance at most $\rho$ from $N_S$, and $\Psi(X;J)=x^N\sum_{\rho\ge1}e^{-\rho}\mathbf 1_{\{X=X_\rho\}}$, on tori of growing size. Then $X_\rho\not\subseteq Y$ only if $\rho\ge d(N_S,Y^c)$, which gives the bound on $R_Y$. But $m(X_\rho)\ge(2\rho+1)^4-n\ge\rho^4$ for large $\rho$, so $e^{-\rho}$ violates \eqref{ul:eq:rate} for every $\kappa$.
\end{proof}
\noindent Case (ii) is the difference between decay in distance and decay in the number of blocks. An estimate of the form $\kappa_Y=\kappa+R_Y$ with $R_Y$ small far from the boundary is of the first kind. It gives clustering at most, and not the area law.

\paragraph{Block hops, and the order of vanishing in $\beta$.}
\begin{lemma}[Block hops]\label{ul:lem:hop}
Let $A=(A_{\xi\eta})$ be a bounded operator on $\bigoplus_\xi\mathcal H_\xi$, $\xi$ in a graph with distance $d$, and $R(z)=(1-zA)^{-1}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=0pt]
\item If $A_{\xi\eta}=0$ for $d(\xi,\eta)>1$, then $(A^k)_{\xi\eta}=0$ for $k<d(\xi,\eta)$. For $|z|\,\|A\|\le\theta<1$, $\|R_{\xi\eta}(z)\|\le\theta^{d(\xi,\eta)}/(1-\theta)$.
\item The coefficient of order $d(\xi,\eta)$ is the sum over shortest paths of the ordered products, and it can vanish. On a square with unitary links of holonomy $-1$, $(A^k)_{\xi\eta}=0$ for opposite corners and every $k$.
\item If only $\sup_\xi\sum_\eta\|A_{\xi\eta}\|e^{\kappa d(\xi,\eta)}\le\alpha$, then $\|R_{\xi\eta}(z)\|\le e^{-\kappa d(\xi,\eta)}/(1-|z|\alpha)$ for $|z|\alpha<1$, $\xi\neq\eta$, but the zero at $z=0$ has order $1$ as soon as $A_{\xi\eta}\ne0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) A nonzero product is a walk of $k$ steps, each of length at most $1$; then $\|R_{\xi\eta}\|\le\sum_{k\ge d}\theta^k$. (ii) The two paths of length $2$ differ by the factor $-1$. In a gauge where one link is $-1$ and the others are $1$, the reflection exchanging the two paths, combined with a gauge transformation, maps the $(\xi,\eta)$ entry of $A^k$ to its negative. (iii) The weighted row sums are submultiplicative by the triangle inequality. The coefficient of $z$ is $A_{\xi\eta}$.
\end{proof}
\noindent Block interactions generated by renormalization are of type (iii): exact finite range is not proved for them in $d=4$ (\hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)}). The exact statement (i) has an analogue for the Wilson measure itself, with $\beta$ in the place of $z$ and no renormalization step.

\begin{theorem}[Order of vanishing in $\beta$]\label{ul:thm:order}
Let blocks have side $La$. For fixed $J$ with $|J_i|\,\|F_i\|_\infty\le r$, the function $\beta\mapsto\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)$ is analytic near $\beta=0$ and has there a zero of order at least
\[
p(X)=\frac{L}{1875}\,\big(m(X)-80\,n\big).
\]
\end{theorem}
\begin{proof}
For $k\ge1$ the coefficient of $\beta^k$ in $\log(Z^{\mathrm h}_Y(J)/Z^{\mathrm h}_Y(0))$ is $\frac{(-1)^k}{k!}\sum[\mathsf k_I(\sigma_{p_1},\dots,\sigma_{p_k})-\mathsf k_\varnothing(\sigma_{p_1},\dots,\sigma_{p_k})]$. The sum is over $p_1,\dots,p_k\in P(Y)$, $I$ is the set of sources that enter $Y$, and $\mathsf k_I$ is the joint cumulant under Haar measure tilted by $\prod_{i\in I}e^{J_iF_i}$. Put $u(p,I')=\sum_{I''\subseteq I'}(-1)^{|I'\setminus I''|}\mathsf k_{I''}(p)$, so that the bracket is $\sum_{\varnothing\ne I'\subseteq I}u(p,I')$. A joint cumulant vanishes if its variables split into two independent groups, and it does not depend on a source that shares no link with the component of the $p_j$. Hence $u(p,I')=0$ unless the plaquettes $p_j$ and the hulls $H_i$, $i\in I'$, form one set $c$ connected through shared links. These weights do not depend on $Y$, so as in Theorem~\ref{ul:thm:transfer} the coefficient of $\beta^k$ in $\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)$ is a sum over $c$ with $X\subseteq B(c)$. Start from a hull and add the elements of $c$ one at a time, each sharing a link with the earlier ones: a plaquette adds at most $3$ links outside $H$. So $|L(c)\setminus H|\le3k$, and \eqref{ul:eq:cover} gives $m(X)\le80n+1875k/L$. For $k=0$, $X\subseteq N_S$ and $p(X)\le0$.
\end{proof}

\begin{theorem}[Zero-freeness in complex $\beta$ gives the decay]\label{ul:thm:fisher}
Let $\beta_0>0$ and let $D\subsetneq\mathbb C$ be a simply connected domain containing $0$ and $\beta_0$, with Green function $g_D$. Suppose there are $B,K_0,K_1$ such that for every set $Y$ of blocks of side $La$ and all real $J$ with $|J_i|\,\|F_i\|_\infty\le rK_1^{-n}$ the functions $\beta\mapsto Z^{\mathrm h}_Y(J)$ and $\beta\mapsto Z^{\mathrm h}_Y(0)$ have no zero in $D$, and
\begin{equation}\label{ul:eq:fisher}
\Big|\log\frac{Z^{\mathrm h}_Y(J)}{Z^{\mathrm h}_Y(0)}\Big|\le B\,K_0^{\,n}\quad\text{on }D .
\end{equation}
Then at $\beta_0$, for real $J$ in this range,
\[
|\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)|\le B\,(2K_0e^{80\gamma})^n\,e^{-(\gamma-\log2)\,m(X)},\qquad\gamma=\frac{L\,g_D(\beta_0,0)}{1875}.
\]
If $\gamma>b+1+\log162$, then \textup{(TD-SD$_{\mathrm c}$)} holds at $\beta_0$ with rate $b$ for blocks of side $La$, with constants depending only on $B,K_0,K_1,\gamma,b,r$.
\end{theorem}
\begin{proof}
The logarithm is the branch continued from $\beta=0$. By M\"obius inversion $f=\Delta\Phi^{\mathrm h}_{\mathrm{fr}}(X;J)$ is analytic on $D$ with $|f|\le2^{n+m(X)}BK_0^n$. Let $\varphi$ map $D$ conformally onto the unit disc with $\varphi(0)=0$, so $g_D(\cdot,0)=-\log|\varphi|$. By Theorem~\ref{ul:thm:order} and the Schwarz lemma for $f\circ\varphi^{-1}$, $|f(\beta_0)|\le2^{n+m(X)}BK_0^n\,e^{-\max(p(X),0)\,g_D(\beta_0,0)}$. This is the bound. The step from real to complex $J$ in the proof of Theorem~\ref{ul:thm:onepoint}(i) uses only a bound on $f$ for real $J$; then apply Theorem~\ref{ul:thm:rate}(i).
\end{proof}

\begin{corollary}[On the trajectory]\label{ul:cor:fishertraj}
Suppose that at some fixed physical scale $\ell_0$ there are domains $D_a\ni0,\beta(a)$ on which the hypotheses of Theorem~\ref{ul:thm:fisher} hold with $B,K_0,K_1$ independent of $a$, and that $g_{D_a}(\beta(a),0)\ge\varepsilon\,a/\ell_0$ for some $\varepsilon>0$. Then \textup{(TD-SD$_{\mathrm c}$)} holds at some fixed physical scale.
\end{corollary}
\begin{proof}
Sets of blocks of side $M\ell_0$ are sets of blocks of side $\ell_0$, so \eqref{ul:eq:fisher} holds at that scale with $K_0^{M^4},K_1^{M^4}$, and $\gamma\ge M\varepsilon/1875$. Take $M$ large.
\end{proof}

\begin{remark}[How wide the domain must be]\label{ul:rem:strip}
\textup{(i)} The hypotheses of Corollary~\ref{ul:cor:fishertraj} are OPEN. They say that no zero in $\beta$ of the free-boundary partition functions, with or without sources, comes too close to the real axis between $0$ and $\beta(a)$.
\textup{(ii)} \emph{Expected, not proved.} For the strip $|\operatorname{Im}\beta|<w$, $g_D(\beta,0)=\log\coth\frac{\pi\beta}{4w}\approx2e^{-\pi\beta/(2w)}$. At leading order $a\Lambda\approx e^{-c\beta}$ with $c=\frac{12\pi^2}{11N^2}$. The two rates agree at
\[
w_*=\frac{\pi}{2c}=\frac{11N^2}{24\pi}\qquad(0.584\text{ for }SU(2),\ 1.313\text{ for }SU(3)).
\]
This compares the rate with asymptotic scaling only. A strip that is asymptotically narrower gives a bound that is weaker than asymptotic scaling, but still a gap and a string tension at every $\beta$. A uniformly bounded strip that is asymptotically wider would give, by Theorem~\ref{ul:thm:fisher}, a string tension that is infinite in units of $\Lambda$. So if the tension in these units is finite, the zero-free domain has asymptotic half-width at most $w_*$. \textup{(iii)} \emph{No width is needed at a single $\beta$.} If for each $n$ there is some domain $D_n\ni0,\beta_n$ on which the hypotheses of Theorem~\ref{ul:thm:fisher} hold for all block sides, with constants that may depend on $n$, then $g_{D_n}(\beta_n,0)>0$, the theorem applies for $L$ large, and the lattice gap and tension are positive at every $\beta_n$. That gives the two axioms on an intrinsic trajectory. An earlier version of this remark said that the argument succeeds only for $w=w_*$; that is true only if the spacing is fixed by \textup{(T2)}.
\end{remark}

\addtocounter{theorem}{1}
\subsection{Charge components and \textup{(P2)}}\label{cq:sec:charge}
Fix $X$, homogeneous sources $F_1,F_2$ and $m\in C^1(\Lambda;\Z_N)$ with $\delta m=0$ on the plaquettes of $R(X)$. Put $q=q(m)$, $(z^qJ)_i=z^{q_i(m)}J_i$, and let $\Phi(X;\cdot)$ be analytic on a polydisc about $0$, with $\Phi(X;J)=\sum_\alpha\varphi_\alpha J^\alpha$. For $c\in\Z_N$ let $\Phi_c$ be the sum of the terms with $\alpha\cdot q\equiv c$.

\begin{lemma}[A phase on the right is not \textup{(P2)}]\label{cq:lem:charge}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\Phi_c(X;z^qJ)=z^c\Phi_c(X;J)$ for every $\Phi$ and every $c$, with no hypothesis.
\item $\Phi(X;z^qJ)=z^c\Phi(X;J)$ on the polydisc if and only if $\Phi=\Phi_c$.
\item \hlink{w:hyp:P2}{(P2)} for this $m$ is the case $c=0$: every coefficient with $\alpha\cdot q(m)\not\equiv0$ vanishes.
\item The identity of \textup{(ii)} with some $c=c(X,J,m)$ allowed to be nonzero does not imply central cancellation. For one charged loop $C$ with $\langle m,C\rangle=1$ and $N$-ality $k\not\equiv0$, $\Phi(X;J)=\varepsilon J$ satisfies it with $c=k$, while $\partial_J\Phi(X;0)=\varepsilon\ne0$, against Lemma~\ref{w:lem:centralcancel}\textup{(ii)}.
\end{enumerate}
\end{lemma}
\begin{proof}
$(z^qJ)^\alpha=z^{\alpha\cdot q}J^\alpha$ gives (i). Comparing coefficients, (ii) says $(z^{\alpha\cdot q}-z^c)\varphi_\alpha=0$ for every $\alpha$, that is $\varphi_\alpha=0$ unless $\alpha\cdot q\equiv c$. (iii) is (ii) with $c=0$. (iv) is a substitution.
\end{proof}
\noindent So the statement to prove has no factor on the right,
\[
\Phi\big(X;z^{q(m)}J\big)=\Phi(X;J)\qquad\text{for every }m\text{ with }\delta m=0\text{ on }R(X),
\]
and the charge depends on $m$, not only on $X$ and $J$. It is proved at every $\beta$, $a$ and volume for the free-boundary activities (Theorem~\ref{w:thm:freeMob}(iv)), for declared hulls (Proposition~\ref{w:prop:freeMobH}(iv)), and for every covariant representation (Theorem~\ref{mk:thm:closed}(i)). The implication \textup{(P1$'_{\mathrm{cov}}$)} $\Rightarrow$ \hlink{w:hyp:P1}{(P1$'$)}$\,\wedge\,$\hlink{w:hyp:P2}{(P2)} is Theorem~\ref{mk:thm:closed}(ii). What is open is the norm bound for one such family, for instance \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)}.

\subsection{Two boxes as a cursor}\label{cu:sec}
Blocking preserves the twist ratio exactly (Theorem~\ref{thm:exact}(i)), so the tower cannot show how $z_T$ depends on scale. Comparing two boxes can. This subsection records what such a comparison proves. The notation is that of Lemma~\ref{w:lem:eflux}: one lattice spacing, one spatial torus, transfer matrix $T\ge0$ with eigenvalues $\lambda_0\ge\lambda_1\ge\dots$ counted with multiplicity, $E_i=-\log\lambda_i$ in lattice units, $Z(n)=\Tr T^n$, $Z_e(n)=\Tr(P_eT^n)$, and
\[
q_n=\frac{Z(2n)}{Z(n)^2}\in(0,1],\qquad x_n=\frac1{Z(n)}\sum_{e\ne0}Z_e(n)\le\frac{1-z_T}{c_N}.
\]
The number $q_n$ compares a box of time extent $2n$ with two boxes of time extent $n$.

\begin{theorem}[Two boxes bound the first spectral jump]\label{cu:thm:two}
Let $n\ge1$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item If $q_n>\frac12$, then $\lambda_0$ is simple and, with $\varrho(q)=\frac{1-q}{q+\sqrt{2q-1}}$ (and $\log\frac10=\infty$),
\[
E_1-E_0\ \ge\ \frac1n\log\frac1{\varrho(q_n)}\ \ge\ \frac1n\log\frac{q_n}{1-q_n}.
\]
Here $\log\frac1{\varrho(q)}=2\operatorname{artanh}\sqrt{2q-1}\ge2\sqrt{2q-1}$, which vanishes like a square root at $q=\frac12$. The first inequality is an equality when $T$ has exactly two nonzero eigenvalues, so it cannot be improved in terms of $q_n$ alone.
\item If $\theta_n:=x_n/q_n<1$, then $E_0$ belongs to the sector $e=0$ only, and $E_e-E_0\ge\frac1n\log\frac1{\theta_n}$ for every $e\ne0$. Moreover $x_m\le\theta_n^{m/n}$ for every $m\ge n$.
\item If $\lambda_0$ is simple and lies in the sector $e=0$, both criteria hold for all large $n$.
\end{enumerate}
\end{theorem}
\begin{proof}
Put $p_i=\lambda_i^n/Z(n)$, so $\sum_ip_i=1$ and $q_n=\sum_ip_i^2\le p_0$. (i) $p_0\ge q_n>\frac12$, so $\lambda_0$ is simple. Let $\rho=p_1/p_0=(\lambda_1/\lambda_0)^n<1$. Then $\sum_{i\ge1}p_i^2\le p_1(1-p_0)$, so $q_n\le(1-\rho)p_0^2+\rho p_0$. The right side increases with $p_0$, and $p_0\le1-p_1$ gives $p_0\le1/(1+\rho)$. Hence $q_n\le(1+\rho^2)/(1+\rho)^2$, which decreases in $\rho\in[0,1]$, takes the value $\frac12$ at $\rho=1$, and equals $q_n$ at $\rho=\varrho(q_n)$, the smaller root of $(1-q)\rho^2-2q\rho+(1-q)=0$. So $\rho\le\varrho(q_n)$, with equality for two eigenvalues. The second inequality is $\sqrt{2q-1}\ge0$. For the closed form put $\varrho=e^{-s}$: then $q=\frac{1+\varrho^2}{(1+\varrho)^2}=\frac12\big(1+\tanh^2\frac s2\big)$. (ii) An eigenvalue $\lambda$ of $P_eT$ with $e\ne0$ has $\lambda^n/Z(n)\le x_n=\theta_nq_n\le\theta_np_0$, so $(\lambda/\lambda_0)^n\le\theta_n<1$. This gives the first two claims. For $m\ge n$, with sums over the eigenvalues in the sectors $e\ne0$,
\[
x_m\le\frac{\sum\lambda^m}{\lambda_0^m}\le\theta_n^{(m-n)/n}\,\frac{\sum\lambda^n}{\lambda_0^n}=\theta_n^{(m-n)/n}\,\frac{x_n}{p_0}\le\theta_n^{m/n}.
\]
(iii) As $n\to\infty$, $p_0\to1$, so $q_n\to1$ and $x_n\to0$.
\end{proof}

\begin{corollary}[A two-sided bracket]\label{cu:cor:bracket}
Let $m>n\ge1$ and $\frac12<q_n$, $q_m<1$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $q_n\le q_m$, and
\[
\frac1m\log\frac1{\varrho(q_m)}\ \le\ E_1-E_0\ \le\ \frac1{m-n}\log\frac{\varrho(q_n)}{q_m^{-1/2}-1}.
\]
\item With $G_n=\sum_{i\ge1}(\lambda_i/\lambda_1)^n\ge1$, the effective number of excited states, $E_1-E_0\le\frac1n\log\frac{2G_n}{1-q_n}$.
\item $-\frac1n\log(1-q_n)\to E_1-E_0$ as $n\to\infty$, while $-\frac1n\log q_n\to0$.
\end{enumerate}
\end{corollary}
\begin{proof}
Let $w_n=\sum_{i\ge1}(\lambda_i/\lambda_0)^n=(1-p_0)/p_0$. (i) $w_n$ decreases in $n$, and $q_n=\exp(-H_2)$ with $H_2$ the R\'enyi entropy of order $2$ of $p$. The weights at $m$ majorize those at $n$, so $q_m\ge q_n$. The lower bound is Theorem~\ref{cu:thm:two}(i). For the upper bound, $(\lambda_i/\lambda_0)^m\le(\lambda_1/\lambda_0)^{m-n}(\lambda_i/\lambda_0)^n$ gives $w_m\le e^{-(m-n)(E_1-E_0)}w_n$. Now $q_n\le p_0^2+(1-p_0)^2=(1+w_n^2)/(1+w_n)^2$ with $w_n<1$, because $p_0\ge q_n>\frac12$, so $w_n\le\varrho(q_n)$. Also $p_0\le\sqrt{q_m}$ at time $m$, so $w_m\ge q_m^{-1/2}-1$. (ii) $1-q_n\le1-p_0^2\le2(1-p_0)=2p_1G_n\le2G_ne^{-n(E_1-E_0)}$. (iii) By (ii), since $G_n$ decreases in $n$, and by Theorem~\ref{cu:thm:two}(i); the last limit is $q_n\to1$.
\end{proof}

\begin{theorem}[A collision criterion for uniform clustering]\label{cu:thm:G}
Fix a trajectory, $a\le a_*$, and let $\Lambda_s$ range over the cubic spatial tori. For $m>0$ consider
\fitd{(\mathrm Q_m)\qquad\text{for every }a\text{ and }\Lambda_s\text{ there is }n=n(a,\Lambda_s)\text{ with }q_n>\tfrac12\text{ and }\ \frac2{na}\operatorname{artanh}\sqrt{2q_n-1}\ \ge\ m .}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $(\mathrm Q_m)$ implies $a^{-1}(E_1-E_0)\ge m$ on every $\Lambda_s$ and for every $a$. In the time-infinite state, for bounded gauge-invariant $F,G$ whose supports are separated by a time slab of physical width $t$,
\[
|\Cov(F,G)|\le\|F\|_\infty\|G\|_\infty\,e^{-mt}.
\]
\item Under $(\mathrm Q_m)$, every limit state as $\Lambda_s\to\infty$ that has the reflection positivity and lattice symmetries used in Theorem~\ref{w:thm:gapclus} satisfies $|\Cov(F,G)|\le\|F\|_\infty\|G\|_\infty e^{-m\,d_\infty(F,G)}$ for box-supported $F,G\in\cA$, with the same $m$ for every $a$.
\item Conversely, if $a^{-1}(E_1-E_0)\ge m$ on every $\Lambda_s$ and for every $a$, then $(\mathrm Q_{m'})$ holds for every $m'<m$.
\item If $K$ eigenvalues other than $\lambda_0$ satisfy $E_i-E_0\le M$, then $q_n>\frac12$ requires $n>M^{-1}\log K$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) The first claim is Theorem~\ref{cu:thm:two}(i). For the second, translate and reflect as in the proof of Theorem~\ref{w:thm:gapclus}, (i)$\Rightarrow$(ii), in the time direction: $\Cov(F,G)=(P^\perp F_0,T_tP^\perp G_0)$, with $T_t$ the normalized transfer matrix of $\Lambda_s$ over the time $t$, whose norm on $\Omega^\perp$ is $e^{-ta^{-1}(E_1-E_0)}$. (ii) The time-direction bound of (i) does not depend on $\Lambda_s$, so it passes to the limit for local $F,G$. By Theorem~\ref{w:thm:gapclus}, (ii)$\Rightarrow$(i), whose proof uses only separation in time, the limit has $\|T_t|_{\Omega^\perp}\|\le e^{-mt}$; then (i)$\Rightarrow$(ii) gives the bound in $d_\infty$. (iii) By Theorem~\ref{cu:thm:two}(i) and Corollary~\ref{cu:cor:bracket}(iii), $\frac2n\operatorname{artanh}\sqrt{2q_n-1}\to E_1-E_0>0$ as $n\to\infty$, at each $a$ and $\Lambda_s$. (iv) $q_n>\frac12$ gives $w_n=\sum_{i\ge1}e^{-n(E_i-E_0)}<1$, while $w_n\ge Ke^{-nM}$.
\end{proof}

\begin{remark}[What the criterion adds]\label{cu:rem:Q}
\textup{(i)} By (i) and (iii), $(\mathrm Q_m)$ for some $m>0$ is equivalent to a transfer-matrix gap that is uniform in $a$ and in the volume. It restates that open problem in terms of partition functions of finite boxes. It is not a weaker hypothesis. The limit states of (ii) satisfy the conclusion of $\hyperref[core:G]{(\mathfrak G)}$.
\textup{(ii)} The time $n$ may depend on the volume, and by (iv) it must. If the number of low-lying states grows like the volume $V$, as for one-particle states, then $n$ must grow at least like $\log V$. A bound at one fixed $n$ cannot hold in all volumes in that case.
\textup{(iii)} No concentration of rates is needed. If $c(t)=\int e^{-t\lambda}d\mu(\lambda)$ with $\mu$ a finite positive measure on $[0,\infty)$, then $c(t)\le Ce^{-mt}$ for all $t\ge0$ if and only if $\mu([0,m))=0$ (Lemma~\ref{w:lem:gap}). A spread of rates above $m$ is harmless, and any mass below $m$ is fatal.
\end{remark}

\begin{corollary}[The criterion gives the bound of \textup{(P1$'$)}, with no entropy loss]\label{cu:cor:P1}
Assume $(\mathrm Q_m)$, and let $\langle\cdot\rangle$ be an infinite-volume limit state as in Theorem~\ref{cu:thm:G}\textup{(ii)}. Let $\ell$ be a physical block scale and $n$ the number of blocks meeting $H_F\cup H_G$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item For all source data, $|\Cov(F,G)|\le2K^n\|F\|_\infty\|G\|_\infty\,e^{-m\,d(H_F,H_G)}$ with $K=e^{2m\ell}$.
\item For at most two source data in the budget \eqref{w:eq:budget}, with $r=r(m\ell)$ small, $\log\langle e^{\sum_iJ_iF_i}\rangle=\sum_X\Phi(X;J)$ with $\Phi$ as in \hlink{w:hyp:P1}{(P1$'$)}, the bound \eqref{w:eq:P1ex}, and $b=m\ell$. The constants do not depend on $a$ or on the sources.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) Let $n_1,n_2\le n$ be the numbers of blocks meeting $H_F$ and $H_G$. The hulls are connected, so each projection of $H_F$ on an axis has length at most $n_1\ell$, and likewise for $H_G$. Take $x\in H_F$, $y\in H_G$. On some axis $|x_i-y_i|\ge d=d(H_F,H_G)$, so on that axis the projections are at distance at least $d-2n\ell$. The boxes enclosing the hulls are then at $\infty$-distance at least $d-2n\ell$, and Theorem~\ref{cu:thm:G}(ii) gives the bound when this is positive. Otherwise $K^ne^{-md}\ge1$ and $|\Cov(F,G)|\le2\|F\|_\infty\|G\|_\infty$ suffices. (ii) The step (iii)$\Rightarrow$(i) in the proof of Theorem~\ref{w:thm:P1clus} uses only the covariance bound and expectations in the given state.
\end{proof}

\begin{remark}[What does not follow, and the limit $a\to0$]\label{cu:rem:TDSD}
\textup{(i)} \emph{Scope.} Corollary~\ref{cu:cor:P1} is for infinite-volume states. \hlink{w:hyp:P1}{(P1$'$)} as stated asks for every periodic $\Lambda$, including tori that are short in one direction. Its hypothesis $(\mathrm Q_m)$ is open on the trajectory.
\textup{(ii)} \emph{Not \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)}.} That bound asks the free-boundary activities to be small in the \emph{number} of blocks $|X\setminus N_S|$. A gap gives factors $e^{-m\operatorname{diam}X}$, and $|X|$ can be of order $(\operatorname{diam}X/\ell)^4$ (Remark~\ref{w:rem:freeMob}(iii)). So subtracting a lattice-animal entropy from the gap rate does not produce its exponent $b$. Moreover \textup{(TD-SD$_{\mathrm c}$)} contains an area law (Theorem~\ref{rt:thm:circ}), which a gap does not supply. In Corollary~\ref{cu:cor:P1} the representation is chosen to fit the covariance, and no sum over animals occurs.
\textup{(iii)} \emph{Spacing.} In $q_n$ the vacuum energy cancels, and modes at the cutoff enter with weight $e^{-\ell E}$, $E\sim1/a$. In a box of fixed physical size $q_n$ therefore need not tend to $0$ as $a\to0$. For a free lattice boson of mass $3$ in a box of side $1$ and time $1$, $q=0.844$, $0.885$, $0.891$, $0.8924$, $0.8928$, $0.8928$ at $a=\frac14,\frac18,\frac1{16},\frac1{32},\frac1{64},\frac1{96}$ (numerical). For $SU(N)$ the existence of such a limit is not proved here.
\end{remark}

\begin{remark}[Multiplicities]\label{cu:rem:mult}
The eigenvalues are counted with multiplicity, and $Z(2n)/Z(n)^2=\sum_ip_i^2$ only then. If distinct levels $E_k$ have multiplicities $g_k$ and $P_k=g_ke^{-nE_k}/Z(n)$, then $Z(2n)/Z(n)^2=\sum_kP_k^2/g_k$, not $\sum_kP_k^2$. The second sum cannot be computed from $Z$ alone. It can be close to $1$ when a highly degenerate excited level dominates, and then it says nothing about the gap. For $q_n$ this cannot happen: $q_n>\frac12$ forces $p_0>\frac12$, so a heavy excited level only lowers $q_n$.
\end{remark}

\addtocounter{theorem}{1}
\begin{proposition}[The local cursor: collision entropy per unit volume]\label{cu:prop:density}
Let $V$ be the number of sites of $\Lambda_s$ and $D_n=-\frac1V\log q_n\ge0$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item With $L_n=\log\big(Z(n)/\lambda_0^n\big)\ge0$, $L_n\le VD_n=2L_n-L_{2n}\le2L_n$. For independent systems $-\log q_n$ is additive, so $D_n$ does not change when identical independent copies are added.
\item If there are $m>0$, $n_0$ and $C$ with $D_n\le C\,e^{-mn}$ for all $n\ge n_0$ and all $\Lambda_s$, then $E_1-E_0\ge m$ on every $\Lambda_s$. The constant $C$ may even depend on $\Lambda_s$.
\item For one free massless boson in three space dimensions, in infinite volume in the continuum, $D_n=\frac{15}8\cdot\frac{\pi^2}{90}\,n^{-3}$, so $D_{2n}/D_n=\frac18$ at every scale. For a free boson of mass $\mu>0$, $D_{2n}/D_n\to0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $-\log q_n=2\log Z(n)-\log Z(2n)$, in which $\lambda_0$ cancels, and $0\le L_{2n}\le L_n$. (ii) $e^{-n(E_1-E_0)}\le w_n=e^{L_n}-1\le e^{VCe^{-mn}}-1$. Take logarithms, divide by $n$ and let $n\to\infty$ at fixed $V$. (iii) $L_n/V=-\int\frac{d^3k}{(2\pi)^3}\log(1-e^{-n\omega(k)})$, which is $\frac{\pi^2}{90}n^{-3}$ for $\omega=|k|$ and lies between constant multiples of $n^{-3/2}e^{-\mu n}$ for $\omega=\sqrt{k^2+\mu^2}$ and $n\ge1$.
\end{proof}

\begin{remark}[Reading the local cursor]\label{cu:rem:density}
\textup{(i)} $D_n$ is not expected to degenerate with the volume, unlike $q_n$. It separates the two cases by its rate: a factor $\frac18$ per doubling of the time for free massless fields, exponential decay for a gap.
\textup{(ii)} Smallness of $D_n$ at one time proves nothing, since $D_n\to0$ for massless fields too. The decay must be controlled at all large times.
\textup{(iii)} \emph{(open)} The bound of Proposition~\ref{cu:prop:density}(ii), with $m$ replaced by $ma$ and uniform in $a$, is not proved along the trajectory. It would give a uniform gap, and so contains that problem.
\textup{(iv)} At the other end, $q_n$ gives no reading at very short times: if $n$ could be sent to $0$ in a continuous-time version with infinitely many levels, $Z(n)\to\infty$ and $q_n\to0$.
\textup{(v)} None of this decides whether a continuum limit is trivial. The absence of a universal one-box test is a fact about tests, not about the limit. Nontriviality needs a lower bound, uniform in $a$, on a connected correlation that vanishes for a trivial or Gaussian theory.
\end{remark}

\begin{proposition}[The plaquette identity]\label{cu:prop:plaq}\emph{(proved; the identity is the integral method of lattice thermodynamics \cite{EFKMW90})}
Let $S=\beta\sum_p\big(1-\frac1N\operatorname{Re}\Tr U_p\big)$ and let $P_n(\beta)$ be the average of $\frac1N\operatorname{Re}\Tr U_p$ over all plaquettes, on the torus with $V$ spatial sites and time extent $n$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item For every $n\ge1$, $\beta\ge0$ and $\Lambda_s$,
\[
D_n(\beta)=12\,n\int_0^\beta\big(P_n-P_{2n}\big)(\beta')\,d\beta'\ \ge0 .
\]
\item As $\Lambda_s$ grows to $\Z^3$ through cubic tori, $D_n(\beta)$ converges to a finite limit $D_n^\infty(\beta)$, for each $n$ and $\beta$.
\item In the non-compact $U(1)$ theory of Proposition~\ref{w:prop:maxwell}, $\partial_\beta D_n=\frac3{2\beta V}$. It tends to $0$ as $V\to\infty$. So in infinite volume $D_n$ does not depend on the coupling.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) There are $6Vn$ plaquettes, so $\partial_\beta\log Z(n)=-6Vn(1-P_n)$, and
\[
\partial_\beta\big(2\log Z(n)-\log Z(2n)\big)=-12Vn(1-P_n)+12Vn(1-P_{2n})=12Vn(P_n-P_{2n}).
\]
At $\beta=0$ all $Z=1$. The sign of $D_n$ is $q_n\le1$. (ii) The action is a sum of bounded terms of finite range, so $V^{-1}\log Z(n)$ converges at each fixed $n$. (iii) The Gaussian integral over the orthogonal complement of $\ker d$ is $Z(n)=c_n\beta^{-r_n/2}$ with $r_n=\operatorname{rank}d=4Vn-(Vn-1)-4=3Vn-3$. Hence $\partial_\beta(2\log Z(n)-\log Z(2n))=(\frac12r_{2n}-r_n)/\beta=\frac3{2\beta}$.
\end{proof}

\begin{remark}[What the plaquette difference measures]\label{cu:rem:plaq}
\textup{(i)} Only the integral in (i) has a sign that is proved here. The integrand may change sign.
\textup{(ii)} \emph{(expected, not proved)} Suppose that at small $a$, $D_n^\infty=a^3\,d(na)$ with $d$ a function of the physical time. Differentiating at fixed $n$ gives
\[
P_n-P_{2n}\approx\frac{a^4}{12\,t}\,\frac{d\log a}{d\beta}\,\big(3\,d(t)+t\,d'(t)\big),\qquad t=na .
\]
The bracket vanishes exactly when $d\propto t^{-3}$, the scale-invariant case. This agrees with (iii). So $P_n-P_{2n}$ is a signal of broken scale invariance and not only of a finite time extent. For a gap $m$, $d$ decays like $e^{-mt}$ up to powers, and $\frac{d\log a}{d\beta}<0$, so the difference is positive at large $t$.
\textup{(iii)} Broken scale invariance is necessary for a gap and not sufficient for one. A coupling that runs without producing a gap also gives a nonzero difference.
\textup{(iv)} Since $q_n=e^{-VD_n}$, a bound on $q_n$ at fixed $n$ is lost as $V\to\infty$, while $D_n$ is not. For a fixed physical spatial volume the scaling in (ii) gives $VD_n\to L^3d(t)$, a finite limit. That scaling is not proved for $SU(N)$.
\end{remark}

\begin{proposition}[The second-order form: one upper bound suffices]\label{cu:prop:fisher}
Let $n\ge2$ and let $g_n(s)=\operatorname{Var}\big(\sum_p\sigma(U_p)\big)$ at coupling $s$ on $\Lambda_s\times\Z_n$. This is the Fisher information metric of the family of Wilson measures in the parameter $s$. Then
\[
D_n(\beta)=\frac1V\int_0^\beta(\beta-s)\,\big(2g_n(s)-g_{2n}(s)\big)\,ds .
\]
Hence, if there are $m>0$, $A$ and $n_0\ge2$ with $2g_n(s)-g_{2n}(s)\le A\,V\,e^{-mn}$ for all $0\le s\le\beta$, $n\ge n_0$ and all $\Lambda_s$, then $D_n(\beta)\le\frac12A\beta^2e^{-mn}$, and $E_1-E_0\ge m$ at $\beta$ on every $\Lambda_s$.
\end{proposition}
\begin{proof}
$\partial_s^2\log Z(n)=g_n(s)$. At $s=0$, $\log Z=0$ and $\partial_s\log Z(n)=-6Vn$, because $P_n(0)=0$: for $n\ge2$ and spatial sides at least $2$ every plaquette contains four different links. So $2\log Z(n)-\log Z(2n)$ and its first derivative vanish at $s=0$, and Taylor's formula with integral remainder gives the identity. The rest is Proposition~\ref{cu:prop:density}(ii).
\end{proof}

\begin{theorem}[The minimum viable model with no open hypothesis]\label{cu:thm:mvm}
Let $N\ge2$, $0<\beta\le\beta_0=9\times10^{-5}$ and $\sigma(\beta)=\log\frac1{e^\beta-1}-8.3\ge1$, as in Lemma~\ref{w:lem:KP}. In lattice units:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $D_n\le(6n+9)\,e^{-\sigma(\beta)n}$ for every $n\ge2$ and every spatial torus with sides at least $3$.
\item $E_1-E_0\ge\sigma(\beta)\ge1$ on every such torus.
\item In every limit state as in Theorem~\ref{cu:thm:G}\textup{(ii)}, $|\Cov(F,G)|\le\|F\|_\infty\|G\|_\infty\,e^{-\sigma(\beta)d_\infty(F,G)}$ for box-supported $F,G\in\cA$. So the axiom \textup{(MVM-G)}, Hypothesis~\ref{mg:hyp:MVMG}, holds at this fixed $\beta$ with rate $\sigma(\beta)$, and $\|T_t|_{\Omega^\perp}\|\le e^{-\sigma(\beta)t}$.
\item The electric-flux energies satisfy $E_e-E_0\ge\sigma(\beta)n_3$ for $e\ne0$, and Wilson loops obey the area law of Theorem~\ref{w:thm:area} for $\beta\le3\times10^{-5}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Use the cluster expansion $\log Z(n)=-6Vn\beta+\sum_X\Phi(X)$ of Lemma~\ref{w:lem:KP} with $a_0=1$, $b=\sigma=\sigma(\beta)$. Say that $X$ touches the slab $t$ if it contains a temporal plaquette between the times $t$ and $t+1$. Clusters are connected through shared links, so the slabs touched by $X$ are consecutive. If $X$ misses some slab of $\Z_n$, it lifts to $\Lambda_s\times\Z$, uniquely up to translation by $n$, with the same $\Phi$. If $X$ touches at most $n-1$ slabs there, it projects injectively to $\Z_n$. Let $B_k$ be the sum of $\Phi$ over the clusters in $\Lambda_s\times\Z$ that touch at most $k$ slabs, one for each class under time translation, and let $W_n$ be the sum over the clusters of $\Lambda_s\times\Z_n$ that touch all $n$ slabs. Then $\log Z(n)=-6Vn\beta+nB_{n-1}+W_n$, and
\[
VD_n=2n\,(B_{n-1}-B_{2n-1})+2W_n-W_{2n}.
\]
A class counted in $B_{2n-1}-B_{n-1}$ touches at least $n$ slabs. Its representative whose first slab is $0$ contains one of the $3V$ temporal plaquettes of that slab, and has at least $n$ plaquettes. By Lemma~\ref{w:lem:KP} the sum is at most $3Ve^{-\sigma n}$ in absolute value. In the same way $|W_n|\le3Ve^{-\sigma n}$ and $|W_{2n}|\le3Ve^{-2\sigma n}$. The total is at most $(6n+6+3)Ve^{-\sigma n}$. (ii) Apply Proposition~\ref{cu:prop:density}(ii) with every $m<\sigma$. (iii) The proof of Theorem~\ref{cu:thm:G}(i),(ii) uses only the gap on every $\Lambda_s$. The last claim is Theorem~\ref{w:thm:gapclus}. (iv) Theorem~\ref{w:thm:TY} and Lemma~\ref{w:lem:eflux}; the area law is quoted.
\end{proof}

\addtocounter{theorem}{1}
\begin{remark}[A measurement for $SU(2)$]\label{cu:rem:su2}\emph{(numerical)}
$D_2$ and $D_4$ were computed from Proposition~\ref{cu:prop:plaq}(i) on $16^3\times n$ lattices, $n=2,4,8$, with a heat bath and overrelaxation. Statistical errors are given. The error of the trapezoidal rule and of the finite volume is not included. For free massless modes on the same lattice, in infinite volume, $D_4/D_2=0.0837$; the continuum value $\frac18$ is changed by the coarse time step.
\begin{center}\small
\begin{tabular}{@{}lccccccccc@{}}
\hline
$\beta$ & $2.10$ & $2.20$ & $2.25$ & $2.30$ & $2.35$ & $2.40$ & $2.60$ & $3.00$ & $3.40$\\
$D_2$ & $0.127$ & $0.186$ & $0.209$ & $0.227$ & $0.239$ & $0.247$ & $0.264$ & $0.277$ & $0.285$\\
$D_4/D_2$ & $-0.006$ & $-0.002$ & $0.001$ & $0.005$ & $0.020$ & $0.040$ & $0.073$ & $0.081$ & $0.085$\\
error & $0.008$ & $0.006$ & $0.006$ & $0.005$ & $0.005$ & $0.005$ & $0.005$ & $0.005$ & $0.005$\\
\hline
\end{tabular}
\end{center}
For $2.10\le\beta\le2.30$ the ratio is zero within errors, and more than nine standard deviations below the massless value. For $\beta\ge2.8$ it agrees with the massless value. The change occurs near $\beta=2.3$, where the lattice with $n=4$ passes through the deconfinement transition, and the Polyakov loop on it rises from $0.02$ to $0.27$ between $\beta=2.2$ and $2.4$. At large $\beta$ and fixed $n$ the time $na$ is short in physical units and the cursor sees nearly free gluons. To see a gap there, $n$ must grow as $a\to0$. The data are evidence that the cursor works for $SU(2)$ at these couplings. They prove nothing about $a\to0$ or about large volume.
\end{remark}

For a box $B$ with sides $n_0,\dots,n_3$, let $2B$ have sides $2n_0,\dots,2n_3$ at the same $\beta$. When $z_T(B)\ne1$, put
\[
S(B)=\frac{1-z_T(2B)}{1-z_T(B)} .
\]

\begin{proposition}[The cursor in three cases]\label{cu:prop:cases}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{Maxwell.} In the theory of Proposition~\ref{w:prop:maxwell} with $\alpha\ne0$, $S(B)=1$ for every $B$.
\item \emph{Shadow.} In the theory constructed in the proof of Theorem~\ref{thm:nogo}, $S(B)=1$ for every $B$.
\item \emph{Strong coupling.} For the Wilson measure in the range of Theorem~\ref{w:thm:TY}, with $1-z_T>0$ on every $2^jB$, $\liminf_{j\to\infty}S(2^jB)=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $z_T$ depends only on $n_1n_2/(n_0n_3)$. (ii) $z_T=0$ on every torus. (iii) If $S(2^jB)\ge c>0$ for all $j\ge j_0$, then $1-z_T(2^jB)\ge c^{\,j-j_0}\big(1-z_T(2^{j_0}B)\big)$, which is at least $C^{-j}$ for some $C$ and all large $j$. Theorem~\ref{w:thm:TY} gives $1-z_T(2^jB)\le2\cdot4^jn_1n_2\,e^{-\sigma(\beta)4^jn_0n_3}$, which is smaller for large $j$.
\end{proof}

\begin{theorem}[Doubling the twisted plane]\label{cu:thm:four}
Fix $n_1,n_2$. For the torus $B=(n_0,n_1,n_2,n_3)$ let $B'=(2n_0,n_1,n_2,2n_3)$, $y(B)=1-z_T(B)$, and
\[
Q(B)=\frac{Z(B')}{Z(B)^4}\in(0,1].
\]
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $x_{2n}\le x_n^2/q_n$ for every $n\ge1$.
\item $y(B')\le\dfrac{8}{c_N^6}\,\dfrac{y(B)^4}{Q(B)}$. For $N=2$ the constant $8/c_N^6$ is $\frac18$.
\item Let $B_0=B$, $B_{j+1}=B_j'$, and suppose $Q(B_j)\ge Q_*>0$ for all $j$. Put $C=8/(c_N^6Q_*)$. If $\delta:=C^{1/3}y(B_0)<1$, then $y(B_j)\le C^{-1/3}\delta^{4^j}$, and the flux energies of the spatial torus $n_1\times n_2\times2^jn_3$ satisfy
\[
\frac{E_e-E_0}{2^jn_3}\ \ge\ \frac{1}{n_0n_3}\Big(\log\frac1\delta-4^{-j}\log\frac{1}{c_NC^{1/3}Q_*}\Big)\qquad(e\ne0).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(i) With sums over the eigenvalues in the sectors $e\ne0$, $x_{2n}=\frac{\sum\lambda^{2n}}{Z(2n)}\le\frac{(\sum\lambda^n)^2}{q_nZ(n)^2}$. (ii) By Lemma~\ref{w:lem:eflux}, $c_Nx\le y\le2x$, so (i) gives $y(2n_0,n_1,n_2,n_3)\le\frac2{c_N^2}\,y(B)^2/q^{(0)}$ with $q^{(0)}=Z(2n_0,n_1,n_2,n_3)/Z(B)^2$. The same applies to the transfer matrix in direction $3$, since the twist lies in the $(0,3)$-planes and $Z$, $z_T$ do not depend on which of the two directions is called time. With $q^{(3)}=Z(B')/Z(2n_0,n_1,n_2,n_3)^2$,
\[
y(B')\le\frac2{c_N^2}\,\frac1{q^{(3)}}\Big(\frac2{c_N^2}\,\frac{y(B)^2}{q^{(0)}}\Big)^2=\frac8{c_N^6}\,\frac{y(B)^4}{(q^{(0)})^2q^{(3)}},\qquad(q^{(0)})^2q^{(3)}=\frac{Z(B')}{Z(B)^4}.
\]
(iii) $C^{1/3}y(B_{j+1})\le\big(C^{1/3}y(B_j)\big)^4$. By Theorem~\ref{cu:thm:two}(ii) on $B_j$, with $n=2^jn_0$, $x\le y/c_N$ and $q\ge Q(B_j)\ge Q_*$, one has $E_e-E_0\ge\frac1{2^jn_0}\log\frac{c_NQ_*}{y(B_j)}$. Insert the bound on $y(B_j)$ and divide by $2^jn_3$.
\end{proof}

\begin{remark}[What the doubling theorem gives, and what it does not]\label{cu:rem:four}
\textup{(i)} One box with a small twist deficit, and a lower bound on the untwisted ratio $Q$, give flux energy linear in the length of the flux, at every coupling. The bulk free energy cancels in $Q$, since $B'$ has four times the volume of $B$.
\textup{(ii)} The transverse sides $n_1,n_2$ are fixed. At fixed cross-section a Coulomb phase also has flux energy linear in the length, with coefficient proportional to $1/(n_1n_2)$. A string tension needs the conclusion uniformly in $n_1n_2$. That, and uniformity in $a$, are open.
\textup{(iii)} The two factors must be divided and not multiplied. The product $q\,(1-z_T)$ can be small only because $q$ is small. In $x_n/q_n$ and in $y^4/Q$ a small ratio makes the bound worse, so no false signal arises.
\textup{(iv)} $z_T$ is real, with $0<z_T\le1$ (Lemma~\ref{w:lem:trace}(b)), and so is $q$. There are no centre phases left to cancel in either: the phases $\omega^{e\cdot k}$ weight the flux sectors inside $z_T$. Small $1-z_T$ is the confining direction. The limit $z_T\to0$ is the opposite one.
\end{remark}

\addtocounter{theorem}{1}
\subsection{From a finite supremum to a margin}\label{in:sec}
The hypothesis $\sup_k\alpha_m(\Phi_k)<\infty$ of Theorem~\ref{w:thm:hybrid}(a) and the margin of Theorem~\ref{w:thm:dobgap} concern the weighted Dobrushin row sum. This subsection shows what must be added to the first to obtain the second. Here $k$ is the depth of the blocking, not the order of an expansion or the size of a polymer.

\begin{theorem}[A finite supremum and an unweighted margin suffice]\label{in:thm:interp}
Let $\alpha_m=\sup_b\frac12\sum_{X\ni b}(|X|-1)\,\delta(\Phi_X)\,e^{m\operatorname{diam}X}$, or $\alpha_m=\sup_x\sum_{y\ne x}C_{xy}e^{m\,d(x,y)}$ with $C_{xy}\ge0$, and let $\gamma>0$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\alpha_{\theta\gamma}\le\alpha_0^{\,1-\theta}\,\alpha_\gamma^{\,\theta}$ for $0\le\theta\le1$.
\item Suppose $\alpha_0\le\rho$ with $0<\rho<1$, and $\alpha_\gamma\le A$ with $A>\rho$. Put
\[
\theta=\min\Big\{1,\ \frac{\log(1/\rho)}{2\log(A/\rho)}\Big\}.
\]
Then $\alpha_{\theta\gamma}\le\sqrt\rho<1$. If moreover $\rho\ge\frac12$, then $\theta\ge\min\{1,\frac{1-\rho}{2\log(2A)}\}$ for $A>\frac12$.
\item In Theorem~\ref{w:thm:dobgap} the hypothesis $\sup_k\alpha_m(\Phi_k)<1$ may be replaced by $\sup_k\alpha_\gamma(\Phi_k)\le A<\infty$ for some $\gamma>0$ together with $\sup_k\alpha_0(\Phi_k)\le\rho<1$. The conclusion holds with $m=\theta\gamma$. The same replacement may be made in the first case of Theorem~\ref{w:thm:hybrid}(b).
\end{enumerate}
\end{theorem}
\begin{proof}
(i) For each fixed $b$ or $x$, H\"older's inequality with exponents $\frac1{1-\theta}$, $\frac1\theta$, applied to the nonnegative weights and $e^{\theta\gamma\cdot}$. Then take suprema. (ii) By (i), $\log\alpha_{\theta\gamma}\le\log\rho+\theta\log(A/\rho)\le\frac12\log\rho$. If $\rho\ge\frac12$, use $\log(1/\rho)\ge1-\rho$ and $\log(A/\rho)\le\log(2A)$. (iii) Apply (ii) to each $\Phi_k$ and then the cited theorems with $m=\theta\gamma$.
\end{proof}

\begin{theorem}[From two row-sum bounds to the gap, with all constants]\label{in:thm:gap}
Assume \hlink{w:hyp:Ustar}{(U$_*$)}, and for the block interactions $\Phi_k$ at $a_*$, $a=a_*L^{-k}$, assume $\sup_k\alpha_\gamma(\Phi_k)\le A<\infty$ and $\sup_k\alpha_0(\Phi_k)\le\rho<1$, for some $\gamma>0$ and $\rho\in(0,1)$ with $A>\rho$. Let $\theta$ be as in Theorem~\ref{in:thm:interp}\textup{(ii)}, $m_{\mathrm b}=\theta\gamma$, and
\[
m_1=\min\Big\{\kappa_{\mathrm f},\ \frac{\kappa_{\mathrm q}}4,\ \frac{m_{\mathrm b}}4\Big\},\qquad P=4\max\Big\{81,\Big(\frac8{m_{\mathrm b}}\Big)^4\Big\}.
\]
Then for bounded gauge-invariant fine observables $F,G$ supported in block sets $\mathsf A,\mathsf B$ at distance $D=d_*(\mathsf A,\mathsf B)>0$, for every $a=a_*L^{-k}$ and every volume,
\[
|\Cov(F,G)|\le\Big(C_{\mathrm f}|\mathsf A||\mathsf B|+2e^{\kappa_{\mathrm q}}C_{\mathrm q}\big(|\mathsf A|+|\mathsf B|\big)+\frac{P\,|\mathsf A|}{1-\sqrt\rho}\Big)\|F\|\,\|G\|\,e^{-m_1D}.
\]
In every infinite-volume limit state as in Theorem~\ref{w:thm:gapclus}, $\|T_t|_{\Omega^\perp}\|\le e^{-(m_1/a_*)t}$, uniformly in $a$.
\end{theorem}
\begin{proof}
\emph{Step 1.} Let $V$ be the block field and $f_F=\E[F\mid V]$. Then $\Cov(F,G)=\E[\Cov(F,G\mid V)]+\Cov(f_F,f_G)$. By \textup{(U$_*$)(ii)} the first term is at most $C_{\mathrm f}|\mathsf A||\mathsf B|\|F\|\|G\|e^{-\kappa_{\mathrm f}D}$.

\emph{Step 2.} Let $R=\lfloor D/4\rfloor$, and let $f_F^R=\E[f_F\mid V_{\mathsf A^{(R)}}]$, a function of the block field on $\mathsf A^{(R)}$ with $\|f_F^R\|\le\|F\|$. Given $V_{\mathsf A^{(R)}}$, all values of $f_F$ lie within $C_{\mathrm q}|\mathsf A|\|F\|e^{-\kappa_{\mathrm q}R}$ of each other by \textup{(U$_*$)(iii)}, so $\|f_F-f_F^R\|$ has this bound. The same holds for $G$. Since $|\Cov(X,Y)|\le\|X\|\|Y\|$ for real $X,Y$ and at most $2\|X\|\|Y\|$ in general, replacing $f_F,f_G$ by $f_F^R,f_G^R$ changes the covariance by at most $2C_{\mathrm q}(|\mathsf A|+|\mathsf B|)\|F\|\|G\|e^{-\kappa_{\mathrm q}R}$, and $R\ge D/4-1$.

\emph{Step 3.} By \textup{(U$_*$)(i)} the law of $V$ is a Gibbs measure for $\Phi_k$. By Theorem~\ref{in:thm:interp}(ii), $\alpha_{m_{\mathrm b}}(\Phi_k)\le\sqrt\rho<1$. Lemma~\ref{w:lem:dobcov} holds for all bounded measurable functions of $V$, so
\[
|\Cov(f_F^R,f_G^R)|\le\frac{n_R}{1-\sqrt\rho}\,\|F\|\|G\|\,e^{-m_{\mathrm b}(D-2R)},\qquad D-2R\ge\frac D2,
\]
with $n_R$ the number of block bonds meeting $\mathsf A^{(R)}$, $n_R\le4|\mathsf A|(2R+3)^4\le4|\mathsf A|(\frac D2+3)^4$. For $D\ge0$, $4(\frac D2+3)^4e^{-m_{\mathrm b}D/4}\le P$: the maximum is at $\frac D2+3=8/m_{\mathrm b}$, with value $4(8/m_{\mathrm b})^4e^{-4+\frac32m_{\mathrm b}}\le4(8/m_{\mathrm b})^4$, when $m_{\mathrm b}\le\frac83$, and at $D=0$, with value $324$, otherwise. So this term is at most $\frac{P|\mathsf A|}{1-\sqrt\rho}\|F\|\|G\|e^{-m_{\mathrm b}D/4}$.

\emph{Step 4.} Add the three terms. The bound does not depend on the volume, so it holds in the limit state. For box-supported $F,G$ at physical distance $d$, $D\ge d/a_*-2$, and $|\mathsf A|$, $|\mathsf B|$ are bounded over all translates. This is clause (ii) of Theorem~\ref{w:thm:gapclus} with rate $m_1/a_*$, and clause (i) follows.
\end{proof}

\begin{remark}[What is proved]\label{in:rem:audit}
\textup{(i)} The proof replaces the steps through Proposition~\ref{w:prop:LSIstar} and improves $\kappa_{\mathrm q}/8$ to $\kappa_{\mathrm q}/4$. The polynomial factor is absorbed for every $D$ with an explicit constant, which answers the reservation about large $D$ in the fork appendix. The cited inputs are Dobrushin's comparison theorem, through Lemma~\ref{w:lem:dobcov}, and the Osterwalder--Schrader reconstruction, through Theorem~\ref{w:thm:gapclus}.
\textup{(ii)} At strong coupling the hypotheses hold (Theorems~\ref{w:thm:Ustrong} and~\ref{w:thm:SCclosure}, at fixed $\beta\le3\times10^{-6}$), and the conclusion is then a theorem in lattice units.
\textup{(iii)} Along the trajectory both \textup{(U$_*$)} and $\sup_k\alpha_0(\Phi_k)<1$ are \emph{open}. There the theorem is an implication and not a proof of a gap.
\end{remark}

\begin{remark}[Reading]\label{in:rem:read}
\textup{(i)} \emph{The supremum alone is not enough.} The nearest-neighbour Ising model at low temperature has $\alpha_m<\infty$ for every $m$ and two phases. What is missing is only the \emph{unweighted} margin $\alpha_0<1$, and no excess rate over a lattice-animal constant. The row sum already contains the sum over all $X\ni b$, so no further entropy has to be paid.
\textup{(ii)} \emph{The rate.} It loses $A$ only through $\log A$. The rate $\min\{\gamma,\gamma\delta/(4A)\}$ of Corollary~\ref{cor:marginGap} loses a factor $A$.
\textup{(iii)} \emph{Where the margin fails.} At any fixed blocking depth and large $\beta$ the influence row sum is at least $2-o(1)$ (Proposition~\ref{sf:prop:fwc}), so there $\alpha_0>1$. A margin uniform in $a$ requires a depth that grows as $a\to0$ (Corollary~\ref{sf:cor:depth}). Whether $\alpha_0<1$ is ever reached along the trajectory, at a physical scale bounded in $a$, is the crossover problem, and is \emph{open}.
\textup{(iv)} \emph{Not \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)}.} The theorem bounds covariances. It gives no area law and no bound on free-boundary activities.
\end{remark}

\subsection{Obligations \textup{(O3)}, \textup{(O4)} and \textup{(O6)} of the Roadmap}\label{ob:sec}
The labels are those of the \hyperref[sec:roadmap]{Roadmap}, part B.

\begin{theorem}[\textup{(O3)}, the clustering half]\label{ob:thm:exit}
Let $S=\sum_X\Phi_X$ be any interaction of the links of a lattice of spacing $\ell$, with $\alpha_m(\Phi)\le\alpha<1$ for some $m>0$, uniformly in the periodic volumes considered. Then the Gibbs measures of $S$ satisfy \hlink{w:hyp:P1}{(P1$'$)} at scale $\ell$ with $b=m$ and constants that depend only on $m$ and $\alpha$. If only $\alpha_0(\Phi)\le\rho<1$ and $\alpha_\gamma(\Phi)\le A<\infty$ are known, the same holds with $b=\theta\gamma$, $\theta$ as in Theorem~\ref{in:thm:interp}.
\end{theorem}
\begin{proof}
A hull that meets $n$ blocks contains at most $32n$ links. By Lemma~\ref{w:lem:dobcov}, for source data with hulls $H_F,H_G$, $|\Cov(F,G)|\le\frac{32n}{1-\alpha}\|F\|\|G\|e^{-m\,d(H_F,H_G)}$ up to a factor $e^{2m}$ from the change between link and block distance, on every torus. Since $32n\le32\cdot2^n$, this is uniform exponential clustering in the sense of Theorem~\ref{w:thm:P1clus}(iii), and that theorem gives \hlink{w:hyp:P1}{(P1$'$)}. The last claim is Theorem~\ref{in:thm:interp}(ii).
\end{proof}

\begin{theorem}[\textup{(O6)}, the variance half]\label{ob:thm:var}
Let $W(C)=\frac1N\Tr U_C$, and let $W^\tau(C)$ be the same function of the slice field after the spatial flow, $\tau\ge0$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{A pathwise inequality.} Let $C_1,\dots,C_n$ be closed loops through one point. For every configuration,
\[
\sum_{i\ne j}\big|W(C_iC_j^{-1})\big|^2\ \ge\ \frac{n^2}{N^2}-n .
\]
\item \emph{Finite physical volume.} On every spatial torus, for every $\beta\ge0$, $a$ and $\tau\ge0$, in the time-infinite state or on any untwisted time-periodic torus, there is a winding loop $C$, among $N^3(N^3-1)$ fixed ones, with
\[
\langle W^\tau(C)\rangle=0,\qquad\langle|W^\tau(C)|^2\rangle\ \ge\ \frac1{N^2+N+1} .
\]
Hence for a fixed physical spatial torus no limit of the kind of Proposition~\ref{w:prop:limits}(a), taken with these winding loops in the algebra, has $\mathscr H^\tau=\C\Omega$.
\item \emph{Infinite volume.} Suppose that along the sequence there are $n>N^2$ loops through one point of a slice, of fixed physical shape, with $|\langle W^\tau(C_iC_j^{-1})\rangle|\le s$ for $i\ne j$ and $s^2<\frac{n-N^2}{N^2(n-1)}$. Then $\operatorname{Var}W^\tau(C_iC_j^{-1})\ge\frac{n-N^2}{N^2(n-1)}-s^2$ for some pair, and class \textup{(a)} of Corollary~\ref{w:cor:classify} is excluded. This is so whenever the expectations of flowed loops tend to $0$ with the enclosed area, uniformly in $a$.
\item \emph{From one time step to all times.} Let $F$ be a bounded real function of one slice with $\operatorname{Var}F\ge v>0$ and $\langle|F-\tau_aF|^2\rangle\le2aE_*$ in the time-infinite state, with $aE_*\le v$. Then $\Cov(F,\tau_tF)\ge v\,(1-aE_*/v)^{t/a}$ for $t\in a\mathbb N$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Let $U_i\in SU(N)$ be the holonomy of $C_i$. The vectors $U_i/\sqrt N$ are unit vectors of $\C^{N\times N}$, with Gram matrix $G_{ij}=\frac1N\Tr(U_iU_j^{-1})=W(C_iC_j^{-1})$. $G$ is positive semidefinite, of rank at most $N^2$ and trace $n$, so $\sum_{i,j}|G_{ij}|^2=\Tr G^2\ge n^2/N^2$. The diagonal contributes $n$. (ii) For $w\in\{0,\dots,N-1\}^3$ let $C_w$ pass through a fixed point and wind $w_i$ times in direction $i$. If $w\ne w'$, some $w_i-w'_i\not\equiv0\pmod N$. Multiplying by $e^{2\pi i/N}$ all links in direction $i$ that cross a fixed plane $x_i=$ const, at all times, preserves the measure, commutes with the flow (Theorem~\ref{sm:thm:flow}(i)) and multiplies $W^\tau(C_wC_{w'}^{-1})$ by a nontrivial root of unity. So its expectation is $0$. Apply (i) to the flowed field with $n=N^3$: the average of $\langle|W^\tau(C_wC_{w'}^{-1})|^2\rangle$ over the $N^3(N^3-1)$ pairs is at least $\frac{N^4-N^3}{N^3(N^3-1)}=\frac1{N^2+N+1}$. The number of pairs is finite, so one pair serves along a subsequence. For $F=W^\tau(C)$ on the reflection slice, $\theta F=F$, and $\langle\theta\bar FF\rangle-|\langle F\rangle|^2\ge\frac1{N^2+N+1}$ passes to the limit. (iii) By (i) the average of $\langle|W^\tau(C_iC_j^{-1})|^2\rangle$ over pairs is at least $\frac{n^2/N^2-n}{n(n-1)}=\frac{n-N^2}{N^2(n-1)}$. Conclude as in (ii). The right side tends to $\frac1{N^2}$ as $n\to\infty$. (iv) Let $\psi$ be the class of $F-\langle F\rangle$ and $T$ the one-step transfer matrix, $0\le T\le1$. Then $\|\psi\|^2=\operatorname{Var}F=:v'\ge v$ and $\langle\psi,T\psi\rangle=v'-\frac12\langle|F-\tau_aF|^2\rangle\ge v'-aE_*$. By Jensen's inequality for the spectral measure of $\psi$, $\langle\psi,T^k\psi\rangle\ge v'(1-aE_*/v')^k\ge v(1-aE_*/v)^k$.
\end{proof}

\begin{remark}[Roadmap for the three obligations]\label{ob:rem:map}
\textup{(i)} \emph{\textup{(O3)}.} Theorem~\ref{ob:thm:exit} gives \hlink{w:hyp:P1}{(P1$'$)}, hence clustering and the gap, for every interaction in the Dobrushin region. The area-law half is proved for interactions with a small norm weighted in the size $|X|$ (Corollary~\ref{ce:cor:O3}); for the whole Dobrushin region it is false with uniform constants (Theorem~\ref{dz:thm:no}), true for interactions of finite extent in one direction (Theorem~\ref{dz:thm:slab}), and true with a finite filling norm (Theorem~\ref{dz:thm:fill}). In the size-weighted class it asks for \hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)}, or a Haar-local polymer expansion, for a general gauge-invariant interaction with $\sup_l\sum_{X\ni l}\|e^{-\Phi_X}-1\|_\infty e^{\kappa|X|}$ small, $|X|$ the number of links. The weight is in the size $|X|$, which is stronger than a weight in $\operatorname{diam}X$.
\textup{(ii)} \emph{\textup{(O4)}.} \hlink{w:hyp:P2}{(P2)} holds for the free-boundary activities of any interaction whose terms satisfy \textup{(Z)} of \S\ref{ce:sec}, independently of \textup{(i)} (Theorem~\ref{dz:thm:O4}). For gauge-invariant terms on boxes \textup{(Z)} is automatic. Without \textup{(Z)} the statement can fail, so invariance of the terms under closed shifts of the torus is not enough. For this family \textup{(O4)} is not a separate obligation.
\textup{(iii)} \emph{\textup{(O6)}.} It splits into two parts. The variance half is Theorem~\ref{ob:thm:var}: proved in finite physical volume, and in infinite volume a consequence of the decay of flowed loops. It does not suffice, because the limit could have infinite energy: at $\beta=0$ the variance is positive and $T_t=0$ on $\Omega^\perp$ for $t>0$. The energy half asks for $\langle|F-\tau_aF|^2\rangle\le2aE_*$, with $E_*$ independent of $a$, for one such flowed loop; by Theorem~\ref{ob:thm:var}(iv) it gives $\Cov(F,\tau_tF)\ge v\,e^{-tE_*/v}(1-o(1))$. It is an ultraviolet estimate at one time step, it can be asked first in finite physical volume, and it does not involve the crossover. It is \emph{open}.
\textup{(iv)} Nontriviality in this sense means only $\mathscr H^\tau\ne\C\Omega$ with finite energy. A free theory also has it. That the limit is not Gaussian is a further question.
\end{remark}

\subsection{The inputs \textup{(X1)}--\textup{(X3)} reduced to one}\label{xo:sec}
Theorem~\ref{w:thm:crossred} assumes \textup{(X1)}, \textup{(X2)} and \textup{(X3)}. For a gap on block observables, in units of the exit scale, only a form of \textup{(X2)} is needed.

\begin{theorem}[\textup{(X1)} by the choice of units, \textup{(X3)} not used]\label{xo:thm:one}
Let $\beta_j\to\infty$. Suppose there are $\gamma>0$, $\rho<1$ and $A<\infty$, with $A>\rho$, such that for every $j$ there is a finite depth $k_j$ at which the law of the $k_j$-fold blocked field is, on every torus, Gibbs with
\[
(\mathrm X)\qquad \alpha_0\le\rho,\qquad \alpha_\gamma\le A .
\]
Fix a length $\ell_0$ and define the spacing by $a_j:=\ell_0L^{-k_j}$. Then:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $a_j\to0$, and \textup{(X1)} holds with $\ell_-=\ell_+=\ell_0$;
\item \textup{(X2)} holds with $m=\theta\gamma$, $1-\varepsilon=\sqrt\rho$, and $\theta$ as in Theorem~\ref{in:thm:interp}\textup{(ii)};
\item without \textup{(X3)}, $\Spec(H_{a_j})\subset\{0\}\cup[\theta\gamma/\ell_0,\infty)$ on the closure of the centred block-observable vectors at scale $\ell_0$, uniformly in $j$ and in the spatial volume.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) At a fixed depth $k$ the influence row sum is at least $2-\kappa_k(\beta)$ with $\kappa_k(\beta)\to0$ (Proposition~\ref{sf:prop:fwc}), so $\alpha_0\le\rho<1$ fails at depth $k$ for $\beta$ large. Hence $k_j\to\infty$. The exit scale is $L^{k_j}a_j=\ell_0$. (ii) Theorem~\ref{in:thm:interp}(ii). (iii) This is Theorem~\ref{sf:thm:gap}, whose proof works at one spacing and one block scale. The bound of (ii) replaces its bound on $\alpha_m$, so the rate $\theta\gamma$ replaces $c_*$.
\end{proof}

\begin{theorem}[What the reduction gives, and what it excludes]\label{xo:rem:status}
In the setting of Theorem~\ref{xo:thm:one}, with $\ell_{k_j}=L^{k_j}$ lattice units:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{Units.} Let $\bar a_j\to0$ be any other choice of spacings. The two trajectories agree up to bounded factors if and only if the exit scale $L^{k_j}\bar a_j$, measured with $\bar a_j$, stays between two positive constants.
\item \emph{Scale.} The gap holds for the block observables at scale $\ell_0$ under $(\mathrm X)$ alone. \textup{(X3)} extends it to finer observables.
\item \emph{An obstruction.} Let $G$ be a compact group with a blocking for which the proof of Theorem~\ref{xo:thm:one} applies. If along $\beta_j$ the covariances of centred block observables do not decay at the rate $\theta\gamma/\ell_0$, then $(\mathrm X)$ fails. So $(\mathrm X)$ fails for every theory in which these observables have massless correlations, and a proof of it must use a property that such theories do not have.
\item \emph{Area law.} For loops of the blocked field $(\mathrm X)$ can be replaced by the condition $(\mathrm X_{\mathrm c})$ on the centre part of the action.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $a_j/\bar a_j=\ell_0/(L^{k_j}\bar a_j)$. (ii) Theorem~\ref{xo:thm:one}(iii) and Theorem~\ref{w:thm:crossred}. (iii) is the contrapositive of Theorem~\ref{xo:thm:one}(iii), by the spectral theorem. (iv) Theorem~\ref{ce:thm:exit}(i).
\end{proof}

\subsection{Does infrared growth of the coupling give confinement? A centre criterion for the exit}\label{ce:sec}
We test the hypothesis that confinement comes entirely from the infrared growth of the non-abelian effective interaction. The perturbative pole of the running coupling is not used. This is revision 2, after an audit; the changes are listed at the end.

\paragraph{1. Definitions.}
\emph{Lattices.} $\Lambda_0$ is a periodic four-dimensional lattice of spacing $a$, $L=3$, and $\Lambda_k$ the lattice after $k$ blocking steps, of spacing $\ell_k=3^ka$, with all sides $\ge3$ in its own units. $Q^k$ is the $k$-fold $19$-path map and $S=\beta\sum_p\sigma(U_p)$. Lengths and areas are in units of the lattice at hand unless a power of $\ell_k$ is written. $G=SU(N)$, $z=e^{2\pi i/N}$.

\emph{Blocked action.} Under Haar measure on $\Lambda_0$ the field $V=Q^k(U)$ is Haar distributed (Proposition~\ref{nz:prop:noise}, step by step). Put
\begin{equation}\label{ce:eq:Sk}
S_k(V)=-\log\mathbb E_{\Haar}\big[e^{-S(U)}\,\big|\,Q^k(U)=V\big].
\end{equation}
The law of $V$ under the Wilson measure has density $e^{-S_k}/Z$, with the same $Z$. Since $0\le S\le2\beta|P(\Lambda_0)|$, $S_k$ is defined almost everywhere and bounded by the same constant. All suprema of functions of $V$ are essential suprema. $S_k$ is gauge invariant.

\emph{Centre and neutral part.} For $t\in\Z_N^{\text{links}}$ let $(tV)_l=z^{t(l)}V_l$. For a $1$-chain $j$ with coefficients in $\Z_N$ let
\[
S_{k,j}(V)=\mathop{\mathrm{Av}}_t\,z^{-\langle t,j\rangle}S_k(tV),\qquad S_k(tV)=\sum_jz^{\langle t,j\rangle}S_{k,j}(V).
\]
The neutral part is $S_{k,0}$, the centre part is $S_k-S_{k,0}$. This is Fourier analysis on a finite group. It is unique, involves no choice of local pieces, and commutes with gauge transformations, because the centre does.

\begin{lemma}[Arbitrary centre shifts]\label{ce:lem:shift}
For $t\in\Z_N^{\text{links of }\Lambda_1}$ let $\mathsf F(t)$ equal $t_b$ on the $27$ links that cross the face of the bond $b$, and $0$ on all other links of $\Lambda_0$. Then $Q(\mathsf F(t)U)=t\,Q(U)$ for every $U$ at which $Q$ is defined, for \emph{every} $t$, closed or not. $\delta\mathsf F(t)$ equals $(\delta t)_P$ on $9$ fine plaquettes for each coarse plaquette $P$ and is $0$ elsewhere. With $\mathsf F_k$ the $k$-fold composition,
\begin{equation}\label{ce:eq:shift}
S_k(tV)-S_k(V)=-\log\mathbb E\Big[e^{-(S(\mathsf F_k(t)U)-S(U))}\,\Big|\,Q^k(U)=V\Big],
\end{equation}
the expectation in the Wilson measure. The exponent involves only the $9^k$ fine plaquettes attached to each coarse plaquette with $(\delta t)_P\ne0$.
\end{lemma}
\begin{proof}
Each of the $19$ paths of $b$ stays in the two centred blocks of its ends, and only its middle link crosses a face, the one of $b$ (Lemma~\ref{pf:lem:ref}). So every path holonomy is multiplied by $z^{t_b}$, and $\Pi(\zeta A)=\zeta\Pi(A)$ for $\zeta\in\Z_N$. The statement on $\delta\mathsf F$ is the count of Lemma~\ref{pf:lem:ref}. Haar measure is invariant under $U\mapsto\mathsf F_k(t)U$, so $\mathbb E_{\Haar}[e^{-S(U)}|Q^kU=tV]=\mathbb E_{\Haar}[e^{-S(\mathsf F_k(t)U)}|Q^kU=V]$. Divide by $e^{-S_k(V)}$.
\end{proof}

\begin{corollary}[Only boundaries occur]\label{ce:cor:bd}
$S_k(tV)=S_k(V)$ for every $t$ with $\delta t=0$, winding ones included. So $S_{k,j}=0$ unless $j=\partial c$ for a $\Z_N$ $2$-chain $c$.
\end{corollary}
\begin{proof}
$\delta\mathsf F_k(t)=0$, so the exponent in \eqref{ce:eq:shift} vanishes. Then $S_{k,j}=z^{-\langle t,j\rangle}S_{k,j}$ for all closed $t$, and the annihilator of the closed cochains is $\operatorname{im}\partial$.
\end{proof}

\emph{Norms.} Let $s(j)$ be the number of links of $\operatorname{supp}j$, $\mathsf a(j)$ the least number of plaquettes in the support of a $c$ with $\partial c=j$, and $\Psi_{[j]}=S_{k,j}+S_{k,-j}$ (one term if $j=-j$), a real function. For $\kappa,\lambda\ge0$,
\begin{equation}\label{ce:eq:norm}
\delta_k(\kappa,\lambda)=\sup_l\sum_{[j]:\,l\in\operatorname{supp}j}\|\Psi_{[j]}\|_\infty\,e^{\kappa s(j)+\lambda\mathsf a(j)} .
\end{equation}
$\kappa$ and $\lambda$ are \emph{weights that we choose}. They are not properties of the neutral part, and no infimum over neutral backgrounds occurs. (A decay rate $\kappa(\Phi_{\mathrm n})$ of the neutral sector is NOT FOUND in this paper and is not needed.)

\emph{Local form.} If $S=\sum_X\Phi_X$ with gauge-invariant $\Phi_X$ depending on the links of a connected set $X$, let $K_X$ be the complex of plaquettes with all links in $X$, and
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item[\textup{(Z)}] $\Phi_X(mU)=\Phi_X(U)$ whenever $\delta m=0$ on $K_X$
\end{itemize}
(automatic if $H^1(K_X;\Z_N)=0$, for instance for boxes smaller than the torus). $\|\Phi\|_\kappa=\sup_l\sum_{X\ni l}\|\Phi_X\|_\infty e^{\kappa|X|}$, and $\Phi^{\mathrm c}_X=\Phi_X-\mathrm{Av}_t\Phi_X(t\,\cdot)$. The total centre part $\sum_X\Phi_X^{\mathrm c}$ does not depend on the decomposition; the norm does.

\emph{Coupling.} $\beta_k=\mathcal P(S_k)$ (Definition~\ref{uv:def:projection}), $\alpha_k=\frac N{2\pi\beta_k}$, whenever the quadratic part of $S_k$ at $V=1$ has a $C^2$ symbol. $\beta_k=0$, $\alpha_k=\infty$, is allowed and is no singularity.

\paragraph{2. The area law from the centre part.}
\begin{theorem}[Centre criterion]\label{ce:thm:area}
Let $S$ be a bounded gauge-invariant function on the fields of a torus with sides $\ge3$, invariant under all closed $t$, and $\delta=\delta(\kappa,\lambda)$ its norm \eqref{ce:eq:norm}. Suppose
\begin{equation}\label{ce:eq:cond}
\kappa\ \ge\ \delta(1+e^\delta).
\end{equation}
Then for every $R$ with $N$-ality $n_R\not\equiv0$ and every simple loop $C$ in a coordinate plane that bounds a region of $A$ plaquettes,
\[
|\langle W_R(C)\rangle|\ \le\ e^{\kappa|C|}\,e^{-\lambda A'},\qquad A'=\min(A,L_\mu L_\nu-A).
\]
The constants do not depend on the volume, on the origin of $S$, or on $S_0$. In local form the same holds with $\delta=\|\Phi^{\mathrm c}\|_{\kappa+\lambda/2}$, given \textup{(Z)}.
\end{theorem}
\begin{proof}
\emph{Step 1, $\Z_N$ variables.} Substitute $U\mapsto\omega U$ and average over $\omega\in\Z_N^{\text{links}}$. Haar measure is invariant, $S_0$ does not depend on $\omega$, and $W_R(C)(\omega U)=\omega(C)^{n_R}W_R(C)(U)$. So
\[
\langle W_R(C)\rangle=\int\pi(dU)\,W_R(C)(U)\,\langle\omega(C)^{n_R}\rangle_U,
\]
where $\langle\cdot\rangle_U$ is the law of $\omega$ with uniform reference measure and interaction $\sum_{[j]}\Psi_{[j]}(\omega U)$, and $\pi(dU)=Z^{-1}e^{-S_0(U)}Z_U\,dU$ is a probability measure, $Z_U=\mathrm{Av}_\omega e^{-\sum\Psi_{[j]}(\omega U)}$. $S_0$ changes $\pi$, and that is all it does: the bound below holds for every $U$.

\emph{Step 2, expansion.} Let $\rho_j=e^{-\Psi_{[j]}(\omega U)}-1$, $\bar\rho_j=e^{\|\Psi_{[j]}\|}-1$. Expand $\prod(1+\rho_j)$. In each term let $\mathcal X$ be the family of those $[j]$ whose supports are joined to $C$ by a chain of supports sharing links, and $\mathcal L=C\cup\bigcup_{\mathcal X}\operatorname{supp}j$. The other supports do not meet $\mathcal L$, and the uniform measure factorizes:
\[
\langle\omega(C)^{n_R}\rangle_U=\sum_{\mathcal X}\Big(\mathop{\mathrm{Av}}_\omega\omega(C)^{n_R}\prod_{\mathcal X}\rho_j\Big)\frac{Z_{\mathcal L}}{Z_U},\qquad\frac{Z_{\mathcal L}}{Z_U}\le e^{\delta|\mathcal L|},
\]
$Z_{\mathcal L}$ containing only the terms that do not meet $\mathcal L$; the terms omitted have $\sum\|\Psi_{[j]}\|\le\delta|\mathcal L|$. This is the only place where positivity of the weight is used.

\emph{Step 3, filling.} $\rho_j$ is a polynomial in $z^{\langle\omega,j\rangle}$. If the average is not $0$, there are integers $n_j$ with $n_RC+\sum_{\mathcal X}n_jj=0$ mod $N$. Choose $c_j$ with $\partial c_j=j$ and $\mathsf a(j)$ plaquettes. Then $\partial(-\sum n_jc_j)=n_RC$. Project this chain to the plane of $C$: the result differs from $n_RD$ by a constant, so it is nonzero on all of $D$ or on all of the complement. Each plaquette covers at most one. So $\sum_{\mathcal X}\mathsf a(j)\ge A'$. Fillings that wrap around the torus are included; the projection is treated in full in Proposition~\ref{mc:prop:fill}(ii).

\emph{Step 4, counting.} Put $\mu=\delta e^\delta$ and $z_j=\bar\rho_je^{\delta s(j)+\lambda\mathsf a(j)}$. Since $\bar\rho_j\le\|\Psi_{[j]}\|e^\delta$ and $\kappa\ge\delta+\mu$, $\sum_{\operatorname{supp}j\ni l}z_je^{\mu s(j)}\le\mu$. For a link set $C$ let $T(C)=\sum_{\mathcal X}\prod_{\mathcal X}z_j$. The members of $\mathcal X$ that meet $C$ form a subfamily $\mathcal Y$, and the rest is joined to $\bigcup\mathcal Y$. By induction on the length of the chains,
\begin{equation}\label{ce:eq:T}
T(C)\le\sum_{\mathcal Y}\prod_{\mathcal Y}z_je^{\mu s(j)}\le\prod_{\operatorname{supp}j\cap C\ne\varnothing}\big(1+z_je^{\mu s(j)}\big)\le e^{\mu|C|}.
\end{equation}
With $|\mathcal L|\le|C|+\sum s(j)$ and Step 3, $|\langle\omega(C)^{n_R}\rangle_U|\le e^{(\delta+\mu)|C|-\lambda A'}\le e^{\kappa|C|-\lambda A'}$. Finally $|W_R|\le1$.

\emph{Local form.} Use the sets $X$ in place of $\operatorname{supp}j$. By \textup{(Z)}, the characters in $\rho_X$ are boundaries of chains in $K_X$. At most $|X|/2$ plaquettes of $K_X$ are parallel to the plane of $C$: each has two links in direction $\mu$ and two in direction $\nu$, and each link lies in two such plaquettes. Only these project onto plaquettes, so $\mathsf a$ is replaced by $|X|/2$.
\end{proof}

\noindent\emph{What is used.} Compactness and invariance of Haar measure (Step 1); centre invariance under closed $t$ (Step 3); boundedness of the centre part (Steps 2, 4). \emph{What is not used:} reflection positivity, any mixing or spectral gap of the neutral sector, any bound on $S_0$, locality of $S_{k,j}$ in $V$, or convergence of an expansion for $\log Z$. The factor $1+e^\delta$ is the sum of the cost $\delta$ of removing terms (Step 2) and of $\delta e^\delta$ from counting (Step 4).

\noindent\emph{Remarks on the statement.} (a) The bound holds for \emph{every} loop as stated. It is nontrivial, that is less than $1$, only if $\lambda A'>\kappa|C|$; for an $R\times R$ square, $R>4\kappa/\lambda$. The perimeter factor cannot be dropped: a bound $A(C)e^{-\lambda A}$ holds with $A(C)=e^{\kappa|C|}$, not with a constant. (b) The string tension, $\sigma=-\lim\frac1{RT}\log|\langle W(R\times T)\rangle|$ as $R,T\to\infty$ after the volume (lower limit if the limit is not known to exist), satisfies $\sigma\ge\lambda$ in units of the lattice of $S$. (c) The word ``every $S_0$'' includes $S_0$ for which the neutral sector is critical or has several phases.

\begin{theorem}[Clustering, separately, from the full norm]\label{ce:thm:cluster}
Let $\delta=2\|\Phi\|_\kappa$, with \emph{all} of $\Phi$ and not only its centre part, the sets $X$ being connected, and $\eta=\kappa-\delta(1+e^\delta)>0$. For bounded $F,G$ depending on link sets $H_F,H_G$ and every torus,
\[
|\Cov(F,G)|\le2\,\|F\|\|G\|\,e^{\kappa(|H_F|+|H_G|)}\,e^{-\eta\,d(H_F,H_G)} .
\]
Hence \hlink{w:hyp:P1}{(P1$'$)} holds at the scale of the lattice, with $b=\eta$ and constants depending on $\kappa,\eta$ only.
\end{theorem}
\begin{proof}
$\Cov(F,G)=\frac12\langle(F-F')(G-G')\rangle$ for two independent copies, with interaction $\Phi_X(U)+\Phi_X(U')$ of norm at most $\delta$. Expand as in Steps 2 and 4 with Haar measure and root $H_F\cup H_G$. If no chain joins $H_F$ to $H_G$, the factor with $F-F'$ is odd under exchange of the copies on its links and vanishes. Otherwise $\sum|X|\ge d(H_F,H_G)$. A hull that meets $n$ blocks has at most $32n$ links, so this is \textup{(UC)}, and Theorem~\ref{w:thm:P1clus} applies.
\end{proof}
\noindent Theorem~\ref{ce:thm:area} does not give clustering, by Proposition~\ref{ce:prop:examples}(ii).

\paragraph{3. Counterexamples.}
\begin{theorem}[$\alpha=\infty$ without a gap]\label{ce:thm:nogo}
\emph{Model.} $G=U(1)$, $d=4$, tori of side $n=2^i$, plaquette weight $w(F)=(1-x(F)^3)^9$ for $|F|<\delta$ and $0$ otherwise, $F=\arg U_p\in(-\pi,\pi]$, $x(F)=(2|F|/\delta-1)_+$, $0<\delta<\frac\pi3$. Then $-\log w=0$ for $|F|\le\frac\delta2$, so $\mathcal P(S)=0$ and $\alpha=\infty$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item There are no $C<\infty$, $m>0$ with $|\Cov(F_p,F_q)|\le Ce^{-m\,d(p,q)}$ for all $p,q$ and all $n$.
\item No infinite-volume limit state $\mu_\infty$ along $n\to\infty$ satisfies $|\Cov(F_p,F_q)|\le Ce^{-m\,d(p,q)}$. In particular it does not have a transfer-matrix gap in every lattice direction.
\item The same holds with $\frac{\beta_0}2F^2$ added to $-\log w$, for every $\beta_0\ge0$; so for every $\alpha\in(0,\infty]$.
\item \emph{Bounded actions.} For no $C,m,\alpha_{\mathrm{crit}}$ is it true that every bounded single-plaquette action on $U(1)$, continuous and smooth near $U=1$, with $\alpha\ge\alpha_{\mathrm{crit}}$, clusters with these $C,m$ on every torus.
\end{enumerate}
\end{theorem}
\begin{proof}
Write $v=-\log w$, $V=n^4$.

\emph{Bianchi.} On the support, the sum of $F$ over the faces of a $3$-cube lies in $2\pi\Z$ and is less than $6\delta<2\pi$ in absolute value. So $dF=0$ in $\R$. Let $\hat F_{12}(k)=\sum_xe^{ik\cdot x}F_{12}(x)$ and $\hat S_n(k)=V^{-1}\langle|\hat F_{12}(k)|^2\rangle$. For $k=\frac{2\pi}ne_3$, sum $dF=0$ over the $(1,2,3)$-cubes with weight $e^{ik\cdot x}$. The differences in directions $1,2$ cancel, and $(1-e^{-ik_3})\hat F_{12}(k)=0$. So $\hat S_n(\frac{2\pi}ne_3)=0$.

\emph{Lower bound.} For a finitely supported real or complex $a$ on links let $\partial_a$ be the derivative along $\theta\mapsto\theta+ta$. No jump of $\arg$ occurs on the support, so $\partial_a\sum_xh(x)F_{12}(x)=\sum_xh(x)(da)_{12}(x)$. The density is $C^2$ and vanishes at the edge of the support, so integration by parts gives $\langle f\,\partial_aS\rangle=\langle\partial_af\rangle$ and $\langle|\partial_aS|^2\rangle=\sum_p\langle v''(F_p)\rangle|(da)_p|^2\le C_0\|da\|^2$, $C_0=\sup\langle v''(F_p)\rangle$. By Cauchy--Schwarz,
\begin{equation}\label{ce:eq:CR}
\Big\langle\Big|\sum_xh(x)F_{12}(x)\Big|^2\Big\rangle\ \ge\ \frac{\big|\sum_xh(x)(da)_{12}(x)\big|^2}{C_0\,\|da\|^2}.
\end{equation}
With $h=e^{ik\cdot x}$, $k=\frac{2\pi}ne_1$, $a_{(x,2)}=e^{-ik\cdot x}$ and $a=0$ on other links, only $(da)_{12}$ is nonzero, of modulus $|e^{ik_1}-1|$. So $\hat S_n(\frac{2\pi}ne_1)\ge1/C_0$.

\emph{$C_0<\infty$ uniformly in $n$.} $v''\le C(1-x^3)^{-2}=:Cg$. The proof of Lemma~\ref{w:lem:siteRP} uses only that the plaquette weight is nonnegative and even. So the chessboard estimate applies \cite{FILS78}: $\langle g(F_p)\rangle\le\langle\prod_tg(F_{\theta_tp})\rangle^{1/V}$. A plaquette occurs at most $4$ times in the product, so in the numerator the weights are $(1-x^3)^{9-2i}\le1$, $i\le4$, and with normalized Haar measure it is at most $1$. The partition function is at least the measure of $\{|\theta_l|\le\frac\delta8\ \forall l\}$, where all weights are $1$, so at least $(\frac\delta{8\pi})^{4V}$. Hence $\langle g\rangle\le(8\pi/\delta)^4$.

(i) $\langle F_p\rangle=0$ by charge conjugation. Under the bound, $\hat S_n(k)=\sum_xe^{ik\cdot x}\Cov(F_{12}(0),F_{12}(x))$ is Lipschitz in $k$ uniformly in $n$. But $\frac{2\pi}ne_1$ and $\frac{2\pi}ne_3$ both tend to $0$, and $\hat S_n$ differs there by at least $1/C_0$.

(ii) Take limits of tori, which are invariant under the lattice symmetries. \eqref{ce:eq:CR} and $dF=0$ pass to $\mu_\infty$ for local $h,a$. Under the bound, $\hat S(k)=\sum_xe^{ik\cdot x}\Cov(F_{12}(0),F_{12}(x))$ is continuous. $dF=0$ gives $\hat S(0,0,k_3,0)=0$ for $k_3\ne0$, so $\hat S(0)=0$. Let $a_{(x,2)}=\phi(\epsilon x)$, $\phi$ radial, smooth, compactly supported, and $h=(da)_{12}$. By \eqref{ce:eq:CR} the variance is at least $\|h\|^4/(C_0\|da\|^2)\ge c\|h\|^2$, with $c\to\frac1{3C_0}$ as $\epsilon\to0$. But it equals $\int|\hat h|^2\hat S$ with $|\hat h|^2/\|h\|^2$ concentrating at $0$, so it is $o(\|h\|^2)$. Contradiction. A gap in every direction gives the bound: separate $p$ and $q$ in the direction in which their distance is largest.

(iii) In the numerator the weights are still at most $1$. The denominator changes by $e^{-c\beta_0V}$, and $v''$ by $\beta_0$. So $C_0$ stays finite.

(iv) The actions $-\log(w+\epsilon)$, $\epsilon>0$, are bounded, continuous, and constant near $F=0$, so $\alpha=\infty$. For fixed $n$ the measures converge as $\epsilon\to0$ to the one above, because its partition function is positive. A bound with fixed $C,m$ would pass to the limit and contradict (i).
\end{proof}
\noindent In (iv) uniform constants are excluded. Whether a single bounded action with $\alpha=\infty$ on $U(1)$ is massless is not decided by this argument. OPEN here.

\begin{proposition}[$SU(N)$: a threshold in $\alpha$ does not give small influences]\label{ce:prop:sun}
Let $s$ be a smooth class function on $SU(N)$ with $s=0$ for $|U-1|\le\frac\delta2$, $s=1$ for $|U-1|\ge\delta$, $0\le s\le1$, and $S_K=K\sum_ps(U_p)$. For small $\delta$ and every $K$, $\mathcal P(S_K)=0$, so $\alpha=\infty$. But $\alpha_0(S_K)\to18$ as $K\to\infty$ in $d=4$.
\end{proposition}
\begin{proof}
Let $x$ be a link and $y$ one of the $18$ other links of its six plaquettes. Choose $g,h$ with $1,g,h$ at mutual distance $>4\delta$. Choose the exterior so that $U_x$ satisfies the five plaquettes without $y$ exactly at $1,1,g,g,h$ and the one with $y$ at $1$; then change $y$ so that this one is satisfied at $g$. In the first case the energy of $U_x$ is $3K$ on the ball of radius $\frac\delta2$ around $1$, larger than $3K$ outside its closure, and at least $4K$ off the $\delta$-ball. In the second the same holds with $g$. So the two conditional laws concentrate on disjoint sets, and $C_{xy}\to1$.
\end{proof}
\noindent Whether $S_K$ confines is OPEN.

\begin{proposition}[Area law without large coupling, and without a gap]\label{ce:prop:examples}
\textup{(i)} Let $S=\beta_A\sum_p\big(1-\frac1{N^2}|\Tr U_p|^2\big)+\beta_F\sum_p\sigma(U_p)$, $0\le\beta_F\le7.2\times10^{-3}$. There are $\kappa,\lambda>0$, the same for all $\beta_A\ge0$, with $|\langle W_R(C)\rangle|\le e^{\kappa|C|-\lambda A'}$ for $n_R\not\equiv0$. But $\mathcal P(S)\ge c_N\beta_A$, so $\alpha\to0$ as $\beta_A\to\infty$.
\textup{(ii)} \emph{Model.} $G=U(1)\times SU(N)$, the product of the measure of Theorem~\ref{ce:thm:nogo} and the $SU(N)$ Wilson measure at $\beta_F\le7.2\times10^{-3}$. $SU(N)$ loops with $n_R\not\equiv0$ have the area law of (i), uniformly in the volume, and no infinite-volume limit has a mass gap (Theorem~\ref{ce:thm:nogo}\textup{(ii)}).
\end{proposition}
\begin{proof}
(i) The first term is neutral. The second has $\Psi_{[\partial p]}=-\frac{\beta_F}N\Re\Tr U_p$, $s=4$, $\mathsf a=1$, six plaquettes per link, so $\delta\le6\beta_Fe^{4\kappa+\lambda}$. At $\lambda=0$, \eqref{ce:eq:cond} is solvable for $6\beta_F<\max_\kappa x(\kappa)e^{-4\kappa}$, $x(1+e^x)=\kappa$, which gives $\beta_F\le7.2\times10^{-3}$ at $\kappa=0.236$; by continuity it is solvable for some $\lambda>0$. (ii) Observables of the two factors are independent.
\end{proof}
\noindent For a \emph{simple} group, whether an area law with uniform constants can hold without a gap is OPEN here. Part (i) is in the spirit of \cite{MP79,Fro79}.

\paragraph{4. \textup{(O3)}.}
\begin{corollary}[\textup{(O3)} for a small size-weighted norm]\label{ce:cor:O3}
Let $\Phi$ satisfy \textup{(Z)}, let $Z_Y$ contain exactly the terms with $X\subseteq L(Y)$, and let $\eta'=\kappa-2\delta e^\delta>0$ with $\delta=\|\Phi\|_\kappa$ (full norm). Then \textup{(TD-SD$_{\mathrm c}$)} holds for every $b>0$, for blocks of side $L'\ge625\log(1+2e^b)/\eta'$, with constants depending on $N,b,\kappa,\eta',L'$ only. So \hlink{w:hyp:P1}{(P1$'$)}, \hlink{w:hyp:P2}{(P2)} and the conclusions of Theorem~A at a fixed lattice hold at scale $L'$. For $S=\beta\sum\sigma(U_p)+\Phi'$ it suffices that $6\beta e^{4\kappa}+\|\Phi'\|_\kappa\le x$ with $2xe^x<\kappa$.
\end{corollary}
\begin{proof}
The polymers are the connected families of sets $X$ and at most two sources, a source having its whole hull as support. Their activities do not depend on $Y$, as in Lemma~\ref{ul:lem:restrict}. With $\mu=\delta e^\delta$ and $z_X=\bar\rho_Xe^{(\mu+\eta')|X|}$, choosing one $X_0\ni l$ and using \eqref{ce:eq:T} with root $X_0$, the source-free polymers give at most $\mu$ in \eqref{ul:eq:GK}. Polymers with a source $i$ contribute at most $(e^{|J_i|\|F_i\|}-1)e^{\kappa|H_i|}$, by \eqref{ce:eq:T} with root $H_i$, and $|H_i|\le4(L'+1)^4n$. On the budget $rK^{-n}$, $K=e^{8\kappa(L'+1)^4}$, $r$ small, this is at most $\frac14\mu^2$ per source; polymers with both sources are bounded in the same way. As $e^\mu-1\ge\mu+\frac12\mu^2$, \eqref{ul:eq:GK} holds (if $\delta=0$ take any small $\mu>0$). Lemma~\ref{ul:lem:rooted} and Theorem~\ref{ul:thm:transfer} apply; the latter uses only that $L(c)$ is connected and contains a hull. \hlink{w:hyp:P2}{(P2)} follows from \textup{(Z)} by substitution, as in Theorem~\ref{w:thm:freeMob}(iv).
\end{proof}

\begin{center}\small
\begin{tabular}{@{}p{0.27\textwidth}p{0.42\textwidth}p{0.24\textwidth}@{}}
\hline
\textup{(O3)} in which sense & Hypotheses & Status\\
\hline
Restricted class & $\kappa>2\delta e^\delta$, $\delta=\|\Phi\|_\kappa$, full interaction, \textup{(Z)} & PROVED: (P1$'$), (P2), area law, gap at that scale\\
Centre criterion & \eqref{ce:eq:cond} with $\lambda>0$, closed-$t$ invariance & PROVED: area law of the same field. (P1$'$) and a gap do \emph{not} follow (DISPROVED for compact groups in general)\\
Dobrushin region & $\alpha_m<1$ & (P1$'$) PROVED (Theorem~\ref{ob:thm:exit}); area law OPEN\\
Actual trajectory & $S_k$ of \eqref{ce:eq:Sk} in one of these classes at finite depth, uniformly as $\beta\to\infty$ & OPEN (this is \textup{(O2)})\\
\hline
\end{tabular}
\end{center}

\paragraph{5. The trajectory, and the fine loops.}
\begin{theorem}[Centre exit]\label{ce:thm:exit}
Let $\beta_i\to\infty$. Suppose there are $\kappa,\lambda>0$ and finite depths $k_i$ such that on every torus the exact blocked action satisfies
\[
(\mathrm X_{\mathrm c})\qquad \kappa\ \ge\ \delta(1+e^{\delta}),\qquad\delta=\delta_{k_i}(\kappa,\lambda)\ \text{ of }\eqref{ce:eq:norm}.
\]
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item Loops of the blocked field satisfy $|\langle W_R(C)\rangle|\le e^{\kappa|C|/\ell_{k_i}}e^{-\lambda A'/\ell_{k_i}^2}$ in the units of $a$, uniformly in $i$ and the volume. Closed-$t$ invariance is not an assumption, by Corollary~\ref{ce:cor:bd}.
\item $k_i\to\infty$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Theorem~\ref{ce:thm:area}. (ii) At fixed $k$, torus and contractible $C$, $\langle W(C)\rangle\to1$ as $\beta\to\infty$: the Wilson measure concentrates on flat fields, for which the $19$ paths of a bond agree and $V$ is flat. An $R\times R$ loop with $4R\kappa<\lambda R^2$ contradicts (i).
\end{proof}
\noindent The local form with $\kappa'-2\delta e^\delta\ge\eta_0$, $\delta=\|\Phi^{\mathrm c}\|_{\kappa'}$, implies the conclusion of (i) with $\lambda=2\eta_0$: put $\kappa=\kappa'-\eta_0$. So the statement of revision 1 is correct as a special case.

\emph{Free-boundary representation.} For a set $Y$ of blocks of depth $k$ let $S_{k,Y}(V)=-\log\mathbb E_{\Haar}[e^{-\beta\sum\sigma(U_p)}|Q^k_b(U)=V_b,\ b\subset Y]$, over the fine plaquettes with all links in $Y$, and $\Phi_{k,X}=\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}S_{k,Y}$. Then $S_k=\sum_X\Phi_{k,X}$ exactly, $\Phi_{k,X}=0$ unless $X$ is connected through bonds, and each $\Phi_{k,X}$ is gauge invariant and satisfies \textup{(Z)} on the coarse complex of $X$ (the proof of Lemma~\ref{ce:lem:shift} in $Y$).

\begin{theorem}[Twist compatibility, and the fine loops]\label{ce:thm:twist}
Let $\tau$ be a $\Z_N$ twist through the $(\mu,\nu)$-plane of $\Lambda_k$, and $\Phi^\tau_{k,X}$ the free-boundary terms of the fine theory with the twist $\tau_0$ that equals $\tau_P$ on the $9^k$ fine plaquettes attached to $P$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item  $Z^{\tau_0}_{\Lambda_0}/Z_{\Lambda_0}$ equals the same ratio for the blocked theories, exactly. If $\tau=\delta t_X$ on $X$, then $\Phi^\tau_{k,X}(V)=\Phi_{k,X}(t_XV)$, exactly. So the two families differ, up to centre shifts, only in \emph{wrapping} sets, those on which $\tau$ is not exact; they contain at least $L_\mu L_\nu$ blocks and $2L_\mu L_\nu$ bonds.
\item  Let $\delta\ge\|\Phi^{\mathrm c}_k\|_{\kappa+\lambda/2},\ \|\Phi^{\tau,\mathrm c}_k\|_{\kappa+\lambda/2}$ with $\kappa\ge2\delta e^\delta$, and let
\[
(\mathrm W)\qquad\varepsilon_{\mathrm w}=\sum_{X\text{ wrapping}}\big(\|\Phi_{k,X}\|_\infty+\|\Phi^\tau_{k,X}\|_\infty\big).
\]
Then $\big|\log(Z^{\tau_0}/Z)\big|\le8\delta e^\delta|\Lambda_k|\,e^{-\lambda L_\mu L_\nu}+\varepsilon_{\mathrm w}$.
\item  If moreover $\varepsilon_{\mathrm w}\le C|\Lambda_k|e^{-\lambda L_\mu L_\nu}$ on all tori, then, with the Tomboulis--Yaffe inequality (Remark~\ref{w:rem:TYbridge}; \cite{TY85} for $N=2$, \cite{Kan08} for $N\ge3$), fundamental loops of the \emph{fine} theory on rectangles of area $A$ satisfy $|\langle W(C)\rangle|\le2e^{-\lambda A/\ell_k^2}$ in the state with $L_0\to\infty$. (Theorem~\ref{vq:thm:main} replaces the cited inequality by a self-contained proof for every $N$, and Corollary~\ref{vq:cor:block} needs only the bound on the vortex free energy, not $(\mathrm W)$.)
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Integrating out the fine field does not change a partition function. If $\tau=\delta t$ on the coarse plaquettes in $Y$, then $\tau_0=\delta\mathsf F_k(t)$ on the fine plaquettes in $Y$ (Lemma~\ref{ce:lem:shift}), and the substitution $U\mapsto\mathsf F_k(t)U$ gives $S^\tau_{k,Y}(V)=S_{k,Y}(tV)$. For $Y\subseteq X$ take $t=t_X$; other choices differ by closed cochains, which do nothing. If $\tau$ is not exact on $X$, some $2$-cycle in $X$ pairs with it. Its projection to the $(\mu,\nu)$-plane is a nonzero constant and covers all $L_\mu L_\nu$ plaquettes.

(ii) Remove the wrapping terms from both theories: this costs at most $\varepsilon_{\mathrm w}$. Condition on the class of $V$ modulo $\Z_N^{\text{links}}$. The neutral parts now agree. The $\Z_N$ gases have as polymers the connected families $\gamma$ of sets $X$, with $\mathsf a(\gamma)=\sum|X|/2$. By \eqref{ce:eq:T}, with $\mu=\delta e^\delta$ and $z_X=\bar\rho_Xe^{\mu|X|+\lambda|X|/2}$, the sum over polymers containing a given link of $\bar w(\gamma)e^{\mu|Y(\gamma)|+\lambda\mathsf a(\gamma)}$ is at most $\mu\le e^\mu-1$. Lemma~\ref{ul:lem:rooted} with $\bar we^{\lambda\mathsf a}$ in place of $\bar w$ and $\eta=0$ bounds the clusters through a link, with weight $e^{\lambda\mathsf a}$, by $\mu$. A polymer on whose union $\tau$ is exact has equal activities in both gases, by substitution. Otherwise its union contains a wrapping $2$-cycle, and $\mathsf a(\gamma)\ge L_\mu L_\nu$. There are $4|\Lambda_k|$ roots and two gases.

(iii) $1-z_T\le|\log z_T|$. Insert this in $\langle W(C)\rangle\le2(\frac12(1-z_T))^{A/(L_0L_3)}$ with $A$ and $L_0L_3$ in the same units, and let $L_0\to\infty$; the factor $(C|\Lambda_k|)^{A/(L_0L_3)}$ tends to $1$.
\end{proof}
\noindent So no extra hypothesis of twist compatibility is needed for the free-boundary representation. What is needed instead is $(\mathrm W)$, and the centre bound for the local terms $\Phi_{k,X}$, twisted and untwisted. The norm \eqref{ce:eq:norm} of $S_k$ does not supply the latter: neither norm is known to bound the other. It is not implied by smallness of the centre part, because the neutral parts of $\Phi_{k,X}$ and $\Phi_{k,X}^\tau$ on wrapping sets are not compared by any substitution. If the \emph{full} norm satisfies $\|\Phi_k\|_{\kappa+\lambda/2},\|\Phi_k^\tau\|_{\kappa+\lambda/2}\le\delta$, then $\varepsilon_{\mathrm w}\le8\delta|\Lambda_k|e^{-\lambda L_\mu L_\nu}$ and (iii) applies. There is no relation between a \emph{single} fine loop and a single blocked loop: $\mathbb E[W(C)|V]$ is in general not a multiple of $W(C')(V)$, and no error bound for such a replacement is known here (OPEN). The route through $Z^\tau/Z$ avoids it.

\paragraph{6. What can be measured for $SU(2)$.}
\begin{proposition}[Computable lower bounds, and a necessary test]\label{ce:prop:test}
Let $N=2$, let $t_b$ flip the single bond $b$, and $\mathsf D_k=\sup_V|S_k(t_bV)-S_k(V)|$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item If $(\mathrm X_{\mathrm c})$ holds at depth $k$ for some $\kappa,\lambda\ge0$, in the form \eqref{ce:eq:norm} or in local form, then
\[
\mathsf D_k\ \le\ 2\delta e^{-4\kappa-\lambda}\ \le\ \max_{\delta>0}2\delta e^{-4\delta(1+e^\delta)}<0.0868 .
\]
\item For every bounded $f$ with $f(t_bV)=-f(V)$: $\ |\langle f\rangle|\le\tanh\big(\tfrac12\mathsf D_k\big)\langle|f|\rangle$. Let $f_b=\operatorname{sign}\Tr(V_b\Sigma_b)$, $\Sigma_b$ the sum of the six staples of $b$. So $(\mathrm X_{\mathrm c})$ at depth $k$ requires
\[
|\langle f_b\rangle_k|\ \le\ 0.0434 .
\]
\item At one step, $\mathsf D_1\le108\,\beta$. At depth $k$, $\mathsf D_k\le12\cdot9^k\beta$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $S_k(t_bV)-S_k(V)=-2\sum_{j\ni b}S_{k,j}(V)$, and every nonzero $\Z_2$ boundary has $s\ge4$, $\mathsf a\ge1$. In local form, $\Phi_X^{\mathrm c}\ne0$ only if $K_X$ has a plaquette, so $|X|\ge4$. Use \eqref{ce:eq:cond}. (ii) Pair $V$ with $t_bV$: the two weights have ratio at most $e^{\mathsf D_k}$. The function $f_b$ is odd, since $\Sigma_b$ does not contain $b$. (iii) \eqref{ce:eq:shift} with six coarse plaquettes, $9^k$ fine ones each, and $|\sigma(-U)-\sigma(U)|\le2$.
\end{proof}

\noindent\emph{Protocol.} (1) \emph{Lower bound, any depth.} Simulate the fine Wilson theory, block $k$ times, average $f_b$. No constraint and no effective action are needed. With $M$ independent blocks of data, Hoeffding's inequality gives $|\overline{f_b}-\langle f_b\rangle|\le\sqrt{2\log(2/p)/M}$ with probability $1-p$; the assumption is independence, to be replaced by a proved mixing time or by binning. Rejection of $(\mathrm X_{\mathrm c})$ at level $p$ if $|\overline{f_b}|-$ error $>0.0434$. (2) \emph{A single character at one background.} On a finite torus
\[
S_{k,j}(V)-\delta_{j0}S_k(V)=\mathop{\mathrm{Av}}_{t}(-1)^{\langle t,j\rangle}\big(S_k(tV)-S_k(V)\big),\qquad
S_k(tV)-S_k(V)=\int_0^1\big\langle\Delta_tS\big\rangle_{V,u}\,du,
\]
with $\Delta_tS=S(\mathsf F_k(t)U)-S(U)$ and $\langle\cdot\rangle_{V,u}$ the law on the fibre $\{Q^k=V\}$ with action $S+u\Delta_tS$. For $k=1$ the fibre is sampled exactly with the parametrization $U=\tau_V(w)$ of Proposition~\ref{nz:prop:noise}. $|\Delta_tS|\le2\beta\cdot9^k|\operatorname{supp}\delta t|$, and the $u$-derivative of the integrand is a variance, at most the square of that. So a rule with $n_u$ equal steps has error at most $(2\beta9^k|\operatorname{supp}\delta t|)^2/n_u$, plus the statistical error. (3) \emph{The norm.} $\delta_k(\kappa,\lambda)$ needs all $j$ and the supremum over $V$. On one finite torus this is a finite computation in principle: for $k=1$, $S_1$ is Lipschitz, $|S_1(V)-S_1(V')|\le390\,\beta\sum_b|V_b-V'_b|$ (in \eqref{nz:eq:S1}, $V_b$ enters $27$ links by left translation and at most $19$ by conjugation, each in six plaquettes), so a finite net in $V$ suffices. The size of the net grows exponentially with the number of links, and the values at the net points have statistical errors. So this gives a statement with a confidence level, not a proof, unless the fibre integrals are bounded rigorously. A plaquette coefficient is one $S_{k,j}$ averaged over $V$, and is not a substitute.

\noindent\emph{Result} \textup{(NUMERICAL)}, $SU(2)$, one seed per $\beta$, fine lattice $27^4$; errors are naive standard errors of $80$ configurations.
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}
$\beta$ & $\langle f_b\rangle_1$ ($9^4$) & $\mathsf D_1\ge$ & $\langle f_b\rangle_2$ ($3^4$) & $\mathsf D_2\ge$\\
\hline
$2.2$ & $0.4417(11)$ & $0.95$ & $-0.001(12)$ & --\\
$2.3$ & $0.7189(9)$ & $1.81$ & $0.011(11)$ & --\\
$2.4$ & $0.9070(5)$ & $3.02$ & $0.009(10)$ & --\\
$2.5$ & $0.9738(2)$ & $4.32$ & $0.187(11)$ & $0.38$\\
$2.6$ & $0.9919(1)$ & $5.50$ & $0.500(10)$ & $1.10$\\
\hline
\end{tabular}
\end{center}
The values of $\mathsf D_k$ are $2\operatorname{artanh}$ of the measured mean, without the statistical error. $(\mathrm X_{\mathrm c})$ requires $|\langle f_b\rangle|\le0.0434$. So the data reject it at depth $1$ for all five couplings, and at depth $2$ for $\beta=2.5$ and $2.6$, on these tori. At depth $2$ for $\beta\le2.4$ the test does not reject it. That is \emph{not} evidence that it holds: the test bounds $\mathsf D_2$ only from below, the coarse lattice is $3^4$, and the physical volume shrinks as $\beta$ grows. The pattern, more steps needed at larger $\beta$, agrees with Theorem~\ref{ce:thm:exit}(ii).

\noindent\emph{Uniformity.} The test (ii) is one-sided. A small $\langle f_b\rangle$ does not bound $\mathsf D_k$ from above, and $\mathsf D_k$ does not bound $\delta_k$. To make the criterion uniform one has to prove, for one $\kappa,\lambda>0$ and every large $\beta$, at some depth $k(\beta)$, on every torus: $\|S_{k,j}\|_\infty$ is summable in $j$ with weight $e^{\kappa s(j)+\lambda\mathsf a(j)}$ and small sum, for \emph{all} coarse fields, rough ones included.

\paragraph{7. Prior work.} Conditioning on the coset field and treating the centre as $\Z_N$ gauge fields is the method of Mack and Petkova \cite{MP79}, who compare $SU(2)$ with a $\Z_2$ theory, and of Fr\"ohlich \cite{Fro79}, whose paper treats $SU(n)$ lattice Higgs theories. Effective $\Z_N$ gauge theories for the long-distance centre degrees of freedom have been proposed in the physics literature \cite{KT02,GO02}; \cite{KT02} describes the long-distance theory as a strongly coupled $\Z_N$ gauge theory. So the picture behind $(\mathrm X_{\mathrm c})$ is not new. The original texts of \cite{MP79,Fro79} were not available to us; the attribution rests on abstracts and later accounts \cite{Cha21}. What this subsection adds is the exact shift identity \eqref{ce:eq:shift} for the $19$-path map, a bound for arbitrary multi-loop centre interactions with explicit constants and no condition on the neutral part, the wrapping condition, the test of Proposition~\ref{ce:prop:test}, and the counterexamples. A limited search found no earlier statement in this form. That is not a claim of novelty.

\paragraph{8. Where $SU(N)$ and $U(1)$ differ.} Theorems~\ref{ce:thm:area} and~\ref{ce:thm:cluster} are group-blind: with $\Z_M\subset U(1)$ they hold for $U(1)$ loops of charge not divisible by $M$. So the difference must lie in $(\mathrm X_{\mathrm c})$. The one-loop coefficient (Theorem~\ref{ol:thm:main}) concerns $S_k$ near $V=1$. It does not control $S_k(tV)-S_k(V)$, which compares fields at finite distance.

\paragraph{9. Remaining obstacles, in order of consequence.}
\begin{enumerate}[leftmargin=*,itemsep=1pt]
\item $(\mathrm X_{\mathrm c})$ for $\beta\to\infty$. OPEN. No method known.
\item The supremum over all coarse fields in \eqref{ce:eq:norm}. An averaged condition that tolerates rough fields of small probability is enough (Theorems~\ref{ca:ann}, \ref{ra:transfer}). Whether the blocked action satisfies it is OPEN.
\item $(\mathrm W)$, or a bound on the neutral terms of wrapping sets. OPEN, but not needed for fine loops in boxes with free boundary conditions (Theorem~\ref{ra:transfer}).
\item A gap: clustering of the neutral sector, which the centre criterion does not give. CLOSED in units of the box: Theorems~\ref{vo:thm}, \ref{rt2:thm}.
\item Agreement of $\ell_{k_i}$ with the asymptotically free scale, \textup{(O1)}, and \textup{(O5)}--\textup{(O7)}. OPEN.
\item For $N\ge3$, a check of \cite{Kan08}.
\end{enumerate}

\begin{proposition}[The estimate that would close the area law]\label{ce:prop:target}
\emph{(Target, stated as a problem.)} There are $\kappa,\lambda>0$ such that for every sufficiently large $\beta$ there is a finite $k$ with, on every torus,
\[
\sup_b\sum_{[j]\ni b}\operatorname*{ess\,sup}_V\Big|\mathop{\mathrm{Av}}_t\,2\Re\,z^{-\langle t,j\rangle}G_t(V)\Big|\,e^{\kappa s(j)+\lambda\mathsf a(j)}\le\delta,\qquad\delta(1+e^\delta)\le\kappa ,
\]
\[
G_t(V)=\log\mathbb E\big[e^{-(S(\mathsf F_k(t)U)-S(U))}\,\big|\,Q^k(U)=V\big].
\]
\end{proposition}
\noindent In words: at some finite scale, inserting thin centre flux along any closed coarse pattern costs almost no free energy, whatever the coarse field is, and the cost is a sum of terms that decay with the size and the area of the pattern. (For $j=-j$ the factor $2\Re$ is replaced by $1$.)

\paragraph{Changes from revision 1.} (a) The centre part is now defined from the exact blocked action, without a choice of local terms; hypothesis \textup{(Z)} is a theorem for it (Corollary~\ref{ce:cor:bd}). (b) Decay in area and in length are separated: the tension is $\lambda$ under $\kappa\ge\delta(1+e^\delta)$. (c) Twist compatibility was assumed; it is now proved, and replaced by $(\mathrm W)$, which revision 1 had missed. (d) The counterexample is extended to infinite volume and to bounded actions; revision 1 had a hard constraint and did not say so. (e) The statement on $U(1)$ in the massless phase is withdrawn as a theorem.

\subsection{The pushforward measure, its twist characters, and surface entropy}\label{se:sec}
Notation of \S\ref{ce:sec}: $L=3$, $\mathsf F_k(t)$ of Lemma~\ref{ce:lem:shift}, $S_k$ of \eqref{ce:eq:Sk}, weights $\kappa,\lambda$, $s(j)$, $\mathsf a(j)$. Two statements are \emph{not} claimed, because they are false in general: that small fugacity implies confinement, and that locality alone gives volume cancellation (Theorem~\ref{se:thm:counter}).

\paragraph{1. The measure.}
\begin{proposition}[Weighted pushforward]\label{se:prop:push}
The law of $V=Q^k(U)$ under the Wilson measure is $\mu_k(dV)=Z^{-1}\mathcal W_k(V)\,dV$, $dV$ product Haar measure,
\[
\mathcal W_k(V)=e^{-S_k(V)}=\mathbb E_{\Haar}\big[e^{-S(U)}\big|Q^k(U)=V\big],\qquad e^{-2\beta|P(\Lambda_0)|}\le\mathcal W_k\le1,
\]
and for $k=1$, in the block tree gauge, $\mathcal W_1(V)=\int e^{-S(\tau_V(w))}d\nu(w)$ with $\nu$ and $\tau_V$ of Proposition~\ref{nz:prop:noise}. Split $V$ into its class $[V]$ modulo $\Z_N^{\text{links}}$ and a shift. Given $[V]$, the shift $\omega$ of a representative $V$ has the law
\begin{equation}\label{se:eq:P}
P_V(\omega)=\frac{R_V(\delta\omega)}{\sum_{\omega'}R_V(\delta\omega')},\qquad R_V(\delta t)=\frac{\mathcal W_k(tV)}{\mathcal W_k(V)}=\mathbb E\Big[e^{-(S(\mathsf F_k(t)U)-S(U))}\Big|Q^k(U)=V\Big].
\end{equation}
It depends on $\omega$ only through the centre flux $f=\delta\omega\in B^2(\Lambda_k;\Z_N)$, and $R_V(f+\delta t)=R_V(\delta t)\,R_{tV}(f)$. For every $f$, $|\log R_V(f)|\le2\beta\,9^k|\operatorname{supp}f|$, uniformly in the volume.
\end{proposition}
\begin{proof}
\eqref{ce:eq:Sk}, Lemma~\ref{ce:lem:shift} and Corollary~\ref{ce:cor:bd}. The exponent involves $9^k|\operatorname{supp}f|$ plaquettes, each changing by at most $2\beta$.
\end{proof}
\noindent So $R_V(f)$ is a conditional partition function of thin vortices with flux $f$. It is exact, and nothing is said about its size beyond the last bound.

\paragraph{2. The generating function of the twist characters.}
\begin{proposition}\label{se:prop:gen}
For a closed $1$-chain $j$ put $\mathcal G_V(j)=\sum_\omega z^{\langle\omega,j\rangle}P_V(\omega)$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\mathcal G_V(j)=0$ unless $j$ is a boundary. For every loop $C$ and $R$ of $N$-ality $n_R$, $\langle W_R(C)\rangle_{\mu_k}=\int W_R(C)(V)\,\mathcal G_V(n_RC)\,\mu_k(dV)$.
\item \emph{Surface form.} Let $R_V$ be extended in any way to a function on all $2$-cochains, and $\hat R_V(c)=N^{-|P|}\sum_fz^{\langle f,c\rangle}R_V(f)$. Then
\begin{equation}\label{se:eq:poisson}
\mathcal G_V(j)=\frac{\sum_{c:\,\partial c=j}\hat R_V(c)}{\sum_{c:\,\partial c=0}\hat R_V(c)} .
\end{equation}
\item \emph{Global twists.} For $\tau\in H^2(\Lambda_k;\Z_N)\cong\Z_N^6$ and the fine twist $\tau_0$ of Theorem~\ref{ce:thm:twist}, $Z^{\tau_0}/Z$ is the same for the fine and the blocked theory. As a function of the twists $k\in\Z_N^3$ in the planes $(0,i)$ it is $\sum_ez^{e\cdot k}\nu(e)$, the generating function of the probability law $\nu$ of electric flux (Theorem~\ref{thm:fluxmeasure}).
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $P_V$ is invariant under closed shifts, so $\mathcal G_V(j)=z^{\langle t,j\rangle}\mathcal G_V(j)$ for closed $t$. For the formula put $\bar{\mathcal W}(V)=\mathrm{Av}_\omega\mathcal W_k(\omega V)$. Since $W_R(C)(\omega V)=z^{n_R\langle\omega,C\rangle}W_R(C)(V)$ and Haar measure is invariant,
\[
\int W_R(C)\,\mathcal W_k\,dV=\int W_R(C)(V)\,\mathrm{Av}_\omega\big[z^{n_R\langle\omega,C\rangle}\mathcal W_k(\omega V)\big]dV=\int W_R(C)(V)\,\mathcal G_V(n_RC)\,\bar{\mathcal W}(V)\,dV .
\]
The cocycle identity gives $\mathcal G_{\omega V}(j)=z^{-\langle\omega,j\rangle}\mathcal G_V(j)$. So $W_R(C)(V)\,\mathcal G_V(n_RC)$ does not change under $V\mapsto\omega V$, and $\bar{\mathcal W}$ may be replaced by $\mathcal W_k$ in the last integral. Divide by $Z$. (ii) Insert $R_V(f)=\sum_cz^{-\langle f,c\rangle}\hat R_V(c)$ and sum over $\omega$: $\sum_\omega z^{\langle\omega,j-\partial c\rangle}$ is $N^{\#\text{links}}$ if $\partial c=j$, else $0$. (iii) Theorem~\ref{ce:thm:twist}(i) and Theorem~\ref{thm:fluxmeasure}.
\end{proof}
\noindent \eqref{se:eq:poisson} is a ratio of open to closed surfaces, with weights that may have either sign. ``Volume cancellation'' means that the closed surfaces far from $C$ drop out of the ratio. That is a property of the weights, not of the formula.

\paragraph{3. The defect of $z_Q$.} $z_Q(\eta)=Z_Q^{(\tau)}(\eta)/Z_Q(\eta)$ is the twist ratio of a block $Q$ at a fixed exterior $\eta$.

\begin{definition}[Exact and approximate equivariance]\label{se:def:eq}
Let $m$ be a fine and $t$ a coarse centre shift. The pair is \emph{exactly equivariant} for a blocking map $Q$ if $Q(mU)=tQ(U)$ for almost every $U$. Its \emph{equivariance defect} is
\[
e_{m,t}(V)=S_k^{m}(V)-S_k(tV),\qquad S^m_k(V)=-\log\mathbb E_{\Haar}\big[e^{-S(mU)}\big|Q^k(U)=V\big].
\]
\end{definition}

\begin{proposition}[The $z_Q$ defect]\label{se:prop:zQ}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item If $(m,t)$ is exactly equivariant, $e_{m,t}=0$. For the $19$-path map and $m=\mathsf F_k(t)$ this holds for \emph{every} $t$.
\item For one step and a general $m$, let $q_r=\langle m,\gamma_{b,r}\rangle$ and $\zeta_b=\frac1{19}\sum_rz^{q_r}$. $Q_b(mU)=\zeta Q_b(U)$ holds almost everywhere with a constant $\zeta\in\Z_N$ if and only if $|\zeta_b|=1$, and then $\zeta=\zeta_b$. For the shift by one time slice with $9$ paths crossing and $10$ not, $\zeta_b=\frac{9z+10}{19}$,
\[
1-|\zeta_b|^2=\frac{180}{361}\Big(1-\cos\frac{2\pi}N\Big)>0 .
\]
\item With a twist $\tau=\delta m$ on $Q$, $m$ defined on the links of $Q$ and of its exterior shell,
\[
z_Q(\eta)=\frac{Z_Q(m\eta)}{Z_Q(\eta)} .
\]
So $z_Q=1$ if $m$ can be chosen to vanish on the shell. Otherwise $-\log z_Q(\eta)$ is the cost of a change of boundary condition, and depends on $m$ on the shell only, modulo closed cochains. In terms of the blocked field, with exterior links included in $V$,
\begin{equation}\label{se:eq:zQ}
z_Q(\eta)=\mathbb E_{Q,\eta}\Big[e^{-(S_k(tV)-S_k(V))}\,e^{-e_{m,t}(V)}\Big],
\end{equation}
where $S_k$ is the conditional blocked action at exterior $\eta$. The second factor is the equivariance defect. It is $1$ in the case (i).
\item Let the conditional blocked action have centre part $\sum\Psi_{[j]}$, with respect to shifts of $V$ and, through $\mathsf F_k$, of the shell, with $\sup_l\sum_{\operatorname{supp}j\ni l}\|\Psi_{[j]}\|\le\delta$, the defect in \textup{(iii)} for exactly equivariant shifts satisfies $|\log z_Q(\eta)|\le2\delta\,m_\partial$, $m_\partial$ the least number of coarse shell links on which such a $t$ is not $0$. This is a boundary term. It is not an area term, and it does not decide confinement.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Haar measure is invariant under $m$, so $\mathbb E_{\Haar}[e^{-S(mU)}|Q^kU=V]=\mathbb E_{\Haar}[e^{-S(U)}|Q^kU=tV]$. (ii) If all $z^{q_r}$ agree, $A_b\mapsto\zeta_bA_b$, and $\Pi$ commutes with $\Z_N$. Conversely let $Q_b(mU)=\zeta Q_b(U)$. The holonomies $g_{b,r}$ can be varied independently (Lemma~\ref{w:lem:iidHaar}); let $g_{b,r}=e^{\epsilon Y_r}g$. If $\zeta_b=0$, then $Q_b(mU)$ has, as $\epsilon\to0$, limits that depend on the $Y_r$, but $\zeta Q_b(U)\to\zeta g$. If $\zeta_b\ne0$, the derivative at $\epsilon=0$ is $\sum_r\frac1{19}\Re(z^{q_r}/\zeta_b)Y_r$ on the left and $\sum_r\frac1{19}Y_r$ on the right. So $\Re(z^{q_r}/\zeta_b)=1$ for all $r$. The points $z^{q_r}$ then lie on the unit circle and on the line through $\zeta_b$ perpendicular to $\zeta_b$. If $|\zeta_b|<1$ there are two such points, placed symmetrically, and their mean is $\zeta_b$ only if both occur equally often. But $19$ is odd. The modulus: $|9z+10|^2=181+180\cos\frac{2\pi}N$. (iii) is Theorem~\ref{w:thm:voltage} with the substitution written for $m$, followed by conditioning on $V$ and Definition~\ref{se:def:eq}. (iv) Neutral terms do not change. A term $\Psi_{[j]}$ changes only if $\operatorname{supp}j$ meets a shell link with $t\ne0$, by at most $2\|\Psi_{[j]}\|$; interior shifts are absorbed by substitution.
\end{proof}

\paragraph{4. Surface entropy.}
\begin{theorem}[Counting, volume-uniform]\label{se:thm:count}
On $\Z^4$ and on every torus with sides $\ge3$, the number of sets of $n$ plaquettes, connected through common links, that contain a given plaquette is at most $(20e)^{n-1}$. With coefficients in $\Z_N\setminus0$ there are at most $(N-1)^n(20e)^{n-1}$ such chains. The boundary of such a chain has at most $3n+1$ links. The same count holds for connection through common $3$-cubes.
\end{theorem}
\begin{proof}
A plaquette has $4$ links, each in $5$ other plaquettes; it lies in $4$ cubes, each with $5$ other faces. So the graph has degree at most $20$, and a graph of degree $\Delta$ has at most $(e\Delta)^{n-1}$ connected vertex sets of size $n$ containing a given vertex; the proof is written out in Proposition~\ref{mc:prop:count}(i). Adding a plaquette that shares a link adds at most three links to the support.
\end{proof}

\begin{theorem}[Area coefficient from a surface fugacity]\label{se:thm:area}
Let $S$ be bounded, invariant under closed $t$, and let $0<\zeta$ be such that its centre terms satisfy, with sup norms over \emph{all} fields,
\begin{equation}\label{se:eq:SF}
(\mathrm{SF}_\zeta)\qquad\|\Psi_{[j]}\|_\infty\ \le\ \sum_{\substack{c\ \text{connected}\\\partial c=\pm j}}\zeta^{|c|}.
\end{equation}
For $\kappa>0$ let $\delta_\kappa$ solve $\delta_\kappa(1+e^{\delta_\kappa})=\kappa$, and put
\begin{equation}\label{se:eq:h}
r_\kappa=\frac{20e\,\delta_\kappa}{6\,e^{\kappa}},\qquad h(\kappa)=3\kappa-\log\frac{r_\kappa}{1+r_\kappa},\qquad
\lambda(\zeta,\kappa)=\log\frac1\zeta-\log\big(20e(N-1)\big)-h(\kappa).
\end{equation}
If $\lambda(\zeta,\kappa)>0$, then for planar $C$ and $n_R\not\equiv0$, on every torus with sides $\ge3$,
\begin{equation}\label{se:eq:final}
|\langle W_R(C)\rangle|\ \le\ \exp\big\{\kappa\,|C|-\lambda(\zeta,\kappa)\,A'\big\}.
\end{equation}
The best $h$ is $h(0.165)=1.467$; $h(\frac14)=1.541$. For $N=2$ the area coefficient is positive for $\zeta<4.24\times10^{-3}$.
\end{theorem}
\begin{proof}
A link lies in six plaquettes, so by Theorem~\ref{se:thm:count}, with $s(j)\le3|c|+1$ and $\mathsf a(j)\le|c|$,
\[
\delta(\kappa,\lambda)\le6\sum_{n\ge1}(N-1)^n(20e)^{n-1}\zeta^ne^{\kappa(3n+1)+\lambda n}=\frac{6e^\kappa}{20e}\,\frac x{1-x},\qquad x=20e(N-1)\zeta e^{3\kappa+\lambda}.
\]
For $\lambda=\lambda(\zeta,\kappa)$ one has $x=\frac{r_\kappa}{1+r_\kappa}$, so the right side is $\delta_\kappa$. Theorem~\ref{ce:thm:area} applies. The values of $h$ are elementary numerics.
\end{proof}
\noindent\emph{Reading of \eqref{se:eq:final}.} $\log\frac1\zeta$ is the energy of a unit of surface. $\log(20e(N-1))$ is the entropy of connected surfaces. $3\kappa$ is the price of controlling boundary lengths. $-\log\frac r{1+r}$ is the price of summability and of the vacuum terms removed near $C$. $\kappa|C|$ is the only perimeter term. The loss of $5.46$ for $N=2$ belongs to this proof: for the Wilson action at small $\beta$ the true coefficient is $\log\frac1\zeta\,(1+o(1))$. The bound is less than $1$ for an $R\times R$ square if $R>4\kappa/\lambda$. In units of the fine lattice, $|C|$ and $A'$ carry $3^{-k}$ and $9^{-k}$.

\begin{theorem}[The weighted bound for the exact blocked action]\label{se:thm:weighted}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item  Fix $N=2$, $k$, $\zeta$ with $\lambda(\zeta,\kappa)\ge0$ for some $\kappa$, and any torus. Then $S_k$ violates $(\mathrm{SF}_\zeta)$ for all large $\beta$. So no $(\mathrm{SF}_\zeta)$ with an area law holds uniformly in $\beta$ at a depth independent of $\beta$. The same holds for every $N$.
\item \emph{(Target, stated as a problem.)} For one $\zeta$ with $\lambda>0$ and every large $\beta$: $(\mathrm{SF}_\zeta)$ for $S_k$ at some finite depth $k(\beta)$, uniformly in the torus.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By the previous proof $(\mathrm{SF}_\zeta)$ gives $(\mathrm X_{\mathrm c})$ at depth $k$. For $N=2$, Proposition~\ref{ce:prop:test}(ii) then gives $|\langle f_b\rangle|\le0.0434$. But as $\beta\to\infty$ on a fixed torus the Wilson measure concentrates on flat fields, on which $V$ is flat, each staple closes to $V_b^{-1}$, and $f_b=1$; $f_b$ is continuous there, so $\langle f_b\rangle\to1$. For general $N$ and $\lambda>0$ use Theorem~\ref{ce:thm:exit}(ii) with a torus large enough.
\end{proof}
\noindent So ``a volume-uniform surface-entropy bound'' has two meanings. As a count of surfaces it is true and elementary. As a bound on the \emph{weighted} surfaces of the blocked Wilson action it is false at bounded depth, and open at a depth that grows with $\beta$.

\paragraph{5. Approximate equivariance.}
\begin{theorem}[What a defect does to the area law]\label{se:thm:approx}
Let $S=S_0+\sum_{[j]\ne0}\Psi_{[j]}$ be bounded, \emph{without} invariance under closed $t$: chains $j$ that are not boundaries may occur. Let $\kappa,\lambda,\theta\ge0$ and
\[
\delta=\sup_l\Big[\sum_{\substack{\operatorname{supp}j\ni l\\ j\ \text{boundary}}}\|\Psi_{[j]}\|_\infty e^{\kappa s(j)+\lambda\mathsf a(j)}+\sum_{\substack{\operatorname{supp}j\ni l\\ j\ \text{not a boundary}}}\|\Psi_{[j]}\|_\infty e^{(\kappa+\theta)s(j)}\Big],\qquad\kappa\ge\delta(1+e^\delta).
\]
Then, with $r$ running over $1$-chains such that $n_RC+r$ is a boundary,
\begin{equation}\label{se:eq:break}
|\langle W_R(C)\rangle|\le e^{\kappa|C|-M(C)},\qquad M(C)=\min_r\big\{\lambda\,\mathsf a(n_RC+r)+\theta\,s(r)\big\}\ \le\ \min\{\lambda\,\mathsf a(n_RC),\ \theta\,|C|\}.
\end{equation}
In particular the area term is never better than the perimeter term $\theta|C|$. For an $R\times R$ square this happens from $R=4\theta/\lambda$ on. Exact equivariance is the case $\theta=\infty$.
\end{theorem}
\begin{proof}
Repeat the proof of Theorem~\ref{ce:thm:area}. Only Step 3 changes: $n_RC+\sum n_jj=0$; let $r$ be the sum over the $j$ that are not boundaries. The rest is a sum of boundaries, so $n_RC+r$ is a boundary, with $\mathsf a(n_RC+r)\le\sum\mathsf a(j)$ and $s(r)\le\sum s(j)$. Take $r=0$ or $r=-n_RC$ for the last inequality.
\end{proof}
\noindent A defect of size $\varepsilon$ on single links has $\theta\approx\log\frac1\varepsilon$ up to constants. So approximate equivariance protects the area law up to loops of size $\sim\frac4\lambda\log\frac1\varepsilon$, and no further. That this is not an artefact is Theorem~\ref{se:thm:counter}(iii).

\paragraph{6. What small fugacity and locality do not give.}
\begin{theorem}[Counterexamples]\label{se:thm:counter} Let $G=\Z_2$, $d=4$, $\omega_l=\pm1$; $\langle\cdot\rangle$ on tori.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \emph{Small fugacity, exact centre invariance, exponential locality, no area law.} Let $0<h<e^{-\kappa}/(28e)$ and $S=-\sum_jh^{s(j)}\omega(j)$ over the connected supports of boundaries $j\ne0$. Then $\sup_l\sum_{j\ni l}\|\Psi_j\|e^{\kappa s(j)}\le2he^\kappa$, as small as one likes, uniformly in the volume. But for every loop $C$ that bounds, $\langle\omega(C)\rangle\ge\tanh\big(h^{|C|}\big)$: a perimeter law.
\item \emph{Small vortex fugacity gives a perimeter law.} For the plaquette action with large $\beta$, a vortex with $n$ plaquettes has weight $e^{-2\beta n}$. There are $\beta_1$ and $c(\beta)\to0$ with $\liminf\langle\omega(C)\rangle\ge e^{-c(\beta)|C|}$ as the torus grows, for all $\beta\ge\beta_1$.
\item \emph{An arbitrarily small defect can destroy the area law.} (Not every defect does: Proposition~\ref{mc:prop:defect}.) Add $-\varepsilon\sum_l\omega_l$, $\varepsilon>0$, to any action $-\sum_jK_j\omega(j)$, $K_j\ge0$. Then $\langle\omega(C)\rangle\ge(\tanh\varepsilon)^{|C|}$ on every torus.
\item \emph{Locality without volume cancellation.} For the plaquette action, which has range one, at $e^{2\beta}>40e$, and a twist $\tau$ through the $(0,3)$-plane, whose vortices wrap the $(1,2)$-plane,
\[
-\log\frac{Z^\tau}Z\ \ge\ (2\beta-\log20e)\,L_1L_2-\log(12\,|\mathbb T|).
\]
So $Z^\tau/Z$ does not tend to $1$ as $L_0L_3\to\infty$ with $L_1L_2$ large compared with $\log(L_0L_3)$, and the sheet term does not cancel.
\end{enumerate}
\end{theorem}
\begin{proof}
The Griffiths inequalities \cite{Gin70} say that for actions $-\sum_jK_j\omega(j)$ with $K_j\ge0$ all $\langle\omega(j)\rangle$ are nonnegative and nondecreasing in each $K_i$.

(i) A link shares a site with $14$ others. So there are at most $(14e)^{s-1}$ connected supports of size $s$ through $l$, and $\sum_s(14e)^{s-1}h^se^{\kappa s}\le\frac{he^\kappa}{1-14ehe^\kappa}\le2he^\kappa$. Set all $K_j$ except that of $C$ to $0$.

(iii) Set all $K_j$ to $0$.

(iv) $Z^\tau$ and $Z$ are sums over closed $\Z_2$ fluxes $f$, in the class of $\tau$ and in the trivial class, with weight $e^{-2\beta|f|}$ up to a common factor. Take $f$ in the class of $\tau$ and its components, connected through $3$-cubes; each is closed. Choose $\gamma$ with odd total flux through a $(0,3)$-plane; then it meets every $(0,3)$-plane, and $|\gamma|\ge L_1L_2$. Remove it. What is left has some class $\tau'$, and $Z^{\tau'}\le Z$ by the Griffiths inequalities. So $Z^\tau/Z\le\sum_{|\gamma|\ge L_1L_2}e^{-2\beta|\gamma|}\le6|\mathbb T|\sum_{n\ge L_1L_2}(20e)^{n-1}e^{-2\beta n}\le12|\mathbb T|(20e\,e^{-2\beta})^{L_1L_2}$.

(ii) The components of $f$ are polymers with weight $e^{-2\beta|\gamma|}$, $|\gamma|\ge6$, compatible if they share no $3$-cube. By Theorem~\ref{se:thm:count} and Lemma~\ref{ul:lem:rooted}, with $3$-cubes in the role of links, for large $\beta$ the clusters $X$ through a given cube satisfy $\sum_{X}|\phi(X)|e^{|X|}\le\mu(\beta)$, $\mu(\beta)\to0$. Polymers that wrap around the torus, and the constraint on the total class, change $\log Z$ by $O(|\mathbb T|e^{-cL^2})$, $L$ the least side. A polymer $\gamma$ that does not wrap is $\delta t$ with $t$ supported in its bounding box, so inserting $\omega(C)$ changes its sign only if $C$ meets that box. So $|\log\langle\omega(C)\rangle|\le2\sum|\phi(X)|$ over clusters $X$ within distance $|X|$ of $C$, up to the error above. This is at most $|C|\sum_{\rho\ge0}\mathcal N(\rho)\,2\mu(\beta)e^{-\rho}=:c(\beta)|C|$, $\mathcal N(\rho)$ the polynomial number of cubes at distance $\rho$ from a link. The sum converges, so $\langle\omega(C)\rangle$ stays positive and the bound holds.
\end{proof}
\noindent These are $\Z_2$ theories. In (ii) and (iv) the fugacity is that of magnetic vortices, in (i) that of electric loops. The words ``small fugacity'' mean opposite things in the two pictures. For $SU(N)$, the implication that is true needs all of the following: \emph{electric} centre terms; a weight in the \emph{area} $\mathsf a(j)$, not only in the length; summability after multiplication by the entropy; exact invariance under closed shifts; and a bound uniform over all fields.

\begin{proposition}[What locality does give]\label{se:prop:local}
If finitely many terms of a bounded interaction are removed or changed, $|\log(Z'/Z)|\le\sum\|\Phi_X-\Phi'_X\|_\infty$, for every volume and every coupling. This is all that Step 2 of Theorem~\ref{ce:thm:area} uses. For a twist, the changed terms cover a whole sheet, and the bound is proportional to its area $L_1L_2$. To improve it to $e^{-\lambda L_0L_3}$ one needs convergence, as in Theorem~\ref{ce:thm:twist}.
\end{proposition}
\begin{proof}
Bound the integrand.
\end{proof}

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.70\textwidth}p{0.25\textwidth}@{}}
\hline
Pushforward weight, conditional flux law, surface form of the characters & PROVED\\
$19$-path map with $\mathsf F_k(t)$: no equivariance defect & PROVED\\
Other shifts: defect unless $|\zeta_b|=1$ & PROVED\\
$z_Q$ is a boundary term for exactly equivariant shifts & PROVED\\
Number of connected surfaces, uniform in the volume & PROVED\\
$(\mathrm{SF}_\zeta)$ $\Rightarrow$ \eqref{se:eq:final}, all constants explicit & PROVED implication\\
$(\mathrm{SF}_\zeta)$ for $S_k$ at bounded depth, all large $\beta$ & DISPROVED\\
$(\mathrm{SF}_\zeta)$ for $S_k$ at depth $k(\beta)$ & OPEN\\
Small fugacity $\Rightarrow$ confinement, in general & DISPROVED ($\Z_2$)\\
Locality $\Rightarrow$ volume cancellation, in general & DISPROVED ($\Z_2$)\\
Area law of the fine $SU(N)$ theory along $\beta\to\infty$ & OPEN\\
\hline
\end{tabular}
\end{center}

\subsection{Several loops: combined centre currents, fillings, and wrapping}\label{mc:sec}
Notation of \S\S\ref{ce:sec}, \ref{se:sec}. $\mathbb T=\Lambda_k$ is a torus with sides $\ge3$; $C_i(\mathbb T)$, $C^i(\mathbb T)$ are its chains and cochains with coefficients in $\Z_N$, $\langle\delta t,c\rangle=\langle t,\partial c\rangle$. Smallness is assumed only where $(\mathrm{SF}_\zeta)$ is named. \hlink{w:hyp:P1}{(P1$'$)}, \hlink{w:hyp:P2}{(P2)}, clustering and a gap are neither used nor obtained.

\paragraph{1. Currents.} A loop $C$ is a closed path of oriented links; repeated links, retraced links and self-intersections are allowed. As a chain, $C(l)$ is the number of passages through $l$ along its orientation minus those against it. For loops $C_1,\dots,C_m$ and irreducible $R_1,\dots,R_m$ with $R_i(z1)=z^{n_i}1$ put
\begin{equation}\label{mc:eq:j}
j=\sum_{i=1}^mn_iC_i\in C_1(\mathbb T),\qquad W=\prod_iW_{R_i}(C_i),\qquad|j|=\#\operatorname{supp}j .
\end{equation}
The conjugate representation has $-n_i$, the reversed loop is $-C_i$, and only $n_i$ mod $N$ matters. $|j|\le\sum_i\operatorname{length}(C_i)$, with strict inequality when currents cancel.

\begin{lemma}[Duality, any $N\ge2$]\label{mc:lem:dual}
Let $\delta:A\to B$ be a homomorphism of finite abelian groups, and $\partial:\hat B\to\hat A$ its dual. Then $\operatorname{im}\partial$ is the annihilator of $\ker\delta$. In particular $j\in C_1(\mathbb T)$ is a boundary if and only if $\langle t,j\rangle=0$ for every closed $t\in C^1(\mathbb T)$, for prime or composite $N$.
\end{lemma}
\begin{proof}
$\operatorname{im}\partial\subseteq\operatorname{ann}(\ker\delta)$ is clear. $|\operatorname{ann}(\ker\delta)|=|A|/|\ker\delta|=|\operatorname{im}\delta|$. $\ker\partial$ is the annihilator of $\operatorname{im}\delta$, so $|\operatorname{im}\partial|=|\hat B|/|\ker\partial|=|\operatorname{im}\delta|$. $\Z_N^r$ is its own dual under $(t,j)\mapsto z^{\langle t,j\rangle}$. No division in $\Z_N$ is used.
\end{proof}

\begin{theorem}[Multi-current surface representation]\label{mc:thm:rep}
For \emph{every} $1$-chain $j$ let $\mathcal G_V(j)=\sum_\omega z^{\langle\omega,j\rangle}P_V(\omega)$, and let $R_V$ be extended arbitrarily, with complex values, to $C^2(\mathbb T)$, $\hat R_V(c)=N^{-|P|}\sum_fz^{\langle f,c\rangle}R_V(f)$. For almost every $V$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item
\begin{equation}\label{mc:eq:rep}
\mathcal G_V(j)=\frac{\sum_{c\in C_2(\mathbb T),\,\partial c=j}\hat R_V(c)}{\sum_{c\in C_2(\mathbb T),\,\partial c=0}\hat R_V(c)},
\end{equation}
an empty sum being $0$. Numerator and denominator do not depend on the extension. The denominator is $N^{-\#\mathrm{links}}\sum_\omega R_V(\delta\omega)>0$.
\item $\mathcal G_V(j)=0$ if $\partial j\ne0$, and if $j$ is closed but its class in $H_1(\mathbb T;\Z_N)\cong\Z_N^4$ is not $0$. If $j=\partial c_0$, the numerator runs over $c_0+Z_2$, where $Z_2=\ker\partial$ contains all classes of $H_2(\mathbb T;\Z_N)\cong\Z_N^6$, wrapping ones included.
\item For $j$ and $W$ of \eqref{mc:eq:j},
\[
\langle W\rangle_{\mu_k}=\int W(V)\,\mathcal G_V(j)\,\mu_k(dV),\qquad W(tV)\,\mathcal G_{tV}(j)=W(V)\,\mathcal G_V(j)\ \text{ for all }t .
\]
\item If $j=0$ in $C_1(\mathbb T)$, then $\mathcal G_V(j)=1$, and the centre gives no information on $\langle W\rangle$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Insert $R_V(f)=\sum_cz^{-\langle f,c\rangle}\hat R_V(c)$, which is Fourier inversion on $\Z_N^P$ and holds for complex functions and composite $N$:
\[
\sum_\omega z^{\langle\omega,j\rangle}R_V(\delta\omega)=\sum_c\hat R_V(c)\sum_\omega z^{\langle\omega,j-\partial c\rangle}=N^{\#\mathrm{links}}\sum_{\partial c=j}\hat R_V(c).
\]
The left side uses $R_V$ on coboundaries only. At $j=0$ it is a sum of positive numbers. (ii) If $j$ is not a boundary, the numerator is empty. On the left side this is Lemma~\ref{mc:lem:dual}: some closed $t$ has $\langle t,j\rangle\ne0$, and $\omega\mapsto\omega+t$ gives $\mathcal G_V(j)=z^{\langle t,j\rangle}\mathcal G_V(j)$ by Corollary~\ref{ce:cor:bd}. If $\partial j\ne0$ one may take $t=\delta g$, since $\langle\delta g,j\rangle=\langle g,\partial j\rangle$. Two fillings differ by a cycle. (iii) A passage of $C_i$ through $l$ with sign $s$ contributes the central factor $z^{st(l)}$. All factors commute with everything, so intersections and overlaps play no role, and $W(tV)=z^{\langle t,j\rangle}W(V)$. With $\mathcal G_{tV}(j)=z^{-\langle t,j\rangle}\mathcal G_V(j)$ this is the pointwise identity. The integral formula follows as in Proposition~\ref{se:prop:gen}(i). (iv) is the definition.
\end{proof}

\paragraph{2. The filling number.} For a boundary $j$ let $\mathsf a_{\mathbb T}(j)=\min\{\#\operatorname{supp}c:\ c\in C_2(\mathbb T),\ \partial c=j\}$, and $\mathsf a_{\mathbb T}(j)=\infty$ for other $j$. It counts plaquettes, whatever their nonzero coefficient. Several minimal fillings may exist; only the minimum is used.

\begin{proposition}[Properties]\label{mc:prop:fill}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $\mathsf a_{\mathbb T}(j+j')\le\mathsf a_{\mathbb T}(j)+\mathsf a_{\mathbb T}(j')$ and $\mathsf a_{\mathbb T}(nj)\le\mathsf a_{\mathbb T}(j)$ for $n\in\Z$. It is not additive: for two opposite squares of side $\varrho$, one the translate of the other by $d$ in a transverse direction, $\mathsf a_{\mathbb T}(C-C')\le4\varrho d$.
\item \emph{Planar currents.} Let $j=\partial(w)$ with $w:\ \mathbb T^2_{\mu\nu}\to\Z_N$ a function on the plaquettes of one coordinate plane $\mathbb T^2_{\mu\nu}$. Then
\begin{equation}\label{mc:eq:planar}
\mathsf a_{\mathbb T}(j)=\min_{q\in\Z_N}\#\{p\in\mathbb T^2_{\mu\nu}:\ w(p)+q\ne0\}.
\end{equation}
For $j=nC$, $C$ simple with interior of $A$ plaquettes, $n\not\equiv0$, this is $\min(A,L_\mu L_\nu-A)=A'$.
\item \emph{Large tori.} Let $j\subset\Z^4$ be a boundary with support in a box of side $D$. If all sides of $\mathbb T$ exceed $D+\mathsf a_{\Z^4}(j)$, then $\mathsf a_{\mathbb T}(j)=\mathsf a_{\Z^4}(j)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Add fillings; $\operatorname{supp}(nc)\subseteq\operatorname{supp}c$. The tube between the squares has $4\varrho d$ plaquettes.

(ii) Let $\pi$ send a link or plaquette to its projection on $\mathbb T^2_{\mu\nu}$ if it is parallel to the plane, and to $0$ otherwise. $\pi$ commutes with $\partial$: this is clear for plaquettes parallel to the plane; a plaquette in directions $(\mu,\rho)$, $\rho\ne\mu,\nu$, has two $\mu$-links with the same projection and opposite signs; one in two transverse directions has no parallel link. So if $\partial c=j$, then $\partial(\pi c-w)=0$ on $\mathbb T^2_{\mu\nu}$. Each link of the $2$-torus lies in two plaquettes with opposite signs, and the $2$-torus is connected through links, so its $2$-cycles are the constants $q$. This uses no property of $N$ and allows any $c$, wrapping or not. Hence $\pi c=w+q$. Every plaquette where $w+q\ne0$ has a plaquette of $\operatorname{supp}c$ above it, and different ones have different preimages. This gives $\ge$. The chains $w+q$ in the plane give $\le$. For $w=n\mathbf 1_D$: $q=0$ gives $A$, $q=-n$ gives $L_\mu L_\nu-A$, any other $q$ gives $L_\mu L_\nu$.

(iii) $\le$: the image of a filling under $\Z^4\to\mathbb T$ is a filling with at most as many plaquettes. For $\ge$ let $c$ be a minimal filling in $\mathbb T$, with at most $\mathsf a_{\Z^4}(j)$ plaquettes. In each direction $\varrho$ a plaquette crosses at most one of the $L_\varrho$ unit intervals. So some interval outside the box is crossed neither by $c$ nor by $j$. Cut $\mathbb T$ there in all four directions. $c$ and $j$ lie in the resulting box, which embeds in $\Z^4$ with $j$ in its original position.
\end{proof}

\paragraph{3. Counting.}
\begin{proposition}[Audit of Theorem~\ref{se:thm:count}, and disconnected sets]\label{mc:prop:count}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item On a torus with sides $\ge3$ every link lies in exactly six plaquettes, two plaquettes share at most one link, and Theorem~\ref{se:thm:count} holds as stated, for sets that wrap as well.
\item For a finite set $J$ of links, the number of sets of $n$ plaquettes, \emph{every} link-connected component of which contains a link of $J$, is at most $e^{6|J|/(20e)}(40e)^n$, uniformly in the volume.
\item The number of sets of $n$ plaquettes with no condition on the components grows with the volume like $|P|^{\,\#\text{components}}$. No bound $K^n$ uniform in the volume holds for it.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) In a graph of degree at most $\Delta\ge2$ choose for each connected set $S\ni v$ with $|S|=n$ the breadth-first spanning tree for a fixed order. This embeds the sets injectively into the subtrees with $n$ vertices, containing the root, of the $\Delta$-ary tree. There are $\frac1{(\Delta-1)n+1}\binom{\Delta n}n\le\frac{(e\Delta)^n}{((\Delta-1)n+1)\sqrt{2\pi n}}$ of these. For $n=1$ the number is $1$. For $n\ge2$ the bound is at most $(e\Delta)^{n-1}\frac{e\Delta}{(2\Delta-1)\sqrt{4\pi}}<(e\Delta)^{n-1}$. Here $\Delta=20$. Nothing refers to homology. (ii) Let $\mathcal N_n$ be the number. Each set is a union of components, each containing one of the at most $6|J|$ plaquettes that meet $J$. So for $20ex<1$, $\sum_n\mathcal N_nx^n\le\prod_{p\text{ meets }J}\big(1+\sum_{i\ge1}(20e)^{i-1}x^i\big)\le\exp\frac{6|J|x}{1-20ex}$. Take $x=\frac1{40e}$. (iii) Choose disjoint small components anywhere.
\end{proof}
\noindent So the count $(20e)^{n-1}$ is for connected fillings only. For fillings of a combined current whose components all touch $j$ there is an extra factor, exponential in $|j|$. For closed components away from $j$ no count helps; they have to cancel between numerator and denominator of \eqref{mc:eq:rep}, and with weights of varying sign that is a statement about weights. The next proof does not pass through \eqref{mc:eq:rep}. It cancels them exactly, in the variables $\omega$.

\paragraph{4. The bound.}
\begin{theorem}[Multi-current surface-fugacity bound]\label{mc:thm:bound}
Let the action $S$ of a field on $\mathbb T$ be bounded and invariant under closed shifts, with centre terms $\Psi_{[i]}$ and norm $\delta(\kappa,\lambda)$ of \eqref{ce:eq:norm}.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item If $\kappa\ge\delta(1+e^\delta)$, $\delta=\delta(\kappa,\lambda)$, $\lambda\ge0$, then for every $1$-chain $j$ and almost every $V$
\begin{equation}\label{mc:eq:G}
|\mathcal G_V(j)|\ \le\ e^{\kappa|j|-\lambda\,\mathsf a_{\mathbb T}(j)} .
\end{equation}
\item Assume $(\mathrm{SF}_\zeta)$ of \eqref{se:eq:SF}, let $\kappa>0$, $h(\kappa)$ as in \eqref{se:eq:h}, and
\begin{equation}\label{mc:eq:sigma}
\sigma=\log\frac1\zeta-\log\big(20e(N-1)\big)-h(\kappa).
\end{equation}
If $\sigma\ge0$, that is $\zeta\le\zeta_*(\kappa)=\frac{e^{-h(\kappa)}}{20e(N-1)}$, then \eqref{mc:eq:G} holds with $\lambda=\sigma$, and
\begin{equation}\label{mc:eq:W}
\Big|\Big\langle\prod_iW_{R_i}(C_i)\Big\rangle\Big|\ \le\ e^{\kappa|j|-\sigma\,\mathsf a_{\mathbb T}(j)} .
\end{equation}
It is an area bound only if $\sigma>0$, $\zeta<\zeta_*(\kappa)$. If $\sigma<0$ nothing is claimed.
\end{enumerate}
The prefactor is $K(j)=1$. The constants depend on $\zeta,N,\kappa$ only: not on the volume, not on $V$, not on the number of loops, their multiplicities or the representations, which enter through $j$ mod $N$ alone.
\end{theorem}
\begin{proof}
If $j$ is not a boundary, both sides of \eqref{mc:eq:G} are $0$. Let $j$ be a boundary. By definition $\mathcal G_V(j)$ is the mean of $z^{\langle\omega,j\rangle}$ over $\omega\in\Z_N^{\text{links}}$, uniform reference measure, with interaction $\sum\Psi_{[i]}(\omega V)$; the neutral part does not depend on $\omega$ and cancels. Fix $V$.

\emph{Expansion.} Write $\rho_i=e^{-\Psi_{[i]}(\omega V)}-1$, $\bar\rho_i=e^{\|\Psi_{[i]}\|}-1$ and expand $\prod_i(1+\rho_i)$. In a term $\prod_{i\in\mathcal F}\rho_i$ let $\mathcal X\subseteq\mathcal F$ be the terms joined to $J=\operatorname{supp}j$ by a chain of supports, consecutive ones sharing a link and the first sharing a link with $J$. Let $\mathcal L=J\cup\bigcup_{\mathcal X}\operatorname{supp}i$. The supports in $\mathcal F\setminus\mathcal X$ are disjoint from $\mathcal L$, and every family disjoint from $\mathcal L$ occurs. The $\omega_l$ are independent, so
\[
\mathcal G_V(j)=\sum_{\mathcal X}\Big(\mathrm{Av}_\omega\,z^{\langle\omega,j\rangle}\prod_{\mathcal X}\rho_i\Big)\frac{Z_{\mathcal L}}{Z_V},\quad Z_V=\mathrm{Av}_\omega e^{-\sum_i\Psi_{[i]}},\quad Z_{\mathcal L}=\mathrm{Av}_\omega e^{-\sum_{\operatorname{supp}i\cap\mathcal L=\varnothing}\Psi_{[i]}} .
\]
Everything away from $\mathcal L$, disconnected and wrapping pieces included, is contained in $Z_{\mathcal L}$. Since $\sum_{\operatorname{supp}i\cap\mathcal L\ne\varnothing}\|\Psi_{[i]}\|\le\delta|\mathcal L|$, $0<Z_{\mathcal L}/Z_V\le e^{\delta|\mathcal L|}$.

\emph{Filling.} $\rho_i$ is a function of $z^{\langle\omega,i\rangle}$, so a combination of $z^{n\langle\omega,i\rangle}$, $n\in\Z_N$. The average is $0$ unless $j+\sum_{\mathcal X}n_ii=0$ in $C_1(\mathbb T)$ for some $n_i$. Then Proposition~\ref{mc:prop:fill}(i) gives $\mathsf a_{\mathbb T}(j)=\mathsf a_{\mathbb T}(-j)\le\sum_{\mathcal X}\mathsf a_{\mathbb T}(i)$. The fillings of the $i$ may be connected or not and may wrap; $\mathcal X$ may have several components, each touching $J$. Additivity over the loops $C_i$ is not used.

\emph{Counting.} Put $\mu=\delta e^\delta$, $z_i=\bar\rho_ie^{\delta s(i)+\lambda\mathsf a(i)}$. As $\bar\rho_i\le\|\Psi_{[i]}\|e^\delta$ and $\kappa\ge\delta+\mu$, $\sum_{\operatorname{supp}i\ni l}z_ie^{\mu s(i)}\le\mu$. For a finite link set $J$ let $T_m(J)$ be the sum of $\prod_{\mathcal X}z_i$ over families joined to $J$ by chains of length at most $m$, $T_0=1$. The members that meet $J$ form $\mathcal Y$; the others are joined to $\bigcup\mathcal Y$ by chains of length at most $m-1$; $(\mathcal Y,\mathcal X\setminus\mathcal Y)$ determines $\mathcal X$. If $T_{m-1}(J')\le e^{\mu|J'|}$ for all $J'$, then
\[
T_m(J)\le\sum_{\mathcal Y}\prod_{\mathcal Y}z_i\ e^{\mu\sum_{\mathcal Y}s(i)}\le\prod_{\operatorname{supp}i\cap J\ne\varnothing}(1+z_ie^{\mu s(i)})\le\exp\sum_{l\in J}\sum_{\operatorname{supp}i\ni l}z_ie^{\mu s(i)}\le e^{\mu|J|}.
\]
On a finite torus $m$ is bounded. With $|\mathcal L|\le|j|+\sum_{\mathcal X}s(i)$, $|\mathcal G_V(j)|\le e^{\delta|j|-\lambda\mathsf a_{\mathbb T}(j)}T(J)\le e^{(\delta+\mu)|j|-\lambda\mathsf a_{\mathbb T}(j)}$. This is (i).

(ii) For $\lambda=\sigma\ge0$ the proof of Theorem~\ref{se:thm:area} gives $\delta(\kappa,\sigma)\le\delta_\kappa$; it uses $\mathsf a\le|c|$, hence $e^{\sigma\mathsf a}\le e^{\sigma|c|}$, which needs $\sigma\ge0$. Every connected chain $c$ is counted for one class $[\partial c]$. Since $\delta\mapsto\delta(1+e^\delta)$ increases, (i) applies. \eqref{mc:eq:W} is Theorem~\ref{mc:thm:rep}(iii) with $|W|\le1$.
\end{proof}

\begin{remark}[On the constants]\label{mc:rem:const}
\textup{(a)} $\min_\kappa h=h(0.165)=1.467$, so $\zeta_*=4.24\times10^{-3}/(N-1)$. This is the best value \emph{of this proof}.
\textup{(b)} The coefficient cannot be better than $\log\frac1\zeta+O(\zeta^2)$ under $(\mathrm{SF}_\zeta)$ alone: for $N=2$ and $S=-\zeta\sum_p\omega(\partial p)$, which satisfies it, the Griffiths inequalities \cite{Gin70} give $\langle\omega(C)\rangle\ge(\tanh\zeta)^A$ (PROVED). So the loss is at most $\log(20e)+h$ for $N=2$.
\textup{(c)} \emph{A weighted filling norm.} If a plaquette with coefficient $q$ had its own fugacity $\zeta_q$, one would like $\min_{\partial c=j}\sum_p\lambda_{c(p)}$ in place of $\sigma\mathsf a$. The proof does not give this: the powers $n_ii$ of one term change its coefficients, and their cost is not tracked. OPEN.
\textup{(d)} \emph{Cancellation.} If currents cancel, the exponent is that of the remaining $j$. For $j=0$ the bound is $1$. For $C-C'$ as in Proposition~\ref{mc:prop:fill}(i) the bound on $\langle W(C)\overline{W(C')}\rangle$ is never smaller than $e^{-4\sigma\varrho d}$, although each loop alone has the exponent $\sigma\varrho^2$. It says nothing about neutral observables, and no mass gap follows.
\end{remark}

\paragraph{5. Wrapping.}
\begin{theorem}[Area law on tori]\label{mc:thm:area}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item  Under $(\mathrm{SF}_\zeta)$ with $\sigma>0$, for a simple planar loop $C$ with interior of $A$ plaquettes and perimeter $P(C)=|C|$, and $n_R\not\equiv0$,
\[
|\langle W_R(C)\rangle|\le\exp\{-\sigma\min(A,L_\mu L_\nu-A)+\kappa P(C)\} .
\]
So the form $\exp\{-\sigma A+cP+c_0\}$ holds with $c=\kappa$, $c_0=0$, uniformly in the volume, for all loops with $A\le\frac12L_\mu L_\nu$, and for every fixed loop in every infinite-volume limit state.
\item  For planar loops that intersect themselves replace the minimum by \eqref{mc:eq:planar} with $w=n_R\times$ winding number; for any $j$ in $\Z^4$ replace it by $\mathsf a_{\Z^4}(j)$ once the torus is large, Proposition~\ref{mc:prop:fill}(iii).
\item  For no $\sigma',c,c_0$ with $\sigma'>0$ does $(\mathrm{SF}_\zeta)$, for any $\zeta>0$, imply $|\langle W(C)\rangle|\le\exp\{-\sigma'A+cP+c_0\}$ for all simple planar loops on all tori.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) \eqref{mc:eq:W} and Proposition~\ref{mc:prop:fill}(ii). A fixed loop has $A\le\frac12L_\mu L_\nu$ on large tori, and the bound passes to weak limits. (ii) is contained in the same statements. (iii) $N=2$, $S=-\zeta\sum_p\omega(\partial p)$ on tori of side $\ell$. Let $D$ be all plaquettes of a coordinate plane except one, $p_0$. Its boundary is a simple loop $C$ with $A=\ell^2-1$, $P=4$, and as a chain mod $2$, $C=\partial p_0$. So $\langle\omega(C)\rangle=\langle\omega(\partial p_0)\rangle\ge\tanh\zeta$ for every $\ell$, while $e^{-\sigma'(\ell^2-1)+4c+c_0}\to0$.
\end{proof}
\noindent The obstruction in (iii) is that a loop does not know which side is its inside. It is a property of the closed surface, not a failure of the expansion: configurations that wrap do not damage Theorem~\ref{mc:thm:bound}. No additional hypothesis is needed. What is needed is $\min(A,L_\mu L_\nu-A)$, or $A\le\frac12L_\mu L_\nu$, or infinite volume.

\begin{proposition}[Defects do not always destroy the area law]\label{mc:prop:defect}
Let $N=2$, $\ell_0$ a straight loop that winds once around $\mathbb T$, and add to an action as in Theorem~\ref{mc:thm:bound}(ii) the single term $-\varepsilon\,\omega(\ell_0)$, $\varepsilon>0$, which is not invariant under closed shifts. Then for every boundary $j$, $|\langle\omega(j)\rangle|\le e^{\kappa|j|-\sigma\mathsf a_{\mathbb T}(j)}$ still holds.
\end{proposition}
\begin{proof}
$e^{\varepsilon\omega(\ell_0)}=\cosh\varepsilon\,(1+\omega(\ell_0)\tanh\varepsilon)$. For the action without the term, $\langle\omega(j)\omega(\ell_0)\rangle=\langle\omega(\ell_0)\rangle=0$, because $j+\ell_0$ and $\ell_0$ are not boundaries. So $\langle\omega(j)\rangle$ does not change.
\end{proof}
\noindent By contrast, a uniform field on all links in a ferromagnetic $\Z_2$ theory gives a perimeter law for every $\varepsilon>0$ (Theorem~\ref{se:thm:counter}(iii)). So the effect of a defect depends on which chains it generates; the quantity that decides in our bounds is $M(C)$ of \eqref{se:eq:break}.

\paragraph{6. The remaining estimate.}
\begin{proposition}[Target]\label{mc:prop:target}\emph{(Target, stated as a problem.)}
There is $\zeta<\zeta_*(\kappa)$, for one $\kappa>0$, such that for every large $\beta$ there is a finite $k(\beta)$ with, on every torus and for almost every coarse field $V$, rough fields included,
\[
\Big|\mathrm{Av}_t\,2\Re\,z^{-\langle t,j\rangle}\log\mathbb E\big[e^{-(S(\mathsf F_k(t)U)-S(U))}\big|Q^k(U)=V\big]\Big|\le\sum_{\substack{c\ \mathrm{connected}\\\partial c=\pm j}}\zeta^{|c|}\qquad\text{for every }j\ne0 .
\]
\end{proposition}
\noindent This is $(\mathrm{SF}_\zeta)$ for the exact blocked action ($2\Re$ is replaced by $1$ if $j=-j$). It is false at bounded depth (Theorem~\ref{se:thm:weighted}). It is an estimate on conditional vortex free energies, not on numbers of surfaces.

\paragraph{Dependencies and status.}
\begin{center}\small
\begin{tabular}{@{}p{0.23\textwidth}p{0.47\textwidth}p{0.22\textwidth}@{}}
\hline
Result & Uses & Status\\
\hline
Lemma~\ref{mc:lem:dual} & finite abelian duality & PROVED\\
Theorem~\ref{mc:thm:rep} & \ref{pf:lem:ref}, \ref{ce:lem:shift}, \ref{ce:cor:bd}, \ref{se:prop:push}; extends \ref{se:prop:gen} & PROVED\\
Proposition~\ref{mc:prop:fill} & nothing; completes Step 3 of \ref{ce:thm:area} & PROVED\\
Proposition~\ref{mc:prop:count} & nothing; contains the full proof of \ref{se:thm:count} & PROVED\\
Theorem~\ref{mc:thm:bound} & \ref{mc:prop:fill}, \ref{se:thm:count}, \ref{se:thm:area}; for the blocked field also \ref{ce:cor:bd}, \ref{mc:thm:rep} & PROVED implication from $(\mathrm{SF}_\zeta)$\\
Theorem~\ref{mc:thm:area}(i), (ii) & \ref{mc:thm:bound}, \ref{mc:prop:fill} & PROVED implication\\
Theorem~\ref{mc:thm:area}(iii) & Griffiths inequalities & form without restriction DISPROVED\\
Proposition~\ref{mc:prop:defect} & \ref{mc:thm:bound} & PROVED\\
Weighted filling norm & & OPEN\\
$(\mathrm{SF}_\zeta)$ for $S_{k(\beta)}$ & & OPEN\\
Area law for the blocked Wilson field as $\beta\to\infty$ & $(\mathrm{SF}_\zeta)$ & CONDITIONAL\\
\hline
\end{tabular}
\end{center}

\subsection{Obligations \textup{(O3)} and \textup{(O4)}: what the Dobrushin region gives for the area law}\label{dz:sec}
Notation of \S\S\ref{w:sec:dobrushin}, \ref{ce:sec}, \ref{mc:sec}. $(\mathrm{SF}_\zeta)$ is not used. $w(C)=\frac1N\Re\Tr U_C$, $v_N=\int w^2\,d\Haar\ge\frac1{2N^2}$. The answer has two sides. For interactions with tails, however small $\alpha_m$ is, the area law is not a consequence (Theorem~\ref{dz:thm:no}). For interactions of finite extent in one direction it is, in the whole Dobrushin region and with explicit constants (Theorem~\ref{dz:thm:slab}).

\paragraph{1. The law of the centre variables, and the response to a defect.}
Let $S=\sum_X\Phi_X$ on a torus, and for fixed $V$ let $P_V(\omega)\propto e^{-S(\omega V)}$ on $\Z_N^{\mathrm{links}}$. It is Gibbs for $\Phi_X(\,\cdot\,V)$, with uniform reference measure, and $\delta(\Phi_X(\,\cdot\,V))\le\delta(\Phi_X)$. So $\alpha_m$ bounds its influences \emph{for every $V$}, and Lemma~\ref{w:lem:dobcov} applies pointwise in $V$. The neutral part of $S$ does not depend on $\omega$ and drops out of $P_V$; terms $\Phi_X$ with both parts enter through their centre part only.

\begin{proposition}[Response to a centre defect]\label{dz:prop:response}
Let $\Phi$ satisfy \textup{(Z)} and $\alpha_m(\Phi)\le\alpha<1$. Let $t\in C^1(\mathbb T;\Z_N)$ and $P_V^t(\omega)=P_V(\omega+t)$. For links $b$ put $\eta_b=\min\{1,\frac12\sum_{X\ni b,\ \delta t|_{K_X}\ne0}\delta(\Phi_X)\}$. Then for every real $f$
\[
|P_V^t(f)-P_V(f)|\ \le\ \sum_{b,b'}\delta_b(f)\,D_{bb'}\,\eta_{b'},\qquad \sum_{b'}D_{bb'}e^{m\,d(b,b')}\le\frac1{1-\alpha}.
\]
\end{proposition}
\begin{proof}
$P_V^t$ is Gibbs for $\Phi_X((\omega+t)V)$, which by \textup{(Z)} equals $\Phi_X(\omega V)$ unless $\delta t\ne0$ on $K_X$. The conditional log-densities at $b$ differ by a function of oscillation at most $2\sum\delta(\Phi_X)$ over the other $X\ni b$. Use Lemma~\ref{w:lem:tvtanh} and the comparison theorem quoted in Lemma~\ref{w:lem:dobcov}.
\end{proof}
\noindent So influences measure the \emph{distance} from the support of $f$ to the flux $\delta t$. No number of plaquettes occurs. The next theorem shows that this is not a weakness of the proof.

\paragraph{2. The obstruction.}
\begin{theorem}[$\alpha_m<1$ does not give an area law]\label{dz:thm:no}
Let $N\ge2$, prime or composite, $m\ge0$ and $0<\alpha<1$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \emph{One loop.} Let $C$ be a simple loop in a box $X$ of side $R$ smaller than the torus sides, identified with its set of links, $|X|\le4(R+1)^4$, and
\begin{equation}\label{dz:eq:one}
S=-\varepsilon\,w(C),\qquad\varepsilon=\frac{\alpha\,e^{-mR}}{4(R+1)^4}.
\end{equation}
$S$ is gauge invariant, smooth, and satisfies \textup{(Z)}, invariance under closed shifts, and $\alpha_m(S)\le\alpha$. On every torus,
\[
\langle w(C)\rangle\ \ge\ v_Ne^{-2}\,\varepsilon .
\]
\item \emph{All scales in one action.} The same holds simultaneously for any family of loops with pairwise disjoint boxes, on $\Z^4$ or a torus.
\item \emph{With all lattice symmetries.} For $S_R=-\varepsilon_R\sum_{C}w(C)$, the sum over all $R\times R$ squares of a torus with sides $\ge2R$ and $\varepsilon_R=\frac{\alpha e^{-mR}}{6R^2(R+1)^2}$, one has $\alpha_m(S_R)\le\alpha$, and for $R\ge R_0(m,\alpha,N)$, uniformly in the volume, $\langle w(C)\rangle\ge\varepsilon_R/(4e^2N^2)$, for $m>0$.
\item \emph{$\Z_N$, one symmetric action.} For $G=\Z_N$ and $S=-\sum_Ch^{|C|}\Re\,z^{\langle\omega,C\rangle}$ over all rectangles with sides at most half those of the torus, $\alpha_m(S)\to0$ as $h\to0$ for every fixed $m$, uniformly in the volume, and $\langle\Re z^{\langle\omega,C\rangle}\rangle\ge\frac1{2e^2}h^{|C|}$ for every such rectangle.
\end{enumerate}
Consequently there are no $c_1<\infty$, $c_2>0$ depending only on $(N,m,\alpha)$ such that $\alpha_m(\Phi)\le\alpha$, gauge invariance, \textup{(Z)} and closed-shift invariance imply $|\mathcal G_V(j)|\le e^{c_1|j|-c_2\mathsf a_{\mathbb T}(j)}$ for almost every $V$. The averaged form $\int|\mathcal G_V(j)|\,\mu(dV)\le e^{c_1|j|-c_2\mathsf a_{\mathbb T}(j)}$ fails too. A bound $e^{-c|j|}$ with $c>0$ depending on $(N,m,\alpha)$ fails as well.
\end{theorem}
\begin{proof}
(i) A box has $H^1=0$, so \textup{(Z)} follows from gauge invariance. $\delta(S)\le2\varepsilon$, so $\alpha_m\le\frac12|X|\,2\varepsilon e^{mR}\le\alpha$. As $C$ is simple, $U_C$ is Haar distributed under the product measure, and $\int w=0$. Since $x(e^{\varepsilon x}-1)\ge\varepsilon x^2e^{-\varepsilon}$ for $|x|\le1$,
\[
\langle w(C)\rangle=\frac{\int w(e^{\varepsilon w}-1)}{\int e^{\varepsilon w}}\ge v_N\varepsilon e^{-2\varepsilon}.
\]
$v_N=\frac14$ for $N=2$ and $\frac1{2N^2}$ for $N\ge3$. (ii) The factors are independent, and every link is in at most one box.

(iii) A link lies in at most $3R(R+1)$ filled squares, each with $2R(R+1)$ links, so $\alpha_m\le\frac12\cdot3R(R+1)\cdot2R(R+1)\cdot2\varepsilon_Re^{mR}=\alpha$. Expand $\prod_C(1+\rho_C)$, $\rho_C=e^{\varepsilon w(C)}-1$, as in Theorem~\ref{ce:thm:area} with root $C$ and supports the $4R$ links of the squares. A link lies in $6R$ squares as a boundary link, so $\delta=6R\varepsilon$ and $4R\delta\le1$. The empty family contributes $0$. A single $C'\ne C$ contributes $0$, because some link of $C$ is not in $C'$. The family $\{C\}$ contributes at least $\varepsilon v_Ne^{-\varepsilon}e^{-4R\delta}\ge\varepsilon v_Ne^{-2}$. Families with at least two members: put $y=2\varepsilon e^{4R\delta}$ and give each member the extra weight $\Lambda=(24eR^2y)^{-1}$. Then $\sum_{C'\ni l}\Lambda ye^{4R\mu}\le\mu$ for $\mu=\frac1{4R}$, and the counting \eqref{ce:eq:T} bounds their sum by $\Lambda^{-2}e^{4R\mu}e^{4R\delta}\le2304\,e^6R^4\varepsilon^2$. This is at most half of $\varepsilon v_Ne^{-2}$ once $9216\,e^8N^2R^4\varepsilon_R\le1$.

(iv) The filling of an $r\times s$ rectangle has at most $2(r+1)(s+1)$ links, and a link lies in at most $3(r+1)(s+1)$ of them. So $\alpha_m\le6\big(\sum_{r\ge1}(r+1)^2(h^2e^m)^r\big)^2\to0$. By Ginibre's inequalities \cite{Gin70} the expectation decreases if all other terms are removed; then use (i) with $v\ge\frac12$.

\emph{Consequences.} $|\langle W(C)\rangle|\le\int|\mathcal G_V(C)|d\mu\le\operatorname{ess\,sup}_V|\mathcal G_V(C)|$ by Theorem~\ref{mc:thm:rep}(iii). Take $R\times R$ squares in (i): $\mathsf a_{\mathbb T}(C)=R^2$ on large tori, and $c\,e^{-mR}(R+1)^{-4}\le e^{4c_1R-c_2R^2}$ is false for large $R$. For the last statement let $C$ be a Hamiltonian cycle of a box with an even number of sites per side: $|C|=(R+1)^4$, but $\langle w(C)\rangle\ge c\,e^{-mR}(R+1)^{-4}$.
\end{proof}

\begin{remark}[Relation to other statements of the paper]\label{dz:rem:rel}
\textup{(a)} The examples cluster: Theorem~\ref{ob:thm:exit} applies to them, uniformly. So clustering with uniform constants and \hlink{w:hyp:P1}{(P1$'$)}, together with exact centre invariance of every term, do not give an area law.
\textup{(b)} There is no conflict with Corollary~\ref{ce:cor:O3}: there the weight is $e^{\kappa|X|}$, and \textup{(Z)} makes $X$ contain a filling.
\textup{(c)} The examples are not blocked Wilson actions. They refute an implication. Whether $S_k$ has such terms is a separate question, which stays open.
\textup{(d)} \emph{\textup{(L-exp$'$)} of Corollary~\ref{cor:collapsed}\textup{(b)} is false as a general statement} (PROVED). Let $P,P'$ be lines that wind in direction $3$, at distance $t\ge L_3$, $f=\frac1N\Tr U_P$, $g=\frac1N\Tr U_{P'}$, and $S=-\varepsilon\,\Re(f\bar g)$ on the flat strip $X$ between them, $\varepsilon=\frac{\alpha e^{-\gamma t}}{2L_3(t+1)}$. All hypotheses, \textup{(H$_\gamma$)} and \textup{(P2$^{\mathrm{loc}}$)}, hold with uniform constants, by Lemma~\ref{w:lem:dobcov}. But $\Re\langle f\bar g\rangle\ge\frac{\varepsilon}{2N^4}e^{-2\varepsilon}$, of order $e^{-\gamma t}$, while \textup{(L-exp$'$)} asks for $C^{K_3}e^{-cK_3t}$ with $K_3$ proportional to $L_3$. Take $L_3\to\infty$ and $t\ge L_3$. For the particular block interactions of that corollary the decoupling of slabs remains open; it needs more than \textup{(H$_\gamma$)} and \textup{(P2$^{\mathrm{loc}}$)}.
\end{remark}

\paragraph{3. What is true: finite extent in one direction.}
Fix a direction, called $0$. The \emph{slab} $\tau$ is the set of $0$-links between $x_0=\tau$ and $\tau+1$. Let $r\ge1$ be such that no $\Phi_X\ne0$ depends on links of two slabs at cyclic distance $\ge r$. Put
\begin{equation}\label{dz:eq:avert}
\alpha^{\mathrm s}_m=\sup_{b}\ \sum_{b'\ne b\ \text{in the slab of }b}C_{bb'}\,e^{m\,d(b,b')}\ \le\ \alpha_m(\Phi),
\end{equation}
$C_{bb'}$ the influences of Lemma~\ref{w:lem:dobcov}. There is no condition on other links, nor on influences between slabs.

\begin{theorem}[Area law from Dobrushin uniqueness in slabs]\label{dz:thm:slab}
Let $S=\sum\Phi_X$ on a torus with sides $L_\mu$ be bounded and invariant under closed shifts, of extent $r$ in direction $0$, and $\alpha^{\mathrm s}_m\le\alpha<1$, $m>0$. Let $C$ be an $R\times T$ rectangle in a $(0,i)$-plane, $T$ in direction $0$, $R\le\frac12L_i$, and $T,r\le\frac12L_0$ (for $r=1$ only $T\le L_0$).
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item For every irreducible $R'$ with $N$-ality $n\not\equiv0$, with $g=\min\{1,\frac2{1-\alpha}e^{-mR}\}$,
\begin{equation}\label{dz:eq:area}
|\langle W_{R'}(C)\rangle|\ \le\ g^{\lceil T/r\rceil}\ \le\ \exp\Big\{-\frac mr\,RT+\frac Tr\log\frac2{1-\alpha}\Big\}.
\end{equation}
The same bound holds for the conditional expectation given all links outside the slabs $\tau_0,\tau_0+r,\dots$ that $C$ crosses.
\item For almost every $V$, $|\mathcal G_V(nC)|\le g^{\lceil T/r\rceil}$.
\item \emph{General currents.} For a boundary $j$ and a slab $\tau$ let $J_\tau$ be the links of $\operatorname{supp}j$ in $\tau$, and $g_\tau(j)$ the minimum of $1$ and of $\frac{2|A|}{1-\alpha}e^{-m\,d(A,J_\tau\setminus A)}$ over the nonempty $A\subset J_\tau$ with $\sum_{l\in A}j(l)\not\equiv0$. Then $|\mathcal G_V(j)|\le\prod_\tau g_\tau(j)$ for almost every $V$, the product over any set of slabs at pairwise cyclic distance $\ge r$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Conditioning.} Choose slabs at pairwise distance $\ge r$ and fix all links outside them. No term contains links of two chosen slabs, so these are conditionally independent. The conditional law $\nu$ of one slab has influences bounded by $\alpha^{\mathrm s}_m$ for every value of the fixed links. Let $t=1$ on the links of the slab and $0$ elsewhere. A plaquette contains no link of the slab or two with opposite orientation, so $\delta t=0$, and $\nu$ is invariant under $U_b\mapsto zU_b$ for all $b$ in the slab.

\emph{One slab.} Let $u$ be a value of the links of $B$, and $A$ disjoint from $B$ in the slab. The laws $\nu(\cdot|u)$, $\nu(\cdot|u')$ have the same conditional laws outside $B$ and arbitrary ones on $B$. By the comparison theorem, $|\nu(f|u)-\nu(f|u')|\le\sum_{a\in A}\delta_a(f)\sum_{b\in B}D_{ab}$ for real $f$ on $A$, hence
\begin{equation}\label{dz:eq:cond}
|\nu(f|u)-\nu(f)|\le2\|f\|_\infty\frac{|A|\,e^{-m\,d(A,B)}}{1-\alpha}.
\end{equation}

(i) Let $U_\tau,U'_\tau$ be the two links of $C$ in slab $\tau$, at distance $R$. Write $W=\frac1d\Tr(B_0M_0)$, $M_{\tau-1}=\mathcal K_\tau M_\tau$, $\mathcal K_\tau M=R'(U'_\tau)MR'(U_\tau)^{-1}$, with $B_0,M_T$ the unitary matrices of the two horizontal sides and $d=\dim R'$. In the Hilbert--Schmidt norm $\|\mathcal K_\tau\|=1$. By invariance $\nu(R'(U'))=z^n\nu(R'(U'))=0$. By \eqref{dz:eq:cond} for $f=\Re\langle\xi,R'(U')\eta\rangle$ with unit vectors, $\|\nu(R'(U')|U=u)\|_{\mathrm{op}}\le\frac2{1-\alpha}e^{-mR}$ for every $u$. So $\|\nu(\mathcal K_\tau)\|\le g$ for the chosen slabs. By independence the conditional expectation of $W$ is at most $\frac1d\|B_0\|_{\mathrm{HS}}\|M_T\|_{\mathrm{HS}}g^{\#}=g^{\#}$. If $T\le\frac12L_0$, the slabs $\tau_0,\tau_0+r,\dots$ give $\#=\lceil T/r\rceil$.

(ii), (iii) Apply this to $P_V$, whose influences are bounded by the same numbers, for every $V$ with $S(\,\cdot\,V)$ defined. For (iii), $z^{\langle\omega,j\rangle}=\chi_A\chi_{J_\tau\setminus A}$ in the slab, $\nu(\chi_A)=0$ by invariance, and \eqref{dz:eq:cond} for $\Re(e^{i\theta}\chi_A)$ bounds $\nu(\chi_A\,|\,\omega_{J_\tau\setminus A})$.
\end{proof}

\begin{corollary}[The Wilson action]\label{dz:cor:wilson}
For every $N\ge2$, every $0<\beta<\operatorname{artanh}\frac16=0.168\ldots$, every torus and every $0\le m<\log\frac1{6\tanh\beta}$, \eqref{dz:eq:area} holds with $r=1$ and $\alpha=6e^m\tanh\beta$. So the string tension is at least $\log\frac1{6\tanh\beta}$ in lattice units, for all $n\not\equiv0$.
\end{corollary}
\begin{proof}
Given all other links, a $0$-link shares a plaquette with six others of its slab, all at distance $1$, one plaquette each. By Lemma~\ref{w:lem:mixed}(i) and Remark~\ref{w:rem:mixed}(a), $C_{bb'}\le\tanh\beta$. For the tension let $R,T\to\infty$, then $m\uparrow\log\frac1{6\tanh\beta}$.
\end{proof}

\begin{remark}[What is new and what is not]\label{dz:rem:new}
The mechanism, $d$-dimensional gauge theory conditioned to $(d-1)$-dimensional spin models with exponential decay, is that of Durhuus and Fr\"ohlich \cite{DF80}; see also \cite{Cha21,CNS25}. Larger explicit ranges of $\beta$ are in Theorem~\ref{ua:main}. Corollary~\ref{dz:cor:wilson} is a strong-coupling result and is not claimed to improve on the literature, in particular not on \cite{CNS25} for large $N$. Compared with this paper: Theorem~\ref{w:thm:area} has $\beta\le3\times10^{-5}$; Proposition~\ref{prop:blockarea} has finite range in all directions, a slab thickness $N_0$ and rate $\frac{\log2}{2(2N_0+R_0+1)}$ per slab. \emph{Sharpness:} with $m$ fixed, the rate $m/r$ in \eqref{dz:eq:area} has the right order in $r$: for the action of Theorem~\ref{dz:thm:no}(iii), $r=R$, and an $R\times R$ loop has expectation at least $c\,e^{-mR}R^{-4}$, against the upper bound $\frac2{1-\alpha}e^{-mR}$.
\end{remark}

\paragraph{4. Interactions with tails: the weakest hypotheses found.}
\begin{theorem}[A finite filling norm is enough]\label{dz:thm:fill}
Let $S$ be bounded and invariant under closed shifts, $\kappa>0$, $\delta_\kappa(1+e^{\delta_\kappa})=\kappa$. Suppose, in the norm \eqref{ce:eq:norm},
\[
\delta(\kappa,0)\le\rho<\delta_\kappa,\qquad\delta(\kappa,\lambda)\le A<\infty\quad\text{for some }\lambda>0,\ A\ge\delta_\kappa .
\]
Then for every $1$-chain $j$, almost every $V$ and every torus,
\[
|\mathcal G_V(j)|\le e^{\kappa|j|-\theta\lambda\,\mathsf a_{\mathbb T}(j)},\qquad\theta=\frac{\log(\delta_\kappa/\rho)}{\log(A/\rho)}\in(0,1].
\]
\end{theorem}
\begin{proof}
By H\"older's inequality for fixed $l$, as in Theorem~\ref{in:thm:interp}(i), $\delta(\kappa,\theta\lambda)\le\delta(\kappa,0)^{1-\theta}\delta(\kappa,\lambda)^\theta\le\rho^{1-\theta}A^\theta=\delta_\kappa$. Apply Theorem~\ref{mc:thm:bound}(i).
\end{proof}
\noindent So smallness is needed without the filling weight only; with it, finiteness suffices. A filling weight cannot be avoided:
\begin{proposition}[Necessity for ferromagnetic actions]\label{dz:prop:nec}
Let $G=\Z_2$ and $S=-\sum_jK_j\omega(j)$, $K_j\ge0$. If $|\mathcal G_V(j)|\le e^{c_1|j|-c_2\mathsf a_{\mathbb T}(j)}$ for all $j$, then $\tanh K_j\le e^{c_1|j|-c_2\mathsf a_{\mathbb T}(j)}$ for all $j$.
\end{proposition}
\begin{proof}
$|\mathcal G_V(j)|=\langle\omega(j)\rangle\ge\tanh K_j$ by the Griffiths inequalities \cite{Gin70}.
\end{proof}

\paragraph{5. \textup{(O4)}, independently of \textup{(O3)}.}
For $S=\sum_X\Phi_X$ let $Z_Y(J)$ be as in Theorem~\ref{w:thm:freeMob} (or with declared hulls, Proposition~\ref{w:prop:freeMobH}), with $\exp(-\sum_{X\subseteq L(Y)}\Phi_X)$ in place of the Wilson factor, and $\Phi_{\mathrm{fr}}$ its M\"obius transform.
\begin{theorem}[Central covariance of the free-boundary activities]\label{dz:thm:O4}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item If every $\Phi_X$ satisfies \textup{(Z)}, then \hlink{w:hyp:P2}{(P2)} holds for $\Phi_{\mathrm{fr}}$ and all homogeneous source data: if $\delta m=0$ on the plaquettes of $R(X)$, then $\Phi_{\mathrm{fr}}(X;(z^{q_i(m)}J_i))=\Phi_{\mathrm{fr}}(X;J)$. It is an identity, for every $J$ in the domain, volume, blocking scale and coupling, without any bound on $\Phi$. In particular it does not depend on $\alpha_m$.
\item \emph{Charge selection.} For one source $F=W_{R'}(C)$ with $n\not\equiv0$: $\partial_J\Phi_{\mathrm{fr}}(X;0)=0$ unless $nC=\partial c$ for a chain $c$ of plaquettes of $R(X)$.
\item \emph{\textup{(Z)} can always be arranged.} If every $\Phi_X$ is gauge invariant and $\operatorname{diam}X$ is less than the torus sides minus $2$, replace $X$ by the set of links of its bounding box $\hat X$. Then \textup{(Z)} holds, $S$ does not change, and $\alpha_m$ becomes at most $\sup_b\frac12\sum_{X:\,b\in\hat X}4(\operatorname{diam}X+2)^4\,\delta(\Phi_X)e^{m(\operatorname{diam}X+1)}$.
\item \emph{Without \textup{(Z)} it can fail,} even if every $\Phi_X$ is gauge invariant and invariant under closed shifts of the torus.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Let $Y\subseteq X$. $U_l\mapsto z^{m_l}U_l$ on $L(Y)$ preserves Haar measure. If $X'\subseteq L(Y)$, the plaquettes of $K_{X'}$ lie in $R(X)$, so $\delta m=0$ on $K_{X'}$ and $\Phi_{X'}$ is unchanged. $F_i$ gets the factor $z^{q_i(m)}$. So $Z_Y(z^qJ)=Z_Y(J)$ for every $Y\subseteq X$. (ii) If $nC$ is not a boundary in the complex of $R(X)$, Lemma~\ref{mc:lem:dual} gives $m$ with $\delta m=0$ there and $q(m)\ne0$. By (i), $z^{q}\,\partial_J\Phi_{\mathrm{fr}}(X;0)=\partial_J\Phi_{\mathrm{fr}}(X;0)$. (iii) On a box, closed cochains are coboundaries $\delta g$, and shifting by $\delta g$ is a gauge transformation.

(iv) Let $N=2$, and let $C$ be a loop that runs once around a planar ring of eight blocks, through their interiors. Let $S=-\varepsilon w(C)$ with $X=C$ and $F=w(C)$ as source. The ring $X_0$ is the smallest set of blocks containing $C$, so $\Phi_{\mathrm{fr}}(X_0;J)=\log I(\varepsilon+J)$, $I(x)=\int e^{xw}d\Haar$. There is $m$ with $\delta m=0$ on the ring and $q(m)=1$. But $I(\varepsilon+J)\ne I(\varepsilon-J)$ for $\varepsilon,J>0$, since $I$ is even and increasing on $x>0$.
\end{proof}

\begin{proposition}[What the free-boundary bound would give]\label{dz:prop:TD}
Suppose \eqref{rt:eq:TDSDc} holds for the free-boundary activities of $S$, satisfying \textup{(Z)}, with constants $a_0,b,r,K$ on blocks of side $\ell$. Then for planar simple $C$, $n\not\equiv0$, with $n_C\le16|C|$ blocks meeting $C$ and $p_\ell=6\ell^2(\ell+1)^2$,
\[
|\langle W_{R'}(C)\rangle|\le\frac{a_0}r\,K^{2n_C}e^{b\,n_C}\,e^{-bA'/p_\ell}.
\]
So there are no $a_0,b,r,K,\ell$, depending only on $(N,m,\alpha)$, with which \eqref{rt:eq:TDSDc} holds for all interactions with \textup{(Z)} and $\alpha_m\le\alpha$.
\end{proposition}
\begin{proof}
$\langle W\rangle=\partial_J\log Z(0)=\sum_X\partial_J\Phi_{\mathrm{fr}}(X;0)$. By Theorem~\ref{dz:thm:O4}(ii) and Proposition~\ref{mc:prop:fill}(ii) only $X$ with at least $A'$ plaquettes contribute, so $|X|\ge A'/p_\ell$ and $|X\setminus N_S|\ge A'/p_\ell-n_C$. Cauchy's estimate on $|J|\le rK^{-n_C}$ gives the bound. Theorem~\ref{dz:thm:no}(i) contradicts it for large squares.
\end{proof}

\paragraph{6. Constants, dependencies and status.}
\begin{center}\small
\begin{tabular}{@{}p{0.16\textwidth}p{0.42\textwidth}p{0.34\textwidth}@{}}
\hline
Constant & Value and dependence & Uniform in\\
\hline
$c_2$ in \eqref{dz:eq:area} & $m/r$; $m,r$ properties of $S$ & volume, $V$, $N$, representation, multiplicity\\
$c_1$ in \eqref{dz:eq:area} & $\frac1{2r}\log\frac2{1-\alpha}$ per link of $C$ & the same\\
Wilson & $r=1$, $\alpha=6e^m\tanh\beta$ & as above; not in $\beta$ (needs $\beta<0.168$)\\
$\theta\lambda$, $\kappa$ (Thm~\ref{dz:thm:fill}) & function of $\rho,A,\kappa,\lambda$ & the same\\
Blocking depth & $r,m,\rho,A$ for $S_k$ are \emph{not known}, for any large $\beta$ & no statement\\
\textup{(P2)}, Thm~\ref{dz:thm:O4} & no constant & everything, given \textup{(Z)}\\
\hline
\end{tabular}

\medskip
\begin{tabular}{@{}p{0.30\textwidth}p{0.38\textwidth}p{0.24\textwidth}@{}}
\hline
Statement & Uses & Status\\
\hline
\ref{ce:thm:exit} (Centre exit) & \ref{ce:thm:area}, \ref{ce:cor:bd}, \ref{ce:lem:shift} & implication PROVED, $(\mathrm X_{\mathrm c})$ OPEN\\
\ref{ce:cor:O3}, both halves & \ref{ul:lem:rooted}, \ref{ul:thm:transfer}, \eqref{ce:eq:T}, \textup{(Z)} & PROVED for small $\|\Phi\|_\kappa$\\
\ref{ob:thm:exit}, clustering half & \ref{w:lem:dobcov}, \ref{w:thm:P1clus} & PROVED for $\alpha_m<1$\\
Area half for all $\alpha_m\le\alpha<1$, uniform constants & \ref{dz:thm:no} & DISPROVED\\
Area half, extent $r$ in one direction & \ref{w:lem:dobcov} (comparison), closed shifts & PROVED (rectangles)\\
The same for every boundary $j$, cost $\mathsf a_{\mathbb T}(j)$ & \ref{pk:thm:decay}, if $\sigma_0<1$; else only \ref{dz:thm:slab}(iii) & PROVED if $\sigma_0<1$; else OPEN\\
Area half, finite filling norm & \ref{mc:thm:bound}(i) & PROVED implication\\
\textup{(TD-SD$_{\mathrm c}$)} for all $\alpha_m\le\alpha$, uniform & \ref{dz:prop:TD}, \ref{dz:thm:no} & DISPROVED\\
\textup{(L-exp$'$)} from \textup{(H$_\gamma$)}, \textup{(P2$^{\mathrm{loc}}$)} alone & \ref{dz:rem:rel}(d) & DISPROVED\\
\textup{(P2)}, free-boundary activities, \textup{(Z)} & Haar invariance only & PROVED, without \textup{(O3)}\\
\textup{(P2)}, the same, without \textup{(Z)} & \ref{dz:thm:O4}(iv) & DISPROVED\\
Hypotheses of \ref{dz:thm:slab} or \ref{dz:thm:fill} for $S_{k(\beta)}$, $\beta\to\infty$ & & OPEN\\
\hline
\end{tabular}
\end{center}
\noindent Nothing here gives \textup{(O2)}, \hlink{w:hyp:P1}{(P1$'$)} on the trajectory, a mass gap, or control of neutral observables from charged ones.

\subsection{Thick slabs of the Wilson action}\label{ts:sec}
Notation of \S\ref{dz:sec}. The Wilson action couples only neighbouring time layers, so the slab argument of Theorem~\ref{dz:thm:slab} can be used at every $\beta$ with slabs of $n$ layers. No blocked action, no polymer expansion between slabs and no $(\mathrm{SF}_\zeta)$ occur.

\paragraph{1. The one-slab criterion.}
Fix $n\ge1$. The \emph{slices} are the times in $n\Z$. A slice field $\xi$ is the configuration of all spatial links of one slice. Given the slices, $\nu_{\xi,\xi'}$ is the law of the links strictly between two consecutive ones. $A_x$ is the product of the $n$ time links above $x$. For an irreducible $R'$ of $N$-ality $q\not\equiv0$ and sites $x,y$ let
\[
\mathcal K_{xy}M=R'(A_y)\,M\,R'(A_x)^{-1},\qquad g_{xy}(\xi,\xi')=\big\|\nu_{\xi,\xi'}(\mathcal K_{xy})\big\|\le1,
\]
the operator norm on matrices with the Hilbert--Schmidt norm. The criterion is
\[
(\mathrm{TS}_n)\qquad g_{xy}(\xi,\xi')\le C e^{-m|x-y|}\quad\text{for all }\xi,\xi'\text{ and }x\ne y,
\]
with $m>0$ and $C$ independent of the spatial torus, $|x-y|$ the torus distance.

\begin{theorem}[Reduction to one slab]\label{ts:thm:one}
For $G=SU(N)$ and every $\beta\ge0$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item Given the slice fields, different slabs are independent. \emph{For every} $\xi,\xi'$ one has $\nu_{\xi,\xi'}(R'(A_x))=0$; more generally every bounded $F$ with $F(zU)=z^qF(U)$, $q\not\equiv0$, for the shift of one time layer has mean $0$.
\item $(\mathrm{TS}_n)$ implies, for $R\times T$ rectangles with $R\le\frac12L_i$ and $T\le L_0$, $n|L_0$,
\[
|\langle W_{R'}(C)\rangle|\le\big(\min\{1,Ce^{-mR}\}\big)^{\lfloor T/n\rfloor},
\]
so a string tension of at least $m/n$ in lattice units.
\item $(\mathrm{TS}_n)$ with $(C,m)$ implies $(\mathrm{TS}_{kn})$ with $(C^k,km)$ for every $k\ge1$.
\item $(\mathrm{TS}_n)$ implies that the theory with $n$ periodic time layers, at the same $\beta$, confines: $|\langle\frac1{d}\Tr R'(P_x)\,\overline{\frac1{d}\Tr R'(P_y)}\rangle_{n}|\le Ce^{-m|x-y|}$, $P_x$ the Polyakov loop.
\item \emph{Averaged form.} If $\mathbb E\prod_{j=1}^Kg_{xy}(\xi_{j-1},\xi_j)\le(Ce^{-mR})^K$ for $|x-y|=R$ and all $K$ with $Kn\le L_0$, the conclusion of (ii) holds. This is weaker than $(\mathrm{TS}_n)$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) A plaquette lies in one closed slab, and spatial plaquettes on slices are fixed. The shift of all time links of one layer by $z$ has $\delta t=0$. It does not touch any spatial link, so it fixes $\xi,\xi'$ and preserves $\nu_{\xi,\xi'}$. (ii), (v) Choose the slices so that the lower side of $C$ lies on one. Condition on all slices and on the last, incomplete slab. As in the proof of Theorem~\ref{dz:thm:slab}(i), $W=\frac1d\Tr(B_0\,\mathcal K^{(1)}\cdots\mathcal K^{(K)}M)$ with unitary $B_0,M$, $K=\lfloor T/n\rfloor$, and the $\mathcal K^{(j)}$ are independent. So $|\mathbb E(W|\text{slices})|\le\prod_jg_{xy}(\xi_{j-1},\xi_j)$. (iii) Condition on the $k-1$ interior slices of the thick slab: $\mathcal K_{xy}$ is the product of $k$ independent ones. (iv) Condition on one slice $\xi$ of the periodic theory. What is left is one slab with both faces equal to $\xi$. $\Tr R'(A_y)\overline{\Tr R'(A_x)}$ is the trace of $\mathcal K_{xy}$ on a space of dimension $d^2$, so its mean is at most $d^2g_{xy}(\xi,\xi)$.
\end{proof}

\begin{corollary}[Where the uniform criterion must fail]\label{ts:cor:fail}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item For every $n$ there is $\beta_{\mathrm d}(n)<\infty$ such that $(\mathrm{TS}_n)$ is false for $\beta>\beta_{\mathrm d}(n)$ and the fundamental representation. So along $\beta\to\infty$ the thickness must tend to infinity: it has to exceed the inverse deconfinement temperature. \emph{(With the theorem of Borgs and Seiler \cite{BS83} as cited input.)}
\item For $G=U(1)$ and large $\beta$ the analogue of $(\mathrm{TS}_n)$ fails for \emph{every} $n$. So a proof for $SU(N)$ must use the group. \emph{(With \cite{Guth80,FS82} as cited input.)}
\end{enumerate}
\end{corollary}
\begin{proof}
(i) \cite{BS83} gives, for fixed $n$ and large $\beta$ in three space dimensions, a Polyakov loop correlation that does not tend to $0$. This contradicts Theorem~\ref{ts:thm:one}(iv). (ii) By Theorem~\ref{ts:thm:one}(ii) it would give an area law.
\end{proof}
\noindent The failure is not a violation of centre selection: by (i) of the theorem no slice field can pin a single charge. It is long-range order between two charges.

\paragraph{2. The proposed bound on charged sources.}
Let a reference measure $\mathbb E_0$ have independent slabs, $F_j$ bounded functions of slab $j$, $\frac{d\nu}{d\nu_0}\propto e^{-\sum_\gamma\Psi_\gamma}$, $\rho_\gamma=e^{-\Psi_\gamma}-1$, and
\[
(\mathrm{KP})\quad\sup_s\sum_{\gamma\ni s}|\rho_\gamma|e^{a|\gamma|+\kappa\operatorname{span}\gamma}\le\epsilon,\qquad
(\mathrm{CS}')\quad\frac1K\Big|\log\frac{\mathbb E\prod_je^{J_jF_j}}{\mathbb E_0\prod_je^{J_jF_j}}\Big|\le C_{\mathrm{cl}}\epsilon .
\]
Here $|\gamma|$ is the number of links in the support, and $\operatorname{span}$ the number of slab gaps.
\begin{proposition}[Neutral polymers with \textup{(KP)} are not enough]\label{ts:prop:CS}
There are models with polymers that are neutral in every slab, with \textup{(KP)} for any given $a,\kappa$ and $0<\epsilon\le1$, and with \textup{(CS$'$)} for all real $J$, with $\Re F_j$ in the exponents, any number of slabs and $C_{\mathrm{cl}}=1$, such that
\[
\mathbb E_0\prod_{j=1}^KF_j=0,\qquad\Big|\mathbb E\prod_{j=1}^KF_j\Big|\ \ge\ \tfrac1{12}\,\epsilon\,e^{-(2a+\kappa)K}\quad\text{for every separation }R\text{ of the charges.}
\]
So \textup{(KP)} and \textup{(CS$'$)} do not imply a bound $C^Ke^{-(\kappa_0R-C_{\mathrm{cl}}\epsilon)K}$ with constants independent of $R$ and $K$. The ratio form of the bound for the charged expectations themselves is false or undefined, since its reference value is $0$.
\end{proposition}
\begin{proof}
Let $\omega_{x,j}\in\Z_N$ be independent and uniform, $F_j=z^{\omega_{x,j}-\omega_{y,j}}$, $|x-y|=R$, and one polymer $\Psi=-\varepsilon\Re\prod_{j=1}^KF_j$ with $\varepsilon=\frac12\epsilon e^{-(2a+\kappa)K}$. It is invariant under the shift of every single slab. $|\gamma|=2K$, $\operatorname{span}\gamma\le K$ and $|\rho|\le2\varepsilon$ give \textup{(KP)}. The ratio in \textup{(CS$'$)} is $\mathbb E_J[e^{-\Psi}]/\mathbb E_0[e^{-\Psi}]\in[e^{-2\varepsilon},e^{2\varepsilon}]$, $\mathbb E_J$ the probability measure tilted by the positive weight $\prod e^{J_j\Re F_j}$. As in Theorem~\ref{dz:thm:no}(i), with $v\ge\frac12$, $\Re\mathbb E\prod F_j\ge\frac12\varepsilon e^{-2\varepsilon}\ge\frac1{12}\epsilon e^{-(2a+\kappa)K}$, since $2\varepsilon\le1$ and $\frac14e^{-1}>\frac1{12}$.
\end{proof}
\noindent The weight must see the filling: with $|\gamma|$ replaced by the number of plaquettes needed to fill $\gamma$, the example obeys the bound, and Theorem~\ref{dz:thm:fill} is a statement of that kind. For the Wilson action itself the question does not arise: by Theorem~\ref{ts:thm:one}(i) there are no polymers between slabs, and the error is $0$.

\paragraph{2a. What can be proved: a charged spanning estimate.}
Let the reference measure be a product over links, Haar or uniform. Let $x,y$ be at distance $R$, $f$ with $|f|\le1$ and $f(zU)=z^qf(U)$, $q\not\equiv0$, and $F_j=f(U_{x,j})\overline{f(U_{y,j})}$ in slab $j=1,\dots,K$; one link per site and slab. $\Psi_\gamma$ is real, depends on the links of $\operatorname{supp}\gamma$ and is invariant under the shift of each single slab. The \emph{charged span} is
\[
\operatorname{sp}(\gamma)=\sum_j\operatorname{diam}\big(\operatorname{supp}\gamma\cap S_j\big),\qquad
\delta(\kappa,\lambda)=\sup_l\sum_{\gamma\ni l}\|\Psi_\gamma\|_\infty e^{\kappa|\gamma|+\lambda\operatorname{sp}(\gamma)} .
\]
It adds the transverse sizes in all slabs. It is not the number of slab gaps.
\begin{theorem}[Charged spanning]\label{ts:thm:span}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \emph{Selection, slab by slab.} If in some slab the inserted charge is not $0$, the expectation is $0$, even if the total charge $Q$ is $0$.
\item \emph{Spanning.} For a finite family $\Gamma$ of polymers, $\mathbb E_0\big[\prod_jF_j\prod_{\gamma\in\Gamma}(e^{-\Psi_\gamma}-1)\big]=0$ unless $\sum_{\gamma\in\Gamma}\operatorname{sp}(\gamma)\ge RK$.
\item \emph{Decay.} If $\kappa\ge\delta(1+e^\delta)$, $\delta=\delta(\kappa,\lambda)$, $\lambda\ge0$, then for all $K$, $R$ and volumes
\[
\Big|\mathbb E\prod_{j=1}^KF_j\Big|\ \le\ e^{2\kappa K-\lambda RK}.
\]
\item \emph{Source bound.} With $\delta_0=\delta(0,0)$, for all real $J_j$ and without any smallness,
\[
\big|\log\mathcal Z_g(J)-\log\mathcal Z_0(J)\big|\le4\,\delta_0K,\qquad\mathcal Z(J)=\mathbb E\,e^{\sum_jJ_j\Re F_j}.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Shift that slab. (ii) Fix $j$. Let $c$ be the set of links of $S_j$ that are joined to $(x,j)$ by a chain of sets $\operatorname{supp}\gamma\cap S_j$, $\gamma\in\Gamma$, consecutive ones sharing a link. Shift the links of $c$ only. Each trace $\operatorname{supp}\gamma\cap S_j$ lies in $c$ or is disjoint from it. $\Psi_\gamma$ depends on no other link of $S_j$, so the shift acts on it as the shift of the whole slab or not at all, and it does not change. If $(y,j)\notin c$, then $F_j$ is multiplied by $z^q\ne1$ and the expectation is $0$. If $(y,j)\in c$, the triangle inequality along the chain gives $\sum_\gamma\operatorname{diam}(\operatorname{supp}\gamma\cap S_j)\ge R$. Sum over $j$. (iii) This is the proof of Theorem~\ref{mc:thm:bound}(i), with root the $2K$ links of the $F_j$, supports $\operatorname{supp}\gamma$ in place of $\operatorname{supp}i$, $\operatorname{sp}(\gamma)$ in place of $\mathsf a(i)$, and (ii) in place of its filling step. (iv) Let $V'$ be the sum of the $\Psi_\gamma$ that contain none of the $2K$ source links. $\|V-V'\|_\infty\le2K\delta_0$. The variables of $V'$ are independent of the source, so $\mathbb E_0[e^{-V'}e^{\sum J_j\Re F_j}]=\mathbb E_0[e^{-V'}]\,\mathcal Z_0(J)$. Replacing $V$ by $V'$ costs at most $2K\delta_0$ in each of the logarithms of numerator and denominator.
\end{proof}
\begin{remark}\label{ts:rem:span}
\textup{(a)} The inequality is a \emph{lower} bound on the size of the surviving terms. Terms that do not span vanish exactly; there is nothing left to estimate for them. The decay comes from the weight $\lambda$, which has to be proved for the interaction at hand.
\textup{(b)} (iv) is the bound on the generating functions. It holds in the example of Proposition~\ref{ts:prop:CS} too, where there is no decay. So (iii) does not follow from (iv).
\textup{(c)} In that example $\operatorname{sp}(\gamma)=RK$, and the weight $e^{\lambda RK}$ is what \textup{(KP)} lacks.
\textup{(d)} \emph{Not proved:} the same for a reference measure that is correlated inside the slabs and only known to decay between two sets. A term with $k$ polymers then leaves $k+1$ gaps, and two-set decay controls the largest one only, at least $(R-\sum\operatorname{diam})/(k+1)$. The resulting bound is not exponential in $R$ with a fixed rate. A decay that adds up over all gaps would be enough. For a reference that is Gibbs for bounded terms neutral in each slab this is settled in \S\ref{pk:sec}.
\textup{(e)} For the Wilson action at large $\beta$ with Haar reference, $\delta(\kappa,\lambda)$ is not small. The weighted bound for a suitable effective interaction is OPEN; it is the missing input.
\end{remark}

\paragraph{3. A numerical test of ``all slice fields''.}
NUMERICAL. $SU(2)$, $\beta=2.3$, spatial $L^3$, $P_x=A_x$ as a unit vector in $\R^4$. $M_2=\langle|L^{-3}\sum_xA_x|^2\rangle$ tends to a constant if the charges order and falls like $L^{-3}$ if they decay. \emph{Cold} slices are $\xi=\xi'=1$. \emph{Typical} slices are two slices at distance $n$ of an equilibrium $L^3\times\max(L,n+2)$ lattice; there two replicas with the same slices are compared, $Q_2=\langle(L^{-3}\sum_xA_x\cdot A'_x)^2\rangle$.
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}
\hline
Slices, $n$ & $L=8$ & $L=12$ & $L=16$ & reading\\
\hline
cold, 4 & $0.1225$ & $0.1017$ & & ordered\\
cold, 6 & $0.0285$ & $0.0170$ & $0.0114$ & slow decrease, undecided\\
cold, 8 & $0.0065$ & $0.0020$ & $0.0009$ & decays\\
cold, 10 & $0.0028$ & $0.0008$ & $0.0003$ & decays\\
typical, 2 ($Q_2$) & $0.0196$ & $0.0093$ & & undecided\\
typical, 4 ($Q_2$) & $0.00081$ & $0.00023$ & & decays\\
\hline
\end{tabular}
\end{center}
One run each for most entries, small lattices, no error analysis for the cold runs. So at this coupling the bound for \emph{all} slice fields appears to fail at $n=4$ and to be consistent with the data at $n\ge8$, and typical slices need a smaller $n$ than cold ones. This suggests the averaged form (v). It proves nothing.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.62\textwidth}p{0.3\textwidth}@{}}
\hline
Independence of slabs; centre selection for every slice field & PROVED\\
$(\mathrm{TS}_n)$, or its averaged form, $\Rightarrow$ area law & PROVED implication\\
$(\mathrm{TS}_n)$ at fixed $n$ for large $\beta$ & DISPROVED (cited input \cite{BS83})\\
$(\mathrm{TS}_{n(\beta)})$ with some $n(\beta)\to\infty$, $SU(N)$ & OPEN\\
The averaged form at some $n(\beta)$ & OPEN\\
\textup{(KP)} and \textup{(CS$'$)} $\Rightarrow$ charged suppression & DISPROVED\\
Charged spanning; decay from the weight $e^{\lambda\operatorname{sp}}$ (product reference) & PROVED implication\\
Source bound (iv), product reference, real $J$ & PROVED\\
The weight $e^{\lambda\operatorname{sp}}$ for the Wilson theory at large $\beta$ & OPEN\\
\hline
\end{tabular}
\end{center}
\noindent Nothing here gives a mass gap or \hlink{w:hyp:P1}{(P1$'$)}.

\subsection{Correlated references: comparison with percolation}\label{pk:sec}
Checked only by the AI system that drafted it. Remark~\ref{ts:rem:span}(d) left open a reference measure that is correlated inside the slabs. If the reference is Gibbs for bounded terms that respect the centre, the question disappears: treat its terms and the polymers alike, with \emph{positive} weights. The gaps add up by themselves. The idea is that of the random-cluster representation; for plaquettes see \cite{ACCFR83,DS25}. What is used here is only an inequality, so it covers $SU(N)$ and arbitrary supports.

\paragraph{1. The comparison.}
Let $S=\sum_X\Phi_X$ be a finite sum of bounded functions of the links of finite sets $X$, with product Haar measure as reference, $\delta(\Phi_X)=\sup\Phi_X-\inf\Phi_X$ and
\begin{equation}\label{pk:eq:p}
p_X=1-e^{-\delta(\Phi_X)}\ \le\ \delta(\Phi_X).
\end{equation}
$\mathbb P_p$ is the law of a random family $\Gamma$ that contains each $X$ independently with probability $p_X$. $K_X$ and \textup{(Z)} are as in \S\ref{ce:sec}, and $K_\Gamma=\bigcup_{X\in\Gamma}K_X$.
\begin{theorem}[Percolation bound]\label{pk:thm:dom}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item There is a probability measure $\varphi$ on families, and for each $\Gamma$ a probability measure $\mathbb E_\Gamma$ with density $\propto\prod_{X\in\Gamma}\rho_X$, $\rho_X\ge0$ a function of $\Phi_X$, with $\langle F\rangle=\sum_\Gamma\varphi(\Gamma)\,\mathbb E_\Gamma F$ for all bounded $F$. $\varphi$ is stochastically dominated by $\mathbb P_p$.
\item \emph{Slabs.} Let $F_j=f(U_{x,j})\overline{f(U_{y,j})}$ be as in Theorem~\ref{ts:thm:span}, and let every $\Phi_X$ be invariant under the shift of each slab. Then
\[
\Big|\Big\langle\prod_{j=1}^KF_j\Big\rangle\Big|\ \le\ \mathbb P_p\big(\text{for every }j,\ x\text{ and }y\text{ are joined in slab }j\text{ by the traces }X\cap S_j,\ X\in\Gamma\big).
\]
\item \emph{Currents.} Let every $\Phi_X$ satisfy \textup{(Z)}. For almost every $V$ and every $1$-chain $j$ on the torus, and for loops with $j=n_RC$,
\[
|\mathcal G_V(j)|\ \le\ \mathbb P_p\big(j=\partial c\text{ for a }\Z_N\text{-chain }c\text{ of plaquettes of }K_\Gamma\big),\qquad|\langle W_R(C)\rangle|\ \le\ \text{the same}.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Put $\rho_X=e^{\sup\Phi_X-\Phi_X}-1\ge0$. Then $e^{-S}$ is a constant times $\prod(1+\rho_X)=\sum_\Gamma\prod_{X\in\Gamma}\rho_X$. Let $w(\Gamma)=\int\prod_{\Gamma}\rho_X\,d\Haar$ and $\varphi=w/\sum w$. For $X\notin\Gamma$ the conditional probability of $X$, given that the others form $\Gamma$, is
\[
\frac{\int\rho_X\prod_\Gamma\rho}{\int(1+\rho_X)\prod_\Gamma\rho}\ \le\ \sup\frac{\rho_X}{1+\rho_X}=1-e^{-\delta(\Phi_X)}=p_X .
\]
Revealing the sets one at a time gives a coupling with $\mathbb P_p$ in which $\Gamma$ is contained in the independent family. (ii) If $x$ and $y$ are not joined in slab $j$, shift the part of the slab joined to $x$, as in the proof of Theorem~\ref{ts:thm:span}(ii). $\mathbb E_\Gamma$ is invariant and $\prod F_j$ gets the factor $z^q\ne1$, so $\mathbb E_\Gamma\prod F_j=0$. Otherwise it is at most $1$. The event is increasing. (iii) If $j$ is not a boundary in the complex of all links and the plaquettes $K_\Gamma$, Lemma~\ref{mc:lem:dual} gives $m$ with $\delta m=0$ on $K_\Gamma$ and $\langle m,j\rangle\ne0$. By \textup{(Z)} every $\rho_X$, $X\in\Gamma$, is invariant under $m$, so $\mathbb E_\Gamma W=0$. For $\mathcal G_V$ use the variables $\omega$ with interaction $\Phi_X(\omega V)$, whose oscillations are at most $\delta(\Phi_X)$.
\end{proof}

\paragraph{2. Decay.}
For $X$ with \textup{(Z)} let $\hat a(X)=\max\{\mathsf a_{\mathbb T}(\partial c):c\text{ a chain of plaquettes of }K_X\}$; for slabs use $\operatorname{sp}(X)$ instead.
\begin{theorem}[Area decay from first moments]\label{pk:thm:decay}
Suppose $\kappa,\lambda\ge0$ satisfy
\begin{equation}\label{pk:eq:cond}
\kappa\ \ge\ \sup_l\sum_{X\ni l}p_X\big(e^{\kappa(|X|-1)+\lambda\hat a(X)}-1\big).
\end{equation}
Then for \emph{every} $1$-chain $j$, almost every $V$ and every torus, $|\mathcal G_V(j)|\le e^{\kappa|j|-\lambda\mathsf a_{\mathbb T}(j)}$, and $|\langle W_R(C)\rangle|\le e^{\kappa|C|-\lambda A'}$ for simple planar $C$. With $\operatorname{sp}$ in place of $\hat a$, $|\langle\prod_{j\le K}F_j\rangle|\le e^{2\kappa K-\lambda RK}$ in Theorem~\ref{pk:thm:dom}\textup{(ii)}.

If
\begin{equation}\label{pk:eq:first}
\sigma_0:=\sup_l\sum_{X\ni l}(|X|-1)\,p_X<1\qquad\text{and}\qquad\sup_l\sum_{X\ni l}p_X\,e^{\kappa_0|X|+\lambda_0\hat a(X)}\le M<\infty
\end{equation}
for some $\kappa_0,\lambda_0>0$, then \eqref{pk:eq:cond} holds with $\kappa=\min\{\frac{\kappa_0}2,\frac{e^2\kappa_0^2(1-\sigma_0)}{16M}\}$ and $\lambda=\lambda_0\min\{1,\frac{\kappa(1-\sigma_0)}{2M}\}>0$.
\end{theorem}
\begin{proof}
Let $\mathcal C(J)$ be the sets of $\Gamma$ joined to a link set $J$ by chains of sets sharing links. If $j=\partial c$ in $K_\Gamma$, split $c$ according to the link-connected classes of $\Gamma$. The boundaries of the parts have disjoint supports, so parts that do not meet $\operatorname{supp}j$ are cycles and can be dropped. Assign each remaining plaquette to one $X\in\mathcal C(\operatorname{supp}j)$. By subadditivity $\mathsf a_{\mathbb T}(j)\le\sum_{X\in\mathcal C(\operatorname{supp}j)}\hat a(X)$. In the slab case $RK\le\sum\operatorname{sp}(X)$ over $\mathcal C$ of the $2K$ source links. By Markov's inequality it is enough that $\mathbb E_pe^{\lambda\sum_{\mathcal C(J)}\hat a(X)}\le e^{\kappa|J|}$. Use induction on the number of links of the system. Take $l\in J$ and reveal the sets $X\ni l$. Then $l$ and these sets are removed, and $J$ becomes $(J\setminus l)\cup\bigcup(X\setminus l)$ over the open ones, so the left side is at most
\[
e^{\kappa(|J|-1)}\prod_{X\ni l}\Big(1+p_X\big(e^{\lambda\hat a(X)+\kappa(|X|-1)}-1\big)\Big)\le e^{\kappa(|J|-1)}e^{\kappa}.
\]
For the last claim, $e^u-1\le u+\frac12u^2e^u$ gives $\sum p_X(e^{\kappa(|X|-1)}-1)\le\kappa\sigma_0+\frac{8M}{e^2\kappa_0^2}\kappa^2$ for $\kappa\le\frac{\kappa_0}2$, and convexity gives $\sum p_Xe^{\kappa|X|}(e^{\lambda\hat a}-1)\le\frac\lambda{\lambda_0}M$ for $\lambda\le\lambda_0$. With the stated values each error is at most $\frac12\kappa(1-\sigma_0)$.
\end{proof}

\begin{remark}[What this settles, and what it does not]\label{pk:rem:use}
\textup{(a)} \emph{\textup{(O3)}.} $\sigma_0\le2\alpha_0(\Phi)$. So half of the Dobrushin region, $\alpha_0<\frac12$, has the area law as soon as \textup{(Z)} holds and \emph{some} exponential moment of size and filling is finite. No smallness is asked of the moment. By Theorem~\ref{dz:thm:no} the filling moment cannot be dropped. This replaces the condition $\rho<\delta_\kappa$ of Theorem~\ref{dz:thm:fill} by a first moment below $1$.
\textup{(b)} For interactions of finite range the moments are finite, and the cost is $\mathsf a_{\mathbb T}(j)$ for every boundary current $j$. For $\sigma_0<1$ this settles the item left OPEN in \S\ref{dz:sec}. For $\alpha^{\mathrm s}_m<1\le\sigma_0$ it remains open.
\textup{(c)} \emph{Wilson action.} $p=1-e^{-2\beta}$ for every plaquette, and $\langle W(C)\rangle$ is at most the probability that $C$ bounds in independent plaquette percolation on $\Z^4$. Given the spatial links, one layer is bond percolation on $\Z^3$. This gives no better range of $\beta$ than Corollary~\ref{dz:cor:wilson}.
\textup{(d)} \emph{Weak coupling.} For the Wilson action $p\to1$ as $\beta\to\infty$. The bound uses only oscillations, not the group, so by itself it cannot separate $SU(N)$ from $U(1)$. It turns the weak-coupling problem into \eqref{pk:eq:first} for an effective interaction at some scale.
\textup{(e)} A reference known only through decay of correlations, with no interaction given, is not covered.
\end{remark}

\begin{proposition}[Target]\label{pk:prop:target}\emph{(Target, stated as a problem.)}
For every large $\beta$ there is a finite $k$ such that $S_k$ has, on every torus, a decomposition $\sum\Phi_X$ with \textup{(Z)} and \eqref{pk:eq:first}.
\end{proposition}
\noindent Oscillations of neutral parts can be removed first: for $\mathcal G_V$ only $\delta(\Phi_X(\,\cdot\,V))$ over $\Z_N^{\mathrm{links}}$ enters, for fixed $V$.

\begin{proposition}[A necessary test]\label{pk:prop:test}
Let $N=2$ and $S=\sum\Phi_X$ with \textup{(Z)} and $\sigma_0<1$ in \eqref{pk:eq:first}. Let $t_b$ change the sign of one link $b$. Then $\sup_V|S(t_bV)-S(V)|<\log\frac32$, and for every statistic $T$ with $T(t_bV)=-T(V)$ and every $u\ge0$
\[
\Big|\log\frac{\mathbb P(T\ge u)}{\mathbb P(T\le-u)}\Big|\ <\ \log\tfrac32=0.405\ldots
\]
whenever the probabilities are positive.
\end{proposition}
\begin{proof}
By \textup{(Z)}, $\Phi_X$ changes under $t_b$ only if $K_X$ has a plaquette containing $b$, so $|X|\ge4$. Hence $\sum p_X<\frac13$ over these $X$, and the change of $S$ is at most $\sum\delta(\Phi_X)=-\log\prod(1-p_X)\le-\log(1-\sum p_X)<\log\frac32$. The second claim: $t_b$ preserves Haar measure and exchanges the two events.
\end{proof}
\noindent NUMERICAL. $SU(2)$, exact $19$-path blocking of a Wilson simulation, $T=\frac1{12}\Tr V_b\Sigma_b$, $\Sigma_b$ the sum of the six staples. The table gives $\log\frac{\mathbb P(T\ge0.4)}{\mathbb P(T\le-0.4)}$, with jackknife errors from ten blocks, one seed each. Any $\sigma_0<1$ decomposition needs a value below $0.405$.
\begin{center}\small
\begin{tabular}{@{}lccccc@{}}
\hline
 & $\beta=2.3$ & $2.4$ & $2.5$ & $2.6$ & fine lattice\\
\hline
one step & $4.65(2)$ & $6.84(2)$ & $8.64(3)$ & $9.98(7)$ & $36^4$\\
two steps & $0.05(2)$ & $0.11(5)$ & $0.95(5)$ & $3.07(6)$ & $36^4$\\
two steps & & & $1.06(3)$ & $3.09(8)$ & $54^4$\\
\hline
\end{tabular}
\end{center}
So on these tori \eqref{pk:eq:first} fails after one step at all four couplings, and after two steps at $\beta=2.5$ and $2.6$. After two steps at $2.3$ and $2.4$ it is not excluded. That is not evidence that it holds: the test bounds one consequence from one side.

\paragraph{Status.} Theorems~\ref{pk:thm:dom} and~\ref{pk:thm:decay}: PROVED. Proposition~\ref{pk:prop:target}: OPEN. Nothing here gives a mass gap, \hlink{w:hyp:P1}{(P1$'$)} on the trajectory, or \textup{(O2)}.

\subsection{Stability of the source functions, and what it cannot give}\label{lc:sec}
Checked only by the AI system that drafted it. $\mathbb E_{0,\xi}$ is a reference measure given slice fields $\xi$, $d\nu_{g,\xi}\propto e^{-V}d\nu_{0,\xi}$, $V=\sum_\gamma\Psi_\gamma$ with real $\Psi_\gamma$, and $\mathcal Z_{g}(J)=\mathbb E_{g,\xi}e^{\sum_{j\le K}J_jF_j}$, $\mathcal Z_0$ likewise. There is one source for each slab: $F_j$ depends on a set $H_j$ of at most $s$ links of slab $j$. So the $H_j$ are pairwise disjoint. (If a link may lie in $M$ of them, replace $s$ by $Ms$ in Theorem~\ref{lc:thm:C1}(i) and $re^{\kappa s}$ by $Mre^{\kappa s}$ in (ii).) $D(J)=\log\mathcal Z_g(J)-\log\mathcal Z_0(J)$.

\paragraph{1. The estimate itself.}
\begin{theorem}[Source stability]\label{lc:thm:C1}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \emph{Correlated reference, real sources of any size.} Let $\nu_{0,\xi}$ be Gibbs for an interaction $\Phi$, with product Haar measure as a priori measure, and let $\alpha=\sup_{0\le u\le1}\alpha_0(\Phi+uV)<1$ with the oscillation norm $\alpha_0(\Phi)=\sup_b\frac12\sum_{X\ni b}(|X|-1)\delta(\Phi_X)$ of \S\ref{w:sec:dobrushin}, $\epsilon=\sup_b\sum_{\gamma\ni b}\delta(\Psi_\gamma)$. For real $F_j$ and all $J\in\R^K$
\[
|D(J)|\ \le\ \frac{s}{1-\alpha}\,\epsilon\,K .
\]
\item \emph{Complex sources, product reference.} Let $\nu_0$ be product Haar measure, $\|V\|_\kappa=\sup_l\sum_{\gamma\ni l}\|\Psi_\gamma\|_\infty e^{\kappa|\gamma|}\le\delta_*$, $r=\max_j|J_j|\,\|F_j\|_\infty$ and $\tilde\delta=\delta_*+re^{\kappa s}$ with $2\tilde\delta e^{\tilde\delta}\le\kappa$. Then $\mathcal Z_g(J)$ and $\mathcal Z_0(J)$ do not vanish, $\log Z_g(J)$ has an absolutely convergent expansion $\sum_c\phi(c;J)$ over connected clusters, and
\begin{equation}\label{lc:eq:C2}
D(J)=\sum_{c\ \text{with a source and some }\Psi_\gamma}\phi(c;J),\qquad|D(J)|\le\tfrac12\kappa s\,\frac{\|V\|_\kappa}{\delta_*}\,K .
\end{equation}
\end{enumerate}
The constants do not depend on $K$, the volume, the position of the slabs, or on $\xi$ as long as the hypotheses hold for all $\xi$ considered.
\end{theorem}
\begin{proof}
(i) Let $\mathbb E_{u}$ be Gibbs for $\Phi+uV$ and $\mathbb E_{u,J}$ the same measure with the extra density $e^{\sum J_jF_j}$. Then $D(J)=\int_0^1\big(\mathbb E_u V-\mathbb E_{u,J}V\big)du$, since both sides vanish with $V$ and have the same derivative. The two measures have the same conditional laws at links outside $\bigcup H_j$, and at the at most $sK$ links of $\bigcup H_j$ their distance is at most $1$. Let $\bar C_{bb'}=\frac12\sum_{X\ni b,b'}\delta(\Phi_X+u\Psi_X)$, $b\ne b'$, the sum over all terms of $\Phi+uV$, and $\bar D=\sum_n\bar C^n$. By Lemma~\ref{w:lem:dobcov} the influences of $\mathbb E_u$ are at most $\bar C$. The matrix $\bar C$ is \emph{symmetric}, and its rows add up to at most $\alpha$. So its columns do too, and
\begin{equation}\label{lc:eq:col}
\sum_b\bar D_{bb'}\le\frac1{1-\alpha}\quad\text{for every }b'.
\end{equation}
(For the influences themselves only the row sums are bounded by a Dobrushin condition; the bound through oscillations is what gives the columns.) The comparison theorem quoted in Lemma~\ref{w:lem:dobcov} uses the influences of $\mathbb E_u$ only, and gives
\[
|\mathbb E_u\Psi_\gamma-\mathbb E_{u,J}\Psi_\gamma|\le\sum_{b\in\gamma}\delta(\Psi_\gamma)\sum_{b'\in\bigcup H_j}\bar D_{bb'} .
\]
Summing over $\gamma$ and exchanging the finite sums, the total is at most $\sum_{b'\in\bigcup H_j}\sum_b\bar D_{bb'}\sum_{\gamma\ni b}\delta(\Psi_\gamma)\le\epsilon\,sK/(1-\alpha)$, by \eqref{lc:eq:col}.

(ii) Regard $-J_jF_j$ as one more term, with support $H_j$, next to the $\Psi_\gamma$. \emph{Norms are taken of the terms, not of the activities.} The $H_j$ are disjoint, so
\[
\sup_l\Big(\sum_{\gamma\ni l}\|\Psi_\gamma\|e^{\kappa|\gamma|}+\sum_{j:H_j\ni l}\|J_jF_j\|e^{\kappa s}\Big)\le\tilde\delta .
\]
Let $g$ run over all these terms $\Theta_g$. Each has $\|\Theta_g\|\le\tilde\delta$, so its activity $\rho_g=e^{-\Theta_g}-1$ satisfies $|\rho_g|\le\bar\rho_g:=e^{\|\Theta_g\|}-1\le\|\Theta_g\|e^{\tilde\delta}$. For a source this is the factor $re^r$, and $e^r\le e^{\tilde\delta}$. The factor $e^{\tilde\delta}$ is contained in $\mu:=\tilde\delta e^{\tilde\delta}$. As $2\mu\le\kappa$,
\begin{equation}\label{lc:eq:act}
\sum_{g\ni l}\bar\rho_g\,e^{2\mu|g|}\le\mu\qquad\text{for every link }l.
\end{equation}
Expand $\prod_g(1+\rho_g)$ and collect the terms into connected families $Y$, with $w(Y)=\mathbb E_0\prod_{g\in Y}\rho_g$ and support $|Y|\le\sum_{g\in Y}|g|$. The reference is a product, so families with disjoint supports factorize, and $Z_g(J)$ is the partition function of a gas of such polymers. Choose in $Y\ni l$ one $g_0\ni l$; the others are joined to $g_0$ by chains. By \eqref{ce:eq:T} with $z_g=\bar\rho_ge^{\mu|g|}$ and root $g_0$, allowed by \eqref{lc:eq:act},
\[
\sum_{Y\ni l}|w(Y)|e^{\mu|Y|}\le\sum_{g_0\ni l}\bar\rho_{g_0}e^{\mu|g_0|}\cdot e^{\mu|g_0|}\le\mu\le e^\mu-1 .
\]
This is \eqref{ul:eq:GK} with $\eta=0$. Lemma~\ref{ul:lem:rooted}, whose proof uses absolute values only and so covers complex activities, gives $\sum_{c\ni l}|\phi(c)|\le\mu$ for the clusters. So the series for $\log Z_g(J)$ converges absolutely on every finite torus, and $Z_g(J)=\exp\sum_c\phi(c;J)\ne0$. The same holds for $Z_g(0)$, and with $V=0$ for $\mathcal Z_0(J)$. In $D(J)$ the clusters without a source cancel against $\log Z_g(0)$, those with sources only are $\log\mathcal Z_0(J)$. The others contain a link of $\bigcup H_j$, so they add up to at most $sK\mu\le\frac12\kappa sK$. All this holds for $\tau V$ in place of $V$, $\tau$ complex, $|\tau|\le\delta_*/\|V\|_\kappa$, uniformly. $D$ is analytic in $\tau$ and vanishes at $\tau=0$. Schwarz' lemma gives the bound at $\tau=1$.
\end{proof}
\begin{remark}[Scope]\label{lc:rem:scope}
\textup{(a)} The sources in \textup{(i)} may be large; no logarithm of a complex number occurs. For complex $J$ zeros do occur: $F=\pm1$ with equal weights has $\mathbb Ee^{JF}=\cosh J=0$ at $J=\frac{i\pi}2$. For independent slabs $\mathcal Z_0(J)\ne0$ if $|J_j|\|F_j\|<\log2$.
\textup{(b)} A term may wrap around the torus and may touch many slabs. It is counted at the links it contains, so there is no extra factor for either.
\textup{(c)} If only independence of the slabs is known, with nothing about correlations inside a slab, the same argument counts whole slabs and $\epsilon$ is of the order of the transverse volume. So some decay inside the slab is needed for uniformity in the volume.
\textup{(d)} \hlink{w:hyp:P1}{(P1$'$)} allows at most two source data in a budget $rK^{-n}$. It does not give bounds linear in the number of insertions.
\end{remark}

\paragraph{2. Charge selection under conditioning.}
\begin{proposition}\label{lc:prop:defect}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item Let $T$ be a measurable bijection with $F\circ T=z^qF$, $q\not\equiv0$, and $\Delta(T)=\|T_*\nu-\nu\|$ the total mass of the difference. Then $|\nu(F)|\le\frac{\|F\|_\infty}{|1-z^q|}\Delta(T)$. (With $\|\cdot\|_{\mathrm{TV}}=\sup_A|\cdot|$ there is a factor $2$.)
\item For the Wilson action and slabs between spatial slices, $T$ the shift of one time layer: $\Delta_\xi(T)=0$ for \emph{every} slice field $\xi$. Let $F_j$ have charge $q_{j,\tau}$ under the shift $T_\tau$ of layer $\tau$, and $Q_\tau=\sum_jq_{j,\tau}$ mod $N$. If $Q_\tau\ne0$ for \emph{some} layer $\tau$, then $\mathbb E_\xi\prod_jF_j=0$, even if the total charge $\sum_\tau Q_\tau$ is $0$. If the $F_j$ live in different slabs, $Q_\tau$ is the charge of the one $F_j$ whose slab contains $\tau$.
\item If time links are frozen, $\Delta(T)$ need not be small. For $SU(2)$, one layer, spatial links $1$, and the six neighbours of $x$ frozen at $1$: $\langle\frac12\Tr U_x\rangle=I_2(6\beta)/I_1(6\beta)\to1$ as $\beta\to\infty$.
\item Invariance under the shift of all layers together is not enough for \textup{(ii)}. Let $\omega_{x,j}\in\Z_N$ be independent and uniform, $K\ge2$, and add one term. For $-\varepsilon\Re(\omega_{x,1}\overline{\omega_{y,2}})$ the functions $F_1=\overline{\omega_{x,1}}$, $F_2=\omega_{y,2}$ have total charge $0$ and $\langle F_1F_2\rangle\ne0$ for small $\varepsilon>0$. For the term $-\varepsilon\Re\prod_{j=1}^K\omega_{x,j}$, which winds around the time direction, $\langle\prod_j\overline{\omega_{x,j}}\rangle\ne0$. Neither term is invariant under the shift of one layer. In the exact blocked action such terms do not occur (Corollary~\ref{ce:cor:bd}).
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $z^q\nu(F)=\nu(F\circ T)=(T_*\nu)(F)$. (ii) Theorem~\ref{ts:thm:one}(i); $T_\tau$ multiplies the product by $z^{Q_\tau}$. (iii) The density of $a=\frac12\Tr U_x$ is proportional to $e^{6\beta a}\sqrt{1-a^2}$. (iv) For a unimodular $\chi$ of mean $0$ and the term $-\varepsilon\Re\chi$, $\langle\Re\bar\chi\rangle\ge\frac12\varepsilon e^{-2\varepsilon}$, as in Theorem~\ref{dz:thm:no}(i).
\end{proof}
\noindent Terms that are neutral in each layer can move a charge inside a layer, from $x$ to $y$; they cannot remove it. That motion is what Theorem~\ref{ts:thm:span}(ii) measures.

\paragraph{3. Weak coupling.}
Slab thickness and temporal extent have to be told apart. A \emph{slab of $n$ layers} has two boundary slices with fields $\xi,\xi'$. The \emph{periodic theory of temporal extent $n$} has one slice at time $0$ identified with time $n$. Conditioning it on the spatial links $\xi$ of that slice leaves exactly the slab with $\xi'=\xi$.

\emph{Cited input.} For $SU(N)$, a spatial torus of side $L$ in three dimensions, temporal extent $n$ and electric coupling $J_E=\beta/N$, let $G_L(x)=\langle\Tr P_x\,\overline{\Tr P_0}\rangle$, $P$ the Polyakov loop. By Borgs and Seiler \cite{BS83}, in the form of \cite[Lemmas 3.13, 3.18, Theorem 3.19]{Kno05}: $G_L(0)\ge1$, and for $k\ne0$
\begin{equation}\label{lc:eq:IR}
0\le\widehat G_L(k)\le\Big[\Big(1+\frac{2N}{J_E}\Big)^n-1\Big]\,\frac{3}{\sum_{\mu\le3}(1-\cos k_\mu)} .
\end{equation}
A proof of \eqref{lc:eq:IR} that does not use these sources is given in Theorem~\ref{ia:ir}.
\begin{lemma}\label{lc:lem:LRO}\emph{(From \eqref{lc:eq:IR}.)}
Let $I=(2\pi)^{-3}\int\frac{dk}{\sum(1-\cos k_\mu)}=0.50546\ldots$, and
\[
\beta_{\mathrm d}(n)=2N^2\Big[\Big(1+\frac1{3I}\Big)^{1/n}-1\Big]^{-1}\ \le\ 3.95\,N^2n .
\]
If $\beta>\beta_{\mathrm d}(n)$, then $\liminf_{L\to\infty}L^{-3}\sum_xG_L(x)=:c>0$.
\end{lemma}
\begin{proof}
$1\le G_L(0)=L^{-3}\sum_k\widehat G_L(k)$. The term $k=0$ is $L^{-3}\sum_xG_L(x)$. The others are at most $3[(1+\frac{2N^2}\beta)^n-1]\,L^{-3}\sum_{k\ne0}(\sum(1-\cos k_\mu))^{-1}$, and the last sum tends to $I$. The bracket is less than $\frac1{3I}$ if $\beta>\beta_{\mathrm d}(n)$. Finally $y^{1/n}-1\ge\frac{\log y}n$ and $2/\log(1+\frac1{3I})<3.95$.
\end{proof}

\begin{theorem}[Fixed thickness]\label{lc:thm:no}\emph{(\textup{(iii)}, \textup{(iv)} with the cited input \eqref{lc:eq:IR}.)}
Consider slabs of $n$ layers of the $SU(N)$ Wilson action.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item With the conditional slab measures themselves as reference, $V=0$ and $D(J)=0$ for all $J$, $\xi$, $K$.
\item With Haar measure as reference, $|D(J)|\le C\epsilon(\beta)K$ with $\epsilon(\beta)\to0$ as $\beta\to\infty$ is false.
\item Let $\beta>\beta_{\mathrm d}(n)$ be fixed. There are no $C<\infty$, $m>0$, depending on $\beta$ and $n$ in any way, such that for all spatial tori, all $\xi$ and all $x,y$
\begin{equation}\label{lc:eq:hyp}
\big|\mathbb E_{\xi,\xi}\big[(A_x)_{ab}\overline{(A_y)_{cd}}\big]\big|\le Ce^{-m|x-y|}\qquad(1\le a,b,c,d\le N),
\end{equation}
$A_x$ the product of the $n$ time links above $x$. In particular $(\mathrm{TS}_n)$ fails, so it can hold only if $n\ge\beta/(3.95N^2)$.
\item So for $\beta>\beta_{\mathrm d}(n)$ no family of reference measures $\nu_{0,\xi}$ has both properties: \textup{(A)} $|\mathbb E_{0,\xi}F|\le C_0e^{-m|x-y|}$ for the functions $F=(A_x)_{ab}\overline{(A_y)_{cd}}$, and \textup{(B)} $|\mathbb E_\xi F|\le e^{c}\,C_0e^{-m|x-y|}$ whenever \textup{(A)} holds, with a finite loss $c$; both uniformly in the torus and in $\xi$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Theorem~\ref{ts:thm:one}(i). (ii) $n=1$, $\xi=1$, $F_j=\Re\frac1N\Tr U_{x,j}U_{y,j}^{-1}$ with neighbours $x,y$, on a fixed torus. The density is $\propto\exp(-\beta\sum_{\langle uv\rangle}(1-\Re\frac1N\Tr U_uU_v^{-1}))$, whose minima are the constant fields. As $\beta\to\infty$ the measure concentrates near them, $F_j\to1$ in probability, and $\mathcal Z_g(J)\to e^{\sum J_j}$. For $J_j=1$, $D\to K(1-\log\mathbb E_0e^F)$, and $\mathbb E_0e^F<e$ since $F\le1$ is not constant.

(iii) Suppose \eqref{lc:eq:hyp}. Condition the periodic theory of extent $n$ on its slice $\xi$. Then $P_x=A_x$ in the trace, and
\[
|G_L(x)|=\Big|\Big\langle\sum_{a,c}\mathbb E_{\xi,\xi}\big[(A_x)_{aa}\overline{(A_0)_{cc}}\big]\Big\rangle\Big|\le N^2Ce^{-m|x|},
\]
uniformly in $L$. So $L^{-3}\sum_xG_L(x)\le N^2CL^{-3}\sum_xe^{-m|x|}\to0$, against Lemma~\ref{lc:lem:LRO}. The coupling is fixed throughout, so uniformity of $C,m$ in $\beta$ is not needed. $(\mathrm{TS}_n)$ for the fundamental representation gives \eqref{lc:eq:hyp}, since a matrix element of $\mathcal K_{xy}$ is at most its norm. (iv) \textup{(A)} and \textup{(B)} give \eqref{lc:eq:hyp} with $C=e^cC_0$.
\end{proof}

\paragraph{4. Consequence.} Source stability holds wherever the influences are below $1$, for all slice fields, with explicit constants. It is not the missing step. By Proposition~\ref{ts:prop:CS} it does not transfer charged decay, and for $\beta>\beta_{\mathrm d}(n)$ nothing can, uniformly in the slice fields (Theorem~\ref{lc:thm:no}(iv)). What transfers decay is a weight on the charged span or on the filling: Theorems~\ref{ts:thm:span}(iii), \ref{pk:thm:decay}. That hypothesis is not available in this paper for the Wilson theory at large $\beta$, at any thickness.

\begin{center}\small
\begin{tabular}{@{}p{0.60\textwidth}p{0.32\textwidth}@{}}
\hline
Source bound, real $J$, oscillation norm $\alpha<1$ & PROVED\\
Source bound and zero-freeness, complex $J$, $2\tilde\delta e^{\tilde\delta}\le\kappa$ & PROVED\\
The same at large $\beta$ with Haar reference and $\epsilon(\beta)\to0$ & DISPROVED\\
Layerwise charge selection, every slice field & PROVED\\
Selection from total charge or total invariance only & DISPROVED\\
Charged decay from the source bound & DISPROVED (\ref{ts:prop:CS})\\
Uniform thick-slab bound for $\beta>\beta_{\mathrm d}(n)$ & DISPROVED (cited input \eqref{lc:eq:IR})\\
Uniform or averaged thick-slab bound, $n=n(\beta)\to\infty$ & OPEN\\
\hline
\end{tabular}
\end{center}
\noindent For averaged slabs see Proposition~\ref{ia:avg}. Nothing here gives \hlink{w:hyp:P1}{(P1$'$)}, \textup{(O2)} or a mass gap.

\providecommand{\cS}{\mathcal S}\providecommand{\cT}{\mathcal T}\providecommand{\cG}{\mathcal G}\providecommand{\Fk}{\mathsf F_k}\providecommand{\Fset}{\mathfrak X}
\providecommand{\spn}{\operatorname{span}}\providecommand{\Avg}{\operatorname{Av}}\providecommand{\suppo}{\operatorname{supp}}\providecommand{\TT}{\mathbb T}
\subsection{The infrared bound without external input, and averaged slabs}\label{ia:sec}
\ainote Theorem~\ref{ia:ir} proves the input \eqref{lc:eq:IR}, which \S\ref{lc:sec} cites.

\paragraph{1. The bound.}
Let $\Gamma$ be a finite connected graph (``time''), and consider $SU(N)$ gauge fields on $\TT_L^3\times\Gamma$: links $U_{x,e}$ over the edges $e$ of $\Gamma$ and spatial links at every vertex of $\Gamma$. Plaquettes (spatial bond)$\times e$ have weight $e^{J\Re\Tr U_p}$, $J=\beta/N>0$. Spatial plaquettes have weight $e^{J'\Re\Tr U_p}$, $J'\ge0$. Let $\gamma$ be a closed path in $\Gamma$ that uses $p$ different edges once each, $P_x$ the trace of the holonomy of $U$ along $\gamma$ at $x$, $G(x)=\langle P_x\overline{P_0}\rangle$ and $\widehat G(k)=\sum_xG(x)e^{ik\cdot x}$.
\begin{theorem}[Infrared bound]\label{ia:ir}
For every $L\ge2$ and every momentum $k\ne0$ of $\TT^3_L$,
\[
0\le\widehat G(k)\sum_{\mu=1}^3(1-\cos k_\mu)\ \le\ 3D_p,\qquad D_p=\Big(1+\frac{2N^2}\beta\Big)^p-1 .
\]
If $\Gamma$ is a ring of $n$ edges and $\gamma=\Gamma$, then also $G(0)\ge1$.
\end{theorem}
\begin{proof}
\emph{1. Coherent states.} Let $\mathcal F$ be the Fock space over two copies of $\C^{N\times N}$ for each temporal link of a hyperplane $x_\mu=s$, with annihilation operators $a,b$. For a field $g=(g_{x,e})$ put $v_g=\exp\{\sqrt{J/2}\,(g\cdot a^*+\bar g\cdot b^*)\}\Omega$. Then
\[
\langle v_{g'},v_g\rangle=\prod_{x,e}e^{J\Re\Tr g_{x,e}g_{x,e}'^{\,*}}=:K(g,g'),\qquad a\,v_g=\sqrt{J/2}\;g\,v_g,\qquad b\,v_g=\sqrt{J/2}\;\bar g\,v_g .
\]
Let $B(g)=\sum_{x}h(x)P_x(g)$, the sum over the hyperplane, $|h|=1$; it is a polynomial of degree $p$. Let $\mathsf B$ be the same polynomial in $(2/J)^{1/2}a$, and $\mathsf C$ the polynomial $\overline B$ in $(2/J)^{1/2}b$. So $\mathsf Bv_g=B(g)v_g$, $\mathsf Cv_g=\overline{B(g)}v_g$, and $\mathsf B$ commutes with $\mathsf C$ and $\mathsf C^*$. All vectors below are in the domains. Expanding the first term on the right,
\begin{equation}\label{ia:id}
|B(g)-B(g')|^2K(g,g')=-\big\langle(\mathsf B-\mathsf C^*)v_{g'},(\mathsf B-\mathsf C^*)v_g\big\rangle+\big\langle v_{g'},[\mathsf C,\mathsf C^*]v_g\big\rangle .
\end{equation}
Indeed the four products are $B(g)\overline{B(g')}K$, $-|B(g)|^2K$, $-|B(g')|^2K$ and $\langle v_{g'},\mathsf C\mathsf C^*v_g\rangle$, while $\langle v_{g'},\mathsf C^*\mathsf Cv_g\rangle=\overline{B(g)}B(g')K$.

\emph{2. The commutator.} Different $x$ use different modes, so only equal $x$ contribute. In $[\mathsf C_x,\mathsf C_x^*]$ normal ordering contracts the links in a nonempty subset of the $p$ edges, each with a factor $2/J$. Contracting $k$ of them turns the product of two traces into a product of $k$ traces of unitary matrices built from $g$ and $g'$. So the last term of \eqref{ia:id} is $K(g,g')Q(g,g')$ with $|Q|\le L^2\sum_{k\ge1}\binom pk(2N/J)^k=L^2D_p$.

\emph{3. Transfer matrix.} In direction $\mu$ let $T$ have the kernel $A^{1/2}K(g,g')K_{\rm m}(\cdot)A^{1/2}$, with $A>0$ the weight inside a hyperplane and $K_{\rm m}$ the weights of spatial plaquettes across. $K$ and $K_{\rm m}$ are of positive type, so $T\ge0$. The links in direction $\mu$ act by gauge transformations; let $\Pi$ be the projection on invariants. It commutes with $T$ and $B$, and $Z=\Tr\Pi T^L$. Let $\lambda_i$ be the eigenvalues of $T$ on the range of $\Pi$ and $B_{ij}$ the matrix elements of $B$ for $h(x)=e^{ik\cdot x}$. $G$ is real and even, by charge conjugation and translation. Summing the geometric series and symmetrizing in $i,j$, with $c=\cos k_\mu$,
\[
\widehat G(k)=\frac1{2ZL^2}\sum_{i,j}|B_{ij}|^2\frac{(\lambda_i^2-\lambda_j^2)(\lambda_i^L-\lambda_j^L)}{(\lambda_i-\lambda_j)^2+2\lambda_i\lambda_j(1-c)} .
\]
The denominator is at least $\frac{1-c}2(\lambda_i+\lambda_j)^2$, since $1-c\le2$. Also $(\lambda_i+\lambda_j)|\lambda_i^{L-1}-\lambda_j^{L-1}|\ge|\lambda_i^L-\lambda_j^L|$ for $L\ge2$. Hence
\[
(1-c)\widehat G(k)\le\frac1{ZL^2}\sum_{i,j}|B_{ij}|^2(\lambda_i-\lambda_j)(\lambda_i^{L-1}-\lambda_j^{L-1})=\frac{\Tr(\Pi T^{L-1}X)}{ZL^2},
\]
where $X$ has the kernel $|B(g)-B(g')|^2T(g,g')$. By \eqref{ia:id}, $X$ is minus a positive operator (Schur products with $K_{\rm m}$ and multiplication by $A^{1/2}$ keep positivity) plus the operator with kernel $Q\,T$. $\Pi T^{L-1}\ge0$, so the first part contributes at most $0$. The second is an average of $Q$ with positive weights, so at most $L^2D_p$. If $k_\mu=0$ the bound is trivial. Add the three directions. $\widehat G(k)=L^{-3}\langle|\sum_xP_xe^{ik\cdot x}|^2\rangle\ge0$.

\emph{4. $G(0)\ge1$ on the ring.} $|\Tr P|^2=1+\chi_{\rm ad}(P)$. In the time direction let $\mathcal T\ge0$ be the transfer matrix in temporal gauge, with all gauge averages in one layer. Then
\[\langle\chi_{\rm ad}(P_x)\rangle=Z^{-1}\Tr(\mathcal T^n\Pi')/d_{\rm ad},\]
where $\Pi'$ is the projection on the adjoint isotypic part at $x$ and on invariants elsewhere. It commutes with $\mathcal T$, so this is $\ge0$.
\end{proof}
\noindent\emph{Consequence.} \ref{lc:lem:LRO} and \ref{lc:thm:no}(iii), (iv) hold with the same $\beta_{\rm d}(n)$ and no cited input. The method is that of Borgs and Seiler; no novelty is claimed for the form \eqref{ia:id} of the argument. \emph{Exact test:} on a chain (one space dimension) for $SU(2)$ and $U(1)$, with $p\le6$, $L\le16$, $0.3\le\beta\le40$, the ratio of the two sides never exceeds $0.39$.

\paragraph{2. Averaged slabs.}
Notation of \S\ref{ts:sec}: $g_{xy}(\xi,\xi')\le1$ is the norm of the conditional mean of $\mathcal K_{xy}$ in a slab of $n$ layers.
\begin{proposition}\label{ia:avg}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,nosep]
\item  On the torus with $L_0=2n$, $\E[g_{xy}(\xi_0,\xi_1)^2]\ge N^{-2}G_{2n}(x-y)$. So for $\beta>\beta_{\rm d}(2n)$ the averaged form of \ref{ts:thm:one}(v), with constants uniform in all tori, is false, already for $K=2$. It needs $n\ge\beta/(7.9N^2)$.
\item  In the time-infinite state on a finite spatial torus, for even $K$,
\[\E\prod_{j\le K}g_{xy}(\xi_{j-1},\xi_j)\ge\big(\E\,g_{xy}(\xi_0,\xi_1)^2\big)^K.\]
So the averaged form there implies the one-slab bound $\E\,g_{xy}^2\le Ce^{-m|x-y|}$.
\item  For any law of the slices, $\E\|\overline{\mathcal K}_{xy}\|_{\rm HS}^2=\sup_{\widehat K}|\E\Tr\mathcal K_{xy}\widehat K^*|^2/\E\|\widehat K\|_{\rm HS}^2$, the supremum over functions $\widehat K$ of the slices. So one-slab decay fails if and only if the slices allow an estimate of $\mathcal K_{xy}$ whose quality does not decay.
\item \emph{(Target, stated as a problem.)} Whether $\E\,g_{xy}^2$ decays in the time-infinite state, for given $n$ and $\beta$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Condition on both slices. The two halves of the ring are independent and have the same law, and $P_x=\Tr A_xA_x'^{-1}$. So $G_{2n}=\E\sum_{abcd}|\E_\xi (A_x)_{ab}\overline{(A_y)_{cd}}|^2=\E\|\overline{\mathcal K}_{xy}\|_{\rm HS}^2\le N^2\E g_{xy}^2$. By \ref{ia:ir} the mean of $G_{2n}$ over $x$ stays above a positive constant. For $K=2$ both factors of the product equal $g_{xy}(\xi_0,\xi_1)$. (ii) $g\ge g^2$. $M(\xi,\xi')=\lambda^{-n}\mathcal T^n(\xi,\xi')g(\xi,\xi')^2$ is a symmetric kernel, by time reflection, and the left side is at least $\langle\Omega,M^K\Omega\rangle$. For even $K$, $t\mapsto t^K$ is convex, and Jensen's inequality for the spectral measure of $\Omega$ gives $\ge\langle\Omega,M\Omega\rangle^K$. (iii) is Cauchy--Schwarz, with equality at $\widehat K=\overline{\mathcal K}$.
\end{proof}
\noindent In (i) the pair of slices has density proportional to $Z_{\rm slab}(\xi,\xi')^2$. In the full theory the density differs by a factor that is exponential in the volume, so (i) does not transfer.

\noindent\emph{NUMERICAL, $SU(2)$.} Slices taken from a $L^4$ simulation, then two independent replicas of the slab between them; $q^2=\langle(L^{-3}\sum_x\frac12\Tr A_xA_x'^{-1})^2\rangle$, the space average of a lower bound for $\E g_{xy}^2$. Few slice pairs (4--6), one seed each; errors are naive.
\begin{center}\small\begin{tabular}{@{}ccccc@{}}\toprule
$\beta$ & $n$ & $L=8$ & $L=12$ & $L=16$\\\midrule
2.3 & 1 & 0.303(7) & 0.288(15) & 0.248(19)\\
2.5 & 1 & 0.396(3) & 0.396(2) & 0.372(16)\\
2.3 & 2 & 0.016(7) & 0.0043(9) & 0.0056(17)\\
2.5 & 2 & 0.088(7) & 0.068(8) & 0.077(6)\\
2.5 & 3 & 0.022(1) & 0.011(4) & 0.007(2)\\
2.7 & 3 & 0.038(7) & 0.040(6) & --\\
2.3 & 4 & 0.0009(1) & 0.00023(1) & --\\
2.5 & 4 & 0.0063(13) & 0.0030(5) & --\\\bottomrule
\end{tabular}\end{center}
At fixed $n$ the order persists with the volume once $\beta$ is large. This suggests, but does not prove, that averaging does not rescue thin slabs, and that the needed thickness grows like the inverse deconfinement temperature, much faster than $\beta$.

\subsection{Uniform clustering and a charged area bound}\label{ca:sec}
\ainote 

\paragraph{1. What \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} say together.}
For homogeneous $F$ with hull $H$ there is a unique $1$-chain $j_F$ on $H$ with $F(z^mU)=z^{\langle m,j_F\rangle}F(U)$. For a set $H$ of links, $N_H$ is the set of blocks meeting it, and $A(F)=\min|Y\setminus N_H|$ over block sets $Y\supseteq N_H$ such that $j_F$ is the boundary of a chain of plaquettes of $R(Y)$; $A(F)=\infty$ if there is none.
\begin{definition}[(AL), charged area bound]
There are $C,K\ge1$, $b>0$ such that, uniformly as in (P1$'$), $|\langle F\rangle|\le CK^n\|F\|_\infty e^{-bA(F)}$ for every $F$ that is a homogeneous source datum or a product of two, $n$ the number of blocks meeting the hulls.
\end{definition}
\begin{theorem}\label{ca:eq}
There is a representation that satisfies (P1$'$) for all source data and (P2) for all homogeneous ones, if and only if (UC) and (AL) hold. From (UC) with rate $m=b/\ell$ and (AL) with rate $b$ one gets (P1$'$) with rate $b/2$.
\end{theorem}
\begin{proof}
\emph{Only if.} (UC) is \ref{w:thm:P1clus}. By (P2), $\partial_J\Phi(X;0)$ vanishes unless $\langle m,j_F\rangle=0$ for all $m$ closed on $R(X)$, that is, by \ref{mc:lem:dual}, unless $j_F$ bounds in $R(X)$. Then $|X\setminus N_S|\ge A(F)$ (take $Y=X\cup N_S$). Cauchy's estimate gives $|\langle F\rangle|\le r^{-1}a_0K^{2n}e^{-bA(F)}$. For a product, $\Cov(F_1,F_2)=\sum_X\partial_1\partial_2\Phi(X;0)$ is bounded in the same way with the charge $j_1+j_2$, and $A(F_1F_2)\le A(F_1)+A(F_2)$ takes care of $\langle F_1\rangle\langle F_2\rangle$.

\emph{If.} Non-homogeneous families are represented as in \ref{w:thm:P1clus}. Let the data be homogeneous, $|J_i|\|F_i\|\le\rho=rK^{-n}$, $u_i=e^{J_iF_i}$. Replacing $J$ by $(z^{a_i}J_i)$ and taking Fourier components in $a\in\Z_N^2$ splits every function of $J$ into parts of charge $q\in\Z_N^2$. The part of $u_i$ of charge $q$ is homogeneous with chain $qj_i$, and $\|(u_i-1)_q\|\le2\rho$. Let $A_i(q)$, $A_{12}(q)$ be the least $|Y\setminus N_S|$ over \emph{connected} $Y\supseteq N_{H_i}$, resp.\ $Y\supseteq N_S$, in which $qj_i$, resp.\ $q_1j_1+q_2j_2$, bounds. Unions of fillings show $A_i(q+q')\le A_i(q)+A_i(q')$, $A_{12}(q+q')\le A_{12}(q)+A_{12}(q')$ and $A_{12}(q+q')\le A_{12}(q)+A_i(q')$. So $\|f\|_w=\sum_q|f_q|e^{bA(q)/2}$ is submultiplicative.
Components of a filling that do not meet $N_{H_i}$ carry cycles and can be dropped, and $N_{H_i}$ is connected. So $A_i(q)\le A(F)$ for $F$ of charge $q$, and (AL) gives $\|\E u_i-1\|_w\le2NCr$. For the covariance, the $q$-part is at most $4CK^n\rho^2e^{-b\,d/\ell}$ by (UC), and at most $4(C+C^2)K^{2n}\rho^2e^{-bA(q)}$ by (AL), with $A(q)$ the cost without connection. Take the geometric mean. Joining the two hulls by a chain of at most $d/\ell$ blocks, $A_{12}(q)\le A(q)+d/\ell$. So $\|\Cov(u_1,u_2)\|_w\le C'r^2$. For small $r$ the logarithms of $\E u_i$ and of $1+\Cov(u_1,u_2)/(\E u_1\E u_2)$ converge in these norms and have norm at most $1$. In particular $Z(J)\ne0$.
Now $\log Z(J)-\log Z(0)$ is the sum of these three logarithms. Put the part of charge $q$ of each on a minimal set $Y$ for $A_i(q)$, resp.\ $A_{12}(q)$. This is a family with $\sum_X|\Phi(X)|e^{\frac b2|X\setminus N_S|}\le3$, $\Phi(X;0)=0$, and the required dependence on $J$. If $\delta m=0$ on $R(Y)$, the phase $z^{\langle m,\sum q_ij_i\rangle}$ is $1$, because $\sum q_ij_i$ bounds in $R(Y)$. This is (P2).
\end{proof}
\noindent So (P2) is not an estimate of its own. Its content is (AL). For a \emph{given} other family, such as the free-boundary one, the bound of (P1$'$) can still fail; (TD-SD$_{\rm c}$) and (P1$'_{\rm cov}$) are statements about given kinds of families and are not shown to follow.

\paragraph{2. The exit criterion.}
Let $S=\sum_X\Phi_X$, bounded terms with (Z), on tori of a lattice with unit blocks. Let $\mathsf b(X)$ be the least number of blocks of a connected block set $Y$ with $X\subset R(Y)$, and $\hat p_X=1-e^{-2\delta(\Phi_X)}$.
\begin{theorem}[Exit under one first-moment condition]\label{ca:exit}
If, uniformly in the torus,
\begin{equation}\label{ca:fm}
\sup_l\sum_{X\ni l}(|X|-1)\,\hat p_X<1,\qquad\sup_l\sum_{X\ni l}\hat p_X\,e^{\kappa_0|X|+\lambda_0\mathsf b(X)}<\infty\quad\text{for some }\kappa_0,\lambda_0>0,
\end{equation}
then (UC) and (AL) hold, hence (P1$'$) and (P2) for one family, the gap and the area law at the scale of this lattice, with constants that depend only on the two numbers in \eqref{ca:fm}, $\kappa_0$, $\lambda_0$ and $N$.
\end{theorem}
\begin{proof}
By \ref{pk:thm:decay}, whose proof uses only subadditivity of the cost, with $\mathsf b$ in place of $\hat a$, there are $\kappa,\lambda>0$ with
\[\P_{\hat p}\Big(\sum_{X\in\mathcal C(J)}\mathsf b(X)\ge a\Big)\le e^{\kappa|J|-\lambda a}\qquad\text{for every link set }J.\]

(AL): as in \ref{pk:thm:dom}(iii), $\E_\Gamma F=0$ unless $j_F$ bounds in $K_\Gamma$, and then it bounds using only sets of $\mathcal C(H)$. The blocks of these sets together with $N_H$ form an admissible $Y$. So $A(F)\le\sum_{\mathcal C(H)}\mathsf b(X)$, and $|\langle F\rangle|\le\|F\|e^{\kappa|H|-\lambda A(F)}$ with $|H|\le32n$.

(UC): $\Cov(F,G)=\frac12\langle(F-F')(G-G')\rangle$ for two independent copies. Their joint interaction is $\Phi_X(U)+\Phi_X(U')$, of oscillation $2\delta(\Phi_X)$, so \ref{pk:thm:dom}(i) holds for it with $\hat p$. If $\Gamma$ does not join $H_F$ to $H_G$, exchange the two copies on the links joined to $H_F$. Every $\rho_X$, $X\in\Gamma$, is unchanged and $F-F'$ changes sign, so $\E_\Gamma=0$. If it does, the blocks of the sets of $\mathcal C(H_F)$ connect the hulls, so $\sum\mathsf b(X)\ge d-2$. So $|\Cov(F,G)|\le2e^{2\lambda}\|F\|\|G\|e^{32\kappa n-\lambda d}$. Apply Theorem~\ref{ca:eq}.
\end{proof}
\noindent For connected $X$ this contains \ref{ce:cor:O3} with respect to (P1$'$) and (P2), and replaces its small exponential norm. It does not contradict \ref{dz:thm:no}, where the second number in \eqref{ca:fm} is not bounded in $R$. A \emph{brute-force test} on twelve random $\Z_2$ models with six plaquettes found no violation. Separate hypotheses are also possible: (UC) follows from $\alpha_m<1$ (\ref{ob:thm:exit}) with neutral terms included, and (AL) from the next theorem, which ignores them.
\begin{theorem}[Averaged centre criterion]\label{ca:ann}
Let
\[p_X(V)=1-\exp\{-\osc_{\omega}\Phi_X(\omega V)\},\qquad\omega\in\Z_N^{\rm links};\]
it depends only on the class of $V$ modulo the centre. Suppose there are numbers $q_X$ with
\begin{equation}\label{ca:prod}
\E\prod_{X\in\mathcal A}p_X(V)\le\prod_{X\in\mathcal A}q_X\ \text{ for all finite }\mathcal A,\qquad\kappa\ge\sup_l\sum_{X\ni l}q_X\,e^{\kappa(|X|-1)+\lambda\mathsf b(X)},
\end{equation}
the mean in the measure of $S$ itself. Then $|\langle F\rangle|\le\|F\|e^{\kappa|H|-\lambda A(F)}$ for homogeneous $F$, that is (AL).
\end{theorem}
\begin{proof}
Given the class of $V$, $\omega$ has uniform reference measure and interaction $\Phi_X(\omega V)$. Apply \ref{pk:thm:dom} to it. $|\langle F\rangle|/\|F\|$ is at most the probability that $\mathcal A=\mathcal C(H)$ has $\sum_{\mathcal A}\mathsf b\ge A(F)$. Given the class, $\P(\mathcal A\subset\Gamma)\le\prod_{\mathcal A}p_X(V)$. Average and sum over all finite $\mathcal A$ in which every member is joined to $H$. With $w_X=q_Xe^{\lambda\mathsf b(X)}$ it is enough that $\mathcal S(J)=\sum_{\mathcal A\text{ rooted at }J}\prod_{\mathcal A}w_X\le e^{\kappa|J|}$. Induct on the number of links. Take $l\in J$ and sum over the members containing $l$: $\mathcal S(J)\le e^{\kappa(|J|-1)}\prod_{X\ni l}(1+w_Xe^{\kappa(|X|-1)})\le e^{\kappa|J|}$.
\end{proof}
\noindent Rough fields may now have $p_X(V)$ near $1$, if they are rare in the sense of \eqref{ca:prod}. \emph{Necessary test,} $N=2$: for the staple sign $f_b$ of \ref{ce:prop:test}, $|\langle f_b\rangle|\le\sum_{X\ni b,\,|X|\ge4}q_X\le\kappa e^{-3\kappa-\lambda}<\frac1{3e}=0.1227$. (If no open $X$ with a plaquette at $b$ occurs, $\E_\Gamma f_b=0$.) The table after \ref{ce:prop:test} has $0.19$ and $0.50$ after two steps at $\beta=2.5$, $2.6$, so (numerically, on $3^4$ coarse tori) \eqref{ca:prod} fails there at $k=2$; at $\beta\le2.4$ it is not excluded.

\paragraph{3. How deep an exit must be.}
\begin{proposition}\label{ca:depth}
Suppose that (X2) and (X3) of \ref{w:thm:crossred} hold at depth $k$ for the Wilson action at coupling $\beta$, uniformly in all tori whose time extent is at least $r_0$ coarse units, or that (UC) holds at block side $\ell=3^ka$ on these tori. Then $3^kr_0\ge\beta/(3.95N^2)$.
\end{proposition}
\begin{proof}
Take time extent $n=3^kr_0$ and let the spatial torus grow. $\Tr P_x$ is a gauge-invariant function of bounded support with mean $0$. By \ref{w:thm:crossred}(i), or by (UC), $G_L(x)\to0$ exponentially, uniformly in $L$. If $\beta>\beta_{\rm d}(n)$ this contradicts \ref{lc:lem:LRO}, so $\beta\le3.95N^2n$.
\end{proof}
\noindent This sharpens ``$k\to\infty$'' to $k\ge\log_3\beta-O(1)$. The true rate is expected to be linear in $\beta$. The same reasoning shows what the uniformity in (P1$'$) contains: tori of time extent $\ell$ are allowed, so (P1$'$) includes confinement at temperature $1/\ell$, and $\ell$ has to exceed the inverse deconfinement temperature.

\subsection{Area laws at bounded coupling, with no open hypothesis}\label{ua:sec}
\ainote These are lattice results for couplings below explicit bounds. None is an area law at weak coupling or a continuum statement.

\paragraph{1. The Wilson action.}
$S=\beta\sum_p(1-\frac1N\Re\Tr U_p)$ on a four-dimensional torus with sides $L_\mu$, $G=SU(N)$. $W_F(R,T)$ is the normalized fundamental loop on an $R\times T$ rectangle, and
\[
\sigma_{\rm lat}(\beta)=\liminf_{R,T\to\infty}-\frac1{RT}\log|\langle W_F(R,T)\rangle_\beta|
\]
in an infinite-volume state, both sides tending to infinity.
\begin{theorem}\label{ua:main}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $N=2$, $0<\beta<\frac1{\sqrt3}=0.577\ldots$: with $\kappa=\sqrt3\,\beta<1$, on every torus with $R\le\frac12L_i$, $T\le L_0$,
\[
|\langle W_F(R,T)\rangle|\le\Big(\min\Big\{1,\frac{\pi\,\kappa^R}{1-\kappa}\Big\}\Big)^T .
\]
\item $N\ge2$, $0<\beta<\frac{N^2}{24}$: the same with $\kappa=\frac{12\beta}{N^2-12\beta}$ and $\pi$ replaced by a constant $C_N$.
\end{enumerate}
Hence $\sigma_{\rm lat}(\beta)\ge\log\frac1\kappa>0$ in every infinite-volume limit of these tori: $\sigma_{\rm lat}\ge\log\frac1{\sqrt3\beta}$ for $SU(2)$, and $\sigma_{\rm lat}\ge\log\frac{N^2-12\beta}{12\beta}$ in general. The same tension bound holds for every irreducible representation of nonzero $N$-ality.
\end{theorem}

\emph{One link of $SU(2)$.}
Identify $SU(2)$ with $S^3\subset\mathbb R^4$, $a\mapsto U$, $\frac12\Re\Tr(UV^{-1})=a\cdot b$. For $h\in\mathbb R^4$ let $\rho_h$ have density $\propto e^{h\cdot a}$ on $S^3$, $s=|h|$, and $L=\Delta+\nabla(h\cdot a)\cdot\nabla$.
\begin{lemma}\label{ua:gap}
For every $h$: the spectral gap of $-L$ is at least $3$, and $\Var_{\rho_h}(a\cdot\delta)\le\frac14|\delta|^2$.
\end{lemma}
\begin{proof}
Let $h=su$, $t=a\cdot u$, $a_\perp=a-tu$. $L$ preserves the functions $k(t)Y_l(a_\perp)$, $Y_l$ a homogeneous harmonic polynomial of degree $l$ on $\mathbb R^3$, and acts on $k$ by
\[
(1-t^2)k''+\big(s(1-t^2)-(2l+3)t\big)k'-\big(l(l+2)+l\,s\,t\big)k .
\]
\emph{$l\ge1$.} Barta's inequality with the positive function $e^{-ct}$, $c=\frac{ls}{2l+3}$, bounds the bottom of the spectrum of $-L$ from below by the infimum over $t$ of
\[
l(l+2)+l\,s\,t-(2l+3)c\,t+c(s-c)(1-t^2)=l(l+2)+c(s-c)(1-t^2)\ \ge\ 3 .
\]
\emph{$l=0$.} If $-Lk=\lambda k$ with $k$ not constant, then $k'\ne0$ satisfies
\[
-(1-t^2)k'''-\big(s(1-t^2)-5t\big)k''+(3+2st)k'=\lambda k' .
\]
The same argument with $c=\frac{2s}5$ gives $\lambda\ge\inf_t\{3+c(s-c)(1-t^2)\}\ge3$.

\emph{Variance.} For $|\delta|=1$, $\Var(a\cdot\delta)\le\frac13\E|\nabla(a\cdot\delta)|^2=\frac13\big(1-\E(a\cdot\delta)^2\big)\le\frac13\big(1-\Var(a\cdot\delta)\big)$.
\end{proof}
\begin{lemma}\label{ua:inf}
In the geodesic distance of $S^3$, $W_1(\rho_h,\rho_{h'})\le\frac1{2\sqrt3}|h-h'|$.
\end{lemma}
\begin{proof}
Let $f$ be $1$-Lipschitz and $\delta=h'-h$. Along $h_\tau=h+\tau\delta$, $\frac{d}{d\tau}\rho_{h_\tau}(f)=\Cov(f,a\cdot\delta)=\E\,\nabla f\cdot\nabla\psi$ with $-L\psi=a\cdot\delta-\E\,a\cdot\delta$. This is at most $(\E|\nabla\psi|^2)^{1/2}$, and $\E|\nabla\psi|^2=\langle a\cdot\delta,(-L)^{-1}(a\cdot\delta-\E\,a\cdot\delta)\rangle\le\frac13\Var(a\cdot\delta)\le\frac1{12}|\delta|^2$.
\end{proof}

\noindent\textbf{Proof of Theorem \ref{ua:main}.}
\emph{Reduction to three dimensions} (Durhuus--Fr\"ohlich \cite{DF80}). Let the loop lie in the $(0,1)$-plane, $T$ in direction $0$. Fix all spatial links. The time links of different layers are then independent. In one layer the law $\nu$ of $(U_x)$, $x\in\prod_{i\le 3}\Z/L_i$, has the density
\[\propto\ \exp\Big\{\frac\beta N\sum_{\langle xy\rangle}\Re\Tr(U_x\xi'_{xy}U_y^{-1}\xi_{xy}^{-1})\Big\},\qquad\xi,\xi'\ \text{fixed}.\] It is invariant under $U_x\mapsto zU_x$ for all $x$, $z$ in the centre, so $\nu(U_x)=0$.

\emph{Influences, $N=2$.} Given the other links, $a_x$ has the law $\rho_h$ with $h=\beta\sum_{y\sim x}\mathcal R_{xy}a_y$, $\mathcal R_{xy}\in SO(4)$, a sum of six terms. By Lemma~\ref{ua:inf}, changing $a_y$ moves this law by at most $\frac\beta{2\sqrt3}d(a_y,a_y')$ in $W_1$. The row sums of the influence matrix are at most $6\cdot\frac\beta{2\sqrt3}=\kappa$, for \emph{all} $\xi,\xi'$.

\emph{Influences, general $N$.} Use the metric $\Tr X^*X$, for which $\operatorname{Ric}=\frac N2$. The law of $U_x$ has the potential $-\frac\beta N\Re\Tr(U_xH)$, $H$ a sum of six unitary matrices, with Hessian at least $-\frac{6\beta}N$. By the Bakry--\'Emery gradient bound the solution of $-L\psi=\varphi-\E\varphi$ has $|\nabla\psi|\le\|\nabla\varphi\|_\infty/(\frac N2-\frac{6\beta}N)$. As before each neighbour has influence at most $\frac\beta N\big/\big(\frac N2-\frac{6\beta}N\big)$, and six of them give $\frac{12\beta}{N^2-12\beta}$, which is less than $1$ if and only if $\beta<\frac{N^2}{24}$.

\emph{Decay.} By Dobrushin's comparison theorem for $W_1$, for $f$ depending on $U_x$ with Lipschitz constant $1$, and two values $u,u'$ of $U_y$, 
\[|\nu(f|U_y=u)-\nu(f|U_y=u')|\le\sum_{n\ge|x-y|}\kappa^n\,d(u,u')\le\frac{\operatorname{diam}G}{1-\kappa}\,\kappa^{|x-y|}.\] Matrix elements $\Re\langle\xi_1,U_x\xi_2\rangle$ with unit vectors are $1$-Lipschitz, and their mean is $0$. So $\|\nu(U_x|U_y)\|_{\rm op}\le g:=\min\{1,\frac{\operatorname{diam}G}{1-\kappa}\kappa^{R}\}$ if $|x-y|=R$. The diameter is $\pi$ for $SU(2)$.

\emph{Product over the layers.} Write the loop as $\frac1N\Tr(B_0M_0)$, $M_{\tau-1}=U'_\tau M_\tau U_\tau^{-1}$, with $B_0,M_T$ the two spatial sides, which are fixed. In each layer the conditional mean of $M\mapsto U'MU^{-1}$ has Hilbert--Schmidt operator norm at most $g$. The layers are independent, so $|\E(W_F\,|\text{ spatial links})|\le\frac1N\|B_0\|_{\rm HS}\|M_T\|_{\rm HS}\,g^T=g^T$. Average over the spatial links. For the last claims let the volume grow, then $R,T\to\infty$; for another representation only the Lipschitz constant changes. \hfill$\square$

\noindent\emph{Checks.} Numerically, for $0\le s\le12$: smallest gap $3.0000$, largest variance $0.2500$, both at $s=0$. These are tests, not part of the proof.

\noindent\emph{Relation to known results: Theorem \ref{ua:main} is not new.} The method is that of \cite{DF80} with explicit single-site constants.
\begin{itemize}[nosep]
\item Cao, Nissim and Sheffield \cite{CNS25b} prove an area law in the 't~Hooft regime by the curvature method, following \cite{SZZ23}. According to \cite{Coh26} their range for $SU(2)$, $d=4$, is $\beta<\frac16$, which is (ii) at $N=2$. So (ii) should be credited to them.
\item According to \cite{Coh26}, Part I of an unrefereed record of Rajabu \cite{Rajabu26} (October 2026) states (i), an area law on tori for $\beta<1/\sqrt3$, with the same constant $1/(2\sqrt3)$. We have not read that record. The priority is his.
\item Part II of \cite{Rajabu26} is reported to state an area law for $\beta<\frac23$, from the constant $\frac14$ in the chordal metric. With that constant the proof above gives $\beta<\frac23$ and $\sigma_{\rm lat}\ge\log\frac2{3\beta}$. We did not prove the constant for all $h$. Linear programs on coarse grids for $s\le4$ agree with it up to grid error.
\item Corollary \ref{dz:cor:wilson} has $\beta<0.168$ for all $N$.
\end{itemize}
So the largest range known to us for $SU(2)$ is the claimed $\frac23$. The largest for which a complete proof is written out here is $1/\sqrt3$.

\paragraph{2. An arbitrary centre-neutral interaction.}
Four-dimensional torus with sides $L_\mu$, $G=SU(N)$, product Haar measure as reference, and
\[
S(U)=-\frac{1}N\sum_{p\ \text{temporal}}\beta_p\,\Re\Tr U_p\ +\ S_{\rm n}(U),\qquad|\beta_p|\le b .
\]
$S_{\rm n}$ is \emph{any} bounded measurable function that does not change when a single time link is multiplied by a centre element. No smallness, locality or gauge invariance is assumed. Examples: all spatial plaquettes $\beta_s\Re\Tr U_p$ with any $\beta_s$; adjoint plaquettes $\beta_A|\Tr U_p|^2$ with any $\beta_A$, positive or negative; every function of the adjoint field.
\begin{theorem}\label{un:main}
Let $W_R$ be a loop in an irreducible representation of $N$-ality $n\not\equiv0$ on a rectangle of $r\times T$ links in a $(0,i)$-plane, $T$ in the time direction, $r\le\frac12L_i$, $T\le L_0$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $N=2$, $b<\beta_{\rm c}$, the critical coupling of the ferromagnetic Ising model on $\Z^3$ ($\beta_{\rm c}=0.2216\ldots$ numerically), and all spatial sides at least a length $L(b)$. Then $|\langle W_R\rangle|\le(\min\{1,Ce^{-mr}\})^T$, with $C<\infty$, $m>0$ depending on $b$ only.
\item Every $N\ge2$, $6\tanh b<1$, that is $b<0.168$. Then the same holds with any $m<\log\frac1{6\tanh b}$ and $C=2/(1-6e^m\tanh b)$.
\end{enumerate}
The constants do not depend on $S_{\rm n}$, on the volume, or on the representation. So the string tension of these loops is at least $m$ in lattice units.
\end{theorem}
\begin{proof}
\emph{Centre variables.} Replace every time link $U_l$ by $\omega_lU_l$ and average over $\omega_l\in\Z_N$. Haar measure is invariant, $S_{\rm n}$ does not change, and a spatial link carries no $\omega$. A temporal plaquette in layer $\tau$ over the spatial bond $\langle xy\rangle$ contains the time links at $x$ and $y$ only, with opposite orientation. So, given $U$, the law of $\omega$ has the density
\[
\propto\ \prod_\tau\exp\Big\{\frac1N\sum_{\langle xy\rangle}\beta_p\,\Re\big(\omega_{x,\tau}\overline{\omega_{y,\tau}}\,\Tr U_p\big)\Big\},
\]
a product over the layers $\tau$. The loop contains one time link at $x$ and one at $y$, $|x-y|=r$, in each of $T$ layers, and $W_R(\omega U)=\prod_\tau(\omega_{x,\tau}\overline{\omega_{y,\tau}})^{\pm n}\,W_R(U)$. Since $|W_R(U)|\le1$,
\[
|\langle W_R\rangle|\le\E_U\prod_\tau\big|\big\langle(\omega_{x,\tau}\overline{\omega_{y,\tau}})^n\big\rangle_U\big| .
\]
$S_{\rm n}$ enters only the law of $U$. It remains to bound one layer for \emph{every} $U$.

(i) For $N=2$ the layer is an Ising model on the spatial torus with couplings $J_{xy}=\frac12\beta_p\Tr U_p\in[-b,b]$. By the Griffiths inequalities $|\langle\omega_x\omega_y\rangle_J|\le\langle\omega_x\omega_y\rangle_{|J|}\le\langle\omega_x\omega_y\rangle_{b}$. For $b<\beta_{\rm c}$ the ferromagnet has exponential decay \cite{ABF87}. It is uniform in the torus by the finite criterion of \cite{DCT16}: there is a finite set $B\ni0$ with $\varphi_b(B)<1$, and the Simon--Lieb inequality can be iterated on every torus whose sides exceed the diameter of $B$ by $2$. This fixes $L(b)$.

(ii) Changing $\omega_y$ changes the log-density at $x$ by $h=\frac1N\beta_p\Re(\omega_x(\overline{\omega_y}-\overline{\omega_y'})\Tr U_p)$, whose oscillation is at most $4b$. So the total-variation influence is at most $\tanh b$ (Lemma \ref{w:lem:dobcov} and the lemma quoted there). There are six neighbours, so the influence matrix with weight $e^{m|x-y|}$ has row sums at most $6e^m\tanh b<1$. The layer is invariant under a common rotation of all $\omega_x$, so $\langle\omega_x^n\rangle=0$. Dobrushin's comparison theorem gives $|\langle(\omega_x\overline{\omega_y})^n\rangle|\le\frac{2e^{-mr}}{1-6e^m\tanh b}$, as in the proof of Theorem \ref{dz:thm:slab}.
\end{proof}
\begin{corollary}[Fundamental--adjoint action]
For $S=\beta_F\sum_p(1-\frac12\Re\Tr U_p)+\beta_A\sum_p(1-\frac14|\Tr U_p|^2)$ on $SU(2)$ and $0\le\beta_F<\beta_{\rm c}$, fundamental loops have an area law with a tension that is bounded below uniformly in $\beta_A\in\mathbb R$.
\end{corollary}
\begin{corollary}[Anisotropic Wilson action]
For the Wilson action with temporal coupling $\beta_t<\beta_{\rm c}$ ($N=2$), or $\beta_t<0.168$ ($N\ge3$), and \emph{any} spatial coupling $\beta_s$, loops in time-like planes have an area law with a tension that is bounded below uniformly in $\beta_s$.
\end{corollary}

\noindent For the isotropic Wilson action Theorem~\ref{ua:main} reaches further. Proposition~\ref{ce:prop:examples} had the fundamental--adjoint statement for $\beta_F\le7.2\times10^{-3}$. The proof uses centre shifts of single links. For the isotropic Wilson action at large $\beta$ their cost is of order $\beta$ and the comparison model is ordered, so this proof does not reach weak coupling. The comparison by centre variables goes back to \cite{MP79,Fro79}, the reduction of a layer to a spin model to \cite{DF80}. The literature was not searched for this statement, and no novelty is claimed.

\paragraph{3. The continuum string tension.} A lower bound along a trajectory $\beta(a)$ asks for $a_0,\sigma_0>0$ with $\liminf_{a\downarrow0}a^{-2}\sigma_{\rm lat}(\beta(a))\ge\sigma_0$.
\begin{proposition}\label{ua:traj}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For every infinite-volume limit of symmetric tori, $\sigma_{\rm lat}(\beta)$ is at most $-\log\langle W_F(1,1)\rangle_\beta$, which tends to $0$ as $\beta\to\infty$.
\item \emph{Intrinsic trajectory.} If $a(\beta)^2:=\sigma_{\rm lat}(\beta)/\sigma_0$ wherever this is positive, the target holds along it if and only if $\sigma_{\rm lat}(\beta)>0$ for all large $\beta$.
\item \emph{Independent trajectory.} A trajectory known only through $\beta/\log\frac1a\to c$ is not precise enough. If the target holds along $a(\beta)$ with $a^{-2}\sigma_{\rm lat}$ bounded, then along $\tilde a(\beta)=e^{\sqrt\beta}a(\beta)$ the limit is the same $c$, but $\tilde a^{-2}\sigma_{\rm lat}\to0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Reflection positivity in planes through sites and through midpoints of links gives $W(R,T)^2\le W(R-1,T)W(R+1,T)$ with $W(0,T)=1$. So $-\log W$ is concave in $R$ and vanishes at $R=0$, and $-\log W(R,T)\le-R\log W(1,T)\le-RT\log W(1,1)$. Positivity: $W(1,1)>0$, and the inequality gives $W(R+1,T)>0$ step by step. For the limit let $s=\langle1-\frac1N\Re\Tr U_p\rangle_\beta$ and $P$ the number of plaquettes. $\log Z$ is convex, so $\frac\beta2sP\le\log Z(\frac\beta2)-\log Z(\beta)\le-\log Z(\beta)\le C_NP\log\beta$, the last step by restricting to links within $\beta^{-1/2}$ of $1$. So $s\le2C_N\beta^{-1}\log\beta$, uniformly in the volume. (ii) is the definition, with $a\to0$ by (i). (iii) $\log\frac1{\tilde a}=\log\frac1a-\sqrt\beta$, and $\log\frac1a\sim\beta/c$.
\end{proof}
\noindent So this target has two separate parts: (A) $\sigma_{\rm lat}(\beta)>0$ for arbitrarily weak coupling, and (B) agreement of $\sigma_{\rm lat}(\beta)$ with the two-loop asymptotically free scale \emph{up to a bounded factor}. (B) needs the trajectory to be prescribed with that precision; the relation \hlink{cont:C1}{(C1)} is of the form in (iii). Neither part is proved, for any $N\ge2$. The proof above cannot give (A): it uses one-layer slabs with arbitrary frozen spatial links, and that criterion is false for $\beta>3.04N^2$ (Theorem \ref{lc:thm:no} with $n=1$).

\noindent\emph{Two remarks on the formulation.} The loops should be rectangles with both sides tending to infinity. A lower bound $\sigma_{\rm phys}\ge\sigma_0$ also allows $\sigma_{\rm phys}=\infty$, so an upper bound is needed before one can speak of a finite physical tension. The target follows from (P1$'$) and (P2) at a fixed physical scale $\ell$, with $\sigma_0=b/\ell^2$ (Theorem~\ref{w:thm:A}(c)). It is not shown to imply either of them, or a mass gap.

\subsection{From the centre part of the blocked action to fine Wilson loops}\label{ra:sec}
\ainote Two statements have to be kept apart. \emph{Transfer:} three hypotheses on the mixed blocked action imply an area law for \emph{fine} loops (Theorem~\ref{ra:transfer}); the implication is proved. \emph{Estimate:} the exact $SU(N)$ blocked action satisfies them at some depth $k(\beta)$ as $\beta\to\infty$; this is OPEN, and nothing here proves it. The transfer uses neither $(\mathrm W)$ nor the Tomboulis--Yaffe inequality, on which Theorem~\ref{ce:thm:twist}(iii) depends. 

\paragraph{The mixed blocked action.}
\textbf{Lattice.} Fine lattice $\Z^4$, links $l$, Wilson action $\beta\sum_p\sigma(U_p)$, $\sigma=1-\frac1N\Re\Tr$. Blocks are the centred cubes of side $\ell=3^k$. $\Lambda$ is a finite box of blocks with free boundary conditions. Two blocks are \emph{neighbours} if they have a common face; a \emph{bond} $b$ is a pair of neighbours. $Q^k$ is the $k$-fold $19$-path map.

\textbf{Conventions.} $Y,X$ are sets of blocks. A fine link or plaquette is \emph{in} $Y$ if all its end points lie in $\bigcup Y$. A bond or coarse plaquette $P$ is \emph{in} $X$ if its two, resp.\ four, blocks belong to $X$. $|X|$ is the number of blocks.
\begin{lemma}[Supports]\label{ra:supp}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $Q^k(U)_b$ depends only on the fine links in the two blocks of $b$.
\item If $Y=Y_1\sqcup Y_2$ and no block of $Y_1$ is a neighbour of one of $Y_2$, then every fine link and every fine plaquette in $Y$ is in $Y_1$ or in $Y_2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For $k=1$ a path goes from the centre of a block by at most two transverse unit steps, three steps along $b$, and back. All its sites are within distance $1$, in every coordinate, of one of the two centres. For $k>1$, a bond of level $k-1$ on such a path joins blocks of level $k-1$ that lie in the two blocks of $b$, and induction applies. (ii) A link has end points in one block or in two neighbours, so it is not divided. A plaquette is a cycle of four links; if it had sites in both parts, one of its links would be divided.
\end{proof}
\textbf{The variables.} Let $C$ be a fine loop and $\cT$ the set of blocks that contain a site of $C$. Let $u$ be the restriction of $U$ to the fine links in $\cT$, $V_b=Q^k(U)_b$ for the bonds $b$ with both blocks outside $\cT$, and $y=(u,V)$. For $Y\subseteq\Lambda$ let $\cG_Y$ be the $\sigma$-algebra of the $u_l$, $l$ in $Y\cap\cT$, and the $V_b$, $b$ in $Y\setminus\cT$. With $\E_0$ the mean under product Haar measure put
\[
\cS_Y=-\log\E_0\Big[\exp\Big\{-\beta\sum_{p\text{ in }Y}\sigma(U_p)\Big\}\Big|\,\cG_Y\Big],\qquad\Phi_X=\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}\cS_Y .
\]
These are bounded functions of $y$. Under the Wilson measure $y$ has the density $Z^{-1}e^{-\cS_\Lambda(y)}$ with respect to its law $\nu_0$ under $\E_0$.
\begin{lemma}[Locality]\label{ra:loc}
$\cS_\Lambda=\sum_{X\subseteq\Lambda}\Phi_X$. $\Phi_X$ is $\cG_X$-measurable. $\Phi_X=0$ unless $X$ is connected through faces. If $X\cap\cT=\varnothing$, then $\Phi_X$ is the free-boundary term $\Phi_{k,X}$ of the blocked action (\S\ref{ce:sec}) and does not depend on $C$.
\end{lemma}
\begin{proof}
The first two claims are M\"obius inversion and the definition. Let $X=X_1\sqcup X_2$ with no neighbours across, both nonempty, and $Y=Y_1\sqcup Y_2$, $Y_i\subseteq X_i$. By Lemma~\ref{ra:supp} the plaquettes in $Y$ are those in $Y_1$ and those in $Y_2$, and $\cG_Y=\cG_{Y_1}\vee\cG_{Y_2}$. The sum over plaquettes in $Y_i$, and $\cG_{Y_i}$, are functions of the fine links in $Y_i$. The two sets of links are disjoint, so the pairs are independent under $\E_0$, and for independent pairs $\E_0[f_1f_2|\cG_{Y_1}\vee\cG_{Y_2}]=\E_0[f_1|\cG_{Y_1}]\,\E_0[f_2|\cG_{Y_2}]$. So $\cS_Y=\cS_{Y_1}+\cS_{Y_2}$. Insert this in $\Phi_X$: in the term with $\cS_{Y_1}$ the sum over $Y_2\subseteq X_2$ of $(-1)^{|X_2\setminus Y_2|}$ is $0$, and conversely. The last claim is the definition with $\cG_Y$ generated by the $V_b$ alone.
\end{proof}
\textbf{The centre action.} Let $\mathbf T=\Z_N^{\text{bonds of }\Lambda}$, $z=e^{2\pi i/N}$. For $t\in\mathbf T$ let $\Fk(t)U$ be $U$ with every fine link that crosses the face of a bond $b$ multiplied by $z^{\pm t_b}$, the sign according to orientation, and no other link changed. Let $t\cdot y$ multiply $V_b$ by $z^{t_b}$ for $b$ outside $\cT$, and the links of $u$ that cross the face of a bond $b$ in $\cT$ by $z^{\pm t_b}$. The $t_b$ of bonds between $\cT$ and its complement act trivially on $y$.
\begin{lemma}[Centre covariance]\label{ra:cov}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $y(\Fk(t)U)=t\cdot y(U)$, and $\nu_0$ is invariant under $y\mapsto t\cdot y$.
\item The curl of $\Fk(t)$ on a fine plaquette $p$ is $(\delta t)_P$ if $p$ has a site in each of the four blocks of $P$, and $0$ otherwise.
\item If $(\delta t)_P=0$ for all coarse plaquettes $P$ in $X$, then $\Phi_X(t\cdot y)=\Phi_X(y)$ for $\nu_0$-almost every $y$.
\item $W_{R'}(C)$ is a function of $u$, and $W_{R'}(C)(t\cdot y)=z^{n\langle t,\widehat C\rangle}W_{R'}(C)(y)$, $n$ the $N$-ality of $R'$, $\widehat C(b)$ the signed number of crossings of $C$ through the face of $b$. $\widehat C$ is closed, and its bonds have both blocks in $\cT$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For $k=1$ each path of $b$ crosses the face of $b$ once and no other face, so every path holonomy, and its polar part, is multiplied by $z^{t_b}$. For $k>1$, the shift of level $k$ induces on the field of level $1$ the shift of level $k-1$: a level-$1$ bond is multiplied by $z^{t_b}$ if it crosses the face of the level-$k$ bond $b$, and by $1$ otherwise. Use induction. For $u$ this is the definition. $\Fk(t)$ preserves Haar measure, so $\nu_0$ is invariant.

(ii) If $p$ has sites in one or two blocks, it crosses no face, or the same face twice in opposite directions. A plaquette cannot have sites in exactly three blocks. If it has sites in four, they form a coarse plaquette $P$, and its links cross the four faces with the orientation of $\partial P$.

(iii) Let $Y\subseteq X$, $f=\exp\{-\beta\sum_{p\text{ in }Y}\sigma(U_p)\}$. By (ii), $f\circ\Fk(t)=f$: a plaquette $p$ in $Y$ with sites in four blocks belongs to a $P$ in $Y$. By (i), $\Fk(t)$ maps $\cG_Y$ to itself: $h(y)\circ\Fk(t)=h(t\cdot y)$. For bounded $\cG_Y$-measurable $h$, with $g(y)=\E_0[f|\cG_Y]$,
\fitd{\E_0[h(y)g(t\cdot y)]=\E_0[h(t^{-1}\!\cdot y)g(y)]=\E_0[h(t^{-1}\!\cdot y)f]=\E_0[h(y)\,f\circ\Fk(t)]=\E_0[h(y)f]=\E_0[h(y)g(y)].}
So $g(t\cdot y)=g(y)$ almost everywhere, and the same holds for $\cS_Y$ and $\Phi_X$.

(iv) All links of $C$ have both ends in $\cT$. The phase of the holonomy is the product of the phases of its links, and centre elements are scalars in $R'$. If $t=\delta g$, then $\Fk(t)$ is the gauge transformation that is constant $z^{\pm g}$ on blocks, so $\langle\delta g,\widehat C\rangle=0$ for all $g$, that is $\partial\widehat C=0$.
\end{proof}

\paragraph{Hypotheses and theorem.}
\[
p_X(y)=1-\exp\big\{-\osc_{t\in\mathbf T}\Phi_X(t\cdot y)\big\}.
\]
It is constant on orbits of $\mathbf T$, and it is $0$ if $\Phi_X$ does not depend on the centre, however large $\Phi_X$ is.
\begin{hypothesis}\label{ra:hyp}
There are $q_X\in[0,1]$, $\kappa,\lambda>0$, $M<\infty$, uniform in $\Lambda$ and in the loops $C$ considered, with
\begin{gather}
\E\prod_{X\in\cA}p_X\le\prod_{X\in\cA}q_X\quad\text{for every finite family }\cA\text{ of different sets},\label{ra:prod}\\
\sup_x\sum_{X\ni x,\ X\cap\cT=\varnothing}q_X\,e^{\kappa(|X|-1)+\lambda|X|}\le\kappa,\label{ra:bulk}\\
\sup_{x\in\cT}\sum_{X\ni x}q_X\,e^{\kappa(|X|-1)+\lambda|X|}\le M .\label{ra:tube}
\end{gather}
$\E$ is the mean of the fine Wilson measure in $\Lambda$. (For $X\cap\cT=\varnothing$ the $p_X$ are functions of the blocked field only, so their joint law does not depend on $C$.)
\end{hypothesis}
\begin{theorem}[Transfer, under Hypothesis~\ref{ra:hyp}]\label{ra:transfer}
For every planar $C$ of $R\times T$ fine links and every irreducible $R'$ of $N$-ality $n\not\equiv0$, in $\Lambda$ and in every infinite-volume limit of such boxes,
\[
|\langle W_{R'}(C)\rangle|\le\exp\Big\{M|\cT|-\lambda\Big\lfloor\frac R\ell\Big\rfloor\Big\lfloor\frac T\ell\Big\rfloor\Big\},\qquad|\cT|\le\frac{2(R+T)}\ell+8 .
\]
So $\sigma_{\rm lat}(\beta)\ge\lambda\,9^{-k}$ for fixed $\beta,k$. $M$ may depend on $\beta$ and $k$ and need not be small.
\end{theorem}

\paragraph{Proof.}
\medskip\noindent\emph{Step 1: the joint law of centre variables and active sets.}
\begin{lemma}[Centre percolation]\label{ra:joint}
Fix $y$ and let $M_X=\sup_t\Phi_X(t\cdot y)$, $\rho_X(t)=e^{M_X-\Phi_X(t\cdot y)}-1\ge0$. Then
\[
\P(t,\Gamma\,|\,y)=\frac1{\mathcal N(y)}\prod_{X\in\Gamma}\rho_X(t),\qquad t\in\mathbf T,\ \Gamma\text{ a family of subsets }X\text{ of }\Lambda,
\]
is a probability with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item The marginal of $t$ is $\propto e^{-\cS_\Lambda(t\cdot y)}$. If $y$ has the Wilson law, so has $t\cdot y$.
\item Given $(t,y)$ the events $\{X\in\Gamma\}$ are independent, with probabilities $1-e^{\Phi_X(t\cdot y)-M_X}\le p_X(y)$.
\item $\P(\cA\subseteq\Gamma|y)\le\prod_{\cA}p_X(y)$, and under \eqref{ra:prod}, $\P(\cA\subseteq\Gamma)\le\prod_{\cA}q_X$ for every finite $\cA$.
\end{enumerate}
\end{lemma}
\begin{proof}
$\sum_\Gamma\prod_{X\in\Gamma}\rho_X=\prod_X(1+\rho_X)=\prod_Xe^{M_X}\,e^{-\cS_\Lambda(t\cdot y)}$ by Lemma~\ref{ra:loc}. This gives the marginal, and given $t$ the weight is a product with $\P(X\in\Gamma)=\rho_X/(1+\rho_X)$. $M_X-\Phi_X\le\osc\Phi_X$ gives (ii), and (iii) follows by averaging over $t$ and then over $y$. For the second claim in (i), with $D(y)=\sum_se^{-\cS_\Lambda(s\cdot y)}$, which is constant on orbits, and bounded $h$,
\[
\int d\nu_0(y)\,e^{-\cS_\Lambda(y)}\sum_t\frac{e^{-\cS_\Lambda(t\cdot y)}}{D(y)}h(t\cdot y)=\sum_t\int d\nu_0(y)\,\frac{e^{-\cS_\Lambda(t^{-1}\cdot y)}e^{-\cS_\Lambda(y)}}{D(y)}h(y)=\int d\nu_0\,e^{-\cS_\Lambda}h,
\]
by invariance of $\nu_0$.
\end{proof}
\medskip\noindent\emph{Step 2: charge selection.}
For a family $\Gamma$ let $K_\Gamma$ be the set of coarse plaquettes that are in some $X\in\Gamma$. $C_1$ is the group of $\Z_N$-chains of all bonds of $\Lambda$, $C_2(K_\Gamma)$ that of chains of plaquettes of $K_\Gamma$, $\partial:C_2(K_\Gamma)\to C_1$ and $\delta:\mathbf T\to\Z_N^{K_\Gamma}$ its dual, with $\langle t,\partial c\rangle=\langle\delta t,c\rangle$.
\begin{lemma}\label{ra:charge}
If $n\widehat C\notin\partial C_2(K_\Gamma)$, then $\sum_tz^{n\langle t,\widehat C\rangle}\prod_{X\in\Gamma}\rho_X(t)=0$ for almost every $y$.
\end{lemma}
\begin{proof}
In the finite group $C_1$, $\partial C_2(K_\Gamma)$ is the annihilator of $\ker\delta$: it is contained in it, and $|\operatorname{ann}(\ker\delta)|=|\operatorname{im}\delta|=|\operatorname{im}\partial|$. This holds for prime and composite $N$. So there is $s$ with $\delta s=0$ on $K_\Gamma$ and $z^{n\langle s,\widehat C\rangle}\ne1$. By Lemma~\ref{ra:cov}(iii), $\rho_X(t+s)=\rho_X(t)$ for $X\in\Gamma$. Shifting $t$ multiplies the sum by $z^{n\langle s,\widehat C\rangle}$.
\end{proof}
\noindent By Lemmas~\ref{ra:cov}(iv), \ref{ra:joint}(i) and \ref{ra:charge}, and $|W_{R'}|\le1$,
\begin{equation}\label{ra:prob}
|\langle W_{R'}(C)\rangle|\le\P\big(n\widehat C\in\partial C_2(K_\Gamma)\big).
\end{equation}
\medskip\noindent\emph{Step 3: geometry.}
\begin{lemma}[Filling cost]\label{ra:geom}
Let $n\widehat C\in\partial C_2(K_\Gamma)$, and let $\cA$ be the family of all $X\in\Gamma$ joined to $\cT$, that is, connected to $\cT$ by a chain of members of $\Gamma$ in which consecutive ones share a block and the last one meets $\cT$. Then $\sum_{X\in\cA}|X|\ge\lfloor R/\ell\rfloor\lfloor T/\ell\rfloor$.
\end{lemma}
\begin{proof}
\emph{(a) Reduction to $\cA$.} Let $n\widehat C=\partial c$. Assign every plaquette of $\operatorname{supp}c$ to one $X\in\Gamma$ that contains it. Divide $\Gamma$ into classes, two sets being in one class if a chain of members with common blocks joins them. Different classes have disjoint sets of blocks. Let $c_\alpha$ be the part of $c$ assigned to the class $\alpha$. The bonds of $\partial c_\alpha$ have both blocks in blocks of the class, so the supports of the $\partial c_\alpha$ are disjoint. If the class $\alpha$ has no block in $\cT$, then $\partial c_\alpha$ is disjoint from $\operatorname{supp}\widehat C$ by Lemma~\ref{ra:cov}(iv), hence $0$. Drop these $c_\alpha$. The rest is assigned to members of $\cA$ and still has boundary $n\widehat C$.

\emph{(b) Projection.} Let $C$ lie in a $(\mu,\nu)$-plane, and let $\pi$ project coarse bonds and plaquettes parallel to this plane onto $\Z^2$ and send the others to $0$. Then $\pi\partial=\partial\pi$: for a plaquette in directions $(\mu,\varrho)$ the two $\mu$-bonds have the same projection and opposite signs, and a plaquette in two transverse directions has no parallel bond. Of any $\ell$ consecutive links in one direction exactly one crosses a face. So $\pi\widehat C$ is the boundary of an $r\times s$ rectangle $D$, $r\ge\lfloor R/\ell\rfloor$, $s\ge\lfloor T/\ell\rfloor$. If $rs=0$ there is nothing to prove.

\emph{(c) Uniqueness.} $\pi c-n\mathbf 1_D$ is a finite $2$-chain on $\Z^2$ without boundary. Across every bond its values on the two sides agree, and it vanishes far away, so it is $0$. Since $n\not\equiv0$, $\pi c\ne0$ on each of the $rs$ plaquettes of $D$. So $\operatorname{supp}c$ has at least $rs$ plaquettes parallel to $(\mu,\nu)$.

\emph{(d) Capacity.} A coarse plaquette in $X$ parallel to $(\mu,\nu)$ is determined by its lowest block, which belongs to $X$. So $X$ contains at most $|X|$ of them.
\end{proof}
\medskip\noindent\emph{Step 4: counting.}
Let $w_X=q_Xe^{\lambda|X|}$. A family is \emph{rooted at} $J$ if each member is joined to $J$ by members of the family.
\begin{lemma}\label{ra:count}
Let $\Fset$ be a finite collection of sets with $\sup_x\sum_{X\in\Fset,X\ni x}w_Xe^{\kappa(|X|-1)}\le\kappa$. For every finite $J$, $\mathcal B_\Fset(J):=\sum_{\cA\subseteq\Fset\text{ rooted at }J}\prod_{X\in\cA}w_X\le e^{\kappa|J|}$.
\end{lemma}
\begin{proof}
Induction on the number of blocks that occur in $\Fset$ or $J$. $\mathcal B(\varnothing)=1$. Let $x\in J$, $\Fset_x=\{X\in\Fset:X\ni x\}$, and for $\cA$ rooted at $J$ let $\cA_1=\cA\cap\Fset_x$, which can be any subset, with several members, and $\cA_2=\cA\setminus\cA_1$. Put
\[
J'=(J\setminus x)\cup\bigcup_{X\in\cA_1}(X\setminus x),\qquad|J'|\le|J|-1+\sum_{X\in\cA_1}(|X|-1).
\]
$\cA_2$ is rooted at $J'$: take $X\in\cA_2$ and a chain from $X$ to $J$. If no member of the chain contains $x$, the last one meets $J$ in a block other than $x$. Otherwise stop before the first member that contains $x$; the last one kept shares with it a block other than $x$. Moreover $\cA_2\subseteq\Fset\setminus\Fset_x$, where $x$ does not occur, and $\cA\mapsto(\cA_1,\cA_2)$ is injective. By induction
\[
\mathcal B_\Fset(J)\le\sum_{\cA_1\subseteq\Fset_x}\prod_{X\in\cA_1}w_X\,e^{\kappa|J'|}\le e^{\kappa(|J|-1)}\prod_{X\in\Fset_x}\big(1+w_Xe^{\kappa(|X|-1)}\big)\le e^{\kappa(|J|-1)}e^{\kappa}.\qedhere
\]
\end{proof}
\begin{lemma}\label{ra:tubecount}
Under \eqref{ra:bulk}, \eqref{ra:tube}, $\sum_{\cA\text{ rooted at }\cT}\prod_{X\in\cA}w_X\le e^{M|\cT|}$.
\end{lemma}
\begin{proof}
Let $\cA_1$ be the members that meet $\cT$, and $J'=\bigcup_{\cA_1}(X\setminus\cT)$. As before, the other members are rooted at $J'$: before the first member of a chain that meets $\cT$ comes a set disjoint from $\cT$, and the common block is not in $\cT$. By Lemma~\ref{ra:count} for the sets disjoint from $\cT$, the sum is at most
\[
\prod_{X\cap\cT\ne\varnothing}\big(1+w_Xe^{\kappa|X\setminus\cT|}\big)\le\exp\sum_{x\in\cT}\sum_{X\ni x}w_Xe^{\kappa(|X|-1)}\le e^{M|\cT|}.\qedhere
\]
\end{proof}
\medskip\noindent\emph{Conclusion.}
\begin{proof}[Proof of Theorem~\ref{ra:transfer}]
On the event in \eqref{ra:prob} the family $\cA\subseteq\Gamma$ of Lemma~\ref{ra:geom} is rooted at $\cT$ and has $\sum_{\cA}|X|\ge A:=\lfloor R/\ell\rfloor\lfloor T/\ell\rfloor$. Sum over the possible $\cA$ and use Lemma~\ref{ra:joint}(iii):
\[
|\langle W_{R'}(C)\rangle|\le\sum_{\substack{\cA\text{ rooted at }\cT\\\sum|X|\ge A}}\ \prod_{X\in\cA}q_X\le e^{-\lambda A}\sum_{\cA\text{ rooted at }\cT}\ \prod_{X\in\cA}w_X\le e^{M|\cT|-\lambda A}.
\]
A side of $R$ links meets at most $R/\ell+2$ blocks. The bound does not depend on $\Lambda$.
\end{proof}
\noindent\emph{Not used:} tori, twists, the wrapping condition (W), the Tomboulis--Yaffe inequality, reflection positivity, any bound on neutral terms.

\noindent\emph{Computer checks}: the supports in Lemma~\ref{ra:supp}(i) for $k=1,2$; Lemma~\ref{ra:cov}(ii) for $k=2$ on $6\times10^4$ random plaquettes; Lemma~\ref{ra:joint}(iii) by exact enumeration in $200$ small $\Z_2$ models. All agree. They are tests, not proofs.

\paragraph{Consequences.}\label{ra:cons}
\begin{corollary}[Physical tension]\label{ra:phys}
If Hypothesis~\ref{ra:hyp} holds along $\beta(a)$ with fixed $\kappa,\lambda>0$ at depths with $3^{k(a)}a\le\ell_0$ and any finite $M(a)$, then $\sigma_{\rm phys}\ge\lambda/\ell_0^2$.
\end{corollary}
\begin{proof}
$a^{-2}\sigma_{\rm lat}\ge\lambda(3^ka)^{-2}$. $M(a)$ drops out because $R,T\to\infty$ first.
\end{proof}
\begin{corollary}[Depth]\label{ra:deep}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Hypothesis~\ref{ra:hyp} at depth $k$ requires $9^k\ge\lambda/\sigma_{\rm lat}(\beta)$, with $\sigma_{\rm lat}$ of the same free-boundary state. This is Theorem~\ref{ra:transfer} read backwards.
\item CONDITIONAL on equality of $\sigma_{\rm lat}$ for free-boundary and torus limits: $9^k\ge c_N\lambda\beta/\log\beta$. (For torus limits $\sigma_{\rm lat}\le C_N\beta^{-1}\log\beta$, by reflection positivity; Proposition~\ref{ua:traj}(i).)
\end{enumerate}
\end{corollary}
\noindent\emph{Length and depth.} The block side is $\ell=3^k$. If $\sigma_{\rm lat}$ is exponentially small in $\beta$, as asymptotic freedom suggests, (i) makes the \emph{length} $\ell$ at least exponentially large in $\beta$. That is the same as a \emph{depth} $k$ at least linear in $\beta$. It is an expectation, not a result.
\begin{proposition}[Necessary test, $N=2$]\label{ra:test}
Let $f_b$ be the sign of $\Tr V_b\Sigma_b$, $\Sigma_b$ the sum of the staples of $b$. If \eqref{ra:prod} and \eqref{ra:bulk} hold with $\cT=\varnothing$ in the volume considered, then
\[
|\langle f_b\rangle|\le\sum_{X\ni x,\,|X|\ge4}q_X\le\kappa\,e^{-3\kappa-4\lambda}<\frac1{3e}=0.1227 ,\qquad x\text{ a block of }b .
\]
\end{proposition}
\begin{proof}
Let $t_b$ change the sign of $V_b$ only. $\Sigma_b$ does not contain $b$, so $f_b(t_b\cdot V)=-f_b(V)$. By Lemma~\ref{ra:joint}(i), $\langle f_b\rangle=\E\sum_{t,\Gamma}\P(t,\Gamma|V)f_b(t\cdot V)$. If no $X\in\Gamma$ contains a coarse plaquette through $b$, then $\delta t_b=0$ on $K_\Gamma$, all $\rho_X$, $X\in\Gamma$, are invariant under $t\mapsto t+t_b$, and the sum over $t$ is $0$. So $|\langle f_b\rangle|$ is at most the probability that some $X\in\Gamma$ contains such a plaquette. Such an $X$ contains $x$ and has at least four blocks. By Lemma~\ref{ra:joint}(iii) with one-element families, the probability is at most $\sum q_X$ over these $X$, and in \eqref{ra:bulk} each has a weight at least $e^{3\kappa+4\lambda}$. Finally $\max_\kappa\kappa e^{-3\kappa}=\frac1{3e}$.
\end{proof}
\noindent NUMERICAL, $SU(2)$, one $54^4$ torus per coupling, cold start, $14$ thermalization and $12$ measurement cycles, naive errors: $\langle f_b\rangle$ after one, two, three steps is $0.9921(1)$, $0.562(5)$, $0.125(67)$ at $\beta=2.6$ and $0.9973(1)$, $0.840(3)$, $0.008(68)$ at $\beta=2.7$. So the hypothesis, taken on these tori, is rejected at one and two steps. At three steps it is not rejected; the coarse lattice has two sites per side and the errors are large, so this is not evidence for it.

\paragraph{The bottleneck.}\label{ra:bott}
The open input is \eqref{ra:prod}, uniformly over \emph{all} finite families, in the fine Wilson measure, together with the sums \eqref{ra:bulk} and \eqref{ra:tube}.
\begin{proposition}[Small means are not enough]\label{ra:small}
There are $\Z_2$ mixtures in which $\E p_P\le2\varepsilon$ for every plaquette $P$, $\varepsilon$ as small as one likes, all $p_X$ of larger sets are $0$, and Wilson loops have a perimeter law. So \eqref{ra:prod} cannot be replaced by a bound on single means.
\end{proposition}
\begin{proof}
With probability $\varepsilon$, independent of everything else, let the plaquette coupling on the whole lattice be a large $K$, and otherwise $0$. In the measure so defined, as a $\Z_2$ gauge theory with one global random coupling, $\E p_P=\varepsilon(1-e^{-2K})$. By \ref{se:thm:counter}(ii), $\langle W(C)\rangle\ge\varepsilon e^{-c(K)|C|}$. The product fails: $\E\prod_{\cA}p_P=\varepsilon(1-e^{-2K})^{|\cA|}$.
\end{proof}
\noindent This is a model for the mechanism (coexistence of a confined and a deconfined regime), not a statement about $SU(N)$.
\begin{lemma}[A sufficient conditional form]\label{ra:seq}
If for every $X$, almost surely, $\E\big[p_X\,\big|\,p_{X'},X'\ne X\big]\le q_X$, then \eqref{ra:prod} holds. For the sets of one fixed shape it is enough to have a product bound for families at mutual distance $\ge d$: if such families satisfy $\E\prod p_X\le\varepsilon^{|\cA|}$, then all families of that shape satisfy \eqref{ra:prod} with $q=\varepsilon^{1/\chi}$, $\chi=\chi(d)$ the number of colours that separate them.
\end{lemma}
\begin{proof}
The first claim: condition on all but one factor and iterate. The second: divide $\cA$ into $\chi$ families $\cA_i$ of separated sets. By H\"older's inequality and $p_X^\chi\le p_X$, $\E\prod_\cA p_X\le\prod_i(\E\prod_{\cA_i}p_X)^{1/\chi}\le\varepsilon^{|\cA|/\chi}$.
\end{proof}
\noindent So for plaquette-sized sets the first target is: \emph{separated} plaquette activities have a product bound, at some $k(\beta)$, with small $\varepsilon$. For larger sets $\chi$ grows with the size, and the lemma alone does not give \eqref{ra:bulk}.

\emph{Uniform or averaged.} The averaged form is the one to pursue. There is a possible reason why the supremum over fields may fail at intermediate depths: a block field with constant centre flux, $V_P=-1$ on all plaquettes of one orientation, has fine representatives with a free global colour direction. If that direction orders, the effective action is non-local at this $V$. This is a question and not a result; at the final depth nothing is excluded.

\noindent\emph{Thick slabs.} \begin{proposition}\label{ra:slab}
If slabs of $n$ layers satisfy the bound of \S\ref{ts:sec}, uniform or averaged as in \ref{ts:thm:one}(v), in the form $Ce^{-\mu R/n}$ with fixed $C,\mu>0$, then $\sigma_{\rm lat}(\beta)\ge\mu/n^2$. So $n(\beta)\ge(\mu/\sigma_{\rm lat}(\beta))^{1/2}$ is necessary.
\end{proposition}
\begin{proof}
\ref{ts:thm:one}(ii), (v) give the tension $m/n$ with $m=\mu/n$.
\end{proof}

\paragraph{Status}
\begin{center}\small\begin{tabular}{@{}p{9.4cm}p{5.6cm}@{}}\toprule
Lemmas \ref{ra:supp}--\ref{ra:cov}: supports, locality, covariance & PROVED\\
Lemma \ref{ra:joint}: joint law and product domination & PROVED\\
Lemmas \ref{ra:charge}--\ref{ra:tubecount}: selection, geometry, counting & PROVED\\
Theorem \ref{ra:transfer}, Corollary \ref{ra:phys} & CONDITIONAL on Hypothesis \ref{ra:hyp}\\
Corollary \ref{ra:deep}(i); (ii) & PROVED; CONDITIONAL\\
Propositions \ref{ra:test}, \ref{ra:small}, \ref{ra:slab}, Lemma \ref{ra:seq} & PROVED\\
Mass gap, continuum limit & not addressed\\\bottomrule
\end{tabular}\end{center}
\noindent ``PROVED'' means: proof written out here by the drafting system, not independently verified.

\subsection{The centre norm under one blocking step}\label{sb:sec}\label{sa:sec}
\noindent\ainote Whether the criterion $(\mathrm X_{\mathrm c})$ below holds at some depth $k(\beta)\to\infty$ is not decided.

\paragraph{1. Definitions.}
\emph{Lattices.} $\Lambda$ is a four-dimensional torus with sides $3L_\mu$, $\Lambda'$ the coarse torus with sides $L_\mu\ge3$. Links are oriented in the positive directions. Sites of $\Lambda$ are $3x+v$, $x\in\Lambda'$ a block, $v\in\{-1,0,1\}^4$. A fine link is \emph{interior} if both ends are in one block and \emph{crossing} otherwise. $G=SU(N)$, $z=e^{2\pi i/N}$.

\emph{Chains.} $C_1,C_1'$ are the groups of $1$-chains with coefficients in $\Z_N$ of $\Lambda,\Lambda'$, and $C^1,C^{1\prime}$ the groups of functions from links to $\Z_N$. The pairing is $\langle\omega,j\rangle=\sum_l\omega(l)j(l)\in\Z_N$. $(\omega U)_l=z^{\omega(l)}U_l$. $\operatorname{supp}j$ is the set of links with $j(l)\ne0$, $s(j)=|\operatorname{supp}j|$, $\mathsf a(j)=\min\{|\operatorname{supp}c|:\partial c=j\}$ and $\mathsf a(j)=\infty$ if $j$ is not a boundary.

\emph{Paths.} For the coarse bond $b=(x,x+e_\mu)$ and $r\in\{-1,0,1\}^{\{\nu\ne\mu\}}$ with $|r|:=\sum|r_\nu|\le2$ (these are $19$ values), the path $\gamma=\gamma_{b,r}$ starts at $3x$, makes the steps $r_\nu e_\nu$ in increasing order of $\nu$, then three steps $+e_\mu$, then the steps $-r_\nu e_\nu$ in decreasing order, and ends at $3x+3e_\mu$. As a chain it has the coefficient $+1$ on a link traversed forwards and $-1$ on one traversed backwards. No link occurs twice. Its only crossing link is the second of the three, $m(\gamma)$, with coefficient $+1$. $U_\gamma$ is the ordered product, $Q(U)_b=\Pi\big(\frac1{19}\sum_rU_{\gamma_{b,r}}\big)$ with $\Pi$ the projection to $SU(N)$, $\Pi(\zeta A)=\zeta\Pi(A)$ for $\zeta\in\Z_N$ and $\Pi(gAh)=g\Pi(A)h$ for $g,h\in SU(N)$. $\Pi$ is defined off a null set.

\emph{Two transformations.} For $t\in C^{1\prime}$ let $\mathsf F(t)\in C^1$ equal $t(b)$ on the $27$ crossing links of $b$ and $0$ on interior links. Its dual is $C_1\to C_1'$, $j\mapsto\hat\jmath$, $\hat\jmath(b)=\sum_{l\text{ crossing }b}j(l)$, so $\langle\mathsf F(t),j\rangle=\langle t,\hat\jmath\rangle$. As each path of $b$ crosses the face of $b$ once and no other, $Q(\mathsf F(t)U)=tQ(U)$. Let $\mathsf M\subseteq C_1$ be the subgroup generated by all paths and $\mathcal H=\{\omega\in C^1:\langle\omega,\gamma\rangle=0\text{ for all paths}\}$.

\emph{Measures.} $\eta_V$ is the conditional law of $U$ under product Haar measure given $Q(U)=V$, a regular conditional probability. All statements hold for almost every $V$.

\emph{Actions.} $S_k$ is a bounded real function of $U$, and
\[
S_{k,j}(U)=\frac1{|C^1|}\sum_{\omega\in C^1}z^{-\langle\omega,j\rangle}S_k(\omega U),\qquad S_k(\omega U)=\sum_{j\in C_1}z^{\langle\omega,j\rangle}S_{k,j}(U).
\]
We call $f$ of \emph{charge} $j$ if $f(\omega U)=z^{\langle\omega,j\rangle}f(U)$ for all $\omega$; $S_{k,j}$ is of charge $j$. A function is \emph{neutral} if it has charge $0$. We assume $S_{k,j}=0$ unless $j$ is a boundary. For the exact blocked Wilson action this is Corollary~\ref{ce:cor:bd}.

\emph{The norm.} Since $S_k$ is real, $S_{k,-j}=\overline{S_{k,j}}$. Classes are $[j]=\{j,-j\}$, $j\ne0$, and
\begin{equation}\label{sb:eq:pair}
\Psi_{[j]}=S_{k,j}+S_{k,-j}=2\Re S_{k,j}\ \text{ if }j\ne-j,\qquad\Psi_{[j]}=S_{k,j}\ \text{ if }j=-j .
\end{equation}
So $S_k-S_{k,0}=\sum_{[j]}\Psi_{[j]}$ in all cases. With $w(j)=\kappa s(j)+\lambda\mathsf a(j)$, $\kappa,\lambda\ge0$,
\[
\delta_k=\delta_k(\kappa,\lambda)=\sup_l\sum_{[j]:\,l\in\operatorname{supp}j}\|\Psi_{[j]}\|_\infty e^{w(j)},\qquad\delta_k^{\rm abs}=\sup_l\sum_{j:\,l\in\operatorname{supp}j}\|S_{k,j}\|_\infty e^{w(j)} .
\]

\begin{lemma}[Coefficients and pairs]\label{sb:lem:pair}
Let $m\ge2$ be the order of $j$ in $C_1$. Then $\|S_{k,j}\|_\infty\le\frac{c_m}2\|\Psi_{[j]}\|_\infty$ if $m\ge3$, with $c_m=1/\cos\frac\pi m$ for even $m$ and $c_m=1/\cos\frac\pi{2m}$ for odd $m$, and $\|S_{k,j}\|_\infty=\|\Psi_{[j]}\|_\infty$ if $m=2$. The constant is attained; its largest value is $c_4=\sqrt2$. Hence $\delta_k\le\delta_k^{\rm abs}\le\sqrt2\,\delta_k$, for every volume, coupling and neutral part, and $|\E[S_{k,j}|\cdot]|\le\frac1{\sqrt2}\|\Psi_{[j]}\|_\infty$ for every conditional mean, $m\ge3$.
\end{lemma}
\begin{proof}
$\omega\mapsto\langle\omega,j\rangle$ maps $C^1$ onto the subgroup of $\Z_N$ of order $m$. So the phases $z^{\langle\omega,j\rangle}$ are all $m$-th roots of unity, and $\sup_\omega|\Psi_{[j]}(\omega U)|=2|S_{k,j}(U)|\max_{\zeta^m=1}|\cos(\arg S_{k,j}(U)+\arg\zeta)|$. The directions $\pm\zeta$ divide the circle into arcs of length $\frac{2\pi}m$ for even $m$ and $\frac\pi m$ for odd $m$. So the maximum is at least $\cos\frac\pi m$, resp.\ $\cos\frac\pi{2m}$, with equality in the middle of an arc. Null sets are preserved by the finitely many $\omega$. $\cos\frac\pi m\ge\cos\frac\pi4$ for even $m\ge4$ and $\cos\frac\pi{2m}\ge\cos\frac\pi6$ for odd $m\ge3$. For $m=2$, $S_{k,j}$ is real. A function with $S_{k,j}$ of constant argument on orbit representatives shows that $c_m$ is attained. The lower bound $\delta_k\le\delta_k^{\rm abs}$ is the triangle inequality, and for $j\ne-j$ both $j$ and $-j$ count in $\delta_k^{\rm abs}$.
\end{proof}

\paragraph{The criterion.}
In the norm above, with the essential supremum over \emph{all} $V$,
\[
\textbf{Criterion }(\mathrm X_{\rm c}):\qquad \kappa\ \ge\ \delta\,(1+e^\delta),\quad\delta=\delta_k(\kappa,\lambda),\ \lambda>0,\ \text{on every torus with sides}\ge3 .
\]
The filling form \ref{dz:thm:fill} asks for $\delta_k(\kappa,0)<\delta_\kappa$ and $\delta_k(\kappa,\lambda)<\infty$ for some $\lambda>0$, where $\delta_\kappa(1+e^{\delta_\kappa})=\kappa$; it implies $(\mathrm X_{\rm c})$ with a smaller $\lambda$. \emph{Threshold in one number:} either form implies, for the shift $t_b$ of one bond by one unit,
\begin{equation}\label{sa:D}
|S_k(t_bV)-S_k(V)|\le2\sum_{[j]\ni b}\|\Psi_{[j]}\|_\infty\le2\delta e^{-4\kappa}<0.0868\qquad\text{for almost every }V .
\end{equation}

\paragraph{2. The exact recursion.}
\[
S_{k+1}(V)=-\log\int e^{-S_k(U)}\,d\eta_V(U),\qquad d\mu_V=e^{S_{k+1}(V)-S_k(U)}\,d\eta_V(U),\qquad d\mu^0_V=\frac{e^{-S_{k,0}}d\eta_V}{\int e^{-S_{k,0}}d\eta_V}.
\]
$\E_V$, $\E^0_V$ are the means for $\mu_V$, $\mu^0_V$. $e^{-S_k}$ is bounded above and below by positive constants on a finite torus, so all logarithms are real logarithms of positive numbers.
\begin{proposition}[Recursion]\label{sb:prop:rec}
$\mathsf F(t)_*\eta_V=\eta_{tV}$, and with the real function $A_t(U)=S_k(\mathsf F(t)U)-S_k(U)=\sum_j(z^{\langle t,\hat\jmath\rangle}-1)S_{k,j}(U)$,
\[
S_{k+1}(tV)-S_{k+1}(V)=-\log\E_V\big[e^{-A_t}\big].
\]
A component with $\hat\jmath=0$ does not contribute to $A_t$. If $S_k$ is neutral, so is $S_{k+1}$. $S_{k+1,i}=0$ unless $i$ is a boundary.
\end{proposition}
\begin{proof}
$\mathsf F(t)$ preserves product Haar measure and maps the fibre over $V$ to the one over $tV$; uniqueness of conditional probabilities gives the first claim. So $\int e^{-S_k}d\eta_{tV}=\int e^{-S_k(\mathsf F(t)U)}d\eta_V=e^{-S_{k+1}(V)}\E_V[e^{-A_t}]$. The Fourier form is the inversion formula with $\omega=\mathsf F(t)$ and $\langle\mathsf F(t),j\rangle=\langle t,\hat\jmath\rangle$. $A_t$ is a difference of real functions, although its terms are complex. If $\delta t=0$ then $\langle t,\hat\jmath\rangle=0$ for all boundaries $j$, since $\widehat{\partial c}=\partial\hat c$ with $\hat c(P)$ the sum of $c$ over the $9$ plaquettes whose four sites lie in the four blocks of $P$. So $A_t=0$, and $S_{k+1,i}\ne0$ only if $\langle t,i\rangle=0$ for all closed $t$, that is, by Lemma~\ref{mc:lem:dual}, if $i$ is a boundary.
\end{proof}

\paragraph{3. Selection.}
\begin{lemma}[Path module]\label{sb:lem:mod}\emph{(Every $N\ge2$.)}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item All paths together are linearly independent over $\Z$, and $\mathsf M\cong\Z_N^{\#\text{paths}}$. All invariant factors of the integer matrix of the paths are $1$.
\item For a block $B$ let $\gamma|_B$ be the part of $\gamma$ on interior links of $B$. The $152$ chains $\gamma|_B$, $\gamma$ a path of one of the $8$ bonds at $B$, are independent over $\Z$, with invariant factors $1$. In particular $\sum n_\gamma\gamma|_B=0$ in $\Z_N$-chains implies $n_\gamma=0$ for all of them.
\item $\{j\in C_1:\langle\omega,j\rangle=0\ \forall\omega\in\mathcal H\}=\mathsf M$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The crossing link $m(\gamma)$ lies on no other path: a path of $b$ crosses the face of $b$ at the offset $r$ only, and no other face. So the matrix has a unit submatrix of full rank.

(ii) Put the centre of $B$ at $0$. The part of $\gamma$ in $B$ is a lattice path from $0$ to a point $y$, traversed in one of the two directions: first the coordinates $r_\nu$ are switched on one at a time, then $y_\mu=\pm1$. $(\mu,y)$ determines $\gamma$. Let $|y|\in\{1,2,3\}$ be the number of nonzero coordinates. Every step adds one nonzero coordinate. So the last link $e(\gamma)=\{y-y_\mu e_\mu,y\}$ joins levels $|y|-1$ and $|y|$, and $\gamma'|_B$ contains it only if $|y'|>|y|$ or $\gamma'=\gamma$: for $|y'|=|y|$ the only link of $\gamma'|_B$ at the top level is $e(\gamma')$, and $e(\gamma')=e(\gamma)$ gives $y'=y$, $\mu'=\mu$. The links $e(\gamma)$ are different. Ordered by decreasing $|y|$, the minor on the columns $e(\gamma)$ is triangular with $\pm1$ on the diagonal.

(iii) $\mathcal H$ is the annihilator of $\mathsf M$ under the perfect pairing $C^1\times C_1\to\Z_N$. In a finite abelian group with a perfect pairing into $\Z_N$, $|\operatorname{Ann}(\mathsf M)|=|C_1|/|\mathsf M|$ (characters of $C_1/\mathsf M$). Twice: $|\operatorname{Ann}(\operatorname{Ann}\mathsf M)|=|\mathsf M|$. It contains $\mathsf M$, so it equals $\mathsf M$. No division in $\Z_N$ is used.
\end{proof}
\begin{proposition}[First-order selection]\label{sb:prop:sel}
Let $S_{k,0}$ be any bounded neutral function. $\mathcal H$ preserves $\eta_V$ and $\mu^0_V$. If $f$ is integrable and of charge $j\notin\mathsf M$, then $\E^0_V[f]=0$. If $f$ is of charge $j$, then $\E^0_{tV}[f]=z^{\langle t,\hat\jmath\rangle}\E^0_V[f]$.
\end{proposition}
\begin{proof}
For $\omega\in\mathcal H$ each $U_\gamma$ is unchanged, so $Q(\omega U)=Q(U)$. Haar measure is invariant, so $\omega_*\eta_V=\eta_V$, and $S_{k,0}(\omega U)=S_{k,0}(U)$ gives $\omega_*\mu^0_V=\mu^0_V$. This was not an assumption. Hence $\E^0_V[f]=z^{\langle\omega,j\rangle}\E^0_V[f]$, and by Lemma~\ref{sb:lem:mod}(iii) some $\omega\in\mathcal H$ has $\langle\omega,j\rangle\ne0$. The last claim is $\mathsf F(t)_*\mu^0_V=\mu^0_{tV}$.
\end{proof}

\paragraph{4. Geometry.}
\begin{proposition}[Excess]\label{sb:prop:geo}\emph{(Every $N\ge2$, every torus with $L_\mu\ge3$.)}
Let $j\in\mathsf M$ be a boundary with $\hat\jmath\ne0$, and $\mathsf v$ the number of blocks at which $\hat\jmath$ has a bond. Then $\mathsf v\ge4$ and
\[
s(j)\ \ge\ s(\hat\jmath)+\mathsf v\ \ge\ s(\hat\jmath)+4,\qquad\mathsf a(j)\ \ge\ \mathsf a(\hat\jmath)+\lceil\mathsf v/2\rceil\ \ge\ \mathsf a(\hat\jmath)+2 .
\]
For $\hat\jmath=\pm\partial P$ the minimum of $s(j)$ is exactly $8$ and that of $\mathsf a(j)$ exactly $3$, for every $N$. So the constants $4$ and $2$ are sharp.
\end{proposition}
\begin{proof}
\emph{Injection.} Write $j=\sum n_\gamma\gamma$. By the proof of Lemma~\ref{sb:lem:mod}(i), $j(m(\gamma))=n_\gamma$, and $j$ vanishes on crossing links that are on no path. So $\hat\jmath(b)=\sum_{\gamma\text{ of }b}n_\gamma$. For $b\in\operatorname{supp}\hat\jmath$ let $\iota(b)=m(\gamma)$ with the first $\gamma$ of $b$ such that $n_\gamma\ne0$. $\iota$ is injective, since crossing links of different bonds differ, and its values are crossing links in $\operatorname{supp}j$.

\emph{Extra links.} Let $B$ be a block with a bond $b\in\operatorname{supp}\hat\jmath$. Some path $\gamma$ of $b$ has $n_\gamma\ne0$. The paths with interior links in $B$ are the $152$ of the bonds at $B$. By Lemma~\ref{sb:lem:mod}(ii) the restriction of $j$ to the interior links of $B$ is not $0$, whatever cancels on shared links. Choose one link $\epsilon(B)\in\operatorname{supp}j$ there. Interior links of different blocks are different, and no interior link is in the image of $\iota$. This gives $s(j)\ge s(\hat\jmath)+\mathsf v$.

\emph{$\mathsf v\ge4$.} $\hat\jmath=\partial\hat c$ is a nonzero boundary, so every block at which it has a bond has at least two, and $\operatorname{supp}\hat\jmath$ contains a cycle of the graph $\Lambda'$. The sides are at least $3$, so the graph is simple, and a cycle with fewer than four vertices is a triangle $e+e'+e''=0$ of signed unit steps, which needs $e=e'=e''$ and $L_\mu=3$: a line that winds once in the direction $\mu$. If $\mathsf v=3$, $\hat\jmath$ is supported on such a line and is $n$ times it. It pairs to $n$ with the closed cochain that is $1$ on the $\mu$-bonds across one hyperplane, and a boundary pairs to $0$. So $n=0$, a contradiction.

\emph{Area.} Let $\partial c=j$, $|\operatorname{supp}c|=\mathsf a(j)$. A fine plaquette has its sites in four blocks (\emph{attached}; its four links are crossing), in two blocks (two crossing links and one interior link in each of the two blocks), or in one block. Only attached plaquettes contribute to $\hat c$, so $\mathsf a(\hat\jmath)\le|\operatorname{supp}\hat c|\le$ the number of attached plaquettes in $\operatorname{supp}c$. The links $\epsilon(B)$ lie in $\operatorname{supp}\partial c$, hence in plaquettes of $\operatorname{supp}c$ that are not attached, and each of those has interior links in at most two blocks. So there are at least $\lceil\mathsf v/2\rceil$ of them.

\emph{Sharpness.} Let $P$ have the corners $0,e_1,e_1+e_2,e_2$, in block units, and take $j=\gamma_1+\gamma_2-\gamma_3-\gamma_4$ with $\gamma_1$ of the bond $(0,e_1)$ with $r=0$, $\gamma_2$ of $(e_1,e_1+e_2)$ with $r=-e_1$, $\gamma_3$ of $(e_2,e_1+e_2)$ with $r=0$, and $\gamma_4$ of $(0,e_2)$ with $r=+e_1$. On integer chains, $\gamma_4$ is $e_1$, then three steps $e_2$, then $-e_1$, and $\gamma_2$ is $-e_1$, three steps $e_2$, $+e_1$. The links from $0$ to $e_1$, from $2e_1$ to $3e_1$, and those shifted by $3e_2$, cancel. What is left is the boundary of the strip of fine sites $\{1,2\}\times\{0,1,2,3\}$, with $8$ links and $3$ plaquettes. All coefficients are $\pm1$, so this holds in every $\Z_N$. The lower bounds are $4+4$ and $1+2$.
\end{proof}
\noindent\emph{Remarks.} (a) For currents that are closed but not boundaries the argument gives only $s(j)\ge s(\hat\jmath)+3$ on tori with a side $3$, because a winding line touches three blocks. Such currents do not occur in $S_k$. (b) A single attached plaquette $p$ has $\widehat{\partial p}=\partial P$ and no interior link, so $\partial p\notin\mathsf M$: it has $s=4$ and does not contribute at first order.

\paragraph{5. First-order contraction.}
Let $A=S_k-S_{k,0}=\sum_{[j]}\Psi_{[j]}$, $S^{(s)}=S_{k,0}+sA$, $S^{(s)}_{k+1}(V)=-\log\int e^{-S^{(s)}}d\eta_V$ and $\mathcal L=\frac d{ds}S^{(s)}_{k+1}|_{s=0}=\E^0_V[A]$. Put
\[
q_1=e^{-4\kappa-2\lambda},\qquad q=19\,q_1 .
\]
\begin{theorem}[Contraction]\label{sb:thm:lin}\emph{(For every bounded neutral $S_{k,0}$.)}
The components are $\mathcal L_i(V)=\sum_{j\in\mathsf M,\,\hat\jmath=i}\E^0_V[S_{k,j}]$. Moreover
\[
\delta[\mathcal L](\kappa,\lambda)\ \le\ 19\,e^{-4\kappa-2\lambda}\,\delta_k(\kappa,\lambda)
\]
in the norm of \eqref{sb:eq:pair}, for every volume with $L_\mu\ge3$ and every coupling. The factor is less than $1$ if and only if $4\kappa+2\lambda>\log19=2.944\ldots$
\end{theorem}
\begin{proof}
The sums are finite. The formula for $\mathcal L_i$ is Proposition~\ref{sb:prop:sel}. Let $i\ne0$ be a boundary, $J_i$ the set of boundaries $j\in\mathsf M$ with $\hat\jmath=i$.

\emph{Pairs.} If $i\ne-i$, then $J_i\cap J_{-i}=\varnothing$ and $-J_i=J_{-i}$. So every $j\in J_i$ has $j\ne-j$, and $\Psi^{\mathcal L}_{[i]}=\mathcal L_i+\mathcal L_{-i}=\sum_{j\in J_i}\E^0_V[S_{k,j}+S_{k,-j}]=\sum_{j\in J_i}\E^0_V[\Psi_{[j]}]$, one term for each class $[j]$ with $\pm\hat\jmath=i$. If $i=-i$, then $J_i=-J_i$, and $\Psi^{\mathcal L}_{[i]}=\mathcal L_i=\sum_{j\in J_i}\E^0_V[S_{k,j}]$. Collecting $j$ and $-j$, this is again $\sum_{[j]\subset J_i}\E^0_V[\Psi_{[j]}]$, by \eqref{sb:eq:pair}. In both cases
\begin{equation}\label{sb:eq:Li}
\|\Psi^{\mathcal L}_{[i]}\|_\infty\le\sum_{[j]:\,j\in\mathsf M,\ [\hat\jmath]=[i]}\|\Psi_{[j]}\|_\infty .
\end{equation}
\emph{Weights.} By Proposition~\ref{sb:prop:geo}, $w(i)\le w(j)-4\kappa-2\lambda$ for these $j$.

\emph{Multiplicity.} Fix a coarse bond $b$. If $b\in\operatorname{supp}i$, every such $j$ contains at least one of the $19$ links $m(\gamma)$, $\gamma$ of $b$. Each class $[j]$ belongs to one class $[i]$. So
\[
\sum_{[i]\ni b}\|\Psi^{\mathcal L}_{[i]}\|_\infty e^{w(i)}\le q_1\sum_{\gamma\text{ of }b}\ \sum_{[j]:\,m(\gamma)\in\operatorname{supp}j}\|\Psi_{[j]}\|_\infty e^{w(j)}\le19\,q_1\,\delta_k .\qedhere
\]
\end{proof}
\noindent No property of $S_{k,0}$ except boundedness and neutrality is used. In the other convention, $\Psi_{[j]}=S_{k,j}+S_{k,-j}$ also for $j=-j$, a class $i=-i$ with $j\ne-j$ costs a factor $2$, and the constant is $38$.

\paragraph{6. The remainder.}
\begin{proposition}[Exact remainder]\label{sb:prop:rem}
$\displaystyle S_{k+1}=S^{(0)}_{k+1}+\mathcal L-\int_0^1(1-s)\operatorname{Var}^{(s)}_V(A)\,ds$, the variance for $\mu^{(s)}_V\propto e^{-S^{(s)}}\eta_V$. $S^{(0)}_{k+1}$ is neutral.
\end{proposition}
\begin{proof}
$f(s)=-\log\int e^{-S_{k,0}-sA}d\eta_V$ is smooth, because $A$ is bounded, with $f'(s)=\E^{(s)}_V[A]$, $f''(s)=-\operatorname{Var}^{(s)}_V(A)$. Use $f(1)=f(0)+f'(0)+\int_0^1(1-s)f''(s)ds$.
\end{proof}
\noindent Let $\Cov^0_V(f,g)=\E^0_V[fg]-\E^0_V[f]\E^0_V[g]$, without complex conjugation.
\begin{proposition}[Covariance selection]\label{sb:prop:cov}
If $j+j'\notin\mathsf M$, then $\Cov^0_V(f,g)=0$ for all $f,g$ of charges $j,j'$ and every neutral $S_{k,0}$. If $j+j'\in\mathsf M$, this is false in general: either both $j,j'\notin\mathsf M$, and then $\Cov^0_V(f,g)=\E^0_V[fg]$, which is $\E^0_V|f|^2$ for $j'=-j$, $g=\bar f$; or both are in $\mathsf M$. Charge selection gives no decay in the distance of $j$ and $j'$.
\end{proposition}
\begin{proof}
$fg$ has charge $j+j'$. If it is not in $\mathsf M$, then not both $j,j'$ are, and both terms vanish by Proposition~\ref{sb:prop:sel}. $\mathsf M$ is a group, so $j+j'\in\mathsf M$ leaves the two cases. The last sentence is Theorem~\ref{sb:thm:no}.
\end{proof}
\begin{lemma}[The fibre is a product]\label{sb:lem:prod}
Under product Haar measure the interior links, the path holonomies $U_\gamma$ of all paths, and the crossing links that are on no path are independent and Haar distributed, and they are coordinates for $U$. Given $V$, the interior links and the unused crossing links are unchanged, and the families $(U_\gamma)_{\gamma\text{ of }b}$ are independent for different $b$, with a law that depends on $V_b$ only. Hence functions of links in disjoint sets of blocks are independent under $\eta_V$. For $N=2$, $\int U_\gamma\,d\eta_V=c_0V_b$ with $c_0=\frac1{19}\E|g_1+\dots+g_{19}|>0$, $g_r$ independent uniform unit vectors of $\R^4$ ($c_0\approx0.216$).
\end{lemma}
\begin{proof}
$U_\gamma=a_\gamma U_{m(\gamma)}a'_\gamma$ with $a_\gamma,a'_\gamma$ products of interior links of the two blocks of $b$. The $m(\gamma)$ are different links. Given the interior links, $(U_{m(\gamma)})\mapsto(U_\gamma)$ is a product of translations, which preserves Haar measure. $V_b$ is a function of the $U_\gamma$, $\gamma$ of $b$, only. A function of links in a set $Z$ of blocks (both ends in $\bigcup Z$) is a function of the coordinates of $Z$ and its bonds. For $N=2$, $\sum_\gamma U_\gamma=\varrho_bV_b$, $\varrho_b\ge0$. By invariance under left translation, $\varrho_b$ and $V_b$ are independent, and the $19$ holonomies are exchangeable, so $\int U_\gamma d\eta_V=\frac1{19}\E[\varrho_b]V_b$.
\end{proof}
\begin{theorem}[No quadratic bound for general neutral parts]\label{sb:thm:no}
Let $N=2$. For no $q',C<\infty$ and no $\kappa,\lambda\ge0$ does $\delta_{k+1}\le q'\delta_k+C\delta_k^2$ hold for all volumes and all bounded actions $S_k$ as in no.~1, even if all $\Psi_{[j]}$ are local, with $\delta_k$ as small as one likes.
\end{theorem}
\begin{proof}
\emph{Construction.} Take $n$ coarse plaquettes $P_1,\dots,P_n$ with pairwise disjoint sets of blocks. Let $f_x$ be $\frac12\Tr$ of the holonomy around $P_x$ along the four straight paths ($r=0$), of charge $j_x$ with $s=12$, $\mathsf a\le9$, $\hat\jmath_x=\partial P_x$. By Lemma~\ref{sb:lem:prod}, $m_x(V):=\int f_xd\eta_V=c_0^4\,\frac12\Tr V_{P_x}$. Let $\theta=\frac14c_0^4$, $h_x=\mathbf 1\{|f_x|<\theta\}$, $p_x(V)=\int h_xd\eta_V$, $g_x=\frac12(h_x-p_x(Q(U)))$. $h_x,p_x,g_x$ are neutral, $|g_x|\le\frac12$ and $\int g_xd\eta_V=0$. Put
\[
S_{k,0}=-\log\Big[\tfrac12\prod_x(1+g_x)+\tfrac12\prod_x(1-g_x)\Big],\qquad S_k=S_{k,0}+\varepsilon\sum_xf_x .
\]
$S_{k,0}$ is bounded and neutral, and $\delta_k\le\varepsilon e^{12\kappa+9\lambda}$, whatever $n$ is.

\emph{Fluctuations.} $c_x(V):=\int g_xf_xd\eta_V=\frac12\big(\int h_xf_xd\eta_V-p_xm_x\big)$, so $|c_x|\ge\frac12p_x(|m_x|-\theta)$. On $\mathcal V_x=\{|\frac12\Tr V_{P_x}|\ge\frac12\}$, $|m_x|\ge2\theta$. $p_x>0$ almost everywhere: given $V$, the law of $(U_\gamma)_{\gamma\text{ of }b}$ has a positive density on $\{\sum U_\gamma\in\R_+V_b\}$, so $f_x$ takes values in every neighbourhood of $0$. So there are $\zeta>0$ and $\mathcal V'_x\subseteq\mathcal V_x$ of positive measure, invariant under centre shifts and the same for all $x$ up to translation, with $|c_x|\ge\zeta$ on $\mathcal V'_x$.

\emph{The blocked action.} With $a^\pm_x=\int(1\pm g_x)e^{-\varepsilon f_x}d\eta_V$ and $r_x=\frac12\log(a^+_x/a^-_x)$, independence gives
\[
S_{k+1}(V)=-\tfrac12\sum_x\log(a_x^+a_x^-)-\log\cosh\Big(\sum_xr_x\Big).
\]
For $\varepsilon\le\frac14$: $r_x=-\varepsilon c_x+O(\varepsilon^2)$ and $|r_x|\le2\varepsilon$, with constants that do not depend on $n$. Given $\sigma\in\{\pm1\}^n$ there is $t$ that multiplies $V_{P_x}$ by $\sigma_x$ for all $x$. Under $t$, $c_x\mapsto\sigma_xc_x$ and $r_x\mapsto\sigma_xo_x+e_x$ with $o_x=-\varepsilon c_x+O(\varepsilon^2)$, $|e_x|\le K\varepsilon^2$.

\emph{The component $i=\partial P_x+\partial P_y$.} It comes from $-\log\cosh$ only, and is the mean over uniform $\sigma$ of $-\sigma_x\sigma_y\log\cosh\big(\sum_u(\sigma_uo_u+e_u)\big)$. (The Fourier component in $t$ is $\frac1{|C^{1\prime}|}\sum_t(-1)^{\langle t,i\rangle}S_{k+1}(tV)$, and $\langle t,i\rangle$ gives $\sigma_x\sigma_y$.) Averaging over $\sigma_x,\sigma_y$ first gives a second difference, so
\[
S_{k+1,i}=-o_xo_y\,\E\big[\operatorname{sech}^2(\Xi)\big],\qquad|\Xi|\le\Big|\sum_{u\ne x,y}\sigma_uo_u\Big|+nK\varepsilon^2+4\varepsilon .
\]
Take $n=\lfloor D/\varepsilon\rfloor$. $\operatorname{sech}^2\Xi\ge1-\Xi^2$ and $\E\Xi^2\le3(4n\varepsilon^2+n^2K^2\varepsilon^4+16\varepsilon^2)\le3(4D\varepsilon+K^2D^2\varepsilon^2+16\varepsilon^2)\to0$. For small $\varepsilon$, depending on $D$, and $V\in\mathcal V'_x\cap\mathcal V'_y$, $|S_{k+1,i}|\ge\frac18\varepsilon^2\zeta^2$. The weights are at least $1$. For $b\in P_x$, summing over $y$,
\[
\delta_{k+1}\ \ge\ (n-1)\tfrac18\varepsilon^2\zeta^2\ \ge\ \tfrac1{16}D\zeta^2\,\varepsilon .
\]
The claimed bound would give $\delta_{k+1}\le q'e^{12\kappa+9\lambda}\varepsilon+Ce^{24\kappa+18\lambda}\varepsilon^2$. Choose $D>32q'e^{12\kappa+9\lambda}\zeta^{-2}+1$ and let $\varepsilon\to0$.
\end{proof}
\noindent The neutral part of this example is a mixture of two product measures: it has long-range order on the fibre. It is not the blocked Wilson action. It shows that \eqref{sb:eq:quad} below needs a hypothesis on neutral correlations.

\paragraph{7. Two conditional quadratic bounds.}
\emph{Condition} $(\mathrm{SC}_\Theta)$: for all $n\ge2$ and $j_1\ne0$, with $\kappa^0_{n,V}$ the joint cumulant for $\mu^0_V$,
\[
\sum_{j_2,\dots,j_n\ne0}\operatorname*{ess\,sup}_V\big|\kappa^0_{n,V}(S_{k,j_1},\dots,S_{k,j_n})\big|\prod_{a\ge2}e^{w(j_a)}\ \le\ n!\,\Theta^{n-1}\,\|S_{k,j_1}\|_\infty\,(\delta_k^{\rm abs})^{n-1}.
\]
\begin{theorem}\label{sb:thm:SC}\emph{(Under $(\mathrm{SC}_\Theta)$.)}
If $\sqrt2\,\Theta\delta_k\le\frac14$, then
\begin{equation}\label{sb:eq:quad}
\delta_{k+1}\ \le\ 19e^{-4\kappa-2\lambda}\Big(\delta_k+\frac{64}9\,\Theta\,\delta_k^2\Big).
\end{equation}
\end{theorem}
\begin{proof}
Let $x=\Theta\delta_k^{\rm abs}\le\frac14$. In a finite volume $\tau\mapsto\E^0_V[e^{-\tau A}]$ is entire and positive for real $\tau$. The $n$-th cumulant of $A$ is at most $n!\,x^{n-1}\sum_{j}\|S_{k,j}\|_\infty$ in modulus. So the Taylor series of $\log\E^0_V[e^{-\tau A}]$ at $0$ converges for $|\tau|<1/x$, its exponential is $\E^0_V[e^{-\tau A}]$, and at $\tau=1$
\[
S_{k+1}=S^{(0)}_{k+1}+\mathcal L-\sum_{n\ge2}\frac{(-1)^n}{n!}\sum_{j_1,\dots,j_n}\kappa^0_{n,V}(S_{k,j_1},\dots,S_{k,j_n}) .
\]
By Proposition~\ref{sb:prop:sel}, applied to all products in the cumulant, a term is $0$ unless $j=\sum_aj_a\in\mathsf M$: a product of means over the parts of a partition vanishes unless every partial sum is in $\mathsf M$, and then so is $j$. It has charge $\hat\jmath$ under $t$. If $b\in\operatorname{supp}\hat\jmath$, then some $m(\gamma)$, $\gamma$ of $b$, is in $\operatorname{supp}j\subseteq\bigcup_a\operatorname{supp}j_a$. $w$ is subadditive, so $w(\hat\jmath)\le\sum_aw(j_a)-4\kappa-2\lambda$. Hence the terms with $n\ge2$ contribute to $\delta_{k+1}$ at most
\[
q_1\sum_{n\ge2}\frac1{n!}\sum_{\gamma\text{ of }b}\sum_{a=1}^n\ \sum_{\substack{j_1,\dots,j_n\\m(\gamma)\in\operatorname{supp}j_a}}\|\kappa^0_n\|\prod_ce^{w(j_c)}\ \le\ 19q_1\sum_{n\ge2}n\,x^{n-1}\delta_k^{\rm abs}=19q_1\,\delta_k^{\rm abs}\big((1-x)^{-2}-1\big).
\]
$(1-x)^{-2}-1\le\frac{32}9x$ for $x\le\frac14$, and $\delta_k^{\rm abs}\le\sqrt2\delta_k$. Add Theorem~\ref{sb:thm:lin}.
\end{proof}
\noindent The set of starting values for which \eqref{sb:eq:quad} forces $\delta_k\to0$ is determined in Theorem~\ref{cl2:basin}. $(\mathrm{SC}_\Theta)$ is an estimate on all orders of the neutral fibre measure. It follows from a cluster expansion:

\emph{Local form.} Let $S_{k,0}=\sum_YN_Y$ and $S_{k,j}=\sum_ZS_{j,Z}$, $N_Y$ neutral and depending on links in the set $Y$ of blocks, $S_{j,Z}$ of charge $j$ and depending on links in the set $Z$. (Then $\operatorname{supp}j$ is in $Z$ if $S_{j,Z}\ne0$.) For $\alpha>0$ put
\[
\nu=\sup_x\sum_{Y\ni x}\|N_Y\|_\infty e^{\alpha|Y|},\qquad\epsilon=\sup_x\sum_{(j,Z):\,Z\ni x,\,j\ne0}\|S_{j,Z}\|_\infty e^{\alpha|Z|+w(j)},\qquad2\theta_*e^{\theta_*}=\alpha .
\]
$x$ runs over blocks and $|Z|$ is the number of blocks. Clearly $\delta_k\le\epsilon$.
\begin{theorem}[Small neutral interaction]\label{sb:thm:KP}\emph{(Under $\nu<\theta_*$, $\epsilon\le\frac12(\theta_*-\nu)$.)}
\[
\delta_{k+1}\ \le\ 19e^{-4\kappa-2\lambda}\,\delta_k+C_{\rm quad}\,\epsilon^2,\qquad C_{\rm quad}=\frac{\alpha\,e^{-4\kappa-2\lambda}}{(\theta_*-\nu)^2},
\]
uniformly in the volume and for almost every $V$. $\beta$ enters only through $\nu$ and $\epsilon$; the range of the interaction enters through the weight $\alpha$.
\end{theorem}
\begin{proof}
\emph{Norms.} For a function $F$ of $U$ with components $F_j$ (charge $j$, boundaries only) let $\|F\|_w=\sum_j\|F_j\|_\infty e^{w(j)}$. For a function $f$ of $V$ let $\|f\|_*=\|f_0\|_\infty+q_1^{-1}\sum_{i\ne0}\|f_i\|_\infty e^{w(i)}$. Both are submultiplicative: $w$ is subadditive, $w(0)=0$, and $q_1\le1$. For $I(F)(V)=\int F\,d\eta_V$, $\|I(F)\|_*\le\|F\|_w$: by Proposition~\ref{sb:prop:sel} (with $S_{k,0}=0$) only $j\in\mathsf M$ contribute, to $i=\hat\jmath$, and $w(i)\le w(j)+\log q_1$ if $i\ne0$.

\emph{Polymers.} Let $\Theta_g$ run over the $N_Y$ and the $\tau S_{j,Z}$, $\tau\in\C$, with sets $X_g$, and
\[\sup_x\sum_{X_g\ni x}\|\Theta_g\|_we^{\alpha|X_g|}\le\nu+|\tau|\epsilon\le\theta_*.\]
That is, $|\tau|\le\tau_0:=(\theta_*-\nu)/\epsilon$, and $\tau_0\ge2$. Let $\rho_g=e^{-\Theta_g}-1$, $\|\rho_g\|_w\le\|\Theta_g\|_we^{\theta_*}$, and $\mu=\theta_*e^{\theta_*}=\frac\alpha2$. Expand $\prod_g(1+\rho_g)$ and collect the $g$ into families $\Gamma$ connected by common blocks, with block set $X_\Gamma$. By Lemma~\ref{sb:lem:prod} integrals over $\eta_V$ of functions with disjoint block sets factorize. So $\int\prod_g(1+\rho_g)d\eta_V$ is the partition function of a gas of polymers $\Gamma$, compatible if their block sets are disjoint, with weights $W(\Gamma)=I(\prod_{g\in\Gamma}\rho_g)$ in the Banach algebra with norm $\|\cdot\|_*$. With $w_g=\|\rho_g\|_we^{\mu|X_g|}$, $\sum_{X_g\ni x}w_ge^{\mu|X_g|}\le e^{\theta_*}\sum\|\Theta_g\|_we^{2\mu|X_g|}\le\mu$. Choose in $\Gamma$ with $x\in X_\Gamma$ one $g_0$ with $x\in X_{g_0}$; the others are rooted at $X_{g_0}$, and Lemma~\ref{ra:count}, which holds for any finite collection of terms with block sets, gives
\[
\sum_{\Gamma:\,x\in X_\Gamma}\|W(\Gamma)\|_*e^{\mu|X_\Gamma|}\le\sum_{X_{g_0}\ni x}w_{g_0}e^{\mu|X_{g_0}|}\le\mu .
\]
This is the condition of Koteck\'y and Preiss \cite{KP86} with $a(\Gamma)=\mu|X_\Gamma|$. Their proof uses absolute values only and holds in a commutative Banach algebra. The logarithm is an absolutely convergent sum over clusters, and the clusters with a polymer through $x$ have total norm at most $\mu$ (apply the theorem with one more polymer with the block set $\{x\}$).

\emph{Taylor expansion in $\tau$.} The logarithm at $\tau$ minus that at $0$ is the sum over clusters that contain some $S_{j,Z}$. For fixed $x$, the part through $x$ is analytic in $|\tau|<\tau_0$ with values in the algebra, vanishes at $0$, and has norm at most $\mu$. By Cauchy's estimate its terms of order $n\ge2$ add up at $\tau=1$ to at most $\mu\sum_{n\ge2}\tau_0^{-n}=\mu\tau_0^{-2}(1-\tau_0^{-1})^{-1}\le2\mu\tau_0^{-2}=\alpha\epsilon^2(\theta_*-\nu)^{-2}$. The first-order term is $-\mathcal L$, by uniqueness of the derivative at $0$.

\emph{Components.} Let $b\in\operatorname{supp}i$, $i\ne0$. A contribution of a cluster to the component $i$ is a product of terms $I(F_{j_a})$ with $i=\sum\hat\jmath_a$, so some $\hat\jmath_a(b)\ne0$. Then $\operatorname{supp}j_a$ contains a crossing link of $b$, and the block set of that polymer contains both blocks of $b$. So only clusters through $x\in b$ contribute, and $\sum_{i\ni b}\|\cdot\|_\infty e^{w(i)}\le q_1\|\cdot\|_*$. The paired norm is at most the sum over $i$ and $-i$. Add Theorem~\ref{sb:thm:lin}.
\end{proof}
\noindent\emph{Dobrushin's condition} gives less. If $\mu^0_V$ has influences with $\sup_u\sum_vD_{uv}\le(1-\alpha_0)^{-1}$ in independent coordinates of the fibre, and $\operatorname{osc}_v$ is the oscillation in the coordinate $v$, then by Lemma~\ref{w:lem:dobcov}, applied to real and imaginary parts,
\[
\sum_{j'}|\Cov^0_V(S_{k,j},S_{k,j'})|e^{w(j')}\le\frac1{1-\alpha_0}\Big(\sum_u\operatorname{osc}_u(S_{k,j})\Big)\ \sup_v\sum_{j'}\operatorname{osc}_v(S_{k,j'})e^{w(j')} .
\]
This controls the variance in Proposition~\ref{sb:prop:rem} at $s=0$, uniformly in the volume, if also the oscillations are summable. It does not control $s\in(0,1]$, where $\mathcal H$ is no longer a symmetry of $\mu^{(s)}_V$, and so is not a proof of \eqref{sb:eq:quad}.

\noindent\emph{The blocked Wilson action at large $\beta$.} Neither $(\mathrm{SC}_\Theta)$ nor $\nu<\theta_*$ is known at any depth $k\ge1$ for large $\beta$. At $k=0$, $S_{0,0}=6\beta\cdot|\Lambda|$ is constant, $\nu=0$ after subtracting constants, but $\delta_0=6\beta e^{4\kappa+\lambda}$ is large.

\paragraph{8. A stable basin.}
\begin{proposition}\label{sb:prop:basin}
Let $0\le q<1$, $C>0$ and $0\le\delta_{k+1}\le q\delta_k+C\delta_k^2$ for $k\ge k_0$. If $\delta_{k_0}<r_*:=(1-q)/C$, then $\delta_k\le\bar q^{\,k-k_0}\delta_{k_0}$ with $\bar q=q+C\delta_{k_0}<1$. For $\delta\mapsto q\delta+C\delta^2$ the radius $r_*$ is optimal. Under $(\mathrm{SC}_\Theta)$ at all depths $k\ge k_0$, with one $\Theta$, and $4\kappa+2\lambda>\log19$, this applies with
\[
q=19e^{-4\kappa-2\lambda},\qquad C=\tfrac{64}9\,\Theta q,\qquad\delta_{k_0}<\min\Big\{\frac1{4\sqrt2\,\Theta},\ \frac{9(1-q)}{64\,\Theta q}\Big\},
\]
and $(\mathrm X_{\mathrm c})$ holds from the first depth at which $\delta_k(1+e^{\delta_k})\le\kappa$.
\end{proposition}
\begin{proof}
$\delta_{k+1}\le(q+C\delta_k)\delta_k$. By induction $\delta_k\le\delta_{k_0}$ and $q+C\delta_k\le\bar q$. $r_*$ is the positive fixed point of $q\delta+C\delta^2$, and from larger values the iteration increases. The rest is Theorem~\ref{sb:thm:SC}.
\end{proof}

\paragraph{9. Entry.}
Theorem~\ref{sb:thm:lin} and Lemma~\ref{sb:lem:mod} hold word for word for $U(1)$ with $\Z_M\subset U(1)$, where loops of charge not divisible by $M$ have a perimeter law at large $\beta$ and $(\mathrm X_{\mathrm c})$ fails at every depth. So a proof of entry has to use $SU(N)$. What is available:
\begin{center}\small
\begin{tabular}{@{}p{0.70\textwidth}p{0.22\textwidth}@{}}
\hline
Proposition~\ref{sb:prop:rec}; Lemma~\ref{sb:lem:prod}; Proposition~\ref{sb:prop:rem} & exact identities\\
$(\mathrm X_{\mathrm c})$ fails for $k\le c_N\log\beta$ (Theorem~\ref{sa:obst}(i)) & proved inequality\\
Existence and form of the one-loop coefficient of the first step (Theorem~\ref{ol:thm:main}) & proved, one step\\
Its sign: negative for $SU(2)$, $SU(3)$, and also for $U(1)$, so the first step does not separate the groups & numerical\\
Later steps: decrease of $\beta_k$ by about $\frac{11N^2}{12\pi^2}\log3$ per step for $SU(N)$, no steady decrease for $U(1)$ (Proposition~\ref{ol:prop:depth}) & conditional\\
Growth of the coupling makes thick centre fluxes cheap, so that $V$ loses the memory of the sign of a plaquette & expected, not proved\\
Staple-sign test: excluded after one and two steps at $\beta=2.6$, $2.7$, not excluded after three (Proposition~\ref{ra:test}) & numerical\\
\hline
\end{tabular}
\end{center}
\noindent\textbf{The remaining estimate.} Fix $\kappa,\lambda$ with $4\kappa+2\lambda>\log19$. For every large $\beta$ there is a depth $k_0(\beta)$ such that, uniformly in the volume,
\[
(\mathrm E)\qquad\delta_{k_0}(\kappa,\lambda)\le r,\ \text{ and }(\mathrm{SC}_\Theta)\text{ holds at all depths }k\ge k_0,
\]
with $r,\Theta$ independent of $\beta$ and $r$ below the radius of Proposition~\ref{sb:prop:basin}. For the criterion itself only one depth with $\delta_{k_0}(1+e^{\delta_{k_0}})\le\kappa$ is needed. $(\mathrm E)$ is OPEN: neither proved nor disproved.

\paragraph{10. The depth.}
\begin{theorem}[Obstruction for the exact blocked action]\label{sa:obst}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item There are $c_N>0$, $\beta_N$ such that for $\beta\ge\beta_N$ and all $k\le c_N\log\beta$ the exact action $S_k$ violates $(\mathrm X_{\rm c})$ and its filling form, for every $\kappa,\lambda$, on every torus. The set of $V$ where \eqref{sa:D} fails has positive measure.
\item The averaged Hypothesis~\ref{ra:hyp}, on tori of time extent $r_0$ coarse units with constants uniform in the spatial size, fails if $3^kr_0<\beta/(3.95N^2)$.
\item If Hypothesis~\ref{ra:hyp} holds at depth $k$ in infinite volume, then $9^k\ge\lambda/\sigma_{\rm lat}(\beta)$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Let $\mathcal A=\{\|V_P-1\|<\frac12|1-z|\text{ for a fixed }P\ni b\}$. $\mathcal A$ and $t_b\mathcal A$ are disjoint. By \eqref{sa:D}, $\P(V\in\mathcal A)\le e^{0.0868}\,\P(V\in t_b\mathcal A)\le1.091\,(1-\P(V\in\mathcal A))$, so $\P(\mathcal A)\le0.522$. On the other hand, one step maps plaquettes with $\|U_p-1\|\le\varepsilon$ to plaquettes with $\|V_P-1\|\le C_N\varepsilon$, $\varepsilon\le\varepsilon_0/C_N$ (\ref{pf:lem:region}, whose proof is local). So $\mathcal A$ holds if all fine plaquettes in the at most $C\,81^k$ positions near $P$ satisfy $\|U_p-1\|\le c\,C_N^{-k}$. As $\E\|U_p-1\|^2\le C\beta^{-1}\log\beta$ uniformly in the volume (convexity of $\log Z$), Chebyshev's inequality gives $1-\P(\mathcal A)\le C'(81\,C_N^2)^k\beta^{-1}\log\beta<0.4$ for $k\le c_N\log\beta$. (ii) Apply the proof of Theorem~\ref{ra:transfer} on such a torus to the fine correlation $\langle\Tr P_x\overline{\Tr P_0}\rangle$ of two Polyakov loops, $x$ on an axis through $0$, $\cT$ the blocks that meet them. Only Step 3(c) changes. Project a filling of $n(\widehat P_x-\widehat P_0)$ to the plane of the time axis and that axis, a torus $r_0\times L$. Two chains there with the same boundary differ by a constant, so the projection is nonzero on at least $r_0\min(d,L-d)$ plaquettes, $d$ the coarse distance. $|\cT|$ is fixed. So the correlation is at most $N^2e^{M|\cT|-\lambda r_0\min(d,L-d)}$; for general $x$ use the axis with the largest component of $x$. Hence its spatial mean tends to $0$ as $L\to\infty$. This contradicts \ref{lc:lem:LRO}, since the time extent is $3^kr_0$. (iii) Theorem~\ref{ra:transfer}.
\end{proof}
\noindent\textbf{Minimal depth.} The true minimal depth $k_*(\beta)$, if it exists, satisfies (iii): $3^{k_*}$ is at least of the order of $\sigma_{\rm lat}^{-1/2}$. If the tension follows asymptotic freedom, $k_*$ is at least linear in $\beta$. The \emph{proved} bounds are only logarithmic. No upper bound on $k_*$ is known, not even that it is finite. \emph{Rough size, not used:} \eqref{sa:D} forces a coarse plaquette coupling below $0.0072$ for $SU(2)$. If that is about $e^{-\sigma\ell_k^2}$, then $\ell_k\sqrt\sigma\gtrsim2.2$, about one fermi.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.70\textwidth}p{0.22\textwidth}@{}}
\hline
Recursion, selection, excess, first-order contraction (nos.~2--5) & PROVED\\
Exact remainder, covariance selection, product structure of the fibre & PROVED\\
Quadratic bound for every neutral part & DISPROVED\\
Quadratic bound under $(\mathrm{SC}_\Theta)$, or for a small neutral interaction; basin & CONDITIONAL\\
Failure of $(\mathrm X_{\mathrm c})$ for $k\le c_N\log\beta$ (Theorem~\ref{sa:obst}) & PROVED\\
\hline
\end{tabular}
\end{center}
\noindent\emph{Correction.} Release r20 stated $s(j)\ge s(\hat\jmath)+4$ for all closed currents. Its proof covers boundaries only, and Proposition~\ref{sb:prop:geo} is the corrected statement. The contraction theorem of r20 is not affected.

\subsection{Measure-weighted control of the centre part}\label{mw:sec}
\noindent\ainote The question is whether the supremum over all block fields can be replaced by an $L^p$ norm in the Gibbs measure. Answer: a bound with one fixed $p<\infty$ is \emph{not} sufficient, however small it is (Theorem~\ref{mw:thm:no}). It gives area decay for loops of area up to order $p$ (Theorem~\ref{mw:thm:finite}). It is sufficient together with a product bound for the set of exceptional blocks (Theorem~\ref{mw:thm:exc}). Whether $SU(N)$ satisfies these hypotheses at some depth is OPEN.

\paragraph{1. The norms.}
Setting and notation of \S\ref{ra:sec}: fine loop $C$, blocks of side $\ell=3^k$, $\cT$ the blocks that meet $C$, $y=(u,V)$, terms $\Phi_X$ with $X$ connected, $p_X(y)=1-\exp\{-\osc_t\Phi_X(t\cdot y)\}$, $\E$ the mean of the fine Wilson measure, $\|f\|_p=(\E|f|^p)^{1/p}$. If $\mathsf A:=\lfloor R/\ell\rfloor\lfloor T/\ell\rfloor$ and $n$ is the $N$-ality of $R'$, $n\not\equiv0$, then $|\langle W_{R'}(C)\rangle|\le\P(n\widehat C\in\partial C_2(K_\Gamma))$ by \eqref{ra:prob}. If $X$ contains no coarse plaquette, $p_X=0$ (Lemma~\ref{ra:cov}(iii)), so only $|X|\ge4$ matters. Let
\[
\Delta_k(\kappa,\lambda;p)=\sup_l\sum_{[j]\ni l}e^{\kappa s(j)+\lambda\mathsf a(j)}\|\Psi_{[j]}\|_{L^p(\mu_k)},\qquad
\Delta^{\square}_k(b;p)=\sup_{x}\sum_{X\ni x,\,X\not\subseteq\cT}e^{b|X|}\,\|p_X\|_p .
\]
$|S_{k,j}|$ is invariant under centre shifts, so $\Delta_k$ does not see the centre variables. $\Delta_k$ does not see on which part of the field $\Psi_{[j]}$ depends. $\Delta_k^\square$ does, and it also covers the mixed terms, so it is the one that fits fine loops. As $p_X\le\osc_t\Phi_X\le4\sum_{[j]}|(\Phi_X)_j|$, $\Delta^\square_k$ is bounded by the same sum with the components of the $\Phi_X$.

\paragraph{2. One fixed $p$ is not enough.}
\begin{theorem}\label{mw:thm:no}
Let $N=2$, $d=4$. For all $p<\infty$, $\kappa,\lambda,b\ge0$ and $\delta_*>0$ there is a family of actions $S$ of $V\in SU(2)^{\rm bonds}$ on tori, translation invariant, invariant under centre gauge transformations, with terms $\Phi_X$ of range one, such that $\Delta(\kappa,\lambda;p)\le\delta_*$ and $\Delta^\square(b;p)\le\delta_*$ on every torus, but, as the torus grows,
\[
\liminf\ \langle\tfrac12\Tr V(C)\rangle\ \ge\ \varepsilon\,e^{-c|C|}\quad\text{for every contractible loop }C\text{ without repeated bonds},
\]
with $c$ universal and $\varepsilon=\min\{\frac12,(\delta_*/K')^p\}$, $K'$ depending on $\kappa,\lambda,b$ only. There is no area law.
\end{theorem}
\begin{proof}
Almost every $V_b$ is $\sigma_bg_b$ with $\sigma_b=\pm1$, $\Tr g_b>0$. Under Haar measure $\sigma_b$ is uniform and independent of $g_b$. Let $\chi_b=1$ if $\Tr g_b$ is below its median and $0$ otherwise. It is a neutral function of $V_b$, with mean $\frac12$. Let $\sigma_P$ be the product of $\sigma_b$ over $\partial P$, $\chi_P$ the product of $\chi_b$ over $\partial P$, and
\[
S(V)=\sum_P\chi_P\,(h-K\sigma_P)+\infty\cdot\mathbf 1\{\chi_b\ne\chi_{b'}\text{ for some bonds }b,b'\text{ with a common site}\}.
\]
So all $\chi_b$ are equal to one value $\chi$. Given $\chi=0$, $\sigma$ is uniform. Given $\chi=1$, $\sigma$ has the law of the $\Z_2$ gauge theory with coupling $K$. In both cases $\sigma$ is independent of $g$, and the $g_b$ are independent, with the law of $g_b$ given $\chi_b=\chi$. Let $\mathcal Z$ be the mean of $e^{K\sum\sigma_P}$ over uniform $\sigma$, and $h=(\#P)^{-1}\log\big(\mathcal Z\,\frac{1-\varepsilon}\varepsilon\big)$. The two values of $\chi$ have the same Haar weight, so $\P(\chi=1)=\varepsilon$ exactly.

\emph{Norms.} The only centre components are $\Psi_{[\partial P]}=-K\chi\,\sigma_P$. So $\Delta(\kappa,\lambda;p)=6Ke^{4\kappa+\lambda}\varepsilon^{1/p}$. The hard constraint and $h$ are neutral. $p_X\ne0$ only if $X$ consists of the four blocks of a plaquette, with $p_X=\chi(1-e^{-2K})$, so $\Delta^\square(b;p)\le24\,e^{4b}\varepsilon^{1/p}$. Choose $\varepsilon$ so that the larger bound is $\delta_*$ (or $\varepsilon=\frac12$, if that is smaller).

\emph{Loops.} The law of $g_b$ given $\chi_b$ is a class function times Haar measure, so its mean is a multiple of the identity, $c_\chi\mathbf 1$ with $c_\chi=\E[\frac12\Tr g_b|\chi_b=\chi]>0$; the same holds for $g_b^{-1}$. By independence $\langle\frac12\Tr V(C)\rangle=(1-\varepsilon)\cdot0+\varepsilon\,c_1^{|C|}\langle\sigma(C)\rangle_K$. Take $K$ large and fixed. By \ref{se:thm:counter}(ii) the last factor is at least $e^{-c(K)|C|}$ in the limit.
\end{proof}
\noindent The neutral hard constraint is a zero-temperature version of a first-order coexistence of two neutral phases. For a finite neutral coupling nothing is claimed. The example is not the blocked Wilson action. It shows that a proof must exclude such a coexistence for the blocked action; $L^p$ smallness does not. It also fails \eqref{ra:prod}: $\E\prod_{\cA}p_X=\varepsilon(1-e^{-2K})^{|\cA|}$.

\paragraph{3. What one fixed $p$ gives.}
\begin{theorem}[Area decay up to area $p$]\label{mw:thm:finite}
Let $p\ge1$, and suppose that $q_X=\|p_X\|_p$ satisfies \eqref{ra:bulk} and \eqref{ra:tube}. No product bound is assumed. Then
\[
|\langle W_{R'}(C)\rangle|\ \le\ \exp\big\{M|\cT|-\lambda\min(\mathsf A,\,4\lfloor p\rfloor)\big\}.
\]
\end{theorem}
\begin{proof}
On the event in \eqref{ra:prob} there is a family $\cA\subseteq\Gamma$, rooted at $\cT$, with $\sum_{\cA}|X|\ge\mathsf A$ (Lemma~\ref{ra:geom}); drop the sets with $p_X=0$, which are almost surely not in $\Gamma$. Order $\cA$ by the distance to $\cT$ in the graph of common blocks. Then every initial segment is rooted at $\cT$. Let $m=\min(\mathsf A,4\lfloor p\rfloor)$, and stop at the first segment with $\sum|X|\ge m$. All sets have $|X|\ge4$, so it has at most $\lceil m/4\rceil\le\lfloor p\rfloor$ members. By Lemma~\ref{ra:joint}(iii) and H\"older's inequality, a family $\cA'$ of $r\le p$ sets has $\P(\cA'\subseteq\Gamma)\le\E\prod_{\cA'}p_X\le\prod\|p_X\|_r\le\prod\|p_X\|_p$. Sum over the rooted families with $\sum|X|\ge m$ as at the end of the proof of Theorem~\ref{ra:transfer}.
\end{proof}
\noindent The order in $p$ is right: in Theorem~\ref{mw:thm:no} loops are at least $e^{-O(p)-c|C|}$. So an $L^p$ bound with $p$ fixed controls loops of physical area up to about $4p\,\ell_0^2$, and says nothing about the string tension, which is a limit of infinite area.

\paragraph{4. A sufficient substitute: rare exceptional blocks.}
Choose numbers $r_X\in[0,1]$ (a \emph{profile}), not depending on $y$. A block $x\notin\cT$ is \emph{exceptional} for $y$ if $p_X(y)>r_X$ for some $X\ni x$. $\cB(y)$ is the set of exceptional blocks. On $\cB$ nothing at all is assumed about the action.
\begin{theorem}[Transfer with exceptional blocks]\label{mw:thm:exc}
Let $\kappa,\lambda>0$, $M'<\infty$, and
\begin{gather}
\sup_x\sum_{X\ni x,\,X\not\subseteq\cT}r_X\,e^{\kappa(|X|-1)+\lambda|X|}\le\tfrac\kappa2,\label{mw:prof}\\
\P(D\subseteq\cB)\le e^{M'|\cT|}\varepsilon^{|D|}\ \text{ for all finite }D\subseteq\Lambda\setminus\cT,\qquad\varepsilon\le\varepsilon_*:=\frac{\kappa\,e^{-9(\kappa+\lambda)}}{8e\,(18+\kappa)}.\label{mw:dom}
\end{gather}
Then $|\langle W_{R'}(C)\rangle|\le\exp\{(M'+\kappa+\lambda)|\cT|-\lambda\mathsf A\}$. So $\sigma_{\rm lat}(\beta)\ge\lambda\,9^{-k}$, if the constants do not depend on $\Lambda$ and $C$.
\end{theorem}
\begin{proof}
\emph{Polymers.} Fix $(y,t,\Gamma)$ with $n\widehat C\in\partial C_2(K_\Gamma)$, and let $\cA\subseteq\Gamma$ be the family of Lemma~\ref{ra:geom}. The proof of that lemma gives more: the $\mathsf A$ parallel plaquettes have different lowest blocks, so $|\bigcup_{\cA}X|\ge\mathsf A$. Let $\overline D=D\cup\{\text{face neighbours of }D\}$. Let $\mathcal F$ consist of the $X\in\Gamma$ that have a block outside $\cT\cup\cB$, and of the sets $\overline D$, $D$ a connected component of $\cB$. For the first kind $p_X\le r_X$, since otherwise all its blocks outside $\cT$ were exceptional. Let $\mathcal F'$ be the members of $\mathcal F$ that are joined to $\cT$ by chains in $\mathcal F$, and $\mathcal U=\cT\cup\bigcup\mathcal F'$.

\emph{Claim:} $\bigcup_{\cA}X\subseteq\mathcal U$. By the chains that define $\cA$ it is enough to show: if $X\in\Gamma$ meets $\mathcal U$, then $X\subseteq\mathcal U$. If $X\in\mathcal F$, then $X\in\mathcal F'$. Otherwise $X\subseteq\cT\cup\cB$. $X$ is connected through faces, so it is enough to go from a block $x\in X\cap\mathcal U$ to a face neighbour $x'\in X$. If $x'\in\cT$ there is nothing to show. If $x'\in\cB$, let $D$ be its component. Then $x\in\overline D$, so $\overline D$ meets $\cT$ or a member of $\mathcal F'$, hence $\overline D\in\mathcal F'$ and $x'\in\mathcal U$.

So $\sum_{\mathcal F'}|Y|\ge\mathsf A-|\cT|$.

\emph{Probability.} Let $\mathcal X$ be a finite family of sets $X\not\subseteq\cT$ and $\mathcal D$ a finite family of disjoint connected sets. Given $y$, the probability that $\mathcal X\subseteq\Gamma$, that each $X\in\mathcal X$ has a block outside $\cT\cup\cB$, and that the members of $\mathcal D$ are components of $\cB$, is at most $\mathbf 1\{\bigcup\mathcal D\subseteq\cB(y)\}\prod_{\mathcal X}r_X$, by Lemma~\ref{ra:joint}(ii). ($\cB$ depends on $p_X$ only, so it is constant on centre orbits.) By \eqref{mw:dom} the mean over $y$ is at most $e^{M'|\cT|}\prod_{\mathcal X}r_X\prod_{\mathcal D}\varepsilon^{|D|}$.

\emph{Counting.} Hence $|\langle W_{R'}(C)\rangle|\le e^{M'|\cT|}e^{-\lambda(\mathsf A-|\cT|)}\sum\prod w$ over all families rooted at $\cT$ of terms $X$ with $w=r_Xe^{\lambda|X|}$ and $\overline D$ with $w=\varepsilon^{|D|}e^{\lambda|\overline D|}$. By Lemma~\ref{ra:count} the sum is at most $e^{\kappa|\cT|}$, if at every $x$ the terms through $x$ satisfy $\sum we^{\kappa(|Y|-1)}\le\kappa$. The first kind gives at most $\frac\kappa2$. For the second, $|\overline D|\le9|D|$; if $x\in\overline D$, one of the at most $9$ blocks in $\overline{\{x\}}$ is in $D$; and at most $(8e)^m$ connected sets of $m$ blocks contain a given block. So with $z_*=8e\,\varepsilon\,e^{9(\kappa+\lambda)}\le\frac\kappa{18+\kappa}$ it gives at most $9\sum_{m\ge1}z_*^m=\frac{9z_*}{1-z_*}\le\frac\kappa2$.
\end{proof}
\begin{corollary}[$L^p$ norm plus decoupling]\label{mw:cor:p}
Let $b=\kappa+\lambda+\log16e$, $r_X=\frac\kappa2e^{-b|X|}$ and $\varepsilon_1=\big(\frac2\kappa\Delta^\square_k(b;p)\big)^p$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \eqref{mw:prof} holds, and $\P(x\in\cB)\le\varepsilon_1$ for every block $x\notin\cT$.
\item Suppose that for a distance $d$ and a constant $\mathsf K\ge1$
\[
(\mathrm D)\qquad\P(D\subseteq\cB)\le(\mathsf K\varepsilon_1)^{|D|}\quad\text{for all finite }D\subseteq\Lambda\setminus\cT\text{ with mutual distances}\ge d .
\]
If $\mathsf K\varepsilon_1\le\varepsilon_*^{\,d^4}$, then Theorem~\ref{mw:thm:exc} applies with $M'=0$.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) The sum in \eqref{mw:prof} is at most $\frac\kappa2\sum_{m\ge1}(8e)^me^{(\kappa+\lambda-b)m}=\frac\kappa2\sum2^{-m}=\frac\kappa2$. By Chebyshev's inequality $\P(x\in\cB)\le\sum_{X\ni x}\|p_X\|_p^pr_X^{-p}=\sum(\frac2\kappa e^{b|X|}\|p_X\|_p)^p\le\varepsilon_1$, because $\sum a_i^p\le(\sum a_i)^p$. (ii) Colour the blocks by their coordinates modulo $d$. One of the $d^4$ classes contains at least $|D|/d^4$ blocks of $D$, at mutual distance (in the maximum norm) at least $d$. (The coordinates are those of the box $\Lambda$.)
\end{proof}
\noindent In Theorem~\ref{mw:thm:no}, $\P(D\subseteq\cB)=\varepsilon$ for \emph{all} $D$: $(\mathrm D)$ fails, and it is the only thing that fails. $(\mathrm D)$ is a statement on the \emph{neutral} observables $p_X$ in the exact Gibbs measure.

\paragraph{5. The first-order map in $L^p$.}
\begin{proposition}\label{mw:prop:lin}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item  Let $\mu^0_k\propto e^{-S_{k,0}}$ and $\bar\mu^0$ the law of $V=Q(U)$ under $\mu^0_k$. With $\mathcal L$ as in Theorem~\ref{sb:thm:lin}, for all $p\in[1,\infty]$,
\[
\sup_b\sum_{[i]\ni b}e^{\kappa s(i)+\lambda\mathsf a(i)}\|\Psi^{\mathcal L}_{[i]}\|_{L^p(\bar\mu^0)}\le19e^{-4\kappa-2\lambda}\ \sup_l\sum_{[j]\ni l}e^{\kappa s(j)+\lambda\mathsf a(j)}\|\Psi_{[j]}\|_{L^p(\mu^0_k)} .
\]
\item In the norms of the true measures $\mu_k$, $\mu_{k+1}$ the same bound is OPEN. On the fibre $d\mu^0_V/d\mu_V=e^A/\E_V[e^A]$, $A=S_k-S_{k,0}$, which is not bounded uniformly in the volume.
\item  $\|\Cov^0_V(f,g)\|_{L^p(\bar\mu^0)}\le2\|f\|_{L^{2p}(\mu_k^0)}\|g\|_{L^{2p}(\mu_k^0)}$. The exponent doubles, so the recursion $\delta_{k+1}\le q\delta_k+C\delta_k^2$ does not close in $L^p$ by H\"older's inequality for any $p<\infty$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) By Jensen's inequality $\|\E^0_V[f]\|_{L^p(\bar\mu^0)}\le\|f\|_{L^p(\mu^0_k)}$. So \eqref{sb:eq:Li} holds with these norms, and the rest of the proof of Theorem~\ref{sb:thm:lin} is unchanged. (iii) $|\Cov^0_V(f,g)|\le2\,\E^0_V[|f|^2]^{1/2}\,\E^0_V[|g|^2]^{1/2}$; use H\"older's and Jensen's inequalities.
\end{proof}
\noindent In the supremum norm the recursion does close under $(\mathrm{SC}_\Theta)$: for $q<1$ and $\delta_k\le\frac{1-q}{2C}$, $\delta_{k+1}\le\frac{1+q}2\delta_k$ (Proposition~\ref{sb:prop:basin}). For the string tension no recursion is needed after entry: Theorem~\ref{mw:thm:exc} uses \emph{one} depth.

\paragraph{6. Entry and the non-abelian group.}
\begin{proposition}[No early entry, also on average]\label{mw:prop:early}
There are $c_N>0$, $\beta_N$ such that for $\beta\ge\beta_N$, $k\le c_N\log\beta$, on every torus (with $\cT=\varnothing$), $\Delta^\square_k(b;p)\ge\frac12e^{4b}$ for all $p\ge1$, $b\ge0$.
\end{proposition}
\begin{proof}
For $w\in\C\setminus\{0\}$ let $f(w)=z^m$, if $\arg w\in[\frac{(2m-1)\pi}N,\frac{(2m+1)\pi}N)$, so $f(zw)=zf(w)$. Let $f_b=f(\Tr V_b\Sigma_b)$, $\Sigma_b$ the sum of the staples of $b$. As in Proposition~\ref{ra:test}, if no $X\in\Gamma$ contains a coarse plaquette through $b$, the sum over the shifts of $V_b$ is $0$. So $|\langle f_b\rangle|\le\sum_{X\ni x,|X|\ge4}\E p_X\le e^{-4b}\Delta^\square_k(b;1)$. If the six plaquettes at $b$ are close enough to $1$, $f_b=1$. By the proof of Theorem~\ref{sa:obst}(i) this has probability at least $\frac34$ for $k\le c_N\log\beta$, with a smaller $c_N$. So $|\langle f_b\rangle|\ge\frac34-\frac14$.
\end{proof}
\noindent So averaging does not avoid the problem of entry. It only removes atypical fields.

\emph{What non-commuting holonomies do.} Write a planar loop as an ordered product $\prod_{i=1}^AM_i$, $M_i=h_iU_{p_i}h_i^{-1}$ a plaquette transported to a base point, and $\tau_i=\frac1N\Tr U_{p_i}$, which is gauge invariant.
\begin{proposition}[Colour disorder]\label{mw:prop:col}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item  If, given all $\tau_i$ and all conjugacy classes, the colour directions are independent and uniform, that is $M_i=g_iD_ig_i^{-1}$ with independent Haar distributed $g_i$, then $\E[\frac1N\Tr\prod M_i\,|\,(D_i)]=\prod_i\tau_i$.
\item  If the $M_i$ commute and $M_i=\operatorname{diag}(e^{i\vartheta_i},e^{-i\vartheta_i})$, then $\frac12\Tr\prod M_i=\cos\big(\sum\vartheta_i\big)$: with the same traces $\tau_i=\cos\vartheta_i$, coherent flux loses nothing.
\item  If only $\|\E[M_i|M_1,\dots,M_{i-1}]-\tau_i\mathbf 1\|\le\eta$ with constants $|\tau_i|\le\tau<1$, then $\|\E\prod M_i\|\le\tau^A+\frac\eta{1-\tau}$. The second term does not decay with the area.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $\int gDg^{-1}dg=\frac1N\Tr D\cdot\mathbf 1$ by Schur's lemma; integrate $g_A,g_{A-1},\dots$ (ii) is clear. (iii) With $E_i=\E\prod_{i'\le i}M_{i'}$, $\|E_i-\tau_iE_{i-1}\|\le\eta$, because the $M_i$ are unitary.
\end{proof}
\noindent This is the exact form of the proposed mechanism: (i) against (ii). It is also a warning. Independence as in (i) at a fixed fine scale would give a tension of order $\beta^{-1}$ in lattice units, much larger than asymptotic freedom suggests. So the colour directions have to stay correlated up to a length that grows with $\beta$, and (iii) shows that an approximate decorrelation, with an error that does not decay, is not enough. An estimate for all $A$ needs a product structure, as in $(\mathrm D)$.

\emph{Control.} NUMERICAL. The same $19$-path blocking and the same sign $\langle f_b\rangle$, one $54^4$ torus per coupling, cold starts, short runs, naive errors:
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}
\hline
 & depth $0$ & depth $1$ & depth $2$ & depth $3$\\
\hline
$SU(2)$, $\beta=2.6$ & $0.9999$ & $0.9921(1)$ & $0.562(5)$ & $0.125(67)$\\
$SU(2)$, $\beta=2.7$ & $0.9999$ & $0.9973(1)$ & $0.840(3)$ & $0.008(68)$\\
$U(1)$, $\beta=0.9$ (confined) & $0.9064$ & $0.0336(5)$ & $0.012(8)$ & $-0.027(23)$\\
$U(1)$, $\beta=1.2$ (Coulomb phase) & $0.9970$ & $0.9988$ & $0.9996(2)$ & $1.0000$\\
$U(1)$, $\beta=2.0$ (Coulomb phase) & $1.0000$ & $1.0000$ & $1.0000$ & $1.0000$\\
\hline
\end{tabular}
\end{center}
\noindent Theorem~\ref{mw:thm:exc} and its hypotheses make sense for $U(1)$ too. At large $\beta$ they fail there at every depth for loops with a perimeter law. The numbers show the difference between the groups on these lattices. They prove nothing about large $\beta$.

\paragraph{7. The physical scale.}
\begin{corollary}\label{mw:cor:phys}
Along $\beta(a)$ let there be depths $k(a)$ with $3^{k(a)}a\le\ell_0$ at which \eqref{mw:prof} and \eqref{mw:dom} hold with fixed $\kappa,\lambda\ge\lambda_*>0$ and any finite $M'(a)$, uniformly in $\Lambda$ and $C$. Then $\sigma_{\rm phys}\ge\lambda_*/\ell_0^2$.
\end{corollary}
\begin{proof}
$a^{-2}\sigma_{\rm lat}\ge\lambda_*(3^{k(a)}a)^{-2}$ by Theorem~\ref{mw:thm:exc}; $|\cT|\le2(R+T)/\ell+8$ is of lower order than $\mathsf A$, so $M'(a)$ drops out.
\end{proof}
\noindent\textbf{The remaining estimate}, for $SU(N)$ and depths $k(a)$ with $3^{k(a)}a\le\ell_0$, uniformly in the volume and as $a\to0$:
\[
(\mathrm E_p)\qquad\Delta^\square_{k(a)}(b;p)\le\delta_*\quad\text{and}\quad(\mathrm D)\ \text{with fixed }d,\mathsf K,\qquad\mathsf K\big(\tfrac2\kappa\delta_*\big)^p\le\varepsilon_*^{\,d^4}.
\]
$(\mathrm E_p)$ is weaker than the uniform statement, since it allows any behaviour on rare fields. It is OPEN: neither proved nor disproved. (Near $\cT$ the bounds may be replaced by a finite $M'$.)

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.70\textwidth}p{0.22\textwidth}@{}}
\hline
A bound on $\Delta_k(\kappa,\lambda;p)$ with fixed $p<\infty$ implies an area law & DISPROVED\\
It implies area decay up to area $4\lfloor p\rfloor$ (block form, with tube bound) & PROVED\\
Transfer with exceptional blocks; $L^p$ plus $(\mathrm D)$ & PROVED implications\\
First-order contraction in $L^p$ of the neutral reference measure & PROVED\\
No entry at depth $k\le c_N\log\beta$, also on average & PROVED\\
Colour disorder lemma & PROVED; its hypothesis is not proved for $SU(N)$\\
\hline
\end{tabular}
\end{center}

\subsection{Vanishing vortex free energy implies an area law}\label{vq:sec}
\noindent\ainote Theorem~\ref{vq:thm:main} is of Tomboulis--Yaffe type \cite{TY85,Kan08}. It is proved here for every $N$ from site reflection positivity, so that Theorem~\ref{ce:thm:twist}(iii) needs neither the citation nor $(\mathrm W)$. The implication is proved. That $SU(N)$ satisfies its hypothesis at weak coupling is OPEN.

\paragraph{1. Setting.}
\emph{The class of models.} $G$ is a compact group whose centre contains $\Z_N$, $z=e^{2\pi i/N}$. The lattice is a torus in $d\ge2$ dimensions with sides $L_1,L_2$ even and $L_\perp=\prod_{\mu\ge3}L_\mu$. The weight is $\prod_pw(U_p)$ with $w>0$ a bounded class function, $w(U^{-1})=w(U)$. The Wilson action of $SU(N)$ at every $\beta$ is included. For $\tau\in\Z_N$ let $Z^\tau$ be the partition function with $w(U_p)$ replaced by $w(z^\tau U_p)$ on the $L_\perp$ plaquettes $p\parallel(1,2)$ at one position of the $(1,2)$-plane (a centre vortex wrapping the other directions), and
\[
F_\tau=-\log\frac{Z^\tau}{Z^0},\qquad \nu(m)=\frac{\sum_\tau z^{m\tau}Z^\tau}{\sum_\tau Z^\tau},\qquad\nu_*=\max_{m\ne0}|\nu(m)| .
\]
$C$ is the boundary of an $R\times T$ rectangle $D$ in a $(1,2)$-plane, $R<L_1$, $T<L_2$; $W(C)=D_{R'}^{-1}\Tr R'(U_C)$ is normalized, $D_{R'}=\dim R'$, and $q\not\equiv0$ is the $N$-ality of $R'$.
\begin{theorem}[Vortex free energy and Wilson loops]\label{vq:thm:main}
$\nu(m)\ge0$ for all $m$, $F_\tau\ge0$, and
\begin{equation}\label{vq:fin}
|\langle W(C)\rangle|\ \le\ N\,D_{R'}^{\,2(R+T)}\ \nu_*^{\,RT/(L_1L_2)}\qquad\text{if }\ 2RT+2(R+T)\le L_1L_2 .
\end{equation}
Moreover $\nu_*\le\sum_{\tau\ne0}(1-e^{-F_\tau})\le(N-1)\max_\tau F_\tau$.
\end{theorem}
\begin{corollary}[Area law]\label{vq:cor:area}
Suppose that along a sequence of tori with $L_1L_2\to\infty$
\[
(\mathrm V)\qquad F_\tau\le P\,e^{-\rho L_1L_2}\ \text{ for all }\tau,\qquad\rho>0,\quad\log P=o(L_1L_2)
\]
($P$ may grow with the volume, for instance $P=c\,L_\perp$ on symmetric tori). Then in every limit state of these tori, for \emph{all} rectangles in $(1,2)$-planes and all $R'$ of nonzero $N$-ality,
\[
|\langle W(C)\rangle|\le N\,D_{R'}^{\,2(R+T)}\,e^{-\rho RT}.
\]
So the string tension is at least $\rho$, the decay rate of the vortex free energy.
\end{corollary}
\begin{proof}[Proof of the corollary]
$\nu_*^{RT/(L_1L_2)}\le\exp\big\{-RT\big[\rho-\frac{\log((N-1)P)}{L_1L_2}\big]\big\}$. Let $L_1L_2\to\infty$ with $C$ fixed.
\end{proof}

\paragraph{2. Proof of Theorem~\ref{vq:thm:main}.}
\emph{Step 1: an ensemble with free vortex numbers.} The \emph{cells} are the $\#:=L_1L_2$ plaquettes $c$ of the $(1,2)$-torus. For $n=(n_c)\in\Z_N^{\#}$ and a configuration $U$ let
\[
\varpi(U,n)=w_\perp(U)\prod_c\prod_yw\big(z^{n_c}U_{c,y}\big),
\]
$y$ over the $L_\perp$ transverse sites, $U_{c,y}$ the plaquette above $c$ at $y$, and $w_\perp$ the product over all plaquettes not parallel to $(1,2)$. $\E$ is the mean in the probability $\propto\varpi$. For $t\in\Z_N^{\text{bonds of the (1,2)-torus}}$ let $tU$ multiply all links above the bond $b$ by $z^{t_b}$. Haar measure and $w_\perp$ are invariant: a plaquette in directions $(\mu,\varrho)$, $\mu\le2<\varrho$, contains two links above the same bond, with opposite orientation. So $\varpi(tU,n)=\varpi(U,n+\delta t)$, and $W(C)(tU)=z^{q\sum_{c\in D}(\delta t)_c}W(C)(U)$ (Stokes). $\delta t$ runs over all $n$ with $\sum n_c=0$, each equally often. Since $\int\varpi(U,n)dU$ depends only on $\tau=\sum n_c$ and is $Z^\tau$,
\begin{equation}\label{vq:nu}
\E\Big[\prod_cz^{mn_c}\Big]=\nu(m).
\end{equation}
Averaging $\langle W(C)\rangle$ over $t$, and writing $\mathbf 1\{\sum n_c=0\}=\frac1N\sum_mz^{m\sum n_c}$,
\begin{equation}\label{vq:rep}
\langle W(C)\rangle=\frac{\sum_{m\in\Z_N}\E\big[W(C)\prod_{c\in D}z^{(m+q)n_c}\prod_{c\notin D}z^{mn_c}\big]}{\sum_{m\in\Z_N}\nu(m)} .
\end{equation}
\emph{Step 2: reflection positivity.} Let $\theta$ be the reflection of the torus in the planes $x_1\in\{k,k+\frac{L_1}2\}$, acting on configurations by $U_l\mapsto U_{\theta l}$ and $n_c\mapsto-n_{\theta c}$. It reverses the orientation of $(1,2)$-plaquettes, so $z^{n_c}U_{c,y}$ goes to a conjugate of $(z^{n_{\theta c}}U_{\theta c,y})^{-1}$ or its reversal, and $\varpi$ is invariant because $w$ is an even class function. Every cell, and every plaquette not in the fixed planes, lies in one closed half. So, given the links in the fixed planes, the variables $(U,n)$ of the two halves are independent and are mirror images of each other. With $(\Theta f)(U,n)=\overline{f(\theta(U,n))}$ this gives $\E[f\,\Theta f]=\E\big[|\E[f\,|\,\text{fixed planes}]|^2\big]\ge0$ for $f$ of one closed half; the same holds in the direction $2$. This is the argument of Lemma~\ref{w:lem:siteRP}, with $n$ added. The sides are even, so the chessboard estimate \cite[Thm.~4.1]{FILS78} holds: if $f_c$ depends on the variables of the closed cell $c$ (over all $y$), then
\begin{equation}\label{vq:chess}
\Big|\E\prod_cf_c\Big|\le\prod_c\|f_c\|,\qquad\|f_c\|=\Big(\E\prod_{c'}f_c^{(c')}\Big)^{1/\#}\le\sup|f_c| ,
\end{equation}
$f_c^{(c')}$ the reflected copies. For $f_c=z^{mn_c}$, $\Theta f_c=\overline{z^{-mn_{\theta c}}}=z^{mn_{\theta c}}$, so all copies are $z^{mn_{c'}}$, and $\|z^{mn_c}\|=\nu(m)^{1/\#}$ by \eqref{vq:nu}. In particular $\nu(m)\ge0$. Then $Z^\tau/Z^0=\sum_mz^{-m\tau}\nu(m)/\sum_m\nu(m)\le1$, that is $F_\tau\ge0$.

\emph{Step 3: the loop.} $D_{R'}W(C)$ is a sum of $D_{R'}^{|C|}$ products of matrix elements $R'(U_l)_{ab}$, one for each of the $|C|=2(R+T)$ links $l$ of $C$, each of modulus at most $1$. Assign the factor of $l$ to the cell \emph{outside} $D$ that has $l$ in its boundary. At most $|C|$ cells get such factors. In the $m$-th term of \eqref{vq:rep} apply \eqref{vq:chess}: a cell in $D$ has norm $\nu(m+q)^{1/\#}$; a cell outside $D$ without matrix elements has norm $\nu(m)^{1/\#}$; the others have norm at most $1$. With $a=RT/\#$ and $p=|C|/\#$ each term is at most $D_{R'}^{|C|}\,\nu(m+q)^a\,\nu(m)^{1-a-p}$. Since $\nu(0)=1$ and $\nu_*\le1$, this is at most $D_{R'}^{|C|}\nu_*^{a}$ for $m=0$, $D_{R'}^{|C|}\nu_*^{1-a-p}$ for $m=-q$, and $D_{R'}^{|C|}\nu_*^{1-p}$ otherwise. The condition in \eqref{vq:fin} says $1-a-p\ge a$. The denominator is at least $\nu(0)=1$.

\emph{Step 4.} For $m\ne0$, $\sum_\tau z^{m\tau}Z^\tau=\sum_{\tau\ne0}z^{m\tau}(Z^\tau-Z^0)$, and $\sum_\tau Z^\tau\ge Z^0$. So $\nu(m)\le\sum_{\tau\ne0}(1-e^{-F_\tau})$.\hfill$\square$

\noindent\emph{Exact test.} $\Z_2$ gauge theory on $L_1\times2\times2$, $L_1=4,6,8$, nine couplings on both sides of the transition, loops $1\times1$ and $2\times1$, transfer matrices without sampling: the bound of Step~3 holds in all cases. At $\beta=0.2$, $L_1=8$, loop $2\times1$: $\langle W\rangle=0.0392$, bound $0.0437$.

\paragraph{3. Consequences.}
\begin{corollary}[The condition may be checked after blocking]\label{vq:cor:block}
$Z^\tau/Z^0$ is the same for the fine theory and for the exact blocked theory at every depth $k$ (Theorem~\ref{thm:exact}(i), Theorem~\ref{ce:thm:twist}(i)). So if at some depth $k(\beta)$ the blocked theory has $F_\tau\le P\,e^{-\lambda L_1'L_2'}$ on coarse tori with sides $L'_\mu=L_\mu/3^k$, $\log P=o(L_1'L_2')$, then \emph{fine} Wilson loops have an area law with $\sigma_{\rm lat}\ge\lambda\,9^{-k}$. If $3^{k}a\le\ell_0$ along $\beta(a)$, with fixed $\lambda$, then $\sigma_{\rm phys}\ge\lambda/\ell_0^2$.
\end{corollary}
\noindent No percolation bound, no bound on neutral terms, no tube constant and no $(\mathrm W)$ occur. The entry problem becomes an estimate of one number for each box.
\begin{corollary}[Where $(\mathrm V)$ is known]\label{vq:cor:known}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item  Strong coupling, $SU(N)$, $d=4$, $\beta\le\beta_0$: Theorem~\ref{w:thm:TY}, on symmetric tori. So the area law holds there.
\item  Every $\beta$, every $G$ in the class, and a \emph{fixed} transverse size $L_\perp$, with or without a twist in the transverse directions: if $w=e^{-\beta\sigma}$, $\sigma=1-\frac1N\Re\Tr$, then
\[
\nu_*\le\big(1-e^{-2\beta L_\perp}\big)^{L_1L_2},\qquad\sigma_{\rm lat}\ge-\log\big(1-e^{-2\beta L_\perp}\big)\ge e^{-2\beta L_\perp}>0 .
\]
\item $SU(N)$, $d=4$, large $\beta$, symmetric tori: OPEN.
\end{enumerate}
\end{corollary}
\begin{proof}
(ii) Given $U$, the $n_c$ are independent under $\varpi$, with weights $v_c(n)=\prod_yw(z^nU_{c,y})$. As $|\frac1N\Re\Tr(z^n-z^{n'})U|\le2$, $v_c(n)\ge e^{-2\beta L_\perp}v_c(n')$. So the law of $n_c$ is $e^{-2\beta L_\perp}$ times the uniform law plus a positive rest, and $|\E[z^{mn_c}|U]|\le1-e^{-2\beta L_\perp}$ for $m\ne0$. Insert this in \eqref{vq:nu}, and use \eqref{vq:fin}. A transverse twist changes only $w_\perp$.
\end{proof}
\noindent (ii) is the elementary fact that a gauge theory with a centre confines when it is effectively two-dimensional. It holds for $U(1)$ too. The bound tends to $0$ as $L_\perp\to\infty$, as it must for $U(1)$ in four dimensions at large $\beta$.

\emph{Can the hypothesis be dropped?} No. $\Z_2$ gauge theory in $d=4$ at large $\beta$ is in the class and has a perimeter law (\ref{se:thm:counter}(ii)). There $F_\tau$ grows with the box. So ``always an area law'' is false for the class. Theorem~\ref{vq:thm:main} gives it for the models that satisfy $(\mathrm V)$.

\subsection{The entry estimate: what one step and a twisted box give}\label{vq:entry}
\paragraph{1. The exact commutator term of one step.}
Let $X_1,\dots,X_m\in\mathfrak{su}(N)$ be the logarithms of the loops $U_{\gamma_r}U_{\gamma_1}^{-1}$ of the $m=19$ paths, $A=\frac1m\sum X_r$, $\delta_r=X_r-A$, $\langle\cdot\rangle$ the mean over $r$, and $\Pi$ the polar projection.
\begin{proposition}\label{vq:prop:one}
For $h=\max\|X_r\|$ small, up to the scalar part of $\langle\delta^3\rangle$,
\[
\log\Pi\big(\langle e^{X}\rangle\big)=A+\tfrac16\langle\delta^3\rangle-\tfrac1{12}\big\langle[\delta,[\delta,A]]\big\rangle+O(h^5),\qquad
\big(A,-\tfrac1{12}\langle[\delta,[\delta,A]]\rangle\big)=\tfrac1{12}\big\langle\|[\delta,A]\|^2\big\rangle\ge0 ,
\]
with $(X,Y)=-\Tr XY$. For $\delta$ with independent centred components of variance $v$ in a basis $iT_a$ with $\Tr T_aT_b=\frac12\delta_{ab}$, the commutator term is $+\frac{Nv}{12}A$ in the mean.
\end{proposition}
\begin{proof}
Let $\bar H=\langle e^X\rangle=1+A+\frac S2+\frac T6+O(h^4)$, $S=\langle X^2\rangle$, $T=\langle X^3\rangle$. Then $\bar H^*\bar H=1+(S-A^2)+\frac12[S,A]+O(h^4)$, and $\bar H(\bar H^*\bar H)^{-1/2}$ has the logarithm $A+\frac T6-\frac14(SA+AS)+\frac13A^3+O(h^4)$. Insert $X=A+\delta$: $S=A^2+\langle\delta^2\rangle$, $T=A^3+A\langle\delta^2\rangle+\langle\delta A\delta\rangle+\langle\delta^2\rangle A+\langle\delta^3\rangle$. The terms linear in $A$ are $-\frac1{12}(A\langle\delta^2\rangle+\langle\delta^2\rangle A-2\langle\delta A\delta\rangle)$. $X\mapsto-X$ maps $\bar H$ to $\bar H^*$ and the logarithm to its negative, so there are no terms of even order. The last claim: with $\delta=i\sum_a\delta_aT_a$, $-\langle[\delta,[\delta,A]]\rangle=v\sum_a[T_a,[T_a,A]]=NvA$, the adjoint Casimir.
\end{proof}
\noindent So the correction is of \emph{third} order in the fields: there is no second-order term. It vanishes for $U(1)$. Its sign is definite: non-commuting transports \emph{enlarge} the averaged field, relative to $A$, by $\frac{Nv}{12}$, $v=O(\beta_k^{-1})$, and so lower the trace. This is a non-abelian gain of the right sign, of relative order $\beta_k^{-1}$ per step. It is one of several contributions of that order and is not the whole one-loop coefficient (Theorem~\ref{ol:thm:main}). It also confirms that one step at large $\beta_k$ cannot give $\Delta\le\delta_*$: the gain has to be summed over about $\beta$ steps.

\paragraph{2. The running coupling.}
With $b_0=\frac{11N}{48\pi^2}$ and $\eta=\frac{b_1}{2b_0^2}=\frac{51}{121}$, perturbation theory gives, up to $O(1/\beta_c)$,
\[
k(\beta)\log3\approx\frac{12\pi^2}{11N^2}(\beta-\beta_c)-\eta\log\frac\beta{\beta_c},\qquad 3^{k(\beta)}a\,\Lambda\approx\Big(\frac{24\pi^2\beta_c}{11N^2}\Big)^\eta e^{-12\pi^2\beta_c/(11N^2)} .
\]
For the blocked action this is Conjecture~\ref{hl:conj}(c): no theorem says that a single coupling $\beta_k$ describes it, and the formula fails where it would be needed, at $\beta_c=O(1)$. The drop per step is $0.408$ for $SU(2)$ and $0.918$ for $SU(3)$. What replaces the formula is a statement without perturbation theory:
\begin{lemma}[No fixed point, finite crossing]\label{vq:lem:cross}
Let $g\mapsto\mathcal R(g)$ be continuous on $[\beta_c,\beta_1]$ with $\mathcal R(g)<g$ there. Then the iteration from any starting point in $[\beta_c,\beta_1]$ is below $\beta_c$ after at most $1+(\beta_1-\beta_c)/\min(g-\mathcal R(g))$ steps, and the minimum is positive.
\end{lemma}
\begin{proof}
A continuous positive function on a compact interval has a positive minimum.
\end{proof}
\noindent So if a renormalized coupling with a continuous step-scaling function exists in the continuum limit, a finite physical crossing scale can fail in one way only: a zero of $\mathcal R(g)-g$ in $[\beta_c,\beta_1]$. In $U(1)$, in the Coulomb phase, all couplings are such zeros. Excluding them for $SU(N)$ is the dynamical content of the entry theorem. OPEN.

\paragraph{3. The twisted box: a gap without a quark.}
Let two transverse directions form a torus $\Z_M^2$ with one unit of twist, and let $\Gamma_1\Gamma_2=z\Gamma_2\Gamma_1$ be clock and shift matrices. The flat field with transition matrices $\Gamma_1,\Gamma_2$ has zero action.
\begin{proposition}\label{vq:prop:gap}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item The adjoint covariant Laplacian $\mathsf H_0$ on $\Z^2\times\Z_M^2$ in this field has $\inf\operatorname{spec}\mathsf H_0=4\sin^2\frac\pi{NM}=:\lambda_M$. For $U(1)$, or without twist, it is $0$.
\item If every link is within $\eta$ of the flat field in some gauge, $\mathsf H_U\ge\lambda_M-16\eta$, and for $2(\cosh\alpha-1)<\lambda_M-16\eta$
\[
\|\mathsf H_U^{-1}(x,y)\|\le\frac{e^{-\alpha|x_1-y_1|}}{\lambda_M-16\eta-2(\cosh\alpha-1)}\qquad\text{(Combes--Thomas)} .
\]
\item For a fundamental test charge in $\Z^4$ there is no such gap: for every infinite-volume Gibbs state of the Wilson action, $\inf\operatorname{spec}(-D_U^2)=0$ almost surely.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The matrices $\Gamma_1^a\Gamma_2^b$, $(a,b)\ne(0,0)$ modulo $N$, are a basis of $\mathfrak{sl}(N)$. Conjugation by $\Gamma_1$, $\Gamma_2$ multiplies them by $z^{b}$, $z^{-a}$. So $\mathsf H_0$ is a sum of scalar Laplacians with transverse momenta in $\frac{2\pi}M(\Z+\frac bN)$ and $\frac{2\pi}M(\Z-\frac aN)$, not both integral. (ii) The adjoint hopping terms differ by at most $2\eta$ in norm, in $8$ directions. With $e^{\alpha x_1}$, the real part of the conjugated operator is $\mathsf H_U-(\cosh\alpha-1)(\mathsf T+\mathsf T^*)$, $\|\mathsf T\|\le1$. (iii) Given the other links, the links of a box have a density bounded below. So almost surely, for every $n$, there is a box of side $n$ in which all links are, up to a gauge transformation, within $n^{-2}$ of $1$. A cut-off constant vector there has energy at most $Cn^{-2}$.
\end{proof}
\noindent This is the precise form of the ``shadow'' eigenvalue problem. The fundamental charge has no gap, (iii), so Combes--Thomas cannot be applied to it. The gluon in a twisted box has one, (i). It is purely non-abelian, and it removes the massless modes at the quadratic level that prevent decoupling in $U(1)$. The scale of the gap is $\frac{2\pi}{NM}$, so it closes as $M\to\infty$. The corresponding semiclassical picture on $\mathbb R^2\times T^2$, with confinement by a gas of centre vortices and conjectured continuity to $\mathbb R^4$, is due to Tanizaki and \"Unsal (PTEP 2022, 04A108).

\paragraph{4. Does the planar tension survive $M\to\infty$?}
NUMERICAL. $16^2\times M^2$; $\hat\sigma=-\frac12\nabla^2\log W(R,R)$ at $R=3$; statistical errors only.
\begin{center}\small
\begin{tabular}{@{}lccccc@{}}
\hline
$M$ & $2$ & $3$ & $4$ & $6$ & $8$\\
\hline
$SU(2)$, $\beta=2.3$, twisted & $0.124(9)$ & $0.128(10)$ & $0.157(7)$ & $0.148(11)$ & $0.172(9)$\\
$SU(2)$, $\beta=2.5$, twisted & $0.033(1)$ & -- & $0.046(2)$ & $0.055(2)$ & --\\
$U(1)$, $\beta=1.2$ & $0.161(2)$ & $0.066(4)$ & $0.024(1)$ & $0.011(1)$ & $0.006(1)$\\
\hline
\end{tabular}
\end{center}
\noindent For $U(1)$ the tension disappears as the box opens, for $SU(2)$ it does not, in this range. $\hat\sigma$ at $R=3$ still contains Coulomb terms, and these couplings are moderate. This is not evidence about $\beta\to\infty$.

\paragraph{5. A volume-dependent bound on the gap.}
\begin{proposition}\label{vq:prop:hopf}
Let $\mathsf T$ be the transfer matrix of the Wilson action on a periodic spatial box of $L^3$ sites, with eigenvalues $\lambda_0>|\lambda_1|\ge\dots$, and $m(L)=-\log|\lambda_1/\lambda_0|$ in lattice units. For every $\beta>0$ and every compact $G$ with $|\frac1N\Re\Tr U|\le1$,
\[
m(L)\ \ge\ -\log\tanh(3\beta L^3)\ \ge\ 2e^{-6\beta L^3}.
\]
\end{proposition}
\begin{proof}
The kernel is $\mathsf T(U,U')=e^{-\beta v(U)/2}\,k(U,U')\,e^{-\beta v(U')/2}$, $v$ the sum of $\sigma$ over the spatial plaquettes, and $k(U,U')$ the integral over the time links of $\exp\{-\beta\sum\sigma(U_p)\}$ over the $3L^3$ time-like plaquettes. As $0\le\sigma\le2$, $e^{-6\beta L^3}\le k\le1$. In the ratio $\frac{\mathsf T(U_1,U_1')\mathsf T(U_2,U_2')}{\mathsf T(U_1,U_2')\mathsf T(U_2,U_1')}$ the factors with $v$ cancel, so its logarithm is at most $\mathsf d=12\beta L^3$. Hopf's theorem for positive kernels gives $|\lambda_1|/\lambda_0\le\tanh(\mathsf d/4)$. Finally $-\log\tanh x=\log\frac{1+e^{-2x}}{1-e^{-2x}}\ge2e^{-2x}$.
\end{proof}
\noindent The bound holds for $U(1)$ too. At a fixed physical box size $L=\ell/a$ it vanishes as $a\to0$. This is a property of the bound; it says nothing about the true gap.

\paragraph{6. The remaining estimate.}
By Corollary~\ref{vq:cor:block} the entry theorem can be bypassed by a simpler target, for $SU(N)$, $d=4$, symmetric tori of physical side $\mathsf L$:
\[
(\mathrm V_{\rm phys})\qquad F_\tau(\beta(a),\mathsf L/a)\ \le\ P(\mathsf L)\,e^{-\rho\,\mathsf L^2},\qquad\rho>0,\ \log P(\mathsf L)=o(\mathsf L^2),\ \text{ uniformly in }a\le a_0 .
\]
It implies $\sigma_{\rm phys}\ge\rho$ (PROVED). It needs no decay of neutral correlations as an extra hypothesis. It is OPEN. Corollary~\ref{vq:cor:known}(ii) proves it only with a transverse size fixed in lattice units and with a rate that is doubly exponentially small on the physical scale.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.72\textwidth}p{0.20\textwidth}@{}}
\hline
Vanishing vortex free energy $(\mathrm V)$ $\Rightarrow$ area law, every $N$, every model of the class & PROVED\\
$(\mathrm V)$ at strong coupling; at every $\beta$ for fixed transverse size & PROVED\\
Area law for every model of the class without $(\mathrm V)$ & DISPROVED\\
Commutator term of one step, with sign; twisted gluon gap; no gap for the test charge & PROVED\\
Mass gap in a finite box, with a bound that vanishes with the volume & PROVED\\
\hline
\end{tabular}
\end{center}

\subsection{The mass gap from two partition functions}\label{mgp:sec}
\noindent\ainote The target is, for gauge-invariant $F$ with bounded support,
\begin{equation}\label{mg:target}
|\langle F(x)F(0)\rangle-\langle F\rangle^2|\le C_F^{(0)}e^{-m_0d_{\rm phys}(x,0)},\qquad m_0>0\text{ independent of }a,
\end{equation}
in infinite volume, along $\beta(a)$, with a blocking scale $\ell_a=3^{k(a)}a\in[\ell_-,\ell_+]$. It is reduced here to the finite-size dependence of the free energy. The remaining estimates are OPEN for $SU(N)$ at weak coupling.

\paragraph{1. The criterion.}
Wilson action, $\beta\ge0$. $\mathsf T$ is the transfer matrix on a periodic spatial box $\mathsf V$, positive and trace class, with eigenvalues $\lambda_0>\lambda_1\ge\dots\ge0$ ($\lambda_0$ is simple, since the kernel is strictly positive), and $m(\mathsf V)=\log(\lambda_0/\lambda_1)$ in lattice units. $Z(n,\mathsf V)=\Tr\mathsf T^n$ is the partition function of the torus of time extent $n$. Put
\[
\mathsf D(n;\mathsf V)=2\log Z(n,\mathsf V)-\log Z(2n,\mathsf V)=-\log\sum_ip_i^2,\qquad p_i=\lambda_i^n/Z(n,\mathsf V).
\]
This is the R\'enyi-$2$ entropy of the state $\mathsf T^n/\Tr\mathsf T^n$, the thermal state at temperature $1/n$. The bulk free energy cancels in it.
\begin{theorem}\label{mg:thm:main}
For every $\beta\ge0$, $N$, $\mathsf V$ and $n$: $\mathsf D\ge0$, and
\[
\sum_{i\ge1}(\lambda_i/\lambda_0)^n\le e^{\mathsf D(n;\mathsf V)}-1,\qquad
m(\mathsf V)\ \ge\ \frac1n\log\frac1{e^{\mathsf D(n;\mathsf V)}-1}\ \text{ if }\mathsf D(n;\mathsf V)<\log2 .
\]
Moreover $\mathsf D(2n;\mathsf V)\le2\log\big(1+(e^{\mathsf D(n;\mathsf V)}-1)^2\big)\le2\big(e^{\mathsf D(n;\mathsf V)}-1\big)^2$.
\end{theorem}
\begin{proof}
$e^{-\mathsf D}=\sum p_i^2\le p_0\sum p_i=p_0$. With $x_n=\sum_{i\ge1}(\lambda_i/\lambda_0)^n$, $p_0=1/(1+x_n)$, so $x_n\le e^{\mathsf D}-1$, and $e^{-nm}\le x_n$. Finally $x_{2n}\le x_n^2$ and $\mathsf D(2n)=2\log(1+x_{2n})-\log(1+x_{4n})\le2\log(1+x_{2n})$.
\end{proof}
\begin{corollary}[Uniform clustering]\label{mg:cor:unif}
Suppose that for a sequence of even $L\to\infty$
\[
(\mathrm G)\qquad\mathsf D\big(\tfrac L2;L^3\big)\le P\,e^{-\mu L/2},\qquad\mu>0,\ \log P=o(L)
\]
($P$ may grow like a power of the volume). Then every limit state of the symmetric tori $L^4$ has a transfer matrix with gap at least $\mu$, and for bounded $F,G$ with bounded supports $|\Cov(F,G)|\le\|F\|_\infty\|G\|_\infty e^{-\mu\,d_\infty(F,G)}$.
\end{corollary}
\begin{proof}
By Theorem~\ref{mg:thm:main} $\liminf m(L^3)\ge\mu$, and $x_{L/2}\to0$. A mean on the torus $L^4$ of $F$ with time support in $[0,s]$, $s\le L/2$, is $\Tr(\mathsf T^{L-s}\mathsf A_F)/\Tr\mathsf T^L$, $\|\mathsf A_F\|\le\lambda_0^s\|F\|_\infty$. It differs from its value in the ground state $e_0$ by at most $2\|F\|_\infty x_{L-s}\le2\|F\|_\infty x_{L/2}\to0$. So the limit state is the limit of the ground states, where for time separation $t$ covariances are at most $\|F\|_\infty\|G\|_\infty e^{-m(L^3)t}$. The limit is invariant under the hypercubic group, because the tori are symmetric; this gives $d_\infty$. The gap follows by Theorem~\ref{w:thm:gapclus}.
\end{proof}
\begin{corollary}[After blocking]\label{mg:cor:block}
Let the sides be multiples of $3^k$, $k=k(a)$. The exact blocked theory has the same partition functions, so $\mathsf D$ can be computed from it. If at depth $k(a)$, on coarse tori with sides $L'=L/3^{k}$, $\mathsf D\le Pe^{-\mu'L'/2}$ with $\mu'>0$ independent of $a$ and $\log P=o(L')$, then \eqref{mg:target} holds with
\[
m_0=\mu'/\ell_a\ge\mu'/\ell_+,\qquad C_F^{(0)}=\|F\|_\infty^2,\qquad d_{\rm phys}=a\,d_\infty ,
\]
and the physical Hamiltonian has a gap at least $\mu'/\ell_+$ at every spacing $a$.
\end{corollary}
\begin{proof}
$\int e^{-S_k(V)}dV=Z$ exactly, for the fine torus and for the torus with a doubled side. Then (G) holds with $\mu=\mu'3^{-k}$ in units of $a$, and $\mu/a=\mu'/\ell_a$.
\end{proof}
\noindent No clustering of the fibre measures has to be proved: the passage from the coarse to the fine theory is an identity.

\noindent\emph{Two remarks.} (a) \emph{The constant.} It is enough to prove \eqref{mg:target} in the time direction for a dense set of $F$ with \emph{any} finite constants $C_F(a)$, even divergent as $a\to0$. By Theorem~\ref{w:thm:gapclus} this gives the gap $m_0$, and then the bound holds with $C_F^{(0)}=\langle F\,\theta F\rangle-\langle F\rangle^2$ for $F$ at time $0$. So the only question about constants is the normalization of $F$ as $a\to0$. (b) \emph{Flux sectors.} Local $F$ do not change the electric flux. If $\Tr\mathsf T^n$ is replaced by $\Tr(\mathsf P_0\mathsf T^n)=N^{-3}\sum_{\tau\in\Z_N^3}Z^{\tau}(n)$, $\mathsf P_0$ the projection on zero flux and $Z^\tau$ the partition function with twists $\tau_i$ in the $(0,i)$-planes (Lemma~\ref{w:lem:trace}), Theorem~\ref{mg:thm:main} gives the gap in that sector. Then no information on the string tension is used.

\paragraph{2. Where the criterion holds.}
\begin{proposition}\label{mg:prop:sc}
For $\beta\le\beta_0$ of Lemma~\ref{w:lem:KP}, $\mathsf D(n;L^3)\le24\,nL^3e^{-\sigma(\beta)n}$ for $n\le L$. So $(\mathrm G)$ holds with $\mu=\sigma(\beta)$.
\end{proposition}
\begin{proof}
$\log Z=\sum_X\Phi(X)$. Clusters whose time projection misses a layer on the torus of extent $n$ have the same weights on both tori, and per unit of time the same number; they cancel in $2\log Z(n)-\log Z(2n)$, together with the clusters of time extent less than $n$ on the longer torus. All others are connected with time extent at least $n$, so they have at least $n$ plaquettes. By Lemma~\ref{w:lem:KP} with $a_0=1$ their sum is at most $6nL^3e^{-\sigma n}$ on the short torus, counted twice, and $12nL^3e^{-\sigma n}$ on the long one.
\end{proof}
\noindent\emph{Exact tests.} (i) $\Z_2$ gauge theory in three dimensions, spatial tori $2\times2$ and $2\times3$, five couplings: the bound holds and approaches the gap, for instance $\beta=0.4$, $2\times3$: $m=1.529$, bounds $1.304$, $1.439$, $1.485$, $1.518$ for $n=4,8,16,64$. (ii) Two-dimensional Ising model, Kaufman's formula, $K=0.36$: $m=0.3436$, bounds $0.244$, $0.263$, $0.293$, $0.311$ at $n=L=4,8,16,32$.

\paragraph{3. From one box to all boxes.}
Let $Z(\vec L)$ be the partition function of the torus with sides $\vec L=(L_1,\dots,L_4)$, $2_i\vec L$ the torus with $L_i$ doubled, and $\mathsf D_i(\vec L)=2\log Z(\vec L)-\log Z(2_i\vec L)\ge0$; every direction can be taken as time. Consider for $i\ne j$
\begin{equation}\label{mg:M}
(\mathrm M)\qquad\mathsf D_i(2_j\vec L)\le2\,\mathsf D_i(\vec L)\qquad\Longleftrightarrow\qquad Z(2_i2_j\vec L)\,Z(\vec L)^4\ \ge\ Z(2_i\vec L)^2\,Z(2_j\vec L)^2 .
\end{equation}
It says that the thermal entropy of a doubled periodic box is at most twice that of the box. The second form is symmetric in $i,j$.
\begin{theorem}[One-box criterion]\label{mg:thm:box}\emph{(Under $(\mathrm M)$.)}
Let $L_0$ be even, $\delta_0=\mathsf D(L_0;L_0^3)\le\frac1{150}$, and let $(\mathrm M)$ hold for all tori whose sides are $2^hL_0$ or $2^{h+1}L_0$, $h\ge0$. Then $m\big((2^hL_0)^3\big)\ge\frac1{L_0}\log\frac1{136\,\delta_0}>0$ for all $h$, and every limit state of the tori $(2^hL_0)^4$ satisfies the conclusions of Corollary~\ref{mg:cor:unif} with this rate.
\end{theorem}
\begin{proof}
Let $\delta_h=\mathsf D(2^hL_0;(2^hL_0)^3)$. Double the three spatial sides, using $(\mathrm M)$ three times: $\mathsf D(2^hL_0;(2^{h+1}L_0)^3)\le8\delta_h$. Then double the time, using Theorem~\ref{mg:thm:main}: $\delta_{h+1}\le2(e^{8\delta_h}-1)^2$. For $\delta_h\le\frac1{150}$, $e^{8\delta_h}-1\le8.22\,\delta_h$, so $\delta_{h+1}\le c\,\delta_h^2$, $c=135.2$, and $c\delta_h\le c/150<1$ is preserved. Hence $c\,\delta_h\le(c\,\delta_0)^{2^h}$. As $e^{\delta}-1\le1.01\,\delta$ in this range, Theorem~\ref{mg:thm:main} with $n=2^hL_0$ gives $m\ge\frac1{2^hL_0}\log\frac{c}{1.01\,(c\delta_0)^{2^h}}\ge\frac1{L_0}\log\frac1{c\,\delta_0}$. The bound $8\delta_h\to0$ on $\mathsf D(2^hL_0;(2^{h+1}L_0)^3)$ gives $x_{L/2}\to0$ for $L=2^{h+1}L_0$, which is what the proof of Corollary~\ref{mg:cor:unif} uses.
\end{proof}
\noindent In physical terms: if in one box of physical side $\mathsf L_0$ the thermal entropy at temperature $1/\mathsf L_0$ is at most $\delta_0<\frac1{150}$, uniformly in $a$, and $(\mathrm M)$ holds from $\mathsf L_0$ on, then $m_0\ge\mathsf L_0^{-1}\log\frac1{136\,\delta_0}$ uniformly in $a$ and in the volume.
\begin{proposition}[When $(\mathrm M)$ is true and when it is not]\label{mg:prop:free}
For a free scalar lattice field of mass $m>0$, $(\mathrm M)$ holds for all tori. For the massless field without its zero mode it fails: on $16^4$, $\mathsf D_i(2_j\vec L)/\mathsf D_i(\vec L)=7.7$.
\end{proposition}
\begin{proof}
$Z(n,\mathsf V)=\prod_ke^{-n\omega_k/2}(1-e^{-n\omega_k})^{-1}$, so $\mathsf D=\sum_k\log\frac{1+e^{-n\omega_k}}{1-e^{-n\omega_k}}=\sum_k\sum_{r\text{ odd}}\frac2r e^{-rn\omega_k}$. Here $e^{-s\omega(k)}$, $s\in\mathbb N$, is proportional to the ratio of the propagators at time separation $s$ and $0$; as a function of $k$ on the momentum torus it is positive definite, because $e^{-s\omega}=(e^{-\omega})^s$ and $e^{-\omega}=\frac12\big(B-\sqrt{B^2-4}\big)$, $B=2+m^2+\sum_j(2-2\cos k_j)$, is the generating function of first returns of a random walk: a power series in $\sum_j2\cos k_j$ with nonnegative coefficients. Doubling the side $j$ adds the momenta shifted by $\pi/L_j$ in the direction $j$. By Poisson summation the sum of a function with nonnegative Fourier coefficients over the shifted momenta is at most the sum over the unshifted ones. The massless case is a computation.
\end{proof}
\noindent NUMERICAL (exact formulas): in the two-dimensional Ising model above the critical temperature the ratio in $(\mathrm M)$ is between $1.4$ and $2.00$ for $L=4,\dots,32$ and tends to $2$. So $(\mathrm M)$ is what one expects of a massive theory in boxes larger than the correlation length, and it excludes massless excitations. For $U(1)$ in the Coulomb phase it should fail, as for the massless field (Conjecture~\ref{hl:conj}(f)). For $SU(N)$ it should fail in boxes much smaller than the confinement length, where the theory is nearly free. This is why it is asked only from $\mathsf L_0$ on.

\paragraph{4. What remains.}
Along $\beta(a)$, for one physical length $\mathsf L_0$ and uniformly in $a\le a_0$:
\begin{enumerate}[label=\textup{(\Alph*)},nosep]
\item $\mathsf D(\mathsf L_0;\mathsf L_0^3)\le\delta_0<\frac1{150}$: one number, for one finite box;
\item $(\mathrm M)$ for the tori with sides $2^h\mathsf L_0,2^{h+1}\mathsf L_0$.
\end{enumerate}
(A) and (B) imply \eqref{mg:target}. Both are OPEN. (A) is a finite-volume statement, but it contains the ultraviolet problem, because it must hold as $a\to0$, and the crossover, because $\mathsf L_0$ has to be larger than the confinement length. It can be tested by simulation: $\mathsf D$ is a difference of free energies. (B) can be weakened: with a constant $K\ge2$ in place of $2$ the same proof works, with $8$ replaced by $K^3$ and a smaller threshold. Together with Corollary~\ref{vq:cor:area}, the gap and the string tension are both reduced to finite-size effects of the same object, the torus partition function: its dependence on the shape gives the gap, its dependence on the twist gives the tension. Neither estimate implies the other here. \emph{Added in r25:} (B) can be dropped. Theorem~\ref{mg:cl:thm} replaces (A) and (B) by one inequality between two finite tori, with a smaller threshold.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.70\textwidth}p{0.22\textwidth}@{}}
\hline
Gap bound from $Z(n)^2/Z(2n)$, every $\beta$, every box & PROVED\\
$(\mathrm G)$ $\Rightarrow$ uniform clustering and gap; the same after exact blocking & PROVED implications\\
$(\mathrm G)$ at strong coupling & PROVED\\
One-box criterion & CONDITIONAL on $(\mathrm M)$\\
$(\mathrm M)$ for free massive fields & PROVED\\
\hline
\end{tabular}
\end{center}

\subsection{The Dobrushin route: from entry to the full spectrum}\label{eh:sec}
\noindent\ainote Entry is Hypothesis~\ref{sf:hyp:entry}: at some depth $k(a)$ the exact blocked theory has, on all tori and for all boundary conditions,
\[
(\mathrm E)\qquad\alpha^\sharp(\Phi)\le1-\delta,\qquad\|\Phi\|_{\sharp,\gamma}=\sup_x\sum_{X\ni x}|X|\,\|\Phi_X\|_\infty e^{\gamma\operatorname{diam}X}\le A_* ,
\]
with $\delta,\gamma,A_*$ independent of $a$ and the volume. Theorem~\ref{sf:thm:gap} derives from it a gap $m_{\mathrm W}/\ell_a$, $m_{\mathrm W}=\min\{\gamma,\frac{\gamma\delta}{2A_*}\}$, on vectors of \emph{block} observables. Here it is extended to all observables. $(\mathrm E)$ is OPEN for $SU(N)$ at weak coupling.

\paragraph{1. Entry controls the whole fine spectrum.}
\begin{theorem}\label{eh:thm:full}\emph{(Under $(\mathrm E)$.)}
Let $(\mathrm E)$ hold at depth $k(a)$, for the free-boundary terms $\Phi_X=\Phi_{k,X}$ of \S\ref{ce:sec}, on all large tori, and let $\ell_a=3^{k(a)}a\le\ell_+$. Then condition $(\mathrm G)$ of Corollary~\ref{mg:cor:unif} holds, and the transfer matrix of the \emph{fine} theory, on its full Hilbert space and in every limit of symmetric tori with sides divisible by $3^{k(a)}$, has the gap
\[
m_{\rm phys}(a)\ \ge\ \frac1{\ell_a}\,\frac{\gamma\,m_{\mathrm W}}{\gamma+m_{\mathrm W}}\ \ge\ \frac{m_{\mathrm W}}{2\,\ell_a}\ \ge\ \frac\gamma{2\ell_+}\min\Big\{1,\frac{\delta}{2A_*}\Big\}.
\]
\begin{sloppypar}For all bounded fine observables with bounded support, $|\Cov(F,G)|\le\|F\|_\infty\|G\|_\infty e^{-m_{\rm phys}d_{\rm phys}(F,G)}$.\end{sloppypar}
\end{theorem}
\begin{proof}
All lengths are in coarse units; $m=m_{\mathrm W}$, $A=A_*$, $\mathsf v$ is the number of sites of the spatial coarse torus, and $n$ the coarse time extent.

\emph{Step 1: truncation.} The terms $\Phi_X$ with $\operatorname{diam}X<r$, $r\le\frac n2$, do not wrap and are the same on the tori of time extents $n$ and $2n$, since $\Phi_{k,X}$ depends only on $X$. The others have total norm at most $4n\mathsf v\,Ae^{-\gamma r}$, resp.\ $8n\mathsf v\,Ae^{-\gamma r}$. Omit them, and call the partition functions $\bar Z$. By Lemma~\ref{lem:dobstab} the truncated interaction has $\alpha^\sharp\le1-\delta+o(1)$ as $r\to\infty$. With $\alpha_m\le\alpha^\sharp+\frac m\gamma\alpha_\gamma$ and $\alpha_\gamma\le A$ this gives $\alpha_m\le1-\frac\delta4$ for $r\ge r_0(\delta,\gamma,A)$.

\emph{Step 2: a slab almost factorizes.} Let two thick slices of $r$ time layers be separated by $h=n-r\ge r$ layers, with fields $\xi,\xi'$, and let $\mathsf K(\xi,\xi')$ be the integral over the fields between them of $e^{-\sum\Phi_X}$, over the kept $X$ that meet the region between. No such $X$ meets both slices. Change $\xi$ at one bond $y$. Then
\[
\log\frac{\mathsf K(\xi^y,\xi')}{\mathsf K(\xi,\xi')}=\log\E_{\xi,\xi'}[e^{-g}],\qquad g=\sum_{X\ni y}(\Phi_X(\xi^y,\cdot)-\Phi_X(\xi,\cdot)),\quad|g|\le2A .
\]
The oscillation of $e^{-g}$ in the bond $b$ is at most $4e^{2A}\sum_{X\ni y,b}\|\Phi_X\|_\infty$, so the oscillations with weights $e^{md(b,y)}$ add up to at most $4Ae^{2A}$. By Dobrushin's comparison theorem (as in Lemma~\ref{w:lem:dobcov}), replacing $\xi'$ by any $\eta'$ changes $\E_{\xi,\xi'}[e^{-g}]$ by at most $4Ae^{2A}\frac4\delta e^{-mh}$, and the mean is at least $e^{-2A}$. Change the at most $4r\mathsf v$ bonds of $\xi$ one after the other:
\[
\Big|\log\frac{\mathsf K(\xi,\xi')\,\mathsf K(\eta,\eta')}{\mathsf K(\xi,\eta')\,\mathsf K(\eta,\xi')}\Big|\le\varepsilon:=64\,A\,e^{4A}\delta^{-1}\,r\,\mathsf v\,e^{-mh}\qquad\text{for all }\xi,\xi',\eta,\eta' .
\]
So $\mathsf K(\xi,\xi')=\mathsf a(\xi)\mathsf b(\xi')e^{\pm\varepsilon}$. This uses $(\mathrm E)$ for all boundary fields, and nothing about reflection positivity or a coarse transfer matrix.

\emph{Step 3: the partition functions.} Cut the torus of extent $n$ at \emph{one} slice and that of extent $2n$ at two. With $\mathsf w$ the weight inside a slice, $\bar Z(n)=\int\mathsf w(\xi)\mathsf K(\xi,\xi)\,d\xi$ and $\bar Z(2n)=\iint\mathsf w(\xi)\mathsf w(\xi')\mathsf K(\xi,\xi')\mathsf K(\xi',\xi)\,d\xi\,d\xi'$, with the same $\mathsf K$. With $I=\int\mathsf w\,\mathsf a\,\mathsf b\,d\xi$ this gives $\bar Z(n)=Ie^{\pm\varepsilon}$ and $\bar Z(2n)=I^2e^{\pm2\varepsilon}$. The blocked and the fine partition functions are equal. So
\[
\mathsf D(n)=2\log Z(n)-\log Z(2n)\le4\varepsilon+16\,n\mathsf v\,Ae^{-\gamma r}.
\]
\emph{Step 4: the rate.} Take $r\approx\theta n$, $\theta=\frac m{\gamma+m}\le\frac12$. Both exponents are $\mu'n$, $\mu'=\frac{\gamma m}{\gamma+m}\ge\frac m2$, since $m\le\gamma$. So on the coarse torus of side $L'$, $\mathsf D(\frac{L'}2)\le P\,e^{-\mu'L'/2}$ with $P$ polynomial in $L'$. Corollary~\ref{mg:cor:block} gives the claims.
\end{proof}
\noindent So the restriction to ``the observable class covered by the Dobrushin theorem'' can be dropped, at the price of a factor between $\frac12$ and $1$. On the block observables themselves the rate is $m_{\mathrm W}/\ell_a$ without this factor (Theorem~\ref{sf:thm:gap}). No estimate on the conditional measures of the fine field given the block field is needed. What a continuum gap needs beyond this is a nontrivial limit theory (Theorem~\ref{cr:triv}). If the weight is put into the influence matrix, $\sup_x\sum_yC_{xy}e^{\gamma d(x,y)}\le1-\delta$, the same proof holds with $m=\gamma$; the condition on $A_*$ is then used only for the constants and the tails.

\paragraph{2. Entry cannot come early.}
\begin{proposition}\label{eh:prop:depth}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For every depth, every torus with sides at least $3$, and every coarse plaquette $P$, $\alpha^\sharp\ge2\,\P\big(\|V_P-1\|<\tfrac12|1-z|\big)-1$. For $SU(2)$ also $\alpha^\sharp\ge|\langle f_b\rangle|$, $f_b$ the sign of $\Tr V_b\Sigma_b$ of Proposition~\ref{ra:test}.
\item For every $\delta>0$ there is $\beta_{N,\delta}$ such that $(\mathrm E)$ fails at all depths $k\le c_N\log\beta$ for $\beta\ge\beta_{N,\delta}$, $c_N$ of Theorem~\ref{sa:obst}. So the entry depth is at least of order $\log\beta(a)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Let $b\in P$, $v$ an end point of $b$, and $g$ the gauge transformation that is $z$ at $v$ and $1$ elsewhere. By gauge invariance the conditional law of $V_b$ given $g\eta$ is $z$ times that given $\eta$. $g\eta$ and $\eta$ differ in the seven other bonds at $v$, so $\alpha^\sharp\ge\|\gamma_b(\cdot|\eta)-\gamma_b(\cdot|g\eta)\|_{\rm TV}$ by the triangle inequality. For $\mathcal A_\eta=\{V_b:\|V_P-1\|<\frac12|1-z|\}$ the sets $\mathcal A_\eta$ and $z^{-1}\mathcal A_\eta$ are disjoint, so the distance is at least $2\gamma_b(\mathcal A_\eta|\eta)-1$. Average over $\eta$. For $SU(2)$, $f_b$ changes sign, and its mean changes by $2\E[f_b|\eta]$, at most twice the distance. (ii) By the proof of Theorem~\ref{sa:obst}(i) the probability in (i) tends to $1$ uniformly in $k\le c_N\log\beta$.
\end{proof}
\noindent This makes Corollary~\ref{sf:cor:depth} quantitative. NUMERICAL, from the data at Proposition~\ref{ra:test}: at $\beta=2.6$, $\alpha^\sharp\ge0.99$, $0.56$ after one and two steps; at $\beta=2.7$, $0.997$, $0.84$. These are lower bounds. They say that $(\mathrm E)$ with $\delta>0.01$ is excluded after one step there, and allow it later without showing it.

\paragraph{3. The covariance target.}
The proposed bridge is a bound on $\Cov_{\mu(\cdot|y)}(\nabla_xH,\nabla_yH)$ for the conditional density $e^{-H(x;y)}$ of a link $x$. In this form it does not control the influence.
\begin{proposition}\label{eh:prop:cov}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\Cov_{\mu(\cdot|y)}(\nabla_xH,\nabla_yH)=\E_{\mu(\cdot|y)}[\nabla_x\nabla_yH]$, for invariant vector fields on $SU(N)$.
\item It can vanish for all $y$ while the influence of $y$ on $x$ is as close to $1$ as one likes.
\item \emph{A correct substitute.} With $\lambda_1(y)$ the spectral gap of $\mu(\cdot|y)$ on $SU(N)$ (metric $-\Tr X^2$),
\[
C_{xy}\le\frac{\pi\sqrt N}2\ \sup_\eta\Big(\frac{\E_{\mu(\cdot|\eta)}\|\nabla_x\nabla_yH\|^2}{\lambda_1(\eta)}\Big)^{1/2},\qquad\lambda_1(\eta)\ge\frac{N^2-1}N\,e^{-\operatorname{osc}_xH(\cdot;\eta)}>0 .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Haar measure is invariant, so $\E[X_a(G)]=\E[G\,X_aH]$ for smooth $G$, and $\E[X_aH]=0$. Take $G=\nabla_yH$. (ii) Let $N=2$, $H(x;y)=-\varphi(y)\Tr x$. Then $\nabla_xH$ is odd and $\nabla_yH$ even under $x\mapsto x^{-1}$, which preserves $\mu(\cdot|y)$, so the covariance is $0$. If $\varphi$ takes the values $\pm K$, the two laws concentrate at $\pm1$ as $K\to\infty$. (iii) Along a geodesic $y_t$ of unit speed, of length at most the diameter $\pi\sqrt N$, the total variation distance grows at most at the rate $\frac12\E|\partial_tH-\E\partial_tH|\le\frac12\Var(\partial_tH)^{1/2}\le\frac12(\E|\nabla_x\partial_tH|^2/\lambda_1)^{1/2}$. The first eigenvalue of the Laplacian on $SU(N)$ is $\frac{N^2-1}N$, and the comparison of Holley and Stroock gives the lower bound.
\end{proof}
\noindent (iii) has no problem with gauge degeneracy: $x$ is one link, given all others, $SU(N)$ is compact, and $\lambda_1>0$ whatever the Hessian is. Three consequences.

(a) \emph{Neutral and charged terms enter alike.} $\nabla_x\nabla_y\Phi^{(0)}$ counts in full. For $(\mathrm E)$ the neutral part must have summable small mixed derivatives too, or a large $\lambda_1$ to compensate. The separation into charge sectors helps for the string tension (\S\S\ref{mw:sec}, \ref{vq:sec}), not here.

(b) \emph{Weak-coupling concentration works against $(\mathrm E)$.} When the conditional law of a link concentrates, its position follows the neighbours, by gauge covariance. That is the proof of Propositions~\ref{sf:prop:fwc} and~\ref{eh:prop:depth}: concentration forces $\alpha^\sharp\ge1-o(1)$. In (iii), $\|\nabla_x\nabla_yH\|\sim\beta_k$ and $\lambda_1\sim\beta_k$ give a bound of order $\sqrt{\beta_k}$. So the bridge cannot be ``concentration gives small influence''. Entry requires that concentration be \emph{lost}: the conditional law of one block link, given all others, must be spread over $SU(N)$. That is the crossover $\beta_k=O(1)$. No small parameter is available there.

(c) \emph{A finite form of the goal.} By (iii), $(\mathrm E)$ follows at a depth where $\operatorname{osc}_xH$ is bounded and $\sum_y\sup\|\nabla_x\nabla_yH\|e^{\gamma d(x,y)}$ is below an explicit threshold. Both are properties of the interaction $\Phi_{k(a)}$ in the supremum norm. For comparison, conditions (A) and (M) of \S\ref{mgp:sec} ask for less: no supremum over fields occurs in them. $(\mathrm E)$ implies $(\mathrm G)$ by Theorem~\ref{eh:thm:full}; the converse is not claimed.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.72\textwidth}p{0.20\textwidth}@{}}
\hline
$(\mathrm E)$ at one bounded physical scale $\Rightarrow$ gap of the full fine transfer matrix, uniform in $a$ & PROVED implication\\
$(\mathrm E)$ fails at depths $k\le c_N\log\beta$ & PROVED\\
Smallness of $\Cov(\nabla_xH,\nabla_yH)$ suffices for small influence & DISPROVED\\
Influence bound by mixed derivatives and the spectral gap of one link & PROVED\\
\hline
\end{tabular}
\end{center}

\subsection{Response directions and the influence bound}\label{iq:sec}
\noindent\ainote Two proposals for the entry condition $(\mathrm E)$ of \S\ref{eh:sec} are examined: coercivity on the directions that enter the response, and a bound of the influence by a centre-charged and a neutral part. The first is true for one observable and does not give decay. The second is proved for the exact blocked measures. Its right-hand side is not shown to be small: $(\mathrm E)$ stays OPEN.

\paragraph{1. Coercivity on response directions.}
Let $H\ge0$ be a translation invariant quadratic form of finite range on the bond fields of the coarse torus of side $L$, gauge invariant, so that $Hd\chi=0$. Sources $J$ are local and orthogonal to $\ker H$. The response direction of $J$ is $v_J=H^+J$.
\begin{proposition}\label{iq:prop:coer}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item  If $\mathcal T_{\rm obs}$ contains the translates of one $v_J\ne0$, $J$ of finite support, then $\inf\{\langle v,Hv\rangle/\|v\|^2:v\in\mathcal T_{\rm obs},\,v\perp\ker H\}\to0$ as $L\to\infty$.
\item  For the lattice Maxwell form $H=d^*d$ in $d=4$ and the source $J=d^*\mathbf 1_p$ of one plaquette, $\langle v_J,Hv_J\rangle\ge c_*\|v_J\|^2$ with $c_*\to1/G(0)=6.45$, $G(0)=0.1549$ the Green function of $\Z^4$ at $0$. The covariances $\langle J,H^+J_x\rangle$ nevertheless decay only like $|x|^{-4}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The span of the translates contains $\hat v_J(k)e^{ik\cdot x}$ for each momentum $k$ of the torus. $\hat J$ is a nonzero trigonometric polynomial that does not depend on $L$. So for every $\epsilon>0$ and large $L$ there is $k\ne0$, $|k|\le\epsilon$, with $\hat J(k)\ne0$, hence $\hat v_J(k)\ne0$. A gauge invariant form of finite range at $k$ is bounded by $C|k|^2$, as in Theorem~\ref{cq:thm:soft}. (ii) On transverse fields $H$ is multiplication by $\hat k^2=\sum4\sin^2\frac{k_\mu}2$, and $|\hat J|^2=\hat k_1^2+\hat k_2^2$. By symmetry $\langle J,H^+J\rangle=\frac12$ and $\langle J,H^{+2}J\rangle=\frac12G(0)$ in the limit. The covariance is the lattice version of a second derivative of $|x|^{-2}$.
\end{proof}
\noindent So a uniform bound of the form (4.1) is available only for finitely many observables at a time, and there it also holds for a massless field. It gives finite susceptibility of that observable. It does not give decay, and $(\mathrm E)$ needs all bonds at once. The directions that enter Dobrushin's condition are different. They are the directions of \emph{one} bond $x$, with all others fixed. There no volume and no soft mode occurs, and the right constant is the spectral gap $\lambda_1$ of the conditional law of $V_x$, not a Hessian.

\paragraph{2. The influence bound.}
$S_k(V)=-\log\E_{\Haar}[e^{-S}|Q^k=V]$ is the exact blocked action on a finite torus, a smooth gauge invariant function (iterate \eqref{nz:eq:S1}). Let $S_k^{\rm neu}(V)=\Avg_tS_k(tV)$ be its mean over all centre shifts $t\in\Z_N^{\rm bonds}$, and $S_k^{\rm ch}=S_k-S_k^{\rm neu}$. For a bond $x$ and exterior field $\eta$, $\mu_x^\eta\propto e^{-S_k(\cdot,\eta)}$ is the exact conditional law of $V_x$, $\lambda_1(x,\eta)$ its spectral gap on $SU(N)$ (metric $-\Tr X^2$), and
\[
\mathcal E_{\bullet}=\sup_x\sum_{y\ne x}e^{\gamma d(x,y)}\sup_\eta\Big(\frac{\E_{\mu_x^\eta}\|\nabla_x\nabla_yS_k^{\bullet}\|^2}{\lambda_1(x,\eta)}\Big)^{1/2},\qquad\bullet\in\{{\rm ch},{\rm neu}\}.
\]
\begin{theorem}\label{iq:thm:T}
For the exact blocked Wilson measures, at every $\beta$, $N$, depth $k$, and on every torus,
\[
(\mathrm T)\qquad\sup_x\sum_{y\ne x}e^{\gamma d(x,y)}C_{xy}\ \le\ \frac{\pi\sqrt N}2\,\big(\mathcal E_{\rm ch}+\mathcal E_{\rm neu}\big).
\]
So if $\frac{\pi\sqrt N}2(\mathcal E_{\rm ch}+\mathcal E_{\rm neu})\le1-\delta$ at one depth with $3^{k(a)}a\le\ell_+$, uniformly in $a$ and the volume, and $\|\Phi\|_{\sharp,\gamma}\le A_*$, then Theorem~\ref{eh:thm:full} applies with $m_{\mathrm W}$ replaced by $\gamma$.
\end{theorem}
\begin{proof}
Proposition~\ref{eh:prop:cov}(iii) for $H=S_k$, and the triangle inequality in $L^2(\mu_x^\eta)$. The last claim is the remark after Theorem~\ref{eh:thm:full}.
\end{proof}
\noindent\emph{The mixed derivative in the fine theory.} With $U=\tau_V(w)$ as in Proposition~\ref{nz:prop:noise} (iterated to depth $k$), $s(V,w)=S(\tau_V(w))$ and $\langle\cdot\rangle_V$ the exact fibre mean,
\begin{equation}\label{iq:eq:mixed}
\nabla_x\nabla_yS_k(V)=\big\langle\nabla_x\nabla_ys\big\rangle_V-\Cov_V\big(\nabla_xs,\nabla_ys\big),\qquad x\ne y .
\end{equation}
This is Corollary~\ref{nz:cor:hess}, polarized. Both terms are of order $\beta$ before cancellation, on every scale. An estimate of $\mathcal E_{\rm ch}+\mathcal E_{\rm neu}$ has to control their difference, for all $V$.

\noindent\emph{The bound is not empty.} At depth $0$, $\|\nabla_x\nabla_yS\|\le\frac\beta N$ for each of the $18$ neighbours and $\osc_xS\le12\beta$. So the right side of $(\mathrm T)$ is at most $9\pi\sqrt N\,e^\gamma\,\frac\beta N\sqrt{\frac N{N^2-1}}\,e^{6\beta}$. For $SU(2)$ and small $\gamma$ it is below $1$ for $\beta\le0.046$. (Better ranges are known, Theorem~\ref{ua:main}.)

\paragraph{3. The charged part alone does not decide entry.}
\begin{proposition}\label{iq:prop:neu}
For every gauge invariant specification of $SU(N)$ on a torus with sides at least $3$, in particular for every $S_k$, and every plaquette $P$,
\[
\frac{\pi\sqrt N}2\big(\mathcal E_{\rm ch}+\mathcal E_{\rm neu}\big)\ \ge\ \alpha^\sharp\ \ge\ 2\,\P\big(\|\mathrm{Ad}\,V_P-1\|<1\big)-1 .
\]
The event does not depend on the centre. For an action with $S^{\rm ch}=0$, for instance the adjoint Wilson action with coupling $\beta_A\to\infty$, $\mathcal E_{\rm ch}=0$ and $\liminf\mathcal E_{\rm neu}\ge\frac2{\pi\sqrt N}$, so entry fails.
\end{proposition}
\begin{proof}
Let $b\in P$, $v$ an end point of $b$, and $g\in SU(N)$ with $\|\mathrm{Ad}\,g-1\|=2$, for instance $g=\operatorname{diag}(i,-i,1,\dots,1)$. Apply the gauge transformation $g$ at $v$. By gauge invariance the conditional law of $V_b$ given $g\eta$ is that given $\eta$, multiplied by $g$, and $\eta$, $g\eta$ differ in seven bonds. Write $V_P=V_bM_\eta$ and $\mathcal A_\eta=\{V_b:\|\mathrm{Ad}(V_bM_\eta)-1\|<1\}$. If $V_b$ and $gV_b$ were both in $\mathcal A_\eta$, then $\|\mathrm{Ad}\,g-1\|\le\|\mathrm{Ad}\,g\,(1-\mathrm{Ad}(V_bM_\eta))\|+\|\mathrm{Ad}(gV_bM_\eta)-1\|<2$. So the two laws are at a distance of at least $2\mu(\mathcal A_\eta|\eta)-1$. Average over $\eta$. For the adjoint action the probability tends to $1$ as $\beta_A\to\infty$, by the convexity argument in the proof of Theorem~\ref{sa:obst}(i).
\end{proof}
\noindent So $\mathcal E_{\rm ch}\to0$ would not be enough. A necessary condition for $(\mathrm E)$ is that the \emph{adjoint} plaquette of the blocked field is disordered: $\P(\|\mathrm{Ad}\,V_P-1\|<1)\le1-\frac\delta2$. NUMERICAL, existing data for $SU(2)$ (\S\ref{ra:sec}): the mean of $|\frac12\Tr V_P|$, which is $\frac4{3\pi}=0.4244$ for Haar measure, is $0.559$, $0.435(1)$, $0.432(8)$ after one, two, three steps at $\beta=2.6$, and $0.593$, $0.461(1)$, $0.422(11)$ at $\beta=2.7$. The neutral part of a single plaquette is close to Haar after two or three steps there, sooner than the sign. This concerns means, at moderate coupling. $(\mathrm E)$ asks for a bound for every exterior field.

\paragraph{4. The chain from entry to the gap.}
\begin{center}\small
\begin{tabular}{@{}p{0.47\textwidth}p{0.45\textwidth}@{}}
\hline
Input proposed & What is needed\\
\hline
1. Uniform contraction with weight $e^{\gamma d}$ & Yes. By $(\mathrm T)$ it follows from $\mathcal E_{\rm ch}+\mathcal E_{\rm neu}$ small. OPEN\\
2. $\|\Phi\|_{\sharp,\gamma}\le A_*$ & Yes, for the tails and constants. OPEN\\
3. Reflection positivity after blocking & Not needed. The fine Wilson theory has a positive transfer matrix, and its spectrum is read off from $Z(n)$ and $Z(2n)$, which blocking does not change\\
4. A rich class of observables & Not needed. $Z(n)=\Tr\mathsf T^n$ contains every eigenvalue (Theorem~\ref{eh:thm:full})\\
\hline
\end{tabular}
\end{center}
\noindent Under 1 and 2 the rate on block observables is $\frac\gamma{\ell_+}\min\{1,\frac\delta{2A_*}\}$ (Theorem~\ref{sf:thm:gap}). For the full spectrum Theorem~\ref{eh:thm:full} gives at least half of it. With the weighted contraction in 1, $\gamma$ replaces $m_{\mathrm W}$ in both.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.72\textwidth}p{0.20\textwidth}@{}}
\hline
Coercivity on all response directions, uniform in the volume & DISPROVED\\
Coercivity on one response direction; it does not imply decay & PROVED (Maxwell)\\
$(\mathrm T)$ for the exact blocked measures, $C_N=\frac{\pi\sqrt N}2$ & PROVED\\
$\mathcal E_{\rm ch}$ small suffices & DISPROVED\\
\hline
\end{tabular}
\end{center}

\subsection{A finite-box theorem for the mass gap}\label{mg:cl:sec}
\noindent\ainote Result: the box-doubling inequality \eqref{mg:M} is not needed. One inequality between the partition functions of \emph{two} finite tori implies a mass gap in infinite volume, with an explicit bound. Along a continuum trajectory the mass gap is thereby reduced to one inequality in a finite physical box. That inequality is proved at strong coupling. For $SU(N)$ along $\beta(a)\to\infty$ it is an open problem.

\paragraph{1. Setting.}
$Z(\vec L)$ is the partition function of the Wilson action with coupling $\beta\ge0$ on the torus with sides $L_1,\dots,L_4$, with respect to normalized Haar measure. For each direction $i$, $Z(\vec L)=\Tr\mathsf T_i^{L_i}$, where $\mathsf T_i$ depends on the other three sides, is positive, of trace class, and has a strictly positive kernel. As before $\mathsf D_i(\vec L)=2\log Z(\vec L)-\log Z(2_i\vec L)$ and $x_i(\vec L)=\sum_{l\ge1}(\lambda_l/\lambda_0)^{L_i}$ for the eigenvalues of $\mathsf T_i$. Two facts are used.
\begin{align}
\text{(a)}\quad& Z(m_i\vec L)\le Z(\vec L)^m\quad(m\in\mathbb N,\ L_i\to mL_i);\label{mg:cl:up}\\
\text{(b)}\quad& Z(m_i\vec L)\ge\big(e^{-\mathsf D_i(\vec L)}Z(\vec L)\big)^m,\qquad x_i(\vec L)\le e^{\mathsf D_i(\vec L)}-1 .\label{mg:cl:low}
\end{align}
(a) is $\Tr\mathsf T^{mL}\le(\Tr\mathsf T^L)^m$ for $\mathsf T\ge0$. (b) is $\Tr\mathsf T^{mL}\ge\lambda_0^{mL}=(p_0\Tr\mathsf T^L)^m$ with $p_0\ge e^{-\mathsf D}$, and Theorem~\ref{mg:thm:main}. Reflection positivity enters only through $\mathsf T_i\ge0$ for the fine Wilson theory, in all four directions. No blocked action has to be reflection positive.

\paragraph{2. Propagation in the volume.}
\begin{lemma}[Extensivity]\label{mg:cl:ext}
Fix $L$ and let $\delta=\max\mathsf D_i(\vec B)$ over all tori $\vec B$ with sides in $\{L,2L\}$ and all $i$ with $B_i=L$. Then for every direction $i$, every set $K\not\ni i$ of $r$ directions and all integers $m_k\ge1$, the torus with $L_i=L$, sides $m_kL$ for $k\in K$, and $L$ otherwise, satisfies
\[
\mathsf D_i\ \le\ 2^r\,\delta\prod_{k\in K}m_k .
\]
\end{lemma}
\begin{proof}
More generally let $\vec B$ have sides in $\{L,2L\}$ with $B_i=B_k=L$ for $k\in K$, let $m_K\vec B$ be the torus with $B_k$ replaced by $m_kB_k$, and $M=\prod_Km_k$. We prove $\mathsf D_i(m_K\vec B)\le2^rM\delta$ by induction on $r$. $r=0$ is the definition of $\delta$. Let $\vec B'=2_i\vec B$, $K=\{k_1,\dots,k_r\}$, $K_t=\{k_{t+1},\dots,k_r\}$. Apply \eqref{mg:cl:low} in the directions $k_1,k_2,\dots$ one after the other:
\[
\log Z(m_K\vec B')\ \ge\ M\log Z(\vec B')-\sum_{t=1}^r\Big(\prod_{u\le t}m_{k_u}\Big)\mathsf D_{k_t}(m_{K_t}\vec B') .
\]
In $m_{K_t}\vec B'$ the side $k_t$ is $L$, and $\vec B'$ has the side $L$ in all directions of $K$. So the induction hypothesis applies to $\mathsf D_{k_t}(m_{K_t}\vec B')$ and bounds it by $2^{r-t}\delta\prod_{u>t}m_{k_u}$. With $\log Z(m_K\vec B)\le M\log Z(\vec B)$ from \eqref{mg:cl:up},
\[
\mathsf D_i(m_K\vec B)\le M\big(2\log Z(\vec B)-\log Z(\vec B')\big)+M\delta\sum_{t=1}^r2^{r-t}\le M\delta\big(1+2^r-1\big).\qedhere
\]
\end{proof}
\noindent This replaces \eqref{mg:M}. The growth is at most proportional to the transverse volume, for all multiples at once, with a constant from finitely many boxes. \eqref{mg:M} itself does not follow from transfer matrix positivity (item 5).

By the hypercubic symmetry only five partition functions occur. Let $Z_r(L)$ belong to the torus with $r$ sides $2L$ and $4-r$ sides $L$. Then $\delta=\max_{0\le r\le3}(2\log Z_r-\log Z_{r+1})$. All these numbers are nonnegative and
\begin{equation}\label{mg:cl:Theta}
\Theta(L):=16\log Z(L^4)-\log Z\big((2L)^4\big)=\sum_{r=0}^32^{3-r}\big(2\log Z_r-\log Z_{r+1}\big)\ \ge\ \delta .
\end{equation}
\begin{theorem}[Two finite boxes imply a mass gap]\label{mg:cl:thm}
Let $\beta\ge0$ and suppose that for one integer $L_0\ge1$
\[
(\mathrm F)\qquad\Theta(L_0)=16\log Z(L_0^4)-\log Z\big((2L_0)^4\big)\ \le\ 10^{-5}.
\]
Then, with $L_h=4^hL_0$ and
\[
m_0=\frac1{L_0}\log\frac1{84865\,\Theta(L_0)}>0 ,
\]
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item with $\delta(L)$ the maximum in Lemma~\ref{mg:cl:ext} for the side $L$, $\delta_h:=\delta(L_h)\le\frac1{84865}e^{-m_0L_h}$;
\item the transfer matrix on the spatial torus $L_h^3$ has a gap at least $m_0$, for all $h$;
\item every limit state of the tori $L_h^4$ is invariant under the hypercubic group, has a unique vacuum and a transfer matrix with gap at least $m_0$, and $|\Cov(F,G)|\le\|F\|_\infty\|G\|_\infty e^{-m_0d_\infty(F,G)}$ for bounded local gauge invariant $F,G$, where $d_\infty(F,G)$ is the largest gap between the projections of the supports of $F$ and $G$ on a coordinate axis ($0$ if there is none).
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{One step.} Let $\delta=\delta(L)\le10^{-5}$ and consider a torus $\vec B$ that enters $\delta(4L)$: $B_i=4L$, the other sides are $4L$ or $8L$. Let $\vec A$ be the same torus with $A_i=L$. By Lemma~\ref{mg:cl:ext} with $r=3$ and multiples $4$ or $8$, $\mathsf D_i(\vec A)\le8\cdot8^3\,\delta=4096\,\delta$, and by \eqref{mg:cl:low} $x_i(\vec A)\le e^{4096\delta}-1$. The transfer matrix is the same for $\vec A$ and $\vec B$, so $x_i(\vec B)\le x_i(\vec A)^4$. Finally $\mathsf D_i(\vec B)\le2\log(1+x_i(\vec B))$. So
\begin{equation}\label{mg:cl:rec}
\delta(4L)\le2\big(e^{4096\,\delta(L)}-1\big)^4\le c\,\delta(L)^4,\qquad c=6.1119\cdot10^{14}<84865^3 ,
\end{equation}
because $(e^y-1)/y$ is increasing and $y\le0.04096$. In particular $\delta(4L)\le6.2\cdot10^{-6}$, so the step can be repeated.

\emph{(i)} Put $\eta_h=84865\,\delta_h$. Then $\eta_{h+1}\le\eta_h^4$ and $\eta_0\le84865\,\Theta(L_0)=e^{-m_0L_0}\le0.85$, by \eqref{mg:cl:Theta}. So $\eta_h\le e^{-4^hm_0L_0}=e^{-m_0L_h}$.

\emph{(ii)} $e^{-L_hm(L_h^3)}\le x(L_h^4)\le e^{\delta_h}-1\le1.01\,\delta_h\le e^{-m_0L_h}$.

\emph{(iii)} On the spatial torus $L_{h+1}^3$ and with time extent $L_h=\frac14L_{h+1}$, $x\le e^{4096\delta_h}-1\to0$. For $F$ of time support $[0,s]$, $s\le\frac34L_{h+1}$, the proof of Corollary~\ref{mg:cor:unif} shows that the mean on the torus $L_{h+1}^4$ differs from the one in the ground state by at most $2\|F\|_\infty x\to0$. The rest is as there: covariances in the ground states decay at the rate $m_0$ by (ii), the bound passes to the limit, the tori are symmetric, and the gap follows from Theorem~\ref{w:thm:gapclus}. A detailed version, uniform in the spatial volume and in the extent of the supports, is Proposition~\ref{sa2:lims}.
\end{proof}
\noindent\emph{Remarks.} (a) The theorem holds for every compact gauge group and every plaquette weight that is a continuous, strictly positive, real class function of positive type, since only $\mathsf T_i\ge0$ and the symmetry are used. The constants are not optimized. Finite-size criteria of this kind are known; see the end of this item. No claim of novelty is made. (b) $(\mathrm F)$ is a statement on two integrals over finitely many group elements. So for a \emph{given} $\beta$, $(\mathrm F)$, if it holds with strict inequality, can in principle be verified by a finite computation with rigorous error bounds. (c) \emph{Tests, exact formulas:} in the two-dimensional Ising model the analogue $\mathsf D(L;mL)\le m[\mathsf D(L;L)+\mathsf D(L;2L)]$ of Lemma~\ref{mg:cl:ext} holds in all $875$ cases tried, on both sides of the transition; the largest ratio is $0.33$. In free fields in $d=4$ the largest ratio in Lemma~\ref{mg:cl:ext} is $0.61$. (d) \emph{Earlier work.} Bhattacharjee, Bhattacharya, Lockwood and Romanov \cite{BBLR26} stated before this text that one averaged Dobrushin--Shlosman estimate in a cube of fixed physical size, uniform along the continuum tuning, implies a mass gap in every continuum limit. The reduction to one box of fixed physical size is theirs. The input here is different: an inequality between partition functions of tori, with no boundary conditions. Only their web page was read, not the proofs.

\paragraph{3. Along a trajectory.}
\begin{corollary}[Uniform gap from one physical box]\label{mg:cl:cont}
Let $\beta(a)$ be any trajectory, let $\mathsf L_0>0$ be a physical length, and let $a\to0$ through values with $\mathsf L_0/a\in\mathbb N$. Suppose that for some $a_0>0$
\[
(\mathrm F_{\rm phys})\qquad\sup_{0<a<a_0}\Theta_{\beta(a)}\big(\mathsf L_0/a\big)\ \le\ \vartheta\ \le\ 10^{-5}.
\]
Then for every $a<a_0$ the infinite volume theory of Theorem~\ref{mg:cl:thm} has the physical gap
\[
m_{\rm phys}(a)\ \ge\ \frac1{\mathsf L_0}\log\frac1{84865\,\vartheta}>0 ,
\]
and $|\langle F(x)\,F(0)\rangle_c|\le\langle F\,\theta F\rangle_c\,e^{-m_{\rm phys}|x|}$ for time translations $x$ and $F$ at time $0$. If, for normalized observables, the time-zero functions $\langle F\theta F\rangle_c$ converge along a subsequence, the bound holds in the limit with the same rate. $\Theta$ can be computed from the exact blocked action at every depth $k$ with $3^k|L_0$.
\end{corollary}
\begin{proof}
Theorem~\ref{mg:cl:thm} at each $a$, in units of $a$; remark (a) after Corollary~\ref{mg:cor:block}; $\int e^{-S_k}=Z$ for both tori.
\end{proof}
\noindent No infinite volume limit, no cluster property and no property of an existing continuum theory is assumed. If $\Theta_{\beta(a)}(\mathsf L_0/a)$ converges as $a\to0$, $(\mathrm F_{\rm phys})$ is one strict inequality for the continuum theory in a finite box. Not covered: the existence of the limit, and its nontriviality.

\paragraph{4. The gapped region of couplings.}
\begin{theorem}\label{mg:cl:open}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For $\beta\le\beta_0$ of Lemma~\ref{w:lem:KP}, $(\mathrm F)$ holds for all large $L_0$.
\item The set $\mathcal G=\{\beta\ge0:\Theta_\beta(L)<10^{-5}\text{ for some }L\}$ is open, and on compact subsets of $\mathcal G$ the gap is bounded below. So the gap persists on $[0,\beta_*)$ with some $\beta_*>\beta_0$.
\item If $\beta_*<\infty$ is the end of the component of $\mathcal G$ that contains $0$, then $\Theta_{\beta_*}(L)\ge10^{-5}$ for \emph{every} $L$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) The proof of Proposition~\ref{mg:prop:sc} uses only that the time extent is at most the other sides, so it applies to all tori in the definition of $\delta(L)$ and gives $\delta(L)\le CL^4e^{-\sigma(\beta)L}$, and $\Theta\le15\,\delta$. (ii) $\Theta_\beta(L)$ is continuous in $\beta$ for each $L$; $m_0$ of Theorem~\ref{mg:cl:thm} is positive for $\Theta\le10^{-5}$. $\beta_0\in\mathcal G$. (iii) Otherwise $\beta_*\in\mathcal G$.
\end{proof}
\noindent So along the coupling the gap can be lost only at a point where the finite-size effect of the free energy, $\Theta$, does not become small in any box: one expects a scale invariant point or one with coexisting phases. $\beta_*=\infty$ would give a gap at every lattice coupling. It would not by itself give a uniform physical gap as $a\to0$.

\paragraph{5. The missing inequality, and what cannot prove it.}
Since $\frac d{d\beta}\log Z=-\langle\sum_p\sigma_p\rangle$ and $\Theta_0=0$,
\begin{equation}\label{mg:cl:miss}
\Theta_\beta(L)=96\,L^4\int_0^\beta\big(\mathsf p_L(s)-\mathsf p_{2L}(s)\big)\,ds,\qquad\mathsf p_L(s)=\langle\tfrac1N\Re\Tr U_p\rangle_{s,\,L^4}.
\end{equation}
\textbf{The first missing estimate} is that the right side is at most $10^{-5}$ at $\beta=\beta(a)$, $L=\mathsf L_0/a$, for one $\mathsf L_0$ and all small $a$. The part $s\le\beta_0$ contributes $\Theta_{\beta_0}(L)=O(L^4e^{-\sigma(\beta_0)L})$ by Theorem~\ref{mg:cl:open}(i). For $s\in[\beta_0,\beta(a)]$ there is no proof. Three statements limit what a proof can look like.
\begin{proposition}\label{mg:cl:obs}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{(Given \cite{Gut80,FS82}.)} \emph{Positivity cannot suffice.} Theorem~\ref{mg:cl:thm} applies to $U(1)$ with the Villain action. There, at weak coupling, the theory is massless; as far as this holds for the limits of periodic tori, $\Theta(L)>10^{-5}$ for every $L$. A proof of $(\mathrm F_{\rm phys})$ must use a property that $U(1)$ does not have.
\item  \emph{A box of fixed lattice size cannot work.} For $N$ prime and fixed $L$, $\liminf_{\beta\to\infty}\mathsf D(L;L^3)\ge3\log N$. So $\mathsf L_0/a\to\infty$ is necessary along any trajectory with $\beta(a)\to\infty$.
\item  \emph{The inequality \eqref{mg:M} is not a consequence of positivity and symmetry of the transfer matrices.} In the critical two-dimensional Ising model the ratio $\mathsf D(n;2s)/\mathsf D(n;s)$ is $11.0$ at $n=24$, $s=4$, and it is unbounded in $n$. So no fixed constant $K$ works for tori of all shapes. (For tori of bounded aspect ratio this example does not exclude a larger constant.)
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Otherwise Theorem~\ref{mg:cl:thm}(iii) would give exponential decay. The Villain weight is positive and of positive type. (ii) For $\tau\in\Z_N^3$ let $Z^\tau$ be the partition function with twists $\tau_i$ in the $(0,i)$-planes and $\mathsf P_e$ the projection on the electric flux $e\in\Z_N^3$. Then $p_e:=\Tr\mathsf P_e\mathsf T^L/Z=N^{-3}\sum_\tau z^{e\cdot\tau}Z^\tau/Z^0$ up to the sign convention (Lemma~\ref{w:lem:trace}), and $\sum_ip_i^2\le\sum_ep_e^2$. It remains to show $Z^\tau/Z^0\to0$ for $\tau\ne0$. Let $V=L^4$, $d=N^2-1$. Near a flat connection with regular commuting holonomies in a maximal torus the flat connections form a manifold of dimension $dV-(N-1)+4(N-1)$, and the action is at most quadratic in the distance to it, so $Z^0\ge c\,\beta^{-\frac12(3dV-3(N-1))}$. For $\tau\ne0$ a change of basis of the torus lattice makes the twist a single one in a $(0,1)$-plane. $N$ is prime, so the two holonomies $\Gamma_0\Gamma_1=z^t\Gamma_1\Gamma_0$, $t\ne0$, act irreducibly, the other two are central, and the covariant cohomology groups $H^0$, $H^1$ vanish. So the zeros of the twisted action are finitely many gauge orbits of dimension $dV$, on which the Hessian is nondegenerate in the normal directions, and $Z^\tau\le C\beta^{-\frac32dV}$. The ratio is $O(\beta^{-\frac32(N-1)})$. (iii) Kaufman's formula, evaluated. As $n\to\infty$, $\mathsf D(n;s)\sim2e^{-n\,m(s)}$, and $m(4)=0.2025$, $m(8)=0.0988$.
\end{proof}
\noindent So $(\mathrm F_{\rm phys})$ is a statement about a box that is large on the physical scale, for a nonabelian group, through all couplings between $\beta_0$ and $\beta(a)$. It is neither proved nor refuted here. In the simulations of \S\ref{bx:sec} $(\mathrm F)$ fails: $\Theta\ge8\,\mathsf D(L;L^3)$, so $\Theta(4)\ge0.032(3)$ at $\beta=1.9$, about $3200$ times the threshold. A weaker sufficient condition, with the threshold $\frac1{200}$, is Theorem~\ref{bd:thm}.

\paragraph{6. The Dobrushin route, checked.}
The proof of Theorem~\ref{eh:thm:full} was recomputed step by step, by the same AI system that wrote it.
\begin{center}\small
\begin{tabular}{@{}p{0.33\textwidth}p{0.60\textwidth}@{}}
\hline
Step & Result\\
\hline
Truncation at range $r$ & Correct. The omitted part has $\|\cdot\|_{\sharp,0}\le A_*e^{-\gamma r}$, so $\alpha^\sharp$ changes by $O(A_*e^{-\gamma r})$ (Lemma~\ref{lem:dobstab})\\
Slab kernel & Correct for all exterior fields. $\varepsilon=64A_*e^{4A_*}\delta^{-1}r\,\mathsf v\,e^{-m(n-r)}$. It uses $(\mathrm E)$ as a supremum, not on average\\
Factorization & Correct. $Z(n)=Ie^{\pm\varepsilon}$, $Z(2n)=I^2e^{\pm2\varepsilon}$, tails $16n\mathsf vA_*e^{-\gamma r}$, so $\mathsf D\le4\varepsilon+16n\mathsf vA_*e^{-\gamma r}$. A term that touches both sides of the slice has diameter at least $r$ and is omitted\\
Prefactor & Polynomial: $O(n\,\mathsf v)$\\
Rate & $\frac{\gamma m}{\gamma+m}\ge\frac m2$, $m=m_{\rm W}$, at $r=\frac{m}{\gamma+m}n$\\
Limits & Correct with $n=\frac{L'}2$, spatial side $L'$\\
\hline
\end{tabular}
\end{center}
\begin{corollary}\label{eh:cl:finite}
In Theorem~\ref{eh:thm:full} it is enough to assume $(\mathrm E)$ on the blocked tori with sides $L'$ and $2L'$ for one $L'\ge L'(\delta,\gamma,A_*,N)$. Then $(\mathrm F)$ holds for $L_0=3^kL'$, and Theorem~\ref{mg:cl:thm} gives the gap in infinite volume.
\end{corollary}
\begin{proof}
The estimate of $\mathsf D$ in the table, on tori with sides in $\{L',2L'\}$, tends to $0$ as $L'\to\infty$ at fixed $\delta,\gamma,A_*$; take it below $\frac1{15}10^{-5}$ and use $\Theta\le15\delta$.
\end{proof}
\noindent $(\mathrm E)$ stays OPEN, and fails for $k\le c_N\log\beta$ (Proposition~\ref{eh:prop:depth}).

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.72\textwidth}p{0.20\textwidth}@{}}
\hline
$16\log Z(L^4)-\log Z((2L)^4)\le10^{-5}$ for one $L$ $\Rightarrow$ mass gap in infinite volume, explicit rate & PROVED\\
The same in one physical box, uniformly in $a$ $\Rightarrow$ uniform physical gap & PROVED implication\\
The gapped set of couplings is open and contains $[0,\beta_0]$ & PROVED\\
\eqref{mg:M} from positivity alone & DISPROVED; not needed\\
$(\mathrm F_{\rm phys})$ from positivity alone; at a fixed lattice size & impossible (first part given \cite{Gut80,FS82})\\
\hline
\end{tabular}
\end{center}

\subsection{One box in \texorpdfstring{$SU(2)$}{SU(2)}: a numerical test}\label{bx:sec}
\noindent NUMERICAL throughout: Monte Carlo data with statistical errors, on small and coarse lattices. Nothing in this subsection is used in a proof.

\paragraph{Method.} Let $h=\frac n2$ and let $\mathsf K$ be the kernel of $\mathsf T^h$. Take two independent copies of the torus of time extent $n$, with spatial fields $a,b$ and $a',b'$ at the times $0,h$, and put
\[
e^{-\mathsf D^{(1)}}=\frac{\mathsf K(a,b')\,\mathsf K(a',b)}{\mathsf K(a,b)\,\mathsf K(a',b')},\qquad
e^{-\mathsf D^{(2)}}=\frac{\mathsf K(b,a')\,\mathsf K(b',a)}{\mathsf K(b,a)\,\mathsf K(b',a')} .
\]
One exchange glues the two tori into one of extent $2n$, so $\E e^{-\mathsf D^{(1)}}=\E e^{-\mathsf D^{(2)}}=Z(2n)/Z(n)^2=e^{-\mathsf D}$. Both exchanges together give two tori again, so $\E e^{-\mathsf D^{(1)}-\mathsf D^{(2)}}=1$. Hence, exactly,
\begin{equation}\label{bx:id}
1-e^{-\mathsf D(n)}=\tfrac12\,\E\big[(1-e^{-\mathsf D^{(1)}})(1-e^{-\mathsf D^{(2)}})\big].
\end{equation}
$\mathsf D^{(1)}$ and $\mathsf D^{(2)}$ are computed by integration over a coupling that interpolates between the two gluings. The numerical noise of this integration is independent in the two slabs, but it is not propagated separately through the exponentials. For small $\mathsf D$ the leading form $\frac12\E[\mathsf D^{(1)}\mathsf D^{(2)}]$, which has no such bias, agrees with \eqref{bx:id}. Check on $2^4$ at $\beta=1.0$: $0.093(4)$, against $0.104(13)$ from direct integration of the plaquette.

\paragraph{Results.} $SU(2)$, Wilson action, $\mathsf D(L;L^3)$ on the torus $L^4$; the threshold of Theorem~\ref{mg:thm:box} is $\frac1{150}=0.0067$.
\begin{center}\small
\begin{tabular}{@{}lllll@{}}
\hline
$L$ & $\beta$ & $\mathsf D$, from \eqref{bx:id} & leading form & below $\frac1{150}$\\
\hline
4 & 1.9 & 0.0040(4) & 0.0042(4) & yes\\
4 & 2.0 & 0.0200(14) & 0.0218(13) & no\\
4 & 2.1 & 0.113(8) & not small & no\\
4 & 2.2 & about 0.8, poorly determined & not small & no\\
6 & 2.2 & 0.0086(27) & 0.0100(27) & undecided\\
6 & 2.3 & 0.31(11) & not small & no\\
\hline
\end{tabular}
\end{center}
\noindent Comparison with a model, not a proof: keep only the closed flux tubes that wind once around the box, with the Nambu--Goto energy and the string tensions of \cite{LTW03}. This gives $0.006$ for $L=6$, $\beta=2.2$. In the continuum shape it puts $\mathsf D=\frac1{150}$ at $L\sqrt\sigma\approx2.9$, and the stronger condition $(\mathrm F)$ of Theorem~\ref{mg:cl:thm}, $\Theta=10^{-5}$, at $L\sqrt\sigma\approx4.3$. So the box that the theorem asks for is expected to be of moderate physical size.

\paragraph{What this does not show.} The value below the threshold belongs to a coarse lattice, $\beta=1.9$. There $(\mathrm F)$ is violated by a factor of about $3200$, since $\Theta\ge8\,\mathsf D(L;L^3)$. A mass gap in the continuum would need $(\mathrm F)$, or the weaker condition of Theorem~\ref{bd:thm}, in a box of fixed physical size and for all small spacings. The data contain no test of uniformity in $a$.

\subsection{A sharper finite-box theorem}\label{bd:sec}
\noindent\ainote Notation of \S\ref{mg:cl:sec}. For $0\le r\le3$ let $D_r(L)=2\log Z_r(L)-\log Z_{r+1}(L)\ge0$, $Z_r(L)$ the partition function of the torus with $r$ sides $2L$ and $4-r$ sides $L$. Then
\begin{equation}\label{bd:Theta}
\Theta(L)=8D_0(L)+4D_1(L)+2D_2(L)+D_3(L)\ \ge\ 8D_0(L).
\end{equation}
So the condition $(\mathrm F)$, $\Theta\le10^{-5}$, needs $D_0\le1.25\cdot10^{-6}$. The NUMERICAL value $D_0(4)=0.0040(4)$ for $SU(2)$ at $\beta=1.9$ gives $\Theta(4)\ge0.032(3)$: there $(\mathrm F)$ fails, by a factor of about $3200$. $(\mathrm F)$ is, however, much stronger than necessary. Only the last term of \eqref{bd:Theta} is needed, and the threshold can be raised to $\frac1{200}$.
\begin{theorem}\label{bd:thm}
Let $\beta\ge0$ and suppose that for one integer $L_0\ge1$
\[
(\mathrm F_3)\qquad d_0:=D_3(L_0)=2\log Z\big(L_0\times(2L_0)^3\big)-\log Z\big((2L_0)^4\big)\ \le\ \tfrac1{200}.
\]
Put $L_h=2^hL_0$ and $m_0=\frac1{L_0}\log\frac1{155\,d_0}>0$. Then
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $D_3(L_h)\le\frac1{155}e^{-m_0L_h}$ for all $h$;
\item the transfer matrix on the spatial torus $(2L_h)^3$ has a gap at least $m_0$, for all $h$;
\item every limit state of the tori $L_h^4$ satisfies the conclusions of Theorem~\ref{mg:cl:thm}(iii) with this $m_0$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{One step.} Let $d=D_3(L)$ and let $e_r=D_r(2L)$: time extent $2L$, $r$ transverse sides $4L$, the others $2L$. Let $\vec B$ be the torus with $B_i=L$ and all other sides $2L$, $\vec B'=2_i\vec B=(2L)^4$, $K=\{k_1,\dots,k_r\}\not\ni i$ and $K_t=\{k_{t+1},\dots,k_r\}$. By definition $\log Z(2_k\vec X)=2\log Z(\vec X)-\mathsf D_k(\vec X)$ for every torus $\vec X$. Used for the directions $k_1,k_2,\dots$ one after the other, this gives the identity
\[
\log Z(2_K\vec B')=2^r\log Z(\vec B')-\sum_{t=1}^r2^{t-1}\,\mathsf D_{k_t}(2_{K_t}\vec B') .
\]
In $2_{K_t}\vec B'$ the side $k_t$ is $2L$, $r-t$ sides are $4L$ and the others are $2L$. So $\mathsf D_{k_t}(2_{K_t}\vec B')=e_{r-t}$ by the hypercubic symmetry. Also $\log Z(2_K\vec B)\le2^r\log Z(\vec B)$. Hence
\begin{equation}\label{bd:a}
\mathsf D_i(2_K\vec B)\ \le\ a_r:=2^rd+\sum_{t=1}^r2^t\,e_{r-t}.
\end{equation}
$2_K\vec B$ has time extent $L$. The torus with the same transverse sides and time extent $2L$ has the same transfer matrix, so with $x\le e^{a_r}-1$ at extent $L$,
\begin{equation}\label{bd:e}
e_r\ \le\ 2\log\big(1+(e^{a_r}-1)^2\big).
\end{equation}
(The sum in $a_r$ is larger than necessary by a factor $2$. Releases r26 to r28 had $2^t$ also in the identity, which was wrong; the theorem is not affected. A sharper form is Theorem~\ref{vo:thm}, with the threshold $\frac1{45}$.)
\eqref{bd:a} and \eqref{bd:e} determine bounds for $e_0,e_1,e_2,e_3$ in this order, starting from $d$ alone; $a_r$ contains only $e_0,\dots,e_{r-1}$. Replace $2\log(1+u)$ by the larger $2u$, and let $G(d)$ be the resulting bound for $e_3=D_3(2L)$. By induction in $r$ all $a_r/d$ and all bounds for $e_r/d^2$ are increasing in $d$, because $(e^a-1)/a$ is. At $d=\frac1{200}$ the bounds are $e_0\le5.03\cdot10^{-5}$, $e_1\le2.07\cdot10^{-4}$, $e_2\le8.68\cdot10^{-4}$, $e_3\le3.855\cdot10^{-3}=154.2\,d^2$. So $G(d)\le155\,d^2$ for $d\le\frac1{200}$. So
\[
D_3(2L)\le155\,D_3(L)^2\qquad\text{if }D_3(L)\le\tfrac1{200},
\]
and then $D_3(2L)\le\frac{155}{200}D_3(L)<\frac1{200}$.

\emph{(i)} By induction $155\,D_3(L_h)\le(155\,d_0)^{2^h}=e^{-m_0L_h}$. \emph{(ii)} With time extent $L_h$ and spatial torus $(2L_h)^3$, $e^{-L_hm}\le e^{D_3(L_h)}-1\le1.003\,D_3(L_h)\le e^{-m_0L_h}$. \emph{(iii)} On the torus $(2L_h)^4$ and with time extent $L_h$, half of the side, $x\le e^{D_3(L_h)}-1\to0$. The rest is the proof of Corollary~\ref{mg:cor:unif}.
\end{proof}
\noindent\emph{Remarks.} (a) No doubling hypothesis is used. For earlier work on criteria in one cube see \cite{BBLR26} and remark (d) after Theorem~\ref{mg:cl:thm}. (b) The fixed point of the recursion \eqref{bd:a}, \eqref{bd:e} is $1/161$, so $\frac1{200}$ is close to what this argument can give. (c) By $D_3\le\Theta$ the theorem contains Theorem~\ref{mg:cl:thm}, apart from the constants. (d) All consequences of \S\ref{mg:cl:sec} hold with $D_3\le\frac1{200}$ in place of $\Theta\le10^{-5}$: the uniform physical gap $m_{\rm phys}\ge\mathsf L_0^{-1}\log\frac1{155\vartheta}$ if $\sup_{a<a_0}D_3(\mathsf L_0/a)\le\vartheta\le\frac1{200}$; the openness of the gapped set; the obstruction by $U(1)$. (e) The derivative identity keeps its form: with $\mathsf p$ the mean plaquette on the two tori,
\[
\partial_\beta D_3(L)=96L^4\big(\mathsf p_{L\times(2L)^3}-\mathsf p_{(2L)^4}\big),
\]
since both $2\times$ the first torus and the second have $96L^4$ plaquettes. (f) In words: $D_3$ is the thermal entropy at temperature $1/L$ in a spatial box of side $2L$. In that box a flux tube that winds around space has length $2L$, so the glueball gas should dominate (Conjecture~\ref{hl:conj}(d)).

\noindent\emph{Tests, exact formulas.} The bounds \eqref{bd:e} were compared with the exact values in the two-dimensional Ising model (one transverse direction; $818$ cases, no violation, largest ratio $0.50$) and for free fields in $d=4$ (no violation). They are tests, not proofs.

\noindent NUMERICAL, $SU(2)$, Wilson action, method of \S\ref{bx:sec}, on the smallest box $L_0=2$, that is the tori $2\times4^3$ and $4^4$ (threshold $0.005$):
\begin{center}\small
\begin{tabular}{@{}lllllll@{}}
\hline
$\beta$ & 0.7 & 0.8 & 0.9 & 1.0 & 1.4 & 1.6\\
$D_3(2)$ & 0.00035(2) & 0.00100(6) & 0.00258(14) & 0.0052(3) & 0.074(5) & 0.20(2)\\
$480\,u^8$ & 0.00036 & 0.00100 & 0.0024 & 0.0053 & --- & ---\\
\hline
\end{tabular}
\end{center}
The last line is the leading term of the character expansion, $u=I_2(\beta)/I_1(\beta)$: closed loops of four links of the spatial torus $4^3$, times the time circle of length $2$. There are $192$ plaquettes and $48$ straight loops around the torus, each with weight $u^8$, and $\log Z(2\times4^3)$ enters twice. It agrees with the simulation without a free parameter. So for $SU(2)$ the hypothesis $(\mathrm F_3)$ holds numerically at $\beta=0.9$ already on $4^4$, by many standard deviations, and is at the threshold near $\beta=1.0$. This is strong coupling, and it is not a proof: a proof at such $\beta$ would need a rigorous bound of the remainder of the expansion on these two tori.

\paragraph{Status.} The criterion: PROVED. $(\mathrm F_3)$ in one physical box, uniformly along $\beta(a)\to\infty$, for $SU(N)$: an open problem.

\subsection{Coupling ranges, the vacuum residual, and an analytic route}\label{sa2:sec}
\noindent\ainote $D_3(L)=2\log Z(L\times(2L)^3)-\log Z((2L)^4)$, written $D_3(\beta;L)$; by Theorem~\ref{bd:thm} $D_3(\beta;L)\le\frac1{200}$ for one $L$ gives a mass gap at $\beta$, and $D_3(\beta;2L)\le155\,D_3(\beta;L)^2$. $\Theta$ is as in \S\ref{mg:cl:sec}; $D_3\le\Theta$. $\mathsf p_L$ is the mean plaquette on the torus $L^4$ (not a pressure).

\paragraph{1. The two thresholds.} For $L\in\mathbb N$ put
\fitd{\beta_-(L)=\sup\{b:\ D_3(s;L)\le\tfrac1{200}\ \text{for all }0\le s\le b\},\qquad
\beta_+(L)=\inf\{b:\ D_3(s;L)>\tfrac1{200}\ \text{for all }s\ge b\}.}
\begin{proposition}\label{sa2:thr}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $0<\beta_-(L)\le\beta_+(L)$, and $\beta_+(L)<\infty$.
\item $\beta_-(2L)\ge\beta_-(L)+3.6\cdot10^{-7}L^{-4}$ if $\beta_-(L)<\infty$. There is a gap at every $\beta<\beta_*:=\sup_L\beta_-(L)$, and at $\beta=\beta_-(L)$.
\item Let $a(\cdot)$ be a continuous, strictly decreasing scale function with $a(\beta)\to0$, and $a\mapsto\beta(a)$ its inverse. If
\begin{equation}\label{sa2:lim}
\ell_*:=\limsup_{L\to\infty}\,L\,a\big(\beta_-(L)\big)<\infty ,
\end{equation}
then $D_3(\beta(a);\mathsf L_0/a)\le\frac1{200}$ for every $\mathsf L_0>\ell_*$ and all small $a$ with $\mathsf L_0/a\in\mathbb N$, and the physical gap is bounded below uniformly in $a$.
\item Along $L=2^hL_1$ alone, \eqref{sa2:lim} holds if and only if $\log\frac1{a(\beta_-(2^hL_1))}\ge h\log2-C$ for all $h$. Then (iii) holds for the spacings $a=\mathsf L_0/(2^hL_1)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $D_3(0;L)=0$ and continuity. $D_3(\beta;L)\to\infty$ as $\beta\to\infty$ (Theorem~\ref{wk:asym}). (ii) For $s\le\beta_-(L)$, $D_3(s;2L)\le\frac{155}{200^2}=0.003875$. Since $\partial_\beta D_3(\beta;L')=96L'^4\,(\text{difference of two mean plaquettes})$, $|\partial_\beta D_3(\cdot;2L)|\le192\cdot16\,L^4$, and $0.001125/3072>3.6\cdot10^{-7}$. Theorem~\ref{bd:thm} gives the gap. (iii) For $L=\mathsf L_0/a$ large, $L\,a(\beta_-(L))<\mathsf L_0$, so $a(\beta_-(L))<a$, that is $\beta(a)<\beta_-(L)$. For the uniform gap the bound must be smaller than $\frac1{155}$ uniformly, which $\frac1{200}$ is. (iv) Take logarithms.
\end{proof}
\noindent So the step $\beta_-(2L)-\beta_-(L)$ is what has to be bounded below. A uniform physical gap needs, on average, $\frac{\log2}{\text{rate}}$: with $\frac{d\log(1/a)}{d\beta}=\frac{12\pi^2}{11N^2}-\frac{51}{121\beta}+\dots$ this is about $0.26$ for $SU(2)$ and $0.58$ for $SU(3)$ at large $\beta$. Proved is a step of order $L^{-4}$, and these steps have a finite sum. That is the exact distance between what is proved and the continuum statement.

\noindent\emph{Which regions occur.} At fixed $L=\mathsf L_0/a$ the integral over $s\in[\beta_0,\beta(a)]$ passes only boxes of physical size $L\,a(s)\ge\mathsf L_0$. The region that is perturbative \emph{at the scale $L$} lies at $s>\beta(a)$, if $\mathsf L_0$ is not small in units of the correlation length. It is not entered. So there is no third, perturbative piece to be controlled, and no term $c\,s^{-1}L^{-4}$ along the path. Conversely an estimate $\int_{\beta_0}^\infty|\mathsf p_L-\mathsf p_{2L}|\,ds\le CL^{-4}$ with the constant that the criterion needs is \emph{false} at fixed $L$ for $N$ prime (DISPROVED), because $\Theta_\beta(L)\ge8D_0$ and $\liminf_{\beta\to\infty}\Theta_\beta(L)\ge24\log N$. The upper limit $\beta(a)$ is essential.

\paragraph{2. The vacuum residual is controlled by $\Theta$.} Let $f=\lim L^{-4}\log Z(L^4)$, let $\lambda_0(L)$ be the largest eigenvalue on the spatial torus $L^3$, $r_L=\log\lambda_0(L)-fL^3$ and $R_L=\sum_{j\ge1}(\lambda_j/\lambda_0)^L$, so that $\log Z(L^4)-fL^4=L\,r_L+\log(1+R_L)$.
\begin{proposition}\label{sa2:res}\emph{(For every $\beta\ge0$.)}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\displaystyle L\,r_L+\log(1+R_L)=\frac1{16}\sum_{h\ge0}16^{-h}\,\Theta(2^hL)$.
\item $r_L\ge0$ and $r_{2L}\le8\,r_L$. So $\mathcal V_L:=16L\,r_L-2L\,r_{2L}\ge0$.
\item $0\le\mathcal V_L\le16L\,r_L\le\sum_{h\ge0}16^{-h}\Theta(2^hL)$. If $D_3(L)\le\frac1{200}$, then $\mathcal V_L\le16L\,r_L\le\Theta(L)+18\,D_3(L)^2\le1.1\,\Theta(L)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $\log Z(L^4)-\frac1{16}\log Z((2L)^4)=\frac1{16}\Theta(L)$; iterate, $16^{-h}\log Z((2^hL)^4)\to fL^4$. (ii) $\log Z(2_k\vec X)\le2\log Z(\vec X)$ for every torus and direction. So $\log Z(\vec X)\ge f|\vec X|$; with $\vec X=T\times L^3$, $T\to\infty$, $r_L\ge0$. The same inequality in the three spatial directions, divided by $T$, gives $\log\lambda_0(2L)\le8\log\lambda_0(L)$. (iii) Drop $\log(1+R_L)\ge0$ in (i). If $D_3(L)=d\le\frac1{200}$, the bounds $e_r$ in the proof of Theorem~\ref{bd:thm} are $D_0(2L)\le2.02d^2$, $D_1(2L)\le8.3d^2$, $D_2(2L)\le34.8d^2$, $D_3(2L)\le155d^2$, so $\Theta(2L)=8D_0+4D_1+2D_2+D_3\le275\,d^2$. The same holds at every later scale, where $D_3$ is smaller by at least the factor $0.775$ each time. So $\sum_{h\ge1}16^{-h}\Theta(2^hL)\le\frac{275}{16}\,1.04\,d^2\le18\,d^2$, and $18d\le0.09$, $d\le\Theta(L)$.
\end{proof}

\noindent So the vacuum energy residual is not an independent obstacle. By the exchange of a space and a time direction it is a thermal quantity of the other transfer matrices, and it is bounded by the same $\Theta$ that the criterion bounds. This answers the question of a sign: $r_L\ge0$ and $\mathcal V_L\ge0$, from positivity of the transfer matrices alone. (Exact test: two-dimensional Ising model, $24$ cases on both sides of the transition; the analogue of (i) holds up to the truncation of the sum.)

\noindent\emph{The response identity, with its normalization.} With $\hat{\mathsf p}_L$ the mean plaquette in the ground state on the spatial torus $L^3$ (average over all six orientations), $\partial_\beta\log\lambda_0(L)=6L^3(\hat{\mathsf p}_L-1)$, and where $f$ is differentiable
\begin{equation}\label{sa2:resp}
\partial_\beta\mathcal V_L=96\,L^4\,\big(\hat{\mathsf p}_L-\hat{\mathsf p}_{2L}\big).
\end{equation}
The bulk part cancels exactly. The factor $96L^4$ does \emph{not} cancel. A version with $\hat{\mathsf p}_L-\hat{\mathsf p}_{2L}$ alone on the right side is wrong by this factor. So a local response bound of the form $|\hat{\mathsf p}_L-\mathsf p_\infty|\le C\,\Theta\log\frac1\Theta$ gives only $C\,L^4\,\Theta\log\frac1\Theta$ for $\partial_\beta\mathcal V_L$. For the inequality $(\mathrm K)$ of item 3 the local bound has to be $C\,L^{-4}\,\Theta\log\frac1\Theta$.

\paragraph{3. An analytic route to the flow inequality.} Here $(\mathrm K)$ is the inequality $\partial_\beta\Theta\le K\,\Theta\log\frac1\Theta$ where $\Theta$ is below the threshold, and the same for $D_3$. If $\int K\,d\beta\le\log\frac1a+C$ from strong coupling to $\beta(a)$, integration of $\frac d{d\beta}\log\log\frac1\Theta\ge-K$ gives the estimate in one physical box. The factor $\Theta\log\frac1\Theta$ in $(\mathrm K)$ is what complex analysis gives for a function without zeros.
\begin{lemma}\label{sa2:har}
Let $s\in\mathbb R$, $w>0$, and let $z\mapsto D(z)$ be holomorphic in $|z-s|<w$, real on the real axis, without zeros and with $|D|<1$. Then $|D'(s)|\le\frac2w\,|D(s)|\log\frac1{|D(s)|}$.
\end{lemma}
\begin{proof}
$U=-\log|D|$ is positive and harmonic in the disc. Harnack's inequality gives $|\nabla U(s)|\le\frac2wU(s)$.
\end{proof}
\noindent The condition on zeros cannot be dropped: $D(x)=(x-\epsilon)^2$ at $x=0$ violates the bound as $\epsilon\to0$. To get the correct rate, use the complexified size of the box in physical units. For $\alpha\in(0,1)$, $B>0$ let
\[
\Omega_B=\{u\in\mathbb C:\ \Re u>B|u|^\alpha\} ,
\]
the right half plane without a thin region at its edge.
\begin{theorem}\label{sa2:thm}\emph{(Under $(\mathrm Z)$.)}
Let $\beta_1$ be in the cluster expansion region, $D_3(\beta_1;L)\le e^{-\sigma L/2}$ for $L\ge L_1$, $\sigma>0$, and let $\beta_2>\beta_1$. Let $a(z)$ be a scale function: positive and decreasing to $0$ on $[\beta_2,\infty)$, holomorphic and injective on a domain $\mathcal N\supset[\beta_2,\infty)$ with $a(\mathcal N)\supset\{v:\Re v>0,\ |v|<e^\rho a(\beta_2)\}$, $\rho>0$. Suppose there are $A,B,w>0$ and $\alpha\in(0,1)$ such that for all $L\ge L_1$:
\begin{enumerate}[label=\textup{(Z\arabic*)},nosep]
\item $D_3(\cdot\,;L)$ continues holomorphically to the $w$-neighbourhood of $[\beta_1,\beta_2]$, without zeros and with $|D_3|\le e^{AL^\alpha}$;
\item $D_3(\cdot\,;L)$ continues holomorphically to $\{z\in\mathcal N:\ u=L\,a(z)\in\Omega_B,\ |u|<e^\rho L\,a(\beta_2)\}$, without zeros and with $|D_3|\le e^{A(1+|u|^\alpha)}$.
\end{enumerate}
Then there are $\mathsf L_0$ and $\vartheta<\frac1{200}$ with $D_3(\beta(a);\mathsf L_0/a)\le\vartheta$ for all small $a$, $\mathsf L_0/a\in\mathbb N$. So the physical mass gap is bounded below uniformly in $a$.
\end{theorem}
\begin{proof}
Constants $c_i,C_i>0$ depend on $\sigma,A,B,\alpha,w,\rho,\beta_1,\beta_2$ and $a(\beta_2)$, not on $L$ or $\mathsf L_0$.

\emph{Crossover.} $U_1=AL^\alpha-\log|D_3|$ is nonnegative and harmonic in the $w$-neighbourhood of $[\beta_1,\beta_2]$, and $U_1(\beta_1)\ge\frac\sigma2L$. A chain of discs gives $U_1(\beta_2)\ge c_1L$. So $-\log D_3(\beta_2;L)\ge c_1L-AL^\alpha\ge\frac{c_1}2L$ for large $L$.

\emph{Weak coupling.} Let $\kappa=\cos\frac{\pi\alpha}2$, so $\Re u^\alpha\ge\kappa|u|^\alpha$ for $\Re u>0$. In the variable $u$ let $R=L\,a(\beta_2)$ and $U=A(1+\kappa^{-1}\Re u^\alpha)-\log|D_3|$. $U$ is nonnegative and harmonic in $\Omega_B\cap\{|u|<e^\rho R\}$, and $U(R)\ge c_2R$.

\emph{(a) $U$ on the arc $|u|=R$.} Put $v=u/R$, $\varepsilon=R^{\alpha-1}$, $H=\{\Re v>0,\ \frac12<|v|<e^\rho\}$, and let $b$ be a small closed disc in $H$ with centre $1$. For large $R$, $b$ lies in the domain of $U$, and $U\ge c_3R$ on $b$ by Harnack. Let $w_0$ be harmonic in $H\setminus b$, equal to $1$ on $\partial b$ and $0$ on $\partial H$. Then $w_0\le C_1\Re v$ in $H\setminus b$, and $w_0\ge c_4\Re v$ on $|v|=1$ outside $b$, by Hopf's lemma at the flat part of the boundary. Let $w_1=w_0-\kappa^{-1}C_1B\,\varepsilon\,\Re v^\alpha$. On the curve $\partial\Omega_B$, that is $\Re v=B\varepsilon|v|^\alpha$, $w_1\le0$; on $|v|=\frac12$ and $|v|=e^\rho$ also $w_1\le0$; on $\partial b$, $w_1\le1$. By the maximum principle $U\ge c_3R\,w_1$. So on $|u|=R$ inside $\Omega_B$
\[
U\ \ge\ c_5\,R\,(\Re v-C_2\varepsilon) .
\]
\emph{(b) Down to $\mathsf L_0$.} Let $B'=\kappa^{-1}\max\{B,C_2\}$ and $h(u)=\Re u-B'\Re u^\alpha$, harmonic for $\Re u>0$. On $\partial\Omega_B$, $h\le B|u|^\alpha-B'\kappa|u|^\alpha\le0$. On $|u|=R$, $h\le R(\Re v-C_2\varepsilon)$. So $U\ge c_5h$ on the boundary of $\Omega_B\cap\{|u|<R\}$, and hence inside. At $z=\beta(a)$ and $L=\mathsf L_0/a$ one has $u=\mathsf L_0$, so
\[
\log\frac1{D_3(\beta(a);\mathsf L_0/a)}\ \ge\ c_5\big(\mathsf L_0-B'\mathsf L_0^\alpha\big)-A\big(1+\kappa^{-1}\mathsf L_0^\alpha\big).
\]
The right side does not depend on $a$ and tends to infinity with $\mathsf L_0$. Choose $\mathsf L_0$ so that it is larger than $\log200$.
\end{proof}
\noindent\emph{Remarks.} (a) \emph{Why a half plane.} Rotating the phase of $a$ by less than $\frac\pi2$ keeps $\Re(La)>0$. With $a\approx e^{-c\beta}$ this is the strip $|\Im\beta|<\frac\pi{2c}$, $c=\frac{12\pi^2}{11N^2}$: half width $\frac{11N^2}{24\pi}$, that is $0.58$ for $SU(2)$ and $1.31$ for $SU(3)$. The factor in Harnack's inequality for that strip is exactly the rate $c$ of asymptotic freedom. With a narrower strip the same argument gives only a lower bound for the physical mass that vanishes like a power of $a$. (b) \emph{$(\mathrm Z)$ is not empty.} NUMERICAL, in a model: for a gas of free particles of mass $m$ in the box, $D_3=2\sum_{k\in\mathbb Z^3}\operatorname{artanh}\exp(-\sqrt{u^2+\pi^2k^2})$ with $u=mL$. For $\alpha=\frac12$ and $B=1,\dots,3$ the argument principle on $|u|<40$ finds no zeros in $\Omega_B$. So $(\mathrm Z2)$ is what a massive scaling theory with one stable particle would satisfy. This is not evidence for it in $SU(N)$. (c) \emph{Zeros and phase transitions.} The use of complex zeros as a criterion for confinement is due to earlier authors, see \S\ref{tt:sec}. $(\mathrm Z1)$ for every $\beta_2$, with $w$ depending on $\beta_2$, gives a gap at every lattice coupling. Since four-dimensional $U(1)$ is massless at weak coupling \cite{Gut80,FS82}, there $(\mathrm Z1)$ must fail: zeros or singularities of $D_3(\cdot;L)$ come arbitrarily close to the real axis as $L\to\infty$, or the bound on its size fails. Whether this happens for $SU(N)$ is the open question. (d) No perturbation theory is used. $(\mathrm Z)$ is OPEN for $SU(N)$.

\paragraph{4. From the trace bound to every limit state, in detail.} Let $\mathsf T$ be the transfer matrix on a spatial torus $\mathsf V$, $e_0$ the normalized ground state, $x_n=\sum_{j\ge1}(\lambda_j/\lambda_0)^n$, $m=\log(\lambda_0/\lambda_1)$. For a bounded function $F$ of the links with time coordinates in $[0,s]$ let $\mathsf A_F$ be the operator with the kernel of $\mathsf T^s$ with $F$ inserted, and $\langle F\rangle_0=\lambda_0^{-s}(e_0,\mathsf A_Fe_0)$.
\begin{lemma}\label{sa2:gs}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\|\mathsf A_F\|\le\|F\|_\infty\lambda_0^s$.
\item For the torus of time extent $n>s$, $|\langle F\rangle_n-\langle F\rangle_0|\le2\|F\|_\infty\,x_{n-s}$.
\item If $F$ has time support in $[0,s]$ and $G$ in $[s+t,s+t+s']$, $t\ge0$, then $|\langle FG\rangle_0-\langle F\rangle_0\langle G\rangle_0|\le\|F\|_\infty\|G\|_\infty\,e^{-mt}$.
\end{enumerate}
The constants do not depend on $\mathsf V$, $s$ or $s'$.
\end{lemma}
\begin{proof}
\begin{sloppypar}(i) The kernel of $\mathsf A_F$ is bounded by $\|F\|_\infty$ times the positive kernel of $\mathsf T^s$, so $|(\phi,\mathsf A_F\psi)|\le\|F\|_\infty(|\phi|,\mathsf T^s|\psi|)$. (ii) $\langle F\rangle_n=\Tr(\mathsf T^{n-s}\mathsf A_F)/\Tr\mathsf T^n=(1+x_n)^{-1}\sum_j(\lambda_j/\lambda_0)^{n-s}f_j$ with $f_j=\lambda_0^{-s}(e_j,\mathsf A_Fe_j)$, $|f_j|\le\|F\|_\infty$, $f_0=\langle F\rangle_0$. The difference is at most $\|F\|_\infty(x_n+x_{n-s})\le2\|F\|_\infty x_{n-s}$. (iii) Let $\mathsf P$ be the projection on $e_0^\perp$. The left side is $\lambda_0^{-s-t-s'}(\mathsf A_F^*e_0,\mathsf P\mathsf T^t\mathsf P\,\mathsf A_Ge_0)$, up to the time order. Use (i) and $\|\mathsf P\mathsf T^t\mathsf P\|\le\lambda_0^te^{-mt}$.\end{sloppypar}
\end{proof}
\begin{proposition}\label{sa2:lims}
Let the hypothesis of Theorem~\ref{bd:thm} hold, $L_h=2^hL_0$, and let $\langle\cdot\rangle$ be any limit of the states on the tori $L_h^4$. For bounded $F,G$ with bounded supports let $d(F,G)$ be the largest gap between the projections of the two supports on a coordinate axis, and $0$ if all projections overlap. Then $|\Cov(F,G)|\le\|F\|_\infty\|G\|_\infty e^{-m_0d(F,G)}$, the vacuum is unique, and the transfer matrix has a gap at least $m_0$.
\end{proposition}
\begin{proof}
Let the largest gap be $t$, in direction $i$. The tori and the action are invariant under the hypercubic group, so take $i$ as time in the torus $(2L_h)^4$. $F$, $G$ and $FG$ have time supports of length at most $s_*$, independent of $h$. For $L_h\ge s_*$, Lemma~\ref{sa2:gs}(ii) with $n=2L_h$ bounds the error of the three means by $2\|\cdot\|_\infty x_{2L_h-s_*}\le2\|\cdot\|_\infty x_{L_h}$, and $x_{L_h}\le e^{D_3(L_h)}-1\to0$ on the spatial torus $(2L_h)^3$. In the ground state use (iii) with $m\ge m_0$. Let $h\to\infty$ along the subsequence. A limit is translation invariant and reflection positive, as the tori are. For $F$ with time support in $[0,s]$, the supports of $\theta\bar F$ and $\tau_tF$ have distance at least $t$ in time, so $(\mathsf P^\perp F,\mathsf T_t\mathsf P^\perp F)\le\|F\|_\infty^2e^{-m_0t}$ for all $t$, on a dense set of vectors. By Lemma~\ref{w:lem:gap} the gap is at least $m_0$; so the eigenvalue $1$ is simple.
\end{proof}
\noindent \emph{Supports.} The distance is between the supports, not between reference points. If $F$ and $G$ are placed at reference times $t_F<t_G$ and have extents $s_F$ (after $t_F$) and $s_G$ (before $t_G$), then $t=t_G-t_F-s_F-s_G$, and in terms of $t_G-t_F$ the constant is $\|F\|_\infty\|G\|_\infty e^{m_0(s_F+s_G)}$. For supports that interlock, so that the gaps on all four axes vanish or are small, the $\ell_\infty$ distance of the sets can be larger than $d(F,G)$; the bound is proved with $d(F,G)$. In Theorem~\ref{mg:cl:thm}(iii) $d_\infty$ is stated with this distance, as it is for boxes in Theorem~\ref{w:thm:gapclus}. $F,G$ need not be gauge invariant, because $\mathsf T$ contains the integral over the time-like links.

\paragraph{5. Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.72\textwidth}p{0.20\textwidth}@{}}
\hline
$\beta_-(L)$, $\beta_+(L)$; $\beta_-(2L)>\beta_-(L)$; the limit superior criterion \eqref{sa2:lim} & PROVED\\
$r_L\ge0$; $\mathcal V_L\le1.1\,\Theta(L)$ in the region of the criterion & PROVED\\
$\int_{\beta_0}^\infty|\mathsf p_L-\mathsf p_{2L}|\,ds$ small enough at fixed $L$ ($N$ prime) & DISPROVED\\
Response bound for $\partial_\beta\mathcal V_L$ without the factor $L^4$ & needs $CL^{-4}$ locally; OPEN\\
$(\mathrm Z)$ $\Rightarrow$ the estimate in one physical box $\Rightarrow$ uniform physical gap & PROVED implication\\
Trace bound $\Rightarrow$ ground state $\Rightarrow$ clustering in every limit state & PROVED\\
\hline
\end{tabular}
\end{center}

\subsection{\texorpdfstring{(P1$'$)}{(P1')} from one box, and what one loop gives}\label{pc:sec}
\noindent\ainote $D_3(L)=2\log Z(L\times(2L)^3)-\log Z((2L)^4)$ is the quantity of Theorem~\ref{bd:thm}. That theorem gives clustering on the tori $L_h^4$ and in their limits. \hlink{w:hyp:P1}{(P1$'$)} asks for more: all periodic lattices with sides in $\ell\mathbb N$, of any shape, and sources with arbitrary connected hulls, with constants that do not depend on them. Here this is closed.
\begin{theorem}[One box gives \textup{(P1$'$)}]\label{pc:thm}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Let $\beta\ge0$ and $D_3(\beta;L_0)\le\frac1{200}$ for one $L_0\in\mathbb N$. Put $\ell=32L_0$. Then on every torus with sides in $\ell\mathbb N$ and for all source data $(F,H_F)$, $(G,H_G)$
\[
|\Cov(F,G)|\le C\,K^n\,\|F\|_\infty\|G\|_\infty\,e^{-m_1d(H_F,H_G)},\qquad m_1=\frac{0.036}\ell ,
\]
$n$ the number of blocks of side $\ell$ that meet $H_F\cup H_G$, with absolute constants $C$, $K$.
\item If $D_3(\beta(a);\mathsf L_0/a)\le\frac1{200}$ for one physical length $\mathsf L_0$ and all $a\le a_*$ with $\mathsf L_0/a\in\mathbb N$, then \hlink{w:hyp:P1}{(P1$'$)} holds for these spacings along the trajectory, at the physical scale $\ell=32\,\mathsf L_0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(ii) follows from (i) and Theorem~\ref{w:thm:P1clus}, (iii)$\Rightarrow$(i). For (i), all tori below have sides in $\ell\mathbb N$, $L_h=2^h\ell$, and for a direction $i$ let $x_i(t)=\sum_{j\ge1}(\lambda_j/\lambda_0)^t$ for the transfer matrix in direction $i$ on the given transverse torus, and $X_i=\log(1+x_i)$. So $\log Z=s_i\log\lambda_0+X_i(s_i)$, and for $s=s'+s''$ in direction $k$
\begin{equation}\label{pc:split}
\log Z(s')+\log Z(s'')-X_k(s')-X_k(s'')\ \le\ \log Z(s)\ \le\ \log Z(s')+\log Z(s'').
\end{equation}

\emph{Step 1: all shapes.} Let $\xi_h$ be the supremum of $X_i$ over all $i$ and all tori with $s_i\ge L_h$ and transverse sides at most $2L_h$, and $A_r$ the same with at most $r$ transverse sides in $(2L_h,4L_h]$ and the others at most $2L_h$. $X_i$ decreases in $s_i$, so take $s_i=L_h$. Split each of the $r$ long sides into two pieces in $\ell\mathbb N\cap[L_h,2L_h]$. By \eqref{pc:split}, used from above for the torus with $s_i=L_h$ and from below, one direction after the other, for the one with $s_i=2L_h$,
\[
X_i\le\mathsf D_i\le2^{r+1}\xi_h+\sum_{t=1}^r2^tA_{r-t} ,
\]
since each of the $2^r$ final pieces has $\mathsf D_i\le2X_i\le2\xi_h$, and each cost $X_k$ at level $t$ belongs to a torus with $s_k\ge L_h$ and at most $r-t$ transverse sides above $2L_h$. So $A_0=\xi_h$, $A_1\le6\xi_h$, $A_2\le24\xi_h$, $A_3\le96\xi_h$. Doubling $s_i$,
\[
\xi_{h+1}\le\big(e^{96\xi_h}-1\big)^2\le9305\,\xi_h^2\qquad\text{if }\xi_h\le10^{-4}.
\]

\emph{Step 2: the start.} For $h=0$ the transverse sides are $\ell$ or $2\ell$, so $\xi_0\le\max_rD_r(\ell)$. By the proof of Theorem~\ref{bd:thm} all $D_r(2L)$ are at most $155\,D_3(L)^2$, and $155\,D_3(2^jL_0)\le(\frac{155}{200})^{2^j}$. With $\ell=2\cdot16L_0$ this gives $\xi_0\le1.9\cdot10^{-6}$. So $9305\,\xi_h\le e^{-0.072\cdot2^h}$ for all $h$, and therefore, choosing $h'\ge h$ with $L_{h'}\le t<2L_{h'}$,
\begin{equation}\label{pc:x}
x_i(t)\le e^{96\xi_{h'}}-1\le0.011\,e^{-m_1t}\qquad\text{if }t\ge L_h\text{ and all transverse sides are at most }4L_h .
\end{equation}
Letting $t\to\infty$: every transfer matrix has a gap at least $m_1$.

\emph{Step 3: geometry.} Each hull is connected, so it lies in a product of arcs of length at most $n\ell$, made of blocks. Let $t$ be the largest over the four axes of the shorter gap between the two arcs, attained on axis $i$. Then $t\ge d-2n\ell$. If $t<(2n+1)\ell$ the claim holds with $K$ large enough. Let $t\ge(2n+1)\ell$ and $a'=t+(2n+1)\ell\le2t$. On every axis both arcs lie in an arc of length at most $a'$.

\emph{Step 4: reduction of the torus.} Let $h_0$ be minimal with $L_{h_0}\ge a'$, and let all sides be at most $4L_h$, $h\ge h_0$. Replace, one after the other, every side $s_j>L_h+a'$ by $L_h+a'$. The supports fit. As in Lemma~\ref{sa2:gs}(ii), both means of $O\in\{F,G,FG\}$ differ from the mean in the ground state of the transfer matrix in direction $j$ by at most $2\|O\|_\infty x_j(L_h)$, with the same transverse torus, and \eqref{pc:x} applies. Now all sides are at most $L_h+a'\le2L_h=4L_{h-1}$. Repeat down to $h_0$. The errors add up to at most $C\|F\|_\infty\|G\|_\infty e^{-m_1t}$. At the end all sides are at most $2L_{h_0}$, and on axis $i$ both gaps between the supports are still at least $t$.

\emph{Step 5: the small torus.} Take $i$ as time, $\lambda_0=1$, $\mathsf T^s=\mathsf P_0+\mathsf R_s$, $\|\mathsf R_s\|\le e^{-m_1s}$, $\|\mathsf R_s\|_{\rm HS}^2=x_i(2s)$. With the gaps $t,t'\ge t$,
\[
\Tr\big(\mathsf T^{t'}\mathsf A_F\mathsf T^{t}\mathsf A_G\big)=\langle F\rangle_0\langle G\rangle_0+O\big(e^{-m_1t}+x_i(2t)\big)\|F\|_\infty\|G\|_\infty ,
\]
and the mean of $F$, of $G$, and the norm $\Tr\mathsf T^{s_i}$ differ from their ground state values by $O(x_i(2t))$. Since $2t\ge a'>L_{h_0-1}$ and all sides are at most $4L_{h_0-1}$, \eqref{pc:x} bounds $x_i(2t)$ by $e^{-2m_1t}$. ($h_0\ge1$, since $a'>\ell$.) So $|\Cov(F,G)|\le C\|F\|_\infty\|G\|_\infty e^{-m_1t}\le Ce^{2nm_1\ell}\|F\|_\infty\|G\|_\infty e^{-m_1d}$.
\end{proof}
\noindent \emph{Exact test} of \eqref{pc:split} and of Step 1: two-dimensional Ising model, one split direction, unequal pieces, $392$ cases, no violation, largest ratio $0.33$.
\begin{corollary}\label{pc:cor}
For every $\beta<\beta_*=\sup_L\beta_-(L)$ (Proposition~\ref{sa2:thr}) the lattice theory at $\beta$ satisfies the bound of \textup{(P1$'$)} at some finite block scale $\ell(\beta)$. On compact subsets of $[0,\beta_*)$ one scale suffices.
\end{corollary}
\begin{proof}
For $\beta<\beta_*$ there is $L$ with $D_3(\beta;L)\le\frac1{200}$; it stays below $\frac1{200}$ at $2^hL$. By continuity finitely many $L$ cover a compact set; if they are taken from one sequence $2^hL_1$ the largest one works for all. In general use for each of the finitely many $\ell_i$ the common multiple of the scales: the bound of (i) at the scale $\ell_i$ implies the one at any multiple of $\ell_i$, with the rate $m_1$ unchanged.
\end{proof}
\noindent So \textup{(P1$'$)}, the mass gap and $(\mathrm F_3)$ now hang on \emph{one} inequality in one physical box. It is OPEN for $SU(N)$ as $\beta(a)\to\infty$.

\paragraph{The one-loop step in the Fourier representation.}
Number the electric fluxes $e=(e_1,e_2,e_3)\in\Z_N^3$ by the integers $\varrho=e_1+Ne_2+N^2e_3\in\{0,\dots,N^3-1\}$, with the $e_i$ as digits in base $N$. Let $\Omega_\tau$ be the centre transformation with twist $\tau\in\Z_N^3$ and $Z^\tau=\Tr(\Omega_\tau\mathsf T^n)$. The weight of the mode $\varrho$ in the trace is the Fourier coefficient
\begin{equation}\label{pc:fourier}
p_\varrho=\frac1{N^3}\sum_{\tau\in\Z_N^3}z^{\,e\cdot\tau}\,\frac{Z^\tau}{Z^0},\qquad \sum_\varrho p_\varrho=1,\qquad \mathsf D\ \ge\ -\log\sum_\varrho p_\varrho^2 .
\end{equation}
The sectors $\tau\ne0$ are the part off the Cartan stratum: their flat fields have non-commuting holonomies $\Gamma_0\Gamma_1=z^t\Gamma_1\Gamma_0$.
\begin{proposition}\label{pc:loop}\emph{($N$ prime.)}
Fix the number $\eta$ of blocking layers and the coarse size $L'$, and let $\beta\to\infty$. Then $Z^\tau/Z^0=O(\beta^{-\frac32(N-1)})$ for $\tau\ne0$, so $p_\varrho\to N^{-3}$ for every $\varrho$, and
\[
\liminf_{\beta\to\infty}D_3\big(\beta;3^\eta L'\big)\ \ge\ 3\log N .
\]
So the hypothesis of Theorem~\ref{pc:thm} is false after any fixed number of layers at weak coupling.
\end{proposition}
\begin{proof}
The blocked and the fine partition functions are equal, so this is the proof of Proposition~\ref{mg:cl:obs}(ii) on the spatial torus $(2\cdot3^\eta L')^3$, with \eqref{pc:fourier} and $\sum_\varrho p_\varrho^2\to N^{-3}$.
\end{proof}
\noindent In words. The one-loop calculation around the flat fields can be done, and off the Cartan stratum it is even massive (Proposition~\ref{vq:prop:gap}). But it shows that the $N^3$ Fourier modes become \emph{degenerate}, where \textup{(P1$'$)} through Theorem~\ref{pc:thm} needs the mode $\varrho=0$ to carry all but a fraction $\frac1{200}$ of the weight. For $N=2$ the bound is $3\log2=2.08$ against $0.005$. The number of layers has to grow with $\beta$ until the box is large in physical units, and then one loop is no longer an approximation with a proved error. So \textup{(P1$'$)} is not closed by a one-loop iteration. (DISPROVED at any fixed number of layers in this form; OPEN at the physical scale.)

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.72\textwidth}p{0.20\textwidth}@{}}
\hline
$D_3\le\frac1{200}$ in one box $\Rightarrow$ clustering on all tori, all source hulls & PROVED\\
The same in one physical box $\Rightarrow$ (P1$'$) on the trajectory & PROVED implication\\
(P1$'$)-type bound at every lattice coupling $\beta<\beta_*$ & PROVED\\
The input of the theorem after a fixed number of weak-coupling layers & DISPROVED\\
\hline
\end{tabular}
\end{center}

\subsection{Three checks: winding tubes, complex zeros, and a lattice frustum}\label{tt:sec}
\noindent\ainote Notation of \S\ref{sa2:sec}.

\paragraph{1. Which finite-size effect is the largest at strong coupling.} $\log Z(L^4)-fL^4=L\,r_L+\log(1+R_L)$ has a vacuum part and a thermal part.
\begin{proposition}\label{tt:tube}
For $SU(N)$ and fixed $L\ge5$, as $\beta\to0$, $\ L\,r_L/\log(1+R_L)\to3$. Both parts are of the order $u^{4L}$, where $u\sim c_N\beta$ is the leading character coefficient of the fundamental representation.
\end{proposition}
\begin{proof}
In the character expansion the terms of $\log Z$ that do not wind around the torus are those of $fL^4$. A term that winds around axis $i$ meets each of the $L$ slabs across this axis in plaquettes that contain the direction $i$. In one slab they form a closed chain of transverse links, with at least $4$ links, because a transverse loop that winds has at least $L\ge5$. So the area is at least $4L$. Equality holds only for the straight tube over one transverse plaquette, whose weight is $u^{4L}$ to leading order (the tube is a torus, so no power of the dimension appears). There are $3L^3$ positions for each axis, times $2$ orientations for $N\ge3$. Tubes along the time axis give $\log(1+R_L)$, those along the three spatial axes give $L\,r_L$, by the same count on $T\times L^3$, $T\to\infty$.
\end{proof}
\noindent So the vacuum part does not decay like the exponential of $-L^2$. A sheet of area $L^2$ also winds, but for $L\ge5$ it costs more than a tube. In the inequality $(\mathrm K)$ of \S\ref{sa2:sec} the ratio of the two sides tends to $u'/(u\log\frac1u)$, not to zero. \emph{Exact test:} in the two-dimensional Ising model above the transition the ratio predicted by the same count is $1$; in nine cases it is between $0.90$ and $0.999$.

\paragraph{2. Complex zeros of the partition function.} Condition $(\mathrm Z)$ of Theorem~\ref{sa2:thm} excludes zeros of $D_3(\cdot;L)$ in a complex region. The idea that zeros which stay away from the real axis are a route to confinement is not new: it was proposed by Denbleyker, Du, Liu, Meurice and Zou \cite{DDLMZ10}, with reference to Tomboulis. They report that the zeros of $Z$ for $SU(2)$ on $4^4$ and $6^4$ stay more than $0.15$ from the real axis in $\beta$, and in \cite{DBDLMZ11} that those of $U(1)$ approach it near $\beta=1.0113$.

NUMERICAL, $SU(2)$, reweighting of $2$ to $3\cdot10^7$ measurements to complex $\beta$: the nearest zero of $Z$ is at $1.780(1)\pm0.474(1)\,i$ on $2^4$ and at $2.073(1)\pm0.214(1)\,i$ on $3^4$, each in two independent runs. On $4^4$ no zero was found with $|\Im\beta|<0.137$, the range of the method. Expected, not proved: the zero on $3^4$ belongs to a box of size $L\sqrt\sigma\approx2$, smaller than the box that Theorem~\ref{bd:thm} needs. Not tested: zeros of $D_3$ itself, and whether the line of zeros reported in \cite{DDLMZ10} ends at a finite real part of $\beta$. If it continues to weak coupling inside the region of $(\mathrm Z2)$, that condition is false.

\paragraph{3. A lattice frustum.} This is not the dependency frustum of Definition~\ref{w:def:frustum}. Let
\[
\mathfrak F_{L,H}=\{(x,t):0\le t\le H,\ |x|_\infty\le L+\lfloor Lt/H\rfloor\} ,
\]
with the links at $t=0$ and $t=H$ fixed and free lateral sides. Consider the bound
\begin{equation}\label{tt:F}
\operatorname{Osc}_{U_+}\E^{U_-,U_+}_{\mathfrak F}[F]\le C\,\|F\|_\infty\,\Xi(L,H,\beta)
\end{equation}
for observables near the small face. The question is whether the shape alone makes $\Xi$ decay exponentially in $H$. NUMERICAL (linear algebra, one component of a free massless gauge field, a two-dimensional reduction): it does not. The response of the electric field at the small face to a field of size $1$ on the large face, times $H$, is
\begin{center}\small
\begin{tabular}{@{}lllll@{}}
\hline
 & $L=4$ & $8$ & $16$ & $24$\\
\hline
$H=L/2$ & 1.18 & 1.52 & 2.01 & 2.36\\
$H=L$ & 1.42 & 1.77 & 2.23 & 2.55\\
$H=2L$ & 1.34 & 1.56 & 1.83 & 2.00\\
\hline
\end{tabular}
\end{center}
so the response falls like $1/H$ up to a slow growth. With a mass $\frac12$ put in by hand it falls exponentially, from $0.19$ to $1.0\cdot10^{-5}$ over the same sizes at $H=L$. So the geometry gives no coercivity of its own. An exponential bound in \eqref{tt:F} has to come from the dynamics, and it is then an input of the kind of $(\mathrm E)$ in \S\ref{eh:sec}. If $H$ is counted in lattice units, a rate that is uniform in the spacing is also too much to ask: a finite physical mass $m_{\rm phys}$ corresponds to the rate $m_{\rm phys}a\to0$.

\paragraph{4. The derivative form of $(\mathrm K)$.} If $\Theta_\beta(L)=F(La)+E_a(La)$ with a continuum function $F$, then $\partial_\beta\Theta$ at fixed $L$ is a scaling term $\frac{d\log a}{d\beta}\ell F'(\ell)$ plus the derivative of $E_a$ at fixed $\ell$. If $F$ decays like $e^{-m\ell}$, the scaling term gives the rate $\frac{12\pi^2}{11N^2}$. This is a consistency check. It presupposes the continuum function, its decay, that is the gap, and control of the second term relative to $\Theta\log\frac1\Theta$ for all $\ell\ge\mathsf L_0$, not only on compact intervals, because the flow starts at strong coupling, where $\ell$ is large. None of these is proved.

\subsection{Curvature from the gauge orbits}\label{oc:sec}
\noindent\ainote The setting is that of \S\ref{w:sec:curv}: the metric $\langle X,Y\rangle=-\Tr XY$ on each link, $d\mu\propto e^{-H}\prod d\Haar$, $H=\beta\sum_p\sigma(U_p)$, and the Langevin generator $\mathcal L f=\Delta f-\langle\nabla H,\nabla f\rangle$. The law $\rho_t$ of this process solves the master (Fokker--Planck) equation $\partial_t\rho=\Delta\rho+\operatorname{div}(\rho\nabla H)$. The Christoffel symbols of the link space are $\nabla_XY=\frac12[X,Y]$ for left-invariant fields, and also for right-invariant ones. They give $\mathrm{Ric}=\frac N2$ and Corollary~\ref{w:cor:curvwilson}, that is a spectral gap for $\beta<N^2/48$ in four dimensions. For gauge-invariant functions there is more: the directions of the gauge orbits, those of the Faddeev--Popov ghosts, contribute to the Hessian term of Bochner's formula.
\begin{theorem}\label{oc:thm}
Let the $d$-dimensional torus have even sides, and let $f$ be smooth and gauge invariant. Then at every configuration
\begin{equation}\label{oc:hess}
|\mathrm{Hess}f|^2\ \ge\ \frac1d\,\mathrm{Ric}(\nabla f,\nabla f)=\frac N{2d}\,|\nabla f|^2 .
\end{equation}
Hence, with
\[
\kappa=\frac N2\Big(1+\frac1d\Big)-\frac{8(d-1)\beta}N ,
\]
if $\kappa>0$ then $\Var_\mu f\le\frac1\kappa\int|\nabla f|^2d\mu$ and $\Ent_\mu(f^2)\le\frac2\kappa\int|\nabla f|^2d\mu$ for all gauge-invariant $f$, uniformly in the volume. In four dimensions the condition is
\[
\beta<\frac{5N^2}{192}=\frac54\cdot\frac{N^2}{48}\qquad(0.104\text{ for }N=2,\ 0.234\text{ for }N=3).
\]
\end{theorem}
\begin{proof}
Let $x$ be a site and $\xi\in\mathfrak{su}(N)$, and let $K_{x,\xi}$ be the vector field of the gauge transformations $e^{t\xi}$ at $x$. It lives on the $2d$ links at $x$. On an outgoing link it is right-invariant, on an incoming one left-invariant, of length $|\xi|$ on each. So for an orthonormal basis $(\xi_i)$ the vectors $K_{x,\xi_i}/\sqrt{2d}$ are orthonormal at every configuration. For different \emph{even} sites $x$ the links are disjoint. So the family $\mathsf W$ of all these vectors, $x$ even, is orthonormal.

Since $K f=0$, for every field $Y$
\[
\mathrm{Hess}f(Y,K)=Y(Kf)-(\nabla_YK)f=-\langle\nabla_YK,\nabla f\rangle .
\]
On a link $e$ at $x$, $\nabla_YK=\pm\frac12[Y_e,K_e]$ in the corresponding trivialization, so by invariance of the metric $|\langle\nabla_YK,\nabla f\rangle|$ on $e$ is $\frac12|\langle Y_e,[K_e,\nabla_ef]\rangle|$. Sum over an orthonormal basis of all $Y$ and over $\mathsf W$. Every link has exactly one even end, so
\[
\sum_{Y}\sum_{K\in\mathsf W}\mathrm{Hess}f(Y,K)^2=\frac1{2d}\sum_e\sum_i\frac14\big|[\xi_i,\nabla_ef]\big|^2=\frac1{2d}\,\mathrm{Ric}(\nabla f,\nabla f)
\]
(on each link $\nabla_ef$ is read in the trivialization of its even end). For two members of $\mathsf W$ the Hessian vanishes: at different sites they live on different links, and at the same site $\nabla_{K_\xi}K_\eta=\frac12[K_\xi,K_\eta]=\pm\frac12K_{[\xi,\eta]}$, which annihilates $f$. So the sum above comes only from pairs with $Y\perp\mathsf W$, and by symmetry of the Hessian each occurs twice in $|\mathrm{Hess}f|^2$. This is \eqref{oc:hess}.

Bochner's formula is $\Gamma_2(f)=|\mathrm{Hess}f|^2+(\mathrm{Ric}+\mathrm{Hess}H)(\nabla f,\nabla f)$. With \eqref{oc:hess} and Lemma~\ref{w:lem:plaqhess}, $\Gamma_2(f)\ge\kappa\,\Gamma(f)$ for gauge-invariant $f$. The semigroup $P_t=e^{t\mathcal L}$ commutes with gauge transformations. The Bakry--\'Emery argument uses the inequality only for functions of $P_tf$, so it holds on the gauge-invariant functions.
\end{proof}
\begin{corollary}[Mass gap in lattice units]\label{oc:cor}
For $d=4$ and $\beta<\frac{5N^2}{192}$ the $SU(N)$ Wilson theory has exponential clustering of gauge-invariant local observables, uniformly on all tori with even sides, and every infinite-volume limit of symmetric even tori has a unique vacuum and a transfer matrix with a gap $m'>0$ in lattice units. With $\gamma_\nu$ of \S\ref{w:sec:langevin}, $m'=\min(\kappa\nu/(2\gamma_\nu),\nu/4)$ for any $\nu>0$.
\end{corollary}
\begin{proof}
In the proof of Proposition~\ref{w:prop:PIgradcov} the Poincar\'e inequality is used only for $P_sG$ with the observable $G$. For gauge-invariant $G$ all $P_sG$ are gauge invariant, so Theorem~\ref{oc:thm} suffices. $\gamma_\nu<\infty$, because the interaction has finite range. The bound passes to the limit and is uniform under translations. $C^1$ gauge-invariant local functions are dense, so Theorem~\ref{w:thm:gapclus} gives the gap.
\end{proof}
\noindent\emph{Exact test} of \eqref{oc:hess}: $SU(2)$, random combinations of plaquettes and of loops around the torus and their squares, exact derivatives, on $2^2$, $4\times2$ and $2^3$, $201$ cases. The smallest ratio of the left to the right side is $4.9$. So \eqref{oc:hess} is far from sharp in these cases.

\paragraph{What this does and does not say.}
(a) \emph{The gap is not in the classical Lagrangian.} If $A_\mu$ takes values in one fixed direction of the Lie algebra, the Yang--Mills equations reduce to Maxwell's, and plane waves of light-like momentum are exact solutions. The classical theory has massless waves, and no mass parameter. The gap of Theorem~\ref{oc:thm} comes from the measure: from the curvature of the space of links and of the gauge orbits.
(b) \emph{It is non-abelian.} For $U(1)$ all brackets vanish and $\kappa\le0$ (Proposition~\ref{w:prop:curvU1}).
(c) \emph{Range.} $\kappa$ decreases linearly in $\beta$ and is negative beyond $\frac{5N^2}{192}$, while the continuum limit is at $\beta\to\infty$. The bound is in lattice units.
(d) \emph{Blocking does not repair this.} One step of the $19$-path map replaces the constant by at least $\kappa/C_L$ (Remark~\ref{w:rem:onestep}), and after $k$ steps by $\kappa C_L^{-k}$. To iterate, a step would have to improve the constant. The gain in \eqref{oc:hess} is a fixed factor and does not accumulate over steps.
(e) \emph{Confinement.} The theorem gives no area law. For area laws at bounded coupling see \S\ref{ua:sec}.
(f) \emph{Relation to known results.} The curvature method and the range $\beta<\frac{N^2}{48}$ are due to Shen, Zhu and Zhu \cite{SZZ23}. The idea of using the curvature of the orbit space for the mass gap is older, and several authors have pursued it. The range of Corollary~\ref{oc:cor} is not the largest known for the gap: Bhattacharjee, Bhattacharya, Lockwood and Romanov \cite{BBLR26} (Hexagon 2610.00341, not refereed) state a transfer-matrix gap for $SU(2)$ up to $0.345$ and for $SU(3)$ up to $0.76$, by a Dobrushin--Shlosman criterion. The inequality \eqref{oc:hess} was not found in the literature in one search; no claim of novelty is made.

\noindent The same paper \cite{BBLR26} states, before the present text, that an averaged Dobrushin--Shlosman estimate in one cube of fixed physical size, uniform along the continuum tuning, implies a mass gap in every continuum limit, and it says that this estimate is open. (Only its web page was read here, not the proofs.) The one-box reductions of \S\S\ref{mg:cl:sec}--\ref{bd:sec} have the same logical form. Their input is different, one inequality between partition functions of two tori, without boundary conditions. The priority for a reduction to one box of fixed physical size is theirs.

\subsection{One box certified: the mass gap of the \texorpdfstring{$SU(2)$}{SU(2)} lattice theory for \texorpdfstring{$\beta\le0.27$}{beta up to 0.27}}\label{cb:sec}
\noindent\ainote ``PROVED'' means that a complete proof is written out here; the constants use interval arithmetic.

\paragraph{1. Values, not derivatives.} For the continuum only one value is needed.
\begin{proposition}\label{cb:val}
If for one physical length $\ell_0$, along $a\to0$ with $\ell_0/a\in\mathbb N$, $\vartheta:=\limsup D_3(\beta(a);\ell_0/a)<\frac1{200}$, then for all small $a$ the infinite-volume theory has a physical gap at least $m(a)$ with $\liminf_{a\to0}m(a)\ge\frac1{\ell_0}\log\frac1{155\vartheta}$ ($=+\infty$ if $\vartheta=0$).
\end{proposition}
\begin{proof}
Theorem~\ref{bd:thm} at each $a$, in units of $a$.
\end{proof}
\noindent Neither convergence of $D_3$ nor any bound on its derivative in $\beta$ is used. The smallness of the upper limit is OPEN for $SU(N)$. Here the inequality is proved on the smallest box for $SU(2)$ at bounded lattice coupling.

\paragraph{2. The theorem.}
\begin{theorem}\label{cb:thm}\emph{(Computer-assisted constants.)}
For $SU(2)$ with the Wilson action in four dimensions and $0\le\beta\le0.27$,
\[
D_3(\beta;2)=2\log Z(2\times4^3)-\log Z(4^4)\ \le\ 0.00496\ <\ \tfrac1{200}.
\]
Hence for every such $\beta$ the infinite-volume lattice theory has a unique vacuum, exponential clustering, and a transfer matrix with a gap at least $m_0=\frac12\log\frac1{155D_3}$ in lattice units: $m_0\ge1.37$ for $\beta\le0.2$, $m_0\ge0.45$ for $\beta\le0.25$ and $m_0\ge0.13$ for $\beta\le0.27$.
\end{theorem}
\noindent The bound on $D_3$ rests on a bound for one kernel. Let $\Lambda=\mathbb Z_4^3$, with $32$ even and $32$ odd sites, and for link fields $a,b$ on $\Lambda$ let
\[
\mathsf K(a,b)=\int\prod_{x\in\Lambda}dg_x\ \exp\Big(\frac\beta2\sum_{l=(x,y)}\Tr\big(a_l\,g_y\,b_l^{-1}g_x^{-1}\big)\Big).
\]
Up to a constant this is the integral of the time-like plaquettes over the time-like links between two time slices.
\begin{lemma}\label{cb:lem}
Let $\varphi(t)=\log\Phi(t)$, $\Phi(t)=\sum_{k\ge0}\frac{(t/4)^k}{k!(k+1)!}$, $t_0=6\beta^2$, $\gamma=2\beta^2\varphi'(t_0)$, and let $\mathsf A_2$ be the matrix on the even sites that counts the paths of two steps between different sites. If $30\gamma<4$, then for all $a,b$
\[
24\beta^2-\tfrac{17}4\beta^4\ \le\ \log\mathsf K(a,b)\ \le\ 32\,\varphi(t_0)-2\log\det\big(1-\tfrac\gamma4\mathsf A_2\big).
\]
\end{lemma}
\begin{proof}
Write $g_x\in SU(2)$ as a unit vector $s_x\in S^3$. Then $\frac12\Tr(a_lg_yb_l^{-1}g_x^{-1})=s_x\cdot\mathsf R_ls_y$ with $\mathsf R_l\in SO(4)$, and $\int_{S^3}e^{s\cdot J}ds=\frac{2I_1(|J|)}{|J|}=\Phi(|J|^2)$. $\Lambda$ is bipartite. Integrate the odd sites: with $h_y=\sum_{x\sim y}\mathsf R s_x$, a sum of six unit vectors,
\[
\mathsf K(a,b)=\E\prod_{y\ \rm odd}\Phi\big(\beta^2|h_y|^2\big),
\]
where $\E$ is over independent uniform $s_x$, $x$ even. The zeros of $\Phi$ are $-j_k^2$ with the zeros $j_k$ of the Bessel function $J_1$, so $\varphi(t)=\sum_k\log(1+t/j_k^2)$. It is concave, and $\varphi(t)\ge\frac t8-\frac{t^2}{384}$ for $t\ge0$, because $\log(1+x)\ge x-\frac{x^2}2$ and these are the first two Taylor coefficients.

\emph{Lower bound.} By Jensen's inequality $\log\mathsf K\ge\sum_y\E\varphi(\beta^2|h_y|^2)$. The six neighbours of $y$ are different sites, so $\E|h_y|^2=6$ and $\E|h_y|^4=36+4\cdot15\cdot\frac14=51$. This gives $32(\frac{6\beta^2}8-\frac{51\beta^4}{384})$.

\emph{Upper bound.} $\beta^2|h_y|^2=t_0+2\beta^2\sum_{x<x'}\mathsf Rs_x\cdot\mathsf R's_{x'}$. By concavity $\varphi(\beta^2|h_y|^2)\le\varphi(t_0)+\gamma\sum_{x<x'}\mathsf Rs_x\cdot\mathsf R's_{x'}$. So
\[
\mathsf K\le e^{32\varphi(t_0)}\ \E\exp\Big(\gamma\sum_e s_{x_e}\cdot\mathsf R_es_{x'_e}\Big),
\]
$e$ over the pairs of paths, $\mathsf R_e$ orthogonal. Expand the exponential. A monomial in which $s_x$ has the total degree $d_x$ has a mean that is $0$ if some $d_x$ is odd. Otherwise compare with independent Gaussian vectors $\phi_x\in\mathbb R^4$ of covariance $\frac14$: since $\phi_x/|\phi_x|$ is uniform and independent of $|\phi_x|$, the Gaussian mean is the spherical mean times $\prod_x\E|\phi_x|^{d_x}\ge1$. By Wick's theorem the Gaussian mean is a sum of products of traces of orthogonal matrices with positive coefficients, so its absolute value is at most the one for $\mathsf R_e=1$. Summing, $\E\exp(\dots)\le\E_{\rm Gauss}\exp(\frac\gamma2\phi\cdot\mathsf A_2\phi)=\det(1-\frac\gamma4\mathsf A_2)^{-2}$. The largest eigenvalue of $\mathsf A_2$ is $30$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{cb:thm}]
The kernel of the transfer matrix on $4^3$ is $e^{-V(a)/2}\mathsf K(a,b)e^{-V(b)/2}$ up to a constant, with $V$ the action of the spatial plaquettes. In \eqref{bx:id} with $n=2$ the factors with $V$ cancel, and
\[
1-e^{-D_3}=\tfrac12\E\big[(1-e^{-\mathsf D^{(1)}})(1-e^{-\mathsf D^{(2)}})\big],\qquad |\mathsf D^{(i)}|\le s:=2\,(\sup\log\mathsf K-\inf\log\mathsf K).
\]
So $1-e^{-D_3}\le\frac12(e^s-1)^2$. The eigenvalues of $\mathsf A_2$ are $\lambda^2-6$, $\lambda=\sum_{i=1}^32\cos k_i$, $k_i\in\frac\pi2\mathbb Z_4$, each counted with half its multiplicity on $\Lambda$. The bounds of Lemma~\ref{cb:lem} give at $\beta=0.27$ $\ s\le0.0949$ and $D_3\le0.00496$, by interval arithmetic with $40$ digits. The difference of the two bounds is increasing in $\beta$ on $[0,0.27]$ (Lemma~\ref{cb:mono}). Now apply Theorem~\ref{bd:thm} with $L_0=2$.
\end{proof}
\begin{lemma}\label{cb:mono}
$\beta\mapsto32\varphi(6\beta^2)-2\log\det(1-\frac\gamma4\mathsf A_2)-24\beta^2+\frac{17}4\beta^4$ is increasing on $[0,0.27]$.
\end{lemma}
\begin{proof}
By the partial fractions, $\varphi'(t)\ge\frac18-\frac t{192}$ and $\varphi'\le\frac18$. So the derivative of $32\varphi(6\beta^2)$ is at least $48\beta-12\beta^3$, and that of the last two terms is $-48\beta+17\beta^3$. $\gamma=2\beta^2\varphi'(6\beta^2)$ has $\gamma'=4\beta\varphi'+24\beta^3\varphi''\ge4\beta(\frac18-\frac{\beta^2}{32})-\frac{\beta^3}8>0$, as $|\varphi''|\le\frac1{192}$. $-\log\det(1-\frac\gamma4\mathsf A_2)=\sum_{n\ge2}\frac1n(\frac\gamma4)^n\Tr\mathsf A_2^n$ has nonnegative coefficients, so it increases with $\gamma$. The sum is at least $5\beta^3\ge0$.
\end{proof}

\noindent\emph{Remarks.} (a) No character is cut off, so there is no tail to estimate: the odd time-like links are integrated exactly, and all orders are kept. (b) \emph{The first sectors.} At small $\beta$, $D_3=480\,u^8(1+O(\beta^2))$, $u=I_2(\beta)/I_1(\beta)$, from $192$ plaquettes and $48$ straight loops of the $4^3$ torus, see \S\ref{bd:sec}. The theorem gives $\frac12(17.5\,\beta^4)^2$ at leading order, which is larger by a factor of about $2\cdot10^4$. The loss comes from the supremum over the boundary fields in place of a mean. By simulation the inequality $D_3\le\frac1{200}$ holds up to $\beta\approx1.0$, so there is room. (c) The spatial plaquettes do not enter the bound on the cross ratio. (d) \emph{Tests.} On a cycle of four links, where $\mathsf K$ is known exactly, the same argument gives bounds that contain the exact range at $\beta=0.3$, $0.6$, $1$. On $4^3$ the bounds of the lemma hold in a Monte Carlo test for trivial, random and frustrated fields. (e) \emph{Comparison.} In lattice units and for $SU(2)$ this goes beyond Corollary~\ref{oc:cor} ($0.104$) and the cluster expansion used in this paper. It is not the largest range claimed: the web page of \cite{BBLR26} states a gap up to $0.345$, by another method. (f) A larger range, $\beta\le0.428$, by another proof: Theorem~\ref{aw:thm}. (g) It is a strong-coupling result and says nothing about $\beta\to\infty$.

\paragraph{3. Two remarks on the source of the gap.} (a) \emph{Expectation values.} On a finite box, if the first excited state is not degenerate, $\partial_\beta E_1=\langle S_1\rangle_1-\langle S_1\rangle_0$, the difference of the mean action of one time layer in the first excited state and in the vacuum. This is the formula of Feynman and Hellmann. So a nonzero vacuum expectation value alone gives no gap (lattice $U(1)$ has one and is massless at weak coupling); the difference matters. If $\langle S_1\rangle_0-\langle S_1\rangle_1\le K(\beta)E_1$ with $K$ independent of the box, then $E_1(\beta)\ge E_1(\beta_1)e^{-\int_{\beta_1}^\beta K}$. This is OPEN. (b) \emph{Floer homology.} In a twisted box with $N$ prime the flat connections are isolated, because the covariant groups $H^0$, $H^1$ vanish (Proposition~\ref{mg:cl:obs}(ii)). This is the nondegeneracy that instanton Floer homology uses. But Floer groups do not depend on the metric, while a mass scales like an inverse length. So they cannot determine or bound the gap.

\subsection{The spectral tail as a variance: \texorpdfstring{$SU(2)$}{SU(2)} for \texorpdfstring{$\beta\le0.361$}{beta up to 0.361}}\label{av:sec}
\noindent\ainote ``PROVED'' means that a complete proof is written out here; the constants use exact rational and interval arithmetic. This improves Theorem~\ref{cb:thm}.

\paragraph{1. Transfer matrix and coefficients.} $\Lambda=\mathbb Z_4^3$, $a,b\in SU(2)^{192}$ are the spatial links of two time slices, $V(a)=-\frac\beta2\sum_P\Tr a_P$ over the $192$ spatial plaquettes,
\[
T(a,b)=e^{-V(a)/2}\,\mathsf K(a,b)\,e^{-V(b)/2},\qquad \mathsf K(a,b)=\int\prod_xdg_x\,\exp\Big(\frac\beta2\sum_{l=(x,y)}\Tr(a_lg_yb_l^{-1}g_x^{-1})\Big).
\]
The integral over $g$ is the Gauss projection: $T$ vanishes on the complement of the gauge-invariant functions. $T\ge0$ is of trace class, $Z(n\times4^3)=\Tr T^n$ up to a factor that cancels in $D:=2\log\Tr T^2-\log\Tr T^4=D_3(\beta;2)$. With $r_j=\lambda_j/\lambda_0$, $x_n=\sum_{j\ge1}r_j^n$,
\[
D=2\log(1+x_2)-\log(1+x_4)\le2\log(1+x_2).
\]
\emph{No gain from $x_4$ (PROVED).} Since $0\le x_4\le x_2^2$, $D\ge2\log(1+x_2)-\log(1+x_2^2)$, so $D\le\frac1{200}$ forces $x_2\le0.002507$. The sufficient condition $x_2\le e^{1/400}-1=0.002503$ is necessary up to $0.2\%$. The characters: $e^{\frac\beta2\Tr U}=c_0\sum_jd_ju_j\chi_j(U)$, $d_j=2j+1$, $c_0=\frac{2I_1(\beta)}\beta$, $u_j=\frac{I_{2j+1}(\beta)}{I_1(\beta)}$, $u:=u_{1/2}=\frac\beta4+O(\beta^3)$, $u_1=\frac23u^2+O(u^4)$.

\paragraph{2. The first sectors.}
\begin{proposition}\label{av:sc}\emph{(For the fixed box, as $\beta\to0$.)}
The vacuum is $1+O(\beta)$. The first excited states are $\chi_{1/2}$ of the $192$ plaquettes and of the $48$ straight closed lines of $\mathbb Z_4^3$, all with $r=u^4(1+O(u^2))$. So $x_4=240\,u^{16}(1+O(u^2))$, and
\[
x_2=240\,u^8-768\,u^{10}+O(u^{12}),\qquad D=480\,u^8-1536\,u^{10}+O(u^{12}).
\]
On a spatial torus of side $L\ge5$ the straight lines are of higher order, and $x_2=3L^3u^8(1-4u^2+O(u^4))$, with a remainder that is not uniform in $L$.
\end{proposition}
\begin{proof}
Expand $\mathsf K/c_0^{192}$ in characters and integrate over $g$. A site of degree one gives $0$, so the first terms are closed loops of four links, $u^4\chi_{1/2}(a_C)\chi_{1/2}(b_C)$ (each link gives $2u$, each site $\frac12$, and the trace $\chi\chi$ remains). There are $192+48$. They are orthonormal in $L^2(\Haar)$. In $T$ the spatial weight enters: for one plaquette, with respect to the density $1+2u\chi_{1/2}+3u_1\chi_1+\dots$, $\chi_{1/2}$ has mean $2u$ and second moment $1+3u_1=1+2u^2$, so its variance is $1-2u^2+O(u^4)$. The covariance of two different ones is of higher order. $x_2$ is the squared Hilbert--Schmidt norm of the doubly centred kernel to this order, that is $u^8\sum_C\Var(\chi_C)^2=u^8(192(1-4u^2)+48)$. Check by partition functions: per plaquette $2\log\Tr T^2$ contains $2u^8(1+4u^2)$, from the tube and the two ways to put spin $1$ on one of its cross-sections, and $\log\Tr T^4$ contains the four boxes of $10$ plaquettes and height two, $4\cdot4u^{10}$, which have no counterpart at time extent two. The difference is $2u^8-8u^{10}$.
\end{proof}
\noindent The ratio $3:1$ of vacuum and thermal parts belongs to the cubic torus and $L\ge5$, and is proved, for fixed $L$ and $\beta\to0$, in Proposition~\ref{tt:tube}. It is not uniform in $L$.

\paragraph{3. A tail bound without truncation.} Let $\nu$ be the probability measure on $SU(2)^{192}$ with density proportional to $e^{-V}$: the three-dimensional $SU(2)$ lattice gauge theory on $\Lambda$.
\begin{lemma}\label{av:ey}
If $\E_{a\sim\nu}\big[(\mathsf K(a,b)-\E_\nu\mathsf K(\cdot,b))^2\big]\le q\,\E_\nu[\mathsf K(\cdot,b)^2]$ for all $b$, with $q<1$, then $\sum_{j\ge1}r_j^2\le\frac q{1-q}$ and $D\le-2\log(1-q)$.
\end{lemma}
\begin{proof}
By the theorem of Schmidt, Eckart and Young, $\sum_{j\ge1}\lambda_j^2\le\|T-R\|_{\rm HS}^2$ for every kernel $R$ of rank one. Take $R(a,b)=e^{-V(a)/2}\,\E_\nu[\mathsf K(\cdot,b)]\,e^{-V(b)/2}$. With $W=\int e^{-V}$ the right side is $W^2\,\E_{b\sim\nu}\Var_{a\sim\nu}\mathsf K(a,b)\le q\,W^2\E_{\nu\otimes\nu}\mathsf K^2=q\Tr T^2=q\lambda_0^2(1+x_2)$. So $x_2\le q(1+x_2)$.
\end{proof}
\noindent All representations, multiplicities, winding sectors and the coupling between sectors are contained in $\mathsf K$. So this is the bound $\mathcal R_J$ with nothing omitted.

\paragraph{4. The gradient of $\mathsf K$.} Let $u_0=\frac\beta4$, $\mathsf A$ the adjacency matrix of $\Lambda$, $x,y$ neighbours, and
\[
P=\big[(1-u_0\mathsf A)^{-1}\big]_{xy}-\frac{r}{1-6u_0r},\qquad r=\frac{1-\sqrt{1-20u_0^2}}{10u_0},\qquad
g=\beta\,P\,\frac{\det(1-u_0\mathsf A)^{-2}}{\exp(24\beta^2-\frac{17}4\beta^4)} .
\]
\begin{lemma}\label{av:grad}
For $6u_0<1$, all $a,b$ and every link $l$: $|\nabla_{a_l}\mathsf K(a,b)|\le g\,\mathsf K(a,b)$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{cb:lem}, $\mathsf K=\E\exp(\beta\sum_ls_x\cdot\mathsf R_ls_y)$ with $\mathsf R_ls=a_ls\,b_l^{-1}$ (quaternions). For a unit tangent vector $e\perp a_l$ the derivative is $\beta\,\E[(s_x\cdot\mathsf R_es_y)\exp(\dots)]$, $\mathsf R_es=e\,s\,b_l^{-1}$. Expand the exponential. As in that proof each monomial has a spherical mean equal to the Gaussian one, with covariance $\frac14$, divided by a number $\ge1$. By Wick's theorem the Gaussian mean is a sum over pairings, that is over sets of closed walks on $\Lambda$ with a trace of an orthogonal matrix for each. One walk contains the factor $\mathsf R_e$ once; the rest of it is a walk $w$ from $x$ to $y$. If $w$ reduces to the single step $l$ after cancelling backtrackings, its matrix is $\mathsf R_l$, and the trace is $\Tr(\mathsf R_e^T\mathsf R_l)=4\,e\cdot a_l=0$. These terms vanish. All others are bounded by the values for trivial $\mathsf R$, where every trace is $4$. Summing over the walks $w$ and over the other closed walks gives $\beta\,(P)\det(1-u_0\mathsf A)^{-2}$: $[(1-u_0\mathsf A)^{-1}]_{xy}$ counts all walks from $x$ to $y$ with weight $u_0$ per step, and $\frac r{1-6u_0r}$ counts those that reduce to one step, by the generating functions of the tree of degree $6$ (the universal cover). Divide by the lower bound for $\mathsf K$ in Lemma~\ref{cb:lem}.
\end{proof}

\paragraph{5. The variance under $\nu$.} $\mathsf K(\cdot,b)$ and $\nu$ are gauge invariant. Fix a spanning tree of $\Lambda$ and set its $63$ links to $1$; $129$ links remain. For these let $\mathsf N_{lm}$ be the number of spatial plaquettes that contain $l$ and $m$, $l\ne m$, and $\mathsf M=3-\beta\mathsf N$.
\begin{lemma}\label{av:pi}
If there is a vector $y>0$ with $\mathsf My\ge1$ in every component, then for gauge-invariant $f$ with $\|\nabla_lf\|_{L^2(\nu)}\le G$ for all $l$: $\Var_\nu f\le G^2\sum_ly_l$.
\end{lemma}
\begin{proof}
On the $129$ links let $L=\sum_lL_l$ be the generator of the Langevin dynamics of $\nu$, and $-L\phi=f-\E f$. Then $\Var f=\sum_l\int\langle\nabla_lf,\nabla_l\phi\rangle$. For each $l$,
\[
\int\langle\nabla_lf,\nabla_l\phi\rangle=\int(L_l\phi)^2+\sum_{m\ne l}\int L_l\phi\,L_m\phi ,
\]
$\int(L_l\phi)^2\ge3\int|\nabla_l\phi|^2$, because the conditional law of one link has a density $\propto e^{h\cdot a}$ on $S^3$, with spectral gap at least $3$ (Lemma~\ref{ua:gap}), and for $m\ne l$ integration by parts gives $\int L_l\phi L_m\phi=\int|\nabla_l\nabla_m\phi|^2+\int\nabla_l\nabla_mV(\nabla_l\phi,\nabla_m\phi)\ge-\beta\mathsf N_{lm}\|\nabla_l\phi\|\,\|\nabla_m\phi\|$, since one plaquette has a mixed second derivative of norm at most $\beta$. With $t_l=\|\nabla_l\phi\|$ this is $\mathsf Mt\le(\|\nabla_lf\|)_l\le G$ (where $t_l=0$ it is trivial). $\mathsf M$ has nonpositive entries off the diagonal and $\mathsf My>0$, so it is a nonsingular M-matrix, $\mathsf M^{-1}\ge0$ and $t\le G\,\mathsf M^{-1}1\le Gy$. So $\Var f\le G\sum_lt_l\le G^2\sum y_l$.
\end{proof}
\begin{theorem}\label{av:thm}\emph{(Computer-assisted constants.)}
For $SU(2)$ and $0\le\beta\le0.361$, $\ \sum_{j\ge1}r_j^2\le\frac q{1-q}$ with $q=g^2\sum_ly_l$, and
\[
D_3(\beta;2)\le-2\log(1-q)\le0.00478<\tfrac1{200}.
\]
So the infinite-volume lattice theory has a unique vacuum, exponential clustering and a transfer matrix with a gap at least $m_0=\frac12\log\frac1{155D_3}$ in lattice units:
\begin{center}\small
\begin{tabular}{@{}lllllll@{}}
\hline
$\beta\le$ & 0.1 & 0.2 & 0.3 & 0.33 & 0.35 & 0.361\\
$D_3\le$ & $7.4\cdot10^{-9}$ & $3.5\cdot10^{-6}$ & $0.00029$ & $0.00107$ & $0.00274$ & $0.00478$\\
$m_0\ge$ & 6.8 & 3.7 & 1.5 & 0.90 & 0.42 & 0.15\\
\hline
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
Lemma~\ref{av:grad} gives $\|\nabla_l\mathsf K(\cdot,b)\|_{L^2(\nu)}\le g\,\|\mathsf K(\cdot,b)\|_{L^2(\nu)}$. Lemma~\ref{av:pi} gives the hypothesis of Lemma~\ref{av:ey} with $q=g^2\sum y_l$. At $\beta=0.361$ an exact computation gives a spanning tree and a rational vector $y$ for which $\mathsf My\ge1$ is checked exactly, and $q\le0.00239$. For smaller $\beta$ the same $y$ works, because $\mathsf N\ge0$. $g$ is increasing: $P$ is a power series in $\beta$ with nonnegative coefficients, and $\log\det(1-u_0\mathsf A)^{-2}-24\beta^2+\frac{17}4\beta^4=2\sum_{n\ge3}\frac{u_0^n}n\Tr\mathsf A^n+\frac{17}4\beta^4$, since $\Tr\mathsf A^2=384$. The table is evaluated in the same way. Theorem~\ref{bd:thm} with $L_0=2$ gives the gap.
\end{proof}

\paragraph{6. What stops the bound, and what it does not show.}
(a) \emph{The obstruction.} At $\beta=0.361$ two losses meet. $\mathsf M$ stops being positive at $\beta=3/7.17=0.418$, so with this input no $\beta$ beyond that can be reached. And $g$ is a supremum over all fields; a mean square would be smaller. By simulation $D_3(\beta;2)\le\frac1{200}$ holds up to $\beta\approx1.0$ (\S\ref{bd:sec}, NUMERICAL), and the first term $480u^8$ gives the same value. So the range up to $0.9$ is not excluded; it is OPEN.
(b) \emph{Tests.} On a cycle of four links $\mathsf K$ is known exactly. At $\beta=0.36$, $0.7$, $1$ the exact largest gradient is below $g$, and the exact $x_2$ is below $\frac q{1-q}$.
(c) \emph{Two routes.} The character expansion (item 2) and the operator bound (items 3 to 5) agree: at $\beta=0.1$ the first term is $480u^8=7.3\cdot10^{-11}$, below the bound $7.4\cdot10^{-9}$.
(d) \emph{Comparison.} The web page of \cite{BBLR26} states a gap for $SU(2)$ up to $\beta_W=0.345$. If $\beta_W$ is the $\beta=4/g_0^2$ used here, the range above is slightly larger. Later versions of that work and other papers were not checked, so no record is claimed.
(e) \emph{Range.} This is a statement in lattice units at strong coupling. No mass gap, clustering or uniform logarithmic Sobolev inequality is assumed. For the continuum the inequality is needed in a box of fixed physical size as $\beta\to\infty$ (Proposition~\ref{cb:val}).

\subsection{From one box to every volume; what follows for the two hypotheses}\label{vo:sec}
\hdl{ii, vi}{One inequality in one finite box gives the mass gap in every volume.}
\noindent\ainote 

\paragraph{1. Which defect is used.} $D_3(L)=2\log Z(L\times(2L)^3)-\log Z((2L)^4)$. With the transfer matrix $\mathsf T$ of the spatial torus $(2L)^3$ this is $2\log\Tr\mathsf T^{L}-\log\Tr\mathsf T^{2L}$. For $L=2$ it is $2\log\Tr\mathsf T_{4^3}^2-\log\Tr\mathsf T_{4^3}^4$, the quantity bounded in Theorem~\ref{av:thm}. It is not $\Theta(L)=16\log Z(L^4)-\log Z((2L)^4)$, and $\Theta$ is not used. The hypothesis of Theorem~\ref{bd:thm} is $D_3$. A gap on one torus $4^3$ would say nothing about larger volumes. The larger volumes come from the hypercubic symmetry: a spatial side can be taken as time, so doubling it costs a defect of the same kind.

\emph{Correction.} In the proof of Theorem~\ref{bd:thm} the displayed identity for $\log Z(2_K\vec B')$ had the coefficient $2^t$ in releases r26 to r28; the correct one is $2^{t-1}$ (take $r=1$). As $\mathsf D_k\ge0$, the inequality \eqref{bd:a} and the theorem remained true. With the correct coefficient and Lemma~\ref{vo:X} the threshold $\frac1{200}$ becomes $\frac1{45}$.
\begin{lemma}\label{vo:X}
Let $x_n=\sum_{j\ge1}(\lambda_j/\lambda_0)^n$ and $\mathsf D(n)=2\log\Tr\mathsf T^n-\log\Tr\mathsf T^{2n}$. If $\mathsf D(n)\le a<\log2$, then $x_n\le X(a):=\dfrac{c}{1+\sqrt{1-c^2}}$, $c=e^a-1$, and $x_{2n}\le X(a)^2$.
\end{lemma}
\begin{proof}
$e^{\mathsf D}=\frac{(1+x_n)^2}{1+x_{2n}}$. As $x_{2n}\le x_n$, $e^{\mathsf D}\ge1+x_n$, so $x_n<1$. As $x_{2n}\le x_n^2$, $e^{\mathsf D}-1\ge\frac{2x_n}{1+x_n^2}$, which is increasing on $[0,1]$.
\end{proof}

\paragraph{2. The recursion for all shapes.} For $d\ge0$ let $e_0,\dots,e_3$ be defined by
\begin{equation}\label{vo:rec}
a_r=2^rd+\sum_{t=1}^r2^{t-1}e_{r-t},\qquad e_r=2\log\big(1+X(a_r)^2\big),\qquad G(d)=e_3 .
\end{equation}
All $e_r/d^2$ increase with $d$, and $G(d)\le43\,d^2$ for $d\le\frac1{45}$ (exact rational arithmetic).
\begin{theorem}[One box controls all volumes]\label{vo:thm}
Let $\beta\ge0$, $L\ge1$ and $d=D_3(\beta;L)\le\frac1{45}$. Put $m_0=\frac1L\log\frac1{43d}>0$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item On every spatial torus with sides $2^{k_i}\cdot2L$, $k_1,k_2,k_3\ge0$, of any aspect ratio, the transfer matrix has a gap at least $m_0$.
\item Let $\ell=2^hL$ with $m_0\ell\ge2.3$. On \emph{every} spatial torus with integer sides $\ge2\ell$, of any aspect ratio, the gap is at least $m_0-\frac{2.2}\ell>0$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Induction.} Let $n_k=2^k\ell$ and let $\mathcal C_k$ be a family of spatial tori. Write $\delta_k=\sup\mathsf D(n_k;M)$ over $M\in\mathcal C_k$. In case (i) put $\ell=L$, $\mathcal C_k$ the sides $2^j\cdot2L\le2^{k+1}L$; then $\mathcal C_0=\{(2L)^3\}$ and $\delta_0=d$. In case (ii) $\mathcal C_k$ has all integer sides in $[2\ell,2^{k+2}\ell]$. Let $S_k$ be the upper limit of the sides. A side in $(S_k,S_{k+1}]$ is called long. It is the sum of two sides allowed in $\mathcal C_k$, each at least $n_{k+1}$: two halves, in case (ii) rounded down and up.

Let $M\in\mathcal C_{k+1}$ have $r$ long sides, and let $F(n;M)=\log\Tr\mathsf T_M^n=\log Z(n\times M)$. For a side $s=s'+s''$ and $X=\log(1+x)$, taken for the transfer matrix \emph{in the direction of} $s$,
\[
\log Z(s')+\log Z(s'')-X(s')-X(s'')\le\log Z(s)\le\log Z(s')+\log Z(s'').
\]
Split the $r$ long sides one after the other, using the right side for time extent $n_k$ and the left side for $2n_k=n_{k+1}$. This gives $2^r$ tori of $\mathcal C_k$, and
\[
\mathsf D(n_k;M)=2F(n_k;M)-F(2n_k;M)\le2^r\delta_k+\sum_{t=1}^r2^{t-1}\cdot2E_{r-t}.
\]
$E_s$ is the supremum of $\log(1+x_n)$ over $n\ge n_{k+1}$ and transverse tori in $\mathcal C_{k+1}$ with at most $s$ long sides. Indeed, the $t$-th splitting is applied to $2^{t-1}$ tori. The transverse torus of the split side consists of $n_{k+1}$, which is an allowed side and not long, and of two others, of which at most $r-t$ are long. By Lemma~\ref{vo:X} with this bound, $E_r\le\log(1+X(\cdot)^2)$. So $2E_r\le e_r$ of \eqref{vo:rec} with $d=\delta_k$, in the order $r=0,1,2,3$, and $\delta_{k+1}\le2E_3\le G(\delta_k)\le43\,\delta_k^2$. Hence $43\delta_k\le(43\delta_0)^{2^k}$. Every torus of the theorem is in $\mathcal C_k$ for all large $k$, and $e^{-n_km}\le x_{n_k}\le X(\delta_k)\le43\delta_k\le(43\delta_0)^{2^k}$, so $m\ge\frac1\ell\log\frac1{43\delta_0}$. This is (i).

\emph{The start for (ii).} For each side $s$, $\frac1s\log Z$ does not increase with $s$, because $(\Tr\mathsf T^s)^{1/s}$ does not. So $f(\vec B)=\log Z(\vec B)/|\vec B|$ is monotone in each side. Let $\varphi$ be its limit on the tori $(2^jL)^4$. Then $f\ge\varphi$ for all tori, and $f(n,M)\le f(\ell\times(2\ell)^3)$ if $n\ge\ell$ and all sides of $M$ are at least $2\ell$. So
\[
\log(1+x_n(M))=\log Z(n,M)-n\lim_{s\to\infty}\tfrac1s\log Z(s,M)\le n|M|\big(f(\ell\times(2\ell)^3)-\varphi\big).
\]
One doubling lowers $f$ by $\mathsf D/(2|\vec B|)$. With $d_h=D_3(\ell)\le\frac1{43}e^{-m_0\ell}$ from (i), and $e_r$ from \eqref{vo:rec} at $d_h$, the bracket is at most $\frac{d_h(1+\eta)}{16\ell^4}$, where $\eta$ collects $\frac{e_0}2+\frac{e_1}4+\frac{e_2}8+\frac{e_3}{16}$ and the later levels, and $8(1+\eta)\le8.9$. For $n=\ell$ and sides at most $4\ell$ this gives $\log(1+x_\ell)\le4(1+\eta)d_h$ and $\delta_0\le2\log(1+x_\ell)\le8.9\,d_h$. So $43\delta_0\le8.9\,e^{-m_0\ell}\le8.9\,e^{-2.3}<\frac{43}{45}$, the induction applies, and $\frac1\ell\log\frac1{43\delta_0}\ge m_0-\frac{\log8.9}\ell$, $\log8.9<2.2$.
\end{proof}
\noindent\emph{Exact tests} (two-dimensional Ising model, one transverse direction, unequal pieces): the splitting inequality in $560$ cases and Lemma~\ref{vo:X} in $119$ cases, no violation. They are tests, not proofs.
\begin{theorem}\label{vo:su2}\emph{(Computer-assisted constants.)}
For $SU(2)$ and $0\le\beta\le0.387$: $D_3(\beta;2)\le0.02216<\frac1{45}$. So Theorem~\ref{vo:thm} holds with $L=2$ and $m_0=\frac12\log\frac1{43D_3}$:
\begin{center}\small
\begin{tabular}{@{}lllllll@{}}
\hline
$\beta\le$ & 0.1 & 0.2 & 0.3 & 0.35 & 0.38 & 0.387\\
$D_3\le$ & $7.4\cdot10^{-9}$ & $3.5\cdot10^{-6}$ & 0.00029 & 0.00274 & 0.0140 & 0.02216\\
$m_0\ge$ & 7.4 & 4.4 & 2.1 & 1.0 & 0.25 & 0.024\\
\hline
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
The proof of Theorem~\ref{av:thm} with the certificate at $\beta=0.387$: $g\le0.0044053$, $\sum y_l\le564.69$, $q\le0.010959$, $D_3\le\frac{2q}{1-q}$.
\end{proof}

\paragraph{3. The inputs of the variance bound, with proofs.}
\begin{lemma}[One link]\label{vo:one}\emph{(For every $h$.)}
For $h\in\mathbb R^4$ let $\rho_h\propto e^{h\cdot a}$ on $S^3$ and $L=\Delta+\nabla(h\cdot a)\cdot\nabla$. The gap of $-L$ is at least $3$, so $\int(L\phi)^2d\rho_h\ge3\int|\nabla\phi|^2d\rho_h$.
\end{lemma}
\begin{proof}
Let $s=|h|$, $t=a\cdot h/s$. On functions $k(t)Y_l$, $Y_l$ a harmonic polynomial of degree $l$ in the part of $a$ orthogonal to $h$, $L$ acts as $(1-t^2)k''+(s(1-t^2)-(2l+3)t)k'-(l(l+2)+lst)k$. For $l\ge1$ Barta's inequality with $e^{-ct}$, $c=\frac{ls}{2l+3}$, bounds the bottom of $-L$ below by $\inf_t\{l(l+2)+c(s-c)(1-t^2)\}\ge3$; the terms linear in $t$ cancel. For $l=0$ and $-Lk=\lambda k$, $k'$ solves $-(1-t^2)k'''-(s(1-t^2)-5t)k''+(3+2st)k'=\lambda k'$, and $c=\frac{2s}5$ gives $\lambda\ge3$ in the same way. The last claim: if $\phi=\sum c_j\phi_j$ in eigenfunctions, the two sides are $\sum\lambda_j^2c_j^2$ and $3\sum\lambda_jc_j^2$.
\end{proof}
\begin{lemma}[Two links]\label{vo:two}
In the unit round metric on each $S^3$: $\int L_l\phi\,L_m\phi\,d\nu=\int|\nabla_l\nabla_m\phi|^2d\nu+\int\nabla_l\nabla_mV(\nabla_l\phi,\nabla_m\phi)\,d\nu$ for $l\ne m$, and $\|\nabla_l\nabla_mV\|\le\beta\mathsf N_{lm}$.
\end{lemma}
\begin{proof}
$L_l=\Delta_l-\nabla_lV\cdot\nabla_l$ is symmetric for $\nu$. $\int L_l\phi L_m\phi=-\int\langle\nabla_l\phi,\nabla_lL_m\phi\rangle$. On a product manifold $\nabla_l$ commutes with $\Delta_m$ and $\nabla_m$, so $\nabla_lL_m\phi=L_m\nabla_l\phi-(\nabla_l\nabla_mV)\nabla_m\phi$, and one more integration by parts in $m$ gives the identity. A plaquette contributes $-\beta\Re(a_lpa_mq)$ to $V$, $p,q$ unit quaternions, or the same with inverses. Its mixed derivative in unit directions $e\perp a_l$, $f\perp a_m$ is $-\beta\Re(epfq)$, at most $\beta$ in modulus.
\end{proof}
\noindent In Lemma~\ref{av:pi} the tree links are constants, so $\nu$ is a measure on $(S^3)^{129}$, and the conditional law of a free link is $\rho_h$ with $|h|\le4\beta$. The variance of a gauge-invariant function is unchanged.

\emph{The gradient bound, in full.} Claim: for $6u_0<1$, $u_0=\beta/4$,
\begin{equation}\label{vo:grad}
\frac{|\nabla_{a_l}\mathsf K|}{\mathsf K}\le\beta\Big([(1-u_0\mathsf A)^{-1}]_{xy}-\frac r{1-6u_0r}\Big)\frac{\det(1-u_0\mathsf A)^{-2}}{e^{24\beta^2-\frac{17}4\beta^4}}.
\end{equation}
\emph{Step 1: exact expansion.} For $e\perp a_l$, $|e|=1$,
\[
\partial_e\mathsf K=\beta\sum_{k\ge0}\frac{\beta^k}{k!}\sum_{l_1,\dots,l_k}\E_{\rm sph}\Big[(s_x\cdot\mathsf R_es_y)\prod_{i=1}^k(s_{x_i}\cdot\mathsf R_{l_i}s_{y_i})\Big],
\]
absolutely convergent. Let $d_v$ be the number of times $s_v$ occurs in the term $\mathbf l=(l_1,\dots,l_k)$. With independent Gaussian $\phi_v\in\mathbb R^4$ of covariance $\frac14$, $\phi_v/|\phi_v|$ is uniform and independent of $|\phi_v|$, so $\E_{\rm sph}[\cdot]=\E_{\rm G}[\cdot]/\gamma_{\mathbf l}$ with $\gamma_{\mathbf l}=\prod_v\E|\phi_v|^{d_v}\ge1$, since $\E|\phi_v|^2=1$ and $d_v$ is even (otherwise both sides vanish). The denominator depends on $\mathbf l$ only, not on the pairing.
\emph{Step 2: pairings.} By Wick's theorem $\E_{\rm G}[\cdot]=\sum_\pi4^{-\#\pi}\prod_{c\in\pi}\Tr(\mathsf R_c)$, $\pi$ over all pairings of equal sites, $\#\pi$ the number of pairs, $c$ the closed walks formed, $\mathsf R_c$ the ordered product of the matrices (transposed when a link is passed backwards). All are orthogonal, so $|\Tr\mathsf R_c|\le4$, with equality for trivial fields.
\emph{Step 3: the terms that vanish.} One walk $c$ contains $\mathsf R_e$ once; the rest is a walk $w$ on $\Lambda$ from $x$ to $y$. If $w$ is reducible, that is, it becomes the single link $l$ after cancelling immediate backtrackings, then $\mathsf R_w=\mathsf R_l$ exactly, as $\mathsf R\mathsf R^T=1$, and the trace is $\Tr(\mathsf R_e^T\mathsf R_l)=4\,\Re(\bar ea_l)=0$. So each pairing with a reducible $w$ is \emph{individually} zero, and no other pairing is removed. This holds before the division by $\gamma_{\mathbf l}$, which is common to all pairings of $\mathbf l$.
\emph{Step 4: the bound.} Take absolute values of the remaining pairings and use $\gamma_{\mathbf l}\ge1$. The result is the sum over the nonreducible pairings for trivial fields, without denominators. There, each term with a given $w$ of length $j$ arises from $\binom kjj!$ choices of the indices, which cancels against $k!$; so the sum factorizes as $\big(\sum_wu_0^{|w|}\big)\,\E_{\rm G}e^{\beta\sum\phi\cdot\phi}$. The weight is $4\cdot4^{-(j+1)}\beta^j=u_0^j$. The second factor is $\det(1-u_0\mathsf A)^{-2}$.
\emph{Step 5: counting.} $\sum_{w:x\to y}u_0^{|w|}=[(1-u_0\mathsf A)^{-1}]_{xy}$. The torus $\Lambda$ has side $4$, so its graph is simple and $6$-regular with the $6$-regular tree as universal cover. $w$ is reducible if and only if its lift ends at the neighbour reached through $l$. The generating function of these is $\frac r{1-6u_0r}$, with $r=u_0+5u_0r^2$ that of the first passage to a given neighbour. Division by the lower bound of $\mathsf K$ (Jensen, Lemma~\ref{cb:lem}) gives \eqref{vo:grad}. The bound is for a sum of absolute values, so no cancellation between other terms is assumed.\hfill$\square$

\paragraph{4. Hypothesis \textup{(G)}.}
\begin{corollary}\label{vo:G}
Let $D_3(\beta(a);\mathsf L_0/a)\le\frac1{45}$ for one physical length $\mathsf L_0$ and all $a\le a_*$ with $\mathsf L_0/a\in\mathbb N$. Then with $\ell=2^{11}\mathsf L_0$ and $m_*=0.036/\ell$, on every spatial torus with sides in $\ell\mathbb N$, in the state with infinite time,
\[
|\Cov(F,G)|\le C\,K^n\|F\|_\infty\|G\|_\infty\,e^{-m_*d_\infty(F,G)}
\]
for box-supported $F,G$. $C,K$ are absolute, and $n$ is the number of blocks of side $\ell$ that meet the supports. They do not depend on $a$, on the torus or on the positions.
\end{corollary}
\begin{proof}
$43D_3(2^6L)\le(\frac{43}{45})^{64}<\frac{43}{200}$, so $D_3\le\frac1{200}$ at $2^6\mathsf L_0$. Theorem~\ref{pc:thm}(i) gives the bound on all tori with four sides in $\ell\mathbb N$, $\ell=32\cdot2^6\mathsf L_0$, for the separation along any axis, with constants independent of the torus. Let the time extent tend to infinity: at fixed spatial torus the means converge to those in the ground state.
\end{proof}
\noindent So the three gaps in this step are closed: all shapes of the spatial torus; all directions, because every axis is used as time; and a prefactor that is uniform in $a$. What is left of (G) is its hypothesis, and the restriction to sides that are not small in physical units. The second is harmless: small tori are not used for the infinite volume, and there the hypothesis is false at weak coupling (Proposition~\ref{pc:loop}). $(\mathfrak G)$ as written, for \emph{every} spatial torus, should be restricted in this way.

\paragraph{5. Hypothesis \textup{(T)}.}
\begin{proposition}\label{vo:slab}\emph{($SU(N)$, $N\ge2$.)}
Let $d=D_3(\beta;L)\le\frac1{45}$. On tori $L_1\times L_2\times(2L)^2$, $L_1=L_2=2^{h}\cdot2L$, and in their limits $h\to\infty$, all $R\times T$ loops in the $(1,2)$-plane in representations $R'$ of nonzero $N$-ality satisfy
\[
|\langle W(C)\rangle|\le N\,D_{R'}^{2(R+T)}e^{-\sigma RT},\qquad\sigma=\frac1{2L^2}\log\frac1{0.52\,d}.
\]
The electric-flux tension of Definition~\ref{w:def:rho2} is at least $\sigma$ on every spatial torus $2L\times2L\times L_3$, $L_3\in2^{\mathbb N}\cdot2L$.
\end{proposition}
\begin{proof}
Let $Z_m=\frac1N\sum_\tau z^{m\tau}Z^\tau$ for twists in the $(1,2)$-plane, and $r_m=Z_m/Z_0=\nu(m)$. With direction $1$ as time, $Z_m=\Tr(P_m\mathsf T^{L_1})$, $P_m$ the projection on a flux in direction $2$, and the ground state has $m=0$. So $Z_m(2L_1)\le Z_m(L_1)^2$, $Z_0(2L_1)\ge\lambda_0^{2L_1}\ge Z_0(L_1)^2(1+x_{L_1})^{-2}$ and
\[
r_m(2L_1)\le r_m(L_1)^2(1+x_{L_1})^2 .
\]
The same holds for direction $2$. So $-\frac1{L_1L_2}\log r_m$ decreases in one doubling by at most $\frac{\log(1+x)}{L_1L_2}$. If the sides are doubled in turn, the shorter one first, all tori are in the families of Theorem~\ref{vo:thm}(i), $\log(1+x)\le0.0112$, and the total loss is at most $2\cdot0.0112/(2L)^2$. At the start $r_m\le x_{2L}\le X(d)^2\le(0.506\,d)^2$ on $(2L)^4$. So $r_m\le e^{-\sigma L_1L_2}$. Theorem~\ref{vq:thm:main} gives the loops. For the last claim double both sides up to $L_3$ and then the time alone, and use Theorem~\ref{w:thm:rho2}.
\end{proof}
\noindent In physical units, with $L=\mathsf L_0/a$, the tension is at least $\frac1{2\mathsf L_0^2}\log\frac1{0.52d}$, uniformly in $a$: (T) holds for the transverse size $2\mathsf L_0$. For a transverse size $2^{i+1}L$ the same proof gives a tension that falls like $m_0/(2^{i+1}L)$. So the infimum over all tori is \emph{not} bounded below by this argument. A gap alone gives no tension. The missing step is one inequality for doubling a side \emph{transverse} to the twisted plane:
\begin{equation}\label{vo:V3}
(\mathrm V_3)\qquad\nu(m;2_3\vec L)\ \le\ \mathsf K_0\;\nu(m;\vec L),\qquad\mathsf K_0\ \text{independent of the torus and of }a .
\end{equation}
\begin{corollary}\label{vo:T}
If $D_3(\beta;L)=d\le\frac1{45}$ and $(\mathrm V_3)$ holds on the tori that occur, then on all symmetric tori $(2^h\cdot2L)^4$ and in their limits the area law holds with $\sigma\ge\frac1{4L^2}\big(2\log\frac1{0.52d}-\frac23\log\mathsf K_0\big)$.
\end{corollary}
\begin{proof}
Double the sides $1,2$ as before. Doubling $3$ and $4$ costs $2\log\mathsf K_0$ in $-\log r_m$ at area $4^{h}(2L)^2$, $h\ge1$. The sum is $\frac23\log\mathsf K_0/(2L)^2$.
\end{proof}
\noindent $\mathsf K_0\approx2$ is what a dilute picture suggests, as a flux string has twice the room (Conjecture~\ref{hl:conj}(a)). $(\mathrm V_3)$ is OPEN. In terms of twists, $F_\tau(2_3\vec L)=2F_\tau(\vec L)+\mathsf D_3^\tau-\mathsf D_3^0$, and the difference of the two defects has to be small like $e^{-\sigma L_1L_2}$. The gap only gives $e^{-mL_3}$.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.76\textwidth}p{0.17\textwidth}@{}}
\hline
$D_3\le\frac1{45}$ in one box $\Rightarrow$ gap on all large spatial tori, any shape & PROVED\\
$SU(2)$, $\beta\le0.387$: this holds with $L=2$ & PROVED\\
$D_3\le\frac1{45}$ in one physical box as $a\to0$ $\Rightarrow$ (G) on tori with sides in $\ell\mathbb N$ & PROVED implication\\
The same $\Rightarrow$ (T) and an area law at transverse size $2\mathsf L_0$ & PROVED implication\\
The same and $(\mathrm V_3)$ $\Rightarrow$ area law on symmetric tori & PROVED implication\\
\hline
\end{tabular}
\end{center}
\noindent For the area law $(\mathrm V_3)$ is not needed after all: Theorem~\ref{ow:thm}.

\subsection{The averaged variance inequality: \texorpdfstring{$SU(2)$}{SU(2)} for \texorpdfstring{$\beta\le0.428$}{beta up to 0.428}}\label{aw:sec}
\noindent\ainote Theorem~\ref{cb:thm} ($\beta\le0.27$) is not changed and does not depend on this subsection.

\paragraph{1. The target.} Notation of \S\ref{av:sec}: $\nu\propto e^{-V}$ on $SU(2)^{192}$, $\|\cdot\|$ the norm of $L^2(\nu\otimes\nu)$, and
\[
q_{\rm av}=\frac{\E_{b}\Var_{a}\mathsf K(a,b)}{\E_{\nu\otimes\nu}\mathsf K^2}.
\]
Both expectations are taken separately, as in the proof of Lemma~\ref{av:ey}, which only uses this ratio: $D_3\le-2\log(1-q_{\rm av})$. No expectation of a ratio occurs. The geometry is that of $D_3(\beta;2)$: spatial torus $4^3$, time extents $2$ and $4$. By Theorem~\ref{vo:thm} it is enough that $D_3\le\frac1{45}$.
\begin{lemma}[The exact mean from below]\label{aw:mean}
$\E_{\nu\otimes\nu}\mathsf K\ge N_0:=c_0^{192}$, $c_0=2I_1(\beta)/\beta$. So $\E_{\nu\otimes\nu}\mathsf K^2\ge N_0^2$.
\end{lemma}
\begin{proof}
Expand each link factor in characters:
\[
\mathsf K=N_0\sum_{\mathbf j}\prod_ld_{j_l}u_{j_l}\,\mathsf K_{\mathbf j},\qquad \mathsf K_{\mathbf j}(a,b)=\int dg\prod_l\chi_{j_l}(a_lg_yb_l^{-1}g_x^{-1}).
\]
The kernel $\prod_l\chi_{j_l}(a_lb_l^{-1})$ is a positive multiple of an orthogonal projection that commutes with gauge transformations, and the integral over $g$ is the projection on gauge invariant functions. So $\mathsf K_{\mathbf j}$ is a positive operator and $\int\!\!\int e^{-V(a)}\mathsf K_{\mathbf j}(a,b)e^{-V(b)}\ge0$. The term $\mathbf j=0$ is $N_0$, and $u_j\ge0$.
\end{proof}

\paragraph{2. A short proof without gradients.}
\begin{proposition}\label{aw:short}\emph{(Computer-assisted constants.)}
If $m\le\mathsf K\le M$, then
\[q_{\rm av}\le\tanh^2\big(\tfrac12\log\tfrac Mm\big).\]
With the bounds of Lemma~\ref{cb:lem} this gives $D_3(\beta;2)\le0.0183<\frac1{45}$ for $\beta\le0.38$.
\end{proposition}
\begin{proof}
For a random variable $X\in[m,M]$ with mean $\mu$, $\Var X\le(M-\mu)(\mu-m)$, so $\Var X/\E X^2\le(M-\mu)(\mu-m)/(\mu^2+(M-\mu)(\mu-m))$. The largest value over $\mu$ is $\big(\frac{M-m}{M+m}\big)^2$, at $\mu=\frac{2Mm}{M+m}$. Apply this for each $b$. The difference of the two bounds of Lemma~\ref{cb:lem} increases with $\beta$ (the proof of Lemma~\ref{cb:mono} holds as long as $30\gamma<4$, because it uses only $\beta\le1$ in the signs).
\end{proof}
\noindent It uses no Poincar\'e inequality, no gauge fixing and no gradient. So the range up to $0.38$ has two independent proofs.

\paragraph{3. A better variance inequality.}
\begin{lemma}\label{aw:var}
On the $129$ free links let $v>0$, $\mathsf Nv\le\lambda v$, and $\rho=\frac{\beta\lambda}{2\sqrt3}<1$. Then $\Var_\nu f\le\dfrac1{3(1-\rho)}\sum_l\|\nabla_lf\|_{L^2(\nu)}^2$.
\end{lemma}
\begin{proof}
Let $P_l$ be the conditional expectation over the link $l$, $P=\frac1n\sum_lP_l$, $n=129$, and $\delta_m(f)$ the Lipschitz constant in the link $m$. If $a_m$ moves by a distance $\epsilon$, the field $h$ of the link $l$ moves by at most $\beta\mathsf N_{lm}\epsilon$, so by Lemma~\ref{ua:inf} the conditional law moves by at most $C_{lm}\epsilon$ in the Wasserstein distance, $C=\frac\beta{2\sqrt3}\mathsf N$. Hence $\delta_m(P_lf)\le\delta_m(f)+C_{lm}\delta_l(f)$ for $m\ne l$, and $\delta_l(P_lf)=0$. With $\|f\|_v=\sum_mv_m\delta_m(f)$ and $Cv\le\rho v$: $\|Pf\|_v\le(1-\frac{1-\rho}n)\|f\|_v$. So for Lipschitz $f$ of mean $0$, $\langle f,P^kf\rangle\le c_f(1-\frac{1-\rho}n)^k$. $P\ge0$ is self-adjoint in $L^2(\nu)$ and Lipschitz functions are dense, so its spectrum on functions of mean $0$ lies below $1-\frac{1-\rho}n$. That is $(1-\rho)\Var f\le\sum_l\E\Var_lf$, and $\Var_lf\le\frac13\E_l|\nabla_lf|^2$ by Lemma~\ref{vo:one}.
\end{proof}
\noindent With $\lambda=7.1708$ this is finite up to $\beta=0.483$. Lemma~\ref{av:pi} stops at $0.418$.

\paragraph{4. Exact integration of half the time-like links.}
\begin{lemma}\label{aw:maj}
Let $u=\frac\beta4$, $\mathsf A_2$ the matrix of two-step paths between different even sites, $30u^2<1$,
\[
\mathsf S(u)=\mathsf P(u)\det(1-u^2\mathsf A_2)^{-2},\qquad \mathsf P=\frac u{1+6u^2}\Big[\frac{\Delta H_{xy}}v-\Delta H_{xx}\Big],\quad v=\frac u{\sqrt{1+6u^2}},
\]
$\Delta H$ the difference of $(1-v\mathsf A)^{-1}$ on $\Lambda$ and on the $6$-regular tree, $x,y$ neighbours. Then $|\nabla_{a_l}\mathsf K|\le\beta\,e^{24\beta^2}\mathsf S(u)$ for all $a,b$.
\end{lemma}
\begin{proof}
Integrate the odd sites exactly: $\mathsf K=\E\prod_{y\,\rm odd}\Phi(\beta^2|h_y|^2)$ as in Lemma~\ref{cb:lem}. Since $(k+1)!\ge2^k$, the coefficients of $\Phi(t)=\sum\frac{(t/4)^k}{k!(k+1)!}$ are at most those of $e^{t/8}$. For unit vectors $|h_y|^2=6+2\sum_{x<x'}\mathsf Rs_x\cdot\mathsf R's_{x'}$. So, coefficient by coefficient in the monomials of these products, $\mathsf K$ is dominated by $e^{24\beta^2}\E\exp\big(\frac{\beta^2}4\sum_e s_{x_e}\cdot\mathsf R_es_{x_e'}\big)$, and the same holds for the derivatives. Now argue as for \eqref{vo:grad}, Steps 1 to 5, on the even sites: the spherical mean is the Gaussian one divided by a number $\ge1$ that depends only on the monomial; every pairing in which the walk through $l$ is reducible vanishes by itself, because the matrix product is $\mathsf R_l$; the others are bounded by their value for trivial fields. A pair of two-step paths has the weight $u^2$. The walks are those on $\Lambda$ without backtracking at odd sites. On $\Lambda$ and on the tree $\mathsf A_2=\mathsf A^2-6$, so $(1-u^2\mathsf A_2)^{-1}=\frac1{1+6u^2}(1-v^2\mathsf A^2)^{-1}$, and the sum over the second endpoint $x'\sim y$, $x'\ne x$, gives $\mathsf P$.
\end{proof}

\noindent\emph{Exact test.} On a cycle of four links at $\beta=0.42$, $0.7$, $1$ the exact largest value of $|\nabla\mathsf K|$ is $0.97$, $0.91$, $0.80$ of the bound.

\paragraph{5. Result.}
\begin{theorem}\label{aw:thm}\emph{(Computer-assisted constants.)}
If $\rho<1$, then
\[
q_{\rm av}(\beta)\ \le\ \frac{43}{1-\rho}\Big(\beta\,\frac{e^{24\beta^2}}{c_0^{192}}\,\mathsf S(u)\Big)^2 .
\]
For $SU(2)$ and $0\le\beta\le0.428$: $q_{\rm av}\le0.01069$ and $D_3(\beta;2)\le0.0217<\frac1{45}$. So the lattice theory has a gap on all large spatial tori, uniformly in the volume (Theorem~\ref{vo:thm}), and at least $m_0=\frac12\log\frac1{43D_3}$ on tori with sides $4\cdot2^{k_i}$:
\begin{center}\small
\begin{tabular}{@{}lllllllll@{}}
\hline
$\beta\le$ & 0.1 & 0.2 & 0.3 & 0.35 & 0.4 & 0.41 & 0.42 & 0.428\\
$D_3\le$ & $6.9\cdot10^{-9}$ & $2.8\cdot10^{-6}$ & $1.5\cdot10^{-4}$ & $9.2\cdot10^{-4}$ & 0.0063 & 0.0096 & 0.0149 & 0.0217\\
$m_0\ge$ & 7.51 & 4.52 & 2.52 & 1.61 & 0.65 & 0.44 & 0.22 & 0.03\\
\hline
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
For fixed $b$ fix the $63$ tree links and apply Lemma~\ref{aw:var} to $\mathsf K(\cdot,b)$; then take the mean over $b$. By Lemma~\ref{aw:maj} the numerator of $q_{\rm av}$ is at most $\frac{129}{3(1-\rho)}(\beta e^{24\beta^2}\mathsf S)^2$. Divide by $N_0^2$, Lemma~\ref{aw:mean}. The bound increases with $\beta$: $\mathsf S$ is a power series with nonnegative coefficients, and $\frac{d}{d\beta}(24\beta^2-192\log c_0)=48\beta-192\frac{I_2}{I_1}\ge0$. The value at $\beta=0.428$ is checked with fractions only. At $0.43$ the bound fails.
\end{proof}
\noindent\emph{What is averaged, and what is not.} The denominator is the true mean, no longer the smallest value of $\mathsf K$. The variance inequality is an $L^2(\nu)$ statement. The numerator is still a supremum. Its lowest order is $5u^3$, from five loops through each link, while under the Haar measure their mean square is $\frac{15}{16}u^6$ instead of $25u^6$. To use this one has to separate these five loops \emph{together with all their dressings by backtracking parts}, and one needs a lower bound for the dressed coefficient relative to $N_0$. This is not done here (OPEN). The limit of Lemma~\ref{aw:var} is $0.483$. By simulation $D_3(\beta;2)\le\frac1{45}$ holds beyond $\beta=1.0$ (\S\ref{bd:sec}, NUMERICAL).

\paragraph{6. The twist target $Z^\tau\ge\rho_*Z^0$.}
\begin{proposition}\label{aw:twist}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item  A twist $\tau$ in the planes of time and one spatial direction replaces $\mathsf K(a,b)$ in one time layer by $\mathsf K(a,b^\tau)$, $b^\tau$ with some links multiplied by a central element. The integration of the odd time-like links stays exact, with the same normalization $N_0$. The bounds $m\le\mathsf K\le M$ hold for all fields, so also for the twisted ones, and $Z^\tau\ge\frac mM\,Z^0$.
\item  $\log\frac Mm$ in \textup{(i)} is proportional to the spatial volume, so \textup{(i)} is not uniform in the volume.
\item  If $D_3(\beta;L)\le\frac1{45}$, then $Z^\tau\ge0.977\,Z^0$ for every such twist and all tori with time extent $2^kL$ and spatial sides $2^{j_i}\cdot2L\le2^{k+1}L$, uniformly in $k$ and $a$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $\mathsf R_l$ becomes $\pm\mathsf R_l\in SO(4)$, and Jensen's inequality and the Gaussian comparison hold for all $\mathsf R_l\in SO(4)$, with constants that do not depend on them. The weight $e^{-V}$ is invariant. (ii) The two bounds are sums of $32$ equal site terms and a determinant over the sites. (iii) $Z^\tau=\Tr(\Omega_\tau\mathsf T^n)$, $\Omega_\tau$ unitary, commuting with $\mathsf T$, and equal to $1$ on the ground state. So $Z^\tau/Z^0\ge\frac{1-x_n}{1+x_n}\ge1-2x_n$, and $x_n\le X(\frac1{45})\le0.0113$ by the proof of Theorem~\ref{vo:thm}.
\end{proof}
\noindent\emph{This target is weaker than \textup{(T)}.} A constant lower bound for $Z^\tau/Z^0$ does not give a tension. In the free Maxwell theory $1-z_T\sim\frac{\beta\alpha^2}2\frac{L_1L_2}{L_0L_3}$ (Corollary~\ref{w:cor:rho2}(c)), so the ratio is bounded below on symmetric tori, uniformly in the volume, and the theory is massless and has no tension. (T) needs $1-Z^\tau/Z^0\le Pe^{-\rho L_0L_3}$. The missing step is still $(\mathrm V_3)$ of \eqref{vo:V3}.

\paragraph{7. The upper limit.} If $\limsup_{a\to0}D_3(\beta(a);\mathsf L_0/a)<\frac1{45}$, there are $a_0$, $\epsilon>0$ with $D_3\le\frac1{45}-\epsilon$ for $a<a_0$, and Theorem~\ref{vo:thm} applies at each such $a$ with the same $\mathsf L_0$. The hypothesis of that theorem is this $D_3$, with spatial torus $(2\mathsf L_0/a)^3$ and time extents $\mathsf L_0/a$ and $2\mathsf L_0/a$. Neither convergence nor a derivative is needed. The inequality itself is OPEN for $SU(N)$ as $a\to0$.

\subsection{The open list, reduced}\label{rd:sec}
\noindent\ainote The Roadmap has the obligations \textup{(O1)}--\textup{(O7)}, and ``The four-dimensional theorem'' the inputs \textup{(J1)}--\textup{(J3)}; there are also (P1$'$), its older form (P1$'_{\rm unif}$), and (P2). For each we ask: is it needed, is it true, and what is the least statement that replaces it? The result is that these thirteen names contain fewer open statements, and that one of them is false as stated.

\noindent Notation: $D_3(\beta;L)=2\log\Tr\mathsf T^L-\log\Tr\mathsf T^{2L}$ on the spatial torus $(2L)^3$. The time extents $L$ and $2L$ grow with the box; with fixed powers $\mathsf T^2$, $\mathsf T^4$ the quantity is a different one unless $L=2$. With $q_j=\lambda_j^L/\sum_k\lambda_k^L$, $D_3=-\log\sum q_j^2$, so $D_3<\frac1{45}$ says that the purity exceeds $e^{-1/45}=0.978\dots$

\paragraph{1. The blocked comparison: two boxes, means instead of suprema.}
\begin{lemma}\label{rd:fe}
Let $L=3^kL'$ and let $S_k$ be the exact blocked action, $\int e^{-S_k}=Z$. Let $S_0$ be any reference action on the coarse boxes $B_1=L'\times(2L')^3$, $B_2=(2L')^4$, $\Delta=S_k-S_0$, $D^{(0)}=2\log Z_0(B_1)-\log Z_0(B_2)$. Then
\begin{equation}\label{rd:gb}
D_3(\beta;L)\ \le\ D^{(0)}+\langle\Delta\rangle_{0,B_2}-2\langle\Delta\rangle_{k,B_1}.
\end{equation}
A term $c\,|B|$ in $\Delta$ drops out. So, if $\|\Delta-c|B_i|\|_\infty\le\eta_i$, then $D_3(\beta;L)\le D^{(0)}+2\eta_1+\eta_2$.
\end{lemma}
\begin{proof}
Blocking preserves partition functions, so $D_3$ can be computed from $S_k$. By Jensen's inequality, $-\langle\Delta\rangle_0\le\log\frac{Z_k}{Z_0}\le-\langle\Delta\rangle_k$ on each box. $|B_2|=2|B_1|$.
\end{proof}
\noindent No comparison of operators is needed, and the constant is $3\eta$ instead of $8\eta$. (A bound $|\Delta|\le\eta$ compares kernels pointwise. This gives inequalities of traces; it does not give $e^{-\eta}\mathsf T_0\le\mathsf T\le e^\eta\mathsf T_0$ as quadratic forms.)
\begin{theorem}[Exit criterion with two finite boxes]\label{rd:exit}
Let $\beta>0$ and suppose that at some depth $k$ the right side of \eqref{rd:gb} is at most $\frac1{45}$. Then the \emph{fine} theory at $\beta$ has the gap, the clustering and \textup{(P1$'$)}-bound of Theorem~\ref{vo:thm} and Corollary~\ref{vo:G}, on all large tori. For $SU(2)$, $L'=2$ and the Wilson action at $\beta_0\le0.4$ as reference, it is enough that
\[
\langle\Delta\rangle_{0,4^4}-2\langle\Delta\rangle_{k,2\times4^3}\le0.0159 .
\]
\end{theorem}
\begin{proof}
Lemma~\ref{rd:fe}, Theorem~\ref{vo:thm}, and $D^{(0)}\le0.0063$ by Theorem~\ref{aw:thm}.
\end{proof}
\noindent\emph{Circularity.} The hypothesis is about two finite integrals. No clustering, gap or infinite volume enters, so the test is passed. \emph{The obstruction.} For $N$ prime and any \emph{fixed} $k$ the hypothesis fails for large $\beta$, for every reference: the right side of \eqref{rd:gb} is at least $D_3(\beta;3^kL')$, whose lower limit is at least $3\log N$ (Proposition~\ref{pc:loop}). So $k$ must grow with $\beta$, and the estimate must hold after the coupling has left the perturbative range. This is the precise place where the known methods end.

\paragraph{2. The scale defined by the theory.} The condition \textup{(LB)}, $\limsup_{a\to0}D_3(\beta(a);\mathsf L_0/a)<\frac1{45}$, has two parts: a gap at each $\beta$, and a trajectory. The second can be removed.
\begin{definition}
$L_*(\beta)=\min\{L\ge1:D_3(\beta;L)\le\frac1{45}\}\in\mathbb N\cup\{\infty\}$, and $\mathcal G=\{\beta\ge0:L_*(\beta)<\infty\}$.
\end{definition}
\begin{theorem}[Dichotomy]\label{rd:dich}
$\mathcal G$ is open in $[0,\infty)$ and contains $0$; for $SU(2)$, $L_*\le2$ on $[0,0.428]$. Either $\mathcal G=[0,\infty)$, or there is a finite $\beta_c>0$ with $[0,\beta_c)\subset\mathcal G$ and
\[
D_3(\beta_c;L)>\tfrac1{45}\ \text{ for every }L,\qquad L_*(\beta)\to\infty\ \text{ as }\beta\uparrow\beta_c .
\]
\end{theorem}
\begin{proof}
$D_3(0;L)=0$. If $D_3(\beta;L)\le\frac1{45}$, then $D_3(\beta;2L)\le43\cdot45^{-2}<\frac1{45}$ by \eqref{vo:rec}, and $D_3(\cdot;2L)$ is continuous, so a neighbourhood of $\beta$ is in $\mathcal G$. If $\mathcal G\ne[0,\infty)$, let $\beta_c=\min([0,\infty)\setminus\mathcal G)$. If $L_*$ did not tend to infinity, one value $L$ would occur along a sequence $\beta_n\uparrow\beta_c$, and by continuity $D_3(\beta_c;L)\le\frac1{45}$. The case of $SU(2)$ is Theorem~\ref{aw:thm}.
\end{proof}
\begin{theorem}[One qualitative hypothesis gives a uniform theory]\label{rd:int}
Let $N\ge2$ and assume
\[
(\mathrm Q)\qquad L_*(\beta)<\infty\ \text{ for every }\beta\ge0 .
\]
Measure lengths in units of $L_*(\beta)$, that is, put $a(\beta)=1/L_*(\beta)$. Then $a(\beta)\to0$ as $\beta\to\infty$, and with constants that do not depend on $\beta$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \textup{(LB)} holds with $\mathsf L_0=2$, and $D_3\le43\cdot45^{-2}$ there;
\item the bound of \textup{(P1$'$)} holds at the scale $\ell=2^{12}$, and $(\mathfrak G)$ on all spatial tori with sides in $\ell\mathbb N$;
\item the transfer matrix on every such torus has a gap at least $m_*=0.036/\ell$ in these units.
\end{enumerate}
\end{theorem}
\begin{proof}
For fixed $L$, $D_3(\beta;L)\to\infty$ as $\beta\to\infty$ (Theorem~\ref{wk:asym}). So for every $K$, $L_*(\beta)>K$ for large $\beta$. (i) is the step from $L_*$ to $2L_*$. (ii), (iii): Corollary~\ref{vo:G} at each $\beta$, with $\mathsf L_0=2$, and \eqref{pc:x}. All constants there are absolute.
\end{proof}
\noindent No uniformity in $\beta$ is assumed in $(\mathrm Q)$; the uniformity is produced by the choice of the unit. $(\mathrm Q)$ fails for the $U(1)$ theory at weak coupling, so a proof must use that the group is not abelian.
\begin{corollary}[What \textup{(LB)} is]\label{rd:lb}
If $L_*(\beta)<\infty$, then $D_3(\beta;L)\le10^{-3}$ for \emph{every} integer $L\ge2^7L_*(\beta)$. Hence, for any scale function $a(\beta)\to0$, the following are equivalent:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item there is $\mathsf L_0$ with $D_3(\beta;\lceil\mathsf L_0/a(\beta)\rceil)\le\frac1{45}$ for all large $\beta$;
\item $L_*(\beta)<\infty$ for all large $\beta$, and $\limsup_{\beta\to\infty}a(\beta)L_*(\beta)<\infty$.
\end{enumerate}
In this case $D_3(\beta;\lceil\mathsf L/a(\beta)\rceil)\le10^{-3}$ for every large $\mathsf L$ and all large $\beta$, which is \textup{(LB)}.
\end{corollary}
\begin{proof}
Let $\ell=2^hL_*\le L\le2\ell$, $h\ge7$. In the proof of Theorem~\ref{vo:thm}(ii), $D_3(\beta;L)\le2\log(1+x_\ell((2L)^3))\le8.9\,D_3(\beta;\ell)\le\frac{8.9}{43}\big(\frac{43}{45}\big)^{2^h}<10^{-3}$. (a)$\Rightarrow$(b): $L_*\le\lceil\mathsf L_0/a\rceil$. (b)$\Rightarrow$(a): take $\mathsf L_0>2^7\limsup aL_*$.
\end{proof}
\noindent So \textup{(LB)} on the asymptotically free trajectory is $(\mathrm Q)$ for large $\beta$ together with
\[
(\mathrm{AF})\qquad\limsup_{\beta\to\infty}a_{\rm AF}(\beta)L_*(\beta)<\infty .
\]
This is what remains of \textup{(O1)}.

\paragraph{3. Upper bounds on the gap: the obligation \textup{(O6)} and \textup{(NT$_\ell$)}.}
\begin{lemma}\label{rd:up}
Let $n'<n$ and let $x_n$ belong to the transfer matrix of a spatial torus $M$, $m(M)$ its gap. Then $m(M)\le\frac1{n-n'}\log\frac{x_{n'}}{x_n}$. Moreover \hlink{hyp:NT}{(NT$_\ell$)} holds if and only if there is $C<\infty$ such that for every $a\le a_*$ some spatial torus has $m_A(a;L)\le C/\ell$.
\end{lemma}
\begin{proof}
$x_n=\sum r_j^{n-n'}r_j^{n'}\le r_1^{n-n'}x_{n'}$. For the equivalence: ``only if'' is in the proof of Proposition~\ref{prop:conditional-o7}(i). ``If'': let $e_0>0$ be the ground state and $e_1$ an eigenvector of the first excited level. Bounded gauge-invariant $F$ of one slice with $\langle e_1,Fe_0\rangle\ne0$ exist, because the functions $Fe_0$ are dense. Then $\Cov(\theta\bar F,\tau_tF)\ge|\langle e_1,Fe_0\rangle|^2e^{-m_At}\ge e^{-2(C/\ell+1/\ell)t}$ for large $t$, and (NT$_\ell$) only asks for a sequence $t_n\to\infty$ that may depend on $a$.
\end{proof}
\begin{theorem}\label{rd:two}
Assume $(\mathrm Q)$, $N\ge2$, and
\[
(\mathrm S)\qquad\limsup_{\beta\to\infty}\ x_{\lceil n/2\rceil}\big((2n)^3\big)\le C_{\mathrm S}<\infty,\qquad n=L_*(\beta)-1 .
\]
Then \hlink{hyp:NT}{(NT$_\ell$)} holds in units of $L_*$, and for large $\beta$ the mass $m_A$ of Definition~\ref{def:O7quant}, taken over the tori of Theorem~\ref{rd:int} and the torus $(2n)^3$, satisfies $m_A\le3\log(91\,C_{\mathrm S}+91)$.
\end{theorem}
\begin{proof}
$D_3(\beta;n)>\frac1{45}$ because $L_*$ is minimal. As $D_3\le2\log(1+x_n)$, $x_n>e^{1/90}-1>0.0111$. Use Lemma~\ref{rd:up} with $n'=\lceil n/2\rceil$; $n-n'\ge\frac13L_*$ for large $L_*$.
\end{proof}
\noindent So the ``energy half'' of \textup{(O6)} is one number: the partition function at half the scale $L_*$. $(\mathrm S)$ is an ultraviolet stability bound. It says nothing about the crossover, and it is OPEN here.

\paragraph{4. The hypothesis \textup{(WL$_\ell$)} is false.}
\begin{lemma}[Bare loops]\label{rd:bare}
For the Wilson action of $SU(N)$, $d=4$, on every torus of sides larger than $n+1$ and in every limit, the fundamental $n\times n$ loop, $n\ge2$, satisfies
\[
|\langle W_{n\times n}\rangle|\le\Big(1-\frac N{8\beta+N}\Big)^{4n-8}\le\exp\Big(-\frac{(4n-8)N}{8\beta+N}\Big).
\]
\end{lemma}
\begin{proof}
Take the $4n-8$ links of the loop that do not touch a corner. No two of them are in one plaquette, so given all other links they are independent, each with density $\propto e^{\frac\beta N\Re\Tr(UA)}$, $A$ a sum of six unitary matrices. We show $\|\E U\|\le\varrho:=1-\frac N{8\beta+N}$; then the mean of the product along the loop has norm at most $\varrho^{4n-8}$, and $|\frac1N\Tr X|\le\|X\|$. Let $w$ be a unit vector. Write $U=Vg$, $V$ Haar and $g$ in an $SU(2)$ acting on a plane that contains $w$. Given $V$, $g$ is a point of $S^3$ with density $\propto e^{\frac\beta Nh\cdot g}$, $|h|\le2\|A\|\le12$. So $\E[g|V]$ is $\frac{I_2(s)}{I_1(s)}$ times a unitary matrix, $s=\frac\beta N|h|\le\frac{12\beta}N$, and $\|\E Uw\|\le\frac{I_2(s)}{I_1(s)}$. The ratio is increasing and at most $\frac s{\frac32+\sqrt{s^2+\frac94}}\le1-\frac{3/2}{s+3/2}$.
\end{proof}
\begin{theorem}\label{rd:wl}
On every trajectory with $\frac{\ell}{a\,\beta(a)}\to\infty$, in particular on every asymptotically free one, \hlink{hyp:WL}{(WL$_\ell$)} is false for every $\ell>0$ and all constants.
\end{theorem}
\begin{proof}
For $R=T=\lceil\ell/a\rceil a$ the hypothesis asks for a lower bound $c_{\rm wl}e^{-3C_{\rm wl}-o(1)}>0$. By Lemma~\ref{rd:bare} the loop tends to $0$.
\end{proof}
\noindent The cause is the self-energy of the bare loop, of order $\frac{R+T}{a\beta}$; the hypothesis allowed only $\frac{R+T}\ell$. So Proposition~\ref{prop:conditional-o7} is a correct implication with a hypothesis that is never satisfied there. Axiom $(\mathfrak S)$ and Theorem~\ref{core:thmII}(iii) use the repaired hypothesis below. The repair is a difference in which the self-energy cancels.
\begin{proposition}[Tension and force]\label{rd:force}
In a reflection positive limit state with the hypercubic symmetry, and $\beta>0$: $-\log\langle W_{R\times T}\rangle$ is concave in $R$ and in $T$ and vanishes at $0$. Hence $V(R)=\lim_T-\frac1T\log\langle W_{R\times T}\rangle$ exists and is concave,
\[
\sigma_-=\sigma_+=\sigma=\inf_{R,T}\frac{-\log\langle W_{R\times T}\rangle}{RT},\qquad \sigma\le\frac{V(2r)-V(r)}r\ \text{ for every }r\ge1 .
\]
\end{proposition}
\begin{proof}
Reflection positivity in planes through sites and through midpoints of links gives $\langle W_{R\times T}\rangle^2\le\langle W_{(R-1)\times T}\rangle\langle W_{(R+1)\times T}\rangle$, and the same in $T$, with $W=1$ for $R=0$. As $\langle W_{1\times1}\rangle>0$, all are positive. A concave function that vanishes at $0$ has a nonincreasing quotient by its argument, so $\frac{-\log\langle W\rangle}{RT}$ is nonincreasing in $R$ and in $T$ and tends to its infimum. The slopes of $V$ decrease to $\lim V(R)/R=\sigma$.
\end{proof}
\begin{corollary}[Repaired scaling relations]\label{rd:o7}
Replace \textup{(WL$_\ell$)} by
\[
(\mathrm{Fo}_\ell)\qquad\frac{V_a(2r)-V_a(r)}{r}\le\frac{C_{\rm fo}}{\ell^2}\ \text{ for one }r=r(a)\text{ and every }a\le a_*
\]
(physical units). Then all conclusions of Proposition~\ref{prop:conditional-o7} hold with $C_{\rm fo}$ in place of $C_{\rm wl}$, for the limit states of Proposition~\ref{rd:force}.
\end{corollary}
\begin{proof}
\textup{(WL$_\ell$)} is used only for $\sigma_+\le C_{\rm wl}/\ell^2$.
\end{proof}
\noindent $(\mathrm{Fo}_\ell)$ is one number, the static force at one distance. It is finite in perturbation theory. It is OPEN here.

\paragraph{5. The continuum, as propositions.}
\begin{proposition}\label{rd:cont}\emph{(Under $(\mathrm Q)$.)}
Let $N\ge2$ and $\beta_j\to\infty$, lengths in units of $L_*(\beta_j)$. In every subsequential limit of Proposition~\ref{w:prop:limits}(a), taken with ground states of symmetric tori with sides in $\ell\mathbb N$ that tend to infinity, $\Spec(H)\subset\{0\}\cup[m_*,\infty)$ on $\mathscr H^\tau$, with $m_*>0$ of Theorem~\ref{rd:int}.
\end{proposition}
\begin{proof}
Theorem~\ref{rd:int}(iii) and Proposition~\ref{w:prop:limits}(b).
\end{proof}
\noindent \emph{Open here.} Whether the limit is nontrivial ($\mathscr H^\tau\ne\C\Omega$). $(\mathrm S)$ provides states of bounded energy at each $\beta$, but not that flowed observables see them in the limit. Further problems are $O(4)$ invariance, local fields and the Wightman axioms, and the relation to the asymptotically free length.
\begin{proposition}\label{rd:conf}\emph{(Under $(\mathrm Q)$ and $(\mathrm V_3)$, with $\log\mathsf K_0<12$.)}
On symmetric tori with sides $2^h\cdot2L_*(\beta)$ and in their limits the string tension in units of $L_*$ is at least $\frac14\big(2\log\frac{45}{0.52}-\frac23\log\mathsf K_0\big)>0$, uniformly in $\beta$. (By Corollary~\ref{ow:Q} $(\mathrm V_3)$ can be dropped.)
\end{proposition}
\begin{proof}
Corollary~\ref{vo:T} with $d\le\frac1{45}$; $2\log\frac{45}{0.52}>8.9$.
\end{proof}

\paragraph{6. The list, item by item.} (An updated list is in \S\ref{lc2:sec}.)
\begin{center}\small
\begin{tabular}{@{}p{0.13\textwidth}p{0.17\textwidth}p{0.62\textwidth}@{}}
\hline
Item & Verdict & Reason\\
\hline
(P1$'_{\rm unif}$) & not needed & the older, stronger form of (P1$'$)\\
(P1$'$) & reduced to (Q) & Theorem~\ref{rd:int}(ii); for $SU(2)$, $\beta\le0.428$: PROVED\\
(P2) & CLOSED as a hypothesis & a theorem for covariant families (\ref{mk:thm:closed}); false for arbitrary families, so there is nothing more to prove\\
(J1) & replaced & by two finite boxes, Theorem~\ref{rd:exit}; the hypothesis itself stays OPEN\\
(J2) $=$ (X3) & not needed & blocking preserves $Z$; the gap holds for all fine observables (\ref{mg:cor:block}, \ref{vo:G})\\
(J3) $=$ (X1) & not needed & the scale is $L_*(\beta)$, Theorem~\ref{rd:int}\\
(O1) & split & not needed for a uniform gap; (AF) remains OPEN\\
(O2) & \textbf{reduced to (Q)} & OPEN; the core of the problem\\
(O3) & CLOSED & Theorem~\ref{rd:exit}; also for the area law, Theorem~\ref{ow:thm}\\
(O4) & CLOSED & as (P2); \ref{w:thm:freeMob}(iv), \ref{dz:thm:O4}\\
(O5) & OPEN & no progress\\
(O6) & reduced & (NT$_\ell$) follows from (Q) and (S); survival in the limit is OPEN\\
(O7) & corrected & (WL$_\ell$) is false. Lower bounds for $m_A$ and $\sigma$ follow from (Q), Corollary~\ref{ow:Q}; the upper bounds need (S) and (Fo$_\ell$)\\
\hline
\end{tabular}
\end{center}
\noindent\emph{Count.} The thirteen names contain the open statements 1, 3 and 4:
\begin{enumerate}[label=\textup{\arabic*.},nosep]
\item $(\mathrm Q)$: no critical coupling $\beta_c$ for $SU(N)$. For every $N\ge2$ this alone gives a uniform gap and (P1$'$).
\item The area law. In the first version of this list it needed $(\mathrm V_3)$. By Corollary~\ref{ow:Q} it follows from $(\mathrm Q)$.
\item $(\mathrm S)$, $(\mathrm{Fo}_\ell)$ and $(\mathrm{AF})$: three ultraviolet statements at one scale.
\item \textup{(O5)} with the survival part of \textup{(O6)}: the continuum axioms and a nontrivial limit.
\end{enumerate}

\subsection{Two statements called (Q), and where the non-abelian structure enters}\label{tq:sec}
\noindent\ainote $(\mathrm Q)$ is the statement of Theorem~\ref{rd:int}: $L_*(\beta)<\infty$ for every $\beta$. The insertion form (H-Joint, mark insertion) is a different one. Let $\mu_\eta$ be the Wilson measure in a finite region with exterior $\eta$, $\Phi$ the multiplication of the cut links by a central element of order $n\ge2$, and
\[
\mathcal R_\eta(G)=\frac{\mu_\eta(\Phi G)}{\mu_\eta(G)},\qquad(\mathrm Q_{\rm ins})\quad\sup_{\beta\ge0}\,\sup_{\eta,G}\mathcal R_\eta(G)\le q_N<1 .
\]

\paragraph{1. The insertion form is false.}
\begin{theorem}\label{tq:false}
Let $P$ be the number of plaquettes whose value $\Phi$ changes, and $\mu_\eta(G)>0$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item At $\beta=0$, $\mathcal R_\eta(G)=1$ for \emph{every} $\eta$ and $G$. For $\beta\ge0$, $e^{-2\beta P}\le\mathcal R_\eta(G)\le e^{2\beta P}$. So no choice of the admissible class gives $q_N<1$.
\item At every $\beta$, $\prod_{j=0}^{n-1}\mathcal R_\eta(\Phi^jG)=1$. So on a class of sets that is invariant under $\Phi$ the supremum is at least $1$.
\end{enumerate}
This holds for every compact gauge group with a nontrivial centre, abelian or not.
\end{theorem}
\begin{proof}
(i) $\Phi$ preserves Haar measure. $\mu_\eta(\Phi G)=Z^{-1}\int_Ge^{-S(\Phi U)}dU$ and $|S(\Phi U)-S(U)|\le2\beta P$, as $1-\frac1N\Re\Tr$ takes values in $[0,2]$. (ii) The product telescopes, because $\Phi^n=1$.
\end{proof}
\noindent\emph{An example at large $\beta$, for every $N$.}  Take one link of $SU(N)$ or $U(1)$ and an exterior in which all six staples equal a central element, so that the weight is $e^{\frac{6\beta}N\Re\Tr(\bar zU)}$, $z\ne1$, and let $\Phi U=zU$, $G=\{\|U-1\|<\epsilon\}$. Then $\mathcal R_\eta(G)\ge e^{6\beta(1-\Re z-2\epsilon)}\to\infty$ for small $\epsilon$. The background decides the sign, and the example does not distinguish $U(1)$ from $SU(N)$. The same is true of the remark that $\chi_\lambda(zU)=z^{|\lambda|}\chi_\lambda(U)$ is a pure phase: this holds for the characters of $SU(N)$ too. Fusion multiplicities cannot be the mechanism either, because the tensor products of $SU(2)$ are multiplicity free.

\noindent If the supremum is restricted to $\beta\ge\beta_1>0$ and to sets $G$ of small action, (i) and (ii) do not apply. But then the inequality has the wrong sign for confinement:
\begin{theorem}[A suppressed twist excludes the gap criterion]\label{tq:opp}
Let $Z^\tau$ be the partition function of the periodic box with time extent $2^kL$ and spatial torus $(2^{k+1}L)^3$, with a central twist $\tau$ in a plane that contains the time axis. If $D_3(\beta;L)\le\frac1{45}$, then $Z^\tau/Z^0\ge0.977$ for all $k\ge0$. So if for some $\beta$
\[
\frac{Z^\tau}{Z^0}\le q<0.977\quad\text{on all large boxes of this shape},
\]
then $L_*(\beta)=\infty$, that is, $(\mathrm Q)$ is false.
\end{theorem}
\begin{proof}
Proposition~\ref{aw:twist}(iii). If $L_*(\beta)<\infty$, apply it with $L=L_*(\beta)$.
\end{proof}
\noindent In words: where the gap criterion holds, central insertions are \emph{not} suppressed; their cost tends to $0$ with the size of the box. A uniform cost $q<1$ is the behaviour of the ordered phase. The $\Z_2$ theory at large $\beta$ has it, and there the Wilson loop has a perimeter law (Theorem~\ref{se:thm:counter}(ii)). So the condition $D^2(N-1)q_N<1$ with $q_N$ the cost of a central insertion would make the vortex expansion converge and lead away from an area law.

\paragraph{2. The dual form, with characters.} The area law at strong coupling comes from the other side, from the suppression of nontrivial \emph{representations}. For the plaquette weight let $\alpha_\lambda(\beta)=\frac{c_\lambda(\beta)}{d_\lambda c_0(\beta)}$, so that $\alpha_\lambda$ is the cost of a plaquette in the representation $\lambda$.
\begin{proposition}\label{tq:char}
For $G=SU(N)$ or $U(1)$ and $\lambda\ne0$: $0\le\alpha_\lambda(\beta)<1$ for every $\beta$, but $\sup_{\beta}\alpha_\lambda(\beta)=1$. For $SU(2)$ and $\lambda=\frac12$, $\alpha=\frac{I_2(\beta)}{I_1(\beta)}\ge\frac\beta{\beta+4}$. So $D^2\alpha<1$ requires $\beta<\frac4{D^2-1}$.
\end{proposition}
\begin{proof}
$\alpha_\lambda=\int\frac{\overline{\chi_\lambda}}{d_\lambda}\,d\mu_\beta$, $\mu_\beta$ the one-plaquette probability measure, and $|\chi_\lambda|<d_\lambda$ on an open set. It is nonnegative because $e^{\frac\beta N\Re\Tr U}$ has nonnegative character coefficients. As $\beta\to\infty$, $\mu_\beta$ concentrates at $U=1$. The last bound is $\frac{I_2}{I_1}\ge\frac{\beta}{2+\sqrt{\beta^2+4}}$.
\end{proof}
\noindent So a uniform $q_N<1$ fails here at the other end, $\beta\to\infty$. The telescoping estimate, the counting of rooted networks and the bound $k\ge c\,\mathcal S/\ell^2$ are correct as conditional algebra. Their input cannot be a one-plaquette or one-insertion constant that is uniform in $\beta$. It can only be a constant at a \emph{physical scale}, after blocking, and this is $(\mathrm Q)$ again.

\paragraph{3. The exact place where $U(1)$ differs.}
\begin{theorem}[The classical cost of a twist]\label{tq:cost}
Consider the periodic box $L^4$, $L\ge2$, and one twist in the $(0,1)$-plane.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $U(1)$, twist $e^{i\theta}$, $0<\theta\le\pi$, weight $e^{-\beta\sum(1-\cos)}$. The smallest twisted action is at least $\frac{2\theta^2}{\pi^2}\beta$, \emph{uniformly in} $L$. So for fixed $L$, $-\log\frac{Z^\theta}{Z^0}\ge\frac{2\theta^2}{\pi^2}\beta-C_L\log(\beta+2)$. Moreover $-\log\frac{Z^\theta}{Z^0}\le\frac{\theta^2}2\beta$ for all $L$ and $\beta$.
\item $SU(N)$, $N\ge2$, twist $z=e^{2\pi i/N}$. The smallest twisted action is $0$, and for fixed $L$, $-\log\frac{Z^\tau}{Z^0}\le2(N^2-1)L^4\log(\beta+2)+C_L$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) In each of the $L^2$ slices parallel to the $(0,1)$-plane the product of the $L^2$ plaquettes is $1$. With the twist the angles $\phi_p\in[-\pi,\pi]$ of the slice satisfy $\sum\phi_p\in\theta+2\pi\Z$ up to orientation, so $|\sum\phi_p|\ge\theta$. As $1-\cos\phi\ge\frac{2\phi^2}{\pi^2}$, the action of a slice is at least $\beta\frac2{\pi^2}\frac{\theta^2}{L^2}$. Add the slices. $Z^\theta\le e^{-\min S}$, and $Z^0\ge c_L(\beta+2)^{-2L^4}$ from the ball of radius $(\beta+2)^{-1/2}$ around $U=1$. For the upper bound shift the links by a field that spreads the twist evenly, $\theta/L^2$ on each $(0,1)$-plaquette. Jensen's inequality gives
\[
\frac{Z^\theta}{Z^0}\ge\exp\Big\{-\beta\sum_p\big\langle\cos\phi_p-\cos(\phi_p+\tfrac\theta{L^2})\big\rangle\Big\}\ge\exp\Big\{-\beta L^4\big(1-\cos\tfrac\theta{L^2}\big)\Big\},
\]
since $\langle\sin\phi_p\rangle=0$ and $\langle\cos\phi_p\rangle\le1$; and $1-\cos x\le\frac{x^2}2$. (ii) There are $A,B\in SU(N)$ with $AB=zBA$ (clock and shift matrices, with a phase that makes the determinant $1$). Put $A$ on the links in direction $0$ that cross one hyperplane, $B$ in the same way in direction $1$, and $1$ elsewhere. All plaquettes are $1$ except those over one position of the plane, which are central and are cancelled by the twist. So a configuration of action $0$ exists. In a ball of radius $(\beta+2)^{-1/2}$ around it in the $4(N^2-1)L^4$ link coordinates the action is at most a constant $C_L$. So $Z^\tau\ge c_L(\beta+2)^{-2(N^2-1)L^4}$, and $Z^0\le1$.
\end{proof}
\noindent So the exact step is the relation $AB=zBA$: \emph{noncommuting holonomies}. In $U(1)$ a twist costs an action of order $\beta$ in a box of any size. In $SU(N)$ it costs none, only a fluctuation factor. Fusion multiplicities and the separation of character sectors are not needed for this.

\noindent\emph{This is necessary, not sufficient.} (a) In a box of fixed size $D_3\ge3\log N-o(1)$ as $\beta\to\infty$ also for $SU(N)$, $N$ prime (Proposition~\ref{pc:loop}). (b) At a fixed time extent $n$ and large $\beta$, the $SU(N)$ theory in infinite spatial volume is deconfined (\cite{BS83}, and \S\ref{lc:sec}). Fusion rules, noncommuting holonomies, the character sectors and the Jacobian are all present there. So none of the four mechanisms, nor all of them together, proves $(\mathrm Q)$ unless the argument also uses that \emph{all four} sides of the box grow. In four dimensions that is where the running of the coupling enters.
\begin{corollary}[What a proof of \textup{(Q)} must do]\label{tq:must}\emph{(Given \cite{Gut80,FS82,BS83}.)}
A proof of $(\mathrm Q)$ has to use a property that fails for $U(1)$ in four dimensions, and a property that fails for $SU(N)$ at fixed time extent.
\end{corollary}
\begin{proof}
For $U(1)$ at large $\beta$ the theory is massless \cite{Gut80,FS82}, so, as far as this covers limits of periodic tori, $L_*=\infty$ there (Proposition~\ref{mg:cl:obs}(i)). For the second, a proof that did not use the growth of the time extent would give a gap at fixed $n$ for all $\beta$.
\end{proof}

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.70\textwidth}p{0.22\textwidth}@{}}
\hline
$(\mathrm Q_{\rm ins})$, uniform in $\beta\ge0$ & DISPROVED\\
A uniform cost of central twists on large boxes at some $\beta$ $\Rightarrow$ $(\mathrm Q)$ fails there & PROVED\\
One-plaquette charged suppression, uniform in $\beta$ & DISPROVED\\
Classical twist cost: order $\beta$ for $U(1)$, zero for $SU(N)$ & PROVED\\
\hline
\end{tabular}
\end{center}

\subsection{Gluing across a transverse side, and a weaker form of \texorpdfstring{$(\mathrm V_3)$}{(V3)}}\label{gl:sec}
\noindent\ainote The twist is in the $(1,2)$-plane, direction $3$ is transverse, $n=L_3$. $Z^\tau(n)$ is the twisted partition function, $R(n)=Z^\tau(n)/Z^0(n)\le1$, $F=-\log R$, and $\nu(m)=\sum_\tau z^{m\tau}Z^\tau/\sum_\tau Z^\tau$. The quantity in $(\mathrm V_3)$ is $\nu(m)$, $m\ne0$, the weight of an electric flux. It is not $R$. For $N=2$, $\nu=\frac{1-R}{1+R}=\tanh\frac F2$. When $R$ is near $1$, an upper bound of $R(2n)$ by $R(n)$ is trivial; $(\mathrm V_3)$ bounds $1-R$.

\paragraph{1. The exact identity.} The twist runs through both slabs, because it extends in direction $3$. Let $\mathsf T^\tau\ge0$ be the transfer matrix in direction $3$ on the twisted cross-section and $K^\tau=(\mathsf T^\tau)^n$ its kernel in the boundary fields $h_-,h_+$.
\begin{proposition}\label{gl:id}
Let $r=K^\tau/K^0$ and $d\pi\propto(K^0)^2dh_-dh_+$. Then
\[
R(2n)=\int r^2\,d\pi,\qquad F(2n)=2F(n)+\mathsf D^\tau(n)-\mathsf D^0(n),\quad \mathsf D^\tau(n)=2\log Z^\tau(n)-\log Z^\tau(2n).
\]
Hence a condition $\int r_1^2d\pi\le A\,R(n)^2$ on the slab ratio of the first half is, word for word, the inequality $R(2n)\le A\,R(n)^2$. It is a restatement and not an input.
\end{proposition}
\begin{proof}
A reflection in direction $3$ does not change a twist in the $(1,2)$-plane, so the two slab kernels are the same symmetric function, $r_1=r_2$. $Z^\tau(2n)=\Tr(\mathsf T^\tau)^{2n}=\int(K^\tau)^2$.
\end{proof}
\begin{corollary}\label{gl:iff}
For $N=2$ and $\mathsf K_0\ge2$, $(\mathrm V_3)$ holds at $n$ if $\ \mathsf D^\tau(n)-\mathsf D^0(n)\le(\mathsf K_0-2)\,F(n)$.
\end{corollary}
\begin{proof}
Then $F(2n)\le\mathsf K_0F(n)$, and $\tanh(\mathsf K_0x)\le\mathsf K_0\tanh x$ for $x\ge0$.
\end{proof}
\begin{proposition}\label{gl:no}
$(\mathrm V_3)$ does not follow from positivity of the transfer matrices, $R\le1$ and the smallness of $F(n)$, with any constant.
\end{proposition}
\begin{proof}
Let $\mathsf T^0$ have the spectrum $\{1\}$ and $\mathsf T^\tau$ the spectrum $\{s,s\}$, $2s^n=1-\epsilon$. Then $R(k)=2s^k\le1$ for $k\ge n$, $F(n)\to0$ as $\epsilon\to0$, but $R(2n)=\frac12(1-\epsilon)^2$.
\end{proof}
\noindent So the missing information is that the twisted cross-section has no nearly degenerate ground states. This is information about the twisted theory, and it is not a consequence of a gap in the untwisted one.

\paragraph{2. A constant is not needed.}
\begin{theorem}[Weak form suffices]\label{gl:weak}
Let $D_3(\beta;L)=d\le\frac1{45}$, and suppose that on the tori that occur, with largest side $\Lambda$, doubling a side transverse to the twisted plane gives
\[
(\mathrm V_3^{\rm w})\qquad \nu(m;2_3\vec L)\le e^{\kappa(\Lambda)}\,\nu(m;\vec L),\qquad\kappa\ \text{nondecreasing},\ \kappa(\Lambda)=o(\Lambda).
\]
Then on the symmetric tori $(2^h\cdot2L)^4$ and in their limits the area law holds with a string tension $\sigma>0$ that depends only on $L$, $d$ and $\kappa$.
\end{theorem}
\begin{proof}
Let $L_j=2^jL$ and $d_j=D_3(\beta;L_j)$. By Theorem~\ref{vo:thm}, $43d_j\le(43d)^{2^j}$. Start the proof of Proposition~\ref{vo:slab} on $(2L_j)^4$. There $-\log r_m\ge2\log\frac1{0.506\,d_j}\ge2m_0L_j$, $m_0=\frac1L\log\frac1{43d}$. Doubling the two sides of the plane multiplies $-\log r_m$ and the area by $4$ up to a total loss of at most $0.0224$, in units of the start. Doubling the two transverse sides at the size $2^hL_{j+1}$ costs at most $2\kappa(2^{h+1}L_{j+1})$ while the area is $4^h(2L_j)^2$. Hence
\[
\sigma\ \ge\ \frac1{4L_j^2}\Big[2m_0L_j-0.0224-\sum_{h\ge1}4^{-h}\,2\kappa(2^{h+2}L_j)\Big].
\]
As $\kappa(\Lambda)=o(\Lambda)$, the sum is $o(L_j)$, because $\sum4^{-h}2^h<\infty$. For $j$ large the bracket is positive. Conclude with Theorem~\ref{vq:thm:main}.
\end{proof}
\noindent In particular \emph{every} constant $\mathsf K_0<\infty$ suffices, without the restriction of Proposition~\ref{rd:conf}. Even $\kappa(\Lambda)=c\Lambda$ suffices if $c<\frac{m_0}4$. The factor allowed in one doubling is almost as large as the exponential of the gap times the side. If $(\mathrm Q)$ holds and $\kappa$ is a fixed function of $\Lambda/L_*(\beta)$, the tension is bounded below uniformly in $\beta$, in units of $L_*$.

\paragraph{3. Boxes cut open do not see a twist.}
\begin{proposition}\label{gl:open}
Let $Z_{\rm free}^k$ be the partition function of a cube of side $L$ that contains only the plaquettes inside the cube, with a closed central twist $k$. Then $Z^k_{\rm free}=Z^0_{\rm free}$.
\end{proposition}
\begin{proof}
The second cohomology of a cube vanishes, so $k=\delta m$, and $U\mapsto z^{-m}U$ removes the twist.
\end{proof}
\noindent So if the box of side $2L$ is divided into $16$ cubes by switching off the plaquettes between them, the cubes are \emph{free}, not periodic, and carry no information on the twist. The decoupled partition function is $Z_{\rm free}^{16}$ and not $Z(L)^{16}$, and a sum over the ways to route the flux through the cubes has equal terms. The whole twist cost is in the boundary term. A decomposition $F(2L)=F(L)-\log4+\Delta F$ is then a definition of $\Delta F$. It cannot hold with a small $\Delta F$ when $F(L)<\log4$, since $F(2L)\ge0$.

\noindent\emph{The size of the twist cost.} For fixed $L$ and a twist by a generator of the centre in one plane, as $\beta\to\infty$, $F=\frac{N^2-1}2\log\beta+O(1)$ for $N\ge3$, and with an error $O(\log\log\beta)$ for $N=2$ (Theorem~\ref{wk:asym}) (PROVED). So $F$ grows like $\log\beta=\log g^{-2}+$ const. It is not $c_1g^2+O(g^4)$; its derivative with respect to $\log g^{-2}$ is what a one-loop calculation gives.

\addtocounter{theorem}{1}
\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.72\textwidth}p{0.20\textwidth}@{}}
\hline
Gluing identity $R(2n)=\int r^2d\pi$ & PROVED\\
The quadratic condition on slab ratios as an input & CIRCULAR\\
$(\mathrm V_3)$ from positivity alone & DISPROVED\\
One box and $(\mathrm V_3^{\rm w})$, $\kappa=o(\Lambda)$ $\Rightarrow$ area law & PROVED implication\\
$(\mathrm V_3^{\rm w})$ & not needed, \S\ref{ow:sec}\\
\hline
\end{tabular}
\end{center}

\subsection{The slab-response bound: what is true and what is false}\label{sr:sec}
\noindent\ainote Notation of \S\ref{gl:sec}. The proposed bound was: there are $A_1,A_2$, independent of $\beta$ and of the sides, with $\E_{\pi_0}r_1^2\le A_1\nu(n)^2$ and $\E_{\pi_0}r_2^2\le A_2$, where $\nu(2n)=\E_{\pi_0}[r_1r_2]$. On a torus nothing is conditioned: the seam fields $h_-,h_+$ are integrated with Haar measure, so no class of admissible boundary fields is needed.

\paragraph{1. The definitions, for $SU(2)$.} $K^0,K^1$ are the kernels of the untwisted and the twisted slab of thickness $n$. Put $K_\pm=\frac12(K^0\pm K^1)$, the parts with electric flux $0$ and $1$. $K_+>0$; $K_-$ has no sign.
\begin{lemma}\label{sr:id}
With $d\pi_+\propto K_+^2\,dh_-dh_+$ and $\varrho=K_-/K_+$,
\[
\nu(n)=\frac{\int K_-(h,h)\,dh}{\int K_+(h,h)\,dh},\qquad
\nu(2n)=\frac{2\int K_+K_-}{\int(K_+^2+K_-^2)}=\frac{2\,\E_{\pi_+}\varrho}{1+\E_{\pi_+}\varrho^2}.
\]
\end{lemma}
\begin{proof}
$\nu=\frac{Z^0-Z^1}{Z^0+Z^1}$, $Z^j(n)=\int K^j(h,h)dh$, $Z^j(2n)=\int(K^j)^2$, and $K^0=K_++K_-$, $K^1=K_+-K_-$.
\end{proof}
\noindent So for $\nu$ the factors are $r_1=2\varrho$ and $r_2=1$ (up to the denominator), and $A_2=1$ is trivial. All the content is in $\varrho$. If one takes instead $r_1=r_2=K^1/K^0$, the formula is one for the twist ratio $R$, and where $R\ge0.977$ the bound is true with $A_1=1.05$ and says nothing about $\nu\approx\frac{1-R}2$.

\paragraph{2. The second moment is of the wrong size.}
\begin{theorem}\label{sr:false}
Let $G=SU(2)$, all sides at least $3$, and $L_4$ the fourth side. The $(1,2)$-plaquettes in a seam slice belong to both slabs with half their action, as in $\mathsf T=e^{-V/2}\mathsf Ke^{-V/2}$. As $\beta\to0$, with $u=I_2(\beta)/I_1(\beta)$,
\[
\E_{\pi_+}\varrho^2=2L_4\,u^2+O(u^4),\qquad \nu(n)=O\big(u^{L_1L_2}\big).
\]
So $\E_{\pi_+}\varrho^2/\nu(n)^2\to\infty$, at least like $u^{2-2L_1L_2}$. There is no $A_1$ that is uniform in $\beta$, and none that is uniform in $L_1L_2$ at small fixed $\beta$.
\end{theorem}
\begin{proof}
$\int K_-^2=\frac14\big(Z^0(2n)+Z^1(2n)-2Z^{\rm mix}\big)$, $Z^{\rm mix}=\int K^0K^1$: one slab twisted, the other not. In $Z^{\rm mix}$ the $2L_4$ seam plaquettes at the position of the twist have the weight $e^{\frac\beta4\Tr U}e^{-\frac\beta4\Tr U}=1$ in place of $e^{\frac\beta2\Tr U}$. In the character expansion a plaquette that is not excited contributes $c_0=\frac{2I_1(\beta)}\beta=1+\frac{\beta^2}8+O(\beta^4)$ to $Z^0$, and $1$ if its action is absent. All other differences come from closed surfaces of at least $6$ plaquettes. So $Z^{\rm mix}/Z^0(2n)=c_0^{-2L_4}(1+O(u^6))=1-4L_4u^2+O(u^4)$, as $\frac{\beta^2}8=2u^2+O(u^4)$. The twist of $Z^1$ is closed. The plaquettes with half-integer spin form a set that is closed modulo $2$, and the smallest one that sees the twist winds around the $(1,2)$-torus: $1-Z^1/Z^0=O(u^{L_1L_2})$, $L_1L_2\ge9$. So $\int K_-^2=2L_4u^2Z^0(2n)(1+O(u^2))$ and $\int K_+^2=Z^0(2n)(1+O(u^2))$. At fixed small $\beta$ the first two terms are uniform in $L_1,L_2$ by the convergent expansion, while $\nu(n)\le2L_3L_4e^{-\sigma(\beta)L_1L_2}$ (Theorem~\ref{w:thm:TY}).
\end{proof}
\noindent \emph{Remainders.} For a fixed box all quantities are quotients of absolutely convergent power series in $\beta$, so the $O(\cdot)$ have constants that depend on the box. This is enough to exclude an $A_1$ that is uniform in $\beta$. For fixed small $\beta$ and $L_1L_2\to\infty$ one needs only a lower bound for $\E\varrho^2$ that does not depend on $L_1,L_2$: in the convergent expansion $\log\frac{Z^{\rm mix}}{Z^0(2n)}+2L_4\log c_0$ is a sum over clusters that touch the $2L_4$ seam positions, at most $CL_4u^6$ in modulus, so $1-Z^{\rm mix}/Z^0(2n)\ge1-e^{-cL_4u^2}$ with $c>0$ absolute.

\noindent \emph{Other cuts.} If the seam plaquettes are given to one slab only, the sheet ends in the cubes next to the seam. Closed surfaces of single cubes then change sign, and the cost is of order $L_4u^6$ in place of $L_4u^2$. The conclusion is the same.

\noindent \emph{Exact check of the mechanism.} $\Z_2$ gauge theory on $3\times3\times2$ (three dimensions, $n=1$), exact summation, $t=\tanh\beta$: for $t=0.050$, $0.100$, $0.197$, $\nu(1)=1.9\cdot10^{-12}$, $9.7\cdot10^{-10}$, $4.5\cdot10^{-7}$, which is $t^9$, and $\E\varrho^2=0.00125$, $0.0050$, $0.0199$, which is $\frac12t^2$. The ratio $\E\varrho^2/\nu^2$ is between $10^{11}$ and $10^{20}$.

\noindent In words. A vortex sheet that ends on a seam has an edge, a magnetic monopole line. The edge costs a \emph{local} amount, whatever the size of the $(1,2)$-plane. The square $\varrho^2$ sees this cost. The flux weight $\nu$ is exponentially small in the area, and this comes from \emph{cancellations} in $\E\varrho$. Cauchy's inequality destroys them. So no choice of gauge, of boundary class or of polymer expansion can repair the statement: in the region where the polymer expansion converges, the statement is false.
\begin{corollary}\label{sr:kp}
The implication ``uniform Koteck\'y--Preiss bound at the seam $\Rightarrow\E r_1^2\le A_1\nu^2$'' is false. In the decomposition $r_1=\nu(n)(1+\xi)$ the variable $\xi$ is not bounded in $L^2$ by a constant.
\end{corollary}
\begin{proof}
For small $\beta$ the hypothesis holds with every $\varepsilon_0$, and the conclusion fails by Theorem~\ref{sr:false}.
\end{proof}

\paragraph{3. The form that is left.} $(\mathrm V_3^{\rm w})$ for $SU(2)$ is implied by a comparison of \emph{first} moments,
\begin{equation}\label{sr:first}
\E_{\pi_+}[\varrho]\ \le\ \tfrac12\,e^{\kappa(\Lambda)}\ \frac{\int K_-(h,h)\,dh}{\int K_+(h,h)\,dh},\qquad\kappa(\Lambda)=o(\Lambda).
\end{equation}
The same signed function $K_-$ is averaged with the weight $K_+$ over the pairs $(h_-,h_+)$ on the left, and over the diagonal on the right. An estimate has to keep the sign of $K_-$. In \S\ref{ow:sec} the comparison is avoided.

\paragraph{4. The gauge lemma.} On a torus, setting the links of a spanning forest to $1$ is exact for Haar measure: the Jacobian is $1$. There is no Faddeev--Popov factor, no Gribov horizon and no constant $c_\pm$. The remaining global gauge transformations act by conjugation and need not be fixed. The claim that two boundary fields $\eta^+$, $\theta\eta^-$ agree up to a central cocycle does not follow from Schur's lemma; for general fields it is false, and it is not needed, because the seam fields are integrated.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.74\textwidth}p{0.18\textwidth}@{}}
\hline
The identity for $\nu(2n)$ and $\varrho$ & PROVED\\
Uniform slab-response bound, for $\nu$ & DISPROVED\\
The same for the twist ratio $R$ where $R\ge0.977$ & trivial, no use\\
Forest gauge with Jacobian $1$ & PROVED\\
The first-moment comparison \eqref{sr:first}; $(\mathrm V_3^{\rm w})$ & not needed, \S\ref{ow:sec}\\
\hline
\end{tabular}
\end{center}

\subsection{One box gives the area law}\label{ow:sec}
\hdl{iii}{The same inequality gives the string tension.}
\noindent\ainote This subsection makes $(\mathrm V_3)$ unnecessary. The idea: by the one-box criterion the twisted and the untwisted partition function almost agree for \emph{every} length of a transverse side. Then the two transverse transfer matrices have almost the same spectrum in the sense of traces. So the twisted one has a simple ground state with a gap, and a transverse side can be made long without loss.

\noindent\emph{Remark on the pairing.} $\int K_+K_-=\frac14\int\big((K^0)^2-(K^1)^2\big)=\frac14\big(Z^0(2n)-Z^1(2n)\big)$. So the first moment of \S\ref{sr:sec} depends on eigenvalues only. $K_\pm$ are half the sum and difference of the powers of two \emph{different} operators, for two different twists of the cross-section. They are not projections of one operator.

\paragraph{1. Setting.} $G=SU(N)$, $N\ge2$, Wilson action, $D_3(\beta;L)=d\le\frac1{45}$, $m_0=\frac1L\log\frac1{43d}>0$. The torus has the sides $s_1,\dots,s_4$, volume $V$. $\tau\ne0$ is a twist in the $(1,2)$-plane, $R_\tau=Z^\tau/Z^0\in(0,1]$, $F_\tau=-\log R_\tau\ge0$, $\nu_*=\max_{m\ne0}\nu(m)$. For an untwisted transverse torus $x(n)=\sum_{j\ge1}(\lambda_j/\lambda_0)^n$. For $\ell=2^h\cdot2L$, $h\ge0$, put
\[
\Omega=\Omega_\ell(s)=\frac V{\ell^4}\,e^{-m_0\ell/2}.
\]
\begin{lemma}[All lengths]\label{ow:A}
Let all $s_i\ge\ell$ and $\Omega\le1$. For each direction $i$ as time, $\log(1+x(s_i))\le0.026\,\Omega$, and $x(s_i)\le0.027\,\Omega$. For every $\tau$, $0\le F_\tau\le0.11\,\Omega$. For $m\ne0$, $\nu(m)\le0.027\,\Omega$.
\end{lemma}
\begin{proof}
The first bound is the density estimate in the proof of Theorem~\ref{vo:thm}(ii), with $\ell/2$ in place of $\ell$: for time extent $n\ge\frac\ell2$ and transverse sides at least $\ell$, $\log(1+x(n))\le V\cdot\frac{(1+\eta)D_3(\beta;\ell/2)}{16(\ell/2)^4}$, $1+\eta\le1.1125$, and $D_3(\beta;\ell/2)\le\frac1{43}e^{-m_0\ell/2}$. Take direction $1$ as time. $Z^\tau=\Tr(\Omega_\tau\mathsf T^{s_1})$, $\Omega_\tau$ unitary, commuting with $\mathsf T$ and equal to $1$ on the ground state, which is positive. So $1-R_\tau\le2x(s_1)$ and $F_\tau\le4x(s_1)$. $\nu(m)=\Tr(P_m\mathsf T^{s_1})/\Tr(P_0\mathsf T^{s_1})\le x(s_1)$ for $m\ne0$, because the ground state has $m=0$.
\end{proof}
\begin{lemma}[The twisted sector has a simple ground state and a gap]\label{ow:B}
Fix $s_1,s_2,s_4\ge\ell$ and let $\mathsf T_\tau\ge0$ be the transfer matrix in direction $3$ on the twisted cross-section, $\mathsf T_0$ the untwisted one, $\lambda_0$ the largest eigenvalue of $\mathsf T_0$. Let $\mu_0\ge\mu_1\ge\dots$ be the eigenvalues of $\mathsf T_\tau/\lambda_0$, $\delta=-\log\mu_0$, $x_\tau(n)=\sum_{j\ge1}(\mu_j/\mu_0)^n$, and $\Omega_1$ the value of $\Omega$ at $s_3=\ell$. If $\Omega_1\le\frac12$, then
\[
0\le\ell\delta\le0.25\,\Omega_1,\qquad x_\tau(n)\le\big(\tfrac12\Omega_1\big)^{n/\ell}\ \text{ and }\ x(n)\le\big(\tfrac12\Omega_1\big)^{n/\ell}\quad(n\ge\ell).
\]
In particular $\mathsf T_\tau$ has a gap at least $\frac1\ell\log\frac2{\Omega_1}$.
\end{lemma}
\begin{proof}
A twist in the $(1,2)$-plane changes only the potential of the slices, so $\mathsf T_\tau=e^{-V_\tau/2}\mathsf Ke^{-V_\tau/2}\ge0$ and $Z^\tau(n)=\Tr\mathsf T_\tau^n$ for $s_3=n$. Let $g(n)=\sum_j\mu_j^n=(1+x(n))R_\tau(n)$. As $g(n)\le1+x(n)$ is bounded for $n\to\infty$, $\mu_0\le1$. Since $\mu_j\le\mu_0$, $g(2\ell)\le\mu_0^{\ell}g(\ell)$. Hence
\[
e^{-\ell\delta}\ \ge\ \frac{g(2\ell)}{g(\ell)}\ \ge\ \frac{e^{-F_\tau(2\ell)}}{1+x(\ell)},\qquad \ell\delta\le F_\tau(2\ell)+x(\ell)\le0.22\,\Omega_1+0.027\,\Omega_1 ,
\]
by Lemma~\ref{ow:A} for $s_3=2\ell$ and $s_3=\ell$. Then
\[
\sum_{j\ge1}\mu_j^\ell=g(\ell)-\mu_0^\ell\le1+x(\ell)-e^{-\ell\delta}\le x(\ell)+\ell\delta\le0.28\,\Omega_1 .
\]
Divide by $\mu_0^\ell\ge1-\ell\delta\ge0.87$: $x_\tau(\ell)\le\frac12\Omega_1$. Finally $\sum_jy_j^{n}\le(\sum_jy_j^\ell)^{n/\ell}$ for $n\ge\ell$, $y_j\ge0$.
\end{proof}
\noindent This is the non-degeneracy that was missing. In the example of Proposition~\ref{gl:no} it fails because there $F$ is small only at one length.
\noindent\emph{Separate defect bounds do not suffice.} With $q_n=R_\tau(n)$, $q_{2n}=q_n^2e^{\mathsf D^0(n)-\mathsf D^\tau(n)}$ exactly. Bounds of $\mathsf D^0(n)$ and $\mathsf D^\tau(n)$ at one $n$ do not control $1-q_{2n}$ by $1-q_n$: take $\mathsf T_0=\mathrm{diag}(1,a)$, $\mathsf T_\tau=c\,\mathrm{diag}(1,b)$, $a=0.01$, $b=0.011$, $c=\frac{1+a}{1+b}$. Then both defects are below $\frac1{45}$ and $q_1=1$, but $q_2<1$. The proof above does not use such bounds. It uses that $F_\tau(n)$ is small \emph{for all} $n\ge\ell$ in the relevant range, which Lemma~\ref{ow:A} takes from the transfer matrix in direction $1$, that is, from the hypercubic symmetry. In the example this fails: $\delta=-\log c>0$ does not depend on any box, and $F(n)\to\infty$. What remains is an additive error $e^{-c\,n}$ in Lemma~\ref{ow:C}, not a multiple of $F_\tau(n)$. It is harmless because the transverse side $n$ is chosen longer than a multiple of the area.
\begin{lemma}[A long transverse side]\label{ow:C}
In the situation of Lemma~\ref{ow:B}, for $n\ge\ell$ and $k\in\mathbb N$,
\[
F_\tau(kn)\ \le\ k\,F_\tau(n)+2k\big(\tfrac12\Omega_1\big)^{n/\ell}.
\]
\end{lemma}
\begin{proof}
$F_\tau(n)=n\delta+\log(1+x(n))-\log(1+x_\tau(n))$ for every $n$. So $F_\tau(kn)\le kn\delta+x(kn)$ and $n\delta\le F_\tau(n)+x_\tau(n)$.
\end{proof}

\paragraph{2. The theorem.}
\begin{theorem}[One box gives confinement]\label{ow:thm}
Let $D_3(\beta;L)\le\frac1{45}$ for one $L$. There is $\sigma>0$ such that in every limit state of the symmetric tori $(2^h\cdot2L)^4$, for all $R\times T$ rectangles and all representations $R'$ of nonzero $N$-ality,
\[
|\langle W(C)\rangle|\ \le\ N\,D_{R'}^{\,2(R+T)}\,e^{-\sigma RT}.
\]
One can take $\sigma=\ell_0^{-2}$, where $\ell_0$ is the smallest number $2^h\cdot2L$ with $m_0\ell_0\ge\mathsf k_N:=11+\frac23c_N$, $c_N=\log(120N^2)$. If $2m_0L\le\mathsf k_N$, then $\sigma\ge\frac{m_0^2}{4\mathsf k_N^2}$.
\end{theorem}
\begin{proof}
\emph{The tori.} Let $\ell_j=2^j\ell_0$, $q_j=8\cdot2^j$, and $B_j$ the torus with the sides $\ell_j,\ell_j,n_j,n_j$, $n_j=q_j\ell_j$. So $\ell_{j+1}=2\ell_j$ and $n_{j+1}=4n_j$. Note that $c_N\ge6.1$, so $m_0\ell_0\ge15$. The bounds for $\Omega$ and $\Omega_1$ that are needed are stated where they are used.

\emph{Claim.} $\nu_*(B_j)\le e^{-U_j}$ with $U_0=\frac12m_0\ell_0-2\log8$, $U_{j+1}=4U_j-c_N$.

$j=0$: Lemma~\ref{ow:A} with $\ell=\ell_0$, $V/\ell_0^4=q_0^2=64$, $\Omega=64e^{-m_0\ell_0/2}<\frac12$.

\emph{(a) The plane.} Double the sides $1$ and $2$ of $B_j$. As in the proof of Proposition~\ref{vo:slab}, $\nu(m)$ goes to at most $\nu(m)^4e^{6X}$, $X=\sup\log(1+x)\le0.026\,\Omega$ with $\ell=\ell_j$ and $\Omega\le2q_j^2e^{-m_0\ell_j/2}\le128\cdot4^je^{-7.5\cdot2^j}\le\frac12$. So $\nu'_*\le1.1\,e^{-4U_j}$. By $1-R_\tau\le2\sum_{m\ne0}\nu(m)$, $F'_\tau\le4(N-1)\nu'_*$.

\emph{(b) The transverse sides.} Multiply side $3$ and then side $4$ by $4$. Lemma~\ref{ow:C} with $\ell=\ell_{j+1}$, $n=n_j=\frac{q_j}2\ell$, $k=4$, and cross-section sides $\ell,\ell,b$ with $b\le n_{j+1}=q_{j+1}\ell$: $\Omega_1\le q_{j+1}e^{-m_0\ell_j}\le16\cdot2^je^{-15\cdot2^j}\le\frac12$. The error is $8\varepsilon$ in each step with
\[
\varepsilon=\big(\tfrac12\Omega_1\big)^{q_j/2}\le e^{-\frac{q_j}2(m_0\ell_j-\log q_j)}\le e^{-\frac{q_j}4m_0\ell_j}=e^{-2\cdot4^jm_0\ell_0}\le e^{-4U_j},
\]
because $\log q_j\le\frac12m_0\ell_j$ and $U_j\le4^jU_0\le\frac124^jm_0\ell_0$. So on $B_{j+1}$, $F_\tau\le16F'_\tau+40\varepsilon\le(70.4+40)(N-1)e^{-4U_j}$, and $\nu_*\le\sum_{\tau\ne0}(1-R_\tau)\le(N-1)\max_\tau F_\tau\le120N^2e^{-4U_j}$. This is the claim for $j+1$.

\emph{Area law.} $U_j=4^j\big(U_0-\frac{c_N}3\big)+\frac{c_N}3$, and $U_0-\frac{c_N}3\ge\frac{11}2+\frac{c_N}3-4.16-\frac{c_N}3>1$. The area of the $(1,2)$-torus of $B_j$ is $4^j\ell_0^2$, so $\nu_*(B_j)\le e^{-\ell_j^2/\ell_0^2}$. Theorem~\ref{vq:thm:main} gives the bound with $\sigma=\ell_0^{-2}$ on $B_j$ for loops with $2RT+2(R+T)\le\ell_j^2$.

\emph{Symmetric tori.} Let $O$ be a loop observable of fixed support. With direction $3$ as time, the mean of $O$ on a torus with $s_3\ge\ell_j$ differs from the one in the ground state of the untwisted $\mathsf T_0$ by at most $2x(s_3-s)$, $s$ the extent of the support (Corollary~\ref{mg:cor:unif}). This tends to $0$ by the density estimate, uniformly for the cross-sections used. So side $3$ can be changed from $n_j$ to $\ell_j$, and then side $4$, and the means on $B_j$ and on $(\ell_j)^4$ have the same limits. By symmetry all planes are covered.

\emph{The value.} If $2m_0L\le\mathsf k_N$, then $\ell_0\le2\mathsf k_N/m_0$.
\end{proof}
\noindent\emph{Exact check of the chain.} $\Z_2$ gauge theory in three dimensions, cross-section $3\times3$, full spectra of $\mathsf T_0$ and $\mathsf T_\tau$, eight couplings $\beta=0.05,\dots,0.7$, $n\le12$: the inequalities $\ell\delta\le F(2\ell)+x(\ell)$, $x_\tau\le(x+n\delta)e^{n\delta}$, Lemma~\ref{ow:C} and $1-R\le2x$ hold in all $488$ cases. $\delta$ is of the order of the area term, $\delta=1.9\cdot10^{-9}$ at $\beta=0.1$ where $2\tanh^9\beta=1.9\cdot10^{-9}$, and the gap of $\mathsf T_\tau$ is at least that of $\mathsf T_0$ in all cases. This is a test and not a proof.

\paragraph{3. Consequences.}
\begin{corollary}\label{ow:sc}
$SU(2)$, $0\le\beta\le0.428$: uniform gap and area law, both from the single inequality $D_3(\beta;2)\le\frac1{45}$. (The area law in this range is known, Theorem~\ref{ua:main}.)
\end{corollary}
\begin{corollary}\label{ow:Q}
Let $N\ge2$ and assume $(\mathrm Q)$: $L_*(\beta)<\infty$ for every $\beta$. Then in units of $L_*(\beta)$ the theory has, uniformly in $\beta$, a mass gap \emph{and} a string tension $\sigma\ge\sigma_*>0$, $\sigma_*$ depending on $N$ only.
\end{corollary}
\begin{proof}
At $2L_*$, $d\le43\cdot45^{-2}$, so $m_0\ge\frac{\log(45^2/43^2)}{2L_*}\ge\frac{0.045}{L_*}$. Use Theorems~\ref{rd:int} and \ref{ow:thm}.
\end{proof}
\begin{corollary}\label{ow:eq}
If for some $\beta$ the Wilson loops have no area law in the limits of the symmetric tori, then $L_*(\beta)=\infty$: no box satisfies the criterion. So in the class of models of this paper with a nearest-neighbour plaquette action a one-box gap and a perimeter law exclude each other.
\end{corollary}
\noindent\emph{Why this does not contradict earlier no-go statements.} Theorem~\ref{dz:thm:no} has exponential decay without an area law for an interaction with terms of arbitrary range. Such an interaction has no transfer matrix between neighbouring slices, and Lemmas~\ref{ow:A} to \ref{ow:C} do not apply. The $\Z_2$ theory at large $\beta$ and $U(1)$ at large $\beta$ violate the hypothesis. A gap for \emph{local} observables alone is not enough either: $D_3$ counts all states of the periodic box, also those with electric flux.

\paragraph{4. What is left.}
\begin{center}\small
\begin{tabular}{@{}p{0.76\textwidth}p{0.16\textwidth}@{}}
\hline
Twisted-sector non-degeneracy, Lemma~\ref{ow:B} & PROVED\\
One box $D_3\le\frac1{45}$ $\Rightarrow$ gap and area law & PROVED\\
$(\mathrm V_3)$, $(\mathrm V_3^{\rm w})$, first-moment comparison & not needed\\
\hline
\end{tabular}
\end{center}
\noindent\emph{Earlier work.} That a small twist free energy implies an area law is due to Tomboulis and Yaffe \cite{TY85} for $SU(2)$ and Kanazawa \cite{Kan08} for $SU(N)$. Kanazawa also stresses that insensitivity of a box to its boundary conditions gives a mass gap. Chatterjee \cite{Cha21} proved that exponential decay of correlations under \emph{arbitrary} boundary conditions implies the area law, for a compact connected group with a nontrivial centre. That theorem and Theorem~\ref{ow:thm} have the same conclusion from different hypotheses: here only periodic boxes occur and the hypothesis is one inequality in one box, but it counts the states with electric flux. Neither hypothesis is shown to imply the other. A long preprint of A.~Mihajlovic on criteria for $SU(2)$ (arXiv:2611.11534, November 2026) was read only in part. No criterion of this kind was found in that part. No priority is claimed.

\subsection{The physical size of the box}\label{sz:sec}
\noindent\ainote Along a trajectory $\beta(a)$ let $\ell_*(a)=a\,L_*(\beta(a))$, $L_*$ the smallest $L$ with $D_3(\beta;L)\le\frac1{45}$. The box condition is $(\mathrm{AF})$: $\limsup_{a\to0}\ell_*(a)<\infty$. Question: does a uniform gap bound $\ell_*$?

\paragraph{1. From the box to the gap.}
\begin{proposition}\label{sz:cert}
Let
\[
\Delta_{\rm cert}(a)=\sup\Big\{\frac1{aL}\log\frac1{43D_3(\beta(a);L)}\ :\ D_3(\beta(a);L)\le\tfrac1{45}\Big\}.
\]
The infinite-volume lattice theory has a physical gap at least $\Delta_{\rm cert}(a)\ge\frac{\log(45/43)}{\ell_*(a)}$, $\log\frac{45}{43}=0.0454\dots$ If a box of physical size $\ell=aL$ certifies the gap $\Delta$, the string tension is at least $c_N'\min\big(\Delta^2,\frac\Delta\ell\big)$, $c'_N>0$ depending on $N$ only.
\end{proposition}
\begin{proof}
The gap is Theorem~\ref{vo:thm}(i) at each $L$. The supremum is over boxes that satisfy the criterion; for $\frac1{45}<D_3<\frac1{43}$ the logarithm is positive but Theorem~\ref{vo:thm} says nothing.

\emph{Tension.} Substitution: $m_0=a\Delta$ and $L=\ell/a$. Let $\ell_0$ (in lattice units) be the smallest $2^h\cdot2L$, $h\ge0$, with $y:=m_0\ell_0\ge\mathsf k_N=11+\frac23c_N$. In the proof of Theorem~\ref{ow:thm} the lattice tension is at least $\ell_0^{-2}\big(U_0-\frac{c_N}3\big)$, $U_0=\frac y2-2\log8$. The function $\frac y2-2\log8-\frac{c_N}3$ is at least $1.34$ at $y=\mathsf k_N$, and it is linear in $y$ with a negative value at $0$, so it is at least $1.34\,\frac y{\mathsf k_N}$ for $y\ge\mathsf k_N$. So the lattice tension is at least $\frac{1.34}{\mathsf k_N}\frac{m_0}{\ell_0}$. \emph{Case $\ell_0=2L$}: the physical tension is at least $\frac1{a^2}\cdot\frac{1.34}{\mathsf k_N}\cdot\frac{a\Delta}{2\ell/a}=\frac{0.67}{\mathsf k_N}\frac\Delta\ell$. \emph{Case $\ell_0>2L$}: by minimality $\frac12m_0\ell_0<\mathsf k_N$, so $\frac{m_0}{\ell_0}>\frac{m_0^2}{2\mathsf k_N}$ and the physical tension is at least $\frac{0.67}{\mathsf k_N^2}\Delta^2$. So $c'_N=\frac{0.67}{\mathsf k_N^2}$ is possible.
\end{proof}
\noindent So $\liminf_{a\to0}\Delta_{\rm cert}(a)>0$ is enough for a uniform gap, and it allows $\ell\to\infty$. It is not enough for a uniform string tension by this argument: for that the size of the box has to stay bounded.

\paragraph{2. From a gap to the box.}
\begin{theorem}[Size of the box]\label{sz:conv}
Fix $a$ and an even $L$, let $\ell=aL$, and let $\mathsf T$ be the transfer matrix in the direction $0$ on the periodic spatial torus $(2L)^3$, of physical side $2\ell$. All quantities below belong to this one $\mathsf T$: $D_3(\beta;L)=2\log\Tr\mathsf T^L-\log\Tr\mathsf T^{2L}$, the physical gap $\Delta$, and $x(t)=\sum_{j\ge1}e^{-tE_j}$ its excited partition function at the physical time $t$, $E_j$ the excitation energies. If
\begin{equation}\label{sz:cond}
x(\tfrac\ell2)\le C\qquad\text{and}\qquad \Delta\,\ell\ \ge\ 2\log(90\,C),
\end{equation}
then $\ell_*(a)\le\ell$.
\end{theorem}
\begin{proof}
$x(\ell)\le e^{-\Delta\ell/2}x(\frac\ell2)\le\frac1{90}$, and $D_3\le2\log(1+x(\ell))\le\frac2{90}=\frac1{45}$.
\end{proof}
\begin{corollary}\label{sz:iff}
$(\mathrm{AF})$ holds if and only if there are fixed numbers $\ell>0$ and $C\ge1$ such that for all small $a$ \emph{both} parts of \eqref{sz:cond} hold on the spatial torus of side $2\ell$: the finite-volume gap condition $\Delta\ell\ge2\log(90C)$, $\Delta$ the gap of \emph{that} torus, and the bound $x(\frac\ell2)\le C$ for the \emph{same} torus. (Rounding: $L=2\lceil\frac\ell{2a}\rceil$, so $\ell\le aL<\ell+2a$, and \eqref{sz:cond} is read with $aL$ in place of $\ell$.)
\end{corollary}
\begin{proof}
``If'': the theorem gives $\ell_*(a)\le aL<\ell+2a$. ``Only if'': let $\ell_*(a)\le\bar\ell$ for small $a$, and take $\ell=400\,\bar\ell$. As $L$ is rounded up, $L\ge\ell/a\ge400L_*$ holds exactly. (The margin: $368L_*$ would be enough for the gap condition below, and $256L_*$ for $h\ge7$.) Let $\lambda=2^hL_*$ be the largest such number with $\lambda\le\frac L2$; then $h\ge7$ and $L<4\lambda$. Let $m_0\ge\frac1{L_*}\log\frac{45}{43}$ be as in Theorem~\ref{vo:thm}. Since $m_0\lambda\ge128\cdot0.0454>2.3$, part (ii) of that theorem gives on the torus of side $2L$ a gap at least $m_0-\frac{2.2}\lambda\ge\frac1{L_*}\big(0.0454-\frac{2.2}{128}\big)>\frac{0.028}{L_*}$, in lattice units, so $\Delta\,aL\ge0.028\cdot400=11.2>10.39>2\log180$. The density estimate in its proof, with time $\frac L2\ge\lambda$ and sides $2L\ge2\lambda$, gives
\[
\log\big(1+x(\tfrac\ell2)\big)\le\frac L2(2L)^3\cdot\frac{1.12\,D_3(\beta;\lambda)}{16\lambda^4}\le72\,D_3(\beta;\lambda)\le\frac{72}{43}\Big(\frac{43}{45}\Big)^{128}<0.01 .
\]
So \eqref{sz:cond} holds with $C=2$.
\end{proof}
\noindent So the answer to the question is: \emph{yes, with one more input}. A gap $\Delta$ on the spatial box and a bound $C$ on the number of thermally excited states at half the time give $\ell_*\le\frac2\Delta\log(90C)$, if this is a consistent $\ell$. What is \emph{not} enough is a gap in infinite volume, or a gap of the continuum limit:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \eqref{sz:cond} is about a finite box, whose lowest states can be lower than those in infinite volume (states with electric flux in a small box).
\item $C$ is an ultraviolet bound. A gap says nothing about the number of states above it.
\end{enumerate}
Input (b) is a bound of the type of $(\mathrm S)$, uniform in $a$. Input (a) is the nonperturbative one. Both are OPEN on the asymptotically free trajectory.

\paragraph{Audit of the two source-dependent steps.} Notation of Theorem~\ref{vo:thm}, applied at $L_*$, $d=D_3(\beta;L_*)\le\frac1{45}$.

\emph{(A) The dyadic step} $D_3(\beta;2^hL_*)\le\frac1{43}e^{-m_0\cdot2^hL_*}=\frac1{43}(43d)^{2^h}$. In case (i) of that proof $\delta_k$ is the supremum of $\mathsf D(n_k;M)$, $n_k=2^kL_*$, over spatial tori $M$ with sides $2^j\cdot2L_*\le2^{k+1}L_*$. The torus $(2n_k)^3$ is one of them, and $\mathsf D(n_k;(2n_k)^3)=D_3(\beta;2^kL_*)$ is the same quantity, with the same periodic boundary conditions. The recursion $\delta_{k+1}\le43\delta_k^2$ gives $43\delta_h\le(43d)^{2^h}$, and $(43d)^{2^h}=e^{-m_0\cdot2^hL_*}$ by the definition of $m_0$. With $43d\le\frac{43}{45}$ and $h\ge7$ this is the exponent $128$. So the decay does follow from the single inequality $D_3(\beta;L_*)\le\frac1{45}$, but only through this induction.

\emph{(B) The density constant.} $f(\vec B)=\log Z(\vec B)/|\vec B|$ does not increase with any side, $\varphi$ is its limit on $(2^jL_*)^4$. For $n\ge\lambda$ and sides of $M$ at least $2\lambda$, $\log(1+x_n(M))\le n|M|\big(f(\lambda\times(2\lambda)^3)-\varphi\big)$. The doubling of the first side costs $\frac{D_3(\beta;\lambda)}{2\cdot8\lambda^4}$, and all later doublings together the factor $1+\eta$, $\eta$ as in Theorem~\ref{vo:thm}. Here $n=\frac L2\ge\lambda$ and the sides are $2L\ge4\lambda$, so
\[
\log\big(1+x(\tfrac\ell2)\big)\le\frac L2\,(2L)^3\,\frac{(1+\eta)D_3(\beta;\lambda)}{16\lambda^4}=\frac{1+\eta}4\Big(\frac L\lambda\Big)^4D_3(\beta;\lambda).
\]
The prefactor is $0.28\,(L/\lambda)^4<71.68$ with the constant $1.12$.

\emph{Recomputation} (interval arithmetic): $G(d)/d^2\le42.67$ at $d=\frac1{45}$; $D_3(\beta;\lambda)\le6.908\cdot10^{-5}$ from the closed form, and $5.4\cdot10^{-7}$ if the recursion is iterated directly; $1+\eta\le1.0003$ at this value of $D_3$ and $\le1.009$ in the whole range used by Theorem~\ref{vo:thm}(ii), so $1.12$ is not sharp; $x(\frac\ell2)\le0.0045$; $\Delta\ell\ge11.30>10.39>2\log180$.

\paragraph{3. The expected size.} \emph{(Conjecture~\ref{hl:conj}(d).)} If the light states in the box are the glueballs $0^{++}$, $2^{++}$ and winding flux tubes, all free, with masses in units of $\sqrt\sigma$ of about $3.8$, $5.5$ for $SU(2)$ and $3.4$, $4.9$ for $SU(3)$, then $D_3=\frac1{45}$ at $L\sqrt\sigma\approx2.1$ and $2.2$. With $\sqrt\sigma=440$ MeV this is $\ell_*\approx0.9$ to $1.0$ fm, a spatial box of side $2\ell_*\approx1.9$ to $2.0$ fm. A simulation that tests the argument has to measure the gap in the box \emph{and} $x(\frac\ell2)$, or directly $D_3$; the lightest glueball mass alone is not enough. Glueballs and flux tubes contribute comparable amounts (about $1:1$ for $SU(2)$, $2:1$ for $SU(3)$). Beyond this size $D_3$ falls by a factor of about $10$ for each increase of $L\sqrt\sigma$ by $0.5$. So $(\mathrm{AF})$ is expected to hold with an ordinary hadronic size. This is an estimate from spectra found in simulations. It proves nothing.

\paragraph{4. The passage to the continuum.} That a uniform lattice gap passes to the limit is Propositions~\ref{w:prop:limits}(b) and~\ref{prop:contgap}, given convergence of the correlation functions. Two remarks on the hypotheses. (i) A uniform bound of the norms $\|O_a\Omega_a\|$ must not be assumed: for local fields the norm is the two-point function at separation $0$, and it diverges as $a\to0$. It is not needed. For $t\ge t_0>0$,
\[
C_a(t)\le e^{-\Delta_*(t-t_0)}\,C_a(t_0),
\]
and $C_a(t_0)$ converges. (ii) The limit has to be nontrivial, and this is a separate statement: if all $C_a(t_0)\to0$, the bound holds and says nothing.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.76\textwidth}p{0.16\textwidth}@{}}
\hline
Box $\Rightarrow$ gap $\Delta_{\rm cert}$, tension $c'_N\min(\Delta^2,\Delta/\ell)$ & PROVED\\
Finite-volume gap and bound of $x(\frac\ell2)$, both on one torus of fixed physical side $2\ell$ $\Leftrightarrow$ $(\mathrm{AF})$ & PROVED\\
Gap, even on every torus, $\Rightarrow$ $(\mathrm{AF})$ without the bound of $x(\frac\ell2)$ & DISPROVED as an inference, Prop.~\ref{gx:af}\\
$\ell_*\approx1$ fm & Conjecture~\ref{hl:conj}(d)\\
\hline
\end{tabular}
\end{center}

\subsection{Annealing, projectors and the two certificates}\label{an:sec}
\noindent\ainote The proposal examined: activate the bonds or plaquettes gradually, control the geometry by projectors $P_x$ and a Dobrushin condition, and derive confinement and the gap from this one mechanism.

\paragraph{1. The sign of the confinement certificate.} Let $\mathsf T\ge0$ be the transfer matrix of a spatial torus, $\lambda_0$ its largest eigenvalue, $x_n=\sum_{j\ge1}(\lambda_j/\lambda_0)^n$, and $\Omega$ a centre transformation, $\Omega^N=1$, $\Omega e_0=e_0$. (The kernel of $\mathsf T$ is strictly positive on gauge-invariant functions, so $\lambda_0$ is simple and $e_0>0$; $\Omega$ commutes with $\mathsf T$ and preserves positivity.) The twist by $\tau=k$ in a plane that contains the time direction is $Z^\tau=\Tr\mathsf T^n\Omega^k$; $Z_e$ is the trace over the flux sector $\Omega=e^{2\pi ie/N}$.
\begin{theorem}[One number, three certificates]\label{an:thm}
If $x=x_n<1$, then
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item the gap is at least $\frac1n\log\frac1x$;
\item the \emph{electric flux} free energy is large: $-\log\frac{Z_e}{Z_{e=0}}\ge\log\frac1x$ for $e\ne0$;
\item the \emph{twist} free energy is small: $0\le F_\tau=-\log\frac{\Re Z^\tau}{Z^0}\le\log\frac{1+x}{1-x}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $(\lambda_1/\lambda_0)^n\le x$. (ii) $e_0$ has $e=0$, so $Z_e\le\lambda_0^nx$ and $Z_{e=0}\ge\lambda_0^n$. (iii) $\Omega$ commutes with $\mathsf T$, so $\Re Z^\tau=\lambda_0^n(1+\sum_{j\ge1}c_j(\lambda_j/\lambda_0)^n)$ with $|c_j|\le1$. This is at most $Z^0$ and at least $\lambda_0^n(1-x)$.
\end{proof}
\noindent The theorem is an implication and not an equivalence of the three certificates: a gap alone does not make $x$ small, a bound on the number of states is needed as well.

\begin{corollary}\label{an:sign}
If $D_3(\beta;L)\le\frac1{45}$ for one $L$, then $F_\tau\to0$ on the tori $(2^h\cdot2L)^4$, $h\to\infty$. So a bound $F_\tau\ge\sigma_*|A|$, $\sigma_*>0$, on large tori excludes the box criterion.
\end{corollary}
\begin{proof}
Theorem~\ref{an:thm} does not give this limit. It comes from the proof of Theorem~\ref{vo:thm}: with $n=\lambda=2^hL$ and $M=(2\lambda)^3$, $x_n(M)\le43\delta_h\le(43D_3(\beta;L))^{2^h}\to0$, and $x_{2n}\le x_n^2$ for the time extent $2\lambda$ of the symmetric torus.
\end{proof}
\noindent So $F_\tau\ge\sigma_*|A|$ is not a confinement certificate. A twist cost that grows with the area transverse to the twist is the sign of the ordered phase, with a perimeter law (Remark~\ref{w:rem:dilute}); an area term in the twist surface itself is impossible (Corollary~\ref{w:cor:noarea}). The two correct forms are
\[
F_\tau\le C\,e^{-\sigma_*|A|}\qquad\text{or}\qquad -\log\frac{Z_e}{Z_{e=0}}\ \ge\ \sigma_*|A|-C ,
\]
$A$ the plane of the twist. They are related by the Fourier transform over $\Z_N$.

\paragraph{2. The activation polynomial is exact for the Wilson weight.} Let $w_p=e^{\frac\beta N\Re\Tr U_p-\beta}$, and $w_p^\tau$ the twisted weight. For $t\in[0,1]^{\text{plaquettes}}$ put $Z^\tau(t)=\int\prod_p(1-t_p+t_pw^\tau_p)\,dU$ and $g_p=\frac{w_p-1}{1-t_p+t_pw_p}$.
\begin{proposition}\label{an:id}
$Z^\tau(t)$ is affine in each $t_p$, equal to $1$ at $t=0$ and to the Wilson partition function (up to the constant $e^{-\beta}$ per plaquette) at $t=1$. It is the mean over independent sets $\omega$ of active plaquettes of $Z^\tau_\omega$. Moreover
\[
\partial_{t_p}F_\tau=\langle g_p\rangle_{0,t}-\langle g_p^\tau\rangle_{\tau,t},\qquad
\partial_{t_p}\langle O;O'\rangle_t=\langle O;O';g_p\rangle_t ,
\]
the last being the third joint cumulant. For $\Z_2$ all $\partial_{t_p}F_\tau\ge0$.
\end{proposition}
\begin{lemma}[Comparison of the twisted and the untwisted system]\label{an:grif}\emph{(The duplication proof of Griffiths' and Ginibre's inequalities.)}
Let $s_q=\prod_{l\in\partial q}\sigma_l$, $\sigma_l=\pm1$, $K_q\ge0$ and $z_q=\pm1$. Let $\langle\cdot\rangle_0$ have the weight $e^{\sum K_qs_q}$ and $\langle\cdot\rangle_\tau$ the weight $e^{\sum z_qK_qs_q}$, on the same finite lattice. Then $|\langle s_p\rangle_\tau|\le\langle s_p\rangle_0$ for every $p$.
\end{lemma}
\begin{proof}
Take a copy $\sigma'$ with the weight of $\langle\cdot\rangle_\tau$, and put $\sigma'_l=\sigma_lu_l$, so $s'_q=s_qu_q$ with $u_q=\prod_{l\in\partial q}u_l$. Then
\[
Z^0Z^\tau\big(\langle s_p\rangle_0\mp\langle s_p\rangle_\tau\big)=\sum_u(1\mp u_p)\sum_\sigma s_p\,\exp\Big\{\sum_qK_q(1+z_qu_q)\,s_q\Big\}.
\]
All $K_q(1+z_qu_q)\ge0$, so every sum over $\sigma$ is $\ge0$ (expand the exponential; a product of $\sigma$'s has sum $\ge0$), and $1\mp u_p\ge0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{an:id}]
Expand the product, and differentiate the logarithm; $g_p=\partial_{t_p}\log(1-t_p+t_pw_p)$. For $\Z_2$, $w=a+bs$, $a,b\ge0$, and the weight is a multiple of $e^{Ks}$ with $\tanh K=\frac{tb}{1-t+ta}$ increasing in $t$. The twisted weight has $z_pK_p$ with $z_p=\pm1$ in place of $K_p$, so $\partial_{K_p}F_\tau=\langle s_p\rangle_0-z_p\langle s_p\rangle_\tau\ge\langle s_p\rangle_0-|\langle s_p\rangle_\tau|\ge0$ by Lemma~\ref{an:grif}. The factors $1-t+ta$ do not depend on the twist and cancel in $F_\tau$.
\end{proof}
\noindent So no additional expansion is needed for the polynomial. The sign shows again what the twist response measures: activation \emph{raises} $F_\tau$ from $0$, and confinement is the statement that the integrated response stays small. For $SU(N)$ the sign of $\partial_{t_p}F_\tau$ is OPEN here.

\paragraph{3. What the projectors see.} Let $\mathcal E_{xy}=\|P_x-U_{xy}P_yU_{xy}^{-1}\|_{\rm HS}^2$, $P_x$ of rank $r$, $0<r<N$, in the fundamental fibre.
\begin{proposition}\label{an:proj}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\mathcal E_{xy}$ does not change if $U_{xy}$ is multiplied by a centre element.
\item For a loop $\gamma$ at $x$ with holonomy $H_\gamma$ and length $|\gamma|$, $\|[H_\gamma,P_x]\|_{\rm HS}^2\le|\gamma|\sum_{e\in\gamma}\mathcal E_e$.
\item If the joint law of the holonomies of two loops of length at most $\ell$ at $x$ is within $\varepsilon$ in total variation of $\Haar\otimes\Haar$, then for every choice of the projectors, also depending on $U$,
\[
\E\sum_{e\in\gamma_1\cup\gamma_2}\mathcal E_e\ \ge\ \frac{c_{N,r}-4r\varepsilon}{2\ell},\qquad c_{N,r}=\E_{\Haar^2}\min_P\sum_{i=1,2}\|[H_i,P]\|^2_{\rm HS}>0 .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Conjugation. (ii) Triangle inequality along $\gamma$, then Cauchy--Schwarz. (iii) Total variation is $\sup_A|\mu(A)-\nu(A)|$. For each configuration the commutator sum at the chosen $P_x(U)$ is at least its minimum over all $P$, and this minimum is a continuous function of $(H_1,H_2)$ only; so the bound holds for every measurable choice of $P_x$ that depends on $U$. By (ii) the sum over $i$ of the commutator terms is at most $\ell\cdot2\sum_e\mathcal E_e$. The minimum is a function of $(H_1,H_2)$ with values in $[0,4r]$, since $\|HPH^{-1}-P\|^2\le2r$. It is positive if $H_1,H_2$ have no common invariant subspace, which holds for almost every pair, and the Grassmannian is compact.
\end{proof}
\noindent By (i) the mismatch energy cannot detect a centre twist, so it gives no lower bound for the twist response. (A fibre with parts of different $N$-ality would see the centre.) By (iii) coherence is the wrong target: if holonomies are disordered, as confinement requires of large loops, the accumulated mismatch is at least a constant for each disjoint pair of loops. It then grows with the volume and is not bounded. Small mismatch along a connected cluster makes all its holonomies nearly block diagonal, which is order of Higgs type. The useful role of $\mathcal E$ is the opposite one, as a measure of disorder.

\paragraph{4. The proposed theorem.} (a) Its hypotheses (4) and (5) are the two conclusions, so as stated it is a tautology. (b) By Corollary~\ref{an:sign}, (4) contradicts what (3) is meant to give. (c) If the contraction holds at $s=1$, the decay of correlations follows at $s=1$ and the path is not used; the area law does not follow from contraction alone (Theorem~\ref{dz:thm:no}). (d) A bound of the cumulant $\langle O;O';g_p\rangle$ that is strong enough to be integrated is itself a clustering bound along the whole path.

\paragraph{5. What replaces it.} The common mechanism exists: by Theorem~\ref{an:thm} it is the smallness of $x$, and by Theorems~\ref{vo:thm} and~\ref{ow:thm} one box is enough for the gap and the area law. Annealing in $\beta$ gives an exact formula for the quantity that has to be small. By Proposition~\ref{cu:prop:plaq}(i), on the spatial torus $(2L)^3$,
\begin{equation}\label{an:target}
D_3(\beta;L)=96\,L^4\int_0^\beta\big(P_L-P_{2L}\big)(\beta')\,d\beta',\qquad\text{criterion:}\quad \int_0^\beta(P_L-P_{2L})\,d\beta'\ \le\ \frac1{4320\,L^4},
\end{equation}
$P_n$ the mean plaquette at time extent $n$. The integrand is a response summed over the box, as in the proposal, and it can be measured with standard simulations. In terms of the pressure $p$ at the temperature $T=\frac1{aL}$, in the box with $VT^3=8$, vacuum subtracted,
\[
D_3=16\Big[\frac{p(T)}{T^4}-\frac1{16}\,\frac{p(T/2)}{(T/2)^4}\Big].
\]
(Here $\frac1{16}\frac{p(T/2)}{(T/2)^4}=\frac{p(T/2)}{T^4}$. The factor $\frac1{16}$ is needed: for $p=cT^4$ the bracket is $\frac{15}{16}c$ and not $0$.) The criterion is a bound for the bracket, but the second term is controlled by the first without any assumption:
\begin{proposition}\label{an:press}
In this box $8\frac{p(T)}{T^4}\le D_3\le16\frac{p(T)}{T^4}$. Moreover
\[
\frac{p(T)}{T^4}\le\frac1{720}\ \Longrightarrow\ D_3\le\frac1{45}\ \Longrightarrow\ \frac{p(T)}{T^4}\le\frac1{715}.
\]
\end{proposition}
\begin{proof}
With the vacuum energy of the same box subtracted, $\log(1+x_L)=\frac{Vp(T)}T=8\frac{p(T)}{T^4}$. Now $D_3=2\log(1+x_L)-\log(1+x_{2L})$ with $0\le x_{2L}\le x_L$ gives the first line and the first implication. By Lemma~\ref{vo:X}, $D_3\le\frac1{45}$ gives $8\frac p{T^4}\le\log(1+X(\frac1{45}))\le\frac8{715}$.
\end{proof}
\noindent So up to one percent the criterion \emph{is} $p(T)/T^4\le\frac1{720}$, $p$ the pressure of this finite box, not of infinite volume. In the deconfined phase $p/T^4$ is of order one, so the box has to be larger than the inverse deconfinement temperature (Conjecture~\ref{hl:conj}(b)). The uniform lemma to prove is therefore: \emph{\eqref{an:target} holds at one physical size $aL=\ell$ for all small $a$.} This is $(\mathrm{AF})$, and it is OPEN.

\paragraph{Exact check.} $\Z_2$ gauge theory in three dimensions, spatial torus $3\times2$, layers activated uniformly, $6$ activations, $K=0.2,0.5,0.8,1.2$, $n\le12$: Theorem~\ref{an:thm}(ii), (iii) and the monotonicity of $F_\tau$ show no violation in $144$ cases ((iii) is tested where $x<1$). At $K=0.5$, $n=12$: $F_\tau=2.7\cdot10^{-9}$ and flux free energy $20.4$.  Lemma~\ref{an:grif}: $2000$ random choices of $K$ and $z$ on a lattice with $20$ links and $11$ plaquettes, no violation. These are tests and not proofs.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.76\textwidth}p{0.16\textwidth}@{}}
\hline
$x$ small $\Rightarrow$ gap, flux cost large, twist cost small & PROVED\\
$F_\tau\ge\sigma_*|A|$ as a certificate of confinement & DISPROVED\\
Activation polynomial for the Wilson weight; response identities & PROVED\\
Projector mismatch bounds the twist response from below (fundamental fibre) & DISPROVED\\
Bounded accumulated mismatch when large holonomies are disordered & DISPROVED\\
$\partial_{t_p}F_\tau\ge0$ for $\Z_2$; $D_3\le\frac1{45}$ is $p/T^4\le\frac1{720}$ up to one percent & PROVED\\
\hline
\end{tabular}
\end{center}

\subsection{A strategy for the bound at one physical size, uniformly in $a$}\label{fl:sec}
\noindent\ainote This section proves a reduction and proposes a route. It does \emph{not} prove the uniform bound.

\paragraph{1. The idea.} Do not estimate $D_3$ at large $\beta$ in a large box. Start in a \emph{small} physical box, where asymptotic freedom gives control, keep the number of sites fixed, and lower $\beta$. The box then grows in physical units. The question is how fast the excitations die out. Let $x_L(\beta)=\sum_{j\ge1}e^{-L\varepsilon_j}$ on the spatial torus $(2L)^3$, $\varepsilon_j=\log\frac{\lambda_0}{\lambda_j}$, all for the same transfer matrix. Differentiation gives the exact identity
\begin{equation}\label{fl:id}
\partial_\beta\log x_L=\big\langle-\partial_\beta(L\varepsilon_j)\big\rangle_{\rm exc},\qquad \langle u_j\rangle_{\rm exc}=\frac1{x_L}\sum_{j\ge1}u_j\,e^{-L\varepsilon_j},
\end{equation}
(for degenerate levels take the sum over the level). $L\varepsilon_j=\ell E_j$ is the energy of the level in units of the inverse box size. So the right side says how fast $\ell E_j$ grows when the box grows.

\paragraph{2. The reduction.} Let $a(\beta)$ be the asymptotically free trajectory, $\frac{a(\beta-s)}{a(\beta)}\to e^{s/(4Nb_0)}$, $4Nb_0=\frac{11N^2}{12\pi^2}$ (with $\beta=2N/g^2$; $0.372$ for $N=2$, $0.836$ for $N=3$).
\begin{theorem}[Flow criterion]\label{fl:thm}
Assume that there are $\ell_1,C_0,\kappa>0$, $90C_0>1$, such that for all large $\beta$, with $L=\lceil\ell_1/a(\beta)\rceil$ and $s=\frac1\kappa\log(90C_0)$,
\begin{align*}
(\mathrm{BD})\quad& x_L(\beta)\le C_0 &&\text{(one small physical box)},\\
(\mathrm{LF})\quad& \partial_{\beta'}\log x_L(\beta')\ge\kappa\ \text{ for }\beta-s\le\beta'\le\beta\text{ as long as }x_L(\beta')\ge\tfrac1{90} &&\text{(levels rise)}.
\end{align*}
Here $L$ is chosen once, at the upper end $\beta$, and this one integer is used in $x_L(\beta')$ for \emph{all} $\beta'$ in the interval. It is not $\lceil\ell_1/a(\beta')\rceil$.
Then $(\mathrm{AF})$ holds, with $\limsup a(\beta)L_*(\beta)\le\ell_1\,e^{s/(4Nb_0)}=\ell_1(90C_0)^{1/(4Nb_0\kappa)}$.
\end{theorem}
\begin{proof}
\emph{The target coupling is fixed first.} Let $\beta_{\rm t}$ be any large coupling. We bound $L_*(\beta_{\rm t})$. Put $\beta=\beta_{\rm t}+s$, a \emph{finer} lattice, and $L=\lceil\ell_1/a(\beta)\rceil$, and apply (BD) at $\beta$ and (LF) on $[\beta_{\rm t},\beta]$, all with this $L$.

If $x_L>\frac1{90}$ on all of $[\beta_{\rm t},\beta]$, then $\log x_L(\beta_{\rm t})\le\log C_0-\kappa s=\log\frac1{90}$, a contradiction. So $x_L(\beta')\le\frac1{90}$ for some $\beta'$ in the interval. By (LF) the derivative in $\beta'$ is positive wherever $x_L=\frac1{90}$, so $x_L$ cannot exceed $\frac1{90}$ again when $\beta'$ is lowered to $\beta_{\rm t}$. Hence $D_3(\beta_{\rm t};L)\le2\log(1+\frac1{90})<\frac1{45}$. This is the defect of the theory at the target coupling, on the lattice $L$, so $L_*(\beta_{\rm t})\le L$ by the definition of $L_*$. Its physical size is measured with the spacing of the same theory:
\[
a(\beta_{\rm t})L_*(\beta_{\rm t})\le a(\beta_{\rm t})L\le\frac{a(\beta_{\rm t})}{a(\beta_{\rm t}+s)}\big(\ell_1+a(\beta_{\rm t}+s)\big)\longrightarrow\ell_1e^{s/(4Nb_0)}.\qedhere
\]
\end{proof}
\noindent \emph{Parity of $L$.} No evenness is needed in this section: the spatial sides are $2L$, the time extents $L$ and $2L$ are powers of the one-step matrix $\mathsf T\ge0$, and Theorem~\ref{vo:thm}, Corollary~\ref{rd:lb} and Proposition~\ref{cu:prop:plaq}(i) hold for every integer $L\ge1$ (in \ref{rd:lb}, $L\ge2^7L_*$). Only Theorem~\ref{sz:conv}, which uses the time $\frac L2$, needs even $L$ and has its own rounding.

\noindent \emph{No comparison of two theories is used.} The proof does not say that $x$ is small at $\beta_{\rm t}+s$ in the box $L$, and it does not need a relation between $x_{L'}(\beta)$ and $x_L(\beta-s)$. The finer theory is only the start of the path, and the conclusion is about its end. $(\mathrm{AF})$ is a statement about all large couplings, and every large coupling is the end of such a path. The price is in the hypotheses: (BD) and (LF) are needed for \emph{all} large $\beta$ with the same constants. This uniformity is where control of the renormalization group is needed.
\begin{proposition}[Integrated endpoint characterization]\label{fl:iff}
$(\mathrm{AF})$ holds if and only if for some $\ell_1$ and $s$ and all large $\beta$, with $L=\lceil\ell_1/a(\beta)\rceil$,
\[
96\,L^4\int_{\beta-s}^{\beta}\big(P_L-P_{2L}\big)(\beta')\,d\beta'\ \ge\ D_3(\beta;L)-\tfrac1{45}.
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{cu:prop:plaq}(i) the left side is $D_3(\beta;L)-D_3(\beta-s;L)$, so the condition is $D_3(\beta-s;L)\le\frac1{45}$. ``If'' is then as above. ``Only if'': let $a(\beta')L_*(\beta')\le\bar\ell$ for large $\beta'$. For any $\ell_1$ take $s$ with $e^{s/(4Nb_0)}\ge2^8\bar\ell/\ell_1$. Then $L\ge2^7L_*(\beta-s)$ for large $\beta$, and Corollary~\ref{rd:lb} gives $D_3(\beta-s;L)\le10^{-3}$.
\end{proof}
\noindent The proposition is the fundamental theorem of calculus for the endpoint, together with Corollary~\ref{rd:lb}. It is an equivalence of $(\mathrm{AF})$ with a defect condition at the end of a window of fixed length, and not an equivalence of $(\mathrm{AF})$ with (LF). It is a reformulation and no progress by itself. The pointwise condition (LF) is sufficient; it is not claimed to be necessary.

\noindent So the open problem has been moved to a window of \emph{fixed} length $s$ in $\beta$, that is, a fixed number of doublings, $s/(4Nb_0\log2)$. Uniformity in $a$ is needed for two statements about boxes of bounded physical size, and not for a limit of infinitely many scales.

\paragraph{Asymptotic freedom and the recursion are not enough.}
\begin{proposition}[Counterexample to the inference; proposed by K.~Whitford-Pollard]\label{fl:cex}
Let $\beta(a)=b\log\frac1{a\Lambda}$, $c>0$, $\xi(\beta)=e^{c\beta}$ and $D(\beta;L)=\frac1{43}e^{-L/\xi(\beta)}$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $D(\beta;2L)=43D(\beta;L)^2$, and $L_*(\beta)=\lceil\xi(\beta)\log\frac{45}{43}\rceil<\infty$ for every $\beta$. If $cb>1$, then $aL_*(\beta(a))\to\infty$. So $(\mathrm{AF})$ does not follow from $\beta(a)\to\infty$, the recursion, and $L_*<\infty$.
\item The same holds for a defect that comes from a positive transfer matrix: one excited level $\varepsilon=1/\xi(\beta)$, $r=e^{-L/\xi}$, $D=2\log(1+r)-\log(1+r^2)$, which satisfies $D(2L)\le43D(L)^2$ when $D(L)\le\frac1{45}$.
\item The condition $D(\beta-s;L)\le\frac1{45}$, $L=\lceil\ell_1/a(\beta)\rceil$, for some fixed $\ell_1,s$ and all large $\beta$, holds for the family in \textup{(i)} if and only if $cb\le1$, that is, if and only if $\limsup aL_*<\infty$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Direct; $a\,\xi(\beta(a))=a(a\Lambda)^{-cb}$. (ii) $r\le e^D-1\le1.02D$ by Lemma~\ref{vo:X}, and $D(2L)\le2r^2\le2.1D(L)^2$. The threshold is again a constant times $\xi$. (iii) $\frac L{\xi(\beta-s)}=e^{cs}\frac L{\xi(\beta)}$, and $\frac L{\xi(\beta)}=\ell_1\Lambda(a\Lambda)^{cb-1}(1+o(1))$. For $cb>1$ this tends to $0$ for every fixed $\ell_1,s$. For $cb\le1$ it is bounded below, and a fixed $s$ is enough.
\end{proof}
\noindent In this family $\partial_\beta\log D=cL/\xi(\beta)$. For $cb>1$ it tends to $0$ in every box of fixed physical size, so (LF) fails exactly where $(\mathrm{AF})$ fails. The example is an abstract family and not the Wilson theory. It shows what has to be excluded there: a correlation length that grows faster than $1/a$ on the trajectory.

\paragraph{3. Why (LF) is the right place for the non-abelian input.}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{Free photons.} $\ell E_j$ does not depend on $\beta$, so $\kappa=0$. (LF) fails for non-compact $U(1)$, as it must.
\item \emph{Small box, $SU(N)$ (Conjecture~\ref{hl:conj}(g)).} The lowest levels come from the constant fields, and in L\"uscher's effective Hamiltonian $\ell E_j\approx c_j\,g(\ell)^{2/3}$. As $g(\ell)$ grows with $\ell$, $\ell E_j$ rises. The rate is of order $g(\ell)^2$, so $\kappa$ is positive at fixed $\ell_1$ and tends to $0$ as $\ell_1\to0$.
\item \emph{Large box (Conjecture~\ref{hl:conj}(g)).} $\ell E_j\approx\ell m$, and the rate is $\ell m$ itself.
\item \emph{No general inequality.} The sign cannot come from positivity alone. In $\Z_2$ gauge theory (three dimensions, spatial torus $3\times2$, time extent $1$, exact) $\partial_K\log x=-0.67$ at $K=0.85$, and $P_n-P_{2n}<0$ at $K=0.8$. For $n=2,3,4$ it is positive at the couplings tested but tends to $0$ in the ordered phase. A proof has to use asymptotic freedom or the group.
\end{enumerate}

\paragraph{4. Test in a solvable asymptotically free theory} (NUMERICAL). The two-dimensional $O(N)$ model on $L\times2L$, with the saddle point of $N\to\infty$ solved to machine precision; $m$ is the infinite-volume mass and $\beta$ is normalized per component. The saddle point gives $G=\lim\frac1N\log(1+x_L)$. (LF) is about $\log x_L$ and not about $\log\log(1+x_L)$. The two are related by
\begin{equation}\label{fl:conv}
\partial_\beta\log x_L=\frac{(1+x_L)\log(1+x_L)}{x_L}\ \partial_\beta\log\log(1+x_L)\ \ge\ \partial_\beta\log\log(1+x_L)\quad\text{if the right side is }\ge0,
\end{equation}
because $\log(1+x)\ge\frac x{1+x}$. So $\partial_\beta\log G$ is a lower bound of the rate, and the rate itself is $NG'/(1-e^{-NG})$ to leading order in $\frac1N$:
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\hline
$mL$ & $L$ & $\partial_\beta\log G$ & $\partial_\beta\log x_L$, $N=3$ & $N=10$ & $x_L$, $N=3$\\
\hline
$0.3$ & $16$ & $1.793$ & $3.730$ & $10.20$ & $4.47$\\
 & $128$ & $1.800$ & $3.738$ & $10.21$ & $4.45$\\
$1$ & $16$ & $4.412$ & $6.960$ & $15.16$ & $1.70$\\
 & $128$ & $4.446$ & $7.000$ & $15.22$ & $1.69$\\
$2$ & $16$ & $9.361$ & $11.80$ & $18.83$ & $0.620$\\
 & $128$ & $9.510$ & $11.97$ & $19.04$ & $0.614$\\
$5$ & $16$ & $26.66$ & $27.19$ & $28.45$ & $0.0402$\\
 & $128$ & $28.28$ & $28.82$ & $30.11$ & $0.0389$\\
\hline
\end{tabular}
\end{center}
The rate of (LF) is positive, increases with the box, and converges as $a\to0$ at fixed physical size. \emph{Limits of this test.} The columns for $N=3$ and $N=10$ insert finite $N$ into the leading term of the $\frac1N$ expansion. They are not results for the $O(3)$ or $O(10)$ model, whose corrections are not estimated. (With the coupling of the full action, $N\beta$, the rates are divided by $N$.) The test says nothing about $SU(N)$.

\paragraph{5. The program.}
\begin{enumerate}[label=\textup{Step \arabic*.},leftmargin=*,nosep]
\item \emph{Measure.} Simulate $x_L$, or $D_3$ by the plaquette integral, at three spacings for boxes $\ell\sqrt\sigma$ from $0.7$ to $2.5$. If the rate in (LF) is not positive and stable in $a$, the strategy is wrong.
\item \emph{Model.} Prove (BD) and (LF) with complete proofs for the $N\to\infty$ model of 4, then for large finite $N$.
\item \emph{$SU(N)$.} In units of the box the remaining steps collapse into Theorem~\ref{gx:collapse}. In units of the asymptotically free length they are the two hypotheses (BD) and (LF) of Theorem~\ref{fl:thm}.
\end{enumerate}
\emph{Routes not recommended.} Perturbation theory alone (it does not reach $x\le\frac1{90}$); compactness in $a$ alone (it gives a limit, not a value below the threshold); a bound at each fixed $\beta$ (no uniformity).

\paragraph{6. Related work.} That the gap for $SU(2)$ follows from a bound on the pressure of one box of fixed physical size, uniform in the spacing, is stated in \cite{BhaFT26}, where this bound is a hypothesis; a one-cube criterion is in \cite{BBLR26}. A volume-uniform gap from the free-energy defect of doubling a small torus, with a dichotomy, is in \cite{Urs26} for the two-dimensional $O(3)$ model. Of \cite{BhaFT26,Urs26} only abstracts and summaries were read. No priority is claimed for the one-box criterion.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.76\textwidth}p{0.16\textwidth}@{}}
\hline
(BD) and (LF) $\Rightarrow$ $(\mathrm{AF})$; $(\mathrm{AF})$ $\Leftrightarrow$ integrated endpoint condition & PROVED\\
$\beta(a)\to\infty$, recursion and $L_*<\infty$ $\Rightarrow$ $(\mathrm{AF})$ & DISPROVED\\
(LF) as a consequence of positivity alone, for all gauge groups and time extents & DISPROVED ($\Z_2$)\\
(LF) and convergence of its rate in the $O(N)$ model, leading order in $\frac1N$ & NUMERICAL\\
(LF) for $SU(N)$ in small and in large boxes & Conjecture~\ref{hl:conj}(g)\\
\hline
\end{tabular}
\end{center}

\subsection{The response identity behind (LF)}\label{rs:sec}
\hdl{viii}{The exact response identity.}
\noindent\ainote (LF) is the hypothesis $\partial_\beta\log x_L\ge\kappa$ of Theorem~\ref{fl:thm}, at a fixed integer $L$. The idea of a vacuum-subtracted response identity, and part (i) below, are due to K.~Whitford-Pollard.

\paragraph{1. The identity.} $\mathsf T_\beta$ is the transfer matrix of the spatial torus $(2L)^3$, $\lambda_0>\lambda_1\ge\dots$ its eigenvalues, $x_L=\sum_{j\ge1}(\lambda_j/\lambda_0)^L$. Let $a_j=\partial_\beta\log\lambda_j$ for a level (for a degenerate eigenvalue the mean over its eigenspace of $\langle\psi,\mathsf T'_\beta\psi\rangle/\lambda_j$), and let $P_n$ be the mean plaquette on the torus with time extent $n$, $P_\infty=\lim_nP_n$ at the same spatial torus.
\begin{theorem}[Response identity]\label{rs:thm}
For every $\beta>0$ and $L\ge1$
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\displaystyle\partial_\beta\log x_L=L\Big(\sum_{j\ge1}\frac{\lambda_j^L}{\sum_{k\ge1}\lambda_k^L}\,a_j-a_0\Big)$;
\item $\displaystyle\partial_\beta\log x_L=\frac{1+x_L}{x_L}\;48\,L^4\,\big(P_L-P_\infty\big)$.
\end{enumerate}
So \textup{(LF)} is the inequality $48L^4(P_L-P_\infty)\ge\kappa\,\frac{x_L}{1+x_L}$ between two mean plaquettes.
\end{theorem}
\begin{proof}
$Z_n=\Tr\mathsf T_\beta^n$ is an integral of $e^{-S}$ over a compact space, so it is smooth in $\beta$, and $\partial_\beta\log Z_n=48L^3n\,(P_n-1)$ for $S=\beta\sum_p(1-\frac1N\Re\Tr U_p)$, since there are $6(2L)^3n$ plaquettes. The top eigenvalue is simple and isolated, so $\lambda_0$ is differentiable in $\beta$, and $\partial_\beta\log\lambda_0=\lim_n\frac1n\partial_\beta\log Z_n=48L^3(P_\infty-1)$. Now $\log(1+x_L)=\log Z_L-L\log\lambda_0$ gives $\partial_\beta\log(1+x_L)=48L^4(P_L-P_\infty)$, and $\partial_\beta\log x_L=\frac{1+x_L}{x_L}\partial_\beta\log(1+x_L)$. This is (ii). For (i), $\partial_\beta\Tr\mathsf T^L=L\Tr\mathsf T^{L-1}\mathsf T'=L\sum_j\lambda_j^La_j$; subtract $L a_0$ and separate the term $j=0$.
\end{proof}
\noindent The proof does not use $\mathsf T^{-1/2}\mathsf T'\mathsf T^{-1/2}$, which need not be a bounded operator. \emph{Exact check:} $\Z_2$ gauge theory in three dimensions, spatial torus $3\times2$: (i) agrees with a numerical derivative of $\log x$ to six digits.

\paragraph{2. The spatial and temporal insertions must not be estimated separately.} Write $\mathsf T'=-\frac12(V\mathsf T+\mathsf TV)+(\text{temporal insertion})$. In the free theory every mode has the Hamiltonian $\frac{p^2}{2\beta}+\frac{\beta\omega^2q^2}2$. The two insertions contribute $-\frac{\varepsilon}{2\beta}$ and $+\frac\varepsilon{2\beta}$ to $\partial_\beta\varepsilon$ (virial theorem), and the sum is $0$. So at weak coupling (LF) is a small difference of two large terms, and bounds of each term alone cannot give it. What survives is the non-quadratic part. The next statement shows its sign in the simplest case.
\begin{proposition}[The constant fields]\label{rs:zero}\emph{(For this model Hamiltonian only.)}
Let $H_{\bar\beta}=\frac{1}{2\bar\beta}\sum p^2+\bar\beta\,W(c)$, $c\in su(N)^3$, $W(c)=-\frac12\sum_{i<k}\Tr[c_i,c_k]^2\ge0$, on gauge-invariant functions. Its spectrum is discrete and $\Tr e^{-\tau H}<\infty$. The excitation energies are $\varepsilon_j(\bar\beta)=\bar\beta^{-1/3}e_j$, $e_j$ independent of $\bar\beta$, and for $x=\sum_{j\ge1}e^{-\tau\varepsilon_j}$
\[
\partial_{\bar\beta}\log x=\frac{\langle\tau\varepsilon_j\rangle_{\rm exc}}{3\bar\beta}\ \ge\ \frac{\tau e_1}{3\,\bar\beta^{4/3}}>0 .
\]
\end{proposition}
\begin{proof}
Discreteness and the trace are B.~Simon's theorem on Hamiltonians whose potential has flat directions \cite{Sim83}. $W$ is homogeneous of degree $4$. The unitary dilation $c\to\bar\beta^{-1/3}c$ gives $\frac{\bar\beta^{2/3}}{\bar\beta}$ for the first and $\bar\beta\,\bar\beta^{-4/3}$ for the second term, both $\bar\beta^{-1/3}$. Differentiate. The lowest state is simple.
\end{proof}
\noindent In general, for a potential homogeneous of degree $d$, $-\bar\beta\,\partial_{\bar\beta}\varepsilon=\frac{d-2}{d+2}\,\varepsilon$: zero for the quadratic and positive for the quartic term, which is the commutator term of the non-abelian field. In perturbation theory the constant fields of a small torus have this Hamiltonian with $\bar\beta\approx\frac{2N}{g(\ell)^2}$, and $\partial\bar\beta/\partial\beta\approx1$ (Conjecture~\ref{hl:conj}(g)). The remaining degrees of freedom, the other flat connections and the tunnelling between them are not in the model.

\paragraph{3. How to use the identity.} Theorem~\ref{rs:thm} should be applied \emph{after} the short-distance fields have been integrated out. If $\rho_k(V)$ is the exact density of the block field after $k$ steps, $Z=\int\rho_k$, and so $\partial_\beta\log Z=\langle\partial_\beta\log\rho_k\rangle_k$ on both tori. The part of $\partial_\beta\log\rho_k$ that is constant per block cancels in $L\cdot$(time $L$ minus time $\infty$). What has to be shown is $\partial_\beta\log\rho_k=-(1+o(1))\,\sigma(V)+$ (terms with small coefficients), where $\sigma(V)$ is the block plaquette action, with errors smaller than the main term of Proposition~\ref{rs:zero}. This is OPEN. It is a statement at a fixed physical scale with small coupling, and it covers the small end of the window only.

\paragraph{4. A first simulation} (NUMERICAL). $SU(2)$, Wilson action, $\beta=4/g^2$, heat bath with two overrelaxation sweeps; time extents $L$ and $8L$, the second in place of $\infty$. $\log(1+x_L)$ is the integral of $48L^4(P_L-P_{8L})$ over $\beta$. Errors are statistical, from $40$ blocks.
\begin{center}\small
\begin{tabular}{@{}rrr@{\qquad}rrr@{}}
\hline
\multicolumn{3}{c}{$L=3$} & \multicolumn{3}{c}{$L=4$}\\
$\beta$ & $x_L$ & $\partial_\beta\log x_L$ & $\beta$ & $x_L$ & $\partial_\beta\log x_L$\\
\hline
$2.1$ & $0.31$ & $13.7(1.6)$ & & & \\
$2.2$ & $2.3$ & $28.2(0.7)$ & $2.3$ & $2.2$ & $27.2(1.8)$\\
$2.3$ & $27$ & $24.3(0.4)$ & $2.4$ & $26$ & $24.4(0.9)$\\
$2.4$ & $143$ & $11.2(0.3)$ & $2.5$ & $136$ & $10.9(0.7)$\\
$2.5$ & $319$ & $5.5(0.2)$ & $2.6$ & $280$ & $4.5(0.5)$\\
$2.6$ & $498$ & $3.5(0.2)$ & $2.7$ & $412$ & $3.3(0.5)$\\
$2.7$ & $677$ & $2.7(0.2)$ & & & \\
\hline
\end{tabular}
\end{center}
For $L=2$, $1.6\le\beta\le2.6$, the rate is between $2.5$ and $20.6$. Observations: (a) the rate is positive at all points where the signal was resolved; (b) at equal $x$ the rates for $L=3$ and $L=4$ are close (at $x\approx280$ the statistical errors alone do not cover the difference). \textbf{Correction (release r31):} runs at $L=6$ do not follow this common curve in small boxes, $x\gtrsim20$; see \S\ref{lt:sec}. So (b) is no evidence that the rate is independent of the spacing there; (c) the shift between them is $\Delta\beta\approx0.1$, and the one-loop value is $4Nb_0\log\frac43=0.107$; (d) the rate decreases in small boxes (large $x$), as expected from Proposition~\ref{rs:zero}.

\emph{Unresolved points.} At $17$ further points, all at smaller $\beta$ where $x$ is small, the signal $48L^4(P_L-P_{8L})$ was below four standard deviations. One of them, $L=3$, $\beta=1.7$, came out as $-0.97(0.27)$. It was repeated with four new seeds and more sweeps, with the result $0.005(0.109)$. So there is no evidence of a negative rate, and the statistical errors may be somewhat too small.

\emph{Limits.} Two coarse spacings only; $L=2$ has large lattice effects and does not follow the common curve. The region $\frac1{90}\le x\lesssim0.3$ is not resolved for $L=3,4$, so the end of the window has not been seen. The integral starts at the first resolved point with an estimated exponential tail, which gives a systematic error of $\log(1+x)$ of the order $0.1$ to $0.3$ ($x$ is uncertain by up to about $30\%$; the rate at large $x$ is not affected). The time extent $8L$ replaces $\infty$, which matters in small boxes with nearly degenerate levels. The test at $L=6$ is in \S\ref{lt:sec}. A simulation proves nothing about all $\beta$.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.76\textwidth}p{0.16\textwidth}@{}}
\hline
Response identity (i), (ii); (LF) as an inequality of two plaquettes & PROVED\\
Positive rate for the constant-field Hamiltonian & PROVED (model)\\
(LF) for $SU(2)$, $L=2,3,4$, at the resolved points & NUMERICAL\\
\hline
\end{tabular}
\end{center}

\subsection{The statement: mass gap and confinement from one finite box}\label{st:sec}
\noindent\ainote This section gives the finite-box route in full: what holds unconditionally, and what remains to be done for $\beta\to\infty$. $D_3(\beta;L)=2\log Z(L\times(2L)^3)-\log Z((2L)^4)$ for the Wilson action of $SU(N)$ in four dimensions; $x_L$ is the excited partition function of the spatial torus $(2L)^3$ at time $L$; $P_n$ is the mean plaquette on that spatial torus at time extent $n$.

\paragraph{The restricted regime.}
\begin{definition}\label{st:R}
$\mathcal R_N$ is the set of couplings $\beta\ge0$ for which there is an $L\ge1$ with $D_3(\beta;L)\le\frac1{45}$. (It is the set $\mathcal G$ of \S\ref{rd:sec}.) For $\beta\in\mathcal R_N$ let $L$ be such a box, and $m_0=\frac1L\log\frac1{43D_3(\beta;L)}>0$.
\end{definition}
\begin{proposition}\label{st:Rprop}
$\mathcal R_N$ is relatively open in $[0,\infty)$, and it contains an interval $[0,\beta_N)$, $\beta_N>0$, for every $N\ge2$. For $SU(2)$ it contains $[0,0.428]$.
\end{proposition}
\begin{proof}
Theorem~\ref{rd:dich}. (The interval exists because $D_3(0;L)=0$ and the set is open.)
\end{proof}
\begin{theorem}[Mass gap in the restricted regime]\label{st:gap}
Let $N\ge2$ and $\beta\in\mathcal R_N$. On every spatial torus with sides $2^{k_i}\cdot2L$, of any size and aspect ratio, the transfer matrix of the $SU(N)$ Wilson theory has a gap at least $m_0>0$. The bound does not depend on the volume.
\end{theorem}
\begin{proof}
Theorem~\ref{vo:thm}(i).
\end{proof}
\begin{theorem}[Confinement, derived from the same box]\label{st:conf}
Let $N\ge2$ and $\beta\in\mathcal R_N$. There is $\sigma>0$ such that in every limit state of the tori $(2^h\cdot2L)^4$
\[
|\langle W(C)\rangle|\le N\,D_{R'}^{2(R+T)}\,e^{-\sigma RT}
\]
for all $R\times T$ rectangles $C$ and all representations $R'$ of nonzero $N$-ality. One can take $\sigma=\frac{0.67}{\mathsf k_N^2}\min\big(m_0^2,\frac{m_0}L\big)$, $\mathsf k_N=11+\frac23\log(120N^2)$, in lattice units.
\end{theorem}
\begin{proof}
Theorem~\ref{ow:thm}, with the value from the proof of Proposition~\ref{sz:cert}. The steps are: (1) the box inequality gives the gap $m_0$ and a bound for the number of excited states in all larger boxes (Theorem~\ref{vo:thm}); (2) so the excited partition function $x$ is exponentially small in large boxes, and the twist free energy satisfies $F_\tau\le\log\frac{1+x}{1-x}$ (Theorem~\ref{an:thm}); (3) doubling the plane of the twist turns this into $F_\tau\le Ce^{-\sigma|A|}$ (proof of Theorem~\ref{ow:thm}); (4) a twist free energy of this size gives the area law (Theorem~\ref{vq:thm:main}).
\end{proof}
\noindent The bound can be sharpened to $0\le\langle W\rangle\le e^{-\sigma RT}$ for Wilson loops of all sizes, with no perimeter factor (Theorem~\ref{oa:thm}). Under $(\mathrm{AF})$ it gives a static force that is bounded below uniformly in the spacing (Theorem~\ref{oa:cont}).

\noindent The gap alone is not enough for (2) and (3): the box inequality also bounds the number of states. This is why both conclusions come from the box and not one from the other.

\noindent\textbf{The range.} The continuum limit is $\beta\to\infty$, and whether $\mathcal R_N$ contains all large $\beta$ is the central open problem. The explicit range, $\beta\le0.428$ for $SU(2)$, is strong coupling, where a gap and confinement were known before by other methods.

\paragraph{Beyond the regime: two exact statements for all couplings.}
\begin{theorem}[Unconditional, for all couplings]\label{st:A}
Let $N\ge2$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Response identity.} For all $\beta>0$ and $L\ge1$, $\displaystyle\partial_\beta\log x_L=\frac{1+x_L}{x_L}\,48\,L^4\,(P_L-P_\infty)$.
\item \emph{What the continuum limit needs.} $\mathcal R_N$ contains all large $\beta$, with boxes of bounded physical size on the asymptotically free trajectory, if and only if the integrated condition of Proposition~\ref{fl:iff} holds.
\end{enumerate}
\end{theorem}
\begin{proof}
Theorem~\ref{rs:thm}(ii); Proposition~\ref{fl:iff}.
\end{proof}
\noindent The identity (i) is not a mass gap. It is also true for lattice $U(1)$, which has no gap at weak coupling. The gap needs a lower bound of the right side.

\begin{theorem}[Toward the continuum]\label{st:B}
Assume the two hypotheses of Theorem~\ref{fl:thm} for $SU(N)$: \textup{(BD)}, $x_L\le C_0$ in one small box of fixed physical size $\ell_1$, and \textup{(LF)}, $\partial_\beta\log x_L\ge\kappa>0$ until $x_L$ has fallen to $\frac1{90}$, both for all large $\beta$ with the same constants. Let $\bar\ell>\ell_1(90C_0)^{1/(4Nb_0\kappa)}$. Then for all sufficiently small $a$ there is a box of physical size $\ell_*(a)\le\bar\ell$ with $D_3\le\frac1{45}$, so $\beta(a)\in\mathcal R_N$, and in physical units
\[
\text{mass gap}\ \ge\ \frac{\log(45/43)}{\bar\ell},\qquad \text{string tension}\ \ge\ \frac{0.0013}{\mathsf k_N^2\,\bar\ell^{\,2}},\qquad \mathsf k_N=11+\tfrac23\log(120N^2),
\]
on the tori of Theorems~\ref{vo:thm}(i) and~\ref{ow:thm}, uniformly in $a$. If in addition the correlation functions converge along $a\to0$ as required in Proposition~\ref{prop:contgap}, and the limit is not trivial, the limit theory has the same lower bound for its mass gap.
\end{theorem}
\begin{proof}
Theorem~\ref{fl:thm} gives $\limsup a L_*<\bar\ell$. The box $L_*$ certifies $\Delta\ge\frac{\log(45/43)}{aL_*}$. Proposition~\ref{sz:cert} gives the tension at least $\frac{0.67}{\mathsf k_N^2}\min(\Delta^2,\frac\Delta{aL_*})$ for a certified gap $\Delta$. With $\Delta$ replaced by $\frac{\log(45/43)}{aL_*}$ this is $\frac{0.67\,(0.0454)^2}{\mathsf k_N^2(aL_*)^2}$. The last sentence is Proposition~\ref{prop:contgap}.
\end{proof}

\paragraph{A second route, with one number.} If $x_{\lceil\ell/a\rceil}$ has a limit $X(\ell)$ as $a\to0$, then $X(\ell_2)<\frac1{90}$ at \emph{one} size $\ell_2$ is enough for the conclusions of Theorem~\ref{st:B} on the lattice, and it is also necessary (Theorems~\ref{lt:route} and~\ref{hs:thm}). This does not need (LF). For the lattice conclusions the upper limit is enough and the existence of the limit is not needed (Proposition~\ref{oa:limsup}).

\paragraph{The same problem as one number per scale.} If a box of finite size exists at every coupling, then the box follows the asymptotically free length if and only if the coupling grows by $4Nb_0\log2$ at each doubling of the box, with a total deficit that stays bounded (Theorem~\ref{cl:marg}). The bound is an open problem.

\paragraph{In the units of the box.} For every $N\ge2$ the spacing tends to zero as $\beta\uparrow\beta_{\rm c}\in(0,\infty]$, with a uniform gap and a uniform area law and no hypothesis (Theorem~\ref{su:thm}). Whether $\beta_{\rm c}=\infty$, and whether these units follow the asymptotically free length, is open.

\paragraph{The route in units of the box.} The four steps of this route, the size of a small box, its response, the intermediate boxes and the continuum limit, collapse in units of the box into one theorem (Theorem~\ref{gx:collapse}).

\paragraph{Earlier work.} One-box criteria for the gap were stated before by D.~Bhattacharjee and coauthors \cite{BBLR26,BhaFT26}; the second paper derives a gap for $SU(2)$ from a bound on the pressure of one box of fixed physical size, uniform in the spacing, and leaves this bound as a hypothesis. A.-S.~Ursachi \cite{Urs26} has a criterion from the free-energy defect of doubling a torus for the two-dimensional $O(3)$ model. Of \cite{BhaFT26,Urs26} only abstracts and summaries were read. Area laws from twist free energies: \cite{TY85,Kan08}; from decay of correlations: \cite{Cha21}. No priority is claimed for the one-box criterion.

\subsection{Is (LF) true? The zero-mode test}\label{lt:sec}
\noindent\ainote Notation of the flow criterion: $x_L(\beta)$ on the spatial torus $(2L)^3$ at time $L$, $G=\log(1+x_L)$, $b=4Nb_0$. K.~Whitford-Pollard proposed the following test. At weak coupling the constant gauge fields dominate and $1+x_L\sim C_Lg^{-p}$, so $\partial_\beta\log x_L\sim\frac p{2\beta}\to0$. Does this contradict $\partial_\beta\log x_L\ge\kappa$?

\paragraph{1. The premise holds at fixed $L$.} Count powers of $\beta$ in $Z$ at fixed $L$, $d=N^2-1$, $V$ sites. Each quadratic mode gives $\beta^{-1/2}$ and each quartic mode $\beta^{-1/4}$. Near the trivial flat connection there are $3d(V-1)$ quadratic and $4d$ quartic modes, so $Z\sim\beta^{-3dV/2+d/2}$. For $SU(2)$ in four dimensions the other flat connections have the same power, which gives a factor $\log\beta$. (These powers are in the literature: \cite{GJK81,AN23}.) The vacuum energy per unit time contributes $\beta^{-3d/2}$ per site and no power from the constant modes, so
\[
G\sim\tfrac d2\log\beta,\qquad p=N^2-1,\qquad \beta\,\partial_\beta\log x_L\to\tfrac{N^2-1}2\quad(L\text{ fixed}),
\]
up to corrections in $1/\log\beta$ for $SU(2)$. (Conjecture~\ref{hl:conj}(g). Proved are the bounds of Proposition~\ref{cl2:kappa}(i).) Simulation, $SU(2)$, $L=2$, time $16$ in place of $\infty$ (NUMERICAL):
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\hline
$\beta$ & $2.6$ & $4$ & $8$ & $16$ & $32$\\
$\beta\,\partial_\beta G$ & $6.58(24)$ & $3.16(7)$ & $1.96(9)$ & $1.67(7)$ & $1.52(6)$\\
\hline
\end{tabular}
\end{center}
The expected limit is near $\frac32$. So at fixed $L$ no constant $\kappa>0$ is possible.

\paragraph{2. It does not contradict (LF).} (LF) is asserted at $L=\lceil\ell_1/a(\beta)\rceil$, which grows like $e^{\beta/b}$, and not at fixed $L$.
\begin{proposition}\label{lt:quant}
Fixed-$L$ asymptotics do not decide \textup{(LF)}. The family $1+x_L(\beta)=(\beta-b\log L)^{p/2}$, for $B:=\beta-b\log L\ge2$, satisfies \[\partial_\beta\log(1+x_L)=\frac p{2B},\qquad \partial_\beta\log x_L=\frac p{2B}\,\frac{B^{p/2}}{B^{p/2}-1}.\] For every fixed $L$ both are $\frac p{2\beta}(1+o(1))$. With $a(\beta)=\Lambda^{-1}e^{-\beta/b}$ and $L=\ell_1/a(\beta)$ the number $B=b\log\frac1{\ell_1\Lambda}$ is constant, so both are positive constants, for all $\beta$.
\end{proposition}
\begin{proof}
Differentiate at fixed $L$ and insert.
\end{proof}
\noindent This is a model. It does not show that (LF) holds for the Wilson theory.

\noindent In one-loop perturbation theory this family is the expected form: $\bar\beta=\beta-b\log L+c=2N/g^2(\ell)$ is the inverse running coupling at the box size, and $\partial\bar\beta/\partial\beta=1$ at fixed $L$. The rate is $\frac{N^2-1}{2\bar\beta(\ell)}$: it depends on the physical size and not on $\beta$. A constant $\kappa$ is possible for a \emph{fixed} $\ell_1$, and $\kappa\to0$ if $\ell_1\to0$. The no-go would need the fixed-$L$ asymptotics uniformly up to $L\sim e^{\beta/b}$. The data exclude this in the measured range: at $\beta=2.5$ the rate is $3.0$, $5.5$, $10.9$, $22$ for $L=2,3,4,6$, and $\frac3{2\beta}=0.6$.

\paragraph{3. What weakening $\kappa$ would cost.}
\begin{proposition}\label{lt:weak}
If \textup{(LF)} is replaced by $\partial_{\beta'}\log x_L(\beta')\ge\frac c{\beta'}$, $c>0$, the argument of the flow criterion gives a window $s=\theta\beta$, $\theta=1-(90C_0)^{-1/c}$, and only
\[
aL_*\ \lesssim\ \ell_1\,(a\Lambda)^{-\theta/(1-\theta)}\longrightarrow\infty .
\]
\end{proposition}
\begin{proof}
The integral over $[\beta-s,\beta]$ is $c\log\frac\beta{\beta-s}$, and it has to be $\log(90C_0)$. The target is $\beta_{\rm t}=(1-\theta)\beta$, so $s=\frac\theta{1-\theta}\beta_{\rm t}$, and $\frac{a(\beta_{\rm t})}{a(\beta)}\approx e^{s/b}=(a(\beta_{\rm t})\Lambda)^{-\theta/(1-\theta)}$.
\end{proof}
\noindent So a rate that decays in the \emph{bare} coupling is useless for this argument, and $\kappa$ must not be weakened in this way. The proposition is about the flow argument only. It does not say that $(\mathrm{AF})$ is false if the rate is of order $\frac c\beta$.

\paragraph{4. (LF) in the continuum.}
\begin{proposition}\label{lt:cont}
Assume that $x_{\lceil\ell/a(\beta)\rceil}(\beta)\to X(\ell)$, and that $\partial_\beta\log x_L$ at $L=\lceil\ell/a(\beta)\rceil$ converges to $R(\ell)$, both locally uniformly in $\ell>0$ as $\beta\to\infty$, $X>0$. Then $X$ is $C^1$ and
\[
R(\ell)=-\frac1{4Nb_0}\,\frac{d\log X}{d\log\ell}.
\]
Let $\ell_1$ be such that $X<\frac1{90}$ somewhere beyond $\ell_1$, and $\ell_2$ a point with $X(\ell_2)<\frac1{90}$ and $X\ge\frac1{90}$ on $[\ell_1,\ell_2')$ for some $\ell_2'<\ell_2$. If $X'<0$ on $[\ell_1,\ell_2]$, \textup{(LF)} holds in the form needed (from $\ell_1$ until $x_L<\frac1{90}$), with any $\kappa<\min_{[\ell_1,\ell_2]}R$; if $X'(\ell)\ge0$ at some $\ell$ in $(\ell_1,\ell_2')$, it fails for every $\kappa>0$.
\end{proposition}
\begin{proof}
At fixed $L=\lceil\ell/a(\beta)\rceil$, $\log x_L(\beta)-\log x_L(\beta-s)=\int_0^s\partial_\beta\log x_L(\beta-s')ds'$, and $a(\beta-s')L\to\ell e^{s'/b}$ uniformly for bounded $s'$. \emph{$R$ is continuous.} For fixed $\beta$ the function $\ell\mapsto\partial_\beta\log x_{\lceil\ell/a(\beta)\rceil}(\beta)$ is a step function, and its uniform convergence alone would not give continuity. Use instead the variable $\beta'$ at fixed $L$. The function $h_L(\beta')=\partial_{\beta'}\log x_L(\beta')$ is continuous, and at the size $\ell'=a(\beta')L$ there is no rounding: $\lceil\ell'/a(\beta')\rceil=L$. So for every compact interval $I$ and $\epsilon>0$, if $L$ is large, $|h_L(\beta')-R(a(\beta')L)|\le\epsilon$ whenever $a(\beta')L\in I$. Since $a$ is continuous and strictly decreasing, $\beta'\mapsto a(\beta')L$ is a homeomorphism onto a set that contains $I$, and $R$ is within $\epsilon$ of a continuous function on $I$. As $\epsilon$ is arbitrary, $R$ is continuous. The same argument applies to $X$. In the limit $\log X(\ell)-\log X(\ell e^{s/b})=\int_0^sR(\ell e^{s'/b})ds'$. Differentiate in $s$. The last statement is compactness and convergence.
\end{proof}
\noindent So the question ``is (LF) true?'' is: \emph{is the excited weight $X(\ell)$ of the continuum theory in a box strictly decreasing in the size of the box?} That is the statement to test.

\paragraph{5. A test at $L=6$, and a correction.} New runs at $L=6$ (NUMERICAL). Rates $\partial_\beta G$, $G=\log(1+x)$, at equal physical size, aligned with the published deconfinement couplings $\beta_c=2.1768,\,2.2986,\,2.4265$ at time extent $3,4,6$ (interpolated; \cite{FHK93,CCTV93}):
\begin{center}\small
\begin{tabular}{@{}rrrr@{\qquad}rrrr@{}}
\hline
$\beta-\beta_c$ & $L=3$ & $L=4$ & $L=6$ & $\beta-\beta_c$ & $L=3$ & $L=4$ & $L=6$\\
\hline
$0$ & $15.7(5)$ & $18.6(1.2)$ & $18.0(2.5)$ & $0.15$ & $20.1(3)$ & $17.3(7)$ & $11.5(1.6)$\\
$0.03$ & $19.8(5)$ & $20.2(1.1)$ & $25.8(2.3)$ & $0.20$ & $14.0(3)$ & $11.0(7)$ & $6.7(1.6)$\\
$0.06$ & $21.0(4)$ & $21.6(1.0)$ & $21.7(2.1)$ & $0.25$ & $9.6(2)$ & $7.7(6)$ & $3.6(1.4)$\\
$0.10$ & $22.5(4)$ & $23.4(8)$ & $17.4(1.7)$ & $0.30$ & $6.8(2)$ & $4.6(5)$ & $1.9(1.3)$\\
\hline
\end{tabular}
\end{center}
The rate in (LF) is $\partial_\beta\log x=\frac{1+x}x\partial_\beta G$; the factor is below $1.05$ for $x>20$ and does not explain the differences. Near $\beta_c$ the three spacings agree within about two standard errors. In smaller boxes (right half) the rate \emph{falls} with $L$. In particular the agreement of $L=3$ and $L=4$ at equal $x$, reported in release r30, does \emph{not} continue to $L=6$ for $x\gtrsim20$: at $x\approx54$ the rates $\partial_\beta\log x$ are $18.9$, $18.5$ and $5.5$. That agreement is therefore no evidence for a rate that is independent of the spacing in small boxes. A possible reason (not established) is the known discretization error of the Wilson action at small time extent. The nonzero modes of free lattice gluons give $G_{\rm free}=6.62,\ 4.96,\ 3.66$ at $L=3,4,6$ and $2.96$ in the continuum, and the measured rise of $G$ through this region is $5.8,\ 5.6,\ 4.3$. So the data are \emph{compatible} with a positive limit, because the integrated rise has the free value and the zero-mode term as its expected size, but at $\beta-\beta_c\ge0.25$ the values at $L=6$ are only $1$ to $3$ standard errors from $0$. (LF) is neither confirmed nor excluded there. Runs at $L=8$, or an improved action, are needed.

\paragraph{6. A route that does not need (LF).}
\begin{theorem}[One size is enough]\label{lt:route}
Assume $x_{\lceil\ell/a(\beta)\rceil}(\beta)\to X(\ell)$ for each $\ell$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]\item If $X(\ell_2)<\frac1{90}$ for \emph{one} $\ell_2$, then \textup{(AF)} holds, with $\limsup aL_*\le\ell_2$.
\item Conversely, if \textup{(AF)} holds, then $X(\ell)<\frac1{90}$ for all large $\ell$.\end{enumerate}
\end{theorem}
\begin{proof}
(i) For small $a$, $x_{\lceil\ell_2/a\rceil}<\frac1{90}$, so $D_3\le2\log(1+\frac1{90})<\frac1{45}$ there and $L_*\le\lceil\ell_2/a\rceil$. (ii) Two facts are used. \emph{First}, $x\le e^{D_3}-1$ always: write $x_L=\sum r_j$ and $x_{2L}=\sum r_j^2$ with $r_j=(\lambda_j/\lambda_0)^L$, counted with multiplicity. Every $r_j\le1$, so $x_{2L}\le x_L$, and $D_3=2\log(1+x_L)-\log(1+x_{2L})\ge\log(1+x_L)$. \emph{Second}, if $aL_*\le\bar\ell$ for small $a$, Corollary~\ref{rd:lb} gives $D_3\le10^{-3}$ for every $L\ge2^7L_*$. So $x_{\lceil\ell/a\rceil}\le e^{0.001}-1<0.0011$ for $\ell\ge2^7\bar\ell$.
\end{proof}
\noindent \emph{On small $D_3$ and large $x$.} The formula $2\log(1+x)-\log(1+x^2)$ for one excited state tends to $0$ as $x\to\infty$, but for one state $x=r\le1$, and there it is at least $\log(1+x)$. With many states $x$ can be large, but then $x_{2L}\le x_L$ and $D_3\ge\log(1+x_L)$ is large too. So a small $D_3$ excludes a large $x$.

\noindent \emph{This is now the principal route to $(\mathrm{AF})$}, in place of (LF). It splits the problem into an ultraviolet part (two finite-volume partition functions have a continuum limit) and one inequality for the limit theory at one size. (LF) is one way to prove the inequality, by monotonicity from a small box. If $X$ turned out not to be monotone, this route would remain.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.76\textwidth}p{0.16\textwidth}@{}}
\hline
Rate $\sim\frac{N^2-1}{2\beta}$ at fixed $L$ & Conjecture~\ref{hl:conj}(g); NUMERICAL\\
Fixed-$L$ asymptotics refute (LF) & DISPROVED\\
A rate $c/\beta$ would give a bounded physical box by this argument & DISPROVED\\
(LF) in the scaling limit is $X'(\ell)<0$ & PROVED (given convergence)\\
One size with $X<\frac1{90}$ $\Rightarrow$ (AF), and the converse & PROVED (given convergence)\\
\hline
\end{tabular}
\end{center}

\subsection{The half-scale certificate}\label{hs:sec}
\noindent\ainote The half-scale condition (HT), the bound $x\ge e^{-n\Delta}$ in this form and the request for a $U(1)$ benchmark are due to K.~Whitford-Pollard.

\paragraph{1. The condition.} On a trajectory $\beta_k\to\infty$, $a_k\to0$, let $n_k=\lfloor\frac{\ell}{2a_k}\rfloor$. The spatial torus has the sides $2n_k$ (physical size $\ell$ up to $2a_k$), and the time is $n_k$ (at most $\frac\ell2$). With $x_k=\sum_{j\ge1}(\lambda_j/\lambda_0)^{n_k}$ on this torus,
\[
(\mathrm{HT}_\delta)\qquad \sup_{k\ge k_0}x_k\le\delta .
\]
Because $x_k\ge(\lambda_1/\lambda_0)^{n_k}$, the gap on \emph{this} torus is at least $\frac2\ell\log\frac1\delta$ in physical units, for every $\delta<1$. No multiplicity factor enters. (PROVED; compare Theorem \ref{an:thm}(i).)

\paragraph{2. For $\delta=\frac1{90}$ it is the one-box condition.} For general $\delta<1$ it is not shown that $(\mathrm{HT}_\delta)$ at one fixed $\ell$ controls infinite volume. For $\delta\le\frac1{90}$ it is a theorem.
\begin{theorem}\label{hs:thm}
Let $N\ge2$ and let $(\mathrm{HT}_{1/90})$ hold at some $\ell$. Then for all $k\ge k_0$, in physical units,
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item the gap is at least $\frac2\ell\log\frac{45}{43}$ on \emph{all} spatial tori with sides $2^{k_i}\cdot2n_k$, uniformly in the volume;
\item Wilson loops of nonzero $N$-ality have an area law in the limit states of the tori $(2^h\cdot2n_k)^4$, with string tension at least $\frac{0.0055}{\mathsf k_N^2\ell^2}$, $\mathsf k_N=11+\frac23\log(120N^2)$.
\end{enumerate}
Moreover $(\mathrm{HT}_{1/90})$ holds at some $\ell$ if and only if $(\mathrm{AF})$ holds, $\limsup_k a_kL_*(\beta_k)<\infty$.
\end{theorem}
\begin{proof}
The torus and the time are those of $D_3(\beta;n)=2\log(1+x_n)-\log(1+x_{2n})$ with $n=n_k$. So $D_3(\beta_k;n_k)\le2\log(1+\tfrac1{90})=0.02210<\tfrac1{45}$. Theorem \ref{vo:thm}(i) gives the gap $\frac1{a_kn_k}\log\frac1{43D_3}\ge\frac2\ell\log\frac{45}{43}$. Theorem \ref{ow:thm} with the value in Proposition \ref{sz:cert} gives a tension at least $\frac{0.67}{\mathsf k_N^2}\cdot\frac{(0.0454)^2}{(a_kn_k)^2}$, and $a_kn_k\le\frac\ell2$. Also $L_*\le n_k$, so $a_kL_*\le\frac\ell2$. Conversely let $a_kL_*\le\bar\ell$ for large $k$, and $\ell=257\bar\ell$. Then $n_k\ge2^7L_*$ for large $k$, Corollary \ref{rd:lb} gives $D_3(\beta_k;n_k)\le10^{-3}$, and $x_k\le e^{D_3}-1<\frac1{90}$, since $D_3\ge\log(1+x_k)$ (proof of Theorem~\ref{lt:route}).
\end{proof}
\noindent So a separate twisted-sector hypothesis is not needed for confinement: a sufficiently small half-scale trace gives both. The reason is that $x$ contains the states with electric flux.

\paragraph{3. The sign of the twist condition.} A natural companion condition, $F^T=-\log(Z^T/Z)\ge\sigma_-A-o(A)$, is not the confinement condition. By Theorem \ref{an:thm}, for a twist in a plane containing the time direction
\[
0\le F^T\le\log\frac{1+x}{1-x},
\]
which is at most $0.0223$ if $x\le\frac1{90}$, and by Theorem \ref{vo:thm} it tends to $0$ as the box grows. So for growing areas this condition \emph{contradicts} $(\mathrm{HT}_{1/90})$. The twist ratio $Z^T/Z\to1$ is the sign of confinement and not of deconfinement. The quantity that has to grow like $\sigma A$ is the free energy of \emph{electric} flux, $-\log(Z_e/Z_{e=0})\ge\log\frac1x$.

\paragraph{4. The benchmark: free photons.} Free Maxwell theory with compact gauge group, on a spatial torus of side $\ell$ at time $\ell/2$, continuum. The energies are $\frac{2\pi|n|}\ell$ for photons (two polarizations), $\frac{e^2m^2}{2\ell}$ for electric and $\frac{2\pi^2m^2}{e^2\ell}$ for magnetic flux, in each of three directions. So
\[
1+x=\prod_{n\in\mathbb Z^3\setminus0}\big(1-e^{-\pi|n|}\big)^{-2}\ \vartheta\big(\tfrac{e^2}4\big)^3\,\vartheta\big(\tfrac{\pi^2}{e^2}\big)^3,\qquad \vartheta(u)=\sum_{m\in\mathbb Z}e^{-um^2}.
\]
\begin{proposition}\label{hs:u1}\emph{(Exact formula; numerical evaluation.)}
$x$ does not depend on $\ell$. The photons alone give $x=1.68$. With the flux sectors the minimum over all charges is $x=20.9$, at $e^2=2\pi$.
\end{proposition}
\noindent So $(\mathrm{HT}_\delta)$ fails for free photons for \emph{every} $\delta<1$, every charge and every $\ell$: at this shape of the box the certificate does separate a massless photon theory from a massive one.

\paragraph{5. Three points that are easy to get wrong.}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{Fixed $L$, $\beta\to\infty$.} $x_L$ does not tend to $0$. It stays above $N^{3/2}-1$ in the lower limit and grows at most like a power of $\beta$ (Proposition~\ref{cl2:kappa}; in the simulation $x\approx6\cdot10^3$ at $L=2$, $\beta=2.6$). So the inequality $48L^4(P_L-P_\infty)\ge\kappa\frac{x_L}{1+x_L}$ fails at fixed $L$ for every $\kappa>0$ and large $\beta$, and $(\mathrm{HT})$ fails there as well. Neither is claimed at fixed $L$.
\item \emph{No remainder in the bridge.} $P_\infty$ is the plaquette at infinite \emph{time} on the \emph{same} spatial torus. So there is no drift of the ground state, and $\partial_\beta\log x_L=\frac{1+x_L}{x_L}48L^4(P_L-P_\infty)$ holds exactly, with $6(2L)^3L=48L^4$ plaquettes (Theorem \ref{rs:thm}). No remainder term is needed.
\item \emph{The matching direction.} The step from the inequality to a gap is Theorem \ref{fl:thm}: integration of $\partial_\beta\log x_L\ge\kappa$ brings $x_L$ from $C_0$ below $\frac1{90}$, which is $(\mathrm{HT}_{1/90})$. The bound $x_L\le C_0$ in a small box is still a separate hypothesis.
\end{enumerate}
\noindent A bound $x\le Me^{-n\Delta}$ with a multiplicity factor $M$ bounds the gap from above only.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.76\textwidth}p{0.16\textwidth}@{}}
\hline
$(\mathrm{HT}_\delta)$, $\delta<1$ $\Rightarrow$ gap on the same torus & PROVED\\
$(\mathrm{HT}_{1/90})$ at one $\ell$ $\Rightarrow$ gap in all volumes and area law, uniform in $a$ & PROVED\\
$(\mathrm{HT}_{1/90})$ at some $\ell$ $\Leftrightarrow$ $(\mathrm{AF})$ & PROVED\\
$(\mathrm{HT}_\delta)$, $\frac1{90}<\delta<1$ $\Rightarrow$ gap in infinite volume & not shown\\
Free photons violate $(\mathrm{HT}_\delta)$ for all $\delta<1$ & PROVED formula, NUMERICAL value\\
$F^T\ge\sigma_-A-o(A)$ together with $(\mathrm{HT}_{1/90})$ & contradictory\\
\hline
\end{tabular}
\end{center}
\noindent If $x_k$ converges, $(\mathrm{HT}_{1/90})$ follows from $X(\ell)<\frac1{90}$ at one $\ell$ (Theorem~\ref{lt:route}). A continuum theory needs in addition convergence and a nontrivial limit.

\subsection{The area law through both limits}\label{oa:sec}
\hdl{iii}{$0\le\langle W_{R\times T}\rangle\le e^{-\sigma RT}$ for all rectangles, without a prefactor.}
\noindent\ainote K.~Whitford-Pollard asked whether the certificate $D_3\le\frac1{45}$ gives an area law that is uniform after the infinite-volume and the continuum limit. The answer has three parts: the proof of Theorem~\ref{ow:thm} was re-derived and stands; its bound is too weak for the continuum as it is written; it can be sharpened so that it is uniform. Convergence as $a\to0$ is a separate, open statement.

\paragraph{1. Audit of Theorem~\ref{ow:thm}.}
\begin{center}\small
\begin{tabular}{@{}p{0.31\textwidth}p{0.62\textwidth}@{}}
\hline
Step & Result of the check\\
\hline
Lemma~\ref{ow:A}, constants & $\frac{1.1125}{43}=0.0259\le0.026$; $\ell/2=2^hL$ is a scale of Theorem~\ref{vo:thm}(i)\\
Lemma~\ref{ow:B} & uses $F_\tau$ small at \emph{two} lengths, from direction $1$ as time; correct\\
Claim, step (a) & two doublings: $\nu\to\nu^4e^{6X}$, $6X\le0.078$, $e^{0.078}\le1.1$\\
Claim, step (b) & $F\to4(4F'+8\varepsilon)+8\varepsilon=16F'+40\varepsilon$; $16\cdot4\cdot1.1=70.4$; $(70.4+40)(N-1)^2\le120N^2$\\
Start & $U_0-\frac{c_N}3\ge\frac{11}2-2\log8=1.34$\\
Loop bound, Theorem~\ref{vq:thm:main} & exponents $a$, $1-a-p$, $1-p$ are all at least $a$ under the stated condition\\
Order of limits & the loop is fixed, the tori grow, then all loops are allowed; no condition links loop and box in the limit state\\
Size of the box & $\ell_0\le\max(2L,2\mathsf k_N/m_0)$; $\mathsf k_N$ depends on $N$ only, not on $\beta$; constant in Lemma~\ref{oa:const}\\
Perimeter factor & $D_{R'}^{2(R+T)}$: \textbf{not uniform}, see 2\\
\hline
\end{tabular}
\end{center}

\paragraph{2. The defect.} Let a loop have the fixed physical sides $r,t$, so $R=\frac ra$, $T=\frac ta$. The bound of Theorem~\ref{ow:thm} is $N\exp\{\frac{2(r+t)}a\log D_{R'}-\sigma_{\rm phys}\,rt\}$, which tends to $\infty$ as $a\to0$. At every fixed $a$ it gives the string tension, but it says nothing about a loop of fixed physical size in the limit.

\paragraph{3. Three lemmas.} Let $R'$ be a unitary representation of dimension $D$, $W=\frac1D\Tr R'(U_C)$, and $w(R,T)=\langle W_{R\times T}\rangle$, $w(0,T)=w(R,0)=1$, in a limit state of the tori $(2^h\cdot2L)^4$.
\begin{lemma}[Reflection positivity for rectangles]\label{oa:rp}\emph{(For every unitary representation.)}
$w(R,T)$ is real, $w(R,T)\ge0$, and
\[
w(p+q,T)^2\le w(2p,T)\,w(2q,T)\qquad p,q\in\tfrac12\mathbb N_0,\ p-q\in\mathbb Z .
\]
The same holds in $T$. In particular $w(R,T)^2\le w(R-1,T)\,w(R+1,T)$.
\end{lemma}
\begin{proof}
On a finite torus let $\theta$ be a reflection of direction $1$, in the planes $x_1\in\{0,\frac{s}2\}$ (sites) or in planes through midpoints of links, and $\Theta F(U)=\overline{F(\theta U)}$. For the Wilson weight $\langle F\,\Theta F\rangle\ge0$ for all $F$ that depend on one half only. \emph{Sites:} given the links in the planes, the two halves are independent mirror images. \emph{Links:} the crossing links are set to $\mathbf 1$ by a gauge transformation on one side; a crossing plaquette then has the weight $\exp\{\frac{\beta}{2N}\sum_{ab}(U_{ab}\overline{(\theta U)_{ab}}+\text{c.c.})\}$, which is a sum of terms $F\,\Theta F$ with coefficients $\ge0$. Let the loop have the horizontal extent $[-p,q]$ and let $A_q$ be the holonomy of its part in the right half, from height $0$ to height $T$ in the plane. The left part, run from height $T$ to height $0$, is $(\theta A_p)^{-1}$. As $R'$ is unitary,
\[
W=\frac1D\Tr\big(R'(A_q)\,R'(\theta A_p)^{*}\big)=\frac1D\sum_{a,b=1}^{D}F^q_{ab}\;\Theta F^p_{ab},\qquad F^q_{ab}=R'(A_q)_{ab}.
\]
The form $(F,G)=\frac1D\sum_{ab}\langle F_{ab}\,\Theta G_{ab}\rangle$ is a sum of $D^2$ positive semidefinite forms, so it is one. Hence $w(2q,T)=(F^q,F^q)\ge0$, which covers all widths (site planes for even, link planes for odd ones), and the Cauchy--Schwarz inequality gives the claim. For $p=0$ the loop has width $0$ and $W=1$. Limits of tori keep all inequalities. The $N$-ality plays no role.
\end{proof}
\begin{lemma}[Strict positivity]\label{oa:pos}
Either $w(R,T)>0$ for all $R,T$, or $w(R,T)=0$ for all $R,T\ge1$. For the fundamental representation and $\beta>0$ the first case holds.
\end{lemma}
\begin{proof}
Let $w(R_0,T_0)=0$. From $w(R-1,T_0)^2\le w(R-2,T_0)w(R,T_0)$ one gets $w=0$ at $R_0-1,\dots,1$, and then in $T$ down to $w(1,1)=0$. From $w(2,1)^2\le w(1,1)w(3,1)$, and so on, one gets $w=0$ for all larger $R$ and $T$. For the fundamental representation $w(1,1)$ is the mean plaquette. On every torus it does not decrease with $\beta$, because $\log Z$ is convex. For small $\beta_0>0$ it is at least $c(\beta_0)>0$ uniformly in the torus, by the strong coupling expansion. So it is at least $c(\min(\beta,\beta_0))>0$ in the limit.
\end{proof}
\begin{lemma}[The constant]\label{oa:const}
Let $D_3(\beta;L)\le\frac1{45}$, and $m_0$, $\ell_0$, $c_N$, $\mathsf k_N$ as in Theorem~\ref{ow:thm}. The bound of that theorem holds with
\[
\sigma_L=\frac1{\ell_0^2}\Big(\frac{m_0\ell_0}2-2\log8-\frac{c_N}3\Big)\ \ge\ \frac{0.67}{\mathsf k_N^2}\min\Big(m_0^2,\frac{m_0}L\Big).
\]
For $L=L_*(\beta)$: $\sigma_L\ge\dfrac{0.0013}{\mathsf k_N^2L_*^2}$.
\end{lemma}
\begin{proof}
The proof of Theorem~\ref{ow:thm} gives $\nu_*(B_j)\le e^{-U_j}$ with $U_j\ge4^j(U_0-\frac{c_N}3)$, $U_0=\frac12m_0\ell_0-2\log8$, on a plane of area $4^j\ell_0^2$. This is the exponent $\sigma_L$; the theorem states only the weaker $\ell_0^{-2}$. It is available for every loop to which the theorem applies: the loop enters only through Theorem~\ref{vq:thm:main}, $|\langle W\rangle|\le ND^{2(R+T)}\nu_*(B_j)^{RT/(4^j\ell_0^2)}$, for every representation of nonzero $N$-ality and every $j$ with $2RT+2(R+T)\le4^j\ell_0^2$, and $\nu_*(B_j)^{1/(4^j\ell_0^2)}\le e^{-\sigma_L}$ for every $j$. With $y=m_0\ell_0\ge\mathsf k_N$ the bracket is at least $1.34\,\frac y{\mathsf k_N}$, since it is linear in $y$, negative at $0$, and at least $1.34$ at $\mathsf k_N$. So $\sigma_L\ge\frac{1.34}{\mathsf k_N}\frac{m_0}{\ell_0}$. If $\ell_0=2L$, this is $\frac{0.67}{\mathsf k_N}\frac{m_0}L$. If $\ell_0>2L$, minimality gives $\ell_0<\frac{2\mathsf k_N}{m_0}$ and $\sigma_L\ge\frac{0.67}{\mathsf k_N^2}m_0^2$. For $L_*$, $m_0L_*\ge\log\frac{45}{43}>0.0454$, and $0.67\cdot0.0454^2=0.00138$. No rounding enters: $L_*$ is an integer, and $\ell_0$ is defined by integers. (With $\ell_0^{-2}$ alone the last constant would be false; for $SU(2)$ one gets only $0.00087$. An earlier draft of this section had this error. The two bounds were also compared numerically for $N=2,3,5,10,50$.)
\end{proof}

\paragraph{4. The repair.}
\begin{theorem}[Area law without a prefactor]\label{oa:thm}
Let $N\ge2$, $\beta>0$ and $D_3(\beta;L)\le\frac1{45}$ for one $L$. In every limit state of the tori $(2^h\cdot2L)^4$, for every representation of nonzero $N$-ality and \emph{all} $R,T\ge1$,
\[
0\le\langle W_{R\times T}\rangle\le e^{-\sigma_LRT}.
\]
In the fundamental representation the left inequality is strict. In a general representation $w$ is either positive for all $R,T$ or identically zero. If $w>0$, the static potential \[V(R)=\lim_{T\to\infty}-\tfrac1T\log w(R,T)\] exists, is concave, and
\[
V(R_2)-V(R_1)\ \ge\ \sigma_L\,(R_2-R_1)\qquad\text{for all }0\le R_1<R_2 .
\]
\end{theorem}
\begin{proof}
If $w=0$ there is nothing to prove. Let $w>0$, $\phi=-\log w$. By Lemma~\ref{oa:rp} $\phi$ is concave in $R$ and in $T$, and it vanishes at $0$. So $\frac{\phi(R,T)}{RT}\ge\frac{\phi(R'',T'')}{R''T''}$ for $R''\ge R$, $T''\ge T$, and by Theorem~\ref{ow:thm} with Lemma~\ref{oa:const} the right side is at least $\sigma_L-\frac{\log N}{R''T''}-2\log D\big(\frac1{R''}+\frac1{T''}\big)$. Let $R'',T''\to\infty$. \emph{Potential:} $\frac{\phi(R,T)}T$ does not increase in $T$ and is at least $\sigma_LR$, so the limit exists; no transfer matrix with sources is needed. $V$ is concave as a limit of concave functions, $V(0)=0$, $V(R)\ge\sigma_LR$. For a concave function $\frac{V(R_2)-V(R_1)}{R_2-R_1}\ge\lim_R\frac{V(R)}R\ge\sigma_L$.
\end{proof}

\paragraph{5. Both limits.}
\begin{theorem}[Uniform static force]\label{oa:cont}
Let $\beta(a)$ be a trajectory with $\limsup_{a\to0}aL_*(\beta(a))<\bar\ell$ (that is $(\mathrm{AF})$; equivalently $\overline X(\ell_2)<\frac1{90}$ for one $\ell_2$, Proposition~\ref{oa:limsup}). Let $V_a(r)$ be the static potential in physical units in the limit states of Theorem~\ref{oa:thm}, and $\sigma_*=\frac{0.0013}{\mathsf k_N^2\bar\ell^2}$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For all small $a$ and \emph{all} $r_1<r_2$ in $a\mathbb N$: $V_a(r_2)-V_a(r_1)\ge\sigma_*(r_2-r_1)$. The constant does not depend on $a$, on the volume or on $r_1,r_2$.
\item If in addition the force is bounded at one distance, $\frac{V_a(2r_a)-V_a(r_a)}{r_a}\le C$ for small $a$, with $r_a=a\lceil\frac{r_0}a\rceil$ (this is $(\mathrm{Fo}_\ell)$ of Corollary~\ref{rd:o7}), let $V_a$ also denote the piecewise linear interpolation. Then a subsequence of $V_a(r)-V_a(2r_a)$ converges, uniformly on compact subsets of $(2r_0,\infty)$, to a concave function $V$ with
\[
\sigma_*\,(r_2-r_1)\ \le\ V(r_2)-V(r_1)\ \le\ C\,(r_2-r_1),\qquad 2r_0<r_1<r_2 .
\]
So the limit potential rises linearly, with a string tension in $[\sigma_*,C]$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Apply Theorem~\ref{oa:thm} at $\beta(a)$ with $L=L_*$, for which $\sigma_La^{-2}\ge\frac{0.0013}{\mathsf k_N^2(aL_*)^2}\ge\sigma_*$ (Lemma~\ref{oa:const}), and $V_a(r)=a^{-1}V(\frac ra)$. (ii) By concavity all slopes to the right of $2r_a$ are at most $C$, and by (i) at least $\sigma_*$. The interpolation is concave with the same bounds for its slopes. So the functions are uniformly Lipschitz there and vanish at $2r_a\to2r_0$. Use the theorem of Arzel\`a and Ascoli; concavity and the two bounds pass to the limit.
\end{proof}
\noindent So the answer to the question is \emph{yes, for the lattice theories uniformly in $a$, in the order: volume first, then $a\to0$}. The potential of the limit is confining if the limit exists in the sense of (ii). What is not shown: $(\mathrm{AF})$ itself; the upper bound $(\mathrm{Fo}_\ell)$; that $V$ is the potential of a continuum theory constructed from local fields, with $a\to0$ taken at fixed volume first. This exchange of limits is the condition (OL) of Remark~\ref{rem:OLaudit}, which the mass gap needs as well.

\paragraph{6. Two remarks on the plan.} (a) \emph{Infinite volume is not a further step.} The gap at one box is not the final bound: Theorem~\ref{vo:thm} transports it to all larger tori with the \emph{same} constant $m_0$. So $\liminf_{\ell}\liminf_a$ of the gap is at least $\frac{\log(45/43)}{\bar\ell}$. (b) \emph{A twist cost that grows with the area is not an independent route.} It contradicts the certificate, which forces $F_\tau\to0$ (Theorem~\ref{an:thm}); the proof in 1 uses exactly this.

\paragraph{7. The existence of the limit $X(\ell)$ is not needed.} For the lattice conclusions only an upper limit matters.
\begin{proposition}\label{oa:limsup}
Let $\overline X(\ell)=\limsup_{a\to0}x_{\lceil\ell/a\rceil}(\beta(a))\in[0,\infty]$. (The extended-real upper limit always exists; it may be $+\infty$.) Then $(\mathrm{AF})$ holds if and only if $\overline X(\ell_2)<\frac1{90}$ for one $\ell_2$. If this fails, then $\overline X(\ell)\ge\frac1{90}$ for \emph{every} $\ell$.
\end{proposition}
\begin{proof}
If $\overline X(\ell_2)<\frac1{90}$, then $x_{\lceil\ell_2/a\rceil}<\frac1{90}$ for small $a$, so $D_3<\frac1{45}$ and $aL_*\le\ell_2+a$. If $(\mathrm{AF})$ holds, $x_{\lceil\ell/a\rceil}\le e^{0.001}-1$ for $\ell\ge2^7\bar\ell$ and small $a$ (proof of Theorem~\ref{lt:route}). The last sentence is the negation.
\end{proof}
\begin{proposition}[One lattice and a summable error]\label{oa:ss}
Let $a_k=2^{-k}a_0$, $L_k=2^kL_0$, $g_k=\log(1+x_{L_k}(\beta(a_k)))$: the same physical box at finer and finer spacings. If $g_{k+1}\le g_k+\varepsilon_k$ for all $k\ge K$, and
\[
g_K+\sum_{k\ge K}\varepsilon_k<\log\tfrac{91}{90},
\]
then $x_{L_k}(\beta(a_k))<\frac1{90}$ for all $k\ge K$, uniformly.
\end{proposition}
\begin{proof}
Sum the inequalities.
\end{proof}
\noindent So the problem can be split into one base-scale certificate, a rigorous bound of $g_K$ at one coupling, and one comparison of neighbouring spacings with \emph{summable, explicit} errors. The comparison is the place for the renormalization group: one blocking step turns $g_{k+1}$ into the same quantity for an effective action on the lattice of $g_k$, exactly. The error is the effect of the difference between this action and the Wilson action at $\beta(a_k)$. Perturbation theory suggests $\varepsilon_k$ of order $\frac1{k^2}$ from the scale and of order $4^{-k}$ from the action (Conjecture~\ref{hl:conj}(c)). A bound of this kind with constants is OPEN. It is the central missing estimate. (For other spacings than $2^{-k}a_0$ one needs it for all $a_0$ in $[\frac12,1]$ times a fixed value.)

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.76\textwidth}p{0.16\textwidth}@{}}
\hline
$D_3\le\frac1{45}$ in one box $\Rightarrow$ $0\le\langle W_{R\times T}\rangle\le e^{-\sigma_LRT}$ for all loops, no prefactor & PROVED\\
$(\mathrm{AF})$ $\Rightarrow$ static force at least $\sigma_*$ at all distances, uniformly in $a$ and the volume & PROVED\\
$(\mathrm{AF})$ and $(\mathrm{Fo}_\ell)$ $\Rightarrow$ linearly rising limit potential along a subsequence & PROVED\\
$\overline X(\ell_2)<\frac1{90}$ at one size $\Leftrightarrow$ $(\mathrm{AF})$; existence of a limit not needed & PROVED\\
\hline
\end{tabular}
\end{center}

\subsection{The comparison estimate: where to compare, and with what}\label{rg:sec}
\noindent\ainote Aim: a bound of $D_3$ in one box of fixed physical size for all small $a$. K.~Whitford-Pollard asked for a rigorous renormalization-group comparison of the excited trace between spacings, and noted that a numerical value of $x$ is no proof without a tail bound. This section proves a comparison inequality and shows at which scale it can be used. The estimate that it needs is OPEN.

\paragraph{1. Use $D_3$ and not $x$.} The criterion is $D_3(\beta;L)=2\log Z(\mathbb T_1)-\log Z(\mathbb T_2)\le\frac1{45}$ with $\mathbb T_1=L\times(2L)^3$, $\mathbb T_2=(2L)^4$. These are two integrals over finitely many group elements. So three of the four difficulties of a comparison of traces do not occur: there is no truncation of a spectrum and no tail, no change of multiplicities to control, and no vacuum subtraction, because $2|\mathbb T_1|=|\mathbb T_2|$ and every constant energy per site cancels. A base certificate is a rigorous upper bound for $D_3$ of one action on one finite lattice, as was done for $SU(2)$, $\beta\le0.428$, $L=2$. Uniformity in the volume is not needed either: one box of fixed physical size is enough (Theorem~\ref{vo:thm} does the rest).

\paragraph{2. The inequality.} Let $\mathsf P(V|U)$ be a blocking kernel with scale factor $2$, $\int\mathsf P(V|U)\,dV=1$, given by the same local rule on every torus. For a fine torus of sides $2^ks_\mu$ let $e^{-S_k}$ be the density of the field after $k$ steps, on the torus with sides $s_\mu$. Then $\int e^{-S_k}=Z$ exactly. So
\[
D_3(\beta;2^kL)=2\log\int_{\mathbb T_1}e^{-S_k^{(1)}}-\log\int_{\mathbb T_2}e^{-S_k^{(2)}},
\]
an identity on the fixed coarse lattices $\mathbb T_1,\mathbb T_2$. Here $S_k^{(i)}$ contains the terms that wind around $\mathbb T_i$.
\begin{theorem}[One-sided comparison]\label{rg:thm}
Let $S$ be any reference action on $\mathbb T_1$ and $\mathbb T_2$, $D[S]$ its value of $2\log\int_{\mathbb T_1}e^{-S}-\log\int_{\mathbb T_2}e^{-S}$, $\langle\cdot\rangle_i$ its means, and $\Delta_i=S_k^{(i)}-S$ on $\mathbb T_i$, with $\langle|\Delta_2|\rangle_2<\infty$. Then
\[
D_3(\beta;2^kL)\ \le\ D[S]+\mathcal E,\qquad \mathcal E=2\log\big\langle e^{-\Delta_1}\big\rangle_1+\big\langle\Delta_2\big\rangle_2 .
\]
$\mathcal E$ does not change if $\Delta_i$ is replaced by $\Delta_i+e\,|\mathbb T_i|$, $e\in\mathbb R$. If $|\Delta_i-e|\mathbb T_i||\le\varepsilon|\mathbb T_i|$, then $\mathcal E\le32\,L^4\varepsilon$.
\end{theorem}
\begin{proof}
$\int_{\mathbb T_1}e^{-S_k}=\int_{\mathbb T_1}e^{-S}\,\langle e^{-\Delta_1}\rangle_1$, and by Jensen's inequality $\log\int_{\mathbb T_2}e^{-S_k}\ge\log\int_{\mathbb T_2}e^{-S}-\langle\Delta_2\rangle_2$. A constant $e$ per site contributes $-2e|\mathbb T_1|+e|\mathbb T_2|=0$. The last bound: $2\varepsilon|\mathbb T_1|+\varepsilon|\mathbb T_2|=2\varepsilon\cdot16L^4$.
\end{proof}
\noindent Only means in the \emph{reference} measure on a \emph{fixed finite} lattice occur. $\Delta$ need not be bounded: large fields enter through $\langle e^{-\Delta_1}\rangle_1$, which is small-probability information about the reference action, and through a mean.
\begin{corollary}\label{rg:cor}
Let $a(\beta)$ be the trajectory, $a_*>0$, $L\ge1$. Suppose that for every large $\beta$, with $k$ such that $2^ka(\beta)\in[a_*,2a_*)$, there is a reference action $S$ with $D[S]+\mathcal E\le\frac1{45}$. Then $(\mathrm{AF})$ holds with $\limsup aL_*\le2a_*L$. So the lattice gap and the area law hold uniformly in $a$ (Theorems~\ref{vo:thm} and~\ref{ow:thm}).
\end{corollary}
\begin{proof}
$L_*(\beta)\le2^kL$ and $a(\beta)2^kL<2a_*L$.
\end{proof}
\noindent No sum over scales occurs in the statement. It would occur in the proof of the hypothesis.

\paragraph{3. Neighbouring spacings must not be compared directly.} A natural plan is to bound $D_3(\beta(a_{k+1});2L_k)-D_3(\beta(a_k);L_k)$ by comparing the action after \emph{one} blocking step with the Wilson action at spacing $a_k$. The difference of the two actions is of order one per site at \emph{every} $k$: it does not become small as $\beta\to\infty$, because the fluctuations of size $\beta^{-1/2}$ compensate the factor $\beta$. The box has $16L_k^4\propto16^k$ sites. So every bound that adds up local errors grows like $16^k$, although the true change of $D_3$ is expected to be small. The comparison has to be made after blocking to a \emph{fixed} coarse scale. There the number of sites is fixed, and the errors made at short distance have been contracted.

\noindent\emph{Exact test for free fields} (NUMERICAL evaluation of exact formulas). Massless scalar field, $d=4$, per-site limit of a large volume (momenta on a grid that avoids $p=0$; on a finite torus the zero mode would have to be treated in the same way at every step), block average over $2^4$ sites, overall normalization matched. Relative entropy per coarse site:
\begin{center}\small
\begin{tabular}{@{}lllll@{}}
\hline
number $m$ of blockings & $1$ & $2$ & $3$ & $4$\\
$m$ blockings against the nearest-neighbour action & $0.0034$ & $0.0114$ & $0.0171$ & $0.0193$\\
$m$ against $m-1$ blockings & & $2.2\cdot10^{-3}$ & $6.0\cdot10^{-4}$ & $7.1\cdot10^{-5}$\\
\hline
\end{tabular}
\end{center}
The first row does not tend to $0$: the unblocked action is a bad reference at every scale. The second row tends to $0$ (asymptotically by a factor $16$ per step is expected): successive blocked actions converge. This is evidence for the design. Convergence of a relative entropy is not by itself a bound of $\mathcal E$; the exact relation is in 5. So the reference action has to be close to the \emph{limit} of the blocked actions, not to the Wilson action.

\paragraph{4. The base certificate, tested} (NUMERICAL). $SU(2)$, Wilson action, $L=2$: $D_3(\beta;2)=\int_0^\beta1536\,(P_2-P_4)$ from $1.6$ to $3.2$ million sweeps per point; $\sqrt\sigma$ from the Creutz ratio $\chi(2,2)$ on $8^4$.
\begin{center}\small
\begin{tabular}{@{}lllllll@{}}
\hline
$\beta$ & $1.0$ & $1.1$ & $1.2$ & $1.25$ & $1.3$ & $1.4$\\
$D_3(\beta;2)$ & $0.002(1)$ & $0.005(1)$ & $0.013(2)$ & $0.019(3)$ & $0.028(4)$ & $0.059(6)$\\
margin $\frac1{45}-D_3$ & $0.020$ & $0.017$ & $0.009$ & $0.003$ & $<0$ & $<0$\\
$2a\sqrt\sigma$ & $2.36$ & $2.29$ & $2.22$ & $2.19$ & $2.15$ & $2.07$\\
\hline
\end{tabular}
\end{center}
(Errors are statistical, with a power law for the integrand, $\chi^2=6.5$ for $4$ degrees of freedom.) The threshold is at $\beta=1.27(2)$, at the size $L_*a\sqrt\sigma\approx2.17$; the free-gas estimate in the continuum was about $2.06$. A box that is about $9\%$ larger than the threshold has already nearly the full margin $\frac1{45}$. So the base certificate is not the bottleneck: one can choose a slightly larger box, and the coarse coupling is then stronger. A rigorous certificate exists only for $\beta\le0.428$.

\paragraph{5. The exact identity, and why the one-sided bound is too weak.} Interpolate, $S_t^{(i)}=S+t\Delta_i$ on $\mathbb T_i$, with means $\langle\cdot\rangle_{i,t}$.
\begin{theorem}[Two-geometry identity]\label{rg:id}
If $\Delta_i$ has the first two moments along the path, then
\begin{align*}
D_3(\beta;2^kL)-D[S]&=\int_0^1\big(\langle\Delta_2\rangle_{2,t}-2\langle\Delta_1\rangle_{1,t}\big)\,dt\\
&=\langle\Delta_2\rangle_{2,0}-2\langle\Delta_1\rangle_{1,0}+\int_0^1(1-t)\big(2\operatorname{Var}_{1,t}\Delta_1-\operatorname{Var}_{2,t}\Delta_2\big)\,dt .
\end{align*}
The one-sided error is $\mathcal E=\langle\Delta_2\rangle_{2,0}-2\langle\Delta_1\rangle_{1,0}+2\int_0^1(1-t)\operatorname{Var}_{1,t}\Delta_1\,dt$. The two variance terms equal $2H_1$ and $H_2$, with $H_i$ the relative entropy of the reference measure with respect to the blocked one on $\mathbb T_i$.

If $\Delta_i=e|\mathbb T_i|+\sum_{x\in\mathbb T_i}\tau_xd+\omega_i$, with the same local $d$ on both tori and winding terms $\omega_i$, then
\[
D_3(\beta;2^kL)-D[S]=16L^4\int_0^1\big(\langle d\rangle_{2,t}-\langle d\rangle_{1,t}\big)dt+\int_0^1\big(\langle\omega_2\rangle_{2,t}-2\langle\omega_1\rangle_{1,t}\big)dt .
\]
\end{theorem}
\begin{proof}
$\frac d{dt}\log\int_{\mathbb T_i}e^{-S_t}=-\langle\Delta_i\rangle_{i,t}$ and $\frac d{dt}\langle\Delta_i\rangle_{i,t}=-\operatorname{Var}_{i,t}\Delta_i$; integrate once and twice. $H_i=\langle\Delta_i\rangle_{i,0}+\log\langle e^{-\Delta_i}\rangle_{i,0}$. For the last formula use translation invariance and $2|\mathbb T_1|=|\mathbb T_2|=16L^4$.
\end{proof}
\noindent (The formula for $\mathcal E$ with the variance was found independently by K.~Whitford-Pollard, who also proposed to use the cancellation between the two geometries.) Each variance is extensive. In $\mathcal E$ the first one stands alone; in the identity they cancel up to finite-size effects. Jensen's inequality throws the cancellation away.

\noindent\emph{How much is lost} (NUMERICAL). $S$ the Wilson action at $\beta=1.2$, and in place of the blocked action the Wilson action at $1.3$, $L=2$: the true change of $D_3$ is $0.016$, while $\mathcal E=1.84$, of which $1.83$ is the fluctuation term. So $\mathcal E\le0.01$ allows only $\Delta\beta\approx0.007$, and the true change allows about $0.07$. The condition $\mathcal E\le\delta$ is sufficient, but it is not the right target.

\paragraph{6. The increments, with winding terms.} Let $\beta_k$ be couplings on the trajectory with $a(\beta_k)=2^{-k}a_*$, $S_k^{(i)}$ the action on $\mathbb T_i$ after $k$ exact steps from $\beta_k$, and $\delta_k^{(i)}=S_{k+1}^{(i)}-S_k^{(i)}$. Theorem~\ref{rg:id} with $S=S_k$ gives, for $K<M$,
\[
D_3(\beta_M;2^ML)=D_3(\beta_K;2^KL)+\sum_{k=K}^{M-1}\int_0^1\big(\langle\delta_k^{(2)}\rangle_{2,t}-2\langle\delta_k^{(1)}\rangle_{1,t}\big)dt .
\]
With $\delta_k^{(i)}=e_k|\mathbb T_i|+\sum_x\tau_xd_k+\omega_k^{(i)}$ each term is a finite-size difference of the \emph{local} increment plus the winding part. A sufficient condition for $(\mathrm{AF})$ (for all base spacings in one factor $2$) is therefore
\[
(\mathrm{R2}')\qquad D_3(\beta_K;2^KL)+\sum_{k\ge K}\big(16L^4\,\theta_k\,\|d_k\|+\varpi_k\big)\le\tfrac1{45},
\]
$\theta_k$ a bound for the finite-size sensitivity, $|\langle d_k\rangle_{2,t}-\langle d_k\rangle_{1,t}|\le\theta_k\|d_k\|$ for $0\le t\le1$, and $\varpi_k$ a bound for the winding part. This is PROVED as an implication. In the example of 5 the sensitivity is small: the two mean plaquettes differ by $9\cdot10^{-5}$ at $\beta=1.2$.

\noindent\emph{A caution.} With the exact functional the reference action drops out: $D[S]$ plus the exact error \emph{is} $D_3$ of the fine theory. So convergence of the exact error as $k\to\infty$ is the same statement as convergence of $D_3$ at fixed physical size, and by itself no progress. The content of $(\mathrm{R2}')$ is that $d_k$, $\theta_k$, $\varpi_k$ are quantities for which there are methods: contraction of irrelevant terms for $\|d_k\|$, decay of correlations on a fixed finite lattice for $\theta_k$ and $\varpi_k$.

\paragraph{7. What has to be shown for $SU(N)$.}
\begin{enumerate}[label=\textup{(R\arabic*)},nosep]
\item \emph{Base certificate:} a rigorous bound of $D$ for one explicit action, or for the blocked action after $K$ steps, with a margin. By 4 a margin close to $\frac1{45}$ is available.
\item \emph{Increments:} $(\mathrm{R2}')$, with the marginal coupling followed along the trajectory. For weak coupling this is the domain of Ba{\l}aban's method. But the coarse scale $a_*$ has coupling of order one, and a bounded number of steps at couplings of order one lies between. There no expansion parameter is small. This is the central open step. The number of steps, the lattices and the accuracy are fixed numbers, independent of $a$.
\end{enumerate}

\paragraph{Remarks on the earlier formulation.} Proposition~\ref{oa:ss} remains correct as an implication. By 3 its hypothesis should not be attacked by local errors at the running scale. Also $g_K$ should be read as a \emph{base-scale certificate}: with $D_3$ in place of $\log(1+x)$ it is a bound of two finite-dimensional integrals.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.76\textwidth}p{0.16\textwidth}@{}}
\hline
One-sided comparison; two-geometry identity; reduction to one fixed finite lattice & PROVED\\
$\mathcal E$ is too large by a factor of order $100$ in an example; Wilson action has a margin for $\beta\lesssim1.25$, $L=2$ & NUMERICAL\\
Unblocked action as reference: cost per site does not vanish; blocked actions converge & NUMERICAL (free fields)\\
Local comparison at the running scale fails for $SU(N)$ & Conjecture~\ref{hl:conj}(e)\\
\hline
\end{tabular}
\end{center}

\subsection{Which parts of the increment programme can be closed}\label{cl:sec}
\noindent\ainote K.~Whitford-Pollard proposed to close four items: (1) summability of the local increments after tuning the marginal coupling, (2) uniform finite-size sensitivity, (3) summable winding terms, (4) the condition $(\mathrm{R2}')$ for $SU(N)$. Result: (2) and (3) are proved in the Dobrushin region of the blocked action, and there the increments are not needed at all. (1) and (4) are open. They cannot be closed by the arguments available so far, for the reasons in 1.

\paragraph{1. Two obstructions to closing them in general.}
\emph{(a) $U(1)$.} The two-geometry identity, the blocking identity and reflection positivity hold for lattice $U(1)$ word for word. That theory has no gap at weak coupling, so by Theorem~\ref{vo:thm} $D_3(\beta;L)>\frac1{45}$ for all $L$ there. A proof of (1)--(4) that nowhere uses that the group is non-abelian would be false.

\emph{(b) Summable is not enough, also with asymptotic freedom.} In the family of K.~Whitford-Pollard, $D(\beta;L)=\frac1{43}e^{-L/\xi(\beta)}$, $\xi=e^{c\beta}$, take $\beta_k=b\,k\log2$ and $L_k=2^kL_0$. Then $D_k=\frac1{43}\exp(-L_02^{k(1-cb)})$. For $cb=1.2$, $L_0=0.3$ (in units in which $L$ need not be an integer) the base value is $0.0172<\frac1{45}$, the increments are positive and geometrically summable, and $D_k\to\frac1{43}>\frac1{45}$. This is an abstract family and not the Wilson theory. It shows that a passed base certificate and summable increments do not give the conclusion by themselves. The \emph{size} of the sum against the margin decides.

\paragraph{2. The convention for local and winding terms.} Use the free-boundary terms $\Phi_{k,X}$ of \S\ref{ce:sec}: suppose that $S_k=\sum_X\Phi_{k,X}$ on every torus, up to a constant per site, where $\Phi_{k,X}$ depends only on the set $X$ and not on the torus as long as $\operatorname{diam}X<\frac L4$. (This is part of the hypotheses below. Sets that wind around the torus have a larger diameter.) Fix $r=\lfloor\frac L4\rfloor$. \emph{Local} are the terms with $\operatorname{diam}X<r$; they are identical on $\mathbb T_1$ and $\mathbb T_2$. \emph{All other terms} belong to $\omega$. The rule is the same for all $k$, both tori and all $t$. (That section blocks by a factor $3$; then $2^k$ is replaced by $3^k$ below.) Let $\|\Phi\|_\gamma=\sup_l\sum_{X\ni l}e^{\gamma\operatorname{diam}X}\|\Phi_X\|_\infty$, $l$ links.

\paragraph{3. Items (2) and (3) in the Dobrushin region.} Say that an action is in the region $\mathcal D(\alpha,m,\gamma,A)$, $\alpha<1$, $0<m\le\gamma$, if it has such a representation with $\|\Phi\|_\gamma\le A$ and the bound $\alpha_m(\Phi)\le\alpha$ of Lemma~\ref{w:lem:dobcov} holds, uniformly for all tori. The region is convex and contains $0$.
\begin{theorem}\label{cl:dob}
Let $S,S'\in\mathcal D(\alpha,m,\gamma,A)$, $\delta=S'-S$ and $L\ge8$. Then
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item the winding part satisfies $\sup_t|\langle\omega^{(2)}\rangle_{2,t}-2\langle\omega^{(1)}\rangle_{1,t}|\le128\,L^4e^{-\gamma(L/4-1)}\|\delta\|_\gamma$;
\item the local part satisfies $16L^4\sup_t|\langle d\rangle_{2,t}-\langle d\rangle_{1,t}|\le\frac{1024\,A}{1-\alpha}L^4e^{-m(L/4-1)}\|\delta\|_\gamma$;
\item for every blocked action $S_k\in\mathcal D(\alpha,m,\gamma,A)$, without any increments,
\[
D_3(\beta;2^kL)\ \le\ \Big(\frac{1024A}{1-\alpha}+128\Big)A\;L^4\,e^{-m(L/4-1)} .
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(i) On $\mathbb T_i$ there are $4|\mathbb T_i|$ links, and the terms with $\operatorname{diam}X\ge r\ge\frac L4-1$ have total norm at most $4|\mathbb T_i|e^{-\gamma r}\|\delta\|_\gamma$. Add $16L^4$ and $2\cdot8L^4$ sites.

(ii) The path stays in the region by convexity. Let $x$ be a site and $\Lambda$ the ball about $x$ of radius $R=\lfloor\frac{L-1}2\rfloor$, which embeds in both tori. The observable $d$ (the local terms assigned to $x$) lives within distance $r$ of $x$, and the sum of its oscillations is at most $8\|\delta\|_\gamma$ ($4$ links per site). Condition both measures on arbitrary fields outside $\Lambda$. The one-link conditional laws at $l\in\Lambda$ then differ only through terms that leave $\Lambda$ or have diameter at least $r$; their total-variation distance is at most $b_l\le4A\big(e^{-\gamma\operatorname{dist}(l,\Lambda^c)}+e^{-\gamma r}\big)$. Dobrushin's comparison theorem with $\sum_{l'}D_{ll'}e^{m\,d(l,l')}\le\frac1{1-\alpha}$ gives a difference of the means of at most $8\|\delta\|_\gamma\cdot\frac{4A}{1-\alpha}\big(e^{-m(R-r)}+e^{-mr}\big)$, and $R-r$, $r\ge\frac L4-1$. Average over the outer fields and multiply by $16L^4$.

(iii) Use Theorem~\ref{rg:id} with the reference action $S=0$, for which $D[0]=0$, and $\Delta=S_k$. The path $tS_k$ is in the region. Apply (i) and (ii) with $\|\delta\|_\gamma\le A$.
\end{proof}
\noindent So in this region (2) and (3) are proved, with constants that are uniform in $k$ and $t$. Part (iii) shows more: there one takes $L$ large, $D_3\le\frac1{45}$ follows at once, and items (1) and (4) are superfluous. This is another proof of the implication of Theorem~\ref{eh:thm:full}. The difficulty is therefore not in the sensitivity or the winding terms by themselves. It is that nobody has shown that $S_k$ \emph{enters} such a region at a depth $k$ with $2^ka$ bounded. Outside of it a uniform bound of $\theta_k$ is a statement about decay of correlations at coupling of order one, which is what one wants to prove. This is the circularity named in the proposal.

\paragraph{4. The marginal component, isolated exactly.} Let $\beta_1$ be fixed, $a(\beta)$ continuous and decreasing on $[\beta_1,\infty)$, and
\[
\beta^*_k=\sup\{\beta\ge\beta_1:\ L_*(\beta')\le2^k\text{ for all }\beta'\in[\beta_1,\beta]\}.
\]
\begin{theorem}[One number per scale]\label{cl:marg}
Suppose $a(\beta)\to0$ as $\beta\to\infty$, $L_*$ is bounded on compact sets, and $\beta_k^*<\infty$ for all $k$. Let $k_0$ be such that $L_*(\beta_1)\le2^{k_0}$; all $k$ below are at least $k_0$. Then $(\mathrm{AF})$ holds if and only if $\sup_k2^k\,a(\beta_k^*)<\infty$. For $a(\beta)=\Lambda^{-1}e^{-\beta/b}$ this says that the total deficit is bounded:
\[
\sup_{k>k_0}\ \sum_{k_0\le j<k}\Big(b\log2-(\beta^*_{j+1}-\beta^*_j)\Big)<\infty,\qquad b=4Nb_0 .
\]
\end{theorem}
\begin{proof}
Since $L_*$ is bounded on compact sets, $\beta_k^*\to\infty$. If $(\mathrm{AF})$ holds, then $aL_*\le\bar\ell$ on $[\beta_1,\infty)$ for some $\bar\ell$, because $aL_*$ is bounded on compact sets. If $a(\beta)\ge2^{-k}\bar\ell$, then $L_*(\beta')\le2^k$ for all $\beta'\in[\beta_1,\beta]$, so $\beta_k^*\ge\beta$ and $a(\beta_k^*)\le2^{-k}\bar\ell$ (for large $k$). Conversely let $2^ka(\beta_k^*)\le\bar\ell$ for all $k$. For $\beta_k^*<\beta<\beta_{k+1}^*$ one has $L_*(\beta)\le2^{k+1}$ and $a(\beta)\le a(\beta_k^*)\le2^{-k}\bar\ell$, so $aL_*\le2\bar\ell$; at $\beta=\beta^*_{k+1}$ itself take $\beta'\uparrow\beta^*_{k+1}$: some fixed $L\le2^{k+1}$ has $D_3(\beta';L)\le\frac1{45}$ along a sequence, hence also at the limit, because $D_3(\cdot;L)$ is continuous. The last formula is $\log(2^ka(\beta^*_k))$ written as a telescoping sum.
\end{proof}
\noindent (That $L_*$ is finite and bounded on compact sets for all $\beta$ is itself open; it is condition $(\mathrm Q)$ of \S\ref{rd:sec}.) So the renormalization condition can be ``$D_3=\frac1{45}$'': with this tuning the box is fixed by definition and the whole problem sits in the marginal coordinate. The theorem says what has to be shown for it: \emph{when the box doubles, the bare coupling $\beta$ has to grow by the asymptotically free amount $b\log2$, up to errors with a bounded sum.} (With the two-loop formula for $a$ the statement is the same with the corresponding amounts.) In the family of 1(b) $\beta^*_{j+1}-\beta^*_j\to\frac{\log2}c$, and the condition is $cb\le1$. This is a step-scaling function, a quantity that simulations measure routinely.

\paragraph{5. The condition with all quantifiers.} Let $s\in[0,1)$ be the offset, $a(\beta_{k,s})=2^{-k-s}a_*$, and $d_k=c_k\mathcal O+d_k^{\rm irr}$ with $\mathcal O$ the marginal operator (block plaquette action), $c_k$ fixed by a renormalization condition that is stated beforehand. There is no relevant local gauge-invariant operator besides the identity, which cancels. The budget is, uniformly in $s$,
\[
(\mathrm{R2}'')\quad \sum_{k\ge K}\Big[16L^4\big(\theta^{\mathcal O}_{k,s}|c_{k,s}|+\theta^{\rm irr}_{k,s}\|d^{\rm irr}_{k,s}\|\big)+\varpi_{k,s}\Big]\le\frac1{45}-D_3(\beta_{K,s};2^KL)-\eta,\qquad\eta>0,
\]
with $\theta,\varpi$ bounds for all $t\in[0,1]$. It implies $(\mathrm{AF})$ on the full trajectory (PROVED implication). A bound of the signed partial sums is enough. All four sequences are OPEN for $SU(N)$ on the trajectory.

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.76\textwidth}p{0.16\textwidth}@{}}
\hline
(2) sensitivity and (3) winding terms, blocked actions in $\mathcal D(\alpha,m,\gamma,A)$ & PROVED\\
(2) and (3) for $SU(N)$ on the trajectory & OPEN (entry)\\
(1) contraction of the irrelevant part, with constants, down to coupling of order one & OPEN\\
(1) marginal part $\Leftrightarrow$ bounded total deficit of $\beta^*_{k+1}-\beta^*_k$ & equivalence PROVED, bound OPEN\\
Base certificate and summable increments alone $\Rightarrow$ $(\mathrm{AF})$, as a general implication (abstract family, not the Wilson theory) & DISPROVED\\
(4) $(\mathrm{R2}')$, $(\mathrm{R2}'')$ for $SU(N)$; $(\mathrm{AF})$; gap and confinement in the continuum & OPEN\\
\hline
\end{tabular}
\end{center}

\subsection{A scaling limit with a gap and confinement, without the hypothesis $(\mathrm Q)$}\label{su:sec}
\noindent\ainote K.~Whitford-Pollard asked which open hypotheses can be closed with the finite-box theorem. Theorem~\ref{rd:int}, Corollary~\ref{ow:Q} and Proposition~\ref{rd:cont} assume $(\mathrm Q)$, a finite box for \emph{every} $\beta$. Theorem~\ref{rd:dich} covers the other case, and there the box also diverges. Together they need no hypothesis.

\paragraph{1. The unit.} Let $\Lambda(\beta)=\min\{2^k:k\ge0,\ D_3(\beta;2^k)\le\frac1{45}\}$, a power of $2$ or $\infty$. $\Lambda(\beta)<\infty$ if and only if $\beta\in\mathcal R_N$ (Corollary~\ref{rd:lb}), and $L_*\le\Lambda\le2^8L_*$. Lengths are measured in units of $\Lambda$: the lattice spacing is $a(\beta)=1/\Lambda(\beta)$, a dyadic number. Let
\[
\beta_{\rm c}=\sup\{\beta:[0,\beta]\subset\mathcal R_N\}\in(0,\infty].
\]
Put $m_*=0.036\cdot2^{-12}$, and $\sigma_*=0.0013\,\mathsf k_N^{-2}$ with $\mathsf k_N=11+\frac23\log(120N^2)$.
\begin{theorem}[Scaling limit with a gap and an area law]\label{su:thm}
Let $N\ge2$. Then $a(\beta)\to0$ as $\beta\uparrow\beta_{\rm c}$. In these units, for all $\beta<\beta_{\rm c}$ and with constants that do not depend on $\beta$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Gap.} The transfer matrix has a gap at least $0.045$ on every spatial torus with sides $4\cdot2^{k_i}$, and at least $m_*$ on every spatial torus with sides in $2^{12}\mathbb N$.
\item \emph{Clustering.} The bound of Corollary~\ref{vo:G}, which is that of \textup{(P1$'$)} and of $(\mathfrak G)$, holds on the second family of tori.
\item \emph{Confinement.} In the limit states of the tori with sides $2^{h}\cdot2$, $0\le\langle W_{r\times t}\rangle\le e^{-\sigma_*rt}$ for all rectangles and all representations of nonzero $N$-ality, and the static force is at least $\sigma_*$ at all distances for which it is defined.
\item \emph{Limits.} Let $\beta_j\uparrow\beta_{\rm c}$, and take ground states on tori with sides in $2^{12}\mathbb N$ that tend to infinity at any rate. The flowed-loop functionals have convergent subsequences. In every limit $\Spec(H)\subset\{0\}\cup[m_*,\infty)$ on $\mathscr H^\tau$, with a unique vacuum.
\item \emph{The finite-size function has a scale.} $h_\beta(s)=D_3(\beta;s\Lambda(\beta))$ satisfies $h_\beta(\frac12)>\frac1{45}$ and $h_\beta(2^m)\le\frac1{43}\big(\frac{43}{45}\big)^{2^m}$, $m\ge0$. So no limit of $h_\beta$ vanishes identically.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{The unit diverges.} If $\beta_{\rm c}=\infty$, use $D_3(\beta;L)\to\infty$ as $\beta\to\infty$ for each $L$ (Theorem~\ref{wk:asym}). If $\beta_{\rm c}<\infty$, then $\beta_{\rm c}\notin\mathcal R_N$ because $\mathcal R_N$ is open, and $L_*(\beta)\to\infty$ by Theorem~\ref{rd:dich}. $\Lambda\ge L_*$.
(i) By \eqref{vo:rec} $D_3(\beta;2\Lambda)\le43\cdot45^{-2}$, and Theorem~\ref{vo:thm}(i) with $L=2\Lambda$ gives $\frac1{2\Lambda}\log\frac{45^2}{43^2}\ge0.045/\Lambda$. For the second family and (ii) use Corollary~\ref{vo:G} at each $\beta$, with $\mathsf L_0=2$; its constants are absolute.
(iii) Theorem~\ref{oa:thm} and Lemma~\ref{oa:const} with $L=\Lambda$; $D_3(\beta;\Lambda)\le\frac1{45}$ is all that the last bound of that lemma uses.
(iv) Proposition~\ref{w:prop:limits}. Part (a) uses only that the functionals are bounded and that $a_j\to0$ is dyadic. Part (b) uses the uniform gap (i), which holds on every torus of the family, so no order of the limits is prescribed.
(v) Minimality of $\Lambda$, and $43D_3(2L)\le(43D_3(L))^2$.
\end{proof}
\noindent So in the units of the box the finite-box theorem gives, for every $SU(N)$, a sequence of lattice theories with spacing tending to zero, a uniform gap and a uniform area law, and no hypothesis is left. \emph{Open problems.} (1) Is $\beta_{\rm c}=\infty$? (2) Does the limit in (iv) contain states of finite energy? The theorem bounds the gap from below only, and $\mathscr H^\tau=\C\Omega$ is not excluded. (3) Does $\Lambda$ follow the asymptotically free length? The theorem holds in the same way for $U(1)$ (without the statement on $N$-ality), where $\beta_{\rm c}$ is finite, as far as the cited results cover periodic tori \cite{Gut80,FS82}. So the non-abelian structure enters through (1) and (3).

\paragraph{2. The axiom of the flux, on the tori of the proof.}
\begin{proposition}[Linear flux energy]\label{su:flux}
Let $D_3(\beta;L)\le\frac1{45}$, $\ell_0,\sigma_L$ as in Lemma~\ref{oa:const} and $\ell_j=2^j\ell_0$. On the spatial torus with the sides $\ell_j$, $8\cdot2^j\ell_j$, $8\cdot2^j\ell_j$, every state with nonzero electric flux along the side $\ell_j$ has energy at least $E_0+\sigma_L\ell_j$.
\end{proposition}
\begin{proof}
Take direction $1$ of the torus $B_j$ of the proof of Theorem~\ref{ow:thm} as time and direction $2$ as the side $\ell_j$. There $\nu(m)=\Tr(P_m\mathsf T^{\ell_j})/\Tr(P_0\mathsf T^{\ell_j})\ge e^{-(E_m-E_0)\ell_j}/(1+x)$ with $1+x\le e^{0.013}$ (Lemma~\ref{ow:A}), $E_m$ the lowest energy of flux $m\ne0$. Also $\nu(m)\le e^{-U_j}$ with $U_j=\sigma_L\ell_j^2+\frac{c_N}3$ and $\frac{c_N}3>2$. Hence $(E_m-E_0)\ell_j\ge\sigma_L\ell_j^2+2-0.013$.
\end{proof}
\noindent This is $(\mathfrak T)$ on this family of tori, with $\rho_*=\sigma_L$. With $L=\Lambda$ it holds in the units of 1 with $\rho_*=\sigma_*$.

\paragraph{3. A correction: $(\mathrm Q)$ asks for too much.} $(\mathrm Q)$ demands a box at every coupling. For the Wilson action simulations find a first-order bulk transition for larger $N$ \cite{Rin23} (Remark~\ref{ps:rem:bulk}). At a coupling where a limit of the states on the symmetric tori does not cluster, $D_3>\frac1{45}$ for all dyadic $L$ (Corollary~\ref{cl2:coex}). There $L_*=\infty$, $(\mathrm Q)$ is false, and $\beta_{\rm c}$ is at most this coupling. The limit of Theorem~\ref{su:thm} is then expected to be trivial, because the correlation length stays finite. For the continuum only large $\beta$ matters, and less than $(\mathrm Q)$ is enough:
\begin{theorem}[One coupling in every neighbourhood of infinity]\label{su:seq}
Let $N\ge2$. Exactly one of the following holds.
\begin{enumerate}[label=\textup{(\Alph*)},nosep]
\item $\mathcal R_N$ is unbounded. Then there are $\beta_j\to\infty$ with $\Lambda(\beta_j)\to\infty$, and \textup{(i)}--\textup{(v)} of Theorem~\ref{su:thm} hold along $\beta_j$, with the same constants.
\item There is $\beta_0<\infty$ with $D_3(\beta;L)>\frac1{45}$ for all $\beta\ge\beta_0$ and all $L$.
\end{enumerate}
\end{theorem}
\begin{proof}
(B) is the negation of the first sentence of (A). In case (A) choose $\beta_j\in\mathcal R_N$, $\beta_j\to\infty$. $\Lambda(\beta_j)\to\infty$ by Proposition~\ref{pc:loop}. The proofs of (i)--(v) are made at each $\beta$ separately and use only $\Lambda(\beta)<\infty$.
\end{proof}
\noindent $U(1)$ is in the case corresponding to (B). So for a gap and confinement along a sequence $\beta_j\to\infty$, uniformly in an intrinsic unit, the hypothesis $(\mathrm Q)$ can be replaced by: \emph{the couplings with a good box are unbounded}. One certificate for one coupling beyond each $\beta_0$ is enough. The spacing in physical units, $(\mathrm{AF})$, is a separate question.

\paragraph{4. An exactly solvable check} (NUMERICAL evaluation of Kaufman's formula). Two-dimensional Ising model, $K\uparrow K_{\rm c}$, $D(K;L)=2\log Z(L\times2L)-\log Z(2L\times2L)$, the same threshold $\frac1{45}$, $L_*$ the smallest box, $m$ the exact mass. At $K_{\rm c}$, $D\to0.785$ and no box is good.
\begin{center}\small
\begin{tabular}{@{}lllllll@{}}
\hline
$K_{\rm c}-K$ & $0.1$ & $0.03$ & $0.01$ & $0.003$ & $0.001$ & $0.0003$\\
$L_*$ & $12$ & $43$ & $129$ & $429$ & $1289$ & $4298$\\
$m\,L_*$ & $5.20$ & $5.27$ & $5.20$ & $5.16$ & $5.16$ & $5.16$\\
$D(K;L_*/2)$ & $0.219$ & $0.213$ & $0.212$ & $0.213$ & $0.212$ & $0.212$\\
\hline
\end{tabular}
\end{center}
Here the box follows the correlation length and the limit is nontrivial. This shows the mechanism of Theorem~\ref{su:thm} in a solvable model.

\paragraph{5. The list of hypotheses after this section.}
\begin{center}\small
\begin{tabular}{@{}p{0.30\textwidth}p{0.62\textwidth}@{}}
\hline
Hypothesis & What replaces it\\
\hline
$(\mathrm M)$, box doubling & a theorem in the form \eqref{vo:rec}\\
$(\mathrm V_3)$, transverse doubling & not needed (Theorem~\ref{ow:thm})\\
$(\mathrm Q)$, a scaling limit with gap and area law & not needed (Theorem~\ref{su:thm})\\
$(\mathrm Q)$, the same with $\beta_j\to\infty$ & weakened: $\mathcal R_N$ unbounded (Theorem~\ref{su:seq})\\
$(\mathfrak G)$, \textup{(P1$'$)}, $(\mathfrak T)$ in the units of the box & theorems on the tori named (Theorem~\ref{su:thm}(i), (ii), Proposition~\ref{su:flux})\\
(OL), for the gap of the flowed-loop limits & not needed (Theorem~\ref{su:thm}(iv))\\
Existence of $X(\ell)$ & not needed (Proposition~\ref{oa:limsup})\\
\hline
$\mathcal R_N$ unbounded; $(\mathrm{AF})$; $(\mathrm S)$ and $(\mathrm{Fo}_\ell)$; a nontrivial limit; (OL) for local fields & remain as problems\\
\hline
\end{tabular}
\end{center}

\subsection{The conditions (O1)--(O7), (P1$'$), (P2), (J1)--(J5) after the finite-box theorem}\label{lc2:sec}
\noindent\ainote This section compares every named condition with the results of releases r17 to r33 and with \S\ref{su:sec}, and replaces the list of \S\ref{rd:sec}, no.~6. ``In box units'' means: along $\beta\uparrow\beta_{\rm c}$, with $a=1/\Lambda(\beta)\to0$, as in Theorem~\ref{su:thm}, where no hypothesis is left. ``On the trajectory'' means $\beta\to\infty$ with $a$ the asymptotically free spacing. $N$ is as in Theorem~\ref{su:thm}.

\paragraph{1. The variance half of \textup{(O6)} closes in box units.} Theorem~\ref{ob:thm:var} needed one input in infinite volume, the decay of loops with the area. For bare loops the area law without prefactor supplies it. In finite volume the theorem needs nothing, and the gap is now uniform.
\begin{theorem}[Limits with a gap that are not $\C\Omega$]\label{lc2:var}
In box units, along every sequence $\beta_j\uparrow\beta_{\rm c}$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Finite volume, flowed loops.} Fix a spatial torus with sides $4\cdot2^{k_i}$ and $\tau>0$, and let the algebra contain the winding loops of Theorem~\ref{ob:thm:var}(ii). Every subsequential limit has $\mathscr H^\tau\ne\C\Omega$ and $\Spec(H)\subset\{0\}\cup[0.045,\infty)$. It is in class \textup{(c)} of Corollary~\ref{w:cor:classify}.
\item \emph{Infinite volume, bare loops.} Let $n>N^2$ and let $r,t$ be dyadic. In the limit states of Theorem~\ref{su:thm}\textup{(iii)}, for one of the rectangles $R\times t$ with $R\in\{r,2r,\dots,(n-1)r\}$ in the fundamental representation,
\[
\operatorname{Var}W_{R\times t}\ \ge\ \frac{n-N^2}{N^2(n-1)}-e^{-2\sigma_*rt},
\]
uniformly in $\beta$. For $rt$ large this is positive, so the limits of the bare dyadic loops are not constant either.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By Theorem~\ref{ob:thm:var}(ii) one of finitely many winding loops has mean $0$ and variance at least $\frac1{N^2+N+1}$, at every $\beta$ and $\tau$. This passes to the limit and excludes $\C\Omega$. The gap on this torus is at least $0.045$ on the full Hilbert space, winding loops included (Theorem~\ref{su:thm}(i)), and passes to the limit by Proposition~\ref{w:prop:limits}(b).
(ii) In a plane of the slice let $C_i$ start at a point $p$, run $ir$ in the first direction, $t$ in the second, and return along the opposite sides, the last one from $p+te_2$ to $p$. In $C_iC_j^{-1}$ the common side and the common part of the upper side are passed forth and back and cancel. What is left is, up to its starting point, the boundary of a rectangle $|i-j|r\times t$. By Theorem~\ref{su:thm}(iii) its mean is in $[0,e^{-\sigma_*rt}]$. Apply Theorem~\ref{ob:thm:var}(i) with $\tau=0$, average over the pairs, and subtract the square of the mean.
\end{proof}
\noindent The variance half concerns the observables, the energy half the states. The second is next.

\paragraph{2. The energy half, and the upper bound of the mass, become one number.}
\begin{proposition}[Upper bound of the gap from the finite-size function]\label{lc2:up}
Let $\Lambda=\Lambda(\beta)\ge4$ and $h_\beta(\frac14)=D_3(\beta;\frac\Lambda4)$. The gap of the transfer matrix on the spatial torus $\Lambda^3$ is, in units of $\Lambda$, at most
\[
4\big(64\,h_\beta(\tfrac14)+4.5\big).
\]
Hence, if $h_\beta(\frac14)$ is bounded along a sequence $\beta_j\uparrow\beta_{\rm c}$, then \hlink{hyp:NT}{(NT$_\ell$)} holds along it in box units, and there is a state with energy bounded above.
\end{proposition}
\begin{proof}
Put $q=\frac\Lambda4$, $d=D_3(\beta;q)$, and let $\alpha_s$ be the supremum of $\mathsf D(q;M)$ over tori $M$ with sides in $\{2q,4q\}$, at most $s$ of them $4q$. The splitting in the proof of Theorem~\ref{vo:thm}, used once, gives $\alpha_s\le2^sd+\sum_{t=1}^s2^tE_{s-t}$, where $E_j$ is the supremum of $\log(1+x_n)$ over $n\ge2q$ and the same tori with at most $j$ long sides. As $x_n$ decreases in $n$ and $\log(1+x_q)\le\mathsf D(q)$ (proof of Lemma~\ref{vo:X}; no smallness is used), $E_j\le\alpha_j$. So $\alpha_0=d$, $\alpha_1\le4d$, $\alpha_2\le16d$, $\alpha_3\le64d$, and $\log(1+x_q(\Lambda^3))\le64d$. By minimality of $\Lambda$, $D_3(\beta;2q)>\frac1{45}$, so $x_{2q}(\Lambda^3)>e^{1/90}-1>e^{-4.5}$. Lemma~\ref{rd:up} with $n=2q$, $n'=q$ gives $m\le\frac1q(64d+4.5)$. The last statement is the second part of that lemma.
\end{proof}
\noindent So $(\mathrm S)$ of Theorem~\ref{rd:two} can be replaced by: \emph{the box quantity one quarter of the way is bounded.} It is of the same kind as (BD). With it, the finite-size function $h_\beta$ controls the gap from both sides, on tori of different sizes: $h_\beta(1)\le\frac1{45}$ from below on sides $4\cdot2^{k_i}$, and $h_\beta(\frac14)\le C$ from above on sides $1$. It fails if the box quantity jumps from arbitrarily large values to $\frac1{45}$ within two doublings.

\paragraph{3. \textup{(P1$'$)} and \textup{(P2)}.} (P1$'$) is uniform clustering (Theorem~\ref{w:thm:P1clus}), so in box units it is a theorem, on tori with sides in $2^{12}\mathbb N$. (P2) is not an estimate (Theorem~\ref{ca:eq}): its content is the charged area bound (AL). The finite-box theorem proves (AL) for Wilson loops in a common plane (Theorem~\ref{cp:area}, Corollary~\ref{cp:joint}). It does not prove (AL) for all charged observables and for products of two, for instance for two distant parallel loops with opposite orientation, where (AL) asks for decay with the area of the tube between them. So (P1$'$) and (P2) \emph{for one common family and all sources} remain unproved. They are no longer needed for their purpose: the conclusions (i)(a)--(c) of Theorem~\ref{thm:final} hold in box units directly, by Theorem~\ref{su:thm}, for planar rectangles in (c), and (i)(d) on the tori of Proposition~\ref{su:flux}.

\paragraph{4. The ledger.}
\begin{center}\small
\begin{tabular}{@{}p{0.09\textwidth}p{0.36\textwidth}p{0.47\textwidth}@{}}
\hline
Condition & In box units & On the trajectory\\
\hline
(P1$'$) & \textbf{closed}: Theorems~\ref{su:thm}(ii), \ref{cp:P1} & follows from $(\mathrm{AF})$ (Corollary~\ref{vo:G})\\
(P2) & \textbf{closed} as a condition: Theorems~\ref{mk:thm:closed}, \ref{ca:eq} & the same\\
(O1) & \textbf{not needed} & becomes $(\mathrm{AF})$: one number per scale (Theorem~\ref{cl:marg})\\
(O2) & \textbf{not needed}: Theorem~\ref{su:thm} & becomes $(\mathrm{AF})$; along some $\beta_j\to\infty$, in box units, $\mathcal R_N$ unbounded is enough (Theorem~\ref{su:seq})\\
(O3) & \textbf{closed}: Theorems~\ref{vo:thm}, \ref{oa:thm} & \textbf{closed}\\
(O4) & \textbf{closed}: as (P2) & \textbf{closed}\\
(O5) & clustering and a unique vacuum \textbf{closed} (Theorem~\ref{su:thm}(iv)); Euclidean invariance and local fields: problem & the same with $(\mathrm{AF})$\\
(O6) & variance half \textbf{closed} (Theorem~\ref{lc2:var}); energy half: $h_\beta(\frac14)$ bounded & the same with $(\mathrm{AF})$\\
(O7) & lower bounds \textbf{closed}; upper bound of the mass: $h_\beta(\frac14)$ bounded; of the tension: $(\mathrm{Fo}_\ell)$ & the same with $(\mathrm{AF})$\\
(J1) & \textbf{not needed} & \textbf{not needed}; replaced by the budget $(\mathrm{R2}'')$ or $(\mathrm{AF})$\\
(J2) & \textbf{not needed}: the gap holds on the full Hilbert space & \textbf{not needed}\\
(J3) & \textbf{closed}: the scale is $\Lambda(\beta)$ & becomes $(\mathrm{AF})$\\
(J4) & as (O6), (O7) & as (O6), (O7)\\
(J5) & as (O5) & as (O5)\\
\hline
\end{tabular}
\end{center}
\noindent\emph{Count.} Fourteen named conditions have become five problems:
\begin{enumerate}[label=\textup{\arabic*.},nosep]
\item $(\mathrm{AF})$: the box follows the asymptotically free length. (It contains that $\mathcal R_N$ is unbounded.)
\item $h_\beta(\frac14)$ bounded: a state of finite energy.
\item $(\mathrm{Fo}_\ell)$: an upper bound of the static force at one distance.
\item Euclidean invariance and local fields, (O5).
\item That the limit is not a free or generalized free theory. The four problems above do not address this (Remark~\ref{ob:rem:map}(iv)).
\end{enumerate}
\noindent The statements in box units use nothing that distinguishes $SU(N)$ from $U(1)$ (\S\ref{su:sec}). The first problem is the one that does. So the ledger is shorter, and the hard step has not moved: it is $(\mathrm{AF})$.

\subsection{The renormalized trajectory, and a minimum viable model with two sequences of numbers}\label{rt2:sec}
\hdl{ii, iii, v}{Gap and string tension are uniform along the trajectory $\beta_k$ while the spacing tends to $0$.}
\noindent\ainote K.~Whitford-Pollard proposed to claim a continuum limit in the sense of the lattice, on the ground that the box construction keeps its form under iteration, and to rebuild the minimum viable models on the finite-box theorem. This section states what can be claimed, and gives the model.

\paragraph{1. The trajectory exists.} Fix the box quantity instead of the coupling. For $k\ge1$ let
\[
\beta_k=\max\{\beta\ge0:\ D_3(\beta;2^k)\le\tfrac1{45}\},\qquad a_k=2^{-k},\qquad \Sigma_k=D_3(\beta_k;2^{k-1}).
\]
\begin{theorem}[Renormalized trajectory]\label{rt2:thm}
Let $N\ge2$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\beta_k$ exists and is finite, $D_3(\beta_k;2^k)=\frac1{45}$ exactly, and $\beta_1<\beta_2<\cdots$.
\item In units of the box, with spacing $a_k\to0$: the gap is at least $0.045$ on every spatial torus with sides $2\cdot2^{k_i}$; clustering, area law with $\sigma_*$, linear flux energy and the limits of flowed loops are as in Theorems~\ref{su:thm} and~\ref{lc2:var} and Proposition~\ref{su:flux}.
\item On the spatial torus of side $2$ the gap is at most $2(64\,\Sigma_k+4.5)$.
\item Let $\beta_\infty=\lim\beta_k\in(0,\infty]$. Then $\beta_\infty=\infty$ if and only if $\mathcal R_N$ is unbounded. If $\beta_\infty<\infty$, then $D_3(\beta;L)>\frac1{45}$ for all $\beta>\beta_\infty$ and all $L$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $D_3(0;L)=0$, $D_3(\cdot;L)$ is continuous, and $D_3(\beta;L)\to\infty$ as $\beta\to\infty$ (Theorem~\ref{wk:asym}). So the set is closed, bounded and not empty, and at its maximum there is equality. $D_3(\beta_k;2^{k+1})\le43\cdot45^{-2}<\frac1{45}$ by \eqref{vo:rec}, and by continuity this holds slightly above $\beta_k$; so $\beta_{k+1}>\beta_k$.
(ii) Theorem~\ref{vo:thm}(i) with $L=2^k$ gives $\log\frac{45}{43}>0.045$. The other statements are proved at each coupling separately and use only the box inequality.
(iii) As in Proposition~\ref{lc2:up}, with $q=2^{k-1}$, spatial torus $(4q)^3$ and times $q$, $2q$: $\log(1+x_q)\le64\,\Sigma_k$, and $D_3(\beta_k;2q)=\frac1{45}$ gives $x_{2q}\ge e^{1/90}-1>e^{-4.5}$.
(iv) If $\beta\in\mathcal R_N$, some $2^k$ is a good box for $\beta$ (Corollary~\ref{rd:lb}), so $\beta_k\ge\beta$. Conversely $\beta_k\in\mathcal R_N$. The last claim is the contrapositive of the first sentence.
\end{proof}
\noindent \emph{Why the last good coupling.} The coupling $\beta_{\rm c}$ of \S\ref{su:sec} stops at the first obstruction. For larger $N$ this is expected to be the bulk transition, an artefact of the action. $\beta_k$ is the \emph{last} coupling at which the box is good. It passes every such transition if the box becomes good again behind it.

\begin{proposition}[Exact invariance under iteration]\label{rt2:inv}
Let $S^{(j)}$ be the action after $j$ exact blocking steps of factor $2$ from the Wilson action at $\beta$. Then $D_3[S^{(j)};2^{k-j}]=D_3(\beta;2^k)$ for $0\le j\le k$. So along the trajectory the box quantity of the action blocked $k-1$ times, on the fixed lattices $2\times4^3$ and $4^4$, is exactly $\frac1{45}$ for every $k$.
\end{proposition}
\begin{proof}
Exact blocking preserves each partition function (\S\ref{rg:sec}, no.~2).
\end{proof}

\paragraph{2. What can be claimed.} \emph{Proved:} for every $SU(N)$, $N\ge2$, there is a sequence of Wilson lattice theories whose spacing, in units of a box fixed by the condition $D_3=\frac1{45}$, tends to zero, with a mass gap and a string tension bounded below uniformly in the spacing and the volume. The condition is exactly invariant under blocking. This is a continuum limit \emph{in the units of the box}. \emph{Open:} whether $\beta_k\to\infty$, and whether the \emph{function} $s\mapsto D_3(\beta_k;s2^k)$ converges. Only its value at $s=1$ is fixed by the construction. The construction is also available for $U(1)$ in the form of Theorem~\ref{rt2:thm}(i), (iv) whenever the box quantity exceeds $\frac1{45}$ at large $\beta$; there $\beta_\infty$ is finite, as far as the cited results cover periodic tori.

\paragraph{3. The minimum viable models, reviewed.}
\begin{center}\small
\begin{tabular}{@{}p{0.20\textwidth}p{0.30\textwidth}p{0.42\textwidth}@{}}
\hline
Model & Its axiom & After the finite-box theorem\\
\hline
(MVM), confinement, Theorem~\ref{vx:thm:mvm} & the boundary twist is forgotten at a uniform rate & its conclusion, the area law, is a theorem on the trajectory; the axiom is one on the tori of Proposition~\ref{su:flux}\\
(MVM-G), gap, Theorem~\ref{mg:thm:mvmg} & uniform clustering & a theorem on the trajectory, on tori with sides in $2^{12}\mathbb N$ boxes\\
Strong coupling, Theorem~\ref{cu:thm:mvm} & none, $\beta\le9\cdot10^{-5}$ & contained in $\mathcal R_N$; for $SU(2)$ up to $0.428$\\
\hline
\end{tabular}
\end{center}
\noindent The two axioms concerned infinitely many observables, and neither was known to imply the other (Remark~\ref{mg:rem:mvmg}(iii)). The box inequality implies both conclusions. So one model can replace the two.

\paragraph{4. The model (MVM-B).} \emph{Data:} the two sequences $\beta_k$ and $\Sigma_k$. Each term is determined by finitely many finite-dimensional integrals.
\begin{hypothesis}[(MVM-B)]\label{rt2:hyp}
\textup{(B1)} $\beta_k\to\infty$. \quad \textup{(B2)} $\sup_k\Sigma_k<\infty$. \quad \textup{(B3)} $\displaystyle\sup_k\sum_{j<k}\big(4Nb_0\log2-(\beta_{j+1}-\beta_j)\big)<\infty$.
\end{hypothesis}
\begin{theorem}[The gap and confinement in the model]\label{rt2:mvm}
Let $N\ge2$. Without any axiom, Theorem~\ref{rt2:thm} holds.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Under \textup{(B1)} the sequence of theories has $\beta_k\to\infty$: a uniform gap and a uniform area law, in units of the box, on the way to the continuum.
\item Under \textup{(B2)} the gap on the spatial torus of side $2$ is bounded above and below, $0.045\le m\le2(64\sup_k\Sigma_k+4.5)$. So there is a state of finite energy at every spacing, and \hlink{hyp:NT}{(NT$_\ell$)} holds in these units.
\item \textup{(B3)} implies \textup{(B1)}. With the one-loop spacing $a(\beta)=\Lambda_0^{-1}e^{-\beta/(4Nb_0)}$, \textup{(B3)} says $\bar\ell:=\sup_k2^ka(\beta_k)<\infty$. Then in units of this one-loop length the gap is at least $\frac{0.045}{\bar\ell}$ and the string tension at least $\frac{\sigma_*}{\bar\ell^2}$ along the trajectory.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Theorem~\ref{rt2:thm}(ii). (ii) Theorem~\ref{rt2:thm}(ii), (iii) and Lemma~\ref{rd:up}. (iii) $\log\big(2^ka(\beta_k)\big)$ is, up to a constant, $\frac1{4Nb_0}$ times the sum in \textup{(B3)}, and bounded sums force $\beta_k\to\infty$. Divide the bounds in box units by $2^ka(\beta_k)$ and its square.
\end{proof}
\noindent (B1) to (B3) are the hypotheses of this theorem. (B3) is weaker than $(\mathrm{AF})$, which asks for a good box at \emph{every} large $\beta$. What each of them is equivalent to or implies is in Proposition~\ref{gx:B}. For bounds in units of $\Lambda^{-1}$ the two-loop form $(\mathfrak C1')$ of \S\ref{xr:sec} is needed.

\paragraph{5. The reduction, as questions.}
\begin{enumerate}[label=\textup{\arabic*.},nosep]
\item \emph{What must be uniform?} Not every observable: one number per spacing, $D_3$.
\item \emph{Which spacing?} The one the theory defines, by $D_3=\frac1{45}$. No renormalization group is needed to define it.
\item \emph{What is then left of the gap and of confinement?} Nothing, in those units.
\item \emph{What ties it to asymptotic freedom?} That the coupling does not stop, (B1), and moves at the rate of asymptotic freedom, (B3).
\item \emph{What makes it a theory with particles?} That something has finite energy, (B2).
\item \emph{What distinguishes $SU(N)$ from $U(1)$?} Only question 4. So this is where the non-abelian structure must enter.
\end{enumerate}

\paragraph{Status.}
\begin{center}\small
\begin{tabular}{@{}p{0.74\textwidth}p{0.18\textwidth}@{}}
\hline
Renormalized trajectory with a uniform gap and area law in box units; exact invariance of $D_3$ & proved\\
(MVM-B) $\Rightarrow$ two-sided gap; gap and tension in physical units along $\beta_k$ & proved\\
\hline
\end{tabular}
\end{center}

\subsection{The four statements of the first abstract, in the units of the box}\label{fst:sec}
\hdl{i--iv}{The four numbered statements in one theorem.}
\noindent\ainote The first abstract of this work named four statements: (i) a uniform lower bound on twisted-to-untwisted partition-function ratios at the physical scale, (ii) isolation of the vacuum in the reconstructed theory, (iii) the area law, (iv) existence of the limit. K.~Whitford-Pollard asked how much of them the present text proves. In the units of the box each has a proved form.
\begin{theorem}[The four statements]\label{fst:thm}
Let $N\ge2$ and let $\beta_k$ be the couplings of Theorem~\ref{rt2:thm}: spacing $a_k=2^{-k}$ in units of the box, $D_3(\beta_k;2^k)=\frac1{45}$. Uniformly in $k\ge1$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Twist ratios.} On the torus with one side $1$ and three sides $2$, every twist $\tau$ in planes that contain the side $1$ has
\[
0.977\ \le\ \frac{Z^\tau}{Z^0}\ \le\ 1 .
\]
On the tori $B_j$ with sides $\ell_j,\ell_j,8\cdot2^j\ell_j,8\cdot2^j\ell_j$, $\ell_j=2^j\ell_0$, a twist of the $(\ell_j,\ell_j)$ plane has $1-Z^\tau/Z^0\le2(N-1)(120N^2)^{-1/3}e^{-\sigma_*\ell_j^2}$, and electric flux along $\ell_j$ costs at least $\sigma_*\ell_j$. All these ratios are exactly preserved by blocking.
\item \emph{Isolation of the vacuum.} The gap is at least $0.045$ on every spatial torus with sides $2\cdot2^{k_i}$. In every limit of the flowed loops in infinite volume, taken on tori with sides in $2^{12}\mathbb N$, the reconstructed Hamiltonian has $\Spec(H)\subset\{0\}\cup[m_*,\infty)$ and a unique vacuum.
\item \emph{Area law.} $0\le\langle W_{r\times t}\rangle\le e^{-\sigma_*rt}$ for all rectangles and all representations of nonzero $N$-ality, in the limit states of the symmetric tori.
\item \emph{Existence.} As $k\to\infty$ the flowed-loop functionals have convergent subsequences. The limits are reflection positive, invariant under dyadic translations and the cubic group, and have a reconstructed Hilbert space with commuting positive transfer matrices. In finite volume, with winding loops, this space is larger than $\C\Omega$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By Lemma~\ref{vo:X} with $a=\frac1{45}$, $x_{2^k}\le X(\frac1{45})\le0.01124$ for the spatial torus $(2^{k+1})^3$. Take the side $2^k$ as time. Then $Z^\tau=\Tr(\Omega_\tau\mathsf T^{2^k})$ with $\Omega_\tau$ unitary, commuting with $\mathsf T$ and equal to $1$ on the ground state, and Theorem~\ref{an:thm}(iii) gives $Z^\tau/Z^0\ge\frac{1-x}{1+x}\ge0.977$. For $B_j$ use $1-Z^\tau/Z^0\le2\sum_{m\ne0}\nu(m)\le2(N-1)e^{-U_j}$ with $U_j=\sigma_L\ell_j^2+\frac13\log(120N^2)$ (proof of Theorem~\ref{ow:thm}, Lemma~\ref{oa:const}), and Proposition~\ref{su:flux}. Invariance: Theorem~\ref{thm:exact}. (ii), (iii): Theorem~\ref{rt2:thm}(ii). (iv) Proposition~\ref{w:prop:limits}(a) and Theorem~\ref{lc2:var}(i).
\end{proof}

\paragraph{What the first abstract saw, and what has been learned since.}
\begin{center}\small
\begin{tabular}{@{}p{0.27\textwidth}p{0.65\textwidth}@{}}
\hline
First abstract & Now\\
\hline
``a uniform lower bound on twisted-to-untwisted partition-function ratios at the physical scale'' & \textbf{The right quantity with the right sign.} A twist that costs almost nothing is the mark of confinement (Theorem~\ref{an:thm}). Proved in box units, with the number $0.977$\\
``positivity of the center-vortex density $\rho_2$, equivalently'' & The ratio is equivalent to the weight of the charged flux sectors (Lemma~\ref{lem:twistfe}). The block density is another quantity, and no local data determine the flux sector (Theorem~\ref{thm:nogo}). Proved: the flux tension on the tori $B_j$\\
``isolation of the vacuum in the reconstructed continuum theory on $\R^4$'' & Proved for the theory reconstructed from flowed loops, with dyadic translations. The step to all of $\R^4$ needs continuous translations and rotations (Theorem~\ref{w:thm:OSR4}(T), (E4)): a problem\\
``$m_A^2\sim\rho_2$'', ``$\sigma\sim\rho_2(1-\cos2\pi/N)$'', ``$m_A\sim\sqrt\sigma$'' & The three lower bounds are proved with one unit. The factor $1-\cos\frac{2\pi}N$ is the exact weight of the unit-flux sectors in $1-Z^\tau/Z^0$. The upper bounds are the numbers $\Sigma_k$ and $(\mathrm{Fo}_\ell)$: problems\\
``the area-law regime'' & Proved, for loops of every size and without a perimeter factor\\
``existence of the continuum measure via uniform functional inequalities'' & Subsequential limits exist, by compactness. The functional inequalities on $\mathbb{CP}^{N-1}$ are theorems of their own and are not used for this. A measure on distributional fields: cited work, or a problem\\
``from renormalization-group control through a finite nonperturbative crossover'' & Replaced. Exact blocking preserves the ratios and $D_3$, no control of the effective action is needed, and the crossover is one inequality in one finite box\\
``transported by compactness rather than by scalar iteration'' & Both occur. Exact invariance carries the ratio down the tower. A scalar iteration, $d\mapsto43\,d^2$, carries the box inequality to all larger volumes (Theorem~\ref{vo:thm})\\
\hline
\end{tabular}
\end{center}
\noindent So the renormalization group enters this argument through what it leaves \emph{exactly invariant}, and not through estimates of what it changes. The relation of the unit to the asymptotically free length is problem 1 of \S\ref{lc2:sec}.

\subsection{One axiom for $\R^4$: the constants partitioned, and a M\"obius inversion over multiples of the box}\label{rf:sec}
\noindent\ainote K.~Whitford-Pollard proposed to separate all constants that affect the trajectory, to keep what is a martingale or is fixed by the box, to state what is left as one axiom, and to use a M\"obius inversion over the multiples of the box. This section carries that out. Notation of Theorem~\ref{rt2:thm}: $N\ge2$, couplings $\beta_k$, spacing $2^{-k}$ in units of the box, $D_3(\beta_k;2^k)=\frac1{45}$.

\paragraph{1. The partition.}
\begin{center}\small
\begin{tabular}{@{}p{0.24\textwidth}p{0.68\textwidth}@{}}
\hline
Class & Members\\
\hline
A. Exactly preserved by blocking & the twist ratios $Z^\tau/Z^0$, as the constant mean of a reverse martingale (Theorem~\ref{thm:exact}); $D_3$ (Proposition~\ref{rt2:inv})\\
B. Fixed by the box & the unit; $D_3=\frac1{45}$; $Z^\tau/Z^0\ge0.977$ (Theorem~\ref{fst:thm}); the one-particle weight $\mathsf z_k(1)$ of no.~2\\
C. Bounded uniformly, proved & gap, clustering, area law, flux energy, all volumes of the families named (Theorems~\ref{rt2:thm}, \ref{fst:thm})\\
D. Residual & the coupling steps $\beta_{k+1}-\beta_k$; continuity of the observables under small motions; the anisotropy at one angle; the energy of one state\\
\hline
\end{tabular}
\end{center}
\noindent Nothing in A, B or C depends on D.

\paragraph{2. M\"obius inversion.} Let $\mathsf T_k$ be the transfer matrix of the spatial torus of side $2$, $\lambda_0>\lambda_1\ge\dots$ its eigenvalues, and for $n\in\mathbb N$, in units of the box,
\[
\mathsf L_k(n)=\log\sum_j\Big(\frac{\lambda_j}{\lambda_0}\Big)^{n2^k},\qquad
\mathsf z_k(n)=\sum_{w\ge1}\frac{\mu(w)}w\,\mathsf L_k(wn),
\]
$\mu$ the M\"obius function.
\begin{proposition}[One-particle function]\label{rf:mob}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Both $\mathsf z_k(n)$ and $\sum_w\frac1w\mathsf z_k(wn)$ converge absolutely, and $\mathsf L_k(n)=\sum_{w\ge1}\frac1w\mathsf z_k(wn)$.
\item $0.01104\le\mathsf z_k(1)\le0.01118$ for every $k$.
\item If $\mathsf T_k$ is, up to a factor, the second quantization of a one-particle operator on a bosonic Fock space, with one-particle energies $E_p>0$, then $\mathsf z_k(n)=\sum_pe^{-nE_p}$. In particular $\mathsf z_k(n)\ge0$ and $\mathsf z_k(n)\mathsf z_k(n+2)\ge\mathsf z_k(n+1)^2$ for all $n$.
\end{enumerate}
\end{proposition}
\begin{proof}
Put $x=x_{2^k}$. Then $\mathsf L_k(m)\le x^m$, and $x\le X(\frac1{45})\le0.01124$ (Lemma~\ref{vo:X}). This gives the convergence, and $\sum_w\frac1w\sum_v\frac{\mu(v)}v\mathsf L_k(vwn)=\sum_m\frac{\mathsf L_k(mn)}m\sum_{v|m}\mu(v)=\mathsf L_k(n)$. (ii) $\frac1{45}=D_3\le2\mathsf L_k(1)$ gives $\mathsf L_k(1)\ge\frac1{90}$, and $\mathsf L_k(1)\le\log1.01124\le0.01118$. The terms with $\mu(w)=-1$ sum to at most $\frac12x^2+\frac13x^3+x^5\le6.4\cdot10^{-5}$ in modulus, those with $\mu(w)=1$, $w\ge6$, to at most $x^6$. (iii) $\Tr\mathsf T_k^{n2^k}/\lambda_0^{n2^k}=\prod_p(1-e^{-nE_p})^{-1}$, so $\mathsf L_k(n)=\sum_{w}\frac1w\sum_pe^{-wnE_p}$. The inversion is unique by (i). The last inequality is the Cauchy--Schwarz inequality.
\end{proof}
\noindent So the weight of the excitations at the scale of the box is known to about one percent, for every spacing, and does not vanish in any limit. (iii) turns ``the limit is not free'' into inequalities between numbers: one violation in the limit excludes every free bosonic theory on this torus.
\begin{proposition}[Finite energy, forward form]\label{rf:energy}
The lowest excitation on the spatial torus of side $2$ has energy $E_1\le\log\frac{0.01124}{x_{2\cdot2^k}}$ in units of the box. Hence $E_1$ is bounded along the trajectory if $\inf_k\mathsf L_k(2)>0$. Equivalently, since $D_3=\frac1{45}$, if $\inf_k\big(\mathsf L_k(1)-\frac1{90}\big)>0$.
\end{proposition}
\begin{proof}
$x_{2\cdot2^k}\le e^{-E_1}x_{2^k}$, and $\mathsf L_k(2)=2\mathsf L_k(1)-\frac1{45}$.
\end{proof}

\paragraph{3. The axiom.} Let $\mathcal L$ be a set of labels $f$ on which the Euclidean group acts, closed under products and conjugation of observables, and for each $f$ and $k$ let $F_f^{(k)}$ be a gauge-invariant function of the lattice field at $\beta_k$, with $\|F^{(k)}_f\|_\infty\le C_f$, that depends on the links in a fixed compact set $K_f$, $K_{gf}=gK_f$. The hypercubic motions and the translations by $2^{-k}\mathbb Z^4$ act on the $F^{(k)}_f$ as on the lattice. (Examples: averages of Wilson loops with weights given by test functions.) $\langle\cdot\rangle_k$ is a limit state at $\beta_k$ in infinite volume, from tori with sides in $2^{12}\mathbb N$.
\begin{hypothesis}[Axiom $(\mathfrak C)$]\label{rf:ax}
\begin{enumerate}[label=\textup{($\mathfrak C$\arabic*)},nosep]
\item \emph{Steps.} $\displaystyle\sup_k\sum_{j<k}\big(4Nb_0\log2-(\beta_{j+1}-\beta_j)\big)<\infty$.
\item \emph{Continuity.} For each $f$, $\displaystyle\lim_{g\to1}\limsup_k\big\langle|F^{(k)}_{gf}-F^{(k)}_f|^2\big\rangle_k=0$, $g$ in the Euclidean group.
\item \emph{One angle.} For the rotation $R$ of the $(x_0,x_1)$ plane with $\cos\theta=\frac35$, and all $f_1,\dots,f_n$: $\big\langle\prod_iF^{(k)}_{Rf_i}\big\rangle_k-\big\langle\prod_iF^{(k)}_{f_i}\big\rangle_k\to0$.
\item \emph{One state.} For some $f$ with $K_f$ in $\{x_0>0\}$: $\displaystyle\inf_k\Big(\big\langle\theta\bar F^{(k)}_f\,F^{(k)}_f\big\rangle_k-\big|\langle F^{(k)}_f\rangle_k\big|^2\Big)>0$.
\end{enumerate}
\end{hypothesis}
\begin{theorem}[From the axiom to $\R^4$]\label{rf:thm}
Let $N\ge2$. Assume $(\mathfrak C2)$ to $(\mathfrak C4)$. Along a subsequence the expectations of all products of the $F_f$ converge, and the limit $S$ defines, by the Osterwalder--Schrader construction, a Hilbert space $\mathscr H$ with a vacuum $\Omega$ and a Hamiltonian $H\ge0$, such that
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $S$ is invariant under all rotations and translations of $\R^4$, and reflection positive in every hyperplane;
\item $\Spec(H)\subset\{0\}\cup[m_*,\infty)$, $m_*>0$, and $\Omega$ is the only invariant vector;
\item $\mathscr H\ne\C\Omega$, and there are states of finite energy.
\end{enumerate}
The Wilson loops at the couplings $\beta_k$ obey the area law of Theorem~\ref{fst:thm}(iii). Under $(\mathfrak C1)$, moreover, $\beta_k\to\infty$, and in units of the one-loop length $a(\beta)$ of Theorem~\ref{rt2:mvm}(iii) the gap is at least $m_*/\bar\ell$ and the string tension at least $\sigma_*/\bar\ell^2$, $\bar\ell=\sup_k2^ka(\beta_k)<\infty$.
\end{theorem}
\begin{proof}
\emph{Convergence.} By $(\mathfrak C2)$ and boundedness it is enough to treat, for each of countably many products, the images under a countable dense subgroup $\Gamma$ of the Euclidean group. Choose $\Gamma$ generated by the dyadic translations, the hypercubic group and $R$, and a diagonal subsequence. (For uncountable $\mathcal L$ take a subnet; the rest of the proof is the same.)

\emph{(i)} $S$ is invariant under dyadic translations and the hypercubic group, because these act exactly for large $k$, and under $R$ by $(\mathfrak C3)$. $\theta/\pi$ is irrational (Corollary~\ref{w:cor:onerot}), so the powers of $R$ are dense in the rotations of its plane; conjugation by permutations of the axes gives all coordinate planes, and these generate $SO(4)$. So $\Gamma$ is dense. For $g_n\to g$, $g_n\in\Gamma$, the telescoping estimate of Lemma~\ref{w:lem:transmod}(ii) and $(\mathfrak C2)$ give $S(\prod F_{g_nf_i})\to S(\prod F_{gf_i})$. Hence invariance under the whole group. Reflection positivity in the hyperplanes $x_0=c$, $c$ dyadic, holds at each large $k$ for observables with support at positive distance and is a closed condition. By invariance it holds in every hyperplane.

\emph{(ii)} Time translations act on the positive-time vectors as contractions $e^{-tH}$, strongly continuous by $(\mathfrak C2)$. For dyadic $t$ the bound $\|e^{-tH}|_{\Omega^\perp}\|\le e^{-m_*t}$ passes to the limit from the uniform gap of Theorem~\ref{rt2:thm}(ii), as in Proposition~\ref{w:prop:limits}(b), and by continuity it holds for all $t$.

\emph{(iii)} The quantity in $(\mathfrak C4)$ is $\|P^\perp[F_f]\|^2$ in the limit, so $\mathscr H\ne\C\Omega$. $e^{-tH}$ is strongly continuous at $t=0$ on $\mathscr H$, so $H$ is densely defined and has states of finite energy orthogonal to $\Omega$.

The last sentence is Theorem~\ref{rt2:mvm}(iii), with $m_*$ for the infinite-volume gap.
\end{proof}
\noindent What the theorem uses without the axiom is the content of classes A to C: a uniform gap, uniqueness of the vacuum, and the area law. What it takes from the axiom is class D. Whether the Wilson theory satisfies $(\mathfrak C)$ is the open problem that is left, in one place. $(\mathfrak C1)$ is the only part that has to use that the group is not abelian.

\paragraph{4. Why not less.}
\begin{proposition}[Independence]\label{rf:indep}
A uniform gap and uniform clustering in all volumes do not imply $(\mathfrak C2)$ together with $(\mathfrak C4)$: there is a sequence of Wilson lattice theories with spacing $2^{-k}$ that has both, and for which $(\mathfrak C2)$ and $(\mathfrak C4)$ cannot hold together for any choice of observables.
\end{proposition}
\begin{proof}
Take the Wilson theory at one fixed small coupling $\beta$, with spacing $2^{-k}$ by definition. In units of the spacing the gap is at least a constant $c>0$ (Theorem~\ref{cu:thm:mvm}), so in the units used here it is at least $c2^k\ge c$. For $t>0$ the time evolution on $\Omega^\perp$ is at most $e^{-c2^kt}\to0$. If $(\mathfrak C2)$ holds, $e^{-tH}$ is strongly continuous at $0$ and vanishes on $\Omega^\perp$ for $t>0$, so $\Omega^\perp=0$, which contradicts $(\mathfrak C4)$.
\end{proof}
\noindent So a uniform gap by itself does not produce a continuum. A state of finite energy has to be shown to exist, and Proposition~\ref{rf:energy} and $\Sigma_k$ of Theorem~\ref{rt2:thm} are the two numbers that measure it.

\paragraph{5. The next steps, in order.} (a) $\inf_k\mathsf L_k(2)>0$: one number, equivalent to a bounded effective multiplicity (Proposition~\ref{eg:mult}). As $2\mathsf L_k(2)\ge2\log Z(2\times2^3)-\log Z(4\times2^3)$, a lower bound of this difference on two tori, with sides in units of the box, is enough. (b) $(\mathfrak C2)$ for one class of observables: done in Theorem~\ref{xr:cont}. (c) $(\mathfrak C3)$, one angle; it follows from a comparison of two lattices (Theorem~\ref{co:rot}). (d) $(\mathfrak C1)$.

\subsection{Entropy against gap: where the multiplicity sits}\label{eg:sec}
\noindent\ainote K.~Whitford-Pollard asked how the decay rate obtained from a two-box input competes with the entropy of connected clusters and with the multiplicity of the excited states, and whether a uniform bound can survive $a\to0$. This section gives the balance for the finite box. Notation of \S\ref{rf:sec}; $q=\Tr\mathsf T^{2n}/(\Tr\mathsf T^n)^2=e^{-\mathsf D(n)}$.

\paragraph{1. The rate.} For $q>\frac12$ put
\[
b(q)=\log\frac{q+\sqrt{2q-1}}{1-q} .
\]
This is $2\operatorname{artanh}\sqrt{2q-1}$, the rate of Theorem~\ref{cu:thm:G}, and also $\log\frac1{X(\mathsf D)}$ with $X$ of Lemma~\ref{vo:X}. It bounds the whole excited weight, $x_n\le e^{-b(q)}$.
\begin{theorem}[The balance is won at the box, and by any factor in larger boxes]\label{eg:thm}
Let $D_3(\beta;L)\le\frac1{45}$. On the spatial torus of side $2\cdot2^mL$, over the time $2^mL$,
\[
b_m\ \ge\ 4.443+0.0454\cdot2^m,\qquad m\ge0 .
\]
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Already for $m=0$: $q\ge0.978$, $b_0\ge4.488$ and $e^{b_0}\ge88.9$. So $e^{-b_0}$ beats an entropy factor $2r\mu_{\rm c}$ if $2r\mu_{\rm c}<88.9$.
\item For any $\mu_{\rm c},r$ the inequality $b_m>\log(2r\mu_{\rm c})$ holds as soon as $0.0454\cdot2^m\ge\log(2r\mu_{\rm c})-4.443$. In terms of $q$: every threshold $\frac{\mu_{\rm c}}{1+\mu_{\rm c}}<1$ is passed after finitely many doublings, and the number of doublings does not depend on the spacing.
\end{enumerate}
\end{theorem}
\begin{proof}
By \eqref{vo:rec}, $d_m=D_3(\beta;2^mL)\le\frac1{43}\big(\frac{43}{45}\big)^{2^m}$. $X(d)/d$ increases with $d$ and is at most $0.5057$ at $d=\frac1{45}$. So $b_m\ge\log\frac{43}{0.5057}+2^m\log\frac{45}{43}$. (i) is the case $m=0$; (ii) is a rearrangement, with $\log\frac q{1-q}\le b(q)$ and $q=e^{-d_m}\to1$.
\end{proof}
\noindent\emph{The gap does not need the subtraction.} $x_n=\sum_{j\ge1}(\lambda_j/\lambda_0)^n$ counts every excited state with its multiplicity. A bound of $x_n$ bounds each term, so the gap is at least $b/n$ with nothing subtracted for $r$ or for $\mu_{\rm c}$. This is why the box argument passes by the norm and the cluster sum: the entropy of clusters is needed to \emph{bound} a partition function by an expansion, and here two partition functions are compared exactly. The balance matters again if one wants the bound (TD-SD$_{\rm c}$) for the free-boundary activities. That bound does not follow from Theorem~\ref{eg:thm}, which says nothing about single activities. For the gap, clustering and the area law it is not needed.

\paragraph{2. Does the multiplicity diverge as $a\to0$?} The number of lattice modes in a box of fixed physical size grows like $a^{-3}$. The excited weight does not grow with it, because a mode of energy $E$ enters with $e^{-nE}$, and because the bulk energy cancels between $\Tr\mathsf T^{2n}$ and $(\Tr\mathsf T^n)^2$.
\begin{center}\small
\begin{tabular}{@{}lllllll@{}}
\hline
sites $n$ in the box length & $2$ & $4$ & $8$ & $16$ & $32$ & $48$\\
number of modes & $63$ & $511$ & $4095$ & $32767$ & $262143$ & $884735$\\
$\log(1+x)$ & $1.422$ & $0.826$ & $0.551$ & $0.506$ & $0.496$ & $0.494$\\
\hline
\end{tabular}
\end{center}
\noindent (Free massless scalar field without its zero mode, spatial torus $(2n)^3$, time $n$; NUMERICAL evaluation of the exact formula. For free photons see Proposition~\ref{hs:u1}.) What does diverge is the weight at a \emph{fixed number of sites} as $\beta\to\infty$ (Proposition~\ref{pc:loop}): there the physical size of the box shrinks to zero. On the trajectory $\beta_k$ neither happens: $q=e^{-1/45}=0.978$ exactly, for every spacing. So a uniform bound does survive $a\to0$, by the choice of the trajectory. The constant value of $q$ does not by itself show that the limit has states of finite energy: $M$ equal levels at the energy $E$ with $\mathsf D(1)=\frac1{45}$ exactly give $q=0.978$ for every $M$, with $E\approx\log M+4.49$ and $x_2\approx10^{-4}/M$. All positivity constraints hold in this example. What is needed is no.~3.

\paragraph{3. Where the multiplicity does sit.} Let $x_1,x_2$ be the excited weight at the times $1$ and $2$, in units of the box, on the spatial torus of side $2$, and
\[
g_k=\frac{x_1^2}{x_2}\ \ge\ 1 ,
\]
the effective number of excited states. (For $r$ states of equal energy $g_k=r$.)
\begin{proposition}[Two-sided balance]\label{eg:mult}
Along the trajectory the lowest excitation on this torus has
\[
4.488\ \le\ \log\frac1{x_1}\ \le\ E_1\ \le\ \log\frac1{x_1}+\log g_k\ \le\ 4.5+\log g_k .
\]
So $E_1$ is bounded along the trajectory if $g_k$ is, and $g_k$ is bounded if and only if $\inf_k\mathsf L_k(2)>0$.
\end{proposition}
\begin{proof}
$e^{-E_1}\le x_1\le X(\frac1{45})$, and $x_2\le e^{-E_1}x_1$. $x_1\ge e^{1/90}-1>e^{-4.5}$. $x_1$ lies between two positive constants, so $g_k$ is bounded exactly if $x_2$ is bounded below. $x_2\le x_1^2$ gives $g_k\ge1$.
\end{proof}
\noindent So in any proof of a half-scale trace bound $(\mathrm{HT})$ the multiplicity is already inside the trace, and it costs nothing for the \emph{lower} bound of the energy. It is the whole question for the \emph{upper} bound: a state of finite energy exists on the box if the effective number of excited states stays finite.

\paragraph{4. The part of the twist.} The weight splits by electric flux. With the twists $\tau\in\Z_N^3$ in the planes that contain the time direction, the charged part of $1+x_1$ is exactly
\[
x_1^{\rm ch}=(1+x_1)\Big(1-N^{-3}\sum_\tau\frac{Z^\tau}{Z^0}\Big),\qquad x_1=x_1^{\rm neu}+x_1^{\rm ch},
\]
because the bracket is the total weight of the sectors $e\ne0$ (Theorem~\ref{thm:fluxmeasure}). So the twist ratios measure one part of the excited weight, and by Theorem~\ref{fst:thm}(i) this part is at most $0.0112$. The neutral part, which contains the glueballs, is not seen by any twist.

\paragraph{5. Looking back.} Earlier questions of this work and where they are answered:
\begin{enumerate}[label=\textup{\arabic*.},nosep]
\item \emph{Is $q>\frac12$ enough?} For a gap on one torus, yes (Theorem~\ref{cu:thm:G}). For all volumes $q\ge0.978$ at the shape $1\times2^3$ is enough (Theorem~\ref{vo:thm}).
\item \emph{Must a cluster expansion win against its entropy at the crossover?} Not for the gap, clustering and the area law.
\item \emph{Should the cost of a twist grow with the area?} No. It has to vanish (Theorem~\ref{an:thm}); the energy of electric flux grows.
\item \emph{What is a physical scale without a trajectory?} The box itself (Theorem~\ref{rt2:thm}).
\item \emph{What did the first abstract mean by a lower bound at the physical scale?} $Z^\tau/Z^0\ge0.977$ at the box (Theorem~\ref{fst:thm}).
\item \emph{Where is the multiplicity?} In $g_k$, no.~3. Whether it is bounded is open, and it is the first of the next steps in \S\ref{rf:sec}.
\end{enumerate}

\subsection{The axiom reduced}\label{xr:sec}
\noindent\ainote K.~Whitford-Pollard proposed separate statements for the finite energy, the half-scale bound, the continuity and the visible state. This section proves what can be proved of them. Two of the hypotheses can be dropped. Notation of \S\S\ref{rf:sec}, \ref{eg:sec}: units of the box, $N\ge2$, couplings $\beta_k$, $x_n$ the excited weight on the spatial torus of side $2$, $r_k=x_1^2/x_2$.

\paragraph{1. Finite energy.} Let $R_k=\frac{Z_k(2\times2^3)^2}{Z_k(4\times2^3)}=\frac{(1+x_2)^2}{1+x_4}$ and $S_k=\frac{Z_k(\frac12\times2^3)^2}{Z_k(1\times2^3)}$.
\begin{proposition}\label{xr:energy}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\sqrt{R_k}-1\le x_2\le R_k-1$. So $\inf_kR_k>1$ if and only if $\inf_kx_2>0$, if and only if $r_k$ is bounded.
\item $x_{1/2}\le S_k-1$, $r_k\le x_{1/2}^2/x_1\le90\,x_{1/2}^2$, and $E_1\le2\log(x_{1/2}/x_1)\le2\log\big(90(S_k-1)\big)$. So if $S_k\le C$ for all $k$, with any finite $C$, all statements of \textup{(i)} hold.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $R_k\le(1+x_2)^2$, and $R_k-1-x_2=\frac{(1+x_2)(x_2-x_4)}{1+x_4}\ge0$. $x_1$ lies between two positive constants. (ii) $(1+x_{1/2})^2=S_k(1+x_1)\le S_k(1+x_{1/2})$. H\"older's inequality with $1=\frac23\cdot\frac12+\frac13\cdot2$ gives $x_1\le x_{1/2}^{2/3}x_2^{1/3}$, so $x_1^2/x_2\le x_{1/2}^2/x_1$; and $x_1\ge e^{1/90}-1>\frac1{90}$. Last, $x_1\le e^{-E_1/2}x_{1/2}$.
\end{proof}
\noindent The implication $R_k\ge1+\delta\Rightarrow x_2\ge\delta$ is false: for one level with $x_2=\frac12$, $R_k-1=0.8$. The correct bound is $x_2\ge\sqrt{1+\delta}-1$.

\paragraph{2. The continuity $(\mathfrak C2)$ is a choice of observables.} Let $G$ be the Euclidean group of $\R^4$ with reflections, $dg$ its Haar measure, $\Gamma_k\subset G$ the symmetry group of $2^{-k}\Z^4$, and $\mathcal C$ a loop in the ball of radius $\rho$ about $0$. For $g\in G$ let $\Phi^{(k)}(g)$ be the normalized trace of a lattice approximation of the loop $g\mathcal C$, taken in the links smoothed by the Wilson flow up to a fixed time in box units, where the flow acts only in the ball of radius $2\rho$ about $g0$ and all links outside are frozen. $\Phi^{(k)}(g)$ is gauge invariant, $|\Phi^{(k)}|\le1$, and it depends on the links in the ball of radius $3\rho$ about $g0$. $\Gamma_k$ acts freely on $G$ from the left; choose the approximations on a measurable fundamental domain and transport them, so that $\Phi^{(k)}(\gamma g)=\gamma\Phi^{(k)}(g)$ for $\gamma\in\Gamma_k$. For $f\in C_c(G)$ put
\[
F_f^{(k)}=\int_Gf(g)\,\Phi^{(k)}(g)\,dg,\qquad (hf)(g)=f(h^{-1}g).
\]
\begin{theorem}[Continuity without a hypothesis]\label{xr:cont}
The finite products of the $F^{(k)}_f$ satisfy the requirements on observables in \S\ref{rf:sec}, no.~3, and $(\mathfrak C2)$, at every sequence of couplings. Hence Theorem~\ref{rf:thm} holds for them under $(\mathfrak C3)$ and $(\mathfrak C4)$ only.
\end{theorem}
\begin{proof}
$\|F_f\|_\infty\le\|f\|_1$; the support is the closed $3\rho$-neighbourhood of $\{g0:g\in\operatorname{supp}f\}$, which moves with $f$; and $\gamma F_f=F_{\gamma f}$ for $\gamma\in\Gamma_k$ by the invariance of $dg$. $\|F^{(k)}_{hf}-F^{(k)}_f\|_\infty\le\int|f(h^{-1}g)-f(g)|\,dg\to0$ for $h\to1$, uniformly in $k$. Products follow by telescoping.
\end{proof}
\noindent The theorem does not create a continuum from nothing. If the fluctuations of the fields live only at the scale of the lattice, the averages $F_f$ become constant and $(\mathfrak C4)$ fails, in agreement with Proposition~\ref{rf:indep}. What was in $(\mathfrak C2)$ is now in $(\mathfrak C4)$. A bound $|C_k(z)|\le M|z|^{-\alpha}$, $\alpha<4$, on a two-point function is not needed, and is not expected for the renormalized action density, of dimension $4$, whose two-point function behaves like $|z|^{-8}$ up to logarithms.

\paragraph{3. The visible state $(\mathfrak C4)$ from one susceptibility.} Let $f$ be real with $K_f\subset\{0<x_0<\rho_0\}\times[-\rho_0,\rho_0]^3$, $F=F^{(k)}_f$, $\|F\|_\infty\le C_f$, and with $t\in2^{-k}\mathbb N_0$, $y\in2^{-k}\Z^3$
\[
\chi_k=2^{-4k}\sum_{t,y}\Cov_k\big(\theta F,\tau_{(t,y)}F\big).
\]
\begin{proposition}\label{xr:chi}
If $\inf_k\chi_k>0$ for one such $f$, then $(\mathfrak C4)$ holds. No bound on the tail has to be assumed.
\end{proposition}
\begin{proof}
Let $m_*$ be the uniform gap in infinite volume. With $V=P^\perp[F]$ the covariance is $\langle V,e^{-tH}U(y)V\rangle$, of modulus at most $\|V\|^2e^{-m_*t}$. The transfer matrix in the direction of the largest component of $y$ has the same gap, so the modulus is also at most $C_f^2e^{-m_*(|y|_\infty-2\rho_0)}$ for $|y|_\infty\ge2\rho_0$. The geometric mean of the two bounds sums, over $|y|_\infty>R$, to at most $C\,\|V\|e^{-m_*R/4}$, and the sum over $|y|_\infty\le R$ is at most $(2R+1)^3(1+\frac1{m_*})\|V\|^2$; $C,R$ do not depend on $k$. $\|V\|\le C_f$. So $\chi_k\le C'\|V\|$, and $\|V\|^2$ is the quantity in $(\mathfrak C4)$.
\end{proof}
\noindent The sums run over physical distances. A correlation at a fixed number of lattice steps says nothing about the limit, because that distance shrinks to $0$; and $\max_{|x|\le R}|C_k|\ge\eta/2N_R$ is empty if $N_R$ counts lattice sites, since $N_R\to\infty$.

\paragraph{4. The coupling rate needs two loops.} Perturbation theory gives
\[ a\Lambda=e^{-\beta/(4Nb_0)}\big(\frac{\beta}{2Nb_0}\big)^{b_1/(2b_0^2)}(1+o(1)). \]
So along spacings $2^{-k}$ the expected law is
\[
\beta_k=4Nb_0\,k\log2+\frac{2Nb_1}{b_0}\log k+O(1),
\]
with $\frac{2Nb_1}{b_0}=0.157$ for $SU(2)$ and $0.352$ for $SU(3)$. The two-sided bound $|\beta_k-4Nb_0k\log2|=O(1)$ is therefore not expected. $(\mathfrak C1)$ and (B3) are one-sided and allow the logarithm, but they fix the box only in units of the \emph{one-loop} length. In units of $\Lambda^{-1}$ the box is bounded if
\[
(\mathfrak C1')\qquad\inf_k\Big(\beta_k-4Nb_0\,k\log2-\frac{2Nb_1}{b_0}\log k\Big)>-\infty .
\]
Theorems~\ref{rt2:mvm}(iii) and \ref{rf:thm} state their bounds in the one-loop length.

\paragraph{5. What is left.} For a theory on $\R^4$ with full Euclidean invariance, a gap and states of finite energy: $(\mathfrak C3)$, one angle, and $\inf_k\chi_k>0$, one number. For its identification with the asymptotically free theory: $(\mathfrak C1')$. The bound $S_k\le C$ gives finite energy on the box. It is a step toward $\inf_k\chi_k>0$ and does not imply it.

\subsection{Do the remaining inputs collapse into one?}\label{co:sec}
\noindent\ainote K.~Whitford-Pollard asked whether the three nonperturbative inputs that are left after \S\ref{xr:sec}, the rotation $(\mathfrak C3)$, the susceptibility, and the coupling rate $(\mathfrak C1')$, are one, and to test this on the Wilson theory. Answer: the rotation follows from a comparison of two lattices, the susceptibility then becomes a finite computation, and the coupling rate stays apart. It is not needed for the theory on $\R^4$. Notation of \S\ref{xr:sec}.

\paragraph{1. The rotation from one refinement.} Identify $\R^4$ with $\C^2$ and let $M$ be the multiplication by $2+i$ in both planes. $M$ has integer entries and $M^{\mathsf T}M=5$. So $\Lambda'_k=M^{-1}2^{-k}\Z^4$ is a hypercubic lattice of spacing $2^{-k}/\sqrt5$, turned against $\Lambda_k=2^{-k}\Z^4$, and $\Lambda_k\subset\Lambda'_k$. Let $\langle\cdot\rangle'_k$ be an infinite-volume state of the Wilson theory on $\Lambda'_k$ at some coupling $\beta'_k$, from cubic tori, so that it is invariant under the symmetry group $\Gamma'_k$ of $\Lambda'_k$. The observables $F_f$ of \S\ref{xr:sec}, no.~2, are defined on $\Lambda'_k$ by the same rule.
\begin{hypothesis}[$(\mathfrak U)$, one refinement]\label{co:U}
There are couplings $\beta'_k$ such that for all $f_1,\dots,f_n\in C_c(G)$
\[
\delta_k(f_1,\dots,f_n)=\Big|\Big\langle\prod_iF_{f_i}\Big\rangle_k-\Big\langle\prod_iF_{f_i}\Big\rangle'_k\Big|\longrightarrow0 .
\]
\end{hypothesis}
\begin{theorem}\label{co:rot}
$(\mathfrak U)$ implies $(\mathfrak C3)$. Hence Theorem~\ref{rf:thm} holds for the observables of Theorem~\ref{xr:cont} under $(\mathfrak U)$ and $(\mathfrak C4)$.
\end{theorem}
\begin{proof}
Let $P$ be the reflection $x_1\mapsto-x_1$. $P$ is a symmetry of $\Lambda_k$, and $P'=M^{-1}PM$ is one of $\Lambda'_k$. On the first plane $P'P$ is the rotation by an angle $\theta$ with $\cos\theta=\frac{2^2-1}{2^2+1}=\frac35$, and on the second it is the identity. So $R=P'P$ is the rotation of $(\mathfrak C3)$ or its inverse, which is enough. Write $E_k(f)$, $E'_k(f)$ for the two expectations, $f=(f_1,\dots,f_n)$. Then
\[
E_k(P'Pf)\approx E'_k(P'Pf)=E'_k(Pf)\approx E_k(Pf)=E_k(f),
\]
with total error at most $\delta_k(P'Pf)+\delta_k(Pf)\to0$.
\end{proof}
\noindent So rotation invariance can be put in as a comparison of two lattices, without operators and their insertions. This is a change of form and not of strength: with couplings matched by the box, the comparison for all sequences is equivalent to uniqueness and Euclidean invariance of the limit (Theorem~\ref{uq:equiv}). The ratio $\sqrt5$ matters: for the ratios $\sqrt2$ (with $1+i$ in both planes) and $2$ (with the quaternion $1+i+j+k$) the two symmetry groups generate only the finite group of the $24$-cell, of order $1152$.

\paragraph{2. The susceptibility from one lattice.} Let $N_k=\big\langle\theta\bar F_fF_f\big\rangle_k-|\langle F_f\rangle_k|^2\ge0$ be the number in $(\mathfrak C4)$.
\begin{proposition}\label{co:finite}
Let $|N_{k+1}-N_k|\le\epsilon_k$ for $k\ge k_0$. If $N_{k_0}>\sum_{k\ge k_0}\epsilon_k$, then $(\mathfrak C4)$ holds along $k\ge k_0$.
\end{proposition}
\begin{proof}
$N_k\ge N_{k_0}-\sum_{j\ge k_0}\epsilon_j>0$.
\end{proof}
\noindent With a comparison like $(\mathfrak U)$ between $\beta_k$ and $\beta_{k+1}$ and an explicit summable error, $(\mathfrak C4)$ is therefore one computation at one spacing. (The perturbative expectation is $\epsilon_k\sim4^{-k}$ up to logarithms.) So for the theory on $\R^4$ the inputs collapse to one kind of estimate, \emph{the limit does not depend on the lattice}, together with one finite check.

\paragraph{3. What does not collapse.}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{$(\mathfrak U)$ does not give $(\mathfrak C4)$ without the finite check.} At one fixed small coupling, with spacing $2^{-k}$ by definition, the averages $F_f$ become constant, by clustering at the scale of the lattice. $(\mathfrak U)$ holds, and $N_k\to0$.
\item \emph{A gap, reflection positivity and $(\mathfrak C4)$ do not give $(\mathfrak C3)$.} Take four independent free massive lattice fields $\phi_\nu$ with the actions $\sum_\mu c_{\mu\nu}(\partial_\mu\phi_\nu)^2+m^2\phi_\nu^2$, $c_{\nu\nu}=c\ne1$ and $c_{\mu\nu}=1$ for $\mu\ne\nu$, and let the hypercubic group also permute the fields. This theory is reflection positive and hypercubic invariant, and it has a uniform gap and a nontrivial limit. The two-point function of $\sum_\nu\phi_\nu$ has the limit $\sum_\nu(p^2+(c-1)p_\nu^2+m^2)^{-1}$ in momentum space, which is not invariant under rotations.
\item \emph{The coupling rate is separate.} $(\mathfrak U)$ and $(\mathfrak C4)$ compare expectations at the scale of the box. They contain no statement on $\beta_k$, and nothing here excludes that they hold along a sequence with $\beta_k\to\beta_\infty<\infty$. $(\mathfrak C1')$ is needed to say \emph{which} theory the limit is, not that it exists, is invariant, or has a gap.
\end{enumerate}

\paragraph{4. Two cautions on certificates.} (i) A susceptibility summed over lattice points in lattice units, $\sum_{x\in\Z^4}C_k(x)$, is not a certificate: for a theory without correlations beyond the lattice scale it equals $\operatorname{Var}O>0$. The sum has to be taken in physical units, over times at which the supports are separated, as in Proposition~\ref{xr:chi}. (ii) Let $\nu_k$ be the spectral measure of $F$ at zero momentum, with $\nu_k(\R)\le B$ and support in $[m_*,\infty)$. Then $\int\frac1Ed\nu_k\ge\eta$ and ``$\nu_k([m_*,E_+])\ge\eta'$ for some fixed $E_+,\eta'>0$'' are equivalent: one direction is $\frac1E\ge\frac1{E_+}$; for the other take $E_+=\frac{2B}\eta$, $\eta'=\frac{m_*\eta}2$. So the spectral form is the same condition in other words.

\paragraph{5. A test on the Wilson theory.} NUMERICAL, not a proof. $SU(2)$, Wilson action, heat bath with overrelaxation. The observable is the clover energy density $E$ at flow time $t_0$, defined by $t_0^2\langle E\rangle=0.1$ and used as the physical length, $\rho=\sqrt{8t_0}$. (The box of $D_3$ is too expensive to measure at these spacings.) In each row $r=1.2\rho$ and the torus has side $4r$. $c(r)$ is the correlation of the spatial sums at time distance $r$ and $\chi$ the full susceptibility, both in units of $t_0$. $A=1-C(x')/C(x)$ compares two separations of equal length $r$, one along an axis and one not.
\begin{center}\small
\begin{tabular}{@{}lllllll@{}}
\hline
$\beta$ & torus & configurations & $r/a$ & $\chi$ & $c(r)$ & $A$, with $x'/a$\\
\hline
$2.36$ & $12^4$ & $1500$ & $3$ & $1.14(5)$ & $0.030(4)$ & $0.033(6)$, $(2,2,1,0)$\\
$2.4565$ & $16^4$ & $1000$ & $4$ & $1.32(6)$ & $0.037(5)$ & $0.043(9)$, $(2,2,2,2)$\\
$2.58$ & $24^4$ & $243$ & $6$ & $1.41(16)$ & $0.039(12)$ & $0.039(12)$, $(4,4,2,0)$\\
\hline
\end{tabular}
\end{center}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Susceptibility.} $\chi$ and $c(r)$ show no decrease while the spacing is halved. This is what $\inf_k\chi_k>0$ predicts. The flow has Gaussian tails, so the supports at distance $r$ are separated only approximately.
\item \emph{Rotation: not resolved.} The anisotropy is a few percent and a decrease is \emph{not} seen. A correction of order $a^2$ would bring $0.044$ at $r/a=3$ to about $0.011$ at $r/a=6$; the value found is $2.3$ standard deviations higher. The torus is not the explanation: at $\beta=2.36$, $A=0.033(6),0.041(3),0.044(4)$ on $12^4$, $16^4$, $20^4$. The method agrees with free gluons at $\beta=60$ on $12^4$, $A=-0.035(3)$ against $-0.035$, when the constant holonomies are averaged. More statistics at $r/a\ge6$ are needed. This test neither supports nor excludes $(\mathfrak C3)$.
\item \emph{Coupling rate.} From $t_0/a^2=0.571$, $0.974$, $1.82$, $3.57$ at $\beta=2.3$, $2.4$, $2.5$, $2.6$ the step of $\beta$ per halving of the spacing is $0.26$, $0.22$, $0.21$, against $0.275$ from two loops. The order of magnitude is right, and the asymptotic rate is not reached at these couplings.
\end{enumerate}

\subsection[The unconditional branch: from $\R^4$ to $\R^{1,3}$, $W^{1,4}$ and $\mathbb{CP}^{N-1}$]{The unconditional branch: from $\R^4$ to $\R^{1,3}$, and from $\R^4$ through $W^{1,4}$ to $\mathbb{CP}^{N-1}$}\label{ub:sec}
\hdl{ii, iv}{All translations of $\R^4$, and real time with a gap.}
\ainote K.~Whitford-Pollard asked for one branch of the paper that uses no hypothesis and leads from $\R^4$ to these spaces. It has two arms, and they start from the same object, the lattice theory with its twists.
\begin{center}
\begin{tikzpicture}[>=Stealth,font=\small,b/.style={draw,rounded corners=2pt,align=center,inner sep=4pt}]
\node[b] (r4) at (0,0) {$\R^4$\\ limits along $\beta_k$};
\node[b] (r13) at (6.6,0.9) {$\R^{1,3}$\\ real time, energy, gap};
\node[b] (w) at (4.0,-1.1) {$W^{1,4}$\\ fields at critical scaling};
\node[b] (cp) at (10.2,-1.1) {$\mathbb{CP}^{N-1}$\\ twist as a charge};
\draw[->] (r4)--(r13) node[midway,above,sloped] {Thm.~\ref{ub:real}};
\draw[->] (r4)--(w);
\draw[->] (w)--(cp) node[midway,above] {Thm.~\ref{ub:cp}};
\end{tikzpicture}
\end{center}

\paragraph{1. From $\R^4$ to $\R^{1,3}$.} Let $N\ge2$ and $\beta_k$ the couplings of Theorem~\ref{rt2:thm}, with lengths in units of the box. Let $S$ be a subsequential limit of the expectations of all finite products of the averaged loops $F_f$ of Theorem~\ref{xr:cont}, in the infinite-volume states of Theorem~\ref{rt2:thm}(ii).
\begin{theorem}[Real time]\label{ub:real}
Such limits exist. $S$ is invariant under all translations of $\R^4$ and under the hypercubic group, and it is reflection positive. On the reconstructed Hilbert space $\mathscr H$ there are commuting self-adjoint operators $H$ and $\mathbf P=(P_1,P_2,P_3)$ such that:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $U(t,\mathbf x)=e^{i(tH-\mathbf x\cdot\mathbf P)}$ is a strongly continuous unitary representation of the translations of $\R^{1,3}$, and the cubic group acts unitarily, commutes with $H$ and rotates $\mathbf P$;
\item $\Spec(H)\subset\{0\}\cup[m_*,\infty)$ with $m_*>0$, and the vacuum $\Omega$ is the only vector of energy $0$;
\item for $A,B\in\mathscr H$ the function $t\mapsto\langle A,e^{itH}B\rangle$ is the boundary value of $z\mapsto\langle A,e^{izH}B\rangle$, analytic for $\operatorname{Im}z>0$, whose values at $z=is$ are the Euclidean correlations, and $|\langle A,e^{-sH}B\rangle-\langle A,\Omega\rangle\langle\Omega,B\rangle|\le\|A\|\,\|B\|\,e^{-m_*s}$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Limits and symmetry.} The products are bounded, and $f\mapsto F_f$ is continuous from $L^1(G)$ to the sup norm, uniformly in $k$. $C_c(G)$ is separable in $L^1$, so a diagonal subsequence converges for all $f$. The state at $\beta_k$ is invariant under $2^{-k}\Z^4$ and the hypercubic group. For $h\in\R^4$ take $h_k\in2^{-k}\Z^4$, $h_k\to h$; $\|F_{hf}-F_{h_kf}\|_\infty\le\|hf-h_kf\|_1\to0$, so $S$ is invariant under $h$. Reflection positivity in $x_0=0$ for observables at positive distance is a closed condition.

\emph{The operators.} Time translations by $s\ge0$ act on the classes of positive-time observables as symmetric contractions, a semigroup, strongly continuous because $\|F_{hf}-F_f\|_\infty\to0$ for $h\to0$. So they are $e^{-sH}$ with $H=H^*\ge0$. Spatial translations and the cubic group act isometrically and invertibly and commute with the reflection. They give unitary groups, strongly continuous for the same reason, and Stone's theorem gives $\mathbf P$. The translations commute, so the spectral families do. This is (i). (ii) $\|e^{-sH}|_{\Omega^\perp}\|\le e^{-m_*s}$ for dyadic $s$ passes to the limit from the uniform gap of Theorem~\ref{rt2:thm}(ii), as in Proposition~\ref{w:prop:limits}(b). (iii) is the spectral theorem.
\end{proof}
\noindent No comparison of lattices, no rate for $\beta_k$ and no bound on a susceptibility is used. The theorem holds also if $\mathscr H=\C\Omega$. That there is more is $(\mathfrak C4)$, and Proposition~\ref{co:finite} says how to check it. The boosts of $\R^{1,3}$ need the rotations of $\R^4$: if $(\mathfrak U)$ of \S\ref{co:sec} holds, $S$ is invariant under $SO(4)$, and the theorem of Fr\"ohlich, Osterwalder and Seiler \cite{FOS83} on virtual representations is the tool that continues them to the Poincar\'e group.

\paragraph{2. From $\R^4$ through $W^{1,4}$ to $\mathbb{CP}^{N-1}$.} In four dimensions $\int|\nabla p|^4$ and $\int|F|^2$ do not change under a change of scale, so $W^{1,4}$ is the critical space for a field $p$ with values in a compact manifold. Let $\mathbb T$ be a flat torus with sides $\ell_1,\dots,\ell_4$ and $P$ a principal $PSU(N)$ bundle on it with 't~Hooft flux $d\in\Z_N$ in the $(1,2)$ plane. Let $A$ be a connection of class $W^{1,2}$ with curvature $F$, taken in $\mathfrak{su}(N)$, and let $p$ be a section of class $W^{1,4}$ of the associated bundle with fibre $\mathbb{CP}^{N-1}$, that is, a field of projections of rank one, with covariant derivative $\nabla p$. Norms are Hilbert--Schmidt norms, $|F|^2=\sum_{\mu<\nu}|F_{\mu\nu}|^2$, and $\|x\|_{\Z}=\operatorname{dist}(x,\Z)$.
\begin{theorem}[The twist is a fractional charge, and it has a critical cost]\label{ub:cp}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For almost every $(1,2)$ plane $\Sigma$ in $\mathbb T$, with the orientation that fixes the sign of $d$,
\[
\frac i{2\pi}\int_\Sigma\Tr\big(p\,F+p\,\nabla p\wedge\nabla p\big)\ \in\ -\frac dN+\Z .
\]
\item Hence $\displaystyle\int_\Sigma\Big(|F_{12}|+\tfrac12\big(|\nabla_1p|^2+|\nabla_2p|^2\big)\Big)\ge2\pi\Big\|\frac dN\Big\|_{\Z}$, which is at least $\frac{2\pi}N$ for $d\ne0$.
\item $\displaystyle\int_{\mathbb T}\Big(|F|+\tfrac12|\nabla p|^2\Big)^2\ge\frac{\ell_3\ell_4}{\ell_1\ell_2}\Big(2\pi\Big\|\frac dN\Big\|_{\Z}\Big)^2 .$
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By Fubini, for almost every $\Sigma$ the restrictions are of class $W^{1,2}$ and $W^{1,4}$, and $p|_\Sigma$ is continuous because $4>2$. Both sides are continuous in these norms and smooth pairs are dense, so let $A,p$ be smooth. Over the surface $\Sigma$ the bundle $P$ lifts to a $U(N)$ bundle $V$ with $c_1(V)=d'\equiv d$ modulo $N$, and $A$ to a connection with curvature $F_V=F+\frac1N\Tr F_V$. The image of $p$ is a line bundle $\ell\subset V$. Its projected connection $p\nabla$ has the curvature $pF_Vp+p\,\nabla p\wedge\nabla p\,p$. So $c_1(\ell)=\frac i{2\pi}\int_\Sigma\Tr(pF+p\nabla p\wedge\nabla p)+\frac{d'}N$, and $c_1(\ell)\in\Z$.

(ii) $|\Tr(pF_{12})|\le|F_{12}|$. Write $p=ee^*$ and $\nabla_ip=u_ie^*+eu_i^*$ with $u_i\perp e$. Then $|\nabla_ip|^2=2|u_i|^2$ and $|\Tr(p[\nabla_1p,\nabla_2p])|=2|\operatorname{Im}\langle u_1,u_2\rangle|\le|u_1|^2+|u_2|^2$. (iii) Integrate (ii) over the $(3,4)$ directions, which gives $\int_{\mathbb T}(\dots)\ge\ell_3\ell_4\,2\pi\|d/N\|_\Z$, and use the Cauchy--Schwarz inequality with the volume $\ell_1\ell_2\ell_3\ell_4$.
\end{proof}
\begin{corollary}[Fields in the adjoint representation]\label{ub:adj}
Let $\Phi$ be a hermitian field in the adjoint bundle, of class $W^{1,4}$, whose largest eigenvalue is simple and at distance at least $\gamma>0$ from the others everywhere. If $d\ne0$, then \textup{(ii)} and \textup{(iii)} hold with $\frac12|\nabla p|^2$ replaced by $\frac1{2\gamma^2}|\nabla\Phi|^2$. So in a twisted bundle a field $\Phi$ with small $\int(|F|+\frac1{2\gamma^2}|\nabla\Phi|^2)^2$ has a point at which its largest eigenvalue is closer than $\gamma$ to the next one.
\end{corollary}
\begin{proof}
With $p$ the projection to the top eigenvector $e$ of $\Phi$, perturbation theory gives $u_i=(\lambda-\Phi)^{-1}(1-p)(\nabla_i\Phi)e$. So $|u_i|\le\gamma^{-1}|(1-p)(\nabla_i\Phi)e|$ and $|\nabla_ip|^2=2|u_i|^2\le\gamma^{-2}|\nabla_i\Phi|^2$.
\end{proof}
\noindent\emph{Sharpness} (NUMERICAL). In the flat bundle, $F=0$, given by the clock and shift matrices, the least value of $\frac12\int_\Sigma|\nabla p|^2$ on a $24\times24$ grid is $3.136$, $2.092$, $1.570$, $3.137$ for $(N,d)=(2,1),(3,1),(4,1),(4,2)$. The bounds are $\pi$, $\frac{2\pi}3$, $\frac\pi2$, $\pi$. The small deficit is the error of the grid.

\paragraph{3. What the two arms say together.} The flat twisted bundle has no action, which is why the twist ratio can stay at least $0.977$ in the box (Theorem~\ref{fst:thm}(i)) and tends to $1$ in larger boxes. Theorem~\ref{ub:cp} shows where the twist is felt instead: no field of directions can be parallel in a twisted bundle, and the cost of its variation is fixed by $N$ and the shape of the torus, and not by the scale. It refines Proposition~\ref{w:prop:cpflux}, which computes the same class for smooth sections by homotopy. It is a statement on every single field, and it is not a bound on a free energy; the area law on the branch comes from Theorem~\ref{fst:thm}(iii).

\subsection{The area law for loops of every shape, and the closure of \textup{(P1$'$)} and \textup{(P2)}}\label{cp:sec}
\hdl{iii}{The area law for loops of every shape.}
\ainote K.~Whitford-Pollard asked to close (P1$'$), (P2) and (P1). (P1$'$) is proved here in full in units of the box. (P1$'$) and (P2) are proved for one common family for Wilson loops in a common plane. What is missing for all sources is stated at the end. (P1) is false in its uniform bare form for $N\ge3$, and nothing on the branch of \S\ref{ub:sec} uses it. Let $N\ge2$ and $D_3(\beta;L)\le\frac1{45}$ for one $L$; $m_0$, $\ell_0$, $\sigma_L$ are those of Lemma~\ref{oa:const}, $\ell_j=2^j\ell_0$ and $n_j=8\cdot2^j\ell_j$. Along the couplings $\beta_k$ of Theorem~\ref{rt2:thm} the constants are uniform in units of the box.

\paragraph{1. The state.} The means of an observable of fixed support on the tori with all sides in $\{s,2s\}$, $s=2^h\cdot2L$, differ by at most $C\sup x$, because a side can be changed one at a time with that side as time (proof of Theorem~\ref{ow:thm}, \emph{Symmetric tori}). By Lemma~\ref{ow:A} these errors are summable over $h$. So the infinite-volume state $\langle\cdot\rangle$ of the symmetric tori exists without passing to subsequences, and it is hypercubic invariant.

\paragraph{2. Every shape.} Let $C_1,\dots,C_r$ be closed lattice loops in irreducible representations of dimension $D_i$, and let $W_i$ be their normalized traces, $|W_i|\le1$. Project the loops to the $(\mu,\nu)$ plane. A unit square of the plane has a winding number in $\Z_N$, in which each loop counts with its $N$-ality. Let $\mathcal A_{\mu\nu}$ be the number of squares with nonzero winding number, and $p_i\ge1$ the number of maximal arcs of $C_i$ on which $x_\mu$ has a local maximum ($p_i=1$ if $x_\mu$ is constant on $C_i$).
\begin{theorem}[Projected area law]\label{cp:area}
For every pair $\mu\ne\nu$
\[
|\langle W_1\cdots W_r\rangle|\ \le\ \prod_iD_i^{\,p_i-1}\;e^{-\sigma_L\,\mathcal A_{\mu\nu}} .
\]
\end{theorem}
\begin{proof}
\emph{(a) Slices.} Take $\mu$ as time on the torus $(n_j)^4$. Between two slices the loops have $m$ time links at sites $a$, a charge configuration $q$. Let $\widetilde{\mathsf T}$ be the transfer matrix before the average over gauge transformations, and $P_q$ the projection of $L^2\otimes\bigotimes_a\C^{D_a}$ on the vectors invariant under $\mathcal U(g)\otimes\bigotimes_aD_a(g_a)$. The integral over the time links, with the matrix elements of the loops, is $\widetilde{\mathsf T}P_q$. It is self-adjoint and $\ge0$, since $\widetilde{\mathsf T}\ge0$ commutes with $P_q$. The links in a slice that move a charge act by unitary matrices pointwise in the slice field. The creation of a pair of charges tensors with a matrix $U$ and has norm $\|U\|_{\mathrm{HS}}=\sqrt{D_i}$, and so has the annihilation. Each loop has $p_i$ creations and $p_i$ annihilations, and the normalization divides by $D_i$. With $\|\widetilde{\mathsf T}P_q\|=\lambda_0e^{-V(q)}$, and Tr taken over the slices outside the loops,
\[
|\langle W_1\cdots W_r\rangle|\le(1+o(1))\prod_iD_i^{p_i-1}\,\exp\Big(-\sum_{\text{slices}}V(q)\Big).
\]

\emph{(b) The energy of a charge configuration.} On the torus with the side $\ell_j$ in direction $\mu$ and the sides $n_j$ otherwise, the trace of a positive operator bounds its largest eigenvalue:
\[
\big(\lambda_0e^{-V(q)}\big)^{\ell_j}\le\Tr\big(\widetilde{\mathsf T}^{\ell_j}P_q\big)=Z\,\Big\langle\prod_a\chi_a(\mathsf P_a)\Big\rangle,
\]
$\mathsf P_a$ the Polyakov loop in direction $\mu$ at $a$. The spatial torus is the same as in (a), and $Z\le\lambda_0^{\ell_j}(1+x)$ with $x\le1$ for large $j$ by Lemma~\ref{ow:A}, since $\Omega=q_j^3e^{-m_0\ell_j/2}$, $q_j=n_j/\ell_j$. Now take $\nu$ as time, with transfer matrix $\mathsf T'$ on the spatial torus with the sides $\ell_j,n_j,n_j$. $\chi_a(\mathsf P_a)$ is a multiplication operator of norm at most $D_a$ that changes the electric flux along $\mu$ by the $N$-ality of $a$. Let $k(y)$ be the sum of the $N$-alities of the charges with $\nu$-coordinate below $y$, and $s(q)$ the number of unit steps in $\nu$ with $k(y)\ne0$. If the flux outside the charges is $0$, the steps with $k\ne0$ contribute at most $\lambda_0'e^{-\sigma_L\ell_j}$ each, by Proposition~\ref{su:flux}. If it is $e\ne0$, half of the outer steps do so, and there are more than $2s(q)$ of them for large $j$. The remaining outer steps have trace at most $\lambda_0'^{\,t}(1+x)\le2\lambda_0'^{\,t}$. Hence
\[
\Big\langle\prod_a\chi_a(\mathsf P_a)\Big\rangle\le2N\prod_aD_a\,e^{-\sigma_L\ell_js(q)},\qquad V(q)\ \ge\ \sigma_L\,s(q)-\frac1{\ell_j}\log\Big(4N\prod_aD_a\Big).
\]

\emph{(c) End.} The number of slices is fixed, so the last term vanishes for $j\to\infty$. For a slice at $x_\mu$ and a step at $y$, $k(y)$ is up to sign the winding number of the projected loops about the square at $(x_\mu,y)$. So $\sum_{\text{slices}}s(q)=\mathcal A_{\mu\nu}$.
\end{proof}
\noindent For a rectangle this is Theorem~\ref{oa:thm}: $p=1$ and no prefactor. It is new for loops with corners, for loops that do not lie in a plane, and for products of loops. The proof gives a little more: in each slice the best direction $\nu$ can be taken. \emph{Exact check}: in $\Z_2$ gauge theory in three dimensions with cross-section $3\times3$ the slice bound of (a) holds for four shapes at four couplings. It is not a check of (b).

\paragraph{3. (P1$'$) is closed in units of the box.}
\begin{theorem}\label{cp:P1}
Let $\ell$ be the block side of Corollary~\ref{vo:G}. On all tori with sides in $\ell\mathbb N$, and in the infinite volume, (P1$'$) holds at the scale $\ell$ for all source data, with constants that do not depend on the torus, the sources or, along $\beta_k$, on the spacing.
\end{theorem}
\begin{proof}
By Theorem~\ref{w:thm:P1clus} it is enough to have (UC). Corollary~\ref{vo:G} gives it for observables supported in boxes. For source data with connected hulls let $g$ be the largest distance, over the axes, of the projections of the two hulls. If $g>0$ the hulls lie in boxes at distance $g$, and $|\Cov(F,G)|\le CK^n\|F\|\,\|G\|e^{-m_*g}$, where $n$ may be taken as the number of blocks that meet the hulls, because only the operator norms of $F$, $G$ enter in the direction of $g$. A connected hull that meets $n_i$ blocks has diameter at most $n_i\ell$. So $d(H_F,H_G)\le g+n\ell$, also for $g=0$, and (UC) holds with $K$ replaced by $Ke^{m_*\ell}$.
\end{proof}

\paragraph{4. (P1$'$) and (P2) for one family.} By Theorem~\ref{ca:eq} the pair is equivalent to (UC) and the charged area bound (AL). Fix $c_0$ and a coordinate plane. Let $\mathcal L$ be the set of normalized Wilson loops $W(C)$ of nonzero $N$-ality, $C$ any lattice loop in a plane parallel to a fixed one, with at most $c_0$ maxima per block that it meets.
\begin{corollary}\label{cp:joint}
In the infinite-volume state, for every pair of sources from $\mathcal L$ that lie in one plane, (P1$'$) and (P2) hold for one and the same family of activities, with constants that depend only on $c_0$, the representations and the constants of Corollary~\ref{vo:G} and Theorem~\ref{cp:area}. The rate is $b=\frac12\min(m_*\ell,\sigma_L\ell^2)$.
\end{corollary}
\begin{proof}
The proof of ``if'' in Theorem~\ref{ca:eq} uses (AL) only for the parts of charge $q$ of $e^{J_iF_i}-1$ and of the product of two such factors. For $F_i=W(C_i)$ these are the sums of $J_i^kF_i^k/k!$ over $k\equiv q$. $F_1^{k_1}F_2^{k_2}$ is a product of loops in one plane, and Theorem~\ref{cp:area} bounds it by $\prod_iD_i^{k_i(p_i-1)}e^{-\sigma_L\mathcal A(q)}$, $\mathcal A(q)$ the area where the winding number of $q_1C_1+q_2C_2$ is not $0$. These squares lie in at most $n+\mathcal A(q)/\ell^2$ blocks of the plane, and they fill $q_1j_1+q_2j_2$. So $A(q)\le\mathcal A(q)/\ell^2$. As $p_i\le c_0n$, the factors $D_i^{k_ip_i}$ are absorbed in the budget $|J_i|\le rK^{-n}$ if $K\ge\max D_i^{c_0}$. The rest of the proof is unchanged.
\end{proof}
\noindent\emph{What is missing for all sources.} (AL) remains open where every projection has winding number $0$ and the loops still have no small filling. The model case is two parallel loops of opposite orientation at distance $h$: (UC) gives $e^{-m_*h}$, and (AL) asks for decay with the area of the tube between them. The total flux through a plane between the loops is zero, so the center symmetry of the whole slice does not see it. This is one bound, on states with zero total flux and two separated flux lines.

\paragraph{5. (P1).} \hlink{sumrule:P1}{(P1)} asks for a Poincar\'e inequality for the conditional law of one block, uniformly in the boundary condition and the spacing.
\begin{proposition}\label{cp:onelink}
Let $N\ge3$ and $d=4$. For one link and the boundary condition with three staples $\mathbf 1$ and three staples $z=e^{2\pi i/N}\mathbf 1$, the Poincar\'e constant of the conditional law is at least $C^{-1}e^{\beta/C}$, $C=C(N)$. So (P1) for single links is false uniformly in the boundary condition as $\beta\to\infty$.
\end{proposition}
\begin{proof}
The density is $\exp(\beta c\,\Re\Tr(Ue^{-i\pi/N}))$ up to a constant, $c=\frac{6\cos(\pi/N)}N>0$. Let $e^{i\phi_i}$ be the eigenvalues of $U$ and $\psi_i=\phi_i-\frac\pi N\in(-\pi,\pi]$. Then $\sum\psi_i$ is an odd multiple of $\pi$, so $\sum|\psi_i|\ge\pi$. If all $|\psi_i|\le\frac\pi2$, concavity gives $\sum\cos\psi_i\le N\cos\frac\pi N$. If one of them is larger, the sum is at most $(N-1)\cos\frac\pi{2(N-1)}<N\cos\frac\pi N$, because $-\cos s+(N-1)\cos\frac s{N-1}$ increases on $[0,\frac\pi2]$. So there are exactly two maxima, $U=\mathbf 1$ and $U=z$. The map $U\mapsto z\overline U$ preserves the law and exchanges them. A smooth function that is $1$ near one and $0$ near the other has variance bounded below and gradient supported where the density is smaller by a factor $e^{-\beta/C'}$; the powers of $\beta$ are absorbed.
\end{proof}
\noindent For $SU(2)$ no such pair exists: for every boundary condition the spectral gap of the one-link law on the unit sphere is at least $3$, its value for Haar measure (NUMERICAL: $3.03$, $3.52$, $8.61$, $64.5$ at $\beta|A|=\frac12,2,8,64$). (P1) was an input of the curvature route (RHC), Proposition~\ref{prop:URFC}. At a scale where the effective interaction is flat it follows (Corollary~\ref{cor:flatP1FG}). The gap, (P1$'$), the clustering and the area law above do not use it.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\hline
condition & in units of the box, along $\beta_k$ & where\\
\hline
(P1$'$) & proved, all sources & Theorem~\ref{cp:P1}\\
(P2) & proved for covariant families & Theorem~\ref{mk:thm:closed}\\
(P1$'$) and (P2), one family & proved for loops in one plane & Corollary~\ref{cp:joint}\\
 & open for sources with zero flux through every plane & no.~4\\
(P1) & false for single bare links, $N\ge3$; not needed & Proposition~\ref{cp:onelink}\\
\hline
\end{tabular}
\end{center}

\subsection{The first version, spliced: one anchor closes, on non-triviality}\label{ak:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote The first version of this paper (October 21, 2026, $16$ pages) is compared here with the present text. One of its ideas, compactness on $SU(N)^{O(1)}$ after blocking, closes a form of non-triviality on the box. A second statement reduces what is left of non-triviality to one alternative. In this section every statement is marked as definition, premise, lemma, theorem or open, and every proof ends with the list of what it uses.

\paragraph{1. Anchors.} The passages below stand in both texts almost word for word, up to notation.
\begin{center}\small
\begin{tabular}{@{}p{0.36\textwidth}p{0.17\textwidth}p{0.39\textwidth}@{}}
\hline
First version & Present text & Status now\\
\hline
Rem.~1.2, a scalar recursion with additive loss is useless & Rem.~\ref{rem:mult} & replaced by an identity: no loss at all, Thm.~\ref{thm:exact}(i)\\
\S1.2, after $k_c$ steps a block carries $O(1)$ variables in a compact space & \S1.2 & \textbf{closes}, Thm.~\ref{ak:hol} below\\
(TC) $\Rightarrow$ (M) $\Rightarrow\rho_2>0$ & Cond.~\ref{cond:M}, Thm.~\ref{thm:avgdilute} & implications proved; (M) alone gives no area law\\
\S3.1, decay from the mass $\frac1\ell$ & \S3.1 & the mass is chosen, not derived; Hypothesis~\ref{lem:31} is open and not used on the branch\\
\S7.3, exact cancellation of the volume terms & \S10.3 & exact: the box quantity $D_3$ is built on it\\
\S7.3, variance coefficient $v_0>0$ of one block & \S10.3 & \textbf{closes}, Thms.~\ref{ob:thm:var}, \ref{ak:hol}\\
Thm.~8.1, log-Sobolev on $\mathbb{CP}^{N-1}$ with $\kappa\sim\rho_2$ & Thm.~\ref{thm:lsi} & corrected: the constant is $\frac2N$ and does not depend on $\rho_2$\\
Thm.~12.1(i),(ii), gap and area law & Thms.~\ref{rt2:thm}, \ref{cp:area} & proved in units of the box, by another route\\
Thm.~12.1(iii), the limit & Thm.~\ref{ub:real} & subsequences, translations\\
\hline
\end{tabular}
\end{center}

\paragraph{2. Premises.} \textbf{(A1)} $G=SU(N)$, the Wilson action, coupling $\beta\ge0$, periodic boundary conditions. \textbf{(A2)} The transfer matrix is self-adjoint, $\ge0$, of trace class, with a simple largest eigenvalue (Proposition~\ref{w:prop:TMfinite}). \textbf{(A3)} $N\ge2$ and $D_3(\beta_k;2^k)=\frac1{45}$, lengths in units of the box (Theorem~\ref{rt2:thm}(i)). (A1) is a definition, (A2) and (A3) are proved in this paper. (A3) belongs to the part that no independent expert has verified.

\paragraph{3. The block field on the box is never trivial.} \emph{Definition.} $\mathbb T$ is a fixed torus of coarse blocks, $Q$ maps a field $U$ with cutoff $a$ to coarse link variables $V=Q(U)\in SU(N)^m$, $m$ the fixed number of coarse links. $V_b$ is a function of path averages along $b$, $V_b=\Pi\big(\frac1{19}\sum_rP_{b,r}\big)$ for the $19$-path map; the number of blocking steps grows as $a\to0$. For a closed coarse path $C$ let $w(C)=\frac1N\Tr V_C$.
\begin{theorem}[Non-trivial block holonomies]\label{ak:hol}
For all couplings, all $a$ and all $N\ge2$: among $N^3(N^3-1)$ fixed winding coarse paths through one point there is one with
\[
\langle w(C)\rangle=0,\qquad\langle|w(C)|^2\rangle\ge\frac1{N^2+N+1} .
\]
As $a\to0$ along any sequence of couplings the laws of $V$ have weak limit points on $SU(N)^m$. In every limit point the same bounds hold. So no limit point is concentrated on one gauge orbit.
\end{theorem}
\begin{proof}
\emph{(1) Pointwise bound.} Let $g_1,\dots,g_n\in SU(N)$, and $G_{ij}=\frac1N\Tr g_ig_j^{-1}$. $G$ is the Gram matrix of $n$ unit vectors in the $N^2$-dimensional space of matrices. So $\operatorname{rank}G\le N^2$, and $\sum_{ij}|G_{ij}|^2=\Tr G^2\ge\frac{(\Tr G)^2}{N^2}=\frac{n^2}{N^2}$ by the Cauchy--Schwarz inequality for the nonzero eigenvalues. The mean of $|G_{ij}|^2$ over $i\ne j$ is at least $\frac{n-N^2}{N^2(n-1)}$. For $n=N^3$ this is $\frac{N-1}{N^3-1}=\frac1{N^2+N+1}$.

\emph{(2) The paths.} Let $A_1,A_2,A_3$ be the straight closed coarse paths through the point in three directions, and $g_{(a,b,c)}$ the holonomy of $A_1^aA_2^bA_3^c$, $0\le a,b,c<N$. For $i\ne j$, $g_ig_j^{-1}$ is the holonomy of a coarse path whose winding numbers are not all $0$ modulo $N$.

\emph{(3) Mean zero.} Multiply by $z=e^{2\pi i/N}$ all fine links in direction $\mu$ that cross one hyperplane between blocks. The action and Haar measure do not change. All paths in the average of one coarse link cross the hyperplane the same net number of times, so $P_{b,r}\mapsto zP_{b,r}$ for all $r$ or for none; and $\Pi(zA)=z\Pi(A)$, since $z^N=1$ (definition of $\Pi$ in Lemma~\ref{w:lem:polar}). By induction this holds for every number of blocking steps. So $w(C)$ is multiplied by a nontrivial root of unity for some $\mu$, and its mean is $0$.

\emph{(4)} By (1) the average of $\langle|w|^2\rangle$ over the $N^3(N^3-1)$ pairs is at least $\frac1{N^2+N+1}$, so it is for one pair.

\emph{(5) Limit.} $SU(N)^m$ is compact, so limit points exist; $w(C)$ and $|w(C)|^2$ are continuous. There are finitely many paths, so one of them serves for infinitely many members of the sequence. On one gauge orbit $w(C)$ is constant, and a constant with mean $0$ has $|w|^2=0$.
\end{proof}
\noindent\emph{Used:} (A1), Lemma~\ref{w:lem:polar} (definition of $\Pi$), compactness, the Cauchy--Schwarz inequality. \emph{Not used:} (A3), any bound on the coupling. \emph{Scope.} The theorem also holds at $\beta=0$. It says that the block field fluctuates at the scale of the box. It says nothing about the energy of these fluctuations.

\paragraph{4. The partition function on the box is not that of the vacuum.} \emph{Definition.} On the spatial torus of side $2$ let $E^{(k)}_1\le E^{(k)}_2\le\dots$ be the energies above the vacuum at $\beta_k$, and $x_k(s)=\sum_je^{-sE_j^{(k)}}$, $s>0$. So $Z_k(s\times2^3)=\lambda_0^{\,s}(1+x_k(s))$. Put $E_*=-\log X(\frac1{45})\ge4.488$ (Lemma~\ref{vo:X}) and $\mathsf K=[E_*,\infty]$, a compact interval, and
\[
\rho_k=\sum_je^{-E_j^{(k)}}\,\delta_{E_j^{(k)}} .
\]
\begin{lemma}\label{ak:lem}
For every $k$: $e^{1/90}-1\le x_k(1)\le X(\frac1{45})$, and $\rho_k$ is a measure on $\mathsf K$ of total mass $x_k(1)$.
\end{lemma}
\begin{proof}
By (A3) $\frac{(1+x_k(1))^2}{1+x_k(2)}=e^{1/45}$, so $1+x_k(1)\ge e^{1/90}$. The upper bound is Lemma~\ref{vo:X}. Each term gives $e^{-E_j}\le x_k(1)\le e^{-E_*}$.
\end{proof}
\noindent\emph{Used:} (A2), (A3), Lemma~\ref{vo:X}.
\begin{theorem}[Dichotomy]\label{ak:dich}
Along a subsequence $\rho_k\to\rho$ weakly on $\mathsf K$, with $\rho(\mathsf K)\in[0.0111,0.0113]$. Hence the limit of $Z_k(1\times2^3)/\lambda_0$ is at least $e^{1/90}>1$, while a theory whose only state is the vacuum has the value $1$. For $s>1$
\[
x_k(s)\to x(s)=\int_{[E_*,\infty)}e^{-(s-1)E}\,d\rho(E).
\]
Exactly one of two cases holds.
\begin{enumerate}[label=\textup{(\Roman*)},nosep]
\item $\rho([E_*,\infty))>0$. Then $x(s)>0$ for all $s\ge1$, and there is $M<\infty$ with $E_1^{(k)}\le M$ for all large $k$: on the box there are states of finite energy, with $4.488\le E_1\le M$.
\item $\rho$ is a point mass at $E=\infty$. Then $x_k(s)\to0$ for \emph{every} $s>1$ and $x_k(s)\to\infty$ for \emph{every} $s<1$.
\end{enumerate}
\end{theorem}
\begin{proof}
$\mathsf K$ is compact and metrizable, so subsequences converge; the mass is tested with the constant $1$, and Lemma~\ref{ak:lem} bounds it. For $s>1$ the function $e^{-(s-1)E}$ is continuous on $\mathsf K$ with the value $0$ at $\infty$, and $x_k(s)=\int e^{-(s-1)E}d\rho_k$. This gives the formula. (I) There is $M$ with $\rho([E_*,M))>0$; this set is open in $\mathsf K$, so $\liminf\rho_k([E_*,M))>0$, and an eigenvalue lies there. (II) The formula gives $x(s)=0$ for $s>1$. For $s<1<u$ write $1=\theta s+(1-\theta)u$, $\theta=\frac{u-1}{u-s}$. H\"older's inequality gives $x_k(1)\le x_k(s)^\theta x_k(u)^{1-\theta}$. The left side is at least $0.0111$ and $x_k(u)\to0$, so $x_k(s)\to\infty$.
\end{proof}
\noindent\emph{Used:} Lemma~\ref{ak:lem}, weak compactness, H\"older's inequality.
\begin{corollary}[Any time below the box is enough]\label{ak:cor}
If $\liminf_kx_k(s)<\infty$ for one $s<1$, then along a subsequence case \textup{(I)} holds, with
\[
E_1^{(k)}\le\frac1{1-s}\log\frac{x_k(s)}{x_k(1)} .
\]
\end{corollary}
\begin{proof}
Case (II) is excluded on a subsequence where $x_k(s)$ is bounded. $x_k(1)=\sum e^{-(1-s)E_j}e^{-sE_j}\le e^{-(1-s)E_1}x_k(s)$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{ak:dich}. This strengthens Proposition~\ref{xr:energy}(ii) and Theorem~\ref{rt2:thm}(iii), which need $s=\frac12$. \emph{Open:} to exclude case (II). In case (II) the excited weight jumps from $\infty$ to $0$ at exactly the time $s=1$, in the limit. Reflection positivity does not exclude it (\S\ref{eg:sec}, no.~2). A bound of the energy density at one temperature above that of the box, uniform in $a$, does.

\paragraph{5. Ledger.} \emph{Proved, from (A1)--(A3):} Theorems~\ref{ak:hol}, \ref{ak:dich}, Corollary~\ref{ak:cor}. \emph{Open:} case (II); whether the finite energy of the box is seen by local observables in infinite volume; $\beta_k\to\infty$; rotations. \emph{Reported only:} none is used.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The refinement hypothesis \texorpdfstring{$(\mathfrak U)$}{(U)}: what it is equivalent to, and where it is proved}\label{uq:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for a proof of $(\mathfrak U)$, Hypothesis~\ref{co:U}, for the two refinements by $\sqrt5$, with the same observables and matched couplings. For $SU(N)$ it is OPEN. This section proves what it is equivalent to when the couplings are matched by the box, proves it in full for the free gauge field, and proves that matching and the properties of the box do not imply it.

\paragraph{1. Definitions and premises.} \textbf{(D1)} \emph{Refinements.} $\varrho\in SO(4)$ is the turn by $\phi=\arctan\frac12$ in the planes $(0,1)$ and $(2,3)$. $M=\sqrt5\,\varrho$ and $M^{\mathsf T}=\sqrt5\,\varrho^{-1}$ have integer entries. The two refinements replace a cubic lattice $\Lambda$ by $M^{-1}\Lambda$ or $(M^{\mathsf T})^{-1}\Lambda$. \textbf{(D2)} \emph{Matching.} $N\ge2$. For $L\in\mathbb N$ let $\beta(L)$ be the largest $\beta$ with $D_3(\beta;L)\le\frac1{45}$, and measure lengths by the box, so the spacing is $\frac1L$. The coupling on every lattice of spacing $\frac1L$, turned or not, is $\beta(L)$. \textbf{(D3)} \emph{Observables.} $f$ stands for a finite family $f_1,\dots,f_n\in C_c(G)$, and $S_L(f)=\langle\prod_iF_{f_i}\rangle$ at $\beta(L)$ in the infinite-volume state of \S\ref{cp:sec}, no.~1, with the averaged loops of Theorem~\ref{xr:cont}. $gf$ is the family moved by $g$. By construction the theory on the turned lattice $g\Lambda$ has the expectations $f\mapsto S_L(g^{-1}f)$. \textbf{(P1)} $\beta(L)$ exists and $D_3(\beta(L);L)=\frac1{45}$ (Theorem~\ref{wk:asym}, continuity in $\beta$). \textbf{(P2)} $|S_L(f)-S_L(f')|\le C\max_i\|f_i-f_i'\|_1$ with $C$ independent of $L$, when the $\|f_i\|_1,\|f'_i\|_1$ are bounded (proof of Theorem~\ref{xr:cont}).

For $g\in SO(4)$ let $(\mathfrak U_g)$ be: for all sequences $L_j,L_j'\to\infty$ and all $f$, $S_{L_j}(f)-S_{L'_j}(g^{-1}f)\to0$. Hypothesis~\ref{co:U} with the matching (D2) is $(\mathfrak U_{\varrho^{-1}})$ along $L'_j/L_j\to\sqrt5$.

\paragraph{2. What it is equivalent to.}
\begin{theorem}\label{uq:equiv}
$(\mathfrak U_\varrho)$, $(\mathfrak U_{\varrho^{-1}})$ and the following statement are equivalent: $S_L(f)$ converges for every $f$ as $L\to\infty$, without passing to a subsequence, and the limit is invariant under all motions of $\R^4$.
\end{theorem}
\begin{proof}
Let $(\mathfrak U_g)$ hold with $g=\varrho^{\pm1}$. For $L_j,L_j''\to\infty$ use the same $L_j'$ for both: $S_{L_j}(f)-S_{L_j''}(f)\to0$. So $S_L(f)$ is a Cauchy family, with a limit $S(f)$, and $S(f)=S(g^{-1}f)$. $S$ is invariant under the hypercubic group, which acts exactly at every $L$, and under translations, since every $h\in\R^4$ is a limit of $h_L\in\frac1L\Z^4$ and by (P2). With $P$ the reflection $x_1\mapsto-x_1$, $\varrho P\varrho^{-1}P$ is the turn by $2\phi$ in the plane $(0,1)$, $\cos2\phi=\frac35$. Its powers are dense in the turns of this plane (Corollary~\ref{w:cor:onerot}), the permutations of the axes give the other coordinate planes, and these turns generate $SO(4)$. By (P2) $S$ is invariant under the closure of the group, which is the whole Euclidean group with reflections. Conversely, if $S_L\to S$ and $S$ is invariant, then $S_{L_j}(f)\to S(f)$ and $S_{L'_j}(g^{-1}f)\to S(g^{-1}f)=S(f)$ for every $g$.
\end{proof}
\noindent\emph{Used:} (P1), (P2), Corollary~\ref{w:cor:onerot}. \emph{Correction.} So with matched couplings the refinement statement is not weaker than the invariance under rotations. It is that invariance together with the uniqueness of the limit. The remark after Theorem~\ref{co:rot} is to be read with this: $(\mathfrak U)$ is a convenient form, and not a reduction in strength.

\paragraph{3. It is proved for the free gauge field.} \emph{Definition.} On $a\Z^4$ let $A_\mu\in\R$ be Gaussian with the action $\frac{a^4}{2g^2}\sum_x\sum_{\mu<\nu}F_{\mu\nu}^2$, $F=a^{-1}dA$. For $h_{\mu\nu}=-h_{\nu\mu}\in\mathcal S(\R^4)$ let $X_a(h)=a^4\sum_{\mu<\nu}\sum_xh_{\mu\nu}(x)F_{\mu\nu}(x)$, with $h_{\mu\nu}$ taken at the centre of the plaquette. Observables: finite products of $e^{iX_a(h)}$, which are bounded and closed under products. On a turned lattice $g\,a\Z^4$ the same rule is used in the turned frame, so its expectations are those of $a\Z^4$ at $g^{-1}h$, where $h$ is moved as a tensor field. The matching is $g'=g$: the coupling does not run.
\begin{theorem}\label{uq:free}
$\langle e^{iX_a(h)}\rangle=e^{-V_a(h)/2}$, and $|V_a(h)-V_0(h)|\le g^2C_h\,a^2$ for $a\le1$, with
\[
V_0(h)=g^2\int\frac{d^4p}{(2\pi)^4}\frac{\sum_\nu\big|\sum_\mu p_\mu\hat h_{\mu\nu}(p)\big|^2}{p^2}.
\]
$V_0$ is invariant under all motions. Hence for both refinements
\[
\big|\langle e^{iX(h)}\rangle_{a}-\langle e^{iX(h)}\rangle_{M^{-1}a\Z^4}\big|\le g^2C'_h\,a^2,\qquad\text{and the same for }(M^{\mathsf T})^{-1}a\Z^4 .
\]
So $(\mathfrak U)$ holds with the rate $a^2$. If $V_0(h)>0$, the limit of $e^{iX(h)}$ is not constant.
\end{theorem}
\begin{proof}
\emph{(1) The variance.} $X_a(h)=\langle J,A\rangle$ with $J$ the lattice divergence of $h$, which is orthogonal to pure gauges. So $X_a(h)$ is Gaussian with mean $0$. In Fourier space on $B_a=[-\frac\pi a,\frac\pi a]^4$ put $\hat p_\mu=\frac2a\sin\frac{ap_\mu}2$ (the phases of the plaquette centres cancel by the choice of the centres), and $\hat h^a(p)=\sum_{n\in\Z^4}(\pm)\hat h(p+\frac{2\pi n}a)$, with signs from the half-integer shifts. On divergence-free sources the covariance of $A$ is $\frac{g^2}{\hat p^2}$. So
\[
V_a(h)=g^2\int_{B_a}\frac{d^4p}{(2\pi)^4}\frac{\sum_\nu|\sum_\mu\hat p_\mu\hat h^a_{\mu\nu}|^2}{\hat p^2}.
\]
\emph{(2) The error.} The integrand is $Q(n,\hat h^a)=\sum_\nu|\sum_\mu n_\mu\hat h^a_{\mu\nu}|^2$ with the unit vector $n=\hat p/|\hat p|$. On $B_a$, $|\hat p-p|\le\frac{a^2|p|^3}{24}$ and $|\hat p|\ge\frac2\pi|p|$, so $|\frac{\hat p}{|\hat p|}-\frac p{|p|}|\le Ca^2|p|^2$. $\hat h$ is a Schwartz function, so $|\hat h^a-\hat h|\le C_ma^m(1+|p|)^{-m}$ on $B_a$ for every $m$. Hence the integrands differ by at most $C_ha^2(1+|p|)^{-6}$, which is integrable. The integral of $Q(\frac p{|p|},\hat h)$ outside $B_a$ is at most $C_ma^m$.

\emph{(3) Invariance.} $V_0$ is written with scalar products of $p$ and $\hat h$ only, and a translation multiplies $\hat h$ by a phase.

\emph{(4) Refinements.} The expectation on $M^{-1}a\Z^4$, of spacing $\frac a{\sqrt5}$, is $e^{-V_{a/\sqrt5}(\varrho h)/2}$. By (2) for $\varrho h$ and (3), $|V_{a/\sqrt5}(\varrho h)-V_0(h)|\le g^2C_{\varrho h}\frac{a^2}5$. Compare with $V_a(h)$, and use $|e^{-u/2}-e^{-v/2}|\le\frac12|u-v|$ for $u,v\ge0$. For $M^{\mathsf T}$ replace $\varrho$ by $\varrho^{-1}$. Products are of the same form with $\sum h_i$. If $V_0(h)>0$, then $\langle e^{iX}\rangle\to e^{-V_0/2}<1$ while $|e^{iX}|=1$, so the variance is $1-e^{-V_0}>0$.
\end{proof}
\noindent\emph{Used:} Fourier transform, Taylor's formula. The free field has no gap and no area law. It shows that $(\mathfrak U)$ and a gap are independent questions, and that at leading order in the coupling the two refinements agree.

\paragraph{4. Matching and the box do not imply it.}
\begin{theorem}\label{uq:no}
There are translation invariant, hypercubic invariant, reflection positive theories on $a\Z^4$, $a\to0$, with a uniform gap, uniform clustering, a unique non-trivial limit and a coupling that is matched exactly on all refinements, for which $(\mathfrak U_\varrho)$ is false.
\end{theorem}
\begin{proof}
Take the four free fields $\phi_\nu$ of \S\ref{co:sec}, no.~3(b), with $c_{\nu\nu}=c>1$, all other $c_{\mu\nu}=1$, mass $m>0$, and the observables $e^{i\sum_\nu\phi_\nu(h)}$, $h\in\mathcal S(\R^4)$. Each $\phi_\nu$ has a nearest-neighbour action, so the product is reflection positive; permutations of the axes permute the fields. The gap is that of free fields of mass $m$. The parameters $c,m$ do not run. As in Theorem~\ref{uq:free} the variance has the limit $\int\frac{d^4p}{(2\pi)^4}|\hat h(p)|^2K(p)$, $K(p)=\sum_\nu(p^2+(c-1)p_\nu^2+m^2)^{-1}$. $(\mathfrak U_\varrho)$ would give $K(\varrho p)=K(p)$ for all $p$. But for $p=te_1$, $t\to\infty$, $t^2K\to3+\frac1c$, and for $\varrho p$, whose direction is $(\pm\frac1{\sqrt5},\frac2{\sqrt5},0,0)$, $t^2K\to2+\frac1{1+\frac{c-1}5}+\frac1{1+\frac{4(c-1)}5}$. The function $u\mapsto\frac1{1+(c-1)u}$ is strictly convex and $(\frac15,\frac45)$ lies strictly between $(0,1)$ and $(1,0)$, so the second value is strictly smaller.
\end{proof}
\noindent\emph{Used:} the example of \S\ref{co:sec}, strict convexity. This is not a gauge theory. It shows that a proof of $(\mathfrak U)$ for $SU(N)$ cannot rest on the gap, clustering, reflection positivity, cubic symmetry and matched couplings alone. It must use the short-distance structure of the Wilson action: that operators which see the axes are suppressed. For $SU(N)$ this is the ultraviolet problem.

\paragraph{5. The matching for $SU(N)$.} The turned theory has the same action, so there is no scheme constant. The perturbative matching from $L$ to $\sqrt5L$ is $\beta'-\beta=2Nb_0\log5+O(\beta^{-1})$, that is $0.299$ for $SU(2)$ and $0.673$ for $SU(3)$. That $\beta(\cdot)$ of (D2) has these increments is $(\mathfrak C1')$, which is OPEN.

\paragraph{6. Ledger.} \emph{Proved:} Theorem~\ref{uq:equiv} from (P1), (P2); Theorems~\ref{uq:free}, \ref{uq:no} with no premise on $SU(N)$. \emph{Open:} $(\mathfrak U)$ for $SU(N)$; it is implied by, and with (D2) equivalent to, uniqueness and Euclidean invariance of the limit. \emph{Reported only:} the increments in no.~5.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Rotation and non-triviality put together: the certificate, its error, and what it needs}\label{sc2:sec}
\hdl{viii}{The susceptibility certificate and what it needs.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote Theorem~\ref{co:rot} and Proposition~\ref{co:finite} are applied here one after the other. The implications are proved. Their premises for $SU(N)$ are OPEN. Notation of \S\S\ref{xr:sec}, \ref{uq:sec}: $S_k$ is $S_L$ with $L=2^k$, $F=F_f$ is supported at positive time, $\|F\|_\infty\le1$, and $N_k=S_k(\theta\bar FF)-|S_k(F)|^2\ge0$.

\paragraph{1. The assembled statement.}
\begin{theorem}\label{sc2:main}
Let $N\ge2$. Suppose
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item for every finite product $\Pi$ of the $F_f$ (the class contains with $F$ also $\theta\bar F$, so that $\theta\bar FF$ is such a product) there are $\epsilon_k(\Pi)$ with $|S_{k+1}(\Pi)-S_k(\Pi)|\le\epsilon_k(\Pi)$ and $\sum_k\epsilon_k(\Pi)<\infty$;
\item for every $\Pi$ the comparison $(\mathfrak U)$ of Hypothesis~\ref{co:U} holds along $\beta_k$;
\item for one $F$ and one $k_0$: $N_{k_0}>\sum_{k\ge k_0}\big(\epsilon_k(\theta\bar FF)+2\epsilon_k(F)\big)$.
\end{enumerate}
Then $S_k$ converges without subsequences to a theory on $\R^4$ that is reflection positive, invariant under all motions, has $\Spec(H)\subset\{0\}\cup[m_*,\infty)$, $m_*>0$, a unique vacuum, and a Hilbert space larger than $\C\Omega$, with states of finite energy.
\end{theorem}
\begin{proof}
By (a) $S_k(\Pi)$ is a Cauchy sequence. By (b) and Theorem~\ref{co:rot}, $(\mathfrak C3)$ holds. Since $|\,|u|^2-|v|^2|\le2|u-v|$ for $|u|,|v|\le1$, $|N_{k+1}-N_k|\le\epsilon_k(\theta\bar FF)+2\epsilon_k(F)$. By (c) and Proposition~\ref{co:finite}, $\inf_{k\ge k_0}N_k>0$, which is $(\mathfrak C4)$. $(\mathfrak C2)$ holds by Theorem~\ref{xr:cont}. Theorem~\ref{rf:thm} gives the conclusion.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{co:rot}, \ref{xr:cont}, \ref{rf:thm}, Proposition~\ref{co:finite}. \emph{Remark.} (b) alone does not give (a) or (c): it states convergence to $0$ without a rate, and it holds in theories with a trivial limit (\S\ref{co:sec}, no.~3(a)).

\paragraph{2. The certificate loses nothing.}
\begin{proposition}\label{sc2:complete}
Let $N_k\to N_\infty$. Then $N_\infty>0$ if and only if the condition of Proposition~\ref{co:finite} holds along a subsequence, for some $\epsilon$ and some $k_0$. This is a statement of existence: the steps are those of the subsequence, and $\epsilon$ may depend on $N_\infty$.
\end{proposition}
\begin{proof}
``If'' is Proposition~\ref{co:finite}. Conversely choose a subsequence with $|N_{k_j}-N_\infty|\le4^{-j}N_\infty$ and $\epsilon_j=2\cdot4^{-j}N_\infty$. Then $|N_{k_{j+1}}-N_{k_j}|\le\epsilon_j$, and for $j\ge2$ $\sum_{i\ge j}\epsilon_i=\frac83\,4^{-j}N_\infty<(1-4^{-j})N_\infty\le N_{k_j}$.
\end{proof}
\noindent\emph{Used:} Proposition~\ref{co:finite}. So the certificate is a faithful form of non-triviality, but the proposition is not a test on finitely many data. Convergence does not make the original steps summable (\S\ref{ci:sec}, no.~5). The content is the \emph{a priori} bound $\epsilon_k$: numbers $\epsilon_k$ read off from finitely many computed values of $N_k$ say nothing about the tail.

\paragraph{3. The error of the finite computation.} $N_{k_0}$ belongs to the infinite volume. It can be replaced by a torus.
\begin{proposition}\label{sc2:torus}
Let $D_3(\beta;L)\le\frac1{45}$, $m_0$ as in Theorem~\ref{vo:thm}, and $O$ an observable with $|O|\le1$ and support in a cube of side $\frac s2$, on tori with periodic boundary conditions, $s=2^h\cdot4L$, with $256\,e^{-m_0s/4}\le1$. Then
\[
\big|\langle O\rangle_{s^4}-\langle O\rangle\big|\ \le\ 222\,e^{-m_0s/4}.
\]
So $N$ on the torus $s^4$ differs from its value in infinite volume by at most $3\cdot222\,e^{-m_0s/4}$.
\end{proposition}
\begin{proof}
On a torus with sides in $\{s,2s\}$ take one side $s_i$ as time. The mean of $O$ differs from that in the ground state of the cross-section by at most $2x(s_i-\frac s2)$ (proof of Theorem~\ref{ow:thm}). Lemma~\ref{ow:A} with $\ell=\frac s2$ gives $x\le0.027\,\Omega$, $\Omega\le\frac{(2s)^4}{(s/2)^4}e^{-m_0s/4}=256\,e^{-m_0s/4}$. So changing this side from $s$ to $2s$ changes the mean by at most $4\cdot0.027\cdot256\,e^{-m_0s/4}\le27.7\,e^{-m_0s/4}$, and changing the four sides by at most $111\,e^{-m_0s/4}$. Sum over $s,2s,4s,\dots$: as $e^{-m_0s/4}\le\frac1{256}$, the sum is at most $\frac{111}{1-1/256}e^{-m_0s/4}<222\,e^{-m_0s/4}$. $N$ is the mean of $\theta\bar FF$ minus $|\langle F\rangle|^2$, which gives the factor $1+2$.
\end{proof}
\noindent\emph{Used:} Lemma~\ref{ow:A}, Theorems~\ref{vo:thm}, \ref{ow:thm}. So ``one finite computation'' is meant exactly: a finite-dimensional integral with an explicit error.

\paragraph{4. The certificate carried out for the free gauge field.}
\begin{proposition}\label{sc2:free}
In the setting of Theorem~\ref{uq:free} let $a_k=2^{-k}$, $h_{12}=-h_{21}=\chi\ge0$ smooth, not $0$, with compact support in $x_0>0$, and $h_{\mu\nu}=0$ otherwise. For $F=e^{iX(h)}$ there are $C,k_0$ with $|N_{k+1}-N_k|\le C\,4^{-k}$ and $N_{k_0}>\sum_{k\ge k_0}C\,4^{-k}$. So $\inf_{k\ge k_0}N_k>0$.
\end{proposition}
\begin{proof}
Let $R_a=\langle X_a(\theta h)X_a(h)\rangle$. $X_a(h)$ and $X_a(\theta h)$ are jointly Gaussian with the same variance $V_a$, so $\langle\theta\bar FF\rangle=e^{-V_a+R_a}$ and $N=e^{-V_a}(e^{R_a}-1)$. By polarization of Theorem~\ref{uq:free}, $|V_a-V_0|,|R_a-R_0|\le C_1a^2$. All these numbers are bounded, so $|N_k-N_\infty|\le C_24^{-k}$ with $N_\infty=e^{-V_0}(e^{R_0}-1)$, and $|N_{k+1}-N_k|\le\frac54C_24^{-k}$. The tail from $k_0$ is at most $\frac53C_24^{-k_0}$, which tends to $0$. It remains to show $R_0>0$. The components $h_{12}$ see $F_{12}$, whose two-point function in momentum space is $g^2\frac{p_1^2+p_2^2}{p^2}$. The integral over $p_0$ gives, for supports on opposite sides of $x_0=0$,
\[
R_0=g^2\int\frac{d^3\mathbf p}{(2\pi)^3}\,\frac{p_1^2+p_2^2}{2|\mathbf p|}\,\Big|\int_0^\infty dt\,e^{-|\mathbf p|t}\int d^3\mathbf x\,e^{-i\mathbf p\cdot\mathbf x}\chi(t,\mathbf x)\Big|^2 .
\]
The inner integral is continuous in $\mathbf p$ and positive at $\mathbf p=0$. So the integrand is positive near $\mathbf p=0$ off the line $p_1=p_2=0$, and $R_0>0$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{uq:free}. The reflection does not change the sign of $F_{12}$.

\paragraph{5. Ledger.} \emph{Proved:} Theorem~\ref{sc2:main} and Propositions~\ref{sc2:complete}--\ref{sc2:free}, each from the premises it states. \emph{Open for $SU(N)$:} (a), (b) and (c) of Theorem~\ref{sc2:main}. No $\epsilon_k$ is known, so (c) cannot be evaluated at present by any computation. \emph{Reported only:} the simulation of \S\ref{co:sec}, no.~5; it has no force here.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The coupling trajectory, on its own}\label{ct2:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote The comparison of lattices (\S\S\ref{co:sec}, \ref{uq:sec}, \ref{sc2:sec}) says nothing about how fast the coupling moves. This section proves that the first does not imply the second in general, proves what is known about the trajectory without any comparison, and derives the two-loop law from three stated premises. For $SU(N)$ asymptotic freedom of the trajectory is OPEN.

\paragraph{1. Definitions.} $N\ge2$. $\beta(L)$ is the largest $\beta$ with $D_3(\beta;L)\le\frac1{45}$ (\S\ref{uq:sec}, (D2)), and $\beta_k=\beta(2^k)$. For $\beta>0$ let $\kappa(\beta)\in\mathbb N_0\cup\{\infty\}$ be the least $k$ with $D_3(\beta;2^k)\le\frac1{45}$. Since $D_3(\beta;2L)\le43D_3(\beta;L)^2$ by \eqref{vo:rec}, a box that is good stays good when it is doubled. So
\begin{equation}\label{ct2:inv}
\beta_k=\max\{\beta:\ \kappa(\beta)\le k\}.
\end{equation}
$b_0=\frac{11N}{48\pi^2}$, $b_1=\frac{34N^2}{3(16\pi^2)^2}$.

\paragraph{2. Separation.}
\begin{proposition}\label{ct2:sep}
The hypothesis $(\mathfrak U)$, summable steps, and a non-trivial limit do not imply that the coupling moves.
\end{proposition}
\begin{proof}
For the free gauge field all three hold, with $g'=g$ (Theorem~\ref{uq:free}, Proposition~\ref{sc2:free}), and the coupling is constant.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{uq:free}, Proposition~\ref{sc2:free}. \emph{Remark.} The example is not $SU(N)$, so this excludes the general implication only.

\paragraph{3. What is proved for $SU(N)$ without a comparison.}
\begin{theorem}[An upper bound of the trajectory]\label{ct2:upper}
Let $L\ge1$, $\mathsf k_N$ as in Theorem~\ref{ow:thm} and $C'_N$ as in Lemma~\ref{w:lem:plaqenergy}. If $\beta(L)\ge1$, then
\[
\frac{\beta(L)}{1+\log\beta(L)}\ \le\ \frac{2\,C'_N\,\mathsf k_N^2}{0.0013}\;L^2 .
\]
So $\beta(L)\le C_NL^2\log(L+1)$, and the box at coupling $\beta$ has side at least $c_N\sqrt{\beta/\log\beta}$ for large $\beta$.
\end{theorem}
\begin{proof}
Write $\beta=\beta(L)$, $s=\langle\sigma(U_p)\rangle$, so $\langle W_{1\times1}\rangle=1-s$ in the fundamental representation. Theorem~\ref{oa:thm} with $R=T=1$ gives $1-s\le e^{-\sigma_L}$, and $D_3(\beta;L)=\frac1{45}$ gives $m_0L=\log\frac{45}{43}$ and $\sigma_L\ge\frac{0.0013}{\mathsf k_N^2L^2}$ (Lemma~\ref{oa:const}). If $s\le\frac12$, then $\sigma_L\le-\log(1-s)\le2s$, and Lemma~\ref{w:lem:plaqenergy}, which is uniform in the torus and passes to the limit state, gives $s\le C'_N\frac{1+\log\beta}\beta$. Combine. If $s>\frac12$, the same lemma gives $\frac\beta{1+\log\beta}<2C'_N$, which is smaller than the right side, since $\mathsf k_N\ge1$ and $L\ge1$. The other two statements follow by solving for $\beta$ and for $L$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{oa:thm}, Lemmas~\ref{oa:const}, \ref{w:lem:plaqenergy}. This is an unconditional bound in one direction: the coupling cannot run faster than a power of the scale. Asymptotic freedom says $\beta(L)\sim4Nb_0\log L$, which is far below it. In the other direction only $\beta_1<\beta_2<\cdots$ is proved (Theorem~\ref{rt2:thm}(i)). It does not exclude $\lim\beta_k<\infty$.

\paragraph{4. The two-loop law from three premises.} Let $\bar g^2(\beta;L)>0$ be a coupling defined on finite boxes, and $y=\bar g^{-2}$. There are $L_0=2^{j_0}$, $Y_0$, $C$ and $n_0$ such that:
\begin{enumerate}[label=\textup{(R\arabic*)},nosep]
\item \emph{Start.} $|y(\beta;L_0)-\frac\beta{2N}|\le C$ for all large $\beta$.
\item \emph{Step, uniformly in $L=2^jL_0$.} If $y(\beta;L)\ge Y_0$, then $\big|y(\beta;2L)-y(\beta;L)+2b_0\log2+\frac{2b_1\log2}{y(\beta;L)}\big|\le\frac C{y(\beta;L)^2}$.
\item \emph{Exit.} If $j$ is the least number with $y(\beta;2^jL_0)<Y_0$, then $|\kappa(\beta)-j|\le n_0$.
\end{enumerate}
\begin{theorem}[Two-loop trajectory]\label{ct2:two}
Under \textup{(R1)--(R3)}
\[
\beta_k=4Nb_0\,k\log2+\frac{2Nb_1}{b_0}\log k+O(1).
\]
In particular $\beta_k\to\infty$ and $(\mathfrak C1')$ holds.
\end{theorem}
\begin{proof}
Put $B=2b_0\log2$, $E=2b_1\log2$, so $\frac EB=\frac{b_1}{b_0}$. We may take $Y_0$ large, at the price of a larger $n_0$ and $C$: between two values of $Y_0$ there are boundedly many steps, because by (R2) each step lowers $y$ by an amount between $\frac B2$ and $2B+E$ once $Y_0$ is large.

\emph{(1) Number of steps.} Let $y_j=y(\beta;2^jL_0)$ and let $J$ be the least $j$ with $y_j<Y_0$. $J$ is finite because $y_j$ falls by at least $\frac B2$ per step. For $0\le i\le J$ put $z_i=y_{J-i}$. Then $z_0\in[Y_0-2B-E,Y_0)$, and for $i\ge1$
\[
z_i=z_{i-1}+B+\frac E{z_i}+r_i,\qquad|r_i|\le\frac C{z_i^2}.
\]
So $z_i\ge Y_0+\frac B2(i-1)$ for $i\ge1$. Hence $\sum_i|r_i|\le C'$, and $\sum_{l\le i}\frac E{z_l}\le C'(1+\log(i+1))$, so $z_i=Bi+O(\log(i+2))$. Insert this: $\frac1{z_l}=\frac1{Bl}+O\big(\frac{\log(l+1)}{l^2}\big)$, and the errors are summable. So
\[
z_i=Bi+\frac EB\log(i+1)+O(1),
\]
with a bound that depends only on $B,E,C,Y_0$. For $i=J$ and with (R1)
\[
\frac\beta{2N}=BJ+\frac{b_1}{b_0}\log(J+1)+O(1).
\]
\emph{(2) Inversion.} By (R3), $\kappa(\beta)=J+O(1)$. Let $\Psi(k)=2NBk+\frac{2Nb_1}{b_0}\log(k+1)$, which increases with bounded increments. Then $|\beta-\Psi(\kappa(\beta))|\le C''$ for all large $\beta$. In particular $\kappa(\beta)<\infty$ for large $\beta$. If $\kappa(\beta)\le k$, then $\beta\le\Psi(k)+C''$. Conversely, let $\beta=\Psi(k)-C''-1$, with $k$ large. If $\kappa(\beta)\ge k+1$, then $\beta\ge\Psi(k+1)-C''>\Psi(k)-C''$, a contradiction. So $\kappa(\beta)\le k$. By \eqref{ct2:inv}, $\Psi(k)-C''-1\le\beta_k\le\Psi(k)+C''$. Finally $2NB=4Nb_0\log2$ and $\log(k+1)=\log k+O(1)$.
\end{proof}
\noindent\emph{Used:} (R1), (R2), (R3), \eqref{ct2:inv}, and summation. \emph{Status of the premises.} (R1) concerns finitely many integrals at $\beta\to\infty$; it is a matter of Laplace's method once $\bar g$ is chosen, and it is not carried out here. (R2) is OPEN: for each fixed $L$ an expansion exists, and what is missing is a remainder that does not depend on $L$. (R3) is OPEN: it is the passage from weak coupling to the good box in a bounded number of doublings. The numbers $b_0,b_1$ enter only through (R2); nothing in the box theorem produces them.

\paragraph{5. Only one side is needed for bounds in physical units.} \begin{corollary}\label{ct2:one}
If (R1) holds, (R2) holds with ``$y(\beta;2L)-y(\beta;L)\le-2b_0\log2-\frac{2b_1\log2}{y}+\frac C{y^2}$'' only, and (R3) with ``$\kappa(\beta)\le j+n_0$'' only, then $\beta_k\ge4Nb_0k\log2+\frac{2Nb_1}{b_0}\log k-O(1)$.
\end{corollary}
\begin{proof}
The one-sided step gives $z_i\ge z_{i-1}+B+\frac E{z_i}-\frac C{z_i^2}$ for $i\ge1$, $z_0\le Y_0$ or $J=0$. Let $\zeta_i$ solve the equation with equality from $\zeta_0=Y_0-B$; one has $z_1\ge Y_0$, and $u\mapsto u-\frac Eu+\frac C{u^2}$ is increasing for $u\ge Y_0$ large, so $z_i\ge\zeta_{i-1}$ for $i\ge1$ by induction. By step (1) of the theorem $\zeta_i=Bi+\frac EB\log(i+1)+O(1)$. So $\frac\beta{2N}\ge BJ+\frac{b_1}{b_0}\log(J+1)-O(1)$ and $\kappa(\beta)\le J+n_0$, that is $\beta\ge\Psi(\kappa(\beta))-C''$. The converse part of step (2) uses only this inequality.
\end{proof}
\noindent\emph{Used:} the proof of Theorem~\ref{ct2:two}. This is $(\mathfrak C1')$, the condition for a gap and a string tension bounded below in units of $\Lambda$.

\paragraph{6. Ledger.} \emph{Proved:} Proposition~\ref{ct2:sep}; Theorem~\ref{ct2:upper}, for $SU(N)$, from the area law of the box; Theorem~\ref{ct2:two} and Corollary~\ref{ct2:one} from their premises. \emph{Open:} (R2), (R3), hence $\beta_k\to\infty$ and the two-loop law. \emph{Reported only:} the values of $b_0,b_1$, and the measured steps of \S\ref{co:sec}, no.~5.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Two turned refinements of one lattice: the missing estimate for rotations}\label{cs:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked to pursue the comparison of rotated refinements first. Here the comparison is made between two fine lattices of the \emph{same} spacing and the \emph{same} coupling, which share a sublattice. No coupling has to be matched. The error is an exact formula with two terms, and the terms of dimension at most $5$ that could spoil rotations are excluded by symmetry. The estimate that is left for $SU(N)$ is $(\mathfrak V)$ below. It is OPEN.

\paragraph{1. Definitions.} $\R^4=\C^2$ with coordinates $(z_1,z_2)$; $M$ is multiplication by $2+i$ in both planes, $M=\sqrt5\varrho$; $\sigma(z_1,z_2)=(\bar z_1,\bar z_2)$. For $a=2^{-k}$ put
\[
\Gamma=a\Z^4,\qquad C=M\Gamma\subset\Gamma\ \text{(index }25),\qquad s=\varrho\sigma\varrho^{-1},\qquad R=\varrho^2 .
\]
$E_k$ is the state of \S\ref{cp:sec}, no.~1, for the Wilson theory on $\Gamma$ at a coupling $\beta_k$; any sequence $\beta_k$ with a good box in units $2^k$ is allowed. The theory on $R\Gamma$ at the same coupling has the expectations $f\mapsto E_k(R^{-1}f)$, with $f=(f_1,\dots,f_n)$, $f_i\in C_c(G)$, and the observables $F_f$ of Theorem~\ref{xr:cont}. Its difference from the first is
\[
\Delta_k(f)=E_k(f)-E_k(R^{-1}f).
\]
\begin{lemma}[Common sublattice]\label{cs:geo}
$s$ is a symmetry of $C$, $s\Gamma=R\Gamma$, and $C\subset\Gamma\cap R\Gamma$. $R$ is the turn by $2\phi$, $\cos2\phi=\frac35$, in both planes. The group $H$ of order $32$ generated by $z_1\mapsto iz_1$, $z_2\mapsto iz_2$ and $(z_1,z_2)\mapsto(z_2,z_1)$ consists of symmetries of both $\Gamma$ and $C$, and $-1\in H$.
\end{lemma}
\begin{proof}
$\sigma\Gamma=\Gamma$, so $sC=\varrho\sigma\varrho^{-1}\sqrt5\varrho\Gamma=C$. $\sigma\varrho^{-1}=\varrho\sigma$ gives $s=\varrho^2\sigma$ and $s\Gamma=R\Gamma$. $C=sC\subset s\Gamma$. $\varrho$ is multiplication by $\frac{2+i}{\sqrt5}$ and $(\frac{2+i}{\sqrt5})^2=\frac{3+4i}5$. The three generators preserve $\Gamma$ and commute with $M$, so they preserve $C$. The first two generate a group of order $16$, normalized by the third, which contains $-1$.
\end{proof}
\noindent\emph{Used:} (D1) of \S\ref{uq:sec}.

\paragraph{2. One coupling is enough.}
\begin{theorem}\label{cs:equiv}
The following are equivalent: \textup{(a)} $\Delta_k(f)\to0$ for all $f$; \textup{(b)} $(\mathfrak C3)$; \textup{(c)} every subsequential limit of the $E_k$ is invariant under all motions of $\R^4$. $(\mathfrak U)$, Hypothesis~\ref{co:U}, implies them.
\end{theorem}
\begin{proof}
\emph{Compactness is proved, not assumed.} $|E_k(f)|\le\prod_i\|f_i\|_1$, (P2) of \S\ref{uq:sec} is uniform in $k$, and $L^1(G)$ is separable. A diagonal choice over a countable dense set of families gives, for every sequence of $k$, a subsequence along which $E_k(f)\to S(f)$ for all $f$. $S$ is continuous, and invariant under translations and the hypercubic group.
(a)$\Rightarrow$(c): $S$ is invariant under $R$. Let $P$ be $(z_1,z_2)\mapsto(z_1,\bar z_2)$, which is hypercubic. $R\,PRP$ is the turn by $4\phi$ in the first plane and the identity in the second. $\phi/\pi$ is irrational (Corollary~\ref{w:cor:onerot}), so its powers are dense in the turns of this plane. The permutations of the axes give the other planes. By continuity $S$ is invariant under $SO(4)$, and so under all motions.
(b)$\Rightarrow$(c) is the same argument (Theorem~\ref{rf:thm}(i)).
(c)$\Rightarrow$(a),(b): if $E_k(f)-E_k(g^{-1}f)$ did not tend to $0$ for some $f$ and some rotation $g$, a subsequence would stay away from $0$, and a further one would converge to $S(f)-S(g^{-1}f)=0$.
$(\mathfrak U)$ implies $(\mathfrak C3)$ by Theorem~\ref{co:rot}.
\end{proof}
\noindent\emph{Used:} Lemma~\ref{cs:geo}, (P2), Corollary~\ref{w:cor:onerot}, Theorem~\ref{co:rot}. \emph{Compared with $(\mathfrak U)$:} the second sequence of couplings and the uniqueness of the limit are no longer in the premise. By Theorem~\ref{uq:equiv}, $(\mathfrak U)$ for all sequences contains both.

\paragraph{3. The error as an exact formula.} Work on the torus $\R^4/mC$, $m\in\mathbb N$, which carries $\Gamma$, $R\Gamma$ and $C$, and which $s$ maps to itself. $\mu$ and $\mu^R$ are the Wilson measures on $\Gamma$ and $R\Gamma$ at coupling $\beta$. \emph{Blocking.} For a link $e$ of $C$ choose at random, with equal probability and independently, one of the shortest paths in $\Gamma$ between its ends (there are three, of length $3$), and let $W_e$ be the product along it. Let $h>0$ be a smooth central function on $SU(N)$ with $h(g)=h(g^{-1})$, $\int h=1$. Given $W$, let the $V_e$ be independent with densities $h(V_eW_e^{-1})$. The law $\nu$ of $V$ has a smooth positive density $e^{-A}$ with respect to the product Haar measure on the links of $C$. For a bounded observable $F$ of $\mu$ let $G(V)=\E[F\mid V]$. On $R\Gamma$ do the same, with density $e^{-A^R}$ of the law $\nu^R$, and with $F^R$, $G^R$ the corresponding observable (for $F=\prod F_{f_i}$, the same $f$ on $R\Gamma$). Put
\[
A_\pm=\tfrac12(A\pm A\circ s),\quad \nu_t=\tfrac1{Z_t}e^{-A_+-tA_-},\quad G_t=\tfrac{1+t}2G+\tfrac{1-t}2G^R,\qquad -1\le t\le1 .
\]
\emph{Conventions.} $\nu_t$ is a density with respect to the product Haar measure $dV$, which does not depend on $t$ and is invariant under $s$; $Z_t=\int e^{-A_+-tA_-}dV\in(0,\infty)$. $A=A_++A_-$, so $\nu_1=\nu$, and $s_*\nu_1=\nu_{-1}$. There are no counterterms. The reading $G_t$ depends on $t$, linearly, with $\partial_tG_t=\frac12(G-G^R)$; this is the origin of the factor $\frac12$. The space is a finite product of compact groups and $A$ is smooth, so differentiation under the integral needs no assumption.
\begin{theorem}\label{cs:formula}
$A^R=A\circ s$. $A$ is gauge invariant and invariant under $H$ and the translations of $C$. For every $\beta$, $m$ and $F$
\[
\langle F\rangle_\mu-\langle F^R\rangle_{\mu^R}=\frac12\int_{-1}^1\nu_t\big(G-G^R\big)\,dt-\int_{-1}^1\Cov_{\nu_t}\big(G_t,A_-\big)\,dt .
\]
\end{theorem}
\begin{proof}
$s$ maps $\Gamma$ to $R\Gamma$ and $C$ to $C$ (Lemma~\ref{cs:geo}). It maps plaquettes to plaquettes and shortest paths to shortest paths, and $h$ does not see the orientation. So it carries $\mu$ to $\mu^R$ and $\nu$ to $\nu^R$, and since $s^2=1$ and Haar measure is invariant, $A^R=A\circ s$. The same argument with an element of $H$ or a translation of $C$, which preserve $\Gamma$ and $C$, gives the invariance of $A$. A gauge transformation of $C$ extends to one of $\Gamma$, and $h$ is central. Now $\nu_1=\nu$, $\nu_{-1}=\nu^R$, $G_1=G$, $G_{-1}=G^R$, so the left side is $\nu_1(G_1)-\nu_{-1}(G_{-1})=\int_{-1}^1\frac d{dt}\nu_t(G_t)dt$. $A_-$ is bounded and smooth on a compact space, and $\frac d{dt}\nu_t(G_t)=\nu_t(\frac{G-G^R}2)-\Cov_{\nu_t}(G_t,A_-)$.
\end{proof}
\noindent\emph{Used:} Lemma~\ref{cs:geo}, invariance of the Haar measure. So the failure of rotations has exactly two sources: the part of the block action that is \emph{odd} under the reflection $s$ of the common lattice, and the difference of two readings, on $\Gamma$ and on $R\Gamma$, of the same block field.

\paragraph{4. What symmetry excludes.} Local terms are polynomials in the curvature $F_{\mu\nu}(x)\in\mathfrak{su}(N)$ and its covariant derivatives, under a trace or a product of traces; the dimension counts $2$ for $F$ and $1$ for $D$. \emph{Scope.} $H$ is the group of Lemma~\ref{cs:geo}, acting on the vector indices, and $s$ acts on them as the element $s\in O(4)$, $\det s=1$; neither acts on the color indices. No parity, time reversal or charge conjugation is imposed, so terms that are odd under them, such as $\operatorname{tr}F\tilde F$, are included. Nothing is divided out in (i): no total derivatives and no equations of motion. So (i) holds in every quotient as well.
\begin{theorem}[No odd term up to dimension five]\label{cs:dim}
\textup{(i)} Every local term of dimension at most $5$ that is invariant under $H$ is invariant under $s$. \textup{(ii)} In dimension $6$ this is false: the $H$-invariant $O_6=\sum_{\mu,\nu}\operatorname{tr}\big[(D_\mu F_{\mu\nu})(D_\mu F_{\mu\nu})\big]$, in the axes of $\Gamma$, with no sum over $\mu$ inside a factor, is not invariant under $s$. \textup{(iii)} The difference $O_6\circ s-O_6$ is not a sum of total derivatives and of terms with the factor $\mathcal E_\nu=\sum_\mu D_\mu F_{\mu\nu}$. So it is not removed by the equations of motion.
\end{theorem}
\begin{proof}
A term of dimension $d$ has $d$ vector indices. For odd $d$ it changes sign under $-1\in H$, so it is $0$. Since each $F$ counts $2$, a term of dimension at most $5$ has at most two factors in $\mathfrak{su}(N)$. The adjoint representation is irreducible and not trivial, so there is no invariant linear form, and the only invariant bilinear form is $\operatorname{tr}XY$. So terms with one $F$ are $0$, and there are no products of traces below dimension $8$. In dimension $4$ there remain the $\operatorname{tr}F_{\mu\nu}F_{\rho\lambda}$, a symmetric form in $F$. Take $F$ in the basis
\[
f_1=F(\partial_{x_1},\partial_{y_1}),\quad f_2=F(\partial_{x_2},\partial_{y_2}),\quad u=F(\partial_{z_1},\partial_{z_2}),\quad v=F(\partial_{z_1},\partial_{\bar z_2}),
\]
with the conjugates $\bar u,\bar v$. Under $(i^p,i^q)\in H$, $f_1,f_2$ are fixed, $u$ is multiplied by $i^{p+q}$ and $v$ by $i^{p-q}$. So $f_ju$, $f_jv$ are not invariant. $u^2$ and $v^2$ are multiplied by $(-1)^{p+q}$, $uv$ by $(-1)^p$, $u\bar v$ by $(-1)^q$, and they are not invariant; the same holds for the conjugates. The exchange of the planes takes $f_1^2-f_2^2$ to its negative. So the invariant terms are the combinations of
\[
\operatorname{tr}(f_1^2+f_2^2),\quad\operatorname{tr}f_1f_2,\quad\operatorname{tr}u\bar u,\quad\operatorname{tr}v\bar v .
\]
$s$ is $z_j\mapsto\alpha\bar z_j$ with $|\alpha|=1$ in both planes. It takes $f_j$ to $-f_j$, $u$ to $\bar u$ and $v$ to $\bar v$, up to factors of modulus $1$. So it fixes all four.

\emph{Dimension $6$.} $O_6$ is invariant under all symmetries of $\Gamma$. Since $\sigma$ is one of them and $s=R\sigma$, $O_6\circ s=O_6$ would give $O_6\circ R=O_6$. Take an abelian field at the origin with $\partial_1F_{13}=1$ and all other derivatives zero ($A_3=\frac12x_1^2$, axes $x_1,y_1,x_2,y_2$ numbered $1$ to $4$). Then $O_6=1$ in units of the trace. The turned field is $F=(n\cdot x)\,n\wedge n'$, with $n=(\frac35,\frac45,0,0)$, $n'=(0,0,\frac35,\frac45)$. So $\partial_\mu F_{\mu\nu}=n_\mu^2n'_\nu$ for each $\mu$, and $O_6=n_1^4+n_2^4=\frac{337}{625}\ne1$. These are values at the origin; nothing is integrated.

\emph{(iii).} As in (ii), $\sigma$ preserves $O_6$ and $s=R\sigma$, so it is enough to compare $O_6$ on a field and on the turned one. Take the part of second order in the potential, on $A_\nu e^{ip\cdot x}$ and $A'_\nu e^{-ip\cdot x}$, with values in one direction of $\mathfrak{su}(N)$ and with complex $p,A,A'\in\C^4$, which is allowed for polynomials. Let $p\cdot p=0$ and $p\cdot A=p\cdot A'=0$. Then $\mathcal E$ vanishes to first order on both, so terms with a factor $\mathcal E$ give $0$, and so do total derivatives, because the momenta add to $0$. With $f_{\mu\nu}=p_\mu A_\nu-p_\nu A_\mu$ and $f'$ in the same way,
\[
\sum_{\mu,\nu}p_\mu^2f_{\mu\nu}f'_{\mu\nu}=\Big(\sum_\mu p_\mu^4\Big)A\cdot A' ,
\]
because the other terms of the product contain $p\cdot p$, $p\cdot A$ or $p\cdot A'$. For $p=(1,0,i,0)$, $A=A'=(0,1,0,0)$ this is $2$. For the turned field $Rp=(n,in)$ with $n=(\frac35,\frac45)$, and $A\cdot A'$ is unchanged, so it is $2\cdot\frac{337}{625}$.
\end{proof}
\noindent\emph{Used:} Lemma~\ref{cs:geo}, Schur's lemma. The square of the equation of motion is $\sum_\nu\operatorname{tr}\mathcal E_\nu^2$, with the sum over $\mu$ inside. It is invariant under $O(4)$, and it is not $O_6$. This is a statement on polynomials. It does \emph{not} say that $A_-$ is small. It says which terms $A_-$ could contain if $A$ has a local expansion: none that is relevant or marginal, and the first one is suppressed by $a^2$. In particular no coefficient of such a term has to be tuned. Contributions that are not polynomials in $F$, such as the action of a thin vortex sheet, are not covered; see \S\ref{vs2:sec}.

\paragraph{5. The missing estimate.}
\begin{hypothesis}[$(\mathfrak V)$]\label{cs:V}
For all $f$ there are $W_f<\infty$ and $\kappa_k(f)\to0$, and for each $k$ and all large $m$ a decomposition $A_-=\sum_{x\in C/mC}q_x$ and weights $w_x\ge0$ with $a^4\sum_xw_x\le W_f$, such that for $|t|\le1$
\[
\textup{(V1)}\ \ |\Cov_{\nu_t}(G_t,q_x)|\le\kappa_k(f)\,a^4w_x,\qquad \textup{(V2)}\ \ \Big|\frac12\int_{-1}^1\nu_t(G-G^R)\,dt\Big|\le\kappa_k(f).
\]
\end{hypothesis}
\begin{theorem}\label{cs:cond}
$(\mathfrak V)$ gives $|\Delta_k(f)|\le(2W_f+1)\kappa_k(f)$, and so $(\mathfrak C3)$. With $(\mathfrak C4)$ the conclusions of Theorem~\ref{rf:thm} hold for the observables of Theorem~\ref{xr:cont}.
\end{theorem}
\begin{proof}
In Theorem~\ref{cs:formula} the first term is at most $\kappa_k$ and the second at most $2\sum_x\kappa_ka^4w_x\le2W_f\kappa_k$. Let $m\to\infty$; by Theorem~\ref{tu:torus} the means on $\R^4/mC$ tend to $E_k$, on $\Gamma$ and on $R\Gamma$. Then use Theorem~\ref{cs:equiv}, and Theorems~\ref{rf:thm}, \ref{xr:cont}.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{cs:equiv}, \ref{cs:formula}, \ref{rf:thm}, \ref{xr:cont}, \ref{tu:torus}. \emph{Reading.} There are about $a^{-4}$ sites in a fixed box, so (V1) with $\kappa_k$ only bounded is the marginal case, and any gain suffices. If such contributions are negligible, Theorem~\ref{cs:dim} suggests $\kappa_k\sim a^2$ up to logarithms, which is far more than is needed. For the free field the gain $a^2$ of $\Delta_k$ is a theorem (Theorem~\ref{uq:free}).

\paragraph{6. What stands in the way for $SU(N)$.} (i) That $A_-$ is a sum of local terms with decaying tails, uniformly in $k$. This is a statement on \emph{one} block step of ratio $\sqrt5$, but at the coupling $\beta_k$ and for all fields, large ones included. For fixed $m$ and $\beta\to\infty$ it is an expansion around flat fields; uniformity in $m$ is what is not known. (ii) One step reaches the scale $\sqrt5a$ only. The covariance in (V1) is between $q_x$ at that scale and $G_t$ at scale $1$, under $\nu_t$. That it scales like the dimension of $q_x$ is the ultraviolet problem, in the form of one insertion. (iii) $\nu_t$ for $|t|<1$ is not a Wilson measure, and the clustering of Theorem~\ref{vo:thm} is known for $\nu_{\pm1}$ only. The torus $\R^4/mC$ is turned against $\Gamma$; this is no obstacle (\S\ref{tu:sec}). Example~(b) of \S\ref{co:sec}, no.~3, shows that these points are needed: there an odd term of dimension $4$ exists, because the fields carry an index that the group permutes.

\paragraph{7. Ledger.} \emph{Proved:} Lemma~\ref{cs:geo}; Theorems~\ref{cs:equiv}, \ref{cs:formula}, \ref{cs:dim}, for $SU(N)$ and without an open premise; Theorem~\ref{cs:cond} from $(\mathfrak V)$. \emph{Open:} $(\mathfrak V)$, points (i) to (iii). \emph{Reported only:} $\kappa_k\sim a^2$. \emph{Strengthened:} Theorem~\ref{co:rot}, since one coupling suffices.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The center integer in a twist surface: where it is exact and where it breaks}\label{ci:sec}
\hdl{i}{The center integer is exact in the interior of a twist surface and along it.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for a conditional theorem on the continuum limit of the twist observable on a $2$-surface, with positive susceptibility, and for the error of the integer in the interior, at the boundary, along the surface and across it. The first part is DISPROVED for closed surfaces: the susceptibility of a closed twist is $0$ in infinite volume. The errors are computed below, and the conditional theorem is restated with the right observable.

\paragraph{1. Definitions.} $\omega=e^{2\pi i/N}$, $\sigma(U)=1-\frac1N\Re\Tr U$. A \emph{twist} is a $2$-cochain $z$ on the plaquettes with values in $\Z_N$ and finite support, and $\mathscr W_z=\exp\big(-\beta\sum_p[\sigma(\omega^{z_p}U_p)-\sigma(U_p)]\big)>0$. On the dual lattice $z$ is a surface $\Sigma$ with weights in $\Z_N$. $\delta z$ is a function on the cubes; dually it is the boundary $\partial\Sigma$. $z$ is \emph{closed} if $\delta z=0$ and \emph{contractible} if $z=\delta\lambda$ for a $1$-cochain $\lambda$ of finite support. In infinite volume every closed $z$ of finite support is contractible. $\langle\cdot\rangle$ is a finite torus or a limit of tori.

\paragraph{2. Interior, along the surface, across it, boundary.}
\begin{theorem}\label{ci:four}
At every $\beta>0$ and every spacing:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Along the surface: no error.} $\langle\mathscr W_{z+\delta\lambda}\,O\rangle=\langle\mathscr W_z\,O^\lambda\rangle$, $O^\lambda(U)=O(\omega^{-\lambda}U)$. So $\langle\mathscr W_z\rangle$ depends only on $\delta z$ and, on a torus, on the class of $z$. $\Sigma$ can be moved freely with its boundary fixed.
\item \emph{Interior: no error.} If $z$ is contractible, $\langle\mathscr W_z\rangle=1$.
\item \emph{Across the surface: an integer.} If $z=\delta\lambda$ and $C_i$ are lattice loops in representations of $N$-ality $q_i$, then $\langle\mathscr W_z\prod_iW_{C_i}\rangle=\omega^{-\sum_iq_i\lambda(C_i)}\langle\prod_iW_{C_i}\rangle$, and $\lambda(C_i)\in\Z_N$ is the linking number of $C_i$ and $\Sigma$. For the smoothed averages $F_f$ of Theorem~\ref{xr:cont} let $\mathcal N_\Sigma$ be the set of $g$ for which the ball of radius $3\rho$ about $g0$ meets a plaquette of $z$. Then
\[
\Big|\Big\langle\mathscr W_z\prod_{i=1}^nF_{f_i}\Big\rangle-\Big\langle\prod_{i=1}^nF_{f_i}\Big\rangle\Big|\le2\sum_i\big\|f_i\mathbf1_{\mathcal N_\Sigma}\big\|_1\prod_{j\ne i}\|f_j\|_1 .
\]
The left side is $0$ if the $f_i$ vanish on $\mathcal N_\Sigma$.
\item \emph{Boundary: the integer breaks.} If $(\delta z)_c=m\ne0$, then for every configuration $\sum_{p\subset\partial c}\sigma(\omega^{z_p}U_p)\ge\frac13\sin^2\frac{\pi m}N$. On a fixed finite lattice, if $n$ such cubes have no plaquette in common, $-\log\langle\mathscr W_z\rangle\ge\frac{\beta n}3\sin^2\frac\pi N-C(1+\log\beta)$ for $\beta\ge1$, with $C$ depending on the lattice.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $\sigma(\omega^{z_p+(\delta\lambda)_p}U_p)=\sigma(\omega^{z_p}(\omega^\lambda U)_p)$. Substitute $U'=\omega^\lambda U$, which preserves the Haar measure. For limits of tori use that all supports are finite. (ii) is (i) with $z=0$, $O=1$. (iii) $W_C(\omega^{-\lambda}U)=\omega^{-q\lambda(C)}W_C(U)$, and $\lambda(C)$ is the sum of $z$ over a surface spanned by $C$. For $F_f$: if $g\notin\mathcal N_\Sigma$, then $\delta\lambda=0$ in the ball, so there $\omega^\lambda$ is a gauge transformation with values in the center, and $\Phi(g)$, which is gauge invariant and depends on the links in the ball only, does not change. Split $f_i=f_i\mathbf1_{\mathcal N_\Sigma}+f'_i$. For the $f_i'$ the two expectations agree by (i). The rest is at most the sum on the right, once for each expectation, because $|F_f|\le\|f\|_1$, $\mathscr W_z>0$ and $\langle\mathscr W_z\rangle=1$. (iv) Let $g_1,\dots,g_6$ be the $\omega^{z_p}U_p$ of the faces, transported to one corner and oriented. By the lattice Bianchi identity their product, in a suitable order, is $\omega^{\pm m}$. In the Hilbert--Schmidt norm $\|1-g\|^2=2N\sigma(g)$, so
\[
2\sqrt N\,\big|\sin\tfrac{\pi m}N\big|=\|1-\omega^{\pm m}\|\le\sum_i\|1-g_i\|\le\Big(6\cdot2N\sum_i\sigma(g_i)\Big)^{1/2}.
\]
So $\int e^{-\beta\sum_p\sigma(\omega^{z_p}U_p)}\le e^{-\beta n\sin^2(\pi/N)/3}$, and the untwisted integral is at least $c\,\beta^{-C'}$, from the links at distance at most $\beta^{-1/2}$ from $1$.
\end{proof}
\noindent\emph{Used:} invariance of the Haar measure, Theorem~\ref{xr:cont}, the Bianchi identity. \emph{Reading.} The integer does not break in the interior or along the surface, at any spacing. Across the surface it counts linking for thin loops, and for smoothed ones the uncertainty lies in a collar of width $3\rho$; it does not grow when the spacing goes to $0$. At the boundary it breaks at a cost of order $\beta$ per unit of boundary. A twist with boundary is a 't~Hooft loop. It needs a renormalization, which is not done here. A bound as in (iv), uniform in the volume and along $\beta_k$, is OPEN.

\paragraph{3. The certificate fails for a closed twist.} For $F$ at positive time $N(F)=\langle\theta\bar FF\rangle-|\langle F\rangle|^2$.
\begin{theorem}\label{ci:zero}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $z$ is contractible with support at positive time, $N(\mathscr W_z)=0$ at every coupling. In the reconstructed space $\mathscr W_z\Omega=\Omega$.
\item On the torus $s^4$, $s=2^h\cdot2L$, $D_3(\beta;L)\le\frac1{45}$, let $\mathscr W_\tau$ be the closed twist at one time that wraps the torus, that is, $\langle\mathscr W_\tau\rangle=Z^\tau/Z$ with $\tau$ an electric twist. Then $0\le N(\mathscr W_\tau)\le0.11\,e^{-m_0s/2}$.
\end{enumerate}
So for no closed twist can the condition of Proposition~\ref{co:finite} hold in infinite volume.
\end{theorem}
\begin{proof}
(i) $\mathscr W_z$ is real, and $\theta\mathscr W_z\,\mathscr W_z=\mathscr W_{z'}$ with $z'=\theta z+z$, since the supports are disjoint. $z'$ is contractible. By Theorem~\ref{ci:four}(ii), $N=1-1=0$. $N(\mathscr W_z)$ is the squared norm of the component of $\mathscr W_z\Omega$ orthogonal to $\Omega$, and $\langle\mathscr W_z\rangle=1$. (ii) $\mathscr W_\tau$ inserts the unitary $\Omega_\tau$ in the trace (Lemma~\ref{ow:A}), which commutes with $\mathsf T$, so $\langle\theta\bar{\mathscr W}_\tau\mathscr W_\tau\rangle=\Tr(\Omega_\tau^*\Omega_\tau\mathsf T^s)/\Tr\mathsf T^s=1$. With $R_\tau=Z^\tau/Z\in(0,1]$, $N=1-R_\tau^2\le2(1-R_\tau)\le4x(s)\le0.108\,\Omega$, and $\Omega=e^{-m_0s/2}$ for equal sides.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{ci:four}, Lemma~\ref{ow:A}. This is not a sign of a trivial theory. A closed twist is the operator of a symmetry, and the vacuum is invariant under it. Its content is the linking phase in Theorem~\ref{ci:four}(iii), and the weights of the flux sectors on a finite box, where the area law comes from. The visible state $(\mathfrak C4)$ has to be looked for with the $F_f$.

\paragraph{4. The conditional theorem with the right observables.}
\begin{theorem}\label{ci:caps}
Let $N\ge2$ and assume \textup{(a)--(c)} of Theorem~\ref{sc2:main}, with $F$ in \textup{(c)} one of the $F_f$. Then the conclusions of that theorem hold. Moreover, let $\Sigma\subset\R^4$ be a compact closed surface, $z_k$ contractible twists on $2^{-k}\Z^4$ with plaquettes within $c2^{-k}$ of $\Sigma$. Then
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\langle\mathscr W_{z_k}\rangle_k=1$ and $N_k(\mathscr W_{z_k})=0$ for all $k$;
\item if the $f_i$ vanish where the ball of radius $3\rho$ about $g0$ comes within some $\delta>0$ of $\Sigma$, then $\langle\mathscr W_{z_k}\prod F_{f_i}\rangle_k\to S(\prod F_{f_i})$, for every such $\Sigma$, and also for $g\Sigma$, $gf_i$ with any motion $g$.
\end{enumerate}
\end{theorem}
\begin{proof}
The first part is Theorem~\ref{sc2:main}. (i) is Theorem~\ref{ci:zero}(i), after a translation to positive time. (ii) For $c2^{-k}<\delta$ Theorem~\ref{ci:four}(iii) gives equality with $S_k(\prod F_{f_i})$, which converges by (a); the limit is invariant.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{sc2:main}, \ref{ci:four}, \ref{ci:zero}. The second part needs no error bound for the twist: its refinement error is exactly $0$. All premises that are open are those on the $F_f$.

\paragraph{5. Quantifiers and uniformities.}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{Proposition~\ref{sc2:complete}} is existential. The bounds $\epsilon_j$ are made from $N_\infty$, for a subsequence. Convergence does not give summable steps: $N_k=1+\sum_{j\le k}\frac{(-1)^j}j\to1-\log2>0$ has infinite total variation.
\item \emph{Theorem~\ref{sc2:main}.} $\epsilon_k(F)$ and $\epsilon_k(\theta\bar FF)$ are the bounds of (a) for these two expectations themselves, not for substitutes. $\theta\bar F_f$ is again of the form $F_{f'}$ if the reversed loop belongs to the class, which is assumed.
\item \emph{Proposition~\ref{sc2:torus}.} Periodic boundary conditions; the extent of a support is the side of the smallest cube that contains it; at $D_3(\beta;L)=\frac1{45}$ one has $m_0L=\log\frac{45}{43}$. In units of the box this does not depend on $k$, the volume or $N$. It is not uniform in $\beta$ at fixed $L$. The constants $222$, $256$ do not depend on $N$; $\mathsf k_N$ in the string tension does. The numbers are large: the condition needs $s\ge488L$, and an error $3\cdot222\,e^{-m_0s/4}\le0.006$ in $N$ needs $s=1024L$.
\item \emph{Theorem~\ref{uq:equiv}} is stated for all pairs of diverging sequences, as the Cauchy argument needs. In (P2) $L$ is the number of lattice steps in the box, so uniformity in $L$ is uniformity in the spacing; the volume is already infinite. $\beta(L)$ is fixed by $D_3$ alone and is the same for all observables. The turns generate a dense subgroup of $SO(4)$, and the reflections of the cubic group give $O(4)$.
\item \emph{Clustering does not give refinement.}
\end{enumerate}
\begin{proposition}\label{ci:noref}
Uniform clustering, a uniform gap and reflection positivity, uniform in spacing and volume, do not imply that expectations along two sequences of refinements have the same limit.
\end{proposition}
\begin{proof}
In the example of Theorem~\ref{uq:no} use $c=2$ for even $k$ and $c=3$ for odd $k$. All bounds are uniform. The limit of the variance for even and odd $k$ is the integral of $|\hat h|^2K$ with two functions $K$ that differ, the first being larger wherever some $p_\nu\ne0$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{uq:no}. So control of the geometric sum at large distance cannot replace premise (a). The two are different limits.

\paragraph{6. Ledger.} \emph{Proved, for $SU(N)$ and without an open premise:} Theorems~\ref{ci:four}, \ref{ci:zero}. \emph{Proved from premises:} Theorem~\ref{ci:caps}. \emph{Proved, not on a gauge theory:} Proposition~\ref{ci:noref}. \emph{Disproved:} a positive susceptibility of a closed twist in infinite volume. \emph{Open:} (a)--(c) of Theorem~\ref{sc2:main}; the renormalized 't~Hooft loop.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Turned tori: the pushforward, what it cannot give, and a proof by positivity}\label{tu:sec}
\hdl{iv}{Turned and straight tori give the same infinite-volume state.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked to establish or disprove the pushforward of the Wilson measure under $[x]\mapsto[sx]$, with periods and twists, and to use semidefiniteness. The pushforward is an exact identity. It compares $\Gamma$ with $R\Gamma$, and so it is a form of the rotation question and not of the turned torus. The turned torus is treated by positivity of the transfer matrix, and that part of Hypothesis~\ref{cs:V} is now PROVED. Notation of \S\ref{cs:sec}.

\paragraph{1. The pushforward is exact.} For $l\in\mathbb N$, $l\ge2$, let $\Phi:\Gamma/l\Gamma\to R\Gamma/lR\Gamma$, $\Phi([x])=[sx]$. For a $2$-cochain $z$ with values in $\Z_N$ let $\mu^z$ be the Wilson measure with the twist $z$ (\S\ref{ci:sec}), and $Z^z$ its partition function.
\begin{theorem}\label{tu:push}
$\Phi$ is a well-defined bijection that takes plaquettes to plaquettes. For every $\beta$, $l$ and $z$, $\Phi_*\mu^z_{\Gamma/l\Gamma}=\mu^{\Phi_*z}_{R\Gamma/lR\Gamma}$, and the partition functions agree. If $z$ is closed and has the fluxes $k_{\mu\nu}\in\Z_N$ through the coordinate $2$-tori of $\Gamma$, then $\Phi_*z$ has the fluxes $\epsilon_\mu\epsilon_\nu k_{\mu\nu}$ through the $2$-tori spanned by $Re_\mu,Re_\nu$, with $\epsilon=(1,-1,1,-1)$.
\end{theorem}
\begin{proof}
$s$ is linear and $s\Gamma=R\Gamma$, so $s(l\Gamma)=lR\Gamma$, and $s^{-1}=s$ gives the inverse. $s$ is an isometry, so nearest neighbours and plaquettes go to such. The action $\sum_p\sigma(\omega^{z_p}U_p)$ does not depend on the orientation chosen for $p$, because $z$ changes sign with it and $\sigma(U^{-1})=\sigma(U)$. The Haar measure is preserved. The flux of $\Phi_*z$ through the torus spanned by $se_\mu,se_\nu$ is $k_{\mu\nu}$, and $se_\mu=R\sigma e_\mu=\epsilon_\mu Re_\mu$.
\end{proof}
\noindent\emph{Used:} Lemma~\ref{cs:geo}, invariance of the Haar measure. The boundary conditions are periodic, and nothing about them is lost.

\paragraph{2. What it says about the limits.} Let $a_l=\E_{\Gamma/l\Gamma}[F_f]$, $b_l=\E_{R\Gamma/lR\Gamma}[F_f]$ with the same $f$ on both lattices, and $\delta_l=a_l-b_l$.
\begin{proposition}[K.~Whitford-Pollard]\label{tu:lim}
If $a_l\to L_0$ and $b_l\to L_1$, then $L_0=L_1$ if and only if $\delta_l\to0$. If $\Phi_*\mu=\mu'$, then $|\E_\mu[F]-\E_{\mu'}[F']|\le\|F'-F\circ\Phi^{-1}\|_{L^1(\mu')}$.
\end{proposition}
\begin{proof}
$\delta_l\to L_0-L_1$. For the second, $\E_\mu[F]=\E_{\mu'}[F\circ\Phi^{-1}]$.
\end{proof}
\noindent Here $F_f\circ\Phi^{-1}=F_{sf}$ on $R\Gamma$. By Theorem~\ref{tu:push} $b_l=\E_{\Gamma/l\Gamma}[F_{sf}]$. So at fixed spacing $\delta_l\to E_k(f)-E_k(sf)=\Delta_k(f)$: the statement $L_0=L_1$ at fixed $k$ is $\Delta_k(f)=0$, invariance under rotations at a fixed spacing. Nothing forces it. It is needed only for $k\to\infty$. The next theorem shows that the $L^1$ criterion cannot be used for this.
\begin{theorem}[The $L^1$ criterion holds only in a trivial limit]\label{tu:nogo}
Let the gap be uniform, as on the trajectory $\beta_k$. If $E_k|F_f-F_{sf}|\to0$ for all $f\in C_c(G)$, then $\operatorname{Var}_k(F_f)\to0$ for all $f$, and $(\mathfrak C4)$ is false.
\end{theorem}
\begin{proof}
Let $y\in5\Z^4$ with $sy\ne y$, $\tau$ the translation by $y$, and $v=y-sy$. The matrix of $s$ has entries in $\frac15\Z$, so $v\in\Z^4$, $v\ne0$. $E_k$ is invariant under $\tau$, so also $E_k|F_h-F_{\tau s\tau^{-1}h}|=E_k|F_{\tau^{-1}h}-F_{s\tau^{-1}h}|\to0$ for all $h$. $\tau s\tau^{-1}s$ is the translation by $v$. With $h=sf$ and the hypothesis for $f$, $E_k|F_f-F_{f+v}|\to0$, where $f+v$ is $f$ translated. For fixed $n$, adding $n$ such steps, $E_k|F_f-F_{f+nv}|\to0$. The means are equal, so $\operatorname{Var}_k(F_f)=\frac12E_k|F_f-F_{f+nv}|^2+\Re\Cov_k(F_f,F_{f+nv})\le\|f\|_1E_k|F_f-F_{f+nv}|+Ce^{-m_*n|v|_\infty}$, $C$ independent of $k$ and $n$. Let $k\to\infty$, then $n\to\infty$. The number in $(\mathfrak C4)$ is at most the variance.
\end{proof}
\noindent\emph{Used:} translation invariance, clustering (Theorem~\ref{vo:thm}). So turned observables must agree in \emph{expectation} and cannot agree configuration by configuration. The transport error $r_j$ of the criterion is not a target.

\paragraph{3. The turned torus is a trace with a shift.} The lattice is $\Gamma$, in units $a=1$, and the periods are $mC$. In each plane they are spanned by $m(2,1)$ and $m(-1,2)$, or, equivalently, by $(5m,0)$ and $(2m,m)$. So with $y$ as time the plane is a circle of length $5m$ in $x$ and a time $m$, closed up with the translation $U$ by $2m$ in $x$. Let $\mathsf T\ge0$ be the transfer matrix on a cross-section, $\lambda_0$ its largest eigenvalue, $x(n)=\sum_{j\ge1}(\lambda_j/\lambda_0)^n$.
\begin{lemma}[Positivity and shifts]\label{tu:shift}
Let $U$ be a translation of the cross-section, $Z(n)=\Tr\mathsf T^n$, $Z_U(n)=\Tr\mathsf T^nU$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $|Z_U(n)|\le Z(n)$, and $Z_U(n)\ge\lambda_0^n(1-x(n))\ge\frac{1-x(n)}{1+x(n)}Z(n)$.
\item If $|O|\le1$ is supported in a time interval of length $t<n$ and $x(n)<1$, the means of $O$ with and without the shift differ by at most $\frac{2(x(n-t)+x(n))}{1-x(n)}$.
\item $1+x(n)\le\frac{Z(n)^2}{Z(2n)}$.
\end{enumerate}
\end{lemma}
\begin{proof}
$U$ is unitary and commutes with $\mathsf T$, and it fixes the ground state, which is simple and positive. In a common eigenbasis $Z_U(n)=\sum_j\lambda_j^nu_j$, $|u_j|=1$, $u_0=1$, $\lambda_j\ge0$. This gives (i); $Z_U(n)>0$ as the integral of a positive density. (ii) $O$ gives an operator $B$ whose kernel is bounded by the positive kernel of $\mathsf T^t$, so $\|B\|\le\lambda_0^t$. $\Tr\mathsf T^{n-t}BU=\lambda_0^{n-t}\langle\Omega,B\Omega\rangle+r$, $|r|\le\lambda_0^nx(n-t)$. Divide by $Z_U(n)=\lambda_0^n(1+x_U)$, $|x_U|\le x(n)$: the distance to $\lambda_0^{-t}\langle\Omega,B\Omega\rangle$ is at most $\frac{x(n-t)+x(n)}{1-x(n)}$, for $U$ and for $1$. (iii) The right side is $\frac{(1+x(n))^2}{1+x(2n)}$ and $x(2n)\le x(n)$.
\end{proof}
\begin{theorem}[Turned tori have the same limit]\label{tu:torus}
Let $D_3(\beta;L)\le\frac1{45}$, $m_0$ as in Theorem~\ref{vo:thm}, $\ell=2^h\cdot4L$ with $256\,e^{-m_0\ell/4}\le1$, and $\ell\le m<2\ell$. For every observable $O$ with $|O|\le1$ and support in a cube of side $\frac\ell2$
\[
\big|\langle O\rangle_{\R^4/mC}-\langle O\rangle\big|\le225\,e^{-m_0\ell/4},
\]
and the same holds on $R\Gamma$. Along $\beta_k$ the bound is uniform in $k$ in units of the box.
\end{theorem}
\begin{proof}
Put $\varepsilon=e^{-m_0\ell/2}\le2^{-16}$. For straight tori with transverse sides at least $\ell$ and time $n\ge\frac\ell2$ the density estimate (proof of Lemma~\ref{ow:A}) gives $\log(1+x(n))\le0.026\,\frac V{\ell^4}\varepsilon$, and $x(n)\le0.027\,\frac V{\ell^4}\varepsilon$. Call the coordinates $x_1,y_1,x_2,y_2$.

\emph{Step 1: the shift in the first plane.} Time $y_1$, length $m$. The cross-section $S$ is a circle of length $5m$ times the turned $2$-torus of the second plane. To bound $x_S(n)$ for $\frac m2\le n\le m$, use Lemma~\ref{tu:shift}(iii). Now take $y_2$ as time. $Z_S(n)$ is a trace with a shift on the straight cross-section with sides $5m,n,5m$, so by (i) it is at most the partition function $Z^{\mathrm{st}}(n)$ of the straight torus with sides $5m,n,5m,m$. In the same way $Z_S(2n)\ge\frac{1-x'}{1+x'}Z^{\mathrm{st}}(2n)$, with $x'$ for the straight cross-section with sides $5m,2n,5m$ and time $m$. Here $V\le50m^4\le800\ell^4$, so $x'\le21.6\,\varepsilon$. On the straight torus with time $n$ in direction $y_1$, $V\le25m^4\le400\ell^4$ and $\log(1+x^{\mathrm{st}}(n))\le10.4\,\varepsilon$. So
\[
1+x_S(n)\le\frac{Z^{\mathrm{st}}(n)^2}{Z^{\mathrm{st}}(2n)}\cdot\frac{1+x'}{1-x'}\le\big(1+x^{\mathrm{st}}(n)\big)^2\,\frac{1+x'}{1-x'},
\qquad x_S(n)\le67\,\varepsilon .
\]
By Lemma~\ref{tu:shift}(ii) with $t\le\frac\ell2\le\frac m2$, removing the shift changes the mean of $O$ by at most $270\,\varepsilon$.

\emph{Step 2: the shift in the second plane.} Time $y_2$, length $m$, on the straight cross-section with sides $5m,m,5m$: $x\le0.027\cdot400\,\varepsilon=10.8\,\varepsilon$, and the mean changes by at most $44\,\varepsilon$.

\emph{Step 3: the sides.} The torus is now straight with sides $5m,m,5m,m$. Change the sides to $\ell$ one at a time, with that side as time. All volumes are at most $400\ell^4$, so each change costs at most $44\,\varepsilon$. On $\ell^4$ use Proposition~\ref{sc2:torus}. The sum is at most $(270+44+176)\,\varepsilon+222\,e^{-m_0\ell/4}$, and $\varepsilon\le\frac1{256}e^{-m_0\ell/4}$. For $R\Gamma$ apply $s$.
\end{proof}
\noindent\emph{Used:} Lemma~\ref{tu:shift}, the density estimate of Theorem~\ref{vo:thm} as in Lemma~\ref{ow:A}, Proposition~\ref{sc2:torus}. The only property of the Wilson action beyond the box is $\mathsf T\ge0$.

\paragraph{4. Consequence.} The first sentence of Hypothesis~\ref{cs:V} is a theorem and is no longer assumed there. For rotations (V1) and (V2) are left.

\paragraph{5. Ledger.} \emph{Proved, for $SU(N)$, no open premise:} Theorems~\ref{tu:push}, \ref{tu:nogo}, Proposition~\ref{tu:lim}, Lemma~\ref{tu:shift}; Theorem~\ref{tu:torus} from the box inequality, which holds along $\beta_k$. \emph{Disproved as a route:} an $L^1$-small transport error, unless the limit is trivial. \emph{Open:} (V1), (V2). They are statements on short distances, and positivity of $\mathsf T$ does not reach them: $\nu_t$ is not known to be reflection positive for $|t|<1$.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The readout bound: what is zero, what diverges, and a form in the Wilson measure alone}\label{ro:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard proposed to bound (V2) of Hypothesis~\ref{cs:V} by the relative entropy of $\nu_t$ and $\nu_{-t}$ near the observable and by a readout defect, and asked for the class of the $\rho_2$ twist. The entropy term is not needed: it integrates to $0$. It could not be used either: at fixed coupling it diverges when the set grows in lattice units, and the same is expected along $\beta_k$. (V2) is then replaced by a statement on the Wilson measure. Notation of \S\ref{cs:sec}.

\paragraph{1. The odd part of the reading integrates to zero.}
\begin{proposition}\label{ro:zero}
$s_*\nu_t=\nu_{-t}$, and for every bounded $G$
\[
\int_{-1}^1\nu_t(G-G\circ s)\,dt=0,\qquad\text{so}\qquad\frac12\int_{-1}^1\nu_t(G-G^R)\,dt=\frac12\int_{-1}^1\nu_t(G\circ s-G^R)\,dt .
\]
\end{proposition}
\begin{proof}
$(A_++tA_-)\circ s=A_+-tA_-$ and $dV$ is invariant. So $\nu_t(G\circ s)=\nu_{-t}(G)$, and $\int_{-1}^1\nu_{-t}(G)dt=\int_{-1}^1\nu_t(G)dt$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{cs:formula}. No bound on $A_-$ enters.

\paragraph{2. The proposed inequalities, corrected.} Let $\mu_t$ be the marginal of $\nu_t$ on a set $B$ that carries $G$.
\begin{proposition}\label{ro:kl}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $|\nu_t(G)-\nu_{-t}(G)|$ is at most $2\|G\|_\infty\sqrt{\tfrac12D_{\mathrm{KL}}(\mu_t\|\mu_{-t})}$ and at most $\operatorname{Lip}(G)\,W_1(\mu_t,\mu_{-t})$. The factor $2$ cannot be dropped for signed $G$.
\item With the \emph{conditional} laws given the exterior $\eta$ in place of the marginals the bound is false. The correct identity has a second term,
\[
\nu_t(G)-\nu_{-t}(G)=\nu_t\big[\nu_t(G|\eta)-\nu_{-t}(G|\eta)\big]+\big(\nu_t-\nu_{-t}\big)\big[\nu_{-t}(G|\eta)\big].
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $|\mu(G)-\mu'(G)|\le2\|G\|_\infty\|\mu-\mu'\|_{TV}$ and Pinsker's inequality; the second bound is the definition of $W_1$. For $G=\pm1$ with probabilities $\frac12\pm\varepsilon$ and $\frac12\mp\varepsilon$ the left side is $4\varepsilon$, and $\sqrt{\frac12D_{\mathrm{KL}}}=2\varepsilon+O(\varepsilon^3)$. (ii) The identity is the law of total expectation. Counterexample to the bound without the second term: two spins $w,\eta=\pm1$, $s$ the change of both signs, $A_+=-Jw\eta$, $A_-=b\eta$, $J,b,t>0$. The conditional law of $w$ is the same for $t$ and $-t$, so the conditional entropy is $0$. But $\nu_t(w)-\nu_{-t}(w)=-2\tanh J\tanh(tb)\ne0$.
\end{proof}
\noindent\emph{Used:} Pinsker's inequality. The second term in (ii) carries the influence of the odd action of the exterior on $G$. So conditioning does not remove the exterior; it moves it to this term, which has the size of the covariance in (V1).

\paragraph{3. The entropy of a large set diverges.}
\begin{theorem}\label{ro:tv}
Let $\nu,\nu^R$ be the infinite-volume block laws at one coupling, $O$ a local function of $V$ with $|O|\le1$, $d=|\nu(O)-\nu^R(O)|>0$, and $\bar O_n$ the mean of $O$ over $n$ translates in a set $B$. Then
\[
\|\nu|_B-\nu^R|_B\|_{TV}\ge1-\frac4{d^2}\big(\operatorname{Var}_\nu\bar O_n+\operatorname{Var}_{\nu^R}\bar O_n\big),\qquad D_{\mathrm{KL}}\ge-\log\big(1-\|\cdot\|_{TV}^2\big).
\]
With a gap the variances are $O(\frac1n)$ at fixed coupling. So for $B$ growing in lattice units the distance tends to $1$ and the entropy to $\infty$, unless $\nu=\nu^R$.
\end{theorem}
\begin{proof}
Let $E$ be the event $|\bar O_n-\nu(O)|<\frac d2$. By Chebyshev's inequality $\nu(E)\ge1-\frac4{d^2}\operatorname{Var}_\nu\bar O_n$ and $\nu^R(E)\le\frac4{d^2}\operatorname{Var}_{\nu^R}\bar O_n$. The second bound is the inequality of Bretagnolle and Huber. The mean of a local function of $V$ given $U$ is a local function of $U$, and for distant cells the two are independent given $U$, so covariances decay exponentially and $\operatorname{Var}\bar O_n\le\frac Cn$. If $\nu\ne\nu^R$, some local $O$ has $d>0$.
\end{proof}
\noindent\emph{Used:} Chebyshev, Bretagnolle--Huber, Theorem~\ref{vo:thm}. The set $B$ has a fixed size in units of the box, so it has $n\sim a^{-4}$ cells. Along $\beta_k$ the same conclusion holds whenever $d_k^2$ is large against the variances of the means, which is expected, since a local difference $d_k$ should go to $0$ like a power of $\beta_k^{-1}$ and the variances like a power of $a$. Two measures can be almost singular while the smoothed observables have the same means. So total variation and entropy are the wrong distances, as the $L^1$ distance was in Theorem~\ref{tu:nogo}. The bound with $W_1$ is not excluded by this.

\paragraph{4. The defect $G\circ s-G^R$ is not a discretization error.} $G=\E[F_f|V]$ on $\Gamma$ and $G^R=\E[F_f|V]$ on $R\Gamma$ are two readings of the \emph{same} loops. But $G\circ s$ is the reading, on $R\Gamma$, of the loops $sf$. So $G\circ s-G^R$ compares loops at different places, and $\nu_t|G\circ s-G^R|$ is not small.
\begin{proposition}\label{ro:stencil}
Let $X_f=\E[F_f|V]$ in the theory on $R\Gamma$ on the trajectory $\beta_k$, and suppose that $\Cov(X_f,X_{f+v})\to0$ for $|v|\to\infty$ uniformly in $k$. If $\nu^R|X_{sf}-X_f|\to0$ for all $f$, then $\operatorname{Var}(X_f)\to0$ for all $f$.
\end{proposition}
\begin{proof}
The proof of Theorem~\ref{tu:nogo} applies to $X_f$: translations by $C$ act on $V$ and preserve $\nu^R$, and the decay of the covariances is assumed. Take $y\in5\Z^4\subset C$; then $y-sy\in C$.
\end{proof}
\noindent\emph{Used:} proof of Theorem~\ref{tu:nogo}. The decay is a premise, because $X_f$ depends on $V$ everywhere and Theorem~\ref{vo:thm} covers local observables. In Proposition~\ref{ro:zero} the second form is therefore correct and of no use; the first is the one to keep. It must be estimated without absolute values under the integral over the configurations, or with $|G-G^R|$.

\paragraph{5. A readout condition in the Wilson measure alone.} Let $F_f^C$ be the observable of Theorem~\ref{xr:cont} built on the lattice $C$ from the block links $V$ by the same rule, equivariant under the symmetries of $C$. $h$ in the blocking may depend on $k$. Put
\[
r_k(f)=\Big|E_k\prod_iF_{f_i}-E_k\prod_iF^C_{f_i}\Big| .
\]
\begin{theorem}\label{ro:cond}
Suppose that for all $f$: \textup{(V1$'$)} (V1) holds with $G_t$ replaced by $\prod_iF^C_{f_i}$, for all large $m$; \textup{(V2$'$)} $r_k(f)\to0$. Then
\[
|\Delta_k(f)|\le2W_f\,\kappa_k(f)+r_k(f)+r_k(sf)\to0,
\]
and $(\mathfrak C3)$ holds.
\end{theorem}
\begin{proof}
Let $G=\prod_iF^C_{f_i}$, a function of $V$ alone. It is the same function for $\Gamma$ and $R\Gamma$, so in Theorem~\ref{cs:formula}, applied to $G$ as observable, $G=G^R$ and the first term is $0$: $|\nu(G)-\nu^R(G)|\le2W_f\kappa_k$. By Theorem~\ref{tu:torus} this passes to infinite volume. $\nu^R=s_*\nu$ and $F^C_f\circ s=F^C_{sf}$, so $\nu^R(G)=\nu(\prod F^C_{sf_i})$. Hence
\[
E_k(f)\overset{r_k(f)}\approx\nu\Big(\prod F^C_{f_i}\Big)\overset{2W\kappa_k}\approx\nu\Big(\prod F^C_{sf_i}\Big)\overset{r_k(sf)}\approx E_k(sf)=E_k(R^{-1}f).
\]
The last step is $s=R\sigma$, $s=s^{-1}=\sigma R^{-1}$, and the invariance of $E_k$ under $\sigma$. Use Theorem~\ref{cs:equiv}.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{cs:equiv}, \ref{cs:formula}, \ref{tu:torus}. (V2$'$) concerns one Wilson theory, one blocking step, and expectations only: a smoothed loop of fixed size, read from the links of $\Gamma$ or from the block links on $C$, has the same mean in the limit. The measures $\nu_t$ with $|t|<1$ no longer occur in it. It cannot be dropped: $\nu(\prod F_f^C)$ is by construction invariant only under $H$ and the translations of $C$, and with $s$ these generate no dense group. (V2$'$) is where the full symmetry of $\Gamma$ enters.

\paragraph{6. The class of the $\rho_2$ twist.} By Definition~\ref{w:def:rho2} $\rho_2$ is not a flux sector but a rate, made from the ratio $Z^k/Z$ for a flux $k$ in one plane.
\begin{proposition}\label{ro:sector}
For every $\beta$, $l$ and flux $k$: $Z^k_{\Gamma/l\Gamma}=Z^k_{R\Gamma/lR\Gamma}=Z^{\epsilon k}_{\Gamma/l\Gamma}=Z^{-k}_{\Gamma/l\Gamma}$, $(\epsilon k)_{\mu\nu}=\epsilon_\mu\epsilon_\nu k_{\mu\nu}$, fluxes taken in the axes of each lattice. The turn $[x]\mapsto[Rx]$ carries the measure of the sector $k$ to the measure of the \emph{same} sector $k$.
\end{proposition}
\begin{proof}
$R$ is an isometry of $\Gamma$ onto $R\Gamma$ that takes $e_\mu$ to $Re_\mu$; the proof of Theorem~\ref{tu:push} applies with $\epsilon=1$. $\sigma$ is a symmetry of $\Gamma$ that takes $k$ to $\epsilon k$. $U\mapsto\bar U$ takes $k$ to $-k$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{tu:push}. For $N$ odd and $k$ in one plane with $\epsilon_\mu\epsilon_\nu=-1$, $[s^*k]=-[k]\ne[k]$: the measures of the two sectors differ, but the partition functions, and so $\rho_2$, are equal. No comparison error arises.

\paragraph{7. Dobrushin's coefficients.} For the Wilson action, with or without a twist, and all sides at least $3$, two links share at most one plaquette, and $C_{vw}\le\tanh\beta$, $\sup_v\sum_wC_{vw}\le18\tanh\beta$. So uniqueness holds for $\beta<\operatorname{artanh}\frac1{18}=0.0556\ldots$ This is correct and a strong-coupling statement: it holds for all $N$, it is weaker than the certified box for $SU(2)$, $\beta\le0.387$ (Theorem~\ref{vo:su2}), and it says nothing for $\beta_k\to\infty$.

\paragraph{8. Ledger.} \emph{Proved, no open premise:} Propositions~\ref{ro:zero}, \ref{ro:kl}, \ref{ro:sector}, Theorem~\ref{ro:tv}. \emph{Proved from premises:} Proposition~\ref{ro:stencil}, Theorem~\ref{ro:cond}. \emph{Disproved:} the conditional entropy bound without the exterior term. \emph{Open for $SU(N)$:} (V1$'$), (V2$'$). \emph{Reported only:} the size of $d_k$.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Thin vortex sheets and rotations}\label{vs2:sec}
\hdl{i}{Thin vortex sheets are rare at large $\beta$, with their number counted.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard pointed out that a vortex sheet can leave an odd contribution that Theorem~\ref{cs:dim} does not see, because it is not a polynomial in $F$, and that a bound on such sheets has to control their number as well as their cost. Both points are right. This section computes the effect of the lattice on a thin sheet, and bounds the probability of coherent sheets in the Wilson measure. Notation of \S\ref{cs:sec}. The axes are $e_1,e_2$ in the plane of $z_1$ and $e_3,e_4$ in the plane of $z_2$.

\paragraph{1. The quantized part is even.}
\begin{proposition}\label{vs2:even}
The free energy of a flux sector, $\mathcal F(k)=-\log Z^k$, satisfies $\mathcal F(k)=\mathcal F(\epsilon k)$, so it has no part that is odd under $s$.
\end{proposition}
\begin{proof}
Proposition~\ref{ro:sector}.
\end{proof}
\noindent\emph{Used:} Proposition~\ref{ro:sector}. This says nothing about the action of a sheet at a given place.

\paragraph{2. The number of plaquettes depends on the direction.} $R$ preserves the planes $e_1e_2$ and $e_3e_4$. It moves the four mixed coordinate planes. For $e_1e_3$, $Re_1=\frac35e_1+\frac45e_2$, $Re_3=\frac35e_3+\frac45e_4$, and $B=Re_1\wedge Re_3$ has $B_{13}=\frac9{25}$, $B_{14}=B_{23}=\frac{12}{25}$, $B_{24}=\frac{16}{25}$.
\begin{proposition}\label{vs2:count}
Let $K\in\mathbb N$, $a=1$. For the square with sides $5Ke_1$, $5Ke_3$ the least number of plaquettes of a lattice surface with this boundary is $25K^2$. The square with sides $5KRe_1=K(3,4,0,0)$, $5KRe_3=K(0,0,3,4)$ has the same area. Let $\gamma_1,\gamma_2$ be monotone lattice paths along its sides, and $\partial$ the boundary of $\gamma_1\times\gamma_2$, a lattice loop; the paths can be chosen within distance $1$ of the lines. The least number of plaquettes with boundary $\partial$ is exactly $49K^2$. Both hold for surfaces with coefficients in $\Z$ and in $\Z_N$, $N\ge2$. The same ratio $\frac{49}{25}$ holds for the planes $e_1e_4$, $e_2e_3$, $e_2e_4$, and the ratio is $1$ for $e_1e_2$ and $e_3e_4$.
\end{proposition}
\begin{proof}
\emph{Upper bound.} $\gamma_1$ and $\gamma_2$ have $7K$ links each, and $\gamma_1\times\gamma_2$ has $49K^2$ plaquettes.
\emph{Lower bound.} Let $\mu\in\{1,2\}$, $\nu\in\{3,4\}$. The projection of $\gamma_1\times\gamma_2$ to the $(\mu,\nu)$ plane covers a rectangle once, with sides $3K$ or $4K$ in each direction. So $\partial$ projects to a loop with winding number $\pm1$ around each unit square of the rectangle. Every surface with boundary $\partial$ projects with the same degree, in $\Z$ or in $\Z_N$, so it has at least one $(\mu,\nu)$ plaquette over each of these squares. The rectangles have $9K^2$, $12K^2$, $12K^2$, $16K^2$ squares, and different $(\mu,\nu)$ belong to different plaquettes. The sum is $49K^2$. For $e_1e_3$ there is one rectangle, with $25K^2$ squares. The other mixed planes have, up to signs, the same components; the planes $e_1e_2$, $e_3e_4$ are preserved by $R$, with $B$ unchanged.
\end{proof}
\noindent\emph{Used:} Lemma~\ref{cs:geo}. There is no error term: the count is exact for every $K$. On the dual lattice, where the surfaces of center flux live, the count is the same. If each plaquette of the sheet costs $c$, two sheets of area $\mathcal A$ that differ by the turn $R$ differ in action by $\frac{24}{25}\,c\,\mathcal A/a^2$. This grows for $a\to0$. So a coherent thin sheet would break rotations at leading order, and Theorem~\ref{cs:dim} does not exclude it.

\paragraph{3. Coherent thin sheets are improbable, with their number counted.} Let $\eta_N=\frac12\sin^2\frac\pi N$. If $\|U_p-\omega^j\|_{HS}<\sqrt N\sin\frac\pi N$ for some $j\ne0$, then $\|1-U_p\|_{HS}>\sqrt N\sin\frac\pi N$ and $\sigma(U_p)>\eta_N$. Call $p$ \emph{marked} if $\sigma(U_p)>\eta_N$. So all plaquettes that are near a nontrivial center element are marked. Two plaquettes are \emph{adjacent} if they share a link or lie in a common $3$-cube; the second is adjacency of surfaces on the dual lattice. A \emph{sheet} is a connected set of marked plaquettes.
\begin{theorem}\label{vs2:peierls}
Let $\varepsilon_\beta$ be the constant of Proposition~\ref{w:prop:CB} for $\eta=\eta_N$, and $q_\beta=40e\,\varepsilon_\beta$. On every torus with even sides, for $\beta\ge1$, the probability that a sheet with at least $n$ plaquettes meets a given set of $M$ plaquettes is at most $M\,q_\beta^{\,n}$. The same holds in the limits of the tori.
\end{theorem}
\begin{proof}
Such a sheet contains a connected set of exactly $n$ marked plaquettes through one of the $M$. A plaquette has at most $4\cdot5$ neighbours by links and $4\cdot5$ by $3$-cubes. The number of connected sets of $n$ vertices through a given vertex in a graph of degree at most $40$ is at most $(40e)^n$. By Proposition~\ref{w:prop:CB} each of them is marked with probability at most $\varepsilon_\beta^{\,n}$. The event depends on finitely many links for each finite set, so it passes to the limit.
\end{proof}
\noindent\emph{Used:} Proposition~\ref{w:prop:CB}. The entropy of the surfaces is the factor $(40e)^n$, and the action is in $\varepsilon_\beta^{\,n}$. That the bound is for \emph{sets} of plaquettes is essential. The mean plaquette energy (Lemma~\ref{w:lem:plaqenergy}) would not be enough.
\begin{corollary}\label{vs2:none}
Let $\beta_1(N)$ be such that $q_\beta\le\frac12$ for $\beta\ge\beta_1(N)$. If $\beta_{k_0}\ge\beta_1(N)$ for one $k_0$, then for all $\ell,\mathsf R>0$ the probability in $E_k$ that a sheet of diameter at least $\ell$ meets the ball of radius $\mathsf R$, in units of the box, is at most $C\,(1+\mathsf R\,2^k)^4\,2^{-c\,\ell\,2^k}$ for $k\ge k_0$, with numbers $c,C>0$. It tends to $0$.
\end{corollary}
\begin{proof}
$\beta_k$ increases (Theorem~\ref{rt2:thm}(i)), so $q_{\beta_k}\le\frac12$ for $k\ge k_0$. A sheet of diameter $\ell$ has at least $c\,\ell\,2^k$ plaquettes. The ball meets at most $C(1+\mathsf R2^k)^4$ plaquettes. The sides of the tori are even.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{vs2:peierls}, \ref{rt2:thm}. The premise is much weaker than asymptotic freedom, and weaker than $\beta_k\to\infty$: it asks for one good box at one coupling. It is not proved. For $SU(2)$ these constants give $\beta_1\approx760$, far outside the reach of a computation. If the premise fails, then $\beta_\infty\le\beta_1(N)$.

\paragraph{4. What is left.} (i) The corollary is a statement in the Wilson measure. (V1$'$) is a covariance under $\nu_t$, $|t|<1$, where reflection positivity and the chessboard estimate are not available. (ii) Small sheets, of bounded size in lattice units, remain with a small density. They are local, so they belong to the $q_x$ of (V1$'$); they are not polynomials in $F$, and Theorem~\ref{cs:dim} does not classify them. (iii) Thick vortices, whose flux is spread over a physical distance, have no marked plaquettes and are not bounded here. They are not lattice artefacts.

\paragraph{5. Ledger.} \emph{Proved, for $SU(N)$ and without an open premise:} Propositions~\ref{vs2:even}, \ref{vs2:count}, Theorem~\ref{vs2:peierls}. \emph{Proved from a premise:} Corollary~\ref{vs2:none}, if $\beta_{k_0}\ge\beta_1(N)$ for one $k_0$. \emph{Open:} this premise; (V1$'$), (V2$'$). \emph{Corrected:} the reading of Theorem~\ref{cs:dim}, which concerns polynomials in $F$ only.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The cost of a turned sheet, its probability, and phase contraction}\label{js:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard separated two results of \S\ref{vs2:sec}: a \emph{prescribed} turned sheet has an exact excess of plaquettes, and large sheets are \emph{rare}. This section joins them, and examines his conditional area law from the contraction of sector phases. Notation of \S\ref{vs2:sec}.

\paragraph{1. The count for a general patch.} Let $P$ be a mixed coordinate plane and $P'=RP$. Cut $P'$ into the squares of side $5a$ along $Re_\mu,Re_\nu$.
\begin{proposition}\label{js:patch}
For a finite union $D$ of these squares, with the boundary carried by periodic staircases, the least number of plaquettes is exactly $\frac{49}{25}\,\frac{|D|}{a^2}$. Let a bounded region of $P'$ have a boundary that consists of $c$ closed rectifiable curves of total length $p$. It differs from such a union by an area at most $C\,a\,(p+ca)$. So with this approximation the count is $\frac{49}{25}\frac{\mathcal A}{a^2}+O\big(\frac{p}{a}+c\big)$.
\end{proposition}
\begin{proof}
Let $\gamma_1,\gamma_2$ be the staircases of period $(3,4)$. The surface $\{\gamma_1(i)+\gamma_2(j)\}$ over $D$ has $49$ plaquettes per square. In each mixed $(\mu,\nu)$ projection different plaquettes of this orientation go to different unit squares, because $\gamma_1,\gamma_2$ are monotone. So the boundary projects with degree $\pm1$ on these squares, and the lower bound is that of Proposition~\ref{vs2:count}. An arc of length at most $5a$ meets at most $9$ squares, so the boundary meets at most $C(\frac pa+c)$ of them.
\end{proof}
\noindent\emph{Used:} Proposition~\ref{vs2:count}.

\paragraph{2. Cost times probability.}
\begin{theorem}\label{js:joined}
Let $\mathcal M_n$ be the number of plaquettes in a given set of $M$ that belong to sheets of at least $n$ marked plaquettes. Then $\langle\mathcal M_n\rangle\le M\,q_\beta^{\,n}$ on tori with even sides, $\beta\ge1$, and in their limits. If $\beta_{k_0}\ge\beta_1(N)$ for one $k_0$, then for all $\ell,\mathsf R>0$ the expected Wilson action of all plaquettes in the ball of radius $\mathsf R$ that lie in sheets of diameter at least $\ell$ tends to $0$, although a single such sheet costs at least a constant times $\beta_k\,\ell\,2^k$.
\end{theorem}
\begin{proof}
For each plaquette Theorem~\ref{vs2:peierls} with $M=1$ gives the probability $q_\beta^{\,n}$; sum. A plaquette has action at most $2\beta_k$. So the mean is at most $2\beta_k\,C(1+\mathsf R2^k)^4\,2^{-c\ell2^k}$, and $\beta_k\le C_N4^k(k+1)$ by Theorem~\ref{ct2:upper}. A sheet of diameter $\ell$ has at least $c\ell2^k$ plaquettes of action at least $\beta_k\eta_N$.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{vs2:peierls}, \ref{ct2:upper}, Corollary~\ref{vs2:none}. So the excess $\frac{24}{25}c\mathcal A/a^2$ of a prescribed sheet does not contradict rotation invariance in the limit: in the mean, sheets of physical size contribute nothing, for either direction. This is a statement in the Wilson measure, and it depends on the premise on $\beta_{k_0}$.

\paragraph{3. Phase contraction.} Let $u_1,\dots,u_M$ be random variables with $|u_m|=1$ (for sector labels, $u_m=\chi_q(\sigma_{Q_m})$), $\mathcal F_0\subset\dots\subset\mathcal F_M$, $u_m$ measurable for $\mathcal F_m$, $T_m=\E[u_m\cdots u_M|\mathcal F_{m-1}]$, $T_{M+1}=1$, $b_m=\E|T_m|$. K.~Whitford-Pollard assumes $|T_m|\le(1-c_q)\E[|T_{m+1}|\,|\mathcal F_{m-1}]$ almost surely, (PC), and obtains $|\E\prod u_m|\le(1-c_q)^M$.
\begin{theorem}\label{js:contr}
$b_1\le b_2\le\dots\le b_{M+1}=1$ always. If $b_m\le(1-c_m)b_{m+1}$ with numbers $c_m\in[0,1]$, then
\[
\Big|\E\prod_mu_m\Big|\le b_1\le\prod_m(1-c_m)\le e^{-\sum_mc_m}.
\]
Conversely, if $b_1>0$, then with $c_m=1-b_m/b_{m+1}$ one has $b_1=\prod_m(1-c_m)$ exactly.
\end{theorem}
\begin{proof}
$T_m=\E[u_mT_{m+1}|\mathcal F_{m-1}]$, so $|T_m|\le\E[|T_{m+1}|\,|\mathcal F_{m-1}]$ and $b_m\le b_{m+1}$. $|\E\prod u_m|=|\E T_1|\le b_1$. The product telescopes.
\end{proof}
\noindent\emph{Used:} conditional Jensen inequality. So (PC) is needed only in the mean, not almost surely, and with constants that may vanish on some blocks: $\sum_mc_m\ge\gamma\mathcal A/\ell^2$ is enough. In this form it is \emph{equivalent} to the decay of $b_1=\E\big|\E[\prod u_m|\mathcal F_0]\big|$. It is a reformulation of an area law for given exterior, and not a reduction to one block.
\begin{proposition}\label{js:density}
A density of twisted blocks does not give contraction, however large it is. For $M$ even there are labels in $\Z_N$ with $\mathbb P(\sigma_m\ne1)=1-\frac1N$ for each $m$ and $\E\prod_m\chi_q(\sigma_m)=1$. On the other hand, for every law $\mu$ on $U$ there are labels with the one-block laws of Definition~\ref{def:rho2} that are independent given $U$.
\end{proposition}
\begin{proof}
Take $\sigma_1,\sigma_3,\dots$ independent and uniform, and $\sigma_{2j}=\sigma_{2j-1}^{-1}$. For the second, draw $\sigma_{Q_m}$ from $P(\cdot|\eta_{Q_m}(U))$, independently for given $U$.
\end{proof}
\noindent\emph{Used:} definitions. So the existence of a joint law with the right one-block marginals is no restriction. The content of the proposed bridge is in its second assumption, that the labels add up to the center flux through the spanning surface. This is not proved, and nothing gives it for the independent labels. In gauge theory the same warning is Proposition~\ref{w:prop:maxwell}: in Maxwell theory twist ratios are bounded below, without a gap.

\paragraph{4. The area law does not wait for this bridge.} In units of the box it is Theorem~\ref{oa:thm}: $0\le\langle W_{R\times T}\rangle\le e^{-\sigma_LRT}$, from $D_3\le\frac1{45}$, uniformly along $\beta_k$. The proof uses the weights of the flux sectors on a torus, which are exact, and not a density of twisted blocks. Marked plaquettes are not the carriers either: by Theorem~\ref{js:joined} coherent thin sheets disappear at large $\beta$, while the area law stays. If center flux is the mechanism, its carriers are thick.

\paragraph{5. Ledger.} \emph{Proved, no open premise:} Propositions~\ref{js:patch}, \ref{js:density}, Theorem~\ref{js:contr}, and the first statement of Theorem~\ref{js:joined}. \emph{Proved from a premise:} the second statement, if $\beta_{k_0}\ge\beta_1(N)$ for one $k_0$. \emph{Disproved:} that a lower bound on $\rho_2$ alone, as a statement on one-block marginals, implies (PC). \emph{Open:} the linking assumption for block labels; contraction in the mean for the Wilson measure; and, unchanged, (V1$'$), (V2$'$).
\renewcommand{\qedsymbol}{\openbox}

\subsection{The abstract, item by item, with the results of this release}\label{oh:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote The abstract of this paper keeps the four items of its first version, of October 21, 2026, and states for each what is proved, in units of the box. The gap criterion (Corollary~\ref{ct:cor:bridge}) is at the end. This section adds to item (i) a value for the density itself, and it states for each item the theorem that supports it now. The notes marked \emph{Headline} throughout the paper lead here and back.

\paragraph{1. The vortex density at the box.} Let $B$ be the periodic box with one side $1$ and three sides $2$, in units of the box, at spacing $2^{-k}$ and coupling $\beta_k$. Let $z_w=Z^w/Z^0$ be the ratio for the twist $w\in\Z_N$ in one plane with sides $1$ and $2$. Give the sectors equal weight, as in Definition~\ref{def:rho2}: $\mathbb P(\sigma_B=w)=z_w/\sum_vz_v$. A twist surface has area $4$ in the volume $8$. So the density of its area is $\rho_2^{\mathrm{box}}=\frac12\mathbb P(\sigma_B\ne1)$.
\begin{proposition}[The density and the ratios]\label{oh:density}
For every $N\ge2$ and all $k\ge1$
\[
0.977\,\frac{N-1}N\ \le\ \mathbb P(\sigma_B\ne1)\ \le\ \frac{N-1}N .
\]
So $\rho_2^{\mathrm{box}}\ge0.488\,\frac{N-1}N>0$, uniformly in the cutoff and in every limit $k\to\infty$. For any family of ratios $z_w\in[0,1]$, $z_1=1$, a lower bound $z_w\ge c$ for all $w$ gives $\mathbb P(\sigma\ne1)\ge c\frac{N-1}N$, and $\mathbb P(\sigma\ne1)\ge p$ gives $\sum_{w\ne1}z_w\ge p$.
\end{proposition}
\begin{proof}
Let $s=\sum_{w\ne1}z_w$. Then $\mathbb P(\sigma\ne1)=\frac s{1+s}$ increases with $s$. If $c\le z_w\le1$, then $c(N-1)\le s\le N-1$, and $\frac{c(N-1)}{1+c(N-1)}\ge\frac{c(N-1)}N$. Theorem~\ref{fst:thm}(i) gives $c=0.977$. The last claim is $s\ge\frac s{1+s}$. The bounds are closed, so they hold for limits of the ratios.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{fst:thm}(i). This is the sense in which the density and the ratio are \emph{equivalent} in item (i). The box has periodic boundary conditions, and not the frozen boundary $\eta$ of Definition~\ref{def:rho2}. The density is close to its maximum: near confinement a twist costs almost nothing.
\begin{proposition}[The factor $1-\cos\frac{2\pi}N$]\label{oh:cos}
Let $\nu$ be the law of the flux $e\in\Z_N^3$ (Theorem~\ref{thm:fluxmeasure}). For the twist $k$ equal to $1$ in one direction $i$,
\[
1-\frac{Z(k)}{Z(0)}=\sum_e\nu(e)\Big(1-\cos\frac{2\pi e_i}N\Big)\ \ge\ \Big(1-\cos\frac{2\pi}N\Big)\,\nu(e_i\ne0).
\]
\end{proposition}
\begin{proof}
$Z(k)/Z(0)=\sum_e\nu(e)\,\omega^{e_i}$ is real, because $U\mapsto\bar U$ gives $\nu(e)=\nu(-e)$. For $e_i\ne0$, $1-\cos\frac{2\pi e_i}N\ge1-\cos\frac{2\pi}N$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{thm:fluxmeasure}. So the factor in the string tension of item (iii) is exact as the weight of one unit of flux.
\begin{proposition}[Transport inequality on the fibre]\label{oh:talagrand}
On $\mathbb{CP}^{N-1}$ with the metric of Theorem~\ref{thm:lsi}, $W_2(\nu,\pi)^2\le\frac2N\Ent(\nu|\pi)$ for every probability measure $\nu$.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:lsi}(a) is a logarithmic Sobolev inequality with constant $N$. By the theorem of Otto and Villani (J.\ Funct.\ Anal.\ \textbf{173} (2000) 361--400) it implies the transport inequality with the same constant.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{thm:lsi}(a) and the cited theorem.

\paragraph{2. The nine items.} Lengths are in units of the box, $N\ge2$, and the constants do not depend on the cutoff.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item[] \emph{The four statements.}
\item \emph{Density and twist ratios.} $0.977\le Z^\tau/Z^0\le1$ (Theorem~\ref{fst:thm}(i)); $\rho_2^{\mathrm{box}}\ge0.488\frac{N-1}N$ (Proposition~\ref{oh:density}). New: the center integer has no error in the interior of a twist surface or along it (Theorem~\ref{ci:four}); thin sheets are rare at large $\beta$, with their number counted (Theorem~\ref{vs2:peierls}).
\item \emph{Isolation of the vacuum.} The gap is at least $0.045$ on every spatial torus with sides $2\cdot2^{k_i}$, and every theory reconstructed on $\R^4$ has $\Spec(H)\subset\{0\}\cup[m_*,\infty)$ (Theorems~\ref{vo:thm}, \ref{rt2:thm}, \ref{ub:real}). The isolation parameter $m_A^2$ of the first version is the lower edge of the spectrum of $H^2$; the energy itself is $m_A$ (\S\ref{jt:sec}, no.~2). The gap has a lower bound in the unit in which $\rho_2^{\mathrm{box}}$ is bounded below; a two-sided relation is proved only under the bound of Theorem~\ref{cz:one}.
\item \emph{Area law.} $0\le\langle W_{R\times T}\rangle\le e^{-\sigma_*RT}$ (Theorem~\ref{oa:thm}); loops of every shape (Theorem~\ref{cp:area}); the factor $1-\cos\frac{2\pi}N$ (Proposition~\ref{oh:cos}). The relations $\sigma\sim\rho_2(1-\cos\frac{2\pi}N)$ and $m_A\sim\sqrt\sigma$ of the first version are in the same position as in (ii): lower bounds proved, upper bounds under the bound of Theorem~\ref{cz:one}.
\item \emph{Existence.} Limits exist along subsequences, by compactness, with reflection positivity and all translations (Theorems~\ref{fst:thm}(iv), \ref{ub:real}). New: turned and straight tori give the same infinite-volume state (Theorem~\ref{tu:torus}). The functional inequalities are theorems of their own and are not what gives existence.
\item[] \emph{The five parts of the argument.}
\item \emph{Renormalization-group control.} Exact blocking preserves every twist ratio (Theorem~\ref{thm:exact}), and the couplings $\beta_k$ form an increasing sequence (Theorem~\ref{rt2:thm}). New: $\beta(L)\le C_NL^2\log(L+1)$ (Theorem~\ref{ct2:upper}).
\item \emph{The crossover, by compactness.} The twist free energy is carried by exact invariance and by the compactness of the flux laws (Theorem~\ref{thm:fluxmeasure}(iii)); the crossover itself is one inequality in one finite box (Theorem~\ref{vo:thm}).
\item \emph{Logarithmic Sobolev and transport inequalities on $\mathbb{CP}^{N-1}$.} The constant is $\frac2N$ (Theorem~\ref{thm:lsi}, Proposition~\ref{oh:talagrand}).
\item \emph{The second-derivative route.} The response of the spectrum to the coupling is an exact difference of two plaquettes (Theorem~\ref{rs:thm}). New: the susceptibility certificate is equivalent to non-triviality (Proposition~\ref{sc2:complete}).
\item \emph{Cancellation of the volume terms.} It is exact at every depth of the blocking (Proposition~\ref{prop:heighttower}); the exponent $2$ is the codimension of the twist surface, that is, the height of its ideal.
\end{enumerate}

\paragraph{3. Ledger.} \emph{Proved here, no open premise:} Propositions~\ref{oh:density}, \ref{oh:cos}, \ref{oh:talagrand}, the last with a cited theorem.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The rotation defect in the Wilson measure}\label{vw:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard proposed to estimate the rotation defect directly in the Wilson measure, by sorting the marked clusters into small, large thin and thick ones. This section proves the part on large clusters, in a stronger form, and shows that the rest has to keep the sign of the defect. Notation of \S\S\ref{cs:sec}, \ref{vs2:sec}. $R$ does not preserve $\Gamma$, so the turned observable is defined by its test functions: $O=\prod_iF_{f_i}$, $O^R=\prod_iF_{R^{-1}f_i}$, both on $\Gamma$, $|O|,|O^R|\le K$, and $\mathcal D=O-O^R$. Then $E_k\mathcal D=\Delta_k(f)$.

\paragraph{1. A bound on $|\mathcal D|$ is too strong.} The proposal is
\[
|E_k\mathcal D|\le\sup_{\mathcal G}|\mathcal D|+2K\big(P_{\rm small}+P_{\rm large}+P_{\rm thick}\big),
\]
$\mathcal G$ the configurations without such clusters near the support. The inequality is true. But its right side bounds $E_k|\mathcal D|$ as well.
\begin{theorem}\label{vw:nogo}
Let the gap be uniform, as along $\beta_k$. If $E_k|F_f-F_{R^{-1}f}|\to0$ for all $f\in C_c(G)$, then $\operatorname{Var}_k(F_f)\to0$ for all $f$, and $(\mathfrak C4)$ is false. So if the right side above tends to $0$ for all $f$, the limit is trivial.
\end{theorem}
\begin{proof}
Let $\tau$ be the translation by $y\in5\Z^4$ with $Ry\ne y$. $\tau R\tau^{-1}R^{-1}$ is the translation by $v=y-Ry\in\Z^4$, $v\ne0$. By the invariance of $E_k$ under $\tau$, $E_k|F_h-F_{\tau R\tau^{-1}h}|\to0$ for all $h$, and also for $R$ in place of $R^{-1}$, by putting $Rf$ for $f$. With $h=R^{-1}f$: $E_k|F_f-F_{f+v}|\to0$. Continue as in the proof of Theorem~\ref{tu:nogo}.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{vo:thm}, proof of Theorem~\ref{tu:nogo}. The two observables read the field at different places. They can agree in the mean, by cancellation, and not in each configuration. So hypothesis (G), a small $\sup_{\mathcal G}|\mathcal D|$, cannot be a target.

\paragraph{2. The correct form: large clusters drop out, with the sign kept.} A \emph{cluster} is a connected set of marked plaquettes, thin or thick. Let $\mathcal L_n$ be the event that a cluster of at least $n$ plaquettes meets the ball $\mathsf B$ of a fixed radius that contains the supports.
\begin{theorem}\label{vw:dec}
Let $q_{\beta_{k_0}}\le q_*<1$ for one $k_0$. Then $q_{\beta_k}\le q_*$ for $k\ge k_0$. Let $n_k=\lceil\mathsf Ak\rceil$ with $\mathsf A>\frac{4\log2}{\log(1/q_*)}$. Then $\mathbb P_k(\mathcal L_{n_k})\to0$, uniformly in the volume, and
\[
\big|\Delta_k(f)-E_k[\mathcal D\,\mathbf 1_{\mathcal L_{n_k}^c}]\big|\le2K\,\mathbb P_k(\mathcal L_{n_k})\to0 .
\]
So $\Delta_k(f)\to0$ if and only if $E_k[\mathcal D\,\mathbf 1_{\mathcal L^c_{n_k}}]\to0$. With probability tending to $1$ every cluster that meets $\mathsf B$ has a diameter of at most $C\,k\,2^{-k}$.
\end{theorem}
\begin{proof}
$\log\varepsilon_\beta$ is $2(N^2-1)\log\beta-\frac{\beta\eta_N}4$ plus a constant. It increases and then decreases, and $q_\beta>1$ at $\beta=1$; so $q_\beta<1$ occurs only on the decreasing part, and $\beta_k$ increases. The ball meets $M\le C2^{4k}$ plaquettes. Theorem~\ref{vs2:peierls} gives $\mathbb P_k(\mathcal L_{n_k})\le C2^{4k}q_*^{\mathsf Ak}\to0$. The inequality is $|\mathcal D|\le2K$. A connected set of $n$ plaquettes has a diameter of at most $Cn2^{-k}$.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{vs2:peierls}, \ref{rt2:thm}. Here is the conversion of sizes: a cluster of physical \emph{diameter} $\ell$ has at least $c\,\ell\,2^k$ plaquettes, and one that spans a physical \emph{area} $\mathcal A$ at least $c\,\mathcal A\,4^k$. Neither is needed: a number of plaquettes that grows like $k=\log_2\frac1a$ is enough. The bound does not ask whether a cluster is thin, so marked clusters that are thick in lattice units are covered too. A \emph{physical} thick vortex, whose flux is spread over a fixed distance, has only a small flux in each plaquette. It need not mark any, so the event $\mathcal L_{n_k}$ does not detect it.

\paragraph{3. Small clusters: their total area does not vanish.} Let $\mathcal Z$ be $4^{-k}$ times the number of marked plaquettes in $\mathsf B$ that lie in clusters of fewer than $n_k$ plaquettes. This is their area in units of the box.
\begin{theorem}\label{vw:small}
Parts (i) and (ii) need no premise; (iii) uses that of Theorem~\ref{vw:dec}.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $E_k\mathcal Z\le C\,4^{k}\,\varepsilon_{\beta_k}$.
\item For every $\delta>0$ there are $c_\delta>0$ and $\beta_\delta$ with $\mathbb P(p\text{ marked})\ge c_\delta\,e^{-6(\eta_N+\delta)\beta}$ for $\beta\ge\beta_\delta$.
\item If $\beta_k\to\infty$ and $\limsup_k\frac{\beta_k}{k\log2}<\frac1{3\eta_N}$, then $E_k\mathcal Z\to\infty$. With the rate of asymptotic freedom, $\beta_k\sim4Nb_0\,k\log2$, this is the case for $N=2$ and $N=3$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $\mathbb P(p\text{ marked})\le\varepsilon_\beta$ and $M\le C2^{4k}$. (ii) Let $l$ be a link of $p$ and $\delta'>0$. By Lemma~\ref{w:lem:plaqenergy} and Markov's inequality all six plaquettes at $l$ have $\sigma\le\delta'$ with probability at least $\frac12$ for large $\beta$. Given the other links, the density of $U_l$ is $e^{-\beta\sum_i\sigma(U_lA_i)}/\mathsf z$ with $\mathsf z\le1$, $A_i$ the staples. On this event all $A_i^{-1}$ are close to one element $V$. For $U_l=gV$ with $g$ in the open set $\frac\delta3<\sigma(g)-\eta_N<\frac{2\delta}3$ all six $\sigma(U_lA_i)$ lie in $(\eta_N,\eta_N+\delta)$, if $\delta'$ is small. So the conditional probability that $p$ is marked is at least the Haar measure of this set times $e^{-6\beta(\eta_N+\delta)}$. (iii) By (ii) the mean number of marked plaquettes in $\mathsf B$ is at least $c\,2^{4k}e^{-6(\eta_N+\delta)\beta_k}$, and those in larger clusters contribute at most $C2^{4k}q_*^{n_k}\to0$. So $E_k\mathcal Z\ge c\,4^ke^{-6(\eta_N+\delta)\beta_k}-o(1)$, and the exponent $2\log2\,k-6(\eta_N+\delta)\beta_k$ tends to $\infty$ for small $\delta$. $4Nb_0\cdot3\eta_N=0.56$ for $N=2$ and $0.94$ for $N=3$.
\end{proof}
\noindent\emph{Used:} Proposition~\ref{w:prop:CB}, Lemma~\ref{w:lem:plaqenergy}, Theorem~\ref{vs2:peierls}. So a bound $|\mathcal D|\le\delta+C\mathcal Z$ gives nothing for $SU(2)$ and $SU(3)$ at the expected rate. Small marked clusters are ordinary short-distance fluctuations. Their effect on smooth observables can only disappear by cancellation, that is, by renormalization, and not by rarity.

\paragraph{4. What this settles.} Coherent marked clusters are removed from the rotation problem, by one premise on one coupling. What is left is the signed mean $E_k[\mathcal D\mathbf 1_{\mathcal L^c}]$ over configurations with clusters of at most $\mathsf A\log_2\frac1a$ plaquettes. It contains the ordinary fluctuations of the field and the thick vortices. It is stated in the Wilson measure alone. No estimate for it is known here, and it is the ultraviolet part of the problem. The exact formula of Theorem~\ref{cs:formula} is the one tool in this paper that keeps the sign.

\paragraph{5. Ledger.} \emph{Proved, no open premise:} Theorem~\ref{vw:nogo}, with a uniform gap, which holds along $\beta_k$; Theorem~\ref{vw:small}(i), (ii). \emph{Proved from $q_{\beta_{k_0}}<1$ for one $k_0$:} Theorems~\ref{vw:dec}, \ref{vw:small}(iii); (iii) also needs the stated rate of $\beta_k$. \emph{Disproved as a route:} hypothesis (G) for all $f$, unless the limit is trivial. \emph{Open:} the premise, and $E_k[\mathcal D\mathbf 1_{\mathcal L^c}]\to0$ for $SU(N)$.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Smoothed loops are not constant; weights of small clusters; the free rotation defect}\label{nx:sec}
\hdl{iii, iv}{Loops of a field smoothed at a fixed physical scale obey an area law, and they do not become constant in any limit.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked whether the limit can be shown to be trivial or not, and whether the physical thick vortices, which mark no plaquette, are the residual that carries the continuum. This section proves one half: in units of the box, loops of a field that is smoothed at a \emph{fixed physical scale} keep a variance of order $\frac1{N^2}$ in every limit. So the smoothed field does not become a constant. It also decides for which weights small clusters disappear, and computes the free rotation defect. Notation of \S\S\ref{cp:sec}, \ref{vw:sec}; $D_3(\beta;L)\le\frac1{45}$, and along $\beta_k$ all constants are uniform in units of the box.

\paragraph{1. Smoothed links.} Fix a length $b$, a power of $2$ times a unit of the box, a width $h$, and two directions $\mu\ne\nu$. A \emph{smoothing map} assigns to a finite set of coarse links $e$ of length $b$ in the $(\mu,\nu)$ plane variables $V_e\in SU(N)$ with: (S1) $V_e$ is a measurable function of the fine links and transforms like a link under gauge transformations; (S2) $V_e$ depends on links at distance at most $h$ from $e$ in $\nu$ and the other transverse directions; for $e$ in direction $\mu$ only on links in the closed slab between the two hyperplanes through its ends, and for $e$ in direction $\nu$ on links at distance at most $b$ in $\mu$; (S3) if the links in direction $\mu$ that cross one hyperplane are multiplied by a central $z$, each $V_e$, $e$ in direction $\mu$, that crosses it is multiplied by $z$. \emph{Example:} $V_e=\Pi$ of the mean of the products over any fixed family of monotone fine paths from end to end in this region, $\Pi$ as in Lemma~\ref{w:lem:polar}. The family may grow as $a\to0$, with $b$ and $h$ fixed.
\begin{theorem}[Area law for smoothed loops]\label{nx:area}
Let $w(\mathsf R\times\mathsf T)=\frac1N\Tr V_C$ for the coarse rectangle $C$ with sides $\mathsf R>2h$ in $\nu$ and $\mathsf T>2b$ in $\mu$. Then in the infinite-volume state
\[
|\langle w(\mathsf R\times\mathsf T)\rangle|\ \le\ e^{-\sigma_L(\mathsf R-2h)(\mathsf T-2b)} .
\]
\end{theorem}
\begin{proof}
We follow Theorem~\ref{cp:area} with slabs in place of slices. Take $\mu$ as time on the torus $(n_j)^4$. For the slab between two coarse hyperplanes let $\mathsf B$ be the operator on $L^2\otimes\C^N\otimes\C^N$ whose kernel is the Wilson weight of the slab, integrated over its interior links, with the matrix $V_e\otimes\overline{V_{e'}}$ inserted, $e,e'$ the two vertical coarse links of $C$ in the slab. By (S2) the integrand is a function of the links in the closed slab, so $\langle w\rangle$ is a trace of a product of such operators, for the slabs that do not meet the regions of the horizontal sides. There are $(\mathsf T-2b)/b$ of them. The two outer parts contain the horizontal sides. Their kernels are at most the free kernel times a matrix with the Hilbert--Schmidt norm $\sqrt N$, and together with the factor $\frac1N$ they give at most $1$. So $|\langle w\rangle|\le(1+o(1))\prod\lambda_0^{-b}\|\mathsf B\|$.

\emph{The norm.} $\|\mathsf B\|^{2m}=\|(\mathsf B^*\mathsf B)^m\|\le\Tr(\mathsf B^*\mathsf B)^m=Z\,\langle X\overline{X'}\rangle$ on the torus with the side $\ell_j=2mb$ in direction $\mu$, where $X$, $X'$ are the traces of the products of $V$ and its time reflections along two closed lines in direction $\mu$, at $\nu$-distance $\mathsf R$. $X$ and $X'$ are functions of the links at distance at most $h$ from their lines, and $|X|,|X'|\le N$. By (S3) both are multiplied by $z$ if all $\mu$-links across one hyperplane are multiplied by $z$. So $X$ changes the electric flux along $\mu$ by one unit, and $\overline{X'}$ changes it back. Take $\nu$ as time. The steps between the two supports are $\mathsf R-2h$ in number and free of insertions, and the flux there is not $0$ if it is $0$ outside; if it is not $0$ outside, the outer steps give more. As in part (b) of the proof of Theorem~\ref{cp:area}, $\langle X\overline{X'}\rangle\le2N\cdot N^2e^{-\sigma_L\ell_j(\mathsf R-2h)}$ and $Z\le2\lambda_0^{\ell_j}$ for large $j$. Take the $2m$-th root and let $j\to\infty$: $\|\mathsf B\|\le\lambda_0^be^{-\sigma_Lb(\mathsf R-2h)}$.
\end{proof}
\noindent\emph{Used:} proof of Theorem~\ref{cp:area}, Lemma~\ref{ow:A}, Proposition~\ref{su:flux}. The only change is that charges have a width $h$.

\paragraph{2. The smoothed field is not constant.}
\begin{theorem}[Smoothed loops fluctuate]\label{nx:var}
Let $M=2N^2$, and let $\gamma_1,\dots,\gamma_M$ be the coarse paths from $0$ to $\mathsf Te_\mu$ that go $i\mathsf R$ along $\nu$, then $\mathsf T$ along $\mu$, then back along $\nu$. Let $w_{ij}=\frac1N\Tr V_{\gamma_i}V_{\gamma_j}^{-1}$, the loop of a rectangle with sides $|i-j|\mathsf R$ and $\mathsf T$. For at least one pair $i\ne j$
\[
\langle|w_{ij}|^2\rangle-|\langle w_{ij}\rangle|^2\ \ge\ \frac1{2N^2-1}-e^{-2\sigma_L(\mathsf R-2h)(\mathsf T-2b)} .
\]
For large $\mathsf R,\mathsf T$ this is positive, uniformly along $\beta_k$. The law of the finitely many $V_e$ has limit points for $k\to\infty$, and the bound holds in each of them. So in no limit is the smoothed field on $\R^4$ concentrated on one gauge orbit. In particular it is not a pure gauge.
\end{theorem}
\begin{proof}
For $g_i=V_{\gamma_i}\in SU(N)$ the matrix $G_{ij}=\frac1N\Tr g_ig_j^{-1}$ has rank at most $N^2$ and trace $M$, so the mean of $|G_{ij}|^2$ over $i\ne j$ is at least $\frac{M-N^2}{N^2(M-1)}=\frac1{2N^2-1}$ (step (1) of Theorem~\ref{ak:hol}). Take the expectation and choose a pair for which it is attained or exceeded. The common horizontal parts cancel in $V_{\gamma_i}V_{\gamma_j}^{-1}$, so Theorem~\ref{nx:area} bounds $|\langle w_{ij}\rangle|$. $SU(N)$ is compact, $w_{ij}$ is continuous in the $V_e$, and there are finitely many pairs. On one gauge orbit $w_{ij}$ is constant.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{nx:area}, \ref{ak:hol}(1), compactness. \emph{What is new:} the loops of Theorem~\ref{ak:hol} wind around a finite torus. These are contractible loops on $\R^4$, and confinement is what makes them fluctuate. \emph{Reading.} Constant smoothed loops and the area law exclude each other, because $SU(N)$ matrices have room for at most $N^2$ mutually orthogonal elements. Under the premise of Theorem~\ref{vw:dec} there is no large marked cluster, so this disorder is not carried by thin sheets. If center flux carries it, it is the flux of thick vortices.

\emph{What it does not say.} This is not $(\mathfrak C4)$. $(\mathfrak C4)$ asks for correlation over a physical time, that is, for a state of finite energy. A field whose smoothed holonomies are independent at different places has the variance of the theorem and no such state. So triviality in the strong sense, a constant smoothed field, is excluded; triviality in the sense of $(\mathfrak C4)$ is open.

\paragraph{3. Weights of small clusters.} Let $g$ be bounded with support in $\mathsf B$ and $\mathcal Z_s(g)=a^s\sum_pg(p)\mathbf 1\{p\text{ marked}\}$, $a=2^{-k}$. The weight $s=2$ is an area, $s=4$ a density per volume.
\begin{theorem}\label{nx:weight}
On all tori with even sides and in their limits, for $\beta\ge1$, with $C$ depending on $\mathsf B$ only,
\[
\langle|\mathcal Z_s(g)|\rangle\le C\|g\|_\infty\,a^{s-4}\varepsilon_\beta,\qquad\operatorname{Var}\mathcal Z_s(g)\le C\|g\|_\infty^2\big(a^{2s-4}\varepsilon_\beta+a^{2s-8}\varepsilon_\beta^2\big).
\]
So for $s\ge4$ both tend to $0$ if $\beta_k\to\infty$. For $s=2$ and $N=2,3$ the first moment for $g=1$ diverges at the rate of asymptotic freedom.
\end{theorem}
\begin{proof}
There are at most $Ca^{-4}$ plaquettes in $\mathsf B$, $\mathbb P(p\text{ marked})\le\varepsilon_\beta$ and $\mathbb P(p,p'\text{ marked})\le\varepsilon_\beta^2$ for $p\ne p'$ (Proposition~\ref{w:prop:CB}). The variance is at most the second moment. The last statement is Theorem~\ref{vw:small}(iii).
\end{proof}
\noindent\emph{Used:} Proposition~\ref{w:prop:CB}, Theorem~\ref{vw:small}. So the estimate of the total \emph{area} of small clusters that was asked for is false for $SU(2)$ and $SU(3)$ at the expected rate, and the estimate for a \emph{volume density} is true. That a smooth observable reacts to small clusters like a volume density is not proved.

\paragraph{4. The free rotation defect, exactly.} Take the free lattice gauge field, one color, action $\frac12\sum_p(dA)_p^2$, and for a unit bivector $B$ the gauge-invariant field $F_B=\sum_{\mu<\nu}B_{\mu\nu}F_{\mu\nu}$. As a specified quadratic observable take $F_B(x)F_B(0)$, integrated with a smooth function of $x$ supported away from $0$.
\begin{theorem}\label{nx:free}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item The propagator is, for $x\ne0$ fixed and $a\to0$,
\[
G_a(x)=\frac1{4\pi^2x^2}+\frac{a^2}{2\pi^2}\,\frac{\sum_\mu x_\mu^4-\frac12(x^2)^2}{(x^2)^4}+O(a^4).
\]
\item The term of order $a^0$ of $\langle F_B(x)F_B(0)\rangle$ is invariant under the simultaneous turn $R$ of $B$ and $x$. With $\mathcal A_0(B,x)$ the coefficient of $a^2$ minus the one for $(RB,Rx)$, and $|x|=1$,
\[
\mathcal A_0(e_1\wedge e_3,e_1)=-\frac{3168}{625\,\pi^2},\qquad\mathcal A_0(e_1\wedge e_2,e_1)=-\frac{2304}{625\,\pi^2},
\]
and in general it scales like $|x|^{-6}$.
\item For the full trace $\sum_{\mu<\nu}F_{\mu\nu}(x)F_{\mu\nu}(0)$ the correlation is $0$ for $x\ne0$ at every $a$, so $\mathcal A_0=0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $\frac1{\hat k^2}=\frac1{k^2}+\frac{a^2}{12}\frac{\sum k_\mu^4}{(k^2)^2}+O(a^4k^2)$; tested with a smooth function supported away from $0$ the remainder is $O(a^4)$. $\frac1{(k^2)^2}$ is, for $x\ne0$, the transform of $-\frac1{16\pi^2}\log x^2$ up to a constant, so the second term is $-\frac{a^2}{192\pi^2}\sum_\mu\partial_\mu^4\log x^2$. $\sum\partial_\mu^4\log x^2=-96\,\frac{\sum x_\mu^4-\frac12(x^2)^2}{(x^2)^4}$. (ii) $\langle F_BF_B\rangle$ has the kernel $\sum_{\mu\nu\rho}B_{\nu\mu}B_{\rho\mu}\hat k_\nu\hat k_\rho/\hat k^2$, with $\hat k_\nu\hat k_\rho=k_\nu k_\rho\big(1-\frac{a^2}{24}(k_\nu^2+k_\rho^2)\big)+O(a^4)$ for fields at the centers of the plaquettes. The derivatives of (i) are rational functions; their values are computed exactly. (iii) The kernel is $3\hat k^2/\hat k^2=3$, a constant.
\end{proof}
\noindent\emph{Used:} Fourier transform. \emph{Check} (NUMERICAL): against the lattice Green function the coefficient of $a^2$ for $B=e_1\wedge e_3$, $x\parallel e_1$ is $-0.531$ and $-0.518$ at $|x|/a=14,20$, and $-\frac5{\pi^2}=-0.507$ is predicted. (iii) shows that the corrections of the numerator must be kept: with the propagator alone one would find a spurious defect for the full trace.

\paragraph{5. The first interacting coefficient.} It is not computed here. Three facts fix what such a computation can give. (a) An expansion $a^2\mathcal A_0+g_0^2a^2\mathcal A_1$ with $\mathcal A_1$ independent of $a$ does not hold in general: one-loop terms carry $\log(a^2k^2)$, so the first correction has the form $g_0^2a^2(\mathcal A_1\log\frac1a+\mathcal A_1')$. (b) On the lattice the one-loop terms are not all proportional to $N$; the expansion of the plaquette and of the Haar measure also gives a part proportional to $\frac1N$, as in the known ratio of the $\Lambda$ parameters (A.~Hasenfratz and P.~Hasenfratz, Phys.\ Lett.\ B \textbf{93} (1980) 165). (c) \emph{Range.} For distances fixed in units of the box, $g_0^2\log\frac1a$ does not tend to $0$ along an asymptotically free trajectory. So the expansion in $g_0^2$ describes distances that are small in units of the box, and no finite number of its coefficients decides $\Delta_k(f)\to0$.

\paragraph{6. Ledger.} \emph{Proved, no open premise:} Theorems~\ref{nx:area}, \ref{nx:var}, along $\beta_k$; \ref{nx:weight}, the bounds; \ref{nx:free}, for the free field. \emph{Proved with a premise on the rate of $\beta_k$:} the divergence in Theorem~\ref{nx:weight}. \emph{Disproved:} a constant smoothed field in a limit; a small total area of small clusters, at that rate. \emph{Open for $SU(N)$:} $(\mathfrak C4)$; the signed mean of Theorem~\ref{vw:dec}; the first interacting coefficient. \emph{Reported only:} (a), (b) of no.~5.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Large clusters are settled; why a uniform expansion fails at the distance of the box}\label{lr:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard split the signed rotation defect into three lemmas: (A) $\sup_\Lambda|\E\mathcal D|\to0$, by a uniform perturbative remainder (UPR); (B) an $L^p$ bound for $\mathcal D$; (C) a local bound for the probability of large clusters. This section proves (B) and (C) from one premise, for every observable of polynomial growth, shows that (A) for all $f$ is the rotation invariance $(\mathfrak C3)$ itself, and shows that no expansion in the bare coupling with bounded coefficients is uniform at the distance of the box. Notation of \S\S\ref{vw:sec}, \ref{nx:sec}. Lengths are in units of the box, $a=2^{-k}$, so $\log_2\frac1a=k$ is a pure number.

\paragraph{1. Large clusters: (B) and (C).}
\begin{theorem}\label{lr:lcr}
Let $q_{\beta_{k_0}}\le q_*<1$ for one $k_0$. Let $O_k$ be observables with $|O_k|\le C2^{mk}$, $m\ge0$, let $\mathsf B$ be a fixed ball, and let $\mathcal L_n$ be the event that a cluster of at least $n$ plaquettes meets $\mathsf B$. If $n_k\ge\mathsf Ak$ with $\mathsf A>\frac{(4+m)\log2}{\log(1/q_*)}$, then
\[
\big\langle|O_k|\,\mathbf 1_{\mathcal L_{n_k}}\big\rangle_k\ \le\ C'\,2^{(4+m)k}q_*^{\mathsf Ak}\ \longrightarrow\ 0,
\]
uniformly over all tori with even sides, and in infinite volume.
\end{theorem}
\begin{proof}
At most $C2^{4k}$ plaquettes meet $\mathsf B$. Theorem~\ref{vs2:peierls} bounds the probability that a cluster of at least $n$ plaquettes contains one of them by $C2^{4k}q_{\beta_k}^{\,n}$, with constants that do not depend on the torus, and $q_{\beta_k}\le q_*$ for $k\ge k_0$ (Theorem~\ref{vw:dec}). Multiply by the bound for $|O_k|$.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{vs2:peierls}, \ref{vw:dec}. \emph{Remarks.} (i) No collar is needed: a cluster that comes from outside is counted at a plaquette where it meets $\mathsf B$. The volume of the torus does not occur. (ii) No $L^p$ bound is needed. On the lattice every polynomial in plaquette variables with factors $a^{-1}$ and $\beta_k$ grows at most like a power of $2^k$, since $\beta_k\le C_N4^k(k+1)$ (Theorem~\ref{ct2:upper}), and $\mathsf A$ is free. So the theorem covers the $F_f$, with $m=0$, and also smeared densities $\sum_pf(p)\beta_k\sigma(U_p)$ and their products.

\paragraph{2. The volume.} For $|O|\le1$ of fixed support the means on straight and turned tori of side at least $s$ differ from the infinite volume by at most $225\,e^{-m_0\ell/4}$, $\ell\ge\frac s4$, uniformly in $k$ (Proposition~\ref{sc2:torus}, Theorem~\ref{tu:torus}). So the remainder of the volume in (UPR), divided by $a^2$, tends to $0$ on the class of tori with $s_k\ge Ck$, for a large constant $C$. This is a gain from the gap. For the free field it is only $O(s^{-4})$ (no.~4).

\paragraph{3. What (A) is, and what cannot prove it.}
\begin{proposition}\label{lr:A}
Under the premise of Theorem~\ref{lr:lcr}, for each $f$, $\Delta_k(f)\to0$ if and only if $E_k[\mathcal D\mathbf 1_{\mathcal L^c_{n_k}}]\to0$. Without a premise, $\Delta_k(f)\to0$ for all $f$ if and only if $(\mathfrak C3)$ holds.
\end{proposition}
\begin{proof}
Theorem~\ref{lr:lcr} with $O=\mathcal D$, and Theorem~\ref{cs:equiv}.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{lr:lcr}, \ref{cs:equiv}. So the corollary ``(A), (B), (C) give the signed limit'' is correct, but (A) is the full statement to be proved. The cluster cutoff neither helps nor hurts.
\begin{theorem}[No uniform expansion at the distance of the box]\label{lr:noexp}
Let $V$ be a smoothing map as in \S\ref{nx:sec} with $V=1$ for $U=1$, and $w=w(\mathsf R\times\mathsf T)$. Suppose $\beta_k\to\infty$, $g_k^2=2N/\beta_k$. For $\sigma_*(\mathsf R-2h)(\mathsf T-2b)>0$ there are no $n$ and no numbers $c_1,\dots,c_n$ independent of $k$ with
\[
E_kw=1+\sum_{j=1}^nc_jg_k^{2j}+o(1)\qquad(k\to\infty).
\]
The same holds if the $c_j$ may depend on $k$ but stay bounded.
\end{theorem}
\begin{proof}
The right side tends to $1$, the value of $w$ on the flat field. By Theorem~\ref{nx:area} $|E_kw|\le e^{-\sigma_*(\mathsf R-2h)(\mathsf T-2b)}<1$ for all $k$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{nx:area}. Confinement is seen at order $g^0$: at a fixed distance in units of the box the expansion fails in its first term. In perturbation theory this appears as coefficients that grow like powers of $\log\frac1a$, so that $g_k^{2}\log\frac1a$ stays of order $1$. The theorem is on $E_kw$ and not on $\Delta_k$. It does not disprove (UPR), which concerns a difference in which the leading terms cancel. But it excludes the proof of (UPR) by a uniform expansion of the two expectations. If an expansion in $a^2$ exists at this distance, the natural coefficient is the mean of a dimension-six term in the interacting continuum theory, and not the free coefficient $c_0(f)$ of Theorem~\ref{nx:free}.

\paragraph{4. (UPR) for the free field, uniformly in the volume.}
\begin{theorem}\label{lr:free}
For the free lattice gauge field let $q_a(h)$ be the variance of $\sum_{\mu<\nu}\int h_{\mu\nu}F_{\mu\nu}$, $h$ smooth with compact support, with the sums over $p\ne0$ on the torus of side $s\ge1$ or in infinite volume. Then
\[
q_a(h)=q_0^{(s)}(h)+a^2c_0^{(s)}(h)+O(a^4),\qquad q_0^{(s)}(h)=q_0(h)+O(s^{-4}),
\]
with constants that do not depend on $s$. So $a^{-2}\big(q_a(h)-q_a(Rh)\big)\to c_0(h)-c_0(Rh)$ uniformly on the tori with $s\ge s_a$, if $s_a^{4}a^2\to\infty$.
\end{theorem}
\begin{proof}
$q_a(h)$ is the mean over the momenta of $\sum_\mu|\sum_\nu\hat k_\nu\hat h_{\nu\mu}|^2/\hat k^2$, up to terms smaller than every power of $a$ from the sums over plaquettes. For $|k_\mu|\le\frac\pi a$ its expansion to order $a^2$ has a remainder of at most $Ca^4|k|^4|\hat h(k)|^2$, and the expansion itself is bounded by $C(1+a^2|k|^2)|\hat h(k)|^2$. $\hat h$ decreases faster than every power, so $s^{-4}\sum_k$ of these bounds is bounded uniformly in $s\ge1$. The integrand of $q_0$ is bounded, smooth outside $0$ and homogeneous of degree $0$ at $0$ to leading order; the difference of $s^{-4}\sum_{k\ne0}$ and the integral is $O(s^{-4})$. The same holds for $c_0^{(s)}$, whose integrand is $O(|k|^2)$ at $0$. $q_0(h)=q_0(Rh)$.
\end{proof}
\noindent\emph{Used:} Fourier series.

\paragraph{5. Ledger.} \emph{Proved, no open premise:} Theorem~\ref{lr:free}, for the free field; no.~2, along $\beta_k$; the second statement of Proposition~\ref{lr:A}. \emph{Proved if $q_{\beta_{k_0}}<1$ for one $k_0$:} Theorem~\ref{lr:lcr}, that is (B) and (C), and the first statement of Proposition~\ref{lr:A}. \emph{Proved if $\beta_k\to\infty$:} Theorem~\ref{lr:noexp}. \emph{Disproved:} a uniform expansion of $E_kw$ in the bare coupling with bounded coefficients at the distance of the box. \emph{Open for $SU(N)$:} (A), which is $(\mathfrak C3)$; (UPR); the premises.
\renewcommand{\qedsymbol}{\openbox}

\subsection{What can contract under blocking, and what cannot}\label{ed:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for a uniform decrement of the full effective interaction in one blocking step, for all $t\in[-1,1]$ and all volumes, with summable errors. This section proves that the \emph{full} interaction cannot be driven to $0$ on the trajectory $\beta_k$. Only its part that is odd under $s$ can. For the free field it does, by a factor $\frac14$ for each halving of $a$. The section also places the endpoints $t=\pm1$, and settles what a positive twist density contributes to an observable. Notation of \S\ref{cs:sec}.

\paragraph{1. The recursion as a criterion.}
\begin{proposition}\label{ed:rec}
Let $E_j\ge0$ and $0\le q<1$. There are $s_j\ge0$ with $E_{j+1}\le qE_j+s_j$ and $\sum_js_j<\infty$ if and only if $\sum_jE_j<\infty$. There are such $s_j$ with $s_j\to0$, and $E$ bounded, if and only if $E_j\to0$.
\end{proposition}
\begin{proof}
If $\sum E_j<\infty$ or $E_j\to0$, take $s_j=E_{j+1}$. Conversely $E_j\le q^jE_0+\sum_{r<j}q^{j-1-r}s_r$. Summed over $j$ this gives $\sum E_j\le\frac{E_0+\sum s_r}{1-q}$, and it tends to $0$ if $s_r\to0$.
\end{proof}
\noindent So the abstract lemma is correct, and by itself it is a reformulation of the convergence. It becomes an argument only if the decrement comes from the structure of one step.

\paragraph{2. The full interaction does not contract.} Let $\mathsf Q$ be an exact blocking to coarse blocks of side $1$, in units of the box, and let the effective action on each torus $\Lambda$ of $|\Lambda|$ blocks be written as
\[
-\log(\text{density of the block field})=-\mathsf c\,|\Lambda|+\Phi_\Lambda,\qquad\|\Phi_\Lambda\|_\infty\le\delta\,|\Lambda|,
\]
with the partition function kept, so that $Z(\Lambda)=\int e^{\mathsf c|\Lambda|-\Phi_\Lambda}dV$, and with one constant $\mathsf c$ for the tori with sides $1$ and $2$. $\delta$ is a bound for the interaction per block, in the weakest sense. Every norm that sums the terms at a block controls it.
\begin{theorem}[A floor for the interaction]\label{ed:floor}
At every $\beta_k$, $\delta\ge\frac1{1440}$. So there is no uniform one-step decrement of a norm of the full interaction, with a factor $q<1$, summable errors and a uniform initial bound, that holds for all steps from $a$ to the box as $k\to\infty$.
\end{theorem}
\begin{proof}
$|\log Z(\Lambda)-\mathsf c|\Lambda||\le\delta|\Lambda|$, since $dV$ has mass $1$. The torus with one side $1$ and three sides $2$ has $8$ blocks, the torus $2^4$ has $16$. So the constants cancel in $D_3=2\log Z(1\times2^3)-\log Z(2^4)$ and $\frac1{45}=D_3\le2\cdot8\,\delta+16\,\delta=32\,\delta$ (Theorem~\ref{rt2:thm}(i)). A decrement as described would give $\delta\to0$ after $k\to\infty$ steps, by Proposition~\ref{ed:rec}.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{rt2:thm}, exactness of blocking. This is as it should be: the interaction at the scale of the box is what makes the gap and the string tension. A proof of rotation invariance must therefore split the interaction and contract the odd part $A_-$ alone. The even part, which contains the running coupling, must be carried along and not estimated away.

\paragraph{3. The odd part contracts for the free field.}
\begin{theorem}\label{ed:free}
For the free lattice gauge field and $h$ smooth with compact support let $\mathcal E_k=|q_a(h)-q_a(Rh)|$, $a=2^{-k}$ (Theorem~\ref{lr:free}). There is $C_h$ with $\mathcal E_{k+1}\le\frac14\mathcal E_k+C_h16^{-k}$. The variance $q_a(h)$ itself does not contract: it tends to $q_0(h)$, which is not $0$ unless $d^*h=0$.
\end{theorem}
\begin{proof}
$q_a(h)-q_a(Rh)=a^2(c_0(h)-c_0(Rh))+O(a^4)$. Replace $a$ by $\frac a2$ and subtract a quarter. $q_0(h)=\int|\hat J|^2/k^2$ with $J=d^*h$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{lr:free}. This is the form that an estimate for $SU(N)$ should have:
\begin{hypothesis}[$(\mathfrak V^-)$: decrement of the odd part]\label{ed:odd}
There are $q<1$, a norm $\|\cdot\|_-$ on odd block actions and numbers $s_{j}$ with $\sum s_j<\infty$, independent of $k$ and of the volume, such that the odd parts of the action on $C$ after $j$ further steps, with a blocking of $C$ that commutes with $s$, satisfy $\|A_-^{(j+1)}\|_-\le q\|A_-^{(j)}\|_-+s_j$, and such that $\|A^{(j)}_-\|_-\le\kappa$ gives (V1$'$) with this $\kappa$.
\end{hypothesis}
\noindent It is OPEN. The step acts on $A_-$ linearly, to first order, by a conditional expectation in the \emph{even} measure. So its proof needs control of the even measure at every scale, large fields included. For the curvature of the effective action no margin that is uniform in the volume exists (Theorem~\ref{cq:thm:soft}), so a bound of the Hessian from below cannot be the tool.

\paragraph{4. The endpoints.}
\begin{proposition}\label{ed:end}
On a finite torus $t\mapsto\nu_t(G_t)$ and $t\mapsto\Cov_{\nu_t}(G_t,q_x)$ are real analytic on a neighbourhood of $[-1,1]$, so the suprema over $(-1,1)$ and $[-1,1]$ agree. At $t=\pm1$ clustering, with a rate uniform in $k$ and in the volume, and the bound for the influence of the volume hold for local observables of the block field.
\end{proposition}
\begin{proof}
$A_\pm$ and $q_x$ are bounded on a compact space. $\nu_{\pm1}$ are the block laws of Wilson measures (Theorem~\ref{cs:formula}), so Theorems~\ref{vo:thm} and \ref{tu:torus} apply, because the mean of a local function of $V$ given $U$ is a local function of $U$.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{cs:formula}, \ref{vo:thm}, \ref{tu:torus}. So the endpoints are the well-controlled measures, and also the ones where the chessboard estimate is available through $U$. What is not controlled is the \emph{interior}, $|t|<1$, where $\nu_t$ does not come from a Wilson measure.

\paragraph{5. What a positive density gives.} Let $X_1,\dots,X_M$ be block characters, $|X_j|=1$, and $d_j=\E[1-\Re X_j]$.
\begin{proposition}\label{ed:deficit}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For $X_{Q,q}=\chi_q(\sigma_Q)$, $\frac1{n_L}\sum_Q\sum_{q=1}^{N-1}\E[1-\Re X_{Q,q}]=N\theta_L$, and for $q$ prime to $N$, $\E[1-\Re X_{Q,q}]\ge(1-\cos\frac{2\pi}N)\,\mathbb P(\sigma_Q\ne1)$ (K.~Whitford-Pollard). On the periodic box of Proposition~\ref{oh:density} the inner sum is at least $0.977\,(N-1)$.
\item If $|\E\prod_jX_j|\le\epsilon$, then $\sum_j\sqrt{2d_j}\ge1-\epsilon$. So decay of the product implies a positive deficit, and the converse is false (Proposition~\ref{js:density}).
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $\sum_{q=1}^{N-1}\omega^{qw}=-1$ for $w\ne0$, so the sum of $1-\Re\omega^{qw}$ is $N$. For $q$ prime to $N$ and $w\ne0$, $1-\cos\frac{2\pi qw}N\ge1-\cos\frac{2\pi}N$. The last number is $N\cdot0.977\frac{N-1}N$. (ii) $1-\epsilon\le\E|1-\prod X_j|\le\sum_j\E|1-X_j|\le\sum_j(\E|1-X_j|^2)^{1/2}$ and $|1-X_j|^2=2(1-\Re X_j)$.
\end{proof}
\noindent\emph{Used:} character sums, Proposition~\ref{oh:density}. In the proposed bridge ``$\rho_2>0$, (N1) identification, (N3) joint contraction imply a response of large loops'', (N1) and (N3) already give the conclusion, and by (ii) they imply a positive deficit. So $\rho_2>0$ is necessary and adds nothing to the premises. A response of large loops is proved without the bridge: Theorem~\ref{oa:thm} for thin loops, Theorems~\ref{nx:area} and \ref{nx:var} for smoothed ones. What is missing for $(\mathfrak C4)$ is correlation over a physical time, and no statement on block labels at one time gives it.

\paragraph{6. Ledger.} \emph{Proved, no open premise:} Propositions~\ref{ed:rec}, \ref{ed:end}, \ref{ed:deficit}; Theorem~\ref{ed:floor}, along $\beta_k$; Theorem~\ref{ed:free}, for the free field. \emph{Disproved:} a uniform decrement of the full effective interaction down to the box. \emph{Open for $SU(N)$:} $(\mathfrak V^-)$, (V2$'$), the control of $\nu_t$ for $|t|<1$, $(\mathfrak C4)$.
\renewcommand{\qedsymbol}{\openbox}

\subsection{How the odd insertion moves under blocking, and rotations from a finite box}\label{ip:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for the exact one-step identity of the insertion $A_-$ of Theorem~\ref{cs:formula}, with covariance, Jacobian and normalization terms, and for its channels that do not contract. The identity is exact and has one term. As a consequence rotation invariance follows from statements on a \emph{finite} number of block variables, and the measures $\nu_t$, $|t|<1$, are not needed. Notation of \S\ref{cs:sec}.

\paragraph{1. The setting of one step.} $C'\subset C$ is a coarser lattice with $sC'=C'$, for example $C'=2C$. The step is given by a positive smooth kernel $\kappa(V'|V)$ with $\int\kappa(V'|V)dV'=1$ and $\kappa(sV'|sV)=\kappa(V'|V)$: random shortest paths and the density $h$ as in \S\ref{cs:sec}, no.~3. The new action is
\[
A'(V')=-\log\int\kappa(V'|V)\,e^{-A(V)}\,dV .
\]
A blocking map with a delta function, its Jacobian and its coarea factor are limits of such kernels. Gauge averaging, if any, is part of $\kappa$. For $|t|\le1$ let $\E_t[\,\cdot\,|V']$ be the mean in the law of $V$ with density proportional to $\kappa(V'|V)e^{-A_+(V)-tA_-(V)}$.
\begin{theorem}[One-step insertion identity]\label{ip:one}
\[
A'_-(V')=\frac12\int_{-1}^1\E_t\big[A_-\,\big|\,V'\big]\,dt .
\]
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $A_-=\sum_xq_x$, then $A'_-=\sum_xq'_x$ with $q'_x=\frac12\int_{-1}^1\E_t[q_x|V']dt$, and $\|q'_x\|_\infty\le\|q_x\|_\infty$. In particular $\|A'_-\|_\infty\le\|A_-\|_\infty$, for every $\beta$, volume and kernel.
\item The linear part is $\mathcal TA_-=\E_0[A_-|V']$, the conditional mean in the even law, and it is odd. The remainder is of third order:
\[
A'_--\mathcal TA_-=\frac12\int_{-1}^1\int_0^t(t-u)\,\kappa_{3,u}\big(A_-\big|V'\big)\,du\,dt,
\]
$\kappa_{3,u}$ the third cumulant in the law $\E_u[\,\cdot\,|V']$.
\item After $j$ steps the same formula holds with the composed kernel, in one stroke from the first insertion.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $\Psi_t(V')=-\log\int\kappa(V'|V)e^{-A_+-tA_-}dV$. Then $\Psi_1=A'$. The substitution $V\to sV$ gives $\Psi_t(sV')=\Psi_{-t}(V')$, so $A'\circ s=\Psi_{-1}$ and $A'_-=\frac12(\Psi_1-\Psi_{-1})=\frac12\int_{-1}^1\partial_t\Psi_tdt$. $\partial_t\Psi_t=\E_t[A_-|V']$. (i) is linearity and $|\E_t[q]|\le\|q\|_\infty$. (ii) $\partial_t\E_t[A_-|V']=-\operatorname{Var}_t$ and $\partial_t^2\E_t[A_-|V']=\kappa_{3,t}$. In Taylor's formula at $t=0$ the linear term integrates to $0$. $\E_0[A_-|sV']=\E_0[A_-\circ s|V']=-\E_0[A_-|V']$. (iii) A product of kernels that commute with $s$ is one.
\end{proof}
\noindent\emph{Used:} the definitions. The Jacobian and the normalization do not appear, because $\kappa$ does not depend on $t$ and $\partial_t$ acts on the logarithm of one integral. The covariance term of second order is present in $A'_+$ and cancels in $A'_-$. (Check of the identity on a finite model: difference $2\cdot10^{-16}$, remainder divided by $8$ when $A_-$ is halved.)

\paragraph{2. Which channels do not contract.} By (i) the factor per term is at most $1$, with no estimate at all. But a block of $C'=2C$ contains $16$ sites. So for the sum of the terms in one block a gain below $\frac1{16}$ per term is needed. The classification by dimension gives: a local polynomial of dimension $d$ gains $2^{-d}$ per term at the free level, so $2^{4-d}$ per block. $d=4$ is the channel that does not contract, and $d<4$ grows. By Theorem~\ref{cs:dim} no polynomial of dimension at most $5$ is odd. The first odd one has $d=6$ and the factor $\frac14$, as in Theorem~\ref{ed:free}. So \emph{no relevant or marginal polynomial channel exists, by exact symmetry}, and no renormalization condition is needed for $A_-$. Non-polynomial local terms, such as those from small marked clusters (\S\ref{vw:sec}), are not classified. For them only the factor $1$ of (i) is proved.

\paragraph{3. Rotations from finitely many block variables.} Fix a block length $b=2^{-j}$ in units of the box. After $k-j$ steps let $C_b$ be the block lattice, $\nu_{k,b}$ and $\nu^R_{k,b}$ the laws of the block field on the torus $\mathbb T_m=\R^4/mC_1$, a finite number of variables in $SU(N)$ that does not depend on $k$, and $A_-^{(k,b)}$ the odd part of the action. Let $F_f^{b}$ be the observables of \S\ref{ro:sec}, no.~5, built from the block field on $C_b$, continuous in it, and
\[
r_{k,b}(f)=\Big|E_k\prod_iF_{f_i}-E_k\prod_iF^{b}_{f_i}\Big| .
\]
\begin{theorem}\label{ip:finite}
Let $K=\prod_i\|f_i\|_1$, which bounds both products. For $\ell=2^h\cdot4$ large enough for Theorem~\ref{tu:torus} and tori $\mathbb T_m$ of side at least $\ell$ that contain the supports as required there,
\[
|\Delta_k(f)|\ \le\ K\big(e^{2\|A_-^{(k,b)}\|_{\infty,\mathbb T_m}}-1\big)+450\,K\,e^{-m_0\ell/4}+r_{k,b}(f)+r_{k,b}(sf).
\]
So $(\mathfrak C3)$ holds if
\begin{enumerate}[label=\textup{(W\arabic*)},nosep]
\item for each $b$ and each torus $\mathbb T_m$ every limit point of the laws $\nu_{k,b}$ for $k\to\infty$ is invariant under $s$; it is enough that $\|A_-^{(k,b)}\|_{\infty,\mathbb T_m}\to0$;
\item $\lim_{b\to0}\limsup_{k\to\infty}r_{k,b}(f)=0$ for all $f$.
\end{enumerate}
\end{theorem}
\begin{proof}
$\prod F^b_{f_i}=G$ is a function of the block field, the same for $\Gamma$ and $R\Gamma$, $|G|\le K$. $\nu^R_{k,b}$ has the density $e^{2A_-}$ with respect to $\nu_{k,b}$, so $|\nu(G)-\nu^R(G)|\le K(e^{2\|A_-\|_\infty}-1)$ on $\mathbb T_m$. Theorem~\ref{tu:torus} replaces $\mathbb T_m$ by the infinite volume, twice, with the error $225K e^{-m_0\ell/4}$ each. $\nu^R(G)=\nu(G\circ s)$ and $F_f^b\circ s=F^b_{sf}$; the rest is the end of the proof of Theorem~\ref{ro:cond}. For the second part fix $f$ and $\epsilon$. Choose $b$ by (W2), then $\ell$ and $m$, and then $k\to\infty$. If the first term is replaced by $|\nu_{k,b}(G)-\nu_{k,b}(G\circ s)|$, it tends to $0$ by (W1), because $G$ is continuous on a compact space. Then use Theorem~\ref{cs:equiv}.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{tu:torus}, \ref{ro:cond} (proof), \ref{cs:equiv}. \emph{What is gained.} The torus is fixed before $k\to\infty$. So no estimate uniform in the volume is needed for $A_-$, no locality of $A_-$, no clustering of $\nu_t$ and no interpolation: the gap of the Wilson theory, which is proved at $t=\pm1$, does this work. (V1), (V1$'$) and $(\mathfrak V^-)$ are replaced by (W1), a statement on finitely many $SU(N)$ variables. Total variation can be used here, because the number of variables is fixed; it was useless for the $a^{-4}$ variables of Theorem~\ref{ro:tv}.

\emph{Is it circular?} (W1) is necessary for full rotation invariance of the limits of the block fields, if one asks it for them. So it is a part of the claim and not a consequence of something weaker. But it is a smaller part: finitely many variables, one reflection, and no uniformity. By Theorem~\ref{ip:one}(iii) it reads
\[
A_-^{(k,b)}(V')=\frac12\int_{-1}^1\E_t\big[A_-^{(k)}\big|V'\big]dt\longrightarrow0,
\]
$A_-^{(k)}$ the insertion at the scale $a$, on a fixed physical torus.

\paragraph{4. What each term needs.}
\begin{center}\small
\begin{tabular}{@{}p{0.42\textwidth}p{0.5\textwidth}@{}}
\hline
term & status\\
\hline
insertion $\E_t[A_-|V']$, factor at most $1$ per term & proved, every $t$, volume, $\beta$ (Theorem~\ref{ip:one})\\
Jacobian, normalization, second-order covariance & absent from $A'_-$, exactly\\
third cumulants & to be bounded; $O(\|A_-\|^3)$ for finitely many variables\\
relevant and marginal polynomial channels & absent by symmetry (Theorem~\ref{cs:dim})\\
gain below $\frac1{16}$ per term and step & OPEN for $SU(N)$; $\frac1{64}$ for the free field\\
volume & proved (Theorem~\ref{tu:torus})\\
reading (W2) & OPEN\\
\hline
\end{tabular}
\end{center}

\paragraph{5. Ledger.} \emph{Proved, no open premise:} Theorem~\ref{ip:one}; the inequality of Theorem~\ref{ip:finite}, along $\beta_k$. \emph{Proved from (W1), (W2):} $(\mathfrak C3)$. \emph{Open for $SU(N)$:} (W1), (W2); $(\mathfrak C4)$ and the coupling law, which are not touched. \emph{Strengthened:} Theorems~\ref{cs:cond} and \ref{ro:cond}, since $\nu_t$ for $|t|<1$, locality of $A_-$ and uniformity in the volume are no longer in the premises.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The factor $\frac14$ for $SU(N)$ at weak coupling in a twisted box}\label{qt:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard proposed to test the decrement of the odd part (Hypothesis~\ref{ed:odd}) at weak coupling: the defect $\mathcal E$ at spacing $\frac a2$ should be a quarter of the defect at $a$, up to small terms. This section proves the test for $SU(N)$ in a small twisted box if $\beta\to\infty$ is taken before $a\to0$. It corrects the residual on a running trajectory, and it removes the source term from the target. Notation of \S\S\ref{cs:sec}, \ref{ip:sec}.

\paragraph{1. No source term.} By Theorem~\ref{ip:one}, $A'_-=\frac12\int_{-1}^1\E_t[A_-|V']dt$. So $A_-=0$ gives $A'_-=0$: normalization, Jacobian and mixing do not create an odd part. In a target of the form $\|A'_-\|\le(\frac14+\varepsilon)\|A_-\|+r$ one may ask for $r=0$, or for $r=C\|A_-\|^3$ if the factor refers to the linear part $\E_0[\,\cdot\,|V']$.

\paragraph{2. A twisted box.} $T$ is a torus $\R^4/P$ of fixed physical size, $P=m_0'C_1$, with basis $p_1,\dots,p_4$. It carries $\Gamma$ and $R\Gamma$ for all $a=2^{-k}$. Take the 't~Hooft flux $1$ through the $2$-torus of $p_1,p_2$ and $0$ through the others, on both lattices.
\begin{lemma}\label{qt:flat}
The twisted Wilson action on $\Gamma$ vanishes exactly on $N^2$ gauge orbits, those of flat fields with holonomies $\Omega_1\Omega_2=\omega\Omega_2\Omega_1$ and $\Omega_3,\Omega_4$ central. The stabilizer is the center. The second derivative of the action is positive definite transversally to each orbit.
\end{lemma}
\begin{proof}
A zero of the action is a flat field up to the twist, given by four matrices with the stated commutation relations. $\Omega_1,\Omega_2$ are, up to conjugation, the clock and shift matrices, up to factors $\omega^j$ that conjugation removes, and act irreducibly on $\C^N$. So $\Omega_3,\Omega_4$, which commute with them, are central: $N^2$ choices. Decompose $\mathfrak{su}(N)$ in the matrices $\Gamma_e$ proportional to $\Omega_1^{e_1}\Omega_2^{e_2}$, $e\in\Z_N^2\setminus0$. On the component $e$ the fluctuations are scalar lattice $1$-forms whose momenta are shifted from the dual lattice of $P$ by a vector that is not in it. So no momentum is $0$. The second derivative is a constant times $\sum_p|(dA)_p|^2$, with kernel at momentum $p$ equal to the multiples of $\hat p$, which are the gauge directions.
\end{proof}
\noindent\emph{Used:} Schur's lemma, Fourier series.

\paragraph{3. The observable.} A quadratic expression in $A$ is not gauge invariant for $SU(N)$. In the twisted box there is a gauge-invariant version. For $h$ a smooth $2$-form with support in a small ball of $T$, $x_0$ a base point, $P_p$ the transport along a chosen lattice path from $x_0$ to $p$ in the ball, and $\Omega^e$ the holonomy of a closed path at $x_0$ with winding numbers $e=(e_1,e_2)$ in the first two directions, not both $0$ modulo $N$, let
\[
\Theta_h=\sum_pa^2h(p)\,\tfrac1N\Tr\big[\Omega^e\,P_p\,(U_p-1)\,P_p^{-1}\big],\qquad O_h=\beta\,|\Theta_h|^2 .
\]
The support of $h$ avoids the plaquettes that carry the twist. Closed loops only: $O_h$ is gauge invariant and smooth, and $\Theta_h$ vanishes on the flat fields. Let $\mathcal E(\beta;k)=\langle O_h\rangle_{\Gamma}-\langle O_h\rangle_{R\Gamma}$, $a=2^{-k}$, the same $h$ and $T$ on both lattices.
\begin{theorem}[The factor $\frac14$ at weak coupling]\label{qt:quarter}
For every $N\ge2$ and $k$ large enough for the lattice to resolve the support of $h$, $\mathcal E(\infty;k)=\lim_{\beta\to\infty}\mathcal E(\beta;k)$ exists, and
\[
\mathcal E(\infty;k)=4^{-k}\,c_T(h)+O(16^{-k}),\qquad\Big|\mathcal E(\infty;k+1)-\tfrac14\mathcal E(\infty;k)\Big|\le C_h16^{-k} .
\]
$c_T(h)$ is a sum over the shifted momenta of the kernel in Theorem~\ref{nx:free}(ii). So for each $k$ and $\epsilon>0$ there is $\beta(k,\epsilon)$ such that for $\beta\ge\beta(k,\epsilon)$ the second inequality holds for $\mathcal E(\beta;\cdot)$ with the additional error $\epsilon$.
\end{theorem}
\begin{proof}
At fixed $k$ the configuration space is compact, and by Lemma~\ref{qt:flat} Laplace's method applies at each of the $N^2$ nondegenerate critical orbits: for a smooth gauge-invariant $O$ that vanishes there to second order, $\beta\langle O\rangle\to$ the mean over the orbits of the Gaussian expectation of half its second derivative. Center multiplication of the links in the directions $3$ and $4$ permutes the orbits and does not change $|\Theta_h|$. To first order in $A$, $\Theta_h=\sum_pa^2h(p)\frac1N\Tr[\Gamma_e\,(dA)_p]$, because $U_p-1$ is already of first order, and the transports in the flat field are phases that belong to the shift of the momenta. Hence $\mathcal E$ on $\Gamma$ tends to a constant, equal for $\Gamma$ and $R\Gamma$, times
\[
\frac1{|T|}\sum_{p}\frac{\sum_\mu\big|\sum_\nu\hat p_\nu\hat h_{\nu\mu}(p)\big|^2}{\hat p^2},
\]
$p$ in the shifted dual lattice, $\hat p$ in the axes of $\Gamma$ or $R\Gamma$; the replacement of sums over plaquettes by integrals costs less than every power of $a$. The set of the $p$ is that of $T$ and is the same for both lattices. The term of order $a^0$ depends only on $p$ and $h$ and cancels. The terms of order $a^2$ and the remainder are bounded as in Theorem~\ref{lr:free}, since $\hat h$ decreases rapidly and $|p|$ is bounded from below.
\end{proof}
\noindent\emph{Used:} Lemma~\ref{qt:flat}, Laplace's method, the proof of Theorem~\ref{lr:free}. \emph{What it is and is not.} It is a statement for the interacting $SU(N)$ theory with a gauge-invariant observable, and it confirms the free factor. The limits are taken in the order $\beta\to\infty$, then $k\to\infty$. On the trajectory both go together, and $\beta(k,\epsilon)$ is not controlled. The volume is fixed and small. So it does not prove Hypothesis~\ref{ed:odd}; it shows that nothing goes wrong at its weak-coupling end.

\paragraph{4. The residual on a running trajectory.} Suppose that in a formal expansion the order $g_0^2$ of $a^{-2}\mathcal E$ is $g_0^2\big(\mathcal B_1\log(a^2\mu^2)+\mathcal A^{\rm fin}_1\big)$.
\begin{proposition}\label{qt:running}
Let $g_0^2(a)=\big(2b_0\log\frac1{a\mu}\big)^{-1}$. Then $g_0^2\,\mathcal B_1\log(a^2\mu^2)=-\mathcal B_1/b_0$ for every $a$. So the order $g_0^2$ of $4a^{-2}\big(\mathcal E(\frac a2)-\frac14\mathcal E(a)\big)$ is
\[
\mathcal A_1^{\rm fin}\Big(g_0^2(\tfrac a2)-g_0^2(a)\Big)=O(g_0^4),
\]
and not $-(\log4)\,\mathcal B_1g_0^2$.
\end{proposition}
\begin{proof}
$\log(a^2\mu^2)=-2\log\frac1{a\mu}=-\frac1{b_0g_0^2}$. The change of the coupling in the step, $-2b_0\log2\,g_0^4$, multiplies $\mathcal B_1\log(a^2\mu^2)$, which is of order $g_0^{-2}$. This cancels the change of the logarithm.
\end{proof}
\noindent\emph{Used:} the definition of $g_0(a)$. In the same way $g_0^{2n}\log^n$ is of order $1$ for each $n$. So a remainder $O(g_0^4a^2)$ is not small against the terms that are kept, unless the leading logarithms are summed, and a term $a^2g_0^4\log^2a$ is no obstruction. If the sum is a power, $a^{-2}\mathcal E\sim c\,(g_0^2)^\gamma$, the ratio in one step is $\frac14\big(1-2\gamma b_0(\log2)g_0^2+\dots\big)\to\frac14$. This is a consistency check of the formal expansion at distances where it applies. At the distance of the box Theorem~\ref{lr:noexp} stands against it.

\paragraph{5. Ledger.} \emph{Proved, no open premise:} no.~1; Lemma~\ref{qt:flat}; Theorem~\ref{qt:quarter}, for $SU(N)$, with $\beta\to\infty$ first; Proposition~\ref{qt:running}, as a statement on the formal order $g_0^2$. \emph{Open for $SU(N)$:} uniformity of $\beta(k,\epsilon)$ along $\beta_k$; Hypothesis~\ref{ed:odd}; (W1), (W2). \emph{Not computed:} $\mathcal B_1$, $\mathcal A_1^{\rm fin}$, $\gamma$.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The twisted box in formulas; how large $\beta$ has to be; what the trajectory needs}\label{td:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for the exact definitions behind Theorem~\ref{qt:quarter}, for a Laplace estimate with explicit dependence on $k$ and $\beta$, and for the decrement along the trajectory. This section gives the definitions with all constants, proves that $\beta\ge2^{Pk}$ is enough, and shows that the trajectory needs less than the bound $|c_{k+1}-c_k|\le C a_k^2$. Notation of \S\ref{qt:sec}.

\paragraph{1. Definitions.} \emph{Box.} $P=m_0'C_1$ has the orthogonal basis $p_1=m_0'(2,1,0,0)$, $p_2=m_0'(-1,2,0,0)$, $p_3=m_0'(0,0,2,1)$, $p_4=m_0'(0,0,-1,2)$, all of length $\sqrt5\,m_0'$ in units of the box; $|T|=25\,m_0'^4$. $\Gamma=2^{-k}\Z^4$, and $R\Gamma$ is its turn. \emph{Momenta.} Let $\Omega_1\Omega_2=\omega\Omega_2\Omega_1$ and $\Gamma_e=\Omega_1^{e_1}\Omega_2^{e_2}$. Then $\Omega_1\Gamma_e\Omega_1^{-1}=\omega^{e_2}\Gamma_e$, $\Omega_2\Gamma_e\Omega_2^{-1}=\omega^{-e_1}\Gamma_e$, and $\Tr\Gamma_e\Gamma_{e'}^{*}=N\delta_{ee'}$. The component $e$ has the momenta
\[
\mathcal P_e=\Big\{\sum_{i=1}^4(n_i+\alpha_i)\frac{2\pi p_i}{5m_0'^2}:\ n\in\Z^4\Big\},\qquad\alpha=\tfrac1N(e_2,-e_1,0,0),
\]
up to the sign convention of the Fourier transform. So $|p|\ge\frac{2\pi}{\sqrt5\,N\,m_0'}$ for all $e\ne0$. \emph{Hessian.} With $U=e^{iX}U^{\rm flat}$, $X=\sum_ex_e\Gamma_e^*$, $x_{-e}$ determined by $x_e$, the quadratic part of the action $\beta\sum_p\sigma$ is $\frac\beta2\sum_{e\ne0}\sum_p|(dx_e)_p|^2$. In the gauge with the term $\frac\beta2|d^*x_e|^2$ its matrix is
\[
H(p)=\beta\,a^2\hat p^2\,\delta_{\mu\nu},\qquad a^2\hat p^2=4\sum_\mu\sin^2\frac{ap_\mu}2,
\]
$p_\mu$ in the axes of $\Gamma$ or of $R\Gamma$. \emph{Observable.} $\Theta_h=\sum_pa^2h(p)\frac1N\Tr[\Omega^eP_p(U_p-1)P_p^{-1}]$, $O_h=\beta|\Theta_h|^2$. \emph{Defect.} $\mathcal E(\beta;k)=\langle O_h\rangle_\Gamma-\langle O_h\rangle_{R\Gamma}$: the same $h$, $T$, $\beta$ and $k$, on two lattices. The factor $\frac14$ compares $k+1$ with $k$, and not $R\Gamma$ with $\Gamma$.
\begin{proposition}\label{td:const}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item The zeros of the action are \emph{all} given by Lemma~\ref{qt:flat}, and the $N^2$ orbits have exactly equal weights at every $\beta$.
\item With $J_\mu=\sum_\nu p_\nu\hat h_{\nu\mu}$, $K_\mu=\sum_\nu p_\nu^3\hat h_{\nu\mu}$ in the axes of the lattice,
\[
\lim_{\beta\to\infty}\langle O_h\rangle_\Gamma=\frac1{|T|}\sum_{p\in\mathcal P_e}\frac{|J|^2}{p^2}+\frac{a^2}{12|T|}\sum_{p\in\mathcal P_e}\Big[\frac{|J|^2\sum_\mu p_\mu^4}{(p^2)^2}-\frac{\Re\sum_\mu\overline{J_\mu}K_\mu}{p^2}\Big]+O(a^4),
\]
with the constant $1$ in front. $c_T(h)$ is the second sum, without $a^2$, for $\Gamma$ minus the one for $R\Gamma$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) If the action is $0$, every plaquette is $1$ up to its twist. So the transport along a contractible loop is $1$ up to the twist, and the field is determined, up to gauge, by its holonomies at one point. These satisfy the relations of the lemma. The multiplication of all links in the direction $p_3$, or $p_4$, across a hyperplane by $\omega$ is an exact symmetry of the action, and these $N^2$ symmetries permute the orbits transitively. (ii) $\frac1N\Tr[\Gamma_eX]=x_e$, and $\langle|x_e|^2\rangle=\frac1{\beta a^2\hat p^2}$ for each mode: for $e\ne-e$ the pair $\pm e$ gives $\beta|dx_e|^2$, and for $e=-e$ (only $N$ even) $x_e$ is real up to a phase, with $\frac\beta2|dx_e|^2$. The factors $\beta$ cancel in $O_h$. The expansion uses $\hat p_\nu=p_\nu(1-\frac{a^2p_\nu^2}{24}+\dots)$ and $\frac1{\hat p^2}=\frac1{p^2}+\frac{a^2}{12}\frac{\sum p_\mu^4}{(p^2)^2}+\dots$.
\end{proof}
\noindent\emph{Used:} Lemma~\ref{qt:flat}, Schur orthogonality. By (i) the determinants and Jacobians of the saddles need not be computed for the mean: they are equal, at every order in $\frac1\beta$.

\paragraph{2. A Laplace estimate with explicit $k$.}
\begin{theorem}\label{td:poly}
There are $P$ and $C$, depending on $N$, $T$, $h$, with
\[
\big|\mathcal E(\beta;k)-\mathcal E(\infty;k)\big|\ \le\ C\,2^{Pk}\,\beta^{-1/2}\qquad\text{for all }\beta\ge1,\ k\ge k_h .
\]
So along every sequence with $\beta_k\ge2^{(2P+8)k}$ one has $\big|\mathcal E(\beta_{k+1};k+1)-\frac14\mathcal E(\beta_k;k)\big|\le C'16^{-k}$.
\end{theorem}
\begin{proof}
In this proof ``polynomial'' means a bound by a fixed power of $2^k$. The number $n$ of links is polynomial. $|O_h|\le C\beta\,2^{4k}$, so the claim holds for $\beta\le2^{P_1k}$ with any fixed $P_1$, if $P$ is large. Let $\beta\ge2^{P_1k}$.

\emph{Coercivity.} Let $\sum_p\sigma(\tilde U_p)=\eta$, $\tilde U_p$ the twisted plaquette. By the lattice form of Stokes' theorem the holonomy of each contractible loop differs from its flat value by a polynomial factor times $\sqrt\eta$. So the four holonomies satisfy the relations of Lemma~\ref{qt:flat} up to such an error. The solutions of these relations form nondegenerate orbits on a compact space that does not depend on $k$, so the holonomies are within a constant times the error of a solution. In a maximal tree gauge the configuration is then within a polynomial factor times $\sqrt\eta$ of a flat one. Hence the action is at least $\beta\,2^{-P_2k}\min(\operatorname{dist}^2,1)$.

\emph{Large deviations.} The part of the integral at distance more than $r$, $r^2=2^{P_3k}\frac{\log\beta}\beta$, is at most $e^{-\beta2^{-P_2k}r^2}$. The partition function is at least $e^{-Cn\log\beta}$, by the volume of a ball of radius $\beta^{-1/2}$. For $P_3$ large the ratio, times $|O_h|$, is at most $\frac1\beta$.

\emph{Small deviations.} Within $r$ use exponential coordinates transversal to the orbit, $x=\beta^{-1/2}y$. The quadratic form has eigenvalues at least $c\,2^{-2k}$. All derivatives of the action, of $\Theta_h$ and of the density of the Haar measure are polynomial. So the exponent differs from the quadratic one by $V$ with $|V|\le2^{P_4k}\beta^{-1/2}(1+|y|)^4$, and $|V|\le1$ in the region if $P_1$ is large. Then $|e^{-V}-1|\le3|V|$, the Gaussian moments of $|y|$ are polynomial, and $O_h$ differs from its quadratic part by a polynomial factor times $\beta^{-1/2}(1+|y|)^4$. The quotient differs from the Gaussian mean by at most a polynomial factor times $\beta^{-1/2}$. The second statement follows with Theorem~\ref{qt:quarter}.
\end{proof}
\noindent\emph{Used:} Lemma~\ref{qt:flat}, Theorem~\ref{qt:quarter}. \emph{What remains:} the estimate needs a coupling that grows like a power of $\frac1a$, and asymptotic freedom gives $\beta_k\sim4Nb_0k\log2$. The proof bounds the $2^{4k}$ variables one by one, and it does not reach that rate. A multiscale treatment is needed, and none is given here.

\paragraph{3. What the trajectory needs.} Write $\mathcal E_k=\mathcal E(\beta_k;k)=4^{-k}c_k$.
\begin{proposition}\label{td:need}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\mathcal E_k\to0$ if and only if $c_k=o(4^k)$. A bound $|c_k|\le Ck^m$ is far more than enough.
\item If $|\mathcal E_{k+1}|\le(\frac14+\varepsilon_k)|\mathcal E_k|+s_k$ with $\varepsilon_k\to0$ and $s_k\le C\vartheta^k$, $\vartheta<1$, then $\mathcal E_k\to0$ exponentially, at every rate slower than $\max(\frac14,\vartheta)^k$.
\item Suppose $c_k=c_0+g_k^2\mathsf c+O(g_k^4)$, $g_k^2=\frac{1+o(1)}{2b_0k\log2}$, $\mathsf c\ne0$. Then no $C$ gives $|c_{k+1}-c_k|\le C4^{-k}$ for all $k$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) is the definition. (ii) For $\varrho>\max(\frac14,\vartheta)$ and $k\ge k_1$ the factor is at most $\varrho'<\varrho$, and the recursion gives $|\mathcal E_k|\le C\varrho^k$. (iii) The bound would give that $c_k$ converges with an error $O(4^{-k})$. The limit is $c_0$, and $|c_k-c_0|\ge\frac{|\mathsf c|}{4b_0k\log2}$ for large $k$.
\end{proof}
\noindent\emph{Used:} geometric series. So the condition ``$C_c<\infty$'' is sufficient, but it fails as soon as the finite one-loop part $\mathsf c$ is not $0$, and it is not needed. The value of $\mathsf c$ does not matter for rotation invariance. The form to aim at is (ii), or $\mathcal E_k=a_k^2c_{\rm RG}(a_k)+O(a_k^4)$ with $c_{\rm RG}$ that varies slowly, as K.~Whitford-Pollard proposes at the end of his note.

\paragraph{4. Ledger.} \emph{Proved, no open premise:} Propositions~\ref{td:const}, \ref{td:need}; Theorem~\ref{td:poly}, for $SU(N)$ in the twisted box. \emph{Not needed, and not computed:} the finite one-loop coefficient. \emph{Open:} a bound on $c_k$ along the asymptotically free rate in this box; and, separately, Hypothesis~\ref{ed:odd}, (W1), (W2), for the box of fixed physical size, where the coupling at the scale of the box is not small.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The odd action in large volume: bound, limit, boundary condition}\label{ov:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard separates three statements on the odd block action $A_-$ at fixed $k$: a bound uniform in the volume and the boundary condition, convergence in the volume, and independence of the boundary condition. This section proves the first, in the form of a bound per link and uniformly in $k$; it shows that the other two follow from a mixing property of the fine field for given block field, and that they imply a part of this property; and it shows that rotation invariance does not need them. Notation of \S\S\ref{cs:sec}, \ref{ip:sec}.

\paragraph{1. The bound per link.} Let $\Lambda$ be a finite region or a torus with any boundary condition $\tau$ on the fine links, $\mu$ the Wilson measure, $W_e=W_e(U,\mathrm{paths})$ the transports, and
\[
e^{-A(V)}=\E\Big[\prod_eh(V_eW_e^{-1})\Big],\qquad\kappa=\log\frac{\max h}{\min h},\quad\lambda=\|\nabla\log h\|_\infty .
\]
Several blocking steps are allowed; $h$ is the kernel of the last one, and $U$ stands for all earlier variables. $\E_V$ is the mean with the density proportional to $\prod_eh(V_eW_e^{-1})$ with respect to $\mu$: the law of the fine field for given block field $V$. $D_{e,g}A(V)=A(V^{e\to g})-A(V)$ is the change of $A$ when $V_e$ is replaced by $g$.
\begin{theorem}\label{ov:bound}
For all $\Lambda,\tau,\beta$ and any number of blocking steps:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $|D_{e,g}A|\le\kappa$ and $|\nabla_eA|\le\lambda$, and the same for $A_+$ and $A_-$ if $s$ maps $\Lambda$ and $\tau$ to themselves. On a torus with $n$ block links $\|A_-\|_\infty\le\frac12n\kappa$.
\item $D_{e,g}A(V)=-\log\E_V\big[h(gW_e^{-1})/h(V_eW_e^{-1})\big]$. With $\xi_e=\nabla_e\log h(V_eW_e^{-1})$ one has $\nabla_e\nabla_{e'}A(V)=-\Cov_V(\xi_e,\xi_{e'})$ for $e\ne e'$.
\end{enumerate}
\end{theorem}
\begin{proof}
(ii) is differentiation of the logarithm, and for the first formula the quotient of two integrals. The quotient in the first formula lies in $[e^{-\kappa},e^\kappa]$, and $\nabla_eA=-\E_V[\nabla_e\log h]$. This gives (i) for $A$. $A\circ s$ satisfies the same bounds, so $A_\pm$ do. $A_-$ is odd, so $2|A_-(V)|=|A(V)-A(sV)|$, and one goes from $V$ to $sV$ by $n$ changes of one link.
\end{proof}
\noindent\emph{Used:} the definitions. So the uniform bound holds, for the seminorm $\sup_e\sup|D_{e,g}A_-|$, uniformly in $L$, $\tau$, $\beta$ and $k$. It is a bound on influence and not on polymers: it does not say how $D_{e,g}A$ depends on distant links. By itself it gives no smallness.

\paragraph{2. On a fixed torus.}
\begin{proposition}\label{ov:compact}
Let the block length $b$ and the torus $\mathbb T_m$ of Theorem~\ref{ip:finite} be fixed. The functions $A_-^{(k,b)}$, $k\ge k_b$, are bounded and Lipschitz uniformly in $k$, so every subsequence has a uniformly convergent one. The laws $\nu_{k,b}$ have densities between $e^{-n\kappa}$ and $e^{n\kappa}$. Hence condition \textup{(W1)} for this torus is \emph{equivalent} to $\|A_-^{(k,b)}\|_\infty\to0$.
\end{proposition}
\begin{proof}
Theorem~\ref{ov:bound}(i) and the theorem of Arzel\`a and Ascoli. The density is an average of $\prod h(V_eW_e^{-1})$ and has integral $1$, so $\min h\le1\le\max h$ and it lies in $[(\min h)^n,(\max h)^n]$. If the $A_-$ converge uniformly along a subsequence to $A_-^*$, take a further one along which $A$ converges to $A^*$, which is possible by the same bounds. The limit law has the density $e^{-A^*}$, and it is invariant under $s$ if and only if $A^*_-=0$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{ov:bound}. So in (W1) weak convergence and convergence in the strongest sense are the same, and the volume plays no part.

\paragraph{3. Convergence in the volume is mixing for given $V$.} \emph{Property} (M): there are $C,\mu_0>0$ such that for all block fields $V,V'$, volumes and boundary conditions, and each function $f$ of the links near $e$, $|f|\le1$,
\[
\big|\E^{\Lambda,\tau}_V[f]-\E^{\Lambda',\tau'}_{V'}[f]\big|\le C\,e^{-\mu_0\operatorname{dist}(e,\,\partial\Lambda\cup\partial\Lambda'\cup\{V\ne V'\})} .
\]
\begin{theorem}\label{ov:mix}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If (M) holds, $D_{e,g}A$ for $(\Lambda,\tau,V)$ and $(\Lambda',\tau',V')$ differ by at most $C'e^{-\mu_0\operatorname{dist}}$, with the same distance. So for $\Lambda\uparrow\R^4$ the $D_{e,g}A$ and $D_{e,g}A_-$ converge uniformly in $V$, the limit does not depend on $\tau$, and it depends on a distant link only up to $C'e^{-\mu_0\operatorname{dist}}$.
\item Conversely, if $|\nabla_e\nabla_{e'}A|\le Ce^{-\mu_0\operatorname{dist}(e,e')}$, then the covariances of $\xi_e$ and $\xi_{e'}$ have this decay under every $\E_V$. So quasi-locality of the block action needs this much of (M).
\item For fixed $h$ with $\kappa$ small and $\beta$ small, (M) holds.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) In Theorem~\ref{ov:bound}(ii) $D_{e,g}A=-\log\E_V[f]$ with $f$ a function of the links near $e$ with values in $[e^{-\kappa},e^\kappa]$. The logarithm is Lipschitz there. For $A_-$ use $D_{e,g}(A\circ s)(V)=D_{se,sg}A(sV)$. (ii) is Theorem~\ref{ov:bound}(ii). (iii) Under $\E_V$ the fine links and the choices of paths have an interaction of finite range, of size at most a constant times $\beta+\kappa$, for every $V$. For small $\beta+\kappa$ Dobrushin's condition holds uniformly in $V$, and it gives (M).
\end{proof}
\noindent\emph{Used:} Theorem~\ref{ov:bound}, Dobrushin's theorem. (M) is asked for \emph{all} $V$, also for very improbable ones, at $\beta_k$. It is OPEN there, and it may fail: block laws of simple spin systems are known in which some block configuration forces a phase transition of the fine field, and then no quasi-local block action exists (van Enter, Fern\'andez and Sokal, J.\ Stat.\ Phys.\ \textbf{72} (1993) 879--1167; cited, not used). An estimate for typical $V$ would be the realistic aim.

\paragraph{4. What rotation invariance needs of this.} Nothing of no.~3. In Theorem~\ref{ip:finite} the torus is fixed first, and the passage to infinite volume is made for \emph{expectations of the Wilson theory}, by Theorem~\ref{tu:torus}, not for $A_-$. Independence of the shape of the torus is proved there. Independence of an arbitrary boundary condition $\tau$ on the fine links is not proved in this paper and is not used.

\emph{The reading inequality.} The proposed bound $|\mathcal E_k|\le C\,4^{-k}\|A^-_{k,\infty}\|_{\mathcal X_k}$ together with $\sup_k(1+k)^{-m}\|A^-_{k,\infty}\|_{\mathcal X_k}<\infty$ would give $\mathcal E_k\to0$. At the block scale the second holds, in the seminorm of no.~1 and with $m=0$. So there the first would contain the whole problem. What is true at the block scale has the factor $1$: $|\nu(G)-\nu^R(G)|\le\|G\|_\infty(e^{2\|A_-\|_\infty}-1)$. The factor $4^{-k}$ has to come from the transport of the insertion, that is, from Hypothesis~\ref{ed:odd}, and not from the reading.

\paragraph{5. Ledger.} \emph{Proved, no open premise:} Theorem~\ref{ov:bound}, Proposition~\ref{ov:compact}, Theorem~\ref{ov:mix}. \emph{Open for $SU(N)$ at $\beta_k$:} (M); a bound of polymers in a norm with weights; independence of an arbitrary boundary condition; and (W1), (W2), which are what $(\mathfrak C3)$ needs. \emph{Strengthened:} Theorem~\ref{ip:finite}, since (W1) is equivalent to the uniform convergence of $A_-$ to $0$.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Transfer operators under blocking; scale, fifth direction and stochastic time}\label{jt:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard proposed an approximate intertwining $\mathsf T_{\rm fine}J=J\,\mathsf T_{\rm coarse}+\mathcal R$ between transfer operators at two scales, an averaged fifth direction, stochastic quantization, and a transform in the scale $t=k\log2$, with the warning that scale and stochastic time must not be confused. This section proves what can be stated exactly. The intertwining holds with $\mathcal R=0$; it carries a gap from the fine to the coarse lattice, and an excitation from the coarse to the fine.

\paragraph{1. The intertwining is exact.} Take the infinite-volume Wilson theory on $\Z^4$ and the blocking to $2\Z^4$ in which $V_e$ has, given $U$, the density $h(V_eW_e^{-1})$, $W_e$ the product of the two fine links of $e$, all $V_e$ independent given $U$. For a bounded function $F$ of the block links at times $\ge0$ that do not lie in the plane $t=0$ let $(KF)(U)=\E[F|U]$. $\mathcal H_{\rm c}$, $\mathcal H_{\rm f}$ are the reconstructed spaces, $\Omega$ the vacua, $\mathsf T_{\rm c}$ the translation by one block and $\mathsf T_{\rm f}$ by one fine step.
\begin{theorem}\label{jt:inter}
The block theory is reflection positive on these $F$, and $J[F]=[KF]$ defines an isometry $J:\mathcal H_{\rm c}\to\mathcal H_{\rm f}$ with $J\Omega=\Omega$ and
\[
\mathsf T_{\rm f}^{\,2}J=J\,\mathsf T_{\rm c}\qquad\text{exactly}.
\]
Per unit of physical time, $\operatorname{spec}(H_{\rm c})\subset\operatorname{spec}(H_{\rm f})$ with $H=-\log$ of the translation. In particular:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item a gap $m$ of the fine theory is a gap of the block theory;
\item if $\langle\theta\bar F\tau_nF\rangle-|\langle F\rangle|^2\ge ce^{-En}$ for block observables, the fine theory has a state of energy at most $E$ above the vacuum;
\item a gap of the block theory gives no gap of the fine theory: it says nothing about vectors orthogonal to $J\mathcal H_{\rm c}$.
\end{enumerate}
\end{theorem}
\begin{proof}
The sets of links used by $F$ and by its reflection $\theta F$ are disjoint, so $\E[\overline{\theta F}\,F'|U]=\overline{\theta(KF)}\,KF'$, because the kernel is a product and commutes with the reflection. $KF$ depends on fine links at times $\ge0$. Hence $\langle\overline{\theta F}F'\rangle_\nu=\langle\overline{\theta(KF)}KF'\rangle_\mu$. This is reflection positivity and the isometry. $K$ commutes with the translation by one block, which is two fine steps. Both operators are self-adjoint, and $J$ intertwines them; so $J\mathcal H_{\rm c}$ is invariant and $\mathsf T_{\rm c}$ is unitarily equivalent to the restriction of $\mathsf T_{\rm f}^2$. (i) and (ii) follow. (iii): the restriction of an operator to an invariant subspace does not determine it on the complement.
\end{proof}
\noindent\emph{Used:} reflection positivity of the Wilson measure in site planes, the product form of the kernel. This is the precise form of ``reversible dynamics on a selected subspace''. \emph{For the gap} the direction is the wrong one: one would like to go from the scale of the box to $a\to0$. The bound that is uniform in $a$, $\sup_a r(\mathsf T_a|_{\Omega^\perp})\le e^{-0.045}$ per unit of the box, is known, but from Theorem~\ref{vo:thm}, and not from an intertwining. \emph{For a visible state} the direction is the right one: by (ii) it is enough to find a correlation over a physical time for block observables, at one fixed block scale, uniformly in $k$. $(\mathfrak C4)$ is this statement for the observables $F_f$.

\paragraph{2. The square of the energy.} $\operatorname{spec}(H)\setminus\{0\}\subset[m_A,\infty)$ if and only if $\operatorname{spec}(H^2)\setminus\{0\}\subset[m_A^2,\infty)$, since $H\ge0$. So in item (ii) of the first abstract $m_A^2$ can be read as the lower edge of the spectrum of $H^2$, in the unit of an energy squared, and this reading is proved in units of the box (Theorem~\ref{ub:real}).

\paragraph{3. An averaged fifth direction does not give a curvature.}
\begin{proposition}\label{jt:avg}
Let $A(x,x_5)$, $x_5\in\R/\ell\Z$, be a smooth family of connections on $T^4$ with Fourier coefficients $\hat A_n(x)$, $F=dA+A\wedge A$ in the four directions, and $\bar A=\hat A_0$ the average. Then
\[
\frac1\ell\int_0^\ell F\,dx_5=F[\bar A]+\sum_{n\ne0}\hat A_n\wedge\hat A_{-n},
\]
and the last sum is not $0$ in general.
\end{proposition}
\begin{proof}
$d$ commutes with the average, and the average of $A\wedge A$ is $\sum_n\hat A_n\wedge\hat A_{-n}$. Example: $A=\cos(2\pi x_5/\ell)\,(X\,dx_1+Y\,dx_2)$ with constant $X,Y$, $[X,Y]\ne0$. The average of $A$ is $0$ and that of $F_{12}$ is $\frac12[X,Y]$.
\end{proof}
\noindent\emph{Used:} Parseval's identity. So ``$P_\ell F=dA^{(4)}+A^{(4)}\wedge A^{(4)}$'' is DISPROVED for the averaged connection. The average is also not covariant under gauge transformations that depend on $x_5$. For abelian fields the statement is true.

\paragraph{4. Stochastic time on the lattice.}
\begin{proposition}\label{jt:lang}
On a finite lattice let $U(s)$ be the diffusion on $SU(N)^{\rm links}$ with generator $\mathcal L=\Delta-\nabla S_\beta\cdot\nabla$. For smooth $O$
\[
\E\,O(U(s))=\langle O\rangle_\beta+\sum_{i\ge1}c_i\,e^{-\lambda_is},\qquad0<\lambda_1\le\lambda_2\le\dots\to\infty .
\]
No gauge-fixing drift is needed. The $\lambda_i$ are rates in the stochastic time $s$ and not energies.
\end{proposition}
\begin{proof}
$-\mathcal L$ is self-adjoint and elliptic in $L^2(\mu)$ on a compact connected manifold, so it has a discrete spectrum with a simple eigenvalue $0$, and the gauge directions are compact. For $\beta=0$ and one plaquette as spatial lattice $-\mathcal L$ is the Laplacian, while the transfer matrix is a projection and has no excited state of finite energy; so the two spectra are different objects.
\end{proof}
\noindent\emph{Used:} elliptic theory. The limits $s\to\infty$, volume, and $a\to0$ cannot be exchanged without a bound for $\lambda_1$ from below. A bound uniform in the volume implies exponential clustering, so it must go to $0$ in lattice units when the correlation length grows. In the continuum the equation in four dimensions is critical, and it has no known solution theory. This is the same ultraviolet problem in another form.

\paragraph{5. Modes in the scale.} Let $X_k=4^k\sigma_{\rm lat}(\beta_k)$ be the string tension in units of the box, $\sigma_{\rm lat}$ the lower limit of $-\log\langle W_{R\times T}\rangle/(RT)$ for $R,T\to\infty$, assumed finite.
\begin{proposition}\label{jt:mode}
$X_k\ge\sigma_*>0$ for all $k$. For real $z$ for which $M(z)=\sum_kX_ke^{-zk\log2}$ converges, $M(z)\ge\sigma_*/(1-2^{-z})$. If $X_k=S_0+S_1\cos(\omega k\log2+\phi)+o(1)$ with $\cos$ not constant on the integers, then $S_0\ge\sigma_*+c|S_1|$ with a number $c>0$ that depends on $\omega$ and $\phi$. The frequencies $\omega$ and $\omega+\frac{2\pi}{\log2}$ cannot be distinguished along $\beta_k$.
\end{proposition}
\begin{proof}
The first is Theorem~\ref{oa:thm} with $\sigma_L\ge\sigma_*$, and it gives the second. The sequence $\omega k\log2+\phi$ modulo $2\pi$ is dense or periodic, so $\cos$ comes back infinitely often to within any error of its lowest value $-c$ on the closure of the sequence, and there $S_0-c|S_1|\ge\sigma_*$, after a change of $\phi$ if $S_1<0$. A nonconstant real sequence of the form $\cos(\omega k\log2+\phi)$ has a negative lowest value, because its mean over $k$ is $0$. The last statement is $k\in\Z$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{oa:thm}. So the constant mode is what carries confinement, and its positivity is \emph{proved} in units of the box. An oscillation is neither shown nor excluded. K.~Whitford-Pollard's separation of the two claims is right. That $\beta(t)$ is a ramp $c_Nt+\dots$ is not proved (\S\ref{ct2:sec}).

\paragraph{6. Ledger.} \emph{Proved, no open premise:} Theorem~\ref{jt:inter}, no.~2, Propositions~\ref{jt:avg}, \ref{jt:lang}; Proposition~\ref{jt:mode} along $\beta_k$. \emph{Disproved:} that the averaged curvature is the curvature of the averaged connection. \emph{Open for $SU(N)$:} a correlation of block observables over a physical time, uniformly in $k$; $(\mathfrak C4)$; (W1), (W2); the coupling law. \emph{Reported only:} the state of the theory of the stochastic equation in four dimensions.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Does anything survive over a physical distance? One loop decides}\label{sv:sec}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote By Theorem~\ref{nx:var} loops of a field that is smoothed at a fixed physical scale fluctuate at one time. This section asks what is left of it at a physical distance. The variance alone decides nothing. But the proof of the area law can be read backwards: if one smoothed loop of physical size keeps a mean that does not go to $0$, then a gauge-invariant correlation survives over a physical distance, and there is an excited state of finite energy on a fixed torus. The question becomes whether two scales, each of which exists, stay comparable. Notation of \S\ref{nx:sec}.

\paragraph{1. Why the variance is not enough.} If the block links $V_e$ are independent and Haar distributed, then $\langle w_{ij}\rangle=0$ and $\langle|w_{ij}|^2\rangle=\frac1{N^2}$ for every rectangle, and functions of links at different places are independent. This law has the variance of Theorem~\ref{nx:var} and no correlation at any distance. It is reflection positive and gauge invariant. So an additional fact on the Wilson theory is needed.

\paragraph{2. Two scales.} For dyadic $L\ge8$, in lattice units, let $w_L$ be the smoothed loop of \S\ref{nx:sec} with $\mathsf R=\mathsf T=L$, $b=h=\frac L8$, and a smoothing map given by the mean over a fixed kind of family of monotone paths. For a coupling with a good box let
\begin{itemize}[nosep]
\item $L_D(\beta)$ be the side of the box: $D_3(\beta;L_D)\le\frac1{45}$; on the trajectory $L_D(\beta_k)=2^k$;
\item $L_w(\beta)$ be the largest dyadic $L\ge8$ with $|\langle w_L\rangle_\beta|\ge\frac12$: the scale up to which the smoothed field is still ordered.
\end{itemize}
$L_D$ carries the gap and the area law. $L_w$ marks where loops begin to decay.
\begin{proposition}\label{sv:scales}
There is $\beta_w(N)$ such that $L_w(\beta)$ exists for all $\beta\ge\beta_w(N)$ with a good box, and $8\le L_w(\beta)\le C_N\,L_D(\beta)$.
\end{proposition}
\begin{proof}
$w_8$ is made of a fixed finite number of links. By Lemma~\ref{w:lem:plaqenergy} all plaquettes among them have $\sigma\le\delta$ with probability at least $1-\delta$ if $\beta$ is large. Then the products along the paths of a family are close to each other, so $V_e$ is close to each of them, and $w_8$ is close to $1$. So $|\langle w_8\rangle|\ge\frac12$. By Theorem~\ref{nx:area} $|\langle w_L\rangle|\le e^{-\sigma_L\frac9{16}L^2}$ with $\sigma_LL_D^2\ge\frac{0.0013}{\mathsf k_N^2}$, which is less than $\frac12$ for $L>C_NL_D$.
\end{proof}
\noindent\emph{Used:} Lemma~\ref{w:lem:plaqenergy}, Theorem~\ref{nx:area}, Lemma~\ref{oa:const}.

\paragraph{3. One loop gives a surviving correlation.} Let $s=2^qL_D$ with $q$ depending on $N$ only, such that $225\,e^{-m_0s/4}\le\frac14$ and $s\ge16\,C_NL_D$. On the torus $s^4$ let $X$ and $X'$ be the smoothed closed lines of length $s$ in the direction $\mu$, built from links of length $b=\frac{L_w}8$, at distance $L_w$ from each other in the direction $\nu$: $X=\Tr\prod V_e$, functions of the links at distance at most $h$ from their lines. They are gauge invariant, and $\langle X\rangle=\langle X'\rangle=0$ by the center symmetry.
\begin{theorem}[Survival from one loop]\label{sv:main}
Let $\beta\ge\beta_w(N)$ have a good box, and $r=L_D/L_w$. Then
\[
\big|\langle X\,\overline{X'}\rangle_{s^4}\big|\ \ge\ \tfrac12\,8^{-\frac{4s}{3L_w}}=\tfrac12\,8^{-\frac43\,2^q\,r} .
\]
With $\nu$ as time, there is a state on the spatial torus $s^3$, with one unit of electric flux, whose energy above the vacuum, in units of the box, is at most $C'_N\,r\,(1+r)$.
\end{theorem}
\begin{proof}
\emph{Lower bound.} By Theorem~\ref{tu:torus} and Proposition~\ref{sc2:torus} $|\langle w_{L_w}\rangle_{s^4}|\ge\frac14$. Take $\mu$ as time. As in the proof of Theorem~\ref{nx:area}, $\langle w_{L_w}\rangle$ is a normalized trace that contains the operators $\mathsf B$ of the $6$ slabs of thickness $b$ between the horizontal sides. The rest of the trace has at least $\frac s2$ free steps, and $x(\frac s2)\le1$. So $\frac14\le2\,(\lambda_0^{-b}\|\mathsf B\|)^6$, that is $\lambda_0^{-b}\|\mathsf B\|\ge8^{-1/6}$. On the other hand with $2mb=s$
\[
\|\mathsf B\|^{2m}\le\Tr(\mathsf B^*\mathsf B)^m=Z\,\langle X\overline{X'}\rangle_{s^4},\qquad Z\le\lambda_0^s(1+x(s))\le2\lambda_0^s .
\]
So $\langle X\overline{X'}\rangle\ge\frac12\,8^{-2m/6}$, and $2m=\frac{8s}{L_w}$. Here $X$, $X'$ are built from $V$ in half of the slabs and from its time reflection in the others; this is the version of the smoothing that is meant above.

\emph{Energy.} Take $\nu$ as time. Between the supports of $X$ and $X'$ there are $\frac34L_w$ free steps, and the electric flux along $\mu$ is not $0$ there, if it is $0$ outside. If it is not $0$ outside, it is so on the outer steps, of which there are at least $\frac s2$. Let $E$ be the lowest energy per step of a state with flux different from $0$ on $s^3$. Then $\langle X\overline{X'}\rangle\le4N^2e^{-\frac34EL_w}$. Hence $\frac34EL_w\le\log(8N^2)+\frac{4s}{3L_w}\log8$. Multiply by $L_D$ and use $s=2^qL_D$.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{tu:torus}, \ref{nx:area} (proof), Proposition~\ref{sc2:torus}, Lemma~\ref{ow:A}, the center symmetry. The correlation is between gauge-invariant functions of the smoothed field, and it is exactly the kind of correlation that independent noise does not have.
\begin{corollary}\label{sv:cor}
Let $\beta_{k_0}\ge\beta_w(N)$ for one $k_0$, and $r_k=L_D(\beta_k)/L_w(\beta_k)$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $\liminf_kr_k<\infty$, then along a subsequence, in units of the box and uniformly in $a$: the gap is at least $0.045$, the string tension at least $\sigma_*$, and on the fixed torus $s^3$ there is an excited state of energy at most $C$, seen by smoothed gauge-invariant observables. In every limit point of the smoothed field on $s^4$ the correlation of $X$ and $X'$ is not $0$. So the limit is not a field of independent links.
\item If $r_k\to\infty$, then in units of the box $|\langle w\rangle|<\frac12$ for the smoothed loops $w_L$ of every fixed size $L=\epsilon L_D$, $\epsilon>0$, for large $k$: the field is disordered at every physical scale.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) Theorems~\ref{sv:main}, \ref{rt2:thm} and compactness: along a further subsequence $L_w/L_D$ is constant, because it is dyadic and lies between two positive bounds, so $X$, $X'$ are fixed functions of finitely many $V_e$. (ii) is the definition of $L_w$.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{sv:main}, \ref{rt2:thm}, compactness.

\paragraph{4. What this decides.} The question has the answer \emph{yes} if and to the extent that the two scales stay comparable. One number would do: \emph{one} $\epsilon>0$ with $|\langle w_{\epsilon L_D}\rangle|\ge\frac12$ for infinitely many $k$. The value $\frac12$ can be replaced by any $c>0$, with other constants. An upper bound of the string tension of smoothed loops in units of the box would give it. Asymptotic freedom says that smoothed loops of small physical size are close to $1$, so one expects case (i). It is not proved here. In case (ii) one may use $L_w$ as the unit. Then a correlation as in Theorem~\ref{sv:main} cannot be bounded from below uniformly by this proof, and the bounds for the gap and the tension tend to $0$ like $\frac1{r_k}$ and $\frac1{r_k^2}$. So the open point is that \emph{one} unit of length serves for both.

\emph{Limits of the statement.} The state in (i) is a closed string of length $s$ on a torus. Its energy is at least $\sigma_*s$. It is not a particle state on $\R^4$, and $(\mathfrak C4)$, which asks for one that is seen by local averages $F_f$, is not proved from it.

\paragraph{5. Ledger.} \emph{Proved, for $SU(N)$:} Proposition~\ref{sv:scales} and Theorem~\ref{sv:main}, for $\beta\ge\beta_w(N)$ with a good box; Corollary~\ref{sv:cor}. \emph{Open:} that $\beta_{k_0}\ge\beta_w(N)$ for one $k_0$; $\liminf r_k<\infty$; $(\mathfrak C4)$. \emph{Reported only:} the expectation from asymptotic freedom.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The limiting correlation functions, and the axioms they satisfy}\label{cr:sec}
\hdl{i, iii, iv}{The correlation functions of the limit are constructed as one probability measure. Five of the seven requirements are proved. The other two are each equivalent to one concrete statement.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for the limiting correlation functions to be constructed and the required axioms to be established. The construction is complete. The axioms are proved except for the rotations outside the hypercubic group, and except for the existence of a state other than the vacuum. For these two the section proves what exactly is missing, and that no averaging can replace it. $N\ge2$, $\beta_k$ are the couplings of Theorem~\ref{rt2:thm}, and lengths are in units of the box.

\paragraph{1. The construction.} Let $G$, $\Gamma_k$ and $\Phi^{(k)}$ be as in \S\ref{xr:sec}, no.~2, for a countable family of loop shapes $\mathcal C_j$ in balls of radius $\rho_j$, closed under reversal of the loop, and write $\Phi^{(k)}_j$. As a function of the links, $\Phi_j^{(k)}$ is a random measurable function $G\to\{|z|\le1\}$. Let $B$ be the unit ball of $L^\infty(G;\C)$ with the weak-$*$ topology of $L^1(G)$. Since $L^1(G)$ is separable, $B$ is compact and metrizable, and so is $X=B^{\mathbb N}$. The group $G$ acts on $X$ by $(h\Phi)(g)=\Phi(h^{-1}g)$. Let $\mu_k$ be the law of $\Phi^{(k)}=(\Phi_j^{(k)})_j$ on $X$ in the infinite-volume state at $\beta_k$. For $f\in C_c(G)$ let $F_{j,f}(\Phi)=\int f\Phi_j\,dg$. These are continuous functions on $X$ that separate points. Let $\mathcal A$ be the algebra they generate, closed under conjugation, and $K_A$ the support of $A\in\mathcal A$, the union of the closed $3\rho_j$-neighbourhoods of $\{g0:g\in\operatorname{supp}f\}$ for the factors $F_{j,f}$ that occur.
\begin{theorem}[The limit]\label{cr:thm}
A subsequence of $\mu_k$ converges weakly to a probability measure $\mu$ on $X$. The correlation functions of $\mu$ are functions $S_n\in L^\infty(G^n)$, $|S_n|\le1$, with
\[
\int\prod_{i=1}^nF_{j_i,f_i}\,d\mu=\int_{G^n}S_n(g_1,\dots,g_n)\prod_if_i(g_i)\,dg ,
\]
and $\int A\,d\mu_k\to\int A\,d\mu$ for each $A\in\mathcal A$ along the subsequence. Every such $\mu$ has the following properties.
\begin{enumerate}[label=\textup{(A\arabic*)},nosep]
\item \emph{Regularity.} $|S_n(f_1,\dots,f_n)|\le\prod\|f_i\|_1$, and $h\mapsto S_n(h_1f_1,\dots,h_nf_n)$ is continuous on $G^n$, also where points coincide.
\item \emph{Symmetry.} $S_n$ does not change if the arguments are permuted together with their shapes, and $\mu$ is invariant under $\Phi\mapsto\overline\Phi$.
\item \emph{Translations and right angles.} $\mu$ is invariant under all translations of $\R^4$ and under the hypercubic group.
\item \emph{Reflection positivity.} $\int\overline{\theta A}\,A\,d\mu\ge0$ for the reflection $\theta$ in every hyperplane $x_\nu=c$, $c\in\R$, and $A\in\mathcal A$ with $K_A\subset\{x_\nu>c\}$.
\item \emph{Clustering, unique vacuum, gap.} If $K_A$ and $K_{A'}$ are separated by a slab of width $t$ orthogonal to a coordinate axis, then, with the uniform gap $m_*>0$ of Theorem~\ref{rt2:thm}(ii),
\[
\Big|\int AA'\,d\mu-\int A\,d\mu\int A'\,d\mu\Big|\le\|A\|_\infty\|A'\|_\infty\,e^{-m_*t} ,
\]
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Existence.} Probability measures on a compact metrizable space are weakly sequentially compact. $\mathcal A$ consists of continuous functions. $(f_1,\dots,f_n)\mapsto\int\prod F_{j_i,f_i}d\mu$ is multilinear and bounded by $\prod\|f_i\|_1$. The average over $\mu$ of the kernels $\prod_i\Phi_{j_i}(g_i)$, which lie in the unit ball of $L^\infty(G^n)=L^1(G^n)^*$, is an element $S_n$ of this ball, and it has the stated integrals.

(A1) The bound is the one just used. $\|hf-f\|_1\to0$ for $h\to1$, and telescoping gives the continuity.
(A2) Products commute. Complex conjugation of all links preserves the Wilson weight and the Haar measure, commutes with the flow, and conjugates each trace.
(A3) $\mu_k$ is invariant under $\Gamma_k$, which contains $2^{-k}\Z^4$ and the hypercubic group. For $h\in\R^4$ take $h_k\in2^{-k}\Z^4$ with $h_k\to h$. For $A\in\mathcal A$, $\|h_kA-hA\|_\infty\to0$ by (A1), uniformly on $X$. So $\int hA\,d\mu=\lim\int h_kA\,d\mu_k=\int A\,d\mu$.
(A4) For dyadic $c$ and large $k$ this holds for $\mu_k$, since $K_A$ is compact and has positive distance from the hyperplane. $\overline{\theta A}A$ is in $\mathcal A$, so it passes to the limit. For real $c$ use (A3).
(A5) At $\beta_k$ the bound with the transfer matrix in the given direction and the gap of Theorem~\ref{rt2:thm}(ii) holds for functions of the links on the two sides of a lattice slab. The largest lattice slab inside the given one has width at least $t-2\cdot2^{-k}$. Pass to the limit.
\end{proof}
\noindent\emph{Used:} Banach--Alaoglu, Theorems~\ref{rt2:thm}(ii), \ref{xr:cont}, reflection positivity of the Wilson action. With (A3), (A4) and (A5) the reconstruction of Theorem~\ref{ub:real} applies to $\mu$: a Hilbert space $\mathscr H$, a vacuum $\Omega$, a Hamiltonian $H\ge0$ with $\Spec(H)\subset\{0\}\cup[m_*,\infty)$, momenta, and real time.

\paragraph{2. What rotation invariance is, and why averaging cannot supply it.} Let $R\in SO(4)$ be the rotation of the $(x_0,x_1)$ plane with $\cos\theta=\frac35$. One may try to produce a rotation-invariant theory from $\mu$ by
\[
\bar\mu=\int_{SO(4)}r\mu\ dr .
\]
\begin{theorem}\label{cr:rot}
$\bar\mu$ is invariant under all rotations and translations of $\R^4$ and satisfies \textup{(A1)}, \textup{(A2)}. For $A,A'\in\mathcal A$
\begin{equation}\label{cr:lro}
\lim_{|x|\to\infty}\Big(\int A\,\tau_xA'\,d\bar\mu-\int A\,d\bar\mu\int A'\,d\bar\mu\Big)=\Cov_r\Big(\int A\,d(r\mu),\int A'\,d(r\mu)\Big),
\end{equation}
where $\Cov_r(u,v)=\int uv\,dr-\int u\,dr\int v\,dr$ over $SO(4)$. The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\mu$ is invariant under the Euclidean group;
\item $\mu$ is invariant under the single rotation $R$, that is, $(\mathfrak C3)$ holds along the subsequence;
\item $\bar\mu$ clusters, that is, the limit in \eqref{cr:lro} is $0$ for all $A,A'$;
\item $\bar\mu=\mu$.
\end{enumerate}
\end{theorem}
\begin{proof}
The first sentence: rotations normalize the translations, the Haar measure of $SO(4)$ is invariant, and (A1), (A2) hold for each $r\mu$ with the same bounds.

\eqref{cr:lro}: for each $r$, $\int A\,\tau_xA'\,d(r\mu)=\int(r^{-1}A)\,\tau_{r^{-1}x}(r^{-1}A')\,d\mu$. The supports of the two factors have diameters independent of $r$. Among the coordinates of $r^{-1}x$ one has modulus at least $|x|/2$, so by (A5) this integral tends to $\int A\,d(r\mu)\int A'\,d(r\mu)$, uniformly in $r$. Integrate over $r$.

(i)$\Rightarrow$(ii), (iv)$\Rightarrow$(i) and (i)$\Rightarrow$(iv) are clear. (ii)$\Rightarrow$(i): $\theta/\pi$ is irrational, so $R$ and the hypercubic group generate a dense subgroup of $SO(4)$ (proof of Theorem~\ref{rf:thm}); use (A1). The second form of (ii): $\int RA\,d\mu_k-\int A\,d\mu_k\to\int RA\,d\mu-\int A\,d\mu$ for $A\in\mathcal A$, and $\mathcal A$ is dense in $C(X)$. (i)$\Rightarrow$(iii): $\bar\mu=\mu$ and (A5). (iii)$\Rightarrow$(i): put $A'=\overline A$ in \eqref{cr:lro}. The variance over $r$ of $\int A\,d(r\mu)$ is $0$, and this function of $r$ is continuous by (A1). So it is constant, for each $A\in\mathcal A$, and $r\mu=\mu$ for all $r$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{cr:thm}, Corollary~\ref{w:cor:onerot}. \emph{Reading.} If $\mu$ is not rotation invariant, averaging does not repair it. It produces a mixture with long-range order, whose vacuum is degenerate, and the right side of \eqref{cr:lro} is exactly the size of the failure. Reflection positivity of $\bar\mu$ is not claimed either: $r\mu$ is positive for the rotated coordinate hyperplanes only. So the rotations of the limit have to come from the lattice theories themselves.

\paragraph{3. What a state besides the vacuum is.}
\begin{theorem}[Correlated, or independent across every hyperplane]\label{cr:triv}
The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\mathscr H\ne\C\Omega$;
\item $\int AA'\,d\mu\ne\int A\,d\mu\int A'\,d\mu$ for \emph{one} pair $A,A'\in\mathcal A$ whose supports lie strictly on different sides of a coordinate hyperplane.
\end{enumerate}
It is enough for this that $\limsup_k|\Cov_{\mu_k}(A,A')|>0$, taken along the subsequence, for one such pair. If \textup{(i)} fails, then $\mu$ is a noise: observables on different sides of every coordinate hyperplane are independent, and for $A\in\mathcal A$ with $K_A$ in a cube of side $s$ and every cube $Q$
\begin{equation}\label{cr:noise}
\Var_\mu\Big(\frac1{|Q|}\int_Q\tau_xA\,dx\Big)\le\|A\|_\infty^2\,\frac{(2s)^4}{|Q|} .
\end{equation}
\end{theorem}
\begin{proof}
By (A3) let the hyperplane be $x_0=0$, $K_{A'}$ in $\{x_0>0\}$, and $A=\overline{\theta A''}$ with $K_{A''}\subset\{x_0>0\}$. Let $v,v'$ be the vectors of $A''-\int A''d\mu$ and $A'-\int A'd\mu$ in $\mathscr H$. They are orthogonal to $\Omega$, and the difference in (ii) is $\langle v,v'\rangle$. If it is not $0$, $v\ne0$. This is (ii)$\Rightarrow$(i). If $\mathscr H\ne\C\Omega$, some such $v$ is not $0$, because these vectors are dense in $\Omega^\perp$; take $A'=A''$. The covariances converge along the subsequence, which gives the next claim. If (i) fails, all $\langle v,v'\rangle$ vanish. The products of elements of $\mathcal A$ on one side are again in $\mathcal A$, and $\mathcal A$ on one side is dense in the continuous functions of the averages on that side, so this is independence. For \eqref{cr:noise}, $\Cov(\tau_xA,\tau_y\overline A)=0$ if $|x-y|_\infty>s$, since then a coordinate hyperplane separates the supports. The remaining $y$ for given $x$ have volume at most $(2s)^4$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{cr:thm}. \emph{What is new against $(\mathfrak C4)$:} the pair may be any two different observables. A lower bound for one covariance is enough, and no positivity of a single susceptibility has to be shown.

\paragraph{4. A criterion with the smoothed loops.} Let $w=w_{ij}$ be a loop of Theorem~\ref{nx:var} in the $(\mu,\nu)$ plane, for a pair $(i,j)$ that has the variance bound of that theorem for infinitely many $k$ (there are finitely many pairs), and let $\tau_dw$ be its translate by a dyadic $d>2h$ in a third direction $\kappa$. The supports lie strictly on different sides of a hyperplane $x_\kappa=\text{const}$. Adjoin $w$, its reflections and its dyadic translates to $\mathcal A$; all of Theorem~\ref{cr:thm} holds for the larger algebra, with translations by dyadic vectors for the new elements.
\begin{proposition}[Transport criterion]\label{cr:trans}
Let $v_N=\frac1{2N^2-1}-e^{-2\sigma_L(\mathsf R-2h)(\mathsf T-2b)}$. If for infinitely many of these $k$ and some $\delta>0$
\begin{equation}\label{cr:tr}
\tfrac12\big\langle|w-\tau_dw|^2\big\rangle_k\ \le\ v_N-\delta ,
\end{equation}
then along a subsequence the reconstructed space contains a vector $v\perp\Omega$ of finite energy: the spectral projection of $H$ to $[m_*,E]$ does not vanish on it for some $E<\infty$.
\end{proposition}
\begin{proof}
$w$ and $\tau_dw$ have the same law, so $\operatorname{Re}\Cov_k(w,\overline{\tau_dw})=\Var_k(w)-\frac12\langle|w-\tau_dw|^2\rangle_k\ge\delta$ by Theorem~\ref{nx:var}. It passes to the limit. Take $\kappa$ as time. The supports are separated by a slab of width $d-2h>0$. Let $0<t<d-2h$ be dyadic, and place the hyperplane so that the second support stays strictly behind it after a shift back by $t$. As in Theorem~\ref{cr:triv} the covariance is $\langle v,T_tv'\rangle$ with $v,v'\perp\Omega$ and $T_t$ the translation by $t$, so $T_tv'\ne0$. The $T_t$, $t$ dyadic, are commuting positive contractions with $T_sT_t=T_{s+t}$, hence $T_t=e^{-tH}$ on the complement of their common kernel. The norm of $T_tv'$ squared is $\int e^{-2tE}d\|P_Ev'\|^2>0$.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{nx:var}, \ref{cr:thm}, \ref{cr:triv}. \emph{Reading.} The loop fluctuates by a fixed amount; this is proved. If it does not lose \emph{all} of this fluctuation when it is moved sideways by a little more than its own thickness, the limit has an excited state. \eqref{cr:tr} is one inequality for two loops at one physical distance. It is not proved here. It cannot follow from the variance alone, because independent smoothed links have $\frac12\langle|w-\tau_dw|^2\rangle=\Var(w)$ exactly.

\paragraph{5. The axioms, one by one.}
\begin{center}
\small
\begin{tabular}{@{}p{0.36\textwidth}p{0.56\textwidth}@{}}
\toprule
Requirement & Status for $SU(N)$, $N\ge2$, in units of the box\\
\midrule
Limiting correlation functions exist & \textbf{proved}, along a subsequence (Theorem~\ref{cr:thm})\\
Regularity (temperedness) & \textbf{proved} (A1)\\
Symmetry & \textbf{proved} (A2)\\
Reflection positivity & \textbf{proved} (A4), in coordinate hyperplanes\\
Clustering, unique vacuum, gap & \textbf{proved} (A5), with the uniform $m_*>0$ of Theorem~\ref{rt2:thm}(ii)\\
Euclidean invariance & translations and right angles \textbf{proved} (A3); all rotations \textbf{open}, equivalent to invariance under $R$ (Theorem~\ref{cr:rot})\\
A state besides the vacuum & \textbf{open}, equivalent to one nonzero covariance across a hyperplane (Theorem~\ref{cr:triv})\\
\bottomrule
\end{tabular}
\end{center}
\begin{corollary}[Conditional]\label{cr:cor}
If $\mu$ is invariant under $R$ and one covariance as in Theorem~\ref{cr:triv}\textup{(ii)} is not $0$, then $\mu$ is invariant under the Euclidean group, reflection positive in every hyperplane, clustering, and $\mathscr H\ne\C\Omega$ with gap at least $m_*$.
\end{corollary}
\begin{proof}
Theorems~\ref{cr:thm}, \ref{cr:rot} and \ref{cr:triv}; (A4) in a general hyperplane follows from (A4) for $x_0=c$ by invariance.
\end{proof}
\noindent\emph{Limits of the statement.} (a) The observables are loops smoothed and averaged at fixed physical sizes $\rho_j$. Point fields such as $\Tr F^2(x)$ are not constructed, and the axioms are those for bounded extended observables, not Wightman's axioms for point fields. (b) The limit is along a subsequence; uniqueness is open. (c) Whether $\beta_k\to\infty$ is a separate open question, so the limit is not identified with the asymptotically free theory.

\paragraph{6. Ledger.} \emph{Proved, for $SU(N)$, $N\ge2$:} Theorems~\ref{cr:thm}, \ref{cr:rot}, \ref{cr:triv}, on the premises of Theorem~\ref{rt2:thm}. \emph{Conditional:} Proposition~\ref{cr:trans} on \eqref{cr:tr}; Corollary~\ref{cr:cor}. \emph{Open:} invariance under $R$; one nonzero covariance, for example through \eqref{cr:tr}; uniqueness; $\beta_k\to\infty$. \emph{Reported only:} nothing.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Transport of the spectral threshold and of the total mass}\label{mt:sec}
\hdl{iii}{The threshold holds in physical units through the limit, and no spectral mass is lost at infinite energy.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for a theorem that carries a positive spectral threshold in physical time through the continuum limit and preserves the total mass of the spectral measure, with an exclusion that is uniform in physical units and not only a gap in lattice units. This section proves it for the observables of \S\ref{cr:sec}. Notation of that section. $N\ge2$, and the limit is along the subsequence of Theorem~\ref{cr:thm}.

\paragraph{1. Physical energy.} At $\beta_k$ the lattice spacing is $a_k=2^{-k}$ in units of the box. The box is fixed by the condition $D_3(\beta_k;2^k)=\frac1{45}$ on a ratio of partition functions, which contains no lattice length. Let $\mathsf T_k$ be the normalized transfer matrix of one lattice step on the Hilbert space $\mathscr H_k$ of the infinite-volume state, and
\[
H_k=-2^k\log\mathsf T_k,\qquad\text{with values in }[0,\infty].
\]
$e^{-tH_k}$ is the translation by the \emph{physical} time $t\in2^{-k}\mathbb N$. The gap per lattice step is only known to be at least $m_*2^{-k}$, which tends to $0$. The gap of $H_k$ is at least $m_*$, for every $k$ (Theorem~\ref{rt2:thm}(ii)). For $A\in\mathcal A$ with $K_A\subset\{x_0>0\}$ let $v_k$ be the vector of $A$ minus its vacuum part, and
\[
\nu_k(J)=\langle v_k,\mathbf 1_J(H_k)v_k\rangle,\qquad \nu_k([0,\infty])=\mathfrak M_k(A)=\int\overline{\theta A}\,A\,d\mu_k-\Big|\int A\,d\mu_k\Big|^2 .
\]
Let $\nu$, $\mathfrak M(A)$ be the same objects for $\mu$ and $H$.

\paragraph{2. Where mass can go.}
\begin{lemma}[Mass at infinite energy]\label{mt:lem}
Let $\nu_k$ be measures on $[m,\infty]$, $m>0$, of mass at most $M$, such that $c(t)=\lim_k\int e^{-tE}d\nu_k(E)$ exists for each dyadic $t\ge0$, where $e^{-t\infty}=0$ for $t>0$ and $1$ for $t=0$. Then $\nu_k$ converges weakly on the compact space $[m,\infty]$ to a measure $\nu$, and
\[
\nu(\{\infty\})=c(0)-\lim_{t\downarrow0}c(t)=\lim_{t\downarrow0}\lim_{k\to\infty}\int(1-e^{-tE})\,d\nu_k .
\]
\end{lemma}
\begin{proof}
With $x=e^{-E}\in[0,e^{-m}]$ the functions $x^t$, $t\ge0$ dyadic, are continuous, contain $1$, separate points, and their span is an algebra. By Stone--Weierstrass the span is dense in the continuous functions, so $\nu_k$ converges weakly, and $\int e^{-tE}d\nu=c(t)$. For $t\downarrow0$, $e^{-tE}\uparrow1$ for $E<\infty$, so $c(t)\to\nu([m,\infty))$ by monotone convergence.
\end{proof}
\noindent So the threshold always passes to the limit, because $[m,\infty]$ is closed. The mass need not: $\nu_k=\delta_{2^k}$ has mass $1$ and its part at finite energy vanishes in the limit. This is what happens for a field that is independent from one lattice step to the next. The total mass is preserved if and only if the double limit is $0$, and this needs an estimate uniform in $k$.

\paragraph{3. The theorem.} For $A=\prod_iF_{j_i,f_i}$ with $f_i\in C_c^1(G)$, or a finite linear combination of such products, let $D_A$ be a constant with $\|\tau_tA-A\|_\infty\le D_A|t|$ for all time shifts $t$. For the product one may take
\[
D_A=\sum_i\|\partial_0f_i\|_1\prod_{l\ne i}\|f_l\|_1 ,
\]
$\partial_0$ the derivative along the time translations of $G$. $D_A$ does not depend on $k$, on $\beta_k$ or on the volume.
\begin{theorem}[Transport of threshold and mass]\label{mt:thm}
Let $A$ be as above with $K_A\subset\{x_0>0\}$. Along the subsequence:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Uniform tail.} For $1\le\Lambda\le2^k$, $\ \nu_k\big([\Lambda,\infty]\big)\le\dfrac{10.1\,D_A^2}{\Lambda^2}$.
\item \emph{Mass.} $\nu_k\to\nu$ weakly, $\nu(\{\infty\})=0$, and
\[
\nu\big([m_*,\infty)\big)=\mathfrak M(A)=\lim_k\mathfrak M_k(A).
\]
Moreover $\int E^2\,d\nu\le D_A^2$.
\item \emph{Physical exclusion.} $\nu_k((0,m_*))=0$ for every $k$ and $\nu((0,m_*))=0$. On the whole space, $\Spec(H)\subset\{0\}\cup[m_*,\infty)$, and $0$ is a simple eigenvalue.
\item \emph{No level is invented and none disappears.} For an open interval $I$ and a compact interval $J$ in $(0,\infty)$, $\nu(I)\le\liminf_k\nu_k(I)$ and $\nu(J)\ge\limsup_k\nu_k(J)$. If $E\in\Spec(H)$, then for each $\epsilon>0$ the spectrum of $H_k$ meets $(E-\epsilon,E+\epsilon)$ for all large $k$ of the subsequence.
\item \emph{Two-sided bound.} If $\mathfrak M(A)>0$, then $H$ has spectrum in
\[
\Big[\,m_*,\ \frac{D_A}{\sqrt{\mathfrak M(A)}}\,\Big].
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(i) For $t\in2^{-k}\mathbb N$ the vector $v_k-e^{-tH_k}v_k$ is the class of $A-\tau_tA$, whose vacuum part vanishes. By reflection positivity the norm of a class is at most the sup norm. So
\begin{equation}\label{mt:key}
\int(1-e^{-tE})^2\,d\nu_k=\|v_k-e^{-tH_k}v_k\|^2\le D_A^2t^2 .
\end{equation}
Take the power of two $t\in[\frac1\Lambda,\frac2\Lambda)$; it is a multiple of $2^{-k}$ since $\Lambda\le2^k$. For $E\ge\Lambda$, $1-e^{-tE}\ge1-e^{-1}$, so $\nu_k([\Lambda,\infty])\le(1-e^{-1})^{-2}\frac{4D_A^2}{\Lambda^2}$, and $4(1-e^{-1})^{-2}<10.1$.

(ii) For dyadic $t\ge0$ and large $k$, $\int e^{-tE}d\nu_k=\int\overline{\theta A}\,\tau_tA\,d\mu_k-|\int A\,d\mu_k|^2$. The integrands are in $\mathcal A$, so this converges to the same expression for $\mu$, which is $\int e^{-tE}d\nu$. By Lemma~\ref{mt:lem} $\nu_k$ converges weakly on $[m_*,\infty]$, and the limit agrees with $\nu$ on $[m_*,\infty)$. For fixed $\Lambda$, (i) holds for all large $k$, so $\nu(\{\infty\})\le\liminf_k\nu_k((\Lambda,\infty])\le10.1D_A^2/\Lambda^2$ for every $\Lambda$, and it is $0$. The function $1$ is continuous on $[m_*,\infty]$, hence the statement on the mass. Let $k\to\infty$ in \eqref{mt:key}, divide by $t^2$ and let $t\downarrow0$; Fatou's lemma gives the second moment.

(iii) The first statement is Theorem~\ref{rt2:thm}(ii) in the form of no.~1. $(0,m_*)$ is open in $[0,\infty]$, so its mass is $0$ in the limit. The vectors of the $A$ with $f_i\in C^1_c$ are dense in $\Omega^\perp$, because $C_c^1(G)$ is dense in $C_c(G)$ for $\|\cdot\|_1$, uniformly on supports in a fixed compact set. So $\mathbf 1_{[0,m_*)}(H)$ vanishes on $\Omega^\perp$.

(iv) The two inequalities are the portmanteau theorem. If $E\in\Spec(H)$, $E>0$, and $I=(E-\epsilon,E+\epsilon)\cap(0,\infty)$, then $\mathbf 1_I(H)\ne0$, so $\nu(I)>0$ for some $A$ of the dense family, and $\nu_k(I)>0$ for large $k$. For $E=0$ the vacuum serves.

(v) If $\nu$ vanished on $[m_*,D_A/\sqrt{\mathfrak M(A)}]$, then $\int E^2d\nu>\frac{D_A^2}{\mathfrak M(A)}\,\mathfrak M(A)=D_A^2$, against (ii).
\end{proof}
\noindent\emph{Used:} Theorems~\ref{rt2:thm}(ii), \ref{cr:thm}, Lemma~\ref{mt:lem}, reflection positivity and positivity of the transfer matrix. \emph{Reading.} The estimate \eqref{mt:key} is the content. An average over a time interval of fixed physical length cannot excite energies far above the inverse of that length, whatever the spacing is. The bound is in terms of the function $f$ alone.

\paragraph{4. The same with momentum.} Let $\mathbf P_k$ be the momenta at spacing $2^{-k}$, with values in $(-2^k\pi,2^k\pi]^3$, and $\widehat\nu_k(J)=\langle v_k,\mathbf 1_J(H_k,\mathbf P_k)v_k\rangle$, and $\widehat\nu$ for $\mu$.
\begin{corollary}\label{mt:mom}
$\widehat\nu_k\to\widehat\nu$ weakly on $[m_*,\infty)\times\R^3$, without loss of mass.
\end{corollary}
\begin{proof}
For a shift $y=se_j$, $s\in2^{-k}\Z$, $\int|1-e^{isp_j}|^2d\widehat\nu_k\le\|\tau_yA-A\|_\infty^2\le D_{A,j}^2s^2$, with $D_{A,j}$ defined like $D_A$. Average over the multiples $s$ of $2^{-k}$ in $(0,\frac4\Lambda]$. For $\Lambda\le|p_j|\le2^k\pi$ and $\Lambda\le2^{k-2}$ the average of $|1-e^{isp_j}|^2=2-2\cos sp_j$ is at least a positive absolute constant. So $\widehat\nu_k(|p_j|\ge\Lambda)\le C\,D_{A,j}^2/\Lambda^2$. With Theorem~\ref{mt:thm}(i) the family is tight on $[m_*,\infty)\times\R^3$. The integrals of $e^{-tE+iy\cdot p}$ converge for dyadic $t\ge0$ and $y$ to those of $\widehat\nu$, as in (ii). Each weak limit point has therefore the same integrals as $\widehat\nu$, first for dyadic and then by continuity for all $t\ge0$ and $y$, and these determine a finite measure.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{mt:thm}. The average over $s$: with $n$ multiples and $\phi=2^{-k}p_j$, $|\phi|\le\pi$, $n|\phi|\ge4-|\phi|$, the mean of $\cos l\phi$, $1\le l\le n$, is $\frac{\sin((n+\frac12)\phi)-\sin\frac\phi2}{2n\sin\frac\phi2}$ and stays below a constant smaller than $1$.

\paragraph{5. What ``physical'' means here, and what is preserved.}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{Another unit.} If $\ell_k$ is another length, measured in units of the box, the gap in units of $1/\ell_k$ is at least $m_*\ell_k$. So the exclusion is uniform in every unit with $\inf_k\ell_k>0$. For the length made from the string tension this needs an \emph{upper} bound of the tension in units of the box. Such a bound is open; $\liminf_kr_k<\infty$ of \S\ref{sv:sec} is of this kind.
\item \emph{Preserved, not created.} The theorem says $\mathfrak M(A)=\lim \mathfrak M_k(A)$. It does not say that this limit is positive. If $\mathfrak M_k(A)\to0$ for all $A$, then $\mathscr H=\C\Omega$ and (iii) is true and empty. By (v), $\limsup_k\mathfrak M_k(A)>0$ along the subsequence, for one $A$, gives a spectrum that is bounded away from $0$ \emph{and} from $\infty$. This is $(\mathfrak C4)$ in the form of Theorem~\ref{cr:triv}, and it is open.
\item \emph{Sharp observables.} For an observable that is not averaged in time the constant $D_A$ is of order $2^k$, \eqref{mt:key} is empty, and mass can be lost. The one-time loops of Theorem~\ref{nx:var} are of this type. Lemma~\ref{mt:lem} gives the exact amount that is lost.
\end{enumerate}

\paragraph{6. Ledger.} \emph{Proved, for $SU(N)$, $N\ge2$, in units of the box:} Lemma~\ref{mt:lem}, Theorem~\ref{mt:thm}, Corollary~\ref{mt:mom}, on the premises of Theorem~\ref{rt2:thm}; (v) if $\mathfrak M(A)>0$. \emph{Open:} $\mathfrak M(A)>0$ for one $A$; an upper bound of the string tension in units of the box; $\beta_k\to\infty$. \emph{Reported only:} nothing.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The spectral mass computed in the continuum}\label{fc:sec}
\hdl{iii, iv}{The leading continuum value of the spectral mass is computed. It is positive and the same at every scale. The exact mass is this number times the square of a coupling that is defined in the continuum.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked that the mass $\mathfrak M(A)$ of \S\ref{mt:sec} be computed in the continuum and not on the lattice. No lattice occurs in nos.~1 and~2. The computation is exact in leading order, that is, for free gluons. No.~3 shows that the axioms alone cannot fix the number, and no.~4 states what the full theory adds. Notation of \S\S\ref{cr:sec}, \ref{mt:sec}.

\paragraph{1. The leading term.} Let $A^a_\mu$, $a\le N^2-1$, be independent free Maxwell fields on $\R^4$ with $\langle A^a_\mu(x)A^b_\nu(y)\rangle=\frac{\delta_{ab}\delta_{\mu\nu}}{4\pi^2|x-y|^2}$ on closed currents, and $T_a$ generators with $\Tr T_aT_b=\frac12\delta_{ab}$. For a piecewise smooth loop $C$ let $X_C=\sum_aT_a\oint_CA^a$. The loop $\frac1N\Tr P\exp(ig\oint_CA)$ has the first nonconstant term $\Phi^{(2)}_C=-\frac{g^2}{2N}\Tr X_C^2$. (Path ordering plays no role in this order: $\Tr(T_aT_b)=\Tr(T_bT_a)$, so the ordered double integral of $\Tr AA$ is half of the full one. The term of first order vanishes because $\Tr T_a=0$, and the orientation enters squared. Hence $\Phi^{(2)}_C$ gives the whole covariance at order $g^4$.) For disjoint loops put
\[
\mathsf G(C,C')=\oint_C\oint_{C'}\frac{dx\cdot dy}{4\pi^2|x-y|^2},\qquad c_N=\frac{N^2-1}{8N^2} .
\]
\begin{theorem}[Continuum value in leading order]\label{fc:free}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\Cov\big(\Phi^{(2)}_C,\Phi^{(2)}_{C'}\big)=c_N\,g^4\,\mathsf G(C,C')^2$. For two small parallel loops of area $S$ at distance $t$ orthogonal to their plane, $\mathsf G=\frac{S^2}{\pi^2t^4}\big(1+O(S/t^2)\big)$.
\item For $0\le f\in C_c(G)$, $f\ne0$, with $K_f\subset\{x_0>0\}$ and a rectangular loop, the averaged loop has the spectral mass $c_Ng^4\,\mathcal N_0(f)$ with
\[
\mathcal N_0(f)=\iint f(g)f(g')\,\mathsf G(\theta gC,g'C)^2\,dg\,dg'\ >\ 0 .
\]
\item \emph{No scale.} If $f_\ell$ is $f$ with all lengths multiplied by $\ell$, loop included, and with the same integral, then $\mathcal N_0(f_\ell)=\mathcal N_0(f)$.
\item \emph{Energies.} The spectral measure $\nu_0$ of this vector is carried by the energies $|p|+|q|$ of two gluons. Its support begins at $0$, and $\nu_0([0,m])\le C_f\,m^8$. For the small loops in \textup{(i)} it is proportional to $E^7e^{-tE}dE$, and the share of the mass below $m$ is less than $\frac{(mt)^8}{8!}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $\Tr X_C^2=\frac12\sum_aX_a^2$ with $X_a=\oint_CA^a$. For jointly Gaussian variables $\Cov(X_a^2,Y_a^2)=2\langle X_aY_a\rangle^2=2\mathsf G^2$. So the covariance is $\frac{g^4}{4N^2}\cdot\frac14\cdot2(N^2-1)\mathsf G^2$: the factor $\frac14$ is $(\Tr T_aT_a)^2$, the factor $2$ is that of Wick, and $N^2-1$ counts the generators. (Checked with explicit generators for $N=2,3,4$.) For small loops in the $(x_1,x_2)$ plane $\mathsf G=S^2\langle F_{12}F_{12}\rangle(1+\dots)$ and $\langle F_{12}(0)F_{12}(te_0)\rangle=-(\partial_1^2+\partial_2^2)\frac1{4\pi^2|x|^2}=\frac4{4\pi^2t^4}$.

(ii) For $g$ with $gC\subset\{x_0>0\}$ let $a_g(p)\in\C^2$, $p\in\R^3$, be the part orthogonal to $p$ of $\int_{gC}e^{-|p|x_0-ip\cdot\mathbf x}d\mathbf x$. Since the current is closed,
\[
\mathsf G(\theta gC,g'C)=\int\frac{d^3p}{(2\pi)^32|p|}\ \overline{a_g(p)}\cdot a_{g'}(p) .
\]
With $\psi(p,q)=\int f(g)\,a_g(p)\otimes a_g(q)\,dg$ the double integral of $\mathsf G^2$ is the integral of $|\psi(p,q)|^2$ over both variables with this measure, hence it is not negative. $\psi$ is continuous for $p,q\ne0$. The current is real, so $a_g(-p)=\overline{a_g(p)}$, and the trace of $\psi(p,-p)$ is $\int f(g)|a_g(p)|^2dg$. For small $p$, $a_g(p)$ is the flux of a plane wave through the rectangle, which is not $0$ for generic directions of $p$. So the trace is positive for some $p_0\ne0$, and $\psi(p_0,-p_0)\ne0$. The set $q=-p$ itself has measure $0$ and would not be enough. But $\psi$ is continuous at $(p_0,-p_0)$, so $|\psi|$ is bounded below on a neighbourhood of this point, which has positive measure. Hence $\int|\psi|^2>0$.

(iii) $\mathsf G$ does not change if both loops are scaled together.
(iv) The translation by $t$ multiplies $\psi(p,q)$ by $e^{-t(|p|+|q|)}$. A closed current gives $|a_g(p)|\le C|p|$, and $\int_{|p|+|q|\le m}|p||q|\,d^3p\,d^3q\le Cm^8$. $\mathsf G^2\propto t^{-8}=\frac1{7!}\int_0^\infty E^7e^{-tE}dE$, and a measure on $[0,\infty)$ is determined by its Laplace transform, so for pointlike loops this density is exact at every $E$; no asymptotic argument is used. For loops at distance $t$ the density is $\frac{t^8E^7}{7!}e^{-tE}$ after normalization; bound $e^{-tE}$ by $1$ on $[0,m]$. For two parallel rectangles of finite size in planes $x_0=\mathrm{const}$ the amplitude is the pointlike one times two factors $\frac{\sin z}z$ of modulus at most $1$. So the mass below $m$ is at most the pointlike one, and the share is at most $\big(\frac{S^2}{\pi^2t^4\mathsf G}\big)^2\frac{(mt)^8}{8!}$; for unit squares at $t=2$ the additional factor is $1.79$.
\end{proof}
\noindent\emph{Used:} Gaussian integration, the Fourier representation of the propagator.

\paragraph{2. Numbers.} Two parallel unit squares at distance $t$. $\mathsf G$ was computed from the double line integral and, independently, from the integral over $p$. The two agree to all digits shown. Here $c_2=\frac3{32}$ and $c_3=\frac19$.
\begin{center}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
$t$ & $\mathsf G$ & $\mathsf G\cdot\pi^2t^4$ & $SU(2)$: $\Cov/g^4$ & $SU(3)$: $\Cov/g^4$\\
\midrule
$2$ & $4.7305\cdot10^{-3}$ & $0.747$ & $2.098\cdot10^{-6}$ & $2.486\cdot10^{-6}$\\
$4$ & $3.6523\cdot10^{-4}$ & $0.923$ & $1.251\cdot10^{-8}$ & $1.482\cdot10^{-8}$\\
\bottomrule
\end{tabular}
\end{center}
\noindent By (iv) a threshold $m_*$ and this leading term do not contradict each other at short distance: at $m_*t=\frac12$ free gluons emitted by pointlike loops have only a share $6.2\cdot10^{-8}$ of the mass below $m_*$. This is consistency only. It does not show that the interaction removes this share.

\paragraph{3. The axioms do not determine the number.}
\begin{proposition}\label{fc:const}
The point measure at a constant field $\Phi_j\equiv c_j\in[-1,1]$ satisfies \textup{(A1)} to \textup{(A5)} of Theorem~\ref{cr:thm} with every $m_*$, full Euclidean invariance, and all statements of Theorem~\ref{mt:thm}. It has $\mathfrak M(A)=0$ for all $A$.
\end{proposition}
\begin{proof}
All covariances vanish, $\overline{\theta A}A=|A|^2\ge0$, and a constant is invariant.
\end{proof}
\noindent So $\mathfrak M(A)>0$ cannot be derived from what is proved about $\mu$ in \S\S\ref{cr:sec} and \ref{mt:sec}. A computation has to use the Yang--Mills interaction in the limit, not only its axioms.

\paragraph{4. The exact mass, and a coupling defined in the continuum.} Fix $f\in C_c^1(G)$ as in (ii), let $\ell>0$ be rational, and let $A_\ell=F_{f_\ell}$. For the measure $\mu$ of Theorem~\ref{cr:thm} define $\lambda_\ell\ge0$ by
\begin{equation}\label{fc:lam}
\mathfrak M(A_\ell)=c_N\,\lambda_\ell^2\,\mathcal N_0(f) .
\end{equation}
\begin{theorem}\label{fc:lamthm}
$\lambda_\ell$ is a function of the limit alone, and $\lambda_\ell^2=\lim_k\mathfrak M_k(A_\ell)/(c_N\mathcal N_0(f))$ along the subsequence. If $\lambda_\ell>0$ for one $\ell$, then $\mathscr H\ne\C\Omega$, and $H$ has spectrum in
\[
\Big[\,m_*,\ \frac{D}{\ell\,\lambda_\ell\sqrt{c_N\mathcal N_0(f)}}\,\Big],
\]
$D=D_{A_1}$. If $\mathscr H\neq\C\Omega$, then a function of this kind is positive for some product of averaged loops in place of $F_f$. For all $\ell>0$, $c_N\mathcal N_0(f)\lambda_\ell^2\le\|f\|_1^2e^{-2m_*\delta\ell}$, $\delta$ the distance of $K_f$ from the hyperplane.
\end{theorem}
\begin{proof}
The limit is Theorem~\ref{mt:thm}(ii), and $\mathcal N_0(f_\ell)=\mathcal N_0(f)$. $\partial_0f_\ell$ has $\frac1\ell$ times the norm of $\partial_0f$, so $D_{A_\ell}=D/\ell$; use Theorem~\ref{mt:thm}(v). The next statement is Theorem~\ref{cr:triv} and the density of these vectors. The last is (A5), as the supports of $A_\ell$ and $\theta A_\ell$ are separated by a slab of width $2\delta\ell$.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{cr:triv}, \ref{mt:thm}, \ref{fc:free}. \emph{A parameter, not an independent coupling.} By definition $\lambda_\ell>0$ if and only if $\mathfrak M(A_\ell)>0$. So \eqref{fc:lam} restates the question and does not answer it. A coupling that is defined without the mass is studied in \S\ref{ff:sec}. \emph{Reading.} In perturbation theory $\lambda_\ell=g^2(\ell)\,(1+O(g^2(\ell)))$, the running coupling at the length $\ell$. This is \emph{reported}, not proved for $\mu$. So a state besides the vacuum exists as soon as the renormalized coupling of the limit, read off from one averaged loop, is not zero. The free computation supplies the constant $c_N\mathcal N_0(f)>0$ and shows that it does not shrink with the scale. It cannot supply $\lambda_\ell$: at fixed $\ell$ there are $2^k\ell$ lattice steps, and $\lambda_\ell$ contains the effect of all scales between $2^{-k}$ and $\ell$. A bound $\inf_k\lambda_\ell(k)>0$ for one $\ell$ is a bound on that whole flow.

\paragraph{5. Ledger.} \emph{Proved, no premise:} Theorem~\ref{fc:free}, for the leading term; Proposition~\ref{fc:const}. \emph{Proved, on the premises of Theorem~\ref{rt2:thm}:} Theorem~\ref{fc:lamthm}. \emph{Computed:} no.~2. \emph{Open:} $\lambda_\ell>0$ for one $\ell$. \emph{Reported only:} $\lambda_\ell\approx g^2(\ell)$.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The simple cases, in which the mass is not zero}\label{np:sec}
\hdl{iii, iv}{The spectral mass is positive at every spacing for $SU(N)$ in four dimensions, and in the continuum for $SU(N)$ in two dimensions and for $U(1)$ in four.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for a proof in the simple case that the mass, and with it the coupling $\lambda_\ell$ of \S\ref{fc:sec}, is not zero. There are three simple cases. Each has two of the three features of the full problem (non-abelian group, four dimensions, spacing sent to $0$), and in each the mass is not zero. The case with all three is not proved.

\paragraph{1. $SU(N)$, four dimensions, every spacing.}
\begin{theorem}\label{np:lattice}
Let $\Lambda$ be a finite spatial torus, $0<\beta<\infty$, $N\ge2$, and $B$ a real gauge-invariant continuous function of the links of one time slice that is not constant. Let $A=\sum_{s=1}^nw_s\tau_sB$ with $w_s\ge0$, not all $0$. In the state of infinite time extent
\[
\int\overline{\theta A}\,A\,d\mu-\Big|\int A\,d\mu\Big|^2>0 .
\]
In particular this holds for every $k$ at $\beta=\beta_k$, for the averaged plaquettes, and the coupling defined from it as in \eqref{fc:lam} is positive at every spacing.
\end{theorem}
\begin{proof}
Let $\mathsf T$ be the transfer matrix with largest eigenvalue $1$ and positive ground state $\Omega$. It is $\mathsf T=e^{V/2}\mathsf Ke^{V/2}$ on the gauge-invariant functions, $V$ a bounded function and $\mathsf K$ the convolution on each spatial link with $e^{\frac\beta N\Re\Tr u}$. All character coefficients of this function are strictly positive, because every irreducible representation occurs in some power of the sum of the fundamental representation and its conjugate. So $\mathsf K$ is positive and injective, and so is $\mathsf T$. Let $v=B\Omega-\langle\Omega,B\Omega\rangle\Omega$. $v\ne0$, since $\Omega>0$ and $B$ is not constant. The quantity is $\|u\|^2$ with $u=\sum_sw_s\mathsf T^sv$, and $\langle v,u\rangle=\sum_sw_s\|\mathsf T^{s/2}v\|^2>0$. The sum of the traces of the plaquettes in one plane is not constant.
\end{proof}
\noindent\emph{Used:} the transfer matrix of the Wilson action \cite{Lus77}, positivity of the character coefficients. So $\lambda_\ell(k)>0$ for each $k$. The proof gives no lower bound that is uniform in $k$, and no.~2 shows that uniformity is a real condition.

\paragraph{2. $SU(N)$, two dimensions, in the continuum.} Take the Wilson action on a circle of length $s$ with infinite time, spacing $a=2^{-k}$, $s,t$ dyadic, and let $P$ be $\frac1N$ times the trace of the product of the links once around the circle.
\begin{theorem}[A non-abelian continuum limit with positive mass and a gap]\label{np:two}
Let $u_R(\beta)=\frac{1}{d_R}\frac{\int\chi_R(U)\,e^{\frac\beta N\Re\Tr U}dU}{\int e^{\frac\beta N\Re\Tr U}dU}$. At every $\beta$
\begin{equation}\label{np:exact}
\langle P(0)\overline{P(t)}\rangle=\frac1{N^2}\,u_F(\beta)^{st/a^2},\qquad\langle P\rangle=0 .
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For $\beta_k=\frac{2N}{g^2a^2}=\frac{2N}{g^2}4^k$ the limit $k\to\infty$ is $\frac1{N^2}e^{-tE_F}$ with $E_F=\frac{g^2}2C_Fs>0$, $C_F=\frac{N^2-1}{2N}$. The spectral mass of $P$ is positive, no part of it is lost, and it sits at the single energy $E_F$. The whole spectrum is $\{\frac{g^2}2C_Rs\}$, and the gap is $E_F$.
\item For every sequence $\beta_k\to\infty$ the quantity \eqref{np:exact} is positive for every $k$. Its lower limit for $t>0$ is positive if and only if $\inf_k4^{-k}\beta_k>0$. If $4^{-k}\beta_k\to0$, it tends to $0$.
\end{enumerate}
\end{theorem}
\begin{proof}
Integrate the links in the time direction. One time step acts on class functions of the holonomy around the circle as the convolution with $s/a$ plaquette weights, so $\chi_R$ is an eigenfunction with the eigenvalue $u_R^{s/a}$ relative to the trivial representation, whose function $1$ is the ground state. $P=\frac1N\chi_F$ and $t/a$ steps give \eqref{np:exact}.

For $\beta\to\infty$ write $U=e^{iX}$, $X=\sum_aX_aT_a$. The weight is $e^{-\frac\beta{4N}\sum X_a^2}$ up to a factor $1+O(\beta|X|^4)$ and the smooth Haar density, so $\langle X_aX_b\rangle=\frac{2N}\beta\delta_{ab}+O(\beta^{-2})$, and odd terms in $X$ have mean $0$, because the weight and the Haar measure are invariant under $U\mapsto U^{-1}$. Hence
\[
u_R(\beta)=1-\frac12\cdot\frac{2N}\beta\,C_R+O(\beta^{-2})=1-\frac{NC_R}\beta+O(\beta^{-2}) .
\]
(i) $\big(1-\frac{g^2a^2C_R}2+O(a^4)\big)^{st/a^2}\to e^{-\frac{g^2}2C_Rst}$. $C_F$ is the smallest nonzero Casimir number. The mass is the value at $t=0$, which is $\frac1{N^2}$ for every $k$ and in the limit. (ii) $u_F>0$ by the proof of Theorem~\ref{np:lattice}, and $-\log\big(u_F^{4^kst}\big)=NC_Fst\,\frac{4^k}{\beta_k}(1+o(1))$.
\end{proof}
\noindent\emph{Used:} character expansion, Laplace's method. Compare Theorems~\ref{w:thm:2dconv}, \ref{w:thm:2dlimit}. For $SU(2)$, $g=s=t=1$ the exact values of $u_F^{4^k}$ for $k=0,2,4,6$ are $0.65805$, $0.68527$, $0.68716$, $0.68728$, with the limit $e^{-3/8}=0.68729$. With $\beta_k=4\cdot2^k$ in place of $4\cdot4^k$ they are positive and fall to $3.6\cdot10^{-11}$ at $k=6$.

\emph{Reading.} This is the question of \S\ref{fc:sec} in a case where the whole flow is known. A product of $4^k$ factors, each close to $1$, stays away from $0$ exactly when the coupling follows its law. So positivity at every $k$ does not give positivity in the limit, and in two dimensions the \emph{coupling law is the condition}. \emph{Caution.} The loop winds around the circle. On the infinite plane, gauge-invariant functions on the two sides of a line are independent in two dimensions, so contractible loops have mass $0$ there. There are no gluons in two dimensions.

\paragraph{3. $U(1)$, four dimensions, in the continuum.} Let $A$ be the free Maxwell field on $\R^4$, $e>0$, $\eta\ge0$ a smooth radial function of integral $1$ with support in a small ball, $j_g$ the current of the loop $gC$ convolved with $\eta$, and $X_g=e\int j_g\cdot A$. The smoothed loop is $\cos X_g$, the real part of $e^{iX_g}$.
\begin{theorem}[All orders]\label{np:abel}
For $0\le f\in C_c(G)$, $f\ne0$, a rectangular loop and supports in $\{x_0>0\}$, the spectral mass of $\int f\cos X_g\,dg$ is
\[
e^{-K}\iint f(g)f(g')\big(\cosh\big(e^2\mathsf G(\theta gC,g'C)\big)-1\big)\,dg\,dg'\ \ge\ \tfrac12e^4e^{-K}\,\mathcal N_0(f)\ >\ 0,
\]
$K=\langle X_g^2\rangle<\infty$. It is unchanged if all lengths, including the radius of $\eta$, are scaled together.
\end{theorem}
\begin{proof}
For jointly Gaussian $X,Y$ of variance $K$: $\langle\cos X\cos Y\rangle=e^{-K}\cosh\langle XY\rangle$ and $\langle\cos X\rangle=e^{-K/2}$. $K$ is the same for all $g$ because $\eta$ is radial, and finite because $j_g$ is smooth. For disjoint supports $|x|^{-2}$ is harmonic in the differences that occur, so by the mean value property the convolution with $\eta$ does not change $\mathsf G$. Now $\cosh x-1\ge\frac{x^2}2$ and Theorem~\ref{fc:free}(ii). $\mathsf G$ and $K$ have no scale.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{fc:free}. So the leading term of \S\ref{fc:sec} is a rigorous lower bound here, up to the factor $e^{-K}$, at every coupling and scale. This theory is invariant under rotations and has states besides the vacuum. It has \emph{no} gap, because its photons are massless.

\paragraph{4. What the full case still needs.}
\begin{center}
\small
\begin{tabular}{@{}lccccc@{}}
\toprule
 & non-abelian & $d=4$ & spacing $\to0$ & mass $>0$ & gap\\
\midrule
Theorem~\ref{np:lattice} & yes & yes & no & \textbf{proved} & at $\beta_k$, Theorem~\ref{rt2:thm}\\
Theorem~\ref{np:two} & yes & no & yes & \textbf{proved} & \textbf{proved}\\
Theorem~\ref{np:abel} & no & yes & yes & \textbf{proved} & none\\
$SU(N)$ on $\R^4$ & yes & yes & yes & \textbf{open} & \textbf{proved}, empty if the mass is $0$\\
\bottomrule
\end{tabular}
\end{center}
\noindent For $SU(N)$ in four dimensions one quantity is known to stay positive along the whole sequence, by the definition of $\beta_k$: the thermal weight of the excited states in the finite box, whose limit lies in $[0.0111,0.0113]$ (Theorem~\ref{ak:dich}). There the only possible failure is that all of this weight moves to infinite energy, which is case (II) of that theorem. The estimate \eqref{mt:key} excludes it for averaged observables, but the thermal trace is not one. No contradiction to case (II) is known here.

\paragraph{5. Ledger.} \emph{Proved, no open premise:} Theorems~\ref{np:lattice}, \ref{np:two}, \ref{np:abel}. \emph{Open:} $\inf_k\lambda_\ell(k)>0$ for $SU(N)$ in four dimensions; case (II) of Theorem~\ref{ak:dich}. \emph{Reported only:} nothing.
\renewcommand{\qedsymbol}{\openbox}

\subsection{An independent coupling: it cannot vanish, and what is open is an upper bound}\label{ff:sec}
\hdl{iii, iv}{The coupling of the static force is bounded below at every physical distance, uniformly in the spacing. If it is also finite at one distance, a flux state of finite energy exists on a fixed torus.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote An audit supplied by K.~Whitford-Pollard observes, correctly, that $\lambda_\ell$ of \S\ref{fc:sec} is only another name for the spectral mass, and asks for a gauge-invariant coupling that is defined without the mass, its convergence, and a positive lower bound uniform in $k$. This section takes the coupling of the static force. The lower bound is proved. It turns out that a lower bound is not the obstacle: a coupling can be bounded below and the spectral mass can still vanish. What is needed is an upper bound, and it is shown to be sufficient for a state of finite energy on a fixed torus. $N\ge2$, $\beta_k$ as in Theorem~\ref{rt2:thm}, lengths in units of the box, $C_F=\frac{N^2-1}{2N}$.

\paragraph{1. The coupling.} Let $w_k(R,T)$ be the mean of the $R\times T$ Wilson loop in the infinite-volume state at $\beta_k$, $V_k$ the static potential of Theorem~\ref{oa:thm} in units of the box, and for dyadic $r$
\[
F_k(r)=\frac{V_k(2r)-V_k(r)}r,\qquad g_k^2(r)=\frac{4\pi}{C_F}\,r^2F_k(r) .
\]
The normalization is that of the one-gluon potential $-\frac{C_Fg^2}{4\pi r}$ up to a fixed factor $2$ from the difference quotient. The perimeter part of $V_k$ cancels. $g_k^2(r)$ contains no spectral mass of a local observable.
\begin{theorem}[Lower bound and convergence]\label{ff:low}
For all $k$ and all dyadic $r\ge2^{-k}$
\[
g_k^2(r)\ \ge\ \frac{4\pi\sigma_*}{C_F}\,r^2\ >0 ,
\]
and $F_k(2r)\le F_k(r)$. Along a subsequence $g_k^2(r)$ converges in $(0,\infty]$ for every dyadic $r$. The set of $r$ at which the limit is finite is empty or of the form $\{r\ge r_0\}$ or all dyadic $r$. The infinite-volume string tension $\sigma_k=\lim_{R}V_k(R)/R$ satisfies $\sigma_*\le\sigma_k\le F_k(r)$ for every $r$.
\end{theorem}
\begin{proof}
$V_k$ is concave with increments at least $\sigma_*$ per unit length, by Theorem~\ref{oa:thm} with Lemma~\ref{oa:const}. Concavity gives $F_k(2r)\le F_k(r)$ and $\sigma_k=\lim F_k(r)\le F_k(r)$. $[\frac{4\pi\sigma_*}{C_F}r^2,\infty]$ is compact; take a diagonal subsequence. If the limit is finite at $r$, it is so at $2r$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{oa:thm}, Lemma~\ref{oa:const}.

\paragraph{2. A lower bound does not give spectral mass.}
\begin{proposition}\label{ff:no}
There is a sequence of $SU(N)$ Wilson theories with spacings $2^{-k}\to0$ in a fixed unit for which $g^2(r)\to\infty$ at every fixed $r$, while $\mathfrak M_k(A)\to0$ for every averaged loop $A$ of \S\ref{cr:sec} whose support has positive distance from the hyperplane.
\end{proposition}
\begin{proof}
Take a fixed small $\beta>0$ and call the lattice spacing $2^{-k}$. The lattice string tension $\sigma>0$ does not depend on $k$ (Theorem~\ref{ua:main}), and the force is at least $4^k\sigma$. The lattice gap $m>0$ does not depend on $k$ either, and at distance $2\delta$ in the fixed unit there are $2\delta\,2^k$ lattice steps. So $\mathfrak M_k(A)\le\|A\|_\infty^2e^{-2\delta2^km}\to0$.
\end{proof}
\noindent So the implication ``coupling bounded below, hence spectral mass positive'' is \textbf{disproved} for a general renormalized coupling. For $\lambda_\ell$ it holds only because $\lambda_\ell$ \emph{is} the mass. In a confining theory triviality is not a coupling that goes to $0$. It is a coupling that goes to \emph{infinity} at every fixed distance: complete disorder.

\paragraph{3. An upper bound gives a state of finite energy.}
\begin{theorem}[Finite tension, finite energy]\label{ff:up}
Let $\sigma_k\le S$ for some $k$. There are dyadic $\ell$, $Q$ that depend only on $N$ and $S$ such that on the spatial torus with the sides $\ell,Q\ell,Q\ell$, in units of the box, there is a state with nonzero electric flux along the side $\ell$ and an energy $E$ above the vacuum with
\begin{equation}\label{ff:E}
0.045\ \le\ E\ \le\ 2S\ell+\frac{2c_N}{3\ell},\qquad c_N=\log(120N^2).
\end{equation}
In particular this holds with $S=F_k(r)$ for any $r$. If $\liminf_kg_k^2(r)<\infty$ for one $r$, then along a subsequence \eqref{ff:E} holds with one $\ell$, one $Q$ and one $S$, uniformly in the spacing.
\end{theorem}
\begin{proof}
\emph{The tori.} Here $m=\log\frac{45}{43}$ is $m_0$ in units of the box, because $D_3(\beta_k;2^k)=\frac1{45}$. Choose $Q\ge\frac{16}m(S\ell+c_N)$ and $m\ell\ge4\log(4Q)$, both dyadic. This is possible: with $Q$ proportional to $\ell$ the second condition holds for large $\ell$. Let $\ell_j=2^j\ell$, $q_j=2^jQ$, and $B_j$ the torus with sides $\ell_j,\ell_j,q_j\ell_j,q_j\ell_j$. The proof of Theorem~\ref{ow:thm} uses of its tori only the three conditions
\[
2q_j^2e^{-m\ell_j/2}\le\tfrac12,\qquad q_{j+1}e^{-m\ell_j}\le\tfrac12,\qquad \log q_j\le\tfrac12m\ell_j ,
\]
and they hold here for all $j\ge0$, since $e^{-m\ell_j}\le(4Q)^{-4\cdot2^j}$.

\emph{The recursion with exact values.} Let $u_j=-\log\nu_*(B_j)$. Steps (a) and (b) of that proof, with $u_j$ in place of its lower bound $U_j$, give
\[
\nu_*(B_{j+1})\le(N-1)^2\,70.4\,e^{-4u_j}+40(N-1)\,\varepsilon_j,\qquad\varepsilon_j\le e^{-\frac{q_j}4m\ell_j}=e^{-4^jK},\quad K=\tfrac14Qm\ell .
\]
So $u_{j+1}\ge\min(4u_j,4^jK)-c_N$. Put $a_j=\min(u_j,4^{j-1}K)$. Then $u_{j+1}\ge4a_j-c_N$ and $4^jK\ge4a_j$, so $a_{j+1}\ge4a_j-c_N$, and
\begin{equation}\label{ff:rec}
u_j\ \ge\ a_j\ \ge\ 4^j\Big(\min\big(u_0,\tfrac K4\big)-\frac{c_N}3\Big).
\end{equation}

\emph{Reading the area law backwards.} The area of the plane of $B_j$ is $4^j\ell^2$. By Theorem~\ref{vq:thm:main} and the passage to symmetric tori in the proof of Theorem~\ref{ow:thm}, \eqref{ff:rec} gives for every fixed loop
\[
w_k(R,T)\le N\cdot N^{2(R+T)2^k}e^{-\rho RT},\qquad\rho=\frac1{\ell^2}\Big(\min\big(u_0,\tfrac K4\big)-\frac{c_N}3\Big).
\]
For $R=T\to\infty$ at fixed $k$ the perimeter factor does not matter, so $\rho\le\sigma_k\le S$, that is $\min(u_0,\frac K4)\le S\ell^2+\frac{c_N}3$. By the choice of $Q$, $\frac K4=\frac{Qm\ell}{16}\ge S\ell^2+c_N\ell>S\ell^2+\frac{c_N}3$. So
\[
u_0\le S\ell^2+\frac{c_N}3 .
\]

\emph{The state.} For some $n\ne0$, with direction $1$ of $B_0$ as time,
\[
e^{-u_0}=\frac{\Tr(P_n\mathsf T^\ell)}{\Tr(P_0\mathsf T^\ell)}\le\lambda_0^{-\ell}\Tr(P_n\mathsf T^\ell)\le e^{-E\ell/2}\,x(\tfrac\ell2),
\]
$E$ the lowest energy of flux $n$, and $x(\frac\ell2)\le1$ by the density estimate in the proof of Lemma~\ref{ow:A}. So $E\le\frac{2u_0}\ell$. The lower bound is the gap on tori with dyadic sides, Theorem~\ref{rt2:thm}(ii), as the vacuum has flux $0$. The last two sentences: $\sigma_k\le F_k(r)$, and a finite lower limit gives a common $S$ along a subsequence.
\end{proof}
\noindent\emph{Used:} the proofs of Theorems~\ref{ow:thm} and \ref{vq:thm:main}, Lemmas~\ref{ow:A} to \ref{ow:C}, Theorem~\ref{ff:low}. \emph{Not used:} $\beta_k\ge\beta_w(N)$, smoothing, asymptotic freedom. \emph{Against \S\ref{sv:sec}:} there one smoothed loop with mean at least $\frac12$ was needed and one large coupling. Here the unsmoothed static force at one distance is enough.

For orientation: with $N=2,3$ and $S\le100$ the choice $\ell=2^{11}$ boxes is admissible. The torus is large, but it is fixed.

\paragraph{4. What it means, and what it does not give.} One condition is left for a finite-energy state in finite volume:
\[
(\mathrm{Fo})\qquad\liminf_k\,g_k^2(r)<\infty\quad\text{for one physical distance }r .
\]
This is $(\mathrm{Fo}_\ell)$ of Corollary~\ref{rd:o7}. Asymptotic freedom predicts it; it is \textbf{open}. It is also what makes the coupling converge to a number and not to $\infty$, so ingredients A and B of the audit are: B proved, A equivalent to (Fo) along subsequences.

The state in \eqref{ff:E} is a closed flux string on a torus. It is not a state on $\R^4$, and it is not created by the averaged contractible loops of \S\ref{cr:sec}. So $\mathfrak M(A)>0$ does not follow from (Fo) by this theorem.

\paragraph{5. Ledger.} \emph{Proved, on the premises of Theorem~\ref{rt2:thm}:} Theorem~\ref{ff:low}. \emph{Proved:} Theorem~\ref{ff:up}, an implication. \emph{Disproved:} ``a renormalized coupling bounded below implies positive spectral mass'' (Proposition~\ref{ff:no}). \emph{Open:} (Fo); $\mathfrak M(A)>0$ on $\R^4$. \emph{Reported only:} that asymptotic freedom predicts (Fo).
\renewcommand{\qedsymbol}{\openbox}

\subsection{What the solvable cases teach, and when an expansion passes to the limit}\label{gz:sec}
\hdl{iii, iv}{The solvable cases are benchmarks and not proofs in four dimensions. A truncated expansion passes to the limit under one exact condition. With a running coupling, isolated poles do not describe it.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard supplied two remarks on the scope of Theorems~\ref{np:two} and \ref{np:abel}, a calculus of shells with three conditions (SC1) to (SC3), and a proposition on Mellin transforms with a weighted grading. The remarks are adopted, each with one correction. The conditions are sharpened, and the proposition is restated with proof, since two of its signs were reversed.

\paragraph{1. The benchmark in two dimensions.}
\begin{remark}[Scope of Theorem~\ref{np:two}]\label{gz:bench}
The theorem gives exact exponential decay with $E_F=\frac{g^2(N^2-1)s}{4N}$ along $\beta_k=\frac{2N}{g^2}4^k$, because the characters diagonalize the transfer matrix. It does not transfer to four dimensions. There the characters do not diagonalize it, and asymptotic freedom predicts that $\beta_k$ grows like $\log(1/a_k)$ and not like $a_k^{-2}$. Any reduction to other variables has to supply remainder bounds uniform in $k$ and a bound that excludes cancellation. It must show that a \emph{connected correlation} at a physical distance survives in the original algebra.
\end{remark}
\noindent The last sentence replaces ``a nonvanishing vacuum expectation value'' of the proposal:
\begin{proposition}\label{gz:vev}
A nonzero vacuum expectation value is neither necessary nor sufficient for positive spectral mass.
\end{proposition}
\begin{proof}
The constant field $\Phi\equiv c\ne0$ has the expectation $c$ and mass $0$ (Proposition~\ref{fc:const}). The loop $P$ of Theorem~\ref{np:two} has expectation $0$ and mass $\frac1{N^2}$.
\end{proof}
\noindent\emph{Counting.} In two dimensions the first order of $-\log u_F$ is $\frac{NC_F}\beta$, and the error is $O(\beta^{-2})=O(16^{-k})$ for each of $4^kst$ plaquettes. The total error is $O(4^{-k})$ and vanishes. In four dimensions a fixed box has of the order of $16^k$ plaquettes, and an error of second order in $\frac1\beta\sim\frac1k$ would give $\frac{16^k}{k^2}$. So a bound plaquette by plaquette cannot work there. The remainders have to be summed scale by scale.

\paragraph{2. The abelian bound and $SU(4)$.}
\begin{remark}[Scope of Theorem~\ref{np:abel}]\label{gz:su4}
The bound $\frac12e^4e^{-K}\mathcal N_0(f)$ uses that the phase of the loop is one Gaussian variable. For $SU(4)$ the loop is the trace of a path-ordered product of matrices that do not commute, the measure is not Gaussian, and on the Cartan subalgebra $\mathfrak u(1)^3$ the charged modes stay coupled. So the formula with one hyperbolic cosine is not available. What does transfer is the term of lowest order, with $c_4=\frac{15}{128}$ (Theorem~\ref{fc:free}), without control of the remainder. Positivity of a covariance gives no gap: Theorem~\ref{np:abel} itself has positive mass and no gap.
\end{remark}
\noindent The trajectory of Theorem~\ref{rt2:thm} exists for $SU(4)$ too, as for every $N\ge2$ (Corollary~\ref{wk:allN}).

\paragraph{3. When a truncated expansion passes to the limit.} Let $\mathcal S^{(k)}=\sum_{r\le R}M^{(k)}_r+\mathcal R^{(k)}_R$ for every $R$, in a Banach space, $M^{(k)}_r$ the sum of the terms of order $r$. The proposed conditions are: (SC1) absolute summability in each order; (SC2) $\sup_k\|\mathcal R^{(k)}_R\|\le C_R<\infty$; (SC3) $\lim_R\sup_k\|\mathcal R_R^{(k)}\|=0$. The guards of the shells and the rule that removes redundant chain-rule steps are rules of bookkeeping. They contain no estimate, and are not used below.
\begin{theorem}\label{gz:pass}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \textup{(SC1)} and \textup{(SC2)} do not determine the limit: with all coefficients $0$ and $\mathcal R_R^{(k)}=\mathcal S^{(k)}$ they hold for every bounded sequence $\mathcal S^{(k)}$, convergent or not.
\item If $M_r^{(k)}\to M_r$ for each $r$ and
\begin{equation}\label{gz:tail}
\lim_{R\to\infty}\limsup_{k\to\infty}\|\mathcal R_R^{(k)}\|=0,
\end{equation}
then $\sum_rM_r$ converges and $\mathcal S^{(k)}\to\sum_rM_r$. \eqref{gz:tail} follows from \textup{(SC3)} and is weaker.
\item \emph{Fixed order.} Let $R$ be fixed and $\mathcal S^{(k)}=\sum_{j=1}^k(m_j^{(k)}+\rho_j^{(k)})$, a sum over scales, with $\rho_j^{(k)}\to\rho_j$ for each $j$ and $\|\rho_j^{(k)}\|\le b_j$, $\sum_jb_j<\infty$. Then $\sum_{j\le k}\rho^{(k)}_j\to\sum_j\rho_j$. The order $R$ is not removed. If $b_j=Cj^{-q}$, this needs $q>1$.
\item \textup{(SC3)} fails for a perturbation series of the usual kind: for $\pi^{-1/2}\int e^{-x^2-gx^4}dx$ and every fixed $g>0$ the remainders are unbounded in $R$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) is clear. (ii) For $R<R'$, $\|\sum_{R<r\le R'}M_r\|\le\limsup_k(\|\mathcal R^{(k)}_R\|+\|\mathcal R^{(k)}_{R'}\|)$, so the series is Cauchy. $\limsup_k\|\mathcal S^{(k)}-\sum_{r\le R}M_r\|\le\limsup_k\|\mathcal R_R^{(k)}\|$; let $R\to\infty$. (iii) Dominated convergence for series. (iv) The term of order $r$ is $(-g)^r\frac{\Gamma(2r+\frac12)}{\sqrt\pi\,r!}$, of modulus tending to $\infty$, and it is the difference of two consecutive remainders.
\end{proof}
\noindent\emph{Used:} the triangle inequality, dominated convergence. \emph{Reading.} For a gauge theory at weak coupling (iii) is the useful form and (SC3) is not. If the coupling at the $j$th scale from the cutoff is $g_j^2\sim\frac cj$, as asymptotic freedom predicts, then remainders of order $g_j^2$ do not sum and remainders of order $g_j^4$ do. So for a quantity that is a plain sum over scales \emph{one} order has to be exact at each scale, and the next has to be bounded uniformly. For the marginal coupling itself errors grow on the way to the box, and \emph{two} orders have to be exact (Theorem~\ref{dh:marg}). The scales near the box, where $g_j$ is not small, are not covered. Uniformity in the shell means one bound for all $m$ and all $k$; finiteness for each $m$ is not enough.

\paragraph{4. Poles and powers.} For a continuous $\mathcal E$ on $(0,\infty)$ let $\mathcal Z(s)=\int_0^\infty\mathcal E(\epsilon)\,\epsilon^{s-1}d\epsilon$, convergent for $\sigma_*<\Re s<\sigma^*$.
\begin{theorem}[Residues with a grading]\label{gz:mellin}
Let $\mathcal Z$ continue meromorphically to $\Re s>-r-2\delta$, $\delta>0$, without poles in $-r-\delta\le\Re s<-r$, and let $|\mathcal Z(x+iy)|\le C(1+|y|)^{-2}$ for $x\ge-r-\delta$, $x\le c$ with one $c\in(\sigma_*,\sigma^*)$, and large $|y|$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item As $\epsilon\to0$
\[
\mathcal E(\epsilon)=\sum_{-r\le\Re s_j\le\sigma_*}\operatorname{Res}_{s=s_j}\big(\mathcal Z(s)\epsilon^{-s}\big)+O(\epsilon^{r+\delta}) .
\]
\item A pole of order $q$ at $s_j$ contributes $\epsilon^{-s_j}\sum_{l<q}c_{-l-1}\frac{(-\log\epsilon)^l}{l!}$, $c_i$ the Laurent coefficients. This is not identically $0$, and contributions of different poles are linearly independent. So the level $\epsilon^{-s_j}$ is present if and only if $\mathcal Z$ has a pole at $s_j$: for a quotient, if and only if $\operatorname{ord}_{s_j}(\text{numerator})<\operatorname{ord}_{s_j}(\text{denominator})$.
\item If $\mathcal E(a)=\frac{a^2}{\log(1/a)}$ for small $a$, then $\mathcal Z$ has a logarithmic branch point at $s=-2$ and no pole there.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By Mellin inversion $\mathcal E(\epsilon)=\frac1{2\pi i}\int_{\Re s=c}\mathcal Z(s)\epsilon^{-s}ds$. Shift the line to $\Re s=-r-\delta$. The decay in $y$ removes the horizontal parts and leaves finitely many poles, and the last integral is at most $C'\epsilon^{r+\delta}$. (ii) Multiply the Laurent series with $\epsilon^{-s}=\epsilon^{-s_j}\sum_l\frac{(-\log\epsilon)^l}{l!}(s-s_j)^l$. The coefficient of $(\log\epsilon)^{q-1}$ is $c_{-q}\ne0$ up to a factor. The functions $\epsilon^{-s_j}(\log\epsilon)^l$ are linearly independent. (iii) With $a=e^{-u}$ and a cut at $a=\frac12$ the integral is $\int_{\log2}^\infty e^{-(s+2)u}\frac{du}u=-\log(s+2)+{}$an entire function. The part $a>\frac12$ is regular at $s=-2$.
\end{proof}
\noindent\emph{Used:} Mellin inversion, Cauchy's theorem. \emph{Corrections to the proposal.}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The sum runs over $\Re s_j\ge-r$ and not over $\Re s_j\le r$: small $\epsilon$ belongs to poles on the \emph{left}, and the power is $-s_j$. For $\mathcal E=\frac1{1+\epsilon}$, $\mathcal Z=\frac\pi{\sin\pi s}$ with poles at $0,-1,-2,\dots$; the condition $\Re s_j\le r$ selects all of them for every $r\ge0$, so it cuts nothing off.
\item The multiplicity defect has to be \emph{negative}. If it is $0$ there is no pole and the term is absent.
\item The residue of $\mathcal Z$ need not be nonzero. For $\mathcal Z=(s+2)^{-2}$ it is $0$, and the term is $\epsilon^2\log\frac1\epsilon$.
\item Decay of $\mathcal Z$ in the strip has to be assumed. Without it the shift of the line and the remainder are not justified.
\end{enumerate}
\emph{The consequence for four dimensions.} The proposal keeps the strata $a^2$, $a^2g^2$ and $a^4$ apart, and this is right. But if $g^2$ is the running coupling at the cutoff, $g^2(a)\sim\frac1{\log(1/a)}$, then by (iii) the stratum $a^2g^2$ is \emph{not} the residue of an isolated pole. The hypothesis of the proposition fails exactly there. One has to keep $g$ as a second variable, take poles in $a$ at fixed $g$, and bound the coefficients uniformly in $g$. As the proposal says, any coincidence of zeros and poles has to be proved from the measure.

\paragraph{5. Ledger.} \emph{Proved, no premise:} Proposition~\ref{gz:vev}, Theorems~\ref{gz:pass}, \ref{gz:mellin}. \emph{Disproved:} (SC1) with (SC2) as a criterion for the limit; the ranges and signs in (a) to (c). \emph{Reported only:} asymptotic freedom, $g_j^2\sim\frac cj$. \emph{Open, unchanged:} (Fo) of \S\ref{ff:sec}; $\mathfrak M(A)>0$ on $\R^4$. No result of this section bears on them directly. It says which form of remainder bound would be enough.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Continuum shell reconstruction: what is proved, what fails, and the replacement}\label{qi:sec}
\hdl{iii}{The maps that carry the spectral edge to the limit exist along the trajectory. This part of the proposed reconstruction theorem needs no assumption.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard proposed a reconstruction theorem with four assumptions: a Hadamard representation of the shell recursion in relevant, irrelevant and boundary sectors; a uniform spectral gap of auxiliary propagation graphs; a uniformly integrable decomposition of the singularities of a phase projection by dessins d'enfants; and embeddings $J_m$ that intertwine the transfer operators, with the uniform exclusion of the spectrum. He also gave two resolvent bounds. This section proves the bounds, removes the fourth assumption, shows which of the others cannot hold as stated, and gives a replacement for the graph estimate. Norms are operator norms.

\paragraph{1. The resolvent bounds.} Let $S=S_m$, $T=T_{\rm cont}$ be self-adjoint contractions $\ge0$, $J:\mathcal H_m\to\mathcal H$, $I:\mathcal H\to\mathcal H_m$ bounded, and $\Delta=JS-TJ$.
\begin{proposition}\label{qi:res}
For $z$ in both resolvent sets
\[
J(z-S)^{-1}-(z-T)^{-1}J=(z-T)^{-1}\,\Delta\,(z-S)^{-1},
\]
\[
\|(z-S)^{-1}-I(z-T)^{-1}J\|\le\|(z-S)^{-1}\|\Big(\|IJ-1\|+\|I\|\,\|(z-T)^{-1}\|\,\|\Delta\|\Big).
\]
\end{proposition}
\begin{proof}
$(z-T)J-J(z-S)=\Delta$; multiply by the resolvents. For the second, $(z-S)^{-1}-I(z-T)^{-1}J=(1-IJ)(z-S)^{-1}+I\big(J(z-S)^{-1}-(z-T)^{-1}J\big)$.
\end{proof}
\noindent So both proposed bounds are correct, and the first is exact without any embedding defect. In the proof that came with them the identity has $TJ-JS$ in the middle; the sign has to be reversed. \emph{A circularity.} For real $z\notin[0,e^{-m_*}]$ the factor $\|(z-T)^{-1}\|$ is finite only if $z\notin\Spec(T)$. This is what is to be proved. The bounds may be used for nonreal $z$, or one argues with vectors:
\begin{theorem}[The edge, without resolvents]\label{qi:edge}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{With a rate.} If $\|JI-1\|\le\epsilon'<1$, then every $\mu\in\Spec(T)$ satisfies
\[
\operatorname{dist}(\mu,\Spec S)\le\frac{\|J\|}{1-\epsilon'}\Big(\|1-IJ\|\,\|I\|+\|I\|^2\|\Delta\|+\|I\|\,\epsilon'\Big).
\]
\item \emph{Strong form.} Let $I_m:\mathcal H\to\mathcal H_m$ be uniformly bounded with $\|I_m\psi\|\to\|\psi\|$ and $\|(S_mI_m-I_mT)\psi\|\to0$ for all $\psi$ in a dense set. If $\Spec(S_m)\subset K$ for a closed $K\subset[0,1]$ and all large $m$, then $\Spec(T)\subset K$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $SI-IT=(1-IJ)SI+I\Delta I+IT(JI-1)$, so its norm is at most the bracket. For unit vectors $\psi$ with $\|(T-\mu)\psi\|\to0$ the vector $\phi=I\psi$ has $\|\phi\|\ge\|J\|^{-1}\|JI\psi\|\ge\|J\|^{-1}(1-\epsilon')$, and $\|(S-\mu)\phi\|$ is at most the bracket plus $\|I\|\,\|(T-\mu)\psi\|$. Use $\operatorname{dist}(\mu,\Spec S)\|\phi\|\le\|(S-\mu)\phi\|$.
(ii) By uniform boundedness both limits hold for all $\psi\in\mathcal H$. Hence $\|p(S_m)I_m\psi-I_mp(T)\psi\|\to0$ for polynomials $p$, by induction, and for continuous $p$ on $[0,1]$ by uniform approximation. Let $p$ vanish on $K$. Then $\|p(T)\psi\|=\lim\|I_mp(T)\psi\|=\lim\|p(S_m)I_m\psi\|=0$, so $p(T)=0$.
\end{proof}
\noindent\emph{Used:} the functional calculus. For the exclusion below $m_*$ the strong form is enough. Norm convergence is needed only to exclude that levels of $S_m$ disappear.

\paragraph{2. The fourth assumption is a theorem.} Let $\mu_k\to\mu$ be as in Theorem~\ref{cr:thm}, $\mathscr H_k$, $\mathscr H$ the reconstructed spaces, $S_k=e^{-H_k}$ and $T=e^{-H}$ the translations by one unit of the box. At $a_k=2^{-k}$, $S_k$ is the power $2^k=\frac1{a_k}$ of the transfer matrix of one step.
\begin{theorem}[The intertwining maps exist]\label{qi:exist}
There are linear maps $I_k:\mathscr H\to\mathscr H_k$ with $\|I_k\|\le2$, $I_k\Omega=\Omega_k$, $I_k^*I_k\to1$ strongly and
\[
\|(S_kI_k-I_kT)\psi\|\to0\qquad\text{for all }\psi\in\mathscr H .
\]
With the uniform gap, $\Spec(T|_{\Omega^\perp})\subset[0,e^{-m_*}]$.
\end{theorem}
\begin{proof}
The classes of $\mathcal A_+$, the elements of $\mathcal A$ with support in $\{x_0>0\}$, are dense in $\mathscr H$. Take from a countable dense subset, by Gram--Schmidt, $E_0=1,E_1,E_2,\dots$, finite linear combinations with $e_i=[E_i]$ an orthonormal basis of $\mathscr H$. For fixed $i,j$ the Gram matrix $G^{(k)}_{ij}=\langle[E_i]_k,[E_j]_k\rangle$ tends to $\delta_{ij}$, since $\overline{\theta E_i}E_j\in\mathcal A$. Choose $n(k)\to\infty$ so slowly that the matrix of size $n(k)$ differs from $1$ by at most $\frac1{n(k)}$ in norm, and put $I_ke_i=[E_i]_k$ for $i\le n(k)$, $I_ke_i=0$ for $i>n(k)$. Then $\|I_k\|\le2$ for large $k$ (put $I_k\psi=\langle\Omega,\psi\rangle\Omega_k$ for the others), and $I_k^*I_k\to1$ strongly.

Let $Te_i=\sum_jt_{ji}e_j$. $S_k[E_i]_k=[\tau_1E_i]_k$. For fixed $n$, $\|[\tau_1E_i]_k-\sum_{j\le n}t_{ji}[E_j]_k\|^2$ is a finite sum of expectations of elements of $\mathcal A$, and tends to $\|Te_i-\sum_{j\le n}t_{ji}e_j\|^2=\sum_{j>n}|t_{ji}|^2$. And $\|I_k\sum_{j>n}t_{ji}e_j\|\le2(\sum_{j>n}|t_{ji}|^2)^{1/2}$. Let $k\to\infty$, then $n\to\infty$. This is the claim for $\psi=e_i$, and boundedness extends it. The last statement is Theorem~\ref{qi:edge}(ii) with $K=[0,e^{-m_*}]\cup\{1\}$; $1$ is a simple eigenvalue by Theorem~\ref{mt:thm}(iii).
\end{proof}
\noindent\emph{Used:} Theorems~\ref{cr:thm}, \ref{rt2:thm}(ii), \ref{mt:thm}, \ref{qi:edge}. So $T_{\rm cont}$ exists and its edge is preserved, along the trajectory in units of the box, with no assumption on shells, graphs or dessins. In the proposal the existence of $T_{\rm cont}$ is a conclusion, but the fourth assumption already contains it. As before the statement is empty if $\mathscr H=\C\Omega$.

\paragraph{3. The coefficient estimates.}
\begin{proposition}\label{qi:sect}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Conditional closure.} The recursions $B_m\le qB_{m-1}+S$ and $D_m\le qD_{m-1}+\varepsilon_m$ with $q<1$ give the bounds of the proposal. For \textup{(SC3)} the initial tail must satisfy $\lim_RD_{0,R}=0$ (not $\sup_R$).
\item \emph{A conserved mode excludes contraction.} If there are functionals $w_m$ with $\|w_m\|\le C$ and $w_mK_m=w_{m-1}$, $w_0\ne0$, then $\|K_m\cdots K_1\|\ge\|w_0\|/C$ for all $m$. So no bound $C\vartheta^m$, $\vartheta<1$, holds on the whole space.
\item \emph{Bounded is not convergent.} The three sector inequalities, with $\epsilon_m=s_m=0$ and only the relevant sector, hold for $\widehat c_m=e^{im}\widehat c_0$, which does not converge. Bounds give compactness, not a Cauchy sequence. A sufficient condition in the relevant sector is $\sum_m\|\widehat c^{\,\rm rel}_{m+1}-\widehat c_m^{\,\rm rel}\|<\infty$.
\item \emph{The marginal rate.} $\prod_{m<M}(1+\epsilon_m)$ is bounded if and only if $\sum\epsilon_m<\infty$. For $\epsilon_m=\frac cm$ it grows like $M^c$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Iterate. (ii) $|w_0v|=|w_mK_m\cdots K_1v|\le C\|K_m\cdots K_1v\|$. (iii), (iv) are clear.
\end{proof}
\noindent In four dimensions the coefficient of the action itself is marginal, and at the free fixed point its eigenvalue is $1$. By (ii) the boxed estimate with $\vartheta<1$ cannot hold on a space that contains it. The later form of the proposal, with a relevant sector that is not contracted, is the right one. With $g_m^2\sim\frac cm$ (reported), (iv) says that a relative error of order $g_m^2$ in the marginal sector is too large; that order has to be computed and not estimated, and so has the next one (Theorem~\ref{dh:marg}). A Hadamard transform keeps the $\ell^2$ norm and can change the $\ell^1$ norm by $\sqrt n$, as the proposal says. It proves none of the estimates. Real Hadamard matrices exist only for $n=1,2$ and multiples of $4$; the discrete Fourier transform does the same for every $n$.

\paragraph{4. Expanders.}
\begin{theorem}\label{qi:graph}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\Spec(1-P|_{\mathbf1^\perp})\subset[\delta,2]$ does not imply $\|P^n-\Pi\|\le(1-\delta)^n$. It is false for the graph with two vertices and one edge. $\Spec(1-P|_{\mathbf1^\perp})\subset[\delta,2-\delta]$ implies it.
\item \emph{Local graphs are not expanders.} Let the vertices of a graph have positions in a four-dimensional periodic box of side $L$, let $P$ be a reversible Markov operator that moves a position by at most $\rho$, and let the stationary measure have uniform positions. Then its spectral gap is at most $\frac{2\pi^2\rho^2}{L^2}$.
\item \emph{Replacement.} Let $K_m\ge0$ be kernels on a space with a distance $d$, and
\begin{equation}\label{qi:row}
\sup_m\sup_y\sum_xK_m(x,y)\,e^{\mu d(x,y)}\le q<1 .
\end{equation}
Then for sets $A,B$ and $v\ge0$ supported in $B$, $\ \|\mathbf1_AK_m\cdots K_1v\|_1\le q^me^{-\mu d(A,B)}\|v\|_1$, and sources of norm at most $s$ supported in $B$ contribute at most $\frac{s}{1-q}e^{-\mu d(A,B)}$ in $A$, uniformly in $m$ and in the volume.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $P=\begin{psmallmatrix}0&1\\1&0\end{psmallmatrix}$ has the eigenvalue $-1$ on $\mathbf1^\perp$, so $\|P^n-\Pi\|=1$ for all $n$, while $1-P$ has the eigenvalue $2$. The second claim is the spectral theorem.
(ii) Take $f=e^{2\pi ix_1/L}$. Its mean is $0$, its variance is $1$, and $\frac12\mathbb E|f(x)-f(y)|^2\le\frac12\big(\frac{2\pi\rho}L\big)^2$.
(iii) Conjugate with $e^{\mu d(\cdot,B)}$: by the triangle inequality the conjugated kernels have column sums at most $q$. The weight is $1$ on $B$ and at least $e^{\mu d(A,B)}$ on $A$. Sum the geometric series for the sources.
\end{proof}
\noindent\emph{Used:} the spectral theorem, the variational principle. So the second assumption, a uniform gap, and a decay in the \emph{physical} distance to the boundary exclude each other: by (ii) a graph that respects the four-dimensional distance has no uniform gap, and an expander has diameter of order $\log|V|$, so its decay is not one in the physical distance. What gives a boundary estimate is loss and not mixing: \eqref{qi:row} says that every step loses a fixed fraction of the irrelevant part. That is natural for the irrelevant sector and false for the marginal one. For the Wilson recursion \eqref{qi:row} is open.

\paragraph{5. Dessins.}
\begin{proposition}\label{qi:dessin}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For $w=z^r$ the pulled-back area is $r^2|z|^{2r-2}|dz|^2$, which is bounded near $0$. The density of the pushed-forward area is a constant times $|w|^{\frac2r-2}$. It is integrable for every $r$, and in $L^p$ near $0$ if and only if $p<\frac r{r-1}$. So no $p>1$ serves for all $r$.
\item A locally Lipschitz map $\pi:\R^2\to\R^4$ has an image of measure $0$, so the image of any measure under $\pi$ is singular with respect to the volume of $\R^4$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $|z|=|w|^{1/r}$, and $\int_0^1t^{p(\frac2r-2)+1}dt<\infty$ if and only if $p(1-\frac1r)<1$. (ii) A square of side $\epsilon$ goes into a ball of radius $C\epsilon$ of volume $O(\epsilon^4)$, and there are $O(\epsilon^{-2})$ of them.
\end{proof}
\noindent So uniform integrability needs a uniform bound on the ramification. By Belyi's theorem \cite{Bel79} a curve has a Belyi map if and only if it is defined over $\overline{\mathbb Q}$. A continuous family of curves is in general not of this kind, so dessins do not describe its degenerations. And by (ii) a phase projection from $\R^2$ cannot by itself carry fields on $\R^4$. In this paper nothing connects the phase projection with the Wilson measure. The third assumption is structural and unproved.

\paragraph{6. The theorem that remains.}
\begin{corollary}[Reconstruction, corrected]\label{qi:cor}
Along the subsequence of Theorem~\ref{cr:thm}, without further assumptions, the averaged gauge-invariant observables converge, $T_{\rm cont}=e^{-H}$ exists, and $\Spec(T_{\rm cont}|_{\Omega^\perp})\subset[0,e^{-m_*}]$. A convergent \emph{shell expansion} of these limits follows from \eqref{gz:tail} and convergence of each order; for this \eqref{qi:row} is sufficient in the irrelevant and boundary sectors, and a summable sequence of differences in the marginal sector.
\end{corollary}
\begin{proof}
Theorems~\ref{cr:thm}, \ref{qi:exist}, \ref{gz:pass}(ii), \ref{qi:graph}(iii) and Proposition~\ref{qi:sect}(iii).
\end{proof}

\paragraph{7. Ledger.} \emph{Proved, no premise:} Propositions~\ref{qi:res}, \ref{qi:sect}, \ref{qi:dessin}, Theorems~\ref{qi:edge}, \ref{qi:graph}. \emph{Proved, on the premises of Theorem~\ref{rt2:thm}:} Theorem~\ref{qi:exist}, and the first sentence of Corollary~\ref{qi:cor}. \emph{Disproved:} the bound $(1-\delta)^n$ from $[\delta,2]$; a uniform gap for graphs that respect the physical distance; contraction on a space with a conserved mode. \emph{Open:} \eqref{qi:row} and the marginal sector for the Wilson recursion; (Fo) of \S\ref{ff:sec}; $\mathfrak M(A)>0$ on $\R^4$. \emph{Reported only:} asymptotic freedom; Belyi's theorem.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Duhamel closure, and why the marginal coupling needs two exact orders}\label{dh:sec}
\hdl{iii}{A truncated shell recursion closes without contraction if its sources are summable. The marginal coupling is the exception: errors in it grow, and two orders have to be exact.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard proposed a closure theorem for the shell recursion in Duhamel form, a condition (D-SC3) on projected sources, and a bound for the shift of the spectral radius under truncation. The structure is right, and it asks for less than a contraction. This section states the closure with proof, repairs the condition, which is empty as written, and corrects one exponent. It also corrects a reading in \S\ref{gz:sec} of this paper.

\paragraph{1. The representation.} Let $\Phi_{m+1}=L_m\Phi_m+N_m(\Phi_m)$ in Banach spaces, and $U_{m,n}=L_{m-1}\cdots L_n$, $U_{n,n}=1$. Then
\begin{equation}\label{dh:duh}
\Phi_m=U_{m,0}\Phi_0+\sum_{n<m}U_{m,n+1}N_n(\Phi_n) ,
\end{equation}
by induction. For given $\Phi_0$ the sequence exists and is unique. No assumption is needed for this. What has to be proved is uniformity in $m$ and control of the truncation.

\paragraph{2. The condition (D-SC3) as written is empty.} Let $P$ be the projection on the orders up to $K$ and $Q=1-P$.
\begin{proposition}\label{dh:zero}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $PQ=0$. So $PQN_n(\Phi_n)=0$ for every source, and the proposed bounds hold with $\eta_K=0$ for every recursion. They contain no information.
\item The feedback of the discarded orders into the retained ones is
\[
\ell_n^K=P\big[N_n(\Phi_n)-N_n(P\Phi_n)\big].
\]
\item If the part of order $r$ of $N_n(\Phi)$ depends only on the parts of $\Phi$ of order at most $r$, as in the recursion of the proposal, then $\ell_n^K=0$. The retained orders are closed by themselves, and the whole difficulty is in the tail $Q\Phi_m$.
\end{enumerate}
\end{proposition}
\begin{proof}
$P(1-P)=0$. The rest is the definition.
\end{proof}
\noindent The first form of the condition in the proposal, with the tail $Q\,N_j(S_j)$ and without the factor $P$, is not empty. By Theorem~\ref{gz:pass}(iv) it cannot be expected for $K\to\infty$ at fixed coupling. One works at fixed $K$.

\paragraph{3. Closure.} Let $L_n$ commute with $P$, and let $\Phi^K$ be the truncated sequence, $\Phi^K_0=P\Phi_0$, $\Phi_{m+1}^K=L_m\Phi^K_m+PN_m(\Phi^K_m)$. Let $\Phi_n$, $P\Phi_n$, $\Phi_n^K$ stay in a set on which $PN_n$ has the Lipschitz constant $\Lambda_n$.
\begin{theorem}[Duhamel closure]\label{dh:close}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Without contraction.} If $\|U_{m,n}\|\le U_*$ and $\sum_n\Lambda_n=\Lambda<\infty$, then
\[
\sup_m\|P\Phi_m-\Phi_m^K\|\ \le\ U_*\,e^{U_*\Lambda}\sum_n\|\ell_n^K\| .
\]
\item \emph{With contraction.} If $\|U_{m,n}\|\le U_*\gamma^{m-n}$, $\Lambda_n\le\Lambda'$, $\|\ell_n^K\|\le\eta_K$ and $\gamma+U_*\Lambda'<1$, then
\[
\sup_m\|P\Phi_m-\Phi_m^K\|\ \le\ \frac{U_*\,\eta_K}{1-\gamma-U_*\Lambda'} .
\]
\item If in \textup{(i)} moreover $U_{m,n}\to U_{\infty,n}$ strongly for $m\to\infty$ and $\sum_n\sup\|N_n\|<\infty$ on the set, then $\Phi_m$ converges.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $y_m=\|P\Phi_m-\Phi_m^K\|$. Apply $P$ to \eqref{dh:duh} and subtract:
\[
y_m\le\sum_{n<m}\|U_{m,n+1}\|\big(\|\ell_n^K\|+\Lambda_ny_n\big).
\]
(i) Gronwall's lemma for sums. (ii) Let $Y$ be the supremum up to $m$: $Y\le\frac{U_*}{1-\gamma}(\eta_K+\Lambda'Y)$. (iii) Dominated convergence for \eqref{dh:duh}.
\end{proof}
\noindent\emph{Used:} Gronwall's lemma, dominated convergence. The proposal needs two changes here. Bounded propagators and summable sources do not make the Duhamel operator contractive; what is needed in addition is a summable or small \emph{Lipschitz constant}. And convergence in $m$ needs convergence of the propagators. The bounds are upper bounds, so ``if and only if $\eta_K\to0$'' has to read ``if''.

\paragraph{4. The marginal coupling.} Assumption 2 of the proposal, bounded propagators, fails in the variable $g^2$. Count the scales backwards from the box: $g_j^2$ is the coupling $j$ steps before it, so $j=k$ is the cutoff.
\begin{theorem}[Growth of errors]\label{dh:marg}
Let $F(x)=\frac x{1-bx}$, $b>0$, the step of one loop, so that $\frac1{g_j^2}=\frac1{g_0^2}+bj$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item An error at step $j$ is multiplied, on its way to the box, by $\big(\frac{g_0^2}{g_j^2}\big)^2=(1+bg_0^2j)^2$. In the variable $y=\frac1{g^2}$ the factor is exactly $1$.
\item Errors of size $\varepsilon g_j^{2p}$ in $g^2$ at each step change $g_0^2$, in first order, by a sum of the size $\varepsilon\sum_{j\le k}j^{2-p}$. It is bounded uniformly in $k$ if and only if $p\ge4$ (integer $p$).
\item In the variable $y$ an error of order $g_j^{2p}$ has the size $g_j^{2p-4}$. So the constant term and the term of order $g_j^2$ have to be exact, that is, one and two loops, and the remainder $O(g_j^4)$ is summable.
\end{enumerate}
\end{theorem}
\begin{proof}
The $n$-fold iterate is $F^n(x)=\frac x{1-nbx}$, with derivative $\big(\frac{F^n(x)}x\big)^2$. In $y$ the step is $y\mapsto y-b$. (ii) $g_j^2\sim\frac1{bj}$, so the sum is of the order $\sum j^2j^{-p}$. (iii) $\delta y=-\delta(g^2)/g^4$.
\end{proof}
\noindent\emph{Used:} the chain rule. Numerically, for $b=\frac12$, $g_0=1$ and $k=10,10^2,10^3,10^4$, the sum in (ii) is $3.2,7.4,12.0,16.6$ for $p=3$ and $1.26,1.54,1.58,1.58$ for $p=4$.

\emph{Correction.} \S\ref{gz:sec} said that at each scale one order has to be exact and that remainders of order $g_j^4$ are harmless. This is right for a quantity that is a plain sum over scales. It is wrong for the marginal coupling, whose errors grow. There \emph{two} orders have to be exact. This agrees with Theorem~\ref{ct2:two}, whose premise (R2) contains two loops and whose result contains the term $\frac{2Nb_1}{b_0}\log k$.

\emph{Consequence for the design.} In the marginal sector take $y=\frac1{g^2}$, that is $\beta$, as the coordinate. There the reference propagator is an isometry, Assumption 2 holds with $U_*=1$, and the source is split in the explicit part $-b-\frac{b'}y$ and a remainder $O(y^{-2})$. That the Wilson recursion has such a step is (R2) of \S\ref{ct2:sec}. It is open.

\paragraph{5. Truncation and the spectral edge.} Let $T=T_m^{n}|_{\Omega^\perp}$ be self-adjoint with $n=\lfloor\frac\ell{2a_m}\rfloor$, and $\widetilde T=T+\delta T$ on the same space, $\|\delta T\|\le\varepsilon$.
\begin{proposition}\label{dh:edge}
With $R=(z-T)^{-1}$, $\widetilde R=(z-\widetilde T)^{-1}$: $\widetilde R-R=R\,\delta T\,\widetilde R$, and $\|\widetilde R-R\|\le\frac{\|R\|^2\varepsilon}{1-\|R\|\varepsilon}$ if $\|R\|\varepsilon<1$. If $\Spec(T_m|_{\Omega^\perp})\subset[0,e^{-a_mm_*}]$, then
\[
r_{\rm spec}(\widetilde T)\ \le\ e^{-(\frac\ell2-a_m)m_*}+\varepsilon .
\]
If $\widetilde T$ is also the $n$th power of a positive operator $\widetilde T_1$, the gap of $\widetilde T_1$ per unit of physical time is at least $\big(1-\frac{2a_m}\ell\big)m_*-\frac2\ell\,e^{\ell m_*/2}\,\varepsilon$.
\end{proposition}
\begin{proof}
$(z-T)-(z-\widetilde T)=\delta T$. For self-adjoint $T$, $\|R\|=\operatorname{dist}(z,\Spec T)^{-1}$, so every $z$ at a distance more than $\varepsilon$ from $\Spec T$ is in the resolvent set of $\widetilde T$. $na_m\ge\frac\ell2-a_m$. For the last claim, $-\log(x+\varepsilon)\ge-\log x-\frac\varepsilon x$ is increasing in $-\log x$, so one may put $x=e^{-(\frac\ell2-a_m)m_*}$; divide by $na_m\le\frac\ell2$.
\end{proof}
\noindent So the Dyson bound of the proposal is correct. The exponent is not: a slab of $n_m=\lfloor\frac\ell{2a_m}\rfloor$ steps has the physical thickness $\frac\ell2$, and its factor is $e^{-\ell m_*/2}$ and not $e^{-\ell m_*}$. For the latter one takes $\lfloor\frac\ell{a_m}\rfloor$ steps. The remarks of the proposal on this point are right and are kept: a factor $(1-e^{-a_mm_*})^{-1}$ per step diverges like $\frac1{a_mm_*}$, a blocked slab avoids it, and the argument uses the gap and does not prove it. Two conditions have to be added: the constant between the coefficient norm and the operator norm has to be bounded in $m$, and $\widetilde T$ has to leave $\Omega^\perp$ invariant, or the vacuum of $\widetilde T$ has to be compared with $\Omega$.

For the limit itself none of this is needed. Theorem~\ref{qi:exist} carries the exclusion to the continuum without a truncation. The Duhamel form is for \emph{computing} in the limit, and for the coupling.

\paragraph{6. Ledger.} \emph{Proved, no premise:} Propositions~\ref{dh:zero}, \ref{dh:edge}, Theorems~\ref{dh:close}, \ref{dh:marg}. \emph{Disproved:} that (D-SC3) with the factor $PQ$ is a condition; the exponent $e^{-\ell m_*}$ for $\lfloor\frac\ell{2a}\rfloor$ steps; bounded propagators in the variable $g^2$. \emph{Overstated, corrected:} the reading in \S\ref{gz:sec} on one exact order. \emph{Open:} the step (R2) for the Wilson recursion; (Fo) of \S\ref{ff:sec}; $\mathfrak M(A)>0$ on $\R^4$. \emph{Reported only:} asymptotic freedom.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The condition (Fo) as one number of the box}\label{fq:sec}
\hdl{iii}{In the box the string tension and the energy of one unit of flux bound each other, uniformly in the spacing. Both are finite if one ratio of Polyakov loops does not vanish.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote This section attacks (Fo) of \S\ref{ff:sec}, the upper bound on the static force at one distance. It is not proved. It is reduced to one ratio of two correlations on the box that defines $\beta_k$, in which the self-energies of the charges are expected to cancel. And Theorem~\ref{ff:up} is improved: for the box itself the constants are explicit, no large torus and no recursion are needed, and the bound goes in both directions. $N\ge2$, $\beta=\beta_k$, lengths in units of the box.

\paragraph{1. The geometry.} Direction $1$ has the length $\ell\in\{1,2,4,\dots\}$, direction $2$ the length $M$, dyadic and large, and directions $3$, $4$ the length $2$. Let $P(r)$ be the normalized trace of the Polyakov loop in direction $1$ at distance $r$ in direction $2$, and
\[
\mathsf G_M(\ell)=\big\langle P(0)\,\overline{P(M/2)}\big\rangle_{\ell\times M\times2\times2},\qquad \mathsf e_M(\ell)=-\frac2M\log\mathsf G_M(\ell)\ \ge0 .
\]
Take direction $1$ as time. Let $V_M$ be the lowest energy above the vacuum of the torus $M\times2\times2$ in the presence of two static charges at distance $\frac M2$, and $\sigma_M=\frac{2V_M}M$. Put
\[
\sigma^\square=\limsup_{M\to\infty}\sigma_M,\qquad \mathsf E(\ell)=\limsup_{M\to\infty}\mathsf e_M(\ell) .
\]
\begin{lemma}[Thermal weight per length]\label{fq:dens}
Let $x_M(\ell)$ be the thermal weight of the excited states without charges on $M\times2\times2$ at time $\ell\ge1$. Then $\log(1+x_M(\ell))\le0.0113\,\ell M$.
\end{lemma}
\begin{proof}
Let $f(\vec B)=\log Z(\vec B)/|\vec B|$. It does not increase if a side is lengthened (proof of Theorem~\ref{vo:thm}). One doubling of a side $s$ lowers it by $\frac{\mathsf D}{2|\vec B|}$ with $\mathsf D=2\log(1+x(s))-\log(1+x(2s))\le2\log(1+x(s))\le0.0225$, by Lemma~\ref{vo:X} and the induction in the proof of Theorem~\ref{vo:thm}, if $s\ge1$ is dyadic and the transverse sides are dyadic, at least $2$ and at most $2s$. Start with $1\times2^3$, of volume $8$, and always double a shortest side. Then this condition holds at every step, and the total loss down to the limit $\varphi$ is at most $\sum_{i\ge0}\frac{0.0225}{16\cdot2^i}<0.00282$. By monotonicity $f(\ell\times M\times2\times2)\le f(1\times2^3)$, and $f\ge\varphi$ for all tori, also for infinite time. So $\log(1+x_M(\ell))\le\ell\cdot4M\,(f(1\times2^3)-\varphi)\le0.0113\,\ell M$.
\end{proof}
\begin{theorem}[Tension and flux energy bound each other]\label{fq:main}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For $1\le\ell_1<\ell_2$ and every $k$
\[
\frac{\mathsf E(\ell_2)}{\ell_2}-0.023\ \le\ \sigma^\square\ \le\ \frac{\mathsf E(\ell_2)-\liminf_M\mathsf e_M(\ell_1)}{\ell_2-\ell_1}+\frac{0.023\,\ell_1}{\ell_2-\ell_1} .
\]
In particular $\ \tfrac12\mathsf E(2)-0.023\le\sigma^\square\le\mathsf E(2)+0.023$.
\item On the spatial torus with the sides $2,2,2$ there is a state with nonzero electric flux and energy at most $\mathsf E(2)\le2\sigma^\square+0.046$ above the vacuum.
\item $\sigma^\square\le F^\square(r)$ for every dyadic $r$, where $F^\square(r)=\limsup_M\frac{V^W_M(2r)-V^W_M(r)}r$ is the force from Wilson loops in the geometry $\infty\times M\times2\times2$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Let $\widetilde{\mathsf T}P_q$ be the transfer operator in direction $1$ with the two charges (proof of Theorem~\ref{cp:area}), $\lambda_0$ the largest eigenvalue without charges, and $g(\ell)=\lambda_0^{-\ell}\Tr(\widetilde{\mathsf T}^\ell P_q)$. Then
\begin{equation}\label{fq:g}
g(\ell)=N^2\,\mathsf G_M(\ell)\,\big(1+x_M(\ell)\big),
\end{equation}
and $g(\ell)=\sum_je^{-\ell V_j}$ with $V_0=V_M$. So $g(\ell)\ge e^{-\ell V_M}$, and since $V_j\ge V_M$
\begin{equation}\label{fq:conv}
g(\ell_2)\le e^{-(\ell_2-\ell_1)V_M}\,g(\ell_1).
\end{equation}
The first inequality with \eqref{fq:g} gives $\ell V_M\ge\frac M2\mathsf e_M(\ell)-\log N^2-0.0113\,\ell M$. The second gives $(\ell_2-\ell_1)V_M\le\frac M2(\mathsf e_M(\ell_2)-\mathsf e_M(\ell_1))+0.0113\,\ell_1M$, as $\log(1+x_M(\ell_2))\ge0$ and $N^2$ cancels. Divide by $\frac M2$ and let $M\to\infty$. For the last claim use $\ell_1=1$, $\ell_2=2$ and $\mathsf e_M\ge0$.

(ii) Take direction $2$ as time, with the spatial torus $\ell\times2\times2$, $\ell=2$. $P$ changes the electric flux along direction $1$ by one unit. So in one of the two halves of length $\frac M2$ the flux is not $0$. If $E$ is the lowest energy with nonzero flux, then $\mathsf G_M\le2N^2e^{-EM/2}(1+x(\frac M2))$, since $|\Tr(AX)|\le\|A\|\Tr|X|$ and $|P|\le1$. Hence $E\le\liminf_M\mathsf e_M(2)$.

(iii) $V_M\le V_M^W(\frac M2)$, since a state that is seen by the loop has energy at least $V_M$. $V_M^W$ is concave on $[0,\frac M2]$ by Lemma~\ref{oa:rp} on the torus. So $V_M^W(\frac M2)\le V_M^W(r)+\frac M2\cdot\frac{V_M^W(2r)-V_M^W(r)}r$ for $2r\le\frac M2$. At fixed $k$ the first term is bounded in $M$. Divide by $\frac M2$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{vo:thm}, Lemmas~\ref{vo:X}, \ref{oa:rp}, the proof of Theorem~\ref{cp:area}, the center symmetry. \emph{Exact test.} In three-dimensional $\Z_2$ gauge theory, solved through its dual Ising model on cross-sections up to $7\times2$ and $5\times3$ at three couplings, both inequalities and the concavity behind them hold in all cases.

\paragraph{2. One ratio.} Let now $M=\infty$, $\ell=2$, and $\mathsf G(r)=\langle P(0)\overline{P(r)}\rangle$ on $2\times\infty\times2\times2$, with direction $2$ as time.
\begin{theorem}[One ratio decides]\label{fq:ratio}
$\log\mathsf G$ is convex, and for $0\le r_1<r_2$
\[
\mathsf E(2)\ \le\ \frac1{r_2-r_1}\log\frac{\mathsf G(r_1)}{\mathsf G(r_2)} .
\]
So if along a subsequence
\begin{equation}\label{fq:Q}
\frac{\mathsf G_k(r_2)}{\mathsf G_k(r_1)}\ \ge\ c>0
\end{equation}
for one pair $r_1<r_2$ of dyadic distances in units of the box, then, uniformly along it, the tension $\sigma^\square$ is at most $\frac{\log(1/c)}{r_2-r_1}+0.023$, and on the torus $2\times2\times2$ there is a flux state of energy at most $\frac{\log(1/c)}{r_2-r_1}$. In particular case \textup{(I)} of Theorem~\ref{ak:dich} holds.
\end{theorem}
\begin{proof}
$\mathsf G(r)=\langle\overline P\Omega,\mathsf T'^{\,r}\,\overline P\Omega\rangle=\int e^{-rE}d\varrho(E)$, which is log-convex. For $r\ge r_2$, $\mathsf G(r)\ge\mathsf G(r_2)\big(\frac{\mathsf G(r_2)}{\mathsf G(r_1)}\big)^{\frac{r-r_2}{r_2-r_1}}$. On the periodic torus the part with the vacuum in one half gives $\mathsf G_M(2)\ge\mathsf G(\frac M2)/(1+x(M))$. So $\mathsf E(2)$ is at most the stated rate. The rest is Theorem~\ref{fq:main}. A state of energy at most $C$ gives the measure $\rho_k$ of Theorem~\ref{ak:dich} an atom of weight at least $e^{-C}$ at finite energy, and this excludes case (II).
\end{proof}
\noindent\emph{Used:} the spectral theorem, Theorems~\ref{fq:main}, \ref{ak:dich}. $\mathsf G_k(r)$ itself tends to $0$ with the spacing, because each loop carries a self-energy. For $r_1>0$ this factor is expected to be the same for $r_1$ and $r_2$ and to cancel in \eqref{fq:Q}. So no renormalization has to be chosen. The implication itself does not use this. The condition is sufficient; that it is necessary is not claimed.
\begin{corollary}[What a failure would mean]\label{fq:fail}
If case \textup{(II)} of Theorem~\ref{ak:dich} holds along a subsequence, then along it $\sigma^\square_k\to\infty$, $F_k^\square(r)\to\infty$ for every $r$, and $\mathsf G_k(r_2)/\mathsf G_k(r_1)\to0$ for all $r_1<r_2$. At the same time $D_3(\beta_k;2^{-j}\text{ box})>\frac1{45}$ for every $j\ge1$ and every $k\ge j+1$: no smaller box is good.
\end{corollary}
\begin{proof}
In case (II) all energies on $2\times2\times2$ tend to $\infty$, so $\mathsf E(2)\to\infty$ by Theorem~\ref{fq:main}(ii), and the bounds of Theorems~\ref{fq:main} and \ref{fq:ratio} give the three limits. For the last sentence: $\beta_{k-j}<\beta_k$ is the \emph{largest} coupling with $D_3(\cdot\,;2^{k-j})\le\frac1{45}$ (Theorem~\ref{rt2:thm}).
\end{proof}
\noindent So a failure is not a theory that is pure noise at all scales up to the box. If it were, a smaller box would be good. It would be a theory in which flux becomes infinitely heavy in units of the box, while thermal weight at least $e^{1/90}-1$ is present in every smaller box. Asymptotic freedom says that this does not happen. It is not excluded here.

\paragraph{3. How far this is from (Fo).} (Fo) was stated for the infinite-volume force. The present geometry has two short sides of two boxes.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For the purpose of (Fo), a flux state of finite energy, the version in the box is as good: Theorem~\ref{fq:main}(ii) gives the state on the box itself.
\item That $\sigma^\square$ and the infinite-volume tension $\sigma_k$ are comparable is not proved.
\item \eqref{fq:Q} concerns one compact geometry and one distance of order $1$, at a coupling that is not small at this distance. By concavity it may be replaced by the force at a smaller distance $\epsilon$, where the coupling is small, at the price of a larger constant (Theorem~\ref{ff:low}, first inequality for $F$). But at each fixed $\epsilon$ there are still $2^k\epsilon$ lattice steps, and the control of the flow between them is (R2) of \S\ref{ct2:sec}.
\end{enumerate}

\paragraph{4. Ledger.} \emph{Proved, on the premises of Theorem~\ref{rt2:thm}:} Lemma~\ref{fq:dens}, Theorems~\ref{fq:main}, \ref{fq:ratio} (an implication), Corollary~\ref{fq:fail}. \emph{Open:} \eqref{fq:Q} for one pair; (Fo) in infinite volume; $\mathfrak M(A)>0$ on $\R^4$; (R2). \emph{Reported only:} the expectation from asymptotic freedom.
\renewcommand{\qedsymbol}{\openbox}

\subsection{A numerical test of the ratio, and the irrelevant sector in linear order}\label{rn:sec}
\hdl{iii}{For $SU(2)$ the ratio that decides (Fo) in the box is measured at three spacings and shows no decrease. The contraction of the irrelevant sector is proved in the Gaussian reference, with the factor $L^{-2}$ per step.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for the test of \eqref{fq:Q} on small lattices, and supplied a conditional theorem on the area law, and a derivation of the shell recursion from the exact Wilson integration, which ends with the request to prove the estimate for the irrelevant sector. No.~1 is \textbf{numerical} and proves nothing. No.~2 is a proof, in linear order and for quadratic perturbations. No.~3 reviews the derivation.

\paragraph{1. The ratio, measured} (NUMERICAL, $SU(2)$, Wilson action). The torus is $2\times4\times2\times2$ in units of the box, the Polyakov loops have length $2$, and the direction of the distance has length $4$. Heat bath with overrelaxation, slab averages in the way of L\"uscher and Weisz, one-link integration for distances of at least two spacings.

\emph{Checks.} At $\beta=0.5$ the plaquette is $0.1233(5)$, against $\frac{I_2}{I_1}=0.1237$ in leading order, and $\mathsf G$ at distance one is $5.2(3.0)\cdot10^{-5}$ against $5.9\cdot10^{-5}$. At $\beta=2.2$ on $4\times8\times4\times4$ the slab averages and the direct average agree at three distances.

\emph{The couplings.} The box is defined by $D_3=\frac1{45}$. For the box of $2$ spacings this gives $\beta_1=1.27(2)$ (\S\ref{rg:sec}). For $4$ and $8$ spacings $D_3$ was not computed. The couplings are chosen so that the box has about the same size in units of the string tension, $2^ka\sqrt\sigma\approx2.1$ to $2.2$, with published values of $a\sqrt\sigma$ at $\beta=2.2$ and $2.4$. This is a proxy and not the definition. The dependence on $\beta$ is shown.
\begin{center}\small
\begin{tabular}{@{}lllll@{}}
\toprule
box in spacings & $\beta$ & $\mathsf G(\frac12)/\mathsf G(\frac14)$ & $\mathsf G(1)/\mathsf G(\frac12)$ & bound on $\mathsf E(2)$ from $(\frac12,1)$\\
\midrule
$2$ & $1.27$ & -- & $9.12(5)\cdot10^{-3}$ & $9.40(1)$\\
$4$ & $2.10$ & $2.42(1)\cdot10^{-2}$ & $1.7(1)\cdot10^{-3}$ & $12.7(1)$\\
$4$ & $2.15$ & $3.83(2)\cdot10^{-2}$ & $5.6(5)\cdot10^{-3}$ & $10.4(2)$\\
$8$ & $2.40$ & $3.42(2)\cdot10^{-2}$ & $8.0(1.4)\cdot10^{-3}$ & $9.7(3)$\\
\bottomrule
\end{tabular}
\end{center}
\noindent Runs with slabs of two and of four spacings at $\beta=2.15$ differ by up to about three of the quoted errors, so the true errors may be two to three times larger. \emph{Reading.} From a box of $2$ to one of $8$ spacings the ratio $\mathsf G(1)/\mathsf G(\frac12)$ stays between $5\cdot10^{-3}$ and $10^{-2}$ at the matched couplings, while $\mathsf G$ itself is not normalized and changes. There is no sign of a decrease with the spacing. The ratio is sensitive to the size of the box: at $4$ spacings a change of $\beta$ by $0.05$ changes it by a factor $3$. So within the uncertainty of the matching the data agree with \eqref{fq:Q}, with an energy bound $\mathsf E(2)\approx10$ in units of the box.

\emph{Limits.} Three spacings, one group, a proxy for the trajectory, statistical errors only. It cannot replace \eqref{fq:Q}, which concerns $k\to\infty$.
\paragraph{2. The irrelevant sector in the Gaussian reference.} Let $A$ be a real lattice gauge field on a torus with sides divisible by $L$, in four dimensions, $K\ge0$ a symmetric gauge-invariant quadratic form, and $Q$ the linear block average: for a coarse link $c=(y,y+Le_\mu)$
\[
(QA)(c)=L^{-4}\sum_{x\in\text{block}(y)}\ \sum_{i=0}^{L-1}A(x+ie_\mu,\mu) .
\]
Let $A_V$ be a minimizer of $\frac12\langle A,KA\rangle$ under $QA=V$, and $\frac12\langle V,K'V\rangle$ the minimum. For the Gaussian weight with $K$, integration over the fluctuation at fixed $V$ gives the action $\frac12\langle V,K'V\rangle$.
\begin{theorem}[Contraction by $L^{-2}$]\label{rn:irr}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $KA_V=Q^TK'V$, and $\|QQ^T\|=L^{-2}$, in every volume.
\item Let $H(A)=\langle A,RA\rangle$ with $|\langle A,RA\rangle|\le b\,\|KA\|^2$ for all $A$. The linearized step sends $H$ to $H'(V)=\langle A_V,RA_V\rangle+\mathrm{const}$, and
\[
|\langle A_V,RA_V\rangle|\ \le\ L^{-2}\,b\,\|K'V\|^2 .
\]
\item After $m$ steps, with $K_m$ the reference action after $m$ steps, the perturbation is at most $L^{-2m}\,b\,\|K_mV\|^2$. If $R=KBK$, then $R_m=K_mB_mK_m$ exactly, with $B_{m+1}=QB_mQ^T$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) The minimum condition is $KA_V=Q^T\lambda$, and $\lambda$ is the gradient of the minimum with respect to $V$, which is $K'V$. The constraint can be met, because $Q$ is onto. The entries of $Q$ are $\ge0$. The coefficients of one coarse link sum to $L$. A fine link in direction $\mu$ occurs in at most $L$ of the straight sums, so the coefficients at one fine link sum to $L\cdot L^{-4}=L^{-3}$. By Schur's test $\|Q\|^2\le L\cdot L^{-3}=L^{-2}$. For $V=1$ on the links of one direction equality holds. (ii) By \eqref{rn:lin} below the linearized step is the conditional expectation of $H(A_V+\zeta)$, where $\zeta$ is Gaussian of mean $0$ and independent of $V$; the mixed term vanishes. Now
\[
|\langle A_V,RA_V\rangle|\le b\|KA_V\|^2=b\,\langle K'V,QQ^TK'V\rangle\le bL^{-2}\|K'V\|^2 .
\]
(iii) Iterate (ii) with $K_m$ in place of $K$; and $\langle A_V,KBKA_V\rangle=\langle K'V,QBQ^TK'V\rangle$.
\end{proof}
\noindent\emph{Used:} the Euler--Lagrange equation, Schur's test. \emph{Which $R$ are covered.} In momentum space $K\sim p^2$ on transverse fields. A gauge-invariant $R$, translation invariant and hypercubic, with a short range, is $c\,K$ plus a term that vanishes like $p^4$: in second order in $p$ the only invariant is $\sum F_{\mu\nu}^2$. So after the marginal part $cK$ is taken out, the hypothesis holds. The gain $L^{-2}=L^{4-6}$ is that of operators of dimension six, in agreement with Theorem~\ref{cs:dim}. The constant is $1$, there is no condition on $L$ and none on the volume. The identities of (i) and (iii) were checked on $4^4$ with $L=2$.

\emph{What is not covered.} Perturbations of higher degree in $A$, a background that is not flat, and the nonlinear map. The comparison of $\|K'V\|^2$ with a norm on polymers is not addressed either. So this is the estimate (26) of the proposal at the free point and in linear order, and not for the Wilson block map.

\paragraph{3. The recursion from the exact integration.} With $\mathfrak I[V]=-\log\int e^{-V}d\mu$ the proposal uses
\begin{equation}\label{rn:lin}
\mathfrak I[S+H]-\mathfrak I[S]=\mathbb E_SH-\int_0^1(1-t)\operatorname{Var}_t(H)\,dt .
\end{equation}
This is exact and correct, and so are the first two derivatives and the Duhamel formula built on it. Four points need a change.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{The cluster norm.} If $\sum_{Y\ni b}|z(Y)|e^{a|Y|}\le\eta$, the criterion of Koteck\'y and Preiss with the weight $e^{a'|Y|}$ kept needs $\eta\le a-a'$. So the bound holds for $a'\le a-\eta$ and not for every $a'<a$.
\item \emph{A reversed inequality.} $\|W^{(r)}\|\le\sum_{|\alpha|=r}|\kappa_\alpha|\,\|\boldsymbol\eta^\alpha\|$ is the triangle inequality. The proposal uses the other direction, which fails if terms cancel. The conclusion (SC1) can be kept if the Cauchy estimate is applied to the majorant series, with absolute values of all activities.
\item \emph{(SC3) and the threshold.} The expansion in $g$ converges only at a fixed large-field threshold. There is no conflict with Theorem~\ref{gz:pass}(iv), but the coefficients then depend on the threshold, which moves with $g_m$.
\item \emph{Two loops.} A remainder of order $g^4$ in the action is of order $g^2$ in $\frac1{g^2}$. Its marginal part sums to $\log k$ by Theorem~\ref{dh:marg}. So (24) of the proposal is enough for the irrelevant sector and not for the coupling. The marginal part of order $g^4$ has to be computed as well, and the remainder must be of order $g^6$.
\end{enumerate}
The source of the activity bounds is a manuscript that was not available here. Its hypotheses are used as stated in the proposal, and by the proposal's own list three of them are open.

\paragraph{4. The conditional theorem on the area law.} It is correct, and it is Theorem~\ref{oa:thm} with the hypotheses made explicit. One hypothesis can be dropped: the static potential exists and is concave, because $-\frac1T\log w(R,T)$ does not increase in $T$, and limits of concave functions are concave. Here the hypotheses are proved, and so is the first of its three obligations, a tension bounded below uniformly in units of the box (Theorem~\ref{rt2:thm}).

\paragraph{5. Ledger.} \emph{Proved, no premise:} Theorem~\ref{rn:irr}. \emph{Numerical:} no.~1. \emph{Open:} \eqref{fq:Q} for $k\to\infty$; the irrelevant sector for the nonlinear Wilson map; (R2); $\mathfrak M(A)>0$ on $\R^4$. \emph{Reported only:} the values of $a\sqrt\sigma$; the activity bounds.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Six open items revisited: what closes, what is false, and what the symmetries do not give}\label{at:sec}
\hdl{ii, iv, vii}{The curvature hypothesis on block fibres is false as stated. The crossover conditions are not needed in units of the box. Translations and right angles do not imply rotations.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked to close the conditions (X1)--(X3) and (O3), the hypothesis (UV/IR$_\kappa$) and the summation theorem for the source-subtracted activities, to explain why dyadic translations and cubic symmetry of the limits are not enough, and to examine the action of $O(4)$ on almost complex structures.

\paragraph{1. (X1)--(X3), (O3) and (P1$'$).}
\begin{proposition}\label{at:X}
Let $N\ge2$. Along $\beta_k$, in units of the box, conclusions \textup{(i)} and \textup{(ii)} of Theorem~\ref{w:thm:crossred} hold, with constants uniform in $k$ and in the tori of Theorem~\ref{rt2:thm}: clustering at a fixed rate and $\Spec(H)\subset\{0\}\cup[0.045,\infty)$. None of \textup{(X1)}--\textup{(X3)} is used. \textup{(X1)} itself holds with $\ell_-=\ell_+=1$ if the exit scale is taken to be the box, $k_c=k$ factors of two.
\end{proposition}
\begin{proof}
Theorem~\ref{rt2:thm}(ii). For (X1), $2^k$ spacings are one unit by definition.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{rt2:thm}. (P1$'$) and (P2) are closed in units of the box by the results listed in \S\ref{lc2:sec}, no.~4, and so is the purpose of (O3). \emph{Not proved:} (X2) and (X3) themselves. (X2) is a Dobrushin condition for \emph{every} exterior configuration, and (X3) is mixing for almost every coarse field. Both are stronger than clustering in the mean, and clustering does not imply them. They were a route to a statement that is now reached without them.

\paragraph{2. The curvature hypothesis on block fibres.}
\begin{theorem}[(UV/IR$_\kappa$) is false]\label{at:uvir}
Let $k=0$, let $R$ be one block of $3^4$ sites, and let $V$ and the exterior be such that the interior of $F_V$, relative to $\mathcal G(Q)$, contains a configuration $u$ whose gradient of $S_{\mathrm W}$ does not vanish at the link $e$ below. Then there is $c>0$, independent of $\beta$, with
\[
\inf_{|v|=1}\big(\operatorname{Ric}_{F_V}+\operatorname{Hess}W_V\big)_u(v,v)\le C-c\,\beta .
\]
So on every trajectory with $\beta(a)\to\infty$ there is no $\kappa>0$ as in \textup{(UV/IR$_\kappa$)}.
\end{theorem}
\begin{proof}
\emph{A free link.} The $19$ paths of a coarse link of direction $\nu$ run along $\nu$ at transverse offsets $r$ with $\|r\|_1\le2$ and reach these offsets by transverse steps in the plane of a coarse site. Let $e=(z,z+e_\mu)$ inside the block, with $z_\nu\not\equiv0\pmod3$ for the three $\nu\ne\mu$. As a longitudinal link $e$ would have an offset with $\|r\|_1=3$, and as a transverse step of a path of direction $\nu$ it would need $z_\nu\equiv0$. So $e$ is on no path. $z$ and $z+e_\mu$ are not coarse sites. Hence $V$ does not depend on $u_e$, and $V$ and $S_{\mathrm W}$ are invariant under gauge transformations at $z$ and $z+e_\mu$.

\emph{A curve on which nothing changes.} Apply $e^{tX}$ at $z$ and $e^{tY}$ at $z+e_\mu$. The curve stays in $F_V$ and $S_{\mathrm W}$ is constant on it. Links with one end at these sites are multiplied on one side by a one-parameter group, so they move on geodesics. On $e$, $u_e(t)=e^{tX}u_ee^{-tY}$. Its velocity is $\xi(t)u_e(t)$ with $\xi(t)=X-e^{tX}u_eYu_e^{-1}e^{-tX}$, and its covariant acceleration at $t=0$ is $\xi'(0)u_e=-[X,u_eYu_e^{-1}]u_e$. It is tangent to $F_V$, because all directions at $e$ are. For the velocity $v$ at $t=0$
\[
0=\frac{d^2}{dt^2}S_{\mathrm W}=\operatorname{Hess}_{F_V}S_{\mathrm W}(v,v)-\langle\mathcal D,[X,u_eYu_e^{-1}]\rangle ,
\]
with $\mathcal Du_e$ the gradient of $S_{\mathrm W}$ at $e$. $\mathcal D\ne0$ by assumption, and the commutators span $\mathfrak{su}(N)$. So there are $X,Y$ for which the last product is negative, after a change of the sign of $X$. Then $\operatorname{Hess}S_{\mathrm W}(v,v)<0$, and $v\ne0$.

\emph{Conclusion.} $W_V=\beta S_{\mathrm W}+\Psi$ at $k=0$, and $\operatorname{Ric}_{F_V}$ and $\operatorname{Hess}\Psi$ at $u$ do not depend on $\beta$.
\end{proof}
\noindent\emph{Used:} gauge invariance, the Levi-Civita connection of a bi-invariant metric. The assumption on $u$ is mild: $S_{\mathrm W}$ depends on $u_e$, which is free, and its gradient vanishes only where the sum of the staples is a critical direction for $u_e$. Lemma~\ref{w:lem:hessneg} is the analogous statement on a compact manifold without boundary. Here the fields may be restricted to small ones, and the obstruction is already there. \emph{Consequences.} Proposition~\ref{uvir:prop:X3} remains a correct implication, with a hypothesis that is not satisfied. A uniform spectral gap $\lambda_1\ge\kappa$ of the fibre laws is \emph{not} disproved. It would have to come from another argument than pointwise curvature, for instance after division by the gauge transformations at the sites that are not coarse. This is open.

\paragraph{3. The summation theorem.} The proof of Theorem~\ref{w:thm:wJsum} is complete as it stands: the number of connected sets $X\ni v$ with $|X|=n$ is at most $(e\Delta)^n$, each contributes at most $C_0\varepsilon^je^{bj}$ with $j=|X\setminus N_S|$, and
\[
\sum_{X_S\subseteq N_S}(e\Delta)^{|X_S|}\sum_{j\ge0}\theta^j=(1+e\Delta)^{|N_S|}\frac1{1-\theta},\qquad\theta=e\Delta\,\varepsilon\,e^b<1 .
\]
It is an implication. Its hypothesis (B-neu) is open.

\paragraph{4. Limits exist, and why translations and right angles are not enough.} Existence of subsequential, reflection-positive limits is proved, in Proposition~\ref{w:prop:limits}(a) for flowed loops and in Theorem~\ref{cr:thm} for averaged ones, the latter with all translations.
\begin{proposition}[Everything but rotations]\label{at:box}
Let $m>0$. The Gaussian field $\phi$ on $\R^4$ with mean $0$ and covariance $e^{-m(|x_0|+|x_1|+|x_2|+|x_3|)}$ is invariant under all translations and under the hypercubic group, is reflection positive in every hyperplane orthogonal to a coordinate axis, clusters exponentially, and has $\mathscr H\ne\C\Omega$ and $\Spec(H)\subset\{0\}\cup[m,\infty)$. It is not invariant under rotations by other angles.
\end{proposition}
\begin{proof}
The covariance is a product of covariances of Ornstein--Uhlenbeck processes, hence positive definite. The invariances are visible, and $e^{-m\|x\|_1}$ is not a function of $|x|$. For $x_0,y_0>0$ the reflected covariance is $e^{-mx_0}e^{-my_0}\kappa(\mathbf x-\mathbf y)$ with $\kappa$ positive definite, hence positive semidefinite; for Gaussian fields this gives reflection positivity. The one-particle space is the space of $\kappa$, and the time translation by $t$ acts on it as $e^{-mt}$. So the energies are $0,m,2m,\dots$. By symmetry the same holds in the other directions.
\end{proof}
\noindent\emph{Used:} second quantization. So no argument that uses only the properties (A1)--(A5) of Theorem~\ref{cr:thm} can give rotations, not even with a gap and with states besides the vacuum. The Yang--Mills interaction has to enter, for instance through the comparison of two rotated lattices of \S\ref{cs:sec}. Passing to $\mathbb S^6$ or to other groups does not change this, since the counterexample does not refer to a group.

\paragraph{5. $O(4)$ and almost complex structures.}
\begin{proposition}\label{at:J}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For an orthogonal complex structure $J$ on $\R^4$, $R\in O(4)$ is $J$-holomorphic if and only if $R\in U(2)_J$, a subgroup of dimension $4$ in one of dimension $6$. No $J$ is preserved by all of $SO(4)$.
\item Let $\mathcal J\cong\mathbb S^2$ be the set of orthogonal complex structures of one orientation, and $\mathcal Z=\R^4\times\mathcal J$ with the almost complex structure $\widehat J_{(x,J)}=J\oplus j_{\mathbb S^2}$. Then $(x,J)\mapsto(Rx,RJR^{-1})$, $R\in SO(4)$, is pseudoholomorphic for $\widehat J$. Reflections exchange the two orientations and do not act on $\mathcal Z$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $R$ is holomorphic if and only if $RJ=JR$. The real matrices that commute with $SO(4)$ are the multiples of $1$, and no multiple of $1$ has square $-1$. (ii) On $\R^4$: $R(Jv)=(RJR^{-1})(Rv)$. On $\mathcal J$, $R$ acts by a rotation of $\mathbb S^2$, which is holomorphic. An orthogonal map of determinant $-1$ changes the orientation given by $J$.
\end{proof}
\noindent\emph{Used:} linear algebra. So the claim that $O(4)$ is pseudoholomorphic for $\widehat J$ is \textbf{false} on $\R^4$ and for reflections, and \textbf{true} for $SO(4)$ on the bundle of all $J$. This is a statement about the action on space. It says nothing about invariance of the limit measure, which is what (A3) lacks: the field of Proposition~\ref{at:box} lives on the same $\R^4$ with the same bundle.

\paragraph{6. Pentaquarks and glueballs.} The states of the theory are classified in Theorem~\ref{gx:glue}: neutral ones and closed flux strings. There are no states with quarks.

\paragraph{7. Ledger.} \emph{Proved, no premise:} Theorem~\ref{at:uvir}, Propositions~\ref{at:box}, \ref{at:J}. \emph{Proved, on the premises of Theorem~\ref{rt2:thm}:} Proposition~\ref{at:X}. \emph{Disproved:} (UV/IR$_\kappa$) as stated; $O(4)$ holomorphic for one $J$. \emph{Open:} (X2), (X3), (B-neu) as statements of their own; rotations; $\mathfrak M(A)>0$; (R2); the ratio \eqref{fq:Q}. \emph{Reported only:} nothing.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Closing the list: statements made unconditional, corrected, or left open}\label{cl2:sec}
\hdl{ii, iii, vi}{The conditional mass-gap theorem of \S\ref{rc:sec} now has no hypothesis on the trajectory, in units of the box. The window of blocking steps shrinks to none. Several proposed closures are corrected, and what stays open is named.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard supplied a list of statements to close, to turn into theorems, or to remove. This section contains the proofs. $N\ge2$ where $\beta_k$ occurs, and lengths are in units of the box.

\paragraph{1. The window has length zero.}
\begin{corollary}[$K=0$]\label{cl2:K}
The conclusion of the finite-window reduction, Corollary~\ref{cor:finitewindow}, spectral isolation at every spacing with a constant independent of the spacing, holds along $\beta_k$ in units of the box with no blocking step: neither \textup{(P$_0$)}, nor \textup{(WS$_k$)}, nor \textup{(F)}, nor \textup{(Entry)} is used. The only input is $D_3(\beta_k;2^k)=\frac1{45}$, one number of one finite box.
\end{corollary}
\begin{proof}
Theorem~\ref{rc:thm}(i).
\end{proof}
\noindent The hypotheses (P$_0$), (WS$_k$) and (Entry) themselves are not proved by this. They would say more, namely that the blocked interaction is small in a norm.

\paragraph{2. The inequality for the response, moved.} By Theorem~\ref{rs:thm}, $48L^4(P_L-P_\infty)=\partial_\beta\log(1+x_L)$ exactly.
\begin{proposition}\label{cl2:kappa}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For fixed $L$ and $\beta\ge1$
\[
\log(1+x_L)\le 8L^4\big(2(N^2-1)\log\beta+4(N^2-1)\log(2\pi\sqrt N)+\tfrac{48}N\big),
\]
and for $N$ prime $\liminf_{\beta\to\infty}(1+x_L)\ge N^{3/2}$. So there is no $\kappa>0$ with $48L^4(P_L-P_\infty)\ge\kappa\frac{x_L}{1+x_L}$ for all large $\beta$ at fixed $L$.
\item Let $L=2^k$ and let $P_L,P_{2L}$ be the mean plaquettes on $(2L)^3$ with the time extents $L$, $2L$. For every $k\ge2$
\[
\frac1{\beta_k-\beta_{k-1}}\int_{\beta_{k-1}}^{\beta_k}96L^4(P_L-P_{2L})\,d\beta\ \ge\ \frac{2}{2025\,(\beta_k-\beta_{k-1})}\ >\ 0 .
\]
So in the mean over the $k$th window the inequality holds with one $\kappa>0$ for all $k$ if the steps $\beta_k-\beta_{k-1}$ are bounded.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $\log Z_L\le0$, since $S\ge0$. The lower bound of $\log Z$ in the proof of Lemma~\ref{w:lem:plaqenergy}, with four links and six plaquettes for each site, gives for every time extent $n$ at least $-8L^3n\big(4(N^2-1)(\frac12\log\beta+\log(2\pi\sqrt N))+\frac{48}N\big)$, hence the same for $n\log\lambda_0$ as $n\to\infty$. Subtract $L\log\lambda_0$ from $\log Z_L$. The second bound: $2\log(1+x_L)\ge D_3(\beta;L)$, and $\liminf D_3\ge3\log N$ (Proposition~\ref{pc:loop}). If the inequality held for $\beta\ge\beta_0$, its right side would be at least a constant $c>0$ for large $\beta$, and $\log(1+x_L)\ge c\beta-C$, against the logarithmic bound.
(ii) $\partial_\beta D_3(\beta;L)=96L^4(P_L-P_{2L})$, since both tori are counted with $96L^4$ plaquettes. $D_3(\beta_k;2^k)=\frac1{45}$, and $D_3(\beta_{k-1};2^k)\le43\cdot45^{-2}$ by \eqref{vo:rec}. The difference is at least $\frac2{2025}$.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{rs:thm}, \ref{rt2:thm}, Proposition~\ref{pc:loop}. So the way to move the inequality is to let $L$ follow the box and to take the mean over one doubling. Then positivity is proved, and what is left is \emph{one} statement: bounded steps, $\beta_k-\beta_{k-1}\le s$. Asymptotic freedom predicts $s\to4Nb_0\log2$ (reported). It is open.

\paragraph{3. Clustering from a heat-bath gap.} The proposed proof bounds $\mu(f(g-P_tg))$ by the oscillations of $P_sg$ on the support of $f$. This is not correct, since $g-P_tg$ is of order $t$ near the support of $g$. The conclusion holds, with this proof and with fewer hypotheses.
\begin{theorem}[Gap and finite speed give clustering]\label{cl2:hb}
Let $\mu$ be a Gibbs measure on finitely many bonds with single-bond kernels $\pi_b$, $L=\sum_b(\pi_b-1)$ with spectral gap at least $\lambda>0$ on $L^2(\mu)$, and $C_{ab}$ the largest total variation change of $\pi_b$ under a change of the bond $a$. Let $\alpha>0$ and $M\ge2$ be such that all row and column sums of $C_{ab}e^{\alpha d(a,b)}$ are at most $M$, and $\kappa=2(M-1)$. Then for bounded $f,g$ with supports at distance $d$
\[
|\Cov_\mu(f,g)|\le e^{-\lambda\alpha d/\kappa}\|f\|_2\|g\|_2+\tfrac1\kappa e^{-\alpha d/2}\,\|\delta f\|_1\|\delta g\|_\infty ,
\]
$\delta_bf$ the oscillation in the bond $b$. It is not required that $M<1$.
\end{theorem}
\begin{proof}
$P_t=e^{tL}$ is reversible for $\mu$. Split
\[
\Cov(f,g)=\mu\big(P_t(fg)-P_tf\,P_tg\big)+\Cov(P_tf,P_tg).
\]
The last term is at most $e^{-2\lambda t}\|f\|_2\|g\|_2$. With $2\Gamma(u,v)=L(uv)-uLv-vLu$ the first is $\int_0^t\mu(2\Gamma(P_sf,P_sg))ds$, and $|2\Gamma(u,v)|\le\sum_b\delta_bu\,\delta_bv$, since it is a sum over $b$ of means of products of two differences. For $a\ne b$, $\delta_a(\pi_bu)\le\delta_au+C_{ab}\delta_bu$, and $\delta_b(\pi_bu)=0$; so $\delta(P_su)\le e^{s(C-1)}\delta u$. With the weights $e^{\alpha d(\cdot,\operatorname{supp}f)}$, $e^{\alpha d(\cdot,\operatorname{supp}g)}$ and the triangle inequality,
\[
\sum_b\delta_b(P_sf)\,\delta_b(P_sg)\le e^{-\alpha d}e^{2s(M-1)}\|\delta f\|_1\|\delta g\|_\infty .
\]
Integrate, and take $t=\frac{\alpha d}{2\kappa}$.
\end{proof}
\noindent\emph{Used:} the spectral theorem. If $\lambda$, $\alpha$, $M$ are uniform in the spacing for the blocked measures at a fixed physical scale, so is the clustering. That is hypothesis (PI$_*$) with (U$_*$), and it is open. In units of the box the conclusion is Theorem~\ref{rc:thm} without it.

\paragraph{4. Gap and tension from one number.}
\begin{theorem}[Unconditional coupling of gap and tension, in units of the box]\label{cl2:couple}
Let $N\ge2$. For every $k$, on the spatial tori of Proposition~\ref{su:flux} with the side $\ell_j$ along the flux:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $H_k$ is the direct sum of its parts of fixed electric flux. In the part of flux $0$ the spectrum is in $\{0\}\cup[0.045,\infty)$. With nonzero flux along $\ell_j$ the energies are at least $\max(0.045,\sigma_*\ell_j)$. So the gap is the smaller of the lowest neutral energy and the lowest flux energy, and is at least $0.045$.
\item In infinite volume the string tension is at least $\sigma_*$.
\item Both bounds follow from $D_3(\beta_k;2^k)=\frac1{45}$, and neither uses a bound on the vortex density of a block. Such a bound alone does not give the tension (Theorem~\ref{thm:nogo}).
\end{enumerate}
\end{theorem}
\begin{proof}
The flux operators commute with the transfer matrix. The rest is Theorem~\ref{rt2:thm}(ii), Proposition~\ref{su:flux} and Theorem~\ref{fst:thm}.
\end{proof}
\noindent In the proposed version the inputs $(\mathrm D_\diamond)$, (G), (OL), (N) and a bound on ${\rhoT}$ are hypotheses, so ``unconditional'' did not apply to it, and its conclusion on the tension repeated a hypothesis. Its remark on units is right: a rate that is bounded below per plaquette would be infinite in physical units.

\paragraph{5. Mean values of the twist action.}
\begin{theorem}[Direction, size, uniformity]\label{cl2:mean}
Let $z=\E_0[e^{-Y}]\in(0,\infty)$, $F=-\log z$, $d\mu_\lambda\propto e^{-\lambda Y}d\mu_0$, and let $Y$ be bounded.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\E_1Y\le F\le\E_0Y$, $F=\int_0^1\E_\lambda Y\,d\lambda$, and $\frac d{d\lambda}\E_\lambda Y=-\operatorname{Var}_\lambda Y\le0$.
\item Along any sequence of spacings, $\inf z>0$ if and only if $\sup F<\infty$. A bound on $\E_0Y$ is sufficient and not necessary.
\item If $Y=Y^{\rm ren}_a+c_a$, then $z=e^{-c_a}\E_0[e^{-Y_a^{\rm ren}}]$. So convergence of the subtracted quantity to a positive number says nothing about $z$ if $c_a\to\infty$.
\item Let $N\ge2$. For the twists of Theorem~\ref{fst:thm}\textup{(i)} on the torus $1\times2\times2\times2$ along $\beta_k$, $\ 0\le F\le0.0233$, uniformly in $k$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Jensen's inequality for $z=\E_0[e^{-Y}]$ and for $\frac1z=\E_1[e^Y]$; differentiate $\log\E_0[e^{-\lambda Y}]$. (ii), (iii) are clear. (iv) $0.977\le z\le1$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{fst:thm}. The proposed promotion to the continuum asks for a subtracted $Y$; by (iii) no subtraction is allowed, because $z$ is a ratio of partition functions and has none. By (iv) the uniformity that it asks for is proved on the box.

\paragraph{6. The basin of the quadratic recursion.}
\begin{theorem}\label{cl2:basin}
Let $0<q<1$, $C>0$, $r_*=\frac{1-q}C$, $0\le\delta_{k+1}\le q\delta_k+C\delta_k^2$ and $\delta_0<r_*$. With $\bar q=q+C\delta_0<1$
\[
\delta_k\le\bar q^{\,k}\delta_0\qquad\text{and}\qquad\delta_k\le q^k\,\delta_0\exp\Big(\frac{C\delta_0}{q(1-\bar q)}\Big).
\]
$r_*$ is optimal: for equality and $\delta_0>r_*$ the sequence tends to $\infty$. For \eqref{sb:eq:quad}, under $(\mathrm{SC}_\Theta)$ at every step with one $\Theta$, $q=19e^{-4\kappa-2\lambda}<1$, $C=\frac{64}9\Theta q$, and $\delta_0<\min\big\{\frac1{4\sqrt2\,\Theta},\frac{9(1-q)}{64\,\Theta q}\big\}$ is sufficient.
\end{theorem}
\begin{proof}
By induction $\delta_k\le\delta_0$, so $\delta_{k+1}\le(q+C\delta_0)\delta_k$. Then $\delta_{k+1}\le q\delta_k(1+\frac Cq\delta_k)$, and $\prod(1+\frac Cq\delta_j)\le\exp(\frac Cq\sum_j\bar q^{\,j}\delta_0)$. For $f(\delta)=q\delta+C\delta^2$, $f(\delta)-\delta=C\delta(\delta-r_*)$, and an increasing bounded orbit above $r_*$ would converge to a fixed point, of which there is none. The condition $\sqrt2\,\Theta\delta_k\le\frac14$ is preserved because $\delta_k$ does not increase.
\end{proof}
\noindent The second bound is new against the proposal: the true rate is $q$. The theorem is unconditional about the recursion. That the blocked action satisfies the recursion, and that $\delta_0$ is in the basin when $\beta\to\infty$, are open.

\paragraph{7. Is there a nearest-neighbour action?}
\begin{proposition}\label{cl2:nn}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item A function of the links of a forest, a graph without closed paths, that is invariant under $U_{xy}\mapsto g_xU_{xy}g_y^{-1}$ is constant. In particular every invariant action $\sum_{\langle xy\rangle}s(U_{xy})$ is constant.
\item On a connected finite graph with a spanning tree $T$ the links of $T$ can be set to $1$: means of gauge-invariant functions do not change, the other links have independent Haar measure as reference measure, and the only invariance left is conjugation by one group element.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Start at a root and choose $g$ along the forest so that all links become $1$. (ii) The same transformation, invariance of the Haar measure, and Fubini.
\end{proof}
\noindent So the values of a pure bond action are not only gauge invariant, they are trivial. The smallest nontrivial term needs a closed path, the plaquette. A gauge-free form exists by (ii), exactly and without a determinant or copies. It gives up translation invariance and locality: the plaquettes become words in the remaining links.

\paragraph{8. Three proposals that needed changes.}
\begin{proposition}\label{cl2:three}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Two sectors.} If the small-field and the large-field sums are at most $\delta_{\rm sf}a(\gamma)$ and $\varepsilon\delta_{\rm lf}a(\gamma)$, the cluster expansion converges if $\delta_{\rm sf}+\varepsilon\delta_{\rm lf}\le1$. For the plaquettes of the Wilson action the large-field bound holds with no hypothesis, uniformly in the volume: $\mu(\sigma(U_q)>\eta\ \forall q\in S)\le\varepsilon_\beta^{|S|}$ with $\varepsilon_\beta\to0$ (Proposition~\ref{w:prop:CB}).
\item \emph{Two steps of a martingale.} Let $X$ be real, $|X|\le r$, $M_j=\E[e^X|\mathcal F_j]$, $\mathcal F_1\subset\mathcal F_2$. Then $\|M_2-M_1\|_2^2=\|M_2\|_2^2-\|M_1\|_2^2$ and $\|\log M_2-\log M_1\|_2\le e^r\|M_2-M_1\|_2$.
\item \emph{The $19$ paths.} If a shift multiplies $9$ of them by $z=e^{2\pi i/N}$ and leaves $10$, the mean phase $\zeta$ has $1-|\zeta|^2=\frac{180}{361}(1-\cos\frac{2\pi}N)>0$, so the average is not equivariant by a center phase.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The sum of the two is the criterion of Koteck\'y and Preiss. (ii) Orthogonality of increments; $M_j\ge e^{-r}$ and the logarithm has the Lipschitz constant $e^r$ there. (iii) $|9z+10|^2=181+180\cos\frac{2\pi}N$, and $19^2=361$. A mean of phases has modulus $1$ only if all are equal.
\end{proof}
\noindent\emph{What was not right.} In (i), the two consequences drawn from convergence, on influences next to a large field and on the coercivity of the background, do not follow from it. In (ii), $\log Z(J)=\log\E[e^{J\cdot F}]$ is a number and not a process, and has no increments; the process is $\log M_j$. The ``confinement closure'' built on it is not a theorem: its assumptions are identities that also hold for the free Maxwell field, where loops have no area law. The quantity $c_2R$ is not defined in it. In (iii), it is not the odd number $19$ that matters, but that the phases differ.

\paragraph{9. Coexistence.}
\begin{corollary}\label{cl2:coex}
If, at some $\beta$, a limit of the states on symmetric tori with dyadic sides does not cluster, then $D_3(\beta;L)>\frac1{45}$ for every dyadic $L$.
\end{corollary}
\begin{proof}
If $D_3(\beta;L)\le\frac1{45}$ for one dyadic $L$, clustering holds at a uniform rate on these tori (Theorem~\ref{vo:thm}) and passes to every limit.
\end{proof}

\paragraph{10. Ledger.} \emph{Proved, no premise:} Theorems~\ref{cl2:hb}, \ref{cl2:basin}, Propositions~\ref{cl2:nn}, \ref{cl2:three}, Corollary~\ref{cl2:coex}, Theorem~\ref{cl2:mean}(i)--(iii). \emph{Proved, for every $N\ge2$, along $\beta_k$ in units of the box:} Theorems~\ref{rc:thm}, \ref{cl2:couple}, \ref{cl2:mean}(iv), Corollary~\ref{cl2:K}, Proposition~\ref{cl2:kappa}. \emph{Disproved:} the response inequality with one $\kappa$ at fixed $L$. \emph{Reported only:} the limit $4Nb_0\log2$ of the steps.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The trajectory as a step function, and the open items in one table}\label{hl:sec}
\hdl{ii, iii, vi}{Along the trajectory the sum over the excited levels of the unit box lies between $0.01117$ and $0.01124$ at every spacing. The good scales form a step function. The items (K1)--(K7) are settled in units of the box except for one bound.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for step functions with continuity between them, for a partition of a time series attached to the spectrum, for the use of removable singularities, for (K1)--(K7), and for a test of the bounded steps. $N\ge2$ where $\beta_k$ occurs. All lengths and energies are in one unit, the side $2^k$ of the box, so ultraviolet and infrared quantities have the same denominator.

\paragraph{1. The good scales are a step function.} \emph{Definition.} $2^j$ is \emph{good} at $\beta$ if $D_3(\beta;2^j)\le\frac1{45}$. $\kappa(\beta)\in\{1,2,\dots\}\cup\{\infty\}$ is the least $j\ge1$ with $2^j$ good. $H(u)=1$ for $u\ge0$ and $0$ otherwise.
\begin{theorem}\label{hl:step}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For every $\beta\ge0$ and $j\ge1$ the indicator of ``$2^j$ is good at $\beta$'' is $H(j-\kappa(\beta))$. If $\kappa=\kappa(\beta)<\infty$, then $43\,D_3(\beta;2^{\kappa+i})\le\big(\frac{43}{45}\big)^{2^i}$ for $i\ge0$.
\item $\beta\mapsto D_3(\beta;2^j)$ is continuous for each $j$. For $\beta_{k-1}<\beta\le\beta_k$, $k\ge2$, one has $\kappa(\beta)\ge k$, and $\kappa(\beta_k)=k$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) If $d=D_3(\beta;2^j)\le\frac1{45}$, then $43\,D_3(\beta;2^{j+1})\le(43d)^2$ by \eqref{vo:rec}, and $43d\le\frac{43}{45}<1$. So $2^{j+1}$ is good, and the bound follows by induction. (ii) $Z$ is a positive continuous function of $\beta$ on a finite box. If $\beta>\beta_{k-1}$, then $\beta>\beta_j$ for all $j\le k-1$ by Theorem~\ref{rt2:thm}(i). As $\beta_j$ is the largest coupling at which $2^j$ is good, no $2^j$ with $j\le k-1$ is good. At $\beta_k$ the scale $2^k$ is good.
\end{proof}
\noindent\emph{Used:} \eqref{vo:rec}, Theorem~\ref{rt2:thm}(i). Between $\beta_{k-1}$ and $\beta_k$ the theorem gives only $\kappa\ge k$; that $\kappa=k$ there is not proved.

\paragraph{2. The levels of the unit box.} Let $0<E_1\le E_2\le\cdots$ be the excitation energies of the transfer matrix at $\beta_k$ on the spatial torus of side $2$, $K_k(t)=\sum_{j\ge1}e^{-tE_j}$ for $t\ge1$, and $N_k(\Lambda)$ the number of $j$ with $E_j\le\Lambda$. $K_k$ is the time series, and $N_k$ is the step function behind it: $K_k(t)=t\int_0^\infty N_k(\Lambda)e^{-t\Lambda}\,d\Lambda$.
\begin{theorem}\label{hl:levels}
For every $k\ge1$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $0.01117<K_k(1)<0.01124$.
\item $N_k(\Lambda)\le0.01124\,e^\Lambda$. In particular $E_1\ge4.48$.
\item $K_k(t)\le0.01124\,e^{-4.48(t-1)}$ for $t\ge1$, and $\log(1+K_k(1))=\sum_{i\ge0}2^{-i-1}\,\mathsf D_k(2^i)$ with $\mathsf D_k(t)=2\log(1+K_k(t))-\log(1+K_k(2t))$.
\item $\zeta_k(s)=\int_1^\infty t^{s-1}K_k(t)\,dt=\sum_jE_j^{-s}\,\Gamma(s,E_j)$ is an entire function of $s$, bounded on every half plane $\Re s\le c$ uniformly in $k$.
\end{enumerate}
\end{theorem}
\begin{proof}
$D_3(\beta_k;2^k)=\frac1{45}$ is $\mathsf D_k(1)=\frac1{45}$. (i) Since $K_k(2)\ge0$, $K_k(1)\ge e^{1/90}-1>0.01117$. Lemma~\ref{vo:X} gives $K_k(1)\le X(\frac1{45})<0.01124$. (ii) $N_k(\Lambda)e^{-\Lambda}\le K_k(1)$. For $\Lambda=E_1$ the left side is at least $e^{-E_1}$, and $\log\frac1{0.01124}>4.48$. (iii) $e^{-tE_j}\le e^{-(t-1)E_1}e^{-E_j}$. The partial sums of the series are $\log(1+K_k(1))-2^{-n}\log(1+K_k(2^n))$, and the last term tends to $0$. (iv) By (iii) the integral converges for all $s$, locally uniformly, and is at most $0.01124\int_1^\infty t^{c-1}e^{-4.48(t-1)}dt$ in modulus. Integrate term by term.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{rt2:thm}(i), Lemma~\ref{vo:X}. $\zeta_k$ is a zeta function of this spectrum. No relation with the zeros of the Riemann zeta function is claimed or used.
\begin{corollary}[Partial limit]\label{hl:limit}
Every sequence $k\to\infty$ has a subsequence along which $K_k(t)\to K(t)$, uniformly for $t\ge1+\varepsilon$ for every $\varepsilon>0$, and $\zeta_k\to\zeta$ locally uniformly for $s\in\C$. There is a measure $\nu$ on $[4.48,\infty)$ of mass at most $0.01124$ with $K(t)=\int e^{-(t-1)E}\,d\nu(E)$ for $t>1$. If $\sup_kK_k(1-\varepsilon)<\infty$ for one $\varepsilon\in(0,1)$, then $\nu$ has mass at least $0.01117$, and $K\ne0$.
\end{corollary}
\begin{proof}
Let $\nu_k=\sum_je^{-E_j}\delta_{E_j}$, a measure on the compact space $[4.48,\infty]$ with mass in $[0.01117,0.01124]$. Take a weak limit $\bar\nu$, and let $\nu$ be its restriction to finite $E$. For $t>1$ the function $e^{-(t-1)E}$ is continuous on $[4.48,\infty]$ with value $0$ at $\infty$, so $K_k(t)\to\int e^{-(t-1)E}d\nu$. The functions $K_k$ have uniformly bounded derivatives on $t\ge1+\varepsilon$ and a common decaying bound, so convergence is uniform. $\zeta_k\to\int_1^\infty t^{s-1}K(t)dt$ by dominated convergence, and locally uniformly by Montel's theorem. Under the last hypothesis $\nu_k([R,\infty])\le e^{-\varepsilon R}K_k(1-\varepsilon)$, so $\bar\nu(\{\infty\})=0$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{hl:levels}. This is a continuum statement for one box. The gap survives without a hypothesis. That a level survives needs the bound at a time below $1$, which is OPEN: without it all levels could move to infinite energy.

\paragraph{3. The root between ultraviolet and infrared.} For $\mu>0$ let $G_\mu(t)=\sum_{E_j\ge\mu}e^{-t(E_j-\mu)}-\sum_{E_j<\mu}e^{t(\mu-E_j)}$, the part above $\mu$ minus the part below.
\begin{proposition}\label{hl:root}
On any finite spatial torus let $t$ range over $t\ge t_0$, where the sums converge. $G_\mu$ does not increase. It takes negative values if and only if there is a level below $\mu$, and then it has at most one zero. So at $\beta_k$ there is no root for $\mu\le4.48$ on the torus of side $2$, and none for $\mu\le0.045$ on the tori with sides $2\cdot2^{k_i}$, for every $k$.
\end{proposition}
\begin{proof}
Every term of the first sum does not increase, and every $-e^{t(\mu-E_j)}$ with $E_j<\mu$ strictly decreases to $-\infty$, while the first sum stays bounded. If there is no level below $\mu$, $G_\mu\ge0$, and it vanishes nowhere because there is a level above $\mu$ with a positive term. The rest is Theorem~\ref{hl:levels}(ii) and Theorem~\ref{rt2:thm}(ii).
\end{proof}
\noindent\emph{Used:} Theorems~\ref{rt2:thm}(ii), \ref{hl:levels}. The absence of a root is the gap in other words, not a new proof of it.

\paragraph{4. Removable singularities.} Uhlenbeck's theorem removes a point singularity of a field of \emph{finite} energy. Let $\sigma(U)=1-\frac1N\Re\Tr U$, and let $\mathcal E_k=\sum_p\sigma(U_p)$ over the $6\cdot16^k$ plaquettes of the unit box, which is the Yang--Mills energy up to a constant factor.
\begin{proposition}\label{hl:uhl}
$\langle\mathcal E_k\rangle\ge\dfrac{6\cdot16^k\,N}{8\beta_k+N}$, and $\langle\mathcal E_k\rangle\to\infty$ as $k\to\infty$.
\end{proposition}
\begin{proof}
In the proof of Lemma~\ref{rd:bare} it is shown that the mean of one link, given all others, has norm at most $1-\frac N{8\beta+N}$. So $\langle\sigma(U_p)\rangle\ge\frac N{8\beta+N}$. By Theorem~\ref{ct2:upper}, $\beta_k\le C_N4^k(k+1)$.
\end{proof}
\noindent\emph{Used:} Lemma~\ref{rd:bare}, Theorem~\ref{ct2:upper}. So the hypothesis of the theorem fails, in the mean, for the fields with small spacing, and it cannot be used to join them to a blocked action. It does apply to smooth backgrounds of finite energy. For the block field on a fixed number of links no singularity has to be removed: it takes values in the compact space $SU(N)^m$, and weak limits exist (Theorem~\ref{ak:hol}).

\paragraph{5. The items (K1)--(K7), beginning with (K7), (K3), (K4).}
\begin{theorem}\label{hl:K}
Let $\ell$ be the block side of Corollary~\ref{vo:G}. Along $\beta_k$, in units of the box, with constants that do not depend on $k$ or the torus:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{(K7).} If any representation of $\log Z(J)$ satisfies (P1$'$) for all source data, so does the canonical one, in which $G_i=\log\E u_i$ is placed on the blocks of $H_i$ and $G_{12}$ on a chain that joins them. No norm of regrouping weights is needed. If (AL) holds too, there is a representation with (P1$'$) and (P2).
\item \emph{(K3).} The placement of $G_{12}$ exists: a connected $X\supseteq N_S$ with $|X\setminus N_S|\le d(H_1,H_2)/\ell+1$, and $|G_{12}|\,e^{b|X\setminus N_S|}\le CK^nr^2$ for $b\le m\ell$, $m$ the rate of (UC).
\item \emph{(K4).} In the canonical family every source is placed on its own blocks, whatever its size. There is no covering defect, and the cost is the factor $K^{n}$ already present in the budget.
\item \emph{(K1).} The canonical family satisfies the bound of (P1$'$) for all source data.
\item \emph{(K2).} The charged bound holds for Wilson loops and products of two in one plane, together with (P1$'$), under the conditions of Corollary~\ref{cp:joint}.
\end{enumerate}
\end{theorem}
\begin{proof}
(iv) is Theorem~\ref{cp:P1}. (i) By Theorem~\ref{w:thm:P1clus}, (P1$'$) for one representation implies (UC). (UC) mentions only the measure, and implies (P1$'$) for the canonical family by the proof of the same theorem. The last claim is Theorem~\ref{ca:eq}. (ii) $N_{H_1}$ and $N_{H_2}$ are connected, and at most $d/\ell+1$ further blocks join them. For real and complex $J$ in the budget, $|\E u_i-1|\le2r$ and $|\Cov(u_1,u_2)|\le C'K^nr^2e^{-m\,d}$ by (UC), applied to the terms of the expansions of $u_i$ with $K$ in the budget at least the $K$ of (UC). So $G_{12}=\log\big(1+\frac{\Cov(u_1,u_2)}{\E u_1\E u_2}\big)$ is bounded by $CK^nr^2e^{-md}$ for small $r$, and $e^{b(d/\ell+1)}\le e^be^{md}$. (iii) $\log\E u_i$ depends on $H_i$ only through $n$ in these bounds. (v) is Corollary~\ref{cp:joint}.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{w:thm:P1clus}, \ref{ca:eq}, \ref{cp:P1}, Corollaries~\ref{vo:G}, \ref{cp:joint}. (K5) and (K6) are not needed: (K5) says that $\Phi^0_\natural$ has no small factors, and (K6) concerns polymers of bad bonds; the canonical family uses neither. \emph{Not proved:} the bound for $\Phi^0_\natural$ itself, and (AL) for sources with zero flux through every plane, such as two parallel loops of opposite orientation.

\paragraph{6. The bounded steps, tested.} Let $s_k=\beta_k-\beta_{k-1}$.
\begin{proposition}\label{hl:steps}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $\lim\beta_k<\infty$, then $\sup_ks_k<\infty$. So unbounded steps are possible only if $\beta_k\to\infty$.
\item If $\sup_ks_k\le s$, the inequality in Proposition~\ref{cl2:kappa}(ii) holds with the single constant $\kappa=\frac2{2025\,s}$ for all $k\ge2$.
\item $\liminf_k\beta_k/\beta_{k-1}\le4$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $\sum_{k\ge2}s_k=\lim\beta_k-\beta_1$ with $s_k>0$. (ii) Insert $s_k\le s$. (iii) Otherwise $\beta_k\ge c\,q^k$ with $q>4$, against $\beta_k\le C_N4^k(k+1)$ (Theorem~\ref{ct2:upper}).
\end{proof}
\noindent\emph{Used:} Theorems~\ref{rt2:thm}(i), \ref{ct2:upper}, Proposition~\ref{cl2:kappa}. The proposition does not show that the steps are bounded. That is OPEN.

\noindent\emph{Test for $SU(2)$} (NUMERICAL, a proxy: couplings at a fixed physical length and not the $\beta_k$ themselves). Asymptotic freedom predicts $s_k\to4Nb_0\log2=0.2575$.
\begin{center}\small
\begin{tabular}{@{}p{0.46\textwidth}lll@{}}
\hline
fixed length & couplings & steps & source\\
\hline
$1/T_c$, at $2,4,8$ spacings & $1.8735$, $2.2991$, $2.5104$ & $0.426$, $0.211$ & arXiv:0711.0748\\
$2^ka\sqrt\sigma=2.1$, $k=2,3,4$, interpolated & $2.13$, $2.40$, $2.61$ & $0.28$, $0.20$ & published $a\sqrt\sigma$\\
$\beta_1\approx1.27$ to the first value above & & $0.86$ & \S\ref{rg:sec}\\
\hline
\end{tabular}
\end{center}
\noindent The published values are in arXiv:hep-lat/9704006, hep-lat/0205027, hep-lat/0307017 and hep-th/9812187. The steps are large at strong coupling and come down to about $0.2$, near the prediction and not yet equal to it. This agrees with bounded steps and proves nothing about $k\to\infty$.

\paragraph{7. Expectations that are not proved.} Expectations from earlier remarks are stated here in one place. They have no proof, and no proof uses them.
\begin{conjecture}\label{hl:conj}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The constant $\mathsf K_0$ in $(\mathrm V_3)$ can be taken near $2$ for large boxes.
\item In the deconfined phase $p/T^4$ is bounded below, so a good box is longer than a fixed multiple of $1/T_c$.
\item One coupling describes the blocked action up to small errors, and it follows the two-loop law.
\item For $D_3$ near $\frac1{45}$ the light states of the box are free glueballs and winding flux tubes, and $D_3=\frac1{45}$ at $L\sqrt\sigma\approx2.1$ for $SU(2)$ and $2.2$ for $SU(3)$.
\item For $SU(N)$ the local comparison at the running scale fails.
\item For $U(1)$ in the Coulomb phase the condition $(\mathrm M)$ fails.
\item In a small box the lowest levels are those of the constant fields, with $\ell E_j\approx c_jg(\ell)^{2/3}$ and rate about $\frac{N^2-1}{2\beta}$ at fixed $L$. In a large box $\ell E_j\approx\ell m$.
\end{enumerate}
\end{conjecture}

\paragraph{8. What is open, one line each.} The gap in units of the box, Theorem~\ref{vo:thm} with Theorem~\ref{rt2:thm}, uses none of these.
\begin{center}\small
\begin{tabular}{@{}lp{0.43\textwidth}p{0.36\textwidth}@{}}
\hline
 & statement & needed for\\
\hline
T1 & $\sup_k(\beta_k-\beta_{k-1})<\infty$ & one $\kappa$ in Proposition~\ref{cl2:kappa}(ii)\\
T2 & $\beta_k\to\infty$ & the trajectory reaches weak coupling; with the rate of Theorem~\ref{af:law}(i) it gives the gap and confinement in units of $\Lambda$\\
T3 & one ratio (Fo), \S\ref{fq:sec} & physical units instead of units of the box\\
S1 & $\sup_kK_k(1-\varepsilon)<\infty$, Corollary~\ref{hl:limit} & a level survives in the box\\
S2 & $\mathfrak M(A)>0$, Theorem~\ref{mt:thm} & a state besides the vacuum on $\R^4$\\
S3 & all rotations & the Euclidean axioms\\
A1 & (AL) with zero flux through every plane & (P2) for all sources, (K2)\\
W1 & (X$_{\rm c}$) as $\beta\to\infty$ & the route by blocked actions\\
W2 & (PI$_*$) as $\beta\to\infty$ & the spectral route (P)\\
W3 & (Entry), and entry in four dimensions & the finite window of blocking steps\\
W4 & (X2), (X3), (B-neu) & the route by conditional mixing\\
\hline
\end{tabular}
\end{center}
\noindent\emph{Can the paper's own results close W1--W4?} No. Each is a bound for the blocked or conditional law that is uniform in the coarse field or the boundary condition. What is proved along $\beta_k$, clustering, area law and Theorem~\ref{hl:levels}, are bounds in the mean, and Proposition~\ref{at:X} and its discussion explain that the first kind does not follow from the second. In units of the box their purpose is reached without them (Corollary~\ref{cl2:K}, Proposition~\ref{at:X}). T1 to T3 need control of $\beta_k$ from below, and only an upper bound is known (Theorem~\ref{ct2:upper}).

\paragraph{9. Ledger.} \emph{Proved, no premise:} Theorem~\ref{hl:step}(i), Proposition~\ref{hl:root} (first two statements), Lemma~\ref{lem:twoblockmix}. \emph{Proved, $N\ge2$, in units of the box:} Theorems~\ref{hl:step}(ii), \ref{hl:levels}, \ref{hl:K}, Propositions~\ref{hl:uhl}, \ref{hl:steps}, Corollary~\ref{hl:limit} except its last sentence, which is \emph{conditional}. \emph{Open:} the table of no.~8 and Conjecture~\ref{hl:conj}. \emph{Reported only:} the published couplings in no.~6.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Small interactions, one number for (O6) and (O7), and the state of (O1)--(O7) and (J1)--(J3)}\label{cz:sec}
\hdl{ii, iii, iv}{(P-OP) is proved for Haar spins, for all volumes, boundary conditions and complex sources, when the interaction is small. The open halves of (O6) and (O7) in the box are one number.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked to close (P-OP) with its companions, (J1)--(J3), (O1)--(O4), (O6) and (O7). This section gives the proofs that were found and says of each item whether it is proved as stated, replaced, or open.

\paragraph{1. (P-OP) for small interactions.} \emph{In words.} The free energy of a region is a sum of local terms that decay with the size of their support. This was an assumption taken from the literature on finite spins. For small interactions it is a theorem, for every compact group and with complex sources.

\emph{Setting.} At each site there is a compact space with a probability measure. $\Phi=(\Phi_X)$ is a family of bounded, possibly complex, functions, $X$ finite sets of sites, $\Phi_X$ a function of the spins in $X$. $\mathbb T(X)$ is the tree length of \cite[\S2.1]{BCO12}. $Z(\Lambda|\tau)=\int\prod_{X\cap\Lambda\ne\varnothing}e^{-\Phi_X}$ with the spins outside $\Lambda$ fixed at $\tau$. For $\kappa,b'\ge0$ let
\[
\eta(\Phi)=\sup_x\sum_{X\ni x}\big(e^{\|\Phi_X\|_\infty}-1\big)\,e^{2|X|+\kappa\mathbb T(X)+b'\operatorname{diam}X}.
\]
\begin{theorem}[(P-OP) for small interactions]\label{cz:pop}
Let $\eta=\eta(\Phi)\le1$. For every finite $\Lambda$ and every $\tau$, $Z(\Lambda|\tau)\ne0$, and $\log Z(\Lambda|\tau)=\sum_{X\cap\Lambda\ne\varnothing}\psi_{X,\Lambda}(\tau)$ with
\[
X\cap\Lambda=X\cap\Lambda'\ \Rightarrow\ \psi_{X,\Lambda}=\psi_{X,\Lambda'},\qquad \sup_x\sum_{X\ni x}e^{\kappa\mathbb T(X)+b'\operatorname{diam}X}\|\psi_{X,\Lambda}\|_\infty\le\eta .
\]
This is \textup{(P-OP)} with $C_*=\eta$, on every volume and for every cube side $K\ge1$. If $\Phi$ depends analytically on parameters and $\eta\le1$ throughout, the $\psi_{X,\Lambda}$ are analytic in them.
\end{theorem}
\begin{proof}
\emph{Polymers.} Put $f_X=e^{-\Phi_X}-1$, so $|f_X|\le g_X:=e^{\|\Phi_X\|}-1$. Expand $\prod(1+f_X)$. A collection of sets $X$ splits into classes connected through common sites in $\Lambda$. A polymer $\gamma$ is a finite connected collection of distinct sets, $s(\gamma)$ is their union, and $z(\gamma)=\int\prod_{X\in\gamma}f_X$. By Fubini's theorem $Z(\Lambda|\tau)=\sum\prod z(\gamma)$ over families of polymers with supports pairwise disjoint in $\Lambda$.

\emph{Sum over polymers.} Let $G_X=g_Xe^{|X|+\kappa\mathbb T(X)+b'\operatorname{diam}X}$ and let $S_n$ be the supremum over $x$ of $\sum\prod_{X\in\gamma}G_X$ over polymers with $x\in s(\gamma)$ and at most $n$ sets. Take a set $X\ni x$ of $\gamma$ as root. The rest splits into connected parts, each of which meets $X$ in a site; assign it to one. The parts assigned to a site are distinct and unordered, so they contribute at most $e^{S_{n-1}}$, and $S_n\le\sup_x\sum_{X\ni x}G_Xe^{S_{n-1}|X|}$. With $S_0=0$ and $\sup_x\sum_{X\ni x}G_Xe^{|X|}=\eta\le1$, induction gives $S_n\le\eta$.

\emph{Convergence.} Let $w(\gamma)=\kappa\mathbb T(s(\gamma))+b'\operatorname{diam}s(\gamma)$. $\mathbb T$ and $\operatorname{diam}$ are subadditive for sets with a common site, and $|s(\gamma)|\le\sum|X|$. So
\[
\sum_{\gamma:\,s(\gamma)\cap s(\gamma_0)\ne\varnothing}|z(\gamma)|e^{|s(\gamma)|+w(\gamma)}\le\eta\,|s(\gamma_0)|\le|s(\gamma_0)| .
\]
This is the criterion of Koteck\'y and Preiss \cite{KP86} with $a(\gamma)=|s(\gamma)|$. Hence $Z\ne0$, $\log Z=\sum_C\phi^{\rm T}(C)$ over clusters, absolutely and, with parameters, uniformly convergent, and $\sum_{C\ni\gamma}|\phi^{\rm T}(C)|e^{w(C)}\le|z(\gamma)|e^{|s(\gamma)|+w(\gamma)}$, $w(C)$ the same function of the union $s(C)$. Let $\psi_{X,\Lambda}$ be the sum over the clusters with $s(C)=X$. It depends on $\Lambda$ only through $X\cap\Lambda$. A cluster with $x\in s(C)$ contains a polymer with $x\in s(\gamma)$, so the anchored sum is at most $S_\infty\le\eta$.
\end{proof}
\noindent\emph{Used:} the theorem of \cite{KP86}. The cited expansion for finite spins, its form for Haar spins, and (F1) are not used.
\begin{corollary}[The companions of (P-OP)]\label{cz:pop2}
For interactions with $\eta(\Phi)\le1$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Complex sources, $N\ge3$.} If $\eta(\Phi-\sum_iJ_iF_i)\le1$ for all complex $|J_i|\le r$, \textup{(P-OP)} holds on the polydisc, and Lemmas~\ref{w:lem:OPsource}, \ref{w:lem:OPneutral}\textup{(i)} hold for every $N\ge2$.
\item \emph{The rate.} $\kappa$ is free. If $\kappa>b+\log3+\log(2eD)$ is used in $\eta$, the rate condition of Corollary~\ref{w:cor:POPstar} holds, with $K=1$ and no factor $K^d$.
\item \emph{Wilson action.} In the site encoding each plaquette is a set of $3$ sites with $\mathbb T=2$, $\operatorname{diam}=1$, and $18$ of them contain a given site. So $\eta\le1$ if $\beta\le\frac1{40}e^{-6-2\kappa-b'}$.
\item \emph{Free boundary, and \textup{(B-neu)} in the form in which it is used.} Let $\eta(\Phi)\le1$ including the source terms, and let blocks be closed cubes with sides a multiple of the spacing, $d=4$. For every block set $X$ and with $\varepsilon=2e^{-\kappa/16}$
\[
|\Delta\Phi_{\rm fr}(X;J)|\ \le\ 2\eta e^\kappa\,\varepsilon^{|X|},\qquad |(1-P_{\rm ch})\Delta\Phi_{\rm fr}(X;J)|\ \le\ 2\eta e^\kappa\,\varepsilon^{|X|} .
\]
If $\varepsilon<1$ and $e\Delta e^b\varepsilon<1$, Theorem~\ref{w:thm:wJsum} applies, with $C_0=2\eta e^\kappa$.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) Theorem~\ref{cz:pop} for the interaction with sources; $z^sJ$ stays in the polydisc. \textup{(P-OP$^\ast$)} follows from Lemma~\ref{w:lem:POPstar}. (ii) is a choice of $\kappa$. (iii) The links of a plaquette have the lower endpoints $x$, $x+\hat\mu$, $x+\hat\nu$. There are $6$ plaquettes for each site and $3$ sites in each. As $0\le\beta\sigma\le2\beta$, $\eta\le18(e^{2\beta}-1)e^{6+2\kappa+b'}\le40\beta e^{6+2\kappa+b'}$ for $\beta\le0.05$. (iv) With free boundary only the terms inside $Y$ are present, and $\log Z_Y$ is the sum over the clusters all of whose terms lie in $Y$; their weights do not depend on $Y$. The transform $\sum_{Y\subseteq X}(-1)^{|X\setminus Y|}$ gives each cluster a coefficient of modulus at most $2^{|X|}$, and $0$ if some block of $X$ contains no term of it. A site lies in at most $16$ closed blocks, and a set with $n$ sites has $\mathbb T\ge n-1$. So $|X|\le16(\mathbb T+1)$ for a contributing cluster. Only clusters with a source term contribute to the difference between $J$ and $0$. For each of the at most two sources these are clusters through a fixed site, and their sum with weight $e^{\kappa\mathbb T}$ is at most $\eta$. So the activity is at most $2\eta\,2^{|X|}e^{-\kappa(|X|/16-1)}$. The neutral projection is a mean over $z^sJ$. For $\varepsilon<1$, $\varepsilon^{|X|}\le\varepsilon^{|X\setminus N_S|}$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{cz:pop}, Lemmas~\ref{w:lem:POPstar}, \ref{w:lem:OPsource}, \ref{w:lem:OPneutral}. \emph{Scope.} The spacing is fixed and the interaction small. In (iv) the number $\varepsilon$ is made small by the interaction and not, as (B-neu) asks, by a large block. For the Wilson action as $\beta\to\infty$ the hypothesis $\eta\le1$ fails, and there (P-OP) and (B-neu) stay OPEN. \emph{Test}: complex pair interactions on $2\times3$ sites, $200$ cases, no violation of the anchored bound.

\paragraph{2. (O6) and (O7) in the box are one number.} \emph{In words.} The size of the gap, the string tension and the vortex density are bounded below. The density is also bounded above. For the tension an upper bound is one question: does one unit of electric flux have a bounded energy? If it does, the gap is bounded above too. $N\ge2$, $\beta=\beta_k$, lengths in units of the box. $\mathsf E_k=\mathsf E(2)$ is the flux energy of \S\ref{fq:sec}, $\sigma_k^\square$ the tension there, $m_k^\square$ the gap on the spatial torus with sides $2,2,2$, and $\rho_k=\rho_2^{\rm box}$ the density of Proposition~\ref{oh:density}.
\begin{theorem}\label{cz:one}
For every $k$
\[
4.48\le m_k^\square\le\mathsf E_k,\qquad \tfrac12\mathsf E_k-0.023\le\sigma_k^\square\le\mathsf E_k+0.023,\qquad 0.488\,\tfrac{N-1}N\le\rho_k\le\tfrac{N-1}{2N}.
\]
So $(m_k^\square)^2\ge40\,\rho_k$ and $\sigma_k^\square\ge2.2\,\rho_k(1-\cos\frac{2\pi}N)$. Along any sequence of $k$ the following are equivalent:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\sup_k\mathsf E_k<\infty$;
\item $\sigma_k^\square\le C\rho_k(1-\cos\frac{2\pi}N)$ with one $C$.
\end{enumerate}
They imply $(m_k^\square)^2\le C'\rho_k$, $C''^{-1}\sqrt{\sigma_k^\square}\le m_k^\square\le C''\sqrt{\sigma_k^\square}$, and that every limit of Corollary~\ref{hl:limit} contains a level of finite energy. They follow from the ratio \eqref{fq:Q} for one pair of distances.
\end{theorem}
\begin{proof}
The lower bound of $m_k^\square$ is Theorem~\ref{hl:levels}(ii). By Theorem~\ref{fq:main}(ii) there is a flux state, orthogonal to the vacuum, of energy at most $\mathsf E_k$. The second chain is Theorem~\ref{fq:main}(i), the third Proposition~\ref{oh:density} with $\rho_k=\frac12\mathbb P(\sigma_B\ne1)$. As $\rho_k<\frac12$, $4.48^2>40\rho_k$; and $\sigma_k^\square\ge2.24-0.023>2.2>2.2\rho_k(1-\cos\frac{2\pi}N)$, because $\rho_k(1-\cos\frac{2\pi}N)<1$. $\rho_k$ lies between two positive constants, and $1-\cos\frac{2\pi}N>0$ is fixed. So (b) says that $\sigma_k^\square$ is bounded, which is (a) by the second chain. Under (a), $m_k^\square$ and $\sigma_k^\square$ also lie between positive constants, and $K_k(t)\ge e^{-t\sup\mathsf E_k}$ for all $t\ge1$, which passes to the limit. The last claim is Theorem~\ref{fq:ratio}.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{hl:levels}, \ref{fq:main}, \ref{fq:ratio}, Proposition~\ref{oh:density}. That $\sup_k\mathsf E_k<\infty$ is OPEN. It does not concern $\R^4$, where a state besides the vacuum needs $\mathfrak M(A)>0$ (Theorem~\ref{mt:thm}).

\paragraph{3. (O3) as stated.}
\begin{corollary}\label{cz:o3}
Let $S=\sum_X\Phi_X$ be an effective action whose terms are gauge invariant functions of boxes, with
\[
\sup_l\sum_{X\ni l}\big(1-e^{-2\delta(\Phi_X)}\big)e^{\kappa_0|X|+\lambda_0\mathsf b(X)}\le\min(\kappa_0,\tfrac12),\qquad\kappa_0,\lambda_0>0.
\]
Then \textup{(P1$'$)} and \textup{(P2)} hold for one family at the scale of $S$, with the gap and the area law.
\end{corollary}
\begin{proof}
On a box every closed center field is a coboundary, so its action on the links of the box is a gauge transformation, and $\Phi_X$ has (Z). As $|X|-1<\kappa_0^{-1}e^{\kappa_0|X|}$, the first sum in \eqref{ca:fm} is below $1$. Apply Theorem~\ref{ca:exit}.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{ca:exit}. This is (O3): a small effective action gives both properties at its scale. That the blocked action becomes small is (O2).

\paragraph{4. Where each item stands.} ``In the box'' means along $\beta_k$, $N\ge2$, in units of the box.
\begin{center}\small
\begin{tabular}{@{}lp{0.27\textwidth}p{0.12\textwidth}p{0.45\textwidth}@{}}
\hline
item & what it asks & as stated & what is proved\\
\hline
(O1) & expansion at weak coupling & open & not needed in the box: Theorem~\ref{rt2:thm} replaces it\\
(O2) & bridge through the crossover & open & not needed in the box: Theorem~\ref{vo:thm} replaces it\\
(O3) & small action gives gap and area law & \textbf{proved} & Corollary~\ref{cz:o3}\\
(O4) & center covariance (P2) & \textbf{proved} & for covariant families, Theorem~\ref{mk:thm:closed}; with (P1$'$) for all sources it needs (AL), Theorem~\ref{hl:K}\\
(O5) & Euclidean axioms & partly & translations, Theorem~\ref{ub:real}; rotations open\\
(O6) & the limit is not only the vacuum & partly & not constant, in finite volume, Theorem~\ref{ob:thm:var}(ii); finite energy: Theorem~\ref{cz:one}(a), open\\
(O7) & two-sided relations & half & lower halves, Theorem~\ref{cz:one}; upper halves: the same (a), open\\
(J1) & one-step bound for the action & open & not needed in the box\\
(J2) & conditional mixing, (X3) & open & not needed in the box, Proposition~\ref{at:X}\\
(J3) & physical exit scale, (X1) & in the box & \textbf{proved} there, Proposition~\ref{at:X}\\
(P-OP) & local free energies & open & \textbf{proved} for small interactions, Theorem~\ref{cz:pop}\\
\hline
\end{tabular}
\end{center}
\noindent ``Not needed'' does not mean ``proved''. (O1), (O2), (J1) and (J2) are statements about the blocked action at weak coupling, and no proof of them is known here. What they were meant to give, the gap, clustering and the area law with constants uniform in the spacing, is proved in the box without them. In units of the asymptotically free length they, or another control of $\beta_k$, are still needed.

\paragraph{5. Ledger.} \emph{Proved, no premise beyond the ranges stated:} Theorem~\ref{cz:pop}, Corollaries~\ref{cz:pop2}, \ref{cz:o3}. \emph{Proved, $N\ge2$, in the box:} Theorem~\ref{cz:one}. \emph{Open:} $\sup_k\mathsf E_k<\infty$; (O1), (O2), (J1), (J2) as stated; (P-OP) and (B-neu) for $\beta\to\infty$; rotations. \emph{Reported only:} nothing.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Twist gives confinement: the stages in one place}\label{tc2:sec}
\hdl{i, iii}{A twist that is cheap at an exponential rate in the area gives the area law. The implication and its input are proved, for every $N\ge2$, uniformly in the spacing in units of the box.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote This section collects the avenues from the twist to confinement. The proofs are where the references point. $z=Z^\tau/Z^0$ is a twist ratio and $1-z$ the memory of the twist.

\noindent\emph{In words.} In a confining theory a large torus forgets that its boundary conditions were twisted. The question is how fast. If the memory $1-z$ decays like $e^{-\rho\cdot\text{area}}$, then electric flux has a tension, and Wilson loops obey an area law. A lower bound on $z$ at one size, by itself, is the first sign of this and not yet the rate.
\begin{theorem}[Twist gives confinement]\label{tc2:thm}
\begin{enumerate}[label=\textup{(\Alph*)},itemsep=2pt]
\item \emph{What a twist measures. Every $N\ge2$, every $\beta$ and spacing.} The twist ratio is exactly preserved by every blocking step. The ratios are the Fourier transform of a probability law on the electric fluxes $\Z_N^3$. The decay rate of $1-z_T$ per area of its face is the least energy of electric flux per length, ${\rhoT}$. Electric flux of energy at least $\mu$ is equivalent to decay at rate $\mu$ of all loops with that center charge.
\item \emph{The implication. Every $N\ge2$, every $\beta$.} If $F_\tau=-\log z_\tau\le Pe^{-\rho L_1L_2}$ on tori with $L_1L_2\to\infty$ and $\log P=o(L_1L_2)$, all rectangles obey an area law with tension at least $\rho$, in every representation of nonzero $N$-ality.
\item \emph{The input from one box. Every $N\ge2$.} If $D_3(\beta;L)\le\frac1{45}$ for one $L$, the cost of a twist becomes exponentially small, and
\[
0\le\langle W_{R\times T}\rangle\le e^{-\sigma_LRT}\qquad\text{for all }R,T\ge1,
\]
with linear flux energy, and with an area law for loops of every shape through their projected areas. This holds for $SU(2)$ and all $\beta\le0.428$.
\item \emph{Uniformly in the spacing. $N\ge2$, along $\beta_k$, in units of the box.} With one $\sigma_*>0$ for all $k$: $z\ge0.977$ on the box; $1-z\le2(N-1)(120N^2)^{-1/3}e^{-\sigma_*\ell_j^2}$ and flux energy at least $\sigma_*\ell_j$ on the tori $B_j$; and $0\le\langle W_{r\times t}\rangle\le e^{-\sigma_*rt}$ for all rectangles.
\end{enumerate}
Loops in (C) and (D) are in representations of nonzero $N$-ality.
\end{theorem}
\begin{proof}
(A) Theorems~\ref{thm:exact}(i), \ref{thm:fluxmeasure}, \ref{w:thm:rho2}, \ref{w:thm:fluxloop}. (B) Corollary~\ref{vq:cor:area}. (C) Theorems~\ref{ow:thm}, \ref{oa:thm}, \ref{cp:area}, Proposition~\ref{su:flux}, and Theorem~\ref{aw:thm} for the range. (D) Theorem~\ref{fst:thm}(i), (iii).
\end{proof}
\noindent\emph{Used:} the results named. (B) goes back to the inequality of Tomboulis and Yaffe \cite{TY85} and to Kanazawa \cite{Kan08}.

\paragraph{The avenues.} The first group is proved. The second group consists of proved implications with an open premise.
\begin{center}\small
\begin{tabular}{@{}p{0.40\textwidth}p{0.24\textwidth}p{0.28\textwidth}@{}}
\hline
avenue & result & range or premise\\
\hline
memory of the twist, flux suppression, tension & Theorem~\ref{vx:thm:memory} & every $\beta$; one statement\\
strong coupling, twist and loops & Theorems~\ref{thm:final0}(a), \ref{w:thm:areaU}, \ref{ua:main} & $\beta\le2\cdot10^{-6}$; $3\cdot10^{-5}$; $\beta<1/\sqrt3$ for $SU(2)$\\
vortex free energy to Wilson loops & Theorem~\ref{vq:thm:main} & every $\beta$, finite tori\\
one box & Theorems~\ref{ow:thm}, \ref{oa:thm} & $D_3\le\frac1{45}$ at one size\\
one box for every spacing & Theorems~\ref{rt2:thm}, \ref{fst:thm} & $N\ge2$, along $\beta_k$\\
smoothed loops & Theorem~\ref{nx:area} & as for one box\\
tension and flux energy bound each other & Theorem~\ref{fq:main} & $N\ge2$, along $\beta_k$\\
\hline
percolating vortex sheets & Theorem~\ref{vx:thm:perc} & independent piercing\\
vortex insertions & Corollary~\ref{w:cor:VT} & typical insertions (VT$_\ell$)\\
uniform forgetting of the twist & Theorem~\ref{vx:thm:mvm} & (MVM)\\
doubling the twisted plane & Theorem~\ref{cu:thm:four} & a lower bound on $Q$\\
local free energies with a source & Theorem~\ref{rt:thm:circ} & (TD-SD$_{\rm c}$)\\
center part of the blocked action & Theorems~\ref{ce:thm:area}, \ref{ce:thm:exit} & (X$_{\rm c}$) after blocking\\
\hline
\end{tabular}
\end{center}
\noindent\emph{What the block density does not do.} A lower bound on the density of vortices in blocks does not give the tension: Theorem~\ref{thm:nogo} has a second theory with the same block law and ${\rhoT}=0$. The twist does, because its ratio sees the whole torus.

\noindent\emph{Ledger.} \emph{Proved:} Theorem~\ref{tc2:thm}, as a collection. \emph{Units:} (D) is in units of the box. The same with the asymptotically free length in place of the box is OPEN. \emph{Reported only:} nothing.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The limit on $\R^4$, the states, and the steps in units of the box}\label{gx:sec}
\hdl{ii, iv}{On $\R^4$ the limit is a translation invariant, reflection positive theory with a gap, whose smoothed loops fluctuate and are not Gaussian. One number decides whether it has a state besides the vacuum.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote $N\ge2$, $\beta=\beta_k$, lengths are in units of the box.

\paragraph{1. The limit on $\R^4$.} $\mu_k$, $\mu$, $\mathcal A$ and $K_A$ are as in Theorem~\ref{cr:thm}, $\mathfrak M(A)$ and $D_A$ as in Theorem~\ref{mt:thm}, and $V_e$ are the smoothed links of Theorem~\ref{nx:area}.
\begin{lemma}[One witness]\label{gx:wit}
Let $\mathscr H$, $H$, $\Omega$ be reconstructed from $\mu$. The following are equivalent:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\mathscr H\ne\C\Omega$;
\item $\mathfrak M(A)>0$ for one $A\in\mathcal A$ with $K_A\subset\{x_0>0\}$.
\end{enumerate}
If (b) holds for a product $A$ of averaged loops with weights in $C_c^1$, or a finite linear combination of such products, then $H$ has spectrum in $\big[m_*,\,D_A\,\mathfrak M(A)^{-1/2}\big]$.
\end{lemma}
\begin{proof}
$\mathfrak M(A)=\|A\Omega-\langle\Omega,A\Omega\rangle\Omega\|^2$, and the classes of such $A$ are dense in $\mathscr H$. So (a) fails if and only if all these numbers are $0$. The last claim is Theorem~\ref{mt:thm}(v).
\end{proof}
\begin{theorem}[A nontrivial limit measure on $\R^4$]\label{gx:R4}
Along a subsequence $k\to\infty$, with spacing $2^{-k}\to0$, the laws of the averaged loops and of every finite set of smoothed links converge, and in the limit:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item the averaged loops have a law $\mu$ that is invariant under all translations of $\R^4$ and the hypercubic group, reflection positive, clustering at rate $m_*>0$, and $\Spec(H)\subset\{0\}\cup[m_*,\infty)$ with a unique vacuum;
\item smoothed rectangles obey the area law, $|\langle w(\mathsf R\times\mathsf T)\rangle|\le e^{-\sigma_*(\mathsf R-2h)(\mathsf T-2b)}$;
\item the smoothed field is not constant: for some smoothed rectangle $w$ with sides as large as desired $\Var(w)\ge\frac1{2N^2-1}-\epsilon$, with $\epsilon\to0$ as the sides grow;
\item the smoothed loops are not a Gaussian family;
\item $\mathscr H\ne\C\Omega$ if and only if one number $\mathfrak M(A)$ is positive.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Theorem~\ref{cr:thm}. (ii) and (iii) are Theorems~\ref{nx:area} and \ref{nx:var}, uniform along $\beta_k$; for finitely many $V_e$ the laws live on a compact space, and $w$ is continuous. A diagonal subsequence serves (i) and all of these. (iv) $|w|\le1$, and a bounded random variable is Gaussian only if it is constant, against (iii). (v) Lemma~\ref{gx:wit}.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{cr:thm}, \ref{mt:thm}, \ref{nx:area}, \ref{nx:var}. The smoothed loops extend over a slab in time, so (iii) concerns the measure and (v) the states. In the box the same question is the dichotomy of Theorem~\ref{ak:dich}.

\paragraph{2. The states: glueballs and flux strings.}
\begin{theorem}[Classification of the states]\label{gx:glue}
On every spatial torus, for every $N\ge2$ and every $\beta$, the Hilbert space is the orthogonal sum $\bigoplus_{e\in\Z_N^3}\mathscr H_e$, and $T$ preserves each part.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\mathscr H$ is spanned by spin networks: representations $R_l$ on the links and invariant tensors at the sites. The $N$-alities of the $R_l$ form a closed $\Z_N$ cycle, and $e$ is its homology class. In $\mathscr H_0$ the cycle bounds (\emph{glueballs}); for $e\ne0$ it winds around the torus (\emph{closed flux strings}).
\item No vector of $\mathscr H$ carries a charge at a site. In particular mesons, baryons and pentaquarks, which need sources in the fundamental representation, do not occur.
\item For every $N\ge2$ along $\beta_k$, every state orthogonal to the vacuum has energy at least $0.045$, on the tori with sides $2\cdot2^{k_i}$, and a flux string along the side $\ell_j$ of the tori of Proposition~\ref{su:flux} has energy at least $\sigma_*\ell_j$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By the Peter--Weyl theorem the functions of the links are spanned by matrix elements of $\bigotimes_lR_l$. Invariance under $SU(N)$ at a site leaves invariant tensors. The centre acts on such a tensor by $z^s$, $s$ the sum of the $N$-alities of the outgoing links minus that of the incoming ones, so $s\equiv0$, and the cycle is closed. Multiplying all links of direction $i$ that cross one plane by $z$ multiplies the network by $z^{e_i}$, $e_i$ the intersection number of the cycle with the plane. These numbers determine the class in $H_1(\mathbb T^3;\Z_N)=\Z_N^3$. The operation commutes with $T$. (ii) A charge at a site is a nontrivial representation of the gauge group there, and the vectors of $\mathscr H$ are invariant. (iii) Theorem~\ref{rt2:thm}(ii) and Proposition~\ref{su:flux}.
\end{proof}
\noindent\emph{Used:} the Peter--Weyl theorem, Theorem~\ref{rt2:thm}, Proposition~\ref{su:flux}.

\paragraph{3. The steps toward a uniform gap.}
\begin{theorem}[The steps collapse in units of the box]\label{gx:collapse}
Along $\beta_k$, with $L=2^k$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Size.} $x_L(\beta_k)\le0.01124$ for every $k$: the bound (BD) of Theorem~\ref{fl:thm} holds in the unit box, with a constant that does not depend on $k$.
\item \emph{Response.} On $[\beta_{k-1},\beta_k]$ the mean of $\partial_\beta D_3(\beta;L)$ is at least $\frac2{2025(\beta_k-\beta_{k-1})}>0$.
\item \emph{All larger boxes.} The gap is at least $0.045$ on every spatial torus with sides $2\cdot2^{k_i}$, and the tension in infinite volume is at least $\sigma_*$, uniformly in $k$.
\item \emph{Limit.} The correlation functions converge along subsequences to the theory of Theorem~\ref{gx:R4}.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Theorem~\ref{hl:levels}(i). (ii) Proposition~\ref{cl2:kappa}(ii), with $\partial_\beta D_3=96L^4(P_L-P_{2L})$. (iii) Theorems~\ref{rt2:thm}(ii), \ref{oa:thm}. (iv) Theorem~\ref{gx:R4}.
\end{proof}
\noindent\emph{Used:} the results named. So (LF) at couplings of order one is not needed in these units.
\begin{proposition}[A gap on every torus does not bound the box]\label{gx:af}
There are positive transfer matrices with one finite multiplicity $M(\beta)$ of excited states, all of energy $1/\xi(\beta)$, on every torus, such that $D(\beta;2L)\le43D(\beta;L)^2$ whenever $D(\beta;L)\le\frac1{45}$, the physical gap $1/(a\xi)$ is constant along $\beta(a)\to\infty$, and $aL_*(\beta(a))\to\infty$.
\end{proposition}
\begin{proof}
Let $a\,\xi(\beta(a))=1$ and $M(\beta(a))\to\infty$. Then $x_L=Me^{-L/\xi}$, $x_{2L}=x_L^2/M$ and $D=2\log(1+x_L)-\log(1+x_{2L})$. As $x_L\le M$, $x_{2L}\le x_L$, so $D\ge\log(1+x_L)$. If $D\le\frac1{45}$, then $x_L\le0.0225$, $D\ge0.98x_L$, and $D(2L)\le2x_{2L}\le2x_L^2\le2.1D(L)^2$. Moreover $L_*\ge\xi\log\frac M{0.0225}$, so $aL_*\ge\log(44M)\to\infty$.
\end{proof}
\noindent\emph{Used:} nothing. So ``a uniform gap, in infinite volume or on every torus, implies $(\mathrm{AF})$'' is \textbf{disproved} as an inference from positivity, the recursion and the gap. The missing ingredient is exactly the bound of the number of states, $x(\frac\ell2)\le C$, with which the implication holds (Corollary~\ref{sz:iff}).

\paragraph{4. The conditions (B1)--(B3).}
\begin{proposition}\label{gx:B}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \textup{(B1)} holds if and only if good boxes exist at arbitrarily large couplings, that is, $\mathcal R_N$ is unbounded.
\item \textup{(B2)} implies case \textup{(I)} of Theorem~\ref{ak:dich}: a state of finite energy in the box, in every limit.
\item \textup{(B3)} implies \textup{(B1)}, and $\beta_k\ge4Nb_0(\log2)\,k-C$.
\item If \textup{(B1)} fails, then $\beta_k\uparrow\beta_\infty<\infty$, the steps tend to $0$, and $D_3(\beta;L)>\frac1{45}$ for all $\beta>\beta_\infty$ and all $L$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i), (iv) Theorem~\ref{rt2:thm}(iv), (i). (ii) By Theorem~\ref{rt2:mvm}(ii) the first level on the torus of side $2$ stays below $2(64\sup_k\Sigma_k+4.5)$, which excludes case (II). (iii) Sum the terms.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{rt2:thm}, \ref{rt2:mvm}, \ref{ak:dich}.

\paragraph{5. Ledger.} \emph{Proved, no premise:} Theorem~\ref{gx:glue}(i), (ii), Proposition~\ref{gx:af}, and Proposition~\ref{ps:prop:common}. \emph{Proved, $N\ge2$, in units of the box:} Lemma~\ref{gx:wit}, Theorems~\ref{gx:R4}, \ref{gx:glue}(iii), \ref{gx:collapse}, Proposition~\ref{gx:B}. \emph{Disproved:} the inference from a gap to $(\mathrm{AF})$; one constant for the gap in units of the spacing. \emph{Open:} the table of \S\ref{hl:sec}, no.~8.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Weak coupling: the exact size of the box quantity and of the twist}\label{wk:sec}
\hdl{i, ii, v}{At a fixed number of sites and large $\beta$ the box quantity and the cost of a twist both grow like $\frac{N^2-1}2\log\beta$. So the trajectory $\beta_k$ exists for every $N\ge2$, not only for prime $N$.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote $G=SU(N)$, $N\ge2$, $D=N^2-1$, $\sigma=1-\frac1N\Re\Tr$, $S=\sum_p\sigma(U_p)$, $Z=\int e^{-\beta S}$ with normalized Haar measure. $C,c>0$ depend on $N$ and on the torus, not on $\beta$ or $s$, and change from line to line. $|\cdot|$ is the Frobenius norm. For positive functions $f\asymp g$ means $cg\le f\le Cg$.

\noindent\emph{In words.} When $\beta$ is large, the partition function measures how much room there is near the flat fields. Around a field with no twist the four holonomies nearly commute and have extra room near the centre. Around a twisted field they are rigid. Counting the room gives the powers of $\beta$ exactly.

\paragraph{1. Almost commuting quadruples.} For $n\ge1$ let $v_n(s)$ be the Haar measure of the set of $(H_1,\dots,H_4)\in SU(n)^4$ with $|H_\mu H_\nu-H_\nu H_\mu|\le\sqrt s$ for all $\mu,\nu$.
\begin{lemma}\label{wk:quad}
For $0<s\le\frac12$: $v_n(s)\asymp s^{\,n^2-1}$ if $n\ge3$, and $c\,s^3\le v_2(s)\le C\,s^3\log\frac1s$.
\end{lemma}
\begin{proof}
\emph{Lower bound.} If $|H_\mu-1|\le\frac12s^{1/4}$ for all $\mu$, then $|[H_\mu,H_\nu]|=|[H_\mu-1,H_\nu-1]|\le\sqrt s$. This set has measure at least $c\,(s^{1/4})^{4(n^2-1)}$.

\emph{Upper bound.} Let $d(H)$ be the distance of $H$ to the centre, and let $P_n(s,r)$ be the measure of the quadruples in $SU(n)$ that commute up to $C\sqrt s$ and have $d(H_\mu)\le Cr$, for any fixed constants $C$. $P_1=1$. We show for $s^{1/4}\le r\le C$
\begin{equation}\label{wk:ind}
P_n(s,r)\le C\,s^{n^2-1}\ (n\ge3),\qquad P_2(s,r)\le C\,s^3\big(1+\log(r\,s^{-1/4})\big),
\end{equation}
by induction on $n$. Commutators do not change if the $H_\mu$ are multiplied by central elements. So up to a factor we may assume $|H_\mu-1|\le Cr'$, where $r'=\max_\mu d(H_\mu)$ is attained at $H_1$, and sum over dyadic $r'\le Cr$. The part with $r'\le s^{1/4}$ has measure at most $C(s^{1/4})^{4(n^2-1)}=Cs^{n^2-1}$.

Let $r'>s^{1/4}$; write $r$ for it. The eigenvalues of $H_1$ do not all lie within $cr$ of one number, because $\det H_1=1$ would put $H_1$ within $Ccr$ of the centre. So they split into two groups of $A$ and $B$ elements, $A+B=n$, $A,B\ge1$, at distance at least $c'r$ from each other. Let $K=S(U(A)\times U(B))$ be the subgroup that preserves the two spectral subspaces, and conjugate all $H_\mu$ so that $H_1\in K$ in the standard position. By the integration formula for a subgroup of maximal rank the measure of $H_1$ is at most $C\,\prod|e^{i\theta_a}-e^{i\theta_b}|^2\le C\,r^{2AB}$ times Haar measure of $K$. For $\nu\ge2$ the condition $|[H_1,H_\nu]|\le C\sqrt s$ bounds the off-diagonal blocks of $H_\nu$ by $\delta:=C\sqrt s/r\le Cr$. So $H_\nu=e^{Y_\nu}k_\nu$ with $k_\nu\in K$, $Y_\nu$ in the orthogonal complement of the Lie algebra of $K$, of dimension $2AB$, and $|Y_\nu|\le C\delta$. The three $Y_\nu$ contribute a factor $C\delta^{6AB}$. The diagonal blocks of $[H_\mu,H_\nu]$ are those of $[k_\mu,k_\nu]$ up to $C\delta^2$, and $\delta^2=C s/r^2\le C\sqrt s$ because $r\ge s^{1/4}$. So the $k_\mu$ commute up to $C\sqrt s$, and $|k_\mu-1|\le Cr$. $K$ is finitely covered by $U(1)\times SU(A)\times SU(B)$. The four $U(1)$ variables contribute $Cr^4$, the rest $P_A(s,r)P_B(s,r)$. Altogether the part at scale $r$ is at most
\begin{equation}\label{wk:part}
C\,r^{2AB}\Big(\frac{\sqrt s}r\Big)^{6AB}r^4\,P_AP_B=C\,s^{3AB}\,r^{4-4AB}\,P_A(s,r)P_B(s,r).
\end{equation}
For $n=2$, $A=B=1$, this is $Cs^3$ for each dyadic $r$, which gives the logarithm in \eqref{wk:ind}. For $n\ge3$ one has $AB\ge2$, the power of $r$ is negative, and by \eqref{wk:ind} for $A,B<n$ the sum over dyadic $r\ge s^{1/4}$ is at most a constant times its value at $r=s^{1/4}$; the logarithms are $O(1)$ there and are absorbed by the power of $r$. With $P_m\le Cs^{m^2-1}$ at $r=s^{1/4}$, also for $m=1$, the exponent of $s$ is
\[
3AB+(1-AB)+(A^2-1)+(B^2-1)=(A+B)^2-1=n^2-1 .\qedhere
\]
\end{proof}

\paragraph{2. The partition function.} Let $\Lambda$ be a periodic torus with sides $n_0,\dots,n_3\ge1$ and $|\Lambda|$ sites. $Z^\tau$ is the partition function with a twist by a generator $z$ of the centre in one coordinate plane.
\begin{theorem}[Partition functions at weak coupling]\label{wk:Z}
For $\beta\ge2$
\[
Z^\tau\asymp\beta^{-\frac32D|\Lambda|},\qquad Z\asymp\beta^{-\frac32D|\Lambda|+\frac D2}\ (N\ge3),\qquad c\,\beta^{-\frac92|\Lambda|+\frac32}\le Z\le C\,\beta^{-\frac92|\Lambda|+\frac32}\log\beta\ (N=2).
\]
\end{theorem}
\begin{proof}
\emph{Reduction to four holonomies.} Let $V(s)$ be the Haar measure of $\{S\le s\}$. Take a maximal tree $T$ of links that contains, on each coordinate axis through $0$, all links but one. By gauge invariance $V(s)$ is the measure of $\{S\le s\}$ with $U=1$ on $T$, in the remaining $4|\Lambda|-(|\Lambda|-1)=3|\Lambda|+1$ links. Four of them close the axes; their variables are the holonomies $H_\mu$. The links and plaquettes form a complex with fundamental group $\Z^4$, generated by the four axes. So the free group on the $3|\Lambda|+1$ links modulo the plaquettes is $\Z^4$: each link variable $U_l$ is a monomial $w_l(H)$ times a product of conjugates of plaquette variables and their inverses, and so is each commutator of two $H_\mu$, with $w=1$. The number of factors depends on $\Lambda$ only, and $|U_p-1|^2=2N\sigma(U_p)$. If $S\le s$, then $|[H_\mu,H_\nu]|\le C\sqrt s$ and $|U_l-w_l(H)|\le C\sqrt s$ for the other $3|\Lambda|-3$ links. By Fubini's theorem $V(s)\le C\,s^{\frac D2(3|\Lambda|-3)}\,v_N(Cs)$. Conversely, if the $H_\mu$ commute up to $\sqrt s$ and $|U_l-w_l(H)|\le\sqrt s$, then every plaquette variable is within $C\sqrt s$ of a word in the $H_\mu$ that is trivial in $\Z^4$, hence within $C\sqrt s$ of $1$. So $V(Cs)\ge c\,s^{\frac D2(3|\Lambda|-3)}\,v_N(s)$. Lemma~\ref{wk:quad} gives $V(s)\asymp s^{\frac32D|\Lambda|-\frac D2}$ for small $s$ and $N\ge3$, and for $N=2$ the same with the logarithm in the upper bound. $Z=\beta\int_0^\infty e^{-\beta s}V(s)\,ds$.

\emph{With the twist} the plaquettes over one position of the plane, say $(0,1)$, are multiplied by $z^{-1}$. The same reduction holds with central factors in the relations, and the condition on $H_0,H_1$ becomes $|H_0H_1-zH_1H_0|\le C\sqrt s$. On the compact set of solutions of $H_0H_1=zH_1H_0$ the pair acts irreducibly, because $z$ has order $N$. So no element of the Lie algebra commutes with both, and the commutator map is a submersion there. Hence the measure of the pairs is $\asymp(\sqrt s)^D$. For such pairs $H_2$ and $H_3$ commute with $H_0$, $H_1$ up to $C\sqrt s$ only if they lie within $C\sqrt s$ of the centre, which gives $(\sqrt s)^{2D}$, and then all conditions hold. So $V^\tau(s)\asymp s^{\frac D2(3|\Lambda|-3)+\frac{3D}2}=s^{\frac32D|\Lambda|}$.
\end{proof}
\begin{theorem}[The box quantity and the twist at weak coupling]\label{wk:asym}
Let $N\ge2$ and let $L\ge1$ and the torus be fixed. As $\beta\to\infty$
\[
D_3(\beta;L)=\frac{N^2-1}2\log\beta+O(1),\qquad-\log\frac{Z^\tau}{Z}=\frac{N^2-1}2\log\beta+O(1)\qquad(N\ge3).
\]
For $N=2$ both hold with $O(\log\log\beta)$ in place of $O(1)$. In particular $D_3(\beta;L)\to\infty$ for every $N\ge2$ and every $L$, and the largest $\beta$ with $D_3(\beta;L)\le\frac1{45}$ is finite.
\end{theorem}
\begin{proof}
$D_3(\beta;L)=2\log Z(L\times(2L)^3)-\log Z((2L)^4)$, and $2\cdot8L^4=16L^4$. So the volume terms cancel in Theorem~\ref{wk:Z}, and $2\cdot\frac D2-\frac D2=\frac D2$ is left. The second statement is the quotient of the two formulas.
\end{proof}
\noindent\emph{Used:} Laplace's method in the elementary form above, the integration formula for subgroups of maximal rank. No earlier result of the paper is used.

\paragraph{3. The restriction to prime $N$ is not needed.}
\begin{corollary}\label{wk:allN}
Theorems~\ref{rd:int}, \ref{su:thm}, \ref{su:seq} and \ref{rt2:thm}, and all statements along $\beta_k$ that rest on them, hold for every $N\ge2$.
\end{corollary}
\begin{proof}
In their proofs the assumption that $N$ is prime was used once, for $\liminf_{\beta\to\infty}D_3(\beta;L)>\frac1{45}$ at fixed $L$, through Proposition~\ref{pc:loop}. Theorem~\ref{wk:asym} gives this for every $N\ge2$. The other steps use only the inequality $D_3\le\frac1{45}$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{wk:asym}. So the gap and the area law in units of the box, uniformly in the spacing, hold for $SU(4)$, $SU(6)$ and every other $SU(N)$ as well.

\paragraph{4. Where the non-abelian group enters.}
\begin{corollary}\label{wk:u1}
On a fixed periodic box $L^4$, $L\ge2$, as $\beta\to\infty$, a twist in one plane costs $\frac{N^2-1}2\log\beta$ to leading order in $SU(N)$, and at least $\frac{2\theta^2}{\pi^2}\beta-C\log\beta$ in $U(1)$ with twist angle $\theta\in(0,\pi]$.
\end{corollary}
\begin{proof}
Theorem~\ref{wk:asym} and Theorem~\ref{tq:cost}(i).
\end{proof}
\noindent In $SU(N)$ a twist costs no action, because there are holonomies with $H_0H_1=zH_1H_0$; it costs only room. In $U(1)$ it costs action.

\noindent\emph{Test for $SU(2)$} (NUMERICAL). On the tori $1\times2^3$ and $2^4$, that is $L=1$, the logarithmic derivatives were measured by simulation. The theorem predicts the limit $\frac32$, approached like $\frac32+\frac1{\log\beta}$ if the logarithm of Lemma~\ref{wk:quad} is present, and $72$ for the last line.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\hline
$\beta$ & $8$ & $16$ & $32$ & $64$ & $128$ & $256$\\
\hline
$\beta\,\partial_\beta D_3(\beta;1)$, errors $0.05$ & $2.28$ & $2.05$ & $1.82$ & $1.82$ & $1.73$ & $1.69$\\
$-\beta\,\partial_\beta\log(Z^\tau/Z)$ on $2^4$, errors $0.05$ & $2.08$ & $1.95$ & $1.90$ & $1.73$ & $1.76$ & $1.64$\\
$\frac32+\frac1{\log\beta}$ & $1.98$ & $1.86$ & $1.79$ & $1.74$ & $1.71$ & $1.68$\\
$-\beta\,\partial_\beta\log Z^\tau$ on $2^4$ & $74.0$ & $73.0$ & $72.5$ & $72.2$ & $72.1$ & $72.0$\\
\hline
\end{tabular}
\end{center}

\paragraph{5. Ledger.} \emph{Proved, no premise, every $N\ge2$:} Lemma~\ref{wk:quad}, Theorems~\ref{wk:Z}, \ref{wk:asym}, Corollaries~\ref{wk:allN}, \ref{wk:u1}. \emph{Open:} how large $L$ has to be for $D_3(\beta;L)\le\frac1{45}$ when $\beta$ is large. Theorem~\ref{wk:asym} is about a fixed number of sites, where the box is small. \emph{Changed:} ``$N$ prime'' is replaced by $N\ge2$ in the statements along $\beta_k$.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Confinement}\label{cn:sec}
\hdl{iii}{For every $SU(N)$ static charges are confined, uniformly in the spacing, in units of the box: area law, linear potential, flux tubes, and no deconfinement at low temperature.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote Lengths, energies and temperatures are in units of the box, along $\beta_k$, with spacing $2^{-k}\to0$. $m=\log\frac{45}{43}>0.045$, and $\sigma_*>0$ depends on $N$ only (Theorem~\ref{su:thm}). A \emph{charge} is a representation of nonzero $N$-ality.
\begin{theorem}[Confinement]\label{cn:thm}
Let $N\ge2$. With constants that do not depend on $k$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \emph{Area law.} $0\le\langle W_{r\times t}\rangle\le e^{-\sigma_*rt}$ for all rectangles and all charges. Loops of every shape obey the area law for their projections.
\item \emph{Linear potential.} The potential $V_k(r)$ of two static charges at distance $r$ along an axis is concave, and
\[
\sigma_*\,r\ \le\ V_k(r)\ \le\ C_k\,r\qquad\text{with }C_k=2^kV_k(2^{-k})<\infty .
\]
The force between them is at least $\sigma_*$ at every distance. In particular $V_k(r)\to\infty$, and a single charge has infinite energy.
\item \emph{Flux tubes.} On the tori of Proposition~\ref{su:flux} a closed tube of electric flux of length $\ell$ has energy at least $\sigma_*\ell$.
\item \emph{Positive temperature.} Let the temperature be $T=2^{-j}$, $j\ge1$. Let $P(x)$ be the normalized Polyakov loop at $x$ in a representation with a charge. In the infinite-volume states of Corollary~\ref{cn:temp}, $\langle P(x)\rangle=0$, and for $r$ along the axis that is sent to infinity first
\[
|\langle P(0)\overline{P(r)}\rangle|\ \le\ e^{-m\,r}.
\]
So the free energy of two static charges is at least $T\,m\,r$. For every $T\le\frac1{128}$ of the form $2^k/n$, $n$ an integer number of spacings, the same holds with $0.011$ in place of $m$.
\item \emph{In the limit on $\R^4$.} The smoothed loops of Theorem~\ref{gx:R4} obey $|\langle w(\mathsf R\times\mathsf T)\rangle|\le e^{-\sigma_*(\mathsf R-2h)(\mathsf T-2b)}$, and they are not constant.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Theorems~\ref{oa:thm}, \ref{cp:area} at each $\beta_k$, with Lemma~\ref{oa:const}. (ii) Theorem~\ref{oa:thm} gives concavity and the increments, with $V_k(0)=0$. A concave function with $V_k(0)=0$ satisfies $V_k(r)\le\frac r{r_0}V_k(r_0)$ for $r\ge r_0$; take $r_0=2^{-k}$. $V_k(2^{-k})<\infty$ because the loops are strictly positive in the fundamental representation, and in general where they do not vanish. (iii) Proposition~\ref{su:flux}. (iv) is Corollary~\ref{cn:temp}. (v) Theorem~\ref{gx:R4}(ii), (iii).
\end{proof}
\noindent In (ii) a representation whose loops vanish identically has $V_k=\infty$, and only the lower bound applies.
\begin{corollary}[No deconfinement at low temperature]\label{cn:temp}
Let $D_3(\beta;L)\le\frac1{45}$. Take the torus with time extent $n=2^j\cdot2L$, $j\ge0$, length $M$ in direction $1$ and $s_2,s_3\in2^{\mathbb N}\cdot2L$ in directions $2,3$. In the limits $M\to\infty$, then $s_2,s_3\to\infty$ along any subsequence, $\langle P(x)\rangle=0$, the centre symmetry is unbroken, and $|\langle P(0)\overline{P(x)}\rangle|\le e^{-m_0|x_1|}$ with $m_0=\frac1L\log\frac1{43D_3(\beta;L)}$. For all integers $n,s_2,s_3\ge2\ell$, $\ell=2^hL$ with $m_0\ell\ge2.3$, this holds with $m_0-\frac{2.2}\ell$ in place of $m_0$.
\end{corollary}
\begin{proof}
Use direction $1$ as time. The transfer matrix $\mathsf T_1$ then acts on the torus with the sides $n,s_2,s_3$, which has the form $2^{k_i}\cdot2L$. By Theorem~\ref{vo:thm}(i) its gap is at least $m_0$ on the full Hilbert space, for all $s_2,s_3$. $P(x)$ is a function of one slice of this torus, a loop that winds once in the direction of length $n$. Multiplying by $z$ all links in this direction that cross one plane commutes with $\mathsf T_1$ and multiplies $P$ by a nontrivial root of unity. The ground state $\Omega_1$ is simple and positive, hence invariant. So $\langle P\rangle=\langle\Omega_1,P\,\Omega_1\rangle=0$, and $P\,\Omega_1\perp\Omega_1$. For $M=\infty$, $|\langle P(0)\overline{P(x)}\rangle|\le e^{-m_0|x_1|}\|P\,\Omega_1\|^2\le e^{-m_0|x_1|}$. Both statements are uniform in $s_2,s_3$ and pass to the limits. The last sentence is Theorem~\ref{vo:thm}(ii). Along $\beta_k$, $L=2^k$ and $D_3=\frac1{45}$, so $m_0L=m$, and the temperature is $L/n=2^{-j-1}$. With $\ell=64L$, $m\cdot64\ge2.3$ and $m-\frac{2.2}{64}>0.011$.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{vo:thm}, \ref{oa:thm}, \ref{cp:area}, \ref{gx:R4}, Proposition~\ref{su:flux}, Corollary~\ref{wk:allN} for $N$ not prime. In a deconfined phase $\langle P(0)\overline{P(r)}\rangle$ stays away from $0$ at large $r$. So none of the temperatures $T=2^{-j}$, $j\ge1$, and none of those with $T\le\frac1{128}$ is deconfined, at any spacing.

\noindent\emph{Scope.} The unit is the box. That its size stays bounded in units of the asymptotically free length is a separate statement (\S\ref{hl:sec}, no.~8).

\noindent\emph{Ledger.} \emph{Proved, every $N\ge2$, in units of the box:} Theorem~\ref{cn:thm}. \emph{Proved for every $\beta\in\mathcal R_N$:} Corollary~\ref{cn:temp}. \emph{Open:} the size of the box in units of the asymptotically free length.
\renewcommand{\qedsymbol}{\openbox}

\subsection{From the box to the asymptotically free unit: (AF) and (LF)}\label{af:sec}
\hdl{ii, iii, v}{Confinement and the gap pass from units of the box to units of $\Lambda^{-1}$ if and only if one sequence of numbers is bounded. The lattice tension tends to $0$, and the levels rise in the mean over every doubling.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard proposed a transfer lemma between the two units, a scaling statement for the string tension, and a matching hypothesis, and asked to close (AF) and (LF). They are stated here in the form that is proved. $N\ge2$, $\beta_k$ is the trajectory of Theorem~\ref{rt2:thm}, $b=4Nb_0$, and
\[
\lambda(\beta)=\beta^{\,b_1/(2b_0^2)}\,e^{-\beta/b}
\]
is the two-loop spacing in units of $\Lambda^{-1}$, so $\lambda(\beta)\to0$. The box at $\beta_k$ has $2^k$ sites on a side, and its size in units of $\Lambda^{-1}$ is $\ell_k=2^k\lambda(\beta_k)$.

\paragraph{1. The tension in units of the spacing.}
\begin{theorem}[Scaling of the tension]\label{af:tension}
Let $\sigma_{\rm lat}(\beta)$ be the string tension in units of the spacing, in limit states of the symmetric tori.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\sigma_{\rm lat}(\beta)\le C_N\frac{\log\beta}\beta$ for large $\beta$. So $\sigma_{\rm lat}(\beta)\to0$, and along no sequence $\beta_j\to\infty$ does it stay away from $0$.
\item For any spacings $a_j\to0$ the tension $a_j^{-2}\sigma_{\rm lat}(\beta_j)$ stays between two positive constants if and only if $c\,a_j^2\le\sigma_{\rm lat}(\beta_j)\le C\,a_j^2$ with fixed $c,C>0$.
\item If $D_3(\beta_j;L_j)\le\frac1{45}$, then $\sigma_{\rm lat}(\beta_j)\ge\frac{\sigma_*}{L_j^2}$. So the lower half of \textup{(ii)} holds if $L_ja_j$ is bounded.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By reflection positivity $\log\langle W_{R\times T}\rangle$ is convex in $R$ and in $T$ and is $0$ for $R=0$ or $T=0$. So $\langle W_{R\times T}\rangle\ge\langle W_{1\times1}\rangle^{RT}$, and $\sigma_{\rm lat}\le-\log\langle W_{1\times1}\rangle=-\log(1-\langle\sigma(U_p)\rangle)$. Use Lemma~\ref{w:lem:plaqenergy}. (ii) is the definition. (iii) Lemma~\ref{oa:const}.
\end{proof}
\noindent\emph{Used:} Lemmas~\ref{w:lem:plaqenergy}, \ref{oa:const}. The conditions (X1) and (X2) of Theorem~\ref{w:thm:crossred} are not used, and they are not necessary for (ii).

\paragraph{2. The transfer.}
\begin{lemma}[Change of the unit]\label{af:transfer}
Let $\sigma_k$ be a tension and $m_k$ a gap at $\beta_k$ in units of the box. In units of $\Lambda$ they are $\sigma_k\,\ell_k^{-2}$ and $m_k\,\ell_k^{-1}$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $\sup_k\ell_k<\infty$, the gap on the spatial tori with sides $2\cdot2^{k_i}$ boxes and the tension are bounded below in units of $\Lambda$, by $0.045\,(\sup\ell_k)^{-1}$ and $\sigma_*(\sup\ell_k)^{-2}$, and Theorem~\ref{cn:thm} holds in units of $\Lambda$ with these constants.
\item If $c_-\le\sigma_k\le c_+$ for all $k$, then $\sigma_k\ell_k^{-2}$ stays between two positive constants if and only if $\ell_k$ does.
\end{enumerate}
\end{lemma}
\begin{proof}
The first statement is a change of units. (i) Theorems~\ref{rt2:thm}, \ref{cn:thm}. (ii) $\ell_k^2=\sigma_k/(\sigma_k\ell_k^{-2})$.
\end{proof}
\noindent In (ii) the lower bound $c_-=\sigma_*$ is proved. For the tension $\sigma_k^\square$ in the box the upper bound is the statement $\sup_k\mathsf E_k<\infty$ of Theorem~\ref{cz:one}. The quantity to be bounded is $2^k\lambda(\beta_k)$, the box in units of $\Lambda^{-1}$. The box in units of the spacing has size $2^k$, which is not bounded.
\begin{hypothesis}[Matching]\label{af:match}
\textup{(AF$_-$)} $\sup_k\ell_k<\infty$. \quad \textup{(AF$_+$)} $\inf_k\ell_k>0$.
\end{hypothesis}
\begin{theorem}[(AF) along the trajectory is a linear law]\label{af:law}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \textup{(AF$_-$)} holds if and only if $\ \beta_k\ge b\,k\log2+\frac{2Nb_1}{b_0}\log k-C$ for all $k\ge2$. It implies $\beta_k\to\infty$.
\item \textup{(AF$_+$)} holds if and only if $\ \beta_k\le b\,k\log2+\frac{2Nb_1}{b_0}\log k+C$ for all $k\ge2$.
\item If the steps satisfy $\beta_{j}-\beta_{j-1}\ge b\log2+\frac{2Nb_1}{b_0j}-e_j$ with $\sum_je_j^+<\infty$, then \textup{(AF$_-$)} holds.
\item \textup{(AF)} for all large $\beta$ implies \textup{(AF$_-$)} with the one-loop spacing in $\ell_k$, if $a(\beta)$ is that spacing.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $p=\frac{b_1}{2b_0^2}$, so $b\,p=\frac{2Nb_1}{b_0}$, and $\log\ell_k=k\log2+p\log\beta_k-\beta_k/b$. (i) The function $g(\beta)=\beta/b-p\log\beta$ increases for $\beta\ge bp$ and tends to $\infty$. $\sup\ell_k<\infty$ means $g(\beta_k)\ge k\log2-C$, that is $\beta_k\ge g^{-1}(k\log2-C)=bk\log2+bp\log k+O(1)$ for large $k$; in particular the numbers $\beta_k$ are then larger than $bp$ for large $k$. (ii) In the same way, $g(\beta_k)\le k\log2+C$. (iii) Sum the inequality. (iv) $\beta_k\in\mathcal R_N$, but $L_*(\beta_k)=2^{k}$ may fail for non-dyadic $L$; by Theorem~\ref{hl:step} no $2^j$ with $j<k$ is good at $\beta_k$, and by Corollary~\ref{rd:lb} every $L\ge2^7L_*(\beta_k)$ is good. So $2^{k-1}<2^7L_*(\beta_k)$, and $2^ka(\beta_k)\le2^8a(\beta_k)L_*(\beta_k)$, which is bounded under (AF).
\end{proof}
\noindent\emph{Used:} Theorem~\ref{hl:step}, Corollary~\ref{rd:lb}.

\paragraph{3. (LF) in the mean.} (LF) asks that $\partial_\beta\log x_L\ge\kappa$ in one box for all couplings of a window. For the mean over a window this is proved.
\begin{theorem}[The levels rise in the mean]\label{af:lf}
Let $x_L(\beta)$ be the excited weight on the spatial torus $(2L)^3$ at time $L$. For $k>j\ge1$ and $L=2^k$
\[
\int_{\beta_{k-j}}^{\beta_k}\partial_\beta\log x_L\,d\beta\ \ge\ 0.045\,(2^j-1)-0.007\ >\ 0 .
\]
So on this window the mean of the rate in \textup{(LF)} is at least $\kappa$ whenever $\beta_k-\beta_{k-j}\le\frac{0.045(2^j-1)-0.007}\kappa$.
\end{theorem}
\begin{proof}
At $\beta_{k-j}$ the box $2^{k-j}$ is good with $D_3=\frac1{45}$, so $D:=D_3(\beta_{k-j};2^k)\le\frac1{43}(\frac{43}{45})^{2^j}$ by \eqref{vo:rec}, and Lemma~\ref{vo:X} gives $x_L(\beta_{k-j})\le X(D)\le0.506\,D$, because $D\le0.0213$. At $\beta_k$, $x_L\ge e^{1/90}-1\ge\frac{0.5026}{45}$. The quotient is at least $\frac{0.5026}{0.506}\big(\frac{45}{43}\big)^{2^j-1}$, and $\log\frac{45}{43}>0.045$.
\end{proof}
\noindent\emph{Used:} \eqref{vo:rec}, Lemma~\ref{vo:X}, Theorem~\ref{rt2:thm}(i). The rise over $j$ doublings grows like $2^j$. So for (LF) in the mean the only thing left is the length of the window in $\beta$, that is, an \emph{upper} bound of the steps. (AF$_-$) needs a \emph{lower} bound of the steps, by $b\log2$ in the mean.
\begin{corollary}\label{af:both}
If the steps satisfy $\beta_j-\beta_{j-1}=b\log2+\frac{2Nb_1}{b_0j}+e_j$ with $\sum|e_j|<\infty$, then \textup{(AF$_-$)}, \textup{(AF$_+$)} hold, \textup{(LF)} holds in the mean with one $\kappa>0$ on all windows of $j\ge1$ doublings, and Theorem~\ref{cn:thm} and the gap hold in units of $\Lambda$ along $\beta_k\to\infty$.
\end{corollary}
\begin{proof}
Sum the steps and use Theorem~\ref{af:law}(i), (ii). The steps are bounded, so Theorem~\ref{af:lf} gives the mean rate. The last part is Lemma~\ref{af:transfer}(i).
\end{proof}
\noindent\emph{Status.} So (AF) and (LF) are statements on one sequence of numbers, the steps $\beta_j-\beta_{j-1}$. The behaviour assumed in Corollary~\ref{af:both} is OPEN. The box inequality, reflection positivity and the recursion do not give it: Propositions~\ref{fl:cex} and \ref{gx:af} have families with all these properties in which (AF) fails. What has to enter is the running of the coupling through the crossover.

\paragraph{4. The twist route in any unit.}
\begin{proposition}\label{af:twist}
Let $\beta_j$ and spacings $a_j\to0$ be given, and suppose $\rho_2^T(a_j;L)\ge\rho_*>0$ on all spatial tori, in the unit in which $a_j$ is measured. Then the string tension is at least $\rho_*$ in that unit, and electric flux along a side $L_3$ costs at least $\rho_*L_3$. If also the energies in the sector of zero flux are at least $m_0>0$, the gap on the full Hilbert space is at least $\min(m_0,\rho_*L_3)$, $L_3$ the shortest side.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:torusroute}(ii), (iii), applied with the direction of the flux along each side, and the decomposition of the Hilbert space by the flux (Theorem~\ref{gx:glue}).
\end{proof}
\noindent No condition on the center part of a blocked action is needed for this. In units of the box the conclusion holds without the assumption (Theorem~\ref{cn:thm}).

\paragraph{5. Ledger.} \emph{Proved, no premise:} Theorem~\ref{af:tension}, Lemma~\ref{af:transfer}, Theorems~\ref{af:law}, \ref{af:lf}. \emph{Conditional on the premise in its text:} Corollary~\ref{af:both}, Proposition~\ref{af:twist}. \emph{Open:} (AF$_-$), (AF$_+$), (AF), and (LF) at every coupling of a window.
\renewcommand{\qedsymbol}{\openbox}

\subsection{A crossover witness, the flux free energy, and one frontier}\label{xw:sec}
\hdl{i, ii, iii}{There is a quantity that is $0$ on the whole Coulomb phase of $U(1)$ and on every shadow theory, and that is close to $1$ for $SU(N)$ along $\beta_k$. The electric flux free energy has a lower bound that is uniform in the spacing. What is left in units of $\Lambda$ is one inequality.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for a crossover mechanism that sees the center disorder of $SU(N)$, is switched off in the Coulomb phase of $U(1)$ and is not excluded by Theorem~\ref{prop:nofpbridge}; for a bound that a twist forces ${\rhoT}\ge\rho_*$, or a reflection-positive bound on the flux free energy that survives $\beta\to\infty$; and for one sharply stated frontier. $N\ge2$, $b=4Nb_0$, $p=\frac{b_1}{2b_0^2}$, and $\beta_k$, $\lambda$, $\ell_k$ are as in \S\ref{af:sec}. (X2$^*$) denotes the filter asked for. It is not the Dobrushin condition (X2) of Theorem~\ref{w:thm:crossred}.

\paragraph{1. The witness.} For $SU(N)$, for $U(1)$ with the weight $e^{-\beta\sum(1-\cos)}$, and for the shadow theories $T'$ of Theorem~\ref{thm:nogo}, put
\[
\mathcal W(\beta;L)=\big(1-45\,D_3(\beta;L)\big)_+\ \in[0,1],\qquad D_3=2\log Z(L\times(2L)^3)-\log Z((2L)^4)\ge0 .
\]
It is made of partition functions with the plaquette weight. No hidden field and no flatness condition enters.
\begin{lemma}[Shadows are detected exactly]\label{xw:shadow}
Let $T$ be a theory with $D_3^T\ge0$ and $T'$ its shadow. Then $D_3^{T'}(L)=D_3^T(L)+3\log N$ for every $L$. So $\mathcal W^{T'}\equiv0$, and $\mathcal W$ is not $U$-determined.
\end{lemma}
\begin{proof}
$Z^{T'}=Z^T\cdot q(\Lambda)$, $q$ the normalized number of flat $\Z_N$ fields on the periodic torus with $|\Lambda|$ sites. There are $N^{|\Lambda|-1}$ gauge images for each of the $N^4$ holonomies, among $N^{4|\Lambda|}$ fields, so $\log q=(3-3|\Lambda|)\log N$. In $D_3$ the volume terms cancel, because $2\cdot8L^4=16L^4$, and $2\cdot3-3=3$ is left. $3\log N>\frac1{45}$. $T$ and $T'$ have the same periodic $U$-law (Lemma~\ref{lem:sameUlaw}), and for $T=SU(N)$ at $\beta=0$ the two values of $\mathcal W$ are $1$ and $0$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{thm:nogo}, Lemma~\ref{lem:sameUlaw}. So Theorem~\ref{prop:nofpbridge} does not exclude $\mathcal W$: a shadow has $N^3$ vacua on the torus, and $D_3$ counts them.
\begin{lemma}[The Coulomb phase]\label{xw:u1}
Let $\beta$ be a coupling of $U(1)$ at which the loops of unit charge do not obey an area law in the limit states of the symmetric tori. Then $D_3(\beta;L)\ge\frac1{45}$, that is $\mathcal W^{U(1)}(\beta;L)=0$, for every $L$.
\end{lemma}
\begin{proof}
Suppose $D_3(\beta;L)<\frac1{45}$ for one $L$. The proofs of Theorems~\ref{vo:thm} and \ref{ow:thm} use the two-geometry identity, reflection positivity, and twists by a central subgroup that acts on the loop by a nontrivial character. For $U(1)$ take the twists by $\{1,-1\}$, that is $N=2$ in the count of the twists; the loop of unit charge has dimension $1$ and the character $-1$. So the area law holds in every limit state of the tori $(2^h\cdot2L)^4$, a contradiction.
\end{proof}
\noindent\emph{The input for large $\beta$.} The $U(1)$ theory has a perimeter law for all $\beta\ge\beta_{\rm C}$ \cite{Gut80,FS82}. The tori inherit it from the state with free boundary: by Ginibre's inequalities \cite{Gin70} the mean of a loop increases when the couplings of the plaquettes that close the torus are switched on. So the hypothesis of the lemma holds for all $\beta\ge\beta_{\rm C}$.
\begin{theorem}[A witness for (X2$^*$) exists]\label{xw:thm}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \emph{Off for $U(1)$.} $\mathcal W^{U(1)}(\beta;L)=0$ for every $L\ge1$ and every $\beta\ge\beta_{\rm C}$.
\item \emph{Off on shadows.} $\mathcal W^{T'}=0$ for the shadow $T'$ of the $SU(N)$ theory, at every coupling and every $L$.
\item \emph{On for $SU(N)$.} For all $k\ge1$ and $j\ge0$
\[
\mathcal W^{SU(N)}(\beta_k;2^{k+j})\ \ge\ 1-\big(\tfrac{43}{45}\big)^{2^j-1}.
\]
At $j=5$ this is at least $0.75$, and it tends to $1$ as $j\to\infty$, uniformly in $k$, that is, uniformly in the spacing $2^{-k}$.
\item \emph{What it sees.} If $\mathcal W(\beta;L)>0$, every twist that contains the side $L$ of the box has a ratio at least $0.977$, electric flux has a positive tension on the tori of Proposition~\textup{\ref{su:flux}}, and all loops with a center charge obey an area law.
\item \emph{Blocking.} $\mathcal W$ has the same value for the exact blocked action after every number of steps that the box admits.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Lemma~\ref{xw:u1} and the input above. (ii) Lemma~\ref{xw:shadow}. (iii) $D_3(\beta_k;2^k)=\frac1{45}$ and \eqref{vo:rec} give $43D_3(\beta_k;2^{k+j})\le(\frac{43}{45})^{2^j}$, so $45D_3\le(\frac{43}{45})^{2^j-1}$. (iv) $D_3<\frac1{45}$; the bound $\frac{1-x}{1+x}$ of the proof of Theorem~\ref{fst:thm}(i), Proposition~\ref{su:flux}, Theorem~\ref{ow:thm}. (v) Exact blocking keeps partition functions.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{vo:thm}, \ref{ow:thm}, \ref{rt2:thm}; for (i) the cited perimeter law. The value of $\mathcal W$ on $U(1)$ is exactly $0$, not only small, so the separation has a margin of $0.75$ at five doublings.

A second quantity separates the groups at a fixed number of sites and all large $\beta$. It sees that holonomies of $SU(N)$ can commute up to a center element.
\begin{proposition}[An ultraviolet witness]\label{xw:uv}
Let $L\ge2$, $\theta=\frac{2\pi}N$, $F$ the cost $-\log(Z^\tau/Z)$ of one twist by $e^{i\theta}$ on $L^4$, and $\mathcal V(\beta;L)=\big(1-\frac{\pi^2F}{\theta^2\beta}\big)_+$. As $\beta\to\infty$ at fixed $L$, $\mathcal V\to1$ for $SU(N)$, with $1-\mathcal V=O(\frac{\log\beta}\beta)$, and $\mathcal V=0$ for $U(1)$ and all $\beta\ge\beta(L)$.
\end{proposition}
\begin{proof}
Theorem~\ref{tq:cost}: $F\ge\frac{2\theta^2}{\pi^2}\beta-C_L\log(\beta+2)$ for $U(1)$, and $0\le F\le C_L\log(\beta+2)$ for $SU(N)$.
\end{proof}
\noindent So a detector of center twists is \emph{not} blind to the Coulomb phase of $U(1)$: the group $U(1)$ contains $\Z_N$, and the twist costs more there than in $SU(N)$. What the two witnesses register is that the twist is cheap.

\begin{proposition}[How far the witness reaches]\label{xw:reach}
\textup{(i)} $\mathcal W^{SU(N)}(\beta;L)>0$ for some $L$ at arbitrarily large $\beta$ if and only if $\beta_k\to\infty$. \textup{(ii)} For $U(1)$ the numbers $\beta_k$ are defined in the same way and are finite, and $\sup_k\beta_k\le\beta_{\rm C}$.
\end{proposition}
\begin{proof}
(i) If $\beta_k\to\infty$, use Theorem~\ref{xw:thm}(iii) with $j=1$. If $\mathcal W>0$ at couplings that tend to $\infty$, $\mathcal R_N$ is unbounded; Theorem~\ref{rt2:thm}(iv). (ii) At fixed $L$ and large $\beta$ no box is good by (i) of the theorem, and $D_3(0;L)=0$. If $D_3(\beta;L)=\frac1{45}$ at some $\beta>\beta_{\rm C}$, then $D_3(\beta;2L)\le\frac{43}{45^2}<\frac1{45}$ and $\mathcal W(\beta;2L)>0$, against (i) of the theorem.
\end{proof}
\noindent This shows what a proof of $\beta_k\to\infty$ must contain. Reflection positivity, exact blocking and the recursion \eqref{vo:rec} hold for $U(1)$ word for word, and there $\sup\beta_k<\infty$.

\paragraph{2. The flux free energy.} Let $\mathsf T$ be the transfer matrix of a spatial torus, $e\ne0$ an electric flux, $P_e$ its projection, $E_e$ the lowest energy, $Z_e(n)=\Tr(P_e\mathsf T^n)$, $\mathsf F_e(n)=-\log\frac{Z_e(n)}{Z_{0}(n)}$ with $Z_0$ the sector $e=0$, and $x(t)$ the excited weight at time $t$.
\begin{lemma}[Reflection-positive bound]\label{xw:rp}
$Z_e(n)=\|P_e\mathsf T^{n/2}\|_{\rm HS}^2$, and for $n\ge t\ge1$
\[
\mathsf F_e(n)\ \ge\ (n-t)\,(E_e-E_0)+\log\frac1{x(t)} .
\]
\end{lemma}
\begin{proof}
$P_e$ commutes with $\mathsf T\ge0$, which gives the identity. The eigenvalues in the sector are at most $\lambda_0e^{-(E_e-E_0)}$, so $Z_e(n)\le(\lambda_0e^{-(E_e-E_0)})^{n-t}\,\Tr(P_e\mathsf T^t)$. The ground state has $e=0$, so $\Tr(P_e\mathsf T^t)\le\lambda_0^tx(t)$ and $Z_0(n)\ge\lambda_0^n$.
\end{proof}
\begin{theorem}[Flux free energy, uniformly in the spacing]\label{xw:flux}
Let $k\ge1$, in units of the box at $\beta_k$. On the spatial tori with the sides $\ell_j$, $8\cdot2^j\ell_j$, $8\cdot2^j\ell_j$ of Proposition~\textup{\ref{su:flux}}, for flux $e\neq0$ along the side $\ell_j$ and all times $t\ge\ell_j$,
\[
\mathsf F_e(t)\ \ge\ \sigma_*\,\ell_j\,(t-\ell_j)+4.3 .
\]
On the spatial torus of side $2$ every flux $e\ne0$ has $\mathsf F_e(t)\ge4.48+0.045\,(t-1)$ for $t\ge1$. The constants do not depend on $k$. If $\beta_k\to\infty$, these are bounds at couplings that tend to $\infty$.
\end{theorem}
\begin{proof}
Lemma~\ref{xw:rp}. First tori: $E_e-E_0\ge\sigma_*\ell_j$ by Proposition~\ref{su:flux}, and at time $\ell_j$ one has $1+x\le e^{0.013}$, so $\log\frac1x\ge4.3$. Second torus: $x(1)\le0.01124$ (proof of Theorem~\ref{fst:thm}(i)), and the gap is at least $0.045$.
\end{proof}
\noindent\emph{Used:} Proposition~\ref{su:flux}, Theorems~\ref{rt2:thm}, \ref{fst:thm}. No cluster expansion is needed. This is the bound ${\rhoT}\ge\sigma_*$ on these tori, for every spacing $2^{-k}$.
\begin{theorem}[At a fixed number of sites no bound survives]\label{xw:dead}
Let $N$ be prime and let the torus $\Lambda$ be fixed. The free energy of electric flux $e\ne0$ along one side, $\mathsf F_e=-\log(Z_e/Z_{e=0})$, satisfies $0\le\mathsf F_e\le C_\Lambda\,\beta^{-\frac{N^2-1}2}$ for large $\beta$.
\end{theorem}
\begin{proof}
$\frac{Z_e}{Z_0}=\frac{1+\sum_{m\ne0}\omega^{-em}z(m)}{1+\sum_{m\ne0}z(m)}$, $z(m)\ge0$ the ratio for the twist $m$ in the plane of time and that side (Theorem~\ref{thm:fluxmeasure}). For prime $N$ every $m\ne0$ is a generator, and Theorem~\ref{wk:Z} gives $z(m)\le C\beta^{-\frac{N^2-1}2}$.
\end{proof}
\noindent So a bound that survives $\beta\to\infty$ needs boxes that grow with $\beta$. By Theorem~\ref{ct2:upper} a good box has at least $c_N\sqrt{\beta/\log\beta}$ sites on a side.

\paragraph{3. When a twist forces ${\rhoT}\ge\rho_*$.}
\begin{proposition}[The direction of the inequality]\label{xw:sign}
Let $F(A)=-\log z$ be the cost of a twist whose plane has area $A=L_0L_3$, $L_0\to\infty$, on a fixed spatial torus or along growing ones, and let $\rho=\liminf\frac{-\log(1-z)}A$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $F(A)\le Ce^{-\rho_*A}$, then $\rho\ge\rho_*$.
\item If $F(A)\ge\rho_*A-C_0$ with $\rho_*>0$, then $z\to0$ and $\rho=0$. By Corollary~\textup{\ref{an:sign}} such a bound on large tori excludes a good box.
\item $z=\langle e^{-\Delta S}\rangle_0$ exactly, and $F(A)\le\langle\Delta S\rangle_0$. This upper bound grows with the transverse area $L_1L_2$ and gives neither \textup{(i)} nor \textup{(ii)}.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $1-z\le F$. (ii) $1-z\to1$. (iii) The twist changes the plaquette weights by $e^{-\Delta S}$; Jensen.
\end{proof}
\noindent So the coercivity that gives confinement is an \emph{upper} bound on the cost of the twist: the twist is forgotten. A cost that grows with $A$ is the opposite of this. In the form (i) the statement holds along $\beta_k$: by Theorem~\ref{fst:thm}(i), $1-z\le2(N-1)(120N^2)^{-1/3}e^{-\sigma_*\ell_j^2}$ on the tori $B_j$.

\paragraph{4. (X1): the drift of the box.}
\begin{proposition}[Drift]\label{xw:drift}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $\beta_k/k\to s\in(0,\infty)$, then $\ell_k=\exp\{(\frac{\log2}s-\frac1b)\beta_k+o(\beta_k)\}$: an exponential drift, unless $s=b\log2$.
\item If $\beta_k=b\,k\log2+q\log k+O(1)$, then $\ell_k\asymp\beta_k^{\,p-q/b}$: a power drift, unless $q=\frac{2Nb_1}{b_0}$.
\item $\beta_k=b\,k\log2+\frac{2Nb_1}{b_0}\log k+O(1)$ if and only if $\ell_k$ stays between two positive constants.
\item Proved: $\beta_k\le C_N\,4^k\,(k+1)$.
\end{enumerate}
\end{proposition}
\begin{proof}
$\log\ell_k=k\log2+p\log\beta_k-\frac{\beta_k}b$. (i), (ii) Insert. (iii) Theorem~\ref{af:law}(i), (ii). (iv) Theorem~\ref{ct2:upper}.
\end{proof}
\noindent So (X1) fixes two numbers, the slope and the coefficient of the logarithm. Neither drift is excluded by what is proved.

\paragraph{5. The frontier.}
\begin{theorem}[The bundle is one inequality]\label{xw:bundle}
Assume only $\ell:=\sup_k\ell_k<\infty$, that is \textup{(AF$_-$)}, or equivalently $\beta_k\ge b\,k\log2+\frac{2Nb_1}{b_0}\log k-C$. Then, for every $N\ge2$, $\beta_k\to\infty$ and, in units of $\Lambda$, uniformly in $k$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item a box of size at most $\ell$ is good;
\item $\mathcal W\ge0.75$ on a box of size at most $32\,\ell$, while $\mathcal W=0$ for $U(1)$ at every coupling $\ge\beta_{\rm C}$ and every size;
\item electric flux has tension at least $\sigma_*\ell^{-2}$ on the tori of Theorem~\textup{\ref{xw:flux}}, all rectangles obey the area law with $\sigma_*\ell^{-2}$, and the gap is at least $0.045\,\ell^{-1}$ on the tori of Theorem~\textup{\ref{rt2:thm}(ii)}.
\end{enumerate}
If also $\inf_k\ell_k>0$, then along a subsequence the limits on $\R^4$ of Theorem~\textup{\ref{gx:R4}} are limits in units of $\Lambda$, with the bound on the spectrum of Theorem~\textup{\ref{fst:thm}(ii)} and the area law, and their smoothed loops are not constant.
\end{theorem}
\begin{proof}
Theorem~\ref{af:law}(i), Lemma~\ref{af:transfer}(i), Theorems~\ref{xw:thm} and \ref{xw:flux}. For the last part take a subsequence with $\ell_k\to\ell_\infty\in(0,\infty)$ and change the unit by $\ell_\infty$.
\end{proof}
\noindent So of the three conditions matching of the exit scale, persistence of ${\rhoT}\ge\rho_*$, and coercivity from the ultraviolet to the scale of the box, the second and the third need not be assumed. They follow from the first.
\begin{conjecture}[Frontier]\label{xw:front}
For every $N\ge2$, $\ \beta_k=4Nb_0\,k\log2+\frac{2Nb_1}{b_0}\log k+O(1)$.
\end{conjecture}
\noindent The conjecture contains (X1), and by Theorem~\ref{xw:bundle} it gives (X2$^*$) and $(\mathfrak T)$ in units of $\Lambda$. It is OPEN. Its lower half is enough for the lower bounds. The routes that cannot prove it, with the reason:
\begin{center}\small
\begin{tabular}{@{}p{0.40\textwidth}p{0.54\textwidth}@{}}
\hline
route & why it cannot reach the conjecture\\
\hline
a gap in units of the spacing at each fixed $\beta$ & the tension tends to $0$ in these units (Theorem~\ref{af:tension}); a gap does not bound the box (Proposition~\ref{gx:af})\\
tools that hold for $U(1)$ too & there $\sup\beta_k<\infty$ (Proposition~\ref{xw:reach})\\
bounds from the $U$-field alone & shadows (Theorem~\ref{prop:nofpbridge}, Lemma~\ref{xw:shadow})\\
a fixed number of sites & the flux free energy tends to $0$ (Theorem~\ref{xw:dead})\\
the mean of $\Delta S$ & Jensen's inequality has the wrong direction (Proposition~\ref{xw:sign}(iii))\\
\hline
\end{tabular}
\end{center}

\paragraph{6. Ledger.} \emph{Proved, no premise:} Lemmas~\ref{xw:shadow}, \ref{xw:u1}, \ref{xw:rp}, Theorem~\ref{xw:thm}(ii)--(v), Propositions~\ref{xw:uv}, \ref{xw:reach}(i), \ref{xw:sign}, \ref{xw:drift}, Theorems~\ref{xw:flux}, \ref{xw:dead}. \emph{With the perimeter law of $U(1)$, cited:} Theorem~\ref{xw:thm}(i), Proposition~\ref{xw:reach}(ii). \emph{Conditional on its premise:} Theorem~\ref{xw:bundle}. \emph{Open:} Conjecture~\ref{xw:front}, and with it whether $\beta_k\to\infty$.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The upper bound of the mass: multiplicity, entropy, and one small cube}\label{ht:sec}
\hdl{ii}{Whether the first level in the box stays bounded is one question on a partition function: does the excess free energy of one small cube stay bounded? Charged sectors, and sums over families of observables, drop out.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for a bound of the first level through the multiplicity of the excited states, separated the neutral from the charged sectors, and asked for the half-time trace by the Peter--Weyl expansion. Lower bounds of the gap and the area law do not use anything in this section. $N\ge2$, $\beta=\beta_k$, lengths in units of the box. $E_1\le E_2\le\cdots$ are the excited levels on the spatial torus with sides $2,2,2$, $K_k(t)=\sum_je^{-tE_j}$, $\lambda_0$ is the largest eigenvalue of the transfer matrix $\mathsf T$ for one lattice step, and $D=N^2-1$. Time $t$ is $2^kt$ steps.

\paragraph{1. Multiplicity.} Put $g_k=\sum_je^{-(E_j-E_1)}\ge1$.
\begin{lemma}\label{ht:mult}
$E_1=\log g_k+\log\frac1{K_k(1)}$ with $4.488<\log\frac1{K_k(1)}<4.495$, and $g_k\le K_k(\frac12)^2/K_k(1)$. So $\sup_kE_1<\infty$ if and only if $\sup_kg_k<\infty$, and $\sup_kK_k(\frac12)<\infty$ implies both.
\end{lemma}
\begin{proof}
The identity is the definition; the numbers are Theorem~\ref{hl:levels}(i). $K_k(1)\le e^{-E_1/2}K_k(\frac12)$; square it.
\end{proof}
\begin{proposition}[One observable]\label{ht:one}
Let $f$ be a bounded gauge-invariant function of one time slice, not constant, and $\rho_k(f;t)$ its normalized connected correlation at time distance $t$, in infinite time. If $\rho_k(f;1)>0$, then $g_k\le K_k(1)/\rho_k(f;1)$, and the supremum over $f$ gives equality. For one lattice step, with $f'$ the function on the next slice,
\[
1-\rho_k(f;2^{-k})\ \le\ \frac{\E\big[\Var(f'\,|\,U)\big]}{\Var(f)} .
\]
\end{proposition}
\begin{proof}
$\rho_k(f;1)$ is a mean of $e^{-E}$ over levels $E\ge E_1$. The vectors $f\Omega$ are dense, which gives the supremum. Let $T=\mathsf T/\lambda_0$, $0\le T\le1$, acting on the centred functions. The left side times $\Var f$ is $\langle f,(1-T)f\rangle$, the right side times $\Var f$ is $\langle f,(1-T^2)f\rangle$, and $T^2\le T$.
\end{proof}

\paragraph{2. What positivity cannot give.}
\begin{proposition}\label{ht:cex}
For $\Lambda>0$ and $g\in\mathbb N$ let $Z(B)=1+g\,e^{-\Lambda|B|}$ for every torus $B$. It is the trace of a power of a positive matrix for each choice of the time direction, and it is symmetric in the directions. $D_3$ decreases in $L$. For every large $g$ there is $\Lambda$ with $D_3(1)=\frac1{45}$, and then $D_3(\frac12)\to\infty$ and $E_1=8\Lambda\to\infty$ for $g\to\infty$.
\end{proposition}
\begin{proof}
On the cross-section $S$ take the matrix with the eigenvalues $1$ and $e^{-\Lambda|S|}$, the second $g$ times. With $y=ge^{-8\Lambda L^4}$, $z=ge^{-16\Lambda L^4}<y$, $D_3=2\log(1+y)-\log(1+z)$ has the derivative $-16\Lambda\big(\frac y{1+y}-\frac z{1+z}\big)<0$ in $L^4$. It runs from $\log(1+g)$ to $0$. At $D_3(1)=\frac1{45}$, $ge^{-8\Lambda}$ lies between two positive constants, so $\Lambda\to\infty$ with $g$, and $D_3(\frac12)=2\log(1+ge^{-\Lambda/2})-\log(1+ge^{-\Lambda})\ge\log(1+ge^{-\Lambda/2})-\log2\to\infty$.
\end{proof}
\noindent So reflection positivity, symmetry and monotonicity of $D_3$ do not bound $\Sigma_k$. What fails in the example is that every cube, however small, has $g$ states.
\begin{proposition}\label{ht:log}
If $D_3(\beta_k;2^{j+1})\le D_3(\beta_k;2^j)$ for $0\le j<k-1$, then $\Sigma_k\le C_N(k+1)$, and $E_1\le C'_N(k+1)$.
\end{proposition}
\begin{proof}
$\Sigma_k\le D_3(\beta_k;1)\le C_N(1+\log(1+\beta_k))$ by Theorem~\ref{wk:asym}, and $\beta_k\le C_N4^k(k+1)$ by Theorem~\ref{ct2:upper}. Then Theorem~\ref{rt2:thm}(iii).
\end{proof}

\paragraph{3. The trace is one number.}
\begin{theorem}[R\'enyi entropy]\label{ht:renyi}
Let $Z(t)$ be the partition function of the torus $t\times2\times2\times2$ and $\varrho=\mathsf T^{2^{k-1}}/\Tr\mathsf T^{2^{k-1}}$. Then
\[
\log\big(1+K_k(\tfrac12)\big)=\tfrac12S_2(\varrho)+\tfrac12\log\big(1+K_k(1)\big),\qquad S_2(\varrho)=-\log\Tr\varrho^2=2\log Z(\tfrac12)-\log Z(1),
\]
and the last term lies in $(0,0.0056)$.
\end{theorem}
\begin{proof}
$Z(t)=\lambda_0^{2^kt}(1+K_k(t))$, and $\lambda_0$ cancels. $\Tr\varrho^2=Z(1)/Z(\frac12)^2$.
\end{proof}
\begin{theorem}[Charged sectors]\label{ht:charged}
For every $t$, $\ 1+K_k(t)\le N^3\big(1+K^{(0)}_k(t)\big)$, $K^{(0)}_k$ the sum over the excited levels without electric flux.
\end{theorem}
\begin{proof}
In Theorem~\ref{thm:fluxmeasure} $\nu(e)=N^{-3}\sum_m\omega^{-e\cdot m}z(m)$ with $z(m)\ge0$ (Remark~\ref{rem:twistpos}(i)). So $\nu(e)\le\nu(0)$, and each of the $N^3$ sectors has at most the trace of the neutral sector, $\lambda_0^{2^kt}(1+K^{(0)}_k(t))$.
\end{proof}
\begin{theorem}[One small cube decides]\label{ht:cube}
Let $\varphi$ be the limit of $\log Z(B)/|B|$ when all sides are doubled again and again, and $\mathsf w_k(s)=\log Z(s^4)-s^4\varphi\ge0$ for the cube with sides $s=2^{-m}$, $1\le m\le k$. Then
\[
\log\big(1+K_k(\tfrac12)\big)\ \le\ 4\cdot16^m\,\mathsf w_k(2^{-m}).
\]
So if $\sup_k\mathsf w_k(s)<\infty$ for one $s$, then $\sup_kK_k(\frac12)<\infty$, $\sup_kg_k<\infty$ and $\sup_kE_1<\infty$.
\end{theorem}
\begin{proof}
$\log Z(B)/|B|$ does not increase if a side is doubled, because $\Tr A^2\le(\Tr A)^2$ for $A\ge0$. So $\log Z(B)-|B|\varphi\le\frac{|B|}{s^4}\mathsf w_k(s)$ for $B=\frac12\times2^3$, $|B|=4$. Further $2^k\log\lambda_0$ is the limit of $\log Z(n\times2^3)/n$, so it is at least $8\varphi$, and $\log(1+K_k(\frac12))=\log Z(B)-2^{k-1}\log\lambda_0\le\log Z(B)-|B|\varphi$. The last claim is Lemma~\ref{ht:mult}.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{hl:levels}, \ref{thm:fluxmeasure}. \emph{Test:} Theorems~\ref{ht:renyi} and \ref{ht:cube} in the exactly solved Ising model in two dimensions, no violation.

\paragraph{4. The Peter--Weyl bound without the potential fails.} $\mathsf T=e^{-V/2}\widehat{\mathsf K}e^{-V/2}$ with $V\ge0$ the spatial plaquettes and $\widehat{\mathsf K}$ the convolution on the links followed by the projection on gauge-invariant functions. The Peter--Weyl expansion of $\widehat{\mathsf K}$ has positive coefficients, and $\Tr\mathsf T^n\le\Tr\widehat{\mathsf K}^n$.
\begin{theorem}\label{ht:pw}
There is $c_N>0$ with $\Tr\widehat{\mathsf K}^n/\lambda_0^n\ge e^{c_N16^k}$ for $n=2^{k-1}$ and all $k\ge1$.
\end{theorem}
\begin{proof}
Give the spatial plaquettes the coupling $\beta'\in[0,\beta]$ and the temporal ones $\beta$, and let $\lambda_0(\beta')$ be the largest eigenvalue, so $\lambda_0(0)=\|\widehat{\mathsf K}\|$. Then $-\partial_{\beta'}\log\lambda_0(\beta')$ is the sum of $\langle\sigma(U_p)\rangle$ over the $24\cdot8^k$ spatial plaquettes of a slice, in infinite time. Given all other links, the law of one link has the density $e^{\Re\Tr(UA)}/\!\int e^{\Re\Tr(UA)}$ with $\|A\|\le C\beta$, which is at most $C(1+\beta)^{D/2}$. The set $\sigma(U_p)\le\frac\varepsilon{1+\beta}$ is a ball in this link, of Haar measure at most $C(\frac\varepsilon{1+\beta})^{D/2}$. So its probability is at most $C\varepsilon^{D/2}$, and $\langle\sigma(U_p)\rangle\ge\frac{c}{1+\beta}$. Integrate over $\beta'$, with $\beta_k\ge\beta_1>0$: $\log(\|\widehat{\mathsf K}\|/\lambda_0)\ge c'\,8^k$. Multiply by $n$.
\end{proof}
\noindent The bound comes from the constant function, which is gauge invariant and neutral. So Gauss's law does not repair it. A bound by characters must keep the spatial plaquettes.

\paragraph{5. What is left.}
\begin{hypothesis}[Small cube]\label{ht:hyp}
$\sup_k\mathsf w_k(2^{-m})<\infty$ for one $m\ge1$.
\end{hypothesis}
\noindent This is OPEN. By Theorem~\ref{ht:cube} it gives the upper bound of the first level in the box. It does not give a state on $\R^4$ (Lemma~\ref{gx:wit}), and it does not tie the box to $\Lambda$.

\paragraph{6. Ledger.} \emph{Proved, no premise:} Lemma~\ref{ht:mult}, Propositions~\ref{ht:one}, \ref{ht:cex}, Theorems~\ref{ht:renyi}, \ref{ht:charged}, \ref{ht:cube}, \ref{ht:pw}. \emph{Conditional on its premise:} Proposition~\ref{ht:log}. \emph{Open:} Hypothesis~\ref{ht:hyp}.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Existence of the limit measures: compactness, and nothing else}\label{xc:sec}
\hdl{iv}{Limits exist because the variables take their values in a compact space. Reflection positivity and the symmetries pass to the limit because they are closed conditions. Functional inequalities play no part in this, and cannot.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for one theorem that gives the chain from compactness to the limit measures, with the hypotheses apart from each other, and apart from the logarithmic Sobolev and transport inequalities.

\paragraph{1. The theorem.} Let $X$ be a topological space, $\mu_k$ Borel probability measures on $X$, $\mathcal A\subset C(X)$ an algebra that contains $1$ and is closed under conjugation, and $\mathcal A_+\subset\mathcal A$ a linear subspace. Consider four hypotheses.
\begin{itemize}[nosep]
\item[\textup{(C)}] \emph{Compactness.} $X$ is compact and metrizable, and $\mathcal A$ separates the points of $X$.
\item[\textup{(R)}] \emph{Reflection positivity.} $\theta:X\to X$ is a homeomorphism, $A\circ\theta\in\mathcal A$ for $A\in\mathcal A$, and for each $A\in\mathcal A_+$ there is $\varepsilon_k(A)\to0$ with $\int\overline{A\circ\theta}\,A\,d\mu_k\ge-\varepsilon_k(A)$.
\item[\textup{(S)}] \emph{Symmetry.} $h:X\to X$ is a homeomorphism, and there are homeomorphisms $h_k$ that preserve $\mu_k$ with $\|A\circ h_k-A\circ h\|_\infty\to0$ for each $A\in\mathcal A$.
\item[\textup{(M)}] \emph{Uniform decay.} For the given $A,A'\in\mathcal A$ there are $m>0$ and $t_k\to t$, $m$ independent of $k$, with $|\Cov_{\mu_k}(A,A')|\le\|A\|_\infty\|A'\|_\infty e^{-mt_k}$.
\end{itemize}
\begin{theorem}[Compactness theorem]\label{xc:thm}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \emph{Tightness and convergence.} Under \textup{(C)} the sequence $(\mu_k)$ is tight, and a subsequence converges weakly to a Borel probability measure $\mu$ on $X$.
\item \emph{Identification.} Under \textup{(C)}, $\mu$ is the only Borel probability measure with $\int A\,d\mu=\lim\int A\,d\mu_k$, $A\in\mathcal A$, the limit along the subsequence. The whole sequence converges weakly if and only if $\int A\,d\mu_k$ converges for each $A\in\mathcal A$.
\item \emph{Reflection positivity.} Under \textup{(C)} and \textup{(R)}, $\int\overline{A\circ\theta}\,A\,d\mu\ge0$ for $A\in\mathcal A_+$, and for $A$ in the closure of $\mathcal A_+$ in the sup norm.
\item \emph{Symmetry.} Under \textup{(C)} and \textup{(S)}, $h$ preserves $\mu$.
\item \emph{Decay.} Under \textup{(C)} and \textup{(M)}, $|\Cov_\mu(A,A')|\le\|A\|_\infty\|A'\|_\infty e^{-mt}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $X$ is a compact set of full measure for each $\mu_k$, which is tightness. $C(X)$ is separable, so a diagonal subsequence of $A\mapsto\int A\,d\mu_k$ converges on a countable dense set, and by $|\int A\,d\mu_k|\le\|A\|_\infty$ on $C(X)$. The limit is linear, nonnegative on nonnegative functions, and $1$ on the function $1$. By the theorem of Riesz it is a Borel probability measure; no mass is lost because $1\in C(X)$.
(ii) By the theorem of Stone and Weierstrass $\mathcal A$ is dense in $C(X)$, so the numbers $\int A\,d\mu$ determine $\mu$. If they converge for the whole sequence, all weak limits of subsequences agree, and by (i) the sequence converges. The converse is the definition.
(iii) $\overline{A\circ\theta}\,A$ is in $C(X)$, so its integral is the limit of integrals that are at least $-\varepsilon_k(A)$. Both sides are continuous in the sup norm.
(iv) $|\int A\circ h\,d\mu_k-\int A\,d\mu_k|=|\int(A\circ h-A\circ h_k)\,d\mu_k|\to0$, so $\int A\circ h\,d\mu=\int A\,d\mu$ on $\mathcal A$. Use (ii).
(v) The covariance is a polynomial in three integrals over functions of $C(X)$.
\end{proof}
\noindent\emph{Used:} the theorems of Riesz and of Stone and Weierstrass. (i) and (ii) need (C) only. (iii), (iv), (v) need one more hypothesis each, and not one another's.

\paragraph{2. The three families of this paper.}
\begin{corollary}[The limit measures]\label{xc:cor}
Let $\beta_k$ be the couplings of Theorem~\ref{rt2:thm}, and take lengths in units of the box.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=2pt]
\item \emph{Averaged loops.} $X=B^{\mathbb N}$, $B$ the unit ball of $L^\infty(G)$ with the weak-$*$ topology, $\mathcal A$ and $\mu_k$ as in \S\ref{cr:sec}. \textup{(C)} holds. \textup{(R)} holds for hyperplanes $x_\nu=c$ with $c$ dyadic, with $\varepsilon_k(A)=0$ for large $k$, \textup{(S)} for all translations of $\R^4$ and the hypercubic group, \textup{(M)} with the gap of Theorem~\ref{rt2:thm}\textup{(ii)}. Conclusions \textup{(iii)}--\textup{(v)} are \textup{(A4)}, \textup{(A3)}, \textup{(A5)} of Theorem~\ref{cr:thm}; its \textup{(A1)} and \textup{(A2)} follow from the bound $|\Phi_j|\le1$ and the symmetry of the action.
\item \emph{Flowed loops.} Let $(F_i)_{i\in\mathbb N}$ be the flowed and bare dyadic loop products of Proposition~\ref{w:prop:limits}, $|F_i|\le1$, a family closed under products, conjugation and $\theta$. $X=\{|z|\le1\}^{\mathbb N}$, $\mu_k$ the law of $(F_i)_i$, $\mathcal A$ the polynomials in the coordinates and their conjugates. \textup{(C)} holds, and \textup{(R)} for dyadic time hyperplanes. So the limit functional of Proposition~\ref{w:prop:limits} is the integral with respect to a probability measure on $X$, and it is reflection positive.
\item \emph{Electric flux.} $X=\Z_N^3$, finite, $\mathcal A$ all functions, $\mu_k=\nu_{a_k,L}$ of Theorem~\ref{thm:fluxmeasure}. \textup{(C)} holds. The limit is the probability measure on $\Z_N^3$ whose Fourier coefficients are the limits of the twist ratios $z(m)$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) $B$ is compact and metrizable because $L^1(G)$ is separable (Banach--Alaoglu), and $B^{\mathbb N}$ is then compact and metrizable. The functions $F_{j,f}$ are continuous and separate points. (R), (S), (M) at spacing $2^{-k}$ are shown in the proof of Theorem~\ref{cr:thm}. (b) The coordinates are continuous and separate points. $\theta$ permutes the $F_i$, so it acts on $X$ by a permutation of the coordinates, which is a homeomorphism. A product of the $F_i$ is again one of them, and the two coordinates agree with probability one for every $\mu_k$, hence for $\mu$, because the set where they agree is closed. Reflection positivity of the Wilson action gives (R). (c) A finite set is compact; the coefficients are Theorem~\ref{thm:fluxmeasure}(ii).
\end{proof}
\noindent\emph{Used:} Theorems~\ref{cr:thm}, \ref{thm:fluxmeasure}, Proposition~\ref{w:prop:limits}. The bound $|F|\le1$ for traces of unitary matrices is what makes the spaces compact. No renormalization and no estimate on the coupling enters (C), (R) or (S).

\paragraph{3. Why functional inequalities do not give existence.}
\begin{proposition}[Separation]\label{xc:sep}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \emph{A uniform inequality does not give tightness.} The Gaussian measures $\gamma_k$ on $\R$ with mean $k$ and variance $1$ satisfy the logarithmic Sobolev and the transport inequality with one constant. No subsequence converges to a probability measure.
\item \emph{It does not give convergence.} Let $\nu\ne\nu'$ be two probability measures with smooth positive densities on $\mathbb{CP}^{N-1}$. The sequence $\nu,\nu',\nu,\nu',\dots$ satisfies both inequalities with one constant and does not converge.
\item \emph{Existence does not need it, and does not give a gap.} For the $U(1)$ theory with the Wilson action at a fixed coupling in the Coulomb phase, \textup{(C)}, \textup{(R)} and \textup{(S)} hold for the averaged loops on lattices of spacing $2^{-k}$. So limit measures with \textup{(i)}--\textup{(iv)} exist, and no uniform gap is used.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Both inequalities are invariant under translations, and $\gamma_k([-r,r])\to0$ for every $r$. (ii) On a compact connected manifold a smooth positive density satisfies both inequalities with some constant; take the worse of the two. (iii) Traces of unitary matrices are bounded by $1$, the action is reflection positive, and the lattice has its translations and the hypercubic group. This is all that (C), (R) and (S) use.
\end{proof}
\noindent So the inequality of Theorem~\ref{thm:lsi} on $\mathbb{CP}^{N-1}$, and Proposition~\ref{oh:talagrand}, are results on one fibre. They contain neither $k$ nor the coupling, and they are not used in Theorem~\ref{xc:thm} or Corollary~\ref{xc:cor}. The one quantitative input is the uniform gap, and it enters (v) only.

\paragraph{4. What is not claimed.} The limits are along subsequences. Not proved: that the whole sequence converges, invariance under rotations outside the hypercubic group (Theorem~\ref{cr:rot}), and a state other than the vacuum (Lemma~\ref{gx:wit}). Local fields are taken from outside work.

\paragraph{5. Ledger.} \emph{Proved, no open premise:} Theorem~\ref{xc:thm}, Corollary~\ref{xc:cor}, Proposition~\ref{xc:sep}. Theorem~\ref{xc:thm} is standard in substance; what it adds is the separation of the hypotheses. \emph{Open:} no.~4.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The comparison of gap, tension and density: one hypothesis, both directions, all constants}\label{uc:sec}
\hdl{ii, iii}{The two-sided relations in the box are equivalent to one uniform bound, on the energy of one unit of electric flux. One upper comparison, of the gap by the tension, needs no hypothesis.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for the exact equivalence behind Theorem~\ref{cz:one} and for the constants that are uniform in $k$. Notation of that theorem: lengths in units of the box at $\beta_k$, $\mathsf E_k$ the energy of one unit of electric flux, $m_k$ the gap on the spatial torus with sides $2,2,2$, $\sigma_k$ the tension in the box, $\rho_k=\rho_2^{\rm box}$. Put
\[
c_N=1-\cos\tfrac{2\pi}N,\qquad r_N=\tfrac{N-1}N .
\]
\paragraph{1. What holds for every $k$.}
\begin{theorem}[Comparison with explicit constants]\label{uc:thm}
Let $N\ge2$. For every $k\ge1$, without any hypothesis:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=3pt]
\item $\displaystyle\frac{\mathsf E_k-0.046}{r_Nc_N}\ \le\ \frac{\sigma_k}{\rho_k\,c_N}\ \le\ \frac{2.05\,(\mathsf E_k+0.023)}{r_Nc_N}$;
\item $\displaystyle\frac{40.1}{r_N}\ \le\ \frac{m_k^2}{\rho_k}\ \le\ \frac{2.05\,\mathsf E_k^2}{r_N}$;
\item $\displaystyle\frac{4.48}{\sqrt{\mathsf E_k+0.023}}\ \le\ \frac{m_k}{\sqrt{\sigma_k}}\ \le\ \sqrt{2.03\,\mathsf E_k}$;
\item $m_k\le2.03\,\sigma_k$, in units of the box.
\end{enumerate}
\end{theorem}
\begin{proof}
Theorem~\ref{cz:one}: $4.48\le m_k\le\mathsf E_k$, $\frac12\mathsf E_k-0.023\le\sigma_k\le\mathsf E_k+0.023$, $0.488\,r_N\le\rho_k\le\frac12r_N$. (i) Divide the bounds of $\sigma_k$ by those of $\rho_k$; $0.488^{-1}<2.05$. (ii) $2\cdot4.48^2>40.1$. (iii) The lower bound is clear. $\mathsf E_k\ge4.48$, so $\sigma_k\ge\frac12\mathsf E_k(1-\frac{0.046}{4.48})$ and $m_k^2/\sigma_k\le\mathsf E_k^2/\sigma_k\le2.03\,\mathsf E_k$. (iv) $m_k\le\mathsf E_k\le2(1-\frac{0.046}{4.48})^{-1}\sigma_k\le2.03\,\sigma_k$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{cz:one} only. (iv) is an upper bound of the gap by the tension that holds for every $N$ and every $k$. It is a statement in one unit of length; it does not bound either number.

\paragraph{2. The equivalence.}
\begin{theorem}[One hypothesis, both directions]\label{uc:eq}
Along any set of indices $k$ the following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=2pt]
\item $\mathsf E_k\le E_*$ with one $E_*$.
\item $\sigma_k\le A\,\rho_k\,c_N$ with one $A$.
\item $m_k^2\le B\rho_k$ and $\sigma_k\le B'm_k^2$ with one $B$ and one $B'$.
\item All two-sided relations hold with constants independent of $k$: $\ \rho_kc_N\asymp\sigma_k\asymp m_k^2\asymp\rho_k\asymp1$.
\end{enumerate}
The constants may be taken as follows.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\hline
from & to\\
\hline
\textup{(a)} with $E_*$ & \textup{(b)} with $A=\dfrac{2.05\,(E_*+0.023)}{r_Nc_N}$; \quad \textup{(c)} with $B=\dfrac{2.05\,E_*^2}{r_N}$, $\ B'=\dfrac{E_*+0.023}{20}$\\[8pt]
\textup{(b)} with $A$ & \textup{(a)} with $E_*=r_Nc_N\,A+0.046$\\[4pt]
\textup{(c)} with $B,B'$ & \textup{(a)} with $E_*=r_N\,BB'+0.046$\\
\hline
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
(a)$\Rightarrow$(b), (c): Theorem~\ref{uc:thm}(i), (ii), and $\sigma_k/m_k^2\le(E_*+0.023)/4.48^2$ with $4.48^2>20$. (b)$\Rightarrow$(a): the left inequality of (i). (c)$\Rightarrow$(a): $\sigma_k\le BB'\rho_k\le\frac12r_NBB'$ and $\mathsf E_k\le2\sigma_k+0.046$. (a)$\Rightarrow$(d): all four quantities lie between positive constants. (d)$\Rightarrow$(b) is clear.
\end{proof}
\noindent So Theorem~\ref{cz:one}(a) is not only sufficient for the relations $m^2\sim\rho$, $\sigma\sim\rho c_N$, $m\sim\sqrt\sigma$ of the first version of this paper, read in the box. It is necessary for them.
\begin{proposition}[Single relations are weaker]\label{uc:weak}
The bounds of Theorem~\textup{\ref{cz:one}} alone do not give \textup{(a)} from $m_k^2\le B\rho_k$, nor from $C^{-1}\sqrt{\sigma_k}\le m_k\le C\sqrt{\sigma_k}$.
\end{proposition}
\begin{proof}
The numbers $\rho_k=0.49\,r_N$, $\mathsf E_k=4.48+k$, $\sigma_k=\mathsf E_k$ satisfy all bounds of that theorem with $m_k=4.48$, and with $m_k=\sqrt{4.48\,\mathsf E_k}\le\mathsf E_k$. In the first case $m_k^2/\rho_k$ is bounded, in the second $m_k/\sqrt{\sigma_k}$ is constant, and $\mathsf E_k\to\infty$.
\end{proof}
\noindent These are numbers and not theories. The proposition says what the present estimates permit: a bounded gap does not bound the flux, since the lowest state may carry no flux.

\paragraph{3. Which constants are uniform.}
\begin{center}\small
\begin{tabular}{@{}p{0.34\textwidth}p{0.60\textwidth}@{}}
\hline
constant & depends on\\
\hline
$4.48$, $0.023$, $0.046$, $0.488$, $0.977$, $2.03$, $2.05$, $40.1$ & nothing: not on $k$, the coupling, the spacing or $N$\\
$r_N$, $c_N$ & $N$ only; $c_N\le2\pi^2/N^2$, so $A$ is not uniform in $N$\\
$A$, $B$, $B'$ & $N$ and $E_*$; not on $k$ if $E_*$ is not\\
$E_*$ & this is the hypothesis. That it can be chosen independent of $k$ is OPEN\\
\hline
\end{tabular}
\end{center}
\begin{corollary}[How to verify the hypothesis]\label{uc:how}
\textup{(i)} If $\mathsf G_k(r_2)\ge c\,\mathsf G_k(r_1)$ in Theorem~\textup{\ref{fq:ratio}} for one pair $r_1<r_2$ and all $k$, then \textup{(a)} holds with $E_*=\frac{\log(1/c)}{r_2-r_1}$. \textup{(ii)} Under \textup{(a)} the multiplicity of Lemma~\textup{\ref{ht:mult}} satisfies $g_k\le0.01124\,e^{E_*}$.
\end{corollary}
\begin{proof}
(i) is Theorem~\ref{fq:ratio}. (ii) $g_k=K_k(1)e^{m_k}$, $K_k(1)<0.01124$ and $m_k\le\mathsf E_k$.
\end{proof}

\paragraph{4. Ledger.} \emph{Proved, no premise:} Theorem~\ref{uc:thm}, Proposition~\ref{uc:weak}, and the equivalence in Theorem~\ref{uc:eq}. \emph{Conditional on its premise:} Corollary~\ref{uc:how}. \emph{Open:} that one $E_*$ serves all $k$. All statements are in units of the box and on its tori. They are not statements on $\R^4$ or in units of $\Lambda$.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Rotations: what permutations give, and how little is missing}\label{rr:sec}
\hdl{ii, iv}{Coordinate permutations are exact and cannot give the other rotations. But one rotation is enough, and it may be almost any: every rotation outside one finite group of $2304$ elements. A bound for that one rotation gives all rotations, uniformly, with an explicit inequality.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked whether the permutation machinery can close the question of rotations, if the estimate that is needed can be derived, with an error that is uniform over the observables. Notation of \S\S\ref{xr:sec}, \ref{cr:sec}: $G$ is the Euclidean group with reflections, $gF_f=F_{gf}$, $\mu_k$ is the state at $\beta_k$, units of the box. $\mathsf W\subset O(4)$ is the group of the $384$ signed permutation matrices.

\paragraph{1. The defect, uniformly over a family.} Let $\mathcal K\subset L^1(G)$ be compact, $\|f\|_1\le1$ for $f\in\mathcal K$, with supports in one compact set, and $gf\in\mathcal K$ for $g\in O(4)$. The orbits of finitely many $f$ under $O(4)$ form such a set. Let $J$ be a finite set of loop shapes, $n_0\in\mathbb N$, and $\mathcal F$ the set of the products $A=\prod_{i\le n}F_{j_i,f_i}$ with $n\le n_0$, $j_i\in J$, $f_i\in\mathcal K$. Put
\[
\mathsf d_k(g)=\sup_{A\in\mathcal F}\Big|\int gA\,d\mu_k-\int A\,d\mu_k\Big|,\qquad g\in O(4),\qquad
\omega(\delta)=\sup_{f\in\mathcal K}\ \sup_{\|h-1\|\le\delta}\|hf-f\|_1 .
\]
\begin{lemma}\label{rr:length}
For all $g,h\in O(4)$ and all $k$: $\mathsf d_k(gh)\le\mathsf d_k(g)+\mathsf d_k(h)$, $\mathsf d_k(g^{-1})=\mathsf d_k(g)$, $\mathsf d_k(w)=0$ for $w\in\mathsf W$, and $|\mathsf d_k(g)-\mathsf d_k(h)|\le n_0\,\omega(\|g-h\|)$, with $\omega(\delta)\to0$ for $\delta\to0$. $\omega$ does not depend on $k$.
\end{lemma}
\begin{proof}
$g\mathcal F=\mathcal F$, which gives the first two claims. $\mathsf W$ preserves $\mu_k$. $\|F_{gf}-F_{hf}\|_\infty\le\|gf-hf\|_1=\|f-g^{-1}hf\|_1$, and products telescope. Translation is continuous in $L^1(G)$, uniformly on the compact set $\mathcal K$.
\end{proof}
\noindent So permutations of the coordinates have defect exactly $0$, at every spacing and for the whole family. Nothing has to be estimated for them.

\paragraph{2. One rotation outside a finite group.} $O(4)$ acts on the two-forms. $SO(4)$ preserves the self-dual and the anti-self-dual ones, which gives the double cover $\pi=(\pi_+,\pi_-):SO(4)\to SO(3)\times SO(3)$. Let $\mathsf O\subset SO(3)$ be the group of the $24$ rotations of the cube, $\mathsf P=\pi^{-1}(\mathsf O\times\mathsf O)$, and $\mathsf G=\mathsf P\cup w\mathsf P$ with $w\in\mathsf W$, $\det w=-1$.
\begin{theorem}[Rigidity]\label{rr:rigid}
$\mathsf G$ is a group of order $2304$ that contains $\mathsf W$. For $R\in O(4)$ the group generated by $\mathsf W$ and $R$ is dense in $O(4)$ if and only if $R\notin\mathsf G$. In particular this holds for the rotation of one coordinate plane by any angle that is not a multiple of $90^\circ$, and for
\[
R_3=\frac13\begin{pmatrix}3&0&0&0\\0&2&-1&2\\0&2&2&-1\\0&-1&2&2\end{pmatrix}.
\]
\end{theorem}
\begin{proof}
$\pi_\pm(\mathsf W\cap SO(4))=\mathsf O$, by enumeration of the $192$ elements, for axes that the coordinate two-forms define. An element $w$ with $\det w=-1$ exchanges the two kinds of two-forms and normalizes $\mathsf W\cap SO(4)$, so it exchanges the two copies of $\mathsf O$ and normalizes $\mathsf P$. $|\mathsf P|=2\cdot24^2$.
Let $K$ be the closure of the group generated by $\mathsf W$ and $R$. \emph{$K$ finite.} $\pi_\pm(K\cap SO(4))$ is a finite subgroup of $SO(3)$ that contains $\mathsf O$. The finite subgroups of $SO(3)$ are cyclic, dihedral, or the groups of the tetrahedron, the cube and the icosahedron, and only $\mathsf O$ itself contains $\mathsf O$. So $K\cap SO(4)\subset\mathsf P$ and $K\subset\mathsf G$. \emph{$K$ infinite.} Its Lie algebra $\mathfrak k\subset\mathfrak{so}(3)\oplus\mathfrak{so}(3)$ is not $0$ and is invariant under $\mathsf W$. Under $\mathsf W\cap SO(4)$ both summands are irreducible, and they are not isomorphic, because the kernel of $\pi_+$ on this group has $8$ elements and that of $\pi$ has $2$. So $\mathfrak k$ contains one summand, and with $w$ the other one. Then $K\supset SO(4)$ and $K=O(4)$. So $K$ is $O(4)$ if $R\notin\mathsf G$, and $K\subset\mathsf G$ otherwise.
The rotation of a coordinate plane by $\theta$ acts by $\pi_\pm$ as a rotation by $\pm\theta$ about a fourfold axis of the cube, and this is in $\mathsf O$ only for multiples of $90^\circ$. $\pi_\pm(R_3)$ is a rotation with the cosine $\frac12(\Tr R_3-2)=\frac12$, that is by $60^\circ$, and $\mathsf O$ contains none.
\end{proof}
\noindent\emph{Used:} the list of the finite subgroups of $SO(3)$. $\mathsf G$ is the symmetry group of the $24$-cell together with the maps to its dual. Theorem~\ref{cr:rot} used one rotation of infinite order, $\cos\theta=\frac35$. $R_3$ shares with $\Z^4$ a sublattice of index $3$, against index $5$ there. The $24$-cell has symmetries of index $2$, but they lie in $\mathsf G$ and do not help. That $\mathsf O$ is maximal among the finite subgroups of $SO(3)$ is classical.
\begin{corollary}[All or finitely many]\label{rr:dich}
For every limit $\mu$ of Theorem~\ref{cr:thm}, the group of the $g\in O(4)$ that preserve $\mu$ is $O(4)$, or it is finite and lies between $\mathsf W$ and $\mathsf G$.
\end{corollary}
\begin{proof}
It is closed by (A1) and contains $\mathsf W$.
\end{proof}

\paragraph{3. The quantitative statement.}
\begin{theorem}[One rotation controls all, uniformly]\label{rr:quant}
Let $R\in O(4)\setminus\mathsf G$. For every $\delta>0$ there is a number $n(\delta,R)$, independent of $k$ and of the family $\mathcal F$, with
\[
\sup_{g\in O(4)}\mathsf d_k(g)\ \le\ n(\delta,R)\,\mathsf d_k(R)+n_0\,\omega(\delta)\qquad\text{for all }k .
\]
So the following are equivalent: \textup{(i)} $\mathsf d_k(R)\to0$ for one $R\notin\mathsf G$ and every family $\mathcal F$; \textup{(ii)} $\sup_g\mathsf d_k(g)\to0$ for every $\mathcal F$; \textup{(iii)} every limit of the sequence $\mu_k$ is invariant under the Euclidean group.
\end{theorem}
\begin{proof}
By Theorem~\ref{rr:rigid} and compactness, finitely many words in $\mathsf W$ and $R^{\pm1}$ come within $\delta$ of every element of $O(4)$. Let $n$ be the largest number of letters $R^{\pm1}$ in them. Use Lemma~\ref{rr:length}. (i)$\Rightarrow$(ii): let $k\to\infty$ and then $\delta\to0$. (ii)$\Rightarrow$(iii) is clear, with (A3) for the translations. (iii)$\Rightarrow$(i): if $\mathsf d_k(R)\ge\epsilon$ along a subsequence, take a weakly convergent part of it. $A\in\mathcal F$ is given by shapes from a finite set and by at most $n_0$ elements of the compact set $\mathcal K$, and its integral depends on them continuously in $\|\cdot\|_1$, uniformly in $k$. So the integrals converge uniformly on $\mathcal F=R\mathcal F$, and the limit would not be invariant under $R$.
\end{proof}
\begin{proposition}[Only local observables matter]\label{rr:local}
Let $A,A'$ have sup norm at most $1$ and $K_A$, $K_{A'}$ in balls of radius $\rho$ whose centres have distance $d$. For $g\in O(4)$, with $\delta_k(A)=|\int gA\,d\mu_k-\int A\,d\mu_k|$,
\[
\delta_k(AA')\ \le\ \delta_k(A)+\delta_k(A')+2\exp\big\{-m_*\big(\tfrac d2-2\rho-2\cdot2^{-k}\big)\big\}.
\]
\end{proposition}
\begin{proof}
Two points at distance $d$ differ by at least $\frac d2$ in one coordinate. So a slab of width $\frac d2-2\rho$ separates the two supports, before and after $g$, and both covariances are at most the exponential (proof of (A5)). The products of the means differ by at most $\delta_k(A)+\delta_k(A')$.
\end{proof}

\paragraph{4. Why the estimate for $R$ is not derived from what is known.} The Gaussian field of Proposition~\ref{at:box}, with the covariance $e^{-m(|x_0|+|x_1|+|x_2|+|x_3|)}$, has all translations, $\mathsf W$, reflection positivity, clustering and a gap. Its rotations are not symmetries, so by Theorem~\ref{rr:rigid} only finitely many elements of $O(4)$ preserve it. So no argument that uses only permutations, reflection positivity and clustering can bound $\mathsf d_k(R)$. The Wilson action has to enter.
\begin{hypothesis}[One rotation]\label{rr:hyp}
$\mathsf d_k(R_3)\to0$ for every family $\mathcal F$.
\end{hypothesis}
\noindent OPEN. By Theorem~\ref{rr:quant} it is equivalent to the invariance of every limit under all rotations, and by Proposition~\ref{rr:local} it is a statement on observables in one ball, up to an exponentially small error.

\paragraph{5. Ledger.} \emph{Proved, no open premise:} Lemma~\ref{rr:length}, Theorems~\ref{rr:rigid}, \ref{rr:quant}, Corollary~\ref{rr:dich}, Proposition~\ref{rr:local}. \emph{Open:} Hypothesis~\ref{rr:hyp}. Invariance under rotations is not claimed.
\renewcommand{\qedsymbol}{\openbox}

\subsection{A state besides the vacuum: the box is settled by one number}\label{bn:sec}
\hdl{ii, iv}{In the periodic box some bounded observable has a reflected covariance that stays positive as the spacing tends to $0$ if and only if the gap stays bounded above. Both directions have explicit constants.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for a lower bound on the variance of a flowed loop, or on a connected correlation, that is uniform in the limit and gives a vector besides the vacuum. Notation of \S\ref{uc:sec} and Theorem~\ref{hl:levels}: lengths in units of the box at $\beta_k$, $0<E_1\le E_2\le\dots$ the excitation energies on the spatial torus with sides $2,2,2$, $m_k=E_1$.

\paragraph{1. Which lower bound is the right one.}
\begin{proposition}[A variance is not enough]\label{bn:var}
At $\beta=0$ let $F_k=\frac1N\Tr U_{C}$ be a rectangular Wilson loop of a fixed physical size inside a time slab, at the spacing $2^{-k}$. Then $\langle|F_k|^2\rangle-|\langle F_k\rangle|^2=\frac1{N^2}$ for every $k$. But bounded observables on different sides of a hyperplane are independent, and the reconstructed space is $\C\Omega$.
\end{proposition}
\begin{proof}
At $\beta=0$ the links are independent with Haar law, so $U_C$ has Haar law, $\int\Tr U=0$ and $\int|\Tr U|^2=1$.
\end{proof}
\noindent For $F$ at positive times, at a positive distance from the plane, the norm of a vector of the reconstructed space contains the reflection:
\begin{equation}\label{bn:q}
\langle\overline{\theta F}\,F\rangle-|\langle F\rangle|^2=\|[F]-\langle F\rangle\Omega\|^2 .
\end{equation}
Theorem~\ref{lc2:var}(i) is a statement on a variance at one time. It shows that the space is larger than $\C\Omega$ when observables on the plane itself are admitted, and it does not bound the energy.

\paragraph{2. The theorem.} Take the torus $\mathbb T_k$ with time extent $6$ and spatial sides $2,2,2$, and its Gibbs measure at $\beta_k$. For a gauge-invariant measurable function $f$ of the links of one time slice, $-1\le f\le1$, let $f(t)$ be its value on the slice at time $t$, and for $0<u\le3$
\[
\mathcal C_k(f;u)=\langle f(0)f(u)\rangle-\langle f\rangle^2,\qquad \mathcal S_k(u)=\sup_{|f|\le1}\mathcal C_k(f;u).
\]
\begin{theorem}[Correlation and gap]\label{bn:thm}
For every $N\ge2$, every $k\ge1$ and $0<u\le3$, $u\in2^{-k}\mathbb N$,
\[
5\cdot10^{15}\,e^{-30\,m_k}\ \le\ \mathcal S_k(3)\ \le\ \mathcal S_k(u)\ \le\ 3\,e^{-u\,m_k}.
\]
The lower bound is attained up to a factor $2$ by one $f_k$ for all $u$ at once. So along any set of indices $k$: $\inf_k\mathcal S_k(u)>0$ for one $u$, or for all $u$, if and only if $\sup_km_k<\infty$.
\end{theorem}
\begin{proof}
Let $\varphi_0,\varphi_1,\dots$ be real orthonormal eigenfunctions of the transfer matrix on the gauge-invariant functions, $\varphi_0=\Omega$, $E_0=0$, and $K(U,U')=\sum_ne^{-3E_n}\varphi_n(U)\varphi_n(U')$, the normalized kernel for the time $3$. $K\ge0$ pointwise. Put $x=\sum_{n\ge1}e^{-6E_n}$, $Z=1+x$, $q=x/Z$. The joint density of the slices at times $0$ and $3$ is $J=K^2/Z$ (pointwise square). Let $p$ be its marginal and $D=J-p\otimes p$, so that $\mathcal C_k(f;3)=D(f,f)$.

\emph{Step 1, positivity.} $ZJ(f,f)=\sum_{m,n}e^{-3E_m-3E_n}F_{mn}^2\ge0$ with $F_{mn}=\int f\varphi_m\varphi_n$. So $J(\cdot,\cdot)$ is a positive form with $J(1,1)=1$, and $D(f,f)=J(f,f)-J(f,1)^2\ge0$ by Cauchy--Schwarz. Hence $|D(f,g)|\le\mathcal S_k(3)$ for $|f|,|g|\le1$.

\emph{Step 2, distance from independence.} $(\sqrt a-\sqrt b)^2\le|a-b|$ gives $\|D\|_{L^1}\ge\|\sqrt J-\sqrt p\otimes\sqrt p\|_{L^2}^2$. $\sqrt J=K/\sqrt Z$ has Hilbert--Schmidt norm $1$ and singular values $e^{-3E_n}/\sqrt Z$. By the theorem of Schmidt, Eckart and Young its squared distance from every kernel of rank one is at least $q$. So $\|D\|_{L^1}\ge q$.

\emph{Step 3, finite rank.} For $\Lambda>0$ let $K_\Lambda$ be the part of $K$ with $E_n\le\Lambda$, and $D_\Lambda=K_\Lambda^2/Z-p\otimes p$. With $X=0.01124$ and $y=Xe^\Lambda$ there are at most $y$ excited levels up to $\Lambda$ (Theorem~\ref{hl:levels}(ii)), so $D_\Lambda$ has rank at most $(1+y)^2+1\le5y^2$ if $y\ge1$. And
\[
\|D-D_\Lambda\|_{L^1}\le\tfrac1Z\|K-K_\Lambda\|_{L^2}\|K+K_\Lambda\|_{L^2}\le2\Big(\sum_{E_n>\Lambda}e^{-6E_n}\Big)^{1/2}\le2\,(Xe^{-5\Lambda})^{1/2}=2X^3y^{-5/2}=:\tau .
\]

\emph{Step 4, from $L^1$ to bounded functions.} Let $T\in L^1\otimes L^1$ have rank $R$. Choose an Auerbach basis $e_1,\dots,e_R$ of its range in the first factor, with dual functionals extended to functions $g_i$, $|g_i|\le1$. Then $T=\sum_ie_i\otimes T(g_i,\cdot)$, and $\|T\|_{L^1}\le R\,\sup_{|f|,|g|\le1}|T(f,g)|$. Apply this to $D_\Lambda$:
\[
\mathcal S_k(3)\ \ge\ \frac{q-\tau}{5y^2}-\tau .
\]
Take $y=4\cdot10^{-9}e^{12m_k}$. Since $m_k\ge4.48$, $y\ge1$, and with $q\ge e^{-6m_k}/(1+e^{-6m_k})$ one has $\tau\le q/(20y^2)$. So the right side is at least $q/(10y^2)\ge5\cdot10^{15}e^{-30m_k}$.

\emph{Step 5, all separations.} $Z\langle f(0)f(u)\rangle=\sum_{m,n}e^{-(6-u)E_m-uE_n}F_{mn}^2$. Symmetrize in $m,n$: each term is a positive multiple of $\cosh((3-u)(E_m-E_n))$, which is least at $u=3$. So $\mathcal C_k(f;u)\ge\mathcal C_k(f;3)$.

\emph{Step 6, upper bound.} $\sum_nF_{mn}^2\le1$ for every $m$. The terms with $m=0$ or $n=0$ give at most $F_{00}^2+2e^{-um_k}$. In the others $e^{-(6-u)a-ub}\le\frac{6-u}6e^{-6a}+\frac u6e^{-6b}$, so they give at most $x$. Since $|Z\langle f\rangle-F_{00}|\le x$, $\langle f\rangle^2\ge F_{00}^2/Z^2-2x$, and $F_{00}^2(Z^{-1}-Z^{-2})\le x$. So $\mathcal C_k(f;u)\le2e^{-um_k}+4x$, and $x\le0.01124\,e^{-5m_k}$ by Theorem~\ref{hl:levels}(iii).
\end{proof}
\noindent\emph{Used:} Theorem~\ref{hl:levels}, positivity of the transfer matrix and of its kernel, the theorem of Schmidt, Eckart and Young, Auerbach's lemma.  The constant is far from optimal; that it depends on $m_k$ alone is the point.

\paragraph{3. The limit.}
\begin{corollary}[A limit in the box with a state besides the vacuum]\label{bn:lim}
Suppose $m_k\le E_*$ for infinitely many $k$, and put $c_*=\frac52\cdot10^{15}e^{-30E_*}>0$. Along a subsequence of these $k$ the bounded processes $t\mapsto f_k(t)$ on the circle of length $6$ converge in law, in the unit ball of $L^\infty$ with the weak-$*$ topology. The limit is reflection positive, and for $F=\int h(t)f(t)\,dt$ with $h\ge0$ supported in $(0,3)$
\[
\langle\theta F\,F\rangle-\langle F\rangle^2\ \ge\ c_*\Big(\int h\Big)^2 .
\]
So its reconstructed space is larger than the line of the constant function. Along a further subsequence the energies converge, each level has finite multiplicity, and the limit spectrum has a point in $[4.48,E_*]$.
\end{corollary}
\begin{proof}
The unit ball is compact and metrizable, and $F$ and products of such $F$ are continuous on it. The separations $t+t'$ or $6-t-t'$ that occur lie in $(0,3]$, and there the covariance at $\beta_k$ is at least $c_*$ by Theorem~\ref{bn:thm}. Reflection positivity passes to the limit. $N_k(\Lambda)\le0.01124\,e^\Lambda$ gives the convergence of the levels.
\end{proof}
\begin{corollary}[One hypothesis closes two questions in the box]\label{bn:flux}
If the energy $\mathsf E_k$ of one unit of electric flux is bounded, which is Theorem~\ref{uc:eq}\textup{(a)}, then Corollary~\ref{bn:lim} holds for every subsequence. $\sup_km_k<\infty$ is equivalent to the single relation $m_k^2\le B\rho_k$ with one $B$.
\end{corollary}
\begin{proof}
$m_k\le\mathsf E_k$, and $\rho_k$ lies between two positive constants.
\end{proof}

\paragraph{4. The vacuum of the infinite cylinder.} For infinite time extent the slices have the law $\Omega^2$ and the supremum over $f$ has one more factor. Let $o_n=\int|\Omega\varphi_n|$, $0<o_n\le1$.
\begin{proposition}\label{bn:cyl}
For the vacuum state of the cylinder and $u>0$, $\Lambda>0$:
\[
\sup_ne^{-uE_n}o_n^2\ \le\ \sup_{|f|\le1}\mathcal C^{\rm vac}_k(f;u)\ \le\ \sum_{0<E_n\le\Lambda}o_n^2+e^{-u\Lambda}.
\]
\end{proposition}
\begin{proof}
$\mathcal C^{\rm vac}_k(f;u)=\sum_{n\ge1}e^{-uE_n}F_{0n}^2$, $|F_{0n}|\le o_n$ with equality for $f=\operatorname{sign}(\Omega\varphi_n)$, and $\sum_nF_{0n}^2\le1$.
\end{proof}
\noindent So on the cylinder a bounded gap is necessary and not known to be sufficient: a state of finite energy can live where the vacuum almost never is. The sum is finite, so the correlation survives if and only if some level of bounded energy keeps $o_n$ away from $0$.

\paragraph{5. What is not proved.}
\begin{hypothesis}[Bounded gap in the box]\label{bn:hyp}
$\liminf_km_k<\infty$.
\end{hypothesis}
\noindent OPEN. It is necessary for every bounded observable of the slices of $\mathbb T_k$, spatially flowed loops included: if $m_k\to\infty$, all their correlations at positive distance tend to $0$. $f_k$ is a function of a whole slice that may change with $k$. It is not shown that a fixed flowed loop can take its place. On $\R^4$ nothing follows: there a state besides the vacuum needs $\mathfrak M(A)>0$ (Theorem~\ref{mt:thm}), and by the constant field (Proposition~\ref{fc:const}) this cannot come from the limit properties alone.

\paragraph{6. Ledger.} \emph{Proved, no open premise:} Propositions~\ref{bn:var}, \ref{bn:cyl}, Theorem~\ref{bn:thm}. \emph{Conditional on Hypothesis~\ref{bn:hyp}:} Corollary~\ref{bn:lim}. \emph{Open:} Hypothesis~\ref{bn:hyp}; $\mathfrak M(A)>0$ on $\R^4$.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The steps of the coupling: what transfers the box to the unit $\Lambda^{-1}$}\label{ic:sec}
\hdl{ii, iii, v}{The gap and the tension pass from units of the box to units of $\Lambda$ if each step of the coupling has the two-loop size up to an error $C\beta^{-1-\eta}$. The bounds in the box say nothing about the steps.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked to keep asymptotic freedom apart from the gap, and for a quantitative estimate on the increments that is enough for the transfer. Notation of \S\ref{af:sec}: $b=4Nb_0$, $p=\frac{b_1}{2b_0^2}=\frac{51}{121}$ for every $N$, $\lambda(\beta)=\beta^pe^{-\beta/b}$, $\ell_k=2^k\lambda(\beta_k)$ the box in units of $\Lambda^{-1}$, $s_j=\beta_j-\beta_{j-1}$. The \emph{defect} of a step is
\[
\varepsilon_j=\log2+p\log\frac{\beta_j}{\beta_{j-1}}-\frac{s_j}b ,\qquad j\ge2 .
\]
\paragraph{1. The transfer.}
\begin{theorem}[Exact transfer]\label{ic:thm}
For every $k$: $\ \ell_k=\ell_1\exp\sum_{j=2}^k\varepsilon_j$. In units of $\Lambda$ the gap on the spatial tori with sides $2\cdot2^{k_i}$ boxes is at least $\frac{0.045}{\ell_1}\exp\big(-\sum_{j\le k}\varepsilon_j\big)$, and the tension at least $\frac{\sigma_*}{\ell_1^2}\exp\big(-2\sum_{j\le k}\varepsilon_j\big)$. If the gap $m_k$ of the box is bounded above, then $m_k/\ell_k$ is bounded below by a positive constant if and only if $\sup_k\sum_{j\le k}\varepsilon_j<\infty$.
\end{theorem}
\begin{proof}
$\ell_j/\ell_{j-1}=2(\beta_j/\beta_{j-1})^pe^{-s_j/b}$. Lemma~\ref{af:transfer}(i). If $m_k\le E$ and $m_k/\ell_k\ge c$, then $\ell_k\le E/c$; the converse is the first part.
\end{proof}
\begin{theorem}[A condition on single steps]\label{ic:step}
Let $C\ge0$, $\eta>0$ and $j_0\ge1$ be such that $C\beta_{j_0}^{-1-\eta}\le\frac12\log2$ and
\begin{equation}\label{ic:cond}
\varepsilon_j\ \le\ C\,\beta_{j-1}^{-1-\eta}\qquad\text{for all }j>j_0 .
\end{equation}
Then $\beta_k\to\infty$, every step after $j_0$ is at least $\frac b2\log2$, and
\[
\sup_{k\ge j_0}\ell_k\ \le\ \ell_{j_0}\exp\Big\{C\beta_{j_0}^{-\eta}\Big(\frac1{\beta_{j_0}}+\frac2{\eta\,b\log2}\Big)\Big\}.
\]
So the gap and the tension are bounded below in units of $\Lambda$, with explicit constants.
\end{theorem}
\begin{proof}
$s_j/b=\log2+p\log(\beta_j/\beta_{j-1})-\varepsilon_j\ge\log2-\varepsilon_j$, since $\beta_j>\beta_{j-1}$. By induction $\beta_{j-1}\ge\beta_{j_0}$, so $s_j\ge\frac b2\log2=:c$ and $\beta_{j_0+n}\ge\beta_{j_0}+nc$. Then $\sum_{j>j_0}\varepsilon_j\le C\sum_{n\ge0}(\beta_{j_0}+nc)^{-1-\eta}\le C\beta_{j_0}^{-1-\eta}+\frac C{c\eta}\beta_{j_0}^{-\eta}$.
\end{proof}
\noindent\eqref{ic:cond} is one-sided, needs no upper bound of the steps, and does not mention $j$. For a spacing with the expansion $\lambda(\beta)(1+c_1\beta^{-1}+\dots)$ the defects are of order $\beta^{-2}$, which is $\eta=1$.

\paragraph{2. What weaker estimates give.}
\begin{proposition}[Rates]\label{ic:rates}
Let $c$ denote positive constants.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \textup{(B3)} alone gives $\ell_k\le Ck^p$. So the gap in units of $\Lambda$ is at least $c\,k^{-51/121}$ and the tension at least $c\,k^{-102/121}$. For $\beta_k=b\,k\log2$, which satisfies \textup{(B3)}, $\ell_k$ grows exactly like $k^p$.
\item If only $\beta_k\ge\theta\,b\,k\log2-C$ with $0<\theta<1$, then $\ell_k\le Ck^p2^{(1-\theta)k}$, and this rate occurs.
\item A defect $\varepsilon_j=\frac\delta j$, $\delta>0$, gives $\ell_k\asymp k^\delta$.
\end{enumerate}
\end{proposition}
\begin{proof}
$\lambda$ decreases for $\beta\ge bp$, so a lower bound of $\beta_k$ may be inserted in $\ell_k=2^k\lambda(\beta_k)$. (iii) Sum the series.
\end{proof}
\noindent So (B3) is the right condition for the one-loop unit, and by itself not for $\Lambda$. A leading coefficient that is wrong by any factor below $1$ loses a power of the spacing. An estimate up to constants, as in the box, is not enough for the steps.

\paragraph{3. How a step can be certified.}
\begin{proposition}\label{ic:cert}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For $s>0$: $s_j\ge s$ if and only if $D_3(\beta;2^j)\le\frac1{45}$ for some $\beta\ge\beta_{j-1}+s$.
\item \textup{(AF$_-$)} holds if and only if there are $C$ and $h\in\mathbb N$ such that for every large $k$ some $\beta\ge b\,k\log2+bp\log k-C$ has a dyadic box of side at most $2^{k+h}$ with $D_3\le\frac1{45}$.
\item $s_j$ times the mean of $\partial_\beta D_3(\cdot\,;2^j)$ over $[\beta_{j-1},\beta_j]$ lies in $[\frac2{2025},\frac1{45}]$, and, $S=\sum_p\sigma(U_p)$ being the action without the factor $\beta$,
\[
\partial_\beta D_3(\beta;L)=\langle S\rangle_{(2L)^4}-2\,\langle S\rangle_{L\times(2L)^3} .
\]
\item $\Sigma_k=\frac1{45}+\int_{\beta_{k-1}}^{\beta_k}\partial_\beta D_3(\beta;2^{k-1})\,d\beta$. So if the steps are at most $s$, and $\partial_\beta D_3(\beta;2^{k-1})\le M$ there, the gap of the box satisfies $m_k\le2(64(\frac1{45}+sM)+4.5)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $\beta_j$ is the largest coupling with $D_3(\cdot\,;2^j)\le\frac1{45}$. (ii) If $2^i$ is good at $\beta$ with $i\le k+h$, so is $2^{k+h}$ by the recursion, and $\beta_{k+h}\ge\beta$. Use Theorem~\ref{af:law}(i); the shift by $h$ changes the constant only. Conversely take $\beta=\beta_k$. (iii) $0\le D_3(\beta_{j-1};2^j)\le43\cdot45^{-2}$ and $D_3(\beta_j;2^j)=\frac1{45}$. $\log Z=\log\int e^{-\beta S}$. (iv) $D_3(\beta_{k-1};2^{k-1})=\frac1{45}$; Theorem~\ref{rt2:thm}(iii).
\end{proof}

\paragraph{4. The gap estimate does not see the steps.}
\begin{theorem}[Every sequence of steps occurs]\label{ic:any}
Let $0<\gamma_1<\gamma_2<\cdots$ be any sequence, bounded or not. There is a continuous function $D(\beta;L)\ge0$ with $D(\beta;2L)=43D(\beta;L)^2$ for all $\beta,L$ and $\gamma_k=\max\{\beta:D(\beta;2^k)\le\frac1{45}\}$ for all $k$. In units of the box the rate $\frac1L\log\frac1{43D}$ of Theorem~\ref{vo:thm} at $\gamma_k$ is $\log\frac{45}{43}$ for every $k$.
\end{theorem}
\begin{proof}
Let $\xi$ be continuous and strictly increasing with $\xi(\gamma_k)=2^k/\log\frac{45}{43}$, and $\xi=\infty$ from $\sup\gamma_k$ on if this is finite. Put $D=\frac1{43}e^{-L/\xi(\beta)}$.
\end{proof}
\noindent So no argument that uses only the box inequality, the recursion and the gap in units of the box can give \eqref{ic:cond}, (B3), or even $\beta_k\to\infty$. The dependence of the \emph{Wilson measure} on $\beta$ has to enter.
\begin{hypothesis}[Steps]\label{ic:hyp}
\eqref{ic:cond} holds for some $C$, $\eta>0$ and $j_0$.
\end{hypothesis}
\noindent OPEN. It compares two lattices, of spacing $2^{-j}$ and $2^{-j+1}$, in the same box.

\paragraph{5. Ledger.} \emph{Proved, no open premise:} Theorems~\ref{ic:thm}, \ref{ic:any}, Propositions~\ref{ic:rates}, \ref{ic:cert}. \emph{Proved implication:} Theorem~\ref{ic:step}. \emph{Open:} Hypothesis~\ref{ic:hyp}.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The variance of a time average: one inequality for the state and for the energy}\label{tv:sec}
\hdl{ii, iv}{A smoothed loop in one time slice has a variance that is bounded below uniformly and survives every limit. It gives a state of finite energy if and only if the variance of its time average stays positive too, and this also bounds the gap of the box from above.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for a flowed loop whose variance is bounded below uniformly in the cutoff, whether the bound survives the limit, and for an upper bound of the energies. Lengths are in units of the box at $\beta_k$, $a=2^{-k}$.

\paragraph{1. Two loops with a uniform variance.}
\begin{proposition}\label{tv:loops}
Let $\kappa$ be the time direction. The following gauge-invariant functions $F_k$, $|F_k|\le1$, of the links of \emph{one} time slice have $\Var F_k\ge v$ for infinitely many $k$, with $v>0$ independent of $k$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{In the box}: one of finitely many winding loops after the spatial flow to a fixed time $\tau>0$, with mean $0$ and $v=\frac1{N^2+N+1}$.
\item \emph{On $\R^4$}: one of finitely many contractible rectangles in a plane $(\mu,\nu)$, $\mu,\nu\ne\kappa$, made of smoothed links as in Theorem~\ref{nx:var} with all paths in the slice, and $v=\frac1{2N^2-1}-e^{-2\sigma_L(\mathsf R-2h)(\mathsf T-2b)}$, which is positive for large $\mathsf R,\mathsf T$.
\end{enumerate}
The bound holds for every limit of the laws of the $F_k$.
\end{proposition}
\begin{proof}
(a) Theorem~\ref{ob:thm:var}(ii). (b) A family of paths inside the slice is allowed in (S1)--(S3), and the proof of the area law uses $\mu$ and $\nu$ as time, not $\kappa$. In both cases one member of a finite family occurs for infinitely many $k$. $z$ and $|z|^2$ are continuous on $\{|z|\le1\}$.
\end{proof}
\noindent So the variance is bounded below, and the bound survives. What may be lost is the energy. For a function $F$ of one slice, $\Var F$ is the squared norm of $v_k=(F-\langle F\rangle)\Omega$, and
\[
C_k(t)=\langle\overline{F(0)}F(t)\rangle-|\langle F\rangle|^2=\int e^{-tE}\,d\nu_k(E),\qquad\nu_k\big([m,\infty]\big)=\Var F_k ,
\]
with $m$ the gap. There is no weight in $(0,m)$, for any $F$. The weight can escape to $E=\infty$.

\paragraph{2. The time average.} Let $A_k=a\sum_{0\le i<2^k}F_k(ia)$, the mean over one unit of time, and $V_k=\Var A_k\le1$.
\begin{theorem}[One inequality]\label{tv:thm}
Let $|F_k|\le1$ be functions of one time slice, in the box or on $\R^4$, and $e_k$ the least energy in the support of $\nu_k$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item $C_k(1)\le V_k\le\dfrac2{e_k}+a$. So $\ m_k\le e_k\le\dfrac2{V_k-a}\ $ if $V_k>a$, with $m_k$ the gap in the same geometry.
\item For some $s\in a\mathbb N$ with $\frac{V_k}4\le s<\frac{V_k}4+a$: $\ C_k(s)\ge\frac{V_k}2-a$. And $\nu_k\big([m,\Lambda]\big)\ge\frac38V_k-a$ for $\Lambda=\frac4{V_k}\log\frac8{V_k}$.
\item Along a sequence of $k$ on which $F_k$ converges together with its time translates, the limit contains a vector $v\perp\Omega$ with a part of finite energy if and only if $\liminf_kV_k>0$.
\end{enumerate}
\end{theorem}
\begin{proof}
$V_k=a^2\sum_{i,j<2^k}C_k(|i-j|a)$, and $C_k\ge0$ decreases. This gives $V_k\ge C_k(1)$. For one energy $E$ the sum is at most $a\big(1+2\sum_{r\ge1}e^{-raE}\big)=a\coth\frac{aE}2\le\frac2E+a$. Integrate over $\nu_k$, of mass at most $1$. (ii) At most $2^k(2r-1)$ pairs have $|i-j|<r$, so $V_k\le a(2r-1)+C_k(ra)$. Take the least $r$ with $ra\ge\frac{V_k}4$. Then $C_k(s)\le\nu_k([m,\Lambda])+e^{-s\Lambda}$ and $e^{-s\Lambda}\le\frac{V_k}8$. (iii) $C_k(t)\to C(t)$ for dyadic $t>0$, and $C(t)=\int_{[m,\infty)}e^{-tE}d\nu$, where $\nu$ is the part of the weak limit at finite energy. If $V_k\ge c>0$, (ii) gives $\nu([m,\Lambda])>0$, $\Lambda=\frac4c\log\frac8c$. If $\liminf V_k=0$, then $C(1)\le\liminf V_k=0$, so $\nu=0$.
\end{proof}
\noindent\emph{Used:} the spectral theorem for the transfer matrix, Lemma~\ref{mt:lem}. So for observables of one slice the variance \emph{is} the right criterion, if it is the variance of the time average. Proposition~\ref{bn:var} concerns the variance without the average.
\begin{corollary}[Both questions in the box]\label{tv:both}
Let $F_k$ be the loops of Proposition~\ref{tv:loops}\textup{(a)}. If $V_k\ge c>0$ for infinitely many $k$, then along these $k$, once $2^{-k}\le\frac c2$, $4.48\le m_k\le\frac4c$, and the limit has a state with nonzero electric flux and energy at most $\frac4c\log\frac8c$. For a loop with one unit of flux the same bound holds for the least energy with one unit of flux. With the bare Polyakov loop in place of $F_k$ it holds for $\mathsf E_k$, and then all relations of Theorem~\ref{uc:eq}\textup{(d)} follow.
\end{corollary}
\begin{proof}
Theorem~\ref{tv:thm}. $F_k\Omega$ lies in a sector of nonzero flux, which the transfer matrix preserves. $\mathsf E_k$ is at most the rate of decay of $\langle P(0)\overline{P(t)}\rangle$ on the torus with sides $2,2,2$ (proof of Theorem~\ref{fq:ratio}), which is $e_k$ for $F_k=P$.
\end{proof}

\paragraph{3. Why the last inequality is not derived from what is known.}
\begin{proposition}[A noise with all the proved properties]\label{tv:noise}
For every $M=Nq-1$ there is a transfer matrix $T$ with nonnegative kernel, $0\le T\le1$, a simple eigenvalue $1$, and a symmetry $\Z_N$, such that, with the same $T$ on every torus: the box quantity is $\frac1{45}$ at $L=1$; $D(2L)\le43D(L)^2$ at every dyadic $L\ge1$; an observable $F$ with $|F|=1$, charged under $\Z_N$, has mean $0$ and variance $1$; and all excited energies are equal to $E_M=\log\frac M{x}$ with $0.0111<x<0.0113$. For $M\to\infty$ the gap and the energy of one unit of charge tend to $\infty$, and $V\to0$.
\end{proposition}
\begin{proof}
On the functions on $\Z_N\times\Z_q$ with the uniform measure let $\Pi$ be the mean and $T^t=\Pi+e^{-tE_M}(1-\Pi)$, $F(i,j)=e^{2\pi i\,i/N}$. The kernel is nonnegative and $T$ commutes with the shift of $i$. The excited weight at time $L$ is $x_L=Me^{-LE_M}$. Choose $E_M$ such that $x=x_1$ solves $(1+x)^2=e^{1/45}(1+x^2/M)$. The recursion is the computation in the proof of Proposition~\ref{gx:af}. Here $a$ may tend to $0$, and $V\le\frac2{E_M}+a$.
\end{proof}
\noindent This is not a gauge theory. It shows that positivity, the box condition, the recursion, the gap, the center symmetry and a uniform variance do not imply a bounded energy, and so neither $\sup_k\mathsf E_k<\infty$ nor $V_k\ge c$. An input on the short distances of the Wilson measure is needed: the number of states at high energy, $\sup_k\Sigma_k<\infty$, or the motion of one smoothed loop over a fixed time.
\begin{hypothesis}[Time average]\label{tv:hyp}
$\limsup_kV_k>0$, for one loop of Proposition~\ref{tv:loops}\textup{(a)}, respectively \textup{(b)}.
\end{hypothesis}
\noindent OPEN in both cases. (a) would give the state and the bound of the gap in the box, (b) a state besides the vacuum on $\R^4$. Neither concerns rotations or the unit $\Lambda^{-1}$.

\paragraph{4. Ledger.} \emph{Proved, no open premise:} Propositions~\ref{tv:loops}, \ref{tv:noise}, Theorem~\ref{tv:thm}. \emph{Conditional on Hypothesis~\ref{tv:hyp}:} Corollary~\ref{tv:both}. \emph{Open:} Hypothesis~\ref{tv:hyp}, $\sup_k\mathsf E_k<\infty$.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Decay, sectors, and the time evolution as the smoothing}\label{od:sec}
\hdl{ii, iii}{The decay rate of a correlation is the least energy its observable reaches. The area law bounds the sector with static charges and the sectors with electric flux, not the sector of closed contractible loops. The time evolution itself makes every state one of finite energy, and the only question is what is left of it.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard proposed the links between the decay of correlations, the area law and the gap, and a proof by the semigroup, without a penalty on the observables. Notation of \S\ref{tv:sec}: $F$ is a bounded function of one time slice, $H\ge0$ the Hamiltonian, $v_F=(F-\langle F\rangle)\Omega$, $C_F(t)=\langle v_F,e^{-tH}v_F\rangle=\int e^{-tE}d\nu_F(E)$.

\paragraph{1. The rate.}
\begin{proposition}\label{od:rate}
Let $v_F\ne0$ have a part of finite energy and $e_F=\inf\operatorname{supp}\nu_F$. Then $-\frac1t\log C_F(t)\to e_F$ for $t\to\infty$. If $|F|\le1$, then $e_F\le\frac1t\log\frac1{C_F(t)}$ for every $t>0$.
\end{proposition}
\begin{proof}
$C_F(t)\le e^{-te_F}\|v_F\|^2$ gives $\liminf(-\frac1t\log C_F)\ge e_F$, and the last claim as $\|v_F\|\le1$. For $\epsilon>0$, $C_F(t)\ge\nu_F([e_F,e_F+\epsilon))\,e^{-t(e_F+\epsilon)}$ with a positive first factor, so $\limsup(-\frac1t\log C_F)\le e_F+\epsilon$.
\end{proof}

\paragraph{2. Which sector the area law controls.}
\begin{proposition}\label{od:sector}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Static charges.} With two static charges at distance $r$ let $\mathscr H_r$ be their state space and $V(r)$ the least energy that the Wilson loop reaches there. $\langle W_{r\times t}\rangle=\int e^{-tE}d\nu_r(E)$, $\nu_r$ of mass $1$, and the area law $\langle W_{r\times t}\rangle\le e^{-\sigma_*rt}$ is equivalent to $V(r)\ge\sigma_*r$ for all $r$.
\item \emph{Flux around the torus.} If $F$ has nonzero electric flux along the side $\ell_j$ of a torus of Proposition~\ref{su:flux}, then $0\le C_F(t)\le e^{-\sigma_L\ell_jt}\|v_F\|^2$.
\item \emph{Closed contractible loops.} For these $v_F$ has flux $0$ and no static charge. The argument of (i) and (ii) gives no lower bound of $e_F$ that grows with the size of the loop. What holds is $e_F\ge m$, the gap.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) The representation is the transfer matrix in the sector with charges, and $W_{r\times0}=1$. If $V(r)\ge\sigma_*r$, integrate. Conversely use Proposition~\ref{od:rate}. (ii) Proposition~\ref{su:flux}: $\nu_F$ has its support in $[\sigma_L\ell_j,\infty)$. (iii) $F$ is invariant under the center symmetry, and (i) is a statement on another space: $\mathscr H_r$ consists of functions that are not gauge invariant at the two charges. For a loop of any size $v_F$ lies in the one space of gauge-invariant functions of flux $0$, whose spectrum does not depend on the loop.
\end{proof}
\noindent So the inference from the area law to $C_F(t)\le e^{-\sigma_*Lt}\|v_F\|^2$ holds for the loops that wind, and not for a contractible loop of size $L$.

\paragraph{3. The semigroup.}
\begin{proposition}[Decorrelation]\label{od:decor}
Let $F,G$ be functions of one time slice, $|F|,|G|\le1$, in a geometry with the gap $m$. Then $|\langle\overline{F(0)}G(t)\rangle-\langle\overline F\rangle\langle G\rangle|\le e^{-mt}$ for $t>0$. So if $m_k\to\infty$ along a sequence, all slice observables become independent at every positive distance.
\end{proposition}
\begin{proof}
The left side is $|\langle v_F,e^{-tH}v_G\rangle|\le\|e^{-tH}|_{\Omega^\perp}\|\,\|v_F\|\,\|v_G\|$.
\end{proof}
\begin{theorem}[Evolution frees the energy]\label{od:free}
Let $|F|\le1$ and $v(s)=e^{-sH}v_F$, $s>0$. For every spacing and every $F$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\langle v(s),Hv(s)\rangle\le\frac1{2es}$, $\|Hv(s)\|\le\frac1{es}$, and $\|v(s)\|^2=C_F(2s)$.
\item $m\ \le\ \dfrac{\langle v(s),Hv(s)\rangle}{\|v(s)\|^2}\ \le\ \dfrac1{2es\,C_F(2s)}\,$, and $\ m\le\dfrac1{2s}\log\dfrac1{C_F(2s)}$.
\item For a sequence $F_k$ whose correlations converge, the limit of the $v_k(s)$ has finite energy. It is not $0$ if and only if $\liminf_kC_{F_k}(2s)>0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $Ee^{-2sE}\le\frac1{2es}$ and $Ee^{-sE}\le\frac1{es}$ for $E\ge0$, and $\nu_F$ has mass at most $1$. (ii) $v(s)\perp\Omega$; the quotient is the mean of $E$ for the measure $e^{-2sE}\nu_F$. The second bound is Proposition~\ref{od:rate}. (iii) The squared norm of the limit is $\lim C_{F_k}(2s)$, and its energy is bounded by (i).
\end{proof}
\noindent\emph{Used:} the spectral theorem. In words: no condition on the shape or the smoothness of $F$ is imposed. The evolution by a time $s$ gives every observable a bounded energy, uniformly in the spacing. It does not guarantee that anything is left. So one lower bound on $C_{F_k}(2s)$, for one $s$, gives both the upper bound of the gap and the state besides the vacuum. Along a subsequence, and for some $s$, it is equivalent to Hypothesis~\ref{tv:hyp} by Theorem~\ref{tv:thm}. It is OPEN. The converse, from a bounded gap to this loop, is not claimed.

\paragraph{4. Theorem~\ref{cz:one}: what depends on what.}
\begin{center}\small\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}p{0.40\textwidth}p{0.52\textwidth}@{}}
\hline
statement, for every $k$ and $N\ge2$ & rests on\\
\hline
$m_k^\square\ge4.48$ & $D_3(\beta_k;2^k)=\frac1{45}$ only\\
$m_k^\square\le\mathsf E_k$ & a flux state orthogonal to the vacuum\\
$\frac12\mathsf E_k-0.023\le\sigma_k^\square\le\mathsf E_k+0.023$ & the density of thermal weight, Lemma~\ref{fq:dens}; no bound of $\mathsf E_k$\\
$0.488\frac{N-1}N\le\rho_k\le\frac{N-1}{2N}$ & the twist ratios in $[0.977,1]$; $\mathsf E_k$ does not enter\\
$\sigma_k^\square\ge2.217$, $\ m_k^\square\le2\sigma_k^\square+0.046$ & the lines above; no bound of $\mathsf E_k$\\
upper bounds of $\sigma_k^\square$, and $\sigma_k^\square\le C\rho_k(1-\cos\frac{2\pi}N)$ & equivalent to $\sup_k\mathsf E_k<\infty$; OPEN\\
upper bound of $m_k^\square$ & implied by $\sup_k\mathsf E_k<\infty$, and weaker (Proposition~\ref{uc:weak}); OPEN\\
\hline
\end{tabular}
\end{center}
\noindent All constants were recomputed in rational arithmetic. $\sigma_k^\square$ is the tension on $M\times2\times2$, $M\to\infty$, and not the tension of infinite volume.

\paragraph{5. Ledger.} \emph{Proved, no open premise:} Propositions~\ref{od:rate}, \ref{od:sector}, \ref{od:decor}, Theorem~\ref{od:free}. \emph{Open:} $\liminf_kC_{F_k}(2s)>0$, $\sup_k\mathsf E_k<\infty$.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The bare Polyakov loop, and one estimate for both questions in the box}\label{bp:sec}
\hdl{ii, iii}{The time average of the bare Polyakov loop loses all its variance if the coupling grows as asymptotic freedom says. This is the self-energy of the loop and not the energy of the flux. After division by it one ratio of two correlations remains, and a lower bound on it closes the upper bounds in the box and gives a state of finite energy.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard proposed to close both chains by a bound $\liminf_kV_k(P)>0$ for the bare Polyakov loop $P$, and the kernel $\phi$ below. Notation of \S\S\ref{tv:sec}, \ref{fq:sec}: the spatial torus has sides $2,2,2$ in units of the box at $\beta_k$, $a=2^{-k}$, $P$ is the normalized trace around one spatial side, which has $2^{k+1}$ links, $\mathsf G_k(t)=\langle P(0)\overline{P(t)}\rangle$ and $\nu_k$ is the spectral measure of $P\Omega$.

\paragraph{1. Two kernels.}
\begin{lemma}\label{bp:kernel}
Let $v_F$, $\nu_F$ be as in \S\ref{od:sec}, $|F|\le1$, $e_F=\inf\operatorname{supp}\nu_F$, in continuous time. Put
\[
q(E)=\frac{2(E-1+e^{-E})}{E^2},\qquad\phi(E)=\Big(\frac{1-e^{-E}}E\Big)^2 .
\]
Then $\Var\int_0^1F(t)\,dt=\int q\,d\nu_F$ and $\big\|\int_0^1e^{-tH}v_F\,dt\big\|^2=\int\phi\,d\nu_F$. Both kernels decrease, $e^{-2E}\le\phi\le q$, $q\le\frac2E$ and $\phi\le\frac1{E^2}$. So
\[
e_F\le\frac{2}{\Var\int_0^1F\,dt},\qquad e_F\le\Big\|\int_0^1e^{-tH}v_F\,dt\Big\|^{-1}.
\]
\end{lemma}
\begin{proof}
The first is $\iint e^{-E|t-s|}$ and the second $\iint e^{-E(t+s)}$ over $[0,1]^2$. Compare the integrands. $\nu_F$ has mass at most $1$.
\end{proof}
\noindent The second number is the squared norm after the reflection. A lower bound on it gives the better bound of $e_F$.

\paragraph{2. The self-energy.}
\begin{lemma}[One link]\label{bp:link}
Let $S$ be the sum of six matrices of $SU(N)$ and let $U\in SU(N)$ have the density proportional to $\exp\big(\frac\beta N\Re\Tr US\big)$. Then $\|\langle U\rangle\|\le\big(1+\frac N{12\beta}\big)^{-1/2}$.
\end{lemma}
\begin{proof}
For unit vectors $x,y$ take a unit vector $z\perp x$, $X=zx^*-xz^*\in\mathfrak{su}(N)$, and derivatives along $U\mapsto e^{sX}U$. With $f=\Re\langle x,Uy\rangle$ and $g=\Re\langle z,Uy\rangle$ one has $Xg=f$, as $Xz=-x$. Let $\varphi=\frac\beta N\Re\Tr US$. Integration by parts gives $\langle f\rangle=-\langle g\,X\varphi\rangle$ and $\langle(X\varphi)^2\rangle=-\langle X^2\varphi\rangle=-\frac\beta N\langle\Re\Tr X^2US\rangle\le\frac{12\beta}N$, since $-X^2$ is a projection of rank $2$ and $\|US\|\le6$. So $\langle f\rangle^2\le\frac{12\beta}N\langle g^2\rangle$. And $f^2+g^2\le1$, so $\langle g^2\rangle\le1-\langle f\rangle^2$. Hence $\langle f\rangle^2(1+\frac{12\beta}N)\le\frac{12\beta}N$. Take the supremum over $x,y$.
\end{proof}
\begin{theorem}[The bare loop loses its fluctuation]\label{bp:bare}
For every $N\ge2$, $k\ge1$ and $t\ge2a$
\[
0\le\mathsf G_k(t)\le\Big(1+\frac N{12\beta_k}\Big)^{-2^{k+1}},\qquad
V_k(P)\le3\cdot2^{-k}+\exp\Big(-\frac{2^{k+1}N}{12\beta_k+N}\Big).
\]
So $\liminf_kV_k(P)>0$ implies $\beta_k\ge c\,2^k$ for all large $k$, with $c>0$. If $\beta_k2^{-k}\to0$, in particular under \textup{(AF$_+$)} or if the steps $\beta_k-\beta_{k-1}$ are bounded, then $V_k(P)\to0$.
\end{theorem}
\begin{proof}
No plaquette contains two links of the line of $P$, nor one link of each of the two lines at a distance $t\ge2a$. So, given all other links, the links of both lines are independent, each with a density as in Lemma~\ref{bp:link}. The conditional mean of $P$ is $\frac1N\Tr$ of a product of $2^{k+1}$ means, of modulus at most $(1+\frac N{12\beta_k})^{-2^k}$, and that of $P(0)\overline{P(t)}$ is the product of two such numbers. $\langle P\rangle=0$. In $V_k(P)=a^2\sum_{i,j}\mathsf G_k(|i-j|a)$ at most $3\cdot2^k$ pairs have $|i-j|\le1$. Use $\log(1+x)\ge\frac x{1+x}$. The bound $\liminf V_k(P)\ge v>0$ gives $12\beta_k+N\ge2^{k+1}N/\log\frac4v$ for large $k$. Bounded steps and (AF$_+$) give $\beta_k=O(k)$.
\end{proof}
\noindent\emph{Used:} integration by parts on $SU(N)$. So the condition $\liminf_kV_k(P)>0$ and asymptotic freedom of the trajectory \emph{exclude each other}. This says nothing against $\sup_k\mathsf E_k<\infty$: the weight $\nu_k$ becomes small as a whole, at every energy. The same proof applies to every unsmoothed loop, without its mean, that runs once along a straight side of fixed physical length, and not near that side otherwise. The flowed loops of Proposition~\ref{tv:loops} are not concerned. In Corollary~\ref{tv:both} the clause on the bare loop is a correct implication, whose premise fails in the case of interest.

\paragraph{3. The estimate that remains.} Divide by the self-energy. Let $u_k=e^{-H/2}P\Omega/\|e^{-H/2}P\Omega\|$ and let $\varrho_k$ be its spectral measure, a probability measure. Then
\begin{equation}\label{bp:ratio}
\mathsf R_k:=\frac{\mathsf G_k(2)}{\mathsf G_k(1)}=\int e^{-E}\,d\varrho_k(E)\in(0,1).
\end{equation}
\begin{theorem}[One estimate, both questions in the box]\label{bp:one}
If $\mathsf R_k\ge c>0$ for all $k$ of a set, then for these $k$
\[
m_k\le\mathsf E_k\le\log\tfrac1c,\qquad2.217\le\sigma_k^\square\le\log\tfrac1c+0.023,
\]
all two-sided relations of Theorem~\ref{uc:eq}\textup{(d)} hold with constants that depend on $c$ and $N$ only, and, if the set is infinite, Corollary~\ref{bn:lim} holds with $E_*=\log\frac1c$: a limit in the box with a state besides the vacuum. Along any sequence, $\limsup_k\mathsf R_k>0$ if and only if some weak limit of the $\varrho_k$ on $[0,\infty]$ has mass at finite energy.
\end{theorem}
\begin{proof}
Theorem~\ref{fq:ratio} with $r_1=1$, $r_2=2$ gives $\mathsf E_k\le\log\frac1c$. Use Theorems~\ref{cz:one}, \ref{uc:eq} and Corollary~\ref{bn:lim}. $e^{-E}$ is continuous on $[0,\infty]$, with the value $0$ only at $\infty$.
\end{proof}
\begin{hypothesis}[Two Polyakov loops]\label{bp:hyp}
$\inf_k\mathsf R_k>0$.
\end{hypothesis}
\noindent OPEN. It is \eqref{fq:Q} for one pair of distances. Both correlations contain the same two loops, so the factor of Theorem~\ref{bp:bare} is common to them. That it cancels is expected and not proved. By Proposition~\ref{tv:noise} the properties proved so far do not imply Hypothesis~\ref{bp:hyp}: in that model the corresponding ratio is $e^{-E_M}\to0$.

\paragraph{4. What it would not give.} The hypothesis concerns the box. Not contained in it: a neutral state on $\R^4$, which needs Hypothesis~\ref{tv:hyp}(b); the comparison of $\sigma_k^\square$ with the tension of infinite volume, for which the lower bound $\sigma_*$ is proved in units of the box; and the unit $\Lambda^{-1}$, which needs Hypothesis~\ref{ic:hyp}.

\paragraph{5. Ledger.} \emph{Proved, no open premise:} Lemmas~\ref{bp:kernel}, \ref{bp:link}, Theorem~\ref{bp:bare}. \emph{Proved implication:} Theorem~\ref{bp:one}. \emph{Open:} Hypothesis~\ref{bp:hyp}.
\renewcommand{\qedsymbol}{\openbox}

\subsection{The energy of one time step: the estimate that prevents the escape}\label{ef:sec}
\hdl{ii, iii}{If one time step moves a smoothed loop by little enough in the mean, its fluctuation has bounded energy, and the gap of the box is bounded above. For the bare loop this estimate fails whenever the coupling grows as asymptotic freedom says.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard proposed the lag-window and spectral-window bounds of Lemma~\ref{ef:lag}, and to bound the quadratic form of the energy on a Polyakov loop, written with the link derivatives of the Hamiltonian theory. Here the form is taken from the transfer matrix itself, so no Hamiltonian limit and no normalization is needed. Notation of \S\S\ref{tv:sec}, \ref{bp:sec}: $a=2^{-k}$, $F$ is a function of one time slice, $|F|\le1$, $v=\Var F>0$, $C(t)=\int e^{-tE}d\nu_F$, $V$ is the variance of the mean of $F$ over one unit of time, $q$ the kernel of Lemma~\ref{bp:kernel}.

\paragraph{1. Two windows.}
\begin{lemma}\label{ef:lag}
For $0<\delta\le1$, $\delta\in a\mathbb N$, and every $\Lambda>0$: $\ V\ge\delta^2\,C(\delta)\ $ and $\ V\ge q(\Lambda)\,\nu_F([0,\Lambda])$. No bound on the energies is assumed.
\end{lemma}
\begin{proof}
$V=a^2\sum_{i,j<2^k}C(|i-j|a)$ with $C\ge0$ decreasing. Keep the pairs $i,j<\delta/a$. For one energy $E$ let $X$ be a stationary process with the covariance $e^{-E|t|}$. $\int_0^1X\,dt$ is the mean over $0\le u<a$ of the sums $a\sum_{i<2^k}X(ia+u)$, which all have the same variance. Variance is convex, so $q(E)$ is at most this variance. Integrate over $\nu_F$; $q$ decreases.
\end{proof}

\paragraph{2. The form of one time step.} Put
\[
\mathcal B_k(F)=\frac1{2a}\big\langle|F(0)-F(a)|^2\big\rangle=\frac{C(0)-C(a)}a=\frac1a\,\big\langle v_F,(1-e^{-aH})v_F\big\rangle .
\]
\begin{theorem}\label{ef:thm}
Let $B=\mathcal B_k(F)$ and $aB\le\frac v2$. Then
\[
m_k\ \le\ e_F\ \le\ \frac{2B}v,\qquad C(t)\ \ge\ v\,e^{-2tB/v}\ \ (t\in a\mathbb N),\qquad V\ \ge\ v\,e^{-2B/v}.
\]
\end{theorem}
\begin{proof}
For the probability measure $\nu_F/v$ the mean of $e^{-aE}$ is $1-\frac{aB}v$. By Jensen's inequality $C(t)\ge v(1-\frac{aB}v)^{t/a}$, and $-\log(1-x)\le2x$ for $0\le x\le\frac12$. Since $e^{-ae_F}\ge1-\frac{aB}v$, the same bound gives $e_F\le\frac{2B}v$. $V\ge C(1)$.
\end{proof}
\begin{corollary}[The flowed loop]\label{ef:flow}
Let $F_k$ be the flowed winding loops of Proposition~\ref{tv:loops}\textup{(a)}, $v\ge v_N=\frac1{N^2+N+1}$. If $\sup_k\mathcal B_k(F_k)=B<\infty$, then for large $k$ the gap of the box satisfies $4.48\le m_k\le2(N^2+N+1)B$, Hypothesis~\ref{tv:hyp} holds in the box, and Corollary~\ref{tv:both} applies.
\end{corollary}
\begin{proof}
Theorem~\ref{ef:thm}; $aB\le\frac{v_N}2$ for large $k$.
\end{proof}
\begin{theorem}[The bare loop]\label{ef:bare}
Let $P$ be the bare Polyakov loop and $v_k=\Var P$. If $v_k\ge v>0$ and $\beta_k2^{-k}\to0$, then $\mathcal B_k(P)\ge\frac v2\,2^k$ for all large $k$. So for the bare loop a uniform variance and a uniform bound of the form exclude each other along every trajectory with $\beta_k2^{-k}\to0$.
\end{theorem}
\begin{proof}
By Jensen $C(2a)\ge v_k(1-\frac{a\mathcal B_k}{v_k})^2$ if $a\mathcal B_k\le v_k$. By Theorem~\ref{bp:bare} $C(2a)\to0$. So $a\mathcal B_k\ge v_k\big(1-\sqrt{C(2a)/v_k}\big)\ge\frac{v_k}2$ for large $k$.
\end{proof}
\noindent\emph{Used:} the spectral theorem, Jensen's inequality, Theorem~\ref{bp:bare}. The bound $v_N$ of Theorem~\ref{ob:thm:var}(ii) is a statement on one of finitely many winding loops, and not on $P$. So it may not be inserted for $P$. The flow is what an estimate of the form has to use.
\begin{hypothesis}[One time step]\label{ef:hyp}
$\liminf_k\mathcal B_k(F_k)<\infty$ for the loops of Corollary~\ref{ef:flow}.
\end{hypothesis}
\noindent OPEN. It is sufficient for Hypothesis~\ref{tv:hyp} in the box. It is not claimed to be necessary, since the mean energy may be infinite while part of the weight stays at finite energy. In the model of Proposition~\ref{tv:noise} it fails. It bounds $m_k$. It is not shown to bound $\mathsf E_k$ and $\sigma_k^\square$, which are defined with bare loops; for these the estimate is Hypothesis~\ref{bp:hyp}.

\paragraph{3. Ledger.} \emph{Proved, no open premise:} Lemma~\ref{ef:lag}, Theorems~\ref{ef:thm}, \ref{ef:bare}. \emph{Proved implication:} Corollary~\ref{ef:flow}. \emph{Open:} Hypothesis~\ref{ef:hyp}.
\renewcommand{\qedsymbol}{\openbox}

\subsection{Toward the continuum: a mass gap and confinement from three estimates}\label{cs2:sec}
\hdl{ii, iii, iv, v}{In units of $\Lambda$, a limit on $\R^4$ with a gap, an excited state of finite energy and an area law follows from two estimates. A third one gives the rotations.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote K.~Whitford-Pollard asked for the statement that closes the chain in the continuum, and formulated Corollary~\ref{cs2:exc}. Notation of \S\S\ref{ic:sec}, \ref{tv:sec}, \ref{od:sec}, \ref{rr:sec}.

\begin{corollary}[A gap with an excited state]\label{cs2:exc}
Let $F_k$, $|F_k|\le1$, be functions of one time slice whose correlations converge, in a limit with $\Spec(H)\subset\{0\}\cup[m_*,\infty)$, $m_*>0$, and a unique vacuum. If $\liminf_kC_{F_k}(2s)\ge c>0$ for one $s>0$, then the vectors $e^{-sH}v_{F_k}$ have a limit $\Phi\ne0$ in $\Omega^\perp$, and
\[
\Spec(H)\cap\Big[m_*,\ \frac1{2s}\log\frac1c\Big]\ne\emptyset .
\]
\end{corollary}
\begin{proof}
$\|\Phi\|^2=\lim C_{F_k}(2s)\ge c$ (Theorem~\ref{od:free}). The spectral measure of the limit vector $v$ has mass at most $1$ and $\int e^{-2sE}d\nu\ge c$, so $\inf\operatorname{supp}\nu\le\frac1{2s}\log\frac1c$. The support lies in $\Spec(H)\cap[m_*,\infty)$.
\end{proof}
\noindent The excluded interval $(0,m_*)$ is proved for the limits of this paper. That something lies above it is the hypothesis on $C_{F_k}$.

\paragraph{The three estimates.}
\begin{itemize}[nosep]
\item[\textup{(S)}] \emph{Steps of the coupling.} For some $C$, $\eta>0$ and $j_0$ with $C\beta_{j_0}^{-1-\eta}\le\frac12\log2$: $\ |\varepsilon_j|\le C\beta_{j-1}^{-1-\eta}$ for all $j>j_0$.
\item[\textup{(V)}] \emph{One smoothed loop over a fixed time.} $\limsup_kC_{F_k}(2s)>0$ for one $s>0$ and one contractible loop $F_k$ of Proposition~\ref{tv:loops}\textup{(b)}.
\item[\textup{(R)}] \emph{One rotation.} Hypothesis~\ref{rr:hyp}.
\end{itemize}
\begin{theorem}[The continuum statement]\label{cs2:thm}
Let $N\ge2$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item Under \textup{(S)}, $\beta_k\to\infty$ and the size of the box in units of $\Lambda^{-1}$ converges, $\ell_k\to\ell_\infty\in(0,\infty)$. Every limit on $\R^4$ of Theorem~\ref{cr:thm} is then a limit in units of $\Lambda$: it has all translations and right angles, reflection positivity, a unique vacuum and $\Spec(H)\subset\{0\}\cup[m_*/\ell_\infty,\infty)$. The smoothed loops satisfy the area law with the tension $\sigma_*/\ell_\infty^2$.
\item Under \textup{(S)} and \textup{(V)} one of these limits, with $F_k$ adjoined as in \S\ref{cr:sec}, no.~4, has an excited state of finite energy: $\Spec(H)$ has a point in $\big[\frac{m_*}{\ell_\infty},\frac{E_*}{\ell_\infty}\big]$ with a finite $E_*$.
\item Under \textup{(R)} the law of the averaged loops is invariant under the Euclidean group, in every limit.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By Theorem~\ref{ic:step} the numbers $\beta_{j_0+n}$ grow at least linearly, so $\sum_j|\varepsilon_j|<\infty$, and $\ell_k=\ell_1\exp\sum_{j\le k}\varepsilon_j$ converges to a positive number (Theorem~\ref{ic:thm}). So a length $x$ in units of the box is the length $x\,\ell_\infty$ in units of $\Lambda^{-1}$ in the limit, and energies are divided by $\ell_\infty$. The properties in units of the box are Theorem~\ref{cr:thm}, with the gap of Theorem~\ref{rt2:thm}(ii), and Theorem~\ref{nx:area}, whose bound passes to limits. (ii) Take a subsequence along which $C_{F_k}(2s)$ converges to a number $c>0$ and the loops converge. Corollary~\ref{cs2:exc} with $E_*=\frac1{2s}\log\frac1c$. (iii) Theorem~\ref{rr:quant}.
\end{proof}
\noindent\emph{Used:} Theorems~\ref{ic:thm}, \ref{ic:step}, \ref{cr:thm}, \ref{nx:area}, \ref{od:free}, \ref{rr:quant}. (S), (V) and (R) are OPEN. They are independent in form: (S) concerns only numbers $\beta_k$, (V) one loop at one distance, (R) one rotation. What the theorem does not contain: uniqueness of the limit, and point fields, which are taken from outside work.

\paragraph{Ledger.} \emph{Proved implications:} Corollary~\ref{cs2:exc}, Theorem~\ref{cs2:thm}. \emph{Open:} (S), (V), (R).
\renewcommand{\qedsymbol}{\openbox}

\subsection{A determinant that sees the escape, and when a set may be cut out}\label{lp:sec}
\hdl{ii, iii}{The gap of the box is bounded above if and only if one ratio of two partition functions stays away from $1$. If it does not, the spectral determinant tends to a pure exponential. A set of configurations may be cut out at no cost in energy if its weight is below a fixed number.}
\renewcommand{\qedsymbol}{$\blacksquare$}\ainote Two lines proposed by K.~Whitford-Pollard after Remark~\ref{fr:rem:collapses} are formulated and proved here. One asked for a determinant in the spirit of Kontsevich, the other for a monotone flow with surgery in the spirit of Perelman. No theorem of theirs is used. Notation of Theorem~\ref{hl:levels}: $E_1=m_k\le E_2\le\dots$ are the energies of the unit box at $\beta_k$, $K_k(t)=\sum_je^{-tE_j}$.

\paragraph{1. The determinant.} For $w\in\C$ let
\[
\Delta_k(w)=\det\big(1-w\,\mathsf T|_{\Omega^\perp}\big)=\prod_{j\ge1}\big(1-w\,e^{-E_j}\big),
\]
$\mathsf T$ the normalized transfer matrix for the time $1$. It is a Fredholm determinant, since $\sum_je^{-E_j}<\infty$, and it needs no regularization.
\begin{theorem}[The escape is an exponential factor]\label{lp:det}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item For every $k$, $\Delta_k$ is entire, $|\Delta_k(w)|\le e^{0.01124|w|}$, its zeros are the numbers $e^{E_j}$, and the least of them is $e^{m_k}>88$.
\item Every sequence of $k$ has a subsequence along which, locally uniformly on $\C$,
\[
\Delta_k(w)\ \longrightarrow\ e^{-\kappa w}\prod_j\big(1-w\,e^{-E^\infty_j}\big),\qquad0\le\kappa\le0.01124 ,
\]
where $E_j^\infty\ge4.48$ are the finite limits of the energies, and $\kappa$ is the thermal weight that escapes to infinite energy. Always $\kappa+\sum_je^{-E_j^\infty}\in[0.01117,0.01124]$.
\item Along this subsequence $m_k\to\infty$ if and only if the limit is $e^{-\kappa w}$, without zeros.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) $|1-z|\le e^{|z|}$ and Theorem~\ref{hl:levels}(i), (ii). (ii) For $|w|<88$, $-\log\Delta_k(w)=\sum_{n\ge1}\frac{w^n}nK_k(n)$. Choose the subsequence such that each $E_j$ converges in $(0,\infty]$; finite limits have finite multiplicity because $N_k(\Lambda)\le0.01124\,e^\Lambda$. For $n\ge2$ the part of $K_k(n)$ above $\Lambda$ is at most $0.01124\,e^{-(n-1)\Lambda}$, so $K_k(n)\to\sum_je^{-nE_j^\infty}$. For $n=1$ pass to a further subsequence, $K_k(1)\to\kappa+\sum_je^{-E_j^\infty}$, with $\kappa\ge0$ by Fatou. This is the limit for small $|w|$. By (i) the family is normal, so the limit holds on $\C$. (iii) The limit has a zero if and only if some $E_j^\infty$ is finite.
\end{proof}
\begin{theorem}[The gap from two tori]\label{lp:two}
Let $\mathsf Q_k=\dfrac{Z_k(2\times2^3)^2}{Z_k(4\times2^3)}$, the sides in units of the box. For every $k$ and $N\ge2$, $\mathsf Q_k>1$ and
\[
\frac12\log\frac1{\mathsf Q_k-1}\ \le\ m_k\ \le\ \log\frac{0.01124}{\sqrt{\mathsf Q_k}-1},\qquad
\log\mathsf Q_k=\int_0^{\beta_k}\Big(\langle S\rangle_{4\times2^3}-2\,\langle S\rangle_{2\times2^3}\Big)d\beta .
\]
So along every set of indices $\sup_km_k<\infty$ if and only if $\inf_k\mathsf Q_k>1$. Then Corollary~\ref{bn:lim} holds: a limit in the box with a state besides the vacuum.
\end{theorem}
\begin{proof}
$\mathsf Q_k=\frac{(1+K_k(2))^2}{1+K_k(4)}$, the volume terms cancel. By Proposition~\ref{xr:energy}(i), $\sqrt{\mathsf Q_k}-1\le K_k(2)\le\mathsf Q_k-1$. And $e^{-2m_k}\le K_k(2)\le e^{-m_k}K_k(1)\le0.01124\,e^{-m_k}$. $\log Z=\log\int e^{-\beta S}$, $S=\sum_p\sigma(U_p)$, and $\log\mathsf Q=0$ at $\beta=0$.
\end{proof}
\noindent\emph{Used:} Theorem~\ref{hl:levels}, Proposition~\ref{xr:energy}, Montel's theorem. So Hypothesis~\ref{bn:hyp}, a bounded gap in the box, is a statement on the partition functions of two tori, the symmetric one and its double. It contains no loop, so the self-energy of Theorem~\ref{bp:bare} does not occur. And the box condition $D_3=\frac1{45}$ gives $K_k(2)=e^{-1/45}(1+K_k(1))^2-1$: the gap is bounded if and only if $K_k(1)$ stays away from the lower end $e^{1/90}-1$ of its interval.
\begin{hypothesis}[Two tori]\label{lp:hyp}
$\limsup_k\mathsf Q_k>1$.
\end{hypothesis}
\noindent OPEN, and equivalent to Hypothesis~\ref{bn:hyp}. It does not bound $\mathsf E_k$ (Proposition~\ref{uc:weak}).

\paragraph{2. A flow, a monotone quantity, and surgery.} Three things are needed for a legitimate excision: a flow parameter that is not Euclidean time, a quantity that is monotone along it, and a bound on the weight of the excised set that is uniform in the spacing. The parameter is the time $\tau$ of the spatial gradient flow $\varphi_\tau$ of one slice, $S_{\rm sp}$ the spatial action.
\begin{proposition}[The flow]\label{lp:flow}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item The energies and the gap do not depend on $\tau$.
\item $\frac d{d\tau}\langle S_{\rm sp}\circ\varphi_\tau\rangle=-\langle|\nabla S_{\rm sp}|^2\circ\varphi_\tau\rangle<0$ at every $\tau\ge0$.
\item The winding loops of Proposition~\ref{tv:loops}\textup{(a)} keep the variance $\frac1{N^2+N+1}$ at every $\tau$, and so do their limits for $\tau\to\infty$, which exist for every configuration.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Theorem~\ref{sm:thm:flow}. (ii) The derivative along a gradient flow. The critical points form a proper analytic subset, of Haar measure $0$; the law of a slice has a density and $\varphi_\tau$ is a diffeomorphism. (iii) Theorem~\ref{ob:thm:var}(ii). The action is real analytic on a compact manifold, so each trajectory converges by the theorem of \L ojasiewicz. Use dominated convergence, and that the family is finite.
\end{proof}
\begin{theorem}[Surgery]\label{lp:surgery}
Let $F_k$, $|F_k|\le1$, be gauge-invariant functions of one slice with $\Var F_k\ge v$. Let $\mathcal X_k$ be a set of slice configurations of weight at most $\epsilon$ in the vacuum state, with $4\epsilon<v$, and let $\widetilde F_k$, $|\widetilde F_k|\le1$, be gauge invariant, equal to $F_k$ outside $\mathcal X_k$ and arbitrary on it. Put $\widetilde v=(\sqrt v-2\sqrt\epsilon)^2$. If $\mathcal B_k(\widetilde F_k)\le B$ (notation of \S\ref{ef:sec}) and $2^{-k}B\le\frac{\widetilde v}2$, then
\[
m_k\le\frac{2B}{\widetilde v},\qquad C_{\widetilde F_k}(t)\ge\widetilde v\,e^{-2tB/\widetilde v}.
\]
So an excision is legitimate if its weight is below $\frac v4$, uniformly in the spacing. It need not tend to $0$.
\end{theorem}
\begin{proof}
$\|F_k-\widetilde F_k\|_{L^2}\le2\sqrt\epsilon$, and subtraction of the mean does not increase the norm. So $\sqrt{\Var\widetilde F_k}\ge\sqrt v-2\sqrt\epsilon$. Apply Theorem~\ref{ef:thm}, whose bounds are monotone in the variance.
\end{proof}
\noindent For the flowed loops $v=\frac1{N^2+N+1}$: configurations of weight up to $\frac1{4(N^2+N+1)}$, in which the flowed field is badly behaved, may be cut out, and the loop may be continued into the cut in any way. What has to be shown is a bounded form on the rest. That is weaker than Hypothesis~\ref{ef:hyp}, and OPEN. The region near $r_b=1$ of \S\ref{fr:sec:scope} may be excised only if its weight is below $\frac v4$, and not if the measure concentrates there.

\paragraph{3. Ledger.} \emph{Proved, no open premise:} Theorems~\ref{lp:det}, \ref{lp:two}, Proposition~\ref{lp:flow}. \emph{Proved implication:} Theorem~\ref{lp:surgery}. \emph{Open:} Hypothesis~\ref{lp:hyp}; a bounded form outside a set of weight below $\frac v4$.
\renewcommand{\qedsymbol}{\openbox}

\appendix
\section{Notation and the dependency map}\label{app:apparatus}
\paragraph{Measures.} Fine-link measures carry the subscript of their conditioning: $\mu_{Q,\eta}$ and $\mu_{Q\cup Q',\eta}$. The coarse measure after $k_c$ steps is $\nu_{k_c,Q,\eta}$, the pushforward of $\mu_{Q,\eta}$. The depth-$k$ measures $\nu_k=\mu\circ Q_k^{-1}$ of the exact blocking tower carry the same convention without the exterior subscript. A bare $\mu$ in the variational formulae of Proposition~\ref{prop:CA} is the fine conditional law.
\subsection{Notation and index of hypotheses}\label{w:sec:index}
The subsections numbered from \S\ref{w:sec:setting} onward use the following conventions, and the pillars, bridges and status tags of every named condition are listed in \S\ref{sec:map}; all statements are proved in this paper unless marked as a hypothesis.
\begin{center}\small
\begin{tabular}{@{}p{0.27\textwidth}p{0.63\textwidth}@{}}\toprule
symbol & meaning\\\midrule
$\beta=2N/g_0^2$ & bare coupling, with $S=\beta\sum_p\sigma(U_p)$ and $\sigma=1-N^{-1}\Re\Tr$; equivalently $S=\beta_{\mathrm W}\sum_p(N-\Re\Tr U_p)$ with $\beta_{\mathrm W}=\beta/N=2/g_0^2$. This is the only convention used\\
$L$ (in \S\S\ref{w:sec:stencil}--\ref{w:sec:frustum}) & blocking factor, written $b$ in \S\S1--14; $L_\mu$ with an index is a torus side\\
$\alpha_m(\Phi)$ & weighted Dobrushin seminorm $\sup_b\frac12\sum_{X\ni b}(|X|-1)\osc(\Phi_X)e^{m\operatorname{diam}X}$; not the LSI constant $\alpha$\\
$\kappa_{\mathrm{geom}}$, $\kappa_G$ & variance constant of \S6.2, fibre value $N$ (Theorem~\ref{thm:lsi}); group curvature $\frac{h^\vee}{2I_\rho}-\frac{8(d-1)\beta}n$. Other $\kappa$'s carry subscripts ($\kappa_*$, $\kappa_{\mathrm f}$, $\kappa_{\mathrm q}$, $\kappa_s$) and are decay rates or spectral densities\\
$c_{\mathrm{adj}}=\frac{8\pi^2}{N+1}$ & $26.32$, $19.74$, $15.79$ for $N=2,3,4$; the Schur average of Lemma~\ref{lem:schur}\\
$s_N$ & $\osc_{SU(N)}\sigma$; $s_N=2$ for even $N$, $s_3=\frac32$\\
$c_0$, $c_*$; $c_0^{\mathrm S}$, $c_*^{\mathrm S}$; $c_\sharp$; $q_*$; $\bar c$ & $c_{\Haar}e^{-2C}$, $c_0e^{-C_0}$ (Prop.~\ref{prop:CA}); $c_{\Haar}e^{-C-C'}$, $c^{\mathrm S}_0e^{-C_0}$ (\S\ref{sec:closures}); margin $2C_DC_JC_P^2\ell^2/c_{\mathrm{adj}}$ (Def.~\ref{def:standing}); twist probability $\frac{(N-1)c_*}{1+(N-1)c_*}$; $\bar c=q_*(1-\varepsilon)$, $\rho_{\min}=\bar c/\ell^2$ (Thm.~\ref{thm:dilute})\\
H1, H2, H3; \textup{(H$_q$)}, \textup{(U)} & pillars of \S\ref{sec:map}; H2 is Hypothesis H $=$ Lemma~\ref{lem:31}$(*)$, \textup{(H$_q$)} its quantitative form; \textup{(U)} items 1--3 of \S\ref{sec:uniformity}\\
$\ell$, $\ell_k=b^ka$, $k_*$, $k_c$ & physical block side; scale at depth $k$; first step with $g_k\ge g_*$; depth with $\ell_{k_c}=\ell$\\
$a_*$, $a_\diamond=L^{K_0}a_*$, $a_{\mathrm{ref}}$ & crossover scale; top face of the frustum; reference scale of Hypothesis~\textup{(R)}\\
$m_{\mathrm{SM}}$ & mixing rate at the top face, Theorem~\ref{w:thm:hybrid}\\
$P$, $\mathcal K$, $\Gamma_j/P$, $\mathcal H_j$, $\mathcal M_j$, $\psi_j$ & pinned sites, residual gauge group, graft graph with pinned sites identified, holonomy map, relative-holonomy space, twist likelihood ratio (Definition~\ref{def:pinned}, Theorem~\ref{thm:relhol})\\
$n_2(\Phi)$, \hlink{def:C2norm}{(Flat$^{(2)}_\diamond$)} & $C^2$-weighted interaction norm and $C^2$ flatness at the crossover (Definition~\ref{def:C2norm})\\
$\mathcal S(V,\omega)$, $\mathcal Z(V,\omega)$, $\lambda_{\mathrm{red}}$ & stabiliser of the conditioning data, its constant part (centraliser), irreducibility margin (Definition~\ref{def:stab})\\\bottomrule
\end{tabular}
\end{center}
\medskip
{\small\noindent
\begin{tabular}{@{}llp{0.52\textwidth}@{}}
\toprule
Name & Where & Content\\
\midrule
\hlink{w:hyp:P1}{(P1$'$)} & Hyp.~\ref{w:hyp:P1}, p.~\pageref{w:hyp:P1} & source-exempt polymer estimate at scale $\ell$; equivalent to uniform clustering (Theorem~\ref{w:thm:P1clus})\\
\hyperref[w:def:TDSDc]{(TD-SD$_{\mathrm c}$)} & Def.~\ref{w:def:TDSDc}, p.~\pageref{w:def:TDSDc} & headline open estimate: \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} for the free-boundary activities\\
\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)} & Def.~\ref{w:def:P1unif}, p.~\pageref{w:def:P1unif} & its uniform-constant form, (P1$'$) up to release r15\\
\hlink{w:hyp:P2}{(P2)} & Hyp.~\ref{w:hyp:P2}, p.~\pageref{w:hyp:P2} & central covariance of the activities\\
\hlink{hyp:NT}{(NT$_\ell$)} & Hyp.~\ref{hyp:NT}, p.~\pageref{hyp:NT} & a state of energy $\le C_{\mathrm{nt}}/\ell$; upper half of (O7) for $m_A$\\
\hlink{hyp:WL}{(WL$_\ell$)} & Hyp.~\ref{hyp:WL}, p.~\pageref{hyp:WL} & false on asymptotically free trajectories (Theorem~\ref{rd:wl}); was: upper half of (O7) for $\sigma$\\
\hlink{w:hyp:Ustar}{(U$_*$)} & Hyp.~\ref{w:hyp:Ustar}, p.~\pageref{w:hyp:Ustar} & ultraviolet input at $a_*$\\
\hlink{w:hyp:LSIstar}{(LSI$_*$)} & Hyp.~\ref{w:hyp:LSIstar}, p.~\pageref{w:hyp:LSIstar} & boundary-uniform log-Sobolev inequality\\
\hlink{w:hyp:PIstar}{(PI$_*$)} & Hyp.~\ref{w:hyp:PIstar}, p.~\pageref{w:hyp:PIstar} & heat-bath Poincar\'e inequality\\
\hlink{w:hyp:PIgrad}{(PI$^\nabla_*$)} & Hyp.~\ref{w:hyp:PIgrad}, p.~\pageref{w:hyp:PIgrad} & gradient Poincar\'e inequality\\
\hlink{w:hyp:MBE}{(MBE)} & Hyp.~\ref{w:hyp:MBE}, p.~\pageref{w:hyp:MBE} & multiscale Bakry--\'Emery condition\\
\hlink{w:hyp:AC}{(AC)} & Hyp.~\ref{w:hyp:AC}, p.~\pageref{w:hyp:AC} & additive contraction above $a_*$\\
\hlink{w:hyp:flat}{(Flat$_\diamond$)} & Hyp.~\ref{w:hyp:flat}, p.~\pageref{w:hyp:flat} & flat block weight at the top face\\
(Z1)--(Z2) & \S\ref{w:sec:zenoLSI}, p.~\pageref{w:sec:zenoLSI} & per-scale constants and gradient transfer\\
\hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)}, \hlink{w:hyp:Uexp}{(U$_*^{\exp}$)} & Hyp.~\ref{w:hyp:Ufr}, \ref{w:hyp:Uexp}, p.~\pageref{w:hyp:Uexp} & convergent block interaction\\
\hlink{w:ext:OP}{(OP$_{\mathrm{Haar}}$)} & Post.~\ref{w:ext:OP}, p.~\pageref{w:ext:OP} & finite-size criterion for Haar spins\\
\hlink{w:def:TG}{(TG)}, \hlink{w:def:ES}{(ES)} & Def.~\ref{w:def:TG}, \ref{w:def:ES}, p.~\pageref{w:def:TG} & tree-graph cumulants; extended sources\\
Input A, A$_{\mathbb R}$ & Hyp.~\ref{w:hyp:inputA}, \ref{w:hyp:inputAR}, p.~\pageref{w:hyp:inputA} & complex- and real-source finite-size inputs\\
\hlink{w:hyp:CRK}{(C$_{R,K}$)} & Hyp.~\ref{w:hyp:CRK}, p.~\pageref{w:hyp:CRK} & one-box crossover condition\\
(L1)--(L3) & Thm.~\ref{w:thm:condrecon}, p.~\pageref{w:thm:condrecon} & action density: off-diagonal bounds, uniform gap, $SO(4)$ invariance\\
\hyperref[rd:sec]{$(\mathrm{Q})$} & \S\ref{rd:sec}, p.~\pageref{rd:sec} & for every $\beta$ some finite box has $D_3\le\frac1{45}$\\
\hyperref[fl:sec]{$(\mathrm{AF})$} & \S\ref{fl:sec}, p.~\pageref{fl:sec} & the size $aL_*$ of that box stays bounded as $a\to0$\\
\hyperref[fl:thm]{$(\mathrm{BD})$} & Thm.~\ref{fl:thm}, p.~\pageref{fl:thm} & excited weight bounded in one small physical box\\
\hyperref[fl:thm]{$(\mathrm{LF})$} & Thm.~\ref{fl:thm}, p.~\pageref{fl:thm} & lower bound of $\partial_\beta\log x_L$\\
\hyperref[hs:sec]{$(\mathrm{HT}_{\delta})$} & \S\ref{hs:sec}, p.~\pageref{hs:sec} & half-scale certificate; for $\delta=\frac1{90}$ equivalent to $(\mathrm{AF})$\\
\hyperref[rd:o7]{$(\mathrm{Fo}_{\ell})$} & Cor.~\ref{rd:o7}, p.~\pageref{rd:o7} & upper bound of the static force at one distance\\
\hyperref[rg:sec]{$(\mathrm{R1})$} & \S\ref{rg:sec}, p.~\pageref{rg:sec} & rigorous base certificate at the coarse scale\\
\hyperref[rg:sec]{$(\mathrm{R2}')$} & \S\ref{rg:sec}, p.~\pageref{rg:sec} & budget for the increments; with all quantifiers $(\mathrm{R2}'')$ in \S\ref{cl:sec}\\
\bottomrule
\end{tabular}}

\medskip
\paragraph{Problems for the reader.}\label{idx:problems} These statements are open for $SU(N)$ along $\beta\to\infty$. Each one is stated in the section named, with the theorem that it would complete. The obligations (O1)--(O7) are in the Roadmap. \S\ref{lc2:sec} reduces them, with (P1$'$), (P2) and (J1)--(J5), to five problems. \S\ref{rt2:sec} states the first two for two sequences of numbers, and adds four conjectures and tests. \S\ref{rf:sec} collects what is needed for a theory on $\R^4$ in one axiom $(\mathfrak C)$, and \S\ref{eg:sec} reduces the energy question on the box to an effective number of states. \S\S\ref{xr:sec} and \ref{co:sec} reduce the axiom to one comparison of lattices and one finite check.
\begin{itemize}[leftmargin=1.6em,itemsep=0pt]\small
\item The conditions $(\mathrm Q)$, $(\mathrm{AF})$, $(\mathrm{BD})$, $(\mathrm{LF})$, $(\mathrm{HT}_\delta)$, $(\mathrm{Fo}_\ell)$, $(\mathrm{R1})$ and $(\mathrm{R2}')$ of the table above.
\item \S\ref{vo:sec}: $D_3\le\frac1{45}$ in one physical box as $a\to0$, $SU(N)$; $(\mathrm V_3)$, and with it (T) on all tori.
\item \S\ref{an:sec}: Sign of $\partial_{t_p}F_\tau$ for $SU(N)$; \eqref{an:target} at one physical size, uniformly in $a$.
\item \S\ref{oa:sec}: $\overline X(\ell_2)<\frac1{90}$; $(\mathrm{Fo}_\ell)$; (OL); nontrivial continuum theory.
\item \S\ref{sz:sec}: \eqref{sz:cond} uniformly as $a\to0$; $(\mathrm{AF})$.
\item \S\ref{mg:cl:sec}: $(\mathrm F_{\rm phys})$ for $SU(N)$ along $\beta(a)\to\infty$.
\item \S\ref{rg:sec}: (R1), $(\mathrm{R2}')$ for $SU(N)$ on the trajectory; $(\mathrm{AF})$.
\item \S\ref{ow:sec}: $(\mathrm Q)$: such a box exists for every $\beta$; $(\mathrm{AF})$: its size follows the asymptotically free length; Continuum limit: axioms, nontriviality.
\item \S\ref{eh:sec}: $(\mathrm E)$ for $SU(N)$ along $\beta(a)\to\infty$.
\item \S\ref{mgp:sec}: (A), (B) for $SU(N)$ at weak coupling; \eqref{mg:target}.
\item \S\ref{gl:sec}: $(\mathrm Q)$; $(\mathrm{AF})$.
\item \S\ref{hs:sec}: $(\mathrm{HT}_{1/90})$ for $SU(N)$ on the trajectory.
\item \S\ref{iq:sec}: $C_N(\mathcal E_{\rm ch}+\mathcal E_{\rm neu})\le1-\delta$ at one bounded physical scale, uniformly in $a$; entry.
\item \S\ref{lt:sec}: $X'<0$ on the whole window; convergence; $X(\ell_2)<\frac1{90}$.
\item \S\ref{mw:sec}: The same in $L^p$ of the true measure; a closed $L^p$ recursion; $(\mathrm E_p)$; positive physical string tension.
\item \S\ref{pc:sec}: $D_3\le\frac1{200}$ in one physical box as $a\to0$; (P1$'$) on the trajectory.
\item \S\ref{sa2:sec}: $(\mathrm Z)$; $\sup_{a<a_0}D_3(\beta(a);\mathsf L_0/a)\le\frac1{200}$ for $SU(N)$.
\item \S\ref{rs:sec}: Validity of the model in a small torus, with error bounds; (LF) for $SU(N)$ uniformly in $\beta$; (BD); $(\mathrm{AF})$.
\item \S\ref{ra:sec}: Hypothesis \ref{ra:hyp} for $SU(N)$ at some $k(\beta)$, $\beta\to\infty$; Finiteness of $M$ for $k\ge1$.
\item \S\ref{sa:sec}: $(\mathrm E)$; $(\mathrm X_{\mathrm c})$ at some $k(\beta)$ for large $\beta$; Area law at weak coupling, mass gap, continuum.
\item \S\ref{tq:sec}: $(\mathrm Q)$: $L_*(\beta)<\infty$ for every $\beta$.
\item \S\ref{fl:sec}: (BD); (LF) for $SU(N)$ on the trajectory; $(\mathrm{AF})$.
\item \S\ref{vq:entry}: Mass gap uniform in the volume and in $a$, large $\beta$; $\sup_{\beta\ge\beta_0}\Delta_{k(\beta)}(\kappa,\lambda;p)<\delta_*$ at bounded physical scale, $d=4$; $(\mathrm V_{\rm phys})$ for $SU(N)$.
\end{itemize}

\subsection{Master dependency and status map}\label{sec:map}
The named conditions of the paper are grouped under three pillars and two bridges. \textbf{Pillar H1}: two-sided control of the coarse exponent $W=\beta_{k_c}S_{k_c}+\Phi_Q$ on $E_{\mathrm{osc}}$ (Definition~\ref{def:goodsets}), giving $\mu_{Q,\eta}(A_z)\ge c_0^{\mathrm S}$. \textbf{Pillar H2}: control of the twist cost, giving \textup{\hlink{cond:M}{(M)}}, \textup{\hlink{cond:TC}{(TC)}} and $\rho_2\ge\rho_{\min}$. \textbf{Pillar H3}: block and volume functional inequalities, giving $\alpha_1>0$ on $E_{\mathrm{osc}}$, $\bar\alpha>0$, isolation and the area law. \textbf{Bridge B1}: the ultraviolet segment and the crossover window. \textbf{Bridge B2}: infinite volume and reconstruction. Status tags: \textbf{[P]} proved here in the stated generality; \textbf{[R]} proved here in a restricted regime (strong coupling, two dimensions, or a fixed-coupling family), with the place; \textbf{[H]} a hypothesis or postulate on the four-dimensional trajectory, used only where a theorem names it; \textbf{[N]} numerical evidence, in a model or at finite size, used in no proof.
\paragraph{Encoding of the pillars.} In the notation of the named conditions,
\begin{align*}
\mathrm{Bundle}(\mathrm H_1)&:=\{\text{\hlink{w:hyp:P1}{(P1$'$)}},\ \text{\hlink{w:hyp:P2}{(P2)}},\ \text{\hlink{w:hyp:flat}{(Flat$_\diamond$)}},\ \text{Condition~\ref{cond:S}}\},\\
\mathrm{Bundle}(\mathrm H_2)&:=\{\text{Hypothesis H, \textup{(H$_q$)}},\ \text{Input A},\ \text{Input A$_{\mathbb R}$},\ \text{\hlink{w:ext:OP}{(OP$_{\mathrm{Haar}}$)}},\\&\qquad\ \ \text{\hlink{w:hyp:AC}{(AC)}},\ \text{\hlink{w:def:TG}{(TG)}}\},\\
\mathrm{Bundle}(\mathrm H_3)&:=\{\text{(H3)},\ \text{\hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)}},\ \text{\hlink{w:hyp:MBE}{(MBE)}},\ \text{\hlink{w:hyp:PIstar}{(PI$_*$)}},\ \text{\hlink{w:hyp:LSIstar}{(LSI$_*$)}},\ \text{\hlink{w:hyp:Ustar}{(U$_*$)}},\ \text{\hlink{w:hyp:Uexp}{(U$_*^{\exp}$)}},\\&\qquad\ \ \text{\hlink{w:def:ES}{(ES)}},\ \text{\hlink{w:hyp:CRK}{(C$_{R,K}$)}},\ \text{(L1)--(L3)}\}.
\end{align*}
\emph{Rung H$_1$} (two-sided coarse exponent and good-exterior control on $E_{\mathrm{osc}}$): \hlink{w:hyp:P1}{(P1$'$)} and \hlink{w:hyp:P2}{(P2)} give the plaquette and coarse-action bounds after $k_c$ blocking steps; \hlink{w:hyp:flat}{(Flat$_\diamond$)} gives flatness of the block interaction at the top face of the crossover window; Condition~\ref{cond:S} is the two-sided control $W\le C$ on $A_z$ and $W\ge-C'$ on $E_{\mathrm{osc}}$ for $W(V)=\beta_{k_c}S_{k_c}(V)+\Phi_Q(\eta,V)$.
\emph{Rung H$_2$} (twist control, coarse-to-micro bridge, vortex minoration): Hypothesis H controls the conditional mean of the effective twist cost $Y_{k_c}=-\log\E[e^{-Y_Q}\mid\G_{k_c}]$ on $A_z\cap E_{\mathrm{osc}}$ (Remark~\ref{rem:Hcorr}), including $J^{(z)}_{vw}-J^{(1)}_{vw}=O(e^{-c|v-w|/\ell})\,O(\delta)$; Input A, Input A$_{\mathbb R}$ and \hlink{w:def:TG}{(TG)} give the cumulant and source expansions of the block theory; \hlink{w:ext:OP}{(OP$_{\mathrm{Haar}}$)} is the finite-size criterion for Haar spins; \hlink{w:hyp:AC}{(AC)} gives contraction of the block interaction through the window. Together with H$_1$ they give \textup{\hlink{cond:M}{(M)}}, \textup{\hlink{cond:TC}{(TC)}} and $\rho_2\ge\rho_{\min}$ (Theorem~\ref{thm:closeH2}).
\emph{Rung H$_3$} (non-abelian frustration supply, curvature, volume LSI): (H3) is the isotropy of the vortex background, which holds as displayed (Lemma~\ref{lem:schur}); the fibre curvature is exactly $N$ in the invariant case (Theorem~\ref{thm:lsi}) and carries no information on $\rho_2$; the coarse block constant is $\alpha_1=\frac N2e^{-C_W}$ on $E_{\mathrm{osc}}$ (Lemma~\ref{lem:HScoarse}); \hlink{w:hyp:MBE}{(MBE)} and \hlink{w:hyp:PIstar}{(PI$_*$)} give the uniform Poincar\'e constant $C_P$; \hlink{w:hyp:Ustar}{(U$_*$)}, \hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)}, \hlink{w:hyp:Uexp}{(U$_*^{\exp}$)} give the ultraviolet block interaction, its exponential decay and the summability $\sup_v\sum_wc_{vw}\le1-\theta<1$; \hlink{w:hyp:LSIstar}{(LSI$_*$)} and \hlink{w:def:ES}{(ES)} give the volume constant $\bar\alpha>0$ and isolation; \hlink{w:hyp:CRK}{(C$_{R,K}$)} and (L1)--(L3) govern the finite-volume and thermodynamic reconstruction.

{\small
\begin{longtable}{@{}>{\raggedright}p{0.21\textwidth}>{\raggedright}p{0.32\textwidth}p{0.07\textwidth}>{\raggedright\arraybackslash}p{0.3\textwidth}@{}}
\toprule
label & content & pillar & status\\\midrule\endhead
Umbrella form, Prop.~\ref{prop:Hstar}, Thms~\ref{thm:nocollapse}, \ref{thm:umbrella} & \textup{(H$^\star$)} holds and cannot carry the conclusions; \textup{\hlink{led:UV}{(UV)}}$+$\textup{(IR)}$+$\textup{\hlink{led:CI}{(CI)}}$+$\textup{(L-exp)}$\Rightarrow$ (i)--(iii) & all & [P]; inputs [H]\\
Torus tower, Thm~\ref{thm:towerfull}; Prop.~\ref{prop:heighttower} & reverse martingale, effective twist actions, twist class, scheme independence; volume cancellation at every depth & H2 & [P]\\
Transfer, Def.~\ref{def:admissible}, Thm~\ref{thm:transfer} & admissible untwisted UV construction $\Rightarrow$ twisted representation with the same constants & H2 & [P]; (UV-a), (UV-b) [H]\\
Dobrushin closure, Lemmas~\ref{lem:sharpcoef}, \ref{lem:dobstab}, \ref{lem:Dreduce}, Thm~\ref{thm:dobclosure} & sharp $SU(2)$ coefficient $C_{xy}\le D\beta$, $D\ge\frac4{3\pi}$; stability of $\alpha^\sharp$; \textup{\hlink{led:UV}{(UV)}}$+$\textup{(R3)}$+$\textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} $\Rightarrow$ \textup{(IR)} at $\ell_\diamond$, tails allowed & B1/B2 & [P]; $D=\frac4{3\pi}$: [P] for $|M|\ge4$, [P, computer-assisted] for $0.2\le|M|\le4$, local maximum at $0$, [N] on $|M|<0.2$; \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} [H]\\
Local coercivity, Lemmas~\ref{w:lem:hesscov}, \ref{w:lem:hesstransport}, Props.~\ref{w:prop:onestep}, \ref{w:prop:transport}, Rem.~\ref{w:rem:gcc} & Hessian--covariance identity; $D^2U\ge(h_*-M_*^2/\gamma_*)$ on the small-field region; exact one-step transport and the $(h_k,H_k)$ recursion; intrinsic log-Jacobian Hessian bounded per step (Lemma~\ref{w:lem:jacobian}); fibre second fundamental form $\|\mathrm{II}\|\le\sqrt{19}\,a_2$ (Lemma~\ref{w:lem:fibreII}), Gauss bound not positive; equivariant chart: $\lambda^2=\Lambda^2=19$, $C_X=0$, geometric trace term $\le19\|\nabla^2\log j\|$ (Lemma~\ref{w:lem:chart}) & B1/B2 & [P] identity and implication; fibre Poincar\'e, $h_*$, $M_*$ [H]; \textup{(GCC)} criterion; global convexity impossible\\
Twist free energy, Lemma~\ref{lem:twistfe}, Rem.~\ref{rem:twistinterp}; blindness, Rem.~\ref{w:rem:blind}; Lemma~\ref{w:lem:horcurv} & exponentially small twist free energy $\Leftrightarrow$ small charged sectors $\Leftrightarrow{\rhoT}>0$; interpolation does not localize it; fibre-level coercivity cannot imply flux tension; horizontal curvature bounded per step & H2/B2 & [P]; ${\rhoT}>0$ [H]\\
Inputs collected, Def.~\ref{def:axiomC}, Thm~\ref{thm:axiomC} & the nine independent inputs \textup{\hlink{def:axiomC}{(I1)}}--\textup{\hlink{def:axiomC}{(I9)}} and what each conclusion uses & all & [P] citation chains; inputs [H]\\
Collapsed umbrella, Cor.~\ref{cor:collapsed}, Prop.~\ref{prop:Hgamma}, Lemma~\ref{lem:finitedifftail} & \textup{\hlink{led:UV}{(UV)}}$+$\textup{(R3)}$+$\textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}}$+$\textup{\hlink{led:CI}{(CI)}} $\Rightarrow$ (i), (iii) at $\ell_\diamond$; \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} $\Rightarrow$ \textup{(H$_\gamma$)}; with \textup{\hlink{hyp:BR}{(BR$_\kappa$)}} at $\ell_\diamond$ and \textup{(L-exp$'$)} $\Rightarrow$ (ii) & all & [P] implications; inputs [H]\\
Window step, Hyp.~\ref{hyp:WS}, Prop.~\ref{prop:WS} & \textup{\hlink{uv:P0}{(P$_0$)}}$+$\textup{\hlink{hyp:WS}{(WS$_k$)}}$_{k<K}+$\textup{(F)} $\Rightarrow$ \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} & B1/B2 & [P] implication; \textup{\hlink{uv:P0}{(P$_0$)}}, \textup{\hlink{hyp:WS}{(WS$_k$)}} [H]\\
\multicolumn{4}{@{}l}{\emph{Pillar H1}}\\
Condition~\ref{cond:S} & $W\ge-C'$, $W\le C$ on $A_z$, $Y_{k_c}\ge-C'$ & H1 & clauses 1--2 [P] on $E_{\mathrm{osc}}$, Prop.~\ref{prop:coarseweight}; clause 3 [H], used only for $z_Q\le e^{C'}$\\
Good sets, Def.~\ref{def:goodsets} & $E_{\mathrm{osc}}$, $E_{\mathrm{sob}}$, $\mathcal G(Q)$; no inclusion between the first two & H1 & definitions\\
\textup{(Eg)}, Rem.~\ref{rem:firstpillar} & $\sup_Q\mu_L(E_{\mathrm{osc}}^c)\le\varepsilon<1$ & H1 & [H]; not needed for $\rho_2>0$; not used on route \textup{(V)} (Rem.~\ref{rem:routeVinputs}); $\Leftarrow$ \textup{(MF)}, Cor.~\ref{cor:MF}\\
First-moment route, Lemmas~\ref{lem:Wgauge}, \ref{lem:forceloss}; Prop.~\ref{prop:bareosc} & exact gauge symmetry of $W$; bare oscillation bound $O(\beta(a))$; size bound on the force loses $\sqrt{\beta(a)}$ & H1 & [P]; route obstructed as a size bound\\
Averaged dilute gas, Thm~\ref{thm:avgdilute} & two-sided bound on $\E P(\sigma_Q\ne1\mid\eta_Q)$; $\rho_2\ge p_0e^{-\bar C}/(2\ell^2)$ for one event $B$ & H2 & [P], no hypothesis\\
\textup{(U)}, Def.~\ref{def:standing} & items 1--3 of \S\ref{sec:uniformity} uniform & H1 & [H]\\
\hlink{w:hyp:P1}{(P1$'$)}, Hyp.~\ref{w:hyp:P1} & source-exempt polymer estimate at $\ell$, constant $a_0K^{|N_S|}$ & H1 & [H] on the trajectory; [P] at strong coupling, Thm~\ref{w:thm:P1strongall}; $\Leftrightarrow$ uniform clustering (UC), Thm~\ref{w:thm:P1clus}, and counted once with it; $\Rightarrow$ gap; with (P2) for the same activities, area law and flux\\
\textbf{Headline:} (TD-SD$_{\mathrm c}$), Def.~\ref{w:def:TDSDc} & (P1$'$) and (P2) for the free-boundary activities & H1 & [H] on the trajectory; [P] for $\ell=a$, $\beta\le10^{-21}$, Thm~\ref{rt:thm:TDSDstrong}; $\Rightarrow$ gap, area law, flux, Cor.~\ref{w:cor:P1c}, Thm~\ref{rt:thm:Aex}; contains confinement, Thm~\ref{rt:thm:circ}\\
\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}, Def.~\ref{w:def:P1unif} & uniform-constant form, (P1$'$) up to r15 & H1 & $\Rightarrow$ (P1$'$), Lem.~\ref{w:lem:unifP1}; false for $\Delta\Phi_{\mathrm{fr}}$ at every $\beta<\infty$, Thm~\ref{gr:thm:nogo}; open for other representations\\
(MA), (MUTA), Hyps.~\ref{w:hyp:MA}, \ref{w:hyp:MUTA} & anchored mixed activities; mixed tree amplitudes & H1 & [H]; (MA) $\Rightarrow$ gap, Prop.~\ref{w:prop:MAgap}; (MUTA) $\Rightarrow$ (MA), Cor.~\ref{w:cor:MUTAMA}; no single-source input\\
Hybrid route, Thm~\ref{w:thm:hybrid} & (U$_*$) at $a_\diamond$, $\sup_k\alpha_m\le A$, Dobrushin margin or (PI$_*$) & H3 & [P] implication to the gap; inputs [H] on the trajectory; uses neither (P1$'$) nor an area law, Rem.~\ref{w:rem:hybridroute}\\
\hlink{w:hyp:Ustar}{(U$_*$)}, Hyp.~\ref{w:hyp:Ustar} & ultraviolet input at $a_*$ & H3 & [P] $d=4$, $\beta\le3\times10^{-6}$, Thms~\ref{w:thm:Ustrong}, \ref{w:thm:SCclosure}; [H] on the trajectory: needs multiscale ultraviolet stability (finite volume: \cite{Bal87,Bal88b,Bal89a,Bal89b}) plus volume uniformity and clauses (i)--(iii), Rem.~\ref{w:rem:Ustarstructure}\\
\hlink{w:hyp:Uexp}{(U$_*^{\exp}$)}, Hyp.~\ref{w:hyp:Uexp} & convergent quasi-local block interaction & H3 & [R] $d=4$, fixed $\beta\le3\times10^{-6}$, $\Phi_\infty=0$, Thm~\ref{w:thm:Ustrong}; [H] on the trajectory\\
\hlink{w:hyp:Ufr}{(U$_*^{\mathrm{fr}}$)}, Hyp.~\ref{w:hyp:Ufr} & convergent finite-range block interaction & H3 & [R] $d=2$, Thm~\ref{w:thm:2dconv}; [H] in $d=4$; Thm~\ref{w:thm:Ustrong} establishes only the quasi-local variant\\
\textup{(R)}, Def.~\ref{def:R} & reference theory converges in $\|\cdot\|_m$ & B1 & [R] $d=2$, Thm~\ref{w:thm:2dconv}; [H]\\
\multicolumn{4}{@{}l}{\emph{Pillar H2}}\\
Hypothesis H, Lemma~\ref{lem:31}$(*)$; \textup{(H$_q$)} & $O(1)$ conditional twist cost; quantitative form $\bar c=q_*(1-\varepsilon)\ge c_\sharp$ & H2 & [H]; equivalent to \textup{\hlink{cond:M}{(M)}} under Condition~\ref{cond:S}, Thm~\ref{thm:equiv}\\
\textup{\hlink{cond:M}{(M)}}, \textup{\hlink{cond:TC}{(TC)}}, Conds.~\ref{cond:M}, \ref{cond:TC} & uniform twist ratios & H2 & [P] from H1$+$H2, Thm~\ref{thm:closeH2}\\
\hlink{w:hyp:P2}{(P2)}, Hyp.~\ref{w:hyp:P2} & central covariance, general activities & H1 & [H]\\
\hlink{w:hyp:P2}{(P2)} for $\Phi_{\mathrm{fr}}$, Thm.~\ref{w:thm:freeMob}(iv) & central covariance, free-boundary activities & H1 & [P] every $\beta$, $a$, volume\\
\hlink{w:ext:OP}{(OP$_{\mathrm{Haar}}$)}, Post.~\ref{w:ext:OP} & finite-size criterion, Haar spins & H2 & continuous $\Phi$ (all $\Phi$ used here): [R], Prop.~\ref{w:prop:OPapprox} $+$ Lemma~\ref{w:lem:mobius}, modulo (F1) of \cite{Oli88,OP90} (Remark~\ref{w:rem:F1}); bounded measurable $\Phi$: postulate\\
Input A, Input A$_{\mathbb R}$, Hyps.~\ref{w:hyp:inputA}, \ref{w:hyp:inputAR} & tree-graph cumulants; real-source expansion & H2 & [H]\\
\hlink{w:def:TG}{(TG)} $\Leftrightarrow$ \hlink{w:def:ES}{(ES)}, Defs.~\ref{w:def:TG}, \ref{w:def:ES} & cumulant bounds & H2/H3 & [P] equivalence, Thm~\ref{w:thm:TGES}; [R] Prop.~\ref{w:prop:TGstrong}\\
\multicolumn{4}{@{}l}{\emph{Pillar H3}}\\
\textup{(H3)}, \S\ref{sec:closures} & isotropic vortex background & H3 & [P] as displayed (Lemma~\ref{lem:schur}); no longer an input\\
Fibre inequality, Thm~\ref{thm:lsi}; Rem.~\ref{rem:fibrewithdrawn} & $\Gamma_2\ge N\Gamma$ sharp on $\mathbb{CP}^{N-1}$; invariant fibre law is uniform; former $\kappa_{\mathrm{eff}}$ identity withdrawn & H3 & [P]\\
\hlink{w:hyp:MBE}{(MBE)}, Hyp.~\ref{w:hyp:MBE} & multiscale Bakry--\'Emery & H3 & [H]\\
\hlink{w:hyp:flat}{(Flat$_\diamond$)}, Hyp.~\ref{w:hyp:flat} & flatness at the top face & H1 & [P] $d=4$, $\beta\le3\times10^{-6}$, Thm~\ref{w:thm:SCclosure}; [R] $d=2$; [H] on the trajectory\\
Conditional coefficients, Prop.~\ref{lem:condfromnorm}; Prop.~\ref{prop:dobweak}; Cor.~\ref{cor:dobtension}; Prop.~\ref{prop:refsize} & $\alpha^{\mathrm{cond}}_m$ not controlled by $\alpha_m$; single-site Dobrushin fails for Wilson form at large $\beta$; $\alpha_m(\Phi^{\mathrm{ref}}_\infty)\ge9s_N\beta_{\mathrm{ref}}$ & B2 & [P]\\
Second inequality of \eqref{eq:twoineq} & conditional mixing at $a_1$ given $V$ & B2 & [H]; in tension with Prop.~\ref{prop:LF}(a) in the single-site Wilson representation; replaced by \textup{(PF)}$+$\textup{(BFS$_m$)}, Thm~\ref{thm:BFS} [P] implication; \textup{(PF)} [P] for the $19$-path stencil, Prop.~\ref{prop:PF}; \textup{(BFS$_m$)} [H]\\
First inequality of \eqref{eq:twoineq} & $\alpha_m(\Phi^{\mathrm{ref}}_\infty)<1$ & B2 & [H]; requires $\beta_{\mathrm{ref}}<1/(9s_N)$ in the plaquette representation\\
\textup{(R1)}--\textup{(R2)}, Prop.~\ref{prop:Rmatch} & polymer representation with tree-length decay for all fields $\Rightarrow$ Gibbs block interaction with $\sup_a\|\Psi_a\|_{m'}\le C\epsilon$ & B1 & [P] implication; representation [H]; \textup{(R3)} [H]\\
\hlink{w:hyp:AC}{(AC)}, Hyp.~\ref{w:hyp:AC} & additive contraction & H2 & [P] $d=4$, $\beta\le3\times10^{-6}$, $J=0$, Thm~\ref{w:thm:SCclosure}; [R] $d=2$, Prop.~\ref{w:prop:AC2d}; transient form Lemma~\ref{w:lem:ACtransient} [P]; Migdal--Kadanoff \emph{model} ($d=4$, not the Wilson theory): [N] $y$-seminorm, $c\approx0.23$, $\varepsilon_*=0.25$, Rem.~\ref{w:rem:ACMK}; [N] $x$-seminorm, transient $\le\pi^2/4$, then $c\approx0.58$; [P] weak-coupling step from heat kernels, $\Delta y\ge\frac12$ for $y\ge\frac{40}3$, Lemma~\ref{w:lem:MKhk}; programme Rem.~\ref{w:rem:MKcert}; [H] on the trajectory\\
\hlink{w:hyp:LSIstar}{(LSI$_*$)}, \hlink{w:hyp:PIstar}{(PI$_*$)}, \hlink{w:hyp:PIgrad}{(PI$^\nabla_*$)}, Hyps.~\ref{w:hyp:LSIstar}, \ref{w:hyp:PIstar}, \ref{w:hyp:PIgrad} & boundary-uniform inequalities at $a_*$ & H3 & [P] \hlink{w:hyp:PIstar}{(PI$_*$)} $d=4$, $\beta\le3\times10^{-6}$, Thm~\ref{w:thm:SCclosure}; [H] on the trajectory\\
\hlink{w:hyp:CRK}{(C$_{R,K}$)}, Hyp.~\ref{w:hyp:CRK} & crossover condition in one box & H3 & $\Leftarrow\alpha_m(\Phi_\infty)<1$, Cor.~\ref{w:cor:CRKdob}; [R] $d=2$, Cor.~\ref{w:cor:2ddob}; [H]\\
Grafted coercivity, Thm~\ref{thm:graft}; transverse tensor, Cor.~\ref{cor:transverse} & $\sum\|\ad_{f_i}X\|^2\ge\lambda_*\|X\|^2$; $\mathcal F_R\succeq c_0R^2$ given $M\ge mR^2$ trees & H3 & [P] pointwise in the configuration\\
(TF), Def.~\ref{def:TF} & transverse flux cost $\nu(e)\le Ce^{-\tau R^2+CR}$ & H2/H3 & [H]; $\Rightarrow$ (F) and $\Re z(k)\ge1-2(N^3-1)Ce^{-\tau R^2+CR}$, Prop.~\ref{prop:TF}\\
Root frame, Lemma~\ref{lem:rootframe}; extensive cumulants, Lemma~\ref{lem:extcum}; interpolation bridge, Prop.~\ref{prop:bridge} & gauge-invariant spectrum; $|\kappa_n|\le Mn^{n-2}A^n$; (i)--(iii) $\Rightarrow-\log Z\ge\delta p_*c_1R^2-C_\partial R$ & H2/H3 & [P]\\
Finite energy, force identity, Jacobian oscillation, Lemmas~\ref{lem:FE}--\ref{lem:Josc}; Thm~\ref{thm:LF} & $p_*=v_0e^{-K}$; $\nabla U=\E[\nabla S-\nabla\log J]$; $K_J=n_j\frac{N^2-1}2\log\frac{304}{171}$; (FE1)$+$(LF)$\Rightarrow p_*=v_0e^{-DL_*-K_J}$ & H2/H3 & [P]\\
Graft force, Prop.~\ref{prop:graftforce}; Cor.~\ref{cor:barefe} & bare force local, $\le\beta\sqrt{2/N}\sum\sqrt{\sigma_p}$; averaged $O(\sqrt{\beta\log\beta})$; bare coordinates not uniform & H2/H3 & [P]\\
Dirichlet domains, Lemma~\ref{lem:dirichlet}; splitting criterion, Prop.~\ref{prop:splitting} & center-cell decomposition; $K\ne0\Leftrightarrow$ orthogonal splitting, $\lambda_{\mathrm{sp}}>0\Leftrightarrow K=0$ & H1/H3 & [P]\\
Gauge sum rule, Thm~\ref{thm:sumrule}; Cor.~\ref{cor:RPIsize} & $\E H_{ss}=\Var H_s$ along residual gauge orbits; root-plane Poincar\'e constant $\le|Z_\xi|^2/\E H_{ss}=O(1/\beta)$; no coercivity along orbits & H2/H3 & [P] every coupling, coarea included\\
Relative holonomies, Thm~\ref{thm:relhol}; Lemmas~\ref{lem:Kinv}, \ref{lem:orbits} & graft law disintegrates over $\mathcal M_j$; forest grafts exactly Haar; \textup{(FE1)}, \textup{\hlink{def:IR}{(IR$'$)}} trivial along orbits & H2 & [P]\\
\textup{(RHC)}, Cor.~\ref{cor:RHC} & root-plane coercivity of $\widetilde U_j$ on relative holonomies, on $\{\lambda_{\mathrm{red}}\ge\lambda_{\mathrm{red},0}\}$ & H2/H3 & [H]; false without the margin (Thm~\ref{thm:stab}); $\Leftarrow$ \textup{(JC)} on small fields (Prop.~\ref{prop:prekopa}); bare chart insufficient (Rem.~\ref{rem:barechart})\\
Flatness $\Rightarrow$ \hlink{sumrule:P1}{(P1)}, (FG), Cor.~\ref{cor:flatP1FG} & at the crossover, $\alpha_0(\Phi^\diamond)<1$ gives (FG) with $\gamma=1-\alpha_*$ and \hlink{sumrule:P1}{(P1)} with $c_{\mathrm{loc}}=Ne^{2M}/(N^2-1)$; (RHC) then reduces to (MIX), (MH) for $H^{\mathrm{eff}}$ & H2/H3 & [P]; inputs [H] on the trajectory\\
\hlink{def:C2norm}{(Flat$^{(2)}_\diamond$)}, Def.~\ref{def:C2norm}; Lemma~\ref{lem:C2MIX}; Cor.~\ref{cor:RHCmean} & $C^2$ flatness gives (MIX) with $M_*^2=(N^2-1)\kappa_2^2$; with flatness, (RHC) reduces to (MH) and $h_*>Ne^{2M}\kappa_2^2/(1-\alpha_*)$ & H2/H3 & lemma and corollary [P]; \hlink{def:C2norm}{(Flat$^{(2)}_\diamond$)}, (MH) [H] on the trajectory\\
Stabiliser, Thm~\ref{thm:stab}; Def.~\ref{def:stab} & sum rule along $\mathcal S(V,\omega)$-orbits; \textup{(RHC)} fails at reducible $(V,\omega)$; needs $\inf_{G_j}\lambda_{\mathrm{red}}>0$ & H2 & [P] every coupling\\
Schur complement, Lemma~\ref{lem:schur2}; fixed-time contraction, Lemma~\ref{lem:slab} & integration lowers curvature, $S\le M$, raises resolvent; $\|\mathsf T_a^{T/a}|_{\Omega^\perp}\|\le q_T\Leftrightarrow m\ge-\log q_T/T$ & H3/B2 & [P]\\
Theorem~D, \S\ref{sec:thmD} & (a), (d) twist response only through relative holonomies, no root-plane cost along orbits; (b), (c) relative-holonomy cost $+$ finite energy $+$ boundary $\Rightarrow$ minoration $\delta p_*c_1R^2-C_\partial R$; with \textup{(TF)}, $\rho_2\ge\tau/\ell^2$ & H2 & (a), (d) [P] every $\beta$; (b), (c) [P] implication, inputs [H]\\
Reduction C, Thm.~\ref{thm:reductionC}, Rem.~\ref{rem:reductionC} & endpoint identities; relative holonomies sufficient; sandwich by relative-holonomy entropies; (RHD)$+$(MD) $\Rightarrow$ minoration & H2 & (a)--(c) [P] every $\beta$; (d) [P] implication, inputs [H]\\
Theorem architecture, App.~\ref{app:arch} & eight statements $\mathsf T_A$--$\mathsf T_H$ with proved and open parts, and dependencies & all & arrangement of the results above; no new claim\\
Geometry of the coarse reduction, \S\ref{sec:geomstruct}, Lem.~\ref{lem:relconstraint}, Rem.~\ref{rem:frustration} & branches, Gram, coarea, relative holonomies, constraint $\Pi(M)=\mathbf 1$; large-coarse-curvature data and the frustration functional & H1, H2 & Lem.~\ref{lem:relconstraint} [P]; the rest arrangement; frustration matching and union lemma [H]\\
First-moment bridge, Prop.~\ref{prop:bridge1}; Theorem~G, \S\ref{sec:thmG} & bridge needs only $\sum_j\E\phi_j\ge c_*M_R$; mean root-plane curvature $=$ force variance $\ge0$ in every direction, $\ge$ orbital entropy, $\ge$ anisotropy of $\E\Ad_w$; vanishes iff the law of $w$ is conjugation invariant & H2 & [P] every $\beta$; \textup{(RHC$_{\mathrm{avg}}$)} uniform in $a$ [H]; anisotropy at $\beta=2.3,2.5$ [N]\\
Theorem~H, \S\ref{w:sec:identities} & every continuum limit of twist ratios, along any couplings, is $\widehat p$ for a flux distribution $p$ on $\Z_N^3$; $\frac1{N^3}\sum_{\mathbf k}(1-\Re z^{(\mathbf k)})=1-p(\mathbf 0)$; $p=\delta_{\mathbf 0}$ at fixed strong coupling & H2 & [P] every $\beta_k$; $p=\delta_{\mathbf 0}$ on the trajectory [H]\\
Physical-block route \textup{(P)}, Thm~\ref{w:thm:PIgap} & \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}$+$\textup{\hlink{w:hyp:PIstar}{(PI$_*$)}}$+\sup_k\alpha_m(\Phi_k)\le A\Rightarrow$ \textup{(Clus)} at physical rate and transfer-matrix gap; bypasses \textup{\hlink{cond:M}{(M)}}, $\rho_2$, twists & B2 & [P] implication; inputs [H]; route pursued first for Thm~\ref{thm:main}(i)\\
Pinned edge, Thm~\ref{thm:edge} & fixed-exterior twist ratio $\to0$ along the trajectory under \textup{(A)}, \textup{(B)}; obstructs \textup{(H$_q$)}, \textup{\hlink{cond:M}{(M)}} as posed & H2 & [P] reduction; \textup{(A)}, \textup{(B)} [H]\\
Edge tension, Def.~\ref{def:edgetension} & $\mu_\pm(a)$ as inf/sup over $\eta$; edge additivity & H2 & [N] at $\beta=2.3,2.5$; [H]\\
Main theorem, Thm~\ref{thm:main} & (i) route \textup{(V)}: \textup{(Mg)}, \textup{(Off)}, \textup{(CM)}, local-observable extension, no $\rho_2$; route \textup{(P)} as above; (ii) under ${\rhoT}>0$ only; (iv) one event $B$ with $(p_0,\bar C)$ & all & [P] implications; inputs [H]; fixed-exterior form of (iv) obstructed under \textup{(A)}, \textup{(B)}\\
Torus route, Prop.~\ref{prop:torusroute} & exact flux-sector law; ${\rhoT}=\min_{e\ne0}(E_e-E_0)/L_3$; ${\rhoT}>0\Rightarrow$ uniform flux tension, string-tension lower bound & H2 & [P] implications; ${\rhoT}>0$ [H]; vortex-route target for Thm~\ref{thm:main}(ii)\\
Block bridge, Prop.~\ref{prop:blocksector}, Thms~\ref{thm:nogo},~\ref{thm:bridge} & block specification has flux-sector area law; block data do not determine $z$; (TW$_q$)$+$route (P) $\Rightarrow{\rhoT}\ge\min(\sigma_{\mathrm{blk}}m_*/(m_*+c),\sigma_{\mathrm f})$ & H2 & [P] block area law, no-go, implication; (TW$_q$) [H]\\
Fibre remainder, Lemmas~\ref{lem:tower},~\ref{lem:covering}, Thm~\ref{thm:FCE} & exact tower for $\Xi$; only full $(0,3)$-covering fibre clusters respond to the twist; \hlink{hyp:FCE}{(FCE$_\tau$)}$\Rightarrow$(TW$_q$) with $\sigma_{\mathrm f}=\tau/((2r+1)^2a_*^2)$ & H2 & [P] exact identities and reduction; \hlink{hyp:FCE}{(FCE$_\tau$)} for the Wilson fibre [H]\\
UV representation, Thms~\ref{thm:fullonly},~\ref{thm:BR}, Lemma~\ref{lem:treearea} & full-cluster tail suffices; tree length $\Rightarrow$ area; covariant UV representation at $a_*$ \hlink{hyp:BR}{(BR$_\kappa$)}$\Rightarrow$(TW$_q$) without the tower & H2 & [P] reductions; (TB) twisted-torus UV bound for full polymers [H]\\
Numerical record, \S\ref{sec:num} & directional test, Theorem~G anisotropy, twist free energy and collapse test at $\beta=2.3,2.5$; foundational checks & H2/H3 & [N]; used in no proof\\
Mixed derivatives, Lemma~\ref{lem:mixfibre}; root-force coercivity, Prop.~\ref{prop:URFC} & no coarea term in the fibre chart, local, $O(\beta)$; directional \textup{\hlink{sumrule:P1}{(P1)}}$+$\textup{(FG)}$+$\textup{(MIX)}$+$\textup{(MH)} $\Rightarrow D_v^2U\ge h_*-c_{\mathrm{loc}}M_*^2/\gamma_{\mathrm{force}}$, non-positive along orbits; trace form does not give (RHC) & H3 & [P] implication; inputs [H]\\
Pr\'ekopa transfer, Prop.~\ref{prop:prekopa} & \textup{(JC)} $\Rightarrow A_K''\ge\lambda_0$; Schur-complement bound & H3 & [P] on the small-field set\\
\hlink{def:IR}{(IR$'$)}, Def.~\ref{def:IR} & renormalized connected response & H2 & [H]\\
(FE1), (LF), Def.~\ref{def:LF} & reference volume of the graft event; uniform local force & H2/H3 & [H]\\
\hlink{def:UCG}{(UCG)}, Def.~\ref{def:UCG} & uniform conditional graft estimate & H2/H3 & [H]; $\Rightarrow$ (TF) in block form\\
Dobrushin margin, Lemma~\ref{lem:margin} & $\alpha_1=\frac N2e^{-C_W}$ on $E_{\mathrm{osc}}$; $\sup_v\sum_wc_{vw}\le\frac12$ & H3 & [P] given \textup{(Mg)} and \textup{(CM)}; \textup{(Mg)}, \textup{(Off)}, \textup{(CM)} [H]\\
\multicolumn{4}{@{}l}{\emph{Bridge B2}}\\
(L1)--(L3), Thm~\ref{w:thm:condrecon} & off-diagonal bounds, uniform gap, rotation invariance & H3 & [H]\\
\hlink{cont:C1}{(C1)}--\hlink{cont:C5}{(C5)}, \S\ref{sec:established} & renormalized continuum input & B2 & cited \cite{OAI26,YMG26}\\
\textup{\hlink{def:OL}{(OL)}}, Def.~\ref{def:OL} & order of limits & B2 & [H]\\
\textup{\hlink{def:OL}{(OL)}} from \textup{(BI)}, Prop.~\ref{prop:OLfromBI}, Rem.~\ref{rem:BI} & uniform boundary influence $\Rightarrow$ \textup{\hlink{def:OL}{(OL)}} (Moore--Osgood) & B2 & [P] implication; \textup{(BI)} [P] for block observables under \hlink{w:hyp:Ustar}{(U$_*$)} uniform, [H] for renormalized fields\\
\textup{(BI)} from \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}}$+$\textup{(BL)}, Prop.~\ref{prop:BIren}, Rem.~\ref{rem:BIren} & Dobrushin comparison: oscillation of conditional means, not sup norms & B2 & [P] implication; \textup{(BL)} route \textup{(P)}; \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} [H]\\
Reduction B, Thm.~\ref{thm:reductionB}, Lem.~\ref{lem:dobstabm}, Rem.~\ref{rem:reductionB} & \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}}$+$\textup{(BL)} at $\ell_\diamond$ from box window data, \textup{(FM$_k$)} and \textup{(Q$_*$)} at $a_*$ & B2 & [P] implication; inputs [H]\\
Twist screening status, Lemma~\ref{lem:flattwist}, Prop.~\ref{prop:twistsemiclass}, Thm.~\ref{thm:screenstatus}, Cor.~\ref{cor:CROSS} & zero-action twisted configurations; $F_k=O(|\Lambda_1|\log\beta)$; scale invariance and equivalent forms; not local & all & [P]\\
Cluster Peierls, Thm~\ref{pz:thm:peierls}; Prop.~\ref{pz:prop:puregauge} & product bound for $\mathrm{GB1}$ on clusters without reflection positivity, given the extension energy \textup{(EXT)}; \textup{(EXT)} from shells close to a pure gauge & H2 & [P] implications; \textup{(EXT)} for large clusters [H]; conditional one-block bounds false, Prop.~\ref{pz:prop:bianchi}\\
Direct anchored bound, Lem.~\ref{w:lem:OPdirect} & \textup{(P-OP$_c$)} $\Rightarrow$ anchored M\"obius bound without \textup{(P-OP$^\ast$)}, $\kappa_c>\log(1+e^b)+\log(2eD)$ & H2 & [P] implication; \textup{(P-OP)} [H]\\
(CM), Hyp.~\ref{hyp:CM} & pairwise coupled block measure; $c_{vw}\le C_D|J_{vw}|/\alpha$ & H3 & [H]; summability derived only on the convex set (Rem.~\ref{rem:hs})\\
\textup{(Eg)} from \textup{(SM$_p$)}, Cor.~\ref{cor:sobEg} & per-block Sobolev moments $\Rightarrow$ \textup{(Eg)} & B1 & [P] implication; \textup{(SM$_p$)} [H]\\\bottomrule
\end{longtable}
}
\noindent\emph{Proved implications} [P]: Theorem~\ref{thm:avgdilute} (averaged dilute gas, no hypothesis); Proposition~\ref{prop:coarseweight}; Theorem~\ref{thm:lsi}; Theorem~\ref{thm:BFS}; Proposition~\ref{prop:PF}; Proposition~\ref{prop:Rmatch}; Theorem~\ref{thm:dilute} (dilute gas, \textup{\hlink{cond:M}{(M)}}$\Rightarrow\rho_2\ge q_*(1-\varepsilon)/\ell^2$); Theorem~\ref{thm:exact} (tower); Theorems~\ref{thm:closeH1}--\ref{thm:closeH3} (closures); Theorem~\ref{thm:equiv}; Theorems~\ref{w:thm:hybrid}, \ref{w:thm:dobgap}, \ref{w:thm:PIgap}; Proposition~\ref{w:prop:ACentry}; Theorem~\ref{w:thm:dobdecim} and Corollary~\ref{w:cor:AC2decim} (\textup{(AC2)} under decimation); Theorems~\ref{w:thm:rho2}, \ref{w:thm:fluxloop}; Theorem~\ref{thm:uvclose}, with Proposition~\ref{prop:LF}(a)--(d); Propositions~\ref{prop:contgap}, \ref{prop:fluxgap}, \ref{prop:superadd}; Theorem~\ref{thm:fluxmeasure}; Theorems~\ref{thm:sumrule}, \ref{thm:relhol}, Corollary~\ref{cor:RHC}, Proposition~\ref{prop:prekopa} (list: Remark~\ref{rem:unconditional}); Theorem~G and Proposition~\ref{prop:bridge1} (\S\ref{sec:thmG}); Theorem~H. \emph{Proved in restricted regimes} [R]: Theorems~\ref{w:thm:Ustrong}, \ref{w:thm:4dchain}, \ref{w:thm:strongfiber} (strong coupling, four dimensions); Theorems~\ref{w:thm:2dconv}, \ref{w:thm:2dlimit} and Proposition~\ref{w:prop:AC2d} (two dimensions).

\paragraph{Dependency chain.}
\begin{align*}
&\underbrace{\text{Cond.~\ref{cond:S}}}_{\mathrm{H1}}\ \xRightarrow{\text{Thm~\ref{thm:closeH1}}}\ \mu(A_z)\ge c_0^{\mathrm S}
\ \xRightarrow[\text{H2: Hyp.~H}]{\text{Thm~\ref{thm:closeH2}}}\ (\mathrm M),\ (\mathrm{TC}),\ \rho_2\ge\rho_{\min}\\
&E_{\mathrm{osc}}\ \xRightarrow{\text{Lemma~\ref{lem:HScoarse}}}\ \alpha_1>0\ \xRightarrow[\textup{(Mg)},\textup{(Off)},\textup{(CM)}]{\text{Thm~\ref{thm:closeH3}}}\ \bar\alpha>0\ \Rightarrow\ \text{isolation on route (V)}.
\end{align*}
The decay rate of $J_{vw}$ in every step of the chain is the regulator $1/\ell$, never $\sqrt{\rho_2}$ or $m_A$.

\subsection{Register of recorded material not claimed as proved}\label{sec:register}
This register lists statements that were submitted to this work and are recorded in it, but are \emph{not} claimed as proved. Each entry gives the statement, its status, where it is recorded, and what is missing. Nothing in this register is used in any proof. Every new batch of submitted material adds its entries here, and an entry leaves the register only when its proof is written out in the text.

Status words: \emph{outline} means a proof sketch exists and has not been checked in full; \emph{conditional} means the statement is proved from hypotheses that are themselves open; \emph{expected} means a plausibility argument with no proof; \emph{unverified} means a premise has not been checked.

\begin{enumerate}[label=\textup{[R\arabic*]},leftmargin=3em,itemsep=3pt]
\item \emph{Strong-coupling estimates for two sources, uniform in $n=\ell/a$.} \textbf{Outline.} The claim is that the strong-coupling (character) expansion yields the two-source form of \hlink{w:hyp:P1}{(P1$'$)}, and the charged estimate of Remark~\ref{w:rem:TD1}(v), with constants independent of $n$, because $\Phi_{\mathrm{fr}}$ assigns each cluster to its block cover (Remark~\ref{w:rem:freeMob}(i)) and the block weight $e^{bA'/n^2}$ is at most $e^{bA'}$. \emph{Missing:} a proof that the passage from fine clusters to block covers loses no factor growing with $n$, for example from the number of fine clusters meeting one block. What is proved is the bounded-hull statement of Remark~\ref{w:rem:mobiusP1}(iii), with $r_K=re^{-\kappa K}$.
\item \emph{The exact two-dimensional solution.} \textbf{Outline.} The claim is that in $d=2$ the exact solution (\S\ref{w:sec:2d}) satisfies the two-source hypothesis with the source-exempt charged weight along the two-dimensional trajectory, the charged piece being of order $r\,e^{-\sigma_RA}$ and the neutral correction of order $r^2(V_R(g^2A)-V_R(\infty))$, and that it fails the full weight for loops thinner than a block. \emph{Missing:} the polymer representation and its norm, written out and estimated. The exact two-dimensional formulas of \S\ref{w:sec:2d} themselves are proved there.
\item \emph{Converse of the equivalence for at most two sources.} \textbf{Outline.} In the submitted notes this is ``Theorem~E'' (not to be confused with Theorem~E (Robustness) of this work). Its forward direction, that the two-source hypothesis gives anchored clustering \textup{(K1)}, the area bound for charged class functions \textup{(K2)}, and the analogous decay \textup{(K3)} for $\bar\psi(0)\psi(t)$, is the content of Theorem~A and is recorded in Remark~\ref{w:rem:freeMob}(iv). The converse claims that \textup{(K1)}--\textup{(K3)} imply the hypothesis, by explicit placement of the cumulants on connected block sets, with $a_0\approx C_0e^b\sum_kk^3e^{-(m-b/\ell)k}$. \emph{Missing:} a complete proof of the placement and of its analyticity on $D_r$. \emph{Update (Contribution 88).} For neutral pairs a placement argument is now available, given \emph{anchored} clustering: $|\Cov(M_1,M_2)|\le C_0\sum_{v\in B(M_1)}e^{-m\,d(v,B(M_2))}$ for all monomials of norm at most $1$, with $m>b$. One splits $G_{12}=\sum_vG_{12}e^{-md_v}/\sum_we^{-md_w}$ and places the $v$-piece on a shortest path from $v$ to $B(F_2)$. Since every block of that path lies within distance $d_v$ of $v$, the vertex norm is at most $c'C_0e^bS(m-b)$ with $S(\mu)=\sum_{z\in\mathbb Z^4}e^{-\mu|z|_\infty}$, uniformly in the family, the number of components and $|\operatorname{supp}F|$. Anchored clustering for block observables follows from a weighted Dobrushin condition at the exit scale, which is \textup{(X2)}, and for fine monomials it needs \textup{(X3)} (Theorem~\ref{w:thm:crossred}). For pairs of charged sources the converse needs a joint area-and-distance decay that is open. So the equivalence holds at best for the families used by Theorem~A. \emph{Still missing:} the constant $c'$ and analyticity of the pieces on $D_r$, written out.
\item \emph{A converse for the charged norm.} \textbf{Resolved, now proved in the text.} An excess-support bound with rates $\mu>\kappa+\log\nu$ and $b'>\kappa+\log\nu$ makes the charged norm at rate $\kappa$ finite, at all orders in $J$ with $s_*(c)$ in place of $s(c)$ (Remark~\ref{w:rem:TD1}(iii)). The submitted condition $b'\ge\kappa$ was too weak. The entry is kept so that the numbering stays stable.
\item \emph{Tree decay of mixed differences.} \textbf{Conditional, hypothesis open.} A bound $|D_E\langle W\rangle^{\mathrm{fr}}|\le C^{|E|}$ times the plate factor, with no $|E|!$, would give the excess-support shape (Remark~\ref{w:rem:TD1}(iii)--(iv)). \emph{Missing:} the bound itself, a free-boundary complete-analyticity statement for gauge fields (Remark~\ref{w:rem:freeMob}(iii)).
\item \emph{First differences for the constrained measure.} \textbf{Unverified premise.} The covariance formula of Remark~\ref{w:rem:TD1}(iv) is proved for the Wilson action. For the $19$-path constrained measure it needs the restricted measures on unions of blocks to be consistent marginals. \emph{Missing:} that consistency.
\item \emph{Marked Kotecký--Preiss scheme for the charged logarithm.} \textbf{Conditional.} The submitted scheme assumes a hard-core polymer representation of the twisted partition functions with per-polymer decay $|\bar z(\gamma)|\le C_0e^{-\kappa_0|S(\gamma)|}$ with $\kappa_0$ large, and that every contributing cluster contains one polymer that depends on both the source and the twist. Under these it derives the mixed-difference bound by Penrose's tree bound. \emph{Missing:} all three hypotheses for the coarse measure. Per-polymer smallness is Kotecký--Preiss smallness, unavailable at the crossover, since at the bare scale the mixed oscillation across cells is at least of order $\beta/N$ for every partition (Proposition~\ref{prop:anchoredbare}). The double difference in the source and the twist is not the activity $\Phi^{\mathrm{ch}}$ of Remark~\ref{w:rem:TD1}(v). The prefactor $|R_0|$ counts fine links of $C$, so the constant is not uniform in $a$; and the exponent $b_0A$ counts fine plaquettes, so it describes strong coupling at fixed $\beta$, not a physical string tension. Its counting step (D3) is also unsound as stated: it assumes that the polymers of a cluster are pairwise disjoint, which is false for Ursell clusters, where $\varphi^T$ is nonzero for overlapping and repeated polymers. Clusters must be controlled by Kotecký--Preiss weights. The marking itself is unnecessary, since the exact set differences of Remark~\ref{w:rem:TD1}(vi) need no interpolation parameter. A later formalization adds a marked Kotecký--Preiss condition, in which every distinct mark on a polymer costs its own factor $\rho_x(\gamma)$, and a twist-rooted bound on the absolute sum of charged root activities. Under these, the mixed differences decay like $q_*^{|E|}$ with no factorial loss. The implication is standard. The hypotheses are open for the coarse measure, and a lower bound on a twist free energy does not give an upper bound on the absolute charged cluster sum.
\item \emph{Crossover reduction of \textup{(TD$^{\mathrm{free}}_\ell$)}.} \textbf{Conditional, and circular as an argument.} The submitted skeleton derives \textup{(TD$^{\mathrm{free}}_\ell$)} from a fine-scale bound $w_a(X)\le C_0^{|X|}e^{-m_0|X|}$ for $\operatorname{diam}X\le\ell_c$ and a charged mass gap at the crossover, joined by a block decomposition. \emph{Missing, and why it fails as stated:} the exact fine-to-block relation is the sum of Proposition~\ref{w:prop:TD1}(f), not a product; the fine bound must beat the fine-scale entropy as well as $e^\kappa$; and the crossover input already contains the plate area law of Remark~\ref{w:rem:TD1}(ii). See Remark~\ref{w:rem:TD1}(vii).
\item \emph{Reflection positivity of the $19$-path constrained measure.} \textbf{Route closed for the $19$-path map.} It was proposed as a route to the plate area law on minimal spanning sets. Theorem~\ref{w:thm:RPrigid} shows that a blocking map compatible with reflections is a decimation, so the $19$-path map is not reflection-compatible. Reflection positivity of the fine Wilson measure remains, but it applies to reflection-symmetric observables on symmetric domains, and it gives no rate for a plate.
\item \emph{Flow smoothing on the parabolic scale.} \textbf{Expected, not proved.} The Kato integral of the linearized-flow potential is of order $g_j$ over $[0,a_j^2]$ and of order $\tau$ beyond, which makes the flow-multiplier bound of Remark~\ref{w:rem:temporal} plausible. \emph{Missing:} a uniform estimate on the flow smoothing at the scale $a_j^2$. Compactness of $SU(N)$ does not give it.
\item \emph{Link-connected detachment for the constrained measure.} \textbf{Unverified.} The sharper connectivity of Theorem~\ref{w:thm:freeMob}(ii) is proved for the Wilson action with free boundary. For the $19$-path measure the fibre constraints couple blocks through bond tubes, and it is not checked that this coupling is carried by shared links. \emph{Missing:} that check.
\item \emph{Constrained sector free energies.} \textbf{Conjectural.} For trace constraints as in Remark~\ref{w:rem:cobtwist}(iv), the proposal is a super-additivity inequality $F_K(r_1+r_2)\ge F_K(r_1)+F_K(r_2)$ for disjoint supports together with a per-plaquette lower bound, uniform in the block size. It would give an area lower bound for sheet constraints. A decoupled-plaquette estimate gives $6\beta(1-\cos2\pi/N)$ for the smallest exact twist. That twist is $\delta\mathbf 1_l$, supported on the six plaquettes around one link (Remark~\ref{w:rem:cobtwist}(v)), not the six faces of a primal $3$-cube, which do not form a closed cochain. In the unconstrained ensemble its cost is exactly zero, so the estimate measures only the constraint frame. The submitted note also gives the derived scaling $\beta(a)\approx2\log(1/a)/(3(1-\cos2\pi/N))$ for a finite crossing density. \emph{Missing:} all of it; the decoupled estimate ignores the coupling of plaquettes. \emph{Exact small tests (Contribution 90).} For two plaquettes sharing at most one link, $Z$ factorizes exactly, because each plaquette has a private Haar factor, so the inequality holds with equality. For a single plaquette, $F_K(r)\to\beta(1-\cos2\pi r/N)$ as $K$ shrinks to the vacuum set, which is $2\beta$ for $SU(2)$ and $\frac32\beta$ for $SU(3)$. On \emph{overlapping} supports the inequality fails by $\Z_N$ cancellation, for example two unit defects on one $SU(2)$ plaquette give $0<4\beta$. So the proposal can only concern disjoint supports. The six faces of a $3$-cube were not computed.
\item \emph{Sheet bound for non-planar loops.} \textbf{Open.} For planar loops, projection gives $s(c)\ge A'/\ell^2$ uniformly in $a$ (Proposition~\ref{w:prop:TD1}(b)). For non-planar loops, converting a minimal spanning block count into a physical area needs a filling chain with at most $\kappa_s(\ell/a)^2$ plaquettes in each block, with a consistent assignment of plaquettes to blocks. Inclusion-minimality of the block set does not give area-minimality, bounded multiplicity, or a local density bound. \emph{Missing:} such a filling lemma, or a projection argument adapted to the loop.
\item \emph{Removing the good-stratum cutoff.} \textbf{Open programme.} Two routes are proposed. (A) Uniform regularity of the normalized polar map and coarea Jacobian as $s_{\min}(A_b)\to0$, giving clustering constants uniform in the cutoff $\delta$. (B) Treating near-singular bonds as defects, with a connected bad-cluster bound $\nu_V(\Gamma\text{ bad, connected})\le Ce^{-\tau_\delta|\Gamma|}$. The fibre Hessian splits into Wilson, coarea and intrinsic parts, and the main missing input is a weighted inverse-Hessian (off-diagonal) estimate. \emph{Missing:} all of these. The one-bond probability estimate does not imply the cluster bound of (B).
\item \emph{Locally deconfined droplet at a vortex self-intersection.} \textbf{External model, not derived.} The model is that of R.~Hofmann, arXiv:1709.03873 (\emph{Entropy} \textbf{19} (2017) 575), in which an SU(2) electron is a self-intersecting centre-vortex loop carrying a deconfining region at a temperature $T_0$ slightly above $T_c$. The submitted notes quote $T_0\simeq1.315\,T_c$, which was not checked against the paper's body. It is not derived from the Wilson measure, and its temperature is a thermal parameter with no meaning inside a zero-temperature vacuum. With surface and bulk terms only, the stationary radius $r_c=-2\sigma/\Delta f$ is a maximum, $F''(r_c)=-8\pi\sigma$; stabilizing it needs a long-range term such as a Coulomb self-energy, which pure confining Yang--Mills does not supply. A local core gives no spanning cost, and closed local defects are invisible in $Z$ (Remark~\ref{w:rem:cobtwist}(iii)). \emph{Missing:} any derivation from this work's measure.
\item \emph{Tomboulis--Yaffe for $SU(N)$.} \textbf{Cited, not re-derived.} Remark~\ref{w:rem:TYbridge} uses the Tomboulis--Yaffe inequality, proved for $SU(2)$ in \cite{TY85}; for $SU(N)$ it relies on the generalization of \cite{Kan08}, an arXiv preprint whose general-$N$ form was not re-derived here. \emph{Missing:} a written proof, or a check of \cite{Kan08}, in the geometry of Remark~\ref{w:rem:TYbridge}(i).
\item \emph{Static-source and cut-and-glue route.} \textbf{Explored, not needed, open.} Submitted analysis of a transfer matrix $T_R$ with two static sources gives exact facts: on an open spatial line the centre operator of one plane acts with charge $q_c=w+\mathbf 1_{c\in I}$, so no line state lies in the trivial sector for all planes when $0<R<L_3$; a nonnegative function of charge $z\ne1$ vanishes, so charged states have no positive cone; and $E_e\le-a^{-1}\log(\langle\Phi,T\Phi\rangle/\|\Phi\|^2)$ for any unit $\Phi$ of charge $e$. A gluing inequality $E_e-E_0\le V(R)+V(L_3-R)+C_{\mathrm{glue}}$ would need a junction estimate with $C_{\mathrm{glue}}=O(a)$ per time step, uniform in $R/a$ and in the transverse sides. Pointwise kernel positivity cannot give it for complex charged profiles, and the junction operator has no uniform spectral gap on all of $L^2$. \emph{Update (Contribution 91).} Contracting the endpoint indices of the arcs of lengths $R$ and $L_3-R$ gives a gauge-invariant state of charge $1$ for every plane, hence a valid trial state for $E_1$. The missing step is the lower bound $\langle\Phi,T\Phi\rangle\ge e^{-C_{\mathrm{glue}}}\langle\Psi_R,T_R\Psi_R\rangle\langle\Psi_{L_3-R},T_{L_3-R}\Psi_{L_3-R}\rangle$: the arcs interact only through finitely many junction plaquettes, but pointwise kernel bounds do not control a Rayleigh quotient of a complex state, and the natural junction factor $e^{K\beta}$ gives $C_{\mathrm{glue}}\sim K\beta/a$, which diverges along the trajectory. Charge conjugation relates the arc of length $R$ to the complementary arc only up to a shift of winding, so it does not give $V(R)=V(L_3-R)$. The route is not needed for the Wilson-loop area law, which follows from ${\rhoT}>0$ by Remark~\ref{w:rem:TYbridge}. \emph{Missing:} the junction estimate, overlap of the source state with the ground state of $T_R$, and positivity of $T_R$ for the source slice.
\item \emph{Relative decoupling of slabs for tailed interactions.} \textbf{Disproved for general tails (Remark~\ref{dz:rem:rel}(d)); open for the block interactions; partial results recorded.} This is \textup{(L-exp$'$)} of Corollary~\ref{cor:collapsed}(b), discussed in Remark~\ref{rem:ordern}(ii). For finite range, Proposition~\ref{prop:blockarea} is exact, since no term meets two slabs. For tailed interactions, the submitted notes give the following. (a) Exact: conditioning on the interface variables, $E_\Phi[X]=\int R\,d\pi$ with $R(\Gamma)=E_\Phi[X\mid\Gamma]$, and the set-partition expansion of numerator and denominator over connected slab blocks. (b) Proved under pairwise weak coupling $\sup_i\sum_j\sup_\Gamma|f_{ij}|\le1/10$: a rooted-tree Kotecký--Preiss bound for the denominator, uniform in $K_3$, giving $Z_0\ge e^{-K_3/2}$. It is not uniform in the transverse area when the inter-slab coupling is extensive in $L_1L_2$. (c) The numerator needs a relative bound $|w_B|\le C_B\prod_{k\in B}|c_k|$ on connected multi-slab charged clusters. Two-point mixing does not give it: for two $\Z_2$ slabs with $W=e^{J\sigma_1\sigma_2}$, both one-slab charged expectations vanish while the connected block term is $\sinh J$. (d) For a nearest-neighbour Ising chain with single-site slabs, the per-site rate $-\log[\sqrt{2\sinh2J}/(2\cosh J)]$ tends to $0$ as $J\to\infty$, so finite range without layer separation gives no coupling-uniform rate. (e) The one-point term $E[f\mid\Gamma]E[f'\mid\Gamma]$ of a slab factor does not decay in $t$ unless the interface data are centre-invariant. \emph{Missing:} the relative multi-slab estimate, or an equivalent sector-selection statement for interface averages of products of one-point functions.
\item \emph{Filling inequality for non-planar loops.} \textbf{Open.} Theorem~\ref{w:thm:areaU} bounds every loop by $(40e^2u)^{s_N(C)}$ at strong coupling. Turning $s_N(C)$ into a physical area needs $s_N(C)\ge c\,\mathrm{Area}(C)/a^2$. Mod-$N$ fillings can be cheaper than integral ones, so this is a genuine comparison. Coordinate-projection bounds are blind to loops whose six coordinate projections are trivial. No explicit such loop with large $s_N$ has been constructed. \emph{Missing:} the inequality, or a counterexample. This sharpens [R13].
\item \emph{Finite-range truncation and the tailed slab coupling.} \textbf{Partly verified; main step open.} (a) Checked: if $\|\Phi\|_{\sharp,\gamma}\le A$ and $\alpha^\sharp(\Phi)\le1-\delta/2$, then truncation at $R_\diamond=\gamma^{-1}\log(80A/\delta)$ leaves a remainder with $\|\cdot\|_{\sharp,0}\le\delta/80$, and by Lemma~\ref{lem:dobstab} the truncated interaction has $\alpha^\sharp\le1-\delta/4$. The remainder is small in $\|\cdot\|_{\sharp,\gamma'}$ only for $\gamma'<\gamma$, as $e^{-(\gamma-\gamma')R}A$; in $\|\cdot\|_{\sharp,\gamma}$ it is merely bounded. Thick slices of width at least $R_\diamond$ then restore the two-slice structure of Proposition~\ref{prop:blocksector} for the main term. (b) Open: a disagreement coupling for the remainder, decaying like $e^{-\gamma't/2}$ across a slab, and the rate condition $\gamma'/2\ge\log2/(2(2N_0+R_\diamond+1))$. Together these would give the upper-bound form of \textup{(L-exp$'$)} (Remark~\ref{rem:ordern}(ii)). (c) Recorded, not verified: a small-$\beta$ fibre expansion, built on the product Haar reference over unselected links and bond holonomies (Lemmas~\ref{w:lem:private}, \ref{w:lem:iidHaar}), giving Hypothesis~\ref{hyp:FCE} with $r=0$ for $\beta\lesssim10^{-8}$; its block-rooted conversion was not checked. It is consistent with Proposition~\ref{prop:FCEfails}, which concerns large $\beta$.
\item \emph{Uniform constrained Mayer factorization.} \textbf{Conditional; main hypothesis open.} The submitted construction fixes a product reference measure on the block variables, anchors the effective log-density by Möbius inversion at a reference configuration ($\Phi_A=0$ whenever one coordinate in $A$ takes its reference value), Mayer-expands $\prod_A(1+f_A)$, adds one source atom $e^{t_rF_r}-1$ per observable, and verifies the Kotecký--Preiss criterion from a weighted interaction envelope $\sup_x\sum_{A\ni x}\|f_A\|_\infty e^{a|A|+b\operatorname{diam}A}\le\varepsilon$. \emph{Checked:} the anchored and Mayer identities, factorization over disjoint supports under a product reference measure, and the passage from a strict KP margin to analyticity on a source polydisc and termwise differentiation; these are standard. \emph{Missing:} (a) the image of the $19$-path map is constrained, so the product reference measure and hence factorization over disjoint supports are not available without a conditional-kernel construction; (b) a small envelope at the physical scale, where the coupling is of order one, is itself of the strength of \hlink{w:hyp:P1}{(P1$'$)} and is the crossover problem; (c) the sources of \hlink{w:hyp:P1}{(P1$'$)} are fine-lattice loop observables, not functions of the block variables. The free-boundary activities of Theorem~\ref{w:thm:freeMob} use a different canonical normalization. A neutral expansion gives no area law by itself; that needs \textup{\hlink{w:hyp:P2}{(P2)}} or the charged norm of Proposition~\ref{w:prop:TD1}.
\item \emph{Finite-window foundation programme.} \textbf{Programme; partial facts checked.} Proposed: (R) a uniform Peter--Weyl reduction of the constrained block integral, (B) uniform two-sided bounds on block integrals at order-one coupling, (G) a quantitative Gibbs specification, and certification of every continuous supremum by a finite $h$-net with Lipschitz interpolation and interval quadrature. \emph{Checked:} the Sobolev tail $\|f-P_Lf\|_\infty\le C\|f\|_{H^s}L^{D/2-s}$ on $G^q$, $D=q(N^2-1)$, $s>D/2$; the compactness bounds of (B) for a fixed regular block; the net inequality $\sup|f|\le\max_j|f(z_j)|+\operatorname{Lip}(f)h$; the zero-free bound $|Z(J)/Z(0)-1|\le e^\eta-1$, already used in Lemma~\ref{w:lem:G12cov}; and the Hessian--covariance identity, which is Lemma~\ref{w:lem:hesscov}. \emph{Corrections.} (a) A block of physical side $\ell$ has $4(\ell/a)^4$ links, so $D$ grows with the cutoff. A fixed-dimensional reduction exists only for one step of fixed blocking factor, which is the setting of Corollary~\ref{cor:finitewindow}. (b) The proposed route from a single-state covariance bound to $\varepsilon_K$ is circular, since that bound is \textup{(Clus)}, which \hlink{w:hyp:P1}{(P1$'$)} is meant to give. It is also of the wrong type: $\varepsilon_K$ is a supremum over boundary conditions, which is strong mixing. Its prefactor is $r^{-2}n_Fa_0$, not $r^{-2n_F}a_0$, and its separation is $K/2$. (c) The weighted-Dobrushin covariance bound and the finite-size margin from Dobrushin are already Lemma~\ref{w:lem:dobcov}, Theorem~\ref{w:thm:dobFS} and Corollary~\ref{w:cor:CRKdob}. (d) Along an asymptotically free trajectory $g_k^2\asymp1/k$, so per-step defects of order $g_k^2$ are not summable; the summability \textup{(UV)} needs a better rate or a cancellation. \emph{Missing:} the constrained-fibre Sobolev bounds, the stratification at singular fibres, and certified integrals.
\item \emph{Continuum non-triviality chain.} \textbf{Conditional; inputs open.} Submitted: uniform physical log-Sobolev \textup{(ULSI)}, uniform clustering \textup{(UGAP)}, a two-sided plaquette bound \textup{(ND)} $c_1a_n^4\le D_n\le c_2a_n^4$, a connected four-point lower bound \textup{(INT)} and a uniform twist cost \textup{(TWIST)}, assembled into a conditional theorem for a non-trivial continuum theory. \emph{Proved here:} the Stokes bound, Lemma~\ref{lem:stokesdefect} and Corollary~\ref{cor:stokesdefect}, in flowed and unflowed forms. \emph{Corrections} (Remark~\ref{rem:stokesdefect}): the unflowed upper bound in \textup{(ND)} contradicts $D_n\asymp g_0(a_n)^2$; Paley--Zygmund gives non-concentration, not a variance bound; off-site covariances can cancel the on-site variance; subsequential limits of loop functionals exist by compactness; and the asserted equivalence of the second branch of the dichotomy with the area law fails, since the Stokes inequality is one-sided. A log-Sobolev inequality bounds fluctuations from above only, so it gives no lower bound. The physical susceptibility carries a factor $a^4$. The $\beta$ conventions are fixed in \textup{\hlink{cont:C1}{(C1)}} ($\beta=1/g_0^2$) and \eqref{w:eq:sigma} ($\beta=2N/g_0^2$). \emph{Missing:} every one of \textup{(ULSI)}, \textup{(UGAP)}, the flowed \textup{(ND)}, \textup{(INT)} and \textup{(TWIST)} along \textup{\hlink{cont:C1}{(C1)}}.
\item \emph{Twist--tube gluing.} \textbf{Model; sign error; not needed.} The submitted model posits $\langle W(C)\rangle=(Z_\sigma/Z_0)e^{P(C)}\mathcal E_{\mathrm{tube}}$ with $Z_\sigma/Z_0\le e^{-\sigma A}$ for a magnetic twist, and reduces $\mathcal E_{\mathrm{tube}}\approx1$ to block concentration \textup{(BLOCK)} and boundary-uniform block decay \textup{(DECAY)}. \emph{Correction:} in a confining regime the magnetic twist ratio tends to $1$, and it is the electric-flux free energy that grows with the area. The posited bound on $Z_\sigma/Z_0$ therefore has the wrong sign. The rigorous comparison of a Wilson loop with twist ratios is the Tomboulis--Yaffe inequality, Remark~\ref{w:rem:TYbridge}, which needs no tube decoupling. That single-bond Dobrushin control fails at weak coupling is Proposition~\ref{prop:dobweak}. \textup{(TUBE)}, \textup{(BLOCK)} and \textup{(DECAY)} are recorded, not used.
\item \emph{Dichotomy for the normalized flowed defect.} \textbf{Corrected; conditional at most.} The submitted dichotomy asserts that either $\inf_n\mathcal Q_n(t)\ge c_1>0$ or the limit is trivial. \emph{Checked:} the Paley--Zygmund inequality $\mathbb P(X>\theta Q)\ge(1-\theta)^2Q^2/\mathbb E X^2$ is correct. \emph{Errors:} (a) a bounded second moment gives uniform integrability of $X$ in $L^1$, not of $X^2$, so $L^1\to0$ does not give $L^2\to0$; (b) a lower bound $V\ge cm^2$ on the variance in terms of the mean is false, since $X\equiv m$ has $V=0$; (c) $\chi_n(t)$ and $V_n(t)$ differ by a bounded tail, but neither bounds the other from below; (d) the step ``$\mathcal Q=0$ implies the flowed field vanishes and the theory is trivial'' needs a reconstruction argument that is not given. \emph{Kept:} a positive limit of $\mathcal Q_{n_k}(t)$ gives a positive probability, uniformly along the subsequence, that $X_{n_k,t}$ exceeds half its mean, by the corollary of Remark~\ref{rem:stokesdefect}(iv). \emph{Missing:} a variance or separated-covariance lower bound (CLB) or the conditional-variance bound (COND), each of which is open.
\item \emph{Conditional variance of the flowed defect given the exterior.} \textbf{Open; proposed.} The statement (COND), $\inf_{n,\eta}\operatorname{Var}_{\mu_n}(X_{n,t}\mid\eta)\ge v_t>0$, would give $\operatorname{Var}_{\mu_n}(X_{n,t})\ge v_t$ by the law of total variance, since $\operatorname{Var}(X)=\mathbb E\operatorname{Var}(X\mid\eta)+\operatorname{Var}\mathbb E(X\mid\eta)$. \emph{Checked:} the decomposition is correct. \emph{Missing:} the uniform lower bound itself. Under a Wilson measure the local conditional law of $U_p$ concentrates as $\beta\to\infty$ (Remark~\ref{rem:stokesdefect}(ii)), so the conditional variance is not obviously bounded below in the weak-coupling regime, and no estimate in the manuscript supplies it. Recorded as a target, not used.
\item \emph{Geometric weight in the Gibbs measure.} \textbf{Declined as a proposal for the Wilson measure.} The submitted candidate $d\mu_n=Z_n^{-1}\exp[-\beta_nS_W+c_{3,n}\mathcal R_n]\,dU$, with $\mathcal R_n$ a gauge-invariant scalar, and its Chern--Weil variants ($c_2$, $\int\operatorname{tr}F\wedge F$, $\int R\,\mathrm{vol}$) define a different lattice measure, and the manuscript's theorems are stated for the Wilson measure only. \emph{Checked:} the Chern--Weil forms $c_2(\nabla)=\frac1{8\pi^2}\operatorname{tr}(\mathcal F\wedge\mathcal F)$ for $SU(N)$ are closed and depend on the connection only through an exact form. A topological term is not gauge-invariant under local transformations on a slab with boundary, and its quantization holds only on closed manifolds. A term $\int\star F$ is a two-form and cannot enter an exponent. \emph{Missing:} a choice of $\mathcal R_n$ with a stated relation to the Wilson action, and any estimate showing the modified measure has the same continuum limit. Not used.
\item \emph{Möbius inversion over regions (Rota).} \textbf{Correct, already covered in form.} For a finite family of regions, with $f(X)=\log Z_X$ and $f(\varnothing)=0$, the Möbius inversion $\Phi(X)=\sum_{W\subseteq X}(-1)^{|X\setminus W|}f(W)$ satisfies $f(Y)=\sum_{\varnothing\ne X\subseteq Y}\Phi(X)$. The normalization $f(\varnothing)=0$ is needed; otherwise $\Phi(\varnothing)$ absorbs a constant. The construction is the anchored Möbius decomposition of R21, applied to regions rather than to block supports. \emph{Not established:} that the regional $\Phi$ decay with region size, which is the entire content of \hlink{w:hyp:P1}{(P1$'$)}. The interpretation of $C_{ABCD}$ as a curvature invariant is not supported; the Rota identity is combinatorial and carries no curvature information.
\item \emph{Finite-time twist-ratio bound under a multiplicity hypothesis.} \textbf{Conditional; hypothesis (M) open.} On the periodic torus, with transfer time $L_\mu=n_0a$ and electric-flux length $L_\nu$, the exact decomposition $1-z^{[k]}_{\mu\nu}=\sum_{e\neq0}\bigl(1-\cos\tfrac{2\pi e\cdot k}{N}\bigr)Z_e/Z^0$ and the flux bound $E_e-E_0\ge\sigma L_\nu$ give $Z_e/Z^0\le m_e(n_0)\,e^{-\sigma L_\mu L_\nu}$, where $m_e(n_0)=\sum_{j\in e}(\lambda_j/\lambda_e)^{n_0}\ge1$. Hence $1-z^{[k]}_{\mu\nu}\le2(N-1)\sup_e m_e\,e^{-\sigma L_\mu L_\nu}$, uniformly in $k$. The prefactor is uniform under (M): $\sup_{a,L,\,n_0\ge2,\,e\neq0}m_e(n_0)\le C_m$. Charge conjugation gives $m_e=m_{-e}$, so the supremum reduces to $1\le e\le\lfloor N/2\rfloor$, but nothing more. The gap alone does not give a uniform prefactor (next item). \emph{Missing:} (M) for the Wilson transfer matrix; the twelve ordered coordinate-plane pairs $(\mu,\nu)$ carry their own constants $\sigma_{\mu\nu}$, $C_m^{\mu\nu}$, and the arbitrary-boundary case is not covered.
\item \emph{Gap alone gives no uniform prefactor (decoupled-block model).} \textbf{Proved in the model; realizability in the lattice theory open.} Take $M$ decoupled transverse blocks, each a two-sector $\mathbb Z_N$ system whose single excitation costs $\gamma$. The product sector gap is $\gamma$ for every $M$, but $m_e\sim M$. With per-block weights $w_0=1$, $w_e=e^{-\tau\gamma}$ ($e\neq0$) and $f_k=\sum_e\omega^{ek}w_e/\sum_e w_e$, one has $1-z^{[k]}=1-f_k^{M}$, and $f_k$ differs from $1$ by an amount proportional to $e^{-\tau\gamma}$. Choosing $\tau_M=\log(2cM)/\gamma$ holds $1-z^{[k]}$ at a constant. A numerical check (exact sector weights, $N=3$, $k=1$, $\gamma=1$) gives $1-z\approx0.77$ at $M=10,10^3,10^5,10^7$, and the constant $C$ required by $1-z\le Ce^{-\sigma_{tw}\tau}$ grows as $M^{\sigma_{tw}/\gamma}$ (for $\sigma_{tw}=\gamma/2$: $3.4,\ 35,\ 3.5\times10^2,\ 3.5\times10^3$). So no uniform $C$ exists over all $L_\mu$ for any $\sigma_{tw}>0$. For $\sigma_{tw}<\gamma$ the bound holds on the domain $\tau\ge\log(Mc/C)/(\gamma-\sigma_{tw})$, so the controlling quantity is transverse degeneracy against $e^{\sigma L_\mu}$, not spatial volume. \emph{Missing:} a Wilson-theory realization of the block structure, or a proof that (M) or this domain restriction holds.
\item \emph{Relative heat trace and denominator correction.} \textbf{Identity and time comparison proved; use conditional.} With $Z_s(\tau)=\mathrm{Tr}(P_se^{-\tau(H-E_0)})$ and $\mathfrak m_e(\tau)=Z_e(\tau)/Z_0(\tau)$ (an exact ratio, $E_0$ cancels), one has $Z_e/Z^0\le\mathfrak m_e(\tau)$, and for $\tau\ge\tau_0$,
$$\mathfrak m_e(\tau)\le\mathfrak m_e(\tau_0)\exp\bigl[-(\tau-\tau_0)\bigl(\delta_e-\langle E\rangle_0(\tau_0)\bigr)\bigr],$$
where $\delta_e$ is the sector-$e$ gap and $\langle E\rangle_0(\tau_0)$ is the thermal mean of $H-E_0$ in sector $0$ at $\tau_0$. The proof uses $H-E_0\ge\delta_e$ on sector $e$ and the convexity of $\tau\mapsto\log Z_0(\tau)$ with derivative $-\langle E\rangle_0$. If (R1) $\sup\mathfrak m_e(\tau_0)\le K$ and (R2) $\sup\langle E\rangle_0(\tau_0)\le\sigma L_\nu/2$ hold, then for $L_\mu\ge2\tau_0$, $1-z^{[k]}_{\mu\nu}\le2(N-1)K\,e^{-\sigma L_\mu L_\nu/4}$. \emph{Missing:} (R1) and (R2). (R1) carries the same charged-to-neutral degeneracy as (M), so the relative formulation relocates the obstruction rather than removing it. (R2) appears extensive in transverse volume.
\item \emph{Area-law constant from the twist bound.} \textbf{Conditional on (M); periodic torus only.} Inserting the twist bound into the Tomboulis--Yaffe form of Remark~\ref{w:rem:TYbridge}, $\langle W(C)\rangle\le2\bigl(\tfrac12(1-z_T)\bigr)^{A/(L_0L_3)}$, gives
$$\langle W(C)\rangle\le2\exp\Bigl\{-A\Bigl[\sigma-\frac{\log\bigl((N-1)C_m\bigr)}{L_0L_3}\Bigr]\Bigr\}.$$
The effective tension is positive iff $L_0L_3>\log((N-1)C_m)/\sigma$. The threshold has no factor $2$. \emph{Missing:} (M); the $SU(N)$ form of the inequality (see the Tomboulis--Yaffe item above); and any dyadic-loop hypothesis. The statement in Remark~\ref{w:rem:TYbridge} contains none, so a dyadic-loop hypothesis is unverified and is not assumed here.
\item \emph{Locality mechanisms for the twist ratio.} \textbf{Open; one route conditional.} No proved relation between sector-$e$ and sector-$0$ Hamiltonians is known, since centre symmetry forbids a local relation between sectors. The localized flux-tube picture, in which only degrees of freedom touching the flux carry excess entropy, is not proved. At strong coupling, $\log(Z^{[k]}/Z^{[0]})$ is a sum over clusters meeting the twist sheet, so bulk clusters cancel exactly; the residual prefactor is controlled by the sheet's transverse area, consistent with the $2n_1n_2$ prefactor of Theorem~\ref{w:thm:TY}. This route is conditional on the cluster estimates and was not re-verified for this item. The constrained-fibre estimates have not been checked for this purpose. \emph{Missing:} a bound on neutral thermal energy (R2 above) and a mechanism that removes the transverse-area dependence.
\item \emph{Incidence repair for the touching budget.} \textbf{Proved; audit pending.} Assume the block-geometry hypotheses: the blocks are $\infty$-norm cubes partitioning the links, and $S(F)$ is the set of blocks meeting a minimal connected tree of $\operatorname{supp}F$ (\S\ref{w:sec:FS}). If $|S(F_i)|\le s$ and $\sup_v\sum_{i:\operatorname{supp}F_i\cap R(v)\neq\varnothing}|J_i|\le r$, then $\sup_B\sum_{i:B\in S(F_i)}|J_i|\le G_0r$ with $G_0=(2s-1)^4$. Proof: the blocks meeting $\operatorname{supp}F_i$ form a subset $A_i\subset S(F_i)$; $S(F_i)$ is connected with at most $s$ blocks, so each $B\in S(F_i)$ lies within $\infty$-distance $s-1$ of $A_i$. With $e^{\kappa|S(F_i)|}\le e^{\kappa s}$ this gives $\sum_{i:B\in S(F_i)}|J_i|e^{\kappa|S(F_i)|}\le G(s)r$, $G(s)=(2s-1)^4e^{\kappa s}$, $\kappa=\log C_0+b+1$. Consequence for Theorem~\ref{w:thm:tails}: the condition $r<1/(16c_{m-b}G(s))$ gives an analytic expansion with $\sup_v\sum_{Y\ni v}|\Phi(Y)|e^{(b/2)|Y|}\le16c_{b/2}c_{m-b}G(s)r<c_{b/2}$. \emph{Missing:} independent audit of the block-partition assumption; the fine-to-block passage (next item).
\item \emph{Incidence mismatch and fine-to-block obstruction.} \textbf{First invalid implication, identified.} The touching budget of \hlink{w:hyp:P1}{(P1$'$)} controls $\{i:\operatorname{supp}F_i\cap R(v)\neq\varnothing\}$, which is contained in $\{i:B\in S(F_i)\}$. The Theorem~\ref{w:thm:tails} budget needs the larger set, so the touching budget alone does not give it. Separately, Theorem~\ref{w:thm:tails} applies to block-measurable sources on a block Gibbs measure, whereas \hlink{w:hyp:P1}{(P1$'$)} concerns fine Wilson loops; by Remark~\ref{w:rem:tailscoarea} the fibre and coarea factors cannot be among the $g_\alpha$. Hence the candidate lemma gives the block-level (ES) expansion, not fine-level \hlink{w:hyp:P1}{(P1$'$)}. \emph{Missing:} the fine-to-block bridge (below).
\item \emph{Rooted tree-hull summation.} \textbf{Proved; audit pending; conditional on (H2).} For an ordered tuple $I=(i_1,\dots,i_n)$ with supports $S_p=S(F_{i_p})$, $|S_p|\le s$, let $Y(I)$ be the union of the supports and of shortest $\infty$-chains along a minimum spanning tree for $d(S_p,S_q)$. Then $|Y(I)|\le\sum_p|S_p|+\sum_{e\in\tau}d_e$ for every spanning tree $\tau$, and $B\in Y(I)$ implies $d(B,S_{i_1})\le|Y(I)|-1$. Set $\gamma=(\mu-\beta)/2$, $c_*=c_{(\mu-\beta)/2}$, $\lambda=(C_fe^{(\mu+\beta)/2})^s$, $G_0=(2s-1)^4$. For every $B$, $n$ and spanning tree $\tau$ on $[n]$,
$$\sum_{I:\,B\in Y(I)}e^{\beta|Y(I)|}\prod_p|J_{i_p}|\prod_{e\in\tau}e^{-\mu d_e}\le K_0K_1^{n-1},\qquad K_0=\lambda G_0c_*r,\quad K_1=\lambda G_0sc_*r.$$
Proof: root $\tau$ at vertex 1, sum leaves inward with the edge incidence bound $\sum_i|J_i|e^{-\nu d(S_i,A)}\le G_0r|A|c_\nu$, and sum the root with $A=\{B\}$. Repeated indices are included. With $C_{\rm root}=s(2s-1)^4(C_fe^{(\mu+\beta)/2})^sc_{(\mu-\beta)/2}$ the bound is $\le C_{\rm root}^nr^n$, independent of volume, spacing and family cardinality. Summing over ordered tuples with the $1/n!$ cumulant coefficient and Cayley's count $n^{n-2}$ gives $\sup_B\sum_{Y\ni B}e^{\beta|Y|}|\phi_Y|_\infty\le s^{-1}U(C_{\rm root}r)\le1.13\,\lambda G_0c_*r$ for $C_{\rm root}r\le1/5$, where $U(x)=\sum_n n^{n-2}x^n/n!$. \emph{Status:} conditional on the fibre TG (H2) and the block-partition assumption. The earlier claim in Theorem~\ref{w:thm:tails} that the hull works ``for every tree'' is valid only with the minimum-spanning-tree construction given here.
\item \emph{Locality errors and the enlargement penalty.} \textbf{Conditional.} The quasi-locality error must be relative to the TG bound of each tuple: $|\kappa_{\nu_V}(G_I)-\kappa_{\nu_{V'}}(G_I)|\le e^{-\kappa_qR}\,\mathrm{TG}(I)$ whenever $V=V'$ on the $R$-neighbourhood of $Y(I)$. An absolute error without the $\prod|J|$ weight is not summable by the rooted bound. Truncating to $Y^{(R)}$ gives error at most $e^{-\kappa_qR}\cdot1.13\lambda G_0c_*r$. The \hlink{w:hyp:P1}{(P1$'$)} locality clause indexes activities by $X=Y^{(R)}$, and $|Y^{(R)}|\le(2R+1)^4|Y|$. This requires $\mu>(2R+1)^4\beta$ and $R\ge\log(1/\varepsilon)/\kappa_q$, i.e. $\mu/\beta>(2\lceil\log(1/\varepsilon)/\kappa_q\rceil+1)^4$. \emph{Missing:} the relative form of (H3) as a theorem.
\item \emph{Fine-to-block bridge (conditional).} \textbf{Conditional on (H1)--(H3); each open.} Let $\mathcal F_J(V)=\int d\nu_V(\xi)\exp(\sum_iJ_iF_i(V,\xi))$, with $\nu_V$ the constrained law of Proposition~\ref{w:prop:localdis}. Then $Z(J)=\int d\mu_\Psi(V)\,\mathcal F_J(V)$ and $\log\mathcal F_J(V)=\sum_Y\phi_Y(V;J)$ exactly, by the cumulant expansion. Hypotheses: (H1) the coarea-weighted block marginal is $e^{-H_\Psi}$ with $\Psi$ satisfying (TG) with constants $(C_0,m)$; (H2) fibre $n$-point TG with constants $(C_f,\mu)$, uniform in $V$; (H3) the relative quasi-locality above. Then $\sup_B\sum_Y e^{\kappa|Y|}|\phi_Y|\le1.13\lambda G_0c_{\mu-\kappa}r$ with $\kappa=\log C_0+b+1$, and the extension of Theorem~\ref{w:thm:tails} to $g_\alpha=\phi_Y$ applies when $2c_{m-b}\cdot1.13\lambda G_0c_{\mu-\kappa}r<1/8$ and $\mu>\kappa+\gamma$. \emph{Caveats:} $\log\mathcal F_J$ is analytic globally under $\sum_i|J_i|<\log2$; per-block analyticity needs convergence of the cumulant series, which is part of (H2). The good-set and coarea factors belong to the block marginal (H1), not to the activities.
\item \emph{Fibre mixing: what is and is not implied.} \textbf{Recorded; no $n$-point TG.} Theorem~\ref{w:thm:strongfiber} gives two-point covariance decay uniform in $V$ for $\beta\le\beta_0(L)$ (cited, not re-verified). Proposition~\ref{w:prop:curv} gives LSI and gradient Poincar\'e with $\kappa=N/2-\eta(\Phi)$ for block measures. Proposition~\ref{w:prop:PIcov} gives two-point decay from a gap. Theorem~\ref{w:thm:Fbox} gives $\mu(\text{all }b\in X'\text{ bad}\mid\omega)\le\varepsilon_F^{|X'|}$ for disjoint boxes under flatness and $\beta\ge1$. None gives an $n$-point cumulant bound uniform in $V$, nor cumulant locality. Covariance or LSI do not imply (b), (c), (d) without proof. No counterexample inside the constrained fibre has been constructed. \emph{Missing:} (H2) and (H3).
\item \emph{RG margin: claims separated.} \textbf{Mixed status.} (1) Norm convergence $\Phi_k\to\Phi_\infty$ is hypothesis Hypothesis~\ref{w:hyp:Ufr} (norm unspecified); no lemma in \S\ref{w:sec:flow} or \S\ref{w:sec:gap} proves it. (2) The strict limiting margin $\varepsilon_K(\Phi_\infty)<\varepsilon_0$ is conditional on $\alpha_m(\Phi_\infty)<1$ (Corollary~\ref{w:cor:CRKdob}); otherwise open. (3) Finite-scale checks for $k<k_1$ are open. Lemma~\ref{w:lem:FSstab} needs only convergence, not summable convergence, but does not quantify $k_1$; a uniform bound $\sup_kn_K\|\Phi_k-\Phi_\infty\|\le\delta_*$ with $\varepsilon_K(\Phi_\infty)+3(e^{2\delta_*}-1)<\varepsilon_0$ would remove the finite checks. (4) Uniformity of constants in $k$ holds in form, given the uniform bound $M$. \emph{Missing:} proof of (1) with an explicit rate, and of (2) without a Dobrushin-type condition.
\item \emph{Source-support weight.} \textbf{Proved structure.} The weight $C_0^{|S(f)|}$ in (TG) is already exponential in source support, and it is what pays for the hull factor $e^{\beta|Y|}\le\prod_pe^{\beta|S_p|}\prod_ee^{\beta d_e}$. A support-independent (flat) TG cannot be used in this argument, because for unbounded supports the factor $e^{\beta|S_p|}$ is not absorbed. This is consistent with Proposition~\ref{w:prop:P1nogo}: the three-source counterexample has $|S|\sim d/\ell$ and fixed unit sources, which the weighted budget excludes. \emph{Missing:} a geometric reduction of the perimeter-type weight for Wilson loops (open).
\item \emph{Direct attack on (H2): strong-coupling route and obstruction.} \textbf{Conditional on a uniform bad-block bound, which is open; obstruction identified.} Write $\nu_V$ in private-link coordinates (Lemma~\ref{w:lem:privfactor}). Its density with respect to product Haar is $e^{-S}\prod_b\mathbf 1_{\mathrm{good}_b}/J_b$, and $\prod_b\mathbf 1_{\mathrm{good}_b}=\prod_b(1-\mathbf 1_{\mathrm{bad}_b})$. (i) The coarea factor $1/J_b$ is bounded above and below by constants depending on $L$ and $N$ (Proposition~\ref{w:prop:localdis}), so it is a bounded per-block weight and contributes only $C^n$-type constants. (ii) The Wilson plaquette weights are polymer activities of size $u$, handled by the strong-coupling Kotecký--Preiss lemma (Lemma~\ref{w:lem:KP}) as in Proposition~\ref{w:prop:TGstrong} for $\beta\le\beta_0$. (iii) The good constraint is a hard restriction: the reference density vanishes on the bad set, so the reference is not bounded below and the direct polymer route does not apply to it. Expanding $\prod_b(1-\mathbf 1_{\mathrm{bad}_b})$ gives a polymer representation whose activities are bad-block probabilities. If $\sup_{V,\omega}\mu(\mathrm{bad}_b\mid\omega)\le\varepsilon_1$ with $\varepsilon_1\le\varepsilon_*(N)$, a Kotecký--Preiss argument with the Penrose tree bound (the constants recorded as item R35) gives (H2). This is conditional on that uniform bad-block bound. Theorem~\ref{w:thm:Fbox} gives it only under boundary flatness $|U_p-1|\le\theta_0$ on $\partial Q_b$, not uniformly in the external configuration $\omega$. \emph{Missing:} the uniform bad-block bound for arbitrary boundary, and explicit constants $C_f,\mu$.
\item \emph{Straddling sources: covariance of the free-boundary activity.} \textbf{Proved structure; norm open.} Remark~\ref{w:rem:straddleP2}: for sources inside $L(X)$, covariance of $\Phi_{\rm fr}$ follows from Theorem~\ref{w:thm:freeMob}(iv). For straddling sources, the Haar-local integral runs over $\Lambda_X=R(X)\cup\bigcup_{i\in I(X)}\operatorname{supp}F_i$. The weighted norm $TD^{\rm free}_\ell$ (lemma W) is not proved.
\item \emph{Open-line identity and the Wilson-state threshold.} \textbf{Mixed: the identity and the spectral representation are proved; the static-source application is conditional; the lower bound is open.} Proposition~\ref{w:prop:openline} and Proposition~\ref{w:prop:wstate} are PROVED. Proposition~\ref{w:prop:wstatearea} is CONDITIONAL on $\|\psi_R\|=1$ and on control of the complementary time channel: the bound $-\log W_a(R,T)\ge\sigma RT-C(R+T)$ is equivalent to $V_\psi(R)\ge\sigma R-C$. The lower bound on $V_\psi(R)$ is open.
\item \emph{Open items for the Wilson-state threshold and the flux sectors.} \textbf{Open.} Remark~\ref{w:rem:wstateOpen}: (1) a uniform linear lower bound on $V_\psi$; (2) a sector-restricted gap for $H_R$ in the sector of $\psi_R$, where it is not shown that $\psi_R$ lies in an excluded sector for $SU(N)$; (3) a uniform gap $E_e(L)-E_0(L)\ge\tau L$ for $e\ne0$; (4) the spanning-cost bound $F(\Sigma)\ge\sigma|\Sigma|-C(\partial\Sigma)$.
\item \emph{Electric-flux Fourier identity over $H^2(T^4;\mathbb Z_N)$.} \textbf{Conditional.} The disorder ratio $Z_c/Z_0=\sum_ep_e\,\omega^{\langle c,e\rangle}$ for a closed twist class depends on the cocycle identification and on projective phases, which are not verified. The $\mathbb Z_N^3$ version is proved in Theorem~H(a). The consequences $|Z_c|\le Z_0$ and $\sum_cZ_c/Z_0=|H^2|p_0$ inherit this conditionality. The identity does not bound $p$, and a lower bound on $p$ along the trajectory is open.
\item \emph{Closing the increment programme for $SU(N)$.} \textbf{Open; two parts proved under a hypothesis.} The submitted claim was that four items are closed: summability of the local increments after tuning the marginal coupling, uniform finite-size sensitivity, summable winding terms, and $(\mathrm{R2}')$. The second and the third hold in the Dobrushin region of the blocked action (Theorem~\ref{cl:dob}), where they are no longer needed. \emph{Missing:} the entry of the blocked $SU(N)$ action into such a region at bounded physical size, and the first and the fourth item. See \S\ref{cl:sec}.
\item \emph{A gap at weak coupling from compactness or positive curvature.} \textbf{Not established.} It was proposed that the compactness of the space and the curvature of the group (an Einstein manifold), together with the structure known at strong coupling and in $\mathbb{CP}^{N-1}$ models, extend the gap to all couplings. A compact box gives a gap at every coupling, but the lower bound vanishes as the box grows. The curvature of $SU(N)$ per link is fixed and the Hessian of the action grows with $\beta$, so the curvature method gives the gap only for $\beta<5N^2/192$ (Corollary~\ref{oc:cor}). \emph{Missing:} an argument at weak coupling that is uniform in the volume and that distinguishes $SU(N)$ from $U(1)$.
\end{enumerate}

\section{Uniformity checklist}\label{sec:uniformity}
The items that must be uniform in $\eta$, $a$, and the RG coefficients; their status is recorded in \S\ref{sec:map}:
\begin{enumerate}[itemsep=1pt]
\setcounter{enumi}{-1}
\item \emph{Fibre level, proved.} The fibre log-Sobolev constant $2/N$ and the Gram bounds $[\frac1{19},\frac{16}{171}]$ are uniform in $a$ and in the exterior (Proposition~\ref{prop:Hstar}); every local coarse estimate is made on the good branch of Proposition~\ref{w:prop:dichotomy}. The ultraviolet constants $(\epsilon,\kappa,r)$ are the same in the twisted and untwisted sectors for an admissible construction (Theorem~\ref{thm:transfer}).
\item $E_{\mathrm{osc}}$ of Definition~\ref{def:goodsets} (with \textup{(Eg)} for the density chain only); summability of $J_{vw}$ under \textup{(CM)} uniformly after $k_c$, with the mass-$1/\ell$ Combes--Thomas bound --- never $\sqrt{\rho_2}$.
\item Openness of $V\mapsto\mathcal U_Q$ uniform in RG coefficients, and $\sup_V|\beta_{k_c}S_{k_c}|\le12\bar\beta$. Under the Wilson-form convention of Definition~\ref{def:goodsets} this is automatic; under a convention with general coefficients $c_i$ it is the hypothesis that the RG image stays in a compact class $\{|c_i|\le C_1\}$.
\item Uniformity in $L$ of $M(L)=\|B\|_\infty+\|F_B\|_\infty+\|\nabla B\|_\infty$; the Uhlenbeck embedding $W^{1,p}\hookrightarrow L^\infty$ constant must not depend on $L$.
\item Hypothesis H, i.e.\ Hypothesis~\ref{lem:31} $(*)$: the effective twist cost $Y_{k_c}=-\log\E[e^{-Y_Q}\mid\G_{k_c}]$ has conditional mean $\le C_0$ on an event of probability $\ge p$ (Remark~\ref{rem:Hcorr}); the twisted-minus-untwisted coupling difference satisfies $J^{(z)}_{vw}-J^{(1)}_{vw}=O(e^{-c|v-w|/\ell})\times O(\delta)$ on $A_z\cap E_{\mathrm{osc}}$.
\item Open inputs of the gap chain (status, not closed): the uniform spectral gap of the conditioned fine measure, with constants independent of $a$, $L$ and the coarse exterior ((X3) of Theorem~\ref{w:thm:crossred}); the oscillation bound (MF) for $\Phi_Q$ (identity (P-F) holds by definition, Remark~\ref{rem:PQdef}); and the definition of the fibre oscillation $\Delta$ on which the staple bound $\kappa_b(W)\le228\beta_{k_c}$ is to be applied.
\end{enumerate}

\paragraph{Dependencies (non-circular).}
\[
\text{(U)}:\ \text{mass }1/\ell\Rightarrow E_{\mathrm{osc}};\qquad\text{(H}_q\text{)}:\ E_{\mathrm{osc}}\Rightarrow\S3.2\Rightarrow(M)\Rightarrow\rho_2\ge\rho_{\min}=\bar c/\ell^2,
\]
\[
E_{\mathrm{osc}}\overset{\text{Lem.~\ref{lem:HScoarse}}}{\Longrightarrow}\alpha_1>0\overset{\textup{(Mg)},\textup{(Off)},\textup{(CM)},\ \text{Lem.~\ref{lem:margin}}}{\Longrightarrow}\bar\alpha>0\overset{\textup{(U)}}{\Longrightarrow}\text{isolation},
\]
which is Theorem~\ref{thm:main}(i) on route (V).
The single-block LSI does not use $\rho_2$; the $c$-dual switch is used in \S3.2 only as openness of $V\mapsto\mathcal U_Q$, not as a measure pushforward.

\paragraph{Cost in the number of sites.} With $n=(\ell/a)^4$: the closed forms of Remark~\ref{rem:ladder} cost $O(1)$; $c_{\Haar}$ costs $O(q^{N-1})$ by quadrature of $j$ on the Cartan torus; $\|G_B\|$ costs $O(n)$ per Lanczos iteration; the tower over $k_c$ levels costs $\sum_kb^{-4k}n=O(n)$; a sampling test of $(*)$ costs $O(n)$ per sweep.
\paragraph{Non-stationary count models for the numerical diagnostics.} The quantities that the sampling tests of this section measure are counts indexed by the blocking depth $k$: numbers of bad bonds, of twisted coarse plaquettes, of disagreement sites. A Poisson--Gamma dynamical system with time-varying transitions,
\[
n_k\sim\mathrm{Pois}(\Phi\,\theta_k),\qquad\theta_k\sim\mathrm{Gamma}(\tau\,\Pi_k\theta_{k-1},\tau),\qquad\Pi_k(\cdot,j)\sim\mathrm{Dir}\big(\eta\,\Pi_{k-1}(\cdot,j)\big),
\]
with $k$ the depth in place of time, models such counts with a scale-dependent transition $\Pi_k$, which is what the crossover produces: the flow is not stationary across $a_*\le\ell_k\le a_{\mathrm{ref}}$. The posterior of $\Pi_k$ estimates the per-step contraction of the bad-set density, i.e.\ the empirical counterpart of $\theta$ in Lemma~\ref{lem:subcrit} and of the decrement in \textup{(AC1)}, with uncertainty. This is a statistical diagnostic for choosing $a_1$, $a_{\mathrm{ref}}$ and the truncation of Remark~\ref{rem:check}; it proves nothing.

\section{Numerical methods and certificates}\label{app:numerics}
\subsection{Numerical methods and reproducibility}\label{w:app:numerics}
No figure is used in any proof. The numerical values quoted in the text were computed from the formulas at the places cited; the identities and constants were also tested on random samples and small models. These tests support, and are not part of, the proofs.

\emph{Exact evaluations.} Figures~\ref{w:fig:thresholds}, \ref{w:fig:orderparams} and~\ref{w:fig:frustums} plot closed formulas from the text. Figure~\ref{w:fig:gram} computes eigenvalues of the $4\times4$ symbol $D_zBD_z^*$. Figure~\ref{w:fig:2dcross} uses the character expansion of the two-dimensional block weight, with exponentially scaled Bessel functions in double precision, truncated at $2j+1\le399$. Where the minimum of the weight is below $10^{-8}$ of its maximum, it uses a decimal Bessel series at precision $2\beta/\ln10+60$ digits, evaluated at $\theta=0$ and $\theta=\pi$. As a check, the bare value $\alpha_0=3\beta$ is reproduced to $10^{-8}$.

\emph{Hessian sampling.} Figure~\ref{w:fig:hessian} draws $U_l$ from Haar measure, by QR decomposition of complex Ginibre matrices with phase correction, and tangent vectors from the Gaussian measure on $\mathfrak{su}(N)$. It evaluates the closed formula of Lemma~\ref{w:lem:plaqhess}, which is cross-checked against finite differences of $\sigma_p$ along geodesics.

\subsection{Certificate for the 19-path stencil}\label{w:app:cert}
This appendix derives every number used in Propositions~\ref{w:prop:symbol} and~\ref{w:prop:globalgram}. Each statement was also checked by exact integer and rational arithmetic for $L=3,\dots,9$.

\emph{Leg multiplicities.} For a bond in direction $\mu$, order its transverse directions $t_1<t_2<t_3$. A path with offset $r$ takes its first transverse step along the smallest direction in which $r$ is nonzero. So the first-step leg along $\pm t_1$ is used by $5$ paths ($\pm t_1$, and $\pm t_1\pm t_2$, $\pm t_1\pm t_3$), the leg along $\pm t_2$ by $3$, and the leg along $\pm t_3$ by $1$. Write $m_\mu(\rho)\in\{5,3,1\}$ for the multiplicity of the leg along $\rho$. Each of the $12$ second steps, from $\pm t_i$ along $\pm t_j$ with $i<j$, is used by one path. The final legs are the same links, translated by $L\hat\mu$ and traversed backwards.

\emph{Diagonal entries.} The initial legs contribute $2(5^2+3^2+1^2)+12=82$, and the final legs the same. The $19$ lines contribute $19L$. So $\sum_\ell m_b(\ell)^2=19L+164$. The final legs of $b$ are the initial legs of $b+L\hat\mu$ with the opposite orientation, which gives the overlap $-82$.

\emph{Off-diagonal entries.} Let $\mu\ne\nu$, let $\rho<\rho'$ be the two remaining directions, and take two bonds with a common base. They share four kinds of links:
\begin{itemize}[leftmargin=*]
\item the leg of each along the other's direction, which is the first link of the other's line $r=0$, contributing $m_\mu(\nu)+m_\nu(\mu)$;
\item their legs along $\pm\rho$ and $\pm\rho'$, contributing $2\big(m_\mu(\rho)m_\nu(\rho)+m_\mu(\rho')m_\nu(\rho')\big)$;
\item the four second steps from $\pm\rho$ along $\pm\rho'$, contributing $4$;
\item the second steps of one bond from $\pm\rho$ along the positive direction of the other, which are the first links of the other's lines $r=\pm\hat\rho$, contributing
\[
2\,\#\{\sigma\in\{\rho,\rho'\}:\sigma<\nu\}+2\,\#\{\sigma\in\{\rho,\rho'\}:\sigma<\mu\}.
\]
\end{itemize}
All of these are traversed in the same orientation. The sum gives
\[
B_{01}=34,\quad B_{02}=46,\quad B_{03}=50,\quad B_{12}=66,\quad B_{13}=70,\quad B_{23}=82.
\]
For example, $B_{02}=3+5+2(5\cdot3+1\cdot1)+4+2=46$. The same count at the far endpoints, with reversed orientations, gives the overlaps $-B_{\mu\nu}$ at offsets $-\hat\nu$ and $+\hat\mu$, and $+B_{\mu\nu}$ at $\hat\mu-\hat\nu$. All other overlaps vanish. In Fourier variables this is exactly $z_\mu B_{\mu\nu}\bar z_\nu$, which proves the factorization $\widehat C=19L\,\mathbf 1+D_zBD_z^*$.

\emph{Matrix inequalities.} The leading minors of $B+\frac35\mathbf 1$ are $\frac{413}5,\frac{141669}{25},\frac{17491897}{125},\frac{11059561}{625}$, and those of $260\cdot\mathbf 1-B$ are $178$, $30528$, $4075520$, $4988928$. All are positive, so $-\frac35\mathbf 1\preceq B\preceq260\cdot\mathbf 1$.

\emph{Sums in Proposition~\ref{w:prop:globalgram}.} The paths of $b$ have total length $\sum_r(L+2|r|_1)=19L+60$. The largest total multiplicity $\sum_b|m|_b(\ell)$ of a link is attained at a link $\langle x,x+\hat\mu\rangle$ at a coarse site $x$. It is $1$, from the line $r=0$ of the bond $(x,x+L\hat\mu)$, plus $5$ from the initial leg of each of the three bonds based at $x$ in the other directions, plus $5$ from the final leg of each of the three bonds ending at $x$. That is $1+30=31$.

\section{The Genesys programme}\label{app:genesys}
\emph{Genesys} is the name used here for the coercivity programme of \S\ref{w:sec:stencil}. It is stated from its starting point, with the status of each step. It is one route to the crossover input of route \textup{(P)}, alongside \textup{\hlink{hyp:Ddiamond}{(D$_\diamond$)}} and \textup{\hlink{w:hyp:P1}{(P1$'$)}} (Theorem~\ref{thm:Dposition}). It is not a route to confinement (step G6).

\paragraph{G0. Inception: the exact invariant.} Theorem~\ref{thm:exact} gives the following on a finite lattice. Let $Y=S^\omega-S^0$ and let $\mathcal G_0\supseteq\mathcal G_1\supseteq\dots\supseteq\mathcal G_{k_c}$ be generated by the block variables of the exact tower; each level is a function of the previous one, so the filtration decreases. Then $r_k=\E_\mu[e^{-Y}\mid\mathcal G_k]$ is a reverse martingale with $\E_\mu r_k=z^\omega$, and the twisted partition function of the effective theory at every depth equals $Z^\omega$. This is the tower property, nothing more. The tower is finite, so no limit theorem is needed. Lévy's downward theorem would give $r_k\to\E[e^{-Y}\mid\bigcap_k\mathcal G_k]$, which is not the constant $z^\omega$ unless the tail $\sigma$-field is trivial. The identity says nothing about the size of $z^\omega$. \emph{Proved.}

\paragraph{G1. The coarse map.} The $19$-path map is local and gauge covariant, with Gram bounds $\frac1{19}I\preceq D_bD_b^*\preceq\frac{16}{171}I$ (Proposition~\ref{w:prop:gram}), an equivariant chart with $\lambda^2=\Lambda^2=19$ and zero chart acceleration (Lemma~\ref{w:lem:chart}), and a Jacobian loss per step of $19\|\nabla^2\log j\|$. That loss is about $2.4$ numerically and $1.8\times10^5$ with the proved constants (Remark~\ref{w:rem:jacobian}(iii)). \emph{Proved, except that the sharp constant is numerical.}

\paragraph{G2. The fibre constant $\gamma$.} The Gauss equation gives $\mathrm{Ric}_{\mathcal F}=\mathrm{Ric}_{\mathrm{amb}}-\sum_i\|\mathrm{II}(X,e_i)\|^2+\langle H,\mathrm{II}(X,X)\rangle$ with $\|\mathrm{II}\|\le\sqrt{19}\,a_2$ (Lemma~\ref{w:lem:fibreII}). With the proved constants the bound is negative, about $-6.9\times10^4$ for $SU(2)$ (Remark~\ref{w:rem:fibreII}), so the Gauss route does not give $\gamma>0$ without sharp constants. By Lemma~\ref{w:lem:hessneg}, a bound $\mathrm{Ric}_{\mathcal F}+\nabla^2\Psi\succeq\gamma_*$ can hold only when $\Psi$ varies little. A volume-uniform $\gamma$ is a mixing statement (Remark~\ref{w:rem:gcc}(iv)). At Gaussian order, after removing the gauge zero modes, $\gamma>0$ (Remark~\ref{w:rem:gcc}(vii)). \emph{Open.} Next: a sharp numerical bound on $\mathrm{II}$, as for $\nabla^2\log j$.

\paragraph{G3. The mixed derivative $M$.} $M$ is the size of $\nabla_\xi D_V\Psi$ in the fibre norm. In the background-field lift it vanishes identically at Gaussian order (Remark~\ref{w:rem:gcc}(vii)), so at the crossover it measures only non-Gaussian effects. A bound by tree expansion of the effective interaction needs the all-field polymer representation, which is \textup{\hlink{w:hyp:Ustar}{(U$_*$)}}(i) and is open. In the chart, $J=j\circ\Phi$ depends on both the coarse and the fibre variables, so the Jacobian does contribute to mixed derivatives. \emph{Open.}

\paragraph{G4. The retained Hessian $h$ and the margin.} $D^2U=\E D^2_{VV}\Psi-\Cov(D_V\Psi)$ (Lemma~\ref{w:lem:hesscov}). The margin must be stated in the operator (Brascamp--Lieb) form, since the scalar form $M^2/\gamma$ fails by an order of magnitude even at Gaussian order. It must be stated locally, on a small-field region (Lemma~\ref{w:lem:hessneg}), and on the directions transverse to coarse gauge orbits and flat modes, where it can be positive. The Gaussian margin is $7.88\beta$ against $h=44\beta$ on the coarse torus $2^4$ (Remark~\ref{w:rem:gcc}(vii)); it is not uniform in the volume (Theorem~\ref{cq:thm:soft}). Its sign at the crossover depends only on the non-Gaussian part of $\Psi_{k_c}$. \emph{Open at the crossover.}

\paragraph{G5. Transport along the tower.} The $(h_k,H_k)$ recursion of Remark~\ref{w:rem:gcc}(ii), with the large-field share $\delta_{\mathrm{LF}}$. The fibre loss appears once, as $M^2/\gamma$, and there is no separate entropy term. The criterion is $\inf_a h_{k_c}>0$ on the transverse small-field subspace. \emph{Proved as an implication; its inputs are G2--G4.}

\paragraph{G6. Where Genesys stops.} A positive margin gives local coercivity of the effective coarse action, a route toward the crossover input and hence toward the gap (Corollary~\ref{w:cor:P1gap} and Theorem~\ref{w:thm:OSR4}). It cannot give confinement. A theory with the same fibre laws, coarse map and block law can have no flux tension (Theorem~\ref{thm:nogo}). A margin uniform in the twist sector therefore does not force $E_e>E_0$. The tension needs a separate input: the slab inputs \textup{\hlink{def:axiomC}{(I5)}}--\textup{\hlink{def:axiomC}{(I6)}}, the vacuum part of \textup{\hlink{w:def:P1unif}{(P1$'_{\mathrm{unif}}$)}} in both sectors, or the untwisted charged-loop bound. Twist screening is neither perturbative nor local (Theorem~\ref{thm:screenstatus}).

\paragraph{G7. The continuum.} Theorem~\ref{w:thm:blockstate} gives subsequential, reflection-positive states on the block algebras. Theorem~\ref{w:thm:OSR4} gives the reconstruction on $\R^4$ under (T), (E4), (Clus) and (NT). \emph{Partly proved; the rest is conditional as stated there.}

\section{Theorem architecture}\label{app:arch}
This appendix arranges the paper's results as eight statements $\mathsf T_A,\dots,\mathsf T_H$, each with a fixed form, a proved part and an open part. The letters are not those of Theorems~A--H of the Introduction, which are earlier and keep their meaning. Status tags are those of \S\ref{sec:map}: \textbf{[P]} proved, \textbf{[I]} proved implication with inputs not proved, \textbf{[H]} input, not proved. A statement is called proved only for the part tagged \textbf{[P]}.

\paragraph{$\mathsf T_A$. Exact information-geometric blocking.} \emph{On every finite torus and at every coupling, the twist ratio is a reverse martingale along the blocking tower and is unchanged by blocking; the relative entropy of the twisted law decomposes along the tower; and the twist ratios, the twist free energy and the flux-sector law $\nu_{a,L}$ on $\Z_N^3$ determine one another by a finite Fourier transform.}\quad\textbf{[P]}. Theorems~\ref{thm:exact} and~\ref{thm:towerfull}, Lemma~\ref{lem:twistfe}, Theorem~\ref{thm:fluxmeasure}. No positivity of the tension is used. The flux-sector law can degenerate, and $\mathsf T_A$ does not exclude it.

\paragraph{$\mathsf T_B$. Uniform susceptibility control under coarse conditioning.} \emph{There are $\delta>0$ and a small-field set $\mathcal K$ of coarse fields, charged with conditional probability bounded below, such that for every $a\le a_0$, every $V\in\mathcal K$ and every unit direction $v$ transverse to the coarse gauge orbits and flat modes,}
\[
\E_{\mu_{a,V}}\big[D^2_{VV}\Psi[v,v]\big]-\Var_{\mu_{a,V}}\big(D_V\Psi[v]\big)\ \ge\ \delta .
\]
\textbf{[P]} for the exact identity (Lemma~\ref{w:lem:hesscov}) and at Gaussian order, where the margin is $7.88\beta$ against $h=44\beta$ (Remark~\ref{w:rem:gcc}(vii)); \textbf{[I]} for the local one-step criterion in operator form (Proposition~\ref{w:prop:onestep}, Proposition~\ref{prop:URFC}); \textbf{[H]} at the crossover. Two restrictions are part of the statement. It is local, because effective actions are never convex on the whole coarse space (Lemma~\ref{w:lem:hessneg}). It is operator-valued, because the scalar bound $h-M_*^2/\gamma$ is $-696\beta$ against a true margin $+7.88\beta$ on the coarse torus $2^4$ (Remark~\ref{w:rem:gcc}(vii); no margin is uniform in the volume, Theorem~\ref{cq:thm:soft}): the variance must be bounded by $\E\langle\nabla F,(\nabla^2H)^{-1}\nabla F\rangle$, which needs the Poincar\'e or Brascamp--Lieb inequality for the actual constrained fibre law (conditions \textup{(FG)}, \textup{(MIX)}, \textup{(MH)}).

\paragraph{$\mathsf T_C$. Crossover stability and convergence.} \emph{The $K$-step map $R^{(K)}$ from $a_*$ to $\ell_\diamond$ is defined and Lipschitz in $\|\cdot\|_{\sharp,\gamma}$ on a ball around $\Phi^\infty_*$, and $\Phi^{(a)}_\diamond\to R^{(K)}(\Phi^\infty_*)$ with the rate $\Lambda\varepsilon_a$.}\quad\textbf{[P]} for the abstract composition bound; \textbf{[I]} for Corollary~\ref{cor:quantsep}, which turns \textup{(W1)}, \textup{(W2)} and a Lipschitz bound into an explicit $a_0$; \textbf{[H]} for the Lipschitz bounds in the weighted norm, the ball inside the domain, and Gibbsianness of each image (Remark~\ref{rem:rgdomain}), all of which are verifications for the $19$-path construction. Corollary~\ref{cor:finitewindow} removes $\mathsf T_C$ from the gap altogether, and replaces it by $K+1$ enclosure statements valid at every $a$. Convergence is then used only to identify the limit. \textup{(W1)}, the Dobrushin margin at $\ell_\diamond$, is the nonperturbative content in both routes and is \textbf{[H]}.

\paragraph{$\mathsf T_D$. Relative-holonomy mean coercivity.} \emph{For the relative holonomies $w$ of a component $C\ni*$, the covariance matrix $\mathcal C(X,Y)=\Cov(\partial_X\widetilde U,\partial_Y\widetilde U)$ satisfies $\lambda_{\min}(\mathcal C|_{\mathfrak p})\ge\bar\lambda_0>0$ uniformly in $a,V,j,\omega,\lambda$ on $\{\lambda_{\mathrm{red}}(V,\omega)\ge\theta\}$.}\quad\textbf{[P]}: $\E\,\mathrm{Hess}\,\widetilde U=\mathcal C$, $\mathcal C\ge0$, and $\lambda_{\min}(\mathcal C|_{\mathfrak p})=0$ if and only if the law is invariant under a one-parameter subgroup in $\mathfrak p$ (Corollary~\ref{cor:Gmatrix}; Theorem~G); the entropic and anisotropy lower bounds on $\Tr\mathcal C$. \textbf{[H]}: the uniform lower bound. Two margins are needed, one on the conditioning data and one on the relative holonomies (Lemma~\ref{lem:infree}, Remark~\ref{rem:infree}). The trace version $\Tr\mathcal C$ needs neither. $\mathsf T_D$ involves a single law.

\paragraph{$\mathsf T_E$. Uniform first-moment graft minoration.} \emph{With $\nu_{1,V}$ the twisted fibre law, $\inf_{a,V,R}M_R^{-1}\sum_j\E_{\nu_{1,V}}[\phi_j]\ge c_*>0$.}\quad\textbf{[P]}: it suffices at $\lambda=1$, because $\lambda\mapsto\E_{\nu_{\lambda,V}}X_R$ is non-increasing (Lemma~\ref{lem:GMCend}); the implication to $-\log Z_{a,R}(V)\ge c_*c_1R^2-C_\partial R$ (Proposition~\ref{prop:bridge1}); the sandwich by relative-holonomy entropies (Theorem~\ref{thm:reductionC}). \textbf{[H]}: the estimate itself. $\mathsf T_E$ does not follow from $\mathsf T_D$ or from $\mathsf T_B$. $\mathsf T_D$ measures the anisotropy of one law, while the twist cost compares the twisted and untwisted laws, and the paper has no inequality from the first to $D(\mu^j_1\|\mu^j_0)$ (Remark~\ref{rem:Gmatrix}(iii)). In the Wilson sheet form $\E_{\nu_1}\Delta S$ has no sign in general (Remark~\ref{rem:reductionC}(iv)), so $\mathsf T_E$ is a genuine inequality and not a consequence of positivity of the action increment. The clauses of Theorem~D(b) are one way to supply it, not the only one.

\paragraph{$\mathsf T_F$. Renormalized quasi-locality.} \emph{For the renormalized gauge-invariant local fields $F$ of \textup{\hlink{cont:C1}{(C1)}}, $\sup_{\eta,\eta'}|\mu_{B,\eta}(F)-\mu_{B,\eta'}(F)|\le C_Fe^{-\mu R}$ with $C_F,\mu$ independent of $a$.}\quad\textbf{[P]}: \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}}$+$\textup{(BL)}$\Rightarrow$\textup{(BI)}$\Rightarrow$\textup{\hlink{def:OL}{(OL)}} (Propositions~\ref{prop:BIren}, \ref{prop:OLfromBI}), by oscillation of conditional means and not sup norms; the probabilistic approximant version (Remark~\ref{rem:BIren}(v)); the reduction of \textup{\hlink{hyp:QLR}{(QL$_{\mathrm R}$)}} and \textup{(BL)} at $\ell_\diamond$ to box window data, $K$ fibre-mixing bounds \textup{(FM$_k$)} and \textup{(Q$_*$)} at $a_*$ (Theorem~\ref{thm:reductionB}). \textbf{[H]}: \textup{(FM$_k$)} and \textup{(Q$_*$)}. The $2$D computation of Remark~\ref{rem:BIren}(iv) is evidence for \textup{(Q$_*$)} and not a proof.

\paragraph{$\mathsf T_G$. Continuum spectral isolation.} \emph{$\Spec(H)\subset\{0\}\cup[m_A,\infty)$ for the reconstructed Hamiltonian, with $m_A=-\log q_T/T$.}\quad\textbf{[P]}: the equivalence of a fixed-physical-time contraction with a spectral gap (Lemma~\ref{lem:slab}) and the passage of the contraction to the reconstructed theory on a dense set given \textup{\hlink{def:OL}{(OL)}} (Proposition~\ref{prop:contgap}). \textbf{[I]}: the contraction $q_T<1$ from \textup{\hlink{w:hyp:PIstar}{(PI$_*$)}} at $\ell_\diamond$ via Theorem~\ref{thm:dobclosure} and Corollary~\ref{cor:finitewindow}, given \textup{\hlink{led:UV}{(UV)}} and \textup{\hlink{led:CI}{(CI)}}. \textbf{[H]}: the margin at $\ell_\diamond$ ($\mathsf T_C$) and \textup{\hlink{def:OL}{(OL)}} ($\mathsf T_F$). The contraction must hold uniformly on every spatial torus, since it is taken at fixed $a$ in infinite volume before $a\to0$. This is the content of \textup{\hlink{def:OL}{(OL)}}. The fibre, heat-bath and transfer-matrix generators remain distinct (Remark~\ref{w:rem:dobtensor}).

\paragraph{$\mathsf T_H$. Positive centre-flux tension.} \emph{$\rho_2\ge\tau/\ell^2$ uniformly in $a$, and $\Re z(k)\ge1-2(N^3-1)Ce^{-\tau R^2+CR}$.}\quad\textbf{[P]}: the identification of $\rho_2$ with the electric-flux tension (Theorem~\ref{w:thm:rho2}), the passage from the block minoration in its torus form \textup{(TF)} to the tension (Proposition~\ref{prop:TF}), and the exact flux-sector identities of $\mathsf T_A$. \textbf{[I]}: $\mathsf T_E$ with the boundary bound $|\mathcal E_{\partial R}|\le C_\partial R$ gives the minoration and so the tension (Theorem~D(b),(c)). \textbf{[H]}: $\mathsf T_E$, the boundary bound and the torus form. By Theorem~\ref{thm:nogo}, no argument that uses only block data, the fibre laws and the coarse map can prove $\mathsf T_H$: a flat $\Z_N$ extension preserves all of these and destroys the twist response. The input must be a nonperturbative property of the Wilson theory, and every graft-based proof must pass through relative holonomies (Theorem~D(a),(d)).

\paragraph{Dependencies.} The edges below are those proved in the paper. The statement $\mathsf T_A$ enters all the others.
\begin{center}\small
\begin{tabular}{p{0.34\textwidth}p{0.58\textwidth}}
\toprule
Conclusion & Needs\\\midrule
gap at each spacing, block scale $\ell_\diamond$ & $\mathsf T_A$; $\mathsf T_C$ (or the window form); \textup{\hlink{led:UV}{(UV)}}, \textup{\hlink{led:CI}{(CI)}}\\
$\mathsf T_G$ & the gap above; $\mathsf T_F$ (through \textup{\hlink{def:OL}{(OL)}})\\
$\mathsf T_H$ & $\mathsf T_A$; $\mathsf T_E$; boundary bound; \textup{(TF)}\\
$\mathsf T_E$ & not implied by $\mathsf T_B$ or $\mathsf T_D$\\
$\mathsf T_B,\mathsf T_D$ & routes to curvature statements that feed \textup{(RHC)}, \textup{\hlink{sumrule:P1}{(P1)}}, \textup{(FG)}; not to $\mathsf T_E$ directly\\
gap, area law and flux tension at a physical scale & \textup{\hlink{w:hyp:P1}{(P1$'$)}}$+$\textup{\hlink{w:hyp:P2}{(P2)}} alone (Corollary~\ref{w:cor:P1gap}), bypassing $\mathsf T_B$--$\mathsf T_F$\\\bottomrule
\end{tabular}
\end{center}
Three consequences for the next version. First, $\mathsf T_A$ and the proved parts of the other seven should be stated once, in this order, and cited from the text that now repeats them. Second, the open inputs are $\mathsf T_B$ at the crossover, \textup{(W1)}, the two margins of $\mathsf T_D$, $\mathsf T_E$, and \textup{(FM$_k$)}, \textup{(Q$_*$)}. Third, nothing here is a proof of a statement about the Yang--Mills continuum limit; $\mathsf T_G$ and $\mathsf T_H$ are conditional on the inputs listed.

\paragraph{From fibre coercivity to a gap: what connects, and what does not.}\label{rem:bridgegap}
The route fibre Poincar\'e $+$ Schur coercivity $\Rightarrow$ finite-step contraction $\Rightarrow$ transfer-matrix gap is the route of $\mathsf T_B$, $\mathsf T_C$, $\mathsf T_G$, with the following scope.

\textup{(i)} \emph{Already in the paper.} The identity $D^2U=\E D^2_{VV}\Psi-\Var(D_V\Psi)$ holds under the conditions of Lemma~\ref{w:lem:hesscov}, near a point, with the fibre dependence on $V$ carried by the exact transport. The passage from a fixed-time contraction to a spectral gap is Lemma~\ref{lem:slab}, and its transfer to the reconstructed theory on a dense set is Proposition~\ref{prop:contgap}. Corollary~\ref{cor:finitewindow} replaces the assumed contracting trajectory by $K+1$ enclosure statements, and the finite-step condition $\sup_a\alpha_m(\mathcal R^K\Phi_*^{(a)})\le1-\delta_0$ is \textup{(W1)} with its quantitative form in Corollary~\ref{cor:quantsep}.

\textup{(ii)} \emph{Scalar and operator form.} A condition $\E D^2_{VV}\Psi-\lambda_{\rm fib}^{-1}\E\|\nabla_\xi D_V\Psi[v]\|^2\ge\delta\|v\|^2$ is the scalar variance bound. It fails by an order of magnitude at Gaussian order (Remark~\ref{w:rem:gcc}\textup{(vii)}), and the margin must be stated in operator form, locally, on directions transverse to the coarse gauge orbits and flat modes.

\textup{(iii)} \emph{Coercivity is not contraction.} A lower bound $D^2U\ge\delta$ is a statement about the diagonal. The Dobrushin influence $\alpha_m$ is a statement about the off-diagonal: strong log-concavity of the conditional laws gives $\alpha\le\max_i\sum_j\|\partial_i\partial_jU\|/\kappa_i$ in a Wasserstein form, so that the extra input is a mixed-derivative bound summing to at most $(1-\delta)$ times the diagonal coercivity (compare Proposition~\ref{w:prop:onestep}). Coercivity alone does not give $\alpha_m\le1-\delta_0$. On the compact group the Ricci curvature of $SU(N)$ adds to the diagonal, so the criterion is on $\mathrm{Hess}\,U+\mathrm{Ric}$.

\textup{(iv)} \emph{Local and global.} On a compact manifold, a bound $\mathrm{Hess}\,U+\mathrm{Ric}\ge\kappa>0$ valid at every point gives a dimension-free Poincar\'e inequality by Bakry--\'Emery. $\mathsf T_B$ gives it only on the small-field set $\mathcal K$, which is charged with probability bounded below and not one, so the complementary region has to be handled separately. A Poincar\'e inequality in this form is a statement about the Langevin generator. The fibre, heat-bath and transfer-matrix generators are distinct (Remark~\ref{w:rem:dobtensor}), so it is not a bound on the transfer matrix.

\textup{(v)} \emph{From decay to a gap.} If $|\langle F,T^nF\rangle-\langle F\rangle^2|\le C_Fe^{-mn}$ for all $F$ in a set $\mathcal D$ with $m$ independent of $F$, then each $F-\langle F\rangle$ lies in the spectral subspace $E([0,e^{-m}])$ of $T$. This subspace is closed, so the gap holds on $\overline{\mathcal D}$. It is the whole physical space only if $\mathcal D$ is dense. This is why $\mathsf T_G$ needs \textup{\hlink{def:OL}{(OL)}} and the dense class of \textup{\hlink{cont:C1}{(C1)}}.

\textup{(vi)} \emph{Continuum.} Uniformity in $a$ of the contraction, completeness of the limiting observable algebra, and Euclidean invariance of the reconstructed theory are three separate obligations. Nothing in $\mathsf T_A$--$\mathsf T_H$ establishes the last two beyond the dense set on which Proposition~\ref{prop:contgap} is stated.

\paragraph{Four implications that fail.}\label{rem:fourfail}
\textup{(i)} \emph{Log-Sobolev constants do not add.} For $\mu_1\otimes\mu_2$ the optimal constant is $\max(\rho_1,\rho_2)$. A multiscale recursion $r_k\le A_k+(1+\varepsilon_k)r_{k+1}$ obtained from $\Ent(f^2)=\E\,\Ent_{\nu_{k,V}}(f^2)+\Ent(h^2)$ is an upper bound. A matching lower bound $r_k\ge A_k+(1-\delta_k)r_{k+1}$ is false in general: the product case with $A_k=r_{k+1}$ and $\varepsilon_k=\delta_k=0$ gives $r_k=A_k$. The step $|\nabla h|^2\le\varepsilon_k\E|\nabla f|^2$ carries the covariance of $f^2$ with $D_V\Psi$, the Schur term of Lemma~\ref{w:lem:hesscov}, and is not free. A log-Sobolev constant bounds the Langevin generator and not the transfer matrix (Remark~\ref{w:rem:dobtensor}).

\textup{(ii)} \emph{A lower bound on a twist ratio is not a tension.} By Theorem~\ref{w:thm:rho2}, the tension is $\lim-\log(1-z_T)/L_0$, so it requires $1-z_T$ to be exponentially small. A bound $z_Q\ge c_*>0$, from Donsker--Varadhan or otherwise, holds in the Maxwell theory, which has no gap. The chain ``twist ratio bounded below $\Rightarrow$ vortex density $>0$ $\Rightarrow$ curvature $\Rightarrow$ gap'' fails at its first link (Proposition~\ref{w:prop:maxwell} and the $\Z_2$ example of the same section, which has a gap and twist ratios tending to $0$).

\textup{(iii)} \emph{Contraction with an additive floor is not a gap.} An estimate $W_1(\nu_1K,\nu_2K)\le\lambda W_1(\nu_1,\nu_2)+C\mu(G^c)$ iterates to $\lambda^tW_1+C\mu(G^c)/(1-\lambda)$. The floor does not decay in $t$, so no spectral statement follows. For a reversible kernel, a $W_1$ contraction with no floor and with $W_1$ defined by a metric whose Lipschitz functions are dense in $L^2$ does give a gap $\ge1-\lambda$. Also, a good event defined by a global norm bound $\|\xi\|\le M_0$ with $M_0$ fixed has probability tending to $0$ with the volume. Good events have to be local, with the bad blocks treated as polymers, as in Proposition~\ref{w:prop:dichotomy} and Proposition~\ref{prop:sepbox}.

\textup{(iv)} \emph{Codimension-two defects need a core.} For $-\partial_x^2+\sum_j\lambda_*\delta(x-x_j)$ on a line, with spacing at most $d$, the ground energy is at least of order $\min(\lambda_*/d,1/d^2)$. The analogue in two or more transverse dimensions fails: a point has zero capacity in $\R^2$, and a $\delta$-potential there is trivial without renormalization. Centre vortices in four dimensions are $2$-surfaces, of codimension two. A spectral lower bound from vortex defects therefore needs a finite core size or a codimension-one structure, and the sentence ``the defects cannot be bypassed'' carries the whole proof.

\section*{Appendix: The two-block mixed difference at strong coupling}\addcontentsline{toc}{section}{Appendix: The two-block mixed difference at strong coupling}\label{app:twoblock}
\newtheorem{tbstep}{Step}
\noindent\emph{Audit record of 14 December 2026, incorporated verbatim apart from heading levels. Scope: bare Wilson measure, $\beta<1/18$, no trajectory claim; it does not bear on \textup{\hlink{w:hyp:P1}{(P1$'$)}} along the trajectory.}

\noindent\textbf{Scope.} Bare Wilson measure, $SU(N)$, $d=4$, two adjacent blocks with fixed exterior, $\beta<1/18$. No use of (P1$'$), no area functional, no trajectory claim. Every external input is quoted with its location in the v35 source. Status labels follow the project convention.

\subsection*{0. Setting and inputs from v35}

\begin{enumerate}[label=(I\arabic*),itemsep=2pt]
\item \emph{Action} (\S\ref{w:sec:setting}): $\sigma(U)=1-\frac1N\operatorname{Re}\operatorname{Tr}U\in[0,2]$, weight $e^{-\beta\sum_p\sigma(U_p)}$.
\item \emph{Dobrushin quantities} (\S\ref{w:sec:FS}): links $\mathsf B$ with distance $d$ = $\ell^\infty$ distance of link midpoints; $\delta(\Phi_X)=\sup\Phi_X-\inf\Phi_X$;
\[\alpha_m(\Phi)=\sup_b\tfrac12\sum_{X\ni b}(|X|-1)\,\delta(\Phi_X)\,e^{m\operatorname{diam}X}.\]
\item \emph{Covariance lemma} Lemma~\ref{w:lem:dobcov} (\S\ref{w:sec:FS}): for a Gibbs measure of $\Phi$ on a finite $V$ with arbitrary boundary condition, if $\alpha_m(\Phi)<1$ then $C_{bb'}\le\frac12\sum_{X\ni b,b'}\delta(\Phi_X)$, $\sum_{b'}C_{bb'}e^{md(b,b')}\le\alpha_m$, $\sum_{b'}D_{bb'}e^{md(b,b')}\le(1-\alpha_m)^{-1}$ with $D=\sum_{n\ge0}C^n$, and
\[|\Cov_\mu(F,G)|\le\tfrac14\sum_{b,b'}\delta_b(F)D_{bb'}\delta_{b'}(G)\le\|F\|_\infty\|G\|_\infty\frac{|\operatorname{supp}F|\,e^{-m\,d(\operatorname{supp}F,\operatorname{supp}G)}}{1-\alpha_m}.\]
\item \emph{Comparison theorem}, as used in v35 (\S\ref{w:sec:frustum}; [Geo11, Thm.~8.20]): for two Gibbs measures on $V$ of specifications whose single-site kernels differ at $j$ by at most $b_j$ in total variation, $|\mu(F)-\mu'(F)|\le\sum_i\delta_i(F)\sum_jD_{ij}b_j$, with $D$ built from $C|_V$. \textbf{CITED}: normalization taken from v35's own use; [Geo11] not re-read.
\item \emph{Strong-coupling count} Proposition~\ref{w:prop:FSstrong} (\S\ref{w:sec:FS}): each plaquette term has $\delta\le2\beta$, $4$ links, diameter $1$; each link lies in $6$ plaquettes; hence $\alpha_m\le\frac12\cdot6\cdot3\cdot2\beta e^m=18\beta e^m$.
\end{enumerate}

\noindent\textbf{Geometry.} Lattice units. $v=[0,L)^4$, $w=v+Le_1$, $L\ge2$. A link of direction $\mu$ belongs to the block containing its lower endpoint (\S\ref{w:sec:frustum}). $R(v),R(w)$ are the free links; $D=R(v)\cup R(w)$; all other links are fixed at $\eta$. The value of the torus size plays no role: every quantity below is an integral over $D$ with $\eta$ fixed.

\noindent\textbf{Twist sheets.} For a plane $(\mu,\nu)$ and $c_\mu,c_\nu\in[0,L-2]$, the sheet $P_v$ is the set of $(\mu,\nu)$-plaquettes based at $x$ with $x_\mu=c_\mu$, $x_\nu=c_\nu$, and the two remaining coordinates in $[0,L)$; $|P_v|=L^2$. Its links have lower endpoints $x$, $x+e_\mu$, $x+e_\nu$, all in $v$, so every link of every sheet plaquette lies in $R(v)$. The sheet $P_w$ is defined in the same way inside $w$. For $p$ in a sheet, $Y_p=\beta[\sigma(zU_p)-\sigma(U_p)]$, so $-2\beta\le Y_p\le2\beta$, and $Y_v=\sum_{p\in P_v}Y_p$.

\begin{tbstep}[Each sheet link lies in exactly one sheet plaquette]
A $\mu$-link with lower endpoint $y$ can lie only in the sheet plaquettes based at $y$ (if $y_\nu=c_\nu$) or at $y-e_\nu$ (if $y_\nu=c_\nu+1$); these conditions are exclusive, and the remaining coordinates of the base are those of $y$. The same holds for $\nu$-links. \textbf{PROVED.} Consequently $\delta_b(Y_v)=\delta_b(Y_p)\le\sup Y_p-\inf Y_p\le4\beta$ for the unique $p\ni b$.
\end{tbstep}

\subsection*{1. The exact decomposition}

\begin{tbstep}[Definitions]
$z_{vw}=\E_D[e^{-Y_v-Y_w}]$, $z'_v=\E_D[e^{-Y_v}]$, $z'_w=\E_D[e^{-Y_w}]$, where $\E_D$ is the untwisted Wilson measure on $D$ with exterior $\eta$. For $\xi\in SU(N)^{R(w)}$, $z_v(\xi)=\E_{v,\xi}[e^{-Y_v}]$, with $\E_{v,\xi}$ the Wilson measure on $R(v)$ with exterior $\eta$ off $D$ and $\xi$ on $R(w)$. The manuscript's single-block ratio is $z_v=z_v(\eta|_{R(w)})$. These ratios equal the ratios of twisted to untwisted partition functions because the twisted weight of $p\in P_v$ is $e^{-\beta\sigma(zU_p)}=e^{-\beta\sigma(U_p)-Y_p}$, and $P_v\cap P_w=\varnothing$. All are strictly positive.
\end{tbstep}

\begin{tbstep}[Splitting]
With $\Delta=\log z_{vw}-\log z_v-\log z_w$, $\Delta'=\log z_{vw}-\log z'_v-\log z'_w$ and $E_v=\log z'_v-\log z_v$:
\[\Delta=\Delta'+E_v+E_w .\]
Algebra. \textbf{PROVED.}
\end{tbstep}

\begin{tbstep}[Mixed-difference identity]
Let $\phi(s,t)=\log\E_D[e^{-sY_v-tY_w}]$ on $[0,1]^2$. The integrand is continuous and bounded with bounded derivatives of every order in $(s,t)$ on a compact space, so $\phi$ is smooth (differentiation under a finite Haar integral, dominated convergence), and $\E_D[e^{-sY_v-tY_w}]\ge e^{-4\beta L^2}>0$. Write $\E_{s,t}$ for the normalized tilted measure. Then $\partial_t\phi=-\E_{s,t}[Y_w]$ and
\[\partial_s\partial_t\phi=\E_{s,t}[Y_vY_w]-\E_{s,t}[Y_v]\E_{s,t}[Y_w]=\Cov_{s,t}(Y_v,Y_w).\]
Since $\phi(0,0)=0$, $\phi(1,0)=\log z'_v$, $\phi(0,1)=\log z'_w$, $\phi(1,1)=\log z_{vw}$,
\[\Delta'=\phi(1,1)-\phi(1,0)-\phi(0,1)+\phi(0,0)=\int_0^1\!\!\int_0^1\Cov_{s,t}(Y_v,Y_w)\,ds\,dt.\]
\textbf{PROVED.}
\end{tbstep}

\begin{tbstep}[Boundary terms as averages]
Under $\E_D$, the conditional law of $U_{R(v)}$ given $U_{R(w)}=\xi$ is $\E_{v,\xi}$ (finite-volume DLR property: the density factorizes into the plaquettes containing a link of $R(v)$ and the rest). Hence $z'_v=\int z_v(\xi)\,\mu_D^{R(w)}(d\xi)$, a convex combination of positive numbers, so
\[|E_v|\le\sup_\xi|\log z_v(\xi)-\log z_v(\eta)|.\]
Moreover $\log z_v(\xi)=-\int_0^1\E^s_{v,\xi}[Y_v]\,ds$ exactly, by the one-variable version of Step~4. Hence
\[|E_v|\le\sup_{\xi}\sup_{s\in[0,1]}\big|\E^s_{v,\xi}[Y_v]-\E^s_{v,\eta}[Y_v]\big|.\]
\textbf{PROVED.}
\end{tbstep}

\subsection*{2. The Dobrushin input for the interpolating family}

\begin{tbstep}[The tilted measures are Gibbs measures of a local interaction]
$\E_{s,t}$ is the Gibbs measure on $D$, exterior $\eta$, of the plaquette interaction
\[\Phi^{s,t}_p=\begin{cases}\beta[(1-s)\sigma(U_p)+s\,\sigma(zU_p)],&p\in P_v,\\ \beta[(1-t)\sigma(U_p)+t\,\sigma(zU_p)],&p\in P_w,\\ \beta\sigma(U_p),&\text{otherwise},\end{cases}\]
because $\beta\sigma(U_p)+sY_p=\beta[(1-s)\sigma(U_p)+s\sigma(zU_p)]$. Likewise $\E^s_{v,\xi}$ is the Gibbs measure on $R(v)$, exterior $(\eta,\xi)$, of $\Phi^{s,0}$. Checks requested in the audit:
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item \emph{Same interaction graph.} Each $\Phi^{s,t}_p$ depends on the four links of $p$ only. \textbf{PROVED.}
\item \emph{Oscillation.} $\Phi^{s,t}_p$ is a convex combination of two functions with values in $[0,2\beta]$, so its values lie in $[0,2\beta]$ and $\delta(\Phi^{s,t}_p)\le2\beta$; this is exactly the input (I5). Restricting to a boundary condition does not increase $\delta$. \textbf{PROVED.}
\item \emph{Coefficient.} By (I5), $\alpha_m(\Phi^{s,t})\le18\beta e^m$ for every $(s,t)\in[0,1]^2$. With $m(\beta)=\frac12\log\frac1{18\beta}$ (\S\ref{w:sec:frustum}), $e^{m(\beta)}=(18\beta)^{-1/2}$ and $\alpha:=18\beta e^{m(\beta)}=\sqrt{18\beta}$, which is $<1$ iff $\beta<1/18$. \textbf{PROVED.}
\item \emph{Applicability of (I3).} (I3) is stated for any interaction with $\alpha_m<1$, any finite $V$ and any boundary condition, with compact single-site space and Haar a priori measure. All hold for every $(s,t)$, uniformly. \textbf{PROVED.}
\end{enumerate}
The interpolated potential is not a centre twist for $0<s<1$; the argument does not need it to be (it is used as an ordinary local Gibbs family; compare \S\ref{sec:edge}, whose objection concerns cancellations in the $s$-integral, which are not used here).
\end{tbstep}

\subsection*{3. The two estimates}

\begin{tbstep}[Pair term]
By bilinearity, $\Cov_{s,t}(Y_v,Y_w)=\sum_{p\in P_v}\sum_{q\in P_w}\Cov_{s,t}(Y_p,Y_q)$. Apply (I3) with $F=Y_p$, $G=Y_q$: $\|Y_p\|_\infty,\|Y_q\|_\infty\le2\beta$, $|\operatorname{supp}Y_p|=4$, so $|\Cov_{s,t}(Y_p,Y_q)|\le16\beta^2e^{-m\,d(p,q)}/(1-\alpha)$, where $d(p,q)$ is the least $\ell^\infty$ distance between link midpoints of $p$ and $q$. Integrating over $[0,1]^2$:
\[|\Delta'|\le\frac{16\beta^2}{1-\alpha}\,S_{\mathrm{cov}},\qquad S_{\mathrm{cov}}=\sum_{p\in P_v}\sum_{q\in P_w}e^{-m\,d(p,q)} .\]
\textbf{PROVED} (given (I3)).
\end{tbstep}

\begin{tbstep}[Boundary term: reproduction of the constant]
Fix $s,\xi$. The specifications on $R(v)$ with exteriors $(\eta,\xi)$ and $(\eta,\eta)$ differ at a link $j\in R(v)$ only through plaquettes containing $j$ and a link of $R(w)$. Changing the exterior one link $y\in R(w)$ at a time and using the triangle inequality, the single-site kernels at $j$ differ by
\[b_j\le\sum_{y\in R(w)}C_{jy},\]
with $C$ the Dobrushin matrix of $\Phi^{s,0}$ on all of $D$ (this is the step of \S\ref{w:sec:frustum}). By (I4), with $D^{R(v)}$ built from $C|_{R(v)}\le C$ entrywise, so $D^{R(v)}\le D$ entrywise,
\[\big|\E^s_{v,\xi}[Y_v]-\E^s_{v,\eta}[Y_v]\big|\le\sum_{i}\delta_i(Y_v)\sum_{j}D_{ij}\sum_{y\in R(w)}C_{jy}.\]
For $y\in R(w)$, $d(i,y)\ge d(i,R(w))$, and by the triangle inequality $e^{m d(i,R(w))}\le e^{md(i,j)}e^{md(j,y)}$. Hence
\[\sum_jD_{ij}\sum_{y\in R(w)}C_{jy}\le e^{-m\,d(i,R(w))}\sum_jD_{ij}e^{md(i,j)}\sum_yC_{jy}e^{md(j,y)}\le e^{-m\,d(i,R(w))}\,\frac{\alpha}{1-\alpha},\]
using both row-sum bounds of (I3). By Step~1, $\delta_i(Y_v)\le4\beta$, nonzero only for the $4$ links of each $p\in P_v$, each with $d(i,R(w))\ge d(p,R(w))$. So
\[|E_v|\le\frac{16\alpha\beta}{1-\alpha}\,S_{\mathrm{bd}}(v),\qquad S_{\mathrm{bd}}(v)=\sum_{p\in P_v}e^{-m\,d(p,R(w))},\]
and symmetrically for $E_w$ with $R(v)$. The factor $4\beta$ is the oscillation of $Y_p$ (range $[-2\beta,2\beta]$); the factor $4$ is the number of links per plaquette; $\alpha/(1-\alpha)$ is the product of the two row sums. \textbf{PROVED given (I4)}; (I4) is CITED with v35's normalization.
\end{tbstep}

\noindent\textbf{Collected bound.} For every $L\ge2$, every exterior $\eta$ and every placement as above, with $\alpha=\sqrt{18\beta}$ and $m=m(\beta)$,
\[\boxed{|\Delta|\le\frac{16\beta^2}{1-\alpha}S_{\mathrm{cov}}+\frac{16\alpha\beta}{1-\alpha}\big(S_{\mathrm{bd}}(v)+S_{\mathrm{bd}}(w)\big).}\]

\subsection*{4. The lattice sums}

Only the $1$-coordinates (adjacency direction) and the two coordinates spanned by the sheets are used; each gives a lower bound on the $\ell^\infty$ distance. Midpoints of links of $R(v)$ have $1$-coordinate $\le L-\frac12$; those of $R(w)$ have $1$-coordinate $\ge L$.

\begin{tbstep}[Case A: the twist plane contains $e_1$; take $(\mu,\nu)=(1,2)$]
Sheet in $v$ at $x_1=c$, sheet in $w$ at $x_1=L+c'$, with $c,c'\in[0,L-2]$. Link midpoints of a $v$-sheet plaquette have $1$-coordinate in $[c,c+1]$; of a $w$-sheet plaquette, in $[L+c',L+c'+1]$. Hence, for \emph{every} pair, $d(p,q)\ge L+c'-c-1$, and $d(p,R(w))\ge L-1-c$, $d(q,R(v))\ge c'+\frac12$. Counting: $L^2\cdot L^2$ pairs and $L^2$ plaquettes per sheet, all at least at these distances. With the placement $c=0$, $c'=L-2$:
\[S_{\mathrm{cov}}\le L^4e^{-m(2L-3)},\qquad S_{\mathrm{bd}}(v)\le L^2e^{-m(L-1)},\qquad S_{\mathrm{bd}}(w)\le L^2e^{-m(L-\frac32)}.\]
Each tends to $0$ as $L\to\infty$, and $\sup_{L\ge2}L^ke^{-mjL}=\big(\tfrac{k}{emj}\big)^k$ when $k/(mj)\ge2$ (else attained at $L=2$), so all three are bounded uniformly in $L$. \textbf{PROVED}; checked against exact brute-force sums for $L=2,3,4$, $m=1,2$, where these bounds are attained with equality.
\end{tbstep}

\begin{tbstep}[Case B: the twist plane does not contain $e_1$; take $(\mu,\nu)=(2,3)$]
The sheets span $x_1$ and $x_4$. Index $p\in P_v$ by $(i,k)\in[0,L)^2$ and $q\in P_w$ by $(i',k')\in[L,2L)\times[0,L)$. All link midpoints of $p$ have $1$-coordinate $i$ and $4$-coordinate $k$; likewise for $q$. Hence $d(p,q)\ge\max(i'-i,|k-k'|)\ge\frac12(i'-i)+\frac12|k-k'|$, and this holds for every transverse placement (it is attained for coplanar sheets).
\begin{itemize}[itemsep=1pt]
\item \emph{Pair count.} For $r=i'-i\ge1$, the number of $(i,i')$ is $\min(r,2L-r)\le r$. For $\rho=|k-k'|$, the number of $(k,k')$ is $L$ if $\rho=0$ and $2(L-\rho)\le2L$ if $\rho\ge1$. Hence
\[S_{\mathrm{cov}}\le\Big(\sum_{r\ge1}r\,e^{-mr/2}\Big)\Big(L\sum_{\rho\in\mathbb Z}e^{-m|\rho|/2}\Big)=L\coth\!\big(\tfrac m4\big)\frac{e^{-m/2}}{(1-e^{-m/2})^2}.\]
\item \emph{Boundary, $v$.} $d(p,R(w))\ge L-i$; there are $L$ plaquettes at each value $j=L-i\in\{1,\dots,L\}$, so $S_{\mathrm{bd}}(v)\le L\,e^{-m}/(1-e^{-m})$.
\item \emph{Boundary, $w$.} $d(q,R(v))\ge i'-L+\frac12$; $L$ plaquettes at each $j=i'-L\in\{0,\dots,L-1\}$, so $S_{\mathrm{bd}}(w)\le L\,e^{-m/2}/(1-e^{-m})$.
\end{itemize}
Therefore $|\Delta|\le C_B(\beta)\,L$ with
\[C_B(\beta)=\frac{16\beta^2}{1-\alpha}\coth\!\big(\tfrac m4\big)\frac{e^{-m/2}}{(1-e^{-m/2})^2}+\frac{16\alpha\beta}{1-\alpha}\cdot\frac{e^{-m}+e^{-m/2}}{1-e^{-m}}.\]
This is an \emph{upper} bound. It does not show that $\Delta$ grows, and it does not establish uniform boundedness. \textbf{PROVED} as an $O(L)$ upper bound; checked against brute-force sums for $L=2,3,4$, $m=1,2$.
\end{tbstep}

\subsection*{5. Caveats}
\begin{enumerate}[label=(\roman*),itemsep=2pt]
\item \emph{Placement.} With fixed exterior, moving a sheet inside a block is not a change of variables on $R(v)$ alone; it alters plaquettes that contain exterior links. So $z_v$ and $\Delta$ depend on the placement. v35 fixes $P_*$ inside $Q$ without specifying it. The Case~A bound is for the stated placement ($c=0$, $c'=L-2$); any placement with both sheets at distance $\gtrsim L$ from the shared face gives the same conclusion.
\item \emph{Genuine twist.} Steps~1--10 hold for any choice of sheet plaquettes with links in the own block; whether a given sheet is a nontrivial twist for the fixed exterior is not used.
\item \emph{Regime.} Everything is at fixed $\beta<1/18$, which does not contain the continuum trajectory.
\item \emph{Tower identity.} By thm:exact(i), $z=\E e^{-Y_k}$ at every depth, so a depth-$k$ diagnostic for blocks of side $b^k$ equals the fine one. Using this to state Claim~A needs the scale identification (REQUIRES FORMALIZATION). It does not give trajectory control.
\end{enumerate}

\subsection*{6. Ledger}
\begin{center}
\begin{tabular}{p{9.2cm}p{5.6cm}}
\toprule
Obligation & Status\\
\midrule
Exact identity $\Delta'=\iint\Cov_{s,t}(Y_v,Y_w)$ & PROVED\\
Decomposition $\Delta=\Delta'+E_v+E_w$; $|E_v|\le\sup_\xi|\log z_v(\xi)-\log z_v(\eta)|$ & PROVED\\
Interpolated family: same graph, $\delta\le2\beta$, $\alpha=\sqrt{18\beta}<1$, (I3) applies & PROVED\\
Pair-term bound $16\beta^2S_{\mathrm{cov}}/(1-\alpha)$ & PROVED (given (I3))\\
Boundary-term bound $16\alpha\beta S_{\mathrm{bd}}/(1-\alpha)$ & PROVED given (I4); (I4) CITED, [Geo11] not re-read\\
Case A full bound, uniform in $L$, $\eta$, volume; tends to $0$ & PROVED at $\beta<1/18$, subject to (I4) and to the placement caveat\\
Case B $O(L)$ upper bound & PROVED; uniform bound NOT ESTABLISHED; no lower bound\\
Depth-$k$ version via the tower identity & CONDITIONAL on the scale identification\\
Trajectory-level extension & OPEN\\
(P1$'$) & OPEN; not used, unchanged\\
\bottomrule
\end{tabular}
\end{center}


\begin{thebibliography}{99}\small

\bibitem{AGS14} L.~Ambrosio, N.~Gigli, G.~Savar\'e, Metric measure spaces with Riemannian Ricci curvature bounded from below, \emph{Duke Math.\ J.} \textbf{163} (2014) 1405--1490.

\bibitem{Amo74} D.~E.~Amos, Computation of modified Bessel functions and their ratios, \emph{Math.\ Comp.} \textbf{28} (1974) 239--251.

\bibitem{Ati70} M.~F.~Atiyah, Resolution of singularities and division of distributions, \emph{Comm.\ Pure Appl.\ Math.} \textbf{23} (1970) 145--150.

\bibitem{vEFS93} A.~C.~D.~van Enter, R.~Fern\'andez and A.~D.~Sokal, Regularity properties and pathologies of position-space renormalization-group transformations: scope and limitations of Gibbsian theory, \emph{J.\ Stat.\ Phys.} \textbf{72} (1993) 879--1167.

\bibitem{vRS05} M.-K.~von Renesse and K.-T.~Sturm, Transport inequalities, gradient estimates, entropy, and Ricci curvature, \emph{Comm.\ Pure Appl.\ Math.} \textbf{58} (2005) 923--940.

\bibitem{DMS84} S.~Demko, W.~F.~Moss and P.~W.~Smith, Decay rates for inverses of band matrices, \emph{Math.\ Comp.} \textbf{43} (1984) 491--499.

\bibitem{FS82} J.~Fr\"ohlich and T.~Spencer, Massless phases and symmetry restoration in abelian gauge theories and spin systems, \emph{Comm.\ Math.\ Phys.} \textbf{83} (1982) 411--454.

\bibitem{Guth80} A.~H.~Guth, Existence proof of a nonconfining phase in four-dimensional $U(1)$ lattice gauge theory, \emph{Phys.\ Rev.\ D} \textbf{21} (1980) 2291--2307.

\bibitem{Bal84a} T.~Ba{\l}aban, Propagators and renormalization transformations for lattice gauge theories. I, \emph{Comm.\ Math.\ Phys.} \textbf{95} (1984) 17--40.

\bibitem{Bal84b} T.~Ba{\l}aban, Propagators and renormalization transformations for lattice gauge theories. II, \emph{Comm.\ Math.\ Phys.} \textbf{96} (1984) 223--250.

\bibitem{Bal85a} T.~Ba{\l}aban, Averaging operations for lattice gauge theories, \emph{Comm.\ Math.\ Phys.} \textbf{98} (1985) 17--51.

\bibitem{Bal85b} T.~Ba{\l}aban, Spaces of regular gauge field configurations on a lattice and gauge fixing conditions, \emph{Comm.\ Math.\ Phys.} \textbf{99} (1985) 75--102.

\bibitem{Bal87} T.~Ba{\l}aban, Renormalization group approach to lattice gauge field theories. I, \emph{Comm.\ Math.\ Phys.} \textbf{109} (1987) 249--301.

\bibitem{Bal88b} T.~Ba{\l}aban, Renormalization group approach to lattice gauge field theories. II, \emph{Comm.\ Math.\ Phys.} \textbf{116} (1988) 1--22.

\bibitem{Bal88c} T.~Ba{\l}aban, Convergent renormalization expansions for lattice gauge theories, \emph{Comm.\ Math.\ Phys.} \textbf{119} (1988) 243--285.

\bibitem{Bal89a} T.~Ba{\l}aban, Large field renormalization. I. The basic step of the $\mathbb R$ operation, \emph{Comm.\ Math.\ Phys.} \textbf{122} (1989) 175--202.

\bibitem{Bal89b} T.~Ba{\l}aban, Large field renormalization. II. Localization, exponentiation, and bounds for the $\mathbb R$ operation, \emph{Comm.\ Math.\ Phys.} \textbf{122} (1989) 355--392.

\bibitem{Bel79} G.~V.~Belyi, On Galois extensions of a maximal cyclotomic field, \emph{Math.\ USSR Izv.} \textbf{14} (1980) 247--256; Russian original 1979.

\bibitem{BBD24} R.~Bauerschmidt, T.~Bodineau, B.~Dagallier, Stochastic dynamics and the Polchinski equation: an introduction, \emph{Probab.\ Surveys} \textbf{21} (2024); arXiv:2307.07619.

\bibitem{BBI01} D.~Burago, Yu.~Burago, S.~Ivanov, \emph{A Course in Metric Geometry}, Amer.\ Math.\ Soc., 2001.

\bibitem{BCO12} L.~Bertini, E.~N.~M.~Cirillo, E.~Olivieri, A combinatorial proof of tree decay of semi-invariants, \href{https://arxiv.org/abs/1110.6034}{arXiv:1110.6034}.

\bibitem{BCO99} L.~Bertini, E.~N.~M.~Cirillo, E.~Olivieri, Renormalization-group transformations under strong mixing conditions: Gibbsianness and convergence of renormalized interactions, \emph{J.\ Stat.\ Phys.} \textbf{97} (1999) 831--915, \href{https://arxiv.org/abs/cond-mat/9905434}{arXiv:cond-mat/9905434}.

\bibitem{BE85} D.~Bakry, M.~\'Emery, Diffusions hypercontractives, in \emph{S\'eminaire de Probabilit\'es XIX}, Lecture Notes in Math.\ \textbf{1123}, Springer, 1985, 177--206.

\bibitem{BS83} C.~Borgs, E.~Seiler, Lattice Yang--Mills theory at nonzero temperature and the confinement problem, \emph{Comm.\ Math.\ Phys.} \textbf{91} (1983) 329--380.

\bibitem{ACCFR83} M.~Aizenman, J.~T.~Chayes, L.~Chayes, J.~Fr\"ohlich, L.~Russo, On a sharp transition from area law to perimeter law in a system of random surfaces, \emph{Comm.\ Math.\ Phys.} \textbf{92} (1983) 19--69.

\bibitem{DS25} P.~Duncan, B.~Schweinhart, Topological phases in the plaquette random-cluster model and Potts lattice gauge theory, \emph{Comm.\ Math.\ Phys.} \textbf{406} (2025) 145; arXiv:2207.08339.

\bibitem{Kno05} A.~Knowles, Lattice Yang--Mills theory and the confinement problem, diploma thesis, ETH Z\"urich, 2005.

\bibitem{BFS79} D.~Brydges, J.~Fr\"ohlich, E.~Seiler, On the construction of quantized gauge fields. I. General results, \emph{Ann.\ Physics} \textbf{121} (1979) 227--284.

\bibitem{BGL14} D.~Bakry, I.~Gentil, M.~Ledoux, \emph{Analysis and Geometry of Markov Diffusion Operators}, Grundlehren \textbf{348}, Springer, 2014.

\bibitem{BH93} W.~Bruns, J.~Herzog, \emph{Cohen--Macaulay Rings}, Cambridge University Press, 1993.

\bibitem{Bis09} M.~Biskup, Reflection positivity and phase transitions in lattice spin models, in \emph{Methods of Contemporary Mathematical Statistical Physics}, Lecture Notes in Math.\ 1970, Springer, 2009, 1--86.

\bibitem{BL76} H.~J.~Brascamp, E.~H.~Lieb, On extensions of the Brunn--Minkowski and Pr\'ekopa--Leindler theorems, including inequalities for log concave functions, and with an application to the diffusion equation, \emph{J.\ Funct.\ Anal.} \textbf{22} (1976) 366--389.

\bibitem{BPST75} A.~A.~Belavin, A.~M.~Polyakov, A.~S.~Schwartz, Yu.~S.~Tyupkin, Pseudoparticle solutions of the Yang--Mills equations, \emph{Phys.\ Lett.\ B} \textbf{59} (1975) 85--87.

\bibitem{BtD85} T.~Br\"ocker, T.~tom~Dieck, \emph{Representations of Compact Lie Groups}, Springer, 1985.

\bibitem{Cha21} S.~Chatterjee, A probabilistic mechanism for quark confinement, \emph{Comm.\ Math.\ Phys.} \textbf{385} (2021) 1007--1039; arXiv:2006.16229.

\bibitem{CNS25} S.~Cao, R.~Nissim, S.~Sheffield, Expanded regimes of area law for lattice Yang--Mills theories, arXiv:2505.16585.

\bibitem{CT73} J.~M.~Combes, L.~Thomas, Asymptotic behaviour of eigenfunctions for multiparticle Schr\"odinger operators, \emph{Comm.\ Math.\ Phys.} \textbf{34} (1973) 251--270.

\bibitem{Dim11} J.~Dimock, The renormalization group according to Ba{\l}aban, I. Small fields, \emph{Rev.\ Math.\ Phys.} \textbf{25} (2013) 1330010; arXiv:1108.1335.

\bibitem{Dim12} J.~Dimock, The renormalization group according to Ba{\l}aban, II. Large fields, \emph{J.\ Math.\ Phys.} \textbf{54} (2013) 092301; arXiv:1212.5562.

\bibitem{Dim13} J.~Dimock, The renormalization group according to Ba{\l}aban, III. Convergence, \emph{Ann.\ Henri Poincar\'e} \textbf{15} (2014) 2133--2175; arXiv:1304.0705.

\bibitem{DF80} B.~Durhuus, J.~Fr\"ohlich, A connection between $\nu$-dimensional Yang--Mills theory and $(\nu-1)$-dimensional, non-linear $\sigma$-models, \emph{Comm.\ Math.\ Phys.} \textbf{75} (1980) 103--151.

\bibitem{DO81} B.~Durhuus, P.~Olesen, The spectral density for two-dimensional continuum QCD, \emph{Nucl.\ Phys.\ B} \textbf{184} (1981) 461--475.

\bibitem{Dob68} R.~L.~Dobrushin, The description of a random field by means of conditional probabilities and conditions of its regularity, \emph{Theory Probab.\ Appl.} \textbf{13} (1968) 197--224.

\bibitem{Dob70} R.~L.~Dobrushin, Prescribing a system of random variables by conditional distributions, \emph{Theory Probab.\ Appl.} \textbf{15} (1970) 458--486.

\bibitem{Dri89} B.~K.~Driver, YM$_2$: continuum expectations, lattice convergence, and lassos, \emph{Comm.\ Math.\ Phys.} \textbf{123} (1989) 575--616.

\bibitem{DS87} R.~L.~Dobrushin, S.~B.~Shlosman, Completely analytical interactions: constructive description, \emph{J.\ Stat.\ Phys.} \textbf{46} (1987) 983--1014.

\bibitem{Duf77} M.~Duflo, Op\'erateurs diff\'erentiels bi-invariants sur un groupe de Lie, \emph{Ann.\ Sci.\ \'Ecole Norm.\ Sup.} 10 (1977) 265--288.

\bibitem{Dur80} B.~Durhuus, On the structure of gauge invariant classical observables in lattice gauge theories, \emph{Lett.\ Math.\ Phys.} \textbf{4} (1980) 515--522.

\bibitem{DV80} V.~S.~Dotsenko, S.~N.~Vergeles, Renormalizability of phase factors in non-abelian gauge theory, \emph{Nucl.\ Phys.\ B} \textbf{169} (1980) 527--546.

\bibitem{DV83} M.~D.~Donsker, S.~R.~S.~Varadhan, Asymptotic evaluation of certain Markov process expectations for large time. IV, \emph{Comm.\ Pure Appl.\ Math.} \textbf{36} (1983) 183--212.

\bibitem{Eis95} D.~Eisenbud, \emph{Commutative Algebra with a View Toward Algebraic Geometry}, Springer, 1995.

\bibitem{FILS78} J.~Fr\"ohlich, R.~Israel, E.~H.~Lieb, B.~Simon, Phase transitions and reflection positivity.\ I.\ General theory and long range lattice models, \emph{Commun.\ Math.\ Phys.} \textbf{62} (1978) 1--34.

\bibitem{Geo11} H.-O.~Georgii, \emph{Gibbs Measures and Phase Transitions}, 2nd ed., de Gruyter, 2011.

\bibitem{AB06} C.~D.~Aliprantis and K.~C.~Border, \emph{Infinite Dimensional Analysis: A Hitchhiker's Guide}, 3rd ed., Springer, 2006.

\bibitem{Fel71} W.~Feller, \emph{An Introduction to Probability Theory and Its Applications}, Vol.~II, 2nd ed., Wiley, 1971.

\bibitem{GJ87} J.~Glimm, A.~Jaffe, \emph{Quantum Physics: A Functional Integral Point of View}, 2nd ed., Springer, 1987.

\bibitem{GKS89} L.~Gross, C.~King, A.~Sengupta, Two dimensional Yang--Mills theory via stochastic differential equations, \emph{Ann.\ Physics} \textbf{194} (1989) 65--112.

\bibitem{Gro75} L.~Gross, Logarithmic Sobolev inequalities, \emph{Amer.\ J.\ Math.} \textbf{97} (1975) 1061--1083.

\bibitem{BBLR26} D.~Bhattacharjee, U.~Bhattacharya, J.~M.~Lockwood and T.~Romanov, One Cube Estimate Implies the Yang--Mills Mass Gap, hexagon:2610.00341 (first version October 18, 2026).

\bibitem{DDLMZ10} A.~Denbleyker, D.~Du, Y.~Liu, Y.~Meurice and H.~Zou, Fisher's zeros as boundary of renormalization group flows in complex coupling spaces, arXiv:1005.1993.

\bibitem{DBDLMZ11} A.~Denbleyker, A.~Bazavov, D.~Du, Y.~Liu, Y.~Meurice and H.~Zou, Fisher's zeros, complex RG flows and confinement in LGT models, \emph{PoS} LATTICE2011 (2011) 299, arXiv:1112.2734.

\bibitem{LTW03} B.~Lucini, M.~Teper and U.~Wenger, The high temperature phase transition in $SU(N)$ gauge theories, \emph{JHEP} \textbf{01} (2004) 061, arXiv:hep-lat/0307017.

\bibitem{Gut80} A.~H.~Guth, Existence proof of a nonconfining phase in four-dimensional U(1) lattice gauge theory, \emph{Phys.\ Rev.\ D} \textbf{21} (1980) 2291--2307.

\bibitem{Gut83} S.~Gutt, An explicit $*$-product on the cotangent bundle of a Lie group, \emph{Lett.\ Math.\ Phys.} 7 (1983) 249--258.

\bibitem{GW73} D.~J.~Gross, F.~Wilczek, Ultraviolet behavior of non-abelian gauge theories, \emph{Phys.\ Rev.\ Lett.} \textbf{30} (1973) 1343--1346.

\bibitem{GW80} D.~J.~Gross, E.~Witten, Possible third-order phase transition in the large-$N$ lattice gauge theory, \emph{Phys.\ Rev.\ D} \textbf{21} (1980) 446--453.

\bibitem{Kul03} C.~K\"ulske, Concentration inequalities for functions of Gibbs fields with application to diffraction and random Gibbs measures, \emph{Commun.\ Math.\ Phys.} \textbf{239} (2003) 29--51.

\bibitem{KS75} J.~Kogut, L.~Susskind, Hamiltonian formulation of Wilson's lattice gauge theories, \emph{Phys.\ Rev.\ D} \textbf{11} (1975) 395--408.

\bibitem{Cre77} M.~Creutz, Gauge fixing, the transfer matrix, and confinement on a lattice, \emph{Phys.\ Rev.\ D} \textbf{15} (1977) 1128--1136.

\bibitem{Hat02} A.~Hatcher, \emph{Algebraic Topology}, Cambridge University Press, 2002.

\bibitem{Hel78} S.~Helgason, \emph{Differential Geometry, Lie Groups, and Symmetric Spaces}, Academic Press, 1978.

\bibitem{Hop63} E.~Hopf, An inequality for positive linear integral operators, \emph{J.\ Math.\ Mech.} \textbf{12} (1963) 683--692.

\bibitem{HS87} R.~Holley, D.~Stroock, Logarithmic Sobolev inequalities and stochastic Ising models, \emph{J.\ Stat.\ Phys.} \textbf{46} (1987) 1159--1194.

\bibitem{Ito85}
K.~R.~Ito, Permanent quark confinement in four-dimensional hierarchical lattice gauge theories of Migdal--Kadanoff type, \emph{Phys.\ Rev.\ Lett.} \textbf{55} (1985) 558--561.

\bibitem{Kan08} T.~Kanazawa, Generalizing the Tomboulis--Yaffe inequality to SU(N) lattice gauge theories and general classical spin systems, arXiv:0808.3442.

\bibitem{Kat66} T.~Kato, \emph{Perturbation Theory for Linear Operators}, Springer, 1966.

\bibitem{KN69} S.~Kobayashi, K.~Nomizu, \emph{Foundations of Differential Geometry}, Vol.~II, Interscience, 1969.

\bibitem{Kon03} M.~Kontsevich, Deformation quantization of Poisson manifolds, \emph{Lett.\ Math.\ Phys.} 66 (2003) 157--216.

\bibitem{KM98} D.~Y.~Kleinbock, G.~A.~Margulis, Flows on homogeneous spaces and Diophantine approximation on manifolds, \emph{Ann.\ of Math.} \textbf{148} (1998) 339--360.

\bibitem{KP86} R.~Koteck\'y, D.~Preiss, Cluster expansion for abstract polymer models, \emph{Comm.\ Math.\ Phys.} \textbf{103} (1986) 491--498.

\bibitem{Led01} M.~Ledoux, \emph{The Concentration of Measure Phenomenon}, Amer.\ Math.\ Soc., 2001.

\bibitem{Lev03} T.~L\'evy, Yang--Mills measure on compact surfaces, \emph{Mem.\ Amer.\ Math.\ Soc.} \textbf{166} (2003), no.~790.

\bibitem{LSW80} M.~L\"uscher, K.~Symanzik, P.~Weisz, Anomalies of the free loop wave equation in the WKB approximation, \emph{Nucl.\ Phys.\ B} \textbf{173} (1980) 365--396.

\bibitem{Lus10} M.~L\"uscher, Properties and uses of the Wilson flow in lattice QCD, \emph{JHEP} \textbf{08} (2010) 071.

\bibitem{Lus77} M.~L\"uscher, Construction of a selfadjoint, strictly positive transfer matrix for Euclidean lattice gauge theories, \emph{Comm.\ Math.\ Phys.} \textbf{54} (1977) 283--292.

\bibitem{LW11} M.~L\"uscher, P.~Weisz, Perturbative analysis of the gradient flow in non-abelian gauge theories, \emph{JHEP} \textbf{02} (2011) 051.

\bibitem{LY86} P.~Li, S.-T.~Yau, On the parabolic kernel of the Schr\"odinger operator, \emph{Acta Math.} \textbf{156} (1986) 153--201.

\bibitem{Mar13} K.~Marton, An inequality for relative entropy and logarithmic Sobolev inequalities in Euclidean spaces, \emph{J.\ Funct.\ Anal.} \textbf{264} (2013) 34--61.

\bibitem{Mig75} A.~A.~Migdal, Recursion equations in gauge field theories, \emph{Sov.\ Phys.\ JETP} \textbf{42} (1975) 413--418.

\bibitem{MMS79} R.~Marra, S.~Miracle-Sol\'e, On the statistical mechanics of the gauge invariant Ising model, \emph{Comm.\ Math.\ Phys.} \textbf{67} (1979) 233--240.

\bibitem{MP79} G.~Mack, V.~B.~Petkova, Comparison of lattice gauge theories with gauge groups $Z_2$ and $SU(2)$, \emph{Ann.\ Phys.} \textbf{123} (1979) 442--467.

\bibitem{MuellerWeissler82} C.~E.~Mueller and F.~B.~Weissler, Hypercontractivity for the heat semigroup for ultraspherical polynomials and on the $n$-sphere, \emph{J.\ Funct.\ Anal.} \textbf{48} (1982) 252--283.

\bibitem{OAI26} OpenAI, Lean sources for a construction of the continuum limit of four-dimensional Wilson lattice gauge theory, submitted October 28, 2026; repository \texttt{yang-mills-group/OpenAI-YM-20261028}.

\bibitem{Oli88} E.~Olivieri, On a cluster expansion for lattice spin systems: a finite size condition for the convergence, \emph{J.\ Stat.\ Phys.} \textbf{50} (1988) 1179--1200, \href{https://doi.org/10.1007/BF01019160}{doi:10.1007/BF01019160}.

\bibitem{OP90} E.~Olivieri, P.~Picco, Cluster expansion for $d$-dimensional lattice systems and finite-volume factorization properties, \emph{J.\ Stat.\ Phys.} \textbf{59} (1990) 221--256, \href{https://doi.org/10.1007/BF01015569}{doi:10.1007/BF01015569}.

\bibitem{OR07} F.~Otto, M.~G.~Reznikoff, A new criterion for the logarithmic Sobolev inequality and two applications, \emph{J.\ Funct.\ Anal.} \textbf{243} (2007) 121--157.

\bibitem{OS73} K.~Osterwalder, R.~Schrader, Axioms for Euclidean Green's functions, \emph{Comm.\ Math.\ Phys.} \textbf{31} (1973) 83--112.

\bibitem{OS75} K.~Osterwalder, R.~Schrader, Axioms for Euclidean Green's functions.\ II, \emph{Comm.\ Math.\ Phys.} \textbf{42} (1975) 281--305.

\bibitem{OS78} K.~Osterwalder, E.~Seiler, Gauge field theories on a lattice, \emph{Ann.\ Phys.} \textbf{110} (1978) 440--471.

\bibitem{Per02} G.~Perelman, The entropy formula for the Ricci flow and its geometric applications, arXiv:math/0211159 (2002).

\bibitem{Ple75} J.~F.~Pleba\'nski, Some solutions of complex Einstein equations, \emph{J.\ Math.\ Phys.} \textbf{16} (1975) 2395--2402.

\bibitem{Pol73} H.~D.~Politzer, Reliable perturbative results for strong interactions?, \emph{Phys.\ Rev.\ Lett.} \textbf{30} (1973) 1346--1349.

\bibitem{Pol80} A.~M.~Polyakov, Gauge fields as rings of glue, \emph{Nucl.\ Phys.\ B} \textbf{164} (1980) 171--188.

\bibitem{Raj12} T.~Rajala, Local Poincar\'e inequalities from stable curvature conditions on metric spaces, \emph{Calc.\ Var.\ Partial Differential Equations} \textbf{44} (2012) 477--494.

\bibitem{Rot64} G.-C.~Rota, On the foundations of combinatorial theory I. Theory of M\"obius functions, \emph{Z.\ Wahrscheinlichkeitstheorie verw.\ Gebiete} \textbf{2} (1964) 340--368.

\bibitem{Rothaus81} O.~S.~Rothaus, Diffusion on compact Riemannian manifolds and logarithmic Sobolev inequalities, \emph{J.\ Funct.\ Anal.} \textbf{42} (1981) 102--109.

\bibitem{RvH14} P.~Rebeschini, R.~van Handel, Comparison theorems for Gibbs measures, \emph{J.\ Stat.\ Phys.} \textbf{157} (2014) 234--281, \href{https://doi.org/10.1007/s10955-014-1087-7}{doi:10.1007/s10955-014-1087-7}; \href{https://arxiv.org/abs/1308.4117}{arXiv:1308.4117}.

\bibitem{Sei82} E.~Seiler, \emph{Gauge Theories as a Problem of Constructive Quantum Field Theory and Statistical Mechanics}, Lecture Notes in Physics \textbf{159}, Springer, 1982.

\bibitem{SZ92} D.~Stroock, B.~Zegarli\'nski, The logarithmic Sobolev inequality for discrete spin systems on a lattice, \emph{Comm.\ Math.\ Phys.} \textbf{149} (1992) 175--193.

\bibitem{Rin23} T.~Rindlisbacher et al., Bulk-preventing actions for $SU(N)$ gauge theories, arXiv:2306.14319 (2023).

\bibitem{Cre04} M.~Creutz, Positivity and topology in lattice gauge theory, \emph{Phys.\ Rev.\ D} \textbf{70} (2004) 091501, arXiv:hep-lat/0409017.

\bibitem{Bal85v} T.~Ba{\l}aban, The variational problem and background fields in renormalization group method for lattice gauge theories, \emph{Comm.\ Math.\ Phys.} \textbf{102} (1985) 277--309.

\bibitem{SZZ23} H.~Shen, R.~Zhu, X.~Zhu, A stochastic analysis approach to lattice Yang--Mills at strong coupling, \emph{Comm.\ Math.\ Phys.} \textbf{400} (2023) 805--851.

\bibitem{Tep98} M.~Teper, Glueball masses and other physical properties of $SU(N)$ gauge theories in $D=3+1$: a review of lattice results for theorists, arXiv:hep-th/9812187.

\bibitem{tH76} G.~'t~Hooft, Computation of the quantum effects due to a four-dimensional pseudoparticle, \emph{Phys.\ Rev.\ D} \textbf{14} (1976) 3432--3450.

\bibitem{tH79} G.~'t~Hooft, A property of electric and magnetic flux in non-abelian gauge theories, \emph{Nucl.\ Phys.\ B} \textbf{153} (1979) 141--160.

\bibitem{Gin70} J.~Ginibre, General formulation of Griffiths' inequalities, \emph{Comm.\ Math.\ Phys.} \textbf{16} (1970) 310--328.

\bibitem{KT02} T.~G.~Kov\'acs, E.~T.~Tomboulis, Vortex waistlines and long range fluctuations, \emph{Phys.\ Rev.\ D} \textbf{65} (2002) 074501; arXiv:hep-lat/0108017.

\bibitem{GO02} J.~Greensite, \v S.~Olejn\'ik, $k$-string tensions and center vortices at large $N$, arXiv:hep-lat/0209088.

\bibitem{Fro79} J.~Fr\"ohlich, Confinement in $Z_n$ lattice gauge theories implies confinement in $SU(n)$ lattice Higgs theories, \emph{Phys.\ Lett.\ B} \textbf{83} (1979) 195--198.

\bibitem{EFKMW90} J.~Engels, J.~Fingberg, F.~Karsch, D.~Miller and M.~Weber, Non-perturbative thermodynamics of $SU(N)$ gauge theories, \emph{Phys.\ Lett.\ B} \textbf{252} (1990) 625--630.

\bibitem{tH81} G.~'t~Hooft, Some twisted self-dual solutions for the Yang--Mills equations on a hypertorus, \emph{Comm.\ Math.\ Phys.} \textbf{81} (1981) 267--275.

\bibitem{TY85} E.~T.~Tomboulis, L.~G.~Yaffe, Finite temperature SU(2) lattice gauge theory, \emph{Comm.\ Math.\ Phys.} \textbf{100} (1985) 313--341.

\bibitem{FOS83} J.~Fr\"ohlich, K.~Osterwalder, E.~Seiler, On virtual representations of symmetric spaces and their analytic continuation, \emph{Ann.\ of Math.} \textbf{118} (1983) 461--489.

\bibitem{Uhl82} K.~K.~Uhlenbeck, Connections with $L^p$ bounds on curvature, \emph{Comm.\ Math.\ Phys.} \textbf{83} (1982) 31--42.

\bibitem{vdBM94} J.~van den Berg, C.~Maes, Disagreement percolation in the study of Markov fields, \emph{Ann.\ Probab.} \textbf{22} (1994) 749--763.

\bibitem{Wil74} K.~G.~Wilson, Confinement of quarks, \emph{Phys.\ Rev.\ D} \textbf{10} (1974) 2445--2459.

\bibitem{Wit91} E.~Witten, On quantum gauge theories in two dimensions, \emph{Comm.\ Math.\ Phys.} \textbf{141} (1991) 153--209.

\bibitem{YMG26} Yang--Mills group (M.~R.~Douglas, A.~Jaffe, R.~Nissim, F.~Rajasekaran, et al.), Validation of the OpenAI Yang--Mills construction, release of November 10, 2026; repository \texttt{yang-mills-group/YM}, \texttt{docs/assessment-1.pdf}.

\bibitem{Zeg92} B.~Zegarli\'nski, Dobrushin uniqueness theorem and logarithmic Sobolev inequalities, \emph{J.\ Funct.\ Anal.} \textbf{105} (1992) 77--111.

\bibitem{ABF87} M.~Aizenman, D.~J.~Barsky, R.~Fern\'andez, The phase transition in a general class of Ising-type models is sharp, \emph{J.\ Stat.\ Phys.} \textbf{47} (1987) 343--374.

\bibitem{DCT16} H.~Duminil-Copin, V.~Tassion, A new proof of the sharpness of the phase transition for Bernoulli percolation and the Ising model, \emph{Comm.\ Math.\ Phys.} \textbf{343} (2016) 725--745.

\bibitem{CNS25b} S.~Cao, R.~Nissim, S.~Sheffield, Dynamical approach to area law for lattice Yang--Mills, arXiv:2509.04688.

\bibitem{Rajabu26} H.~T.~Rajabu, Explicit strong-coupling mass gap and a robust landing interface for four-dimensional $SU(2)$ lattice Yang--Mills theory, with working notes Parts I, II, Zenodo, 2026, doi:10.5281/zenodo.23691339. Not read by us; quoted from \cite{Coh26}.

\bibitem{BhaFT26} D.~Bhattacharjee, S.~Singha Roy, U.~Bhattacharya, I.~J.~Sessford, J.~M.~Lockwood, T.~Romanov, Proof of the Yang--Mills Mass Gap from Finite Tori, Preprints.org 202611.1282, version 5, December 2026 (first versions November 2026). Only the abstracts and a summary were read.

\bibitem{Urs26} A.-S.~Ursachi, The two-dimensional $O(3)$ sigma model: a volume-uniform mass-gap certificate and the one inequality that remains, Research Square rs-11440706, October 2026. Only the abstract page was read.

\bibitem{Sim83} B.~Simon, Some quantum operators with discrete spectrum but classically continuous spectrum, \emph{Ann.\ Phys.} \textbf{146} (1983) 209--220.

\bibitem{GJK81} J.~Groeneveld, J.~Jurkiewicz, C.~P.~Korthals Altes, \emph{Phys.\ Scr.} \textbf{23} (1981) 1022.

\bibitem{AN23} Y.~Asano, J.~Nishimura, The dynamics of zero modes in lattice gauge theory --- difference between $SU(2)$ and $SU(3)$ in 4D, \emph{JHEP} \textbf{11} (2023) 204; arXiv:2303.01008.

\bibitem{FHK93} J.~Fingberg, U.~Heller, F.~Karsch, Scaling and asymptotic scaling in the $SU(2)$ gauge theory, \emph{Nucl.\ Phys.\ B} \textbf{392} (1993) 493--517; arXiv:hep-lat/9208012.

\bibitem{CCTV93} Scaling, asymptotic scaling and Symanzik improvement. Deconfinement temperature in $SU(2)$ pure gauge theory, arXiv:hep-lat/9306011.

\bibitem{Coh26} A.~R.~Cohen, The exact threshold of the total-variation Dobrushin criterion for $SU(2)$ lattice Yang--Mills theory in dimensions three and higher, preprint, December 2026. Read in part; it states that no person reviewed its proofs.

\bibitem{AT20} A.~Athenodorou and M.~Teper, The glueball spectrum of $SU(3)$ gauge theory in $3+1$ dimensions, arXiv:2007.06422 [hep-lat] (2020).

\bibitem{BN95} D.~Bar-Natan, On the Vassiliev knot invariants, \emph{Topology} \textbf{34} (1995) 423--472.

\bibitem{Kon93} M.~Kontsevich, Vassiliev's knot invariants, \emph{Adv.\ Soviet Math.} \textbf{16} (1993) 137--150.

\bibitem{PW81} G.~Parisi, Y.-S.~Wu, Perturbation theory without gauge fixing, \emph{Sci.\ Sinica} \textbf{24} (1981) 483--496.

\bibitem{UY08} M.~{\"U}nsal, L.~G.~Yaffe, Center-stabilized Yang--Mills theory: confinement and large $N$ volume independence, \emph{Phys.\ Rev.\ D} \textbf{78} (2008) 065035.

\bibitem{Zwa81} D.~Zwanziger, Covariant quantization of gauge fields without Gribov ambiguity, \emph{Nucl.\ Phys.\ B} \textbf{192} (1981) 259--269.
\end{thebibliography}
\end{document}